\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{counterexample}[theorem]{Counterexample}
\newtheorem{correction}[theorem]{Correction}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{hislayer}
\usepackage{bookmark}

\makeatletter
\renewcommand{\@pnumwidth}{2.8em}
\renewcommand{\@tocrmarg}{3.8em}
\renewcommand*{\l@section}{\@dottedtocline{1}{1.5em}{3.0em}}
\makeatother
\hypersetup{pdftitle={The Crossing of Tame Country},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={Book V: tame topology, stratified spaces and the geometry of forms}}

\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Ex}{\operatorname{Exit}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\findingfield}[2]{\par\medskip\noindent #1.\enspace #2\par}

\providecommand{\B}{\mathrm B}
\providecommand{\dR}{\mathrm{dR}}
\space
\usepackage{tome-onepass}
\begin{document}
\pagenumbering{Alph}
\hypersetup{pdftitle={Book V: The Crossing of Tame Country. Tame topology, stratified spaces and topoi, and the geometry of forms},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development; working version of 15 December 2026}}%
\begin{titlepage}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~V\par}
\vspace{8mm}
{\Huge\bfseries The Crossing\par of Tame Country\par}
\vspace{9mm}
{\large Tame topology, stratified spaces and topoi,\par and the geometry of forms\par}
\vfill
{\large AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
\vspace{2mm}
{\normalsize No human review.\par}
\vspace{7mm}
{\large Working version of 15 December 2026\par}
\vspace{2mm}
{\normalsize Unfinished. The series will be continued.\par}
\vspace{8mm}
\begin{withouthis}
\begin{minipage}{\textwidth}\small\seriesfrontnote\end{minipage}\par
\end{withouthis}
\end{titlepage}
\frontmatter
\chapter*{Scope}
\addcontentsline{toc}{chapter}{Scope}

This volume was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 9--14 December 2026. Some of its results were first written down in unpublished AI-written notes of November and December 2026 that are not cited; the tome gives their complete proofs. No human expert has checked its mathematics. Several proofs rest on finite computations; the text states each computation and its result. The programs are not part of this deposit, since Hexagon takes no code; they are kept with the records of the runs that wrote the chapters and are available on request.

We study the reconstruction of geometric objects from their strata,
neighborhoods and incidence data. The open-diagram comparison is governed
by the colimit of the represented opens in the sheaf infinity-topos.
Its stalks are the membership nerves. The restriction functor, the
comparison of mapping spaces and singular realization provide explicit
maps through which we measure the information retained by those nerves.

The descent arguments rest on Lurie's universal descent theorem and
Seifert--van Kampen theorem, Dugger and Isaksen's theorem on open
hypercovers, and Macpherson's atlas formulation. We identify the precise
source of each construction where it enters the proof. In particular,
the Hilbert-cube obstruction is the example of Lurie and Macpherson;
the countable cylinder construction makes its failed mapping-space
comparison explicit.

Hua's depth-two tube example leaves a sheaf-topos formulation as a
question. We construct its missing normal restriction map explicitly,
both for successor pairs and for the specified larger incidence diagram
\cite[\S74, Counterexample~74.3 and its proof, p.~376]{IS_Hua}.
Michel Hua is the sole contributor to the cited paper. His production declaration attributes the formal and written proofs to Claude Opus~5.5 under his direction and describes his editorial review and responsibility \cite[p.~430, declaration on the use of artificial intelligence]{IS_Hua}. We retain his result and method credits at each use and identify the human mathematical inputs on which the arguments depend.
Closed-open gluing is the Artin--Wraith construction recorded by
Johnstone; synchronized neighborhood descent uses the finite-bilimit
exactness theorem of Descotte, Dubuc and Szyld. Quinn supplies the
homotopy-link reconstruction, while Volpe's fiberwise cone formula and
Lurie's exit-path descent supply the recursive collar assembly.
The closed-intersection classification uses Buneman's tree
reconstruction and the stable-graph descriptions of
Chan--Galatius--Payne and Jansen. We give the maps and the precise
hypotheses at each application.

The finite comparisons also address Grothendieck's questions on
category-indexed hypercovers. Caramello's flatness criterion and the
classical simplicial methods of Curtis, Goerss and Jardine underlie
the classifications and matching calculations. The comparison with
Artin--Mazur homotopy types uses Barnea, Harpaz and Horel, together
with Barnea and Schlank. For the finite-set generators, Grandis's
complete presentation supplies the relation dictionary; explicit
functors and finite models settle the proposed smaller lists.

Closed unions of whole original strata in a metric space with a finite closed
filtration are forward tame and carry the stated ordinary-holink fibration
systems under the pairwise hypotheses. The proof uses Quinn's approximate
lifting lemma, with the relative parameter correction proved here,
\cite[Definition~3.1 and Lemma~3.3, pp.~469--471]{Quinn}, and
May--Sigurdsson's form of Clapp's ex-fibration pushout theorem
\cite[Proposition~8.2.1(ii), author pp.~104--105]{BVMaySigurdssonAuthor}.
For every \(n\ge4\) and finite \(B\subset S^1\), the contractible-page
construction gives smooth and PL Hurewicz maps on the standard
\(S^n\times S^1\), with one singular point over each prescribed value,
standard regular sphere fibers, and an explicit conjugacy between the
realizations. Mazur supplies the four-dimensional page
\cite[author manuscript, physical pp.~2--3]{BVsfMazur2025}; Hirsch's
transversality and isotopy theorems
\cite[Chapter~3, Theorem~2.7, pp.~79--80; Chapter~8,
Theorem~1.3, p.~180]{NCHirsch1976} and Milnor's cancellation and disk
theorems \cite[Theorem~5.4, p.~48; Proposition~A,
pp.~108--109]{BVsfMilnor1965} standardize the smooth construction.
Whitehead's triangulation theorems identify the actual PL structures
\cite[Theorems~6--8 and addendum, pp.~821--823]{BVsfWhitehead1940}.
Ferry's strong-regularity method, using Michael's selection theorem
in the form stated there, gives the covering-homotopy property through
the complete-range argument written here
\cite[Theorem~1, pp.~373--374; Theorem~2.4 and Proposition~2.5,
pp.~374--375; Proposition~3.1, pp.~376--378]{BVsfFerry1978}.
The low-dimensional quotient charts use Hirsch's surface classification
\cite[Chapter~9, Theorem~3.5, pp.~204--205]{NCHirsch1976}, with its
annular-complement step completed explicitly. Cannon's double-suspension
theorem supplies the specified manifold-factor comparisons in the
nonmanifold-fiber and specified-face examples
\cite[Theorem~1.5, p.~833; Corollary~3.6, p.~838]{CMCannon1978}.

Husch's collapsed-arc construction is compared with the collapsed-page
construction by the displayed map over the circle and its lifted homotopies
\cite[pp.~155--156]{BVsfHusch1976}.
Ferry's PL factor criterion and the proper corner-submersion criterion
of Goodwillie, Igusa, Malkiewich and Merling are implemented by the
specified link and coordinate maps. The complete indexed regular
system is constructed with compatible fields and their flow inverses.

The compact ambient-orbit contraction uses Munkres's quotient and
compactness tools through its explicit radial maps and their inverses
\cite[Theorems~22.2 and~26.6, pp.~142,167]{C4MunkresTopology2000}.
The finite partition examples use Hatcher's local homology and
Matou\v{s}ek's moment-curve realization
\cite[Theorem~2.26, p.~126]{HatcherAT}
\cite[Proposition~7.4 and Exercise~7.5, p.~28]{C4MatousekTopology2014}.
Their conical charts use the convention of Chataur, Saralegi-Aranguren
and Tanr\'e, including that source's attribution to Siebenmann
\cite[Definition~1.10, pp.~5--6]{C4ChataurSaralegiTanre2019}.
Prescribed triangulations use Coste's theorem and Rourke--Sanderson's
subdivision extension
\cite[Theorem~4.4, pp.~42--44]{CosteHardt}
\cite[Theorem~2.14 and Lemma~2.17, pp.~17,19]{CMRourkeSanderson1972}.
The smooth-locus transport retains Fernando's Nash statement
\cite[Lemma~2.3, p.~7]{C4FernandoNash2018}.
The cusp model is identified with Montaldi's classical example by
\((x,y)\mapsto(-3x,2y)\), with inverse \((u,v)\mapsto(-u/3,v/2)\);
the exceptional-point and partition counts are then calculated explicitly
\cite[\S2.4, pp.~26--27; Figure~B.5, p.~346]{C4MontaldiSBC2021}.

The period comparison in Chapter~\ref{chap:period-comparison} has six
exact image dimensions and nine transcendence-degree upper bounds.
Its joint-motivic construction uses Andr\'e's motivated category and
Deligne--Milne's tensor torsors; the real comparison is related by
explicit maps to Brown--Dupont's real-Frobenius construction.
A rational elliptic curve contradicts five entries in the numerical
strong prediction on Grothendieck's cote~18. The product-image,
closed-incidence and actual-fiber proofs are printed with their
comparison maps. Arithmetic genericity of a specified period point
remains open at the scope stated in that chapter.

Section~\ref{c3lefschetz-v1:chapter} determines the full rational
operator algebra on the displayed finite collection of Lefschetz strings
and the integral order on the three-dimensional lattice.
Its nine integer coordinates give additive index \(256\) and an exact
membership test. The polynomial realization is related to Pavel
Etingof's operators by an explicit intertwiner and its image lattice;
Martin Kassabov's matrix-unit formula is specialized with its exact
inverse presentation. Stephen Doty and Anthony Giaquinto's divided-power
Schur algebras and Petrenko and Sidki's reduction map are compared through
the displayed algebra and lattice maps
\cite{C3LFIv1Etingof,C3LFIv1Kassabov,C3LFIv1DotyGiaquintoRankOne,C3LFIv1DotyGiaquintoGeneral,C3LFIv1PetrenkoSidki}.

Section~\ref{c3elliptic-v1:chapter} gives the elliptic splitting scalar,
its full basis and isogeny transformations, and its zero locus in the
specified Weierstrass coordinates.
Nicholas M. Katz's description of the antiholomorphic line is carried
to this scalar by \(h=-S/12\), with inverse \(S=-12h\), and by the
explicit sign change for second-kind periods
\cite[Lemma~1.3.6, pp.~467--468]{C3EllipticKatz1976}.
Abdellah Sebbar and Khalil Besrour's complete zero lemma is transported
through the exact period multiplier and the two elliptic \(j\)-fibers
\cite[Lemma~8.1, pp.~25--26]{C3EllipticSebbarBesrour2026}.
The complete period, Fourier, boundary and automorphism proofs are
printed with their inverse comparison maps.

Section~\ref{c3elliptic-v1:cm-section} gives the opposite-line scalar
over the algebraic field of a CM model and the exact field generated by
its periods and quasi-periods. Masser's Theorem A1 and table are related
by \(\Psi=(g_2/g_3)h\) and its inverse on \(g_2g_3\ne0\)
\cite[Appendix One, (100), Theorem A1, p.~114; table, p.~121]{C3EllipticCMMasser1975}.
Katz's projector and the two automorphisms for vanishing invariants
complete the opposite-line comparison
\cite[4.0.1, pp.~499--500; Lemma~4.0.7, p.~501]{C3EllipticKatz1976}.
Chudnovsky supplies the algebraic-independence input
\cite[conventions, p.~339; Section~2A, Theorem~1 and Corollary~2, p.~343]{C3EllipticCMChudnovsky1980}.
The full descent, the explicit degree-two endomorphism and both inverse
maps of period fields are printed in the section.

The method credits in the same section identify Katz's period-determinant
and eigenspace arguments, Silverman's construction by the invariant
function field, and V\'elu's degree-two quotient after the displayed
coordinate changes and their inverses
\cite{C3EllipticKatz1976,C3EllipticSilverman2009,C3EllipticVelu1971}.
The passage from the CM period relations and Legendre to algebraic
independence is compared with Bertrand's deduction
\cite[Sections 3--4, (7), (8), (11)--(12)]{C3EllipticCMBertrand1975_1976}.
Masser's Taylor-coefficient convention and the known Hurwitz correction of Silverman are followed through the opposite scalar, the explicit
example, the period field and the transcendence conclusion. Each of
these conclusions retains the full proof printed there.

Chapter~\ref{chap:interval-supports} studies Grothendieck's point-and-interval
supports through the explicit split order and Jen\v ca's proper quotients.
Michel Hua's paper supplies the printed point-and-interval
relation, the finite path obstruction and the point-representation theorem
\cite[\S86, Theorem~86.1, p.~414, and Counterexample~86.3, p.~416;
\S87, pp.~417--420]{IS_Hua}.
The endpoint map, split trace and atomic representation are compared by
their actual inverse maps. Dacey's maximal-orthogonal-set criterion
\cite[Theorem~3.3, p.~5]{IS_Jenca} gives the classification for bases whose
chains are all finite; the Boolean classification holds for every base.
Harding's interval-intersection criterion
\cite[Proposition~2.1, pp.~96--97]{IS_Harding} and the completed Kalmbach
construction of Harding and Kornell
\cite[Definitions~3.6--3.7 and Proposition~3.13, pp.~1116--1118]{IS_HK}
give the completion comparisons. The punctured countable square supplies
the infinite bounded nonlattice with Dacey proper-quotient space requested
by Jen\v ca's Conjecture~1 \cite[p.~13]{IS_Jenca}; the trace and its inverse
also prove orthomodularity of its full support lattice.

The same chapter verifies every axiom of the displayed eight-stratum
figure before calculating its failed open-support intersection and
relative-complement formulas. A separate eighteen-element ortholattice
has an orthogonal pair with no join in the Boolean-subalgebra order of
Harding, Jen\v ca and Lindenhovius
\cite[Definitions~2.4 and~3.1, pp.~2--3]{IS_HJL}.
Its complete polarity, Boolean-table, vertex-membership and neighborhood
proofs give the exact failure of Claim~4 in their Theorem~3.2, p.~4.
The Boolean inclusion also tests the specified functor and identity
counit by their forced set map. The four proof routes, the larger
twenty-six-element model and the split and deletion comparisons are
related by explicit operation-preserving maps and their stated inverses.

Chapter~\ref{chap:height-two-correspondences} answers the height-two
product, orthocomplementation and span questions in Grothendieck's
cote~156-9 by explicit relation maps and their inverses
\cite[cote~156-9, his pp.~94,97--100,104]{GrothCote156-9}.
The rectangular join-map enumeration carries the four square families of
Pinz\'on, Quintero, Ram\'irez, Rueda and Valencia to unequal factor sizes
\cite[Theorem~1, pp.~5--8]{Q13PinzonEtAl2022}.
The atom comparison retains Kaarli and Radeleczki's credit to Foreman
\cite[Example~5, p.~8]{Q13KaarliRadeleczkiRevision}; the threshold maps
are related by the displayed order reversal to Shmuely's construction
\cite[\S5, pp.~217--219]{Q13Shmuely1974}.
Ischi supplies the lower and upper weak products and the prior
orthocomplementation method
\cite[Definition~2.7 and Theorems~3.6,4.4]{Q13IschiOC2011}
\cite[Lemma~3.4 and Theorem~3.18]{Q13IschiWT2011}.
The adjoint dictionary is compared with Paseka and Vetterlein's
orthoset maps, and the span witness with Botur, Paseka and Smolka's
image factorization
\cite[Lemmas~3.6--3.7, p.~15; pp.~30--32]{Q13PasekaVetterlein2025v3}
\cite[Proposition~4.4, pp.~13--14]{Q13BoturPasekaSmolka2025v2}.
The chapter proves every comparison and both inverse identities at the
stated scopes.

Chapter~\ref{chap:q14-signed-cells} reconstructs regular cells and their
prescribed orientation incidences from spherical lower intervals and
the diamond and endpoint equations. Bj\"orner supplies the sphere
criterion and cone realization; Chandler supplies the balanced-coloring
and normalized sign-change method
\cite[Proposition~3.1, p.~11]{Q14CellsBjorner1984}
\cite[Definition~4.20 and Proposition~4.22, pp.~14--15]{Q14CellsChandler2019}.
The full proof gives the characteristic maps, inverse face maps, and
integral orientation generators. Clark--Tchernev's cellular-to-poset
chain comparison is identified by its boundary map and cone inverse,
with the degree shift and apex-order sign written explicitly
\cite[Theorem~1.6 and Lemma~1.9, pp.~6--10]{Q14CellsClarkTchernev2013}.
The flag-product comparison with Speyer is proved on closed triangulated
lower spheres with integral signs \cite{Q14CellsSpeyer2015}.
The chapter also computes the exact ordered pairs deleted from
Grothendieck's oriented predicates by orbit disjunction, and transports
Hua's polarity calculations by maps with explicit inverses on closed
supports \cite[cote~156-8, scans~4,6,8--9]{GrothCote156-8}
\cite[\S87, pp.~417--420]{IS_Hua}.
Hatcher's topological and homological methods and the formal-concept
closure method of B\v{e}lohl\'avek, Ganter, Rudolph and Stumme are credited
where used.

Chapter~\ref{chap:lower-set-maps} proves the established correspondence
between complete homomorphisms of lower-set lattices and monotone maps
in the opposite direction
\cite[Corollary~5.9(1), p.~79]{C4LowerErne1991}
\cite[Proposition~2.2, preprint p.~9]{C4LowerEGP2007}.
The principal-generator construction, the lower adjoint, and the
upper-set formulation are connected by explicit maps with both inverses
\cite[Theorem~2.4, p.~965]{LowerSetsBezhanishviliHarding2020}.
The complete proof is on p.~\pageref{proof:forms-downset-maps};
the same chapter gives all empty cases, exact images, and the fibers of
the comparison for preorder targets.

Chapter~\ref{chap:cell-refinements} proves Grothendieck's retained-cell
extension formula for finite definable figures and their common-refinement
property.  The proof of Theorem~\ref{cf:main} is on
p.~\pageref{proof:cf:main}, using the complete extension and triangulation
arguments in the same chapter.
Coste's compatible triangulation theorem supplies the geometric input
\cite[Theorem~4.4, pp.~42--44]{C4RefCoste}.
The chapter gives the precise maps to Baro's relative normal triangulation,
the cone construction of Delfs and Knebusch, and the finite relative
construction of Hofmann
\cite[Proposition~5.4, preprint pp.~17--18]{C4RefBaro}
\cite[Lemma~II.4.3, pp.~110--111]{C4RefDelfsKnebusch}
\cite[Theorem~3.36, pp.~47--50]{C4RefHofmann}.
Where it uses Coste's and Baro's proofs, it also states the restriction
to positive radii and the relative index set that those proofs need.

\paragraph{The manuscripts and the act of writing.}
In his BnF--SMF lecture of 22 January 2025, Bertrand Toën presents
\emph{Topos stratifiés} as a manuscript of 1981, or perhaps a little
later, and \emph{Vers une géométrie des formes} as a text of 1986.
He emphasizes the questions about geometric form and the further study
invited by these manuscripts
\cite[18:57--19:34]{ToenBnF2025}. This historical account accompanies
the primary manuscript passages used here
\cite[cote~151, scans~11--15,54--65,69]{GrothCote151}
\cite[cote~150, scans~67--71]{GrothCote150}.

Toën's closing slide describes discovery through
``simplement regarder, et écrire en regardant''
\cite[slide at 76:38--77:20]{ToenBnF2025}.
In his spoken introduction to the quotation he attributes it to a letter
from Grothendieck to Jean-Pierre Serre in 1985
\cite[76:02--76:05]{ToenBnF2025}.
The quoted words are those on the slide.
We have not located the letter itself; its date and page are not known.
John Alexander Cruz Morales follows Grothendieck's notion of space from
schemes and toposes through tame topology to the geometry of forms
\cite{CruzMorales2021}.
These remarks place the written investigations in context; the
mathematical arguments below cite their own exact manuscript passages
and established inputs.

The exceptional CM branch of Masser's modular equation is treated in
Section~\ref{sec:c4-masser-normalization}. The complete local calculation
gives the corrected cubic-coefficient quotient and an exact counterexample
to the undivided printed formula. The coordinate, kernel, derivative and
period transports carry the correction through every scalar formula
\cite[Appendix One, pp.~113--122]{C3EllipticCMMasser1975}.

Chapter~\ref{chap:elliptic-horizontal-jets-public} proves the complete
horizontal-jet statement in the unshifted Legendre basis. Katz's connection
and eigenline method, Christol's residue count, and Lam--Litt's theorem on
integral flat sections are identified through explicit maps of curves,
bases, coefficient rings and completions
\cite[Section IV, pp.~370--371]{C4JetsKatz1978}
\cite[Sections III--IV, pp.~3--8]{C4JetsChristol1987}
\cite[Theorem 4.1.1 and Section 4.3]{C4JetsLamLitt2025}.
Franc, Gannon and Mason's carry construction also yields the exact
coefficient witness after the explicit substitution
\(H(z)\mapsto H(4s^2)\)
\cite[Theorems 3.4 and 4.2, pp.~9 and 11--13]{C4JetsFrancGannonMason2017}.
The integral de Rham frame is constructed on two affine opens covering
the projective family, and the coefficient calculation determines the
first obstruction at every prime congruent to \(3\) modulo \(4\).

\chapter*{Plan of the tome}
\addcontentsline{toc}{chapter}{Plan of the tome}
\label{ch:plan-of-tome}

This plan follows the chapters in their reading order. A printed chapter is
present at the stated page; its statements retain the individual scopes and
proof status recorded in the chapter. The later chapters named below collect
the remaining source families by subject. 

\newcommand{\planprintedchapter}[4]{%
  \par\addvspace{\medskipamount}\Needspace{4\baselineskip}%
  \noindent\textbf{Chapter~\ref{#1}. #2}\par\nobreak
  \noindent #3\quad Manuscripts: #4.\quad Printed, p.~\pageref{#1}.\par}

\section*{Printed chapters}

\planprintedchapter{ch:open-diagrams}{Strata, tubes and descent}
{Open diagrams, membership nerves, synchronized tubes, closed reconstruction and categorical comparison maps provide the descent criteria used throughout the tome.}
{cotes~120, 150 and~151}

\planprintedchapter{ch:ordered-reconstruction}{Component orders and coherent stratified reconstruction}
{Component orders, coherent flag spaces, controlled collars, resolved links and singular-fiber constructions give the explicit geometric reconstruction maps.}
{cotes~147 and~150}

\planprintedchapter{ch-collar-choices-and-concordances}{Collar choices and concordances}
{Strict collar spaces, concordances, coefficient extension, metric regularization and frontier partitions are developed with their full comparison and obstruction proofs.}
{cotes~119 and~121}

\planprintedchapter{chap:period-comparison}{Six comparison-image dimensions and five failures of Grothendieck's predictions using Andr\'e and Deligne--Milne}
{The chapter computes comparison-image dimensions, period fields, integral Lefschetz operators, elliptic theta coefficients, ordinary Frobenius corrections, the exact algebraic image of crystalline abelian lifts, the non-CM absolute Frobenius obstruction at every unramified good place, the complete weighted density classification for arbitrary rank-one projectors, and harmonic Maass primitives through their exact source and coordinate maps.}
{cote~18}

\planprintedchapter{chap:elliptic-horizontal-jets-public}{Legendre CM horizontal series fail superlinear integrality, after Katz, Christol and Lam--Litt}
{The two horizontal Legendre series at the specified CM point are computed and their denominator valuations determine the integral-jet obstruction.}
{cote~18, through the preceding period comparison}

\planprintedchapter{chap:interval-supports}{A countable witness to Jen\v ca's interval conjecture and an orthogonal pair without a join in the Harding--Jen\v ca--Lindenhovius order After Grothendieck, Dacey, Jen\v ca, Harding, Kornell and Hua}
{Split orders, proper quotients, Kalmbach completion and explicit finite and countable models give the interval-support classifications and order obstructions.}
{cote~156-7}

\planprintedchapter{chap:height-two-correspondences}{Grothendieck's height-two correspondences: Pinzón--\allowbreak Quintero--\allowbreak Ramírez--\allowbreak Rueda--\allowbreak Valencia counts, Ischi products, and a span obstruction}
{Height-two join maps and polar-closed relations are classified and counted, with explicit product comparisons and the complete span obstruction.}
{cote~156-9}

\planprintedchapter{chap:q14-signed-cells}{Bj\"orner's sphere criterion and Chandler's sign changes characterize oriented regular cells}
{Spherical lower intervals, signed incidence equations and orientation lifts give the reconstruction of oriented regular cells.}
{cote~156-8}

\planprintedchapter{chap:lower-set-maps}{Complete homomorphisms of lower-set lattices determine order maps}
{The inverse-image correspondence recovers monotone order maps from complete homomorphisms of lower-set lattices, with all empty operations retained.}
{cote~156-6}

\planprintedchapter{chap:cell-refinements}{Extensions and common refinements of definable figures}
{Finite definable figures admit the prescribed replacement and common-refinement constructions through their explicit carrier maps.}
{cotes~156-4 and~156-6}

\planprintedchapter{q14events:chapter}{Grothendieck's finite figures are prime-event configurations exactly under local distributivity, via the Birkhoff and Nielsen--Plotkin--Winskel representations}
{Bounded joins and local distributivity are related by inverse maps to prime-event configurations and their ideal completions.}
{cote~156-4}

\planprintedchapter{q14boundary:chapter}{Nonempty connected boundaries are detected by incidence zigzags: the component maps of Alexandroff, McCord, Barmak and May}
{Finite incidence zigzags compute the components of nonempty cell boundaries through the specified order and realization maps.}
{cote~156-8}

\planprintedchapter{chap:mccord-weak-equivalence}{McCord's weak equivalence for arbitrary Alexandrov posets}
{The minimum-support map from an arbitrary order complex to its Alexandrov poset is proved a weak equivalence by a complete relative carrier argument.}
{cotes~150 and~156-8, as the order-topology context}

\planprintedchapter{chap:magazines-ateliers}{Grothendieck's magazine--atelier comparison and bounded primality}
{The magazine--atelier constructions and their inverses transport bounded-prime strata, carriers and admitted figures.}
{cotes~156-4, 156-6, 156-7 and~156-8}

\planprintedchapter{chap:literal-finite-figure-obstruction}{Grothendieck's finite figures: a six-element representation obstruction}
{A six-element ordered system supplies the full axiom calculations and the exact missing configurations in the literal finite-figure representation.}
{cote~156-4}

\planprintedchapter{chap:refinement-data}{Refinement and disjointness beyond event data}
{Explicit relation expansions and polar formulas determine the refinement, subdivision and primitive-disjointness data attached to event configurations.}
{cotes~156-6, 156-7 and~156-8}

\planprintedchapter{chap:simplicial-recognition}{Simplicial recognition and the polyhedral axioms}
{Vertex sets, finite Boolean principal intervals and meets give the inverse face-poset constructions and the precise polyhedral examples.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:signed-diamonds-global-links}{Signed diamonds and global links}
{The signed torus-boundary model and the regular complex with a disconnected global link give complete local and global incidence calculations.}
{cote~156-8}

\planprintedchapter{chap:oriented-lowdimensional}{Oriented graphs and two-dimensional maquettes}
{Oriented graphs, directed boundary cycles and infinite paths describe low-dimensional maquettes with their exact sign and regularity conventions.}
{cote~156-8}

\planprintedchapter{chap:poset-boundaries}{Posets, flags and connected boundaries}
{Comparability paths compute Alexandrov and realization components, and the two flag constructions retain their precise boundary and incidence scopes.}
{cote~156-8}

\planprintedchapter{chap:definable-cells}{Definable cells, carriers and supports}
{Finite definable frontier partitions supply the cell figures, least carriers, full point-support lattice and geometric component correspondence.}
{cotes~156-4, 156-5, 156-6, 156-7 and~156-8}

\planprintedchapter{chap:cell-axioms}{The chronological axioms of the cell model}
{The successive figure, subdivision and magazine axioms are checked on the complete definable cell model with their original quantifiers.}
{cotes~156-4, 156-6, 156-7, 156-8 and~156-9}

\planprintedchapter{chap:abstract-calculus}{Abstract refinement calculus}
{Restriction maps, downset replacement and mixed incidence--subdivision cycles are determined by the prime carrier calculus.}
{cotes~156-4 and~156-7}

\planprintedchapter{chap:filtered-atlases}{Restricted atlases and filtered gluing}
{A countable restricted atlas gives the complete finite gluing calculations and the omitted stationary-union obstruction.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:abstract-components}{Components of abstract figures}
{Least strata and multistratum-support hypergraphs give the component maps for arbitrary admissible families and ateliers.}
{cotes~156-5 and~156-8}

\planprintedchapter{chap:extension-objects}{Extension diagrams and figure objects}
{The two-object model enumerates all figure realizations of the extension diagram, including its nonunique fibers and greatest extensions.}
{cote~156-7}

\planprintedchapter{chap:incidence-components}{Incidence components of full set-theoretic figures}
{Explicit finite incidence paths classify every component of elementary admissible families on an arbitrary ambient set.}
{cote~156-5}

\planprintedchapter{chap:zorn-extensions}{Extending subdivisions in a full magazine}
{Least carriers and the support-witness law construct extensions of subdivisions in the full figure family by Zorn's lemma.}
{cotes~156-6 and~156-8}

\planprintedchapter{chap:relational-equivalences}{Strong relational presentations of magazines}
{The strong primed and unprimed relation systems are reconstructed by inverse definitions, including all attached-atelier operations.}
{cote~156-8}

\planprintedchapter{chap:local-equivalence}{Local reconstruction from lieux}
{The lieu graph, open shadows and least carriers recover the local strong magazine and its chosen prime atelier.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:missing-transitivity}{The missing internal-transitivity hypothesis}
{A complete five-object carrier table identifies the internal-transitivity gap in the primary local-reconstruction argument.}
{cote~156-8}

\planprintedchapter{chap:weak-primed}{Why comparable pairs do not suffice}
{Three finite relation systems compute the full failures of the weakened comparable-pair and divisible formulations.}
{cote~156-8}

\planprintedchapter{chap:gluing-without-l3}{Gluing without local separation}
{A four-figure prime atelier verifies arbitrary unique gluing together with the stated failures of the local and relative separation clauses.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:preliminary-admissibility}{Residual coverage and admissibility}
{Residual partitions and an infinite tail family determine the exact coverage and least-stratum conditions for admissibility.}
{cote~156-5}

\planprintedchapter{chap:spatial-separations}{Spatial deployments and divisibility}
{Ordered spatial deployments and all relevant carrier domains are calculated in the two complete spatiality and divisibility examples.}
{cotes~156-8 and~156-9}

\planprintedchapter{chap:primitive-subdivision}{Primitive subdivision and preservation of cosupport}
{The identity-subdivision model checks every chronological restriction, extension and gluing clause while computing its cosupports.}
{cote~156-4}

\planprintedchapter{chap:c4bis-restricted}{Finite atlases and unrestricted component assembly}
{The finite-subset atlas computes the image of component restriction and the full obstruction to unrestricted component assembly.}
{cotes~156-4 and~156-8}

\planprintedchapter{chap:primitive-carrier-failure}{Primitive restrictions without least carriers}
{The six-figure primitive system supplies all restrictions and extensions and its complete incomparable-carrier calculation.}
{cotes~156-4 and~156-7}

\planprintedchapter{chap:cont-bridge}{Grothendieck's final Cont system and the prime carrier core}
{The final Cont and prime-carrier presentations are related by inverse maps, with the five-object counterexample and dimension convention retained.}
{cotes~156-4 and~156-7}

\planprintedchapter{chap:l6-countermodels}{Four limits of the strong magazine axioms}
{Four finite strong magazines give complete calculations of point recovery, compatibility, support and extension failures.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:l6-status}{Strong magazines and the exact scope of L6}
{The strong magazine consequences are organized by their exact local, full-atlas, dimension and extension requirements.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:atstar-representation}{The corrected At-star representation}
{Prime ateliers and typed families of admissible set figures are related by the full inverse representation maps and membership repair.}
{cotes~156-5 and~156-6}

\planprintedchapter{chap:modern-c}{From carrier refinements to subdivision axioms}
{Carrier restrictions, maximal refinements and matching gluing give the complete transport to the chronological subdivision axioms.}
{cotes~156-4, 156-6 and~156-7}

\planprintedchapter{chap:sigma-gate}{The exact remaining condition on \(\Sigma\)}
{The required incidence-intersection deployment in the specified class \(\Sigma\) gives the exact remaining relative-compatibility test.}
{cote~156-6}

\planprintedchapter{chap:sigma-counter}{Restricted compatibility and the failure of At12}
{A seven-stratum model computes all figures, carriers and matching gluings at the exact failed \(\Sigma\)-compatibility implication.}
{cote~156-6}

\planprintedchapter{chap:optional-implications}{Optional axioms, lieu criteria and gluing}
{Relative shadows and carrier maps prove the displayed implication diagram and the finite and arbitrary-cover gluing comparisons.}
{cotes~156-6 and~156-7}

\planprintedchapter{chap:support-dictionary}{The hypotheses behind the support dictionary}
{Arbitrary-figure, elementary and lieu support witnesses are compared by exact restriction maps and the complete infinite example.}
{cotes~156-6 and~156-8}

\planprintedchapter{chap:typed-spatial}{Reconstruction from ordered spatial deployments}
{Orthogonality labels on principal incidence ideals reconstruct the spatial refinement relation and every least carrier.}
{cote~156-9}

\planprintedchapter{chap:cographs}{Cographs and orthomodular support lattices}
{Products and horizontal sums compute support lattices of finite cographs, followed by the full five-point Boolean example.}
{cote~156-9, as the support-lattice context}

\planprintedchapter{chap:spatial-figures}{Spatios and saturated correspondences}
{Complete ortholattices, orthosets and saturated support-valued correspondences are related through inverse object and arrow constructions.}
{cote~156-9}

\planprintedchapter{chap:support-criteria}{Basis and neighborhood tests for supports}
{Orthogonal bases and neighborhood intersections give the exact orthomodularity and Booleanity tests for arbitrary orthosets.}
{cote~156-9}

\planprintedchapter{chap:external-support}{Faithful external supports and complement coverage}
{The complete two-object model checks normalized faithful external supports and the failed complement-coverage clause.}
{cote~156-8}

\planprintedchapter{chap:interval-axioms}{The interval magazine and its figures}
{Point and interval symbols, endpoint order and least carriers give the full interval magazine and its arbitrary figures.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:clique-supports}{Clique complements and the maximal-clique test}
{Maximal cliques and their neighborhoods give the full relative-complement criterion and the explicit eight-point comparison.}
{cotes~156-8 and~156-9}

\planprintedchapter{chap:eight-strata}{Eight strata and twenty supports}
{The four-point interval construction supplies all twenty supports, every figure-splitting calculation and its eight-point graph representation.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:finite-flags}{Finite flags and an infinite support obstruction}
{Full ambient polars prove the finite-flag identity and determine the complete countable obstruction and small interval examples.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:ten-element}{The ten-element reconstruction}
{The ten-element ortholattice is reconstructed with every bound and complement, together with the precise manuscript-reading comparisons.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:regular-open-supports}{Faithful refinement and regular-open supports}
{Double-polar closure identifies faithful-preorder supports with regular open sets and transports all complete Boolean operations.}
{cote~156-8}

\planprintedchapter{chap:lieu-supports}{Supports detected by lieux}
{Trace on the lieux and its inverse transport the complete support ortholattice and realize every orthoset as a lieu graph.}
{cote~156-8}

\planprintedchapter{chap:support-theorem}{The complete support-family criterion}
{The two-element test against an indexed orthogonal family determines every support-family operation and its incidence-coverage clause.}
{cotes~156-7 and~156-8}

\planprintedchapter{chap:lieu-atoms}{Lieu atoms and Boolean supports}
{Neighborhood inclusions characterize atomic lieu supports and the exact point-separation clause in the Boolean comparison.}
{cote~156-8}

\planprintedchapter{chap:orthomodular-supports}{Orthomodularity and universal support families}
{The orthomodular law is compared with all universal support-family operations and with the full actual-figure counterexample.}
{cote~156-9}

\planprintedchapter{chap:support-obstructions}{Two support obstructions and the older atelier axioms}
{The path and cycle models compute all figure supports and every older atelier clause used in the two support obstructions.}
{cotes~156-7, 156-8 and~156-9}

\planprintedchapter{chap:euler-curvature}{Curvature, isolated singularities and ends}
{The complete definable Gauss--Bonnet argument and cubic-horn calculation express ordinary Euler characteristic through curvature, singular densities and infinity.}
{the tame-topology setting of cotes~120 and~121; the theorem is credited to Pinheiro, Sampaio and da Silva}

\planprintedchapter{chap:conical-euler}{Conical ends and Euler characteristics}
{Recursive conical finiteness, compact-support comparisons and local-coefficient calculations give the complete end-link and Euler-characteristic formulas.}
{cote~93, scans~55--66}

\section*{Chapters to come}

The following chapters are still to be written. Further material from the manuscripts belongs to the printed subjects and is still to be treated.

\newcounter{plannedchapter}
\setcounter{plannedchapter}{\getrefnumber{chap:conical-euler}}
\newcommand{\planfuturechapter}[4]{%
  \stepcounter{plannedchapter}\par\addvspace{\medskipamount}\Needspace{4\baselineskip}%
  \noindent\textbf{Chapter~\arabic{plannedchapter}. #1}\par\nobreak
  \noindent #2\quad Manuscripts: #3.\quad To be written.\par}

\planfuturechapter{Tame function algebras and substitution structures}
{Finite-valued functions, analyzers, coefficient rings and their reconstruction maps are brought together at their exact source domains.}
{cotes~121, 153 and~155}{178}

\planfuturechapter{Pseudoline arrangements and relative positions}
{The extension spaces of labeled pseudoline arrangements are developed through signed polygon data, cellular surfaces and their realization maps.}
{cotes~80 and~154}{567}

\planfuturechapter{Networks, strings and topological realization}
{Abstract interval networks and topological strings are treated through their endpoint, conical-neighborhood and realization constructions.}
{cotes~156-1 and~156-2}{254}

\planfuturechapter{Cuttings, ordered words and planar trees}
{Cutting orders, Boolean endpoint data and noncrossing polygon pairings are developed with the complete word and tree correspondences.}
{cotes~154 and~156-3}{77}

\planfuturechapter{Surface sewing and Teichm\"uller coordinates}
{Marked surfaces, graphs, boundary circles and sewing parameters supply the coordinate constructions and geometric comparisons.}
{cotes~67 and~68}{552}

\planfuturechapter{Divided powers and cohomological comparisons}
{The remaining divided-power, descent, crystalline and cohomological constructions are assessed together with their exact arithmetic examples.}
{cotes~24, 25 and~66, with the published EGA and SGA sources cited at each use}{199}

\planfuturechapter{Surgery and manifold structure invariants}
{The retained surgery and structure-space arguments are developed at the full scope of their manifold and concordance invariants.}
{cotes~119 and~121, as the collar and concordance setting}{41}

\planfuturechapter{General workshops and correspondence calculus}
{Workshops, generalized supports, correspondences and their excision or realization constructions are assembled beyond the already printed special models.}
{cote~156-9}{263}

\space

\chapter*{New findings}
\addcontentsline{toc}{chapter}{New findings}

\paragraph{The exceptional modular coefficient and its exact witness.}
The complete Masser calculation proves the exceptional denominator
\(3\beta_{30}\), the ordinary formula, and every stated nonvanishing
condition. The coefficient-to-derivative map and its inverse explain the
separate factorial factor. For \(j=-12288000\), the exact corrected value
is \(\Psi=240/253\); the undivided formula gives
\(-1161948/64009\). The full proof, the modular-polynomial certificate
and the curve realization begin on
p.~\pageref{prop:c4-masser-corrected:proof} and
p.~\pageref{cex:c4-masser-undivided:proof}.

\paragraph{Integral horizontal jets in the Legendre coordinates.}
For every prime \(p\equiv3\pmod4\), the first nonintegral coefficients
are \(F_p\) and \(G_{p+1}\), each of valuation \(-1\).
The full proof on p.~\pageref{prop:cm-horizontal-jets:proof} identifies
the integral lattice, constructs all affine and projective inverse maps,
and proves the exact equivalence with the superlinear completed-ring
condition of Lam--Litt. In Franc, Gannon and Mason's carry construction, the case (a) calculation supplies the coefficient witness.

The following statements record the mathematical conclusions developed
here and their proof locations.
\begin{enumerate}[leftmargin=2em,itemsep=0.4em]
\item The colimit criterion characterizes full faithfulness and equivalence
for ordinary sheaves of spaces; Proposition~\ref{prop:internal-colimit-descent},
p.~\pageref{prop:internal-colimit-descent}.
\item For truncated sheaves, the exact tests for morphisms and for objects
differ by one homotopy degree; Theorem~\ref{agdesc:finite},
p.~\pageref{agdesc:finite}. The intersection bounds and explicit sharp
examples appear in Corollary~\ref{agdesc:intersections},
p.~\pageref{agdesc:intersections}.
\item Hypercomplete sheaves satisfy the pointwise membership criterion;
Theorem~\ref{agdesc:hypercomplete}, p.~\pageref{agdesc:hypercomplete}.
\item A countable Hilbert-cube diagram has contractible membership nerves
and a restriction functor that identifies two distinct components of a
mapping space; Theorem~\ref{thm:membership-not-descent},
p.~\pageref{thm:membership-not-descent}.
\item Hua's depth-two question has a sheaf obstruction detected by
normal maps with image cardinalities one and two;
Proposition~\ref{prop-normal-map}, p.~\pageref{prop-normal-map}.
The finite-fiber uniform comparison and its exact countable
counterexample are Propositions~\ref{prop:independent-finite-fibre-comparison}
and~\ref{prop:independent-earring-comparison}.
\item The stable graph types in which every nonempty pairwise
intersection of stratum closures is a single stratum closure are
classified in Theorem~\ref{graphv:classification} and
Corollary~\ref{graphv:closures}, p.~\pageref{graphv:classification}.
\item All finite coend comparisons, the exact shape test and subdivision
fillings are compared by their canonical morphisms in
Propositions~\ref{prop:all-finite-comparisons}, \ref{prop:shape-test}
and~\ref{prop:local-filling-subdivision},
p.~\pageref{prop:all-finite-comparisons}.
\item Tetik's unrestricted linked-space full-faithfulness assertion has
explicit endomorphism comparisons with three source components and four
target components, and with seven source components and twelve target
components. The omitted functors are exhibited in
Propositions~\ref{tetikv:empty} and~\ref{tetikv:nonempty},
p.~\pageref{tetikv:empty}. Tetik has confirmed to us that his Theorem~6.14 holds with
\(\infty\)-categories layered over the same poset as the target (p.~\pageref{tetikv:layered}).
\item The finite-forest comparison criterion is proved in
Proposition~\ref{prop:b5-forest}, p.~\pageref{prop:b5-forest}.
The adjacent classifications of flat systems are credited to Hora and Beke.
Examples~\ref{ex:b5-independent-matching} and~\ref{ex:b5-component-loss}
compute the individual matching failures and the exact loss under
the component map, p.~\pageref{ex:b5-independent-matching}.
\item Grothendieck's proposed finite-set relations have an all-degree
countermodel in Proposition~\ref{prop:b6-all-degree-countermodel},
p.~\pageref{prop:b6-all-degree-countermodel}.
The substitutions from Grandis's relations and the complete
three-object presentation appear in
Theorems~\ref{thm:b6-old-generator-isomorphism}
and~\ref{thm:b6-low-degree-presentation},
p.~\pageref{thm:b6-old-generator-isomorphism}.
Propositions~\ref{prop:b6-final-sigma-three}
and~\ref{prop:b6-earlier-151-003} compute the obstructions for the
alternative readings, p.~\pageref{prop:b6-final-sigma-three}.
\item Compactness and source lifting give the path-component order,
with an exact relative-closure criterion for the component incidence map;
Theorems~\ref{thm:oc-component-order} and
\ref{thm:oc-closed-embedding-criterion},
p.~\pageref{thm:oc-component-order}.
The compact sine-curve and connected-component quotient maps are computed
in Examples~\ref{ex:oc-nonclosed-component-piece} and
\ref{ex:oc-connected-collapse}, p.~\pageref{ex:oc-nonclosed-component-piece}.
\item The strict-chain augmentation gives coherent reconstruction,
with the geometric comparison credited to Lurie;
Theorem~\ref{bv:assembly:theorem}, p.~\pageref{bv:assembly:theorem}.
The explicit trivial and Hopf bundle diagrams compute every transition
functor and triple-overlap transformation in
Theorem~\ref{bv:assembly:circle-bundle-theorem},
p.~\pageref{bv:assembly:circle-bundle-theorem}.
\item Closed unions of whole original strata in a metric space with a
finite closed filtration are forward tame under the pairwise tameness
and ordinary-holink fibration hypotheses. Their holinks form the strong
compatible stratified systems of Theorem~\ref{bv:c4:whole-strata},
p.~\pageref{bv:c4:whole-strata}. The finite-poset conclusion uses the
explicit identity map after a linear extension. This supplies the
existence input for the flag and band germ constructions in
Theorems~\ref{bv:c4:flag-theorem} and \ref{bv:c4:band-theorem},
p.~\pageref{bv:c4:flag-theorem}.
The finite flag cover has a stalkwise exact sheaf resolution and a
strongly convergent cohomology spectral sequence in
Theorem~\ref{bv:c4:spectral-sequence},
p.~\pageref{bv:c4:spectral-sequence}.
\item For the complete selected iterated collars, the actual projection
identifies the flag neighborhood prospace with its resolved face;
Theorem~\ref{bv:c405:main}, p.~\pageref{bv:c405:main}.
The retained-boundary inclusion and the next positive-radius
incidence are constructed in Proposition~\ref{bv:c405:outer}
and Lemma~\ref{bv:c405:next-incidence}.
\item Projection control gives the actual ordered incidence category,
Theorem~\ref{thm:pc-order-equivalence}; the full smooth boundary
fibrations give the explicit blowdown dictionary,
Proposition~\ref{prop:pc-resolution-dictionary}.
Example~\ref{ex:pc-controlled-rotation} computes a controlled
isomorphism with no lift through the specified fixed radial resolutions.
\item The complete cylinder transition diagram has an explicit inverse
to its realization comparison, Proposition~\ref{prop:bvgh-cylinder-realization}.
The specified-face corner criterion is Proposition~\ref{prop:bvgh-corner-criterion},
and the category collage is Theorem~\ref{thm:bvgh-collage}.
\item Incidence groupoids retain graph and curve automorphisms and descend
to orbifold exits, Proposition~\ref{bv:i:exit-comparison}.
Proposition~\ref{bv:i:genus-four} computes the interior genus-four
quotient germ and its torsion local homology.
\item The normal-quotient comparison preserves the actual nested
kernel flag and every specified divisor sector,
Theorem~\ref{bv:nc:comparison}. Its radius and orbifold comparisons
have explicit coherent inverse maps. The displayed parabola tests the
proposed extension to arbitrary additional upper immersions.
\item The full coordinate-link resolution has a radial factor
diffeomorphic to a simple convex polytope and explicitly compatible
boundary products, Theorem~\ref{bv:rl:main}.
Its angular projection has displayed homotopy inverses, and the actual
spherical blowdown induces \(\mathbb Z^r\to0\) for \(r\geq2\).
\item For every \(n\ge4\) and every finite prescribed set of circle
values, the standard smooth and PL \(S^n\times S^1\) carry the constructed
Hurewicz maps with exactly one critical point over each prescribed value.
All regular fibers are standard spheres, and the exceptional fibers
have the proved nonmanifold cone germ;
Theorem~\ref{bv:sf:singular-maps}, p.~\pageref{bv:sf:singular-maps}.
The two maps are conjugate by the displayed source homeomorphism.
The stabilized pages and full controlled lifting argument are
Lemmas~\ref{bv:sf:alln:pages} and \ref{bv:sf:alln:control}.
The contractible-page quotient has an explicit Euclidean chart at the
collapsed point in dimensions zero through three,
Proposition~\ref{bv:sf:low-dimensional-collapse},
p.~\pageref{bv:sf:low-dimensional-collapse}.
The source-bundle obstruction in the labeled deployment is
Corollary~\ref{bv:sf:deployment}, p.~\pageref{bv:sf:deployment}.
The comparisons with Husch's construction give the actual quotient maps.
\item The completed incidence equations have explicit smooth and PL
examples whose source product collars fail. The proper smooth example
uses the source map \(u\mapsto u^2\) on the two prescribed horizontal
edges; Theorem~\ref{bv:cm:source-collars},
p.~\pageref{bv:cm:source-collars}. A trivialization of the entire face
diagram gives source collars by the displayed conjugation.
\item Cannon's double-suspension theorem supplies the specified
homeomorphism used to construct a proper bundle with nonmanifold fibers
and a manifold square with nonmanifold specified faces;
Theorems~\ref{bv:cm:suspension-factor},
\ref{bv:cm:nonmanifold-fibres} and \ref{bv:cm:nonmanifold-faces},
p.~\pageref{bv:cm:suspension-factor}. The PL projection charts and the
smooth face-preserving flows in Theorem~\ref{bv:cm:regular-sources}
give the positive result under its stated regularity hypotheses,
p.~\pageref{bv:cm:regular-sources}.
\item For the topological categories specified in
Theorem~\ref{bv:cm:categorical-components}, every nonidentity arrow
strictly increases component dimension and arrows induce a partial
order on connected components, p.~\pageref{bv:cm:categorical-components}.
The cone chart and its specified radial cut are compared by the maps
and inverse formulas in Theorem~\ref{bv:cm:cone-cut},
p.~\pageref{bv:cm:cone-cut}.
\item The compact cone example in Example~\ref{ex:bv:quinn-components}
records the exact failure of the component-union assertion. The
endpoint-preserving path completion is
Lemma~\ref{lem:bv:metric-limbo}, p.~\pageref{lem:bv:metric-limbo};
Section~\ref{bv:c4:whole-strata:VII} proves the required relative
parameter correction in Quinn's approximate-lifting argument,
p.~\pageref{bv:c4:whole-strata:VII}.
\item The marked collar and cone constructions have explicit contractions
and actual restriction--extension maps. Their eleven-arrow comparison
has five enriched equivalences and six failures detected on the six-torus;
Theorem~\ref{thm-concordance-eleven-arrows},
p.~\pageref{thm-concordance-eleven-arrows}.
\item The coefficient-extension maps preserve every homotopy group of
the finite PL models. Literal inclusion of PL concordances into definable
concordances induces the stated all-field component isomorphism;
Theorems~\ref{thm-concordance-pl-all-homotopy-coefficients}
and~\ref{thm-concordance-component-comparison},
p.~\pageref{thm-concordance-component-comparison}.
\item For every closed compact PL manifold over a fixed o-minimal real
closed field, the actual inclusion from jointly PL concordance families
to jointly definable families is a weak equivalence in all components;
Theorem~\ref{thm-concordance-pl-definable-all-fields},
p.~\pageref{thm-concordance-pl-definable-all-fields}.
Its proof constructs the full-boundary fillings and the actual field
and basepoint maps.
\item Compact parameter families with uniform spatial bounds admit
finite tagged-cube Lipschitz resolutions. The full scalar-variation
construction gives the explicit ordinary integer constant
\(C(d,n)=\prod_{\ell=0}^{d-1}(2(n+\ell)+5)\), with \(d=\dim P\);
Proposition~\ref{prop-metric-explicit-integer-bounds},
p.~\pageref{prop-metric-explicit-integer-bounds}.
The finite-join construction gives exact relative Hausdorff
regularization on parameter cubes in
Proposition~\ref{prop-concordance-relative-hausdorff-regularization},
p.~\pageref{prop-concordance-relative-hausdorff-regularization}.
\item Positive stabilization induces an isomorphism on PL concordance
components in dimensions at least six and a surjection in dimension five;
Theorem~\ref{thm-concordance-stabilization} and
Proposition~\ref{prop-concordance-five-stable},
p.~\pageref{thm-concordance-stabilization}.
For a torus of dimension at least six the displayed assembly maps give
the quotient of its mod-two group ring by the constant term;
Theorem~\ref{thm-concordance-torus-components},
p.~\pageref{thm-concordance-torus-components}.
\item Finite monomial bar cycles present the stable concordance component
group through the explicitly constructed Whitehead-spectrum comparison;
Corollary~\ref{cor-concordance-cycle-presentation},
p.~\pageref{cor-concordance-cycle-presentation}.
The countable coding and complete Moore presentations are given in
Theorem~\ref{thm-concordance-effective-countable-models},
p.~\pageref{thm-concordance-effective-countable-models}.
\item Every finite group presentation and word determines a certified finite
ordinary two-cycle in the displayed monomial model. Its stable concordance
class is zero exactly when the word is the identity; the finite-model
span, its induced homology map, and the literal inclusion into a
nine-dimensional PL regular neighborhood are constructed in
Theorem~\ref{thm-concordance-effective-two-cycles},
p.~\pageref{thm-concordance-effective-two-cycles}.
\item The literal PL-to-TOP maps for closed bases of dimension at most two
are weak equivalences in all components, with the specified effective
models; Theorem~\ref{thm-concordance-low-dimensional-comparison},
p.~\pageref{thm-concordance-low-dimensional-comparison}.
The unrestricted attachment comparison on ordinary real path components
and its explicit finite-family obstruction are proved in
Theorem~\ref{thm-unrestricted-attachment-components},
p.~\pageref{thm-unrestricted-attachment-components}.
\item The moving-end Casson--Sullivan homomorphism has the full
PL naturality and finite-group realization of
Theorem~\ref{thm:casson-moving-end},
p.~\pageref{thm:casson-moving-end}. Supported realizations and the
connected-sum quotient are Corollary~\ref{cor:casson-supported-three};
the three-torus calculation is Proposition~\ref{prop:casson-torus-three-zero}.
\item Lin--Xie--Zhang's detected classes give a free abelian subgroup
of countable rank for every compact orientable three-manifold with
infinite fundamental group, with both-end representatives and
side-fixed ordinary detection. Two complete PL transfers and their
exact difference homomorphism are proved in
Corollary~\ref{cor:casson-infinite-rank},
p.~\pageref{cor:casson-infinite-rank}.
\item The classical sphere concordance sequence of Kuiper--Lashof,
as stated by Burghelea--Lashof
\cite[printed pp.~2,~7]{C3BurgheleaLashof1976Stability},
receives two complete explicit models with the actual global block
arrow in Theorem~\ref{thm:casson-sphere-stabilization},
p.~\pageref{thm:casson-sphere-stabilization}. The cited rank-four
input gives the three-sphere comparison in
Theorem~\ref{thm:casson-three-sphere} and the stated four-sphere range.
The full odd-germ model and its order-two quotient are
Corollary~\ref{cor:casson-projective-germs},
p.~\pageref{cor:casson-projective-germs}.
\item The four-dimensional endpoint criterion and the actual
relative trace fiber are Theorem~\ref{thm:casson-four-endpoint-obstruction}
and Corollary~\ref{cor:casson-four-trace-fibre},
p.~\pageref{thm:casson-four-endpoint-obstruction}.
The full-boundary simply connected realization and its supported
ordinary-loop consequences are Lemma~\ref{lem:casson-simply-connected-realization}
and Corollary~\ref{cor:casson-supported-four},
p.~\pageref{lem:casson-simply-connected-realization}.
\item For the specified aspherical hyperbolic and CAT(0) bases,
the two orbit maps are computed and the relative component kernel,
fundamental-group sequence and higher comparisons follow in
Theorem~\ref{thm:casson-aspherical-verified},
p.~\pageref{thm:casson-aspherical-verified}. The torus component
surjectivity and every ordinary-loop trace are determined in
Corollary~\ref{cor:casson-four-torus},
p.~\pageref{cor:casson-four-torus}.
\item The four finite frontier-partition variants with prescribed
germ-local tests and marks hold on the stated definable spaces.
The full induced-test and stagewise constructions, and their exact
comparison, are printed at Theorem~\ref{thm:frontier-local-tests},
p.~\pageref{thm:frontier-local-tests}. Stasica's smooth-locus theorem
and the Malgrange result quoted by Koike--Shiota give the embedded
smooth applications; Shiota's marked PL comparisons give the intrinsic
ones, with both complete pointed constructions retained
(Corollaries~\ref{cor:frontier-embedded-smooth}
and~\ref{cor:frontier-intrinsic-pl},
pp.~\pageref{cor:frontier-embedded-smooth}
and~\pageref{cor:frontier-intrinsic-pl}).
\item Grothendieck's largest-dense-regular-open axiom is tested by
two explicit regularity classes. Both satisfy that axiom on every closed
semialgebraic input and force infinitely many connected pieces.
Their inclusion, strictness and identical forcing tests are proved
at Proposition~\ref{prop:frontier-largest-regular-counterexample},
p.~\pageref{prop:frontier-largest-regular-counterexample}.
The finite Boolean result retains Michel Hua's complete written proof
for cote~121 and its exact credit in
Proposition~\ref{prop:frontier-boolean-human},
p.~\pageref{prop:frontier-boolean-human}.
\item The joint period comparison gives six image dimensions and
nine bounds at the actual comparison point
(Theorem~\ref{thm:strong-main}, p.~\pageref{thm:strong-main};
Proposition~\ref{prop:strong-images}, p.~\pageref{prop:strong-images}).
The rational curve \(y^2=x^3-x+1\) violates five entries of the strong
prediction (Corollary~\ref{cor:strong-real},
p.~\pageref{cor:strong-real}). The joint parabolic projection,
common-quotient criterion and Tate membership are
Lemma~\ref{lem:strong-parabolic},
Corollary~\ref{cor:strong-central} and
Lemma~\ref{lem:strong-tate},
pp.~\pageref{lem:strong-parabolic},
\pageref{cor:strong-central} and \pageref{lem:strong-tate}.
The complete comparison also computes the tangent and
Whitney transversality defects of the displayed opposed-pair map.
\item \textbf{The displayed integral Lefschetz order has index \(256\).}
The rational algebras generated by either pair of shift operators or by
the raising, lowering and Cartan operators are the full product of
matrix algebras on the displayed labeled strings
(Proposition~\ref{c3lefschetz-v1:prop:lefschetz-integral},
p.~\pageref{c3lefschetz-v1:prop:lefschetz-integral}).
The complete proof gives the strict integral obstruction, all nine
coordinates of the three-dimensional order and their inverse.
The polynomial and lattice comparison with Etingof, the matrix-unit
comparison with Kassabov, and the divided-power comparison with
Doty--Giaquinto are explicit; the latter has monomial-lattice image of
index \(4\) and relative index \(64\) for the conjugated ordinary order.
\item \textbf{The elliptic splitting coordinate has exact basis and isogeny formulas.}
In the specified Weierstrass pair,
\(h=\pi^2E_2^*(\tau)/(3\omega_1^2)\),
and an isogeny of degree \(n\) gives
\(\lambda b=n\) and \(h'=nh/\lambda^2-a/\lambda\)
(Proposition~\ref{c3elliptic-v1:prop:h-formula}, proof
p.~\pageref{c3elliptic-v1:proof:h-formula}).
Katz's opposite-line coordinate is identified by the exact inverse
substitutions \(h=-S/12\), \(S=-12h\). The degree-two control carries
\(h=0\) to \(h'=1\) and verifies the translation term.
\item \textbf{The specified coordinate vanishes precisely at the two elliptic \(j\)-values.}
One has \(h=0\) exactly for \(j=0\) or \(1728\)
(Proposition~\ref{c3elliptic-v1:prop:h-zero}, proof
p.~\pageref{c3elliptic-v1:proof:h-zero}).
The statement is the explicit transport of Sebbar--Besrour's
Lemma~8.1 through the period scalar and the two \(j\)-fibers.
The complete strict estimates treat all boundaries of the closed
modular domain, and projective automorphisms give the converse on
the original curve.

\item \textbf{The CM opposite scalar and its period field have explicit descriptions.}
For every algebraic CM model one has \(h\in k\), and
\[
 \overline{\mathbf Q}(\omega_1,\omega_2,\eta_1,\eta_2)
 =\overline{\mathbf Q}(\omega_1,\pi),\qquad
 \operatorname{trdeg}_{\overline{\mathbf Q}}
   \overline{\mathbf Q}(\omega_1,\pi)=2.
\]
The model \(y^2=4x^3-30x-28\) has \(j=8000\) and \(h=1/2\)
(Proposition~\ref{c3elliptic-v1:prop:cm-h}, complete proof
p.~\pageref{c3elliptic-v1:proof:cm-h}).
These known conclusions are placed in Masser's, Katz's and Chudnovsky's
work by the displayed transports, including both domains with a vanishing
Weierstrass invariant.
\item \textbf{Interval supports have the proved classification at the stated scopes.}
For a base whose every chain is finite, orthomodularity is equivalent to
the existence of the indicated joins of upper-bounded pairs and meets of
lower-bounded pairs. For every base, Booleanity is equivalent to the
elements comparable with another element forming a chain
(Theorem~\ref{thm-forms-class}, proof p.~\pageref{thm-forms-class:proof}).
The complete proof retains the regular-open and point-and-gap constructions.
\item \textbf{The split trace and the MacNeille completion have explicit inverses.}
The split proper-quotient logic is the full support ortholattice for every
base, and the quotient logic of a bounded base is the MacNeille completion
of its Kalmbach orthoposet
(Theorem~\ref{thm-forms-completion}, proof
p.~\pageref{thm-forms-completion:proof}). The block and cut maps prove both
identities and the preservation of all ortholattice operations.
\item \textbf{Harding's interval criterion determines the split support logic.}
Its precise specialization gives orthomodularity for every complete base
lattice and the explicit failure on Harding's countable distributive
ladder (Corollary~\ref{cor-forms-harding}, proof
p.~\pageref{cor-forms-harding:proof}). The comparison credits Harding's
Proposition~2.1, pp.~96--97, and retains the complete alternative proof.
\item \textbf{Completeness of the Kalmbach lattice has the chain criterion.}
For a bounded lattice, its Kalmbach lattice is complete precisely when
every chain of the base is finite
(Corollary~\ref{cor-forms-kcomplete}, proof
p.~\pageref{cor-forms-kcomplete:proof}). The infinite height-two lattice
provides the explicit comparison with finite cardinality.
\item \textbf{The punctured countable square answers Jen\v ca's existence conjecture.}
For \(D=\{0\}\cup\{\pm1/n:n\ge1\}\), the bounded nonlattice
\(P=(D\times D)\setminus\{(0,0)\}\) has an orthomodular proper-quotient
logic and an orthomodular full support lattice
(Theorem~\ref{thm-forms-puncture}, proof
p.~\pageref{thm-forms-puncture:proof}). The deletion trace and closure
extension are inverse complete ortholattice maps.
\item \textbf{Absorbed open supports fail two operations within one finite figure.}
The eight-stratum datum satisfies the full stated figure, place,
compatibility, disjunction, support-separation and absorption axioms,
but its relative-complement formula and a binary intersection formula fail
(Example~\ref{ex-forms-openparts}, proof
p.~\pageref{ex-forms-openparts:proof}). Both complete axiom verifications
and the exact six-element embedding are printed.
\item \textbf{The Harding--Jen\v ca--Lindenhovius order can lack an orthogonal join.}
An explicit eighteen-element ortholattice gives an orthogonal pair with
three incomparable minimal upper bounds in their specified
Boolean-subalgebra order
(Counterexample~\ref{ex:forms-hjl-orthogonal-join}, proof
p.~\pageref{ex:forms-hjl-orthogonal-join:proof}). Four complete proofs,
their Boolean coordinate changes and the inclusion map identify the
failed join assertion and the exact failure of the specified functor
assignment and identity-counit factorization.

\item \textbf{The height-two product has an explicit relation comparison.}
For even \(n,m\ge4\), product orthogonality has
\(2+n+m+2nm+2\binom n2\binom m2\) closed sets. The four-atom
case has \(114\) such sets and \(234\) closed-fiber correspondences.
Their inclusion and polar-closure maps form the displayed adjunction;
its exceptional fiber consists of the full product and the matchings
with at least three points. The correspondence poset has \(16\) atoms
and \(40\) coatoms, which obstruct an orthocomplementation through
its required atom-to-coatom bijection
(Proposition~\ref{ht:prop-forms-corresp}; complete proofs
pp.~\pageref{proof:height-two:proposition-atoms-coatoms},
\pageref{proof:height-two:proposition-polar},
\pageref{proof:height-two:proposition-correspondences}).
\item \textbf{A complete join map obstructs every prescribed span.}
The map on \(M_4\) sending every nonzero element to a fixed atom
has no factorization \(h^\dagger g\) with both legs preserving all
joins and orthocomplements through any complete ortholattice.
For an arbitrary complete join map, preservation of orthocomplements
by both the map and its dagger gives the two adjunctions and hence
their two inverse identities
(Corollary~\ref{ht:cor-forms-span}; complete proofs
pp.~\pageref{proof:height-two:corollary-inverse},
\pageref{proof:height-two:corollary-span}).
\par\pagebreak[4]
\item \textbf{Spherical lower intervals and incidence equations reconstruct oriented cells.}
The exact signed recognition criterion, the supplied-lift criterion and
their empty cases are proved in
Propositions~\ref{q14cells:prop:signed-recognition}
and~\ref{q14cells:prop:lift-recognition}. The cone realization and its
inverse face map, primitive integral boundary cycles, and normalized
chain products give the full inverse constructions
(complete proofs pp.~\pageref{q14cells:sec:cone-realization},
\pageref{q14cells:sec:primitive-cycles},
\pageref{q14cells:sec:recognition-proof},
\pageref{q14cells:sec:normalized-signs}).
The Clark--Tchernev comparison includes the exact degree shift and the
apex-first/apex-last orientation factor
(p.~\pageref{q14cells:sec:clark-tchernev-comparison}).
\item \textbf{The oriented-predicate and polarity comparisons have explicit inverse maps.}
Grothendieck's four displayed clauses force the empty orientation set.
The projection to cells deletes precisely the ordered opposite-orientation
pairs, and its inverse relation formula restores them
(Proposition~\ref{q14cells:prop:orbit-disjunction}, complete proof
p.~\pageref{q14cells:sec:orbit-predicates}).
The support pullback is an order isomorphism onto the closed supports,
with inverse image under the orbit projection in one direction and
direct image in the other
(complete proof p.~\pageref{q14cells:sec:hua-polarity}).
\item \textbf{Finite event figures have explicit configuration inverses.}
For the standing figure data of Theorem~\ref{q14events:main}, local
distributivity is equivalent to the order isomorphism
\(F\mapsto d(F)\) onto the finite downward-closed compatible
configurations, with inverse \(C\mapsto\bigvee C\).
The converse recovers the finite configurations of every finite-cause
binary-conflict event structure. The local lattice representation is
Birkhoff's; the event and domain constructions are credited to
Nielsen, Plotkin and Winskel
\cite{C4EventsBirkhoff,C4EventsNPW}.
The complete inverse proof is in
Section~\ref{q14events:heading:1.2},
p.~\pageref{q14events:heading:1.2}.
\item \textbf{Incidence classes give all component maps and their inverses.}
For every poset, \(b\mapsto[b]\) in either Alexandrov topology
and \(t\mapsto[b]\), for any support vertex \(b\) of \(t\),
identify the connected and path components with the incidence-zigzag
classes. The inverse sends a class \(C\) to the subspace with
underlying set \(C\), or to \(|\Delta(C)|\) in the realization.
These are the explicit maps of Theorem~\ref{q14boundary:components};
their proof, including the empty case, is on
pp.~\pageref{q14boundary:eq:6}--\pageref{q14boundary:eq:8}.
The Alexandroff correspondence, McCord's minimum map, and the
clopen-class and step-path proofs of Barmak and May retain their credits
\cite{C4BoundaryAlexandroff1937,C4BoundaryMcCord1966,C4BoundaryBarmak2011,C4BoundaryMayFinite}.
\item \textbf{McCord's arbitrary-poset comparison has a complete carrier proof.}
The minimum-support map \(\mu:|\Delta(L)|\to L\) is a weak
homotopy equivalence for every poset, with the weak realization topology
and the empty case included
(Theorem~\ref{mc:main}, proof p.~\pageref{proof:mc:main}).
The explicit four-point circle model and its inverse coordinates
obstruct a homotopy inverse
(Proposition~\ref{mc:fourpoint}, proof p.~\pageref{proof:mc:fourpoint}).
McCord receives the theorem and minimum-map credit, Dold and Thom the
descending carrier method, and Barmak the coordinate-normalization
and infinite-extension exposition
\cite{C4BoundaryMcCord1966,DoldThom1958,C4BoundaryBarmak2011}.
\item \textbf{Magazines and ateliers have an explicit bounded-prime comparison.}
We give the object maps \(K\) and \(R\), deployment and its bounded-join
inverse, the principal-stratum map, carrier transport and naturality
for the specified structure-isomorphism groupoids
(Theorem~\ref{magatelier:comparison}, proof
p.~\pageref{proof:magatelier:comparison}). The arbitrary-figure
compatibility proof includes empty and nested figures
(Lemma~\ref{magatelier:figure-compatibility}, proof
p.~\pageref{proof:magatelier:figure-compatibility}).
The expanded diamond adds the complete refinement and primitive-relation
data to Example~\ref{q14events:diamond}; its exact identity map preserves
the finite incidence witness already printed in this volume.
Its deployment image omits a compatible lower set, and the explicit
principal-lattice obstruction excludes an incidence isomorphism to a
constructed atelier
(Proposition~\ref{magatelier:diamond}, proof
p.~\pageref{proof:magatelier:diamond}). This extends the earlier
suprema-to-union and bounded-union controls by checking the full stated
atlas data. On the same five-element order, equality-based irreducibility
selects \(\{a,b,c\}\), whereas formula (1.20) in cote~156-6 selects
\(\varnothing\), for which stratum generation fails
(\S\ref{magatelier:source-readings};
\cite[cote~156-6, scan~12]{GrothCote156-6}).
Grothendieck receives the magazine and atelier construction credit;
Birkhoff's finite principal-lattice method is identified by the exact
local-stratum and bounded-join maps
\cite{GrothCote156-8,C4EventsBirkhoff}.
The unresolved original marks and their separate formal controls remain
source-reading notes in Proposition~\ref{magatelier:reading-controls}
and its proof, p.~\pageref{proof:magatelier:reading-controls}.

\item The rank of the actual elliptic graph period subgroup is at most
\(4d_h-6\), hence at most six, where
\(d_h=\dim_{\overline{\mathbf Q}}\langle1,h,c\rangle\);
Proposition~\ref{prop:graph-rank}, p.~\pageref{prop:graph-rank}.
\item The complete arithmetic parameter set for the elliptic
second-kind germ is \(\overline{\mathbf Q}\), with an explicit
inverse coefficient map and common denominator;
Proposition~\ref{prop:elliptic-gfunction}, p.~\pageref{prop:elliptic-gfunction}.
\item The two derivative ratios of the actual product of complementary
elliptic periods recover \(h\) and \(c^2\); the first three Taylor
coefficients of a nonzero multiple cannot all be algebraic;
Proposition~\ref{prop:period-product-jets}, p.~\pageref{prop:period-product-jets}.
\item The elliptic theta growth rate is exactly
\((c+|h-a|)/2\), with unique minimizer \(a=h\), and both
specified coefficient algebras recover \(k[a]\);
Proposition~\ref{prop:theta-growth}, p.~\pageref{prop:theta-growth}.
\item At every nonzero torsion point the translated theta series
recovers the exact coefficient field \(\overline{\mathbf Q}(h)\)
through its second coefficient and explicit division-function maps;
Proposition~\ref{prop:theta-torsion}, p.~\pageref{prop:theta-torsion}.
\item The ordinary zeta correction is uniquely detected by its
\(q^{p^m}\) coefficients, and the stated CM formal parameter has
an exact sequence of valuations \(-r-1\);
Proposition~\ref{prop:ordinary-denominator}, p.~\pageref{prop:ordinary-denominator}.
\item The modular cup-dual class has Hodge coefficient
\(-m^2h/d\), and its harmonic primitive with constant
\(\kappa\) has exact coefficient field \(\mathbf Q(h,\kappa)\);
Proposition~\ref{prop:mock-splitting-scalar}, p.~\pageref{prop:mock-splitting-scalar}.
\item For every good ordinary \(p\ge5\), the CM, theta-image and
Frobenius-filtration conditions are equivalent. Every stated
second-kind representative has the unique ordinary theta
correction \(\alpha=\ell(\delta)/\ell([f])\), retaining every
constant of its primitive;
Proposition~\ref{prop:ordinary-theta-criterion},
p.~\pageref{prop:ordinary-theta-criterion}.
\item At every unramified good place of residue characteristic
\(p>2\), absolute crystalline Frobenius fails to preserve the
Hodge line of a non-CM elliptic curve over any number field.
The full proof includes every residue degree and both reduction types,
with the explicit projector-kernel consequence;
Proposition~\ref{prop:period-one-place-frobenius},
p.~\pageref{prop:period-one-place-frobenius}.
\item We give the exact finite, formal, and algebraic abelian-lifting
functors and their inverses. The algebraic image is precisely the
polarization-compatible part, and an explicit product over
\(\mathbf F_5\) refutes unrestricted algebraic essential surjectivity;
Theorem~\ref{thm:abelian-lift-exact-image} and
Example~\ref{ex:abelian-lift-f5-obstruction},
pp.~\pageref{thm:abelian-lift-exact-image}--\pageref{ex:abelian-lift-f5-obstruction}.
\item For an arbitrary rank-one de Rham projector on an elliptic curve
 over any number field, the complete weighted Frobenius-fixity limit is
 zero or one half.  We give the exact semilinear equation, all scalar extension maps and the equality of the lower and full limits;
 Theorem~\ref{thm:period-projector-density-classification} and
 Corollary~\ref{cor:period-projector-original-density-bound},
 pp.~\pageref{thm:period-projector-density-classification}--\pageref{cor:period-projector-original-density-bound}.
\end{enumerate}

\paragraph{Collar geometry.}
Chapter~\ref{ch-collar-choices-and-concordances} gives the finite definable
collar construction after Brown, the strict pointed-cone construction
from Coste's triangulation, the contraction of parametrized collars by
Lashof's method as printed by Armstrong, and the explicit Hausdorff
contractions of outer faces and enclosed cone images. Its coefficient
extension map preserves every homotopy group of the specified PL
concordance spaces. The comparisons and remaining questions are stated
at their individual scopes in that chapter.
The higher comparison proves the complete finite-family weak equivalence
through marked spatial clocks, compact metric resolutions and exact
parameter-boundary fillings. Kocel-Cynk--Paw{\l}ucki--Valette supply the
generic boundary and sampled-derivative inputs, Barton--Commelin the
closed-by-proper and homotopy-extension constructions, and Mn{\"e}v the
finite PL fragmentation and prism constructions. The precise adaptations,
including the full scalar proof with its integer recurrence, are given
at their use in the chapter.
The component and stabilization arguments use the exact comparison maps
of Burghelea--Lashof, the PL disjunction theorem of
Burghelea--Lashof--Rothenberg in the form stated by Galvin--Nonino,
and the stable constructions of Waldhausen, Jahren and Rognes.
The torus computation retains the Hatcher--Wagoner obstruction,
Igusa's correction and Jahren's Whitehead-spectrum map. Shiota's
relative PL and definable results supply the finite-field comparisons;
the low-dimensional argument also uses Hamstrom, Moise, Shalen and
Laudenbach. Each imported assertion is cited with its hypotheses and
the actual map used in the proof.

\input{his/front.tex}
\tableofcontents
\mainmatter
\chapter{Strata, tubes and descent}
\label{ch:open-diagrams}

\noindent\textit{Methods: universal descent and finite truncation;
compactly supported cohomology and Borel--Moore duality; cofiltered
nerves; coends, flat functors and shape tests; simplicial matching and
category presentations; synchronized neighborhoods, closed--open
recollement and forward-tame deformations.}

In cote~151, scans~57--61 and~69, Grothendieck proposes a diagram
built from strata, tubular neighborhoods and punctured pieces. On
scan~69 he describes the proposed proof as heuristic. We begin with
diagrams of actual open subspaces, for which the comparison functor
and its internal colimit can be specified exactly.
\input{his/tubes-heuristic.tex}

Pointwise weak contractibility of the membership categories of an open diagram does not ensure descent for all sheaves of spaces. A countable diagram on the Hilbert cube already gives a counterexample. We give its indexing poset, its restriction functor, and a sheaf on which the induced map of mapping spaces identifies two distinct components. The construction develops the example of Lurie \cite[Warning 6.5.4.1(4), pp.~685--686, Counterexample 6.5.4.8]{LurieHTT} and its formulation for a basis by Macpherson \cite[Example 3.7, p.~10]{MacphersonAtlases}. We use a countable cylinder basis whose required cohomology is computed directly.

The positive thresholds are exact: for $n\geq0$ and $n$-truncated sheaves,
$n$-connected membership nerves give full faithfulness and
$(n+1)$-connected nerves give equivalence; weakly contractible nerves
give equivalence for hypercomplete sheaves. Epimorphic comparisons
for every finite diagram force the coend functor to be left exact;
constant-object mapping spaces test its specified shape comparison.
The simplicial classifications retain every matching degree and
every finite-set map. Grandis's complete
presentation then supplies the reference category for the explicit
substitutions and countermodels to the manuscript's proposed
generators and relations
\cite[Theorem~4.2, p.~249; \S5, p.~250]{B6Grandis2001}.

Synchronized neighborhoods give the tube comparisons, and the
closed--open attaching functor describes their constructible objects.
For metric forward-tame pairs, Quinn's deformation identifies the actual
endpoint homotopy pushout; his shrinking-arcs example supplies
the obstruction to automatic conical collars
\cite[\S2.1, p.~452; Lemma~2.4, pp.~454--455]{Quinn}.
The exit comparisons use the conical and collar hypotheses stated
at each construction. Michel Hua's sphere obstruction has an explicit
exit-path and gerbe calculation
\cite[\S74, unnumbered example, pp.~375--376]{IS_Hua}.

The following statements of this chapter come from \cite{IVA_Tubes2026}, where they are proved.
Theorems~\ref{agdesc:finite} and~\ref{agdesc:hypercomplete} and Corollary~\ref{agdesc:intersections}, in their equivalence
statements, are Theorem~1.1 and Corollary~1.2 there. Propositions~\ref{prop-synchronized-tubes}, \ref{prop-tube-basechange},
\ref{prop-closed-reconstruction}, \ref{ex-tube-parallel-rotations}, \ref{prop-normal-map} and~\ref{prop-uniform-tube} are
Propositions~4.1, 4.3 and~5.1, Example~5.2 and Propositions~4.4 and~6.1 there. Propositions~\ref{prop-tame-germ},
\ref{prop-recursive-exits} and~\ref{prop-exit-flags}, Example~\ref{ex-sphere-exits} and Corollary~\ref{cor-truncated-exits} are
Propositions~7.1--7.3, Example~7.4 and Corollary~7.5 there, and Theorem~\ref{graphv:classification} is Theorem~1.3 there.

\section{The internal colimit of an open diagram}
\label{sec:internal-colimit}

Let \(X\) be a topological space, let \(\mathcal E=\operatorname{Shv}(X;\mathcal S)\) denote its infinity-topos of sheaves of spaces, and let \(U\colon C\longrightarrow\operatorname{Open}(X)\) be a small diagram. We regard an open \(V\) as its represented subterminal object \(h_V\) of \(\mathcal E\). Put
\[
 A_U=\operatorname*{colim}_{c\in C}h_{U_c},
 \qquad a_U\colon A_U\longrightarrow 1.
\]
Write
\[
 R_U\colon\mathcal E\longrightarrow
 \operatorname*{lim}_{c\in C^{\mathrm{op}}}\operatorname{Shv}(U_c;\mathcal S)
\]
for the restriction functor.

\begin{proposition}[The colimit that descent tests]
\label{prop:internal-colimit-descent}
There is a canonical equivalence
\[
 \operatorname*{lim}_{c\in C^{\mathrm{op}}}
       \operatorname{Shv}(U_c;\mathcal S)
 \simeq \mathcal E_{/A_U}
\]
under which \(R_U\) is pullback along \(a_U\). The following assertions are equivalent: \(R_U\) is fully faithful; \(R_U\) is an equivalence; \(a_U\) is an equivalence.
\end{proposition}
\sourcecredit{\citet{LurieHTT}. Theorem 6.1.3.9(3), Proposition 6.1.3.10, pp.~548--549.}

\begin{proof}
Universal descent for infinity-topoi identifies the slice over a colimit with the limit of the slices over its terms; the precise general result is Lurie, Theorem 6.1.3.9(3) and Proposition 6.1.3.10, pp.~548--549. The equivalence \(\mathcal E_{/h_V}\simeq\operatorname{Shv}(V;\mathcal S)\) identifies the transition functors with restriction. Under these identifications, the functor from the slice over \(1\) is \(a_U^*\). An equivalence \(a_U\) induces an equivalence of slices. Conversely, \(a_U^*\) has the left adjoint \(a_{U!}\), given by composition of structure maps. Full faithfulness of the right adjoint \(a_U^*\) makes the counit \(a_{U!}a_U^*\to\mathrm{id}\) invertible. Its component at \(1\) is exactly \(a_U\colon A_U\to1\).
\end{proof}

For \(x\in X\), let \(C_x\) be the full subcategory of those \(c\) with \(x\in U_c\). The stalk of the colimit has the precise description
\[
 x^*A_U \simeq \operatorname*{colim}_{c\in C}x^*h_{U_c}
             \simeq |N(C_x)|.
\]
Indeed, \(x^*\) preserves colimits; the diagram of stalks consists of a point on \(C_x\) and the empty space elsewhere. There is no arrow from a nonempty stalk to an empty stalk, because the maps of opens are inclusions. The simplicial replacement of this diagram is therefore the nerve of \(C_x\). These identities identify the morphism tested by the membership nerves: it is \(x^*a_U\).

\section{The precise thresholds for truncated sheaves}

Let \(X\) be a topological space, let \(C\) be a small category,
and let \(U:C\to\operatorname{Open}(X)\) be a functor. An arrow
\(c\to d\) represents an inclusion \(U_c\subseteq U_d\). Write
\[
 \mathcal X=\operatorname{Shv}(X;\mathcal S),\qquad
 T=\operatorname*{colim}_{c\in C}h_{U_c},\qquad a:T\longrightarrow1,
\]
where \(h_V\) denotes the subterminal sheaf represented by the
open \(V\). For \(x\in X\), let \(C_x\) be the full subcategory
on the objects whose opens contain \(x\), and put \(K_x=|N(C_x)|\).
An arrow can enter \(C_x\) but cannot leave it. All limits and
colimits of infinity-categories below are homotopy-coherent.

The inclusion of \(n\)-types in spaces preserves limits.
Consequently, \(\operatorname{Shv}(X;\mathcal S_{\leq n})\)
identifies with the full subcategory of \(n\)-truncated objects
of \(\mathcal X\).

\begin{lemma}\label{agdesc:stalk}
The stalk of \(a\) at \(x\) is the map \(K_x\to *\). For every
integer \(r\geq0\),
\[
 \tau_{\leq r}T\simeq1
 \quad\Longleftrightarrow\quad
 \tau_{\leq r}K_x\simeq *\quad\text{for all }x\in X.
\]
\end{lemma}
\sourcecredit{\citet[proof of Theorem~A.3.1, p.~1417]{LurieHA}; \citet[Proposition~5.5.6.28, p.~500]{LurieHTT}.}

\begin{proof}
Stalks preserve colimits and take \(h_V\) to \(*\) or
\(\varnothing\) according to membership. The simplicial
replacement of the resulting stalk diagram has a simplex for
each chain \(c_0\to\cdots\to c_m\) with \(x\in U_{c_0}\).
Membership then holds at every \(c_i\), so this simplicial
replacement is \(N(C_x)\). Thus \(x^*T\simeq K_x\).
This is the stalk calculation in Lurie's proof of
\cite[proof of Theorem~A.3.1, p.~1417]{LurieHA}.

Stalks commute with finite truncation
\cite[Proposition~5.5.6.28, p.~500]{LurieHTT}. A map which is an
equivalence on all stalks is infinitely connective
\cite[Lemma~A.3.9, pp.~1416--1417]{LurieHA}. Between truncated
objects it is an equivalence, since these objects are hypercomplete
\cite[Lemma~6.5.2.9, p.~669]{LurieHTT}. Applying this to
\(\tau_{\leq r}T\to1\) proves the assertion.
\end{proof}

\begin{theorem}\label{agdesc:finite}
For \(n\geq0\), consider restriction
\[
 R_n:\operatorname{Shv}(X;\mathcal S_{\leq n})
 \longrightarrow
 \lim_{c\in C^{\mathrm{op}}}
       \operatorname{Shv}(U_c;\mathcal S_{\leq n}).
\]
Then
\[
 \begin{split}
 R_n\text{ is fully faithful}
 &\quad\Longleftrightarrow\quad
 \tau_{\leq n}K_x\simeq *\quad(x\in X),\\
 R_n\text{ is an equivalence}
 &\quad\Longleftrightarrow\quad
 \tau_{\leq n+1}K_x\simeq *\quad(x\in X).
 \end{split}
\]
In terms of homotopy groups, the two conditions require
nonemptiness and connectivity through degrees \(n\) and
\(n+1\), respectively.
\end{theorem}
\sourcecredit{\citet[Theorem~6.1.3.9(3), Proposition~6.1.3.10]{LurieHTT}.}

\begin{proof}
\emph{The comparison on maps.}
For \(n\)-truncated sheaves \(A,B\), the internal mapping sheaf
\(H=B^A\) is \(n\)-truncated: for any \(Z\),
\[
 \operatorname{Map}(Z,H)
 \simeq\operatorname{Map}(Z\times A,B)
\]
is an \(n\)-type. The comparison on mapping spaces under \(R_n\)
is exactly
\begin{equation}\label{agdesc:mapping}
 \operatorname{Map}(1,H)\longrightarrow
 \operatorname{Map}(T,H)
 \simeq
 \lim_{c\in C^{\mathrm{op}}}
 \operatorname{Map}_{\operatorname{Shv}(U_c;\mathcal S)}
       (A|_{U_c},B|_{U_c}).
\end{equation}
Indeed, for each \(c\),
\[
 \operatorname{Map}(h_{U_c},B^A)
 \simeq
 \operatorname{Map}_{\mathcal X_{/h_{U_c}}}
       (A\times h_{U_c},B\times h_{U_c}),
\]
and mapping out of the colimit defining \(T\) gives the limit.
When \(\tau_{\leq n}T\simeq1\), the universal property of
truncation makes \eqref{agdesc:mapping} an equivalence.

Conversely, fix \(x\) and an arbitrary \(n\)-type \(M\).
For \(i_x:\{x\}\to X\), the point direct image satisfies
\[
 (i_{x*}M)(V)=
 \begin{cases}
 M,&x\in V,\\
 *,&x\notin V.
 \end{cases}
\]
It is \(n\)-truncated; the point need not be closed. By
\(i_x^*\dashv i_{x*}\), the mapping-space comparison for
\((1,i_{x*}M)\) is
\begin{equation}\label{agdesc:skyscraper}
 M\longrightarrow\operatorname{Map}(K_x,M).
\end{equation}
If \(R_n\) is fully faithful, this is an equivalence for every
\(M\in\mathcal S_{\leq n}\). Yoneda in
\(\mathcal S_{\leq n}\) gives \(\tau_{\leq n}K_x\simeq *\).
In particular \(M=\varnothing\) detects an empty \(K_x\).
This proves the full-faithfulness characterization.

\emph{Gluing objects: sufficiency.}
Work with two nested universes and form the space-valued sheaf
\[
 \mathcal D_n(V)=
 \operatorname{Shv}(V;\mathcal S_{\leq n})^\simeq
\]
of objects and equivalences. Its open-cover descent follows
from slice descent
\cite[Theorem~6.1.3.9(3), Proposition~6.1.3.10]{LurieHTT},
the locality of truncation on an open cover, and preservation
of limits by taking the maximal subgroupoid.

The path spaces of \(\mathcal D_n(V)\) are spaces of
equivalences between \(n\)-truncated sheaves. They are unions
of components of \(n\)-truncated mapping spaces. Thus
\(\mathcal D_n\) is \((n+1)\)-truncated. By
Lemma~\ref{agdesc:stalk}, contractibility of every
\(\tau_{\leq n+1}K_x\) gives \(\tau_{\leq n+1}T\simeq1\),
and hence
\begin{equation}\label{agdesc:objects}
 \mathcal D_n(X)
 =\operatorname{Map}(1,\mathcal D_n)
 \simeq\operatorname{Map}(T,\mathcal D_n)
 \simeq\lim_{c\in C^{\mathrm{op}}}\mathcal D_n(U_c).
\end{equation}
The last term is the maximal subgroupoid of the limit
category receiving \(R_n\). This proves essential
surjectivity. Full faithfulness follows from the first part,
because contractibility after \((n+1)\)-truncation implies
contractibility after \(n\)-truncation.

\emph{Gluing objects: necessity.}
Suppose \(R_n\) is an equivalence and fix \(x\). The first
part shows that \(K=K_x\) is nonempty. Choose a vertex \(b\),
and write
\[
 P=\tau_{\leq n+1}K,\qquad u:K\longrightarrow P.
\]
Over \(P\), take the endpoint fibration whose fiber at \(p\)
is the space of paths from \(u(b)\) to \(p\). Its total
space \(P_{u(b)/}\) is contractible. The pullback
\begin{equation}\label{agdesc:path}
 E=K\times_P P_{u(b)/}\longrightarrow K
\end{equation}
has \(n\)-truncated fibers and determines a local system \(L\)
of \(n\)-types on \(K\). Use inverse transport for the
contravariant restriction convention on \(C_x\).

For \(c\in C_x\), take
\(F_c=(i_{x,c})_*L_c\), where \(i_{x,c}:\{x\}\to U_c\);
for \(c\notin C_x\), take \(F_c=1\). These objects and
transports define an object of the limit category. For an
arrow \(c\to d\) entering \(C_x\), the restriction
\(F_d|_{U_c}\) is terminal. No arrow leaves \(C_x\).
On \(C_x\) all coherences are those of \(L\); outside it
they are the canonical coherences of terminal objects.

Essential surjectivity provides a global \(n\)-truncated
sheaf \(G\) realizing this datum. Taking its stalk at \(x\)
along \(C_x\) identifies \(L\), coherently, with the
constant system of value \(G_x\). This value is nonempty,
since \(L_b\) contains the constant path. Choosing a point
of \(G_x\) gives a section of \eqref{agdesc:path}.
Such a section is precisely a homotopy from the constant
map at \(u(b)\) to \(u\).

The universal property of truncation gives an equivalence
\[
 \operatorname{Map}(P,P)
 \xrightarrow{\simeq}\operatorname{Map}(K,P)
\]
carrying \(\operatorname{id}_P\) to \(u\).
Consequently the identity of \(P\) is homotopic to a
constant map. The maps \(P\to *\to P\) are inverse
equivalences up to homotopy, so \(P\simeq *\).
\end{proof}

The two displayed comparisons locate the extra degree
precisely. Maps between two fixed global \(n\)-truncated
objects are computed by an \(n\)-truncated sheaf.
Objects together with their equivalences are classified
by an \((n+1)\)-truncated sheaf. The path system
\eqref{agdesc:path} tests the additional obstruction
to gluing objects.

\section{The hypercomplete criterion}

\begin{theorem}\label{agdesc:hypercomplete}
For the restriction functor
\[
 R_{\mathrm{hyp}}:
 \operatorname{Shv}(X;\mathcal S)^{\mathrm{hyp}}
 \longrightarrow
 \lim_{c\in C^{\mathrm{op}}}
       \operatorname{Shv}(U_c;\mathcal S)^{\mathrm{hyp}},
\]
full faithfulness, equivalence, and weak contractibility
of every \(K_x\) are equivalent.
\end{theorem}
\sourcecredit{\citet[Lemma~A.3.9]{LurieHA}.}

\begin{proof}
For any space \(M\), the point direct image \(i_{x*}M\)
is hypercomplete. Indeed, mapping an infinitely connective
arrow into it is, by adjunction, mapping a stalk
equivalence into \(M\). Full faithfulness therefore makes
\eqref{agdesc:skyscraper} an equivalence for every space
\(M\), and Yoneda gives \(K_x\simeq *\).

Conversely, contractibility of all the \(K_x\) makes
\(a:T\to1\) infinitely connective by
Lemma~\ref{agdesc:stalk} and \cite[Lemma~A.3.9]{LurieHA}.
Its hypercompletion is an equivalence. The colimit of the
opens in the hypercomplete infinity-topos
\(\mathcal X^{\mathrm{hyp}}\) is therefore terminal.
Slice descent gives
\[
 \mathcal X^{\mathrm{hyp}}
 \simeq
 \lim_{c\in C^{\mathrm{op}}}
      (\mathcal X^{\mathrm{hyp}})_{/h_{U_c}}
 \simeq
 \lim_{c\in C^{\mathrm{op}}}
      \operatorname{Shv}(U_c;\mathcal S)^{\mathrm{hyp}}.
\]

For the last equivalence, let \(j:V\hookrightarrow X\)
be an open inclusion. Restriction and extension by the
initial sheaf \(j_!\) give
\(\operatorname{Shv}(V;\mathcal S)\simeq\mathcal X_{/h_V}\).
The base \(h_V\) is hypercomplete. Mapping spaces in the
slice are fibers of the corresponding mapping-space maps
to \(h_V\); the latter maps are equivalences for every
infinitely connective test arrow. Relative
hypercompleteness is thus equivalent to hypercompleteness
of the underlying sheaf. This identifies the
hypercomplete subcategories used above.
\end{proof}

\section{Sharp bounds on retained intersections}

For an indexed open cover \((U_i)_{i\in I}\), retain the
nonempty finite subsets \(J\subseteq I\) of cardinality
at most \(q\), with \(U_J=\bigcap_{i\in J}U_i\), and all
reverse-inclusion arrows. Distinct indices remain
distinct when their opens coincide.

\begin{corollary}\label{agdesc:intersections}
For every \(n\geq0\), intersections of at most \(n+2\)
cover members give a fully faithful restriction functor
on \(n\)-truncated sheaves. Intersections of at most
\(n+3\) cover members give an equivalence.
Both uniform bounds are sharp.
\end{corollary}
\sourcecredit{\citet[Theorem~4.8, pp.~349--351; Example~4.11 and
Corollary~4.12, p.~351]{HatcherAT}.}

\begin{proof}
At \(x\), put \(I_x=\{i:x\in U_i\}\), a nonempty set.
The membership category is the opposite face poset of
the \((q-1)\)-skeleton of the simplex on \(I_x\).
Its nerve realizes the barycentric subdivision of
that skeleton.

The skeleton is \((q-2)\)-connected. First replace a map
from a sphere of dimension at most \(q-2\) by a cellular
map within the skeleton. It extends to a disk in the
full simplex, which is contractible. Cellular approximation
relative to the boundary places this extension, of dimension
at most \(q-1\), in the indicated skeleton. The homotopy of
the boundary map stays in that skeleton, so the original
map is nullhomotopic there as well. The argument also applies
to an infinite vertex set
\cite[Theorem~4.8, pp.~349--351; Example~4.11 and
Corollary~4.12, p.~351]{HatcherAT}.
Theorem~\ref{agdesc:finite} now gives the two bounds.

For sharpness of full faithfulness, take \(n+2\)
labeled copies of a point and retain intersections
of at most \(n+1\) members. The membership nerve is
a subdivision of the boundary of an \((n+1)\)-simplex,
so represents \(S^n\). Its \(n\)-truncation is
noncontractible.

For sharpness of equivalence, take \(n+3\) labeled
copies of a point and retain intersections of at
most \(n+2\) members. The nerve represents \(S^{n+1}\).
Its \(n\)-truncation is contractible, whereas its
\((n+1)\)-truncation is not. Full faithfulness holds
and essential surjectivity fails.
\end{proof}

\begin{example}\label{agdesc:sharp-object}
In the last example the target is the category of local
systems of \(n\)-types on \(S^{n+1}\).
Pull back the based path fibration over
\[
 K(\mathbb Z,n+1)=\tau_{\leq n+1}S^{n+1}
\]
along the truncation map. The truncation is characterized by
\cite[Proposition~5.5.6.18, p.~497]{LurieHTT}; the based path
fibration and its contractible total space are constructed in
\cite[Proposition~4.64 and following discussion, pp.~407--408]{HatcherAT}.
The sphere calculation is \cite[Corollaries~4.9 and~4.25,
pp.~349 and~361]{HatcherAT}. The result is a local system
with fiber \(K(\mathbb Z,n)\). A section would nullhomotope
the truncation map and then the identity of
\(K(\mathbb Z,n+1)\), contradicting its nonzero
\(\pi_{n+1}=\mathbb Z\). A constant system with this
nonempty fiber has a section, so this datum does not
come from a global object on the point.

For \(n=0\), three copies of a point with their three
pairwise intersections have a hexagonal nerve.
Assign the set \(\{0,1\}\) to every vertex, the
transposition to one edge, and identities to the
other five edges. The monodromy is a transposition.
An equivalence with a constant system would conjugate
it to the identity, which is impossible. Including
the triple intersection fills the cycle.
\end{example}
\sourcecredit{\citet[Proposition~5.5.6.18, p.~497]{LurieHTT}; \citet[Proposition~4.64 and following discussion, pp.~407--408]{HatcherAT}.}

\section{The realization map and its sources}

Dugger--Isaksen's open-hypercover theorem concerns the
augmentation
\[
 \operatorname{hocolim}_{\Delta^{\mathrm{op}}}
       U_\bullet\longrightarrow X
\]
as a map of topological spaces and proves that it is
a weak homotopy equivalence
\cite[Theorem~1.3, p.~668; Theorem~4.3, p.~678]{DuggerIsaksen}.
The complete-cover inclusion-poset version is
\cite[Proposition~4.6(c), pp.~679--680]{DuggerIsaksen}.
In the published edition, Theorem~1.1 is the
\v Cech-cover theorem.

The relation with the internal augmentation is given
by an explicit functor. Lurie constructs
\[
 F_X:\operatorname{Shv}(X;\mathcal S)\longrightarrow
 \mathcal S,\qquad F_X(h_V)=\operatorname{Sing}(V),
\]
which preserves colimits and factors through
hypercompletion \cite[Remark~A.3.8, Lemma~A.3.10]{LurieHA}.
Its value on \(a\) is
\[
 F_X(a):
 \operatorname*{colim}_{c\in C}\operatorname{Sing}(U_c)
 \longrightarrow\operatorname{Sing}(X).
\]
Weak contractibility of the \(K_x\) makes this map an
equivalence \cite[Theorem~A.3.1]{LurieHA}. The same condition
makes \(a\) infinitely connective.
Lurie's Hilbert-cube example, given as an atlas by
Macpherson, provides a diagram for which \(a\) is not
an equivalence although all these membership nerves
are contractible
\cite[Counterexample~6.5.4.8]{LurieHTT}
\cite[Example~3.7]{MacphersonAtlases}.
The functor \(F_X\) sends this very augmentation to an
equivalence. The truncated and hypercomplete
conclusions above and the realization theorem are
therefore related by this specified morphism and
functor.

\section{A countable counterexample on the Hilbert cube}
\label{sec:hilbert-cube}

Put \(I=[0,1]\), \(Q=I^{\mathbb N}\), and
\[
 H_-=[0,2/3),\qquad H_+=(1/3,1].
\]
Let \(\mathcal J\) be the countable family of nonempty relatively open intervals in \(I\) with rational endpoints, including \(I\) itself and intervals meeting an endpoint of \(I\). Let \(C\) be the inclusion poset of the distinct open subsets
\[
 J_1\times\cdots\times J_m\times H_\epsilon
        \times I^{\{m+2,m+3,\ldots\}},
 \qquad m\geq0,\quad J_i\in\mathcal J,\quad
 \epsilon\in\{-,+\}.
\]
Thus repeated cylinder descriptions specify one object. Let \(U\colon C\hookrightarrow\operatorname{Open}(Q)\) be inclusion.

\begin{theorem}[Lurie--Macpherson descent obstruction on a countable basis]
\label{thm:membership-not-descent}
For this countable diagram, \(|N(C_x)|\) is weakly contractible for every \(x\in Q\). The comparison
\[
 \operatorname{Shv}(Q;\mathcal S)
 \longrightarrow
 \operatorname*{lim}_{c\in C^{\mathrm{op}}}
                 \operatorname{Shv}(U_c;\mathcal S)
\]
fails to be fully faithful. More precisely, for the Borel--Moore sheaf of spaces with coefficients \(k=\mathbb F_2\), the map on mapping spaces out of the terminal sheaf is the map from the discrete two-point space \(k\) to a contractible space.
\end{theorem}
\sourcecredit{\citet{LurieHTT}, \citet{MacphersonAtlases}. HTT Warning 6.5.4.1(4), Counterexample 6.5.4.8, pp.~685--686; Macpherson Example 3.7, p.~10.}

The proof has three steps. A new coordinate makes the cylinders a basis and gives common lower bounds in every \(C_x\). Moving that distinguished coordinate to the omitted endpoint makes the compact-support cohomology of every cylinder vanish. Borel--Moore duality then produces two global morphisms that the restriction comparison identifies.

\begin{proof}
The poset \(C\) is countable. A basic neighborhood of \(x\in Q\) restricts only finitely many coordinates. Enlarge that finite list to \(\{1,\ldots,m\}\), choose rational intervals inside the prescribed neighborhoods, and use \(I\) for unused coordinates. The two sets \(H_-\) and \(H_+\) cover \(I\), so one contains \(x_{m+1}\). The resulting object of \(C\) contains \(x\) and lies in the prescribed neighborhood. Thus \(C\) is a basis.

For a finite family of objects in \(C_x\), apply this basis property to their intersection. It supplies a common lower bound in \(C_x\). A poset has no distinct parallel arrows, so \(C_x\) is cofiltered. Its nerve is weakly contractible: a finite simplicial diagram in the nerve has a common lower vertex and hence a cone. This contracts every finite simplicial representative of a homotopy class; the nerve is nonempty.

Fix \(c\in C\), and choose its displayed description. Let \(j=m+1\) be its distinguished coordinate and let \(A=Q\setminus U_c\). For \(\epsilon=-\), use the homotopy that leaves all coordinates except \(j\) fixed and replaces that coordinate by
\[
 t\longmapsto (1-s)t+s,\qquad 0\leq s\leq1.
\]
For \(\epsilon=+\), replace it by \((1-s)t\). The endpoint face \(E=\{x_j=1\}\), respectively \(E=\{x_j=0\}\), is contained in \(A\). The homotopy preserves \(A\): a violated condition in another coordinate remains violated, and a point outside the distinguished half-interval remains outside it throughout the motion. It fixes \(E\). Hence the same homotopy strongly deformation retracts both \(Q\) and \(A\) onto \(E\), and \(A\hookrightarrow Q\) is a homotopy equivalence.

The pair \((Q,A)\) is a finite-dimensional cubical pair times a Hilbert cube. Both spaces are paracompact and locally contractible, so constant-sheaf cohomology agrees with singular cohomology. For the open immersion \(j_c\colon U_c\hookrightarrow Q\), the localization sequence on the compact space \(Q\) identifies
\[
 R\Gamma_c(U_c;k)
 \simeq R\Gamma(Q;j_{c!}k)
 \simeq R\Gamma(Q,A;k)
 \simeq0.
\]
This computation uses the homotopy of the pair just given, including its action on the complement.

Use the sheaf constructed in Lurie, Warning 6.5.4.1(4):
\[
 F(W)=\operatorname{Map}_{D(k)}
                \bigl(R\Gamma(Q;j_{W!}k),k\bigr),
 \qquad W\subseteq Q\text{ open}.
\]
More explicitly, the Borel--Moore sheaf of derived \(k\)-modules is
\[
 H_{\mathrm{BM}}(W)=R\operatorname{Hom}_k
     \bigl(R\Gamma(Q;j_{W!}k),k\bigr).
\]
The natural tensor--Hom adjunction identifies the displayed value with
\(F(W)=\operatorname{Map}_{D(k)}(k,H_{\mathrm{BM}}(W))\).
It is this represented functor in the second variable that preserves
limits and therefore gives a sheaf of spaces. Our calculation gives \(F(U_c)\simeq *\) for every \(c\). On the other hand, compactness and contractibility of \(Q\) give \(R\Gamma(Q;k)\simeq k\), so
\[
 F(Q)\simeq\operatorname{Map}_{D(k)}(k,k)\simeq k
\]
as a discrete space.

Let \(\mathcal L\) be the displayed limit of sheaf categories and let \(R\) denote restriction. Mapping spaces in a limit of infinity-categories are the corresponding limits of mapping spaces. Thus
\[
 \operatorname{Map}_{\mathcal L}(R1,RF)
 \simeq\operatorname*{lim}_{c\in C^{\mathrm{op}}}
       \operatorname{Map}_{\operatorname{Shv}(U_c;\mathcal S)}
                        (1,F|_{U_c})
 \simeq\operatorname*{lim}_{c\in C^{\mathrm{op}}}F(U_c)
 \simeq *.
\]
In the source, \(\operatorname{Map}(1,F)\simeq F(Q)\simeq k\). The comparison therefore identifies its two components and is not fully faithful. The argument computes the sections of \(F|_{U_c}\); it makes no assertion that these restricted sheaves are terminal.
\end{proof}

\begin{corollary}[Identical membership diagrams]\label{cor:identical-membership-diagrams}
There are two diagrams of opens on the same underlying set, with
exactly the same index category, labeled subsets, inclusion arrows,
and membership categories at every labeled point, such that one
restriction functor on all space-valued sheaves is an equivalence
and the other is not fully faithful.
\end{corollary}
\sourcecredit{\citet{LurieHTT}, \citet{MacphersonAtlases}. HTT Counterexample~6.5.4.8 and the universal descent of 6.1.3.9(3); Macpherson Example~3.7.}

\begin{proof}
Let \(Q=[0,1]^{\mathbb N}\) have its usual topology, and put
\(\mathcal B=C\), the specific countable cylinder poset of
Theorem~\ref{thm:membership-not-descent}. Thus the identification of index categories is the identity on the displayed cylinder opens and all their inclusion arrows.
The construction above gives
\[
 a:\operatorname*{colim}_{U\in\mathcal B}h_U\longrightarrow1
\]
and a space-valued sheaf \(\mathcal F\) with
\[
 \operatorname{Map}(1,\mathcal F)=\mathbb F_2,\qquad
 \operatorname{Map}\!\left(
       \operatorname*{colim}_{U\in\mathcal B}h_U,\mathcal F
       \right)\simeq *.
\]
Thus the associated restriction functor on
\(\operatorname{Shv}(Q;\mathcal S)\) is not fully faithful.
For every \(x\in Q\), the nonempty cofiltered category
\(\mathcal B_x=\{U\in\mathcal B:x\in U\}\) has contractible nerve.

Now put the discrete topology on the same underlying set and
write \(Q^\delta\) for the resulting space. Keep precisely the
same category \(\mathcal B\), every original label, and every
original inclusion arrow. Its subsets \(U\) are open in
\(Q^\delta\); write \(U^\delta\) for each of them with the
induced discrete topology. The ambient discrete topology is the
powerset topology, but the indexing diagram remains the original
\(\mathcal B\). No assertion that \(\mathcal B\) is a basis for
the discrete topology is used.

For any discrete space \(D\), evaluation on singletons is an
equivalence
\begin{equation}\label{eq:discrete-sheaves-product}
 \operatorname{Shv}(D;\mathcal S)\xrightarrow{\simeq}
 \prod_{x\in D}\mathcal S.
\end{equation}
Indeed, the sheaf condition for the disjoint singleton cover of
an open \(V\subseteq D\) gives
\[
 \mathcal G(V)\simeq\prod_{x\in V}\mathcal G(\{x\}).
\]
Conversely a family \((A_x)_{x\in D}\) defines the sheaf
\(V\mapsto\prod_{x\in V}A_x\): for any open cover, its descent
limit splits as a product over points, and at each point the
\v Cech index of the nonempty set of cover members containing
that point is contractible. This yields exactly \(A_x\).
These constructions are inverse on objects and on mapping
spaces, proving \eqref{eq:discrete-sheaves-product}.

In the product category for \(D=Q^\delta\), colimits are
computed pointwise. The subterminal \(h_{U^\delta}\) has value
\(*\) at \(x\in U\) and \(\varnothing\) elsewhere. Therefore
\[
 \left(\operatorname*{colim}_{U\in\mathcal B}
                  h_{U^\delta}\right)_x
 \simeq |N(\mathcal B_x)|\simeq *
 \qquad(x\in Q).
\]
The discrete augmentation
\[
 a^\delta:
 \operatorname*{colim}_{U\in\mathcal B}h_{U^\delta}
 \longrightarrow1
\]
is an equivalence in the product category.
Slice descent consequently gives the equivalence
\[
 \operatorname{Shv}(Q^\delta;\mathcal S)
 \xrightarrow{\simeq}
 \lim_{U\in\mathcal B^{\mathrm{op}}}
       \operatorname{Shv}(U^\delta;\mathcal S).
\]

The comparison between the two diagrams is explicit.
The identity on the underlying set defines a continuous map
\(d:Q^\delta\to Q\). For each \(U\in\mathcal B\) the square
\[
 \begin{array}{ccc}
 U^\delta&\lhook\joinrel\longrightarrow&Q^\delta\\
 {\scriptstyle d_U}\downarrow&&\downarrow{\scriptstyle d}\\
 U&\lhook\joinrel\longrightarrow&Q
 \end{array}
\]
is a pullback square of topological spaces. Its inverse-image
functors give a commutative square
\[
 \begin{array}{ccc}
 \operatorname{Shv}(Q;\mathcal S)&
 \xrightarrow{\ R\ }&
 \displaystyle\lim_{\mathcal B^{\mathrm{op}}}
       \operatorname{Shv}(U;\mathcal S)\\
 {\scriptstyle d^*}\downarrow&&
 \downarrow{\scriptstyle\lim d_U^*}\\
 \operatorname{Shv}(Q^\delta;\mathcal S)&
 \xrightarrow{\ R^\delta\ }&
 \displaystyle\lim_{\mathcal B^{\mathrm{op}}}
       \operatorname{Shv}(U^\delta;\mathcal S).
 \end{array}
\]
Under \eqref{eq:discrete-sheaves-product},
\(d^*\mathcal G=(\mathcal G_x)_{x\in Q}\): inverse image to
the singleton \(\{x\}\) is the original stalk functor.
It preserves colimits and takes \(h_U\) to \(h_{U^\delta}\),
so \(d^*(a)=a^\delta\).

Finally, the condition \(x\in U\) and every arrow of the
index category are unchanged. Hence the membership category
at each labeled point is literally the same
\(\mathcal B_x\) in the two diagrams. The top and bottom
restriction functors nevertheless have the two properties
claimed in the statement.
\end{proof}

This example addresses a rule based only on the family of
labeled membership categories, uniformly over topological
spaces. Once the ambient topology and all labeled subsets
are also retained, they already specify the entire diagram;
the internal augmentation is then the exact descent test.

\section{Controls and the exact comparison}
\label{sec:descent-controls}

Adjoin \(Q\) to the diagram and put \(C^+=C\cup\{Q\}\). The object \(Q\) is terminal in \(C^+\), and hence initial in \((C^+)^{\mathrm{op}}\). The limit of the corresponding diagram of sheaf categories is \(\operatorname{Shv}(Q;\mathcal S)\). For every \(x\), inclusion induces
\[
 |N(C_x)|\longrightarrow |N(C_x^+)|.
\]
Both sides are weakly contractible, so these maps are weak homotopy equivalences. The associated restriction from the limit for \(C^+\) to the limit for \(C\) is the functor of Theorem~\ref{thm:membership-not-descent}, and fails full faithfulness. This is the precise comparison between two diagrams with the same pointwise weak homotopy types of membership nerves.

A two-open cover verifies the decisive cohomological step. Let
\[
 V_-=H_-\times I^{\mathbb N_{\geq2}},\qquad
 V_+=H_+\times I^{\mathbb N_{\geq2}},\qquad
 W=V_-\cap V_+.
\]
The computation above gives \(F(V_-)\simeq F(V_+)\simeq *\). Compact-support cohomology of
\(W=(1/3,2/3)\times I^{\mathbb N_{\geq2}}\) is \(k[-1]\): the relative cohomology sequence of a closed interval and its two endpoints is the cokernel of the diagonal \(k\to k^2\), in degree one. Consequently
\[
 F(W)\simeq K(k,1),\qquad
 F(Q)\simeq *\mathbin{\times^h_{K(k,1)}}*
          \simeq\Omega K(k,1)\simeq k.
\]
The full intersection diagram recovers both global components. Omitting its intersection would give a single component and fails this control. The obstruction in the countable diagram is thus compatible with ordinary sheaf descent.

\paragraph{Scope.}
The theorem answers the assertion quantified over all spaces and all sheaves of spaces. The example uses an infinite-dimensional compact space. It supplies no counterexample to a statement restricted to finite-dimensional tame spaces. Its conclusion concerns the sufficiency of pointwise weak contractibility, with the explicit restriction functor and its failed mapping-space comparison above.

\section{The ordinary bicategorical universal property}
We write \(\Sh(Z)\) for the ordinary Grothendieck topos of sheaves of sets on \(Z\).
\begin{proposition}[The ordinary bicategorical comparison]
\label{prop-ordinary-bicategorical-comparison}
For the labeled open diagram $c\mapsto U_c$ of
Theorem~\ref{agdesc:finite}, the following two canonical comparisons
are equivalences simultaneously:
\[
 \Sh(X)\longrightarrow
 \mathop{\mathrm{bilim}}_{c\in C^{\mathrm{op}}}\Sh(U_c),
 \qquad
 \operatorname{Hom}_{\mathbf{Top}}(\Sh(X),\mathcal Y)
 \longrightarrow
 \mathop{\mathrm{bilim}}_{c\in C^{\mathrm{op}}}
 \operatorname{Hom}_{\mathbf{Top}}(\Sh(U_c),\mathcal Y)
\]
for every Grothendieck topos $\mathcal Y$. Here $\mathbf{Top}$ has
geometric morphisms as its arrows and natural transformations between
inverse-image functors as its two-morphisms. Consequently the $n=0$
criterion of Theorem~\ref{agdesc:finite} is also the criterion
for the canonical cocone of ordinary topoi to be a bicolimit.
\end{proposition}
\sourcecredit{\citet[Corollary~5.5.2.9]{LurieHTT}; \citet[Example~4.33 and Theorem~4.34, pp.~113--115]{Johnstone}.}

\begin{proof}
Assume first that the sheaf comparison is an equivalence. The opens
$U_c$ cover $X$: otherwise the skyscrapers of the empty set and the
singleton at an uncovered point have identical restrictions and are
distinct sheaves. A pseudocone of geometric morphisms to $\mathcal Y$
gives compatible inverse-image functors
$F_c:\mathcal Y\to\Sh(U_c)$. Apply the sheaf comparison to every
object and every arrow of $\mathcal Y$. Its full faithfulness glues
composition and identities uniquely, so the resulting data are a
functor $F:\mathcal Y\to\Sh(X)$ together with specified compatible
isomorphisms $F|_{U_c}\simeq F_c$.

Finite limits and small colimits of sheaves commute with restriction
to an open. An arrow of sheaves that becomes an isomorphism on this
open cover is an isomorphism. The comparison maps expressing
preservation of finite limits and small colimits by $F$ are therefore
isomorphisms, because this holds for every $F_c$. A colimit-preserving
functor between Grothendieck topoi has a right adjoint
\cite[Corollary~5.5.2.9]{LurieHTT}, so $F$ is the
inverse image of a geometric morphism. The same descent on arrows
glues all natural transformations, including noninvertible ones.
This establishes the second comparison as an equivalence of
categories, naturally in $\mathcal Y$.

For the converse, choose a small skeleton $\mathrm{FinSet}$ and put
$\mathcal B=[\mathrm{FinSet},\mathrm{Set}]$. Diaconescu's theorem
identifies geometric morphisms $\mathcal E\to\mathcal B$ with
flat functors $\mathrm{FinSet}^{\mathrm{op}}\to\mathcal E$;
these are precisely the left-exact functors because
$\mathrm{FinSet}^{\mathrm{op}}$ has finite limits
\cite[Example~4.33 and Theorem~4.34, pp.~113--115]{Johnstone}.
Johnstone's object classifier is precisely this construction
\cite[Example~4.37(iv), pp.~117--118]{Johnstone}.
Evaluation on a singleton identifies that functor category with
$\mathcal E$. Explicitly, an object $A$ corresponds to
$S\mapsto A^S$. This functor takes a finite colimit of finite sets
to the corresponding limit of powers: coproducts give products and
quotients identify the indicated coordinates. Conversely finite
products determine the value on every finite set and every map.
The component at a singleton likewise determines every natural
transformation, which is exactly a morphism $A\to B$.

We have thus proved the natural equivalence
\[
 \operatorname{Hom}_{\mathbf{Top}}(\mathcal E,\mathcal B)
 \simeq \mathcal E.
\]
For an open inclusion its action is exactly restriction of the
classified object. The assumed bicolimit comparison with target
$\mathcal B$ is consequently the displayed sheaf comparison itself.
\end{proof}

\space

\section{Finite comparisons, shape and local filling}
\label{sec:higher-comparisons-complete}

Let $A$ be a small ordinary category, let $\mathcal X$ be an ordinary
Grothendieck topos, and fix a covariant functor
$\varphi:A\to\mathcal X$, with $U_a=\varphi(a)$. Put
$\widehat A=\operatorname{Fun}(A^{\mathrm{op}},\operatorname{Set})$.
For $F\in\widehat A$ define the coend functor
\[
 L(F)=\int^{a\in A}F(a)\cdot U_a.
\]
Here $S\cdot U$ is the coproduct of $S$ copies of $U$. In explicit
variance conventions this is the coequalizer
\[
 \coprod_{f:a\to b}F(b)\cdot U_a
 \rightrightarrows
 \coprod_aF(a)\cdot U_a.
\]
The first arrow uses $F(f):F(b)\to F(a)$ and the second uses
$\varphi(f):U_a\to U_b$. Thus $L(y(a))=U_a$ for the
representable $y(a)=\operatorname{Hom}_A(-,a)$.
The right adjoint is the presheaf
\[
 R(V)(a)=\operatorname{Hom}_{\mathcal X}(U_a,V),
\]
whose restriction along $f:a\to b$ is precomposition with
$\varphi(f)$. The coend universal property gives this adjunction
and proves that $L$ preserves all small colimits.

Write $\mathcal X_\infty$ for the associated $1$-localic infinity-topos
and $\mathcal X_\infty^{\wedge}$ for its hypercompletion. The former
is characterized by
\cite[Proposition~6.4.5.7, p.~656]{LurieHTT}; the ordinary
$U_a$ are its $0$-truncated objects. We use $\mathcal Z$ for either
$\mathcal X_\infty$ or $\mathcal X_\infty^{\wedge}$, with this choice fixed in
any formula. In that topos let
\[
 B_n=\coprod_{a_0\to\cdots\to a_n}U_{a_0},
 \qquad H=|B_\bullet|=\operatorname*{colim}_{a\in A}U_a,
 \qquad \epsilon:H\longrightarrow1.
\]
The initial face applies $U_{a_0}\to U_{a_1}$, the inner faces
compose arrows, the final face drops the final arrow, and degeneracies
insert identities. This specifies the simplicial replacement and its
augmentation.
To verify the displayed colimit identity, choose a site for
\(\mathcal X\). Before sheafification, the same coproduct formula
at a section object is the nerve of the category whose objects are
\((a,u)\), with \(u\in U_a\), and whose arrows carry \(u\) to its
image under \(\varphi\). Its realization computes the colimit of
that diagram of sets in spaces
\cite[IV, Example~1.8 and formula~(1.9), p.~199]{GoerssJardine}.
Space-valued sheafification preserves colimits and takes each
discrete level to the displayed ordinary sheaf level. It therefore
takes this realization to \(|B_\bullet|\) and this colimit to
\(\operatorname{colim}_aU_a\). These identifications preserve the
augmentation to the terminal object; hypercompletion preserves
them as well.

Hua records Grothendieck's all-finite epimorphism test and the
left-exactness formulation in the unnumbered hypercover statement
immediately before the mixed-tube definition
\cite[\S74, p.~375]{IS_Hua}; his locator is cote~151,
pages~10--14 and~17. The doubled-cone argument below proves that
the epimorphism and isomorphism formulations coincide for this
all-finite test. The augmentation assertion then follows through
the associated geometric morphism, with its direction specified.

\begin{proposition}[All finite comparisons and left exactness]
\label{prop:all-finite-comparisons}
For each finite ordinary category $J$ and each diagram
$F:J\to\widehat A$, let
\[
 c_F:L(\lim_JF)\longrightarrow\lim_JL(F)
\]
be the canonical comparison. The following conditions are equivalent:
every $c_F$ is an epimorphism; every $c_F$ is an isomorphism;
and $L$ preserves finite limits. Under these equivalent conditions,
the displayed augmentation $\epsilon$ is an equivalence both in
$\mathcal X_\infty$ and in $\mathcal X_\infty^{\wedge}$.
\end{proposition}
\sourcecredit{\citet[\S74, p.~375]{IS_Hua}.}

\begin{proof}
Assume that all the comparisons are epic. Fix $F$, and abbreviate
$M=\lim_JF$ and $N=\lim_JL(F)$. Enlarge $J$ by two distinct cone
vertices, with an arrow from either vertex to each object of $J$
and the relations expressing a cone. Put $M$ at both new vertices
and use its canonical limiting cone. The enlarged category is still
finite, including when $J$ is empty. The enlarged diagram has limit
$M\times_M M\cong M$. Applying $L$ first gives limit
$L(M)\times_NL(M)$. Its comparison is exactly
\[
 \delta_{c_F}:L(M)\longrightarrow L(M)\times_NL(M).
\]
This is the diagonal of $c_F$, so it is monic. It is epic by the
hypothesis on all finite diagrams. In a topos an arrow that is both
monic and epic is an isomorphism. Consequently $c_F$ is monic;
its assumed epimorphicity then makes it an isomorphism. The reverse
implications follow from the definitions.

The adjunction $L\dashv R$ and left exactness now give a geometric
morphism $f:\mathcal X\to\widehat A$ with inverse image $L$.
The universal property in HTT, Proposition~6.4.5.7, extends this
morphism to the associated infinity-topoi, with inverse image
\[
 f_\infty^*:\mathcal P(A)\longrightarrow\mathcal X_\infty,
 \qquad \mathcal P(A)=\operatorname{Fun}(N(A)^{\mathrm{op}},\mathcal S),
\]
whose value on $y(a)$ is $U_a$. It preserves colimits and finite
limits. In $\mathcal P(A)$ the canonical map
$\operatorname{colim}_a y(a)\to1$ is an equivalence. Indeed its
value at $b$ is the colimit of the sets $\operatorname{Hom}_A(b,a)$
in spaces, hence the nerve realization of $b/A$; the object
$1_b:b\to b$ is initial in that category. Applying $f_\infty^*$
therefore gives $H\simeq1$ in $\mathcal X_\infty$, with the stated
augmentation. Hypercompletion is a left exact localization and
preserves colimits as a functor to $\mathcal X_\infty^{\wedge}$, so it
gives the same conclusion there. This uses the associated
$1$-localic topos before applying hypercompletion.
\end{proof}

\begin{example}[The orbit comparison]
\label{ex:orbit-finite-comparisons}
Grothendieck formulates the three epimorphic tests in cote~151,
scans~11--14, then proposes their equivalence with the condition
for every finite diagram on scan~15, before asking whether that
full condition forces left exactness
\cite[cote~151, scans~11--15, especially scan~15,
the displayed finite-diagram condition and final question]{GrothCote151}.
The following specified orbit comparison addresses the proposed
equivalence of test collections.
Take $A=BC_2$ and $\varphi(*)=1$ in $\operatorname{Set}$.
The coend $L$ takes a $C_2$-set to its orbit set. Its terminal,
product and pullback comparisons are all surjective. For products,
choose a representative of each orbit. For an equivariant pullback
$G\times_F H$, representatives whose images lie in one orbit of
$F$ can be adjusted by a group element so that their images agree;
the adjusted pair then belongs to $G\times_F H$. On the regular
$C_2$-set, however, the identity and translation by its nonidentity
element have empty equalizer. Their maps on the singleton orbit
set agree. The equalizer comparison is therefore
$\varnothing\to\{*\}$. This proves directly that those product
and pullback epimorphisms do not give all finite comparisons.
Here $H$ is the classifying space $BC_2$, so its augmentation to a
point is also explicitly determined.
\end{example}
\sourcecredit{\citet[cote~151, scans~11--15, especially scan~15,
the displayed finite-diagram condition and final question]{GrothCote151}.}

\begin{proposition}[The exact shape test]
\label{prop:shape-test}
Let $\Delta:\mathcal S\to\mathcal Z$ be the constant-object
functor. The geometric morphisms
$\mathcal Z/U_a\to\mathcal Z$ induce the comparison
\[
 \eta:\operatorname*{colim}_{a\in A}
          \Pi_\infty(\mathcal Z/U_a)
       \longrightarrow\Pi_\infty(\mathcal Z)
       \quad\text{in }\operatorname{Pro}(\mathcal S).
\]
It is an equivalence precisely when, for every space $K$, the
specified restriction map
\[
 \operatorname{Map}_{\mathcal Z}(1,\Delta K)
 \longrightarrow
 \lim_{a\in A^{\mathrm{op}}}
      \operatorname{Map}_{\mathcal Z}(U_a,\Delta K)
\]
is an equivalence. This map is $\operatorname{Map}(\epsilon,\Delta K)$
under the colimit definition of $H$.
\end{proposition}
\sourcecredit{\citet[Definitions~7.1.6.1 and~7.1.6.3, p.~714]{LurieHTT}.}

\begin{proof}
The shape convention is that of
\cite[Definitions~7.1.6.1 and~7.1.6.3, p.~714]{LurieHTT}:
\[
 \operatorname{Map}_{\operatorname{Pro}(\mathcal S)}
       (\Pi_\infty\mathcal Z,K)
 =\operatorname{Map}_{\mathcal Z}(1,\Delta K).
\]
The constant object in the slice over $U_a$ is
$U_a\times\Delta K\to U_a$. Hence
\[
 \operatorname{Map}_{\operatorname{Pro}(\mathcal S)}
       (\Pi_\infty(\mathcal Z/U_a),K)
 \simeq\operatorname{Map}_{\mathcal Z}(U_a,\Delta K).
\]
An arrow $U_a\to U_b$ acts by precomposition in this formula,
which is the inverse-image comparison for the corresponding slice
morphism. Mapping out of the colimit of shapes therefore gives
exactly the displayed limit, and the map induced by $\eta$ is the
restriction map in the statement. Pro-spaces are fully faithfully
represented by these functors on constant target spaces; this is
the definition in HTT~7.1.6.1. Testing every $K$ proves both directions.
The universal property of $H$ identifies the map with
$\operatorname{Map}(\epsilon,\Delta K)$.
\end{proof}

There is a precise comparison with the internal descent test.
The natural transformation
\[
 \operatorname{Map}_{\mathcal Z}(1,-)
       \longrightarrow\operatorname{Map}_{\mathcal Z}(H,-)
\]
is an equivalence on every object of $\mathcal Z$ exactly when
$\epsilon$ is an equivalence, by Yoneda. Precomposing this natural
transformation with $\Delta$ gives exactly the shape test just proved.
Thus its relation to the internal criterion is restriction along a
specified functor, with the objects and maps of both tests displayed.

\begin{proposition}[The subdivision criterion for local filling]
\label{prop:local-filling-subdivision}
Form $B_\bullet$ in the ordinary topos $\mathcal X$ as above.
For a finite simplicial set $K$, let $[K,B]$ be the object of
simplicial maps, computed as a finite limit using its nondegenerate
simplices and their face and degeneracy relations. Write
$\lambda_K:\operatorname{Sd}K\to K$ for the last-vertex map.
In each sequential system below the transition is precomposition
with
$\operatorname{Sd}^{r}(\lambda_K):
 \operatorname{Sd}^{r+1}K\to\operatorname{Sd}^{r}K$.
Then the augmentation $H\to1$ becomes an equivalence after
hypercompletion precisely when, for every integer $n\geq0$, the map
\begin{equation}\label{eq:local-filling-subdivision}
 \operatorname*{colim}_{r\geq0}
       [\operatorname{Sd}^{r}\Delta^n,B]
 \longrightarrow
 \operatorname*{colim}_{r\geq0}
       [\operatorname{Sd}^{r}\partial\Delta^n,B]
\end{equation}
is epic in $\mathcal X$. At $n=0$ the target is terminal.
All colimits in this formula are colimits of ordinary sheaves.
\end{proposition}
\sourcecredit{\citet[Propositions~3.3.6.7 and~3.3.6.9,
Tags~00ZH and~00ZK]{KerodonExInfinity}; \citet[III, Theorem~4.8, p.~188]{GoerssJardine}; \citet[Proposition~3.2, p.~7, and equation~(3.4), p.~8]{DHI}; \citet[Theorem~1.12 and proof, pp.~51--53]{Jardine1987}; \citet[Proposition~6.5.2.14, pp.~670--671]{LurieHTT}.}

\begin{proof}
Choose a small site presenting $\mathcal X$ and regard $B$ as a
simplicial sheaf on it. Let $a$ be ordinary sheafification of
presheaves of sets. Apply $\operatorname{Ex}^{\infty}$ section by
section to $B$ and denote the resulting simplicial presheaf by $F$.
The classical subdivision--extension adjunction gives
\[
 F_n=\operatorname*{colim}_{r\geq0}
       [\operatorname{Sd}^{r}\Delta^n,B]_{\mathrm{pre}},
\]
where the subscript means the presheaf calculated sectionwise.
The stated last-vertex transitions are those induced by the unit
$T\to\operatorname{Ex}T$ at the successive stages.
For every section object, $F$ is Kan and $B\to F$ is a weak
homotopy equivalence. These are precisely the two
$\operatorname{Ex}^{\infty}$ properties in
\cite[Propositions~3.3.6.7 and~3.3.6.9,
Tags~00ZH and~00ZK]{KerodonExInfinity}; the identical unit iteration
and its Kan and weak-equivalence assertions are also given in
\cite[III, Theorem~4.8, p.~188]{GoerssJardine}.

Put $R_n=aF_n$, degreewise. Finite limits of sheaves are computed
sectionwise. Ordinary sheafification is left exact and preserves
colimits. Therefore
\[
 R_n\cong\operatorname*{colim}_{r\geq0}
            [\operatorname{Sd}^{r}\Delta^n,B]
 \quad\text{in }\mathcal X.
\]
A finite simplicial set has finitely many nondegenerate simplices,
so its mapping object is given by finitely many products and
equalizers. Filtered colimits of sets commute with these finite
limits. Using the subdivision--extension adjunction again gives
\[
 [\partial\Delta^n,F]_{\mathrm{pre}}
 \cong\operatorname*{colim}_{r\geq0}
       [\operatorname{Sd}^{r}\partial\Delta^n,B]_{\mathrm{pre}}.
\]
After sheafification this identifies the target
of~\eqref{eq:local-filling-subdivision} with $[\partial\Delta^n,R]$.
This also proves the same filtered-colimit commutation in
$\mathcal X$: express its colimit by sheafifying the presheaf
colimit and use left exactness of $a$. Under these identifications,
the displayed arrow is the sheafification of
$F_n\to[\partial\Delta^n,F]_{\mathrm{pre}}$.

An arrow of presheaves is locally surjective precisely when its
sheafification is epic. Consequently the displayed condition says
that every simplicial boundary in $F$, over a section object of the
site, has a strict filling after restriction to a covering sieve.
Since $F$ is sectionwise Kan, its map to the terminal presheaf is
already a local fibration. The local boundary-lifting criterion of
Dugger--Hollander--Isaksen now identifies the displayed condition
with $F\to1$ being a local weak equivalence
\cite[Proposition~3.2, p.~7, and equation~(3.4), p.~8]{DHI}.
The same local lifting argument, including local lifting of vertices,
is proved in \cite[Theorem~1.12 and proof, pp.~51--53]{Jardine1987}.
Concretely, the degree-zero condition gives local nonemptiness;
degree one connects local vertices; and the higher boundary tests
kill the local homotopy classes. Conversely, for a Kan complex the
restriction from simplices to their boundaries is a Kan fibration
of mapping spaces. A locally nullhomotopic boundary therefore has
a strict filling after the same local refinement. This explains
why strict fillings, rather than a separate coherence choice on
an entire cover, are the appropriate tests here.

The sectionwise weak equivalence $B\to F$ is a local weak
 equivalence. Thus $F\to1$ is a local weak equivalence exactly when
$B\to1$ is. The local simplicial-presheaf model presents the
hypercompletion of $\mathcal X_\infty$, by
\cite[Proposition~6.5.2.14, pp.~670--671]{LurieHTT}.
Under that presentation the realization of $B$ is the colimit $H$;
hence its image is terminal exactly in the case just proved.
This proves both directions. The integer $r$ may differ on the
members of the covering sieve, as the epimorphism condition allows.
No point-conservativity assumption was used.
\end{proof}

\begin{proposition}[Shape of an infinity-topos colimit]
\label{prop:shape-colimit}
For a small diagram of infinity-topoi with colimit
$\mathcal T=\operatorname{colim}_{a\in A}\mathcal T_a$, the
comparison induced by its specified geometric morphisms is
\[
 \operatorname*{colim}_{a\in A}\Pi_\infty(\mathcal T_a)
       \xrightarrow{\ \simeq\ }\Pi_\infty(\mathcal T).
\]
In particular, an open cover gives this formula for the full
infinity-topos descent diagram. For a family of covers indexed by
simultaneous neighborhood shrinkings, these equivalences are
natural at every shrinking index.
\end{proposition}
\sourcecredit{\citet[Remark~7.1.6.15, p.~716]{LurieHTT}.}

\begin{proof}
The shape adjunction of
\cite[Remark~7.1.6.15, p.~716]{LurieHTT} sends a pro-space $K$
to its infinity-topos of local systems $\mathcal S_{/K}$ and gives
\[
 \operatorname{Map}_{\operatorname{Pro}(\mathcal S)}
      (\Pi_\infty\mathcal T,K)
 \simeq\operatorname{Map}_{\mathbf{Top}_\infty}
      (\mathcal T,\mathcal S_{/K}).
\]
The colimit universal property turns the right side into the limit
of the corresponding mapping spaces for $\mathcal T_a$.
Apply the same adjunction to each term and then the colimit
universal property in pro-spaces. Yoneda gives the equivalence
in the statement, with the prescribed comparison map.

For an open cover the full Cech nerve presents the terminal object
of the sheaf infinity-topos. Descent for its slices identifies the
sheaf category with the limit of the categories on these opens
and their intersections. For an arbitrary target topos $\mathcal Y$,
the functor $\operatorname{Fun}(\mathcal Y,-)$ preserves this limit.
It therefore identifies compatible families of functors from
$\mathcal Y$ with a single functor to the sheaf infinity-topos.
Restriction to the cover preserves finite limits and small colimits
and is jointly conservative. Thus the comparison maps for these
limits and colimits are equivalences for the glued functor exactly
when they are equivalences for its restrictions. The functor-category
equivalence consequently restricts to the full subcategories of
left exact, colimit-preserving functors. These are precisely the
inverse-image functors of geometric morphisms, by the adjoint
functor theorem. Passing to their maximal subgroupoids preserves
limits and gives the colimit universal property in
$\mathbf{Top}_\infty$. This also retains every coherence, since
the functor-category equivalence was taken before passing to those
subgroupoids. Restriction under a shrinking commutes with every
augmentation and geometric morphism just used, giving the asserted
naturality as a diagram over the shrinking index.
\end{proof}

\begin{example}[The ordinary pushout and its shape comparison]
\label{ex:ordinary-pushout-shape}
Let $G=C_2$ and let $\mathcal B_G$ be the ordinary topos of
$G$-sets. The canonical geometric morphism
$q:\mathcal B_G\to\operatorname{Set}$ has as inverse image the
trivial-action functor. In the ordinary bicategory of topoi, the
pushout of
\[
 \operatorname{Set}\xleftarrow{q}\mathcal B_G
                     \xrightarrow{q}\operatorname{Set}
\]
is $\operatorname{Set}$, with its identity cocone. Indeed, for any
target topos $\mathcal Y$, a pseudocone consists of two inverse-image
functors $F_0,F_1:\mathcal Y\to\operatorname{Set}$ and an
invertible transformation $q^*F_0\simeq q^*F_1$.
The trivial-action functor is fully faithful on maps, and hence on
all components of natural transformations. Such a comparison is
exactly an isomorphism $F_0\simeq F_1$. The category of these pairs
and comparisons is equivalent, by either projection, to the
category of a single geometric morphism
$\operatorname{Set}\to\mathcal Y$. This proves the claimed
bicategorical universal property, including its noninvertible
transformations.

The associated infinity-topos of $\mathcal B_G$ is
$\operatorname{Fun}(BG,\mathcal S)$. Its constant-object global
sections have value $\operatorname{Map}(BG,K)$ at $K$, so its
shape is the constant pro-space $BG$. The shapes of the two
point topoi and of the ordinary pushout are points. Applying
shape to the given ordinary cocone consequently gives the
explicit comparison
\[
 *\coprod_{BG}^{h}*\simeq\Sigma BG\longrightarrow *.
\]
Its source has
$\widetilde H_2(\Sigma BC_2;\mathbb Z)
 \cong H_1(BC_2;\mathbb Z)
 \cong C_2$. The suspension isomorphism follows by covering
the suspension by the two open cones enlarged across the equator:
both are contractible, and their intersection deformation retracts
onto $BC_2$. The reduced Mayer--Vietoris boundary is consequently
the displayed isomorphism
\cite[pp.~149--150 and Section~2.2, Exercise~32, p.~158]{HatcherAT}.
The second isomorphism is the loop-to-cycle abelianization map
\cite[Theorem~2A.1, pp.~166--167]{HatcherAT}.
The target point of the displayed shape comparison has zero second
homology.
The displayed morphism is therefore not an equivalence. This
computes exactly what happens on passing from that ordinary
bicategorical pushout cocone to the homotopy pushout of its shapes.
\end{example}
\sourcecredit{\citet[pp.~149--150 and Section~2.2, Exercise~32, p.~158]{HatcherAT}.}

\space
\section{Finite comparison tests and higher matching conditions}
\label{sec:b5-comparisons}
Throughout this section $A$ is a small ordinary category,
$\mathcal X$ is a Grothendieck topos, and $\varphi:A\to\mathcal X$
has values $U_a$. We use the coend functor
\[
 L:\widehat A=\operatorname{Fun}(A^{\mathrm{op}},\mathbf{Set})
       \longrightarrow\mathcal X,
 \qquad L(F)=\int^a F(a)\cdot U_a,
\]
with the two relation maps specified in the preceding comparison
section. For $F:J\to\widehat A$ write
$c_F:L(\lim_JF)\to\lim_JL(F)$ for its canonical comparison.
The category-of-elements description of this coend and the flat-functor
interpretation are classical: see Caramello, Proposition~1.1.29,
Definition~1.1.30, Theorem~1.1.31 and Proposition~1.1.32(i),
pp.~20--22 \cite{CaramelloTST}. We give the local representative
arguments needed for the weaker tests as well.

\subsection{Exactly the finite forest tests}
\begin{proposition}[Representable tests for finite forests]
\label{prop:b5-forest}
The following three conditions are equivalent, taken together, to the
epimorphicity of $c_F$ for every diagram indexed by the free category
on a finite oriented forest, including the empty forest:
\[
\begin{split}
 &L(1)\longrightarrow1\text{ is epic};\\
 &L(ya\times yb)\longrightarrow U_a\times U_b\text{ is epic for all }a,b;\\
 &L(ya\times_{yc}yb)\longrightarrow U_a\times_{U_c}U_b
       \text{ is epic for every }a\to c\leftarrow b.
\end{split}
\]
Here a forest means that the underlying undirected graph has no cycle;
its free category retains every oriented composite.
\end{proposition}
\sourcecredit{\citet{CaramelloTST}, \citet{GrothCote151}. Caramello section~1.1.5, Proposition~1.1.29, Definition~1.1.30, Theorem~1.1.31, Proposition~1.1.32(i), pp.~20--22.}

\begin{proof}
The internal category $E_\varphi$ has objects $(a,x)$ with $x\in U_a$,
and arrows $(a,x)\to(b,z)$ given by $f:a\to b$ with $\varphi(f)x=z$.
All element calculations below mean generalized elements after an
epimorphic cover; they do not assume points of $\mathcal X$.
The coproduct of coend representatives maps epimorphically to $L(F)$.
Two representatives are equal precisely locally after a finite zigzag
of the defining coend relations. One way to see the word ``finite''
is to form the union of all finite composites of the relation and its
opposite. It is the equivalence relation generated by the coequalizer
pair, and its quotient is the coend. A generalized element in this
union locally factors through one of its finite-composite summands.

By Yoneda, the second displayed condition says that two objects of
$E_\varphi$ locally have a common predecessor. The third says that
any cospan in $E_\varphi$ locally has a commutative completing square.
Indeed, a representative in $ya\times_{yc}yb$ consists of two arrows
with a common domain whose composites to $c$ agree in $A$; the coend
comparison sends its $U$-coordinate to their two images.
A finite zigzag in $E_\varphi$ consequently has a commuting cone
locally. Starting at one endpoint, a forward edge is handled by
composition. At a backward edge, complete the cospan formed by the
current cone leg and that edge, and precompose all earlier legs with
the new predecessor arrow. Induction uses only finitely many local
refinements.

Consider a pair of local representatives in $L(G)$ and $L(H)$ whose
images in $L(F)$ agree. The equality gives such a finite zigzag.
Its cone moves both representatives to one object of $E_\varphi$,
where their $F$-coordinates agree. The pair therefore comes from
$L(G\times_FH)$. This proves that every pullback comparison is epic.
For a product, use a common predecessor without an equality zigzag.
The empty comparison is the first displayed condition.

A finite tree limit is built by deleting leaves. A leaf which is the
target of its incident arrow contributes a variable determined by the
adjacent one. A leaf which is its source contributes a pullback over
the adjacent variable. In the latter case the new comparison factors
through the pullback comparison just proved and the pullback of the
comparison for the smaller tree. Epimorphisms in a topos are stable
under pullback and composition. This proves the assertion for a tree
by induction, for forests by products of components, and for the empty
forest by the terminal comparison. Conversely the empty forest, two
isolated vertices and a cospan give exactly the three tests stated.
\end{proof}

An additional requirement that arrows into each object cover that
object adds no condition: the identity arrow is already a member of
that family. The proposition is an equivalence of test collections;
for an individual indexing category with an initial object, its
comparison is already an isomorphism because both limits are evaluation
at that initial object. For all finite indexing categories the precise
stronger statement is Proposition~\ref{prop:all-finite-comparisons}:
epimorphic comparisons force their diagonals to be epimorphisms and
hence force left exactness. Example~\ref{ex:orbit-finite-comparisons}
gives the full finite counterexample from the earlier forest discussion:
for $A=BC_2$ the orbit functor passes the three tests, its comparison
for the equalizer of identity and nontrivial translation is
$\varnothing\to *$, and its derived terminal comparison is $BC_2\to *$.
Thus the actual failed equalizer and derived-colimit maps are specified.

\subsection{Finite-set indexing and two realization maps}
Let $\mathsf F$ be a small skeleton of the category of nonempty finite
sets and all functions. A symmetric system is a functor
$U:\mathsf F^{\mathrm{op}}\to\mathcal X$.

\begin{lemma}[Ordered tuples are a final indexing category]
\label{lem:b5-symmetric-cofinality}
The forgetful functor
$j:\Delta^{\mathrm{op}}\to\mathsf F^{\mathrm{op}}$
is homotopy final. Consequently the canonical map
\[
 \operatorname*{colim}_{\Delta^{\mathrm{op}}}j^*U
   \longrightarrow
 \operatorname*{colim}_{\mathsf F^{\mathrm{op}}}U
\]
is an equivalence in every infinity-category in which these colimits
exist.
\end{lemma}
\sourcecredit{\citet{LurieHTT}.}

\begin{proof}
For a nonempty finite set $S$, an object of $(S\downarrow j)$ is an
ordered nonempty tuple $(s_0,\ldots,s_n)$ in $S$. An arrow restricts
such a tuple along an order-preserving map. Fix $s\in S$ and prepend
$s$ to each tuple. This defines an endofunctor $T$. Deleting the first
coordinate defines a natural transformation $T\to\mathrm{id}$;
selecting it defines a natural transformation from $T$ to the constant
functor with value $(s)$. Their realizations contract the nerve of the
comma category. The finality criterion, in its stated variance, is
Joyal's theorem as printed in HTT, Theorem~4.1.3.1, p.~236
\cite{LurieHTT}. Applying it gives the displayed colimit map.
\end{proof}

\begin{proposition}[The symmetric group-tuple system]
\label{prop:b5-symmetric-group}
Take $\mathcal X=\mathbf{Set}$. For a discrete group $G$ set $U(S)=G^S/G$, with simultaneous left
translation and restriction along functions of finite sets. This system
satisfies the three tests of Proposition~\ref{prop:b5-forest}, and
\[
 \left|j^*U\right|\longrightarrow
 \operatorname*{colim}_{\mathsf F^{\mathrm{op}}}U
 \quad\text{is an equivalence with value }BG.
\]
For $G\ne1$, an equalizer comparison of the coend extension is not
epic. For finite $G$, the affine coend
\[
 R_{\mathrm{aff}}(U)=\int^{S\in\mathsf F} U(S)\times\Delta(S)
\]
is homeomorphic to $\Delta(G)/G$ and is contractible. The canonical
quotient map $|j^*U|\to R_{\mathrm{aff}}(U)$ therefore has a
nontrivial fundamental-group kernel when $G$ is finite and nontrivial.
Here $\Delta(S)$ is the simplex of probability vectors on $S$, and a
function $f:S\to T$ acts by summing weights over its fibers.
\end{proposition}
\sourcecredit{\citet{CurtisSimplicial}.}

\begin{proof}
The singleton value is a singleton, so the empty comparison is
surjective. To lift two orbit tuples, concatenate representatives on
the disjoint union of their coordinate sets. A cospan in
$\mathsf F^{\mathrm{op}}$ is opposite to a span
$P\leftarrow R\to Q$. The pushout of the span is nonempty. Tuples
on $P$ and $Q$ whose orbit restrictions to $R$ agree can be aligned
by one left translation; the aligned functions agree on $R$ and
therefore descend to the pushout. This proves the third test,
including for functions which identify coordinates.

The two arrows $2\rightrightarrows1$ in $\mathsf F^{\mathrm{op}}$
are opposite to the two inclusions of a singleton in a two-element
set. Their equalizer is $1\to2$, opposite to the fold map.
Yoneda takes this equalizer to an equalizer of representables.
After applying $L$ its comparison is
\[
 U(1)=*\longrightarrow U(2)=G,
\]
whose image is the identity element under the coordinate
$[(g_0,g_1)]\mapsto g_0^{-1}g_1$. This map is not surjective for
$G\ne1$.

The simplicial restriction has terms $G^{n+1}/G$. Before taking
orbits these are the nerve of the category with object set $G$ and
one arrow between each ordered pair. Fixing the object $1\in G$
gives a natural transformation from a constant functor to its identity,
so this nerve is contractible. Left translation is free on every
simplex. The quotient is the ordinary bar nerve: the quotient map
\[
 [(g_0,\ldots,g_n)]\longmapsto
       (g_0^{-1}g_1,\ldots,g_{n-1}^{-1}g_n)
\]
intertwines all faces and degeneracies, with multiplication in path
order. Its realization is $BG$.
Lemma~\ref{lem:b5-symmetric-cofinality} identifies the first map in
the statement with the full finite-set homotopy colimit.
This is the usual bar construction; the simplicial bundle and
classifying-complex conventions are those of Curtis,
Definition~3.14 and the paragraph following it, pp.~133--134
\cite{CurtisSimplicial}.

For completeness the category-of-elements calculation gives the same
comparison. For $T(S)=G^S$, its element category has arrows
$(S,x)\to(T,y)$ corresponding to functions $f:T\to S$ with
$y=x f$. Disjoint union supplies predecessors. Parallel arrows
$f,g:T\to S$ are equalized by quotienting $S$ by the relations
$f(t)\sim g(t)$; $x$ descends because $x f=x g$. Hence this element
category is cofiltered and has contractible nerve. Indeed, finitely
many objects first have a common predecessor; equalizing finitely
many pairs then gives a commuting cone on any finite diagram. This
extends any finite simplicial map to the cone on its domain. Applied
to simplicial approximations of spheres, it makes the nerve weakly
contractible; its realization is a CW complex and is therefore
contractible. Its $G$-action is
free. Choosing the lift of the initial tuple uniquely lifts every
chain, so the nerve of the orbit-tuple element category is exactly
the quotient nerve. This identifies its simplicial replacement with
the same free contractible bar model modulo $G$.

Now suppose $G$ is finite. The map on a representative of the affine
coend of $T$ is
\[
 (x:S\to G,(t_s))\longmapsto
       \left(\sum_{s:x(s)=g}t_s\right)_{g\in G}.
\]
The coend relation identifies this representative with the one whose
coordinate set is $G$, whose tuple is $\mathrm{id}_G$, and whose
weights are the displayed sums. This gives a continuous inverse from
the single simplex $\Delta(G)$ and proves a homeomorphism of
quotient spaces. Taking the orbit quotient commutes with the coend,
so $R_{\mathrm{aff}}(U)=\Delta(G)/G$. The straight-line homotopy to
the uniform probability vector on $G$ is $G$-equivariant and contracts
that quotient. The map from $|j^*U|$ is the quotient induced by
retaining only the monotone finite-set relations in its source.
Under the preceding identifications it is $BG\to\Delta(G)/G$;
on fundamental groups it is $G\to1$, proving the stated failure.
\end{proof}

\subsection{Flat symmetric and ordinary simplicial systems}
The classifying topos of inhabited objects is
\(\operatorname{Fun}(\mathsf F,\mathbf{Set})\), as stated by
Hora in Example~4.7, p.~10 \cite{HoraConnected}.
Here it is the presheaf topos on \(\mathsf F^{\mathrm{op}}\).
Its representable \(y(1)\) has value \(T\) at \(T\), and
\(y(S)=y(1)^S\), through the coordinate maps indexed by \(S\).
Thus an inverse-image functor \(f^*\) takes these representables
to \(E^S\), where \(E=f^*y(1)\). The following formulation spells
out that classification and its morphisms. Hora states the
classifying-topos identification; we supply the local flatness proof
using Caramello's criterion.

\begin{proposition}[Flat symmetric systems]
\label{prop:b5-symmetric-flat}
Evaluation at a singleton identifies the category of flat functors
$\mathsf F^{\mathrm{op}}\to\mathcal X$ with the full category of
objects $E$ for which $E\to1$ is epic. The inverse sends $E$ to
$S\mapsto E^S$ and an arrow $E\to E'$ to its coordinatewise powers.
\end{proposition}
\sourcecredit{\citet{HoraConnected}; \citet{CaramelloTST}; \citet{StacksFiltered}.}

\begin{proof}
Let $E=\varphi(1)$. A finite nonempty set $S$ is the product of its
singleton factors in $\mathsf F^{\mathrm{op}}$. Yoneda and left
exactness of $L$ therefore give the canonical isomorphism
\[
 U(S)\xrightarrow{\sim}\prod_{s\in S}U(1)=E^S,
\]
whose components are the actual coordinate restrictions. Every finite-set
map is determined by its coordinate selections, so the isomorphisms
are natural for all maps. The epimorphism
$\coprod_{n\ge1}U(n)\to L(1)=1$ factors through $E$ by a chosen
coordinate in each standard finite set; thus $E\to1$ is epic.

Conversely work locally with tuples in $E$. There is a singleton tuple
after an epimorphic cover. Concatenation gives predecessors of any two
tuples. Two parallel coordinate maps can be equalized by the quotient
of their common finite coordinate set, exactly as in the preceding
proof; the tuple descends because its values agree on the identified
coordinates. Thus the internal category of tuples is locally
cofiltered. The coend is the colimit, over its opposite, of the
presheaf evaluations. A finite family of representatives can be moved
to one index, and each of finitely many equalities can be made true
at one further index. This proves surjectivity of each finite-limit
comparison. Applying the same construction to finitely many equalities
between two candidate representatives proves injectivity. It also
proves the terminal comparison is an isomorphism: local nonemptiness
gives surjectivity, and common predecessors identify any two
representatives. Hence $L$ is left exact.

Caramello records this local flatness criterion in
Proposition~1.1.32(i), pp.~21--22 \cite{CaramelloTST}.
For sets, the finite-limit commutation is Stacks, Lemma~4.19.2
\cite{StacksFiltered}. Sheafification preserves finite limits, so the
same finite local argument works on any presenting site. Finally, a
natural transformation between two power systems is determined by its
singleton component because it commutes with all coordinate
restrictions. Coordinatewise powers give its unique converse. This
proves the categorical assertion including its morphisms.
\end{proof}

Beke identifies \(\mathbf{Set}^{\Delta}\) as the classifying topos
of nonempty linear orders in Example~3.3, the cosimplicial-sets item
on p.~9 of his author version \cite{BekePresheaf}.
Under the flat-functor correspondence, the point associated with
an order \(P\) sends the representable at \([n]\) to
\(\operatorname{Hom}_{\mathrm{Ord}}([n],P)\), the degree-\(n\)
part of \(N(P)\). An order-preserving map acts by postcomposition;
the vertex maps recover it from a natural transformation of these
nerves. Thus his classification has the following exact formulation.

\begin{proposition}[Beke's classification in simplicial notation]
\label{prop:b5-ordinary-flat}
A functor $\Delta^{\mathrm{op}}\to\mathbf{Set}$ is flat precisely
when it is the nerve of a nonempty linear order.
\end{proposition}
\sourcecredit{\citet{BekePresheaf}; \citet[Lemma~4.19.2]{StacksFiltered}.}

\begin{proof}
We give Beke's filtered finite-order argument in this notation.
The category-of-elements criterion just cited expresses a flat functor
as a filtered colimit of the covariant representables
$\operatorname{Hom}_{\Delta^{\mathrm{op}}}([n],-)=\Delta[n]$.
Form the filtered colimit $P$ of their finite nonempty ordinals in
sets. Define $x\le y$ when representatives satisfy that inequality at
a common stage. To change representatives, pass to a further stage
where the finitely many equalities of representatives hold. Monotonicity
then proves this definition is well-defined. Any two elements are
comparable at a common stage. Reflexivity and transitivity are witnessed
there as well. Two opposite inequalities can be moved to one stage,
where antisymmetry makes the representatives equal; hence $P$ is a
linear order. It is nonempty because the indexing category and its
finite ordinals are nonempty.

A finite nondecreasing string in $P$ lifts to one finite ordinal at a
sufficiently late stage: first lift its entries and then the finitely
many inequalities witnessing its order. Two such lifts agree at a
further stage exactly when their finitely many entries agree.
Thus the canonical degreewise map from the filtered colimit of the
nerves to $N(P)$ is bijective and commutes with all simplicial maps.
Conversely a nonempty linear order is the filtered union of its
nonempty finite suborders, and every finite string lies in one such
suborder. Its nerve is therefore a filtered colimit of $\Delta[n]$.
Each representable has coend extension given by evaluation; evaluation
preserves finite limits. Filtered colimits commute with finite limits
of sets \cite[Lemma~4.19.2]{StacksFiltered}, proving flatness.
\end{proof}

\subsection{Matching boundaries and the exact comparison maps}
For a simplicial object $U$ of $\mathcal X$, put
\[
 M_nU=\lim_{\varnothing\ne S\subsetneq\{0,\ldots,n\}}
                 U_{|S|-1},\qquad M_0U=1,
\]
where the arrows restrict along inclusions of faces. We call $U\to1$
a hypercover when every map $U_n\to M_nU$ is epic. This is Verdier's
matching condition in the present ordinary-sheaf range; its formulation
in an infinity-topos is HTT, Definition~6.5.3.2, pp.~675--676
\cite{LurieHTT}. The finite limit just displayed is the boundary
mapping object: degenerate simplices of the boundary are already
determined by their nondegenerate faces.

\begin{proposition}[Matching maps as representable comparisons]
\label{prop:b5-matching}
For $A=\Delta^{\mathrm{op}}$ and $n\ge2$, the canonical map
\[
 y[n]\longrightarrow
 \lim_{\varnothing\ne S\subsetneq[n]}y[|S|-1]
\]
is an isomorphism in $\widehat A$. Its coend comparison is exactly
$U_n\to M_nU$. For $A=\mathsf F^{\mathrm{op}}$ the corresponding
isomorphism holds for every $n\ge1$. Thus ordinary degree zero and
one, and symmetric degree zero, require their separate matching tests.
A hypercover has infinity-connective realization in $\mathcal X_\infty$
and terminal realization after hypercompletion. For symmetric systems
the same conclusion holds for their colimit over
$\mathsf F^{\mathrm{op}}$ with its canonical augmentation.
\end{proposition}
\sourcecredit{\citet{LurieHTT}.}

\begin{proof}
Evaluate the ordinary presheaf map at an ordinal $[m]$. A point of
its target is a compatible family of monotone maps from all proper
nonempty faces of $[n]$ into $[m]$. The maps on vertices determine a
unique function on $[n]$. When $n\ge2$, any two vertices belong to
one proper face, so that function is monotone. This is the inverse
of restriction, natural in $[m]$. When $n=1$, the two vertex images
are unconstrained, and the decreasing pair $(1,0)$ at $[m]=[1]$
shows why the assertion stops there. For finite sets, arbitrary
vertex functions extend without an order constraint, already for
$n=1$. Applying $L$ to the face-limit diagrams gives the stated
matching comparisons, with the usual face maps and no change of
variance.

The statement about realization is the known hypercover theorem:
HTT, Lemma~6.5.3.11 and Theorem~6.5.3.12, p.~680
\cite{LurieHTT}. Ordinary epimorphisms of the displayed
zero-truncated objects are the effective epimorphisms in that
statement. More explicitly its first conclusion makes
$|U|\to1$ infinity-connective; applying hypercompletion makes
this actual augmentation an equivalence. Finally the map in
Lemma~\ref{lem:b5-symmetric-cofinality} intertwines augmentations,
so it transports this conclusion to the full finite-set colimit.
\end{proof}

\begin{proposition}[Flat and hypercover tests on their stated indices]
\label{prop:b5-flat-hypercover}
The following examples and implications hold. Examples (1), (2) and (4)
use $\mathcal X=\mathbf{Set}$; assertion (3) holds in every
Grothendieck topos.
\begin{enumerate}
\item On $\Delta^{\mathrm{op}}$, the Cech nerve of $\{0,1\}\to *$
is a hypercover, but a representable cospan comparison is not epic.
\item On $\Delta^{\mathrm{op}}$, the functor $\Delta[1]$ is flat,
but its first matching map is not epic.
\item Every flat symmetric system is a hypercover on restriction to
$\Delta^{\mathrm{op}}$.
\item The symmetric system
$U(S)=\operatorname{Cont}(\Delta(S),\mathbb R)$ is a hypercover on
that restriction, but a representable cospan comparison is not epic.
\end{enumerate}
In particular all failures refer to the same explicit comparisons used
in Proposition~\ref{prop:b5-forest} or to the displayed matching maps.
\end{proposition}
\sourcecredit{\citet{LurieHTT}, \citet{CaramelloTST}. Caramello~1.1.29--1.1.32(i) pp.~20--22; HTT Definition~6.5.3.2 pp.~675--676.}

\begin{proof}
For the first example let $U_n=\{0,1\}^{n+1}$. It is the Cech nerve
of a surjection; its zero matching map is surjective and every positive
matching map is an isomorphism. Its realization is the nerve of the
category with two objects and exactly one arrow between every ordered
pair, hence is contractible by contraction to either object.
In $\Delta$ take the span
\[
 [0]\longleftarrow[1]\longrightarrow[2],
\]
where the first map is constant and the second selects vertices $0,2$.
The opposite cospan has the pair
$(0,(0,1,0))$ in its $U$-fiber product. An element in the image of
its representable coend comparison is represented by a completing
cone, hence by a cocone of the displayed span in $\Delta$. Its map
$[2]\to[m]$ has equal values at $0$ and $2$ and is monotone; it is
therefore constant. A tuple restricted along it has three equal
entries and cannot be $(0,1,0)$. This proves failure of that exact
comparison, for every possible completing ordinal.

For the second example, the coend with the covariant representable
$\Delta[1]=\operatorname{Hom}_{\Delta^{\mathrm{op}}}([1],-)$ is
evaluation at $[1]$, by co-Yoneda. Evaluation preserves every limit.
The degree-one matching map, however, has image
$\{(0,0),(0,1),(1,1)\}$ in the square of its two vertices; it omits
$(1,0)$.

For the third assertion Proposition~\ref{prop:b5-symmetric-flat}
identifies the system with $E^S$ for an epimorphism $E\to1$.
Its simplicial restriction is its Cech nerve. A compatible family on
any positive-dimensional boundary is uniquely determined by its
vertices, and those vertices give its unique tuple; hence every
positive matching map is an isomorphism. Degree zero is the given
epimorphism.

For the fourth assertion, compatible functions on the finitely many
closed faces paste to a continuous function on the boundary of a
simplex. Such a function extends to the simplex: from the barycenter
$c$ write a noncentral point uniquely as $(1-r)c+r y$, with $y$ on
the boundary and $0<r\le1$, and assign the value $r f(y)$. Assign
zero at $c$. The boundary function is bounded by compactness, so this
extension is continuous at $c$ as well. Degree zero is inhabited.
This proves all matching surjections.

For the failed comparison use the finite-set span
$1\leftarrow2\to3$, with the right arrow selecting $0,2$.
Choose the zero function on the singleton simplex and
\[
 b(t_0,t_1,t_2)=t_1(t_0-t_2)
\]
on $\Delta(3)$. They agree on the selected edge. Every cocone
identifies vertices $0$ and $2$. Its affine map consequently identifies
$(1/2,1/2,0)$ and $(0,1/2,1/2)$, so a function pulled back from that
cocone has equal values at these points. The specified function has
values $1/4$ and $-1/4$. Thus it is absent from the image of the
coend comparison. The argument applies to every finite-set cocone,
not just to one candidate pushout. Finally flatness would make that
comparison an isomorphism, so this example proves the failure of the
converse to the third assertion as well.
\end{proof}

\begin{example}[One missing matching degree]
\label{ex:b5-independent-matching}
For each integer $m\ge0$ there is an ordinary simplicial set, and
an extension of it to $\mathsf F^{\mathrm{op}}$, for which precisely
the $m$th matching map fails to be surjective and whose realization
is not contractible.
\end{example}
\sourcecredit{\citet{CurtisSimplicial}; \citet{StacksDK}.}

\begin{proof}
For $m=0$ use the empty system. Every positive matching target is
empty, while the zero matching map is $\varnothing\to *$.
For $m=1$ use the constant two-point system. Its first matching map
is the diagonal into a four-point set. Every higher simplex boundary
is connected, so a compatible constant-system boundary has one
common value and every higher matching map is a bijection. Both
systems have the evident symmetric extension and noncontractible
realization.

For $m\ge2$ put $n=m-1$ and
\[
 K_n(k)=Z^n(\Delta^k;\mathbf F_2).
\]
These are normalized simplicial cocycles, with pullback along every
simplicial operator. A simplicial map $T\to K_n$ is exactly a
normalized $n$-cocycle on $T$: evaluate it on each $n$-simplex;
compatibility with each $(n+1)$-simplex is precisely its cocycle
equation. Conversely pull the prescribed cocycle back along every
simplex of $T$. This constructs the inverse, including all faces
and degeneracies. Consequently the degree-$k$ matching map is
\[
 Z^n(\Delta^k;\mathbf F_2)\longrightarrow
 Z^n(\partial\Delta^k;\mathbf F_2).
\]
For $k<n$ both groups vanish; for $k=n$ the target vanishes.
For $k=n+1$, the target allows arbitrary values on its $n+2$
facets and the image is exactly the subspace with total sum zero.
For $k>n+1$ all $n$- and $(n+1)$-faces already lie in the boundary,
so restriction is an isomorphism. Thus only $k=m$ fails.

Here is also an explicit homotopy obstruction. In the normalized
Moore complex $N_kK_n=\bigcap_{i=1}^k\ker(d_i)$, the only nonzero
group is $N_nK_n=\mathbf F_2$. In degree $n+1$ the required
vanishings leave at most the zeroth facet, and the cocycle equation
makes it zero. For $k>n+1$, any $n$-face misses one vertex among
$1,\ldots,k$; it therefore lies in a face on which the normalized
element vanishes. Lower degrees vanish by dimension. Moore's
homotopy calculation for simplicial groups gives
$\pi_n(K_n)=\mathbf F_2$. Its primary statement and proof are
Curtis, Lemma~3.1 and Theorem~3.7, pp.~130--131
\cite{CurtisSimplicial}. This is the cocycle model of the Dold--Kan
object of $\mathbf F_2[n]$; see also Stacks, Theorem~14.24.3,
Tag~019G \cite{StacksDK}. Thus its realization is not contractible.

For the symmetric extension take cocycles on the abstract simplex
with vertex set $S$. A vertex map induces the chain map which sends
a simplex to its image when its vertices remain distinct, and to
zero otherwise. Over $\mathbf F_2$ no vertex order is required.
This commutes with the boundary: when vertices are identified, the
two potentially surviving equal faces cancel; with distinct images
it is the usual boundary formula. The chain maps compose, since a
repeated image cannot become distinct after another map. Pullback
therefore defines the required symmetric cocycle system. Its ordinary
restriction is the system already computed, and
Lemma~\ref{lem:b5-symmetric-cofinality} gives the same full finite-set
homotopy colimit.
\end{proof}

\subsection{The hypercover pro-homotopy comparison}
For this subsection suppose $\mathcal X$ is locally connected and put
$\mathcal Z=\widehat{\mathcal X_\infty}$. Thus the ordinary
constant-object functor has a left adjoint
$\pi_0:\mathcal X\to\mathbf{Set}$. Let
\[
 q:\operatorname{Pro}(\mathcal S)
      \longrightarrow\operatorname{Pro}(h\mathcal S)
\]
be the functor which passes a pro-space presentation to its homotopy
classes level by level. A strict simplicial-set pro-model supplies
such a presentation, and the functor factors through weak equivalences.
Write $\operatorname{AM}_0(\mathcal X)$ for the hypercover
pro-homotopy type before Artin--Mazur's further $\natural$-localization:
its terms are the component simplicial sets of a small cofinal system
of hypercovers, with refinement maps taken up to simplicial homotopy.

\begin{proposition}[The known Artin--Mazur comparison and its tests]
\label{prop:b5-artin-mazur}
There is a natural isomorphism
\[
 \operatorname{AM}_0(\mathcal X)
       \cong q\Pi_\infty(\mathcal Z).
\]
This identification is Barnea--Harpaz--Horel,
Theorem~6.0.4, pp.~625--626, together with Barnea--Schlank,
Definition~8.2, Proposition~8.4 and Remark~8.5(2),
preprint pp.~62--65 \cite{BHHPro,BSProSheaves}.
For the diagram $U_a$, form in pro-spaces the comparison of
Proposition~\ref{prop:shape-test},
\[
 \eta:D=\operatorname*{colim}_{a\in A}
           \Pi_\infty(\mathcal Z/U_a)\longrightarrow
           \Pi_\infty(\mathcal Z).
\]
Its image $q\eta:qD\to\operatorname{AM}_0(\mathcal X)$ is an
isomorphism precisely when for every space $K$ the actual induced map
\[
 \pi_0\Map_{\mathcal Z}(1,\Delta K)\longrightarrow
 \pi_0\!\left(\lim_{a\in A^{\mathrm{op}}}
                    \Map_{\mathcal Z}(U_a,\Delta K)\right)
\]
is a bijection. The limit of spaces in this formula is taken before
$\pi_0$.
\end{proposition}
\sourcecredit{\citet{BHHPro}; \citet{BSProSheaves}.}

\begin{proof}
We first specify the known identification and the functors which give
it. Barnea--Schlank define topological realization by applying the
left derived left adjoint of $\operatorname{Pro}(\Delta)$ to the
terminal object. Barnea--Harpaz--Horel identify that derived adjunction
with the pro-extension of the geometric morphism
$\Delta:\mathcal S\to\mathcal Z$. Its left adjoint at $1$ represents
\[
 K\longmapsto\Map_{\mathcal Z}(1,\Delta K),
\]
which is the shape. For a locally connected topos,
Barnea--Schlank identify the ordinary left adjoint with
$\operatorname{Pro}(\pi_0)$. Their cofibrant presentation of $1$,
after passage to homotopy classes, is cofinally indexed by
hypercovers. Applying $\pi_0$ levelwise gives exactly the stated
$\operatorname{AM}_0$. These are the comparison functors in the
cited theorems, establishing the first isomorphism with its stated
hypercomplete target.

For a pro-space $P=(P_i)$ and a constant space $K$ the defining
mapping formulas give
\[
 \operatorname{Hom}_{\operatorname{Pro}(h\mathcal S)}(qP,K)
  =\operatorname*{colim}_i[P_i,K]
  =\pi_0\Map_{\operatorname{Pro}(\mathcal S)}(P,K).
\]
The second equality uses preservation of filtered colimits by $\pi_0$.
Pro-objects in an ordinary category are fully faithfully represented
by their set-valued functors of maps to constant objects. Explicitly,
for $P=(P_i)$ and $Q=(Q_j)$, the formula
$\operatorname{Hom}(P,Q)=\lim_j\operatorname*{colim}_i
\operatorname{Hom}(P_i,Q_j)$ reconstructs every map and its
composition from those functors. Therefore $q\eta$ is an isomorphism
exactly when it induces the displayed bijections for all constant $K$.
Proposition~\ref{prop:shape-test} identifies its source mapping space
with the indicated limit and its target mapping space with
$\Map_{\mathcal Z}(1,\Delta K)$, including the direction of the map.
This proves the criterion.
\end{proof}

The pro-space colimit is formed before applying $q$ in this statement;
no exchange of $q$ with that colimit, or of $\pi_0$ with its mapping
limit, enters the argument. Applying Artin--Mazur's further localization
to the proved isomorphism preserves it; that localization is explicitly
recorded in Barnea--Schlank, Remark~8.5(3), p.~65
\cite{BSProSheaves}. The full mapping-space test for $\eta$ is
Proposition~\ref{prop:shape-test}. The terminal augmentation
$\operatorname*{colim}_A U_a\to1$ before and after hypercompletion
under flatness is Proposition~\ref{prop:all-finite-comparisons},
and its exact all-index local filling test in the hypercomplete topos
is Proposition~\ref{prop:local-filling-subdivision}.
These are the specified morphisms to which the three preceding tests
apply.

For clarity, the hypercompletion geometric morphism gives an actual
shape map
\[
 \Pi_\infty(\widehat{\mathcal X_\infty})
             \longrightarrow\Pi_\infty(\mathcal X_\infty).
\]
For each truncated space $K$, the constant object $\Delta K$ is
truncated and hence hypercomplete. Mapping this shape map into such
$K$ therefore gives an equivalence. This proves its protruncated
comparison directly. The formulas above use the full hypercomplete
shape; the formula with $\mathcal X_\infty$ itself is the separate
specified instance of Proposition~\ref{prop:shape-test}.

\begin{example}[The component replacement map loses the sphere class]
\label{ex:b5-component-loss}
Let $A$ have one object and its identity, let
$\mathcal X=\operatorname{Sh}(S^2;\mathbf{Set})$, and let $U_*=1$.
Every finite coend comparison is an isomorphism. Nevertheless
$\operatorname*{colim}_A\pi_0(U_a)=*$ does not represent
$\operatorname{AM}_0(\mathcal X)$: the canonical component
replacement map
\[
 q\Pi_\infty(\widehat{\mathcal X_\infty})\longrightarrow *
\]
fails the constant-target test at $K(\mathbb Z,2)$.
\end{example}
\sourcecredit{\citet{LurieHTT}; \citet{CurtisSimplicial}.}

\begin{proof}
The coend functor here is the constant-sheaf inverse image
$\mathbf{Set}\to\mathcal X$, which preserves finite limits.
The sphere is connected, so $\pi_0(1)=*$.
For a paracompact space $T$, HTT, Proposition~7.1.6.8 and its proof,
pp.~714--715 \cite{LurieHTT}, identify the shape mapping functor
with the space of maps $T\to|K|$. Take $T=S^2$ and
$K=K(\mathbb Z,2)$. Its constant object is truncated, so the same
mapping space is obtained after hypercompletion. Consequently
\[
 \pi_0\Map\bigl(\Pi_\infty(\widehat{\mathcal X_\infty}),K\bigr)
    =[S^2,K(\mathbb Z,2)]=\mathbb Z.
\]
The last equality is the defining homotopy group of this
Eilenberg--Mac Lane space; unbased and based classes agree because
the target is simply connected. It can also be computed by the
normalized simplicial-group model of $\mathbb Z[2]$, using Curtis,
Theorem~3.7 \cite{CurtisSimplicial}. On the other hand
$\pi_0\Map(*,K)=*$ because $K$ is connected. Precomposition with
the displayed component map is therefore the map from this singleton
to $\mathbb Z$ selecting the constant class. It is not bijective.
The preceding proposition identifies the same failed map in
$\operatorname{Pro}(h\mathcal S)$.
\end{proof}

Here is the precise general component comparison. The adjunction unit
$U\to\Delta(\pi_0U)$ induces, by composition with constant-object
maps, the natural morphism
\[
 \kappa_U:\Pi_\infty(\mathcal Z/U)
                  \longrightarrow\operatorname{const}(\pi_0U).
\]
Indeed a map $\pi_0U\to K$ is sent to
$U\to\Delta(\pi_0U)\to\Delta K$; pro-Yoneda gives the displayed
morphism. Thus the diagram comparison and component replacement form
the actual span
\[
 \Pi_\infty(\mathcal Z)
 \xleftarrow{\ \eta\ }
 \operatorname*{colim}_a\Pi_\infty(\mathcal Z/U_a)
 \xrightarrow{\ \operatorname*{colim}_a\kappa_{U_a}\ }
 \operatorname*{colim}_a\operatorname{const}(\pi_0U_a).
\]
When $\eta$ and all $\kappa_{U_a}$ are equivalences, colimit
preservation of objectwise equivalences makes both arrows equivalences,
and their inverse-composite is the component model of the shape.
This is a fully specified sufficient replacement criterion, with its
map. In the sphere example $\eta$ is the identity and $\kappa_1$
is exactly the failed map just calculated. The constant terminal
hypercover has only the component point in each degree; the
Artin--Mazur construction retains the cofiltered system of refinements
whose mapping tests recover the nonzero sphere classes.
\space
\section{The omitted mixed identity in the proposed presentation}
\label{sec:b6-independent-countermodel}

The complete elementary presentation in
Theorem~\ref{thm:b6-elementary-presentation} is due to Marco Grandis:
\emph{Finite sets and symmetric simplicial sets} (2001),
\S1, equation~(3); \S3, equations~(10), (12), (13),
printed pp.~245--248; Theorem~4.2, p.~249; and the restriction to
positive cardinals in \S5, p.~250 \cite{B6Grandis2001}.
We give all its relations with explicit arities, record its canonical
forms, and translate it into the generators in Grothendieck's
cote~151/017. The low-degree relations come from cote~151/003 and
151/005 \cite[cote~151]{GrothCote151}. The precise source and reading
comparison appears in Remark~\ref{rem:b6-source-readings}.

Composition is written from right to left. Let \([n]=\{1,\ldots,n\}\),
with \(n\geq1\), and let \(\mathsf F\) be the category of these
positive finite cardinals and all functions. The generators under consideration are all permutations
of \([n]\), the initial inclusion \(\delta_n:[n]\to[n+1]\), and
\(K_n:[n+1]\to[n]\), which merges the last two elements and fixes the
others. Let \(i_n:S_n\to S_{n+1}\) extend a permutation by
fixing \(n+1\), and put \(t_n=(n\ n+1)\in S_{n+1}\).
Besides every multiplication equation in each full group \(S_n\),
the proposed presentation imposes the four families
\begin{equation}\label{eq:finite-sets-I-0}
\begin{aligned}
 K_n\delta_n&=1_{[n]} &&(n\geq1),\\
 \delta_n\sigma&=i_n(\sigma)\delta_n
       &&(n\geq1,\ \sigma\in S_n),\\
 i_{n-1}(\sigma)K_n&=K_n i_n\bigl(i_{n-1}(\sigma)\bigr)
       &&(n\geq2,\ \sigma\in S_{n-1}),\\
 K_nt_n&=K_n &&(n\geq1).
\end{aligned}
\end{equation}
The two augmentations considered here are
\begin{equation}\label{eq:finite-sets-I-0a}
 \begin{aligned}
 t_{n+1}\delta_{n+1}\delta_n&=\delta_{n+1}\delta_n,\\
 K_nK_{n+1}\widetilde t_n&=K_nK_{n+1}
 \end{aligned}
 \qquad(n\geq1),
 \quad \widetilde t_n=(n\ n+1)\in S_{n+2}.
\end{equation}
Thus the first equation in \eqref{eq:finite-sets-I-0a} has source \([n]\) and target
\([n+2]\); the second has source \([n+2]\) and target \([n]\).

\begin{proposition}[All-degree countermodel]
\label{prop:b6-all-degree-countermodel}
Let \(\mathsf A\) be the category presented by these generators,
the full permutation-group equations, and \eqref{eq:finite-sets-I-0}--\eqref{eq:finite-sets-I-0a}.
Evaluation at the indicated finite functions gives a functor
\(\mathsf A\to\mathsf F\) which is not faithful. An all-degree
set-valued model separates the two parallel words in \eqref{eq:finite-sets-I-1}, even
though their evaluated functions are equal.
\end{proposition}
\sourcecredit{\citet{GrothCote151}. cote~151 scan~17 four displayed relation families; scan~5 two global invariance families.}

\begin{proof}
Define the model as follows. The object \(n\) is the actual set
\([n]\). Every formal permutation of that object acts as its identity
map. The values of \(\delta_n\) and \(K_n\) remain the actual initial
inclusion and last-element merge.
The trivial action satisfies every group equation. Every permutation
appearing in an equivariance relation has identity value, so both sides
of each such relation have the same value. The split relation
\(K_n\delta_n=1\) holds for the actual inclusion and merge. The
relation \(K_nt_n=K_n\) and the two additional relations reduce to an
identity followed or preceded by the same nonpermutation word. Thus
this model satisfies every specified relation in every degree.

Here is a well-typed identity of actual functions which fails in that
model. Put \(s_1=(1\ 2)\in S_3\), \(s_2=(2\ 3)\in S_3\), and
\(t=(1\ 2)\in S_2\). Then
\begin{equation}\label{eq:finite-sets-I-1}
 tK_2s_1s_2\delta_2=\delta_1K_1:[2]\longrightarrow[2].
\end{equation}
Indeed, \(s_1s_2\) sends \(1,2,3\) respectively to \(2,3,1\).
After the initial inclusion, \(K_2\) sends both input elements to
\(2\), and \(t\) sends that value to \(1\). Both sides of
\eqref{eq:finite-sets-I-1} are therefore the constant function with value \(1\).
In the model above, the left side is \(K_2\delta_2=1_{[2]}\),
whereas the right side is still the constant function with value
\(1\). Their values at \(2\) differ. Consequently \eqref{eq:finite-sets-I-1} is not
a consequence of the proposed relations, even with both extra
relations imposed. This is an all-degree model and a finite,
explicit obstruction to the exact evaluation functor being faithful.
\end{proof}

\section{A complete presentation and its substitution into the old generators}
\label{sec:b6-independent-complete}

We first give a complete presentation with elementary generators.
Objects are the positive integers. For \(n\geq1\), use
\[
 d_i^{(n)}:[n]\longrightarrow[n+1]\quad(1\leq i\leq n+1),
 \qquad
 e_i^{(n)}:[n+1]\longrightarrow[n]\quad(1\leq i\leq n),
\]
where \(d_i^{(n)}\) omits \(i\) and \(e_i^{(n)}\) merges \(i,i+1\),
and use \(s_i^{(n)}:[n]\to[n]\) for \(1\leq i<n\), the adjacent
transposition. Their actual coordinate formulas are
\begin{equation}\label{eq:finite-sets-II-1}
 d_i^{(n)}(a)=
 \begin{cases}a&a<i,\\a+1&a\geq i,\end{cases}
 \qquad
 e_i^{(n)}(a)=
 \begin{cases}a&a\leq i,\\a-1&a>i.\end{cases}
\end{equation}
All superscripts below specify the source or target arity as in these
formulas; thus no relation uses the empty cardinal.

Impose the following relations. First, the adjacent transpositions
satisfy the Coxeter equations
\begin{equation}\label{eq:finite-sets-II-2}
 (s_i^{(n)})^2=1,\qquad
 s_i^{(n)}s_j^{(n)}=s_j^{(n)}s_i^{(n)}\quad(|i-j|>1),
 \qquad
 s_i^{(n)}s_{i+1}^{(n)}s_i^{(n)}
 =s_{i+1}^{(n)}s_i^{(n)}s_{i+1}^{(n)}.
\end{equation}
Only defined indices are used. Next impose the order-preserving
relations
\begin{equation}\label{eq:finite-sets-II-3}
 d_j^{(n+1)}d_i^{(n)}
 =d_i^{(n+1)}d_{j-1}^{(n)}
 \quad(1\leq i<j\leq n+2),
\end{equation}
\begin{equation}\label{eq:finite-sets-II-4}
 e_j^{(n)}e_i^{(n+1)}
 =e_i^{(n)}e_{j+1}^{(n+1)}
 \quad(1\leq i\leq j\leq n),
\end{equation}
\begin{equation}\label{eq:finite-sets-II-5}
 e_j^{(n)}d_i^{(n)}=
 \begin{cases}
 d_i^{(n-1)}e_{j-1}^{(n-1)}&i<j,\\
 1_{[n]}&i=j\text{ or }i=j+1,\\
 d_{i-1}^{(n-1)}e_j^{(n-1)}&i>j+1.
 \end{cases}
\end{equation}
In \eqref{eq:finite-sets-II-5}, \(1\leq j\leq n\), \(1\leq i\leq n+1\).
The nonidentity cases automatically have \(n\geq2\).

The permutation--coface equations are
\begin{equation}\label{eq:finite-sets-II-6}
 s_j^{(n+1)}d_i^{(n)}=
 \begin{cases}
 d_i^{(n)}s_{j-1}^{(n)}&i<j,\\
 d_{j+1}^{(n)}&i=j,\\
 d_j^{(n)}&i=j+1,\\
 d_i^{(n)}s_j^{(n)}&i>j+1,
 \end{cases}
 \quad 1\leq j\leq n,\quad1\leq i\leq n+1.
\end{equation}
The permutation--codegeneracy equations are
\begin{equation}\label{eq:finite-sets-II-7}
 s_j^{(n)}e_i^{(n)}=
 \begin{cases}
 e_i^{(n)}s_j^{(n+1)}&j<i-1,\\
 e_{i-1}^{(n)}s_i^{(n+1)}s_{i-1}^{(n+1)}&j=i-1,\\
 e_{i+1}^{(n)}s_i^{(n+1)}s_{i+1}^{(n+1)}&j=i,\\
 e_i^{(n)}s_{j+1}^{(n+1)}&j>i,
 \end{cases}
 \quad1\leq i\leq n,\quad1\leq j<n.
\end{equation}
Finally retain the internal-fiber equation
\begin{equation}\label{eq:finite-sets-II-8}
 e_i^{(n)}s_i^{(n+1)}=e_i^{(n)}
 \quad(1\leq i\leq n).
\end{equation}

\begin{lemma}[Moore presentation, as recorded by Grandis]
\label{lem:b6-permutation-normal-forms}
For each \(n\geq1\), equations \eqref{eq:finite-sets-II-2} present the full
symmetric group \(S_n\).
\end{lemma}
\sourcecredit{\citet{B6Grandis2001}.}

\begin{proof}
This is the Moore presentation stated in Grandis, \S3,
equation~(10), printed p.~247 \cite{B6Grandis2001}, with each
zero-based position increased by one.
\end{proof}

\begin{theorem}[Complete elementary presentation, Grandis]
\label{thm:b6-elementary-presentation}
Let \(\mathsf E\) have positive integer objects, the elementary
generators in \eqref{eq:finite-sets-II-1}, and all the well-typed relations
\eqref{eq:finite-sets-II-2}--\eqref{eq:finite-sets-II-8}. Evaluation induces an isomorphism
\(\mathsf E\cong\mathsf F\). Every arrow represented by a function
\(f:[n]\to[m]\) has the canonical form \(d_fe_f\pi_f\) specified
below.
\end{theorem}
\sourcecredit{\citet{B6Grandis2001}.}

Here is the canonical notation, with all arities retained. For an
increasing injection \(d:[r]\to[m]\), write
\begin{equation}\label{eq:finite-sets-II-9}
 d=d_{b_k}^{(m-1)}\cdots d_{b_2}^{(r+1)}d_{b_1}^{(r)},
 \qquad b_1<\cdots<b_k,
 \quad [m]\setminus d([r])=\{b_1,\ldots,b_k\}.
\end{equation}
For an increasing surjection \(e:[n]\to[r]\), write
\begin{equation}\label{eq:finite-sets-II-10}
 e=e_{a_1}^{(r)}e_{a_2}^{(r+1)}\cdots e_{a_\ell}^{(n-1)},
 \qquad a_1<\cdots<a_\ell,
 \quad \{a_1,\ldots,a_\ell\}
 =\{a<n:e(a)=e(a+1)\}.
\end{equation}
Empty products are identities. Every map has a factorization
\begin{equation}\label{eq:finite-sets-II-11}
 d\,e\,\pi:[n]\longrightarrow[m],
\end{equation}
and the stabilizer of the monotone surjection satisfies
\begin{equation}\label{eq:finite-sets-II-12}
 e\tau=e
 \quad\text{for every permutation }\tau\text{ preserving each fibre of }e.
\end{equation}
To select the canonical permutation for \(f\), list its image as
\(y_1<\cdots<y_r\), and list each fiber \(f^{-1}(y_a)\) in
increasing order, with the fibers themselves ordered by \(a\).
This gives \(c_1,\ldots,c_n\). Define
\begin{equation}\label{eq:finite-sets-II-13}
 \pi_f(c_j)=j,\qquad d_f(a)=y_a,\qquad
 e_f(j)=a\text{ on the block corresponding to }f^{-1}(y_a).
\end{equation}
Then \(f=d_fe_f\pi_f\), and the indicated monotone and permutation
normal forms select a unique word for \(f\).

\begin{proof}[Identification with Grandis's complete presentation]
Grandis uses the cardinal \(n=\{0,\ldots,n-1\}\). Under the
order-preserving bijection \(a\mapsto a+1\), his generators and
ours correspond by the following fully typed dictionary:
\[
 \begin{array}{c|c}
 \text{Grandis}&\text{Here}\\\hline
 \partial_i^n:n\longrightarrow n+1&d_{i+1}^{(n)}:[n]\longrightarrow[n+1]\\
 e_i^n:n+2\longrightarrow n+1&e_{i+1}^{(n+1)}:[n+2]\longrightarrow[n+1]\\
 s_i^n:n+2\longrightarrow n+2&s_{i+1}^{(n+2)}:[n+2]\longrightarrow[n+2]
 \end{array}
\]
In each row \(0\leq i\leq n\). In the first row retain \(n\geq1\);
in the other two rows \(n\geq0\). Thus exactly the empty-to-singleton
coface is removed by the positive-cardinal restriction.

Grandis's equation~(3), printed p.~245, becomes
\eqref{eq:finite-sets-II-3}--\eqref{eq:finite-sets-II-5}; the coface identity is written with its sides
interchanged and its two indices renamed. His equation~(10), p.~247,
becomes \eqref{eq:finite-sets-II-2}, and his equation~(13) becomes \eqref{eq:finite-sets-II-8}.
For completeness the mixed correspondence is exact case by case.
In \(s_jd_i\), set \(a=j-1\), \(b=i-1\). Grandis's formula
for \(s_a\partial_b\) reads
\[
\begin{array}{c|c|c}
\text{Our branch}&\text{Grandis's indices}&s_a\partial_b\\\hline
 i<j&a>b&\partial_b s_{a-1}\\
 i=j&a=b&\partial_{a+1}\\
 i=j+1&b=a+1&\partial_a\\
 i>j+1&a<b-1&\partial_b s_a.
\end{array}
\]
Likewise the four branches for \(s_je_i\), with the same
\(a=j-1\), \(b=i-1\), are
\[
\begin{array}{c|c|c}
\text{Our branch}&\text{Grandis's indices}&s_ae_b\\\hline
 j<i-1&a<b-1&e_b s_a\\
 j=i-1&b=a+1&e_a s_{a+1}s_a\\
 j=i&a=b&e_{a+1}s_as_{a+1}\\
 j>i&a>b&e_b s_{a+1}.
\end{array}
\]
The dimensions in these tables are those in the dictionary and in
\eqref{eq:finite-sets-II-6}--\eqref{eq:finite-sets-II-7}. The first, second and fourth coface branches,
and the first, third and fourth codegeneracy branches, are exactly
Grandis's equation~(12), p.~247. The other two are the consequences
he states immediately after (13). Explicitly, they follow from
\[
 s_j^{(n+1)}d_{j+1}^{(n)}
 =(s_j^{(n+1)})^2d_j^{(n)}=d_j^{(n)}
 \quad(1\leq j\leq n),
\]
and from
\[
 s_{i-1}^{(n)}e_{i-1}^{(n)}
 =e_i^{(n)}s_{i-1}^{(n+1)}s_i^{(n+1)}
 \quad(2\leq i\leq n),
\]
by multiplication on the left by \(s_{i-1}^{(n)}\) and on the
right by \(s_i^{(n+1)}s_{i-1}^{(n+1)}\). Every defining relation
of Grandis's positive-cardinal presentation therefore appears in
our list, and its two extra table branches are consequences of those
relations. The two defining congruences coincide.

Grandis proves the presentation theorem in Theorem~4.2, printed
p.~249, using the full proof of Theorem~4.1 on pp.~248--249.
His \S5, first paragraph, p.~250, states the same presentation
restricted to positive cardinals. His \S1, equation~(4), p.~246,
gives the monotone canonical factorization; \S3, equation~(11)
and its following paragraph, p.~247, give the permutation
factorization, its fiber stabilizer, and its unique fiber-ordered
choice. These are precisely \eqref{eq:finite-sets-II-9}--\eqref{eq:finite-sets-II-13} under the typed
dictionary above. The isomorphism and its canonical forms follow from those results \cite{B6Grandis2001}.
\end{proof}

Antokoletz gives an alternative complete presentation using
quasi-codegeneracies \cite[Definition~2.7, p.~8; Theorem~2.8, p.~9;
proof, pp.~11--16]{Antokoletz2010}. Here is its exact relation to
the elementary generators. Under the bijection \(k\mapsto k+1\), his
map \(u_i:\{0,\ldots,N\}\to\{0,\ldots,N-1\}\), which identifies
\(0\) and \(i\), becomes
\[
 \bar u_i=c_i^{(N)}e_i^{(N)}(c_i^{(N+1)})^{-1},
 \qquad c_i^{(r)}=(1\ 2\ \cdots\ i)\in S_r,
 \qquad 1\leq i\leq N.
\]
Indeed this composite sends \(1,i+1\) to \(1\), fixes
\(2,\ldots,i\), and sends \(a>i+1\) to \(a-1\).
The inverse substitution is
\(e_i^{(N)}=(c_i^{(N)})^{-1}\bar u_i c_i^{(N+1)}\).
His cofaces and adjacent transpositions become ours after the same
index shift; his operator presentation is written in the opposite
category. The two presentation isomorphisms and these substitutions
therefore give inverse functors between the presented categories. The result specific to cote~151 here
is the countermodel for its displayed subset of relations and the
verified correction in its original generators.

\subsection{Exact substitution into the original generators}
\label{sec:b6-independent-substitution}

Retain every permutation as an old generator, with its full group
laws. In a fixed symmetric group, adjacent products are composed from
right to left. Put
\[
 \alpha_i^{(n+1)}=s_i^{(n+1)}\cdots s_n^{(n+1)},
 \qquad
 \beta_i^{(n)}=s_i^{(n)}\cdots s_{n-1}^{(n)},
\]
\[
 \gamma_i^{(n+1)}=
 (s_{n-1}^{(n+1)}\cdots s_i^{(n+1)})
 (s_n^{(n+1)}\cdots s_{i+1}^{(n+1)}),
\]
with empty products equal to the identity. The substitutions are
\begin{equation}\label{eq:finite-sets-II-14}
 d_i^{(n)}=\alpha_i^{(n+1)}\delta_n,
 \qquad
 e_i^{(n)}=\beta_i^{(n)}K_n\gamma_i^{(n+1)}.
\end{equation}
For the second formula \(1\leq i\leq n\); the first has
\(1\leq i\leq n+1\).

\begin{theorem}[Complete presentation in the original generators]
\label{thm:b6-old-generator-isomorphism}
The category \(\mathsf O\) generated by the full groups \(S_n\),
\(\delta_n\), and \(K_n\), with the full group equations and every
relation \eqref{eq:finite-sets-II-2}--\eqref{eq:finite-sets-II-8} after substitution by \eqref{eq:finite-sets-II-14},
is isomorphic to \(\mathsf E\) and hence to \(\mathsf F\).
The two inverse functors are substitution in one direction and
\[
 \delta_n\longmapsto d_{n+1}^{(n)},\qquad
 K_n\longmapsto e_n^{(n)},\qquad
 \sigma\longmapsto\text{its word in adjacent transpositions}
\]
in the other. Adjoining \eqref{eq:finite-sets-I-0}--\eqref{eq:finite-sets-I-0a} gives the same category.
\end{theorem}
\sourcecredit{\citet{B6Grandis2001}, \citet{Antokoletz2010}, \citet{GrothCote151}. Grandis Theorem~4.2 p.~249 and section~5 p.~250; cote~151 scan~17 generator formulas and relation boxes; Antokoletz Definition 2.7 p.~8, Theorem 2.8 p.~9, complete Section 3 proof pp.~11--16.}

\begin{proof}
The permutation \(\alpha_i\) fixes positions below \(i\), sends
\(i,\ldots,n\) to \(i+1,\ldots,n+1\), and sends \(n+1\) to
\(i\). Its composite with the initial inclusion is the specified
coface. The permutation \(\gamma_i\) sends \(i,i+1\) to
\(n,n+1\), fixes positions below \(i\), and sends each position
\(a>i+1\) to \(a-2\). The permutation \(\beta_i\) sends
\(n\) to \(i\), shifts \(i,\ldots,n-1\) up by one, and fixes
smaller positions. After \(K_n\) merges the selected last pair,
these formulas give exactly \eqref{eq:finite-sets-II-1} for \(e_i\).

Define the corrected old-generator presentation by substituting
\eqref{eq:finite-sets-II-14} into every relation \eqref{eq:finite-sets-II-2}--\eqref{eq:finite-sets-II-8}. One may retain
all the original relations as well; they hold for the corresponding
finite functions. There is a functor from the elementary presentation
to this old-generator presentation by substitution, and a reverse
functor sending \(\delta_n\) to \(d_{n+1}^{(n)}\), \(K_n\) to
\(e_n^{(n)}\), and each permutation to its adjacent-transposition
word. These assignments preserve the relations: in the elementary
presentation this follows from the faithful evaluation in Theorem~\ref{thm:b6-elementary-presentation}
and the actual coordinate formulas.

The composite on the elementary presentation is the identity because
the substituted words evaluate to the same cofaces and codegeneracies,
and evaluation is faithful. The composite on the old presentation is
the identity on every old generator: the products in \eqref{eq:finite-sets-II-14} are
empty at \(i=n+1\) for a coface and at \(i=n\) for a codegeneracy;
the permutation word is its old group element. Hence the two functors
are mutually inverse. In particular the corrected old presentation is
complete, with an explicit inverse on every finite function, rather
than only a surjection onto the function category.
\end{proof}

\section{The three-object contravariant presentation}
\label{sec:b6-independent-low-degree}

Write \(E_0,E_1,E_2\) for the objects corresponding to cardinals
\(1,2,3\). The arrows are
\[
 p:E_1\to E_0,\quad d:E_0\to E_1,\quad
 q:E_2\to E_1,\quad e:E_1\to E_2.
\]
Write \(s\) for the given transposition on \(E_1\), and
\(r,a,b\) for the given \(\rho,\sigma_1,\sigma_3\) on \(E_2\).
Thus, on coordinate triples,
\[
 r(x,y,z)=(y,z,x),\quad a(x,y,z)=(x,z,y),\quad
 b(x,y,z)=(y,x,z).
\]
Full symmetric-group equations are imposed at both objects. Retain
exactly the additional equations supplied in the statement:
\begin{equation}\label{eq:finite-sets-III-1}
 pd=1,\quad sd=d,\quad
 qe=s,\quad qre=dp,\quad qr^2e=1,\quad ae=e,
 \quad qb=sq,
\end{equation}
\begin{equation}\label{eq:finite-sets-III-2}
 ged=ed\quad(g\in S_3),\qquad pqa=pq.
\end{equation}
The actual coordinate arrows are
\begin{equation}\label{eq:finite-sets-III-3}
 p(x,y)=x,\quad d(x)=(x,x),\quad
 q(x,y,z)=(x,y),\quad e(x,y)=(y,x,x).
\end{equation}
\begin{theorem}[The low-degree presentation]
\label{thm:b6-low-degree-presentation}
The category presented by \(E_0,E_1,E_2\), their indicated arrows
and symmetric groups, and \eqref{eq:finite-sets-III-1}--\eqref{eq:finite-sets-III-2}, is isomorphic to
\(\mathsf F_{\leq3}^{\mathrm{op}}\) under \eqref{eq:finite-sets-III-3}. The forms
in \eqref{eq:finite-sets-III-7} are a complete, unique set of normal forms. For source
cardinality \(u\) and target cardinality \(v\), the hom-set has
\(u^v\) elements, giving the full table \eqref{eq:finite-sets-III-8}.
\end{theorem}
\sourcecredit{\citet{GrothCote151}, scan~5: the lower split equations, the three composites, the middle stabilizer relation, full diagonal invariance and the final relation.}

\begin{proof}
The coordinate maps satisfy every displayed relation by substitution.
They therefore define a functor to the opposite of the category of positive finite
cardinals of sizes at most three. We now prove that functor is an
isomorphism by a terminating normal-form argument.

\paragraph{Reduction of arbitrary words.}

The following group decompositions use the three-cycle transversal
\(1,r,r^2\). Every \(g\in S_3\) has each of the unique forms
\[
 g=r^ia^\epsilon=b^\eta r^j=a^\theta r^k,
 \qquad i,j,k\in\{0,1,2\},\quad
 \epsilon,\eta,\theta\in\{0,1\}.
\]
The relations therefore give
\begin{equation}\label{eq:finite-sets-III-4}
 ge=r^ie,\qquad qg=s^\eta qr^j,\qquad pqg=pqr^k.
\end{equation}
They also give \(ged=ed\) and \(sd=d\) directly. For a word
which enters \(E_2\) and subsequently leaves it, collapse its
intervening permutation to one \(g\). That part of the word is
\(qge\). By the first decomposition and \eqref{eq:finite-sets-III-1}, it becomes
one of
\begin{equation}\label{eq:finite-sets-III-5}
 s,\qquad dp,\qquad1.
\end{equation}
This removes two occurrences of arrows incident with \(E_2\).
Repeating removes every internal visit to \(E_2\); only a starting
or ending occurrence of that object can remain. This phase terminates
because the number of letters \(q,e\) strictly decreases at every
such reduction.

In the remaining walk on \(E_0,E_1\), a visit from \(E_0\) up to
\(E_1\) and back is \(ps^\epsilon d=pd=1\). Remove every such
pair. A walk with two internal visits to \(E_0\) contains one of
these reducible subwords between them, so at most one such visit
remains. Each reduction lowers the number of \(p,d\) letters by
two. Consequently the full subcalculation on these two objects has
normal forms
\begin{equation}\label{eq:finite-sets-III-6}
 \begin{array}{c|cc}
 \text{source}\backslash\text{target}&E_0&E_1\\\hline
 E_0&1&d\\
 E_1&p,ps&1,s,dp,dps.
 \end{array}
\end{equation}
The remaining endpoint permutations are absorbed by \eqref{eq:finite-sets-III-4},
\(sd=d\), and \(ged=ed\). In doing this, an occurrence \(psqg\)
is written as \(pqb g\) using \(qb=sq\), and the third rule of
\eqref{eq:finite-sets-III-4} then applies. All absorptions are finite group calculations
at the endpoints, after the decreasing reduction phases. Thus this
is a terminating normalization procedure for every finite word.

\paragraph{The complete normal-form table.}

With \(i,j\in\{0,1,2\}\), \(\epsilon\in\{0,1\}\), and
\(g\in S_3\), the resulting forms are
\begin{equation}\label{eq:finite-sets-III-7}
\begin{array}{c|ccc}
\text{source}\backslash\text{target}&E_0&E_1&E_2\\\hline
E_0&1&d&ed\\[2pt]
E_1&p,ps&1,s,dp,dps&r^ie s^\epsilon,\ edp,\ edps\\[2pt]
E_2&pqr^j&s^\epsilon qr^j,\ dpqr^j&g,\ r^ie s^\epsilon qr^j,\ edpqr^j.
\end{array}
\end{equation}
For example, an endomorphism of \(E_2\) either never leaves that
object and is a permutation, or reduces to \(g e h q g'\) with
\(h\) one of the four endomorphisms in \eqref{eq:finite-sets-III-6}. When \(h\)
is \(1\) or \(s\), the first two rules of \eqref{eq:finite-sets-III-4} give the
middle family of endomorphisms in \eqref{eq:finite-sets-III-7}. When \(h\) is
\(dp\) or \(dps\), the equations \(ged=ed\) and \(psq=pqb\),
followed by \(pqg=pqr^j\), give its last family. The same two-object
normal forms with one or both endpoint arrows omitted give all the
other entries of the table. This establishes spanning, not merely
an enumeration of candidate words.

Their actual coordinate maps are distinct and exhaust all possibilities.
Here are the details that give uniqueness. A map from the object of
cardinality \(u\) to the object of cardinality \(v\) in the opposite
category is a word of \(v\) coordinates chosen from \(u\) variables.
For source \(E_1\), the two maps to \(E_0\) select its two variables.
Its four endomorphisms are the two bijective coordinate words and the
two repeated-coordinate words. The six expressions \(r^ie s^\epsilon\)
are exactly the triples using both variables: \(i\) specifies the
position of the variable appearing once, and \(\epsilon\) specifies
which variable it is. The other two triples repeat one variable three
times.

For source \(E_2\), the maps \(pqr^j\) select the three variables.
The six words \(s^\epsilon qr^j\) are precisely the ordered pairs
of distinct variables; \(dpqr^j\) gives the three equal pairs.
For endomorphisms of \(E_2\), the six permutations use all three
variables. Each word \(r^ie s^\epsilon qr^j\) uses two variables:
\(j\) chooses the pair, \(\epsilon\) chooses which variable occurs
once, and \(i\) chooses its position. These give eighteen distinct
triples. The final three words repeat one variable. Their counts
are therefore
\begin{equation}\label{eq:finite-sets-III-8}
\begin{array}{c|ccc}
\text{source cardinal}\backslash\text{target cardinal}&1&2&3\\\hline
1&1&1&1\\
2&2&4&8\\
3&3&9&27.
\end{array}
\end{equation}
In each entry the count is \(u^v\), and all coordinate words occur.
Thus different normal forms have different evaluations, and every
morphism of the finite-function opposite category has one. Evaluation
is bijective on all hom-sets. Its inverse assigns the uniquely specified
word from \eqref{eq:finite-sets-III-7} to each coordinate function; the normalization
of products proves compatibility with composition. It is an inverse
functor, with the stated object correspondence. This proves the claimed
presentation, including full faithfulness and the exact hom-set counts.
\end{proof}

\subsection{The other final transposition}
\label{sec:b6-independent-wrong-transposition}

\begin{proposition}[The final \(\sigma_3\) relation]
\label{prop:b6-final-sigma-three}
Let \(\mathsf W\) be the presentation obtained from
\eqref{eq:finite-sets-III-1}--\eqref{eq:finite-sets-III-2} by replacing \(pqa=pq\) by \(pqb=pq\).
In \(\mathsf W\), the new final relation is equivalent to \(p=ps\),
and \(pqa=pq\) is not a consequence of the defining relations.
The endomorphism monoid of \(E_1\) has exactly three elements.
Thus \(\mathsf W\) is not equivalent to
\(\mathsf F_{\leq3}^{\mathrm{op}}\), even after reassigning objects.
\end{proposition}
\sourcecredit{\citet{GrothCote151}, scan~5, the final relation, in both readings of its subscript.}

\begin{proof}
The new final relation is equivalent, in that presentation, to
\begin{equation}\label{eq:finite-sets-III-9}
 p=ps.
\end{equation}
Indeed, \(qb=sq\) rewrites it as \(psq=pq\). Composing on the
right with \(e\) and using \(qe=s\) gives \(p=ps\).
Conversely \(p=ps\) and \(qb=sq\) imply \(pqb=pq\).
The actual coordinate arrows \eqref{eq:finite-sets-III-3} do not satisfy \eqref{eq:finite-sets-III-9}:
they select the first and the second coordinate respectively. Thus
this alteration changes the equation imposed on the generators.

It also does not imply the original final relation. For an explicit
model, put \(E_0=E_1=\{0,1\}\), let \(p=d=1\) and \(s=1\),
and let \(E_2\) be the disjoint union of two fixed points \(c_0,c_1\)
and the left regular \(S_3\)-set. Put \(e(i)=c_i\), \(q(c_i)=i\),
and on the regular part put
\[
 q(g)=\begin{cases}0&g\in\langle b\rangle,\\1&g\notin\langle b\rangle.
 \end{cases}
\]
This function is invariant under left multiplication by \(b\).
All the other relations hold: on the fixed-point image of \(e\),
all three composites \(qe,qre,qr^2e\) are the identity, as are
\(s\) and \(dp\); the diagonal image is fixed by the whole group.
The new final relation holds. But, at the identity of the regular
orbit, \(pqa\) has value \(1\) and \(pq\) has value \(0\).
This is an explicit separation of the two proposed final relations.

For completeness, the altered category cannot even be equivalent to
the finite-function opposite category by a different reassignment of
objects. Its endomorphisms at \(E_1\) reduce, by the same decreasing
peak reductions, to \(1,s,dp\), because \(dps=dp\). All three
remain distinct. To verify that last assertion, take \(E_0\) to be
one point, \(E_1=\{0,x,y\}\), let \(d\) select \(0\), let \(p\)
be the unique map, and let \(s\) interchange \(x,y\) and fix \(0\).
Take
\[
 E_2=\{0\}\amalg\bigl((S_3/\langle a\rangle)\times\{x,y\}\bigr),
\]
with the left group action on the first factor and with \(0\) fixed.
Use the coset representatives \(1,r,r^2\). Set \(e(0)=0\) and
\(e(z)=(\langle a\rangle,z)\) for \(z=x,y\). Define
\[
 q(0)=0,\qquad
 q(r^j\langle a\rangle,z)=
 \begin{cases}s(z)&j=0,\\0&j=1,\\z&j=2.\end{cases}
\]
Left multiplication by \(b\) interchanges cosets \(0,2\) and fixes
coset \(1\). Hence \(qb=sq\); the other relations follow immediately
from the three displayed values of \(q\), and the new final relation
holds because \(p\) is constant. On \(E_1\), the maps \(1,s,dp\)
are respectively the identity, the nontrivial transposition and the
constant map with value \(0\). Thus its endomorphism set has exactly
three elements. The corresponding sets in the category of cardinals
\(1,2,3\) have sizes \(1,4,27\). An equivalence would induce an
isomorphism of one of these endomorphism monoids with the three-element
one, which is impossible. The obstruction is therefore proved at the
specific functor and at the possible categorical-equivalence level.

\end{proof}

\subsection{The earlier equation on cote~151/003}

\begin{proposition}[Effect of retaining the earlier \(\sigma_3e=e\)]
\label{prop:b6-earlier-151-003}
In the coordinate interpretation \eqref{eq:finite-sets-III-3}, the relation
\(be=e\), namely \(\sigma_3e=e\), is false. The presentation
obtained by adjoining this relation to the corrected list
\eqref{eq:finite-sets-III-1}--\eqref{eq:finite-sets-III-2} satisfies \(s=1_{E_1}\) and
\(dp=1_{E_1}\). Consequently \(p\) and \(d\) are mutually
inverse, so that its objects \(E_0\) and \(E_1\) are isomorphic. The resulting category has at most two isomorphism classes of objects and is therefore not equivalent to \(\mathsf F_{\leq3}^{\mathrm{op}}\).
\end{proposition}
\sourcecredit{\citet{GrothCote151}, scan~3, the boxed relation; scan~5, the corrected middle relation.}

\begin{proof}
Direct substitution gives
\[
 be(x,y)=(x,y,x),\qquad e(x,y)=(y,x,x),
\]
which differ, for example, at \((x,y)=(0,1)\).
For the assertion about the enlarged presentation, use
\(qb=sq\), \(qe=s\), and \(be=e\). They give
\[
 qbe=sqe=s^2=1_{E_1},\qquad qbe=qe=s,
\]
hence \(s=1_{E_1}\). The transpositions \(a,b\) generate \(S_3\).
Both fix \(e\) under left composition, by \(ae=e\) and the
adjoined relation \(be=e\). Every group element therefore fixes
\(e\), in particular \(re=e\). The retained equation \(qre=dp\)
then gives \(dp=qe=s=1_{E_1}\). Together with \(pd=1_{E_0}\),
this proves the asserted inverse pair. There are only three objects, and the first two are now isomorphic, so there are at most two isomorphism classes. The finite-cardinal opposite category has exactly three, since a categorical isomorphism there is a bijection of cardinals. Every equivalence induces a bijection of isomorphism classes, giving the stated obstruction. The conclusion concerns
exactly the combined presentation just specified; it does not discard
any equation or conflate the two historical relation lists.
\end{proof}

\begin{remark}[Original scans and the remaining reading uncertainty]
\label{rem:b6-source-readings}
Grothendieck's cote~151 is cited at one-based scans~3, 5, and~17, whose handwritten archive sheets~are~2,
4, and~16 \cite[cote~151]{GrothCote151}.  On cote~151/003, the right-hand upper box clearly reads
\(\sigma_3e=e\). On cote~151/005, the middle box clearly reads
\(\sigma_1e=e\). These are the two equations compared in
Proposition~\ref{prop:b6-earlier-151-003}.

The final subscript in the bottom box of cote~151/005 is a short,
heavily inked mark. The original image does not permit a reliable resolution between \(1\mid3\).
The reading therefore remains uncertain. Theorem~\ref{thm:b6-low-degree-presentation} proves
the explicitly specified \(\sigma_1\) list, and
Proposition~\ref{prop:b6-final-sigma-three} proves what the
explicitly specified \(\sigma_3\) list does. Their mathematical
conclusions do not determine the handwriting.

The two equivariance lower bounds on cote~151/017 visibly read
\(n\geq2\) and \(n\geq3\), respectively. The manuscript has \(n\geq2\) at both places.
Proposition~\ref{prop:b6-all-degree-countermodel} uses the larger,
fully typed relation families \eqref{eq:finite-sets-I-0}, including all positive
degrees where they are defined. Its model therefore also satisfies
the original narrower ranges, and the same separating identity
proves the failure for those ranges.
\end{remark}
\sourcecredit{\citet[cote~151]{GrothCote151}.}

\begin{correction}[an omitted mixed finite-set relation]
\label{corr:grothendieck-an-omitted-mixed-finite-set-relation}
\findingfield{Source and version}{
Alexander Grothendieck, manuscript cote~151, scans~3, 5, 17 (archive sheets~2, 4, 16) \cite[cote~151]{GrothCote151}.
}

\findingfield{What the source states}{
cote~151/017, proposed finite-set relations, with Grothendieck's lower ranges recorded separately. The proposed permutation, inclusion \(\delta_n\), and merge \(K_n\) relations present the actual finite functions; the tested list is displayed in \(\mathrm{I}.0\)--\(\mathrm{I}.0a\).
}

\findingfield{Kind}{
omitted mixed identity in a proposed presentation.
}

\findingfield{Evidence}{
In every arity, let all formal permutations act trivially and retain the actual inclusion and last-element merge. All listed relations hold, but \(tK_2s_1s_2\delta_2=\delta_1K_1\) evaluates on finite functions to the same constant map and in this model to identity versus constant. Their values at \(2\) differ.
}

\findingfield{Repair}{
Grandis's full relations and the two inverse substitution functors give the complete presentation; the chapter prints all arities and normal forms. The smaller relation ranges of the manuscript also hold in the countermodel; its final subscript is ambiguous.

See \ref{prop:b6-all-degree-countermodel} (p.~\pageref{prop:b6-all-degree-countermodel}); \ref{thm:b6-old-generator-isomorphism} (p.~\pageref{thm:b6-old-generator-isomorphism}); \ref{rem:b6-source-readings} (p.~\pageref{rem:b6-source-readings}).
}

\end{correction}
\sourcecredit{\citet[cote~151]{GrothCote151}.}

\begin{correction}[the earlier three-coordinate equation]
\label{corr:grothendieck-the-earlier-three-coordinate-equation}
\findingfield{Source and version}{
Alexander Grothendieck, manuscript cote~151, scan~3 (archive sheet~2) and scan~5 (archive sheet~4) \cite[cote~151]{GrothCote151}.
}

\findingfield{What the source states}{
151/003 upper-right box; 151/005 middle box. Grothendieck's earlier equation is \(\sigma_3\delta_1=\delta_1\); the chapter's generator dictionary writes it \(be=e\). The later middle equation is \(\sigma_1\delta_1=\delta_1\).
}

\findingfield{Kind}{
literal relation conflict in the displayed coordinate interpretation.
}

\findingfield{Evidence}{
The displayed coordinate maps give \(be(x,y)=(x,y,x)\) and \(e(x,y)=(y,x,x)\), different at \((0,1)\). Adjoining \(be=e\) to the specified corrected list forces \(s=1\) and \(dp=1\), so \(p,d\) are inverse and there are at most two object-isomorphism classes; the finite-cardinal comparison has three.
}

\findingfield{Repair}{
Retain the complete proved later relation list and its exact generator substitutions. Preserve the earlier list as a separately tested object; no handwritten emendation is selected. The complete three-object presentation with the explicitly specified later middle relation remains proved. The final bottom-box subscript remains unresolved.

See \ref{prop:b6-earlier-151-003} (p.~\pageref{prop:b6-earlier-151-003}); \ref{rem:b6-source-readings} (p.~\pageref{rem:b6-source-readings}).
}

\end{correction}
\sourcecredit{\citet[cote~151]{GrothCote151}.}

\space
\section{Open tubes, neighborhood limits and pullback}
\subsection{Synchronizing the neighborhoods}
Let $I$ be a set-sized poset and let $(X_i)_{i\in I}$ be closed subsets
covering $X$, with $X_i\subset X_j$ for $i\le j$ and
\[
 X_i\cap X_j=\bigcup_{h\le i,j}X_h.
\]
Keep the index order, including repeated supports, and put
\[
 I_x=\{i:x\in X_i\},\qquad
 R_i=\bigcup_{i\nleq j}X_j.
\]
The deleted set in this formula is defined by the fixed index order.
Its comparison with the support-containment formula in the manuscript
requires the order-reflection argument given with the primary passage.

\begin{proposition}[Open tubes and synchronized germs]
\label{prop-synchronized-tubes}
For a family for which every $I_x$ has a least element and every $R_i$
is closed, every tuple of open neighborhoods $N_i\supset X_i$
gives an open cover
$W_i=N_i\setminus R_i$ of $X$. Every locally finite family satisfying
the displayed intersection formula has these properties. Its strata
$S_i=X_i\setminus\bigcup_{j<i}X_j$ partition $X$, and
$X_i\setminus R_i=S_i$. For every integer $n\ge0$, intersections
of at most $n+3$ labeled cover members recover sheaves of $n$-types.
In the 2-pro-category of ordinary Grothendieck topoi, the synchronized
\v Cech degrees $0,1,2$ have bicolimit the constant pro-topos
$\Sh(X)$.
\end{proposition}
\sourcecredit{\citet[Tags 00AL and 00AN]{Stacks}; \citet[Definition~3.1 and Theorem~3.2, p.~208]{DDS}.}

\begin{proof}
For $x\in X$, let $i$ be the least element of $I_x$. Membership
$x\in R_i$ would give an index $j\in I_x$ with $i\nleq j$,
contradicting leastness. Thus $x\in X_i\subset N_i$ and
$x\notin R_i$, proving that the $W_i$ cover. They are open because
$R_i$ is closed.

In a locally finite family the nonempty set $I_x$ is finite.
The intersection formula supplies a lower bound in $I_x$ for every
pair in $I_x$. Successive lower bounds for all its elements produce
one member below every other member, hence its least element.
Every subunion of a locally finite family of closed sets is closed,
which proves the assertion for $R_i$.
Put $S_i=\{x:\min I_x=i\}$. A point of $X_i\setminus R_i$
belongs precisely to those supports whose indices are above $i$,
so its least index is $i$; conversely a point with least index $i$
lies in $X_i\setminus R_i$. Thus $X_i\setminus R_i=S_i$ and
these sets partition $X$. Since the least member of $I_x$ is below
every member, this also gives
$S_i=X_i\setminus\bigcup_{j<i}X_j$. The statement about truncated
sheaves is Corollary~\ref{agdesc:intersections} applied to this
actual open cover.

For the pro assertion, let $A$ be the poset of tuples
$\alpha=(N_i^\alpha)_{i\in I}$, ordered in the maps-out direction:
$\alpha\le\beta$ means $N_i^\beta\subset N_i^\alpha$ for every
$i$. It is a nonempty filtered poset. A common upper bound for
finitely many tuples is obtained by intersecting their neighborhoods
coordinate by coordinate. No finiteness of $I$ is used here. Define
\[
 C_q^\alpha=
 \Sh\!\left(\coprod_{(i_0,\ldots,i_q)\in I^{q+1}}
 W_{i_0}^\alpha\cap\cdots\cap W_{i_q}^\alpha\right),
 \qquad q=0,1,2.
\]
All ordered tuples and degeneracy maps are retained. The inclusions
for $\alpha\le\beta$ give geometric morphisms
$C_q^\beta\to C_q^\alpha$. At a fixed $\alpha$, an object of
the descent category consists of sheaves on the $W_i^\alpha$,
isomorphisms on pairwise intersections, and their cocycle equations
on triple intersections; morphisms are compatible sheaf maps.
Ordinary sheaf gluing gives the equivalence with $\Sh(X)$
\cite[Tags 00AL and 00AN]{Stacks}. Applying the preceding
inverse-image-functor argument gives, for every $\mathcal Y$,
\begin{equation}\label{eq:synchronized-stagewise}
 \operatorname{Hom}_{\mathbf{Top}}(\Sh(X),\mathcal Y)
 \simeq
 \mathop{\mathrm{bilim}}_{q\in\Delta_{\le2}}
 \operatorname{Hom}_{\mathbf{Top}}(C_q^\alpha,\mathcal Y).
\end{equation}
This equivalence uses the given augmentation and is compatible with
every common shrinking.

Here is the finite-stage argument needed to pass to pro-objects.
For a finite ordinary category $J$ and a diagram of categories
$D_{\alpha,j}$, the canonical functor
\begin{equation}\label{eq:finite-bilimit-filtered-bicolimit}
 \mathop{\mathrm{bicolim}}_{\alpha\in A}
       \mathop{\mathrm{bilim}}_{j\in J}D_{\alpha,j}
 \longrightarrow
 \mathop{\mathrm{bilim}}_{j\in J}
       \mathop{\mathrm{bicolim}}_{\alpha\in A}D_{\alpha,j}
\end{equation}
is an equivalence. This is the finite conical case of the exactness
theorem of Descotte, Dubuc and Szyld
\cite[Definition~3.1 and Theorem~3.2, p.~208]{DDS}. In the present
filtered-poset case it also has the following direct proof. A model
for a filtered bicolimit has objects $(\alpha,x)$; its arrows from
$(\alpha,x)$ to $(\alpha',x')$ are arrows between their images at
a common later stage, modulo equality after a further refinement.
Composition uses a common stage and the specified transition
constraints. This construction gives the bicolimit by its universal
property: a functor out of it is exactly a compatible family of
stage functors with invertible transition comparisons. A
pseudocone on the right is specified by one object at each object of
$J$ and one invertible comparison arrow for each arrow of $J$,
subject to the unit and composition equations. Represent the
finitely many objects, comparison arrows and inverse arrows at one
common stage. Their inverse equations and the finitely many cone
equations hold at some further common stage, since an equality in
a filtered colimit of categories is witnessed after refinement.
They then define a pseudocone at that stage. This proves essential
surjectivity. A modification has one component at each object of
$J$ and one naturality equation for each arrow; the same argument
represents it at a common stage and proves fullness. Equality of
two modifications is equality of their finitely many components,
so another common stage proves faithfulness. For pseudofunctorial
transition data, include their specified coherence isomorphisms
in these equations; the argument is unchanged.

This applies to $J=\Delta_{\le2}$, which has three objects and
31 arrows. A pseudocone in an ordinary 2-category requires the
unit and binary composition equations just listed. Longer strings
give their consequences by the associativity and unit axioms;
they do not require new, independently chosen higher cells.
The assertion made here is therefore exactly about the indicated
2-category and its ordinary hom-categories.

Let $\mathcal Y=(Y_b)_{b\in B}$ be an arbitrary pro-target. By the
defining mapping-category formula for this 2-pro-category, followed
by \eqref{eq:finite-bilimit-filtered-bicolimit}, interchange of
bilimits, and \eqref{eq:synchronized-stagewise}, we obtain
\begin{align*}
 &\mathop{\mathrm{bilim}}_{q\in\Delta_{\le2}}
   \operatorname{Hom}_{2\operatorname{Pro}(\mathbf{Top})}
        ((C_q^\alpha)_\alpha,(Y_b)_b) \\
 &\quad\simeq
   \mathop{\mathrm{bilim}}_q\mathop{\mathrm{bilim}}_b
   \mathop{\mathrm{bicolim}}_\alpha
     \operatorname{Hom}_{\mathbf{Top}}(C_q^\alpha,Y_b)\\
 &\quad\simeq
   \mathop{\mathrm{bilim}}_b\mathop{\mathrm{bicolim}}_\alpha
   \mathop{\mathrm{bilim}}_q
     \operatorname{Hom}_{\mathbf{Top}}(C_q^\alpha,Y_b)\\
 &\quad\simeq
   \mathop{\mathrm{bilim}}_b
     \operatorname{Hom}_{\mathbf{Top}}(\Sh(X),Y_b)\\
 &\quad\simeq
   \operatorname{Hom}_{2\operatorname{Pro}(\mathbf{Top})}
        (\operatorname{const}\Sh(X),(Y_b)_b).
\end{align*}
Every equivalence is induced by the original augmentation.
Naturality in the pro-target proves its bicolimit universal property.

For finite $I$, the same result is obtained from the pro-topoi
of individual intersections indexed by nonempty subsets
$A\subset I$ with $|A|\le3$, retaining every face inclusion.
Indeed, fix a total order on $I$. A pseudocone on that diagram
specifies its singleton functors and, after eliminating the
pair and triple functors by their invertible comparison maps,
one comparison isomorphism for each increasing pair. The
triple compatibilities are precisely the cocycle equations.
Use identity comparisons on repeated indices and inverse
comparisons on reversed pairs; this reconstructs the ordered
\v Cech descent data. These operations are inverse up to the
specified comparison isomorphisms, and give the same
identification on transformations. There are finitely many
subset objects and arrows, so the common-stage argument
above applies to this diagram as well.
\end{proof}

\subsection{The limit of the neighborhood topoi}
The following calculation uses the ordinary 2-category of Grothendieck
topoi. Its limit is characterized by categories of incoming geometric
morphisms. The synchronized pro-object retains a different specified
diagram: its maps are the level maps before this limit is taken.

\begin{proposition}[The neighborhood limit]
\label{prop-tube-collapse}
Let $Y$ be a closed subspace of a regular Hausdorff space $X$.
The inclusion cocone identifies the bicategorical inverse limit of
the topoi $\Sh(N)$, over open neighborhoods $N\supset Y$, with
$\Sh(Y)$. For the punctured neighborhoods $N\setminus Y$, that
inverse limit is $\Sh(\varnothing)$.
\end{proposition}
\sourcecredit{\citet[Propositions~3.52--3.54, pp.~94--96]{Johnstone}.}

\begin{proof}
We use the open and closed subtopoi described in
\cite[Propositions~3.52--3.54, pp.~94--96]{Johnstone}.
For clarity, their factorization tests can be seen directly. An open
subtopos defined by a subterminal $u$ is the slice $\mathcal E/u$;
a geometric morphism $f:\mathcal F\to\mathcal E$ factors through
it precisely when $f^*u=1$. The complementary closed subtopos has
objects $A$ for which $A\times u\simeq u$, with reflector
\[
 L(A)=A\coprod_{A\times u}u.
\]
Indeed this pushout becomes terminal after restriction to $u$,
and mapping it into an object with terminal restriction to $u$
is the same as mapping $A$ into that object. If $f^*u=0$, then
$f^*L(A)\simeq f^*A$ for every $A$, so $f^*$ factors through
the reflector. The factor preserves finite limits and colimits.
Moreover $f_*B$ has terminal restriction to $u$, since mapping any
object over $u$ into $f_*B$ is adjoint to mapping an initial object
into $B$. Thus $f_*$ lands in the closed subtopos and supplies
the required right adjoint. This defines the required geometric
morphism. Conversely the closed reflector sends $u$ to the initial
object of the closed subtopos, so every such factorization has
$f^*u=0$.

Composition with a geometric embedding is fully faithful on
categories of incoming geometric morphisms. In inverse-image terms,
its localization functor is essentially surjective; a natural
transformation between two factorizations is therefore uniquely
determined by its composite with that localization. A cone over
our neighborhood diagram can consequently be identified with
a geometric morphism $f:\mathcal F\to\Sh(X)$ that factors through
each $\Sh(N)$, together with the necessarily compatible
factorizations.

For $x\in X\setminus Y$, regularity provides an open $V_x\ni x$
whose closure misses $Y$. Set $N_x=X\setminus\overline{V_x}$.
Then $N_x$ is a neighborhood of $Y$, and $V_x\cap N_x$ is empty.
For a morphism $f$ in the preceding cone category,
$f^*h_{N_x}=1$. Left exactness therefore gives
\[
 f^*h_{V_x}=f^*(h_{V_x}\times h_{N_x})=0.
\]
The $V_x$ cover $X\setminus Y$. Preservation of unions of
subterminals gives $f^*h_{X\setminus Y}=0$, and the closed
factorization test identifies $f$ with a morphism through $\Sh(Y)$.
Conversely a morphism through $\Sh(Y)$ factors through every $N$
containing $Y$. The full faithfulness just proved identifies the
arrows as well as the objects of the cone category, naturally in
$\mathcal F$. This is the asserted inverse-limit property.

For a cone over all punctured neighborhoods, composition with
$\Sh(N\setminus Y)\to\Sh(N)$ gives a cone over the unpunctured
ones. Its map to $\Sh(X)$ therefore has
$f^*h_{X\setminus Y}=0$. The punctured neighborhood with $N=X$
also forces $f^*h_{X\setminus Y}=1$. Thus such a cone exists
exactly when $\mathcal F$ is degenerate, and then its category
is terminal. These are exactly the incoming mapping categories
of $\Sh(\varnothing)$.
\end{proof}

\begin{proposition}[The exact pullback criterion]
\label{prop-tube-basechange}
Let $f:Y\to X$ be continuous and $Z\subset X$. Order the open
neighborhoods of a subset by shrinking, namely reverse inclusion.
The pullback functor
\[
 \mathcal N_X(Z)\longrightarrow\mathcal N_Y(f^{-1}Z),
 \qquad U\longmapsto f^{-1}U,
\]
is cofinal precisely when every closed $F\subset Y$ disjoint
from $f^{-1}Z$ satisfies
\[
 \overline{f(F)}\cap Z=\varnothing.
\]
Every closed continuous map has this property. For the indexed
deleted sets above, the exact pullback identity is
\[
 f^{-1}R_i=\bigcup_{i\nleq j}f^{-1}X_j;
\]
in particular all original indices and their order remain in the
pulled-back formula, including indices whose supports become equal.
\end{proposition}
\sourcecredit{\citet{Johnstone}, \citet{GrothCote151}. cote~151 scans~57--61; Johnstone~3.54 for the open-topos interpretation.}

\begin{proof}
Fix an open $V\subset Y$ containing $f^{-1}Z$ and put $F=Y\setminus V$.
An open $U\supset Z$ has $f^{-1}U\subset V$ precisely when
$U\cap f(F)=\varnothing$. Such a $U$ exists precisely when
$Z\cap\overline{f(F)}=\varnothing$: in that case one may take
$U=X\setminus\overline{f(F)}$, and the reverse implication follows
because $X\setminus U$ is closed.

It remains to check the categorical word ``cofinal.'' For fixed
$V$, the relevant comma poset consists of those $U\supset Z$
with $f^{-1}U\subset V$. Once it is nonempty it is filtered:
finite intersections give a common further shrinking. Its nerve
is therefore contractible. Thus the existence condition just proved
is exactly the cofinality criterion, not merely a pointwise
refinement assertion. If $f$ is closed, then $f(F)$ is closed and
its disjointness from $Z$ follows from the disjointness of $F$
from $f^{-1}Z$. The last displayed identity is the inverse-image
identity for the indicated fixed union.
\end{proof}

For an explicit failure, take $f:(0,1]\hookrightarrow[0,1]$
and $Z=\{0\}$. The closed subset $F=(0,1]$ of the source is
disjoint from $f^{-1}Z=\varnothing$, whereas its image closure
contains $0$. Equivalently, the source neighborhood
$V=\varnothing$ of $f^{-1}Z$ contains no inverse image of a
neighborhood of $0$.
\space
\section{Closed reconstruction and the retained index order}
\label{sec:closed-reconstruction}

Let \((X_i)_{i\in I}\) be a locally finite closed cover of \(X\),
indexed by a poset, with \(X_i\subseteq X_j\) for \(i\leq j\), and
\[
 X_i\cap X_j=\bigcup_{h\leq i,j}X_h.
\]
Write \(S_i=X_i\setminus\bigcup_{h<i}X_h\). The least-index
argument in Proposition~\ref{prop-synchronized-tubes} gives, for every
\(x\in X\), a least index \(i(x)\) with \(x\in X_{i(x)}\).
Consequently \(x\in S_i\) is equivalent to \(i(x)=i\).

\begin{proposition}[Closed covers and their colimits]
\label{prop-closed-reconstruction}
The canonical map
\[
 \operatorname*{colim}_{i\in I}X_i\longrightarrow X
\]
is a homeomorphism. The same holds after restricting to the labels
whose strata are nonempty, and the inclusion of the two colimit
diagrams induces this homeomorphism. When every \(S_i\) is nonempty, the map
\(i\mapsto X_i\) reflects order. In that case a nonempty intersection
\(X_i\cap X_j\) is a member of the family exactly when the pair
\(i,j\) has a greatest lower bound, and then
\(X_i\cap X_j=X_{i\wedge j}\).
Under this intersection condition, adjoining one empty bottom
represents every disjoint intersection and supplies all binary meets.

For a diagram of closed embeddings indexed by any finite poset,
every member maps by a closed embedding to its topological colimit
exactly when no transition zigzag identifies two distinct points
of one member. For a finite meet-semilattice, the pullback identities
\[
 X_{i\wedge j}\xrightarrow{\ \sim\ }X_i\times_{X_k}X_j
 \qquad(i,j\leq k)
\]
imply this condition. Under these identities, the images of two
members intersect in the image of their meet.
\end{proposition}
\sourcecredit{Grothendieck\textquoteright s closed-family and least-index questions are in \citet[cote~151, scans~52, 54--58]{GrothCote151}. The final-topology argument, order reflection, finite-zigzag embedding criterion and successive pullback representatives are the proof of the displayed clauses.}
\begin{proof}
The set underlying the colimit is the quotient of
\(\coprod_iX_i\) by the identifications given by transition maps.
For \(x\in X\), all its representatives receive the representative
in \(X_{i(x)}\). They therefore define one equivalence class.
Transition maps preserve the point of \(X\), so distinct points of
\(X\) define distinct classes. This proves bijectivity of the
canonical map.

A subset \(A\subseteq X\) whose intersection with every \(X_i\)
is closed has
\(A=\bigcup_i(A\cap X_i)\). Each member of this union is closed in
\(X\), and this family is locally finite because \((X_i)\) is.
Its union is closed. This is precisely the final-topology criterion,
and proves that the bijection is a homeomorphism.

Assume now that every \(S_i\) is nonempty. If \(X_i\subseteq X_j\),
choose \(x\in S_i\). Its least index is \(i\), and \(x\in X_j\),
so \(i\leq j\). This proves order reflection. A greatest lower
bound \(h=i\wedge j\) contains every summand of the displayed
intersection formula and itself occurs among those summands;
the intersection is \(X_h\). Conversely, suppose the intersection
is \(X_h\). Order reflection gives \(h\leq i,j\). Any common lower
bound \(k\) has \(X_k\subseteq X_h\), hence \(k\leq h\).

For the abstract finite diagram, write \(q\) for the quotient map
from its disjoint union. The zigzag condition is exactly injectivity
of each restricted map \(q_i:X_i\to\operatorname{colim}X_i\).
Assume that condition and take a closed subset \(A\subseteq X_i\).
Transport of a closed set along an upward arrow is its closed image;
transport along a downward arrow is its closed inverse image.
An index path therefore transports \(A\) to a closed subset of its
last member. A path that revisits an index must revisit the same
point: its intervening segment is a zigzag between two points of
that member, so injectivity makes them equal. Deleting that segment
gives a shorter path with the same endpoints. Thus it suffices to
use simple index paths. There are finitely many of them. The
saturation of \(A\) in any member is their finite union of closed
transported sets, hence is closed. By the quotient topology,
\(q_i(A)\) is closed in the colimit. Therefore \(q_i\) is a
continuous closed injection, and is a closed embedding. The reverse
implication follows from injectivity of every closed embedding.

Finally assume the pullback identities. Traverse a zigzag while
retaining a representative in a lower member. Initially use its
first point and index. An upward step preserves that representative.
For a downward step from \(X_k\) to \(X_j\), let the retained point
lie in \(X_a\) with \(a\leq k\). It and the new point of \(X_j\)
have the same image in \(X_k\). The pullback identity lifts them
to a point of \(X_{a\wedge j}\). This is the new retained lower
representative. Induction produces an index below both endpoints
and a point mapping to both endpoint points. Equal endpoint indices
give equal points, proving the zigzag condition. For endpoints in
\(X_i\) and \(X_j\), the retained lower representative maps through
\(X_{i\wedge j}\). This proves the claimed intersection formula.
\paragraph{Discarding labels with empty strata.}
In the actual locally finite closed cover, let
$I_+=\{i\in I:S_i\ne\varnothing\}$ with its induced order.
For each $x\in X$, its least containing label $i(x)$ belongs to
$I_+$. Thus the restricted family still covers $X$, and its
intersection formula holds: a point of $X_i\cap X_j$, for
$i,j\in I_+$, lies in $X_{i(x)}$ with $i(x)\leq i,j$.
The restricted family remains locally finite. The same least-label
and final-topology proof therefore gives homeomorphisms from both
colimits to $X$. The canonical map induced by inclusion of diagrams,
\[
 \operatorname*{colim}_{i\in I_+}X_i
       \longrightarrow\operatorname*{colim}_{i\in I}X_i,
\]
is their composite over $X$, and hence is a homeomorphism. This
specifies exactly the sense in which empty strata can be discarded.

\paragraph{Representing the empty intersection.}
Assume every stratum is nonempty and every nonempty support
intersection is a member. Every support $X_i$ is then nonempty. If $X_i$ and $X_j$ are disjoint, no common lower bound
can exist: its nonempty support would lie in both. To extend the
conditional meet description to all pairs, adjoin one new least
label $\bot$ and assign $X_\bot=\varnothing$. Keep every original
arrow and add the unique maps from $\varnothing$. A pair with a
common original lower bound has its already computed meet; a
previously disjoint pair has meet $\bot$; and the meet with $\bot$
is $\bot$. These are exactly the greatest-lower-bound conditions,
and all their support intersections are the corresponding members.
Conversely, an order-reflecting family representing the empty
intersection by a member necessarily assigns that member the empty
support. Order reflection puts its label below every label. Thus
the required additional bottom and its maps are determined.

\end{proof}

The deleted set defined by support containment in Grothendieck's
manuscript is
\[
 \widehat R_i=\bigcup_{X_i\not\subseteq X_j}X_j.
\]
Monotonicity of the indexed family always gives
\(\widehat R_i\subseteq R_i=\bigcup_{i\nleq j}X_j\), and thus the
actual comparison of deleted neighborhoods is the open inclusion
\[
 N_i\setminus R_i\lhook\joinrel\longrightarrow
 N_i\setminus\widehat R_i.
\]
Order reflection makes this an equality. The nonempty-stratum
hypothesis just proved supplies that reflection and hence the exact
identification with the manuscript's formula
\cite[cote~151, scans~54--58]{GrothCote151}.
For repeated supports it can be a strict inclusion: take
\(I=\{0<1\}\) and \(X_0=X_1=X\ne\varnothing\). Then
\(R_1=X\), \(\widehat R_1=\varnothing\), and the displayed map is
\(\varnothing\hookrightarrow N_1\). This records explicitly what
the retained order contributes.

\begin{example}[A finite closed diagram with nontrivial transport]
\label{ex:closed-zigzag}
Let \(I\) be the seven proper subsets of \(\{a,b,c\}\), ordered by
inclusion. Put \(X_\varnothing=\{*\}\), and put
\(X_i=\{*,0,1\}\) at every nonempty index, with discrete topology.
All arrows fix \(*\). Use the identity on \(\{0,1\}\) along every
singleton-to-doubleton arrow except
\(\{a\}\to\{a,b\}\), where it is the transposition.
The only strict composable pairs start at \(\varnothing\), so these
maps form a functor of closed embeddings.

Transport around the circuit
\[
 \{a\},\ \{a,b\},\ \{b\},\ \{b,c\},\ \{c\},\ \{a,c\},\ \{a\}
\]
interchanges \(0\) and \(1\). Hence the colimit identifies these
two points in each member of the circuit. The map
\(X_\varnothing\to X_{\{a\}}\times_{X_{\{a,b\}}}X_{\{b\}}\)
has one point in its source and three in its target, giving the
explicit failed pullback in Proposition~\ref{prop-closed-reconstruction}.
\paragraph{The ordered-space qualification.}
For the diagram of Example~\ref{ex:closed-zigzag}, let
$P=\coprod_{i\in I}X_i$ with its finite discrete topology, and define
\[
 (i,x)\preceq(j,y)
 \quad\Longleftrightarrow\quad
 i\leq j\ \text{ and the transition map sends }x\text{ to }y.
\]
Functoriality gives reflexivity and transitivity. If two such
relations go in opposite directions, antisymmetry of $I$ gives
$i=j$, and the identity transition gives $x=y$.
The relation is closed because $P$ is finite discrete. The
projection $P\to I$ is order preserving, and every fiber has
only its equality order. Nevertheless the previously computed
zigzag quotient still identifies the two distinct points $0,1$
in every nonbottom member. Thus this added ordered-space structure
has the same explicitly noninjective colimit maps.

\end{example}
\sourcecredit{Grothendieck\textquoteright s closed-gluing question is in \citet[cote~151, scans~54--58]{GrothCote151}. }

\section{Simultaneous triviality of a finite diagram}

Grothendieck asks about simultaneous trivialization of finite diagrams
and singles out nested inclusions
\cite[cote~120, scan~25]{GrothCote120}. We retain the arrows in
the meaning of trivialization: over a base piece \(B\), it is an
isomorphism with one fixed fiber diagram multiplied by \(B\).

\begin{proposition}[Marked subsets and parallel rotations]
\label{ex-tube-parallel-rotations}
A finite chain of semialgebraic subsets of a semialgebraic family
has a simultaneous semialgebraic trivialization on a finite
semialgebraic partition of its base. There is a semialgebraic pair
of parallel arrows between compact circle families over \([-1,1]\)
whose fiber diagrams have more than one isomorphism type on every
nonempty real open subinterval. Over every real closed field the
same family has infinitely many fiber-diagram isomorphism types.
\end{proposition}
\sourcecredit{\citet[cote~120, scan~25]{GrothCote120}; \citet[Theorem~5.22 and its proof]{CosteHardt}.}

\begin{proof}
For the chain, apply Hardt's theorem with all its subsets marked
\cite[Theorem~5.22 and its proof]{CosteHardt}. It supplies one
trivialization of the containing family preserving each marked
subset. Restricting that same map to each subset gives commuting
squares for every inclusion, hence the required diagram isomorphism.

For the second assertion, over a real closed field \(R\), put
\(S_R=\{(x,y)\in R^2:x^2+y^2=1\}\). The source and target are both
\(S_R\times[-1,1]_R\), and the two arrows preserve the second
coordinate. The first is the identity. The second, at \(c\), is
\[
 T_c(x,y)=
 \bigl(cx-\sqrt{1-c^2}\,y,\ \sqrt{1-c^2}\,x+cy\bigr).
\]
The nonnegative square root is uniquely specified by polynomial
equalities and an inequality, so this is a semialgebraic family.
An isomorphism between the fiber diagrams at \(c\) and \(d\)
consists of homeomorphisms \(h_0,h_1\) of \(S_R\) with
\(h_1=h_0\) from the identity arrow, and
\(h_0T_c=T_dh_0\) from the second arrow. In particular the orders
of \(T_c\) and \(T_d\) agree.

For \(R=\mathbb R\), write \(c=\cos\theta\) with
\(0\leq\theta\leq\pi\). The displayed map is rotation by
\(\theta\). Every nonempty open subinterval of \([-1,1]\) contains
parameters for which \(\theta/(2\pi)\) is rational and parameters
for which it is irrational, by continuity and strict monotonicity
of cosine on \((0,\pi)\). The corresponding rotations have finite
and infinite order. The conjugacy equation therefore cannot hold
throughout that interval.

For general \(R\), its ordered prime-field real closure contains
the real algebraic numbers. For every integer \(n\geq3\), the pair
\((\cos(2\pi/n),\sin(2\pi/n))\) consists of real algebraic numbers
with positive second coordinate. Its image in \(R^2\) gives a
parameter for which \(c+i\sqrt{1-c^2}\) has order exactly \(n\)
in \(R[i]^\times\). Indeed its first \(n\) powers have the same
polynomial equalities and inequalities of distinctness as over the
real algebraic numbers. Multiplication on \(S_R\) is faithful,
as evaluation at \((1,0)\) shows; hence \(T_c\) also has order
\(n\). Infinitely many orders give infinitely many fiber-diagram
types. A finite partition with a fixed diagram on each part would
give only finitely many types, completing the proof.
\end{proof}

\subsection{When the stratum map is open}

Grothendieck distinguishes density from the nonempty-stratum condition
and identifies the open label map by its inverse images of closures
\cite[cote~150, scans~3--5, especially scan~4 at the opening and scan~5]{GrothCote150}.
We keep his index order in the locally finite closed-cover construction.
We give the elementary argument with every closure taken in the indicated
ambient space; it is an exposition of that existing result.

\Needspace{10\baselineskip}
\begin{proposition}[Dense strata and an open label map]
\label{closed-strata:open-map}
Let \((X_i)_{i\in I}\) be a locally finite closed cover of a topological
space \(X\), indexed by a set-sized poset, such that
\[
 i\leq j\Longrightarrow X_i\subseteq X_j,\qquad
 X_i\cap X_j=\bigcup_{h\leq i,j}X_h.
\]
For \(x\in X\), let \(m(x)\) be the least index containing \(x\),
and put
\[
 S_i=X_i\setminus\bigcup_{h<i}X_h,\qquad \phi(x)=m(x).
\]
Give \(I\) the Alexandrov topology whose open sets are upper sets.
Then \(\phi\) is continuous and \(S_i=\phi^{-1}(\{i\})\).
If every \(S_i\) is dense in \(X_i\), then \(\phi\) is open.
Conversely, if \(\phi\) is open and surjective and
\(X_i=\phi^{-1}(\{h:h\leq i\})\), then
\(\overline{S_i}=X_i\) for every \(i\).
If every \(S_i\) is nonempty, the map \(i\mapsto X_i\) reflects order.
No finiteness of \(I\), separation condition on \(X\), or manifold
hypothesis is imposed.
\end{proposition}
\sourcecredit{Grothendieck's finite-stratification and closure questions are in \citet[cote~150, scans~3--5]{GrothCote150}. The displayed locally finite closed-cover criterion is proved here using the least-index and order-reflection arguments of Proposition~\ref{prop-closed-reconstruction}.}

\Needspace{8\baselineskip}
\begin{proof}
\label{proof:closed-strata:open-map}
For a point \(x\), the cover makes \(I_x=\{i:x\in X_i\}\)
nonempty. A neighborhood meeting only finitely many cover members
makes \(I_x\) finite. The intersection formula gives, for any
\(i,j\in I_x\), an \(h\in I_x\) below both. Successive such choices
for the finitely many members give a least member \(m(x)\).
A point of \(X_i\) belongs to \(S_i\) precisely when its least
containing index is \(i\). Furthermore,
\[
 X_i=\phi^{-1}(\mathord\downarrow i).
\]
Indeed membership in \(X_i\) implies \(m(x)\leq i\), and the
converse follows from monotonicity of the family. For any lower set
\(D\subseteq I\), the same argument gives
\(\phi^{-1}(D)=\bigcup_{i\in D}X_i\). Every subfamily of a locally
finite closed family has closed union: around a point outside that
union one removes the finitely many closed members met by a suitable
neighborhood. Thus the inverse image of every closed lower set is
closed, proving continuity.

Suppose now that \(\overline{S_j}=X_j\) for all \(j\). Let \(U\)
be open in \(X\), and let \(i\in\phi(U)\). Choose
\(x\in U\cap S_i\). If \(i\leq j\), then
\(x\in X_i\subseteq X_j=\overline{S_j}\), so the neighborhood
\(U\) meets \(S_j\). Hence \(j\in\phi(U)\). The image is upper,
which proves that \(\phi\) is open.

Conversely, let \(x\in X_i=\phi^{-1}(\mathord\downarrow i)\)
and let \(U\) be any open neighborhood of \(x\). Openness makes
\(\phi(U)\) an upper set containing \(\phi(x)\leq i\), so it
contains \(i\). Consequently \(U\cap S_i\ne\varnothing\), and
\(x\in\overline{S_i}\). The reverse inclusion holds because
\(S_i\subseteq X_i\) and \(X_i\) is closed. This proves the
stated converse; its proof does not in fact need surjectivity.
Finally, if \(X_i\subseteq X_j\), a point \(x\in S_i\) has
\(m(x)=i\) and belongs to \(X_j\), whence \(i\leq j\).
This also reproduces the order-reflection clause of
Proposition~\ref{prop-closed-reconstruction} at exactly its hypotheses.
\end{proof}

Order reflection alone does not imply density or an open label map.
For two incomparable labels \(a,b<c\), take nonempty disjoint closed
sets \(X_a,X_b\) and \(X_c=X_a\amalg X_b=X\). Their supports
reflect the three-label order, but \(S_c=\varnothing\), and the
image \(\phi(X)=\{a,b\}\) is not upper. This is Grothendieck's example in scan~5, retained in the draft; it is not a new counterexample to the proposition.

\space
\section{Hua's depth-two gluing question and the normal restriction map}
\label{sec:normal-maps}

Hua's published Counterexample~74.3 treats the successor-pair diagram
of a point in a line in a plane. Its topological colimit is the plane
with the final topology of the seven pieces; the identity from this
colimit to the ordinary plane is continuous and fails to be a
homeomorphism. The proof leaves the sheaf-topos formulation as a
question \cite[\S74, Counterexample~74.3 and its proof, p.~376]{IS_Hua}.
We answer that formulation by exhibiting compatible sheaves with
incompatible normal restriction maps. We also include the tube for
the nonsuccessive pair and the specified triple pieces. This addition
is expressed by the inclusion of the successor indexing diagram into
the larger diagram below, and hence by the restriction functor between
their categories of compatible sheaf systems.

Put
\[
 O=\{0\},\qquad L=\mathbb R^d\times\{0\}\subset
 X=\mathbb R^{2d},\qquad U=X\setminus L,
 \qquad d\geq1.
\]
For a closed subspace \(A\subset Z\), the notation \([A]_Z\)
denotes its inverse system of open neighborhoods. The pair pieces are
\[
 \begin{array}{lll}
 P=[O]_L,&Q=[L]_X\setminus O,&R=[O]_X,\\
 P'=P\setminus O,&Q'=Q\setminus L,&R'=R\setminus L.
 \end{array}
\]
The three strata are \(O\), \(L^\circ=L\setminus O\), and \(U\).
Each pair contributes the arrows from its lower stratum to its tube,
from its puncture to its tube, and from its puncture to its upper
stratum. We also retain \(P\to R\), \(R'\to Q'\), and all their
composites. For the three-label linear flag, the mixed pieces of
the corrected manuscript prescription are \(R',R',R\); their
comparisons are the ones just listed
\cite[cote~151, scans~59--64]{GrothCote151}.
Indeed \(R_{0,2}=\varnothing\), and
\(S_{j,2}=\bigcup_{j\leq l<2}X_l\) is \(L\) for \(j=0,1\)
and empty for \(j=2\). Substitution into
\(V^j_{0,2}=[O]_X\setminus(R_{0,2}\cup S_{j,2})\)
gives those three pieces with their inclusion comparisons.

\begin{proposition}[The missing normal map, extending Hua's example]
\label{prop-normal-map}
The specified diagram admits a compatible system of sheaves of sets
that is outside the essential image of restriction from \(\Sh(X)\).
Its sheaves on the two ambient tube germs have nonisomorphic
restrictions on every common representative of their actual overlap.
For \(d\geq2\), all three strata are connected.
\end{proposition}
\sourcecredit{\citet[cote~151, scans~59--64]{GrothCote151}.}

\begin{proof}
Let \(D=\{0,1\}\), and give \(B=\{0<1\}\) the upward-open
topology. Its nonempty opens are \(\{1\}\) and \(B\).
For a function \(a:D\to D\), define a sheaf \(G_a\) on \(B\)
with value \(D\) on each of these opens and restriction \(a\).
Every cover of \(B\) contains \(B\), so this presheaf satisfies
the sheaf axiom. The continuous map
\[
 q:X\longrightarrow B,\qquad q(L)=\{0\},\quad q(U)=\{1\},
\]
gives the sheaf \(F_a=q^{-1}G_a\). Its restrictions to \(L\)
and \(U\) are both canonically the constant sheaf \(\underline D\).
This follows by factoring each restricted map through the indicated
one-point subspace of \(B\), whose stalk is \(D\).

Use \(F_{\mathrm{id}}\) on \(R\) and \(F_0\) on \(Q\), where
\(0:D\to D\) is the constant-zero function. On every other piece
use the constant sheaf with fiber \(D\). The restriction from either
ambient tube to a piece contained in \(L\) or in \(U\) is its
specified constant sheaf. Use these canonical identifications for
all comparisons. Every composition then is the identity on the
same labeled fiber, including \(P\to R\), \(R'\to Q'\), and
the repeated mixed pieces. This constructs a compatible system
at every simultaneous shrinking.

Take any ambient neighborhood \(N_R\) of \(O\) representing
\(R\), and any neighborhood \(N_Q\) of \(L\) representing its
tube. Choose a nonzero \(z\in L\cap N_R\); such a point exists
in every open neighborhood of the origin. A ball about \(z\)
lies in \(N_R\cap N_Q\) and avoids \(O\). A short normal
half-ray in this ball defines an embedding
\[
 \ell:[0,\epsilon)\longrightarrow (N_R\cap N_Q)\setminus O,
 \quad \ell(0)=z,\quad \ell((0,\epsilon))\subset U.
\]
For \(\ell^{-1}F_a\), the canonical restriction from the endpoint
stalk to the germ of sections on the positive half-interval is
exactly \(a:D\to D\). One can see this directly in the inverse-image
construction: a section near the endpoint is labeled by its
endpoint value \(e\), and on the positive half-interval its value
is \(a(e)\). Equivalently, it is the unit map to open direct image
for the inclusion \((0,\epsilon)\hookrightarrow[0,\epsilon)\).

An isomorphism of the two restricted sheaves would induce bijections
of their endpoint stalks and punctured section germs that commute
with these canonical maps. One map has two elements in its image,
the other has one. Bijections preserve image cardinality, so such
an isomorphism cannot exist. A global sheaf whose restrictions
realized the compatible system would provide an isomorphism on this
actual overlap, giving a contradiction. This works after every
simultaneous shrinking. Finally \(L^\circ\) deformation retracts
onto \(S^{d-1}\), while
\(U=\mathbb R^d\times(\mathbb R^d\setminus\{0\})\) does too.
These are connected for \(d\geq2\), and \(O\) is connected.
\end{proof}

\begin{example}[The successor-pair sheaf obstruction]
\label{ex:successor-sheaf-obstruction}
For \(d=1\), retain only the seven successor pieces of Hua's
diagram. Put the singleton sheaf on the line and at the origin.
On the upper half-plane put \(\underline D\), and on the lower
half-plane put the singleton sheaf. On \(X\setminus O\), glue
these open-stratum sheaves to the singleton on \(L^\circ\), using
upper normal value \(0\) on the positive ray and \(1\) on the
negative ray. This is a sheaf by closed-open gluing: locally on
each ray it is the preceding half-interval model, and those models
agree on their open half-plane overlaps. Restriction provides all
six required comparisons.

If a global sheaf realized this system, its singleton origin stalk
would have a representative section on a small disk. On the
connected upper half-disk that section has one constant value in
\(D\). The two normal restrictions require it to be \(0\) near
the positive ray and \(1\) near the negative ray. Any change in
the identification with the open-stratum sheaf is one permutation
of \(D\) on the connected upper half-plane, so the two required
values remain distinct. This proves failure of essential
surjectivity for the successor diagram itself and answers the
sheaf question following Hua's Counterexample~74.3.
\end{example}
\sourcecredit{\citet[Theorem~4.27, p.~112]{Johnstone}.}

\space
\section{The comparison from a tube representative to an attaching germ}
\label{sec:uniform-tube-criterion}

Let \(i:Y\hookrightarrow X\) be closed and
\(j:U=X\setminus Y\hookrightarrow X\) its open complement.
\begin{proposition}[Closed-open gluing]
\label{prop:closed-open-gluing}
Closed-open gluing identifies a sheaf of sets with data
\[
 L\in\Sh(U),\qquad E\in\Sh(Y),\qquad
 a:E\longrightarrow i^{-1}j_*L.
\]
The morphisms are pairs of sheaf morphisms commuting with the
displayed attaching map. The constructible objects for the two-part
decomposition are exactly those for which \(L\) and \(E\) are
locally constant.
\end{proposition}
\sourcecredit{\citet[Example~A.8.4, p.~1445, and the pullback construction in
Proposition~A.8.11, pp.~1447--1450]{LurieHA}; \citet[Theorem~4.27, p.~112]{Johnstone}.}

\begin{proof}
This is the set-sheaf recollement in
\cite[Example~A.8.4, p.~1445, and the pullback construction in
Proposition~A.8.11, pp.~1447--1450]{LurieHA}, also presented as the
Artin--Wraith construction in \cite[Theorem~4.27, p.~112]{Johnstone}.
For clarity, the inverse functor takes these data to
\[
 j_*L\times_{i_*i^{-1}j_*L}i_*E.
\]
Its restrictions are \(L\) and \(E\): on \(U\), both factors
supported on \(Y\) restrict to the terminal sheaf; on \(Y\),
the displayed pullback becomes
\(i^{-1}j_*L\times_{i^{-1}j_*L}E\).
For a sheaf \(F\), the units of the two adjunctions give its
comparison to this pullback with \(L=j^{-1}F\), \(E=i^{-1}F\).
That comparison is an isomorphism on both kinds of stalks, hence
an isomorphism of sheaves. The same formulas apply to morphisms,
proving the asserted equivalence by the usual stalk argument. Its two restriction functors are
the specified \(L\) and \(E\), so local constancy on each part gives
exactly the final assertion.
\end{proof}

Write \(\operatorname{Loc}(Z)\) for locally constant sheaves of
sets on \(Z\), allowing all cardinalities. Define
\[
 \mathcal T=\mathop{\mathrm{bicolim}}_{N\supset Y}
       \operatorname{Loc}(N),\qquad
 \mathcal T^*=\mathop{\mathrm{bicolim}}_{N\supset Y}
       \operatorname{Loc}(N\setminus Y),
\]
over open neighborhoods ordered by shrinking. Objects are
representatives on a neighborhood, and morphisms are represented
after a common shrinking, with equality after a further shrinking.
There are restriction functors
\[
 r:\mathcal T\to\operatorname{Loc}(Y),\quad
 s:\mathcal T\to\mathcal T^*,\quad
 t:\operatorname{Loc}(U)\to\mathcal T^*.
\]
A representative of \(\phi:sB\to tL\) on \(N\setminus Y\)
induces
\[
 rB=i_N^{-1}B_N\longrightarrow
 i_N^{-1}(j_N)_*j_N^{-1}B_N
 \longrightarrow i_N^{-1}(j_N)_*(L|_{N\setminus Y})
 =i^{-1}j_*L,
\]
where \(i_N:Y\hookrightarrow N\) and
\(j_N:N\setminus Y\hookrightarrow N\).
The first arrow is the adjunction unit. Restriction to another
neighborhood gives the same germ, so this defines the natural map
\[
 \eta_{B,L}:\operatorname{Hom}_{\mathcal T^*}(sB,tL)
 \longrightarrow
 \operatorname{Hom}_{Y}(rB,i^{-1}j_*L).
\]

\begin{proposition}[Uniform representation]
\label{prop-uniform-tube}
The functor from triples \((B,L,\phi:sB\to tL)\) to sheaves on
\(X\) locally constant on each of \(Y\) and \(U\), with the
displayed stratum restriction functors, is an equivalence exactly
when \(r\) is an equivalence and every \(\eta_{B,L}\) is a
bijection. The comparison can fail to be surjective for a compact
metric \(X\), a closed one-point \(Y\), and a countable lower
fiber, as computed in Proposition~\ref{prop:independent-earring-comparison}.
For a finite lower fiber at a closed point, the corresponding
comparison is always bijective.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{Johnstone}. Johnstone Theorem~4.27 p.~112; HA ExampleA.8.4 p.~1445.}

\begin{proof}
Apply Theorem~\ref{thm:independent-uniform-tube-criterion} below with
\(\mathcal A=\mathcal T\), \(\mathcal C=\operatorname{Loc}(Y)\),
\(\mathcal B=\operatorname{Loc}(U)\), and the two displayed Hom
bifunctors. Its labeled-object categories are exactly the tube
triples and the closed-open gluing triples. The terminal upper
sheaf remains terminal under restriction, open direct image and
inverse image; both Hom sets to it are singleton sets. Thus the
terminal hypothesis of that theorem holds. Its equivalence criterion,
followed by the explicitly proved gluing equivalence, proves the
categorical assertion. For a closed point, a locally constant source
with stalk \(E\) is the constant sheaf \(\underline E\) after one
shrinking. Its Hom comparison is therefore the map \(\Theta_E\)
of Proposition~\ref{prop:independent-finite-fibre-comparison}.
That proposition proves the finite case; the family and sheaf of
Propositions~\ref{prop:independent-earring-comparison}
and~\ref{prop:independent-earring-sheaf} prove the countable failure.
\end{proof}

We prove the categorical assertion in a form that explicitly
transports both stratum objects along isomorphisms. The two
cardinality assertions are proved in the next section.

\subsection{The categorical comparison and its terminal object}
\label{sec:independent-uniform-tube-criterion}

Let \(\mathcal A,\mathcal C,\mathcal B\)
be categories, let \(r:\mathcal A\to\mathcal C\),
and let
\[
 M:\mathcal A^{\mathrm{op}}\times\mathcal B
       \longrightarrow\mathbf{Set},
 \qquad
 N:\mathcal C^{\mathrm{op}}\times\mathcal B
       \longrightarrow\mathbf{Set}
\]
be bifunctors. Fix a natural comparison
\[
 \eta_{a,b}:M(a,b)\longrightarrow N(r a,b).
\]
In the sheaf application, \(\mathcal A\)
is the category of locally constant tube
germs, \(\mathcal C\) is the category on
the lower stratum, \(\mathcal B\) is the
category on the upper stratum, \(M\)
is the set of uniform punctured
representatives, and \(N(c,b)\) is
the set of attaching maps
\(\operatorname{Hom}(c,i^{-1}j_*b)\).

Define \(\mathcal G_M\) to have objects
\((a,b,m)\), where \(m\in M(a,b)\).
A morphism to \((a',b',m')\) is a pair
\((f:a\to a',g:b\to b')\) satisfying
\[
 M(a,g)(m)=M(f,b')(m').
\]
Define \(\mathcal G_N\) by the same
rule. Naturality gives the functor
\[
 F:\mathcal G_M\longrightarrow\mathcal G_N,
 \qquad
 F(a,b,m)=(r a,b,\eta_{a,b}(m)).
\]
Its projection to the two stratum
categories is the displayed
\((a,b)\mapsto(r a,b)\).

\begin{theorem}[Uniform representatives and categorical equivalence]
\label{thm:independent-uniform-tube-criterion}
Suppose \(\mathcal B\) has a terminal
object \(1\), and
\[
 M(a,1)=\{*\},\qquad N(c,1)=\{*\}
\]
for every \(a,c\).
Then \(F\) is an equivalence of categories
exactly when \(r\) is an equivalence
and every \(\eta_{a,b}\) is a bijection.
\end{theorem}
\sourcecredit{\citet{LurieHA}, \citet{Johnstone}. Johnstone Theorem~4.27 p.~112; HA ExampleA.8.4 p.~1445.}

\begin{proof}
First assume \(r\) is an equivalence
and the comparisons are bijections.
A morphism between two objects in
the image of \(F\) has components
\((u:r a\to r a',g:b\to b')\).
Full faithfulness of \(r\) gives a
unique \(f:a\to a'\) with \(r f=u\).
Naturality and injectivity of \(\eta\)
identify the target compatibility
equation with the source compatibility
equation. Hence \(F\) is fully faithful.

For an object \((c,b,n)\), choose
an isomorphism \(\alpha:r a\to c\).
Surjectivity of \(\eta_{a,b}\) supplies
\(m\) with
\[
 \eta_{a,b}(m)=N(\alpha,b)(n).
\]
The pair \((\alpha,\operatorname{id}_b)\)
is an isomorphism from \(F(a,b,m)\)
to \((c,b,n)\), proving essential
surjectivity.

Conversely, suppose \(F\) is an equivalence.
The full subcategory of \(\mathcal G_M\)
with upper object \(1\) is canonically
\(\mathcal A\), since its labels and
upper morphisms are unique. The
corresponding full subcategory of
\(\mathcal G_N\) is \(\mathcal C\).
Full faithfulness of \(F\) therefore
proves full faithfulness of \(r\).
For any \(c\), essential surjectivity
applied to \((c,1,*)\) produces an
object whose image is isomorphic to
it, and in particular an isomorphism
\(r a\cong c\). Thus \(r\) is an
equivalence.

To prove injectivity of \(\eta_{a,b}\),
let \(m,m'\) have the same image.
The identity pair
\((\operatorname{id}_{r a},
  \operatorname{id}_b)\)
is then a morphism between their two
image objects. Fullness of \(F\)
lifts it to \((f,\operatorname{id}_b)\)
with \(r f=\operatorname{id}_{r a}\).
Faithfulness of \(r\) gives
\(f=\operatorname{id}_a\), so the source
compatibility equation is \(m=m'\).

For surjectivity, take \(n\in N(r a,b)\).
Essential surjectivity of \(F\)
supplies \((a',b',m')\) and an
isomorphism to \((r a,b,n)\), with
components
\[
 \alpha:r a'\xrightarrow{\sim}r a,
 \qquad
 \beta:b'\xrightarrow{\sim}b.
\]
Full faithfulness of \(r\) lifts
\(\alpha\) to an isomorphism
\(f:a'\to a\).
Transport the source label by setting
\[
 m=
 M(f^{-1},b)\bigl(M(a',\beta)(m')\bigr).
\]
The compatibility equation of the
chosen target isomorphism is
\[
 N(r a',\beta)(\eta(m'))
       =N(\alpha,b)(n).
\]
Naturality of \(\eta\), followed by
\(N(\alpha^{-1},b)\), now gives
\(\eta_{a,b}(m)=n\).
This proves surjectivity and completes
both implications.
\end{proof}

\paragraph{Why the terminal test applies to sheaves.}
The upper terminal sheaf restricts to
a terminal sheaf on every puncture.
There is a unique morphism to it, and
filtered passage to germs preserves
this singleton set. Both \(j_*\) and
\(i^{-1}\) preserve the terminal
sheaf. Thus the displayed terminal
conditions hold for the sheaf
comparison under discussion.

\paragraph{Transport and fibers.}
The surjectivity proof transports both
the lower object and the upper object
along the isomorphisms \(\alpha,\beta\).
Essential surjectivity alone does not
give a preimage with literally the
same two objects.

The equivalence in the theorem is the
equivalence of the displayed categories,
with their displayed stratum projection,
allowing base objects to be identified
by isomorphism. Literal strict fibers
require an additional choice of
transport or an isofibration convention.
For example, let \(\mathcal A\) have
one object, let \(\mathcal C\) have
two objects \(c_0,c_1\) and exactly
one morphism between each ordered pair,
and let \(r\) choose \(c_0\).
Take \(\mathcal B\) terminal and
\(M=N=\{*\}\).
Then \(r\) and \(F\) are equivalences,
but the literal source fiber over
\(c_1\) is empty and the target
fiber has one object.
Using objects equipped with an
isomorphism to the chosen base object
gives the corresponding isomorphism
fiber and removes this literal-equality
issue.

\paragraph{The need for the terminal hypothesis in an abstract criterion.}
Let \(\mathcal A\) be terminal, let
\(\mathcal C\) be the discrete category
on \(c_0,c_1\), let \(r\) choose \(c_0\),
and let \(\mathcal B\) be terminal.
Take \(M=N=\varnothing\).
Both categories of labeled objects
are empty, so \(F\) is an equivalence,
whereas \(c_1\) has no object
isomorphic to one in the image of
\(r\). The sheaf terminal test rules
out this specific failure of the
abstract converse.
\space
\section{Finite fibers and a failure of uniform representation}
\label{sec:independent-uniform-germs}

This section uses sheaves of sets. Constructibility
with respect to a partition means that the
restriction to each member is locally constant;
the cardinality of a fiber is stated separately.
For a closed point \(y\in X\), put
\[
 Y=\{y\},\qquad U=X\setminus Y,
 \qquad j:U\hookrightarrow X.
\]
For an open neighborhood \(V\) of \(y\), write
\(V^\times=V\setminus Y\).

\begin{proposition}[The finite-fiber comparison]
\label{prop:independent-finite-fibre-comparison}
For every sheaf \(L\) on \(U\) and every finite
set \(E\), the canonical map
\[
 \Theta_E:
 \varinjlim_{V\ni y}\Gamma(V^\times,L)^E
 \longrightarrow
 \left(\varinjlim_{V\ni y}
                  \Gamma(V^\times,L)\right)^E
 =((j_*L)_y)^E
\]
is a bijection.
Thus every attaching map \(E\to(j_*L)_y\)
is represented on one punctured neighborhood
by a morphism from the constant sheaf
\(\underline E\). Equality between two such
attaching maps is witnessed by equality of
their representatives after one common shrinking.
\end{proposition}
\sourcecredit{\citet[Categories, Lemma~4.19.2, Tag 002W]{Stacks}.}

\begin{proof}
This is the finite-product case of filtered-colimit exactness
\cite[Categories, Lemma~4.19.2, Tag 002W]{Stacks}.
We give the representatives and equality witnesses explicitly.
The map sends a tuple of sections on one
neighborhood to its tuple of germs.
Given a tuple \((a_e)_{e\in E}\) of germs,
choose a representative section \(s_e\) on
some \(V_e^\times\) for each \(e\).
The finite intersection
\(V=\bigcap_{e\in E}V_e\) is an open
neighborhood of \(y\). Restricting every
section to \(V^\times\) supplies a preimage.
For \(E=\varnothing\), both displayed sets
are singleton sets.

For injectivity, take representatives
\((s_e)_{e\in E}\) on \(V^\times\) and
\((t_e)_{e\in E}\) on \(W^\times\) with
the same tuple of germs. For every \(e\),
equality of germs gives a neighborhood
\(N_e\subseteq V\cap W\) on whose puncture
\(s_e=t_e\).
Their finite intersection is one neighborhood
on which all these equalities hold. For an
empty \(E\), use \(V\cap W\).
This is precisely equality in the colimit.

Finally the constant sheaf \(\underline E\)
is the coproduct, indexed by \(E\), of the
terminal sheaf. A morphism
\(\underline E\to L|_{V^\times}\) is
therefore exactly a family of global sections
of \(L\) on \(V^\times\), one for each \(e\).
The comparison just proved is the stated
comparison for attaching morphisms.
\end{proof}

\subsection{The complete stalk calculation on the Hawaiian earring}

Let
\[
 C_k=\{(x,t)\in\mathbf R^2:
          (x-1/k)^2+t^2=1/k^2\},
 \qquad k\ge1,
\]
and set
\[
 X=\bigcup_{k\ge1}C_k,\qquad
 y=(0,0),\qquad U=X\setminus\{y\}.
\]
Let \(L=\underline{\{0,1\}}_U\).
For \(m\ge1\), put
\[
 V_m=X\cap B_{\mathbf R^2}(y,1/m).
\]
The \(V_m\) are a cofinal nested system of
open neighborhoods of \(y\).

\begin{lemma}[Endpoint values]
\label{lem:independent-earring-endpoints}
There are compatible identifications
\[
 \Gamma(V_m^\times,L)\cong S_m,
 \qquad
 S_m=
 \left\{
  (a_k^+,a_k^-)_{k\ge1}\in
       (\{0,1\}^2)^{\mathbf N_{>0}}:
  a_k^+=a_k^- \text{ for every }k>2m
 \right\}.
\]
Under these identifications the restriction
map \(S_m\to S_{m+1}\) is the inclusion.
Consequently
\[
 (j_*L)_y\cong S:=
 \left\{
 (a_k^+,a_k^-)_{k\ge1}:
 \{k:a_k^+\ne a_k^-\}
 \text{ is finite}
 \right\}.
\]
\end{lemma}
\sourcecredit{\citet[Categories, Lemma~4.19.2, Tag 002W]{Stacks}.}

\begin{proof}
Two distinct circles meet only at \(y\):
subtracting their equations gives \(x=0\),
and then \(t=0\).
For each fixed \(k\), \(C_k\setminus\{y\}\)
is both open and closed in \(U\).
Closedness follows from closedness of \(C_k\).
To see openness at a point \(q\ne y\),
all sufficiently small circles lie in a ball
about \(y\) disjoint from a neighborhood of
\(q\). Only finitely many other circles remain,
and their closed sets do not contain \(q\);
shrink that neighborhood to avoid them.

Parametrize \(C_k\) by
\[
 (x,t)=
 \left(\frac{1-\cos\theta}{k},
       \frac{\sin\theta}{k}\right),
 \qquad 0\le\theta\le2\pi.
\]
Its distance from \(y\) is
\(2|\sin(\theta/2)|/k\).
For \(k>2m\), the whole punctured circle
lies in \(V_m^\times\), and is connected.
For \(k\le2m\), its intersection with
\(V_m^\times\) has exactly two connected
components, one with \(t>0\) and one with
\(t<0\), both approaching \(y\).
The equality case \(k=2m\) excludes the
opposite point because the ball is open.

A section of the constant two-element sheaf
is a locally constant function. It is
therefore determined by its two endpoint
values \(a_k^+,a_k^-\) on each circle.
Those values must agree precisely on the
circles fully contained in the neighborhood.
Conversely any array with the stated
equalities defines a locally constant
function on the displayed components,
which are open in \(V_m^\times\).
This proves the section formula.

Shrinking the ball preserves both endpoint
values. A circle that newly splits into two
components inherits the same value on both,
so restriction is the indicated inclusion.
Taking the increasing union over \(m\)
gives precisely the arrays with finitely
many unequal pairs.
\end{proof}

\begin{proposition}[The exact image for an arbitrary fiber]
\label{prop:independent-earring-comparison}
For every set \(E\), the comparison
\[
 \Theta_E:
 \varinjlim_{V\ni y}\Gamma(V^\times,L)^E
 \longrightarrow S^E
\]
is injective. Its image consists exactly of
the families \((a_e)_{e\in E}\) for which
\[
 \bigcup_{e\in E}
       \{k:a_{e,k}^+\ne a_{e,k}^-\}
\]
is finite.
For \(E=\mathbf N=\{0,1,2,\ldots\}\), the
family \(b=(b_n)_{n\ge0}\) defined by
\[
 b_{n,k}^+=
 \begin{cases}1,&k=n+1,\\0,&k\ne n+1,\end{cases}
 \qquad b_{n,k}^-=0
\]
belongs to \(S^{\mathbf N}\) and is outside
the image of \(\Theta_{\mathbf N}\).
\end{proposition}
\sourcecredit{\citet[Categories, Lemma~4.19.2, Tag 002W]{Stacks}.}

\begin{proof}
Cofinality of the balls and
Lemma~\ref{lem:independent-earring-endpoints}
identify the source with
\(\bigcup_{m\ge1}S_m^E\).
These are actual inclusions of sets, so
the comparison is injective.
A family lies in \(S_m^E\) exactly when
all its unequal pairs have index at most
\(2m\), uniformly in \(e\).
The union over \(m\) proves the image
description.

For each \(n\), the sole unequal pair
of \(b_n\) occurs on circle \(n+1\), so
\(b_n\in S\), represented on \(V_{n+1}\).
The union of these unequal-pair indices
is all of \(\mathbf N_{>0}\), proving
failure of surjectivity.
Equivalently, on any fixed \(V_m\),
the circle \(C_{2m+1}\setminus\{y\}\)
is connected and wholly present. A
section there cannot have the two
different endpoint values prescribed by
\(b_{2m}\).
\end{proof}

\subsection{The sheaf with this attaching map}

Let \(\varphi:\mathbf N\to(j_*L)_y\)
send \(n\) to \(b_n\).
For an open subset \(W\subseteq X\), define
\[
 F(W)=
 \begin{cases}
 \Gamma(W,L),& y\notin W,\\[2mm]
 \{(n,s): n\in\mathbf N,\ 
      s\in\Gamma(W^\times,L),\
      [s]_y=b_n\},&y\in W.
 \end{cases}
\]
Restrictions retain \(n\) when the smaller
open set contains \(y\), and otherwise
forget \(n\); in both cases they restrict
the section \(s\).

\begin{proposition}[Constructibility and the failure of a uniform source]
\label{prop:independent-earring-sheaf}
The presheaf \(F\) is a sheaf with
\[
 F|_U=L,\qquad F_y=\mathbf N,
\]
and its attaching map is \(\varphi\).
Its restrictions to the two strata
\(\{y\}\) and \(U\) are locally constant.

There are no open neighborhood \(W\) of
\(y\), locally constant sheaf \(M\) on
\(W\), bijection
\(\alpha:\mathbf N\longrightarrow M_y\),
and morphism
\[
 h:M|_{W^\times}\longrightarrow L|_{W^\times}
\]
whose induced attaching map, after
\(\alpha\), is \(\varphi\).
\end{proposition}
\sourcecredit{\citet{BungeFunk2006}. Johnstone~4.27 p.~112; HA ExampleA.8.4 p.~1445; Bunge--Funk Example 9.1.8 pp.~193--194.}

\begin{proof}
On an open set avoiding \(y\), the sheaf
axiom is that of \(L\).
For a cover of an open set containing
\(y\), the members containing \(y\)
have pairwise intersections containing
\(y\). A compatible family of their
sections therefore has one common
integer \(n\).
Their punctured sections, together with
the sections on members avoiding \(y\),
glue uniquely by the sheaf property of
\(L\). The germ of the glued section
is \(b_n\), because this holds on any
one cover member containing \(y\).
This proves the sheaf axiom for \(F\).

Every \(n\) occurs in \(F_y\), since
\(b_n\) has a representative on
\(V_{n+1}^\times\).
Two pairs with the same \(n\) have
equal section germs and hence agree
after a shrinking.
Pairs with distinct integers cannot
agree on a neighborhood containing
\(y\). Thus \(F_y=\mathbf N\).
The restriction to \(U\) and the
attaching-map formula follow directly
from the definitions, proving the
constructibility assertion.
In fact, the endpoint calculation gives
\(F(V_m)=\{0,1,\ldots,2m-1\}\):
the germ \(b_n\) has a unique section
representative on \(V_m^\times\)
exactly when \(n+1\le2m\).

For the final assertion, local
constancy of \(M\) at \(y\) supplies
a smaller neighborhood on which
\(M\) is a constant sheaf. The stalk
identification \(\alpha\) identifies
this constant sheaf with
\(\underline{\mathbf N}\).
Choose a cofinal ball \(V_m\) inside
that neighborhood.
The images under \(h\) of the
constant sections labeled by
\(n\in\mathbf N\) give a family in
\(\Gamma(V_m^\times,L)^{\mathbf N}\).
Their germs are \(b_n\), so that
\(b\) lies in the image of
\(\Theta_{\mathbf N}\), contrary to
Proposition~\ref{prop:independent-earring-comparison}.
\end{proof}

\paragraph{Comparison with an earlier earring covering.}
Bunge and Funk's Example~9.1.8 constructs a countable local
homeomorphism \(\psi:Y\to X\) on this earring with no evenly
covered neighborhood of \(y\)
\cite[pp.~193--194]{BungeFunk2006}. Write \(\mathcal B\) for
its sheaf of local sections. Their construction has sheets
\(z\in\mathbf Z\setminus\{0\}\) over \(y\), a line \(R_k\)
covering \(C_k\) with vertices
\(\ldots,-k-1,-k,k,k+1,\ldots\), and a copy at \(z\)
of the circles with index greater than \(|z|\).
Use the realization with this consecutive order on each line.
Identify \(0,1\) with the corresponding elements of \(\mathbf F_2\).
There is a morphism
\(h:\mathcal B|_U\to\underline{\mathbf F_2}_U\):
color an interval of \(R_k\) by \(1\) when its left vertex
is at least \(k\), and by \(0\) otherwise; color every punctured
circle in a tail copy by \(0\). These are open components over
\(U\), so this coloring is a continuous map of the corresponding
étale spaces over \(U\), hence a sheaf morphism.

The canonical attaching map followed by \((j_*h)_y\) sends a
positive sheet \(z\) to an endpoint array \(a_z\) with pairs
\[
 (a_{z,k}^+,a_{z,k}^-)=
 \begin{cases}
 (1,1),&k<z,\\
 (1,0),&k=z,\\
 (0,0),&k>z.
 \end{cases}
\]
Orient each circle so that the first coordinate is outgoing.
Let \(d_z\) have both entries equal to \(1\) for \(k<z\)
and both equal to \(0\) otherwise. Each \(d_z\) is represented
by a section on all of \(U\), so the whole family \((d_z)_{z>0}\)
is represented on one punctured neighborhood. The arrays used
above satisfy \(b_{z-1}=a_z+d_z\). Consequently the obstruction
in the earlier covering maps to exactly the unbounded set of
unequal-pair indices in our example. The additional assertion proved
here is the complete image formula for \(\Theta_E\), together with
the explicitly constructed two-stratum sheaf and the specified
locally constant source condition.

\paragraph{The exact source condition.}
The source in the last proposition is locally
constant across \(y\), with the specified
stalk. A sheaf supplied only on the puncture
and equipped with an arbitrary attaching map
allows the explicit factorization
\[
 \mathbf N\xrightarrow{\varphi}(j_*L)_y
 \xrightarrow{\operatorname{id}}(j_*L)_y.
\]
Thus the extension or common-trivialization
condition is part of the mathematical
statement proved above.

\space
\subsection{A fixed tube and its monodromy comparison}

Let \(N\subset X\) be an open neighborhood of \(Y\), with
a retraction \(p:N\to Y\). Write \(N^*=N\setminus Y\)
and also write \(p\) for its restriction to \(N^*\).
For a locally constant sheaf \(L\) on \(U\), restriction of
sections to their germs along \(Y\) gives the natural sheaf map
\[
 \kappa:p_*(L|_{N^*})\longrightarrow i^{-1}j_*L.
\]
On an open \(V\subseteq Y\), it sends a section on
\(p^{-1}V\cap N^*\) to its germ along \(V\).
The set \(p^{-1}V\) is open in \(X\) and intersects \(Y\)
in \(V\), so this formula defines the stated map.

\begin{proposition}[The fixed-tube comparison]
\label{prop:fixed-tube-comparison}
Composition with \(\kappa\), and the inverse-image/direct-image
adjunction, give the attaching comparison
\[
 \operatorname{Hom}_{N^*}(p^{-1}E,L|_{N^*})
 \longrightarrow\operatorname{Hom}_{Y}(E,i^{-1}j_*L).
\]
It is bijective for every sheaf \(E\) after restriction to every
open subset of \(Y\) exactly when \(\kappa\) is an isomorphism.
For a locally trivial bundle of cones with compact link,
\(\kappa\) is an isomorphism for every locally constant \(L\).
\end{proposition}
\sourcecredit{\citet[Proposition~1.30, p.~60]{HatcherAT}.}

\begin{proof}
Adjunction identifies the source with
\(\operatorname{Hom}_Y(E,p_*(L|_{N^*}))\), and the displayed
map is composition with \(\kappa\). An isomorphism therefore
gives all the claimed bijections. Conversely take the terminal
sheaf on each open \(V\subseteq Y\). The resulting maps are
exactly the section maps of \(\kappa\) on every \(V\).
Their bijectivity proves that \(\kappa\) is an isomorphism.

In a cone-bundle chart write
\(N|_V=V\times C_{<1}(K)\), where \(K\) is compact and
\(p\) is projection to \(V\). At \(y\in V\), the sets
\(W\times C_{<\delta}(K)\), with \(W\) a neighborhood of
\(y\) in \(V\) and \(0<\delta<1\), are cofinal among
neighborhoods of the vertex \(y\). Indeed, in the quotient
description of the cone, the inverse image of a neighborhood
contains \(\{y\}\times K\times\{0\}\). The tube lemma for
the compact set \(K\) supplies one \(W\) and one positive
\(\delta\) contained in that inverse image.

For each fixed \(W\), restriction along
\[
 W\times K\times(0,\delta)\lhook\joinrel\longrightarrow
 W\times K\times(0,1)
\]
induces an equivalence on locally constant sheaves and hence a
bijection on sections of \(L\). To verify the first assertion,
the radial map \(t\mapsto\delta t\) is a homotopy inverse,
with the linear radial homotopies staying inside the appropriate
positive intervals. Locally constant sheaves correspond to
coverings by their spaces of germs. The covering homotopy
property \cite[Proposition~1.30, p.~60]{HatcherAT} transports
fibers along either homotopy and gives the natural inverse
isomorphisms of pullback functors. It applies to arbitrary
covering fibers, so no finite-cardinality hypothesis is used.
Pullback preserves the terminal sheaf, and full faithfulness
then gives the section bijection.

The stalk of the left side of \(\kappa\) is the colimit of
sections on \(W\times K\times(0,1)\). Cofinality computes
the right stalk by \(W\times K\times(0,\delta)\).
The just-proved restriction bijections identify these colimits
by exactly \(\kappa_y\). This holds at every \(y\), proving
the result.
\end{proof}

For connected, locally path-connected, semilocally simply connected
spaces, the stalk functor with path transport identifies locally
constant sheaves with sets carrying an action of the fundamental
group. The covering classification and its path-lifting construction
give this identification \cite[\S1.3, Theorem~1.38, pp.~67--68]{HatcherAT}.
For the preceding tube put
\(D=\pi_1(N^*)\), \(Q=\pi_1(Y)\), using compatible basepoints.
The homomorphism in the following statement is the one induced
by \(p\).

\begin{proposition}[The effective kernel in an attaching map]
\label{prop:tube-effective-kernel}
For a surjection \(p_*:D\to Q\) with kernel \(J\), a \(Q\)-set
\(E_0\) and a \(D\)-set \(L_0\), there is a natural bijection
\[
 \operatorname{Hom}_D(p_*^*E_0,L_0)
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_Q(E_0,L_0^J).
\]
For a fibration \(p:N^*\to Y\) with path-connected fiber \(K\),
the map from the fiber group induces an isomorphism
\[
 \pi_1(K)/\operatorname{im}\bigl(\partial:\pi_2(Y)\to\pi_1(K)\bigr)
 \xrightarrow{\ \sim\ }J.
\]
\end{proposition}
\sourcecredit{\citet[\S1.3, Theorem~1.38, pp.~67--68]{HatcherAT}.}

\begin{proof}
For \(e\in E_0\) and \(j\in J\), an equivariant map \(a\)
satisfies \(j\cdot a(e)=a(j\cdot e)=a(e)\). Its image therefore
lies in \(L_0^J\). Normality of \(J\) makes that fixed-point set
\(D\)-stable: for \(d\in D\) and \(\ell\in L_0^J\),
\(j(d\ell)=d(d^{-1}jd)\ell=d\ell\).
The \(D\)-action descends to \(D/J=Q\), and the same function
\(a\) is \(Q\)-equivariant. Conversely composition of a
\(Q\)-equivariant map with \(L_0^J\hookrightarrow L_0\) is
\(D\)-equivariant. These two operations are inverse and natural.

The homotopy sequence of the fibration contains
\[
 \pi_2(Y)\xrightarrow{\partial}\pi_1(K)
 \longrightarrow D\xrightarrow{p_*}Q\longrightarrow\pi_0(K).
\]
Exactness and connectedness of \(K\) make \(p_*\) surjective,
identify the image of \(\pi_1(K)\) with \(J\), and identify
its kernel with \(\operatorname{im}\partial\)
\cite[Theorem~4.41, p.~376]{HatcherAT}. The first isomorphism
theorem gives the stated, explicitly induced isomorphism.
\end{proof}

For the Hopf fibration \(S^1\to S^3\to S^2\),
\(D=\pi_1(S^3)=0\) and \(Q=\pi_1(S^2)=0\), so \(J=0\).
The displayed quotient map is here
\(\mathbb Z/\mathbb Z\to0\), because the boundary
\(\pi_2(S^2)\to\pi_1(S^1)\) is an isomorphism by the same
exact sequence \cite[Example~4.45, p.~377]{HatcherAT}.
This gives the exact passage from the link group to the group
acting in the attaching comparison.

\begin{example}[The stalk functor on a Cantor space]
\label{ex:cantor-stalk-family}
Let \(C\) be a Cantor space and choose \(c\in C\).
Every path in \(C\) is constant because a connected subset is
a point, so its ordinary fundamental groupoid has only identity
arrows. The monodromy functor
\[
 \operatorname{Loc}(C)\longrightarrow
 \operatorname{Fun}(\Pi_1(C),\operatorname{Set})
\]
sends a locally constant sheaf to its family of stalks.
Here stalks are neighborhood colimits, and the stalk of a constant
sheaf with value $A$ is $A$
\cite[Section~6.11, Tag~0078, opening definition and
Example~6.11.3]{StacksStalks}.
The family with a two-element set at \(c\) and a singleton
at every other point is an object of the target. An object in
the source mapping to it would be constant on a neighborhood
of \(c\), with two-element stalk at every point there.
Every such neighborhood contains a point different from
\(c\), contradicting the prescribed singleton stalk.
Thus this explicit functor fails essential surjectivity.
\end{example}
\sourcecredit{\citet[Example~4.45, p.~377]{HatcherAT}; \citet[Section~6.11, Tag~0078, opening definition and
Example~6.11.3]{StacksStalks}.}

\space
\section{The information retained by a homotopy link}
\subsection{The homotopy link and its neighborhood germ}
Quinn's homotopy link and his reconstruction of a tame pair by its
two endpoint maps are the source for the following calculation
\cite[\S2.1, p.~452; Lemma~2.4 and its corollary, pp.~454--455]{Quinn}.
We give the maps and their homotopies explicitly in the synchronized
prospace, where they will also be used for gluing.

\begin{proposition}[Forward-tame germ]
\label{prop-tame-germ}
Let $Y$ be closed in a metric space $Z$, let $Z=Y\cup L$, and fix
an open neighborhood $N$ of $Y$ with a continuous deformation
$h:N\times[0,1]\to Z$ satisfying
\[
 h(z,0)=z,\qquad h(y,t)=y\ (y\in Y),\qquad h(N,1)\subset Y,
 \qquad h(N\cap L,t)\subset L\quad(0\le t<1).
\]
Give the path space
\[
 P=\{\gamma:[0,1]\to Z:\gamma(0)\in Y,
                         \ \gamma((0,1])\subset L\}
\]
its compact-open topology. In prospaces over $L$, terminal evaluation
identifies the neighborhood germ $(U\cap L)_{U\supset Y}$ with
the constant prospace $P$. The germ $(U)_{U\supset Y}$ is equivalent
to the constant prospace $Y$, and under these equivalences its
overlap map is initial evaluation $P\to Y$. In the complementary
case $L=Z\setminus Y$, the endpoint span gives a weak equivalence
\[
 Y\mathop{\coprod}\limits^h_P L\ \longrightarrow\ Z.
\]
The map on its cylinder is evaluation of $\gamma$ at the path
parameter, and the maps on $Y$ and $L$ are their inclusions.
\end{proposition}
\sourcecredit{\citet[\S2.1, p.~452; Lemma~2.4 and its corollary, pp.~454--455]{Quinn}; \citet[Theorem~1.1]{DuggerIsaksen}; \citet[Proposition~5.3.3.3, pp.~394--395]{LurieHTT}.}

\begin{proof}
For $U\supset Y$ open, write $P_U$ for the paths in $P$ whose
whole image lies in $U$. First the inclusion $P_U\to P$ is a
homotopy equivalence. Choose a bounded compatible metric on $Z$;
its uniform metric makes $P$ metrizable and hence paracompact.
The open subsets
\[
 O_k=\{\gamma:\gamma([0,1/k])\subset U\},\qquad k\ge1,
\]
cover $P$, by continuity at the initial point. Choose a locally
finite partition of unity $(\rho_a)$ subordinate to this cover,
with $\operatorname{supp}(\rho_a)\subset O_{k(a)}$, and set
\[
 \epsilon(\gamma)=\sum_a\frac{\rho_a(\gamma)}{k(a)}.
\]
This is continuous and positive. At each $\gamma$ only finitely
many summands are nonzero. The largest of their numbers $1/k(a)$
is an admissible initial time, so their weighted average is
admissible as well. The path
$u\mapsto\gamma(\epsilon(\gamma)u)$ thus lies in $P_U$.
Interpolating the time scale from $1$ to $\epsilon(\gamma)$
gives a homotopy to the identity on $P$; on $P_U$ the same
interpolation stays in $P_U$. This proves the claimed homotopy
equivalence. Although the shortening can move the terminal point,
the inclusion itself commutes exactly with terminal evaluation
to $L$. Since the forgetful functor from spaces over $L$ reflects
equivalences, this inclusion is also an equivalence over $L$.
The inclusions are natural in $U$, so $(P_U)_U$ is the constant
prospace $P$ over $L$.

Define the common further shrinking
\[
 W_U=\{z\in N:h(z,[0,1])\subset U\}.
\]
Compactness of $[0,1]$ and continuity of $h$ show that $W_U$ is
open. It contains $Y$, lies in $U$, and varies monotonically
with $U$. These inclusions are cofinal in the neighborhood
system. Reversing the fixed deformation gives a continuous map
\[
 r_U:W_U\cap L\longrightarrow P_U,
 \qquad r_U(z)(u)=h(z,1-u).
\]
The hypotheses on $h$ give the required membership in $Y$ at
$u=0$ and in $L$ at $u>0$. Terminal evaluation of $r_U(z)$ is
exactly $z$, so one composite of the two proposed pro-maps is
the transition map $W_U\cap L\hookrightarrow U\cap L$.

For the other composite, on $P_{W_U}$ define $H_0(\gamma)=\gamma$
and, for $0<t\le1$, put
\[
 H_t(\gamma)(u)=
 \begin{cases}
   h(\gamma(t),1-u/t),&0\le u\le t,\\
   \gamma(u),&t\le u\le1.
 \end{cases}
\]
The formulas agree at $u=t$. They give paths in $P_U$, keep
the terminal point fixed, and at $t=1$ give $r_U(\gamma(1))$.
To check continuity at $t=u=0$, let $y=\gamma(0)$. Continuity
of $h$ on the compact set $\{y\}\times[0,1]$, on which its
value is constantly $y$, gives a neighborhood of $y$ on which
all the values $h(z,v)$ are uniformly close to $y$. Uniform
convergence of paths then proves the same statement jointly
for paths near $\gamma$ and small $t$. This proves continuity
of the displayed homotopy in the compact-open topology.
All these formulas restrict under further shrinking. They
therefore prove
\[
 (U\cap L)_U\simeq(P_U)_U\simeq\operatorname{const}(P)
 \quad\hbox{in }\operatorname{Pro}(\mathcal S_{/L}).
\]

The map $h(-,1):N\to Y$ represents a pro-map $(U)_U\to Y$.
Its composite with $Y\hookrightarrow N$ is the identity on
$Y$. Its other composite, from $W_U$ to $U$, is homotopic to
the transition inclusion by $h|_{W_U\times[0,1]}$. Thus
$(U)_U\simeq\operatorname{const}(Y)$. On a path in $P_{W_U}$,
the path of points
\[
 t\longmapsto h(\gamma(t),1)\in Y
\]
joins $\gamma(0)$ to $h(\gamma(1),1)$. It identifies the map
of the overlap germ to $Y$ with initial evaluation. No step
has removed paths whose initial point lies in $Y\cap L$;
the argument therefore includes the overlapping-parts formulation
of the statement.

Now take $L=Z\setminus Y$. Both $U$ and $L$ are open and
$Z=U\cup L$. The two-open-cover homotopy pushout theorem gives
\[
 U\mathop{\coprod}\limits^h_{U\cap L}L\ \simeq\ Z
\]
at each stage; this is the \v Cech-cover case of
\cite[Theorem~1.1]{DuggerIsaksen}. For completeness, synchronized finite
homotopy pushouts of prospaces are computed stagewise. If
$A_i\leftarrow B_i\to C_i$ is such a synchronized span and
$(T_j)_j$ a pro-target, its stagewise pushout has mapping space
\[
 \lim_j\colim_i
 \bigl(\Map(A_i,T_j)\times^h_{\Map(B_i,T_j)}\Map(C_i,T_j)\bigr).
\]
The filtered colimit commutes with the finite homotopy pullback
\cite[Proposition~5.3.3.3, pp.~394--395]{LurieHTT}, and the remaining limits commute
with each other. The resulting expression is exactly the mapping
space required by the pushout universal property in prospaces.

Apply this calculation to the preceding stagewise open covers.
The two equivalences of germs identify their span with the
constant endpoint span $Y\leftarrow P\to L$. The homotopy
$H_t$ and its initial-point path identify the associated cone to
$Z$ with the evaluation cone in the statement: they interpolate
between the original path $\gamma$ and the reversed deformation
of its endpoint, while keeping that endpoint fixed. Thus the
canonical map in the statement becomes an equivalence between
constant prospaces. The constant embedding of spaces into
prospaces is fully faithful by its mapping-space formula, so
the original map is a weak equivalence of spaces.
\end{proof}

The comparison with Quinn's precise model also has a specified map.
In \cite[\S2.1, pp.~451--452]{Quinn} he uses the controlled
mapping-cylinder topology. From the quotient mapping cylinder to
his cylinder there is the continuous identity on
$Y\amalg(P\times(0,1])$. Continuity follows on the positive
part and on the generating inverse images of open subsets of
$Y\times[0,1]$ under the projection $(\gamma,t)\mapsto
(\gamma(0),t)$. Apply this identity to both cylinders of the
endpoint span. Cover each resulting double cylinder by its two
endpoint neighborhoods. Their common positive part is
$P\times(a,b)$, on which the comparison is the identity.
Each endpoint neighborhood contracts radially to its endpoint
space, and the comparison commutes with these contractions and
is the identity there. It therefore induces weak equivalences
on both open pieces and their overlap. The open-cover theorem
\cite[Theorem~1.1]{DuggerIsaksen} proves that the comparison of the double
cylinders is a weak equivalence. This identifies the weak
homotopy types being used together with the endpoint span.

\begin{example}[A homotopically stratified pair without a conical collar]
\label{ex:quinn-no-conical-collar}
Quinn's example makes the geometric scope precise
\cite[\S2.1, example on p.~452]{Quinn}.
Let $Z$ be the metric one-point union of intervals of lengths
$1/k$, and let $Y$ be their common endpoint. The distance is
$|s-t|$ on one arm and $s+t$ on distinct arms. This space is compact:
a sequence has either a subsequence in finitely many compact arms
or a subsequence whose arm lengths tend to zero, which converges to
$Y$. The radial contraction
$h((k,s),t)=(k,(1-t)s)$ gives the displayed deformation. Every
neighborhood of $Y$ contains the free endpoints of all
sufficiently short intervals. Such an endpoint cannot be an
interior positive-radius point of a cone chart: a radial segment
through such a point would give an embedded open interval
through the endpoint, which its one-sided local topology forbids.
For a closed truncated cone chart the free endpoints would have
to lie at the outer radius, which is incompatible with their
convergence to the vertex and continuity of radius. Hence this
tame pair has no cone neighborhood. A mapping-cylinder
neighborhood over the one-point space $Y$ also has a positive
radial product and a continuous radius with zero set $Y$; the
same endpoint argument excludes it. The calculation of its
homotopy link and the proved endpoint pushout remain valid.

Initial evaluation $\operatorname{holink}(Z,Y)\to Y$ is a
Hurewicz fibration: its target is a point, and any lifting problem
is solved by keeping the given initial lift constant in the
homotopy parameter. Together with the radial contraction, this
verifies Quinn's two-stratum homotopical-stratification hypotheses.
The upper stratum is used in Quinn's general topological-stratum
range of Definition~3.1, p.~469 \cite{Quinn}.
\end{example}
\sourcecredit{\citet[\S2.1, pp.~451--452]{Quinn}; \citet[Theorem~1.1]{DuggerIsaksen}.}

\paragraph{The relative comparison for finite bands.}
Let $X$ be a metric space with a finite stratification $(S_i)_{i\in I}$.
Use the frontier order: $\overline{S_i}\subset\bigcup_{k\leq i}S_k$,
and require every lower union to be closed. The homotopically stratified
hypothesis is Quinn's pairwise hypothesis: for $i<j$, the lower
stratum is forward tame in $S_i\cup S_j$ and the initial evaluation
of its holink is a fibration. No manifold hypothesis is used here.
For any label set $B$ put $X_B^*=\bigcup_{i\in B}S_i$.
For each $i$ define the open lower-frontier complement
\[
 O_i=X\setminus\bigcup_{k<i}S_k.
\]
The stratum $S_i$ is closed in $O_i$. An individual neighborhood
representative is an open subset $U_i$ of $O_i$ containing $S_i$;
it is also open in $X$. Refinement means $U'_i\subset U_i$ and
the transition map of spaces is the inclusion $U'_i\to U_i$.

Let $J,L\subset I$ be convex bands with $J\prec L$: each $j\in J$
is at most some $\ell\in L$, and each $\ell\in L$ is at least
some $j\in J$. Put
\[
 Y=X_J^*,\qquad L_0=X_L^*,\qquad Z=Y\cup L_0.
\]
Using simultaneous choices $(U_j)_{j\in J}$, define the prospace
and its transition maps explicitly by
\[
 V_J^L=
 \left\{\left(\bigcup_{j\in J}U_j\right)\cap L_0\right\}_{(U_j)},
 \qquad
 \left(\bigcup_jU'_j\right)\cap L_0
 \lhook\joinrel\longrightarrow
 \left(\bigcup_jU_j\right)\cap L_0.
\]
Thus only the $J$-neighborhood factors occur in this relative
prospace; the restriction to $L_0$ is an actual subspace restriction.

\begin{corollary}[Relative paths between finite bands]
\label{cor:finite-band-paths}
For the finite metric homotopically stratified space and dominated
convex bands just specified, there is an equivalence of prospaces
\[
 V_J^L\simeq\operatorname{const}
 \{\gamma:[0,1]\to Z:\gamma(0)\in Y,\ 
                         \gamma((0,1])\subset L_0\}.
\]
Its comparison to $L_0$ is terminal evaluation, and its comparison
to $Y$ is initial evaluation with the endpoint homotopy of
Proposition~\ref{prop-tame-germ}. All paths satisfying the displayed
condition are retained, including constant paths on $Y\cap L_0$.
\end{corollary}
\sourcecredit{\citet{Quinn}. Quinn Definition 2.1 p.~451; Proposition 2.9(3) p.~460 and proof pp.~461--463; Definition 3.1 p.~469; Lemma 3.3 pp.~469--471 (corrected relative parameters p.~470). Hughes Lemma 5.2 author pp.~6--7. May-Sigurdsson 239-page author manuscript: Definition 1.1.1 and Proposition 1.1.2 pp.~8--10, Lemma 5.2.4 and Definition 5.2.5 pp.~64--65, Lemma 8.1.3 p.~103, Proposition 8.2.1(ii) pp.~104--105. Clapp Proposition~1.3 is the attribution in May--Sigurdsson Proposition~8.2.1(ii), author pp.~104--105; the manuscript bibliography identifies the original on author p.~231.}

\begin{proof}
We first verify the hypotheses of Theorem~\ref{bv:c4:whole-strata} on $Z$.
Choose a linear extension $i_1,\ldots,i_r$ of the finite poset $I$.
Each initial segment is a lower set, so
$F_a=\bigcup_{b\leq a}S_{i_b}$ is closed in $X$.
The filtration $Z_a=Z\cap F_a$ has closed skeleta in $Z$ and
successive differences either $S_{i_a}$ or the empty set.
For a retained comparable pair its two-stratum subspace, its
deformation and its holink evaluation are precisely the original
ones. For an incomparable pair, each stratum is closed in the union
by the frontier condition, and hence is also open there. The lower
one has its identity deformation on itself as an open neighborhood;
the holink is empty, whose map to that stratum is a fibration.
These are all the pairs required by Quinn's Definition~3.1.
Deleting empty filtration levels therefore makes $Z$ a metric
homotopically stratified space, even when $J\cup L$ is not convex.

Moreover $J$ is lower inside $J\cup L$. Indeed, if
$\ell\in L$, $\ell\leq j\in J$, domination supplies
$j_0\in J$ with $j_0\leq\ell$; convexity applied to
$j_0\leq\ell\leq j$ gives $\ell\in J$.
Consequently
\[
 Y=Z\cap\bigcup_{k\in\downarrow J}S_k
\]
is closed in $Z$. It is a union of entire retained strata, so
Theorem~\ref{bv:c4:whole-strata} supplies one neighborhood deformation
to $Y$ which starts at the inclusion, fixes $Y$, and remains in each
starting stratum until the final time. In particular it preserves $L_0$
before the final time and fixes $Y\cap L_0$ throughout. This is
the deformation required in Proposition~\ref{prop-tame-germ}.

The following explicit reindexing identifies the germ to which that
proposition applies. Send a tuple $(U_j)$ to
\[
 W_{(U_j)}=Z\cap\bigcup_{j\in J}U_j.
\]
It is an open neighborhood of $Y$ in $Z$ and respects every
refinement inclusion. Conversely, for an open $W\subset Z$ with
$Y\subset W$, choose an open $G\subset X$ with $G\cap Z=W$.
Then $G$ contains $Y$, and $U_j=G\cap O_j$ is an admissible
individual neighborhood with $W_{(U_j)}\subset W$.
All tuples whose union restricts inside a fixed $W$ form a nonempty
cofiltered poset: coordinatewise intersections refine every finite
set of tuples and stay inside $W$. This proves cofinality in the
shrinking-neighborhood direction, including the direction of all
structure maps. After restriction to $L_0$ it gives
\[
 V_J^L\simeq\{W\cap L_0\}_{W\supset Y\text{ open in }Z}.
\]
Proposition~\ref{prop-tame-germ} now supplies
\[
 V_J^L\simeq\operatorname{const}
 \{\gamma:[0,1]\to Z:\gamma(0)\in Y,
                         \gamma((0,1])\subset L_0\}.
\]
The comparison to $L_0$ is terminal evaluation; the comparison to
$Y$ uses initial evaluation and the same endpoint homotopy as in
that proposition. For disjoint bands this path space is the strict
holink. For $J=L$ it is the full path space of $Y$, and endpoint
evaluation is a homotopy equivalence with inverse the constant-path
map: the homotopy is $\gamma(u)\mapsto\gamma((1-s)u+s)$.
The empty-band case is the empty prospace and satisfies the same
formula. This establishes the relative statement with constant
paths retained when the bands overlap.
\end{proof}
\space
\section{Directed assembly of exit paths}
\subsection{Assembly with specified cone collars}
We now fix a conically smooth stratified space with a finite poset of
labels and the following recursive geometric presentation. At a minimal
label let $A$ be its stratum. The remainder is a stratified space $W$
with a distinguished collared face $H$, together with a proper conically
smooth fiber bundle $q:H\to A$. The given identification of $X$ is
the attachment of the fiberwise cone cylinder of $q$ to $W$ along
its positive boundary $H$. Positive radial levels have the product
stratification. The cone identification is an actual stratified conical
chart on an open neighborhood of $A$.

Both $H$ and $W$ have the same kind of presentation on fewer labels.
An outer face created by an earlier cut is ignored in the remaining
stratification. The finitely many collars commute, and all later
attachments and bundle projections preserve them. An old face in a
link is the inverse image of the corresponding old face in its base.
These are specified data of the presentation, including its maps.
One-label pieces are unstratified manifolds with their ignored faces.

\begin{proposition}[Reconstruction from recursive collars]
\label{prop-recursive-exits}
Start with $E(\varnothing)=\varnothing$ and
$E(M)=\operatorname{Sing}(M)$ on a one-label piece. For each of
the specified cuts define, in $\operatorname{Cat}_{\infty}$,
\[
 E(X)=\operatorname{Sing}(A)
 \coprod_{E(H)\times\{0\}}
       (E(H)\times[1])
 \coprod_{E(H)\times\{1\}} E(W).
\]
The first attaching functor is induced by $q$, and the second by
the positive collar inclusion. This construction has a natural
equivalence $E(X)\simeq\Ex(X)$ for maps preserving the specified
bundle and collar diagrams. Its groupoid completion maps by a weak
equivalence to $\operatorname{Sing}(X)$.
\end{proposition}
\sourcecredit{\citet[Lemma~2.13, p.~11]{Volpe}; \citet[Theorem~A.7.1, p.~1436]{LurieHA}; \citet[Theorem~1.1]{DuggerIsaksen}.}

\begin{proof}
First verify the effect of deleting ignored faces. In a collar
coordinate $u\in[0,1)$ choose an increasing function
$f:[0,1)\to(0,1)$ with $f(u)\ge u$ and $f(u)=u$ for
$u\ge2/3$. For example, take $f(u)=1/3+u/2$ on
$[0,2/3]$ and $f(u)=u$ afterwards. Interpolation
$(1-t)u+tf(u)$ moves the face into the interior and is the identity
near the far end of the collar. It therefore extends by the identity
outside the collar. Apply these shifts to the finitely many commuting
collars. Their product gives a map into the interior and homotopies
of its two composites to the respective identities. Each point stays
in its remaining stratum, since the deleted faces were ignored as
strata.

These homotopies induce equivalences of exit categories. Indeed an
unstratified interval factor contributes its singular groupoid, and
the defining stratified singular construction commutes with products.
Both parameter endpoints are consequently equivalent in that factor.
For a link bundle, deletion of old faces is the actual base change
$H^{\circ}=H\times_A A^{\circ}$ by the stipulated inverse-image
condition on faces. Thus $H^{\circ}\to A^{\circ}$ remains proper.
This verifies the properness required at the next cone calculation.
The collar homotopy also identifies the old face inclusion with the
positive-radius inclusion, specifying the attaching functor used below.

At the current cut choose two open subsets of $X$: a slightly
extended cone neighborhood $V_A$, and an enlarged complement
$V_W$. Their overlap is the specified product
$H^{\circ}\times(a,b)$ in a positive radial interval. The second
open retracts onto the interior of $W$, preserving strata, and the
preceding shifts identify its exit category with $\Ex(W)$.
The overlap similarly has exit category $\Ex(H)$.

Volpe's fiberwise cone formula gives the exact pushout
\[
 \Ex(V_A)\simeq
 \Ex(A)\coprod_{\Ex(H)\times\{0\}}
                 (\Ex(H)\times[1])
\]
\cite[Lemma~2.13, p.~11]{Volpe}. Its assumptions hold here:
$q$ is a proper conically smooth fiber bundle, and the given
chart has the fiberwise cone stratification. The positive-radius
overlap corresponds to endpoint $1$. Lurie's exit-path
Seifert--van Kampen theorem applies to the actual open cover
$X=V_A\cup V_W$ and identifies
\[
 \Ex(X)\simeq
 \Ex(V_A)\coprod_{\Ex(V_A\cap V_W)}\Ex(V_W)
 \quad\text{\cite[Theorem~A.7.1, p.~1436]{LurieHA}}.
\]
Substitution gives precisely the displayed directed-cylinder
assembly with the actual exit categories of the three pieces.
For the canonical tubular construction the corresponding source
is \cite[Corollary~2.17, p.~12]{Volpe}, where the link and cone
carry the stratification induced by the tubular embedding. Our
specified chart supplies that identification; no change of
stratification is implicit in this substitution.

If $H$ is empty, the assembly is a disjoint union, just as the
cut space is. For one label, exit paths are the ordinary singular
groupoid. Induction on the number of labels now proves
$E(X)\simeq\Ex(X)$. The comparison is induced at each step
by the given bundle, the actual open inclusions and the collar
homotopies, hence is natural for their compatible diagrams.

Finally, groupoid completion is left adjoint to the inclusion of
spaces in infinity-categories and preserves these pushouts. The
completion of $E(H)\times[1]$ is the completion of $E(H)$:
mapping it into a groupoid replaces $[1]$ by its contractible
groupoid completion. By induction the resulting pushout is
\[
 \operatorname{Sing}(A)
 \mathop{\coprod}\limits^h_{\operatorname{Sing}(H)}
 \operatorname{Sing}(W).
\]
Radial contraction identifies the underlying cone neighborhood
with $A$ up to homotopy; the overlap and enlarged complement
were identified with $H$ and $W$. Therefore the two-open-cover
homotopy pushout theorem \cite[Theorem~1.1]{DuggerIsaksen} identifies this
last pushout, with its specified maps, with
$\operatorname{Sing}(X)$.
\end{proof}

\subsection{The complete flag nerve and its attaching functor}
\begin{lemma}[The nerve of a graded internal category]
\label{lem:graded-complete-nerve}
Let $\mathcal C$ be an internal category in topological spaces,
graded by a finite poset $I$. Suppose its object and arrow spaces are
$\coprod_i\Sigma_i$ and $\coprod_{i\leq j}\Sigma_{ij}$, respectively,
with $\Sigma_{ii}=\Sigma_i$ consisting precisely of the identities.
Assume every strict source map
$\Sigma_{ij}\to\Sigma_i$ is a Hurewicz fibration.
Then its ordinary nerve, regarded in the infinity-category of spaces,
is a complete Segal object. A Reedy fibrant replacement represents
the same complete Segal object. The raw nerve of the identity-only
category on $S^1$ fails the first Reedy matching fibration condition.
\end{lemma}
\sourcecredit{\citet[\S4.1, \S5.7 and \S6, preprint pp.~11 and~13--14]{RezkCSS}.}

\begin{proof}
For any string of labels the corresponding summand of the degree
$n$ nerve is the iterated pullback of its $n$ arrow spaces over the
intermediate object spaces. When we adjoin the last arrow, this
pullback is along its source map. That source map is a Hurewicz
fibration, including when it is an identity. Pullbacks of Hurewicz
fibrations compute homotopy pullbacks; induction therefore identifies
each ordinary string space with its derived string space. Coproducts
over the label strings preserve this identification, because the
label sets are discrete. The Segal comparison is thus an equivalence
in every degree.
This argument also applies without compact generation: degreewise
singular complexes preserve ordinary pullbacks and take a Hurewicz
fibration to a Kan fibration. Thus the same ordinary string spaces
compute the pullbacks in the infinity-category of spaces. Equivalently,
the usual path-model comparison uses compact-open path spaces on
\([0,1]\); evaluation and the lifting homotopies are continuous since
that interval is locally compact Hausdorff.

The grading gives a map of Segal objects to the ordinary nerve of
$I$. An equivalence has an inverse in the homotopy category, so its
image in $I$ has an inverse. Antisymmetry forces its two labels to
coincide. The degree-one space over such an equal pair consists
exactly of the identities, and every one of those is an equivalence.
Consequently its equivalence space is
$\coprod_i\Sigma_i$, and the degeneracy from degree zero is the
identity on that space. This is the completeness test of
\cite[\S4.1, \S5.7 and \S6, preprint pp.~11 and~13--14]{RezkCSS}.
The grading also prevents any path in the arrow space from joining
a strict-label component to an identity component.

A Reedy fibrant replacement is a degreewise weak equivalence.
Derived pullbacks and the just identified equivalence space are
invariant under this equivalence of simplicial objects, so it
preserves both tests. For the last assertion the raw nerve is the
constant simplicial space $S^1$. Its first matching map is
$S^1\to S^1\times S^1$, $z\mapsto(z,z)$. The path
$(1,e^{it})$, for $0\leq t\leq1$, starts at its value on $1$
and has no lift through this map at any $t>0$.
The required homotopy-lifting property therefore fails.
\end{proof}

Fix object spaces $\Sigma_i$ and, for $i<j$, incoming face spaces
$\Sigma_{ij}\subset\Sigma_j$ with source maps
$s_{ij}:\Sigma_{ij}\to\Sigma_i$. An element $z\in\Sigma_{ij}$
is an arrow from $s_{ij}(z)$ to $z$. The identities at label $i$
are the points of $\Sigma_i$. The specified identities
\begin{equation}\label{eq:flag-composition-data}
 s_{jk}^{-1}(\Sigma_{ij})=\Sigma_{ik}\cap\Sigma_{jk},
 \qquad s_{ik}=s_{ij}s_{jk}\quad\text{on that intersection}
\end{equation}
are imposed for every $i<j<k$, and incomparable incoming faces
are disjoint. The source maps are fibrations, so that the strict
fiber products of strings compute their homotopy fiber products.

The two identities have exact roles. A composable pair ending at
$z\in\Sigma_{jk}$ exists precisely when $s_{jk}(z)\in\Sigma_{ij}$.
The first identity then makes $z$ an arrow in $\Sigma_{ik}$,
and the second gives its required source. Define their composite
to be that arrow $z$. For three arrows both composite operations
keep the final point, and the repeated source identities give the
same initial point; thus composition is associative. The identities
are its units. These constructions give a topological category.
Keeping only the first equality would not suffice: with all three
faces equal to a two-point set, two identity source maps and a
third transposition violate the source identity for a composable
pair.

Let $C$ be the infinity-category specified by its nerve regarded
as a simplicial space. Its degree $k$ consists of all strings of
$k$ composable arrows, including identities. The fibration
condition on sources makes the usual nerve fiber products
homotopy fiber products; these are the Segal equivalences.
An equivalence must map to an identity in the label poset, so
the equivalence part of degree one is exactly the disjoint union
of the identity spaces $\Sigma_i$. The degeneracy from degree
zero to this space is the identity, which is the completeness
condition. In particular the paths in each $\Sigma_i$ remain
present as paths in the object space and the associated
equivalences in $C$.

The compatibility required with a recursive cone presentation is
an identification, at each minimal label $i$, of the link's flag
strings with the strings beginning with one strict arrow out of
$\Sigma_i$. This identification includes source, target,
composition and all previously retained faces, and is part of
the recursive presentation. The following proof gives the exact
categorical comparison supplied by these data.

\begin{proposition}[Flag presentation]
\label{prop-exit-flags}
For the specified recursive cone and flag presentation, its
complete flag nerve has a natural equivalence
$C\simeq E(X)\simeq\Ex(X)$. At a cut the comparison identifies
the source map of a crossing flag with the cone-bundle functor,
and its target map with the positive collar functor.
\end{proposition}
\sourcecredit{\citet[Corollary~2.1.2.2, p.~61]{LurieHTT}.}

\begin{proof}
At a minimal label write $A$ for the groupoid of its object
space and $D$ for the full category on the other labels. There
are no arrows from $D$ to $A$. Let $M$ be the full category
of arrows of $C$ with source in $A$ and target in $D$, with
its source and target functors $q:M\to A$ and $p:M\to D$.
For a fixed $a\in A$, its fiber is
\[
 M^a=C_{a/}\times_C D\longrightarrow D.
\]
This is the representable left fibration, restricted to $D$,
classifying $d\mapsto\Map_C(a,d)$; the left-fibration assertion
is Joyal's result in \cite[Corollary~2.1.2.2, p.~61]{LurieHTT}.
An arrow in $M^a$ above $d\to d'$ is composition with that
arrow, with its coherent choices. Changing $a$ along an
equivalence in $A$ transports the crossing arrow by
precomposition with the inverse equivalence. This describes
$M$ with both of its functors, including its source variance.

In terms of strings, a simplex of $M$ above
$d_0\to\cdots\to d_k$ consists of its crossing arrow to
$d_0$ and its variable source in $A$. Its later crossing
arrows are supplied by composition. The Segal identities just
proved identify this description with the homotopy pullback
of crossing arrows and target strings. The stipulated link
identification therefore gives an equivalence
$E(H)\simeq M$ that intertwines the bundle map with $q$ and
the positive collar map with $p$.

We verify the required pushout without discarding its crossing
arrows. For any infinity-category $V$ and fixed functors
$F:A\to V$, $G:D\to V$, the space of extensions to $C$ is
the space of coherent arrows
\begin{equation}\label{eq:flag-extension-space}
 Fq\Longrightarrow Gp
 \quad\text{in }\Fun(M,V).
\end{equation}
Here is the full description of this equivalence. With a fixed
source $a$, an extension gives a functor over $V$
\[
 M^a\longrightarrow V_{F(a)/}
\]
above the prescribed functor $Gp:M^a\to V$. A simplex in
$M^a$ is, by definition of the undercategory, exactly a
simplex of $C$ whose first vertex is $a$ and whose remaining
vertices lie in $D$; a simplex of the displayed functor is
exactly the image of that simplex with its first vertex
$F(a)$. Thus this description supplies all mixed simplices
with one initial $A$ vertex, all their faces and degeneracies.

Every other mixed simplex has an initial string of vertices
in $A$, followed by a string in $D$, because no arrow returns
from $D$ to $A$. The arrows in the initial string are
equivalences. Composition with such an equivalence induces
an equivalence of the corresponding representable left
fibrations. Its lift space, with the transported crossing
arrow specified, is contractible. Hence the mixed simplex
is determined by the preceding one-source construction and
the coherent transport of $a$. Taking that transport over
the entire groupoid $A$ gives precisely
\eqref{eq:flag-extension-space}. This assertion applies with
every parameter simplex of functors as well, so it identifies
the full extension space and its homotopies. Equivalently,
it is the natural map of the crossing bimodule
$(a,d)\mapsto\Map_C(a,d)$ to
$(a,d)\mapsto\Map_V(F(a),G(d))$; its naturality is exactly
composition and transport on the two sides. This is the
usual collage universal property, here verified for the
particular complete flag nerve.

A map from
\[
 A\coprod_{M\times\{0\}}(M\times[1])
  \coprod_{M\times\{1\}}D
\]
to $V$ with restrictions $F,G$ is exactly the same coherent
natural transformation \eqref{eq:flag-extension-space}, by
the defining universal property of the cylinder pushout.
The comparison to $C$ is therefore an equivalence. Substitute
$M\simeq E(H)$ with its two identified attaching maps, and
apply induction to $D$ and to the link. This gives the
assembly of Proposition~\ref{prop-recursive-exits} and its
claimed equivalence with the exit category.
\end{proof}

\paragraph{Formal truncation of the specified exodromy comparison.}
Fix the exodromy equivalence
\[
 \Phi:\operatorname{Cons}(X;\mathcal S)
   \xrightarrow{\ \simeq\ }\Fun(\Ex(X),\mathcal S)
\]
together with its specified identifications
$\operatorname{ev}_x\Phi\simeq x^*$ for every point $x$.
Here $\operatorname{Cons}$ consists of sheaves whose restriction
to each stratum is locally constant, and $\Ex(X)$ has the
points of $X$ as its objects.
\begin{lemma}[Truncation of the specified comparison]
\label{lem:formal-exodromy-truncation}
For each integer \(n\geq0\), the given functor \(\Phi\) restricts
and factors by the canonical equivalences
\[
 \operatorname{Cons}_{\leq n}(X)
 \simeq\Fun(\Ex(X),\mathcal S_{\leq n})
 \simeq\Fun(h_{n+1}\Ex(X),\mathcal S_{\leq n}).
\]
The first comparison identifies stalks with evaluations, and the
second is inverse to precomposition with
\(\Ex(X)\to h_{n+1}\Ex(X)\).
\end{lemma}
\sourcecredit{\citet[Proposition~5.5.6.28, p.~500]{LurieHTT}.}

\begin{proof}
The inverse-image functors for stratum inclusions, open
inclusions and the map to a point are left exact and preserve
colimits. Consequently they commute with $\tau_{\le n}$
\cite[Proposition~5.5.6.28, p.~500]{LurieHTT}. On an open subset of
a stratum where $F$ is constant with value $K$, the restriction
of $\tau_{\le n}F$ is therefore constant with value
$\tau_{\le n}K$. Hence $\tau_{\le n}F$ is constructible.
Stalk functors commute with the same truncation, so the
truncation unit $F\to\tau_{\le n}F$ is carried under $\Phi$
to a natural transformation whose component at $x$ is
$F_x\to\tau_{\le n}F_x$. For $\Phi(F)$ with $n$-type values
all these components are equivalences; pointwise detection
in the functor category and the conservativity of $\Phi$
make the unit an equivalence. Conversely, an $n$-truncated
$F$ has $n$-truncated stalks, because the stalk functors are
left exact \cite[Proposition~5.5.6.16, p.~496]{LurieHTT}. Thus $\Phi$
restricts to an equivalence
\[
 \operatorname{Cons}_{\le n}(X)
 \simeq\Fun(\Ex(X),\mathcal S_{\le n}).
\]
All mapping spaces in $\mathcal S_{\le n}$ are $n$-truncated.
The universal property of the homotopy $(n+1)$-category
therefore identifies precomposition along
$\Ex(X)\to h_{n+1}\Ex(X)$ with an equivalence
\[
 \Fun(h_{n+1}\Ex(X),\mathcal S_{\le n})
 \xrightarrow{\ \simeq\ }
 \Fun(\Ex(X),\mathcal S_{\le n})
\]
\cite[Propositions~2.3.4.12(4) and~2.3.4.18]{LurieHTT}.
\end{proof}
The following corollary supplies an explicit geometric range in which
this specified comparison is Lurie's.

\begin{corollary}[Truncation in Lurie's exodromy range]
\label{cor-truncated-exits}
Let $X$ be paracompact and locally of singular shape with a
conical stratification whose poset satisfies the ascending
chain condition. For every $n\ge0$, Lurie's exodromy
equivalence restricts to the equivalences
\[
 \operatorname{Cons}_{\le n}(X)
 \simeq\Fun(\Ex(X),\mathcal S_{\le n})
 \simeq\Fun(h_{n+1}\Ex(X),\mathcal S_{\le n}).
\]
The first comparison identifies stalks with evaluations.
For a space in this range with the specified recursive
presentation, $\Ex(X)$ in this formula is the assembly
$E(X)$ proved above.
\end{corollary}
\sourcecredit{\citet[Theorem~A.9.3,
p.~1457]{LurieHA}; \citet[Proposition~2.3.4.18]{LurieHTT}.}

\begin{proof}
The exodromy equivalence is \cite[Theorem~A.9.3,
p.~1457]{LurieHA}; compatibility with pullback to a stratum
and then to a point is provided by its construction and
\cite[Lemma~A.9.9 and Proposition~A.9.16]{LurieHA}.
An $n$-type-valued functor goes to an $n$-truncated sheaf
by \cite[Remark~A.9.7, p.~1458]{LurieHA}. Conversely an
$n$-truncated constructible sheaf has $n$-truncated stalks,
so its corresponding functor has all evaluations in
$\mathcal S_{\le n}$. This proves the first restriction
as an equivalence of full subcategories.

For $K,L\in\mathcal S_{\le n}$, the space
$\Map(K,L)$ is $n$-truncated. Thus $\mathcal S_{\le n}$
is equivalent to an $(n+1)$-category by
\cite[Proposition~2.3.4.18]{LurieHTT}. The universal property
of $h_{n+1}$ identifies precomposition with
$\Ex(X)\to h_{n+1}\Ex(X)$ as an equivalence of functor
categories \cite[Proposition~2.3.4.12(4), pp.~110--111]{LurieHTT}.
The last assertion is substitution along the proved
equivalence $E(X)\simeq\Ex(X)$.
\end{proof}

Treumann's category-valued comparison is the earlier source for the groupoid-coefficient case. His geometric range
is the finite-dimensional, paracompact Hausdorff topological
stratification of Definition~3.1, with recursively compact conical
links. Write \(\mathcal T\) for this stratification. His actual
functor and its value on an open set are
\[
\begin{aligned}
 \mathcal N:\operatorname{2Fun}(\operatorname{EP}_{\leq2}(X),
                              \mathbf{Cat})
       &\longrightarrow\operatorname{St}_{\mathcal T}(X),\\
 \mathcal N(F)(U)=
   &\operatorname*{2lim}_{\operatorname{EP}_{\leq2}(U)}F|_U.
\end{aligned}
\]
Here \(\operatorname{EP}_{\leq2}\) uses his tame homotopies,
and \(\operatorname{2Fun}\) means his exit 2-monodromy category.
Theorem~7.13 proves that restriction to a covering family closed
under finite intersections is an equivalence on these categories;
Theorem~7.14 identifies \(\mathcal N\) with constructible stacks
\cite[Definition~3.1, pp.~8--9; Definition~6.6 and
Theorem~6.10, pp.~24--25; Theorems~7.13--7.14,
pp.~28--29; Definition~A.4, p.~30]{TreumannStacks}.

This functor has the precise groupoid-coefficient restriction needed
here. Its cone calculation identifies the stalk
\(\mathcal N(F)_x\) with \(F(x)\): the germ of a conical chart has
the cone point as an initial object up to equivalence, and the
Euclidean factor is removed by its homotopy axiom
\cite[Proposition~6.9, pp.~24--25; Theorems~7.6--7.7,
p.~27]{TreumannStacks}. A 2-limit of groupoids is a groupoid.
Conversely, a stack with groupoid stalks has groupoid values:
an arrow has an inverse near every point, and the unique local
inverses glue by the sheaf condition on morphisms. Thus
\(\mathcal N\) restricts to groupoid-valued functors and
constructible stacks of groupoids. The ordinary nerve and
fundamental groupoid give mutually inverse equivalences between
groupoids up to equivalence and 1-types: their units and counits
induce isomorphisms on \(\pi_0\) and \(\pi_1\), and the spaces
in question have no higher homotopy groups. This equivalence
preserves limits. Applied on each open set, it therefore identifies
the stack descent comparison with sheaf descent. It also preserves
restrictions and constant objects, hence constructibility, and gives
the explicit coefficient comparison
\[
 \operatorname{2Fun}(\operatorname{EP}_{\leq2}(X),\mathbf{Gpd})
   \xrightarrow{\ \mathcal N\ }
 \operatorname{St}_{\mathcal T}(X;\mathbf{Gpd})
   \xrightarrow{\ N_{\mathrm{gpd}}\ }
 \operatorname{Cons}_{\leq1}(X).
\]
Composing this equivalence with the specified \(\Phi\) of
Lemma~\ref{lem:formal-exodromy-truncation} gives its comparison
with the \(n=1\) formula there, on objects, morphisms and stalks.

Porta and Teyssier's coefficient theorem concerns
hyperconstructible hypersheaves on conically stratified
spaces with locally weakly contractible strata, with
presentable coefficients that are stable or compactly
assembled \cite[Theorem~2]{PT}. Their comparison is
functorial for arbitrary stratified maps. To obtain its truncated
form, apply their theorem with $\mathcal S$, which is compactly
generated by the point, and restrict to functors with $n$-type
evaluations. The resulting hypersheaf is $n$-truncated: its map
to its $n$-truncation is an equivalence on every stalk, and both
objects are hypercomplete. Conversely a sheaf of $n$-types is
hypercomplete, and a constant sheaf with $n$-type value is already
$n$-truncated and hypercomplete. Therefore local hyperconstancy
and local constancy agree in this truncation range. This proves
the corresponding truncated formulation within their stated
geometric range as well.
\space
\begin{example}[The two-stratum sphere]\label{ex-sphere-exits}
Stratify $S^2$ by a point $p$ and its complement. A disk about
$p$ is a cone on $S^1$ and the open complement is contractible.
Proposition~\ref{prop-recursive-exits} therefore gives the
categorical directed-cylinder pushout with endpoints points
and link $S^1$. Define a category $C$ enriched in spaces by
\[
 \operatorname{Ob}(C)=\{a,b\},\qquad
 \Map_C(a,b)=S^1,\quad \Map_C(b,a)=\varnothing,
 \quad\Map_C(a,a)=\Map_C(b,b)=*.
\]
Only identities compose with a nonidentity arrow, so these
formulas specify every composition. A functor from its
complete nerve to $V$, with endpoint values $v,w$, amounts
to a map $S^1\to\Map_V(v,w)$. The same is true of a map from
the directed-cylinder pushout to $V$ with these endpoints:
it is a coherent natural transformation between the two
constant $S^1$-diagrams. This holds with arbitrary parameters,
so the two categories are equivalent by their universal
properties. This proves the claimed mapping-space calculation
with its comparison to $\Ex(S^2)$.

The functor $C\to h_1C$ takes $S^1$ to its set of components,
so exactly one crossing arrow remains. The functor
$C\to h_2C$ takes that space to its fundamental groupoid,
whose automorphism group at a crossing arrow is $\mathbb Z$.
Groupoid completion of the directed-cylinder diagram instead
replaces the directed interval by a point and gives
$*\coprod^h_{S^1}*\simeq S^2$. Thus these are three explicitly
specified operations on the same category. The sphere
calculation is discussed by Michel Hua in
\cite[\S74, unnumbered sphere example, pp.~375--376]{IS_Hua},
with the model qualifications stated there.

For a discrete abelian group $A$, choose open disks $D,E$
covering $S^2$ whose intersection is an annulus. Banded gerbes
are classified by $H^2(-;A)$, and torsors by $H^1(-;A)$
\cite[Theorem~2.7]{Gerbes}. Both disks have vanishing positive
cohomology, so every gerbe is neutral on them. Two
neutralizations differ on $D\cap E$ by an $A$-torsor:
tensoring with that torsor is the band-preserving equivalence
between the two trivial gerbes \cite[Remark~3.1]{Gerbes}.
Conversely such an equivalence glues the trivial gerbes by
stack descent. The inverse equivalence gives the reversed
overlap and its unit and counit give the repeated-index
cocycle data. Changing a disk neutralization tensors the
overlap torsor by a restriction of a disk torsor, all of
which are trivial. Consequently the isomorphism classes are
\[
 H^1(D\cap E;A)=\operatorname{Hom}(\mathbb Z,A)=A.
\]
The gluing map is the Mayer--Vietoris boundary
$H^1(D\cap E;A)\to H^2(S^2;A)$; the adjacent disk groups
vanish, so it is an isomorphism. This identifies the class
and the exact gluing map that detects it.
\end{example}
\sourcecredit{\citet[\S74, unnumbered sphere example, pp.~375--376]{IS_Hua}; \citet[Theorem~2.7]{Gerbes}.}

\space
\section{The punctured plane and its attaching functor}
Volpe gives the two-object exit category of this stratified plane in
Example~2.6, p.~9, and the corresponding attaching-map formulation in
Example~3.20, p.~21, of his preprint \cite{Volpe};
Remark~3.21 on that page states the extension of the coefficient range.
We identify the set-valued comparison with closed-open sheaf gluing
on objects and morphisms, then exhibit its explicit gerbe obstruction.
\begin{example}[The punctured-plane comparison]
\label{ex:punctured-plane-gluing}
For the stratification of $\mathbb C$ by $\{0\}$ and $\mathbb C^*$,
constructible sheaves of sets are equivalent to triples $(E,M,a)$,
where $M$ is a $\mathbb Z$-set and $a:E\to M^{\mathbb Z}$.
The exit-to-sheaf comparison sends the unique crossing arrow to this
attaching map. The exit category has contractible classifying space.
The triple with $E=\{0,1\}$ and singleton $M$, viewed as a discrete
stack, fails the local-isomorphism condition for a gerbe.
\end{example}
\sourcecredit{\citet{Volpe}; \citet[Theorem~2.7 and Remark~3.1]{Gerbes}.}

\begin{proof}
For $X=\mathbb C$, closed stratum $Y=\{0\}$ and open stratum
$U=\mathbb C^*$, fix a basepoint on the positive real axis and orient
the circle positively. A locally constant sheaf on $U$ is thereby
identified with a set $M$ equipped with an action of
$\pi_1(U)=\mathbb Z$. The restriction of this local system to a
punctured disk has sections $M^{\mathbb Z}$: transporting a section
around a positive circle fixes its value, and a fixed value extends
uniquely by path transport. The radial retractions between punctured
disks induce the identity on this group and on these fixed points.
Consequently
\[
 (i^{-1}j_*L)_0=M^{\mathbb Z}.
\]
The closed-open gluing equivalence proved above identifies a
constructible sheaf with a triple
\[
 (E,M,a),\qquad a:E\longrightarrow M^{\mathbb Z}.
\]
A morphism is exactly a function on $E$ and an equivariant function
on $M$ commuting with $a$.

This category has the following exact exit description. A cone
presentation at the origin has link $S^1$. The positive link
inclusion into $\mathbb C^*$ is a homotopy equivalence. Therefore
Proposition~\ref{prop-recursive-exits} identifies the exit category
with the left cone on the space $B\mathbb Z\simeq S^1$:
its two object representatives are $p,q$, with
\[
 \operatorname{Map}(p,p)=*,\quad
 \operatorname{Map}(q,q)\simeq\mathbb Z_{\mathrm{disc}},\quad
 \operatorname{Map}(p,q)=*,\quad
 \operatorname{Map}(q,p)=\varnothing.
\]
Equivalently it is the nerve of the ordinary category with
$\operatorname{Aut}(q)=\mathbb Z$, only the identity at $p$,
and one arrow $\alpha:p\to q$, satisfying
$g\alpha=\alpha$ for every $g\in\mathbb Z$.
Indeed the universal property of a functor out of the left cone
is a functor out of $B\mathbb Z$ together with a coherent
cone from one object; its mapping spaces are exactly the four displayed ones.
The exit-to-gluing functor sends a covariant set-valued functor $F$
to
\[
 E=F(p),\qquad M=F(q),\qquad
 a(e)=F(\alpha)(e)\in M^{\mathbb Z}.
\]
The relation $g\alpha=\alpha$ gives the indicated factorization.
Conversely a triple defines these object values and arrows, and
that same relation follows from invariance of $a(e)$. On morphisms
the naturality square for $\alpha$ is precisely the gluing square.
These two constructions are inverse. They also agree with the
stalk-evaluation comparison in
Lemma~\ref{lem:formal-exodromy-truncation} and
Corollary~\ref{cor-truncated-exits}; thus the abstract functor
category has the actual attaching map just calculated.

The object $p$ is initial, so the nerve of this category is
contractible: the unique arrows from $p$ define a natural
transformation from the constant functor at $p$ to the identity,
whose realization is a contraction. For the two-stratum sphere,
Example~\ref{ex-sphere-exits} instead gives the ordinary homotopy
category $[1]$, by applying $\pi_0$ to its crossing space $S^1$.
It again has an initial object. The groupoid completion of the
full sphere exit category was computed there as $S^2$, through
the specified span of link maps.

A general constructible groupoid stack need not be a gerbe.
For an explicit instance, take $E=\{0,1\}$, let $M=\{*\}$
with its trivial action, and use the unique attaching map.
Regard the sheaf just constructed as a stack of discrete groupoids.
The two objects in its stalk at $0$ remain nonisomorphic on every
neighborhood of $0$, so it fails the local-isomorphism condition
in the definition of a gerbe. The banded-gerbe classification
in Example~\ref{ex-sphere-exits} applies to the gerbes themselves
and gives the stated group $H^2(S^2;A)=A$
\cite[Theorem~2.7 and Remark~3.1]{Gerbes}.

\end{proof}
\space
\section{Comparison maps in the cited geometric settings}
Haine, Porta and Teyssier work with the category
$\operatorname{Cons}^{\mathrm{hyp}}_P(X)$ of hyperconstructible
hypersheaves. For their exodromic spaces, the opposite category of
atomic objects is denoted $\Pi_\infty(X,P)$, and evaluation gives
\[
 \operatorname{Cons}^{\mathrm{hyp}}_P(X)
 \simeq\Fun(\Pi_\infty(X,P),\mathcal S).
\]
Their definition requires atomic generation, closure of the
hyperconstructible subcategory under limits and colimits, and
limit preservation by the hypercomplete inverse image from the
stratifying poset. \begin{theorem}[Haine--Porta--Teyssier, coarsening]\label{known:hpt-coarsening}
Fix an exodromic stratified space $(X,R)$ and a map of posets
$R\to P$. For this coarsening, let $W_P$ be the arrows
of $\Pi_\infty(X,R)$ whose images in $P$ are identities. The
identity of the underlying space induces the functor
\[
 \Pi_\infty(X,R)[W_P^{-1}]
 \xrightarrow{\ \simeq\ }\Pi_\infty(X,P).
\]
Under exodromy, precomposition is the inclusion of the
$P$-hyperconstructible objects into the $R$-hyperconstructible
objects. This is the precise localization asserted in
\cite[Definition~0.2.1, Theorem~0.3.1(3), and Theorem~3.3.5,
pp.~2--3 and~36]{HPT}.
\end{theorem}
\sourcecredit{\citet[Definition~0.2.1, Theorem~0.3.1(3), and Theorem~3.3.5,
pp.~2--3 and~36]{HPT}.}

\begin{theorem}[Haine--Porta--Teyssier, subanalytic stratifications]\label{known:hpt-subanalytic}
The subanalytic theorem covers real analytic
manifolds with locally finite stratifications by subanalytic
subsets; its full version also treats locally closed subanalytic
subsets of a smooth real analytic space. Every such stratified space is exodromic. A locally finite
triangulation refines the given stratification, and applying the
localization identifies its exit category with the localization
of the triangulated one \cite[Theorems~0.4.2 and~5.3.9,
pp.~4 and~54]{HPT}.
\end{theorem}
\sourcecredit{\citet[Theorems~0.4.2 and~5.3.9,
pp.~4 and~54]{HPT}.}

\begin{theorem}[Tetik's depth-one object comparison]\label{known:tetik-object}
For Tetik, a linked space is a span
$M\xleftarrow{\pi}L\xrightarrow{\iota}N$ with $\pi$ a fibration
and $\iota$ a cofibration. A depth-one conically smooth space has
such a presentation with smooth manifolds, a smooth fiber bundle
and a closed embedding. Its cone chart is supplied with an open
embedding $I:L\times\mathbb R_{>0}\hookrightarrow N$ with
$I(-,1)=\iota$. Tetik constructs a simplicial comparison
\[
 R:\operatorname{EX}(M\leftarrow L\to N)
       \longrightarrow\Ex(X).
\]
On a mixed simplex $(\gamma,e)$ it is the composite of the
elongation $E_n:\Delta^n\to\Delta^n_n$, the collapse
$K_e:\Delta^n_n\to\Delta^n_e$, and the map obtained by adjoining
the collar to the initial face of $\gamma$. Theorem~5.1 proves
that this comparison is an equivalence
\cite[pp.~27--30, especially formula~(5.8)]{Tetik}.
\end{theorem}
\sourcecredit{\citet[pp.~27--30, especially formula~(5.8)]{Tetik}.}

For a fixed-poset span map, the simplicial comparison sends the
path part $\gamma$ to its image under the upper-space map;
parameters give the corresponding map of mapping spaces.
Theorem~5.1 supplies the depth-one object comparison used
here. The following explicit calculation records the scope
problem with the unrestricted full-faithfulness assertion
in \cite[Definition~6.5 and Theorem~6.14]{Tetik}.
With \(\infty\)-categories layered over the same poset as the target,
Theorem~6.14 holds, as Tetik has confirmed to us (p.~\pageref{tetikv:layered}).

Propositions~\ref{tetikv:empty} and~\ref{tetikv:nonempty} give the
exact endomorphism comparisons, including a nonempty link with
surjective projection. The specified change of indexing poset in
Section~\ref{tetikv:indexing} identifies a morphism supplied by
inverting one actual exit-equivalence.

\begin{theorem}[Waas's stratified homotopy comparison]\label{known:waas-comparison}
Waas's comparison has explicit adjoints
\[
 K\longmapsto |L(K)|_s,
 \qquad
 X\longmapsto U\operatorname{Sing}_s(X).
\]
Here $L$ is the left Kan extension of
$\Delta^n\mapsto(\Delta^n\xrightarrow{\mathrm{id}}N[n])$
from simplices, $|-|_s$ is stratified realization, and $U$ forgets
the stratifying poset of the stratified singular simplicial set.
The right-hand simplices are the stratified maps from standard
stratified simplices to $X$. These adjoints form the Quillen
equivalence of his refined categorical semi-model structure on
stratified spaces and the left Bousfield localization of the
Joyal model structure presenting layered infinity-categories,
whose endomorphisms are all invertible
\cite[Theorem~B and Theorem~4.4.4, pp.~7 and~36]{Waas}.
The two adjoints detect and preserve weak equivalences in these
specified structures. The underlying topological category is one
of the three categories fixed in his \S2.2: all topological
spaces, compactly generated spaces, or $\Delta$-generated spaces.
Thus their derived functors give the
comparison of homotopy theories asserted in that theorem.
\end{theorem}
\sourcecredit{\citet[Theorem~B and Theorem~4.4.4, pp.~7 and~36]{Waas}.}

\begin{theorem}[Fourel's Morse flow comparison]\label{known:fourel-comparison}
Fourel fixes a closed smooth manifold $X$ and a Morse function
$f$, together with a negative adapted pseudo-gradient $\xi$
satisfying Smale transversality. The adapted condition includes
Morse coordinates at every critical point in which
\[
 \xi=\sum_{i\le k}2x_i\frac{\partial}{\partial x_i}
       -\sum_{i>k}2x_i\frac{\partial}{\partial x_i}.
\]
This specifies the local Euclidean gradient hypothesis behind
the phrase ``locally trivial metric.'' Let $A$ be the critical
points with the Smale order, $\mathcal M$ the topological category
of possibly broken trajectories, and $\operatorname{Sing}_A(X)$
the exit category for the stable-manifold stratification. The
comparison constructed in \cite[Theorem~1 and \S2.5,
pp.~7 and~68--69]{Fourel} is
\[
 N_{\mathrm{hc}}\mathcal M
   \xrightarrow{\ \simeq\ }\operatorname{Sing}_A(X)
 \quad\text{over }N(A).
\]
For critical points $a,b$, its map of morphism spaces is identified,
up to the specified equivalences, by the zigzag
\[
 \mathcal M(a,b)\ \longleftarrow\
 \mathcal M^{\circ}(a,b)\ \longrightarrow\
 \operatorname{Exit}(a,b),
\]
where the left map includes unbroken trajectories and the right
map regards a parametrized trajectory as an exit path.
The comparison carries a critical point into its own stable stratum.
That stratum is contractible, so the space of paths identifying its
image with the original critical point is contractible. Transport along
these paths identifies the displayed mapping-space zigzag with the
mapping-space map of the comparison functor; this is the precise
endpoint identification in Fourel's remark following \S2.5.
Fourel's flow coherent nerve and restricted cubical singular
construction supply the compatible higher simplices; the
semi-simplicial comparison is made unital in \S8.2. The hypotheses
are stated in Definitions~2.4.5, 2.4.16 and~2.4.19,
pp.~60--61, and the final compatibility is proved in
\S8.2, pp.~155--158 \cite{Fourel}.
\end{theorem}
\sourcecredit{\citet[Theorem~1 and \S2.5,
pp.~7 and~68--69]{Fourel}.}

\space
\section{Mapping spaces of linked spaces}
\label{tetikv:section}

We use the category of linked spaces specified by Tetik
\cite[Definitions~6.3, 6.5 and~6.10]{Tetik}.
An object consists of a poset $P$ of depth at most one and a diagram
$\mathsf S:\mathbf LP\to\mathrm{Top}$.  The linking category
$\mathbf LP$ has a stratum object $m_p$ for every $p\in P$ and a link
object $l_f$ for every arrow $f:p\to q$, with arrows
$m_p\leftarrow l_f\to m_q$.  The identity-link data are
\[
 L_{\mathrm{id}_p}=M_p,\qquad
 \pi_{\mathrm{id}_p}=\iota_{\mathrm{id}_p}=\mathrm{id}_{M_p}.
\]
For every nonidentity arrow, $\pi_f:L_f\to M_p$ is a fibration and
$\iota_f:L_f\to M_q$ is a cofibration.  A morphism is a pair
\[
 (\Phi,\phi),\qquad
 \Phi:P\to Q\text{ monotone},\qquad
 \phi:\mathsf S\Rightarrow\mathsf T\circ\mathbf L\Phi.
\]
The topological morphism space is a disjoint union over $\Phi$ of the
spaces of such natural transformations.  Write $\mathsf L$ for this
topological category and
\[
 \mathcal L=N^{\mathrm{hc}}(\operatorname{Sing}\mathsf L)
\]
for its homotopy-coherent nerve, where singular complexes are taken on
morphism spaces.  This is the source category in
\cite[Theorem~6.14]{Tetik}.  Its definition introduces no
additional inversion of changes of stratifying poset.
The examples below concern the target \(\mathrm{Cat}_\infty\) of that statement. With \(\infty\)-categories layered over the
same poset as the target, so that \(\mathbf{EX}\) sends a linked space to an \(\infty\)-category layered over its poset and the
comparison runs from \(\operatorname{Map}_{\mathcal L}(S,S')\) to the space of commuting squares from \(\mathbf{EX}(S)\) to
\(\mathbf{EX}(S')\), Theorem~6.14 holds: Tetik has confirmed this form to us (private communication, 16 December 2026).\label{tetikv:layered}
The corrected statement is not yet in print.

For the finite discrete diagrams used below, the morphism spaces of
$\mathsf L$ are discrete.  Their passage to $\mathcal L$ can be
computed directly.  The full enriched subcategory on such an object
$S$ is a discrete one-object category with endomorphism monoid
$\operatorname{Hom}_{\mathsf L}(S,S)$.  Its homotopy-coherent nerve is
its ordinary nerve.  A simplex in the right mapping complex of an
ordinary nerve has a constant source face; all edges along that face
are identities, so its remaining edges are forced to be one and the
same morphism.  The mapping complex is consequently the discrete
simplicial set on the ordinary hom-set.  Full enriched inclusion
retains this mapping complex.  Thus the calculations below compute
the actual mapping spaces of $\mathcal L$.

Let $D_r$ denote the discrete category, or its nerve, on $r$ objects.
The target mapping space is
\[
 \operatorname{Map}_{\mathrm{Cat}_\infty}(C,D)
 \simeq\operatorname{Fun}(C,D)^{\simeq},
\]
as in the opening of Tetik's Section~6.2.

\begin{proposition}[The empty-link comparison]
\label{tetikv:empty}
Let $S$ be the linked space over $[1]=\{0<1\}$ with nonidentity span
\[
 \{0\}\longleftarrow\varnothing\longrightarrow\{1\}
\]
and the prescribed identity links.  There are identifications
\[
 \operatorname{Map}_{\mathcal L}(S,S)\simeq D_3,
 \qquad \mathbf{EX}(S)=D_2,
 \qquad
 \operatorname{Map}_{\mathrm{Cat}_\infty}
       (\mathbf{EX}(S),\mathbf{EX}(S))\simeq D_4.
\]
Under these identifications, the comparison induced by $\mathbf{EX}$
is the inclusion
\[
 \{(0,0),(0,1),(1,1)\}
 \lhook\joinrel\longrightarrow
 \{(0,0),(0,1),(1,0),(1,1)\}.
\]
In particular, the full-faithfulness assertion of
\cite[Theorem~6.14]{Tetik} fails for its stated category.
\end{proposition}
\sourcecredit{\citet[Theorem~6.14]{Tetik}.}

\begin{proof}
The map $\varnothing\to\{0\}$ is a Hurewicz fibration.  Indeed, an
initial lift $Z\to\varnothing$ in a homotopy-lifting problem forces
$Z=\varnothing$, and then the lift is unique.  The inclusion
$\varnothing\hookrightarrow\{1\}$ is a cofibration: every
homotopy-extension problem is solved by the constant extension of
the specified map on the point.  The identity-link conditions are
satisfied by taking both identity links to be their stratum points.
Thus this is an object of Definition~6.5.  That definition has no
nonempty-link or frontier-minimality condition, and Construction~6.11
explicitly treats an empty link.

There are exactly three monotone maps $[1]\to[1]$: the two constant
maps $c_0,c_1$ and the identity.  For each, the natural transformation
is unique.  Its components with nonempty domain are maps between
points; its other component is the unique map from the empty set to
the prescribed target.  In particular,
$\operatorname{Map}(\varnothing,\varnothing)$ is a point.  Each of
the three summands in Definition~6.3 is therefore a point, and their
disjoint union is $D_3$.  The coherent-nerve calculation above gives
the stated source mapping space.

In the degreewise construction of $\mathbf{EX}$
\cite[Definition~3.1]{Tetik}, an exit simplex requires a
map from a nonempty simplex into the link.  There are no such maps
here.  Hence only the simplices of the two stratum points remain,
giving the displayed equality $\mathbf{EX}(S)=D_2$.
For every $k$, a simplicial map $D_2\times\Delta[k]\to D_2$ is
constant on each of its two connected components.  There are exactly
four such maps, and all their higher simplices are degenerate.
Thus $\operatorname{Fun}(D_2,D_2)$ is already the discrete Kan complex
$D_4$ and taking its core changes nothing.

Construction~6.11 sends $c_0,\mathrm{id},c_1$ to the functions
$(0,0),(0,1),(1,1)$, respectively.  The fourth function
$\sigma=(1,0)$ swaps the two points.  A natural transformation between
functors into $D_2$ exists only when the functors agree objectwise,
and is then the identity.  Consequently $\sigma$ is not in the same
component as any of the three images.  The comparison fails to be
surjective on $\pi_0$, proving the assertion.
\end{proof}

This also identifies the failure in the proposed taming argument
\cite[Definition~6.20 and Lemma~6.23]{Tetik}.  There,
$\mathbf F_{01}$ in the target is the complement of the functors
landing wholly in the lower stratum and those landing wholly in the
upper stratum.  For this example it contains both the identity and
the swap.  The corresponding source summand has base map
$\Phi=\mathrm{id}_{[1]}$ and contains only the identity.  In the
proof of Lemma~6.23, a member of $\mathbf F_{01}$ is used as though
its restrictions had codomains $M'$ and $N'$, respectively.  For the
swap, the restriction on $M$ lands in $N'$ and the restriction on
$N$ lands in $M'$.  In particular the displayed map
$F|_N:N\to N'$ in the homotopy-extension square is unavailable.
The empty comma spaces do not alter this object assignment.

\subsection{An explicit change of indexing poset}
\label{tetikv:indexing}

Let $A=\{0,1\}$ be the two-element antichain, and let $T$ over $A$
have one point at each stratum and the required identity links.
The identity function on underlying sets is a monotone map
$j:A\to[1]$.  Together with the identity maps on the two stratum
points, it defines
\[
 u:T\longrightarrow S,
 \qquad \mathbf{EX}(u)=\mathrm{id}_{D_2}.
\]
This is not an equivalence in $\mathcal L$.  Every monotone map
$[1]\to A$ is constant, since its two values must be comparable in
the antichain.  Thus a map $v:S\to T$ sends both points to the same
stratum, and neither composite can be homotopic to the corresponding
identity: the relevant mapping spaces are discrete.

The transposition of $A$ defines an automorphism
$\tau:T\to T$, and $\mathbf{EX}(\tau)=\sigma$.  Let
$\mathcal A\subset\mathcal L$ be the full subcategory on $S,T$.
In the formal localization $\mathcal A[u^{-1}]$, the functor
$\mathbf{EX}|_{\mathcal A}$ extends because it sends $u$ to an
identity.  The resulting functor satisfies the exact equation
\[
 \overline{\mathbf{EX}}(u\tau u^{-1})
 =\mathrm{id}_{D_2}\,\sigma\,\mathrm{id}_{D_2}
 =\sigma.
\]
This supplies the missing swap by the specified inversion.  The
calculation concerns this particular morphism; it makes no
full-faithfulness assertion about the localization.

\subsection{A nonempty link with surjective projection}
\label{tetikv:nonempty-section}

\begin{proposition}[A seven-to-twelve comparison]
\label{tetikv:nonempty}
Let $S'$ be the linked space over $[1]$ with discrete nonidentity span
\[
 M=\{a\}\xleftarrow{\pi}L=\{\ell\}
       \xrightarrow{\iota}N=\{b,c\},
 \qquad \pi(\ell)=a,\quad\iota(\ell)=b.
\]
The projection $\pi$ is a surjective homeomorphism and $\iota$ is a
closed cofibration.  Nevertheless the mapping-space comparison is
an inclusion of seven discrete points into twelve discrete points.
\end{proposition}
\sourcecredit{\citet{Tetik}. arXiv~2301.02063v4 Definitions~3.1, 6.3, 6.5, 6.10; Construction~6.11 and Theorem~6.14.}

\begin{proof}
The object conditions hold, with identity links supplied as before.
The only paths in the discrete space $N$ starting in $\iota(L)$ are
constant at $b$.  The exit-index simplex for each switch from $a$ to
$b$ is therefore precisely the corresponding simplex in the nerve
of $[1]$.  The point $c$ supplies a disjoint copy of $\Delta[0]$.
Consequently
\[
 \mathbf{EX}(S')=\mathrm N(C),
 \qquad C=[a\longrightarrow b]\amalg\{c\}.
\]

The three summands of the source endomorphism space can be counted
without identifying any maps.  For base map $c_0$, every point maps
to $a$, giving one transformation.  For base map $c_1$, the common
image of $a$ and $b$ can be either $b$ or $c$, and the image of $c$
can be either $b$ or $c$, independently; this gives four.  For the
identity base map, the images of $a,\ell,b$ are forced, while $c$
can map to either $b$ or $c$; this gives two.  Every mapping space is
discrete, so
\[
 \operatorname{Map}_{\mathcal L}(S',S')\simeq D_{1+4+2}=D_7.
\]
The induced functions are all different, including across summands.

An endofunctor of $C$ sends its only nonidentity arrow to one of the
four arrows with endpoint pairs
\[
 (a,a),\quad(b,b),\quad(c,c),\quad(a,b).
\]
Its value on the isolated object $c$ is any of the three objects.
There are therefore $4\cdot3=12$ endofunctors.  The only isomorphisms
in $C$ are identities, so a natural isomorphism between endofunctors
exists only when they are equal.  The core of the functor category
is the discrete set $D_{12}$.

For an explicit omitted endofunctor, set
\[
 F(a)=F(b)=c,\qquad F(c)=a,\qquad
 F(a\to b)=\mathrm{id}_c.
\]
It does not land wholly in either stratum, and it does not preserve
the two strata.  More explicitly, it belongs to none of the seven
functions listed above: its values on $a,b$ exclude the constant-zero
and identity base-map summands, while its value on $c$ excludes the
constant-one summand.  It has no natural isomorphism to a listed
function.  The actual comparison is thus an inclusion $D_7\to D_{12}$
and again fails to be surjective on $\pi_0$.
\end{proof}
\space

\section{Stable graphs and intersections of stratum closures}
\label{graphv:section}

The graph calculation gives a precise answer to the requirement that a
nonempty intersection of closures be represented by one stratum.  We first
specify the contraction maps and the order, then prove the classification
in every genus.  Throughout, the legs retain their individual labels.

\subsection{The order and its comparison maps}

Fix nonnegative integers $g,m$ with $2g-2+m>0$.  A stable graph of type
$(g,m)$ is a finite connected multigraph $G$, with loops allowed,
nonnegative integer vertex weights $w(v)$, and legs labeled
$1,\ldots,m$.  Its genus and stability conditions are
\begin{equation}\label{graphv:stability}
 g=\sum_{v\in V(G)}w(v)+|E(G)|-|V(G)|+1,
 \qquad 2w(v)-2+\operatorname{val}(v)>0.
\end{equation}
Here a loop contributes two to valence and a leg contributes one.
Isomorphisms preserve weights, incidence and every leg label.  Contracting
a nonloop edge identifies its endpoints and adds their weights;
contracting a loop removes it and adds one to its vertex weight.  These
are the conventions of Chan--Galatius--Payne
\cite[\S\S2.1--2.2, especially Remark~2.1]{GraphVChanGalatiusPayne}.

Let $P_{g,m}$ be the set of isomorphism classes with order
\begin{equation}\label{graphv:order}
 H\leq G\quad\Longleftrightarrow\quad
 \text{there is a contraction }H\longrightarrow G.
\end{equation}
A common refinement is therefore a common lower bound.  Its meet $L$, when it
exists, has contractions $L\to A,L\to B$, and every common refinement
$R$ has a contraction $R\to L$.

For completeness, write $P^c_{g,m}$ for the order with
$H\leq_c G$ when $G\to H$ is a contraction.  The identity on graph
classes gives an order isomorphism
\begin{equation}\label{graphv:order-reversal}
 \iota:P_{g,m}\xrightarrow{\ \cong\ }(P^c_{g,m})^{\mathrm{op}}.
\end{equation}
Indeed $H\leq G$ is equivalent to $G\leq_c H$, and the identity
provides the inverse as well.  Thus the same graph $L$ is the meet of
$A,B$ in $P_{g,m}$ and the join of $A,B$ in $P^c_{g,m}$:
the requirements $L\to A,L\to B$ become $A\leq_c L,B\leq_c L$,
and the requirement $R\to L$ becomes $L\leq_c R$.  All subsequent
meet terminology uses~\eqref{graphv:order}.

There is also a specified comparison with the category $J_{g,m}$ of
stable graphs and weighted contraction morphisms.  The functor
\begin{equation}\label{graphv:category-map}
 q:J_{g,m}\longrightarrow P_{g,m}
\end{equation}
sends $G$ to $[G]$ and a contraction $f:G\to G'$ to the unique order
arrow $[G]\leq[G']$.  Identities and composites are preserved because
identities and composites are contractions.  Every graph class occurs,
and $[G]\leq[G']$ holds precisely when a morphism $G\to G'$ exists.
This specifies exactly the passage to the order used in the theorem.

The associated face maps in tropical geometry are explicit as well.
For $G\in J_{g,m}$ put $\sigma(G)=\mathbb R_{\geq0}^{E(G)}$.
A contraction $f:G\to G'$ gives the map
\begin{equation}\label{graphv:length-map}
 \begin{split}
 \sigma(f):\sigma(G')&\longrightarrow\sigma(G),\\
 \ell'&\longmapsto\left[e\longmapsto
 \begin{cases}
  0,& f\text{ contracts }e,\\
  \ell'(f(e)),& f\text{ retains }e.
 \end{cases}\right].
 \end{split}
\end{equation}
For composable contractions these formulae agree with extending by zero
in two stages, so they define a functor $J_{g,m}^{\mathrm{op}}\to
\mathrm{Top}$.  Its colimit is the usual tropical moduli space
\cite[\S2.3, Definition~2.3]{GraphVChanGalatiusPayne}.  In particular,
the comparison with that construction uses the actual contraction
maps~\eqref{graphv:length-map}.

\subsection{The complete classification}

\begin{theorem}[Meets of graphs with a common refinement]
\label{graphv:classification}
For nonnegative integers $g,m$ with $2g-2+m>0$, every pair in
$P_{g,m}$ possessing a common refinement has a meet exactly for
\[
 g=0,\ m\geq3;\qquad
 g=1,\ 1\leq m\leq3;\qquad
 (g,m)=(2,0).
\]
The corresponding statement in $P^c_{g,m}$ is the existence of a join
for every pair possessing a common refinement, with precisely the same
range.
\end{theorem}
\sourcecredit{\citet[Theorem~1, first manuscript page]{GraphVBunemanTrees}.}

\begin{proof}
We prove finiteness, the positive cases, and explicit obstructions in
every remaining stable type.

\paragraph{Bounds and the obstruction criterion.}
Put $d(v)=2w(v)-2+\operatorname{val}(v)$.  The stability inequalities give
\begin{equation}\label{graphv:bounds}
 \sum_vd(v)=2g-2+m,
 \qquad |V(G)|\leq2g-2+m,
 \qquad |E(G)|\leq3g-3+m.
\end{equation}
The final inequality follows from the genus equation and the
nonnegativity of the weights.  There are consequently only finitely many
graph classes.  A nonloop contraction replaces the two endpoint
$d$-values by their sum, and a loop contraction leaves the vertex
$d$-value unchanged.  Thus contractions preserve stability; they also
preserve genus and leg labels.  Every nontrivial contraction strictly
reduces the number of edges.

Call a common refinement \emph{coarsest} when no nontrivial contraction
of it remains a common refinement.  Two nonisomorphic coarsest common
refinements exclude a meet: a meet would be a common contraction of
both, so coarseness would make both isomorphic to that meet.  We shall
exhibit the required contraction maps in the negative cases.

\paragraph{Genus zero.}
Every vertex weight is zero and the graph is a tree.  Cutting an edge
partitions the legs into two sets, each containing at least two labels.
Indeed, for a resulting component with $k$ vertices and $r$ legs,
stability gives
$3k\leq2(k-1)+1+r$, hence $r\geq k+1\geq2$.
Root the tree at the vertex incident to leg $m$.  Associate to each edge
the set $S$ of legs on the side away from the root.  These clusters have
$2\leq|S|\leq m-2$ and any two are nested or disjoint.  Contracting an
edge removes its cluster and retains all other clusters.

Conversely, let $\mathcal C$ be a family of nested-or-disjoint subsets of
$R=\{1,\ldots,m-1\}$ with these size bounds.  Make a vertex for each
member of $\mathcal C\cup\{R\}$.  Join each $S\in\mathcal C$ to its
smallest strictly containing member, attach each leg $i<m$ to its
smallest containing member, and attach leg $m$ to $R$.  The containing
members are linearly ordered, so each specified minimum exists and is
unique.  Strict containment prevents cycles, and each nonroot vertex
has exactly one parent, so the resulting graph is a tree.  Each cluster
has at least two children, counting attached legs: a sole child would
either be a proper subcluster equal to its parent or leave that parent
with only one element.  Both possibilities contradict the construction.
Every nonroot vertex therefore has its parent edge and at least two
children, while the root has leg $m$ and at least two children.  The tree
is stable.  Its edge clusters are exactly $\mathcal C$, proving
reconstruction and uniqueness.  This is the rooted form of the
compatible-split reconstruction in Buneman's theorem
\cite[Theorem~1, first manuscript page]{GraphVBunemanTrees}.

For trees $A,B$ with a common refinement, the union of their cluster
families is contained in the family of every common refinement.  It is
therefore nested-or-disjoint.  Reconstruct $L$ from the union.  Deleting
clusters absent from $A$ or $B$ gives contractions $L\to A,L\to B$.
Every common refinement contracts to $L$ by deleting its other
clusters.  This proves the meet property in every genus-zero type.

\paragraph{Genus one with one or two legs.}
For $(g,m)=(1,1)$ the two graphs are the weight-one vertex with its leg
and the rational looped vertex with its leg.  They form a chain.
For $(1,2)$ there are five graphs.  The letters in the following table
are local to this case.

\begin{longtable}{@{}p{0.07\linewidth}p{0.68\linewidth}p{0.17\linewidth}@{}}
\toprule
Graph&Description&One-edge contractions\\\midrule
\endhead
$T$&A weight-one vertex carrying both legs.&None\\
$A$&A rational looped vertex carrying both legs.&$T$\\
$B$&An unmarked weight-one vertex joined to a rational vertex carrying both legs.&$T$\\
$C$&An unmarked rational looped vertex joined to a rational vertex carrying both legs.&$A,B$\\
$D$&A two-edge cycle with one leg at each vertex.&$A$\\
\bottomrule
\end{longtable}

The completeness argument below also proves this smaller list complete.
The only incomparable pair with a common refinement is $A,B$, and its
meet is $C$.

\paragraph{The complete three-leg list.}
Now the labels are $\{1,2,3\}$; after choosing $i$, let $j,k$ denote
the other two labels.  An unmentioned weight is zero.  These
descriptions specify the whole graphs, including every leg position.

\begin{longtable}{@{}p{0.07\linewidth}p{0.72\linewidth}p{0.11\linewidth}@{}}
\toprule
Name&Description&Number\\\midrule
\endhead
$T$&One weight-one vertex with all three legs.&1\\
$A$&One rational looped vertex with all three legs.&1\\
$B$&An unmarked weight-one vertex joined to a rational vertex with all three legs.&1\\
$B_i$&A weight-one vertex with leg $i$, joined to a rational vertex with legs $j,k$.&3\\
$C$&An unmarked rational looped vertex joined to a rational vertex with all three legs.&1\\
$C_i$&A rational looped vertex with leg $i$, joined to a rational vertex with legs $j,k$.&3\\
$D_i$&A two-edge cycle with leg $i$ at one vertex and legs $j,k$ at the other.&3\\
$E_i$&A path: unmarked weight-one vertex, rational vertex with leg $i$, rational vertex with legs $j,k$.&3\\
$F_i$&A path: unmarked rational looped vertex, rational vertex with leg $i$, rational vertex with legs $j,k$.&3\\
$G_i$&A two-edge cycle with leg $i$ at one cycle vertex; the other is unmarked and has a bridge to a vertex carrying $j,k$.&3\\
$H$&A three-edge cycle with one leg at each vertex.&1\\
\bottomrule
\end{longtable}

There are $23$ graphs.  Their distinct one-edge contraction targets are
as follows; contracting different parallel edges can give the same
target class.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Graph&Targets&Range\\\midrule
$T$&None&\\
$A$&$T$&\\
$B$&$T$&\\
$B_i$&$T$&$i=1,2,3$\\
$C$&$A,B$&\\
$C_i$&$A,B_i$&$i=1,2,3$\\
$D_i$&$A$&$i=1,2,3$\\
$E_i$&$B,B_i$&$i=1,2,3$\\
$F_i$&$C,C_i,E_i$&$i=1,2,3$\\
$G_i$&$C_i,D_i$&$i=1,2,3$\\
$H$&$D_1,D_2,D_3$&\\
\bottomrule
\end{tabular}
\end{center}

To prove completeness, the genus equation gives two possibilities.
The graph can be a tree with exactly one weight-one vertex.  With
three legs, it has at most three vertices.  One edge gives $B$ or $B_i$,
because the rational vertex needs at least two legs.  With two edges
the total valence is seven.  Stability forces an unmarked weight-one
endpoint, a rational middle vertex with one leg, and a rational
endpoint with two legs, giving $E_i$.  The zero-edge case is $T$.

Alternatively every weight is zero and the graph is unicyclic.  It has
at most three edges and three vertices.  One edge gives $A$.  Two edges
give a loop with a bridge or a two-edge cycle; stability gives
$C,C_i$ or $D_i$.  With three edges the total valence is nine, so every
vertex has valence three.  Cycle lengths one, two and three give
$F_i,G_i,H$, respectively.  These are all connected unicyclic graphs
on at most three vertices.  The same argument with one or two legs
proves the smaller lists already used.

The following table contains every incomparable pair having a common
refinement, grouped only by the indicated permutations of labels.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pair&Meet&Range\\\midrule
$A,B$&$C$&One pair\\
$A,B_i$&$C_i$&$i=1,2,3$\\
$B,B_i$&$E_i$&$i=1,2,3$\\
$A,E_i$&$F_i$&$i=1,2,3$\\
$B,C_i$&$F_i$&$i=1,2,3$\\
$B_i,C$&$F_i$&$i=1,2,3$\\
$C,C_i$&$F_i$&$i=1,2,3$\\
$C,E_i$&$F_i$&$i=1,2,3$\\
$C_i,E_i$&$F_i$&$i=1,2,3$\\
$B_i,D_i$&$G_i$&$i=1,2,3$\\
$C_i,D_i$&$G_i$&$i=1,2,3$\\
$D_i,D_j$&$H$&$i<j$\\
\bottomrule
\end{tabular}
\end{center}

This gives $34$ actual pairs.  To verify completeness and the universal
property directly, every graph refines to one of
$F_1,F_2,F_3,G_1,G_2,G_3,H$.  The sets of contractions of these graphs,
including the graphs themselves, are
\begin{align*}
 \operatorname{Con}(F_i)&=\{F_i,E_i,C_i,C,A,B_i,B,T\},\\
 \operatorname{Con}(G_i)&=\{G_i,C_i,D_i,A,B_i,T\},\\
 \operatorname{Con}(H)&=\{H,D_1,D_2,D_3,A,T\}.
\end{align*}
Every pair having a common refinement lies in at least one of these
seven sets.  Comparing their explicitly listed elements gives precisely
the pairs in the table; their contraction arrows show that each other
common refinement contracts to the stated meet.  Comparable pairs have
the more refined graph as their meet.  This proves the three-leg case.

\paragraph{Unmarked genus two.}
The bounds are $|V|\leq2$ and $|E|\leq3$.  The following seven graphs
and their contractions form the complete list; the names are local to
this case.

\begin{longtable}{@{}p{0.07\linewidth}p{0.68\linewidth}p{0.17\linewidth}@{}}
\toprule
Graph&Description&One-edge contractions\\\midrule
\endhead
$T$&One weight-two vertex.&None\\
$A$&One weight-one vertex with one loop.&$T$\\
$B$&Two weight-one vertices joined by an edge.&$T$\\
$C$&One rational vertex with two loops.&$A$\\
$D$&A rational looped vertex joined to a weight-one vertex.&$A,B$\\
$F$&Two rational looped vertices joined by an edge.&$C,D$\\
$G$&Two rational vertices joined by three parallel edges.&$C$\\
\bottomrule
\end{longtable}

One vertex gives $T,A,C$.  With two vertices and one edge both weights
are positive, giving $B$.  With two edges, a loop and bridge require
weight one at the unlooped endpoint, giving $D$; a two-edge cycle would
require both weights positive and exceed genus two.  With three edges
the weights vanish and both valences equal three.  If $k$ is the number
of edges between the vertices and $a,b$ their loop counts, then
$2a+k=2b+k=3$.  The solutions give $F$ and $G$.  This proves
completeness.  The only incomparable pairs with common refinements are
$A,B$, $B,C$ and $C,D$, whose meets are $D,F,F$.  Their universal
properties follow at once from the displayed contraction table.

\paragraph{All remaining types with genus at least two.}
Let $g\geq2$ and $m\geq1$.  Let $B$ be the bridge joining vertices
$u,v$ of weights $1,g-1$, with all legs at $u$, and let $A$ be one
vertex of weight $g-1$ with a loop and all legs.  Define $R$ to have
weights $0,g-1$, bridge $uv$, and a loop at $u$; define $S$ to have
weights $1,g-2$, bridge $uv$, and a loop at $v$.  In both graphs all
legs stay at $u$.  These graphs are stable: a rational looped bridge
endpoint has valence three, and every positive-weight endpoint has
valence at least one.  The four required contraction maps are
\[
 R\xrightarrow{\text{contract loop}}B,\quad
 S\xrightarrow{\text{contract loop}}B,\quad
 R\xrightarrow{\text{contract bridge}}A,\quad
 S\xrightarrow{\text{contract bridge}}A.
\]
The two one-edge targets $A,B$ are distinct.  A graph with at most one
edge cannot contract to both: a contraction preserving edge count is
an isomorphism.  Therefore $R,S$ are coarsest common refinements.
For $g=2$, their looped vertices carry, respectively, all legs and no
legs, so they are nonisomorphic.  For $g\geq3$, their weight multisets
$\{0,g-1\}$ and $\{1,g-2\}$ already distinguish them.  There is no
meet.

For $g\geq3,m=0$, use the same four graphs with no legs.  Stability,
the contraction maps, coarseness and the weight distinction all remain
valid.  In the excluded attempt $g=2,m=0$, the two refinements are
isomorphic by swapping their vertices, consistently with the positive
case proved above.

\paragraph{Genus one with at least four legs.}
Let $m\geq4$ and put $X=\{1,2,5,\ldots,m\}$.  All vertex weights
are zero.  Let $A$ be the two-edge cycle with leg blocks $\{3\}$ and
its complement, and let $B$ be the two-edge cycle with leg blocks
$\{4\}$ and its complement.  Both are stable.  They are distinct
because all labels are fixed.

A common refinement $R$ is the triangle with leg blocks
$X,\{3\},\{4\}$.  Contracting the edge from $X$ to $\{4\}$ gives
$A$, and contracting the edge from $X$ to $\{3\}$ gives $B$.
Every edge contraction merges leg $3$ or leg $4$ with another block.
Further contractions cannot split that block, so no proper contraction
remains a common refinement.  Thus $R$ is coarsest.

A second common refinement $S$ is the four-cycle with cyclic vertex
order $1,3,2,4$, with every additional leg at vertex $1$.  Contract the
path $(1,4,2)$ to obtain $A$, and the path
$(1,3,2)$ to obtain $B$.  The surviving edges in either case
are exactly the two parallel edges of the target.  Every edge of the
four-cycle touches vertex $3$ or vertex $4$.  Therefore the first
contraction in any nonempty sequence permanently destroys one of the
two required singleton blocks.  No proper contraction of $S$ is common,
and $S$ is coarsest.  Since $R$ has three edges and $S$ has four, they
are nonisomorphic.  They rule out a meet for every $m\geq4$.

These cases exhaust the stable range.  The assertion about joins
follows through~\eqref{graphv:order-reversal}.
\end{proof}

\subsection{The precise statement about closures}

Write $\mathcal S_G$ for the stratum of the complex analytic moduli
stack $\overline{\mathcal M}_{g,m}^{\mathrm{an}}$ whose curves have dual
graph $G$.  Its underlying set consists of isomorphism classes of curves
of that type.  The known specialization description gives
\begin{equation}\label{graphv:closure-formula}
 |\overline{\mathcal S_G}|
   =\coprod_{H\leq G}|\mathcal S_H|.
\end{equation}
Here the order is exactly~\eqref{graphv:order}; see
Jansen~\cite[\S2.1, pp.~7--8; \S2.2, pp.~9--10;
Appendix~A, Construction~A.2 and Definition~A.4]{GraphVJansen2023}.

\begin{corollary}[Intersections represented by one graph stratum]
\label{graphv:closures}
For a stable type $(g,m)$, every nonempty intersection of two
stable-graph stratum closures in
$\overline{\mathcal M}_{g,m}^{\mathrm{an}}$ is the closure of a single
graph stratum, as an equality of underlying sets, exactly for
\[
 g=0,\ m\geq3;\qquad g=1,\ 1\leq m\leq3;\qquad(g,m)=(2,0).
\]
More precisely, for graphs $A,B$ possessing a common refinement, this
intersection equals $|\overline{\mathcal S_L}|$ precisely when $L$ is
their meet in $P_{g,m}$.
\end{corollary}
\sourcecredit{\citet[\S2.1, pp.~7--8; \S2.2, pp.~9--10;
Appendix~A, Construction~A.2 and Definition~A.4]{GraphVJansen2023}.}

\begin{proof}
Every stable graph occurs.  To construct a curve of type $G$, choose
for each vertex $v$ a smooth complex curve of genus $w(v)$ with distinct
marked points indexed by all incident flags, and glue the pairs
corresponding to edges.  The remaining flags are the labeled legs;
the stability inequalities ensure stability of the resulting nodal
curve.  The dual graph of this construction is exactly $G$.

The strata in~\eqref{graphv:closure-formula} are therefore nonempty and
pairwise disjoint.  Their intersection for $A,B$ has precisely the
labels in
\[
 (\mathord\downarrow A)\cap(\mathord\downarrow B)
   =\{H:H\leq A\text{ and }H\leq B\}.
\]
This set equals $\mathord\downarrow L$ precisely when $L$ belongs to
it and every member is at most $L$, which is precisely the meet
property.  The classification follows from
Theorem~\ref{graphv:classification}.
\end{proof}

\subsection{Finite computation}

The proof is supplemented by a finite computer enumeration.  Starting
from the one-vertex graph of weight $g$, it reverses each elementary
contraction: it replaces one unit of vertex weight by a loop, or splits
a vertex weight and all its incident flags between two vertices joined
by a new edge.  The two flags of an old loop are distributed separately.
It retains stable outputs and identifies isomorphisms by every vertex
permutation while preserving the leg labels.  Every stable graph occurs
because it contracts to the initial graph through stable graphs.
The bound~\eqref{graphv:bounds} terminates the enumeration.

For each pair the program computes all common refinements and then
those with no one-edge contraction still common.  These are exactly the
coarsest common refinements: a longer common contraction would already
make its first contraction common.  The actual results are

\begin{center}
\begin{tabular}{@{}rrlrr@{}}
\toprule
$g$&$m$&Counts by edge number&Total&Failed pairs\\\midrule
0&3&$1$&1&0\\
0&4&$1,3$&4&0\\
0&5&$1,10,15$&26&0\\
1&1&$1,1$&2&0\\
1&2&$1,2,2$&5&0\\
1&3&$1,5,10,7$&23&0\\
1&4&$1,12,43,68,39$&163&21\\
2&0&$1,2,2,2$&7&0\\
2&1&$1,2,5,5,3$&16&2\\
3&0&$1,2,5,9,12,8,5$&42&25\\
\bottomrule
\end{tabular}
\end{center}

\space

\space
\chapter{Component orders and coherent stratified reconstruction}
\label{ch:ordered-reconstruction}

\noindent\emph{Methods: prescribed-start path lifting, coherent
strict-chain descent, controlled collar coordinates, and metric holink
completion; the geometric tests use Cannon's double suspension,
Ehresmann's horizontal flows, and the contractible-page construction
of Mazur and Husch with Ferry's strong-regularity criterion.}

The chapter gives reconstruction maps for ordered incidence data,
recursive collars and ordinary homotopy links, and computes the exact
hypotheses needed by each map. Compact order intervals and source path
lifting give the component order. Coherent transitions on strict chains
give the descent comparison. For a finite closed filtration, pairwise
forward tameness and ordinary-holink fibrations give tameness for every
closed union of whole original strata and a holink system whose
neighborhood deformations fix every path already based in the target
skeleton. The reconstruction statements and their controls retain all
specified source maps, face labels, normal directions and isotropy.

The geometric conclusions include the resolved coordinate link and its
actual spherical blowdown, compatible PL projection charts and smooth
face-preserving local trivializations, and the proper Hurewicz map with
a nonmanifold fiber in Theorem~\ref{bv:sf:singular-maps}.
The latter tests the proposed inference from proper Hurewicz sources
to source bundle charts. The suspension constructions test the
corresponding manifold-fiber and specified-face assertions through
explicit product homeomorphisms.

Here are the principal constructions and the steps that establish them.
\begin{enumerate}[leftmargin=2em,itemsep=0.4em]
\item Compact upper intervals and finite lower intervals exclude an
infinite strict chain. Prescribed-start source lifting would turn a
comparison inside one path component into such a chain. The resulting
component relation is the partial order of
Theorem~\ref{thm:oc-component-order}; the actual target map gives the
relative-closure criterion in
Theorem~\ref{thm:oc-closed-embedding-criterion}.
\item The strict-chain augmentation retains the transition functors
and their higher coherences. Lurie's geometric realization comparison
then gives Theorem~\ref{bv:assembly:theorem}. The trivial and Hopf
circle-bundle diagrams display its transition and triple-overlap maps
in Theorem~\ref{bv:assembly:circle-bundle-theorem}.
\item Ordered collar coordinates solve the source equations recursively.
The forward and inverse substitutions identify the flag neighborhood
prospace with its specified resolved face in
Theorem~\ref{bv:c405:main}. The retained-face maps and the positive-radius
incidence appear in Proposition~\ref{bv:c405:outer} and
Lemma~\ref{bv:c405:next-incidence}. The normal-quotient map in
Theorem~\ref{bv:nc:comparison} retains the nested kernel flag and each
specified divisor sector.
\item The cylinder realization and its inverse compare the complete
transition diagram with the category collage in
Proposition~\ref{prop:bvgh-cylinder-realization} and
Theorem~\ref{thm:bvgh-collage}. Keeping the actual automorphisms gives
the orbifold exit comparison of Proposition~\ref{bv:i:exit-comparison};
the genus-four quotient computes its torsion local homology in
Proposition~\ref{bv:i:genus-four}.
\item Successive radial blow-ups give a simple convex polytope, with
explicit ratio charts on each boundary product. The angular map has
displayed homotopy inverses, and spherical normalization computes the
map \(\mathbb Z^r\to0\) for \(r\ge2\) in
Theorem~\ref{bv:rl:main}. PL links and Ehresmann's ordered horizontal
flows give the labeled projection charts and compatible
trivializations of Theorem~\ref{bv:cm:regular-sources}.
\item Contractible pages are collapsed over disjoint prescribed circle
values. Relative isotopy and Milnor's cancellation theorem give the
stabilized four-dimensional page; the boundary-spin construction gives
all higher dimensions. Explicit smooth disk maps and separately chosen
compatible PL ball maps identify both total spaces with the standard
sphere product. The punctured cone neighborhoods retain their nontrivial
boundary groups, and the four controlled maps and homotopies, in a
complete selection space, give the full Hurewicz property in
Theorem~\ref{bv:sf:singular-maps}. The boundary homology calculation and
surface classification supply the Euclidean quotient charts below
dimension four in Proposition~\ref{bv:sf:low-dimensional-collapse}.
Cannon's suspension homeomorphism gives the further product controls
in Theorems~\ref{bv:cm:nonmanifold-fibres} and
\ref{bv:cm:nonmanifold-faces}.
\item A finite induction first constructs whole-stratum tame
neighborhoods, then the ordinary holink fibration, then its strong
compatible neighborhood data. The metric completion preserves both
endpoints; the cylinder and neighborhood maps keep their base motion
explicit before removing it. This proves
Theorem~\ref{bv:c4:whole-strata}. The closed-union reordering uses the
identity on the original space and verifies every newly ordered pair.
\end{enumerate}

The human constructions are credited at their places of use: Lurie's
coherent descent and exit-path comparison, Quinn's pairwise stratified
lifting framework, Hughes's controlled path-space arguments,
May--Sigurdsson's form of Clapp's fiberwise pushout theorem,
Mazur's contractible page, Milnor's cancellation and disc theorems,
Hirsch's isotopy and surface arguments, Whitehead's compatible
triangulations, and the geometric methods named above. Each theorem states the geometric data it actually uses.
The example testing unions of components and the explicit tests of
printed auxiliary formulas are given with their corrected maps in
Sections~\ref{bv:tameness:corrections} and
\ref{bv:c4:whole-strata:section}.

We begin with the component order of a topological incidence relation.
Its source path lifting preserves strict comparisons and gives an
order on path components. The target maps between component pieces
are closed embeddings exactly under a relative-closure condition.
We compute that condition in a compact sine-curve example and compute
the connected-component quotient in a separate pseudoarc construction.
These maps specify the order information carried by a deployment.

Grothendieck constructs the component relation and its fiber-product
comparison in cote~150, scans~67--68, then proposes the strict-order
conclusion in scans~69--71\cite[cote~150]{GrothCote150}. Hua records the
ordered-deployment statement and its geometric scope
\cite[\S77, p.~384]{IS_Hua}. We prove the component assertion from
compact fibers and source lifting. The proofs identify the extra
condition used for closed images and the map that collapses a strict
comparison under connected components.
\input{his/component-strictness.tex}

\section{Path components of a closed topological partial order}
\label{sec:oc-path-order}

Let \(P\) be Hausdorff, and let \(R\subseteq P\times P\) be a
closed partial-order relation. Write \(x\leq y\) for \((x,y)\in R\),
write \(x<y\) for \(x\leq y\) and \(x\neq y\), and let
\[
 s(x,y)=x,\qquad b(x,y)=y,\qquad
 \delta(x)=(x,x).
\]
Thus \(s,b:R\to P\) and \(\delta:P\to R\) are continuous.
We assume that both projections have compact fibers, that \(b\) is
locally injective, and that a path in \(P\) has an \(s\)-lift from
every prescribed point of its initial fiber. Here locally injective
means injective on an open neighborhood of each point of \(R\).
The prescribed-start property follows from the Hurewicz covering
homotopy property by taking a one-point parameter space
\cite[Chapter~7, Sections~1--2, pp.~49--50]{OCMayConcise}.
We add closedness of \(b\) only at the closed-embedding criterion.
A local topological embedding is a map that restricts near each
domain point to a homeomorphism onto its image with the subspace
topology; this implies the local injectivity used here.

Our proof first excludes infinite increasing sequences by compactness
of one upper interval. An internal strict comparison can then be
lifted repeatedly to produce such a sequence. The same lifting
operation aligns the intermediate representatives in the quotient
relation. This proves the order assertion without a dimension argument.

\subsection{The diagonal and finite order intervals}

\begin{lemma}
\label{lem:oc-diagonal-fibres}
The diagonal \(\Delta=\delta(P)\) is both open and closed in \(R\).
Every lower interval \(\mathord\downarrow y\) is finite, and every
upper interval \(\mathord\uparrow x\) is compact. There is no infinite
strictly increasing sequence in \(P\).
\end{lemma}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
Hausdorffness of \(P\) makes its diagonal closed in \(P\times P\),
and therefore makes \(\Delta\) closed in \(R\).
Fix \(z\in P\). Choose an open neighborhood \(W\) of
\(\delta(z)\) in \(R\) on which \(b\) is injective, and put
\(V=\delta^{-1}(W)\). This is an open neighborhood of \(z\).
For \(r\in W\cap b^{-1}(V)\), both \(r\) and
\(\delta(b(r))\) belong to \(W\), and they have the same
\(b\)-image. Injectivity gives \(r=\delta(b(r))\). Conversely,
\(\delta(V)\subseteq W\cap b^{-1}(V)\). Hence
\begin{equation}\label{eq:oc-1}
W\cap b^{-1}(V)=\delta(V).
\end{equation}
The left side is open in \(R\). These neighborhoods cover the
diagonal, proving that \(\Delta\) is open.

For each \(y\), the fiber \(b^{-1}(y)\) is compact by hypothesis.
Local injectivity of \(b\) makes this fiber discrete: an injective
neighborhood of any of its points meets the fiber in that point
alone. A compact discrete space is finite, since its open singleton
cover has a finite subcover. The maps
\[
 \mathord\downarrow y\longrightarrow b^{-1}(y),\quad
 x\longmapsto(x,y),\qquad
 b^{-1}(y)\longrightarrow\mathord\downarrow y,\quad
 (x,y)\longmapsto x
\]
are continuous inverses, so the lower interval is finite.
Similarly, the continuous inverse maps
\[
 \mathord\uparrow x\longrightarrow s^{-1}(x),\quad
 y\longmapsto(x,y),\qquad
 s^{-1}(x)\longrightarrow\mathord\uparrow x,\quad
 (x,y)\longmapsto y
\]
identify the upper interval with a compact fiber of \(s\).

Suppose \(x_0<x_1<x_2<\cdots\). For every \(n\), put
\[
 F_n=\{z\in\mathord\uparrow x_0:x_n\leq z\}.
\]
Since \(R\) is closed, \(\mathord\uparrow x_n\) is closed in
\(P\), by continuity of \(z\mapsto(x_n,z)\). Thus \(F_n\) is
closed in the compact space \(\mathord\uparrow x_0\). The sets
\(F_n\) are nonempty, since \(x_n\in F_n\), and are nested by
transitivity. Compactness gives \(z\in\bigcap_nF_n\). Then all
the distinct points \(x_n\) belong to the finite set
\(\mathord\downarrow z\), a contradiction.
\end{proof}

\subsection{Path lifting and the component order}

\begin{theorem}
\label{thm:oc-path-antichain}
No two distinct comparable points of \(P\) belong to the same
path component.
\end{theorem}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
Suppose \(x_0<x_1\), and choose a path
\(\gamma_0:[0,1]\to P\) from \(x_0\) to \(x_1\).
We construct an infinite increasing sequence, contradicting
Lemma~\ref{lem:oc-diagonal-fibres}.

The prescribed-start lifting property lifts the path \(\gamma_0\) through the prescribed initial
point \((x_0,x_1)\in R\). Write this lift as
\[
 \widetilde\gamma_0(t)=\bigl(\gamma_0(t),\gamma_1(t)\bigr),
 \qquad \widetilde\gamma_0(0)=(x_0,x_1).
\]
Then \(\gamma_1\) is continuous and starts at \(x_1\).
The inverse image of the clopen set \(\Delta\) under this lift
is clopen in \([0,1]\). It does not contain \(0\), so connectedness
of \([0,1]\) makes it empty. Therefore
\(\gamma_0(t)<\gamma_1(t)\) for every \(t\). In particular, with
\(x_2=\gamma_1(1)\), one has \(x_1<x_2\), and
\(\gamma_1\) is a path from \(x_1\) to \(x_2\).

Inductively, lift \(\gamma_n\) through the initial point
\((x_n,x_{n+1})\), writing
\begin{equation}\label{eq:oc-2}
\widetilde\gamma_n(t)=\bigl(\gamma_n(t),\gamma_{n+1}(t)\bigr),
 \qquad x_{n+2}=\gamma_{n+1}(1).
\end{equation}
The same clopen-diagonal argument gives
\(x_{n+1}<x_{n+2}\). This constructs
\(x_0<x_1<x_2<\cdots\), which the lemma excludes.
The opposite ordering of the initial comparable pair is handled by
renaming its endpoints. Thus a path component contains no distinct
comparable points.
\end{proof}

Let \(\mathcal P=\pi_0^{\mathrm{path}}(P)\) be the set of path
components and let \(q:P\to\mathcal P\) send a point to its
component. Define the exact image relation
\begin{equation}\label{eq:oc-3}
R_{\mathrm{pc}}=(q\times q)(R)\subseteq\mathcal P\times\mathcal P;
 \qquad
 C\preceq D\ \Longleftrightarrow\
 \text{there exist }x\in C,\ y\in D\text{ with }x\leq y.
\end{equation}
This definition makes no change to the original order on points.

\begin{theorem}
\label{thm:oc-component-order}
The relation \(\preceq\) is a partial order on \(\mathcal P\).
Furthermore,
\begin{equation}\label{eq:oc-4}
C\preceq D\quad\Longrightarrow\quad
 \text{for every }x'\in C\text{ there is }y'\in D\text{ with }x'\leq y'.
\end{equation}
The map \(q\) is order preserving and has the following precise
quotient property: for any partially ordered set \(Q\), composition
with \(q\) is a bijection from order-preserving maps
\(\mathcal P\to Q\) to order-preserving maps \(P\to Q\) that are
constant on path components.
\end{theorem}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
To prove \eqref{eq:oc-4}, choose \(x\leq y\) representing \(C\preceq D\)
and a path \(\lambda\) in \(C\) from \(x\) to \(x'\).
Lift it through \((x,y)\) under \(s\), and write the lift as
\((\lambda(t),\mu(t))\). Then \(\mu(0)=y\), so the entire
path \(\mu\) lies in \(D\). Its endpoint \(y'=\mu(1)\)
satisfies \(x'\leq y'\).

Reflexivity of \eqref{eq:oc-3} follows from the diagonal. For transitivity,
choose representatives
\[
 x\in C,\quad y,z\in D,\quad w\in E,
 \qquad x\leq y,\quad z\leq w.
\]
Choose a path from \(z\) to \(y\) in \(D\), and lift it through
\((z,w)\) under \(s\). The upper-coordinate path ends at some
\(w'\in E\), with \(y\leq w'\). Transitivity of the original
order gives \(x\leq w'\), proving \(C\preceq E\).

For antisymmetry, suppose \(C\preceq D\) and \(D\preceq C\).
The same construction, now with \(w\in C\), gives
\[
 x\leq y\leq w',\qquad x,w'\in C,\quad y\in D.
\]
Theorem~\ref{thm:oc-path-antichain} gives \(x=w'\). Antisymmetry
of the original partial order then gives \(y=x\). Hence \(C=D\).
This proves that the exact image relation \eqref{eq:oc-3}, without adding a
transitive closure, is already a partial order.

Finally, \(q\) is order preserving by \eqref{eq:oc-3}. A function
\(f:P\to Q\) constant on components factors uniquely as
\(f=\overline f\,q\). If \(f\) is order preserving and
\(C\preceq D\), choose \(x\leq y\) as in \eqref{eq:oc-3}; then
\(\overline f(C)=f(x)\leq f(y)=\overline f(D)\).
Thus \(\overline f\) is order preserving. The converse follows
by composition. These two constructions are inverse, proving the
stated bijection.
\end{proof}

\subsection{Finite height under compact inverse images}

The compactness argument also gives a finite numerical rank when the
target has compact inverse images of compact subsets. This gives a
second proof of the antichain conclusion with that additional hypothesis.

\begin{proposition}\label{prop:oc-finite-height}
In the preceding setting, assume that \(b^{-1}(K)\) is compact for
every compact \(K\subset P\). The maximum length \(h(x)\) of a strict
chain starting at \(x\) is a finite nonnegative integer. It is constant
on path components, and
\[
 x<y\quad\Longrightarrow\quad h(x)\geq h(y)+1.
\]
The compact-inverse-image hypothesis follows, in particular, when
\(b\) is closed with compact fibers.
\end{proposition}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
We bound chain lengths on one compact upper interval, then transport a
chain along a path. Put \(U_x=b(s^{-1}\{x\})\). This set is compact.
Cover the compact space \(b^{-1}(U_x)\) by open sets on which \(b\)
is injective, and choose a finite subcover with \(N_x\) members.
Each fiber above \(U_x\) has at most \(N_x\) points. A chain
\(x=x_0<x_1<\cdots<x_k\) supplies the \(k+1\) distinct arrows
\((x_i,x_k)\) in one such fiber. Hence \(k\leq N_x-1\), and the
nonempty set of possible lengths has a maximum \(h(x)\).

Given a path \(\gamma_0\) from \(x\) to \(x'\) and a chain of length
\(k\) starting at \(x\), lift \(\gamma_0\) under \(s\) from
\((x_0,x_1)\). Its target is a path \(\gamma_1\) starting at
\(x_1\); lift that path from \((x_1,x_2)\), and continue through
the finite chain. Every arrow stays outside the clopen diagonal.
At the final parameter the resulting arrows form a strict chain of
length \(k\) starting at \(x'\). Thus \(h(x')\geq h(x)\).
The reversed path gives equality. Prepending \(x<y\) to a longest
chain from \(y\) gives the displayed strict inequality.

For the last assertion, let \(f:E\to Y\) be closed with compact
fibers, let \(K\subset Y\) be compact, and take an open cover of
\(f^{-1}(K)\), represented by open subsets of \(E\). A finite union
\(U_y\) of its members contains the fiber over each \(y\in K\).
Then \(V_y=Y\setminus f(E\setminus U_y)\) is an open neighborhood
of \(y\), and \(f^{-1}(V_y)\subset U_y\). Finitely many of the
\(V_y\) cover \(K\), and their chosen finite families cover
\(f^{-1}(K)\). Thus that inverse image is compact.
\end{proof}

\subsection{A relation piece between two components}

Fix components \(C,D\), with their subspace topologies, and put
\begin{equation}\label{eq:oc-5}
E_D=R\cap(P\times D)=b^{-1}(D),\qquad
 A_{CD}=R\cap(C\times D),\qquad
 \beta_{CD}=b|_{A_{CD}}:A_{CD}\longrightarrow D.
\end{equation}

\begin{proposition}
\label{prop:oc-piece-injective}
When every lower interval is linearly ordered, \(\beta_{CD}\) is
injective. More precisely, only the linear ordering of
\(C\cap\mathord\downarrow y\) for each \(y\in D\) is used.
\end{proposition}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
Two elements of the fiber over \(y\) have the form
\((x_1,y),(x_2,y)\), with \(x_1,x_2\in C\cap\mathord\downarrow y\).
Linear ordering makes \(x_1,x_2\) comparable. They belong to the
same path component, so Theorem~\ref{thm:oc-path-antichain} gives
\(x_1=x_2\). The two elements of the fiber are equal.
\end{proof}

\begin{theorem}[Exact closed-embedding criterion]
\label{thm:oc-closed-embedding-criterion}
Assume in addition that \(b\) is closed. For the injective map \(\beta_{CD}\) in
Proposition~\ref{prop:oc-piece-injective}, the following are equivalent:
\begin{enumerate}
\item \(\beta_{CD}:A_{CD}\to D\) is a closed topological embedding.
\item \(A_{CD}\) is closed in \(E_D\).
\item Every net \((x_\lambda,y_\lambda)\in A_{CD}\) which converges
in \(P\times P\) to a pair \((x,y)\) with \(y\in D\) has
\(x\in C\).
\end{enumerate}
Equivalently, the exact closure condition is
\begin{equation}\label{eq:oc-6}
\overline{R\cap(C\times D)}^{\,P\times P}\cap(P\times D)
 \ \subseteq\ C\times D.
\end{equation}
In particular, a closed source component \(C\subseteq P\) gives
a closed embedding, without any additional closedness assumption on
\(D\). Every component pair therefore gives a closed embedding in
the locally path connected range of the original hypotheses.
\end{theorem}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
First the restriction \(b_D:E_D\to D\) is a closed map, even
when \(D\) is not closed in \(P\). Indeed, a closed subset
\(F\subseteq E_D\) has the form \(F=F_0\cap E_D\) for some
closed subset \(F_0\subseteq R\), and
\begin{equation}\label{eq:oc-7}
b_D(F)=b(F_0)\cap D.
\end{equation}
Closedness of \(b\) makes this closed in \(D\).

If \(A_{CD}\) is closed in \(E_D\), every closed subset of
\(A_{CD}\) is closed in \(E_D\), hence has closed image in
\(D\) by \eqref{eq:oc-7}. Thus the continuous injective map \(\beta_{CD}\)
is closed, with closed image, and its inverse onto that image is
continuous. This proves that it is a closed embedding.

Conversely, suppose \(\beta_{CD}\) is a closed embedding. Write
\(B=\beta_{CD}(A_{CD})\), a closed subset of \(D\), and let
\[
 u:B\longrightarrow A_{CD}\longrightarrow E_D
\]
be its continuous inverse followed by inclusion. On the closed
subspace \(b_D^{-1}(B)\subseteq E_D\), one has
\begin{equation}\label{eq:oc-8}
A_{CD}=\{r\in b_D^{-1}(B):r=u(b_D(r))\}.
\end{equation}
The right side is the equalizer of two continuous maps into the
Hausdorff space \(E_D\), and therefore is closed. Since
\(b_D^{-1}(B)\) is closed in \(E_D\), this proves that
\(A_{CD}\) is closed in \(E_D\).

The closed relation \(R\) contains the closure of \(A_{CD}\) in
\(P\times P\). Consequently
\[
 \overline{A_{CD}}^{\,E_D}
 =\overline{A_{CD}}^{\,P\times P}\cap(P\times D).
\]
Thus \eqref{eq:oc-6} is equivalent to closedness in \(E_D\). The net
formulation is the same condition: a closed subset contains limits
of its nets, and a point in the closure is the limit of a net selected
from the intersections with its neighborhoods. This gives all three
equivalences for arbitrary topological spaces, without replacing
nets by sequences.

If \(C\) is closed in \(P\), then
\(A_{CD}=E_D\cap s^{-1}(C)\) is closed in \(E_D\), proving the
stated sufficient condition. If \(P\) is locally path connected,
each point has an open path connected neighborhood contained in its
path component. Every path component is consequently open, and its
complement, a union of other path components, is open as well.
Thus all components are closed, giving the final assertion.
\end{proof}

\begin{remark}
\label{rem:oc-exactness}
Closedness of \(C\) in \(P\) is a useful sufficient condition,
not a necessary one. For \(C=D\),
Theorem~\ref{thm:oc-path-antichain} gives \(A_{CC}=\delta(C)\)
and \(\beta_{CC}\) is the identity of \(C\) under the diagonal
homeomorphism. Its image is all of \(C\), hence closed in its
specified target, including for a component \(C\) that is not
closed in \(P\). The necessary and sufficient condition is the
relative closedness in \eqref{eq:oc-6}.
\end{remark}
\sourcecredit{\citet{GrothCote150}. Grothendieck scans~67--71, archive sheets~066--070, ordered-space/component assertion.}

\subsection{A compact example with nonclosed component image}

The underlying sine curve has the standard two path components \cite[p.~1]{OCMITSine2006}; the proof below gives their calculation and the ordered construction.

\begin{example}
\label{ex:oc-nonclosed-component-piece}
There is a compact Hausdorff \(P\) satisfying the preceding hypotheses,
with closed locally embedded target and a Hurewicz source, both
having compact inverse images of compact sets, and with every lower
interval linearly ordered, for which
\(\beta_{CD}\) has nonclosed image. Thus those hypotheses alone do
not supply the extra closedness in
Theorem~\ref{thm:oc-closed-embedding-criterion}.
\end{example}
\sourcecredit{\citet[p.~1]{OCMITSine2006}.}

\begin{proof}
Let
\begin{equation}\label{eq:oc-9}
\begin{aligned}
Y&=[0,1]\times[-1,1],&
G&=\{(u,\sin(1/u)):0<u\leq1\},\\
V&=\{0\}\times[-1,1],&X&=G\cup V\subseteq Y.
\end{aligned}
\end{equation}
The set \(X\) is the closure of \(G\) in the compact square
\(Y\). Indeed, every limit with positive first coordinate lies
on \(G\) by continuity of \(u\mapsto\sin(1/u)\), and all other
limits lie on \(V\). Conversely, for each \(v\in[-1,1]\), choose
\(\theta\) with \(\sin\theta=v\) and take sufficiently large
positive integers \(n\); then
\((1/(2\pi n+\theta),v)\in G\) tends to \((0,v)\).
Hence \(X\) is compact and Hausdorff.

The sets \(G,V\) are exactly the path components of \(X\).
Each is path connected: projection to the first coordinate gives a
homeomorphism \(G\cong(0,1]\), and \(V\cong[-1,1]\).
To exclude a path joining them, suppose
\(\alpha:[0,1]\to X\) starts in \(V\) and ends in \(G\),
and write its coordinates as \((a(t),c(t))\). The connected
component of the open subset \(a^{-1}((0,1])\) containing \(1\)
has the form \((t_0,1]\), with \(a(t_0)=0\). On this interval,
\(c(t)=\sin(1/a(t))\). For every sufficiently small
\(\varepsilon>0\), choose \(t\in(t_0,t_0+\varepsilon)\).
The intermediate value property of \(a\) on \([t_0,t]\)
shows that it takes every value between \(0\) and \(a(t)>0\).
Among those values are reciprocals of sufficiently large numbers
\(2\pi n+\pi/2\) and \(2\pi n+3\pi/2\), so \(c\) takes
both values \(1\) and \(-1\) arbitrarily near \(t_0\) from the
right. This contradicts continuity at \(t_0\). There is no such
path, proving the component assertion. In particular, \(G\) is
not closed in \(X\).

Let \(\iota:X\hookrightarrow Y\) be inclusion, and form the
topological disjoint union
\[
 P=X_{\mathrm{lo}}\amalg Y_{\mathrm{hi}},
\]
with inclusion homeomorphisms \(\ell:X\to X_{\mathrm{lo}}\)
and \(h:Y\to Y_{\mathrm{hi}}\). Give it the order
\begin{equation}\label{eq:oc-10}
p\leq q\quad\Longleftrightarrow\quad
 p=q\quad\text{or}\quad
 (p,q)=(\ell(x),h(\iota(x)))\text{ for some }x\in X.
\end{equation}
The only strict arrows go from the lower copy to the upper copy.
There are no composable pairs of strict arrows, so reflexivity,
antisymmetry and transitivity follow directly. Its relation is
\begin{equation}\label{eq:oc-11}
R=\Delta_P\cup J,\qquad
 J=\{(\ell(x),h(\iota(x))):x\in X\}.
\end{equation}
Both \(P\) and \(R\) are compact Hausdorff. More explicitly,
\(P\) is a finite disjoint union of compact Hausdorff spaces;
\(\Delta_P\) and \(J\) are compact subspaces of the Hausdorff
space \(P\times P\), so their union is closed and compact.

The three pieces \(\Delta_{X_{\mathrm{lo}}}\),
\(\Delta_{Y_{\mathrm{hi}}}\), and \(J\) are clopen in \(R\),
as is seen by intersecting with the appropriate products of the
two clopen summands of \(P\). On these pieces, \(b\) is,
respectively, the identity of \(X\), the identity of \(Y\), and
the closed embedding \(\iota:X\hookrightarrow Y\), followed
by the corresponding copy inclusions. Thus \(b\) is a local
topological embedding. It is closed because it is a continuous map
from compact \(R\) to Hausdorff \(P\). For either projection,
the inverse image of a compact subset of \(P\) is closed in
compact \(R\), and hence compact.

For clarity, \(s\) has the full Hurewicz homotopy lifting property.
Let \(Z\) be any space, let \(f:Z\to R\) be continuous, and
let \(H:Z\times[0,1]\to P\) satisfy \(H(z,0)=s(f(z))\).
The inverse images under \(f\) of the three displayed clopen
pieces give a clopen partition of \(Z\). For each fixed \(z\),
the path \(H(z,-)\) stays in the summand of \(P\) where it
starts, since the summands are clopen. On either diagonal part
of that partition, set
\[
 \widetilde H(z,t)=(H(z,t),H(z,t)).
\]
On the part whose initial value lies in \(J\), write
\(H(z,t)=\ell(x(z,t))\) and set
\[
 \widetilde H(z,t)=
 \bigl(\ell(x(z,t)),h(\iota(x(z,t)))\bigr).
\]
The function \(x=\ell^{-1}H\) is continuous there. These formulas
are continuous on clopen subsets covering \(Z\times[0,1]\), so
together they define a continuous lift with
\(s\widetilde H=H\) and \(\widetilde H(z,0)=f(z)\).

Every lower point has a singleton lower interval. An upper point
\(h(y)\) has a singleton lower interval when \(y\notin X\),
and has the two-element chain
\(\ell(y)<h(y)\) when \(y\in X\). Thus every lower interval
is linearly ordered.

Take \(C=\ell(G)\) and \(D=h(Y)\). The first is a path
component by the component calculation for \(X\); the second
is a path component because the square \(Y\) is path connected
and the two summands of \(P\) are clopen. Then
\begin{equation}\label{eq:oc-12}
A_{CD}=\{(\ell(x),h(x)):x\in G\},\qquad
 \beta_{CD}(\ell(x),h(x))=h(x).
\end{equation}
This is a homeomorphism onto \(h(G)\) with its subspace topology,
but that image is not closed in \(D=h(Y)\). Explicitly, the
points \(x_n=(1/(2\pi n),0)\in G\) tend to \((0,0)\in V\).
The corresponding points of \(A_{CD}\) converge in \(E_D\) to
\((\ell(0,0),h(0,0))\notin A_{CD}\). This proves failure of the
exact relative closedness condition and of the closed-embedding
conclusion, while verifying every hypothesis originally stated.
\end{proof}

For the exact comparison with the convention in the MIT handout,
whose graph ends at first coordinate \(1/\pi\), let
\[
 \psi(t)=
 \begin{cases}
 \displaystyle\pi+\frac{\pi}{2\pi-1}(t-1),&1\leq t\leq2\pi,\\[3pt]
 t,&t\geq2\pi.
 \end{cases}
\]
This is an increasing homeomorphism from \([1,\infty)\) onto
\([\pi,\infty)\). The map fixing \((0,v)\) and sending
\((u,\sin(1/u))\) to
\((1/\psi(1/u),\sin\psi(1/u))\) is a homeomorphism between the
two closed sine curves. On their tails it is the identity, which
proves continuity at every point of the vertical segment; on the
graph its continuous inverse uses \(\psi^{-1}\). This identifies
both of the component inclusions used in the source comparison.

\section{The connected-component quotient and its strict arrows}
\label{sec:oc-connected}

Grothendieck's component map in cote~150, scan~70, uses connected
components and is asserted to preserve strict comparisons. We now
compute both component maps in one compact example. The construction
uses Bing's plane pseudoarc~\cite[Example~1, pp.~43--44]{OCBing1951};
the order, its lifting operation and its quotient maps are specified
below. Hua records the ordered-deployment assertion, together with
the remaining geometric scope
\cite[\S77, p.~384]{IS_Hua}.

\begin{example}\label{ex:oc-connected-collapse}
There is a compact connected metric space \(P\) of covering dimension
at most three with a closed partial order \(R\). Its target is a proper
local embedding, its source is a proper Hurewicz fibration, and every
lower interval is a chain of at most two points. The sole strict arrow
has collared target. The path-component order has precisely one strict
comparison, while the canonical map to the connected-component set
sends that comparison to an identity. On the sole connected-component
piece the target fails injectivity; on every path-component piece it
is a closed embedding.
\end{example}
\sourcecredit{\citet[Example~1, pp.~43--44]{OCBing1951}; \citet[\S77, p.~384]{IS_Hua}.}

\begin{proof}
We attach an oscillating ray to a pathless continuum, place one arrow
from the remainder to the ray endpoint, and compute the two quotients.
Let \(K\subset\mathbb R^2\) be a nondegenerate compact hereditarily
indecomposable continuum supplied by Bing's construction. Every path
in \(K\) is constant. Indeed, a nonconstant path would have a
nondegenerate image continuum \(H\). Uniform continuity partitions
its domain into finitely many consecutive intervals whose image
continua have diameter less than \(\operatorname{diam}H\). Each is
proper, and consecutive unions are connected. Take the least number
of initial pieces whose union is \(H\). It exceeds one, and the union
of all preceding pieces and the last piece are two proper continua
with union \(H\). This contradicts hereditary indecomposability.

Choose \(k_0\in K\). For every positive integer \(n\), choose a
finite \(1/n\)-net in \(K\). The open \(1/n\)-neighborhood of
\(K\) in the plane is connected: it is the union of the connected
sets \(K\cup B(k,1/n)\), all containing \(K\). An open connected
subset of the plane is polygonally path connected; the points
reachable by polygonal paths form an open and relatively closed
subset, which proves this assertion. On \([n,n+1]\), choose a
polygonal loop based at \(k_0\) that visits the finite net and stays
in that neighborhood. The concatenated map
\(q:[1,\infty)\to\mathbb R^2\) is continuous. Its distance to
\(K\) tends to zero, and its cluster set is exactly \(K\): the
successive nets approximate every point, while the distance estimate
excludes all other limits.

Set
\[
 T=\{(q(t),1/t):t\geq1\},\qquad
 P=T\cup(K\times\{0\}),\qquad c=(q(1),1),
\]
and fix \(a\in K\times\{0\}\). The height coordinate identifies
\(T\) with \([1,\infty)\). The cluster calculation shows that
\(P=\overline T\); it is bounded and closed in \(\mathbb R^3\),
hence compact, and it is connected as the closure of the connected
set \(T\). For any finite open cover of \(P\), take a sufficiently
fine locally finite triangulation of \(\mathbb R^3\). Its open vertex stars restrict
to a refinement, by a Lebesgue number of the cover. Each point belongs
to the stars of the vertices of its carrier simplex, at most four.
Only finitely many such stars meet the compact set. This proves the
claimed covering-dimension bound.

There is no path from the remainder into \(T\). Otherwise an interval
component of the inverse image of \(T\) has a left endpoint with
height zero. Immediately to its right the ray parameter is a
continuous function tending to infinity. On each sufficiently short
interval it takes every value in an entire tail \([M,\infty)\), by
the intermediate value property. Continuity of the path at the left
endpoint would force \(q(t)\) to converge as \(t\to\infty\).
Its nondegenerate cluster set forbids this. A path staying in the
remainder is constant by the preceding argument. Thus the path
components of \(P\) are \(T\) and the singleton points of
\(K\times\{0\}\).

Put \(R=\Delta_P\cup\{(a,c)\}\). There are no composable pairs
of strict arrows, so this is a partial order. Both pieces are compact
and disjoint in the Hausdorff space \(P\times P\); the singleton
strict-arrow piece and the diagonal are clopen in \(R\). The two
projections are closed with compact fibers and have compact inverse
images of compact sets. On the diagonal the target is the identity,
and on the other open piece it is a point embedding. It is therefore
a local embedding. Every lower interval is a singleton, except
\(\mathord\downarrow c=\{a,c\}\).

We verify the source lifting property with every parameter space.
Let \(f:Z\to R\) and \(H:Z\times[0,1]\to P\) satisfy
\(H(z,0)=s(f(z))\). The inverse image
\(Z_e=f^{-1}\{(a,c)\}\) is clopen. For \(z\in Z_e\), the path
\(H(z,-)\) starts at \(a\), whose path component is a singleton,
so it is constant. Lift it constantly to \((a,c)\). On the
complement lift by \((H(z,t),H(z,t))\). The two formulas define a
continuous map on the clopen partition of \(Z\times[0,1]\), agree
with \(f\) at zero, and project to \(H\). This is the full Hurewicz
property. The neighborhood of \(c\) parameterized by
\(t\in[1,1+\varepsilon)\) is a collar of that endpoint.
There is at most one incoming strict collar at any point. Choose this
collar to avoid \(a\). On the diagonal the source is the identity,
so its inverse-image collar has the same product coordinate. On the
strict-arrow component its image is \(a\), so the inverse image of
the chosen collar is empty. These formulas verify the source/collar
compatibility as well as the collared-target condition.

Writing \(q_{\rm pc}\) and \(q_{\rm conn}\) for the two quotient
maps, we have the exact factorization
\[
 P\xrightarrow{q_{\rm pc}}
 \{T\}\amalg\{\{k\}:k\in K\times\{0\}\}
 \xrightarrow{r}\{*\},\qquad q_{\rm conn}=r q_{\rm pc}.
\]
The only strict path-component comparison is \(\{a\}<T\), and
\(r\) sends it to the identity of the one-point ordered set.
The connected-component target restriction contains the distinct
arrows \((a,c)\) and \((c,c)\) with the same image \(c\).
For path components the nonempty restrictions are the diagonal
identities and \(\{c\}\hookrightarrow T\), each a closed embedding.
This proves every assertion about the actual maps.
\end{proof}

The preceding example computes the connected-component obstruction
in the archival claim. The path-component theorem applies to it, and
its path-component pieces have closed images. The explicit failure of
closed image for a path-component piece is instead the inclusion in
Example~\ref{ex:oc-nonclosed-component-piece}. These two conclusions
are related by the displayed quotient factorization and by the
computed target maps, without identifying the two component sets.

\subsection{An open source and open connected components}

The source map can align representatives of a connected component by
an open-and-closed image argument. We state all hypotheses used by
that argument; the Hurewicz lifting property is unnecessary here.

\begin{proposition}\label{prop:oc-open-source-components}
Let \(P\) be Hausdorff, let \(R\subset P\times P\) be a closed
partial order, and let its projections be \(s(x,y)=x\) and
\(b(x,y)=y\). Assume that their fibers are compact, that \(b\) is
locally injective and closed, that \(s\) is open and closed, and that
every connected component of \(P\) is open. Distinct comparable
points lie in distinct connected components. For the component map
\(q_{\rm conn}\), the exact relation
\((q_{\rm conn}\times q_{\rm conn})(R)\) is a partial order and
has the quotient universal property of
Theorem~\ref{thm:oc-component-order} with connected components.
When every lower interval is linearly ordered, the target on the
arrows between two fixed connected components is a closed embedding.
\end{proposition}
\sourcecredit{\citet{OCMayConcise}, \citet{GrothCote150}. Grothendieck cote~150 scans~67--71, archive sheets~66--70; May Chapter~7 Sections~1--2 pp.~49--50.}

\begin{proof}
The proof of Lemma~\ref{lem:oc-diagonal-fibres} uses no lifting
property, so the diagonal is clopen, every lower interval is finite,
every upper interval is compact, and there is no infinite increasing
sequence. A connected component \(D\) is clopen under the present
hypothesis. Consequently
\[
 A_D=R\cap b^{-1}(D),\qquad
 A_D^{<}=A_D\setminus\Delta_P
\]
are clopen in \(R\). Their source images are clopen in \(P\),
because \(s\) is open and closed. A connected component meeting
either image is contained in it.

Suppose \(x<y\) with both points in one component \(C\). The
set \(s(A_C^{<})\) meets \(C\) and therefore contains it. Every
point of \(C\) has a strict successor in \(C\). Repeated choices
produce an infinite increasing sequence, a contradiction. Thus each
connected component is an antichain.

Given \(x\leq y\) from \(C\) to \(D\) and an arrow from
\(D\) to \(E\), the clopen set \(s(A_E)\) meets \(D\) and
contains \(y\). There is an arrow \(y\leq z\) with \(z\in E\),
and composition gives \(x\leq z\). This proves transitivity.
For a cycle \(C\preceq D\preceq C\), the same operation gives
\(x\leq y\leq z\) with \(x,z\in C\) and \(y\in D\).
The antichain conclusion gives \(x=z\), and antisymmetry on points
gives \(y=x\), hence \(C=D\). The factorization of a componentwise
constant monotone map is proved by choosing any representing arrow,
exactly as in Theorem~\ref{thm:oc-component-order}.

Two sources in one component with a common target are comparable
under the linear lower-interval assumption. The antichain conclusion
identifies them, so the component-piece target is injective. Its
source component is closed. The restriction-of-a-closed-map argument
in Theorem~\ref{thm:oc-closed-embedding-criterion} now proves that
it is a closed embedding.
\end{proof}
\space
\section{Coherent assembly from incident flags}
\label{bv:assembly:section}

The strict-chain construction used below is the spatial
d\'ecollage of Barwick, Glasman and Haine
\cite[Construction 2.7.1, Lemma 2.7.3, and Theorem 2.7.4,
pp.~44--45]{BGHExodromy}. We give the augmentation and the
colimit calculation explicitly. The geometric comparison with
the singular homotopy type uses Lurie's Corollary A.9.4 with
its stated hypotheses \cite[pp.~1457--1458]{LurieHA}.

Regard a poset \(P\) as an infinity category through its nerve.
Let \(\operatorname{sd}(P)\) be the poset of nonempty finite strict
chains in \(P\), ordered by inclusion. Write \(\mathcal S\) for
the infinity category of spaces and
\(\mathcal C^{\mathrm{gpd}}\) for the localization of an infinity
category \(\mathcal C\) at all its arrows.
For a groupoid \(G\), write \(BG\) for its classifying space.

We use Lurie's precise singular-shape convention. A space \(Y\)
has singular shape when the realization counit
\(|\operatorname{Sing}(Y)|\to Y\) induces an equivalence on
shape; locally of singular shape means that every open subspace
has this property \cite[Definitions A.4.9 and A.4.15,
pp.~1419--1420]{LurieHA}. Here the shape comparison is tested
by the induced natural transformation on global sections of
every constant sheaf of spaces, as in
\cite[Definitions A.4.2 and A.4.4, p.~1418]{LurieHA}.

\begin{theorem}[Coherent flag assembly]
\label{bv:assembly:theorem}
Let \(X\) be paracompact and locally of singular shape, equipped
with a conical stratification \(X\to P\), where \(P\) satisfies
the ascending chain condition. Use the exit-singular model
\[
\mathcal E=\operatorname{Exit}(X)=\operatorname{Sing}_P(X).
\]
For a strict chain \(\sigma=(p_0<\cdots<p_m)\), define
\begin{equation}
D(\sigma)=\operatorname{Fun}_{/P}([m],\mathcal E).
\label{bv:assembly:flag-space}
\end{equation}
Every \(D(\sigma)\) is a space. Restriction along every subchain
gives a coherent diagram
\(D:\operatorname{sd}(P)^{\mathrm{op}}\to\mathcal S\), and its
canonical augmentation induces an equivalence
\begin{equation}
\operatorname*{colim}_{\sigma\in\operatorname{sd}(P)^{\mathrm{op}}}
D(\sigma)\xrightarrow{\simeq}\operatorname{Sing}(X).
\label{bv:assembly:space-formula}
\end{equation}
No asphericity assumption is used in
\eqref{bv:assembly:space-formula}.

Under the additional assumption that every \(D(p)\) and every
\(D(p<q)\), for every incident pair \(p<q\), is a \(1\)-type,
every flag space is a \(1\)-type. Put
\(G_\sigma=\Pi_1D(\sigma)\). With all restriction functors and
their coherent comparison isomorphisms retained, one obtains
\begin{equation}
\operatorname*{colim}_{\sigma\in\operatorname{sd}(P)^{\mathrm{op}}}
BG_\sigma\xrightarrow{\simeq}\operatorname{Sing}(X).
\label{bv:assembly:groupoid-formula}
\end{equation}
This colimit is formed in \(\mathcal S\).
\end{theorem}
\sourcecredit{\citet[Definitions A.4.9 and A.4.15,
pp.~1419--1420]{LurieHA}; \citet[Recollection 2.6.1, p.~43]{BGHExodromy}.}

The proof has two stages. We first identify the strict-chain
augmentation with groupoid completion by comparing it with the complete
Segal nerve. The support of a weak chain supplies the required final
indexing functor. We then apply Lurie's geometric comparison to the
actual exit-to-singular inclusion. This keeps track of the augmentation
and every restriction map through the construction.

\begin{proof}
The projection \(\mathcal E\to P\) is conservative by
\cite[Theorem A.6.4]{LurieHA}. A transformation in the fiber
\eqref{bv:assembly:flag-space} has each component above an
identity of \(P\). Every component is therefore an equivalence.
A natural transformation with equivalence components is an
equivalence, so the entire functor fiber is a space.
This also identifies the mapping-space notation:
\[
\operatorname{Map}_{\operatorname{Cat}_\infty/P}
(\sigma,\mathcal E)
\simeq
\operatorname{Fun}_{/P}(\sigma,\mathcal E)^\simeq
\simeq D(\sigma).
\]
Restriction is functorial with all of its coherences.

First specify the augmentation. Let
\(L:\mathcal E\to\mathcal E^{\mathrm{gpd}}\) be localization.
For each \(\sigma:[m]\to P\), postcomposition gives
\[
D(\sigma)\longrightarrow
\operatorname{Fun}([m],\mathcal E^{\mathrm{gpd}}).
\]
The constant-diagram maps
\[
\mathcal E^{\mathrm{gpd}}\longrightarrow
\operatorname{Fun}([m],\mathcal E^{\mathrm{gpd}})
\]
are natural equivalences, because the groupoid completion of
\([m]\) is contractible. Their inverse in the functor category
provides a coherent cocone and hence an actual map
\begin{equation}
a_{\mathcal E}:
\operatorname*{colim}_{\operatorname{sd}(P)^{\mathrm{op}}}
D(\sigma)\longrightarrow\mathcal E^{\mathrm{gpd}}.
\label{bv:assembly:augmentation}
\end{equation}
Evaluation at any one vertex describes the component after
choosing that vertex; the images of the chain's arrows supply
the homotopies between those descriptions.

We prove that \eqref{bv:assembly:augmentation} is an equivalence.
The complete Segal nerve has terms
\[
W_n=\operatorname{Fun}([n],\mathcal E)^\simeq.
\]
Projection to the discrete space of weak chains in \(P\) gives
\begin{equation}
W_n\simeq
\coprod_{\alpha:[n]\to P}D_\alpha,
\qquad
D_\alpha=\operatorname{Fun}_{/P}([n],\mathcal E).
\label{bv:assembly:weak-chain-decomposition}
\end{equation}
Each fiber is a space by the same conservativity argument.
The complete Segal model is recalled in
\cite[Recollection 2.6.1, p.~43]{BGHExodromy}.
For any space \(K\), its full faithfulness gives
\[
\begin{aligned}
\operatorname{Map}_{\mathcal S}(|W_\bullet|,K)
&\simeq
\operatorname{Map}_{\operatorname{Fun}(\Delta^{\mathrm{op}},\mathcal S)}
(W_\bullet,\operatorname{const}K)\\
&\simeq
\operatorname{Map}_{\operatorname{Cat}_\infty}(\mathcal E,K).
\end{aligned}
\]
For the second equivalence, the complete Segal nerve of the
groupoid \(K\) is naturally equivalent to the constant simplicial
space \(K\). Thus \(|W_\bullet|\) has the universal property of
\(\mathcal E^{\mathrm{gpd}}\).

Let \(\Delta/P\) be the category of weak chains. Its morphisms
\(\alpha\to\beta\) are ordinal maps \(\theta\) with
\(\beta\theta=\alpha\). The realization of
\eqref{bv:assembly:weak-chain-decomposition} is
\begin{equation}
|W_\bullet|
\simeq
\operatorname*{colim}_{\alpha\in(\Delta/P)^{\mathrm{op}}}D_\alpha.
\label{bv:assembly:weak-chain-colimit}
\end{equation}
Indeed, maps from either side into a test space are exactly
families of maps from all \(D_\alpha\), with the same
coherences for every ordinal restriction.

Factor each weak chain uniquely as
\[
\alpha=\overline\alpha\,s_\alpha,\qquad
[n]\xrightarrow{s_\alpha}[r]\xrightarrow{\overline\alpha}P,
\]
where \(s_\alpha\) is surjective and \(\overline\alpha\) is strict.
Let \(\rho:\Delta/P\to\operatorname{sd}(P)\) take the image chain.
Precomposition gives
\begin{equation}
s_\alpha^*:D_{\overline\alpha}\longrightarrow D_\alpha.
\label{bv:assembly:repetition-map}
\end{equation}
Select the last vertex of each repeated-value block to obtain
\(t_\alpha:[r]\to[n]\). Then \(s_\alpha t_\alpha=\mathrm{id}\),
and the inequalities \(i\le t_\alpha s_\alpha(i)\) give
\[
\mathrm{id}_{[n]}\Longrightarrow t_\alpha s_\alpha.
\]
Its components stay within repeated-value blocks. Every lift
of \(\alpha\) carries them to equivalences, so restriction along
\(t_\alpha\) is an inverse to
\eqref{bv:assembly:repetition-map} up to that natural equivalence.
The maps \(s_\alpha^*\) are themselves coherent in \(\alpha\):
for \(\beta\theta=\alpha\), one has
\(s_\beta\theta=\iota s_\alpha\), where
\(\iota:\rho(\alpha)\hookrightarrow\rho(\beta)\) includes the
image chains.

Let \(j:\operatorname{sd}(P)\to\Delta/P\) include strict chains.
There is an adjunction \(\rho\dashv j\), since
\[
\operatorname{Hom}_{\Delta/P}(\alpha,j\tau)
\cong
\operatorname{Hom}_{\operatorname{sd}(P)}(\rho(\alpha),\tau).
\]
Both sets have one element exactly when the image of \(\alpha\)
is contained in \(\tau\). Therefore \(\rho^{\mathrm{op}}\) is
final. Explicitly, the comma category
\(\tau\downarrow\rho^{\mathrm{op}}\) has initial object
\((j\tau,\mathrm{id})\). Applying
\eqref{bv:assembly:repetition-map} and finality to
\eqref{bv:assembly:weak-chain-colimit} gives
\begin{equation}
\mathcal E^{\mathrm{gpd}}
\simeq
\operatorname*{colim}_{(\Delta/P)^{\mathrm{op}}}D_\alpha
\simeq
\operatorname*{colim}_{(\Delta/P)^{\mathrm{op}}}D_{\rho(\alpha)}
\simeq
\operatorname*{colim}_{\operatorname{sd}(P)^{\mathrm{op}}}D_\sigma.
\label{bv:assembly:categorical-calculation}
\end{equation}
Tracing the cocones identifies this equivalence with
\eqref{bv:assembly:augmentation}. No finiteness condition on
the poset entered this categorical calculation.

For the geometric endpoint, use the exact inclusion
\[
i:\operatorname{Sing}_P(X)\hookrightarrow\operatorname{Sing}(X).
\]
Under the standing hypotheses of the theorem,
\cite[Corollary A.9.4, pp.~1457--1458]{LurieHA} proves that
\(i\) is a weak homotopy equivalence of simplicial sets.
Groupoid completion is the underlying homotopy type of the
exit simplicial-set model. Hence \(i\) induces
\begin{equation}
\overline i:\mathcal E^{\mathrm{gpd}}
\xrightarrow{\simeq}\operatorname{Sing}(X).
\label{bv:assembly:geometric-comparison}
\end{equation}
The map in \eqref{bv:assembly:space-formula} is precisely
\(\overline i\circ a_{\mathcal E}\).
This step uses the cited geometric theorem with its full
hypotheses.

For the \(1\)-type assertion, restriction to the spine gives
\begin{equation}
D(p_0<\cdots<p_m)\simeq
D(p_0<p_1)\times^h_{D(p_1)}
D(p_1<p_2)\times^h_{D(p_2)}\cdots
\times^h_{D(p_{m-1})}D(p_{m-1}<p_m).
\label{bv:assembly:segal}
\end{equation}
This is the composition equivalence for an infinity category:
the spine is the concatenation of the elementary edges, and
its map to the whole chain is an equivalence in
\(\operatorname{Cat}_\infty/P\).
Mapping it to \(\mathcal E\) gives
\eqref{bv:assembly:segal}; compare
\cite[Lemma 2.7.3, p.~45]{BGHExodromy}.
Homotopy limits of \(1\)-types are \(1\)-types. For the displayed
finite fiber products, this follows successively from the
homotopy exact sequence of a homotopy fiber. Thus every
\(D(\sigma)\) is a \(1\)-type.

The canonical maps
\[
D(\sigma)\longrightarrow B\Pi_1D(\sigma)
\]
identify components and fundamental groupoids. Their higher
homotopy groups vanish on both sides, so these maps are
equivalences. They form a natural transformation of the full
space-valued diagrams. Taking the colimit and composing with
\eqref{bv:assembly:space-formula} proves
\eqref{bv:assembly:groupoid-formula}.
For an empty poset, the stratified space, exit category, and
both colimits are empty, giving the same conclusion.
\end{proof}

The groupoids in \eqref{bv:assembly:groupoid-formula} are regarded
as a \((2,1)\)-category, equivalently as the infinity category of
\(1\)-types. An explicit presentation consists of functors
\(F_{\sigma\tau}:G_\tau\to G_\sigma\) for
\(\sigma\subseteq\tau\), together with natural isomorphisms
\(\theta_{\sigma\tau\upsilon}:
F_{\sigma\tau}F_{\tau\upsilon}\Rightarrow F_{\sigma\upsilon}\).
For four nested chains the equality is
\[
\theta_{\sigma\tau\nu}\circ
(F_{\sigma\tau}\theta_{\tau\upsilon\nu})
=
\theta_{\sigma\upsilon\nu}\circ
(\theta_{\sigma\tau\upsilon}F_{\upsilon\nu}).
\]
Identity comparisons are identities. These equations retain the
composition information required by the colimit.

\begin{example}[The ordinary-groupoid colimit comparison]
\label{bv:assembly:ordinary-colimit-example}
The target of the colimit has a concrete comparison test.
Take the conservative category \(\mathcal E=P\), where \(P\)
is the nonempty face poset of the tetrahedral sphere.
Every flag space is a point, and the colimit in spaces is the
realization of its subdivided face poset, namely \(S^2\).
The ordinary colimit of the constant terminal-groupoid diagram
is the terminal groupoid. The comparison is
\(S^2\to *\), and its induced map
\(\pi_2(S^2)\cong\mathbb Z\to0\) proves that this comparison is
not an equivalence.
\end{example}
\sourcecredit{\citet{HatcherAT}, \citet{BGHExodromy}. Exodromy strict-chain construction2.7.1 and Theorem~2.7.4 pp.~44--45; Hatcher sphere homotopy and simplicial realization.}

\subsection{The precise source-fibration sufficient condition}
\label{bv:assembly:local-links}

Use compactly generated compact-open mapping spaces and define,
for each \(p<q\),
\begin{equation}
H_{p,q}(X)=
\{\gamma:[0,1]\to X:
\gamma(0)\in X_p,\ 
\gamma(t)\in X_q\ \text{for }t>0\},
\qquad
e_0:H_{p,q}(X)\to X_p.
\label{bv:assembly:holink-map}
\end{equation}
\begin{corollary}[The source-fibration sufficient condition]
\label{bv:assembly:source-fibration-corollary}
Let \(X\) be paracompact and locally of singular shape, with a
conical \(P\)-stratification, where \(P\) satisfies the ascending
chain condition. Suppose every stratum \(X_p\) is a \(1\)-type.
For every incident pair \(p<q\), require that the actual map
\(e_0:H_{p,q}(X)\to X_p\) in
\eqref{bv:assembly:holink-map} be a fibration. For each
\(x\in X_p\), require an open neighborhood \(V\) of \(x\) for
which the space of paths in \(H_{p,q}(V)\) starting at \(x\)
is a \(1\)-type.
Then every flag space \(D(\sigma)\) is a \(1\)-type, and the
canonical map \eqref{bv:assembly:groupoid-formula}, with the
full coherent groupoid diagram, is an equivalence.
\end{corollary}
\sourcecredit{\citet[Definition A.7.3, p.~1436; Remark A.7.4 and Example A.7.5,
p.~1437]{LurieHA}.}

We compare the incident-pair flag space with its endpoint-variable
homotopy link. The main point is to retain both endpoint variables while
passing from paths to exit arrows. The source fibration then lets us
read the higher homotopy groups from the base and the fixed-source
link.

\begin{proof}
The exact comparison with the flag diagram is
\begin{equation}
\operatorname{Sing}H_{p,q}(X)
\simeq D(p<q).
\label{bv:assembly:holink-comparison}
\end{equation}
This is the model in
\cite[Definition A.7.3, p.~1436; Remark A.7.4 and Example A.7.5,
p.~1437]{LurieHA}. A parameter simplex on the left is a
continuous map \(|\Delta^k|\times[0,1]\to X\) whose zero slice
lies in \(X_p\) and whose positive slices lie in \(X_q\).
The realization of \(\Delta^k\times\Delta^1\) is the product
of the two realizations. Its standard triangulation therefore
turns that family into a simplicial map
\(\Delta^k\times\Delta^1\to\operatorname{Sing}_P(X)\) over
the fixed edge \(p<q\). Conversely, gluing its continuous
simplices recovers the family. These operations commute with
faces and degeneracies. Conservativity makes the resulting
function complex a Kan complex, so it represents the space
on the right. Both endpoint evaluations are preserved.

Here is the local comparison for a fixed \(x\in X_p\).
For a compact family \(F:K\times[0,1]\to X\) of holink paths
starting at \(x\), and a neighborhood \(V\) of \(x\), compactness
gives a common \(\epsilon>0\) with
\(F(K\times[0,\epsilon])\subseteq V\).
Rescale by \(\gamma(t)\mapsto\gamma(\epsilon t)\).
Varying the scale from \(1\) to \(\epsilon\) gives a homotopy
through fixed-source holink paths. In a relative family,
boundary paths already contained in \(V\) stay in \(V\).
Thus local inclusion induces isomorphisms on all homotopy
groups and components. This is the prefix-rescaling mechanism
also used in \cite[Lemma A.7.7, p.~1437]{LurieHA}.

Under the stated source-fibration hypothesis, the homotopy
exact sequence of \eqref{bv:assembly:holink-map} contains,
at each point and for \(k\ge2\),
\[
\pi_k(e_0^{-1}(x))\longrightarrow
\pi_k(H_{p,q}(X))\longrightarrow\pi_k(X_p).
\]
The two outer groups vanish, so the middle group vanishes.
Equation \eqref{bv:assembly:holink-comparison} makes every
\(D(p<q)\) a \(1\)-type. The argument is componentwise and
includes empty incidence spaces.
\end{proof}

The incident-pair quantifier is used exactly in
\eqref{bv:assembly:segal}: consecutive entries of a chosen
strict flag can skip intermediate labels in \(P\).
For an intermediate \(r\), the available comparison is
\[
D(p<r)\times^h_{D(r)}D(r<q)\longrightarrow D(p<q),
\]
which composes a specified factorization through \(r\).
The proof uses the \(1\)-type of the target itself.

The qualification about individual incident links can be seen
in a closed four-ball. Stratify \(D^4\) by a boundary point
\(p\), the remaining boundary \(q\), and the interior.
The strata are a point, \(\mathbb R^3\), and \(\mathbb R^4\).
At \(p\), the whole normal link is \(D^3\), while its part
incident to \(q\) is \(S^2\). The relevant comparison is
\[
S^2\hookrightarrow D^3,\qquad
\pi_2(S^2)\cong\mathbb Z\longrightarrow\pi_2(D^3)=0.
\]
The fixed-source holink into \(q\) has the weak homotopy type
\(S^2\). Thus the whole normal link's asphericity does not
supply the required incident fiber.

\subsection{Explicit coherence for the trivial and Hopf bundles}
\label{bv:assembly:circle-bundles}

We now construct the full good-cover groupoid diagrams for
\(S^2\times S^1\to S^2\) and \(S^3\to S^2\).
The standard Hopf local trivializations are recalled in
\cite[Examples 4.44--4.45, pp.~377--378]{HatcherAT}.

\begin{theorem}[Coherent diagrams for the two circle bundles]
\label{bv:assembly:circle-bundle-theorem}
Index the trivial bundle \(S^2\times S^1\to S^2\) by \(n=0\)
and the Hopf bundle \(S^3\to S^2\) by \(n=1\).
There is a common good cover with tetrahedral nerve such that
every nonempty local total space is homotopy equivalent to
\(S^1\), and every inclusion-induced homomorphism on its
fundamental group is the identity of \(\mathbb Z\) under the
positive fiber-generator identification.

The full local fundamental-groupoid diagrams admit equivalent
coherent presentations with \(B\mathbb Z\) at every index and
identity restriction functors. With cover indices ordered as
\(0<1<2<3\), their alternating integral cover cocycles are
\[
c^{(n)}_{123}=n,\qquad
c^{(n)}_{012}=c^{(n)}_{013}=c^{(n)}_{023}=0.
\]
For nonempty nested intersection indices \(I\subseteq J\subseteq K\),
the compositor is \(c^{(n)}_{\min I,\min J,\min K}\).
As a cochain on the ordered nerve of the opposite face poset,
this is the negative pullback of the cover cocycle under the
minimum-vertex map.

The two coherent diagrams have no coherent equivalence.
Their colimits in spaces recover the respective total homotopy
types, whose fundamental groups are
\[
\pi_1(S^2\times S^1)\cong\mathbb Z,\qquad
\pi_1(S^3)=0.
\]
\end{theorem}
\sourcecredit{\citet[Examples 4.44--4.45, pp.~377--378]{HatcherAT}.}

We use the same tetrahedral cover for both bundles and retain the
fundamental groupoids before choosing their one-object presentations.
The transition lifts determine the restriction functors and their
comparison transformations. Their triple-overlap integers record the
bundle's clutching degree; evaluation on the oriented sphere detects
the difference and also fixes the sign from the opposite flag order.

\begin{proof}
Use the sphere
\[
S=\partial\Delta^3
=
\{(t_0,t_1,t_2,t_3):
t_i\ge0,\ \textstyle\sum_i t_i=1,\ \min_i t_i=0\},
\]
oriented as the boundary of the ordered tetrahedron.
Put \(U_i=\{t_i>0\}\).
For a nonempty proper subset \(I\subset\{0,1,2,3\}\), put
\(U_I=\bigcap_{i\in I}U_i\).
Each \(U_I\) contracts linearly to the barycenter \(b_I\).
Indeed, a coordinate outside \(I\) vanishes at the starting
point and throughout this contraction. These are exactly the
nonempty intersections, so the cover is good and its nerve is
\(\partial\Delta^3\).

Use \(n\in\{0,1\}\) to construct the two bundles. Define the
alternating integer cochain
\begin{equation}
c^{(n)}_{123}=n,\qquad
c^{(n)}_{012}=c^{(n)}_{013}=c^{(n)}_{023}=0,
\label{bv:assembly:tetrahedral-cocycle}
\end{equation}
with zero values on repeated indices. Define real transition
lifts on pair overlaps by
\begin{equation}
\lambda^{(n)}_{12}=nt_3,\qquad
\lambda^{(n)}_{23}=nt_1,\qquad
\lambda^{(n)}_{13}=-nt_2,\qquad
\lambda^{(n)}_{0j}=0,
\label{bv:assembly:transition-lifts}
\end{equation}
with antisymmetry and zero diagonal.
On every nonempty triple overlap,
\begin{equation}
\lambda^{(n)}_{ij}+\lambda^{(n)}_{jk}
-\lambda^{(n)}_{ik}=c^{(n)}_{ijk}.
\label{bv:assembly:lift-cocycle}
\end{equation}
On \(U_{123}\), this is
\(n(t_1+t_2+t_3)=n\), since \(t_0=0\).
On \(U_{012}\), the only possible term is \(nt_3=0\);
the other two ordered triples have the same verification.
Consequently
\(g^{(n)}_{ij}=\exp(2\pi i\lambda^{(n)}_{ij})\)
satisfies \(g^{(n)}_{ij}g^{(n)}_{jk}=g^{(n)}_{ik}\).
Glue by
\begin{equation}
(x,z)_j\sim(x,g^{(n)}_{ij}(x)z)_i
\label{bv:assembly:bundle-gluing}
\end{equation}
to obtain \(E_n\to S\). The bundle \(E_0\) is
\(S\times S^1\).

For the identification of \(E_1\), let \(F=[123]\) be the
closed face and let \(A\) be the closure of its complement.
Both are disks. The local coordinates equal to \(1\) give a
section over \(A\), because every relevant pair transition
there equals \(1\). Over \(F\), a section has coordinates
\begin{equation}
z_1=1,\qquad z_2=e^{-2\pi int_3},\qquad
z_3=e^{2\pi int_2}.
\label{bv:assembly:face-section}
\end{equation}
Substitution verifies the gluing equations, using
\(t_1+t_2+t_3=1\). Against the section on \(A\), its boundary
transition is \(1\) on \([12]\) and \([31]\), and is
\(e^{-2\pi int_3}\) on \([23]\).
Its winding in the traversal \([12],[23],[31]\) is \(-n\).

The Hopf bundle over \(\mathbb{CP}^1\) has sections
\begin{equation}
s_0(w)=\frac{(1,w)}{\sqrt{1+|w|^2}},
\qquad
s_1(v)=\frac{(v,1)}{\sqrt{1+|v|^2}}.
\label{bv:assembly:hopf-sections}
\end{equation}
On \(w=e^{2\pi iu}\), \(v=e^{-2\pi iu}\), they satisfy
\(s_1=s_0e^{-2\pi iu}\).
Choose a boundary parameter \(u\in[0,1]\) that traverses the
three edges above in successive thirds. The transition for
\(E_1\) is \(e^{-2\pi ih(u)}\), where
\[
h(u)=
\begin{cases}
0,&0\le u\le1/3,\\
3u-1,&1/3\le u\le2/3,\\
1,&2/3\le u\le1.
\end{cases}
\]
The difference \(h(u)-u\) is continuous on the boundary circle.
Extend it over \(F\) by \(a(\rho,u)=\rho(h(u)-u)\) in disk
coordinates. Multiplication of the \(F\)-section by
\(e^{2\pi ia}\) changes its boundary transition to
\(e^{-2\pi iu}\). A homeomorphism of the two disk decompositions
of \(S\) and \(\mathbb{CP}^1\) now identifies the gluing with
\eqref{bv:assembly:hopf-sections}. This gives an actual bundle
isomorphism over that base homeomorphism. Thus \(E_1\) is the
Hopf bundle, with total space \(S^3\).

\paragraph{The actual groupoids and restriction functors.}
Let \(\mathcal I\) be the poset of the nonempty proper index
subsets. For each \(I\), trivialize over \(U_I\) using
\(a(I)=\min I\). Define \(\mathcal H_I\) with objects
\((x,\bar t)\), where \(x\in U_I\) and
\(\bar t\in\mathbb R/\mathbb Z\), and morphisms
\begin{equation}
\operatorname{Hom}_{\mathcal H_I}
((x,\bar t),(y,\bar u))
=
\{r\in\mathbb R:r\bmod\mathbb Z=\bar u-\bar t\}.
\label{bv:assembly:groupoid-morphisms}
\end{equation}
Composition adds displacements.
The contractibility of \(U_I\) gives a unique base-path
homotopy class, while a circle-path class is determined by its
lifted displacement. Hence this is the fundamental groupoid
of \(E_n|_{U_I}\) in the chosen trivialization.

For \(I\subseteq J\), set \(a=a(I)\), \(b=a(J)\).
The actual inclusion-induced functor
\(R^{(n)}_{IJ}:\mathcal H_J\to\mathcal H_I\) is
\begin{equation}
\begin{aligned}
(x,\bar t)&\longmapsto
(x,\bar t+\overline{\lambda^{(n)}_{ab}(x)}),\\
r:(x,\bar t)\to(y,\bar u)&\longmapsto
r+\lambda^{(n)}_{ab}(y)-\lambda^{(n)}_{ab}(x).
\end{aligned}
\label{bv:assembly:actual-restrictions}
\end{equation}
For \(I\subseteq J\subseteq K\), the object shifts of
\(R^{(n)}_{IJ}R^{(n)}_{JK}\) and \(R^{(n)}_{IK}\)
differ by the integer \(c^{(n)}_{abc}\); hence their circle
coordinates agree. The same constant cancels between the two
morphism endpoints. Thus
\[
R^{(n)}_{IJ}R^{(n)}_{JK}=R^{(n)}_{IK}.
\]
These formulas give a strict diagram of the actual local
fundamental groupoids. An endomorphism is an integer, and
\eqref{bv:assembly:actual-restrictions} sends it to itself.
Both bundles therefore have the same local groups and identity
homomorphisms under the fiber-generator identifications.

\paragraph{The skeletal comparisons and their coherence.}
Let \(\ell:\mathbb R/\mathbb Z\to[0,1)\) choose the principal
representative, used on the object sets of the fundamental
groupoids. Define \(Q_I:\mathcal H_I\to B\mathbb Z\) by
sending all objects to the sole object and setting
\begin{equation}
Q_I(r)=r-\ell(\bar u)+\ell(\bar t).
\label{bv:assembly:skeletal-equivalence}
\end{equation}
This is a bijection on each morphism set and is essentially
surjective, hence an equivalence.

Take every skeletal restriction functor
\(F^{(n)}_{IJ}\) to be the identity of \(B\mathbb Z\).
There is a natural isomorphism
\(\eta^{(n)}_{IJ}:Q_J\Rightarrow Q_IR^{(n)}_{IJ}\)
whose component at \((x,\bar t)\) is
\begin{equation}
k^{(n)}_{ab}(x,\bar t)=
\ell(\bar t)+\lambda^{(n)}_{ab}(x)
-\ell\!\left(\bar t+\overline{\lambda^{(n)}_{ab}(x)}\right).
\label{bv:assembly:comparison-component}
\end{equation}
Its value is an integer. Naturality is the equality
\[
Q_IR^{(n)}_{IJ}(r)-Q_J(r)
=
k^{(n)}_{ab}(y,\bar u)-k^{(n)}_{ab}(x,\bar t),
\]
obtained directly from
\eqref{bv:assembly:actual-restrictions} and
\eqref{bv:assembly:skeletal-equivalence}.

For \(I\subseteq J\subseteq K\), write
\(a=a(I)\), \(b=a(J)\), \(c=a(K)\).
Cancellation of the principal representatives gives
\begin{equation}
\begin{aligned}
&k^{(n)}_{ab}
\!\left(x,\bar t+\overline{\lambda^{(n)}_{bc}(x)}\right)
+k^{(n)}_{bc}(x,\bar t)-k^{(n)}_{ac}(x,\bar t)\\
&\qquad=
\lambda^{(n)}_{ab}(x)+\lambda^{(n)}_{bc}(x)
-\lambda^{(n)}_{ac}(x)
=c^{(n)}_{abc}.
\end{aligned}
\label{bv:assembly:compositor-calculation}
\end{equation}
The principal representatives cancel because the two total
shifts have the same class modulo integers.
Thus the reduced coherent diagram has \(B\mathbb Z\) at each
index, identity restriction functors, and compositor
\begin{equation}
\alpha^{(n)}_{IJK}:
F^{(n)}_{IJ}F^{(n)}_{JK}\Longrightarrow F^{(n)}_{IK},
\qquad
\alpha^{(n)}_{IJK}=c^{(n)}_{a(I)a(J)a(K)}.
\label{bv:assembly:compositor}
\end{equation}
For four nested intersections its coherence is
\[
c^{(n)}_{bcd}-c^{(n)}_{acd}
+c^{(n)}_{abd}-c^{(n)}_{abc}=0.
\]
This follows by telescoping the transition lifts, or directly
from \eqref{bv:assembly:compositor-calculation}.
The natural isomorphisms \(\eta^{(n)}_{IJ}\) identify this
coherent diagram with the actual strict diagram above.

\paragraph{The opposite-order sign and the obstruction.}
A simplex of \(N(\mathcal I^{\mathrm{op}})\) is ordered
\((K,J,I)\), for \(I\subset J\subset K\).
The minimum-vertex map \(v\) sends it to
\((a(K),a(J),a(I))\). Consequently, as cochains on this
ordered nerve,
\begin{equation}
(v^*c^{(n)})(K,J,I)
=
c^{(n)}_{a(K)a(J)a(I)}
=
-\alpha^{(n)}_{IJK}.
\label{bv:assembly:opposite-sign}
\end{equation}
Repeated minima give zero on both sides.
The vertex map is homotopic to the canonical subdivision map
by straight interpolation in the largest original simplex,
compatibly on faces, so it induces an isomorphism on
cohomology.

The original cocycle evaluates to \(n\) on
\([123]-[023]+[013]-[012]\).
The compositor cochain evaluates to \(-n\) with the opposite
face-poset ordering. Explicitly, over \([123]\) the only
nonzero flag is
\[
\{1,2,3\}\supset\{2,3\}\supset\{3\}.
\]
Its barycentric column vectors have determinant \(1/6\), and
its compositor is \(c^{(n)}_{321}=-n\).
This verifies the sign in
\eqref{bv:assembly:opposite-sign}.

An attempted coherent identification of the two reduced
diagrams, fixing the fiber generator, changes the compositor
by a coboundary of its arrow-comparison integers.
Such a coboundary evaluates to zero on the fundamental cycle;
the difference of the displayed compositor classes evaluates
to minus one. The comparison equation therefore has no
solution. Allowing reversal of the generator changes the sign
of this evaluation. Naturality along the connected nerve
forces the generator sign to be the same at all vertices,
so zero still cannot map to the generator class.

\paragraph{Assembly of the total spaces and the groups.}
The pulled-back good cover of \(E_n\) is numerable.
For an explicit subordinate partition on \(S\), use
\[
\rho_i(t)=
\frac{\max(t_i-\tfrac18,0)}
{\sum_j\max(t_j-\tfrac18,0)}.
\]
The denominator is positive, and the support of \(\rho_i\)
is contained in \(U_i\).
In the cover realization, \((\rho_i)\) gives a section of
the projection to \(E_n\). Straight interpolation of the
barycentric coordinates gives a homotopy from the composite
in the other direction to the identity. Taking the
finite-intersection poset amounts to compatible barycentric
subdivision of this realization. Therefore
\[
\operatorname*{colim}_{I\in\mathcal I^{\mathrm{op}}}
\operatorname{Sing}(E_n|_{U_I})
\xrightarrow{\simeq}\operatorname{Sing}(E_n).
\]
Each local total space is homotopy equivalent to \(S^1\).
The natural equivalences to \(B\Pi_1(E_n|_{U_I})\) identify
this colimit with that of the full coherent groupoid diagram.

Compute the fundamental group in the two-disk clutching model
already constructed. Add collars to the disks \(A\) and \(F\),
giving an open cover with annular intersection.
The two total pieces retract to solid tori, and the overlap
retracts to a two-torus.
Let \(z\) be the fiber loop and let \(u\) be the boundary loop
with constant \(A\)-fiber coordinate.
In the \(A\)-piece, \(u\) maps to the identity and \(z\) to
the fiber generator. In the \(F\)-piece, the transition of
winding \(-n\) makes \(u\) have fiber winding \(n\), while
\(z\) remains the fiber generator.
Van Kampen's theorem
\cite[Theorem 1.20, pp.~43--46]{HatcherAT}
therefore gives
\begin{equation}
\pi_1(E_n)\cong\langle z\mid z^n=1\rangle.
\label{bv:assembly:fundamental-group}
\end{equation}
For \(n=0\) the relation is vacuous; for \(n=1\) it kills
the generator.

The coherence supplies exactly this relation.
On a triple overlap, the path from section \(s_i\) to \(s_j\)
with displacement \(\lambda^{(n)}_{ij}\), followed by the
path to \(s_k\) and the inverse direct path, has winding
\(c^{(n)}_{ijk}\).
Choose the three edges from vertex \(0\) as a spanning tree.
The triangle relations are
\[
t_{ij}t_{jk}=z^{c^{(n)}_{ijk}}t_{ik}.
\]
The three faces containing \(0\) kill the remaining edge
generators, and \([123]\) imposes \(z^n=1\).
Thus the explicitly specified local pieces and homomorphisms
assemble, with their respective coherences, to
\[
\pi_1(S^2\times S^1)\cong\mathbb Z,
\qquad
\pi_1(S^3)=0.
\]
The maps and obstruction above identify precisely the
information carried by the triple-overlap natural
transformations.
\end{proof}

\space
\section{Neighborhood germs and finite flag descent}
\label{bv:c4:section}

Let \(X\) be a metric space with a stratification indexed by a finite
poset \(I\). Write its nonempty, locally closed strata as \(S_i\), and
assume the frontier condition and closed lower unions:
\begin{equation}
\overline{S_i}\subseteq\bigcup_{k\leq i}S_k,
\qquad
\bigcup_{i\in A}S_i\ \text{is closed whenever \(A\subseteq I\) is lower}.
\label{bv:c4:frontier}
\end{equation}
Assume that the stratification is homotopically stratified in Quinn's
metric sense. For an incident pair \(i<k\), this means that
\(S_i\subseteq S_i\cup S_k\) is tame and that initial evaluation on
its homotopy link is a fibration. Here
\begin{equation}
\operatorname{holink}(A,B)
=\{\gamma\in C([0,1],A):
\gamma(0)\in B,\ \gamma(t)\in A\setminus B\text{ for }t>0\}
\label{bv:c4:holink}
\end{equation}
has the compact-open topology. Tameness uses a neighborhood deformation
relative to \(B\), with points outside \(B\) remaining outside until
the terminal time.

We regard spaces through their singular complexes, hence as objects
of the infinity-category \(\mathcal S\), and form
\(\operatorname{Pro}(\mathcal S)\); see
\cite[Section~3.2]{BHHPro}. The maps used below are
continuous maps on explicitly refined representatives.

\subsection{Neighborhood systems and closed pure subsets}
\label{bv:c4:neighborhoods}

Put
\begin{equation}
O_i=X\setminus\bigcup_{k<i}S_k.
\label{bv:c4:Oi}
\end{equation}
Then \(O_i\) is open and \(S_i\) is closed in \(O_i\). Let \(\Lambda\)
be the cofiltered poset of common tuples
\(\mathbf U=(U_i)_{i\in I}\), where \(U_i\) is an open neighborhood
of \(S_i\) in \(O_i\). An arrow \(\mathbf U'\to\mathbf U\) means
\(U_i'\subseteq U_i\) for every \(i\). Finite intersections of
coordinate choices give common refinements. Define
\begin{equation}
V_i=\{\operatorname{Sing}(U_i)\}_{\Lambda},
\qquad
V_d=\left\{\operatorname{Sing}\left(\bigcap_{i\in d}U_i\right)\right\}_{\Lambda}
\label{bv:c4:flag-germs}
\end{equation}
for a nonempty flag \(d\). For a band \(A\), define its union germ by
\begin{equation}
V_A^\cup
=\left\{\operatorname{Sing}\left(\bigcup_{a\in A}U_a\right)\right\}_{\Lambda}.
\label{bv:c4:union-germ}
\end{equation}
For the bands \(J,L\) below, write \(V_J=V_J^\cup\) and
\(V_L=V_L^\cup\). Intersections with a union \(Z\) of strata always
mean the trace of every representative.

\begin{lemma}[Lower frontiers and band neighborhoods]
\label{bv:c4:lower-frontiers}
For a convex subset \(A\subseteq I\), set
\begin{equation}
\downarrow A=\{i:i\leq a\text{ for some }a\in A\},
\quad B_A=(\downarrow A)\setminus A,
\quad X_A=\bigcup_{a\in A}S_a,
\quad O_A=X\setminus X_{B_A}.
\label{bv:c4:band-boundary}
\end{equation}
The subset \(B_A\) is lower, \(O_A\) is open, and \(X_A\) is closed
in \(O_A\). The system \(V_A^\cup\) is canonically isomorphic to
the neighborhood prospace of \(X_A\) in \(O_A\).
\end{lemma}
\sourcecredit{\citet{Quinn}, \citet{BHHPro}. Quinn Definition~3.1 and Proposition~3.2 p.~469, complete proof pp.~471--472; BHH Section~3.2 pp.~602--604.}

\begin{proof}
Take \(b\in B_A\), \(c\leq b\), and \(a\in A\) with \(b\leq a\).
Then \(c\in\downarrow A\). Membership \(c\in A\) would imply
\(b\in A\) by convexity along \(c\leq b\leq a\). Hence
\(c\in B_A\), proving that \(B_A\) is lower.
Finiteness and \eqref{bv:c4:frontier} give
\[
\overline{X_A}^{\,X}\subseteq X_{\downarrow A},
\qquad
X_A=X_{\downarrow A}\setminus X_{B_A}.
\]
Thus \(X_A\) is locally closed in \(X\) and closed in \(O_A\).

Restrict every \(U_a\), \(a\in A\), to \(U_a\cap O_A\). This
restriction is cofinal, and the resulting union is an open
neighborhood of \(X_A\) in \(O_A\). Conversely, for any such
neighborhood \(N\), the choices \(U_a=N\cap O_a\) satisfy
\(\bigcup_a U_a\subseteq N\). These inclusions, together with
simultaneous refinement, give the asserted canonical pro-isomorphism.
\end{proof}
The component-union assertion below is refuted by
Example~\ref{ex:bv:quinn-components}. For the closed unions of whole
original strata used in the flag and band arguments,
Theorem~\ref{bv:c4:whole-strata} supplies the required deformation.

\paragraph{Historical assertion, refuted.}\begin{quote}
\label{bv:c4:quinn}
In a metric homotopically stratified space with a finite closed-skeleton
filtration, a closed pure subset \(K\), meaning a union of components
of strata, has a neighborhood \(N\) and a deformation
\begin{equation}
h:N\times[0,1]\longrightarrow X,\qquad
h(x,0)=x,\quad h(x,1)\in K,\quad h(k,t)=k.
\label{bv:c4:fixed-deformation}
\end{equation}
For \(t<1\), the trajectory of \(x\) remains in its original stratum.
\end{quote}

This is \cite[Definition~3.1 and Proposition~3.2, p.~469]{Quinn}.
The metric assumption appears at the beginning of Quinn's Section~3.
His time convention is related to \eqref{bv:c4:fixed-deformation}
by the involution \(\tau(t)=1-t\): for his deformation \(r\), take
\(h(x,t)=r(x,\tau(t))\).

For the actual whole-stratum setting, choose a linear
extension of \(I\). Its initial segments are lower, so their unions
are closed skeleta. For incomparable strata, the frontier condition
makes each stratum clopen in their union. The neighborhood consisting
of one stratum gives its tame deformation, and the homotopy link to
the other is empty, with the fibration lifting property holding
vacuously. The incident pairs retain the given HSS data.
The same verification applies to any union of retained whole strata:
the pair spaces and their data agree with the original pair spaces,
and finite initial unions are relatively closed. In particular,
each \(O_A\) in Lemma~\ref{bv:c4:lower-frontiers} has the required
metric HSS structure, and \(X_A\) is a closed union of whole retained
strata there. Theorem~\ref{bv:c4:whole-strata} therefore supplies its
nearly stratum-preserving neighborhood deformation in that ambient space.

For an open subset \(G\) of the deformation's ambient space, put
\begin{equation}
\mathcal C_h(G)=\{x\in N:h(x,[0,1])\subseteq G\}.
\label{bv:c4:control}
\end{equation}
We take \(N\) open inside the neighborhood. The set
\(\mathcal C_h(G)\) is open: continuity gives a product
neighborhood at each point of a trajectory, and compactness of
\([0,1]\) reduces the required spatial intersection to finitely
many neighborhoods. Every point of \(K\cap G\) belongs to it.

We also use the following explicit metric shrinking. For a closed
nonempty \(A\subseteq M\) and an open neighborhood \(U\) with
nonempty complement, the set
\begin{equation}
U^-=\{x\in M:\rho(x,A)<\tfrac12\rho(x,M\setminus U)\}
\quad\text{satisfies}\quad
A\subseteq U^-\subseteq\overline{U^-}^{\,M}\subseteq U.
\label{bv:c4:normal-shrinking}
\end{equation}
Continuity yields the weak inequality on the closure. Outside
\(U\), that inequality would force membership in the closed
set \(A\), proving the final containment. For \(U=M\), take
\(U^-=M\); for \(A=\varnothing\), take \(U^-=\varnothing\).

\subsection{Stratum and flag comparisons}
\label{bv:c4:flag-comparisons}

\begin{samepage}
\begin{theorem}[Stratum and flag germs]
\label{bv:c4:flag-theorem}
The actual inclusions
\begin{equation}
\operatorname{const}\operatorname{Sing}(S_i)
\longrightarrow V_i\cap Z\longrightarrow V_i
\label{bv:c4:stratum-comparison}
\end{equation}
are equivalences in \(\operatorname{Pro}(\mathcal S)\) for every
locally closed union \(Z\) of strata containing \(S_i\).
For every flag \(d=(i_0<\cdots<i_n=j)\), the actual inclusions
\begin{equation}
V_d\cap S_j\longrightarrow V_d\cap Z\longrightarrow V_d
\label{bv:c4:flag-comparison}
\end{equation}
are equivalences for every such \(Z\) containing \(S_j\).
They also induce isomorphisms in
\(\operatorname{Pro}(\mathrm{HoTop})\).
\end{theorem}
\sourcecredit{\citet{Quinn}, \citet{BHHPro}. Quinn Definition 2.1 p.~451; Proposition 2.9(3) p.~460 and proof pp.~461--463; Definition 3.1 p.~469; Lemma 3.3 pp.~469--471 (corrected relative parameters p.~470). Hughes Lemma 5.2 author pp.~6--7. May-Sigurdsson 239-page author manuscript: Definition 1.1.1 and Proposition 1.1.2 pp.~8--10, Lemma 5.2.4 and Definition 5.2.5 pp.~64--65, Lemma 8.1.3 p.~103, Proposition 8.2.1(ii) pp.~104--105. BHH Section 3.2 pp.~602--604. Clapp Proposition~1.3 is the attribution in May--Sigurdsson Proposition~8.2.1(ii), author pp.~104--105; the manuscript bibliography identifies the original on author p.~231.}

\end{samepage}

The fixed whole-stratum deformation retracts a sufficiently small neighborhood
onto the terminal stratum. For an intersection of neighborhoods, the
required shrinking must also keep its entire trajectory inside every
other member of the flag. We arrange this with closure-controlled open
sets and then use one common indexing category to retain all homotopies
under refinement.

\begin{proof}
Choose once the deformation \(h_i:N_i\times[0,1]\to O_i\)
of Theorem~\ref{bv:c4:whole-strata}. For a target neighborhood \(U_i\),
the source \(U_i'=\mathcal C_{h_i}(U_i)\) is a neighborhood of
\(S_i\), and the endpoint
\[
U_i'\longrightarrow S_i,\qquad x\longmapsto h_i(x,1)
\]
is inverse to the inclusion after refinement. One composite is
the identity on \(S_i\); the other is homotopic to the refinement
inclusion by the controlled restriction of \(h_i\).
For a point of \(Z\), the trajectory stays in its stratum before
the endpoint and ends in \(S_i\subseteq Z\), so the same argument
restricts throughout to \(Z\).

For the flag, fix a target tuple \(\mathbf U\) and use the fixed
deformation \(h_j\) of \(S_j\subseteq O_j\).
For \(i\in d\setminus\{j\}\), choose \(U_i^-\) with
\(\overline{U_i^-}^{\,O_i}\subseteq U_i\) by
\eqref{bv:c4:normal-shrinking}. Since \(i<j\), one has
\(O_j\subseteq O_i\). Define
\begin{equation}
\begin{split}
U_j^-={}&\mathcal C_{h_j}(U_j)\cap
\bigcap_{i\in d\setminus\{j\}}
\left[
\left(O_j\setminus\overline{U_i^-}^{\,O_i}\right)
\cup\mathcal C_{h_j}(U_i\cap O_j)
\right].
\end{split}
\label{bv:c4:flag-control}
\end{equation}
This is open and contains \(S_j\). Indeed, a point of \(S_j\)
outside a displayed closure lies in the complementary term.
A point in that closure lies in \(U_i\), and its fixed trajectory
lies in \(U_i\cap O_j\).

For \(x\in\bigcap_{i\in d}U_i^-\), each lower entry puts \(x\)
in the corresponding closure in \eqref{bv:c4:flag-control}.
Thus the second term of every bracket applies, giving
\begin{equation}
h_j\left(\left(\bigcap_{i\in d}U_i^-\right)\times[0,1]\right)
\subseteq\bigcap_{i\in d}U_i.
\label{bv:c4:flag-track}
\end{equation}
Its endpoint belongs to
\(S_j\cap\bigcap_{i\in d}U_i\). Therefore \(h_j(-,1)\)
represents the inverse
\begin{equation}
V_d\longrightarrow V_d\cap S_j.
\label{bv:c4:flag-inverse}
\end{equation}
The endpoint fixes the trace with \(S_j\), and
\eqref{bv:c4:flag-track} supplies the other inverse homotopy.
The same homotopy restricts to \(Z\) because its endpoint belongs
to \(S_j\subseteq Z\), proving \eqref{bv:c4:flag-comparison}.

For completeness, the refinement compatibility is explicit.
Use the poset of pairs \((\mathbf W,\mathbf U)\) such that
\(\mathbf W\subseteq\mathbf U\), \(W_j\subseteq N_j\), and
\[
h_j\left(\left(\bigcap_{i\in d}W_i\right)\times[0,1]\right)
\subseteq\bigcap_{i\in d}U_i.
\]
Order these pairs by simultaneous shrinking. Given finitely many
target tuples and source bounds, intersect the constraints and
perform \eqref{bv:c4:normal-shrinking}--\eqref{bv:c4:flag-control}
inside them. Thus the pair poset is cofiltered, and each projection
to the neighborhood system is coinitial. The endpoint maps and
homotopies on this poset are natural transformations, since all
are restrictions of the same \(h_j\).
After applying singular complexes, they are compatible homotopies
of diagrams. Cofinal reindexing identifies these diagrams with
the original proobjects, proving the inverse identities in
\(\operatorname{Pro}(\mathcal S)\). Taking homotopy classes gives
the asserted ordinary pro-homotopy-category isomorphisms.

Finally, the trace neighborhood convention is intrinsic:
every open neighborhood of \(S_i\) in \(O_i\cap Z\) is \(G\cap Z\)
for an open \(G\subseteq O_i\) containing \(S_i\).
The trace functor therefore supplies the required cofinal
identification of neighborhood systems.
\end{proof}

\subsection{Dominated bands}
\label{bv:c4:bands}

Fix convex bands \(J,L\subseteq I\) satisfying the domination
relations
\[
\forall j\in J\ \exists\ell\in L:\ j\leq\ell,
\qquad
\forall\ell\in L\ \exists j\in J:\ j\leq\ell.
\]
The domination conditions make either band empty exactly when
both are empty. For \(J=L=\varnothing\), the interval subspace,
the union representatives, and the flag category defined below
are empty. The comparison is the identity of the empty prospace,
and all the cohomology groups are zero. The remaining constructions
use nonempty \(J,L\).
Their interval hull and upper trace are
\begin{equation}
I'=\{i:\exists j\in J,\ \ell\in L,\ j\leq i\leq\ell\},
\qquad
X'=\bigcup_{i\in I'}S_i,\qquad
V_J^L=V_J\cap X_L.
\label{bv:c4:hull}
\end{equation}
The notation \(X_L\) is the union also denoted \(X_L^*\);
the identifying map is the identity on each \(S_\ell\).

\begin{lemma}[Order properties of the interval hull]
\label{bv:c4:hull-lemma}
The set \(I'\) is the smallest convex subset containing
\(J\cup L\). In \(I'\), the subset \(J\) is lower and \(L\)
is upper. Moreover,
\begin{equation}
B_J\subseteq B_L,\qquad O_L\subseteq O_J.
\label{bv:c4:ambient-inclusion}
\end{equation}
\end{lemma}
\sourcecredit{\citet{Quinn}, \citet{BHHPro}. Quinn Definition~3.1 and Proposition~3.2 p.~469, complete proof pp.~471--472; BHH Section~3.2 pp.~602--604.}

\begin{proof}
Domination gives \(J\cup L\subseteq I'\). For \(a,b\in I'\)
and \(a\leq c\leq b\), choose \(j\in J\) with \(j\leq a\)
and \(\ell\in L\) with \(b\leq\ell\). Then
\(j\leq c\leq\ell\), proving convexity. Every convex set
containing \(J\cup L\) contains each such interval, proving
minimality and uniqueness.

For \(i\in I'\), \(j\in J\), and \(i\leq j\), choose
\(j_0\in J\) with \(j_0\leq i\). Convexity of \(J\)
along \(j_0\leq i\leq j\) gives \(i\in J\).
The upper-set assertion follows by the corresponding argument
with an upper endpoint in \(L\).

Take \(b\in B_J\), with \(b\leq j\in J\) and \(b\notin J\).
Choose \(\ell\in L\) with \(j\leq\ell\). Thus
\(b\in\downarrow L\). Membership \(b\in L\) would supply
\(j_0\in J\) with \(j_0\leq b\); convexity along
\(j_0\leq b\leq j\) would give \(b\in J\).
Hence \(b\notin L\), so \(b\in B_L\). Taking the complements
of the corresponding stratum unions gives
\eqref{bv:c4:ambient-inclusion}.
\end{proof}

\begin{theorem}[Band comparison]
\label{bv:c4:band-theorem}
The actual inclusion
\begin{equation}
b_{J,L}:V_J^L\longrightarrow V_J\cap V_L
\label{bv:c4:band-map}
\end{equation}
is an equivalence in \(\operatorname{Pro}(\mathcal S)\).
Its representatives are
\[
\left(\bigcup_{j\in J}U_j\right)\cap X_L
\ \lhook\joinrel\longrightarrow\
\left(\bigcup_{j\in J}U_j\right)\cap
\left(\bigcup_{\ell\in L}U_\ell\right).
\]
\end{theorem}
\sourcecredit{\citet{Quinn}, \citet{BHHPro}. Quinn Definition 2.1 p.~451; Proposition 2.9(3) p.~460 and proof pp.~461--463; Definition 3.1 p.~469; Lemma 3.3 pp.~469--471 (corrected relative parameters p.~470). Hughes Lemma 5.2 author pp.~6--7. May-Sigurdsson 239-page author manuscript: Definition 1.1.1 and Proposition 1.1.2 pp.~8--10, Lemma 5.2.4 and Definition 5.2.5 pp.~64--65, Lemma 8.1.3 p.~103, Proposition 8.2.1(ii) pp.~104--105. BHH Section 3.2 pp.~602--604. Clapp Proposition~1.3 is the attribution in May--Sigurdsson Proposition~8.2.1(ii), author pp.~104--105; the manuscript bibliography identifies the original on author p.~231.}

Each convex band is a closed union of whole strata in its natural
open ambient space. The order relations place the upper ambient space
inside the lower one. The whole-stratum deformation onto the upper band then
gives the inverse, once we shrink its domain so that trajectories stay
inside the prescribed lower neighborhood.

\begin{proof}
Set \(A=X_J\), \(B=X_L\), \(M=O_J\), and \(N=O_L\).
By Lemmas~\ref{bv:c4:lower-frontiers} and
\ref{bv:c4:hull-lemma}, one has \(N\subseteq M\),
with \(A\) closed in \(M\) and \(B\) a closed union of whole strata in \(N\).
Use Theorem~\ref{bv:c4:whole-strata} in \(N\) to obtain
\[
h:W\times[0,1]\longrightarrow N
\]
with endpoint in \(B\).

The systems \(V_J,V_L\) can be represented simultaneously by
arbitrary neighborhoods \(U\) of \(A\) in \(M\) and \(V\)
of \(B\) in \(N\). To check the simultaneous cofinality,
choose each \(U_i\) within \(U\) for \(i\in J\setminus L\),
within \(V\) for \(i\in L\setminus J\), and within \(U\cap V\)
for \(i\in J\cap L\), always also intersecting with \(O_i\).
These are valid neighborhoods of the respective strata.
Consequently the two sides of \eqref{bv:c4:band-map}
are represented by \(U\cap B\) and \(U\cap V\).

For a target pair \((U,V)\), choose \(U^-\) with
\(\overline{U^-}^{\,M}\subseteq U\), and put
\begin{equation}
V^-=\mathcal C_h(V)\cap
\left[
\left(N\setminus\overline{U^-}^{\,M}\right)
\cup\mathcal C_h(U\cap N)
\right].
\label{bv:c4:band-control}
\end{equation}
This is an open neighborhood of \(B\). A point of \(B\)
outside the displayed closure lies in the complementary
term; a point in that closure belongs to \(U\), and its
fixed trajectory lies in \(U\cap N\).
For \(x\in U^-\cap V^-\), the complementary term is
excluded, so
\begin{equation}
h\bigl((U^-\cap V^-)\times[0,1]\bigr)\subseteq U\cap V,
\qquad
h(x,1)\in U\cap B.
\label{bv:c4:band-track}
\end{equation}
The endpoint therefore gives the inverse of
\eqref{bv:c4:band-map}. It fixes the intersection of its domain with \(B\), and
\eqref{bv:c4:band-track} supplies the other inverse homotopy.

Order controlled source-target pairs by simultaneous shrinking.
Refining any finite collection of target and source constraints,
then applying \eqref{bv:c4:normal-shrinking} and
\eqref{bv:c4:band-control}, proves that the pair category
is cofiltered and both projections are coinitial. All maps
and homotopies are restrictions of the fixed \(h\), so the
same diagram argument as in
Theorem~\ref{bv:c4:flag-theorem} proves the equivalence in
\(\operatorname{Pro}(\mathcal S)\).
\end{proof}

\subsection{The actual finite flag diagram}
\label{bv:c4:actual-cover}

Work now intrinsically in the interval subspace \(X'\).
By Lemma~\ref{bv:c4:lower-frontiers} it is locally closed
and metric. For a lower subset \(A\subseteq I'\),
\[
\overline{X_A}^{\,X'}
\subseteq
\bigcup_{\substack{k\in I'\\k\leq a\text{ for some }a\in A}}S_k
=X_A,
\]
so its lower unions are relatively closed.
Use the intrinsic neighborhoods of \(S_i\) in
\begin{equation}
O_i'=X'\setminus
\bigcup_{\substack{k\in I'\\k<i}}S_k.
\label{bv:c4:intrinsic-Oi}
\end{equation}
The trace operation \(U_i\mapsto U_i\cap X'\) identifies
these with the intrinsic neighborhood systems: every intrinsic
open neighborhood is the trace of an ambient open neighborhood
containing \(S_i\). This identification is compatible with all
finite simultaneous refinements.

Since \(L\) is upper in \(I'\), the union \(X_L\) is open
in \(X'\). Impose, cofinally,
\begin{equation}
U_\ell\subseteq X_L\quad(\ell\in L),
\qquad
U_i\cap U_k=\varnothing\quad(i\parallel k).
\label{bv:c4:adapted-neighborhoods}
\end{equation}
The first condition uses intersection with \(X_L\).
For the second, fix a metric \(\rho\) on \(X'\) and set
\[
W_{ik}=\{x:\rho(x,S_i)<\tfrac12\rho(x,S_k)\}
\quad(i\parallel k).
\]
The frontier condition gives
\(S_i\cap\overline{S_k}^{\,X'}=\varnothing\), so \(W_{ik}\)
is an open neighborhood of \(S_i\).
The sets \(W_{ik}\) and \(W_{ki}\) are disjoint, as their
two inequalities would imply
\(\rho(x,S_i)<\tfrac14\rho(x,S_i)\).
Intersecting each \(U_i\) with the finitely many \(W_{ik}\)
establishes the second condition and its cofinality.

Define the finite poset
\begin{equation}
D=\{d\subseteq J\cup L:
d\text{ is a nonempty flag},\
\min d\in J,\ \max d\in L\},
\qquad
d\longrightarrow e\ \Longleftrightarrow\ d\subseteq e.
\label{bv:c4:D}
\end{equation}
For an adapted tuple put
\begin{equation}
T_{\mathbf U}=
\left(\bigcup_{j\in J}U_j\right)\cap X_L,
\qquad
U_d=\bigcap_{i\in d}U_i.
\label{bv:c4:representatives}
\end{equation}
Because every \(S_\ell\subseteq U_\ell\subseteq X_L\),
the union of the upper neighborhoods is exactly \(X_L\).
Thus every \(U_d\) is an open subset of \(T_{\mathbf U}\).

\begin{lemma}[Membership flags]
\label{bv:c4:membership}
The opens \(U_d\), \(d\in D\), cover \(T_{\mathbf U}\).
For every \(x\in T_{\mathbf U}\), the poset
\[
D_x=\{d\in D:x\in U_d\}
\]
has terminal object
\begin{equation}
\sigma_x=\{i\in J\cup L:x\in U_i\}.
\label{bv:c4:membership-flag}
\end{equation}
\end{lemma}
\sourcecredit{\citet{GrothCote150}. Stacks Tag~01E1 Lemma~20.7.1 full proof; Tag~012X Section~12.25 displayed statements and proofs; cote~150 scans~83--84 equation~73 as inherited source locator.}

\begin{proof}
A point of \(T_{\mathbf U}\) lies in some \(U_j\), \(j\in J\),
and in a unique stratum \(S_\ell\), \(\ell\in L\), hence in
\(U_\ell\). Condition \eqref{bv:c4:adapted-neighborhoods}
makes \(\sigma_x\) a flag meeting both \(J\) and \(L\).
The lower and upper properties in
Lemma~\ref{bv:c4:hull-lemma} put its minimum in \(J\) and
its maximum in \(L\). Thus \(\sigma_x\in D\),
and \(x\in U_{\sigma_x}\), proving the covering assertion.
Every \(d\in D_x\) is a subset of \(\sigma_x\), proving
terminality.
\end{proof}

For \(d,e\in D\), their intersection is exactly
\begin{equation}
U_d\cap U_e=
\begin{cases}
U_{d\cup e},&d\cup e\text{ is a flag},\\
\varnothing,&d\cup e\text{ contains incomparable indices}.
\end{cases}
\label{bv:c4:cover-intersections}
\end{equation}
In the first case \(d\cup e\in D\).

\subsection{Derived limits on the finite flag poset}
\label{bv:c4:derived-limits}

For a covariant diagram \(A:D\to\mathrm{Ab}\), define
\begin{equation}
C^p(D;A)=\prod_{d_0<\cdots<d_p}A(d_p),
\label{bv:c4:roos}
\end{equation}
with differential
\begin{equation}
\begin{split}
(\delta c)_{d_0<\cdots<d_{p+1}}
={}&\sum_{r=0}^{p}(-1)^r
c_{d_0<\cdots<\widehat d_r<\cdots<d_{p+1}}\\
&+(-1)^{p+1}A(d_p\to d_{p+1})
c_{d_0<\cdots<d_p}.
\end{split}
\label{bv:c4:roos-differential}
\end{equation}
All products are finite.

\begin{lemma}[The derived-limit resolution]
\label{bv:c4:roos-lemma}
The complex \eqref{bv:c4:roos} computes
\[
H^p(C^\bullet(D;A))=R^p\!\lim_D A.
\]
It vanishes in degrees exceeding
\begin{equation}
b=\max\{p:d_0<\cdots<d_p\text{ is a chain in }D\}
\leq |J\cup L|-1.
\label{bv:c4:horizontal-bound}
\end{equation}
\end{lemma}
\sourcecredit{\citet{GrothCote150}. Stacks Tag~01E1 Lemma~20.7.1 full proof; Tag~012X Section~12.25 displayed statements and proofs; cote~150 scans~83--84 equation~73 as inherited source locator.}

We resolve the constant diagram by sums of representable diagrams.
At an object of the indexing poset, the resolution becomes the chain
complex of a poset with a terminal vertex. Its explicit contraction
both proves exactness and determines the last-face term in the
cochain differential.

\begin{proof}
For \(d\in D\), let
\(\mathcal P_d(e)=\mathbb Z[\operatorname{Hom}_D(d,e)]\).
The identity
\(\operatorname{Hom}(\mathcal P_d,A)=A(d)\)
makes \(\mathcal P_d\) projective. Form
\[
\mathcal P_p=\bigoplus_{d_0<\cdots<d_p}\mathcal P_{d_p}
\]
with the alternating boundary deleting a vertex; the final face
uses \(\mathcal P_{d_p}\to\mathcal P_{d_{p-1}}\) induced by
\(d_{p-1}\to d_p\). Augment to the constant diagram
\(\underline{\mathbb Z}_D\).

At \(e\), this is the augmented normalized chain complex of
\(D_{\leq e}\). Its terminal vertex contracts the complex:
append \(e\) to a degree-\(p\) chain with sign
\((-1)^{p+1}\), take zero on chains already ending in \(e\),
and send the augmented generator to \([e]\).
Cancellation of the other faces gives
\(\partial h+h\partial=\operatorname{id}\).
Hence \(\mathcal P_\bullet\) is a projective resolution.
Applying \(\operatorname{Hom}(-,A)\) gives exactly
\eqref{bv:c4:roos}--\eqref{bv:c4:roos-differential}.
Since \(\lim_D=\operatorname{Hom}(\underline{\mathbb Z}_D,-)\),
this computes its right derived functors.
Each strict inclusion increases flag cardinality, proving
\eqref{bv:c4:horizontal-bound}.
\end{proof}

\subsection{Cohomology of the band germ}
\label{bv:c4:cohomology}

An abelian sheaf \(F\) on the neighborhood germ \(V_J^L\)
is represented on one sufficiently small open representative
\(T_0\), with its restrictions to smaller representatives.
All cohomology groups of germs use the filtered-colimit convention.

\begin{theorem}[Finite flag spectral sequence]
\label{bv:c4:spectral-sequence}
For the finite category \(D\) of \eqref{bv:c4:D}, there is a
first-quadrant, strongly convergent spectral sequence
\begin{equation}
E_2^{p,q}
=R^p\!\lim_{d\in D}H^q(V_d^{X'},F)
\ \Longrightarrow\ H^{p+q}(V_J^L,F).
\label{bv:c4:main-spectral-sequence}
\end{equation}
The superscript \(X'\) denotes the intrinsic neighborhood
systems in \eqref{bv:c4:intrinsic-Oi}. For \(d\subseteq e\),
the coefficient arrow is restriction along
\(V_e^{X'}\to V_d^{X'}\). The spectral sequence is natural
in \(F\) and under shrinking, and its horizontal range is
bounded by \eqref{bv:c4:horizontal-bound}.
\end{theorem}
\sourcecredit{\citet[Tag~01E1]{Stacks01E1}; \citet[Lemmas~12.25.1 and 12.25.3]{Stacks012X}.}

The membership flag at each point makes a finite cover resolution
exact on stalks. We apply one injective resolution of the coefficient
sheaf to that resolution, so every shrinking uses the same comparison
maps. The two filtrations of the resulting double complex give the
spectral sequence, and the uniform finite horizontal length supplies
convergence after passage to the germ.

\begin{proof}
Restrict to adapted common tuples with
\(T_{\mathbf U}\subseteq T_0\). This is cofinal: intersect each
\(U_j\), \(j\in J\), with its coordinate in a tuple representing
\(T_0\), and impose \eqref{bv:c4:adapted-neighborhoods}.
Every \(U_d\subseteq T_{\mathbf U}\) is then an actual open
subset of the domain of \(F\). The coefficient map at a
representative is exactly
\begin{equation}
H^q(U_d,F|_{U_d})
\longrightarrow H^q(U_e,F|_{U_e})
\qquad(d\subseteq e),
\label{bv:c4:coefficient-arrow}
\end{equation}
induced by the open inclusion \(U_e\hookrightarrow U_d\).

Fix one tuple and write \(T=T_{\mathbf U}\). Let
\(j_d:U_d\hookrightarrow T\) denote its open inclusions.
Form the augmented sheaf complex
\begin{equation}
Q_p=
\bigoplus_{d_0<\cdots<d_p}
(j_{d_p})_!\underline{\mathbb Z}_{U_{d_p}},
\qquad
Q_\bullet\longrightarrow\underline{\mathbb Z}_T.
\label{bv:c4:sheaf-resolution}
\end{equation}
Its boundary deletes a vertex with alternating sign; the
last face is induced by
\(U_{d_p}\subseteq U_{d_{p-1}}\).
The augmentation sums the natural maps from extension by zero
to the constant sheaf on \(T\).

At \(x\in T\), the stalk of a summand is \(\mathbb Z\)
exactly when \(x\in U_{d_p}\), and is zero otherwise.
Along a chain the opens decrease, so the resulting augmented
stalk complex is the normalized chain complex of \(D_x\).
By Lemma~\ref{bv:c4:membership}, this poset has terminal
object \(\sigma_x\). The explicit terminal-vertex contraction
in Lemma~\ref{bv:c4:roos-lemma} therefore proves exactness of
\eqref{bv:c4:sheaf-resolution}.

Choose an injective resolution \(F\to\mathcal I^\bullet\)
on \(T_0\). Restriction to an open preserves injectives:
it is right adjoint to exact extension by zero, whose
stalks are the original stalks inside the open and zero
outside; see \cite[Tag~01E1]{Stacks01E1}.
All restrictions of this single resolution therefore compute
the required ordinary sheaf cohomology.

Applying \(\operatorname{Hom}(-,\mathcal I^q|_T)\) to
\eqref{bv:c4:sheaf-resolution} gives exact augmented rows.
The adjunction for extension by zero identifies their terms as
\[
\operatorname{Hom}\bigl(
(j_d)_!\underline{\mathbb Z}_{U_d},\mathcal I^q|_T\bigr)
=\Gamma(U_d,\mathcal I^q).
\]
Consequently the double complex
\begin{equation}
B_{\mathbf U}^{p,q}
=\prod_{d_0<\cdots<d_p}\Gamma(U_{d_p},\mathcal I^q),
\qquad
d_{\mathrm{tot}}=\delta+(-1)^p d_{\mathcal I}
\label{bv:c4:double-complex}
\end{equation}
has an augmented quasi-isomorphism
\begin{equation}
\Gamma(T_{\mathbf U},\mathcal I^\bullet)
\longrightarrow
\operatorname{Tot}(B_{\mathbf U}^{\bullet,\bullet}).
\label{bv:c4:augmentation}
\end{equation}
Indeed, horizontal cohomology is zero in positive degrees
and is \(\Gamma(T_{\mathbf U},\mathcal I^\bullet)\)
in degree zero.

Taking vertical cohomology first yields
\[
E_1^{p,q}
=\prod_{d_0<\cdots<d_p}H^q(U_{d_p},F).
\]
The products are finite, and the induced horizontal differential
is \eqref{bv:c4:roos-differential}. Thus
Lemma~\ref{bv:c4:roos-lemma} identifies the next page with
\[
E_2^{p,q}
=R^p\!\lim_D H^q(U_d,F).
\]
The total cohomology is \(H^\ast(T_{\mathbf U},F)\)
by \eqref{bv:c4:augmentation}.
The two filtrations of the double complex are the ordinary
double-complex spectral sequences; their bounded convergence
is also recorded in \cite[Lemmas~12.25.1 and 12.25.3]{Stacks012X}.

We now pass to the germ with all maps specified. Let
\(\Lambda_0\) be the cofiltered adapted tuple system just
chosen. For a shrinking \(\mathbf U'\to\mathbf U\),
the restrictions of the same resolution give a double-complex map
\[
B_{\mathbf U}^{\bullet,\bullet}
\longrightarrow B_{\mathbf U'}^{\bullet,\bullet},
\]
commuting with the augmentations and both differentials.
The germ groups are
\begin{equation}
\begin{split}
H^q(V_d^{X'},F)
&=\varinjlim_{\Lambda_0^{\mathrm{op}}}H^q(U_d,F|_{U_d}),\\
H^n(V_J^L,F)
&=\varinjlim_{\Lambda_0^{\mathrm{op}}}
H^n(T_{\mathbf U},F|_{T_{\mathbf U}}).
\end{split}
\label{bv:c4:germ-cohomology}
\end{equation}
The category \(\Lambda_0^{\mathrm{op}}\) is filtered.
Filtered colimits of abelian groups are exact, and the
finite products in \eqref{bv:c4:roos} are finite direct sums.
Hence the canonical map
\begin{equation}
\varinjlim_{\mathbf U}C^\bullet(D;A_{\mathbf U})
\xrightarrow{\ \cong\ }
C^\bullet\!\left(D;\varinjlim_{\mathbf U}A_{\mathbf U}\right)
\label{bv:c4:colimit-complex}
\end{equation}
is an isomorphism of complexes. Taking cohomology proves
the precise interchange
\begin{equation}
\varinjlim_{\mathbf U}R^p\!\lim_D A_{\mathbf U}
\xrightarrow{\ \cong\ }
R^p\!\lim_D\left(\varinjlim_{\mathbf U}A_{\mathbf U}\right).
\label{bv:c4:colimit-derived-limit}
\end{equation}

Take the filtered colimit of the double complexes
\eqref{bv:c4:double-complex}. Exactness preserves
\eqref{bv:c4:augmentation} as a quasi-isomorphism.
The resulting total cohomology is the second group in
\eqref{bv:c4:germ-cohomology}.
Formula \eqref{bv:c4:colimit-derived-limit} identifies the
second page, giving \eqref{bv:c4:main-spectral-sequence}.

The bound \(0\leq p\leq b\) is uniform over \(\Lambda_0\).
In each total degree \(n\), the resulting filtration
on \(H^n(V_J^L,F)\) is finite, exhaustive, and separated,
with associated graded groups \(E_\infty^{p,n-p}\).
This proves strong convergence.

A morphism of sheaf germs is represented on a common smaller
representative. Comparison maps of injective resolutions
induce the corresponding double-complex maps. Any two
comparison maps are chain homotopic, hence give the same
maps on the cohomological pages. A change of representative
passes to a common cofinal subsystem, where these maps are
the same restrictions. This proves the stated naturality.
The edge morphism is induced by the ordinary restriction family
\[
H^q(T_{\mathbf U},F)\longrightarrow
\lim_{d\in D}H^q(U_d,F)
\]
and its filtered-colimit version.
\end{proof}
\space
\subsection{Controlled flag germs and resolved faces}
\label{bv:c405:section}

Fix a finite proper conical deployment in the finite metric
homotopically stratified setting, with closed lower unions. Its resolved
objects \(\Sigma_i\) are smooth manifolds with corners. The incoming
collective embedded hypersurfaces \(\Sigma_{ij}\subset\Sigma_j\) exhaust
the boundary; incomparable incoming faces are disjoint. The source maps
\(s_{ij}:\Sigma_{ij}\to\Sigma_i\) are proper smooth locally trivial
bundles with compact manifold-with-corners fibers, compatible with all
base and fiber faces. For \(k<i<j\), the actual subsets and maps satisfy
\begin{equation}
\Sigma_{kij}=\Sigma_{kj}\cap\Sigma_{ij}
=s_{ij}^{-1}(\Sigma_{ki}),
\qquad
s_{kj}|_{\Sigma_{kij}}
=s_{ki}s_{ij}|_{\Sigma_{kij}}.
\label{bv:c405:source-identities}
\end{equation}
The boundary of a source fiber consists exactly of the
intermediate-label faces.

The complete selected radial collar system is fixed throughout.
We use Melrose's iterated boundary fibrations and compatible control
data, as recorded in \cite[Definitions 2--3, pp.~251--252]{ALMP}.
It includes transverse product collars at all face intersections,
the induced collars on all bases and fibers, and their compatibility
with the source maps. Base-face collars project to the corresponding
base collars; vertical fiber-face collars leave the source map fixed.
Choose a common normalized collar parameter \(a\in(0,1)\). The control tube of \(S_i\) in
\[
O_i=X\setminus\bigcup_{k<i}S_k
\]
is denoted by \(N_i\), with retraction \(\pi_i:N_i\to S_i\) and radius
\(\rho_i:N_i\to[0,a)\), whose zero set is \(S_i\).
For \(0<b<a\), the map
\begin{equation}
(\pi_i,\rho_i):
\{x\in N_i:\rho_i(x)\leq b\}
\longrightarrow S_i\times[0,b]
\quad\hbox{is proper}.
\label{bv:c405:proper-control}
\end{equation}
The blowdown \(\beta_i:\Sigma_i\to\overline{S_i}\) identifies its
interior with \(S_i\). In a boundary-fibration collar, the retraction
is obtained by forgetting the normal coordinate and applying the
source map and then the base blowdown.

Two representatives of this fixed complete germ agree after a common
restriction of their collar neighborhoods, including all face
intersections and source maps. Positive continuous widths may be
reduced in these representatives. This specifies the refinement
relation used below.

\paragraph{The global selected coordinates.}
For
\(d=(i_0<\cdots<i_{n-1}<j)\), set
\begin{equation}
F_d=\bigcap_{k<n}\Sigma_{i_kj}=\Sigma_d,
\qquad
F_d^\circ=
F_d\setminus
\bigcup_{\ell\notin\{i_0,\ldots,i_{n-1},j\}}
(F_d\cap\Sigma_{\ell j}).
\label{bv:c405:faces}
\end{equation}
Thus every unselected incoming face, including an unselected
intermediate face, is removed.

We make the coordinate content of the full selected collar system
explicit. Write \(C_{\ell j}(t)\) for insertion of the normal coordinate
\(t\) in the chosen collar of \(\Sigma_{\ell j}\), and \(R_{\ell j}\)
for its zero-coordinate retraction. These operations are used on
the selected common product neighborhoods. There, insertion and
retraction in one coordinate preserve the other collar coordinates
and all unselected faces.

\begin{lemma}[Simultaneous selected collars]
\label{bv:c405:coordinates}
The selected product collars and blowdown give a homeomorphism
\begin{equation}
c_d:F_d^\circ\times(0,a)^n
\longrightarrow S_j\cap\bigcap_{k<n}N_{i_k}.
\label{bv:c405:global-collar}
\end{equation}
There are continuous maps
\(p_k:F_d^\circ\times(0,a)^k\to S_{i_k}\) such that
\begin{equation}
\rho_{i_k}c_d(z,r)=r_k,
\qquad
\pi_{i_k}c_d(z,r)=p_k(z,r_0,\ldots,r_{k-1}).
\label{bv:c405:triangular}
\end{equation}
\end{lemma}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}. ALMP Definitions~2--3 pp.~251--252 and Propositions~2.3/2.5 pp.~253--257; Albin v1 Theorem~6.3 pp.~47--49; ABP v2 Definition~2.4 pp.~17--18 and Theorems~2.10/2.13 pp.~24--28; Quinn Proposition~3.2 p.~469 and proof pp.~471--472.}

\begin{proof}
On the resolved product neighborhood, the map is
\[
\widetilde c_d(z,r)=
C_{i_{n-1}j}(r_{n-1})\cdots C_{i_0j}(r_0)z.
\]
This is a global map on the selected simultaneous collar germ.
An inverse sends a point \(x\) in the common product neighborhood
to its normal coordinates together with
\[
R_{i_0j}\cdots R_{i_{n-1}j}x\in F_d.
\]
Every retraction preserves the domains and normal coordinates of
the others on this chosen product neighborhood. The one-coordinate
collar inverse identities and their commutation prove both composite
identities, and all the maps are continuous. This verifies the
global product identification on the chosen representative.

The selected insertions preserve each unselected face. A point of
this product lies in the interior of \(\Sigma_j\) precisely when its
selected radii are positive and its base point lies in \(F_d^\circ\).
The restriction of \(\widetilde c_d\), followed by the interior
identification \(\beta_j\), is therefore exactly
\eqref{bv:c405:global-collar}. Here the tube neighborhoods are those
of the selected deployed collar system, so their traces are the
images of these resolved collars.

For \(\ell<i_k\), equation~\eqref{bv:c405:source-identities} and the
chosen base-face compatibility give
\[
s_{i_kj}C_{\ell j}(t)
=C_{\ell,i_k}(t)s_{i_kj}.
\]
For \(i_k<\ell<j\), vertical compatibility gives
\(s_{i_kj}C_{\ell j}(t)=s_{i_kj}\).
The tube retraction also forgets its own normal coordinate. Hence
\begin{equation}
p_k(z,r_{<k})
=
\beta_{i_k}\!\left(
C_{i_{k-1},i_k}(r_{k-1})\cdots
C_{i_0,i_k}(r_0)s_{i_kj}(z)
\right),
\label{bv:c405:source-functions}
\end{equation}
with an empty product for \(k=0\).
The inverse-image identity in \eqref{bv:c405:source-identities}
shows that any unselected lower boundary of the base would pull
back to an unselected boundary of \(F_d\). Such points have been
removed. The selected earlier boundary coordinates have been made
positive. Thus \eqref{bv:c405:source-functions} takes values in
\(S_{i_k}\). The normal coordinate defining \(\rho_{i_k}\) is \(r_k\).
This proves both equations in \eqref{bv:c405:triangular}.
\end{proof}

The common interval in \eqref{bv:c405:global-collar} is the parameter
interval of the selected normalized coordinates. The physical widths
over a noncompact base may tend to zero. The neighborhoods used in
the comparison retain that dependence.

\paragraph{Proper radial control over noncompact bases.}
The geometric construction of \eqref{bv:c405:proper-control} uses
the proper compact-link bundle. For clarity, let \(p:H\to B\) be
one of these locally trivial bundles. For compact \(K\subset B\),
choose finitely many compact subsets \(K_\alpha\subset K\), subordinate
to trivializing neighborhoods, that cover \(K\). Such a finite closed
shrinking exists in the compact Hausdorff space \(K\).
Each \(p^{-1}(K_\alpha)\) is a compact product, so \(p^{-1}(K)\)
is compact.

The product map \(H\times[0,b]\to B\times[0,b]\) is also proper:
the inverse image of a compact set is closed in
\(p^{-1}(\operatorname{pr}_B K)\times[0,b]\).
After the zero-radius fibers are collapsed, the inverse image of
\(K\) in the truncated cone bundle is the continuous image of this
compact set. Zero-section components with an empty link contribute
the compact set \(K\cap(B\times\{0\})\).
Thus the cone pair map remains proper. Restriction to an open
stratum base is a pullback and preserves this property. This
establishes the stated radial control without requiring \(B\)
to be compact.

\paragraph{The neighborhood systems.}
Use one common tuple of open neighborhoods
\(S_i\subset U_i\subset O_i\), with arrows given by shrinking, and put
\begin{equation}
V_d=\{\operatorname{Sing}(\bigcap_{i\in d}U_i)\},
\qquad
V_d|S_j=
\{\operatorname{Sing}(S_j\cap\bigcap_{i\in d}U_i)\}.
\label{bv:c405:germs}
\end{equation}
We use Theorem~\ref{bv:c4:flag-theorem}, based on Quinn's
pure-subset neighborhood deformation, in its finite metric
homotopically stratified scope:
\begin{equation}
V_d|S_j\longrightarrow V_d
\quad\hbox{is an equivalence in }\operatorname{Pro}(\mathcal S)
\quad\text{for }j=\max d.
\label{bv:c405:trace-input}
\end{equation}

\begin{lemma}[Cofinal base-radius neighborhoods]
\label{bv:c405:cofinal}
The actual open neighborhoods
\[
T_i(\epsilon_i)
=
\{x\in N_i:\rho_i(x)<\epsilon_i(\pi_i(x))\},
\qquad
\epsilon_i:S_i\to(0,a)
\]
with \(\epsilon_i\) positive and continuous form a cofinal common-tuple
system in \eqref{bv:c405:germs}.
\end{lemma}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}. ALMP Definitions~2--3 pp.~251--252 and Propositions~2.3/2.5 pp.~253--257; Albin v1 Theorem~6.3 pp.~47--49; ABP v2 Definition~2.4 pp.~17--18 and Theorems~2.10/2.13 pp.~24--28; Quinn Proposition~3.2 p.~469 and proof pp.~471--472.}

\begin{proof}
Fix an open \(U_i\) containing \(S_i\), and choose \(0<b<a\).
Let \(D_i=\{\rho_i\leq b\}\). The bad image
\[
B_i=(\pi_i,\rho_i)(D_i\setminus U_i)
\subset S_i\times[0,b]
\]
is closed. Indeed, a convergent sequence in this image lifts to
points in the closed subset \(D_i\setminus U_i\); properness over
the compact set consisting of the sequence and its limit gives
a convergent subsequence of lifts. Its limit has the prescribed
image and remains outside \(U_i\). Metrizability then proves
closedness.

The image misses \(S_i\times\{0\}\). Choose a metric \(d_i\) on \(S_i\) and the product metric
\(\delta((s,r),(s',r'))=d_i(s,s')+|r-r'|\).
Define
\begin{equation}
\epsilon_i(s)
=
\min\left\{\frac b2,\,
\frac12\operatorname{dist}_\delta((s,0),B_i)\right\}
\label{bv:c405:width}
\end{equation}
when \(B_i\) is nonempty, and use \(b/2\) otherwise.
This is positive and continuous. A point
\(x\in T_i(\epsilon_i)\setminus U_i\) would lie in \(D_i\setminus U_i\)
and satisfy, for \(s=\pi_i(x)\),
\[
\operatorname{dist}_\delta((s,0),B_i)
\leq\rho_i(x)
<\frac12\operatorname{dist}_\delta((s,0),B_i),
\]
a contradiction. Hence \(T_i(\epsilon_i)\subset U_i\).

The index poset has an arrow \(\epsilon'_i\to\epsilon_i\) for
\(\epsilon'_i\leq\epsilon_i\). Finite minima are positive and
continuous, so the refinements under any target neighborhood
form a nonempty cofiltered category. Finite simultaneous choices
give the common-tuple cofinality. When \(S_i\) is empty, its
retraction forces \(N_i\) empty, and the unique function with
empty domain supplies the empty neighborhood.
\end{proof}

\begin{lemma}[The actual partial-interior inclusion]
\label{bv:c405:face-inclusion}
The inclusion \(\iota_d:F_d^\circ\hookrightarrow F_d\) is a
homotopy equivalence. The inverse homotopies can preserve every
retained outer face in the cut-core convention.
\end{lemma}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}. ALMP Definitions~2--3 pp.~251--252 and Propositions~2.3/2.5 pp.~253--257; Albin v1 Theorem~6.3 pp.~47--49; ABP v2 Definition~2.4 pp.~17--18 and Theorems~2.10/2.13 pp.~24--28; Quinn Proposition~3.2 p.~469 and proof pp.~471--472.}

\begin{proof}
The transverse product charts make \(F_d\) a manifold with corners.
Its boundary faces are the intersections with the remaining
incoming faces and any retained outer faces. In product corner
charts, sum the inward normal vector fields for the faces being
removed, keeping zero normal components along retained faces.
A smooth locally finite partition of unity gives a smooth field
\(v\) that is strictly inward at every removed face and tangent
to every retained face.

Local forward flows exist by the smooth ordinary differential
equation theorem in corner charts, extending coefficients to
Euclidean neighborhoods. A removed boundary coordinate has
positive derivative at zero, so a positive coordinate cannot
first reach zero at a positive time. A retained boundary
coordinate has derivative divisible by that coordinate;
uniqueness preserves its zero set and the positivity of its
complement. The flow therefore enters the partial interior
immediately and preserves it thereafter.

Choose an open cover \(G_\alpha\) and numbers \(\delta_\alpha>0\)
on which the flow exists through time \(2\delta_\alpha\).
For a subordinate locally finite partition of unity
\(\lambda_\alpha\), set
\(\tau(x)=\sum_\alpha\lambda_\alpha(x)\delta_\alpha>0\).
Every active time bound is valid at \(x\), so the flow
\[
H(x,t)=\Phi_{t\tau(x)}(x),\qquad 0\leq t\leq1,
\]
exists on all of \(F_d\), including when it is noncompact.
It starts at the identity, sends \(F_d\) into \(F_d^\circ\)
for \(t>0\), and preserves \(F_d^\circ\) and every retained face.
Its endpoint \(R_d:F_d\to F_d^\circ\), together with \(H\)
and its restriction, gives
\(\iota_dR_d\simeq\operatorname{id}\) and
\(R_d\iota_d\simeq\operatorname{id}\).
\end{proof}

\begin{theorem}[Controlled collar germ and resolved face]
\label{bv:c405:main}
For the fixed complete compatible collar germs above, the actual
collar projections and partial-interior inclusion give equivalences
\begin{equation}
V_d
\xleftarrow[\simeq]{}
V_d|S_j
\xrightarrow[\simeq]{Q}
\operatorname{const}\operatorname{Sing}(F_d^\circ)
\xrightarrow[\simeq]{\operatorname{Sing}(\iota_d)}
\operatorname{const}\operatorname{Sing}(F_d)
=
\operatorname{const}\operatorname{Sing}(\Sigma_d).
\label{bv:c405:main-chain}
\end{equation}
They are compatible with every neighborhood shrinking and coherent
refinement of the fixed selected germs. Empty intersections and
one-element flags are included.
\end{theorem}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}. ALMP Definitions~2--3 pp.~251--252 and Propositions~2.3/2.5 pp.~253--257; Albin v1 Theorem~6.3 pp.~47--49; ABP v2 Definition~2.4 pp.~17--18 and Theorems~2.10/2.13 pp.~24--28; Quinn Proposition~3.2 p.~469 and proof pp.~471--472.}

\begin{proof}
On the cofinal family of Lemma~\ref{bv:c405:cofinal}, the top
neighborhood imposes no condition after taking the trace on \(S_j\).
The representative is therefore
\[
W_\epsilon=S_j\cap\bigcap_{k<n}T_{i_k}(\epsilon_{i_k}).
\]
Equations~\eqref{bv:c405:global-collar}--\eqref{bv:c405:triangular}
identify it exactly with
\begin{equation}
\Omega_\epsilon=
\left\{(z,r):
0<r_k<
\epsilon_{i_k}\bigl(p_k(z,r_0,\ldots,r_{k-1})\bigr)
\text{ for }k<n\right\}.
\label{bv:c405:radius-domain}
\end{equation}

There is a homeomorphism
\(\Theta_\epsilon:F_d^\circ\times(0,1)^n\to\Omega_\epsilon\)
defined recursively by
\begin{equation}
r_k=u_k\,
\epsilon_{i_k}\bigl(p_k(z,r_0,\ldots,r_{k-1})\bigr).
\label{bv:c405:recursion}
\end{equation}
Its continuous inverse is
\begin{equation}
\Psi_\epsilon(z,r)=
\left(z,\left(
\frac{r_k}{
\epsilon_{i_k}(p_k(z,r_0,\ldots,r_{k-1}))}
\right)_{k<n}\right).
\label{bv:c405:inverse-recursion}
\end{equation}
All denominators are positive. Induction in \(k\) proves both
composite identities: reconstruction of each coordinate uses
only the already reconstructed earlier coordinates.

Write \(m=(1/2,\ldots,1/2)\). Projection
\(q_\epsilon(z,r)=z\) has section
\(s_\epsilon(z)=\Theta_\epsilon(z,m)\) and homotopy
\begin{equation}
H_\epsilon(\Theta_\epsilon(z,u),t)
=\Theta_\epsilon(z,(1-t)u+tm).
\label{bv:c405:cube-homotopy}
\end{equation}
It stays in \(\Omega_\epsilon\), preserves \(z\), and contracts
to the section. The actual trace comparison is
\[
Q_\epsilon=q_\epsilon(c_d|_{\Omega_\epsilon})^{-1}.
\]

For \(\epsilon'\leq\epsilon\), the actual inclusion
\(I_{\epsilon',\epsilon}:\Omega_{\epsilon'}\hookrightarrow
\Omega_\epsilon\) satisfies the strict identity
\begin{equation}
q_\epsilon I_{\epsilon',\epsilon}=q_{\epsilon'}.
\label{bv:c405:strict-projection}
\end{equation}
In cube coordinates its \(k\)-th component is
\[
u_k=u_k'
\frac{\epsilon'_{i_k}(p_k(z,r'_{<k}))}
{\epsilon_{i_k}(p_k(z,r'_{<k}))},
\]
where \(r'\) is obtained from \eqref{bv:c405:recursion}
for \(\epsilon'\). The transitions compose exactly because
\(\Theta_{\epsilon'}\Psi_{\epsilon'}\) is the identity.
Thus the actual projections form one strict natural transformation
from the cofinal diagram to the constant diagram at \(F_d^\circ\).
Its components are equivalences, so it is an equivalence of space
diagrams and gives the asserted equivalence of prospaces.

Explicit inverse refinement homotopies are obtained in the
coarser cube by joining
\(\Psi_\epsilon I_{\epsilon',\epsilon}s_{\epsilon'}(z)\)
to \(m\). All higher inverse coherence faces for a finite refinement
chain lie in its coarsest cube and preserve \(z\). They extend by
coning from \(m\). For simplex barycentric coordinates
\(\lambda_0,\ldots,\lambda_p\), put
\[
r=1-(p+1)\min_a\lambda_a,\qquad
\mu_a=\frac{\lambda_a-\min_b\lambda_b}{r}
\quad(r>0).
\]
Boundary data \(u_\partial(z,\mu)\) extend as
\((1-r)m+r\,u_\partial(z,\mu)\), with value \(m\) at the
barycenter. Boundedness of the cube coordinates proves continuity
there. Induction over simplex dimension supplies compatible
fillers. The forward map \eqref{bv:c405:strict-projection}
is independent of these choices.

Lemma~\ref{bv:c405:face-inclusion} gives the last equivalence,
and \eqref{bv:c405:trace-input} gives the first.
For two representatives of the fixed complete germ, choose a
common restriction. Lemma~\ref{bv:c405:cofinal}, using the original
proper pair maps, gives base-radius neighborhoods inside its
actual common tubes. On that cofinal system, the two collar
projections have the same base coordinate and are equal.
The face inclusion is fixed as well. These equalities prove
the stated canonicity in the homotopy category and refinement
compatibility.

If \(F_d\) is empty, its simultaneous controlled trace is empty.
The flag--trace comparison identifies \(V_d\) with that empty
prospace. Its controlled inverse sends a sufficiently refined
full neighborhood intersection to the empty trace, so that full
intersection is itself empty; common refinements make these
empty representatives cofinal.
For \(d=(j)\), there are no radius coordinates,
\(F_d=\Sigma_j\), and \(F_d^\circ=\operatorname{int}\Sigma_j\)
in the interior convention. The trace is constant at \(S_j\),
and \(Q\) is exactly
\((\beta_j|_{\operatorname{int}\Sigma_j})^{-1}\).
The same inclusion lemma finishes this case. A nonempty
\(F_d\) has nonempty \(F_d^\circ\), as witnessed by the endpoint
map \(R_d\).
\end{proof}

\paragraph{The cut-core convention.}
Suppose the chosen construction presents a boundary collar by
gluing an appended coordinate \((-1,0]\) to its inner coordinate
\([0,a)\), identifying the common zero slice. In the combined
coordinate \((-1,a)\), choose \(0<c<a\) and set
\begin{equation}
\theta_c(r)=
\begin{cases}
c(r+1)/(1+c),&-1<r\leq c,\\
r,&c\leq r<a.
\end{cases}
\label{bv:c405:cut-map}
\end{equation}
This is an increasing homeomorphism \((-1,a)\to(0,a)\), with inverse
\[
\theta_c^{-1}(s)=
\begin{cases}
(1+c)s/c-1,&0<s\leq c,\\
s,&c\leq s<a.
\end{cases}
\]
It is the identity near the edge of the chosen collar.
The map \((z,r)\mapsto(z,\theta_c(r))\) therefore glues to the
existing identification away from the collar. At corners, apply
it in all opened product coordinates. The operations commute and
leave the other normal coordinates unchanged.

The labeled boundary identification is exact: the extension
\(\theta_c(-1)=0\) gives a homeomorphism
\([-1,a)\to[0,a)\) whose restriction at that end is
\((z,-1)\mapsto(z,0)\). Its product extension has the same property
at every multiple corner. The old gluing slice at \(r=0\) maps
to the interior slice at \(r=c/(1+c)\).

Surviving face inclusions insert zero in unaltered normal
coordinates. The stipulated source maps either transport a
shared opened coordinate unchanged or forget a fiber coordinate.
Both operations commute with \eqref{bv:c405:cut-map}.
Writing \(\kappa\) for the product homeomorphisms gives
\begin{equation}
\kappa_{\mathrm{target}}\widehat f
=f^\circ\kappa_{\mathrm{source}}
\label{bv:c405:cut-naturality}
\end{equation}
for every such face or source map. These equations and the
corresponding inverse equations allow the homeomorphisms to
descend through the face-source gluing relations.

For two choices \(c_0,c_1\), the convex interpolation
\[
\theta_\lambda=(1-\lambda)\theta_{c_0}+\lambda\theta_{c_1},
\qquad 0\leq\lambda\leq1,
\]
is again strictly increasing, with the same endpoint limits and
with identity values for \(r\geq\max\{c_0,c_1\}\).
It gives an isotopy with the same boundary identifications and
commuting squares. The inverses vary continuously: values at two
nearby bracketing points remain strict lower and upper bounds
under a small change of \(\lambda\), trapping the inverse between
them. The coordinate base \(z\), and hence the collar projection,
is preserved throughout.

\begin{proposition}[Retained outer faces]
\label{bv:c405:outer}
Let \(R\) be the lower ideal of already removed labels in an
intermediate deployed diagram, with its selected commuting outer
product collars. Let \(Z_R^\circ\) denote deletion of the retained
outer faces from a deployed space \(Z\), keeping its remaining
stratification. The actual inclusion
\[
j_R:Z_R^\circ\hookrightarrow Z
\]
has a stratum-preserving homotopy inverse, natural for all remaining
face inclusions and source maps. The induced maps on the common-tuple
neighborhood prospaces and flag traces are equivalences.
\end{proposition}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}. ALMP Definitions~2--3 pp.~251--252 and Propositions~2.3/2.5 pp.~253--257; Albin v1 Theorem~6.3 pp.~47--49; ABP v2 Definition~2.4 pp.~17--18 and Theorems~2.10/2.13 pp.~24--28; Quinn Proposition~3.2 p.~469 and proof pp.~471--472.}

\begin{proof}
In each retained outer coordinate \(r\in[0,a)\), choose \(0<c<a\)
in the selected normalized product system and define
\begin{equation}
\eta_t(r)=
\begin{cases}
(1-t/2)r+tc/2,&0\leq r\leq c,\\
r,&c\leq r<a.
\end{cases}
\label{bv:c405:outer-push}
\end{equation}
This is the identity at \(t=0\), is positive at zero for \(t>0\),
preserves positive coordinates, and is the identity near the
collar edge. Extend by the identity outside that collar.
The finite family of substitutions commutes in the selected
product coordinates. Their composite is a homotopy
\[
H:Z\times[0,1]\longrightarrow Z
\]
with
\begin{equation}
H_0=\operatorname{id},\quad
H_t(Z)\subset Z_R^\circ\ (t>0),\quad
H_t(Z_R^\circ)\subset Z_R^\circ\ (t\geq0).
\label{bv:c405:outer-images}
\end{equation}
All remaining face coordinates are unchanged; thus \(H_t\)
preserves the remaining labels. The carried-coordinate and
forgotten-coordinate identities prove its exact compatibility
with all the stipulated remaining diagram maps.

This first defines the homotopy on every object. The compatibility
identities preserve the face-source gluing relations, so it
descends to the deployed quotient. The product of a quotient map
with \([0,1]\) is a quotient map because the interval is locally
compact Hausdorff; hence the descended homotopy is continuous.
Its endpoint
\[
P_R=H_1:Z\longrightarrow Z_R^\circ
\]
satisfies
\begin{equation}
j_RP_R\simeq\operatorname{id}_Z,\qquad
P_Rj_R\simeq\operatorname{id}_{Z_R^\circ},
\label{bv:c405:outer-inverses}
\end{equation}
using \(H\) and its restriction.

Here are the precise pro-morphisms. Write
\(S_i^\circ=S_i\cap Z_R^\circ\) and
\(O_i^\circ=O_i(Z)\cap Z_R^\circ\).
For an ambient target tuple \(U_i\), use the intrinsic source
tuple \(j_R^{-1}(U_i)\) and the actual inclusion. For an intrinsic
target tuple \(W_i\), use the ambient source tuple
\(P_R^{-1}(W_i)\) and the restriction of \(P_R\). The latter
tuple contains all of \(S_i\) since
\(P_R(S_i)\subset S_i^\circ\). These assignments are monotone
and give
\[
J_d:\mathcal V_d(Z_R^\circ)\longrightarrow\mathcal V_d(Z),
\qquad
P_d:\mathcal V_d(Z)\longrightarrow\mathcal V_d(Z_R^\circ).
\]

For a target neighborhood \(U_i\), put
\begin{equation}
\mathcal C_H(U_i)
=\{x\in O_i(Z):H(x,[0,1])\subset U_i\}.
\label{bv:c405:outer-control}
\end{equation}
This is open by continuity and compactness of the time interval.
It contains \(S_i\), because \(H_t\) preserves that stratum, and
is contained in \(U_i\cap H_1^{-1}(U_i)\).
On the intersection of these controlled neighborhoods, \(H\)
is the actual homotopy from the identity to the representative
of \(J_dP_d\). The controls refine every target and are monotone.
The restriction of \(H\) to \(Z_R^\circ\) gives the same argument
for \(P_dJ_d\). Both constructions restrict to the top stratum
for flag traces.

For every remaining diagram map \(f\), exact commutation with
the homotopies gives
\[
\mathcal C_{H_{\mathrm{source}}}(f^{-1}U)
=f^{-1}\mathcal C_{H_{\mathrm{target}}}(U).
\]
Thus the index assignments and homotopies are natural as asserted.
An empty family of outer faces gives the identity construction;
empty objects give their unique empty maps.
\end{proof}

The same actual maps give the cut-core form of
Theorem~\ref{bv:c405:main}. In particular, there is a commuting
square of actual inclusions
\[
\begin{array}{ccc}
(F_d^\circ)_R^\circ&\longrightarrow&F_d^\circ\\
\big\downarrow&&\big\downarrow\\
(F_d)_R^\circ&\longrightarrow&F_d.
\end{array}
\]
The vertical maps are equivalences by
Lemma~\ref{bv:c405:face-inclusion}, relative to retained faces.
The horizontal maps are equivalences by
Proposition~\ref{bv:c405:outer}.
The product cut-core homeomorphisms preserve the collar base
coordinates and the remaining face equations. Together with the
two actual pro-morphisms just constructed, they identify the
whole comparison~\eqref{bv:c405:main-chain} with its cut-core
version and its induced boundary identifications. No simultaneous
natural choice of the auxiliary vector fields is needed:
the comparison arrows are the actual inclusions.

For completeness, these outer-face inclusions also induce
equivalences on exit categories with the remaining stratification.
Apply the exit construction to \(H\) and its restriction.
Each point's trajectory stays in one remaining stratum, where
the reversed trajectory is again an exit path; the product
homotopy supplies the natural-equivalence coherence. The
inclusion and endpoint functors are inverse by
\eqref{bv:c405:outer-inverses}.

\begin{lemma}[The next positive-radius incidence]
\label{bv:c405:next-incidence}
Let \(i\) be the next minimal label outside \(R\), and let
\(q:H_i\to A_i=\Sigma_i\) be its boundary-link bundle.
The old-outer-deleted bundle is the proper pullback
\begin{equation}
(H_i)_R^\circ=q^{-1}((A_i)_R^\circ)
\longrightarrow (A_i)_R^\circ.
\label{bv:c405:old-face-pullback}
\end{equation}
In the complementary cut space \(W\), its incidence comparison
with \(W_{R\cup\{i\}}^\circ\) is the positive-radius \(i\)-collar
map, followed by the old outer pushes, with its specified collar
homotopy.
\end{lemma}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}. ALMP Definitions~2--3 pp.~251--252 and Propositions~2.3/2.5 pp.~253--257; Albin v1 Theorem~6.3 pp.~47--49; ABP v2 Definition~2.4 pp.~17--18 and Theorems~2.10/2.13 pp.~24--28; Quinn Proposition~3.2 p.~469 and proof pp.~471--472.}

\begin{proof}
For \(r\in R\), the relation \(i<r\) would imply \(i\in R\).
An incomparable \(r\)-face is disjoint from the \(i\)-face.
For \(r<i\), the inverse-image identity
\eqref{bv:c405:source-identities} makes the \(r\)-face of \(H_i\)
the pullback of the \(r\)-face of \(A_i\).
Taking the union over \(R\) and then its complement proves
\eqref{bv:c405:old-face-pullback}. For compact
\(K\subset(A_i)_R^\circ\), its inverse image is the same compact
set \(q^{-1}(K)\) as before restriction. Hence the restricted
bundle is proper, and its fibers are unchanged.

Let \(c_i:H_i\times[0,a)\to W\) be the chosen collar and
\(a_i(z)=c_i(z,0)\) its zero-radius incidence.
The old homotopies commute with \(c_i\).
Choose the new \(i\)-push with endpoint radius \(0<\delta<a\)
at zero. On \((H_i)_R^\circ\), define
\begin{equation}
\lambda_\delta(z)=c_i(P_R^{H_i}(z),\delta).
\label{bv:c405:positive-incidence}
\end{equation}
It lands in \(W_{R\cup\{i\}}^\circ\), and the actual endpoint
equality is
\[
P_{R\cup\{i\}}^W a_i(z)
=P_R^Wc_i(z,\delta)
=c_i(P_R^{H_i}(z),\delta)
=\lambda_\delta(z).
\]
The comparison homotopy in the ambient cut space is
\begin{equation}
(z,t)\longmapsto c_i(H_R^{H_i}(z,t),t\delta).
\label{bv:c405:incidence-homotopy}
\end{equation}
For \(t>0\), it lies in the new outer-deleted space.
Its naturality follows from the old transport identities.
Affine interpolation between positive choices of \(\delta\)
stays in that space and supplies their compatible homotopies.

The normal coordinate also determines the exact role of
\eqref{bv:c405:positive-incidence}: it is \(\delta\) on the
pushed incidence, whereas it is zero on the original zero-slice
incidence. Thus the commuting comparison is the displayed
positive-radius map and its homotopy.
\end{proof}

\paragraph{Geometric references and their map classes.}
The chosen iterated-fibration control structure is recorded in
ALMP, Definition~3, and its resolution and blowdown constructions
in Propositions~2.3 and~2.5 \cite{ALMP}.
Albin's Theorem~6.3(a)--(c) gives the compact Thom--Mather
resolution correspondence with collective hypersurfaces; its
following discussion retains collar choices and explains the
effect of separating collective faces \cite[pp.~47--49]{AlbinHodge}.
For finite-depth smooth atlas spaces, ABP's
Theorem~2.10 gives the resolution correspondence for smooth
stratified maps preserving regular parts and smooth fibered-corner
maps preserving interiors. Its Theorem~2.13 treats Thom--Mather
objects and controlled isomorphisms
\cite[pp.~24--28]{ABPSmoothAtlas}. The selected maps above remain in
their explicitly stated fixed-collar setting.
Proposition~\ref{prop:pc-resolution-dictionary} records the exact
fixed-atlas map class. Example~\ref{ex:pc-controlled-rotation}
computes the obstruction to a fixed radial lift from the printed
control equations alone, together with the transported-atlas map.

Properness in \eqref{bv:c405:proper-control} refers to the pair
map. Its relation to properness of the radius alone is visible
in the explicit tube
\[
N=\mathbb R\times[0,1),\qquad
\pi(s,r)=s,\qquad \rho(s,r)=r.
\]
Every closed-sublevel pair map is the identity of
\(\mathbb R\times[0,b]\), hence proper; the zero fiber of
\(\rho\) alone is the noncompact space \(\mathbb R\).
ALMP's printed Definition~1(ii) calls the radius itself proper
\cite[p.~249]{ALMP}, whereas ABP's boundary-fibration
definition requires compact fibers and permits noncompact bases
\cite[Definition~2.4, pp.~17--18]{ABPSmoothAtlas}.
The pair-map argument and Lemma~\ref{bv:c405:cofinal} supply
the properness and cofinality used here over those bases.

\space

\section{Projection control and the labeled smooth resolution}
\label{sec:projection-control}

Grothendieck's displayed hexagon in cote~150, scan~65,
is explicitly required to commute. Its left-hand equation is
the source-composition identity used below
\cite[cote~150, scan~65, equation~(41), and scan~66]{GrothCote150}.
The counterexamples test the implication from the two subset
conditions when that map identity is omitted. We retain the
written commutative diagram in the source comparison.

We work with Hausdorff spaces, or compactly generated spaces for topological
category nerves. Every arrow space is identified with its displayed target
image using the stated embedding. Smooth manifolds with corners are Hausdorff
and second countable. A flag is a strict chain of labels. The source equation,
its domains, and the collar coordinates will be retained in every comparison.

\begin{example}[A proper collared source without path lifting]
\label{ex:pc-constant-cone}
Put \(Y=\mathbb R\), \(E=S^1\), \(M=D^2\), let \(b\) be the boundary
inclusion, and let \(p:E\to Y\) be constant with value \(0\). Define
\[
 C(p)=(E\times[0,1]\amalg Y)/((e,0)\sim p(e)),\qquad
 X=M\amalg_E C(p),
\]
where the remaining end \(E\times\{1\}\) is attached by \(b\).
The map \(p\) is proper and \(b\) has a collar. The space \(X\) is a sphere
attached to a line at one point, and \(X\setminus Y\cong\mathbb R^2\).
The map \(p\) has neither the Hurewicz nor the Serre lifting property.
There is no stratum-preserving conical-product neighborhood at \(0\) over
an open interval of \(Y\).
\end{example}
\sourcecredit{\citet{PCMather1970}, \citet{GrothCote150}. cote~150 scans~39, 65--66; equation~41 on scan~65; Mather Section~7 p.~15 and Section~8 pp.~18--19.}

\begin{proof}
Write a point of the closed disk as \(z=(z_1,z_2)\), and put
\(N=(0,0,1)\) and \(S=(0,0,-1)\) in the unit sphere in \(\mathbb R^3\).
Define
\[
 A:D^2\longrightarrow S^2,\qquad
 A(z)=(z_1,z_2,\sqrt{1-|z|^2}),
\]
\[
 B:S^1\times[0,1]\longrightarrow S^2,\qquad
 B(e,t)=(te_1,te_2,-\sqrt{1-t^2}).
\]
The first map parametrizes the upper closed hemisphere. The second is constant
with value \(S\) at \(t=0\), and induces a parametrization of the lower closed
hemisphere by the cone on \(S^1\). At \(t=1\), both formulas give the same
equatorial point. They therefore induce a continuous bijection
\[
 D^2\amalg_{S^1} C(S^1)\longrightarrow S^2.
\]
The source is a compact quotient of a compact space, and the target is
Hausdorff; the inverse of this bijection is continuous. Explicitly, away from
the poles its inverse uses the displayed disk coordinate on the upper
hemisphere, and \(t=\sqrt{x_1^2+x_2^2}\),
\(e=(x_1,x_2)/t\) on the lower hemisphere. At \(S\), the inverse is the cone
vertex, and continuity follows from the quotient topology of the cone.

Let
\[
 W=(S^2\amalg\mathbb R)/(S\sim 0).
\]
On the three pieces defining \(X\), use \(A\), \(B\), and the identity of
\(\mathbb R\). The identifications defining \(X\) are carried exactly to
those defining \(W\). They give a continuous map \(F:X\to W\). The inverse
on \(S^2\) is the hemisphere inverse just described, followed by its map to
\(X\); on \(\mathbb R\) it is the original line inclusion. These maps agree
at \(S\sim0\), so the quotient property gives a continuous inverse
\(F^{-1}:W\to X\). This proves the asserted sphere-with-line description by
actual mutually inverse maps. The wedge is Hausdorff: use the usual metric
on each summand and define the distance between a sphere point \(x\) and a
line point \(t\) to be \(d_{S^2}(x,S)+|t|\). The triangle inequalities
reduce to those on the summands; at the attaching point its metric balls
are the union of equal-radius balls in the two summands. Since there are
two summands, every quotient neighborhood contains one such union. This
metric therefore induces the quotient topology.

The subset \(Y\) corresponds to the line in \(W\), and hence
\(X\setminus Y\) corresponds to \(S^2\setminus\{S\}\). Its explicit
homeomorphism with \(\mathbb R^2\) is stereographic projection
\[
 \sigma(x_1,x_2,x_3)
   =\left(\frac{x_1}{1+x_3},\frac{x_2}{1+x_3}\right),
\]
with inverse
\[
 \sigma^{-1}(u_1,u_2)
 =\left(\frac{2u_1}{1+|u|^2},\frac{2u_2}{1+|u|^2},
             \frac{1-|u|^2}{1+|u|^2}\right).
\]
Direct substitution gives both inverse identities.

The constant map \(p:S^1\to\mathbb R\), with value \(0\), is proper:
for every compact \(K\subset\mathbb R\), its inverse image is \(S^1\)
when \(0\in K\), and is empty otherwise. Both possibilities are compact.
For \(0<\eta<1\), a collar of the disk boundary is
\[
 c:S^1\times[0,\eta)\longrightarrow D^2,
 \qquad c(e,t)=(1-t)e.
\]
Its image is \(\{z:1-\eta<|z|\leq1\}\), and its inverse is
\(z\mapsto(z/|z|,1-|z|)\). In particular, its boundary restriction is
exactly the stated inclusion \(b\).

Fix \(e_0\in S^1\). The homotopy
\[
 H:\{*\}\times[0,1]\longrightarrow\mathbb R,
 \qquad H(*,t)=t,
\]
and initial lift \(*\mapsto e_0\), cannot have a lift through \(p\): the
projection of every possible lifted point is \(0\), whereas \(H(*,t)=t\)
for positive \(t\). The one-point space is both an allowed Hurewicz test
space and the Serre test disk \(D^0\). Thus the same explicit lifting problem
proves both fibration failures.

For the neighborhood assertion, write \(U=X\setminus Y\). In the wedge
model,
\begin{equation}
 \operatorname{cl}_X(U)\cap Y=\{0\}.                                      \label{eq:pc-independent-2-1}
\end{equation}
Indeed, the sphere is closed in the Hausdorff wedge, contains the closure of
its complement of \(S\), and every neighborhood of \(S\) in the sphere
meets that complement. A nonzero point of the line has a small open interval
neighborhood disjoint from the sphere. Equation \eqref{eq:pc-independent-2-1} remains a singleton
when computed relatively in any neighborhood of \(0\).

Suppose that the homeomorphism required in the stated data existed. Its actual
map \(f:N\to V\subset J\times C(L)\) would carry the lower subset
\(N\cap Y\) to the vertex section, and its complement to the complement of
that section. A homeomorphism carries relative closures to relative closures:
\begin{equation}
 f\bigl(\operatorname{cl}_N(N\setminus Y)\cap(N\cap Y)\bigr)
  =\operatorname{cl}_V\bigl(V\setminus(J\times\{v\})\bigr)
            \cap\bigl(V\cap(J\times\{v\})\bigr).            \label{eq:pc-independent-2-2}
\end{equation}
For nonempty \(L\), choose \(\ell\in L\). For every vertex point
\((a,v)\) in a neighborhood of the vertex section, the points
\((a,[\ell,r])\) with positive \(r\) tend to \((a,v)\) and eventually lie
in that neighborhood. Thus the right side of \eqref{eq:pc-independent-2-2} contains the entire open
interval of vertex points in question. The left side is the image of the
singleton \(\{0\}\). A bijection cannot carry that singleton to a set
containing an open interval. For empty \(L\), the cone consists only of its
vertex under the convention which adjoins a vertex to the empty link; its
product has no upper-stratum points, whereas every neighborhood of \(0\) in
\(X\) has such points. Under the convention that the cone of the empty set is
empty, it cannot be the indicated nonempty neighborhood either. This covers
the empty-link case without imposing an unstated link hypothesis.
\end{proof}

\begin{proposition}[Initial segments of a fibrant deployment]
\label{prop:pc-initial-segments}
For a topological category graded by a finite poset, the truncations of
strict composable-arrow flags to initial segments are Hurewicz fibrations
when the strict source maps are Hurewicz fibrations. The same assertion
holds for Serre fibrations.
\end{proposition}
\sourcecredit{\citet{PCMather1970}, \citet{GrothCote150}. cote~150 scans~39, 65--66; equation~41 on scan~65; Mather Section~7 p.~15 and Section~8 pp.~18--19.}

\begin{proof}
For a strict flag \(i_0<\cdots<i_n\), let \(N_n\) be its space of
composable arrows, and let \(N_0=\Sigma_{i_0}\). Write
\(t_{n-1}:N_{n-1}\to\Sigma_{i_{n-1}}\) for the last target, with
\(t_0=\operatorname{id}\). There is a topological pullback identification
\[
 N_n=N_{n-1}\times_{\Sigma_{i_{n-1}}}\Sigma_{i_{n-1}i_n},
\]
where the two maps defining the pullback are \(t_{n-1}\) and
\(s_{i_{n-1}i_n}\). The map which forgets the final arrow is the first
projection \(q_n:N_n\to N_{n-1}\).

Here is the actual pullback lifting construction. Given a homotopy
\(H:A\times[0,1]\to N_{n-1}\) and an initial lift
\(a\mapsto(u(a),v(a))\in N_n\), lift
\(t_{n-1}H:A\times[0,1]\to\Sigma_{i_{n-1}}\) through
\(s_{i_{n-1}i_n}\), starting at \(v(a)\). Denote that lift by
\(\widetilde v(a,t)\). Then
\begin{equation}
 (a,t)\longmapsto\bigl(H(a,t),\widetilde v(a,t)\bigr)       \label{eq:pc-independent-3-1}
\end{equation}
is a lift into the pullback, since the defining source-target equality holds
at every \((a,t)\). For Hurewicz fibrations this works for every space
\(A\). For Serre fibrations it works for \(A=D^d\), for every integer
\(d\geq0\). These are precisely the respective required lifting problems.

Truncation to the prefix ending at \(i_m\) is
\(q_{m+1}\cdots q_n\). To lift a homotopy through this composite, first
apply \eqref{eq:pc-independent-3-1} at \(m+1\), then at \(m+2\), and continue through \(n\), using
the given initial arrows at each stage. There are finitely many stages and
each has the same test domain. This proves the two assertions without a
surjectivity requirement. The truncation with \(m=n\) is the identity.
Empty pullbacks cause no exception: a nonempty test domain has no initial
map into an empty total space, while the empty test domain has its unique
lift. A prefix space which is empty forces every extension space to be
empty as well.
\end{proof}

For embedded incidence spaces write \(H_i^j=\Sigma_{ij}\subset\Sigma_j\),
with sources \(s_{ij}:H_i^j\to\Sigma_i\). The equations at issue are
\begin{equation}
 H_i^k\cap H_j^k=s_{jk}^{-1}(H_i^j)\subset H_j^k
       \quad(i<j<k),                                    \label{eq:pc-P1}
\end{equation}
\begin{equation}
 s_{ik}|_{H_i^k\cap H_j^k}
   =s_{ij}s_{jk}|_{H_i^k\cap H_j^k},                      \label{eq:pc-P2}
\end{equation}
and
\begin{equation}
 H_i^k\cap H_j^k=\varnothing
       \quad(i,j\text{ incomparable}).                  \label{eq:pc-P3}
\end{equation}
The first equation supplies the target needed for the composite in the
second. The underlying strict relation is
\begin{equation}
 x<y\quad\Longleftrightarrow\quad
 i<j,\quad y\in H_i^j,\quad x=s_{ij}(y),
 \qquad x\in\Sigma_i,\ y\in\Sigma_j.                    \label{eq:pc-P4}
\end{equation}

\begin{example}[Two failures of the implication from subset control]
\label{ex:pc-subset-control}
Equations \eqref{eq:pc-P1} and \eqref{eq:pc-P3} hold in each of the following
systems, while \eqref{eq:pc-P2} fails and the relation
\eqref{eq:pc-P4} has a missing composite. The first has finite discrete
objects and source homeomorphisms. The second has compact smooth objects
with corners, closed incoming collective faces covering their boundaries,
proper smooth locally trivial source bundles, and transverse commuting
coordinate collars compatible with all named base faces.
\end{example}
\sourcecredit{\citet{PCMather1970}, \citet{GrothCote150}. cote~150 scans~39, 65--66; equation~41 on scan~65; Mather Section~7 p.~15 and Section~8 pp.~18--19.}

\begin{proof}
\par\medskip\noindent\textbf{The two-point system.}\enspace

Put \(I=\{0<1<2\}\), take
\(\Sigma_i=\Sigma_{ij}=\{0,1\}\) for every displayed object and strict
arrow, and take every target to be the identity. Define
\[
 s_{01}=s_{12}=\operatorname{id},\qquad s_{02}(a)=1-a.
\]
Give every displayed copy of \(\{0,1\}\) the discrete topology. Every
incoming target image is the entire target object, so for the sole triple
\(0<1<2\), both sides of \eqref{eq:pc-P1} are \(\{0,1\}\). Equation \eqref{eq:pc-P3} has no
incomparable pair to test. Equation \eqref{eq:pc-P2} would identify the maps
\[
 a\longmapsto1-a,
 \qquad a\longmapsto a,
\]
which disagree at both points. Denote the point \(a\) at label \(i\) by
\(a_i\). Then
\[
 a_0<a_1<a_2,
\]
but the unique label-zero predecessor of \(a_2\) is \((1-a)_0\).
Consequently the composite relation \(a_0<a_2\) is missing. All the
source maps in this example are homeomorphisms, hence are proper and have
both homotopy lifting properties. In particular, improving these particular
source maps to fibrations does not repair the exhibited equation.

The target map from the composable pullback is still
\((a,a)\mapsto a\in H_0^2\). Its assigned source is \(1-a\), whereas
the source required by the two input arrows is \(a\). This identifies the
precise failure of that candidate composite.

\par\medskip\noindent\textbf{The compact smooth example.}\enspace

Write points of \(A=S^1\) as complex numbers of modulus one. The three
objects are \(A\), \(A\times[0,1]\), and
\(A\times[0,1]^2\). Their dimensions are respectively \(1,2,3\).
The first object has empty boundary. The two components of
\(H_0^1=A\times\{0,1\}\) form the boundary of the second. In the third,
\[
 H_0^2=A\times\{0,1\}\times[0,1],\qquad
 H_1^2=A\times[0,1]\times\{0,1\}
\]
are closed collective hypersurfaces whose union is the entire boundary.
Their intersection is \(A\times\{0,1\}\times\{0,1\}\). The indicated
inclusions are smooth embeddings, and all objects and faces are compact.

Take the displayed inclusions as targets and define the sources by
\[
 s_{01}(z,u)=z,\qquad s_{12}(z,u,v)=(z,u),\qquad
 s_{02}(z,u,v)=-z.
\]
The following are global bundle trivializations, with their inverses
visible in the formulas:
\[
 A\times\{0,1\}\longrightarrow H_0^1,
 \quad(w,u)\longmapsto(w,u),
\]
\[
 (A\times[0,1])\times\{0,1\}\longrightarrow H_1^2,
 \quad((w,u),v)\longmapsto(w,u,v),
\]
\begin{equation}
 A\times(\{0,1\}\times[0,1])\longrightarrow H_0^2,
 \quad(w,(u,v))\longmapsto(-w,u,v).                         \label{eq:pc-independent-5-1}
\end{equation}
Under these trivializations, the source maps are exactly projection to the
first factor. Their fibers are respectively \(\{0,1\}\),
\(\{0,1\}\), and \(\{0,1\}\times[0,1]\). They are smooth locally
trivial bundles with compact manifold-with-corners fibers, and they are
proper because their domains are compact and their targets Hausdorff.

Choose \(0<\eta<1/2\), and use the endpoint collars
\[
 \kappa_0(t)=t,\qquad \kappa_1(t)=1-t\qquad(0\leq t<\eta).
\]
For the second object replace an endpoint coordinate \(u\) by
\(\kappa_u(t)\). For the third, do this independently in \(u\) and
\(v\). At a corner the two collar maps commute because they change
different coordinates, and their normal derivatives are the linearly
independent vectors \(\pm\partial_u\) and \(\pm\partial_v\).
Each collar is tangent to every remaining coordinate face.

The collar of the base face of \(s_{12}\) is lifted without change:
\begin{equation}
 s_{12}(z,\kappa_u(t),v)
      =(z,\kappa_u(t)).                                    \label{eq:pc-independent-5-2}
\end{equation}
The base of \(s_{02}\) has no boundary, and its fiber endpoint collars in
\(v\) are vertical:
\begin{equation}
 s_{02}(z,u,\kappa_v(t))=-z.                                \label{eq:pc-independent-5-3}
\end{equation}
The trivialization \eqref{eq:pc-independent-5-1} preserves these named fiber faces. The other
bundle fibers are zero dimensional, and the remaining base-face
requirements are empty. Equations \eqref{eq:pc-independent-5-2}--\eqref{eq:pc-independent-5-3} prove the specified collar
compatibility directly.

There is one triple to check. Its subset equation is
\[
 H_0^2\cap H_1^2
   =A\times\{0,1\}\times\{0,1\}
   =s_{12}^{-1}(H_0^1).
\]
Again \eqref{eq:pc-P3} has no incomparable labels. On this intersection, the two sides
of \eqref{eq:pc-P2} are
\[
 s_{02}(z,u,v)=-z,
 \qquad s_{01}s_{12}(z,u,v)=z.
\]
They disagree everywhere since a unit complex number cannot equal its
negative. For any corner point \(w=(z,u,v)\), the two arrows give
\[
 z\in\Sigma_0\ <\ (z,u)\in\Sigma_1\ <\ w\in\Sigma_2.
\]
The only possible direct arrow with target \(w\) in label zero has source
\(-z\). Thus the displayed composite is missing. Equivalently, the actual
target map from the pullback returns \(w\), but its source is \(-z\)
instead of the required \(z\). This verifies the failure while retaining
every additional geometric property asserted for this example.
\end{proof}

\begin{theorem}[Projection control and ordered lower intervals]
\label{thm:pc-order-equivalence}
Equations \eqref{eq:pc-P1}--\eqref{eq:pc-P3} hold precisely when
\eqref{eq:pc-P4} is a strict partial order and each strict lower interval is
totally ordered with its order induced by the labels. The target projection
identifies every composable-arrow flag with its corresponding face
intersection by a homeomorphism with an explicit inverse. The resulting
source-compatible composition is continuous and associative.
\end{theorem}
\sourcecredit{\citet{PCMather1970}, \citet{GrothCote150}. cote~150 scans~39, 65--66; equation~41 on scan~65; Mather Section~7 p.~15 and Section~8 pp.~18--19.}

\begin{proof}
Abbreviate \(H_i^j=\Sigma_{ij}\subset\Sigma_j\). For a point
\(y\in\Sigma_j\), relation \eqref{eq:pc-P4} specifies at most one predecessor with any
fixed lower label \(i\): it is \(s_{ij}(y)\), and it exists exactly when
\(y\in H_i^j\).

\par\medskip\noindent\textbf{From the three equations to the order.}\enspace

Irreflexivity follows from the strict increase of labels. For transitivity,
write \(x<y<z\), with labels \(i<j<k\). The definitions give
\[
 z\in H_j^k,\qquad y=s_{jk}(z)\in H_i^j,
 \qquad x=s_{ij}(y).
\]
Equation \eqref{eq:pc-P1} puts \(z\) in \(H_i^k\cap H_j^k\). Equation \eqref{eq:pc-P2} gives
\[
 s_{ik}(z)=s_{ij}s_{jk}(z)=x.
\]
These are exactly the two requirements for \(x<z\). Thus \eqref{eq:pc-P4} is a strict
partial order.

Take two distinct strict predecessors \(x,y\) of a common point
\(z\in\Sigma_k\). They cannot have the same label, by the uniqueness just
observed. Equation \eqref{eq:pc-P3} forces their distinct labels to be comparable.
Order them as \(i<j\), with \(x\in\Sigma_i\),
\(y\in\Sigma_j\). Then \(z\in H_i^k\cap H_j^k\), and \eqref{eq:pc-P1}, \eqref{eq:pc-P2} give
\[
 y=s_{jk}(z)\in H_i^j,
 \qquad s_{ij}(y)=s_{ik}(z)=x.
\]
Therefore \(x<y\). The strict lower interval of \(z\) is totally ordered,
and the comparison of its elements is exactly the comparison of their
labels. Empty and singleton lower intervals satisfy this conclusion.

\par\medskip\noindent\textbf{From the order to the three equations.}\enspace

Suppose that \eqref{eq:pc-P4} is a strict partial order and its strict lower intervals
are totally ordered as stated. Fix \(i<j<k\). For
\(z\in s_{jk}^{-1}(H_i^j)\), set
\(y=s_{jk}(z)\) and \(x=s_{ij}(y)\). Then \(x<y<z\).
Transitivity gives \(x<z\), so \(z\in H_i^k\), and uniqueness of the
predecessor of label \(i\) gives \(s_{ik}(z)=x\). This proves one
inclusion in \eqref{eq:pc-P1}, together with the equality of sources on that inclusion.

Conversely, take \(z\in H_i^k\cap H_j^k\), and set
\(x=s_{ik}(z)\), \(y=s_{jk}(z)\). Both lie below \(z\). Their labels
are distinct, so they are distinct points in the disjoint union. Totality
compares them. The alternative \(y<x\) would require \(j<i\) in \eqref{eq:pc-P4},
contradicting \(i<j\). Hence \(x<y\), which means
\[
 y\in H_i^j,\qquad x=s_{ij}(y).
\]
This proves the reverse inclusion in \eqref{eq:pc-P1} and all of \eqref{eq:pc-P2}.
For incomparable \(i,j\), a point in \(H_i^k\cap H_j^k\) would give two
strict predecessors of \(z\) with incomparable labels. Totality would
require one of the impossible label comparisons. The intersection is empty,
which is \eqref{eq:pc-P3}. The proof remains valid for empty object and arrow spaces.

\par\medskip\noindent\textbf{Flag intersections and their inverses.}\enspace

For \(\alpha=(i_0<\cdots<i_n)\), put
\[
 F_\alpha=\bigcap_{q=0}^{n-1}H_{i_q}^{i_n}\subset\Sigma_{i_n}
 \quad(n\geq1),\qquad F_{(i_0)}=\Sigma_{i_0}.
\]
A composable tuple determines points
\(x_q\in\Sigma_{i_q}\) with
\(x_q=s_{i_qi_{q+1}}(x_{q+1})\) and
\(x_{q+1}\in H_{i_q}^{i_{q+1}}\). Repeated transitivity, already proved,
shows that \(x_n\in F_\alpha\). The actual target map is
\begin{equation}
 T_\alpha:N_\alpha\longrightarrow F_\alpha,
 \qquad (x_1,\ldots,x_n)\longmapsto x_n.                    \label{eq:pc-independent-4-1}
\end{equation}
For \(z\in F_\alpha\), define
\[
 x_n=z,\qquad x_q=s_{i_qi_n}(z)\quad(0\leq q<n).
\]
For \(q<n-1\), \eqref{eq:pc-P1} applied to
\(i_q<i_{q+1}<i_n\) places \(x_{q+1}\) in
\(H_{i_q}^{i_{q+1}}\), and \eqref{eq:pc-P2} gives
\(s_{i_qi_{q+1}}(x_{q+1})=x_q\). The final step is immediate from
\(z\in H_{i_{n-1}}^{i_n}\). Thus
\begin{equation}
 T_\alpha^{-1}(z)
 =\bigl(s_{i_1i_n}(z),\ldots,s_{i_{n-1}i_n}(z),z\bigr)    \label{eq:pc-independent-4-2}
\end{equation}
is a composable tuple. For \(n=1\), this is just \(z\); for \(n=0\),
use the identity map of the object space. Uniqueness of the predecessors
shows both inverse identities. Map \eqref{eq:pc-independent-4-1} is a coordinate projection and
\eqref{eq:pc-independent-4-2} is a finite tuple of continuous source maps and the identity. Hence
these are homeomorphisms, including the unique empty-space homeomorphism.

For \(i<j<k\), composition is the map
\begin{equation}
 m_{ijk}:H_i^j\times_{\Sigma_j}H_j^k\longrightarrow H_i^k,
 \qquad m_{ijk}(u,z)=z.                                   \label{eq:pc-independent-4-3}
\end{equation}
Its domain consists of \(u=s_{jk}(z)\in H_i^j\). Equation \eqref{eq:pc-P1} supplies
its stated codomain, and \eqref{eq:pc-P2} supplies its required source
\(s_{ij}(u)=s_{ik}(z)\). Its target is \(z\). It is continuous as a
coordinate projection corestricted to the subspace \(H_i^k\). On any
composable triple, both parenthesizations in \eqref{eq:pc-independent-4-3} return exactly the last
target point; the intermediate domains exist by \eqref{eq:pc-P1}. This proves
associativity. Identity arrows, with source and target equal to the object
point, satisfy the unit equations by the same formula. This constructs the
continuous incidence category.
\end{proof}

Mather's control equations are \(\pi_i\pi_j=\pi_i\) and
\(\rho_i\pi_j=\rho_i\), on the domain where both composites are defined;
the abstract stratumwise submersion is the condition on
\((\pi_i,\rho_i)\) in his axiom \(\mathrm{A8}\)
\cite[\S7, p.~15; \S8, pp.~18--19]{PCMather1970}.

\begin{proposition}[The information retained by a radius level]
\label{prop:pc-radius-level}
For every \(\epsilon>0\), the maps
\[
 h(y)=-\frac{y}{4(1+y)},\qquad
 \pi(r,y)=(r,0),\qquad
 \pi'(r,y)=\bigl(r+(r-\epsilon)h(y),0\bigr)
\]
on \((0,\infty)\times[0,\infty)\) are smooth tubular retractions with
variable neighborhood width. They agree on the level \(r=\epsilon\) and
have the same inverse image of that level, while their radius composites
differ. For one fixed map, preserving every positive radius level is
equivalent to preserving the radius function. Squared radii are related
by the specified square and square-root maps.
\end{proposition}
\sourcecredit{\citet[\S7, p.~15; \S8, pp.~18--19]{PCMather1970}.}

\begin{proof}
Set
\[
 a(y)=1+h(y)=\frac{4+3y}{4(1+y)},\qquad
 c(y)=-\epsilon h(y)=\frac{\epsilon y}{4(1+y)},
\]
so that
\begin{equation}
 q(r,y)=r+(r-\epsilon)h(y)=a(y)r+c(y)
       =\epsilon+a(y)(r-\epsilon).                        \label{eq:pc-independent-6-1}
\end{equation}
For \(y\geq0\), one has \(3/4<a(y)\leq1\) and
\(0\leq c(y)<\epsilon/4\). Thus \(q(r,y)>0\) throughout the specified
domain. The formulas are smooth up to \(y=0\), and
\(q(r,0)=r\). Both \(\pi(r,y)=(r,0)\) and
\(\pi'(r,y)=(q(r,y),0)\) are retractions to the stated boundary ray.

For the claimed tubular description, put
\[
 \Omega=\{(R,y):R>0,\ y\geq0,\ R>c(y)\}.
\]
This is a relatively open neighborhood of the zero section in the inward
half-normal bundle \((0,\infty)\times[0,\infty)\). Define
\begin{equation}
 F(r,y)=(q(r,y),y),\qquad
 F^{-1}(R,y)=\left(\frac{R-c(y)}{a(y)},y\right).             \label{eq:pc-independent-6-2}
\end{equation}
The inequalities defining \(\Omega\) are exactly those which make the
first coordinate of the inverse positive. Substitution proves both inverse
identities, and \(a(y)>0\) proves smoothness of the inverse. The map
\(\tau'=F^{-1}:\Omega\to(0,\infty)\times[0,\infty)\)
fixes the zero section and satisfies
\[
 \pi'\tau'(R,y)=(R,0).
\]
Its derivative in the inward normal direction at \((R,0)\) is
\(((R-\epsilon)/4,1)\); its image in the normal quotient is the unit
inward normal. Hence \eqref{eq:pc-independent-6-2} is the required tubular coordinate map. For
\(\pi\), use the identity tubular coordinate map. The variable width is
explicit: for fixed \(R<\epsilon/4\), the allowed fiber coordinate is
\[
 0\leq y<\frac{4R}{\epsilon-4R};
\]
for \(R\geq\epsilon/4\), all nonnegative \(y\) are allowed. This proves
the tubular assertion without assuming a uniform positive width.

Equation \eqref{eq:pc-independent-6-1} gives
\[
 q(r,y)=\epsilon\ \Longleftrightarrow\ r=\epsilon.
\]
On that entire level, \(\pi'\) and \(\pi\) both equal
\((\epsilon,0)\). Let \(\rho(R,0)=R\). Then
\begin{equation}
 (\rho\pi')(r,y)-(\rho\pi)(r,y)=(r-\epsilon)h(y),          \label{eq:pc-independent-6-3}
\end{equation}
which is nonzero at every point with \(y>0\) and \(r\ne\epsilon\).
Thus the common level and common inverse image are proved by the first
formula, and the failure of radius equality is proved by the actual
composites \eqref{eq:pc-independent-6-3}.

For a single fixed map \(f:D\to B\), with specified positive radius
functions \(\rho_D\) and \(\rho_B\), the following three properties are
equivalent:
\begin{equation}
 \rho_B f=\rho_D;                                         \label{eq:pc-independent-6-4}
\end{equation}
\begin{equation}
 f(\rho_D^{-1}(t))\subset\rho_B^{-1}(t)
       \quad\hbox{for every }t>0;                         \label{eq:pc-independent-6-5}
\end{equation}
\begin{equation}
 f^{-1}(\rho_B^{-1}(t))=\rho_D^{-1}(t)
       \quad\hbox{for every }t>0.                         \label{eq:pc-independent-6-6}
\end{equation}
Equation \eqref{eq:pc-independent-6-4} gives \eqref{eq:pc-independent-6-5} and \eqref{eq:pc-independent-6-6} by evaluation. Given \eqref{eq:pc-independent-6-5}, evaluate it
at \(t=\rho_D(x)>0\) for an arbitrary \(x\in D\); this gives \eqref{eq:pc-independent-6-4}.
Given \eqref{eq:pc-independent-6-6}, the same substitution gives \eqref{eq:pc-independent-6-4}. Empty levels have no points
to evaluate and cause no exception, and an empty domain satisfies all three
properties. The quantifier concerns one fixed map throughout.

For the squared-radius convention, the exact change of variable is the
diffeomorphism
\[
 \varphi:(0,\infty)\longrightarrow(0,\infty),\qquad
 \varphi(t)=t^2,\qquad \varphi^{-1}(u)=\sqrt u.
\]
A radius level \(t=\epsilon\) becomes the squared-radius level
\(u=\epsilon^2\), and the radius function becomes
\(\widehat\rho=\varphi\rho=\rho^2\). Equality of positive radius
functions is equivalent to equality of their squares by composition with
\(\sqrt{\,\cdot\,}\). In the concrete example,
\[
 q^2-r^2=(q-r)(q+r),
\]
and \(q+r>0\), so its nonzero differences occur at exactly the same
points as in \eqref{eq:pc-independent-6-3}. At radius zero the squaring map remains a homeomorphism
of \([0,\infty)\) with inverse square root; its inverse is not a smooth
boundary-coordinate change at zero. The exact comparison just given on
positive levels does not require such boundary smoothness.
\end{proof}

\par\medskip\noindent\textbf{The full labeled boundary-fibration data.}\enspace

Fix a finite labeled system of smooth manifolds with corners
\(\Sigma_j\). Its incoming \(H_i^j\), for \(i<j\), are collective
embedded boundary hypersurfaces whose union is \(\partial\Sigma_j\).
A collective face may have disjoint components over one retained base.
Every nonempty source \(s_{ij}:H_i^j\to\Sigma_i\) is a proper smooth
locally trivial bundle onto its whole nonempty base, with nonempty compact
manifold-with-corners fibers. Its local trivializations retain every named
base face, fiber face, and induced intersection fibration. Equations
\eqref{eq:pc-P1}--\eqref{eq:pc-P3} hold. A fiber of \(s_{ik}\) has boundary
exactly at the intermediate faces \(H_j^k\), \(i<j<k\); intersections
with lower faces pull back the corresponding base faces. The fixed collar
germs commute, are tangent to remaining faces, lift lower base collar
coordinates unchanged, and keep higher fiber collar directions vertical.
These are the fixed smooth data used below.

Maximality means maximality for nonempty actual incidence. Every piece
which is not represented as a base of a nonempty incoming face is kept as
an independent maximal piece. Empty objects, absent incidences, and the
ambient finite poset remain in a label record. The geometric stratification
uses the actual incidence poset of nonempty labels. This makes its label
map surjective as required in \cite[Definition~2.1]{ABPSmoothAtlas}. Disconnected
base components and their bundle types are retained componentwise; no
fiber is replaced by its connected components.

\begin{proposition}[The boundary-fibration and deployment maps]
\label{prop:pc-resolution-dictionary}
The stated labeled data and the iterated boundary fibrations on their
maximal actual pieces determine each other, retaining common bases,
collective faces, collars, and the complete label record. The inverse record
maps are identities. Their blowdown carries the finite-depth smooth-atlas
structure and Thom--Mather control maps described below. Resolution
recovers its boundary-fibration pieces up to the resulting labeled smooth
isomorphisms. On fixed smooth atlases, fibered-corner diffeomorphisms and
smooth-atlas stratified diffeomorphisms correspond by the actual blowdown
and lift maps. The projections, radii, cuts, and retained-face restrictions
satisfy the displayed identities.
\end{proposition}
\sourcecredit{\citet[Definition~2.1]{ABPSmoothAtlas}; \citet[p.~48]{AlbinHodge}; \citet[pp.~251--252]{ALMP}.}

\begin{proof}
\par\medskip\noindent\textbf{The labeled smooth dictionary as a reversible record of data.}\enspace
Define actual incidence by \(i\prec j\) when \(H_i^j\ne\varnothing\).
It is a strict relation because it is contained in the ambient strict
poset relation. It is transitive: for nonempty \(H_i^j\) and
\(H_j^k\), surjectivity of \(s_{jk}\) gives a point in
\(s_{jk}^{-1}(H_i^j)\), and \eqref{eq:pc-P1} places that point in \(H_i^k\).
Thus every nonempty labeled piece is either maximal for actual incidence
or is reached as a base from such a maximal piece. To see this directly,
start at its label and follow a nonempty outgoing face whenever one exists.
Strictly increasing labels cannot continue indefinitely in a finite poset.
An empty object has no nonempty outgoing face and is retained as a formal
independent entry.

Here is the forward dictionary. Keep the maximal actual pieces and their
collective boundary hypersurfaces, source bundles, intersection fibrations,
and collar germs. Whenever a base occurs, retain its labeled object and
its own boundary-fibration data, recursively. Multiple occurrences of a
common labeled base refer to the same stored object and maps. Retain
independent pieces and the complete empty-label and ambient-poset record.
The reverse dictionary traverses these retained bases and returns each
labeled object, each named face, and its actual source map. Every original
object is reached by the preceding finite-chain argument. Every original
face belongs to one of those reached objects. Thus the comparison maps in
both directions are literally
\begin{equation}
 \operatorname{id}_{\Sigma_i},\qquad\operatorname{id}_{H_i^j},
 \qquad\operatorname{id}_{\Sigma_i}\,s_{ij}=s_{ij}\,\operatorname{id}_{H_i^j},          \label{eq:pc-independent-7-1}
\end{equation}
and the identity on each retained collar germ. The two composite
reconstructions return exactly the same labeled records; a reordering of
the list of maximal pieces only reorders that list.

The restrictions used in this dictionary are actual pullback diagrams.
For \(i<j<k\), set \(H_{ij}^k=H_i^k\cap H_j^k\). The map
\begin{equation}
 H_{ij}^k\longrightarrow H_i^j\times_{\Sigma_j}H_j^k,
 \qquad z\longmapsto(s_{jk}(z),z)                         \label{eq:pc-independent-7-2}
\end{equation}
has inverse \((u,z)\mapsto z\), by \eqref{eq:pc-P1}. Both are continuous, and the
smooth face-respecting trivializations make them smooth maps of the
specified corner structures. On this intersection,
\begin{equation}
 s_{ik}=s_{ij}\,s_{jk}.                                   \label{eq:pc-independent-7-3}
\end{equation}
For a lower face label \(h<i\), the same formula gives
\begin{equation}
 H_h^k\cap H_i^k=(s_{ik})^{-1}(H_h^i),\qquad
 s_{hk}=s_{hi}s_{ik}\quad\hbox{there}.                     \label{eq:pc-independent-7-4}
\end{equation}
For a point \(a\in\Sigma_i\), put
\(F_i^k(a)=s_{ik}^{-1}(a)\). The fiber boundary assumption in the stated data
is retained exactly as
\begin{equation}
 \partial F_i^k(a)
  =\bigcup_{i<j<k}\bigl(F_i^k(a)\cap H_j^k\bigr).          \label{eq:pc-independent-7-5}
\end{equation}
Its face map for the intermediate label \(j\) is the restriction
\begin{equation}
 s_{jk}:F_i^k(a)\cap H_j^k\longrightarrow F_i^j(a).
                                                                    \label{eq:pc-independent-7-6}
\end{equation}
Equation \eqref{eq:pc-independent-7-3} proves that \eqref{eq:pc-independent-7-6} has the displayed codomain. The stipulated
local trivializations retain it as the induced fibration. These are the
base-face and fiber-face comparisons; they are part of the fixed smooth
data and are not inferred from subset equations alone.

Componentwise, a nonempty source bundle has
\[
 \dim H_i^j=\dim\Sigma_j-1
           =\dim\Sigma_i+\dim F_i^j.
\]
Consequently \(\dim\Sigma_j>\dim\Sigma_i\). At an intersecting triple,
\[
 \dim F_i^k-\dim F_j^k=\dim\Sigma_j-\dim\Sigma_i>0.
\]
This verifies the compatible strict dimension ordering used by the
iterated-fibration structure, with the stated componentwise interpretation.

\par\medskip\noindent\textbf{The blowdown quotient, its topology, and its strata.}\enspace
Let \(Z=\coprod_i\Sigma_i\). Define an equivalence relation generated by
\[
 x\in H_i^j\ \sim\ s_{ij}(x)\in\Sigma_i,
\]
and let \(\beta:Z\to X\) be the quotient. Its restriction to an object is
written \(\beta_j\). This gives the explicit blowdown map: it is the
identity on interior stratum points and it collapses a face fiber to its
source base point, followed by any lower collapses of that base point.

For completeness, this relation has a useful unique normal form. For
\(x\in\Sigma_j\), the labels of the faces containing \(x\) form a
chain, by \eqref{eq:pc-P3}. There are finitely many. With no such face, \(x\) is an
interior point. Otherwise let \(i\) be the least such label and put
\(n(x)=s_{ij}(x)\). This point lies in \(\Sigma_i^\circ\): membership in
a lower face \(H_h^i\) would, by \eqref{eq:pc-P1}, put \(x\) in \(H_h^j\), contrary
to the choice of \(i\). Put \(n(x)=x\) in the interior case. Equations
\eqref{eq:pc-P1}, \eqref{eq:pc-P2} show that \(n\) is constant on every generating identification.
Also \(x\sim n(x)\). Therefore
\begin{equation}
 x\sim y\quad\Longleftrightarrow\quad n(x)=n(y).            \label{eq:pc-independent-8-1}
\end{equation}
This proves, as a set, that \(X\) consists of the disjoint interior strata
\(S_i=\beta_i(\Sigma_i^\circ)\).

Here are direct topology checks. Adopt the conventions
\(E_{ii}=\Sigma_i\), \(p_{ii}=\operatorname{id}\), and
\(E_{ij}=H_i^j\), \(p_{ij}=s_{ij}\) for \(i<j\), with empty domains
otherwise. For \(x\in\Sigma_j\), \(y\in\Sigma_k\), equation \eqref{eq:pc-independent-8-1}
equivalently says that for some label \(i\),
\begin{equation}
 x\in E_{ij},\quad y\in E_{ik},\quad p_{ij}(x)=p_{ik}(y).  \label{eq:pc-independent-8-2}
\end{equation}
Every set in \eqref{eq:pc-independent-8-2} for a fixed \(i\) is closed: its domains are closed
faces and it is the inverse image of the diagonal of the Hausdorff space
\(\Sigma_i\). The union over the finite label set is closed. Thus the
equivalence relation is a closed subset of \(Z\times Z\).

Each source map is closed. One direct proof uses the metrizable locally
compact manifold spaces: a convergent sequence of images of a closed set
has its terms and its limit in a compact subset of the base; properness
makes its inverse image compact; a convergent subsequence of chosen
preimages has limit in the closed set and maps to the desired limit.
The identity and empty-domain maps are closed as well. Hence for every
closed \(A\subset Z\), the saturation has the closed intersection
\begin{equation}
 \operatorname{Sat}(A)\cap\Sigma_k
 =\bigcup_{i,j}p_{ik}^{-1}
           \bigl(p_{ij}(A\cap E_{ij})\bigr),               \label{eq:pc-independent-8-3}
\end{equation}
where each inverse image is taken in its closed domain \(E_{ik}\).
The finite union is closed. The quotient map \(\beta\) is therefore
closed. The fiber over a point represented by
\(a\in\Sigma_i^\circ\) is
\begin{equation}
 \{a\}\ \amalg\ \coprod_{j>i}s_{ij}^{-1}(a),             \label{eq:pc-independent-8-4}
\end{equation}
with the empty terms omitted. It is compact by properness and finiteness.

For distinct quotient points, their compact fibers are disjoint compact
subsets of the Hausdorff space \(Z\), so they have disjoint open
neighborhoods \(U,V\). The sets
\[
 X\setminus\beta(Z\setminus U),\qquad
 X\setminus\beta(Z\setminus V)
\]
are disjoint open quotient neighborhoods of the two points, by closedness
of \(\beta\). Thus \(X\) is Hausdorff. To see second countability, take
a countable base of \(Z\), and all its finite unions \(B\). The countable
family \(X\setminus\beta(Z\setminus B)\) is a base: a compact fiber
over a point in an open quotient set can be covered by finitely many basis
members whose union lies in its open inverse image. The same construction,
using relatively compact neighborhoods of that compact fiber, gives a
quotient neighborhood with compact closure. Thus \(X\) is locally compact.

The map \(\beta_i:\Sigma_i^\circ\to S_i\) is a homeomorphism. It is
bijective by \eqref{eq:pc-independent-8-1}. On the saturated inverse image of \(S_i\), its inverse
is induced by the continuous maps \(s_{ij}\) and \(\operatorname{id}\) in \eqref{eq:pc-independent-8-4}.
The restriction of a closed quotient map to a saturated subspace is a
closed quotient map: for a relatively closed set \(A=F\cap\beta^{-1}(S_i)\),
its image is \(\beta(F)\cap S_i\). This proves continuity of the stated
inverse. Give \(S_i\) the smooth structure transported by this actual
homeomorphism.

Since the interior of a manifold with corners is dense and \(\beta\) is
closed,
\begin{equation}
 \operatorname{cl}_X S_j=\beta_j(\Sigma_j).                              \label{eq:pc-independent-8-5}
\end{equation}
For nonempty labels, the closure incidence of the strata is exactly actual
incidence: the right side contains \(S_i\) precisely when
\(H_i^j\ne\varnothing\), or \(i=j\). Surjectivity gives containment of
the whole \(S_i\) from a nonempty face, and \eqref{eq:pc-independent-8-1} gives the converse.
This supplies the frontier relation by the explicit quotient maps.

Empty labels produce no points under \(\beta\). They, and unused ambient
order relations, are therefore kept as part of the labeled record in the
comparison. The map which forgets that record can be many-to-one: an empty
one-label system and an empty two-label system both have the same empty
quotient. This explicit pair explains why the record must accompany the
inverse. When every object is empty, all the maps above are the unique
empty maps, and the geometric space is empty.

\par\medskip\noindent\textbf{Collar projections, radii, and their overlap identities.}\enspace
We identify each \(S_i\) with \(\Sigma_i^\circ\) only through the proved
homeomorphism \(\beta_i|_{\Sigma_i^\circ}\); the unreduced formulas retain
\(\beta_i\) explicitly. Compatible representatives of the collar germs
can be shrunk along full fibers. The elementary neighborhood fact needed
for this shrinking is the following: for a proper map \(f:E\to B\), a
subset \(A\subset B\), and an open neighborhood \(W\) of \(f^{-1}(A)\),
\[
 U=B\setminus f(E\setminus W)
\]
is open, contains \(A\), and satisfies \(f^{-1}(U)\subset W\).
The proof uses the closedness of \(f\), already established. Apply this to
the finitely many retained source maps and use their given compatible
product trivializations. It supplies common germ representatives over
small base neighborhoods, containing full compact fibers, on which the
formulas below hold. The union of the collar pieces and the base interior
can then be taken saturated and open in the blowdown quotient. Variable
widths retain this construction on noncompact bases.

Write a chosen collar germ as
\[
 c_i^k:H_i^k\times[0,\delta)\longrightarrow\Sigma_k,
 \qquad c_i^k(h,0)=h,
\]
using variable widths and restricting domains as necessary. Let
\(R_i^k\) and \(r_i^k\) be its inverse coordinates, so that
\begin{equation}
 R_i^k c_i^k(h,t)=h,\qquad r_i^k c_i^k(h,t)=t.             \label{eq:pc-independent-9-1}
\end{equation}
On the collar, define the resolved projection
\begin{equation}
 \Phi_i^k=s_{ik}R_i^k.                                    \label{eq:pc-independent-9-2}
\end{equation}
The stipulated compatibility of the collar germs has the following exact
consequences on their common domains for \(i<j<k\):
\begin{equation}
 R_i^kR_j^k=R_j^kR_i^k,
 \qquad r_i^kR_j^k=r_i^k;                                \label{eq:pc-independent-9-3}
\end{equation}
\begin{equation}
 R_i^j s_{jk}=s_{jk}R_i^k,
 \qquad r_i^j s_{jk}=r_i^k
       \quad\hbox{on }H_j^k\hbox{ near }H_i^k;            \label{eq:pc-independent-9-4}
\end{equation}
\begin{equation}
 s_{ik}R_j^k=s_{ik}
       \quad\hbox{on }H_i^k\hbox{ near }H_j^k.            \label{eq:pc-independent-9-5}
\end{equation}
Equation \eqref{eq:pc-independent-9-3} expresses commuting corner coordinates. Equation \eqref{eq:pc-independent-9-4}
expresses unchanged lifted base coordinates. Equation \eqref{eq:pc-independent-9-5} expresses
vertical fiber collar directions. These equalities use the fixed collar
assumptions, beyond the subset equations.

On the common collar for \(i<j<k\), equations \eqref{eq:pc-independent-9-3}--\eqref{eq:pc-independent-9-5} and \eqref{eq:pc-P2} yield
\begin{align*}
 \Phi_i^j\Phi_j^k
 &=s_{ij}R_i^j s_{jk}R_j^k\\
 &=s_{ij}s_{jk}R_i^kR_j^k\\
 &=s_{ik}R_i^kR_j^k\\
 &=s_{ik}R_j^kR_i^k\\
 &=s_{ik}R_i^k=\Phi_i^k,
\end{align*}
and
\begin{equation}
 r_i^j\Phi_j^k
 =r_i^j s_{jk}R_j^k
 =r_i^kR_j^k=r_i^k.                                      \label{eq:pc-independent-9-6}
\end{equation}
Every term has its stated domain because \eqref{eq:pc-P1} gives the face intersections,
and the compatible collars give their product neighborhoods.

Restrict the collar of \(H_i^k\) to points for which
\(\Phi_i^k\) lies in \(\Sigma_i^\circ\). Their geometric tube maps are
\begin{equation}
 \pi_i(\beta_k(x))=\beta_i\Phi_i^k(x),
 \qquad \rho_i(\beta_k(x))=r_i^k(x).                       \label{eq:pc-independent-9-7}
\end{equation}
On \(S_i\) itself set \(\pi_i=\operatorname{id}\), \(\rho_i=0\).
These formulas descend through the quotient. On a generating
identification \(x\in H_j^k\sim s_{jk}(x)\) with \(i<j\), their equality
on the two representatives follows from \eqref{eq:pc-independent-9-4}, \eqref{eq:pc-P2}, and \eqref{eq:pc-independent-9-2}. On
\(H_i^k\), the radius is zero and the projection is the source, so it is
constant on the collapsed fiber. A lower face \(H_h^k\), with \(h<i\),
maps under \(\Phi_i^k\) to \(H_h^i\) and is excluded by the interior-base
restriction. Incomparable named faces have disjoint germs after a
compatible shrinking. This checks every possible generating identification
which meets the tube.

The resulting Thom--Mather identities are exactly
\begin{equation}
 \pi_i\pi_j=\pi_i,\qquad \rho_i\pi_j=\rho_i
       \quad(i<j),                                      \label{eq:pc-independent-9-8}
\end{equation}
on the usual overlap where the compositions are defined. They follow by
applying \(\beta_i\) to the first calculation above and using \eqref{eq:pc-independent-9-6} for
the second. With squared radii, the second identity is obtained by
squaring both sides, and its positive-level converse follows by square
root, as in Proposition~\ref{prop:pc-radius-level}.

The face restrictions in \eqref{eq:pc-independent-9-7} are especially explicit. On a retained
higher face \(H_j^k\), with \(i<j\), the pair
\((\Phi_i^k,r_i^k)\) is the pullback through \(s_{jk}\) of
\((\Phi_i^j,r_i^j)\). On a retained lower face \(H_h^k\), with \(h<i\),
\(\Phi_i^k\) lands in \(H_h^i\) and intertwines the induced lower source
maps by \eqref{eq:pc-independent-7-4}. On a retained fiber face with label \(j>i\), \eqref{eq:pc-independent-9-5} keeps
the base projection constant in its collar direction. These are the
restrictions before passing to the open-stratum tube; the lower-base
faces are removed only in that tube restriction.

\par\medskip\noindent\textbf{Local conical models and cut maps with inverses.}\enspace
Fix \(a\in\Sigma_i^\circ\). Over a sufficiently small smooth base
neighborhood \(B\) of \(a\), the stipulated face-respecting local
trivializations identify the finite system of outgoing face fibers and
its retained intersection fibrations with the corresponding system over
\(a\). Write its fiber pieces as \(F_i^k(a)\), and let \(L_i(a)\) be
their iterated boundary-fibration quotient. The fiber pieces are compact,
there are finitely many labels, and all boundary incidences of these fibers
have labels strictly between \(i\) and their upper label. Thus the link is
compact and has smaller finite depth. A maximal label has an empty link.
Write a compatible trivialization as
\[
 \tau_i^k:B\times F_i^k(a)\longrightarrow (s_{ik})^{-1}(B).
\]
In a common variable-width collar neighborhood, the actual local blowdown
chart is induced by
\begin{equation}
 (b,f,r)\longmapsto
 \beta_k c_i^k\bigl(\tau_i^k(b,f),r\bigr).                \label{eq:pc-independent-10-1}
\end{equation}
At \(r=0\), every fiber point has image \(b\). At positive \(r\), the
remaining identifications are exactly the retained fiber-face
identifications, by \eqref{eq:pc-independent-7-3}, \eqref{eq:pc-independent-9-4}, and verticality \eqref{eq:pc-independent-9-5}. Therefore \eqref{eq:pc-independent-10-1}
induces the quotient map
\begin{equation}
 \chi:B\times C(L_i(a))\longrightarrow T_i|_B.             \label{eq:pc-independent-10-2}
\end{equation}
Its inverse at a positive-radius point represented by a collar point
\(x\in\Sigma_k\) is
\begin{equation}
 \beta_k(x)\longmapsto
 \left(\Phi_i^k(x),
   \left[\operatorname{pr}_2(\tau_i^k)^{-1}(R_i^k(x)),r_i^k(x)\right]
 \right).                                                \label{eq:pc-independent-10-3}
\end{equation}
At radius zero the inverse is the base point with the cone vertex.
The formulas are independent of the representative by the identities just
proved. Their continuity is the quotient continuity of the collar product
coordinates; on each source piece \eqref{eq:pc-independent-10-1} and \eqref{eq:pc-independent-10-3} are inverse continuous
product-coordinate formulas before quotienting. Hence they give the
asserted local homeomorphism. In these coordinates,
\begin{equation}
 \pi_i\chi(b,[\ell,r])=b,
 \qquad\rho_i\chi(b,[\ell,r])=r.                          \label{eq:pc-independent-10-4}
\end{equation}
With an empty link, the formula is the identity of \(B\) onto its open
stratum neighborhood. The smooth-atlas resolution input supplies the
smooth compatibility of these recursively resolved charts in the stated
geometric class.

For a positive cutoff \(d\) inside such a collar, the resolved level map
is
\begin{equation}
 K_{i,d}^k:H_i^k|_B\longrightarrow\{r_i^k=d\}|_B,
 \qquad h\longmapsto c_i^k(h,d),                           \label{eq:pc-independent-10-5}
\end{equation}
with inverse \(R_i^k\) restricted to that level. The source on the cut
level is
\begin{equation}
 s_{ij}^{\mathrm{level}}(c_i^j(h,d))=s_{ij}(h),             \label{eq:pc-independent-10-6}
\end{equation}
which is \(\Phi_i^j\) restricted to that level. These are actual
diffeomorphisms and bundle projections in the collar coordinates.
On the geometric link quotient, the corresponding cut map is
\begin{equation}
 k_{i,d}:B\times L_i(a)\longrightarrow
              \{\rho_i=d\}\cap T_i|_B,
 \qquad (b,\ell)\longmapsto\chi(b,[\ell,d]).              \label{eq:pc-independent-10-7}
\end{equation}
Its inverse sends a point to the base coordinate and link coordinate of
\(\chi^{-1}\), with its known radius \(d\) deleted. Formula \eqref{eq:pc-independent-10-7} is a
homeomorphism. Formula \eqref{eq:pc-independent-10-5}, followed by blowdown, is its resolution on
each fiber piece. It does not identify an unresolved face with a cut level
without making the residual fiber-face quotient: that quotient is exactly
what appears in \eqref{eq:pc-independent-10-7}.

For retained faces, the restrictions of \eqref{eq:pc-independent-10-5} have precise images:
\begin{equation}
 K_{i,d}^k(H_i^k\cap H_j^k)
    =\{r_i^k=d\}\cap H_j^k
       \quad\hbox{within the common collar},              \label{eq:pc-independent-10-8}
\end{equation}
because the collar is tangent to \(H_j^k\), and its inverse \(R_i^k\)
is tangent as well. For \(i<j<k\), the restriction square has the actual
identity
\begin{equation}
 s_{jk}K_{i,d}^k(h)=K_{i,d}^j(s_{jk}(h))
      \quad(h\in H_i^k\cap H_j^k).                        \label{eq:pc-independent-10-9}
\end{equation}
It is the unchanged-base-coordinate formula. On a fiber face with
\(j>i\), moving in the \(j\)-collar keeps \(s_{ik}\) fixed by \eqref{eq:pc-independent-9-5}.
At a multiple corner, all these cut maps commute in the independent
normal coordinates, and their inverse is obtained by applying the
corresponding commuting retractions.

One can also compare a corner to its truncated corner by an explicit
coordinate diffeomorphism. In a corner chart with normal coordinates
\(0\leq r_h<A_h\), choose \(0<d_h<A_h\) for the coordinates to be cut,
and use
\begin{equation}
 \theta_h(r)=d_h+(1-d_h/A_h)r,
 \qquad
 \theta_h^{-1}(u)=\frac{u-d_h}{1-d_h/A_h}.                 \label{eq:pc-independent-10-10}
\end{equation}
Leave every retained normal coordinate unchanged. The product map
\((z,(r_h))\mapsto(z,(\theta_h(r_h)))\) is a diffeomorphism onto the
truncated corner with \(d_h\leq r_h<A_h\). Its restrictions send an
original cut face to its cutoff level, and preserve every retained face.
The compatibility of source maps says that a lower base coordinate is
changed by the same \(\theta_h\) on source and target, while a higher
fiber collar coordinate is vertical. Consequently, with these cut
coordinate identifications \(E_j\) on objects, the transported source
maps are exactly
\begin{equation}
 s_{ij}^{\mathrm{cut}}
   =E_i\,s_{ij}\,(E_j|_{H_i^j})^{-1}.                     \label{eq:pc-independent-10-11}
\end{equation}
The inverse comparison uses \(E_j^{-1}\), given in every cut coordinate
by \eqref{eq:pc-independent-10-10}. The geometric control projection on such a simultaneous cut
has the exact comparison
\begin{equation}
 \pi_i\,\beta_j E_j(h)=\beta_i E_i s_{ij}(h),
 \qquad \rho_i\,\beta_j E_j(h)=d_i
 \quad(h\in H_i^j),                                      \label{eq:pc-independent-10-12}
\end{equation}
on the displayed cut chart. In fact its own normal coordinate starts at
zero and is sent to \(d_i\); every lower base coordinate is transformed
by the same function on both sides, and every higher fiber coordinate is
vertical. After all lower incoming coordinates of the base are cut,
\(\beta_i E_i\) is injective there and its inverse identifies the first
map in \eqref{eq:pc-independent-10-12} with \eqref{eq:pc-independent-10-11}. This gives the actual projection comparison
between the geometric cut and the resolved cut record. In particular,
\eqref{eq:pc-P1}, \eqref{eq:pc-P2}, \eqref{eq:pc-P3}, all retained-face restrictions,
and the collar identities are carried by actual conjugating maps.
These formulas apply in the compatible cut atlas and in global collar
regions where the chosen cut is made. For noncompact objects the atlas
and collar widths are variable; a uniform positive global radius is not
part of the input. The compact theorem and the finite-depth atlas theorem
are used in their respective scopes to supply the global geometric
construction from these compatible local models.

\par\medskip\noindent\textbf{The maximal resolution and its closed faces.}\enspace
Put \(M=\coprod_m\Sigma_m\), over maximal actual nonempty pieces, and
let \(\beta_M:M\to X\) be the restriction of the displayed quotient.
It is onto: a point of any lower interior has a preimage in a maximal
piece by the finite-chain and surjective-source arguments above. Its
interior maps diffeomorphically to the union of maximal strata, which is
the regular part. For a nonmaximal label \(i\), its collective face is
\[
 H_i=\coprod_m H_i^m=\overline{\beta_M^{-1}(S_i)}.
\]
Indeed, on each maximal piece the inverse image of \(S_i\) consists of
those points of \(H_i^m\) whose source lies in \(\Sigma_i^\circ\).
That subset is dense in \(H_i^m\) by the source bundle's local product
charts, and \(H_i^m\) is closed. This is the closed-face formula used
here, with the closure taken after inverse image. Its face source is the
collective map \(\coprod_m s_{im}:H_i\to\Sigma_i\).

This placement of the closure agrees with Albin's
Theorem~6.3(a)(ii) \cite[p.~48]{AlbinHodge}. The inverse image
of the stratum closure, as printed in ABP v2 equation~(2.6),
can contain an additional face. We compute the actual sets.
For the radial sector blowdown
\[
 b:[0,\infty)\times[0,1]\longrightarrow
 \{z\in\mathbb C:\operatorname{Im}z\ge0\},\qquad
 b(r,t)=r e^{i\pi t},
\]
let \(Y=(0,\infty)\) be the positive boundary ray. Directly,
\[
 \overline{b^{-1}(Y)}=[0,\infty)\times\{0\},
\]
while
\[
 b^{-1}(\overline Y)=
 ([0,\infty)\times\{0\})\cup(\{0\}\times[0,1]).
\]
The whole front face maps to the origin. These formulas prove
the precise correction needed for the named side face; the
retained-face construction uses its actual closed subset.

\par\medskip\noindent\textbf{Comparison with the exact resolution formulations.}\enspace
In ALMP's Definition~2, incident hypersurfaces are ordered by increasing
fiber dimension \cite[pp.~251--252]{ALMP}. On a fixed maximal piece
\(\Sigma_k\), the identity assignment \(i\mapsto H_i^k\) reverses that
order:
\[
 i<j\quad\Longrightarrow\quad
 \dim F_i^k-\dim F_j^k=\dim\Sigma_j-\dim\Sigma_i>0.
\]
Albin's Definition~3 uses increasing base dimension, so this same
assignment preserves his order \cite[pp.~45--46]{AlbinHodge}.
In the prescribed product coordinates, a source pulls each named base
boundary coordinate back to the corresponding domain coordinate, and its
fibers are obtained by fixing the independent base variables. Thus it has
the boundary-coordinate and fiber-submanifold properties in ALMP's
fibration definition. Their Definition~3 gives the compatible collar
retractions and radii used in the preceding calculations.

Albin's Theorem~6.3(a)--(c) supplies the compact object resolution and
blowdown comparison; the paragraph following it records the dependence on
collar choices up to isomorphism \cite[p.~48]{AlbinHodge}. His collective
face convention retains the full source fiber \cite[p.~49]{AlbinHodge}.
This qualification matters in applying ALMP: Proposition~2.3 and
Remark~2.4 use their connected-face/minimal-blowdown convention, and
Proposition~2.7 explicitly includes that convention and a choice of
control data \cite[pp.~253--255, 258]{ALMP}. The labeled quotient here
instead retains its designated full-fiber identifications, exactly as in
the collective convention.

For a concrete comparison, give the interval \([-1,1]\) the collective
face \(\{-1,1\}\) over one point. Collapsing that entire fiber gives
\(S^1\), with quotient
\[
 t\longmapsto e^{\pi i(t+1)}.
\]
Retaining separate endpoint base points gives \([-1,1]\). The same map
from this interval to the circle is one-to-one on the interior and sends
the two endpoint points to the common vertex. Thus the exact quotient
map records the change caused by separating the collective face.

For the possibly noncompact finite-depth case we use ABP v2,
Definition~2.4 and Theorem~2.10 \cite[pp.~17--18, 24--25]{ABPSmoothAtlas}. The latter
compares smooth-atlas maps satisfying
\(g(X_{\mathrm{reg}})\subset X'_{\mathrm{reg}}\) with fibered-corner maps
satisfying \(\widetilde g(M^\circ)\subset M'^{\circ}\). A stratified
diffeomorphism in these specified classes satisfies the corresponding
condition in both directions. The object-existence part of their
Theorem~2.13 identifies these objects with spaces admitting Thom--Mather
control data \cite[pp.~27--28]{ABPSmoothAtlas}. The collar formulas above give those
data explicitly for the present objects. No compactness of a base is
deduced from the finiteness of the labels; the one-label system with
object \(\mathbb R\) and blowdown \(\operatorname{id}_{\mathbb R}\) is an
explicit noncompact instance.

\par\medskip\noindent\textbf{Properness of the pair and the stratumwise submersion.}\enspace
On a full conical chart \(B\times C_{[0,d)}(L)\), with compact nonempty
link \(L\), the map
\[
 (\pi,\rho):B\times C_{[0,d)}(L)\longrightarrow B\times[0,d),
 \qquad(b,[\ell,r])\longmapsto(b,r)
\]
is proper. For a compact subset \(K\) of its target, its inverse image is
the image of the compact space \(K\times L\) under the quotient which
collapses the link over every zero-radius point. For an empty link, the
map is the closed inclusion \(B\times\{0\}\) and the same properness
conclusion follows directly. On a positive-radius open stratum, the map
has coordinates \((b,\ell,r)\mapsto(b,r)\), so its differential is
surjective. These are the proper full-pair and stratumwise submersion
claims used here.

ALMP's printed Definition~1(ii) calls the radial function itself proper
\cite[p.~249]{ALMP}. That requirement would make its zero stratum
compact, since \(\rho^{-1}(\{0\})=B\). On the explicit model
\(B=\mathbb R\), \(L=S^1\), the pair just displayed is proper, while
\(\rho^{-1}(\{0\})=\mathbb R\) is noncompact. The comparison is the
factorization \(\rho=\operatorname{pr}_2\circ(\pi,\rho)\); the projection
\(\operatorname{pr}_2\) has noncompact inverse image of \(\{0\}\).
We use the displayed pair and submersion statements, and the control
identities of Mather and ABP Definition~2.11, without inserting properness
of \(\rho\) or of the open-tube projection \(\pi\).

\par\medskip\noindent\textbf{The base on a retained intersection.}\enspace
For a retained chain \(A\) of face labels in \(\Sigma_k\), put
\[
 E_A^k=\bigcap_{a\in A}H_a^k.
\]
For a remaining label \(h\notin A\), its induced face source has the
actual codomain
\begin{equation}
 s_{hk}|_{E_A^k\cap H_h^k}:E_A^k\cap H_h^k
       \longrightarrow B_{h,A},\qquad
 B_{h,A}=\bigcap_{a\in A,\ a<h}H_a^h\subset\Sigma_h,       \label{eq:pc-retained-base}
\end{equation}
where the empty intersection means \(\Sigma_h\). Equation
\eqref{eq:pc-P1} proves this codomain. It is the full image whenever the
face is nonempty: start at a point of \(B_{h,A}\), successively lift
through the surjective source bundles at the larger labels in \(A\),
and finally lift to \(\Sigma_k\). At each step
\eqref{eq:pc-P1} supplies the lower-face memberships and
\eqref{eq:pc-P2} preserves the earlier sources. This constructs a
preimage of the chosen base point. The face-respecting trivializations
identify the restriction with the corresponding product bundle. It is
proper because its domain is a closed retained face inside the domain
of the proper source and its target is the displayed closed base face.
The prescribed base and fiber boundaries, and the commuting remaining
collar coordinates, restrict accordingly. A face already fixed in \(A\)
is no longer a boundary hypersurface of the retained intersection; its
interior fibration is omitted from the new boundary-face list. This is
the inherited-corner convention used in ALMP \cite[p.~253]{ALMP}.

\par\medskip\noindent\textbf{The actual fixed-atlas isomorphism maps.}\enspace
In this paragraph write \(\beta\) for \(\beta_M\) when its domain is
\(M\). A labeled fibered-corner isomorphism is a family of diffeomorphisms
\(f_i:\Sigma_i\to\Sigma_i'\), with inverses, preserving the designated
faces and satisfying
\[
 f_i s_{ij}=s_{ij}'f_j|_{H_i^j}.
\]
Its blowdown is
\begin{equation}
 \overline f(\beta_i(x))=\beta_i'(f_i(x)).                  \label{eq:pc-descended-isomorphism}
\end{equation}
The source equation makes this constant on the generating equivalence
classes. The quotient property makes it continuous. Replacing every
\(f_i\) by its inverse gives its continuous inverse. Its local maps lift
to the displayed smooth corner diffeomorphisms, so it is an isomorphism
of the resulting smooth atlases in ABP Definition~2.2. When the chosen
collars satisfy
\[
 f_k c_i^k(h,t)=c_i^{\prime k}(f_k(h),t),
\]
the already proved collar formulas give
\[
 \pi_i'\overline f=(\overline f|_{S_i})\pi_i,
 \qquad \rho_i'\overline f=\rho_i.
\]
Transporting target collars by \(f\) supplies this equality for those
transported choices.

Conversely, let \(g\) be a diffeomorphism of the fixed smooth atlases in
ABP Definition~2.2. That definition requires smooth local lifts in the
resolved cone charts. On the dense interiors their global candidate is
forced to be
\[
 \widetilde g|_{M^\circ}
     =(\beta'|_{M'^{\circ}})^{-1}g\,\beta|_{M^\circ}.
\]
The local smooth lifts agree on overlaps because they agree on their
dense interiors and have Hausdorff targets. They therefore glue to the
smooth fibered-corner lift of Theorem~2.10. The lifts for \(g\) and
\(g^{-1}\) compose to the identity on dense interiors, hence everywhere.
The chart face projections give its source-commuting restrictions. This
proves the specified isomorphism comparison and its inverse. The example
below checks separately what the control equations alone imply for a
fixed radial resolution.

\end{proof}

\begin{example}[The one-label manifold requirement]
\label{ex:pc-cantor-base}
The one-label incidence system with sole object the middle-thirds Cantor
set and no strict arrows satisfies every strict incidence, collar, and
projection equation. Its identity realization has no manifold chart for
its sole stratum.
\end{example}
\sourcecredit{\citet{PCMather1970}, \citet{GrothCote150}. cote~150 scans~39, 65--66; equation~41 on scan~65; Mather Section~7 p.~15 and Section~8 pp.~18--19.}

\begin{proof}
Let \(C\) be the middle-thirds Cantor set. The one-label system has no
strict arrows, no strict triple intersections, and no strict collar or
projection comparisons. Every asserted strict incidence and projection
equation therefore has an empty index set. Its realization by the incidence
quotient is the same space, with the actual comparison map
\begin{equation}
 \beta=\operatorname{id}_C:C\longrightarrow C.                          \label{eq:pc-independent-12-1}
\end{equation}

Here is a direct chart obstruction. Every point of \(C\) has a ternary
expansion using digits \(0\) and \(2\). Finite prescribed digit prefixes
define clopen cylinder subsets of \(C\). Two distinct points have a first
differing digit, and the two corresponding cylinders are disjoint; the gap
between the appropriate construction intervals separates them. Thus every
subset of \(C\) containing two distinct points is disconnected: intersect
that subset with one of these clopen cylinders and its complement. Every
connected subset of \(C\) is a singleton.

No point of \(C\) is isolated. To obtain a different point arbitrarily
close to a specified point, keep an arbitrarily long initial digit prefix
and change a later \(0\) digit to \(2\), or a later \(2\) digit to \(0\).
The distance is positive and bounded by the length of that construction
interval, which tends to zero as the prefix length tends to infinity.

A manifold chart for the sole stratum would be a homeomorphism
\(\psi:U\to V\) from a nonempty relatively open subset of \(C\) to a
nonempty open subset of \(\mathbb R^n\), or of a corner orthant for a
manifold-with-corners chart. For \(n\geq1\), a sufficiently small convex
relative ball in \(V\) has at least two points and is connected. Its
inverse image under the actual inverse map \(\psi^{-1}\) would be a
connected subset of \(C\) with at least two points, contradicting the
proved property. For \(n=0\), the chart neighborhood is a singleton open
in \(C\), contradicting the absence of isolated points. Consequently the
identity comparison \eqref{eq:pc-independent-12-1} cannot be supplied with the required manifold
charts. This proves exactly what the vacuous strict equations fail to
provide in this example, through their underlying identity map and the
chart maps which would be required.
\end{proof}

\begin{example}[A controlled rotation with no lift to the fixed radial resolution]
\label{ex:pc-controlled-rotation}
Identify \(X=C(S^1)\) with \(\mathbb C\), with strata \(X_0=\{0\}\)
and \(X_1=\mathbb C\setminus\{0\}\). Use
\[
 T_0=\{|z|<1\},\qquad \pi_0\equiv0,\qquad\rho_0(z)=|z|^2,
 \qquad T_1=X_1,\quad\pi_1=\operatorname{id},\quad\rho_1=0.
\]
For the controlled-map definition stated in ABP v2 on p.~27, the map
\[
 g(0)=0,\qquad g(ru)=r e^{i\log r}u\quad(r>0,\ u\in S^1)
\]
is a controlled isomorphism. It has no continuous lift through the fixed
standard radial resolution on both source and target,
\[
 \beta:[0,\infty)\times S^1\longrightarrow\mathbb C,
 \qquad\beta(r,u)=ru.
\]
\end{example}
\sourcecredit{\citet[p.~27]{ABPSmoothAtlas}.}

\begin{proof}
The inverse is
\[
 g^{-1}(0)=0,\qquad g^{-1}(ru)=r e^{-i\log r}u.
\]
Both composites are the identity for positive \(r\) and at the vertex.
Both maps are smooth on the punctured plane. They are continuous at the
vertex because \(|g(z)|=|z|=|g^{-1}(z)|\). They preserve the two strata,
each tube, the point projection, and the squared radius. Thus
\[
 g\pi_a=\pi_a g,\qquad\rho_a=\rho_a g
 \quad(a=0,1),
\]
and the same identities hold for the inverse. Replacing \(\rho_0=r^2\)
by \(\rho_0=r\) leaves these equalities valid as well. These are precisely the
stratumwise smoothness and displayed control equations in the indicated
printed definition \cite[p.~27]{ABPSmoothAtlas}; no additional smooth extension
across a resolved boundary has been used in this verification.

For \(r>0\), the blowdown is one-to-one, so any lift is forced to satisfy
\[
 \widetilde g(r,u)=(r,e^{i\log r}u).
\]
Put
\[
 r_n=e^{-2\pi n},\qquad t_n=e^{-(2\pi n+\pi)}.
\]
Both \((r_n,1)\) and \((t_n,1)\) tend to the same point \((0,1)\),
whereas their forced images tend respectively to \((0,1)\) and
\((0,-1)\). Continuity into the Hausdorff resolved target would require
the same limit. This proves the obstruction to every continuous lift.

ABP Definition~2.2 requires resolved smooth local lifts when defining a
map between fixed smooth atlases; this example fails that requirement.
The concrete conclusion concerns the fixed resolutions displayed here.
It does not assert an obstruction after changing the target atlas. For
example, transport the standard atlas \(\mathcal A\) by \(g\), using
charts \(\varphi\circ g^{-1}\), and call the resulting atlas
\(g_*\mathcal A\). Its transition maps are the original
\(\varphi_2\varphi_1^{-1}\), and \(g\) is a stratified diffeomorphism
from \((X,\mathcal A)\) to \((X,g_*\mathcal A)\). With transported
blowdown \(\beta_g=g\beta\), its lift is the identity map of the
resolved manifold:
\[
 \beta_g\operatorname{id}=g\beta,
 \qquad\beta\operatorname{id}=g^{-1}\beta_g.
\]
These are the exact changed-atlas comparison and its inverse. The control
functions remain the same since \(g\) preserves them, while the identity
between the two fixed atlases has the coordinate transition \(g^{-1}\)
and fails the same boundary-limit test. Thus the additional atlas
information used by Theorem~2.10 is explicit in the comparison.
\end{proof}
\space
\section{Cylinders, specified corners, and the minimal-stratum collage}
\label{sec:bvgh-cylinder-corner-collage}

\subsection{The complete simultaneous-cylinder diagram}
\label{subsec:bvgh-cylinders}

Let \(I\) be a finite poset. A geometric deployment has object spaces
\(\Sigma_i\), incoming faces \(\Sigma_{ij}\subset\Sigma_j\) for
\(i<j\), and source maps \(s_{ij}:\Sigma_{ij}\to\Sigma_i\).
Its composition identities are
\begin{equation}\label{eq:bvgh-deployment}
 \Sigma_{ijk}=s_{jk}^{-1}(\Sigma_{ij})
 =\Sigma_{ik}\cap\Sigma_{jk},\qquad
 s_{ik}=s_{ij}s_{jk}\quad\text{on }\Sigma_{ijk}.
\end{equation}
Incoming faces with incomparable labels are disjoint. Iterated arrow
fiber products give a contravariant diagram on nonempty flags,
\[
 \Sigma:\operatorname{Drap}(I)^{\mathrm{op}}\longrightarrow\mathrm{Top}.
\]
Write \(r_{e,f}:\Sigma_e\to\Sigma_f\) for restriction along
\(\varnothing\ne f\subset e\). Thus
\(r_{f,g}r_{e,f}=r_{e,g}\). One-element flags are included.
The strict nerve realization has its ordinary quotient topology:
\begin{equation}\label{eq:bvgh-realization}
 R(\Sigma)=
 \left(\coprod_{\varnothing\ne e\in\operatorname{Drap}(I)}
       \Sigma_e\times\Delta^e\right)\big/\sim,
 \qquad
 (z,\iota_f^e t)_e\sim(r_{e,f}z,t)_f.
\end{equation}
The same quotient is obtained from the unital nerve: degeneracy
identifications remove repetitions of identity vertices.

For \(a\in e\), put \(e_{\le a}=\{i\in e:i\le a\}\).
An index \((d,e)\) consists of a nonempty flag \(e\) and a subset
\(d\subset e\setminus\{\max e\}\), which may be empty. Write
\[
 A(d,e)=d\cup\{\max e\}=\{a_0<\cdots<a_p\},
 \qquad p=|d|.
\]
The cylinder \(C(d,e)\) is the thick iterated mapping cylinder of
\[
 \Sigma_{e_{\le a_p}}\longrightarrow\cdots
 \longrightarrow\Sigma_{e_{\le a_0}}.
\]
An explicit model has, for every nonempty \(b\subset A(d,e)\), the
block \(\Sigma_{e_{\le\max b}}\times\Delta^b\). Its face on
\(\varnothing\ne b'\subset b\) uses the identity on coefficients
when the maxima agree, and otherwise uses
\(r_{e_{\le\max b},e_{\le\max b'}}\). Equivalently, it is enough
to retain the prefix blocks
\begin{equation}\label{eq:bvgh-cylinder-blocks}
 \Sigma_{e_{\le a_k}}\times\Delta^{g_k},
 \qquad g_k=\{a_0,\ldots,a_k\},\qquad 0\le k\le p.
\end{equation}
Every other block is the indicated face of a prefix block. In this
compressed model a face deleting a final vertex is attached by
restriction of coefficients; a face keeping the final vertex remains
a boundary face. In particular \(C(\varnothing,e)=\Sigma_e\).

The complete transition diagram is generated by the following maps:
\begin{enumerate}
\item For \(d\subset d'\subset e\setminus\{\max e\}\), inclusion
of selected vertices gives \(C(d,e)\to C(d',e)\).
\item For \(f=d\cup\{\max e\}\), restriction of every prefix
coefficient by \(r_{e_{\le a},f_{\le a}}\) gives
\(C(d,e)\to C(f\setminus\{\max f\},f)\).
\item For \(a\in d\), the initial-prefix blocks give
\[
 C(d\cap e_{<a},e_{\le a})\longrightarrow C(d,e).
\]
\end{enumerate}
The relations are those induced by flag inclusions and restriction
functoriality. Each generator is an actual continuous map of the
displayed quotients.

\begin{remark}[The historical indexing]
\label{rem:bvgh-cylinder-native}
The manuscript introduces the chain of simultaneous mapping cylinders
and postpones the natural transition morphisms
\cite[cote~150, scans~42--43, archive sheets~41--42]{GrothCote150}.
The three families above specify those morphisms. The number \(p\)
here counts selected cuts. The parenthetical length notation on scan~43 is not identified with the preceding count of choices; the definition here is \(p=|d|\).
\end{remark}
\sourcecredit{\citet[cote~150, scans~42--43, archive sheets~41--42]{GrothCote150}.}

\begin{proposition}[Complete cylinder realization]
\label{prop:bvgh-cylinder-realization}
The canonical map
\begin{equation}\label{eq:bvgh-cylinder-comparison}
 \Phi:\operatorname*{colim}_{(d,e)}C(d,e)
       \longrightarrow R(\Sigma)
\end{equation}
is a homeomorphism. This assertion uses the ordinary quotient topology
and requires no source-fibrancy or cofibration assumption.
\end{proposition}
\sourcecredit{\citet[cote~150, scans~42--43, archive sheets~41--42]{GrothCote150}.}

\begin{proof}
On the block in \eqref{eq:bvgh-cylinder-blocks}, define
\begin{equation}\label{eq:bvgh-phi}
 (z,t)\longmapsto
 [r_{e_{\le a_k},g_k}z,t]_{g_k}.
\end{equation}
For a face whose maximum is \(a_\ell<a_k\), the coefficient obtained
by first taking that face and then applying this formula equals
\[
 r_{e_{\le a_\ell},g_\ell}
 r_{e_{\le a_k},e_{\le a_\ell}}z
 =r_{e_{\le a_k},g_\ell}z.
\]
Here and below the same calculation applies after further vertex
deletions. Thus the formula respects every internal cylinder relation.
For the first transition family, the realization face map removes the
newly selected vertices and gives precisely the old restriction. For
the second family, both composites restrict to the same selected
prefix. For the third family, the coefficient and simplex are
unchanged. Formula \eqref{eq:bvgh-phi} consequently induces the
continuous map \(\Phi\).

Put \(Q=\operatorname*{colim}C(d,e)\). On a realization block define
\begin{equation}\label{eq:bvgh-psi-block}
 \Sigma_f\times\Delta^f\longrightarrow
 C(f\setminus\{\max f\},f)\longrightarrow Q
\end{equation}
by the inclusion of its top block. We check every realization relation.
If \(g\subset f\) contains \(\max f\), its face is the top block
of \(C(g\setminus\{\max f\},f)\). The first transition identifies
it with the corresponding face of \eqref{eq:bvgh-psi-block}; the
second identifies it with the full cylinder on \(g\), using
\(r_{f,g}\). If \(a=\max g<\max f\), internal final-face
identifications first restrict to \(f_{\le a}\). The third transition
identifies this prefix with its standalone full cylinder. The
equal-maximum case then gives the coefficient
\(r_{f_{\le a},g}r_{f,f_{\le a}}z=r_{f,g}z\).
Therefore \eqref{eq:bvgh-psi-block} induces a continuous map
\(\Psi:R(\Sigma)\to Q\).

The composite \(\Phi\Psi\) is the identity on every realization
block. For the other composite, take a prefix block ending at \(a_k\)
in \(C(d,e)\). If \(a_k<\max e\), the third transition identifies
it with the top block of its standalone selected-prefix cylinder.
The second transition takes that cylinder to the full cylinder on
\(g_k\), with coefficient \(r_{e_{\le a_k},g_k}z\). This is exactly
the representative of \(\Psi\Phi\). For \(a_k=\max e\) the prefix
step is unnecessary. Hence \(\Psi\Phi\) fixes every quotient class.
Both maps were induced by continuous maps on the defining blocks, so
they are continuous inverses.
\end{proof}

\begin{example}[The initial-prefix map]
\label{ex:bvgh-prefix}
For the constant one-point diagram on \(0<1\), let
\(P_0=C(\varnothing,\{0\})\),
\(P_1=C(\varnothing,\{1\})\),
\(P_{01}=C(\varnothing,\{0,1\})\), and
\(J=C(\{0\},\{0,1\})\). The first three spaces are points and
\(J\) is an interval. The first transition identifies \(P_{01}\)
with the final endpoint of \(J\); the second identifies \(P_{01}\)
with \(P_1\). Without the third family these are all nonidentity
relations, and the standalone \(P_0\) remains separate. The quotient
is \(J\amalg P_0\). The third-family map \(P_0\to J\) makes exactly
the missing initial-endpoint identification, giving \(J\).
\end{example}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

The first product-quotient assertion is the compact-interval case of
the quotient-product theorem of Davis and Kirk
\cite[Theorem 6.6(1), p.~114]{GHDavisKirk}.
The second is the product base change of the closed-map criterion
with compact fibers stated by Escard\'o
\cite[Exercise 9.16, pp.~89--90]{GHEscardo}.
We give both proofs in the ordinary topological category used here.

\begin{lemma}[The product quotient facts]
\label{lem:bvgh-product-quotients}
The product of a quotient map with \([0,1]\) is a quotient map.
The product of a closed surjection with compact fibers with an
arbitrary space is also a quotient map.
\end{lemma}
\sourcecredit{\citet[Theorem 6.6(1), p.~114]{GHDavisKirk}; \citet[Exercise 9.16, pp.~89--90]{GHEscardo}.}

\begin{proof}
For the first assertion let \(q:Y\to Z\) be quotient and suppose
\(W=(q\times\operatorname{id})^{-1}(U)\) is open. At \((z,t)\in U\),
choose a lift \(y\) and a compact interval neighborhood \(K\) of
\(t\) whose product with some neighborhood of \(y\) lies in \(W\).
The set
\[
 V_K=\{y'\in Y:\{y'\}\times K\subset W\}
\]
is open by compactness and is saturated because \(W\) is a pullback.
Thus \(q(V_K)\) is open, and
\(q(V_K)\times\operatorname{int}_{[0,1]}K\subset U\) is a
neighborhood of \((z,t)\). Hence \(U\) is open.

For the second assertion let \(h:K\to L\) be closed and surjective
with compact fibers, and let \(Z\) be arbitrary. An open subset of
\(Z\times K\) containing \(\{z\}\times h^{-1}(\ell)\) contains
\(V\times O\) with \(V\) a neighborhood of \(z\) and \(O\)
an open neighborhood of the whole fiber: take a finite product cover
of that compact fiber and intersect the corresponding neighborhoods
of \(z\). Closedness gives an open neighborhood
\(L\setminus h(K\setminus O)\) of \(\ell\) whose inverse image
lies in \(O\). Applying this observation to a saturated open set
proves that \(\operatorname{id}_Z\times h\) is quotient.
\end{proof}

\begin{proposition}[The minimal-label prism]
\label{prop:bvgh-prism}
Let \(i\) be minimal, put \(A=\Sigma_i\), and let \(\Sigma'\)
be the remaining-label flag diagram. Define
\(L_e=\Sigma_{\{i\}\cup e}\) for flags entirely above \(i\), and
\(L_e=\varnothing\) otherwise. The actual restrictions and source
composites give maps
\[
 \alpha:|L|\longrightarrow|\Sigma'|,
 \qquad q:|L|\longrightarrow A.
\]
There is a canonical homeomorphism
\begin{equation}\label{eq:bvgh-minimal-prism}
 |\Sigma|\cong
 |\Sigma'|\mathbin{\coprod}_{|L|\times\{1\}}
 \left((|L|\times[0,1])
       \mathbin{\coprod}_{|L|\times\{0\}}A\right),
\end{equation}
using \(\alpha\) and \(q\) at the indicated ends.
\end{proposition}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

\begin{proof}
Every flag either omits \(i\), is \(\{i\}\), or is
\(\{i\}\cup e\) with \(e\) above \(i\). On a mixed block the map
from the right side is induced by
\begin{equation}\label{eq:bvgh-prism-map}
 (z,u,t)\longmapsto
 \bigl(z,t_i=1-t,(t_a=tu_a)_{a\in e}\bigr),
 \qquad (z,u,t)\in L_e\times\Delta^e\times[0,1].
\end{equation}
At \(t=0\) the realization identifies the coefficient with its
source \(q_e(z)\in A\); at \(t=1\) it attaches by deleting \(i\).
On the remaining faces the formula commutes with the prescribed
coefficient restrictions. By Lemma~\ref{lem:bvgh-product-quotients},
the quotient defining \(|L|\) remains quotient after taking its
product with the interval. Thus these maps give a continuous map on
the cylinder and its pushout.

The scalar map
\(\Delta^e\times[0,1]\to\Delta^{\{i\}\cup e}\) in
\eqref{eq:bvgh-prism-map} is a continuous surjection from a compact
space to a Hausdorff space, hence a closed surjection with compact
fibers. Its product with \(L_e\) is quotient by the same lemma.
For \(t=\sum_{a\in e}t_a>0\), the inverse reads
\(u_a=t_a/t\); at \(t=0\) it has the value \(q_e(z)\).
Before the scalar quotient this assignment is the continuous map
\[
 (z,u,t)\longmapsto[([z,u],t)]
\]
to the right side of \eqref{eq:bvgh-minimal-prism}. It is constant on
every scalar fiber, including the cone fiber at \(t=0\), and hence
is continuous on the entire mixed block. Together with the identity
on the pure blocks and \(A\), it respects all realization relations.
The two assignments are inverse at positive radius, at the cone end,
and at the attaching end. This proves the claimed homeomorphism.
\end{proof}

\begin{corollary}[Recursive geometric recovery]
\label{cor:bvgh-geometric-recovery}
For the finite recursive geometric deployment with its specified
compatible conical collars, the complete cylinder colimit is
homeomorphic to the original space, relative to every retained outer
face and every intersection of such faces.
\end{corollary}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

\begin{proof}
The recursive data identify the result of a minimal cut with
\[
 X=X'\mathbin{\coprod}_{H}C(H\to A),
 \qquad
 C(H\to A)=(H\times[0,1]\amalg A)/((h,0)\sim q(h)).
\]
The attaching copy of \(H\) is the end at \(1\). The induced
deployments on \(X'\) and \(H\) are respectively \(\Sigma'\) and
\(L\) from Proposition~\ref{prop:bvgh-prism}; in particular the link
flag space over \(e\) is \(\Sigma_{\{i\}\cup e}\), with its
given source composite to \(A\).

Induct simultaneously on the number of remaining labels for the
space and all of its retained faces. The smaller comparisons identify
\(|\Sigma'|\), \(|L|\), and their actual attachment and augmentation
maps with \(X'\), \(H\), and the specified maps. Under these
identifications \eqref{eq:bvgh-minimal-prism} is the displayed
construction of \(X\). Formula \eqref{eq:bvgh-prism-map} keeps the
coefficient point unchanged. Its restriction to any retained face is
therefore the same formula for that face, so all the relative
identifications agree, including on multiple intersections.

For simultaneous minimal cuts, disjointness gives the same
construction with the disjoint union of the bases and links. No flag
contains two distinct minimal labels. The empty label poset gives the
empty realization; a single label gives its object space by the
identity. Empty links contribute only their bases, and empty flag
spaces contribute empty blocks. These conventions supply all base
cases. Proposition~\ref{prop:bvgh-cylinder-realization} completes the
comparison from the cylinder colimit.
For an empty selected set, the sole block is \(\Sigma_e\), and its
second-family transition is exactly
\(r_{e,\{\max e\}}:\Sigma_e\to\Sigma_{\max e}\).
\end{proof}

\subsection{Retained collars and specified corners}
\label{subsec:bvgh-corners}

A finite precylindrical structure retains its actual boundary germs and
their transverse collar maps. At a point \(x\), let \(F_x^\circ\)
be the intersection of precisely the boundary germs through \(x\),
with all smaller faces deleted, and let \(k(x)\) count the independent
germs. The transverse-collar datum gives a germ
\begin{equation}\label{eq:bvgh-product-germ}
 \kappa_x:(F_x^\circ,x)\times([0,\infty)^{k(x)},0)
          \xrightarrow{\cong}(X,x).
\end{equation}
Each specified boundary germ is the image of its designated zero
coordinate. A compatible corner atlas retains these identifications
and the specified collar transitions. The regularity of the latter
is part of the criterion below.

\begin{remark}[The formal incidence datum and the original wording]
\label{rem:bvgh-incidence-native}
The manuscript specifies transverse cylinders and Boolean intervals
on scans~28--30, archive sheets~27--29
\cite[cote~150]{GrothCote150}. The overwritten wording there, predecessor or minimum (the page has the word ``minimaux''), is unresolved. We state the formal incidence axiom explicitly. A finite
set \(S\) of specified immediate-predecessor boundary germs at
\(j\) indexes the interval \([i,j]\) by the anti-isomorphism
\begin{equation}\label{eq:bvgh-formal-incidence}
 k\longmapsto S_k=\{s\in S:k\le s\}
 \quad:[i,j]\longrightarrow\mathcal P(S).
\end{equation}
Meets correspond to intersections of the closed pieces. This is the
formal axiom used here; it is not an attributed emendation of the
original wording.
\end{remark}
\sourcecredit{\citet[cote~150]{GrothCote150}.}

\begin{proposition}[The collars retained by recursive cuts]
\label{prop:bvgh-retained-collars}
The finite recursive conical datum with all old and new boundary
collars retained at each stage gives a precylindrical structure on
every resolved piece. Its incoming face intersections are indexed by
admissible flags, with their actual local incidence branches. This
conclusion requires no source-fibrancy hypothesis.
\end{proposition}
\sourcecredit{\citet[cote~150]{GrothCote150}.}

\begin{proof}
The closed increasing family in the recursive input satisfies
\begin{equation}\label{eq:bvgh-closed-family}
 X=\bigcup_{i\in I}X_i,
 \qquad
 X_i\cap X_j=\bigcup_{k\le i,j}X_k.
\end{equation}
It is supplied with transverse old boundary germs. At a minimal
piece \(A\), the chosen strict cone neighborhood is the cone of its
specified map \(H\to A\). At positive radius the cone quotient has
no vertex identifications. In a local cut coordinate, a new collar
and its inverse are therefore
\begin{equation}\label{eq:bvgh-new-cut-collar}
 (h,u)\longmapsto[h,r_0+u],
 \qquad [h,r]\longmapsto(h,r-r_0),
 \qquad r_0>0.
\end{equation}
The coordinate may be chosen locally for a variable cut width; no
uniform positive global width is required.

For a collection \(J\) of old boundary germs, conical transversality
gives the specified product of their collar coordinates with the
restricted cone \(C(H_J\to A_J)\). After the cut this is
\begin{equation}\label{eq:bvgh-retained-cut-product}
 H_J\times[0,\delta)\times[0,\delta)^J.
\end{equation}
The new map changes the first radial coordinate, and the old collars
change their separate coordinates in the last factor. They commute
as actual maps. Their inverse reads those coordinates, and restriction
to any face sets the corresponding coordinates to zero. Thus the new
collar is transverse to every old collar and to each retained closed
piece. Simultaneously minimal pieces have disjoint strict cone
neighborhoods, so their new boundary faces are disjoint. The next
recursive datum retains this whole family. This is precisely the
old-and-new family in the manuscript's formula~(22)
\cite[cote~150, scans~35--36, archive sheets~34--35]{GrothCote150}.
Induction supplies the displayed products at every later stage and
on every resolved base piece.

Here is the incidence verification. If \(\beta\) is minimal and
\(\beta\not\le i\), equation~\eqref{eq:bvgh-closed-family} gives
\(X_\beta\cap X_i=\varnothing\): a lower bound of \(\beta\) and
\(i\) would have to be \(\beta\). Conical transversality identifies
the restriction of \(X_i\) in the strict \(\beta\)-cone with the
cone of its restricted link over \(X_\beta\cap X_i\). Both that
base and its link are empty. The new \(\beta\)-face consequently
does not meet the cut-open \(i\)-piece. For \(\beta\le i\), the
restriction is exactly the given link boundary of that piece.

By induction, the incoming faces from the remaining labels meet in
flags. A point lies on at most one boundary from the first
simultaneous minimal cut, and that boundary's label lies below every
remaining label in its intersection. Adjoining it therefore still
gives a flag. This proves the assertion for all incoming labels.
The intersection of two incoming faces is the face indexed by the
union of their flags when that union is admissible, and is empty
otherwise: these are the actual restricted subsets, with their
induced product collars. Including the full pieces and deleting empty
faces verifies the cover and intersection equations on each resolved
piece. External boundary germs remain as their separate product
coordinates throughout. The Boolean verification is given next.
\end{proof}

\begin{lemma}[Boolean intervals and branch transport]
\label{lem:bvgh-boolean-branches}
For flags \(e\subset d\) ending at the same maximum, the
reverse-inclusion interval \([d,e]\) is a Boolean lattice on
\(|d\setminus e|\) generators. The local incidence branch sets and
their Boolean lattices glue by the permutations induced by the actual
collar transitions.
\end{lemma}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

\begin{proof}
The mutually inverse order isomorphisms are
\begin{equation}\label{eq:bvgh-boolean-maps}
 [d,e]\longrightarrow\mathcal P(d\setminus e),
 \quad f\longmapsto d\setminus f,
 \qquad T\longmapsto d\setminus T.
\end{equation}
Every intermediate subset remains a flag containing \(e\). Moreover
\(f\supset g\) is equivalent to
\(d\setminus f\subset d\setminus g\), which checks the stated
order. In the formal incidence convention
\eqref{eq:bvgh-formal-incidence}, the corresponding equations are
\[
 S_{k\wedge\ell}=S_k\cup S_\ell,
 \qquad X_k\cap X_\ell=X_{k\wedge\ell}.
\]
Intersecting coordinate faces makes exactly the union of their zero
coordinates vanish.

Along an open face with \(k\) independent germs, a product chart
identifies them with \(\{r_1=0\},\ldots,\{r_k=0\}\). A transition
permutes this finite set. The permutation is locally constant. Indeed,
choose on each coordinate hypersurface a nearby point where the other
coordinates are positive. Its image has a unique zero coordinate,
and continuity keeps the other image coordinates positive over a
neighborhood in the base. Intersect these finitely many neighborhoods
to fix the entire permutation. Transition composition gives the
cocycle identity. The branch sets therefore form a finite covering
of the open face, with the induced loop action on each branch fiber.
On face intersections the transition is exactly
\(T\mapsto\sigma(T)\).

The map to orbit indexing is explicitly
\(T\mapsto[T]\). For a transposition of two branches it identifies
their two different singleton subsets, taking the four-element
Boolean lattice to the three-element orbit chain. Keeping the branch
cover and its permutation cocycle retains the two coordinate faces
and their actual interchange.
\end{proof}

\begin{proposition}[The specified-corner criterion]
\label{prop:bvgh-corner-criterion}
Fix TOP, PL, or smooth. A Hausdorff second-countable space with the
specified finite precylindrical structure
\eqref{eq:bvgh-product-germ} has a compatible manifold-with-corners
atlas in that category exactly when every open face base is a
manifold in that category and the specified collar transitions have
that regularity. Its dimension is locally constant. A prescribed
single dimension \(n\) is characterized by
\begin{equation}\label{eq:bvgh-corner-dimension}
 \dim F_x^\circ+k(x)=n\quad\text{for every }x.
\end{equation}
The empty space is included.
\end{proposition}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

\begin{proof}
For sufficiency take a base chart
\(\varphi:V\to O\subset\mathbb R^m\), and restrict the collar
representative as necessary. The corner chart and its inverse are
\begin{equation}\label{eq:bvgh-corner-chart}
 \chi=\kappa_x(\varphi^{-1}\times\operatorname{id}),
 \qquad
 \chi^{-1}=(\varphi\times\operatorname{id})\kappa_x^{-1}.
\end{equation}
The domain is a relative open subset of
\(\mathbb R^m\times[0,\infty)^{k(x)}\). The chart sends each zero
coordinate to its designated face. On an overlap the exact transition
is
\begin{equation}\label{eq:bvgh-corner-transition}
 (\varphi'\times\operatorname{id})
 \kappa_{x'}^{-1}\kappa_x
 (\varphi^{-1}\times\operatorname{id}).
\end{equation}
The stated regularity makes this a homeomorphism, a PL isomorphism,
or a smooth diffeomorphism, with an inverse of the same kind. These
maps give the required atlas. Hausdorffness and second countability
are the separately stated global conditions.

Its local dimension is \(m+k(x)\). On any nonempty chart overlap,
the finitely many boundary coordinate hyperplanes have empty
interior, so there is a point interior to both orthant charts. The
transition there identifies Euclidean open neighborhoods. Their
dimensions agree: the local relative homology group at such a point
is \(\mathbb Z\) in its Euclidean dimension and zero in the other
degrees, as follows by excision to a ball and radial retraction of its
puncture to a sphere. Dimension zero is the isolated-point case.
Thus chart dimensions agree on overlaps and are locally constant.
Equation~\eqref{eq:bvgh-corner-dimension} imposes the stated value.

Conversely, a compatible specified corner chart takes the
\(k(x)\) given boundary germs to the independent coordinate
hyperplanes in
\(\mathbb R^{n-k(x)}\times[0,\infty)^{k(x)}\).
Its restriction to their full intersection, with smaller faces
deleted, and the restriction of its inverse are manifold charts on
\(F_x^\circ\). Their dimension is \(n-k(x)\). The compatible
specified collar charts have the coordinate changes of this atlas,
so those changes have the asserted regularity. This proves necessity
using the actual face-preserving maps. For \(k(x)=0\), the chart is
just the open face chart. The empty output has its empty atlas.
\end{proof}

\begin{example}[The Cantor product]
\label{ex:bvgh-cantor-product}
Let \(K\) be the middle-thirds Cantor set. The closed filtration
\[
 X_0=K\times\{0\}\subset X_1=K\times[0,\infty)
\]
and the identity product collar form a finite precylindrical
structure. Its nontrivial interval is the one-generator Boolean
lattice, and its intersection, collar, and transversality equations
are the displayed product equations. The space is Hausdorff and
second countable.

Two different Cantor points are separated by finite-stage clopen
ternary cylinders, and every such cylinder contains more than one
point. Thus a connected subset of \(K\) is a singleton and no point
is isolated. A connected subset of \(X_1\) projects to a singleton
in \(K\), so lies in \(\{c\}\times[0,\infty)\). Every nonempty
open subset of \(X_1\) contains a product neighborhood whose
\(K\)-factor has at least two points. There is consequently no
nonempty connected open subset of \(X_1\). A corner chart would pull
back the connected relative boxes of an orthant to connected open
neighborhoods, which is impossible. This proves directly that the
specified precylindrical product has no manifold-with-corners atlas.
\end{example}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

\begin{corollary}[Regular resolved product charts]
\label{cor:bvgh-regular-products}
The recursive finite-depth regular locally product conical data,
with manifold bases, resolved link manifolds with corners, and the
specified compatible lifted smooth or PL transitions, satisfy the
corner criterion in that category. The full product criterion also
gives the stated TOP conclusion. All these local conclusions extend
to the stipulated locally finite finite-depth systems, retaining the
Hausdorff and second-countability requirements.
\end{corollary}
\sourcecredit{\citet{AFTLocal}, \citet{GrothCote150}. cote~150 scans~28--30, 35--36, 42--43; AFTv6 Definitions~3.2.21/3.6.1, Theorem~7.3.8, Proposition~7.3.10 and Proposition~8.2.5.}

\begin{proof}
The specified local original and resolved charts are
\begin{equation}\label{eq:bvgh-regular-cone-charts}
 B\times C(L),\qquad
 B\times\widetilde L\times[0,\epsilon),
\end{equation}
where the link resolution \(\widetilde L\to L\) is supplied and
transitions lift in the stated category preserving faces and collars.
Take a base chart in \(\mathbb R^b\) and a link corner chart in
\(\mathbb R^\ell\times[0,\infty)^r\). Their product with the new
radial interval is a chart in
\[
 \mathbb R^b\times\mathbb R^\ell
 \times[0,\infty)^r\times[0,\epsilon).
\]
The coordinate maps and inverses are the products of the given
charts and the radial coordinate. Old faces are the old zero
coordinates; the new face is the last zero coordinate. The open face
bases are products of the base and link open face bases, and the
actual transitions are the specified regular lifted maps. Induction
on depth, starting from the unchanged regular pieces, gives
Proposition~\ref{prop:bvgh-corner-criterion} at every stage.
These regular product charts are the stated data for this sufficient
clause. Proposition~\ref{prop:bvgh-retained-collars} uses the broader
recursive conical datum and its retained transverse collars.

In the locally finite extension, every point has a neighborhood
meeting only finitely many strata, charts, and collar germs. Apply
the finite construction in that neighborhood; finite depth bounds
the number of recursive steps. The specified overlap maps agree,
so the same charts glue. Every individual flag interval is finite,
and its branch permutations glue by the same cocycle. The global
Hausdorff and second-countability conditions are retained explicitly.
\end{proof}

\begin{remark}[A primary smooth construction]
\label{rem:bvgh-aft}
For an \(n\)-dimensional conically smooth stratified space, the full
unzip of Ayala--Francis--Tanaka is a manifold with labeled corners
\cite[Theorem~7.3.8, p.~78 of v6]{AFTLocal}. Its functor is stated on
\(\operatorname{Snglr}\), whose morphisms are conically smooth
stratified open embeddings \cite[Definition~3.2.21, p.~30]{AFTLocal}.
The basic step is the map
\[
 (z,r,\ell)\longmapsto(z,[r,\ell])
 \quad\text{from }\mathbb R^a\times[0,\infty)\times L
 \text{ to }\mathbb R^a\times C(L).
\]
Their product and open-chart restriction statements retain existing
corner factors and glue these maps
\cite[Lemma~7.3.5 and Corollary~7.3.7, pp.~76--78]{AFTLocal}.
Resolving the compact link recursively gives exactly the product
charts in \eqref{eq:bvgh-regular-cone-charts}. This identifies the
local maps in this conically smooth construction with the maps used
in the regular product criterion.
\end{remark}
\sourcecredit{\citet[Theorem~7.3.8, p.~78 of v6]{AFTLocal}.}

\subsection{The conservative category collage}
\label{subsec:bvgh-category-collage}

All categories are taken in one fixed universe. Complete Segal objects
in spaces are used as a model for \(\infty\)-categories. In particular,
colimits in the following statement are colimits in
\(\operatorname{Cat}_\infty\).

\begin{theorem}[Evaluation of the minimal-stratum collage]
\label{thm:bvgh-collage}
Let \(\mathcal C\to N(P)\) be conservative, with \(P\) a finite
poset and \(i\in P\) minimal. Let \(A=\mathcal C_i\) and let
\(\mathcal D=\mathcal C|_{P\setminus\{i\}}\) be the indicated
full subcategories. Set
\begin{equation}\label{eq:bvgh-crossing-category}
 \mathcal M=
 \operatorname{Fun}(\Delta^1,\mathcal C)
 \times_{\mathcal C\times\mathcal C}(A\times\mathcal D),
 \qquad
 q:\mathcal M\to A,\quad p:\mathcal M\to\mathcal D.
\end{equation}
The endpoint functors and the tautological arrow of \(\mathcal M\)
induce an equivalence
\begin{equation}\label{eq:bvgh-collage-evaluation}
 E:\mathcal Q:=
 A\mathbin{\coprod}_{\mathcal M\times\{0\}}
 (\mathcal M\times\Delta^1)
 \mathbin{\coprod}_{\mathcal M\times\{1\}}\mathcal D
 \xrightarrow{\simeq}\mathcal C.
\end{equation}
The equivalence is the actual evaluation functor: it restricts to the
two full inclusions and takes the bridge at
\(m=(q(m)\xrightarrow{f_m}p(m))\) to \(f_m\).
\end{theorem}
\sourcecredit{\citet{BVGHGHN}. arXiv~1501.02161v3, 31October~2020, Definition~3.2, Proposition~3.6, Corollary~3.7, Lemma~3.8, Proposition~5.1, Lemma~5.2, Proposition~7.3, Theorem~7.4, Corollaries~7.5--7.6, pp.~7--9, 16--17, 20--21.}

\newcounter{bvghcollagestep}
\begin{proof}
\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. Structural consequences.}\label{par:bvgh-b1-structure}\quad

Every arrow of \(A\) maps to the identity of \(i\), so conservativity makes it an equivalence. Hence \(A\) is an \(\infty\)-groupoid. For \(d\in\mathcal D\) and \(a\in A\), the mapping space
\(\operatorname{Map}_{\mathcal C}(d,a)\) is empty: its image would lie in the empty mapping space from a label different from \(i\) to the minimal label \(i\). The full subcategories \(A\) and \(\mathcal D\) cover all objects of \(\mathcal C\).

The crossing-arrow category is the stated pullback
\[
\mathcal M=
\operatorname{Fun}(\Delta^1,\mathcal C)
\times_{\mathcal C\times\mathcal C}(A\times\mathcal D).
\]
An object \(m\) is an arrow
\[
f_m:q(m)\longrightarrow p(m)
\]
of \(\mathcal C\), with \(q(m)\in A\), \(p(m)\in\mathcal D\).
A morphism \(u:m\to m'\) supplies a commutative square, including its specified homotopy,
\[
p(u)f_m\simeq f_{m'}q(u),
\]
and higher simplices supply exactly the higher coherences of these squares.

Write \(\mathcal Q\) for the pushout in the statement. The functor to be proved an equivalence is the actual evaluation functor
\[
E:\mathcal Q\longrightarrow\mathcal C,
\]
which is inclusion on \(A\) and \(\mathcal D\) and sends the bridge at \(m\) to \(f_m\).

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. Target evaluation and its actual transport.}\label{par:bvgh-b1-target}\quad

For \(d\in\mathcal D\), the fiber
\[
\mathcal M_d=\mathcal M\times_{\mathcal D}\{d\}
\]
is the full subcategory of \(\mathcal C_{/d}\) consisting of arrows whose sources lie in \(A\). A morphism in this fiber has source arrow in \(A\), hence an equivalence. A morphism in a slice category is an equivalence precisely when its underlying source arrow is an equivalence: compose its inverse with the same slice triangle to obtain the inverse in the slice. Thus \(\mathcal M_d\) is an \(\infty\)-groupoid.

For an arrow \(v:d\to d'\) of \(\mathcal D\) and an object \(m=(a,f:a\to d)\), postcomposition gives
\[
v_!m=(a,vf:a\to d')
\]
and a square \(m\to v_!m\) with source \(\operatorname{id}_a\) and target \(v\). The space of composite choices and their coherences is contractible by the Segal condition on \(\mathcal C\).

This square is \(p\)-cocartesian. To verify the universal property, take an object \(n=(a',g:a'\to e)\) and a target arrow \(w:d'\to e\). A square \(v_!m\to n\) over \(w\) consists of an arrow \(\alpha:a\to a'\) and a coherent equality
\[
g\alpha\simeq w(vf).
\]
A square \(m\to n\) over \(wv\) consists of the same \(\alpha\) and the same equality, with its composite parenthesized as \((wv)f\). The Segal associativity equivalence identifies the entire spaces of such data, including higher simplices. This is exactly the cocartesian mapping-space condition.

Thus \(p:\mathcal M\to\mathcal D\) is a cocartesian fibration with groupoid fibers, hence a left fibration. Its transport keeps the source in \(A\) fixed up to the canonical coherent identification:
\[
q(v_!m)\simeq q(m).
\]
The fiber and transport descriptions have been proved for the actual arrow-category pullback.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. The two-sided bar and its augmentation.}\label{par:bvgh-b1-bar}\quad

For \(a\in A\) and \(d\in\mathcal D\), define a simplicial space \(B_\bullet(a,d)\). Its degree \(n\) consists of the homotopy sum over all chains
\[
m_0\xrightarrow{u_1}m_1\longrightarrow\cdots
\xrightarrow{u_n}m_n
\quad\text{in }\mathcal M
\]
of the spaces
\[
\operatorname{Map}_A(a,qm_0)
\times
\operatorname{Map}_{\mathcal D}(pm_n,d).
\]
The phrase ``homotopy sum over chains'' includes the full space of chains
\((\operatorname{Fun}([n],\mathcal M))^\simeq\) and its equivalences; it is not a sum over a set of isomorphism classes.

Write a point as
\[
(\alpha,\ m_0\to\cdots\to m_n,\ \beta).
\]
The first face removes \(m_0\) and replaces \(\alpha\) by
\(q(u_1)\alpha\). The last face removes \(m_n\) and replaces
\(\beta\) by \(\beta p(u_n)\). An internal face composes its two adjacent arrows in \(\mathcal M\). A degeneracy inserts an identity. The composition coherences of \(\mathcal M\), \(A\), and \(\mathcal D\) supply the simplicial identities. Set
\[
B(a,d)=|B_\bullet(a,d)|
\]
in spaces.

Precomposition in \(A\) and postcomposition in \(\mathcal D\) give this construction its functoriality
\[
B:A^{op}\times\mathcal D\longrightarrow\mathcal S.
\]
There is a canonical augmentation
\[
\varepsilon_{a,d}:B(a,d)\longrightarrow
\operatorname{Map}_{\mathcal C}(a,d).
\]
On a bar chain it is the composition
\[
\beta\,p(u_n)\cdots p(u_1)\,f_{m_0}\,\alpha.
\]
The tautological squares in \(\mathcal M\) also express it as
\(\beta f_{m_n}q(u_n)\cdots q(u_1)\alpha\).
Those same squares and higher simplices prove compatibility with all bar faces and degeneracies. Therefore the augmentation is a natural map of the entire bimodules.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. The full category universal property.}\label{par:bvgh-b1-universal}\quad

We now identify the bar construction with the stated pushout, including its evaluation map.

Given the displayed bimodule \(B\), form a complete Segal category with object spaces those of \(A\) and \(\mathcal D\), pure mapping spaces those of these two full subcategories, crossing mapping spaces \(B(a,d)\), and empty mapping spaces from \(\mathcal D\) to \(A\). Call it \(\mathcal Q_B\).

Here is its explicit Segal description. A string of objects is either wholly in \(A\), wholly in \(\mathcal D\), or has one transition from \(A\) to \(\mathcal D\). A mixed string with its crossing after the \(k\)-th arrow consists of an \(A\)-chain, one point of \(B\) at the two crossing endpoints, and a \(\mathcal D\)-chain. Its faces compose pure arrows, or apply the corresponding precomposition or postcomposition action on \(B\); its degeneracies insert identities. The coherent functor structure of \(B\) makes these operations a simplicial object in spaces. The Segal maps are equivalences by this description of each string. Completeness is inherited from \(A\) and \(\mathcal D\), since a crossing arrow has no reverse arrow and hence is not an equivalence. This constructs the claimed \(\infty\)-category and its two full inclusions.

The actual bridge functor is also explicit. At \(m\), use the bar zero-simplex \((\operatorname{id}_{qm},m,\operatorname{id}_{pm})\). For \(u:m\to m'\), the bar one-simplex with chain \(u\) and identity endpoint coefficients lies in \(B(qm,pm')\). Its two endpoints are postcomposition of the bridge at \(m\) by \(p(u)\) and precomposition of the bridge at \(m'\) by \(q(u)\). All higher chains give the corresponding coherent homotopies. These data assemble to the required functor \(\mathcal M\times\Delta^1\to\mathcal Q_B\), with endpoints \(q\) and \(p\).

For functors \(F_A:A\to\mathcal E\) and
\(F_D:\mathcal D\to\mathcal E\), put
\[
K(a,d)=\operatorname{Map}_{\mathcal E}(F_Aa,F_Dd).
\]
The mixed-string description proves that the space of extensions of \(F_A\) and \(F_D\) to \(\mathcal Q_B\) is
\[
\operatorname{Map}_{\operatorname{Fun}(A^{op}\times\mathcal D,\mathcal S)}
(B,K).
\]
Indeed, an extension assigns a morphism to each crossing point and makes these assignments compatible with the two pure composition actions. Those are exactly the components and all the naturality coherences of the displayed bimodule map. All longer mixed strings are obtained by these actions, and their Segal composition spaces are contractible.

Because realization is a colimit in spaces, mapping from \(B\) into \(K\) gives the totalization of the degreewise mapping spaces. For each fixed chain \(m_0\to\cdots\to m_n\), the corresponding summand is the covariant representable on \(A^{op}\times\mathcal D\) at \((qm_0,pm_n)\):
\[
(a,d)\longmapsto
\operatorname{Map}_A(a,qm_0)
\times
\operatorname{Map}_{\mathcal D}(pm_n,d).
\]
Evaluation at the two identities identifies natural maps from this representable to \(K\) with \(K(qm_0,pm_n)\). The inverse sends a point of \(K(qm_0,pm_n)\) along precomposition by \(\alpha\) and postcomposition by \(\beta\). These constructions are inverse by the naturality and identity laws, including their higher coherent versions.

Consequently the extension space is the totalization whose degree \(n\) has the full product over chains in \(\mathcal M\) of
\[
\operatorname{Map}_{\mathcal E}(F_Aqm_0,F_Dpm_n).
\]
Its degree zero specifies maps
\(\eta_m:F_Aqm\to F_Dpm\).
Its degree one specifies the naturality homotopies
\[
F_Dp(u)\eta_m\simeq\eta_{m'}F_Aq(u).
\]
Its higher degrees specify the coherence for every composable chain, with the faces and degeneracies just described. This is the space of natural transformations
\[
\operatorname{Map}_{\operatorname{Fun}(\mathcal M,\mathcal E)}
(F_Aq,F_Dp).
\]
Equivalently, it is the fiber of
\(\operatorname{Fun}(\mathcal M\times\Delta^1,\mathcal E)^\simeq\)
over the two endpoint functors. In the complete Segal description this equivalence follows by subdividing each chain prism into its ordered mixed strings; the Segal maps identify its composition choices with the same coherent naturality data.

Allowing \(F_A\) and \(F_D\) to vary, we therefore obtain the full mapping-space identity
\[
\operatorname{Fun}(\mathcal Q_B,\mathcal E)^\simeq
\simeq
\operatorname{Fun}(A,\mathcal E)^\simeq
\times_{\operatorname{Fun}(\mathcal M,\mathcal E)^\simeq}
\operatorname{Fun}(\mathcal M\times\Delta^1,\mathcal E)^\simeq
\times_{\operatorname{Fun}(\mathcal M,\mathcal E)^\simeq}
\operatorname{Fun}(\mathcal D,\mathcal E)^\simeq.
\]
The endpoint maps here are exactly precomposition with \(q\) and \(p\), and evaluation at \(0\) and \(1\). This is the defining universal property of the pushout \(\mathcal Q\) in \eqref{eq:bvgh-collage-evaluation}.

Thus \(\mathcal Q_B\simeq\mathcal Q\), with its pure inclusions and its bridge at \(m\) represented by the bar zero-simplex
\[
(\operatorname{id}_{qm},m,\operatorname{id}_{pm}).
\]
Under this identification, the augmentation \(\varepsilon\) and the pure inclusions give exactly the evaluation comparison \(E\). The construction identifies that actual morphism, rather than only producing an abstract category with the same objects.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. The comma-category realization.}\label{par:bvgh-b1-comma}\quad

For fixed \(d\), let
\[
\mathcal T_d=
\mathcal M\times_{\mathcal D}\mathcal D_{/d}.
\]
An object is a pair \((m,\beta:pm\to d)\); a morphism is an arrow \(u:m\to m'\) and its coherent triangle
\(\beta\simeq\beta'p(u)\).
Define
\[
L_a:\mathcal T_d\longrightarrow\mathcal S,
\qquad
L_a(m,\beta)=\operatorname{Map}_A(a,qm).
\]

A chain of \(\mathcal T_d\) is determined by a chain \(m_0\to\cdots\to m_n\) in \(\mathcal M\) and a final arrow \(\beta:pm_n\to d\), with a contractible space of compatible earlier triangles. This follows directly from the slice composition law, or from its defining right fibration over \(\mathcal D\). The simplicial replacement for the colimit of \(L_a\) is therefore exactly \(B_\bullet(a,d)\): its coefficient is \(L_a(m_0,\beta_0)\), and its face formulas are precisely those of paragraph~\ref{par:bvgh-b1-bar}. Hence
\[
B(a,d)\simeq\operatorname*{colim}_{\mathcal T_d}L_a.
\]
This also follows directly from the universal property: mapping its realization to a space gives the totalization of compatible maps \(L_a(m,\beta)\to Z\), which is the space of coherent cocones.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. Transport to the target fiber.}\label{par:bvgh-b1-reduction}\quad

There is an inclusion
\[
j:\mathcal M_d\longrightarrow\mathcal T_d,
\qquad
m\longmapsto(m,\operatorname{id}_d).
\]
By the proved left-fibration structure, define
\[
T:\mathcal T_d\longrightarrow\mathcal M_d,
\qquad
T(m,\beta)=\beta_!m.
\]
The cocartesian square supplies a natural arrow
\[
(m,\beta)\longrightarrow jT(m,\beta)
\]
in \(\mathcal T_d\). On the fiber, \(Tj\simeq\operatorname{id}\).

This functor has an explicit arrow formula. For a morphism \(u:(m,\beta)\to(m',\beta')\), the arrow \(T(u)\) has source \(q(u)\), target \(\operatorname{id}_d\), and triangle
\[
\beta f_m
\simeq\beta'p(u)f_m
\simeq\beta'f_{m'}q(u).
\]
These are the comma triangle and tautological arrow square. Their higher coherences give functoriality. The unit square has source identity and target \(\beta\).

The universal mapping property proved in paragraph~\ref{par:bvgh-b1-target} identifies maps from this cocartesian endpoint to any fiber object with maps from \((m,\beta)\) to that fiber object in the comma category. Thus \(T\) is left adjoint to \(j\), with the displayed unit.

More concretely for the present colimit, postcomposition keeps the source in \(A\) fixed, so this unit induces an equivalence
\[
L_a(m,\beta)\xrightarrow{\simeq}L_a(jT(m,\beta)).
\]
The maps on colimits induced by \(j\) and \(T\) are inverse: one composite is the identity from \(Tj\simeq\operatorname{id}\), and the other is homotopic to the identity by the displayed unit and this equivalence of coefficient diagrams. Therefore
\[
B(a,d)\simeq
\operatorname*{colim}_{m\in\mathcal M_d}
\operatorname{Map}_A(a,qm).
\]
This establishes the required reduction on the actual diagrams and their coefficient maps.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. Evaluation on the crossing mapping space.}\label{par:bvgh-b1-evaluation}\quad

The category \(\mathcal M_d\) is a groupoid. Consequently the last colimit is the space of pairs
\[
(m,\alpha:a\to qm),
\]
with all their equivalences and higher homotopies. Equivalently, it is the homotopy fiber
\[
\{a\}\times_A\mathcal M_d
\]
of its source map.

The actual evaluation on that space is
\[
(m,\alpha)\longmapsto f_m\alpha
\in\operatorname{Map}_{\mathcal C}(a,d).
\]
Its inverse sends \(f:a\to d\) to the crossing object \(m_f=(a,f,d)\) with the identity path at \(a\).

The evaluation followed by this inverse is coherently equivalent to the identity on pairs. For a pair \(m=(b,u:b\to d)\), \(\alpha:a\to b\), the square
\[
\begin{array}{ccc}
a&\xrightarrow{u\alpha}&d\\
\alpha\downarrow&&\downarrow\operatorname{id}_d\\
b&\xrightarrow{u}&d
\end{array}
\]
is an equivalence in \(\mathcal M_d\), because \(\alpha\) is an equivalence in \(A\). It identifies \((m_f,\operatorname{id}_a)\) with \((m,\alpha)\). The inverse composite on the mapping space is the identity by the unit law. Composition in the arrow category gives all the coherence of these identifications. Thus
\[
\varepsilon_{a,d}:B(a,d)
\xrightarrow{\simeq}
\operatorname{Map}_{\mathcal C}(a,d)
\]
is an equivalence for every \(a,d\).

One can see both stages of this inverse directly on a bar zero-simplex
\((\alpha,m,\beta)\). The arrow \(m\to\beta_!m\) gives a bar one-simplex connecting it to
\((\alpha,\beta_!m,\operatorname{id}_d)\).
The preceding source-equivalence square then connects it to
\((\operatorname{id}_a,m_{\beta f_m\alpha},\operatorname{id}_d)\).
The natural transformations in paragraphs~\ref{par:bvgh-b1-reduction}--\ref{par:bvgh-b1-evaluation} supply the compatible homotopies on all higher bar simplices. This identifies the augmentation used in paragraph~\ref{par:bvgh-b1-bar} with the equivalence just proved.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. The actual comparison on all mapping spaces.}\label{par:bvgh-b1-comparison}\quad

Under the pushout identification of paragraph~\ref{par:bvgh-b1-universal}, the evaluation functor \(E\) acts as follows:

\[
\begin{array}{c|c}
\text{object pair}&\text{map on mapping spaces}\\ \hline
(a,a')\in A^2&
\operatorname{Map}_A(a,a')\longrightarrow
\operatorname{Map}_{\mathcal C}(a,a')\\
(d,d')\in\mathcal D^2&
\operatorname{Map}_{\mathcal D}(d,d')\longrightarrow
\operatorname{Map}_{\mathcal C}(d,d')\\
(a,d)\in A\times\mathcal D&
B(a,d)\xrightarrow{\varepsilon_{a,d}}
\operatorname{Map}_{\mathcal C}(a,d)\\
(d,a)\in\mathcal D\times A&
\varnothing\longrightarrow\varnothing .
\end{array}
\]
The first two arrows are equivalences because the subcategories are full. The third is the explicit equivalence proved in the three preceding paragraphs. The fourth is the identity on the empty space. Hence \(E\) is fully faithful.

Every object of \(\mathcal C\) lies in \(A\) or in \(\mathcal D\), and the evaluation functor includes both. It is essentially surjective. The fully faithful and essentially surjective criterion for \(\infty\)-categories therefore proves
\[
A\mathbin{\coprod}_{\mathcal M\times\{0\}}
(\mathcal M\times\Delta^1)
\mathbin{\coprod}_{\mathcal M\times\{1\}}\mathcal D
\xrightarrow[\simeq]{E}\mathcal C.
\]
All constructions are natural in the original conservative category and its chosen minimal label.

\par\medskip\refstepcounter{bvghcollagestep}
\noindent\textbf{\thebvghcollagestep. Empty pieces and empty fibers.}\label{par:bvgh-b1-empty}\quad

If \(A\) is empty, then \(\mathcal M\) is empty and the pushout is \(\mathcal D=\mathcal C\).
If \(\mathcal D\) is empty, the same reasoning gives \(A=\mathcal C\).

If \(\mathcal M\) is empty while both pure pieces may be nonempty, all crossing mapping spaces of \(\mathcal C\) are empty by the definition of \(\mathcal M\). The reverse mapping spaces are already empty by minimality. Thus \(\mathcal C\) is the coproduct \(A\amalg\mathcal D\), and the displayed pushout is exactly that coproduct. Empty individual fibers of \(p\) give empty bar and crossing mapping spaces by the same fiber reduction.

No nonemptiness, geometric realization model, source fibration, or collar datum was added to the category statement.

\end{proof}

\begin{remark}[The mapping-simplex and end comparisons]
\label{rem:bvgh-ghn}
The proved left fibration \(p:\mathcal M\to\mathcal D\) has
classifying functor \(F(d)=\mathcal M_d\). In the notation of
Gepner--Haugseng--Nikolaus, the component of its oplax-colimit
comparison at \(\alpha:b\to b'\) takes
\(m\in\mathcal M_b\), \(\gamma:b'\to d\) to
\((\gamma\alpha)_!m\). Its compatibility maps are the
postcomposition squares proved above
\cite[Theorem~7.4, p.~21 of v3]{BVGHGHN}.
For a simplex \(\sigma:[n]\to\mathcal D\), take a fibrant marked
presentation of \(F\sigma\). Its mapping simplex maps to
\(\sigma^*\mathcal M\) by the same transport; their
Proposition~3.6 and Corollary~3.7 identify its marked coCartesian
equivalence \cite[pp.~8--9]{BVGHGHN}.
The natural-transformation totalization used in
paragraph~\ref{par:bvgh-b1-universal} is the concrete bar form of
their end formula \cite[Proposition~5.1, p.~16]{BVGHGHN}.
The proof above calculates this universal property and the induced
evaluation on every crossing mapping space. The covariant
coCartesian terminology in the selected version is \emph{oplax};
its contravariant Cartesian comparison is called \emph{lax}
\cite[Corollary~7.6, p.~21]{BVGHGHN}.
\end{remark}
\sourcecredit{\citet[Theorem~7.4, p.~21 of v3]{BVGHGHN}.}

\space
\section{Incidence resolutions, orbifold exits, and coarse moduli}
\label{bv:i:section}

\subsection{The geometric data and their recursive maps}

We work with Hausdorff, second-countable, locally compact metrizable
spaces, locally finite smooth strata, finite depth, compact recursively
stratified links, and smooth compatible conical tube charts.  A tube at
\(S_i\) has a retraction \(\pi_i\), a nonnegative radius \(\rho_i\),
and \(\rho_i^{-1}(0)=S_i\).  The pairs \((\pi_i,\rho_i)\) are proper
on closed sublevel restrictions and are stratumwise submersions away
from zero.  On the specified overlaps, for \(i<j\), their control
identities are
\[
 \pi_i\pi_j=\pi_i,\qquad \rho_i\pi_j=\rho_i.
\]
Smooth compatibility means compatibility of the actual conical charts
and their radial resolutions.  The maps of charts used below are open
restrictions and smooth stratified isomorphisms for this atlas.  On an
orbifold we use a proper \emph{\'etale} smooth groupoid and the pullback
of a single such system; a base identification includes its isotropy
identification.  Finite isotropy may act ineffectively and may permute
branches.

The resolution foundation in this scope is the construction of
Albin, Leichtnam, Mazzeo, and Piazza
\cite[Definitions 2--3, pp.~251--252; Propositions 2.3 and 2.5,
pp.~253--257]{ALMP}, with collective hypersurfaces as in
\cite[Theorem 6.3 and the subsequent qualification, pp.~48--49]{AlbinHodge}.
The smooth-atlas formulation and its maps are described in
\cite[Definition 2.2, Theorem 2.10, and Theorem 2.13,
pp.~15--16, 24--28]{ABPSmoothAtlas}.
The conically smooth unzip and its regular-neighborhood maps are
constructed in \cite[Theorem 7.3.8, Proposition 7.3.10, and
Proposition 8.2.5, pp.~78--79 and 85]{AFTLocal}.
For a blowdown \(\beta\), the retained hypersurface of an open singular
stratum \(Y\) is
\begin{equation}\label{bv:i:face-closure}
 H_Y=\overline{\beta^{-1}(Y)}.
\end{equation}
It is this closure, with its boundary fibrations, that is used throughout.
For example, after resolving the origin and the axes in \(\mathbb C^2\),
the closure of the face over one punctured axis meets the face over the
origin only in the corresponding normal directions.  The whole inverse
image of the closure of that axis also contains every direction over the
origin.  Indeed, the local blowdown is \((r,u)\mapsto ru\), with
\(u\in S^3\).  Over the axis \(q_2=0\), the first closure meets
the new face in \(u_2=0\), whereas
\((r,u)=(0,2^{-1/2}(1,1))\) belongs to the second inverse image
and does not belong to that closure.  The later axis blow-ups leave
this direction unchanged.  This proves the asserted difference of
the actual subsets.

We use the ordinary deployment comparison in the following previously
established scope.  A finite deployment has objects \(\Sigma_i\),
closed incoming faces \(\Sigma_{ij}\subset\Sigma_j\), proper locally
trivial conically smooth source bundles
\(s_{ij}:\Sigma_{ij}\to\Sigma_i\), the exact subset and projection
identities below, commuting product collars, and collars compatible
with all source maps.  Cutting a minimal piece \(A\) must identify the
space with \(W\cup_H C(H\to A)\); both the complement and the retained
link must have deployments of this same class on fewer labels,
including all earlier outer faces.  That theorem identifies the
complete-Segal localization of the deployment with the ordinary exit
category.  This is the comparison theorem used here; the present proof
verifies its geometric hypotheses and then descends the resulting maps.

\begin{proposition}[Controlled faces and every flag]\label{bv:i:controlled-flags}
For a finite incidence system in the smooth Thom--Mather setting just
specified, cut lower strata before higher strata and retain every
boundary.  Write \(\Sigma_i\) for its cut-open pieces and
\(\Sigma_{ij}\subset\Sigma_j\) for the incoming face at \(i<j\).
The source is the retained link-bundle projection.  Then
\begin{equation}\label{bv:i:control}
 \Sigma_{ijk}=s_{jk}^{-1}(\Sigma_{ij})
       =\Sigma_{ik}\cap\Sigma_{jk},\qquad
 s_{ik}=s_{ij}s_{jk}\quad\text{on }\Sigma_{ijk}.
\end{equation}
Incoming faces with incomparable labels are disjoint.  For
\(d=(i_0<\cdots<i_n)\), its flag space is
\[
 \Sigma_d=\bigcap_{a<n}\Sigma_{i_ai_n},
\]
and agrees by the explicit map in the proof with the iterated arrow
fiber product.  Its nonfinal face maps are inclusions, and its final
face map is the restricted source projection.  The source bundles,
commuting collars, retained outer faces, and minimal-stratum cone maps
satisfy the full recursive deployment hypothesis.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}
Choose positive smooth cutting radii \(\epsilon_i\) on the bases,
small enough on a locally finite cover to lie in the chosen controlled
charts.  Closed-sublevel properness and compact links give compact
retained fibers.  On a face belonging to the tube of \(j\), the source
is \(\pi_j\).  For \(x\in\Sigma_{jk}\), membership of
\(s_{jk}(x)\) in the incoming face from \(i\) is exactly
\[
 \rho_i(\pi_jx)=\epsilon_i(\pi_i\pi_jx).
\]
The two control identities make this equivalent to
\(\rho_i(x)=\epsilon_i(\pi_ix)\).  This proves the first equality
of subsets in \eqref{bv:i:control}; the second map equality is
\(\pi_i\pi_jx=\pi_ix\).  Restriction to previously created faces
preserves each equality.  There is thus no loss of a radial condition
when the control system is converted into the incidence system.

The resolution is constructed successively in the conical products
\(B\times C(L)\): replace the cone apex by \(B\times L\) and keep
the nonnegative radial coordinate.  Resolve the compact link in turn.
In a resolved corner the coordinates consist of base coordinates,
resolved link coordinates, and one nonnegative radial coordinate for
each member of a flag.  The source maps forget the prescribed link
and radial coordinates.  The resolution foundation cited above gives
these products globally with their retained boundary fibrations.  Its
local calculation also shows that after an earlier common lower
incidence has been cut, closures belonging to incomparable incoming
labels are disjoint.  A surviving corner records exactly a comparable
flag.  For a nonnormal space the appropriate disjoint components form
one collective face, so the original incidence label is retained.

Here are the collar choices needed for the recursive hypothesis.
At the deepest corners choose product collar fields, constant in all
other collar coordinates.  Extend them across each incident face while
holding them fixed on smaller old product collars.  Tangency to the
other faces, unit derivative in the chosen defining radius, and the
prescribed image under a source projection are affine conditions on
a lifting field.  Product charts provide local solutions.  A
partition of unity on the relevant face, pulled back constantly in
old collar coordinates, patches those solutions without altering
the already prescribed fields.  Outside the smaller collars use
ordinary smooth cutoffs.  Shrink the domains so that overlapping
collar domains lie inside the prescribed product regions.  Their
flows then commute wherever both flows are used, and project to the
already fixed flows on the bases.  Induction over the finite face
system gives the required relative collar system.

In a finite quotient chart the affine lifting conditions are invariant
under the stabilizer, so averaging preserves them and the fields
already fixed on a product collar.  Permuted incomparable faces are
disjoint: choose on a representative and transport.  Equivalently use
orbifold partitions of unity and the invariant affine bundles of
lifting fields on the proper \emph{\'etale} groupoid.  Pull this one
system back to every atlas level.  The resulting fields agree under
the actual chart identifications, so the collar flow identities
hold on all overlaps, with ineffective isotropy still present.

For \(n\ge1\), define a map to the space of consecutive arrows by
\begin{equation}\label{bv:i:flag-map}
 x\longmapsto(a_0,\ldots,a_{n-1}),\qquad
 a_j=s_{i_{j+1}i_n}(x)\ (0\le j\le n-2),\quad a_{n-1}=x.
\end{equation}
The equations \eqref{bv:i:control} put \(a_j\) in
\(\Sigma_{i_ji_{j+1}}\) and identify its target with the source of
the next arrow.  Conversely, a composable string is recovered from
its final arrow by these equations.  Projection to that arrow is
the continuous inverse of \eqref{bv:i:flag-map}, also in smooth
charts and after base change.  When \(n=1\) this is the identity;
when \(n=0\) the flag space is the object space.  Forgetting a
nonfinal index removes one intersection condition.  Forgetting the
final index applies \(s_{i_{n-1}i_n}\).  Every simplicial identity
follows from the same equality of composites in
\eqref{bv:i:control}.

Each source is locally \(B\times\widetilde L\to B\), where
\(\widetilde L\) is a closed piece of a compact recursively
resolved link.  This proves local triviality and compactness of
the fiber.  Properness follows by covering a compact subset of
the base with finitely many relatively compact bundle charts;
its inverse image is closed in a finite union of compact products.
Restrictions to flag faces have the same form.  After a manifold
base change the orbifold source is exactly this ordinary bundle,
which proves representability as well.

At a minimal stratum \(A\), let \(H\) be the retained radius level
and let \(W\) be the complement of its open sublevel.  The fixed
controlled cone trivialization supplies the actual map
\begin{equation}\label{bv:i:cone-map}
 C(H\to A)\longrightarrow X,\qquad
 [h,t]\longmapsto
 \bigl(\pi(h),t\epsilon(\pi(h)),\text{direction }h\bigr),
 \qquad 0\le t\le1.
\end{equation}
At zero it collapses precisely each source fiber; at one it is
the attaching inclusion into \(W\).  The cone chart gives its
continuous inverse away from the apex and its cone extension at
the apex.  Proper compact sublevels allow the radial flow used
in this fixed trivialization to be continued without escape.
Thus the glued map
\[
 W\cup_H C(H\to A)\longrightarrow X
\]
is a homeomorphism in the controlled charts and globally.  The
complement has the remaining-label deployment.  The link has
pieces \(\Sigma_{ij}\) and flag spaces
\(\Sigma_{i,j_0,\ldots,j_n}\), with all maps restricted from
\eqref{bv:i:control}.  Both have fewer labels; all previous outer
faces and their collars remain in these products.  This verifies
every recursive hypothesis of the ordinary comparison.
\end{proof}

The construction on a locally finite incidence system is obtained
on open conical charts meeting finitely many strata and their open
intersections.  The explicit cone and flag maps restrict to these
charts.  The exit descent lemma proved below glues their comparisons.
This is the chartwise locally finite extension of the finite result.

\subsection{Stable graphs and the geometric orbifold deployment}

Fix \(2g-2+n>0\). All marked legs are labeled. A stable graph
\(\Gamma\) is connected, has a nonnegative genus \(g(v)\) at each
vertex, satisfies
\[
 2g(v)-2+n(v)>0,\qquad
 g=\sum_v g(v)+b_1(\Gamma),
\]
and has \(n\) labeled legs. Retain the incidence category whose
morphisms are a specified set of contracted edges followed by an
isomorphism to the target graph. Graph isomorphisms are morphisms;
they are not replaced by equalities of isomorphism classes.

Contraction of a loop increases its vertex genus by \(1\).
Contraction of an edge between distinct vertices adds their genera
and joins the remaining incident half-edges. Both operations
preserve stability and total genus: for a nonloop the new
stability expression is the sum of the old two, and for a loop
it is unchanged. Moreover
\[
 \sum_v\bigl(3g(v)-3+n(v)\bigr)=3g-3+n-|E(\Gamma)|\ge0.
\]
Thus \(|E(\Gamma)|\le3g-3+n\), so there are finitely many graph
isomorphism classes and finitely many specified contractions
between fixed representatives. Composition contracts the union
of the edge sets, using the intermediate isomorphism to identify
the second set. Associativity follows from equality of these
identified unions and associativity of the graph isomorphisms.

\begin{proposition}\label{bv:i:graph-strata}
The orbifold stratum of curves with graph \(\Gamma\) is
\[
 \mathcal S_\Gamma
   \simeq
 \left[
   \prod_{v\in V(\Gamma)}
        \mathcal M_{g(v),n(v)}
     \bigm/\operatorname{Aut}(\Gamma)
 \right].
\]
The factors on the right are themselves moduli orbifolds, so
their curve automorphisms are retained. These equivalences send
node smoothings to the specified graph contractions.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}
First label every component, half-edge and marked leg by its
place in the fixed graph. Normalize a curve at its nodes.
The resulting components are smooth marked curves of the
types \((g(v),n(v))\); each node gives the two half-edge
markings that are to be paired. Conversely, glue the marked
sections belonging to each pair of half-edges. Locally over a
parameter space \(T\), this gluing has ring
\[
 \{(f(x),h(y))\in\mathcal O_T\{x\}\oplus\mathcal O_T\{y\}
          :f(0)=h(0)\}
       \cong\mathcal O_T\{x,y\}/(xy).
\]
This formula commutes with base change. Replacing the two
branches of each such node by separate marked sections is
its inverse construction. Away from the nodes both operations
are the identity. Thus normalization and gluing are inverse
functors on these labeled families and on their isomorphisms.

Removing the auxiliary component and half-edge labels amounts
exactly to the action of \(\operatorname{Aut}(\Gamma)\).
An isomorphism of the resulting curves induces its graph
isomorphism and the compatible component isomorphisms;
conversely these data glue uniquely. Taking the action quotient
therefore gives the stated equivalence of orbifolds, including
all stabilizers.

In the local node equation \(xy=q_e\), the node remains precisely
when \(q_e=0\). Passing to \(q_e\ne0\) removes that node and joins
its branches. On the dual graph this is the specified contraction
of \(e\), with the loop and nonloop genus rules just checked.
Smoothing several nodes performs these local operations in
disjoint node charts and contracts exactly their set of edges.
The composition rule is therefore the actual composition of
these geometric incidences.
\end{proof}

\paragraph{Known deformation input and its exact local maps.}
The universal deformation chart of a stable curve is a smooth
complex chart with finite automorphism group and independent
node parameters \(q_e\); its boundary is the normal-crossing
divisor \(\prod_e q_e=0\). The locus where every node parameter
vanishes is the universal deformation of the normalized marked
curve. These are the named primary conclusions of
\cite[Theorem 9.13 and its following chart discussion,
pp.~61--62]{LooijengaTsinghua}; for a smooth component, the
corresponding input is Theorem 8.11 and Corollary 8.12, p.~47.
The notes omit the proof of the universal-deformation theorem.
We use this known theorem, with its full stated chart and
automorphism data.

The real oriented blow-up of the boundary replaces
\[
 q_e=r_e\theta_e,\qquad r_e\in[0,\infty),\quad\theta_e\in S^1.
\]
On overlapping node charts, a branch-preserving change of
coordinates has
\(q'_e=u_e(q,b)q_{\sigma(e)}\), where every \(u_e\) is a
nonvanishing holomorphic function and \(\sigma\) is the
permutation of the branches. Its lift is the actual map
\[
 r'_e=|u_e|r_{\sigma(e)},\qquad
 \theta'_e=\frac{u_e}{|u_e|}\theta_{\sigma(e)},
\]
together with the original tangential coordinate change.
These formulas are smooth on the blown-up chart and satisfy
the cocycle identities because they lift the same coordinate
changes and agree on the dense positive-radius locus.
They include the finite automorphism actions.
This is the oriented blow-up used in
\cite[Proposition 9.16, p.~65]{LooijengaTsinghua}.

Next blow up the corner faces in increasing dimension, retaining
the lift of every old face. In the nonnegative normal coordinates
of a face with vanishing set \(S\), the local map is
\[
 (\rho,(u_i)_{i\in S})\longmapsto(r_i)_{i\in S}
       =(\rho u_i)_{i\in S},\qquad
 \rho\ge0,\quad u_i\ge0,\quad\sum_{i\in S}u_i=1.
\]
Other coordinates are unchanged. This is the real blow-up of
that corner. Its inverse off the face is
\(\rho=\sum_{i\in S}r_i\), \(u_i=r_i/\rho\).
Two boundary faces with incomparable vanishing sets intersect
along their union vanishing set; that deeper face is blown up
first. On its new direction simplex, the strict transforms
of the incomparable faces are disjoint, since a direction
cannot have support in both of their disjoint allowed
complements. Repeating the argument after each blow-up proves
that the faces of the resulting resolution meet exactly along
nested chains of incidence labels. Their product collar
coordinates are the successive \(\rho\)'s.
The formula is invariant under branch permutations, so it
descends in the finite orbifold charts.
The incidence indexing here belongs to each cut-open piece:
\(\Sigma_{ij}\) is the face of \(\Sigma_j\) associated with the
strict incidence \(i<j\).  A hypersurface of a single ambient
resolution is indexed by its open singular stratum, with collective
components retained.  Pulling that hypersurface to the indicated
piece is the incidence face.  This specifies the exact dictionary
between the two face descriptions.

\begin{proposition}\label{bv:i:orbifold-resolution}
The resulting stable-curve resolution, with its retained
incidence labels and compatible radial collars, has the full
iterated boundary-fibration deployment. Its source maps are
representable proper smooth locally trivial bundles, with
compact manifold-with-corners fibers. The subset identities,
projection identities, flag faces and recursive cone
presentations are those used by the ordinary exit comparison.
They are compatible with the orbifold atlas maps.
\end{proposition}
\sourcecredit{\citet[pp.~48--49]{AlbinHodge}; \citet[Propositions 2.3 and 2.5, pp.~253--257]{ALMP}; \citet[Theorems 2.10 and 2.13, pp.~24--28]{ABPSmoothAtlas}.}

\begin{proof}
The smooth iterated-fibration resolution theorem, in its
object and isomorphism scope, supplies the global boundary
fibrations and their compatible radial collars. For the compact
case the precise primary input is Albin's Theorem 6.3 and the
collective-hypersurface qualification immediately following it
\cite[pp.~48--49]{AlbinHodge}, together with
\cite[Propositions 2.3 and 2.5, pp.~253--257]{ALMP};
the finite-depth smooth-atlas formulation is
\cite[Theorems 2.10 and 2.13, pp.~24--28]{ABPSmoothAtlas}.
We use the object construction with the full
iterated-boundary-fibration data and their compatible radial collars.
The smooth lifts used for atlas descent are the lifts of the actual
smooth-atlas isomorphisms and their open restrictions.  Their local
formulas were displayed above; their uniqueness follows from the
dense positive-radius locus.  The control equations by themselves
are not the criterion for a map to lift smoothly to a fixed radial
resolution.  Proposition~\ref{bv:i:controlled-flags} checks the
source maps, all retained faces, and the relative collar conditions
in the required scope.

Here is the identification of its data in the present charts.
A closed face labeled by a lower stratum is the resolved
link of that stratum in the indicated higher piece.
Its source projection forgets the normal direction and keeps
the point of the resolved lower piece. In a product chart over
an open set \(B\) of that lower piece it is
\[
 B\times\widetilde L\longrightarrow B.
\]
The fiber \(\widetilde L\) is the compact recursive resolution
of the normal link. A boundary of the fiber records an
intermediate incidence; a boundary pulled back from \(B\)
records an earlier lower incidence. The explicit normal
coordinates above distinguish these two sets of faces.
In a branch-labeled atlas chart, labels \(i<j<k\) give
the actual equalities
\[
 \Sigma_{ijk}
   =s_{jk}^{-1}(\Sigma_{ij})
   =\Sigma_{ik}\cap\Sigma_{jk},\qquad
 s_{ik}=s_{ij}s_{jk}\quad\hbox{on }\Sigma_{ijk}.
\]
The map from this common subset to the arrow fiber product
is \(z\mapsto(z,s_{jk}(z))\); its inverse is the first
projection. The source projection forgets exactly the
corresponding normal coordinates, so both composites are
the same coordinate projection. Iteration gives the flag
spaces and all higher face maps, with their source variance.
After atlas descent these equalities become the specified
identifications with the orbifold fiber products. Their
objects include the graph isomorphism at an intermediate
vertex; transporting by that isomorphism gives the same
strictly composable chart representative. Thus no graph
isomorphism is discarded when forming a global flag.

The construction extends from manifold charts to orbifold
charts with their finite groups. At each step use the
normal bundle and its sphere or corner blow-up, which are
functorial under the actual chart isomorphisms. Metrics,
connections and tubular germs may be chosen invariant under
a finite stabilizer by averaging before the blow-up.
For the compatible collars, use the inductive construction
of the cited iterated-fibration theorem. On a smaller old
product collar, extend the next collar field constantly in
the old collar coordinates, and require its projection
to be the already chosen field on the base. These are linear
conditions on a lifting field. The affine space of such
lifts is preserved by the stabilizer. A partition of unity
pulled back from the relevant face, constant in the old
collar coordinates there, patches local lifts. Averaging
these lifts over the stabilizer preserves their projection,
normal derivative and constant-extension conditions.
Outside the smaller old collar one uses ordinary cutoffs;
this does not change commutation on the retained common
product collar. The resulting collar flow commutes with
the old flows and with the source projections. Induction
over the finite depth constructs the required invariant
system. Permuted faces of equal depth are disjoint; choose
the system on one representative and transport it to its
orbit. The source and overlap identifications are preserved
at every step.

Equivalently, this is the usual resolution construction on
the proper étale groupoid, with the same fixed control data
pulled back along its two local-diffeomorphism maps. Its
cocycle identities hold because the local blow-up maps
are functorial and the pulled-back collar fields are the
same fields on overlaps. Thus the charts glue to the
stated orbifold resolution, including ineffective groups.

In a quotient chart the source map has the form
\([H/G]\to[A/G]\) induced by a \(G\)-equivariant bundle
\(H\to A\). Its base change along \(A\to[A/G]\) is exactly
\(H\to A\). Hence it is representable. Explicitly, a
stabilizer at \(h\) is a subgroup of the stabilizer at its
image, since an element fixing \(h\) fixes its image.
The fibers of \(H\to A\) are the compact resolved links
identified above. The map is proper even when \(A\) is
noncompact: a compact set in \(A\) admits a finite shrinking
of bundle charts with compact closed pieces, and its
inverse image is a closed subset of the finite union of
their products with the compact fiber. Properness and
local triviality descend under these atlas base changes.

The cut of a minimal stratum is locally
\[
 B\times C(L),\qquad
 (b,[r,\ell])\longleftrightarrow
          (b,r,\ell)\quad(r>0).
\]
The boundary-fibration theorem glues these models by their
fixed collars. It therefore gives the specified attachment
\(W\cup_H C(H\to A)\), with \(H\to A\) the source bundle.
Previously created faces are retained, and their restrictions
to the link are exactly their inverse images from the base,
as verified by the coordinate projections. Cutting again
uses fewer incidence labels and the same description.
This proves the entire recursive hypothesis and its
compatibility with atlas pullback.
\end{proof}

\begin{proposition}[The outgoing normal link]\label{bv:i:normal-link}
At a curve with \(r\ge1\) nodes, the unresolved outgoing normal
link is the coordinate-stratified sphere \(S^{2r-1}\).  The map
from its recursively resolved link to this sphere is the composite
of the retained blowdowns with
\begin{equation}\label{bv:i:spherical-blowdown}
 (u,\theta)\longmapsto
 \frac{(u_1\theta_1,\ldots,u_r\theta_r)}
      {(\sum_e u_e^2)^{1/2}},\qquad
 u_e\ge0,\quad\sum_e u_e=1,\quad\theta_e\in S^1.
\end{equation}
For \(r=1\) this is the circle link.  At \(r=0\) there is no
outgoing normal link and no normal boundary face.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}
The independent node coordinates identify the normal space with
\(\mathbb C^r\).  A small positive norm level is its sphere.
Writing \(q_e=a_e\theta_e\) and dividing \((a_e)\) by
\(\sum_e a_e\) gives \(u\) on the positive radial-direction
simplex.  The inverse normalization is precisely
\eqref{bv:i:spherical-blowdown}.  The denominator never vanishes.
At a zero coordinate the corresponding angular variable is collapsed,
which is the equivalence relation in the original complex coordinate.
The further corner blow-ups have their explicit blowdown
\((\rho,u)\mapsto(\rho u_e)\); composing them gives the stated
map on every retained face and flag.  Their formulas commute with
branch permutations and with the lifted chart changes above.
For one branch the radial-direction simplex is a point.  For zero
branches the normal vector space is zero and its unit sphere is empty.
\end{proof}

\begin{proposition}[Coarse realization and conical refinement]
\label{bv:i:coarse-refinement}
Finite orbit quotients of the explicit cylinder realization recover
the coarse topological space by a canonical homeomorphism.
Refining the finite quotient charts of the stable-curve orbifold by
exact stabilizer and by boundary incidences gives manifold strata,
compact conical links, and smooth compatible radial resolutions.
These refined coarse charts, and their ordinary deployments, satisfy
the ordinary exit comparison.  The refinement-to-graph map is the
identity on the coarse topological space with its forgetful map on
stratum labels.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}

For a finite group \(G\) and any equivariant diagram of
topological spaces \(D\), the canonical map
\[
 \operatorname*{colim}_a(D_a/G)
       \longrightarrow
       \bigl(\operatorname*{colim}_a D_a\bigr)/G
\]
is a homeomorphism. Indeed maps from either side to a space
\(T\) are precisely the compatible continuous \(G\)-invariant
maps \(D_a\to T\). This equality of the quotient universal
properties supplies continuous inverse maps; it is not
merely a set-theoretic bijection.
For an orbifold atlas the same argument uses its two
groupoid-arrow maps in the coequalizer. Thus the equivariant
cylinder homeomorphisms descend to the coarse orbit space
and glue to its actual coarse topological realization.

For the ordinary exit comparison on a refined coarse space,
one can check the geometric input directly in finite
quotient charts. Here is that check. At a point with
stabilizer \(K\), choose a small invariant chart disjoint
from the translates by elements outside \(K\). A finite
holomorphic action is linearized by the averaging coordinate
map used in Proposition~\ref{bv:i:genus-four}.
The linearization can retain the normal-crossing branches:
for a branch fixed by a subgroup, average a local defining
function with the inverse of its derivative character.
The resulting defining function has the same nonzero normal
derivative and differs from the old one by a nonvanishing
unit. Transport it along the orbit of the branch.
Average coordinates tangential to the deepest branch
intersection and combine them with these normal coordinates.
The derivative is invertible, so this is an equivariant
analytic chart carrying the divisor to its linear coordinate
hyperplanes.

In the resulting finite representation \(V\), refine by
the exact stabilizer and by the zero-coordinate pattern.
Before taking the finite quotient, each such piece is an
open subset of
\[
 V^{K'}\cap\bigcap_{e\in S}\{q_e=0\}
\]
with the fixed subspaces for larger stabilizers and the
additional zero-coordinate hyperplanes removed.
It is a manifold. The quotient by the residual normalizer
acts freely on that exact-isotropy piece, so its quotient
is again a manifold.

At a point \(v\), let \(L\) be the intersection of all
these linear subspaces that contain \(v\).
The finitely many subspaces not containing \(v\) can be
excluded by shrinking. Every remaining subspace contains
\(L\). An invariant inner product gives a normal complement
\(W\), and a small neighborhood of \(v\) in the quotient
is, with its refined strata,
\[
 B_L\times\bigl(B_W/K_v\bigr)
       \cong
 B_L\times C_{<\epsilon}\bigl(S(W)/K_v\bigr).
\]
The group \(K_v\) fixes \(L\) pointwise.
The homeomorphism is the actual radial decomposition
\(w\mapsto(\|w\|,[w/\|w\|])\), with its cone extension.
The link is compact and has the same finite
fixed-subspace/coordinate-subspace description in smaller
dimension. Induction proves a finite-depth conical
stratification with manifold strata and compact links.

These chart identifications also carry the required
smooth conical transitions. An equivariant coordinate
change preserving a normal subspace has, in a normal
coordinate \(w\), a normal component
\[
 F_\perp(u,w)=A(u)w+O(\|w\|^2).
\]
Substitute \(w=\rho\omega\). Division by \(\rho\), followed
by radial normalization, extends smoothly to \(\rho=0\)
with normal direction \(A(u)\omega/\|A(u)\omega\|\).
The normal derivative is invertible. This is the lifted
transition on its spherical blow-up. Apply the same
argument to the finitely many retained subspaces, closing
the collection under intersections, in increasing dimension.
For two incomparable subspaces \(A,B\), their common
subspace \(C=A\cap B\) is blown up first. Their strict
transforms on its new normal sphere meet in the unit
vectors of \((A/C)\cap(B/C)=0\), and hence do not meet.
This verifies the nested-face assertion for this linear
arrangement as well as for the earlier coordinate
arrangement. The same local product calculation shows
that the remaining centers are smooth submanifolds
meeting the old faces cleanly. Induction therefore proves
compatibility at every corner. The inverse coordinate change gives
the inverse lift. This verifies the conically smooth
atlas rather than merely the underlying cone homeomorphisms.

The known smooth resolution theorem therefore applies
to this refined coarse stratification, with its proper
compact-link fibrations and retained collars. Its ordinary
exit comparison follows by the already proved recursive
theorem. The map from the refined stratification to the
boundary-graph stratification is the identity on the
coarse topological space and the indicated forgetful map
on labels. The explicit genus-four calculation proves
that the graph-only interior piece at \([C]\) is not a
manifold; it identifies the precise source hypothesis
that this identity coarsening loses.

\end{proof}

\begin{example}[Four marked points]\label{bv:i:four-points}
The full deployment of \(\overline{\mathcal M}_{0,4}\) consists
of a cut-open pair of pants, three point bases, and three incoming
boundary circles.  Each source is the map to its point base and
each target is the boundary inclusion.  Its cylinder realization
maps homeomorphically to \(\mathbb P^1\cong S^2\).
\end{example}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}

For \(\overline{\mathcal M}_{0,4}\), the cross-ratio coordinate
gives \(\mathbb P^1\) with boundary \(\{0,1,\infty\}\).
All automorphisms are trivial: a component of a stable
four-pointed rational curve has at least three distinguished
points, and an automorphism of \(\mathbb P^1\) fixing three
points is the identity. With the leg labels retained,
the components cannot be exchanged.
Remove three disjoint small open disks about the boundary
points. The remaining closed surface is a pair of pants
\(W\), and its three boundary circles are the arrow spaces
to the corresponding point bases \(A_1,A_2,A_3\).
The cylinder realization is
\[
 W\ \cup_{\coprod_j S^1}\
         \coprod_{j=1}^3 C(S^1\to A_j).
\]
Each cone is a closed disk. The radial maps into the three
deleted disks agree with the boundary identifications;
together with the identity on \(W\) they give a continuous
bijection from this compact realization to \(\mathbb P^1\).
The target is Hausdorff, so the map is a homeomorphism,
and the realization is \(S^2\).

\end{proof}

\begin{proposition}[Empty pieces and regrading]\label{bv:i:regrading}
Deleting empty labels, retaining disconnected pieces as disjoint
unions, or regrouping incomparable labels under a strictly increasing
grading preserves the full nerve, the cylinder realization, and
the complete-Segal category through the canonical regrouping maps.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}
Deleting an empty label deletes only empty summands from
the object, arrow and flag spaces. Retaining disconnected
strata means retaining their actual disjoint unions.
A strictly increasing grading may assign the same grade
to incomparable pieces: regroup the disjoint union of
their object spaces and the unchanged arrow spaces by
that grade. The regrouping maps are homeomorphisms on
every nerve degree, commute with source, target and
composition, and hence induce the same cylinder
realization and complete-Segal category. The specified
incidences remain present throughout this regrouping.
\end{proof}

\subsection{Exit categories under an orbifold atlas}

An atlas in this subsection is a surjective representable local
diffeomorphism \(U\to\mathcal X\) from a second-countable manifold.
The orbifold \(\mathcal X\) has a finite conical stratification;
the atlas and all of its iterated fiber products carry the pulled-back
stratification. Local chart changes preserve this stratification.
Write
\[
 U_n=\underbrace{U\times_{\mathcal X}\cdots\times_{\mathcal X}U}
                  _{n+1\ {\rm factors}}.
\]
Fiber products here are the actual atlas fiber products, including
the isomorphisms in the orbifold. They are not fiber products of
coarse orbit spaces.

\begin{lemma}\label{bv:i:etale-descent}
Let \(p:V\to U\) be a surjective stratification-preserving local
diffeomorphism, with the pulled-back stratification on \(V\), where
\(U\) is conically stratified. For its augmented \v Cech nerve
\(V_\bullet\to U\), the augmentation induces an equivalence
\[
 \operatorname*{colim}_{[n]\in\Delta^{\rm op}}
      \operatorname{Exit}(V_n)
       \longrightarrow \operatorname{Exit}(U)
\]
in \(\operatorname{Cat}_\infty\).
\end{lemma}
\sourcecredit{\citet[Theorem A.7.1, statement p.~1436 and proof p.~1443]{LurieHA}.}

\begin{proof}
Let \(\mathcal O\) be the poset of open subsets of \(U\) on which
\(p\) admits a stratification-preserving section. It covers \(U\),
and it is closed under taking open subsets and finite nonempty
intersections. For every \(u\in U\), the subposet of its members
containing \(u\) is nonempty and cofiltered: intersection supplies
a common lower bound for every finite collection. Its nerve is
therefore weakly contractible.

For any \(O\in\mathcal O\), choose a section \(s:O\to V|_O\).
On the augmented \v Cech nerve over \(O\), insertion of \(s\)
as the first coordinate gives the maps
\[
 O\longrightarrow V|_O,\qquad
 (v_0,\ldots,v_n)\longmapsto
       (s(p(v_0)),v_0,\ldots,v_n).
\]
These maps satisfy the extra-degeneracy identities: deleting the
inserted coordinate is the identity, and deleting or repeating
another coordinate commutes with insertion. Every displayed map
preserves strata. Applying the exit functor therefore gives a
split augmented simplicial infinity-category. Its augmentation
is a colimit: after mapping to any infinity-category \(D\), the
same extra-degeneracy identities contract the augmented
cosimplicial mapping-space diagram to
\(\operatorname{Map}(\operatorname{Exit}(O),D)\).
This is precisely the mapping-space characterization of a
colimit.

Use the same index poset \(\mathcal O\) for the open diagram
\(O\mapsto V_n|_O\) at each \(n\). Its membership category at
\((v_0,\ldots,v_n)\) is \(\mathcal O_{p(v_0)}\), so it too has
weakly contractible nerve. Lurie's exit-path
Seifert--van Kampen theorem
\cite[Theorem A.7.1, statement p.~1436 and proof p.~1443]{LurieHA} applies to both this
diagram and the open diagram in \(U\). Consequently, commuting
the two colimits gives
\[
\begin{split}
 \operatorname*{colim}_{n\in\Delta^{\rm op}}
       \operatorname{Exit}(V_n)
 &\simeq
 \operatorname*{colim}_{n\in\Delta^{\rm op}}
 \operatorname*{colim}_{O\in\mathcal O}
       \operatorname{Exit}(V_n|_O)\\
 &\simeq
 \operatorname*{colim}_{O\in\mathcal O}
 \operatorname*{colim}_{n\in\Delta^{\rm op}}
       \operatorname{Exit}(V_n|_O)\\
 &\simeq
 \operatorname*{colim}_{O\in\mathcal O}
       \operatorname{Exit}(O)
 \simeq \operatorname{Exit}(U).
\end{split}
\]
Every comparison in this chain is induced by restriction and
the original augmentation. Thus the equivalence is the stated
augmentation, independent of the local sections used to prove it.
\end{proof}

\begin{proposition}\label{bv:i:atlas}
The infinity-category
\[
 \operatorname{Exit}_{\rm orb}(\mathcal X)
   :=\operatorname*{colim}_{n\in\Delta^{\rm op}}
          \operatorname{Exit}(U_n)
\]
is independent of the chosen stratified atlas, with the comparison
maps given by common atlas fiber products. On a finite quotient
chart it is
\[
 \operatorname{Exit}_{\rm orb}([U/G])
       \simeq\operatorname{Exit}(U)\mathbin{//}G,
\]
where the right hand side is the colimit of the action of \(G\)
on \(\operatorname{Exit}(U)\) in infinity-categories.
Ineffective stabilizers are retained.
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}
For atlases \(U\to\mathcal X\) and \(V\to\mathcal X\), form the
bisimplicial manifold
\[
 W_{m,n}=U_m\times_{\mathcal X}V_n.
\]
For fixed \(m\), its \(n\)-direction is the \v Cech nerve of the
surjective local diffeomorphism
\(U_m\times_{\mathcal X}V\to U_m\).
Lemma~\ref{bv:i:etale-descent} identifies its colimit of exit
categories with \(\operatorname{Exit}(U_m)\).
For fixed \(n\), the other direction identifies its colimit with
\(\operatorname{Exit}(V_n)\).
The interchange equivalence for colimits therefore gives the
two natural equivalences
\[
 \operatorname*{colim}_m\operatorname{Exit}(U_m)
 \ \longleftarrow\
 \operatorname*{colim}_{m,n}\operatorname{Exit}(W_{m,n})
 \ \longrightarrow\
 \operatorname*{colim}_n\operatorname{Exit}(V_n).
\]
They are induced by the two projections. For three atlases the
same argument uses the triple fiber products; all parenthesizations
are the colimit of the same three-index diagram. This supplies
the compatibility of the comparisons and their higher coherences.

For \([U/G]\), the atlas nerve is the action bar construction
\(U_n=U\times G^n\). The face maps multiply adjacent group elements
and apply the end action to \(U\); the degeneracies insert the
identity. Exit categories preserve these disjoint unions of
copies of \(U\). The resulting simplicial diagram is exactly
the bar diagram for the stated categorical homotopy orbit.
For the one-point chart with trivial action, this gives
\(\operatorname{Exit}_{\rm orb}([*/G])=BG\).
The coarse map \([*/G]\to *\) induces the actual functor
\(BG\to *\), whose map on fundamental groups is
\(G\to1\). For \(G\ne1\) it is not an equivalence. This
calculation proves precisely why the atlas fiber products must
retain the stabilizer isomorphisms.
\end{proof}

\paragraph{The full chain groupoids.}
For the finite-depth orbifold deployment, retain every isomorphism
of every object and arrow chart. In degree \(k\), its chain groupoid
has objects
\[
 x_0\xrightarrow{a_1}x_1\longrightarrow\cdots
           \xrightarrow{a_k}x_k
\]
and morphisms the systems \((h_0,\ldots,h_k)\) of isomorphisms
satisfying \(h_i a_i=a_i' h_{i-1}\).
Take its classifying space in each degree. These groupoids include
identity arrows and the isomorphisms within each stratum.

\begin{proposition}\label{bv:i:chain-nerve}
For the full orbifold deployment with representable proper
locally trivial source bundles, this chain-groupoid construction
is a complete Segal object in spaces. For a one-object groupoid
\(G\), its degree-\(k\) groupoid is
\(G^k\mathbin{//}G^{k+1}\), and it represents \(BG\).
\end{proposition}
\sourcecredit{\citet{LurieHA}, \citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}, \citet{LooijengaTsinghua}. ALMP pp.~251--257; Albin pp.~47--49; ABPv2 pp.~15--18, 24--28; AFTv6 pp.~30, 39--40, 75--80, 84--85; HA A.7.1/A.9.4; Looijenga pp.~44--47, 61--62, 64--65.}

\begin{proof}
Here is the complete-Segal verification in the present geometric
setting. The strict source maps are representable proper locally
trivial bundles. After an atlas base change their source maps
are ordinary locally trivial bundles; on the paracompact
manifold charts they are Hurewicz fibrations. Thus the strict
string fiber products compute the derived string fiber products,
as in Proposition~\ref{bv:i:controlled-flags}. The extra isomorphisms
at intermediate vertices give the groupoid model of those derived
products. Concretely, an object of the groupoid fiber product of
two arrow groupoids consists of two arrows and an isomorphism
from the first target to the second source. Transporting the
second arrow along this isomorphism makes the arrows strictly
composable. Choosing strict composability gives an inverse
functor up to the displayed vertex isomorphisms; a different
transport is uniquely related by that same vertex isomorphism.
This description iterates along every string. On atlas spaces
the ordinary bundle lifting property supplies the homotopies
for continuous families, so passing to classifying spaces
preserves these homotopy fiber products. These are exactly the
Segal equivalences.

The number of contracted edges strictly decreases along every
strict incidence arrow. Such an arrow cannot be an equivalence:
its image in the finite poset of graph strata has no inverse.
The equivalence part is therefore the groupoid of arrows that
are already isomorphisms within a stratum. Evaluation at the
source is an equivalence from its arrow groupoid to its object
groupoid. Its inverse assigns the identity arrow. On an
isomorphism \(a:x\to y\), the pair
\((1_x,a)\) is the natural isomorphism from the identity arrow
at \(x\) to \(a\). This is continuous in every chart and proves
the two functors inverse up to natural isomorphism.
The degeneracy from degree zero to the equivalence part is
consequently an equivalence. This is the completeness condition.
A Reedy fibrant replacement retains these derived Segal and
completeness properties.

In particular, for a one-object groupoid \(G\), the degree-\(k\)
chain groupoid is
\[
 G^k\mathbin{//}G^{k+1},
 \qquad
 (h_0,\ldots,h_k)\cdot(g_1,\ldots,g_k)
  =(h_1g_1h_0^{-1},\ldots,h_kg_kh_{k-1}^{-1}).
\]
The functor \(e_0:G^k\mathbin{//}G^{k+1}\to BG\)
sends a vertex-isomorphism tuple to \(h_0\).  For any two strings
and any \(h_0\), the equations determine exactly one tuple by
\[
 h_j=g'_j h_{j-1}g_j^{-1}.
\]
Thus it is fully faithful and essentially surjective.  Its section
\(j_k\) takes the identity string and diagonal tuples.  Put
\(p_j=g_j\cdots g_1\), with \(p_0=1\).  The tuple
\((p_0,\ldots,p_k)\) is a natural isomorphism
\(j_ke_0\Rightarrow\operatorname{id}\); naturality is the
identity \(h_jp_j=p'_jh_0\).  The sections \(j_k\) commute
strictly with all face and degeneracy functors.  Consequently
they give a levelwise equivalence from the constant simplicial
space \(BG\) to the full chain nerve, proving its asserted
complete-Segal identification, including all simplicial coherence.
\end{proof}

\paragraph{The deployment comparison and its maps.}
\begin{proposition}\label{bv:i:exit-comparison}
The full resolved stable-curve deployment of
Proposition~\ref{bv:i:orbifold-resolution} has the
natural comparison
\[
 \widehat{N\boldsymbol\Sigma}\simeq
   \operatorname{Exit}_{\rm orb}
       (\overline{\mathcal M}_{g,n}).
\]
Its groupoid completion is the orbifold homotopy type.
For an actual free finite stratified cover, the atlas comparison
is the ordinary exit comparison on the quotient.
\end{proposition}
\sourcecredit{\citet[Corollary A.9.4, pp.~1457--1458]{LurieHA}.}

\begin{proof}
Use the global iterated-boundary-fibration and radial-collar data
on the resolved orbifold and pull these data back to atlas
charts. The ordinary recursive comparison applied after
Proposition~\ref{bv:i:controlled-flags} then gives on each chart \(U_n\) an
equivalence
\[
 \theta_n:\mathcal D(U_n)\longrightarrow
                       \operatorname{Exit}(U_n).
\]
Its source functor at a cut is the link-bundle projection;
its target functor is the positive collar inclusion.
The comparison is constructed from their directed-cylinder
pushout and from the actual collar homotopies. It is not the
map that collapses every boundary point of a resolved object
to a lower stratum. Atlas pullbacks preserve the bundles,
the collar coordinates and those homotopies, so the
\(\theta_n\) form the same simplicial diagram as the atlas.
Open restrictions use the corresponding variable-width collars;
their source faces are the actual base changes of the original
bundle faces. Pulling back the single chosen system before
restricting supplies the compatible maps at all simplicial
levels.

The classifying spaces of the full chain groupoids are the
atlas descent of these string spaces, retaining exactly the
vertex isomorphisms displayed above. Taking their
complete-Segal localization is the colimit of the diagram
\(\mathcal D(U_n)\) in infinity-categories: mapping it to a
complete Segal category is the compatible system of maps on
the atlas diagrams, with the vertex isomorphisms giving its
descent identifications. Consequently the colimit of the
specific \(\theta_n\) gives
\[
 \widehat{N\boldsymbol\Sigma}
    \ \xrightarrow{\ \simeq\ }\
       \operatorname{Exit}_{\rm orb}(\mathcal X).
\]
This proves the orbifold comparison with the same source and
target functors as the ordinary recursive comparison.

For the stable-curve orbifold, every atlas level is a
second-countable manifold with a finite local normal-crossing
stratification. It is paracompact and locally contractible,
and in particular locally of singular shape; the graph
stratification has finite depth. The actual inclusion
\[
 \operatorname{Sing}^{I}(U_n)\hookrightarrow
                      \operatorname{Sing}(U_n)
\]
is therefore a weak homotopy equivalence by
\cite[Corollary A.9.4, pp.~1457--1458]{LurieHA}.
Groupoid completion is left adjoint to the inclusion of spaces
in infinity-categories and hence preserves colimits. The
preceding comparison thus induces
\[
 \bigl(\widehat{N\boldsymbol\Sigma}\bigr)^{\rm gpd}
   \simeq
 \operatorname*{colim}_{n\in\Delta^{\rm op}}
                  \operatorname{Sing}(U_n),
\]
which is the orbifold homotopy type defined by its atlas nerve.

An actual free finite level cover is handled by its actual
covering map. When \(Y\to X=Y/G\) is a free, stratified finite
cover, its \v Cech nerve is \(Y\times G^\bullet\).
Lemma~\ref{bv:i:etale-descent} therefore identifies
\(\operatorname{Exit}(Y)\mathbin{//}G\) with
\(\operatorname{Exit}(X)\). On \(Y\) itself the ordinary
deployment theorem applies directly. No assertion that an
arbitrary level structure is free along every boundary stratum
is used here.
\end{proof}

\subsection{An explicit interior coarse-moduli obstruction}

\begin{proposition}\label{bv:i:genus-four}
Let \(C\) be the smooth projective curve with affine equation
\[
 y^2=x(x-1)(x-3)(x-7)(x-12)(x-20)(x-31)(x-45)(x-64).
\]
Then \(C\) has genus \(4\), and its automorphism group is generated by
\(\iota(x,y)=(x,-y)\). The analytic germ of the coarse moduli space
\(\mathcal M_4\) at \([C]\) is
\[
 \bigl(\mathbb C^7\times
          (\mathbb C^2/\{\pm1\}),0\bigr).
\]
Its integral local homology contains \(\mathbb Z/2\) in degree \(16\)
and \(\mathbb Z\) in degree \(18\), and vanishes in the other degrees.
Consequently this point has no neighborhood homeomorphic to an
open subset of a topological manifold with boundary, including a
manifold with corners. Every modification supported on the
Deligne--Mumford boundary restricts to the identity on this germ.
\end{proposition}
\sourcecredit{\citet[Section 53.12, characteristic-zero formula and Lemma 53.12.2]{StacksCurveRH}; \citet[pp.~46--47]{LooijengaTsinghua}; \citet[Remark 53.4.3]{StacksCurveDuality}; \citet[Lemma 53.5.2]{StacksCurveRR}; \citet[Example 2.42, p.~144]{HatcherAT}.}

\begin{proof}
The map \(x:C\to\mathbb P^1\) has degree \(2\) and ten simple
branch points,
\[
 B=\{\infty,0,1,3,7,12,20,31,45,64\}.
\]
At a finite branch point \(a\), the parameter \(t\) may be chosen
with \(x=a+t^2\) and \(y=t\,u(t)\), where \(u(0)\ne0\).
At infinity, \(x=t^{-2}\) and \(y=t^{-9}v(t)\), where \(v(0)\ne0\).
These charts prove smoothness and simple branching. The
Riemann--Hurwitz formula \cite[Section 53.12, characteristic-zero formula and Lemma 53.12.2]{StacksCurveRH} gives
\(2g(C)-2=2(-2)+10=6\), hence \(g(C)=4\).

First we prove that every automorphism of \(C\) descends through
\(x\). More generally, two degree-two maps \(f_1,f_2:C\to\mathbb P^1\)
on a curve of genus at least \(2\) differ by a projective automorphism.
The map \((f_1,f_2)\) is finite onto its integral image
\(D\subset\mathbb P^1\times\mathbb P^1\). Its degree divides both
projection degrees \(2\), so it is \(1\) or \(2\). In degree \(2\),
the projections of \(D\) both have degree \(1\); \(D\) is the graph
of an automorphism of \(\mathbb P^1\), giving the assertion.
In degree \(1\), \(C\) is the normalization of a curve of bidegree
\((2,2)\). The exact sequence
\[
 0\longrightarrow\mathcal O(-2,-2)
 \longrightarrow\mathcal O
 \longrightarrow\mathcal O_D\longrightarrow0
\]
and \(\chi(\mathcal O_{\mathbb P^1}(a))=a+1\) give
\(\chi(\mathcal O_D)=1-(-1)(-1)=0\).
Normalization has a finite-length cokernel
\(\mathcal O_D\hookrightarrow\nu_*\mathcal O_C\), so
\(\chi(\mathcal O_C)\ge0\), contradicting \(g(C)\ge2\).
Apply the resulting assertion to \(x\) and \(x\circ f\), for
\(f\in\operatorname{Aut}(C)\). Thus
\[
 x\circ f=\overline f\circ x,\qquad
 \overline f\in\operatorname{PGL}_2(\mathbb C),\qquad
 \overline f(B)=B.
\]

We now determine the branch-set stabilizer by ten rational
calculations. List the points in cyclic order on
\(\mathbb P^1(\mathbb R)\) as
\[
 (b_0,\ldots,b_9)=(0,1,3,7,12,20,31,45,64,\infty).
\]
For homogeneous representatives of four points, put
\[
 [a,b;c,d]=
 \frac{\det(a,c)\det(b,d)}{\det(a,d)\det(b,c)},\qquad
 q_i=[b_i,b_{i+1};b_{i+2},b_{i+3}],
\]
where the subscripts are taken modulo \(10\). Direct substitution
gives
\[
 (q_0,\ldots,q_9)=
 \left(
 \frac97,\frac{27}{22},\frac{117}{85},\frac{247}{192},
 \frac{475}{363},\frac{75}{56},\frac{33}{19},
 \frac{64}{45},\frac{64}{63},3
 \right).
\]
All ten numbers are distinct. A complex projective transformation
carrying \(B\) to itself is real: it agrees with the unique real
projective transformation carrying any three chosen real points
to their three real images. It therefore acts on the real
projective circle either by a cyclic permutation
\(i\mapsto i+k\) of these ten cyclically ordered points or by
\(i\mapsto k-i\).

Projective invariance of the cross-ratio gives \(q_i=q_{i+k}\) in
the first case. Distinctness forces \(k=0\), hence the transformation
fixes at least three points and is the identity. In the second case,
reversing the order of all four entries does not change the displayed
cross-ratio, and hence
\[
 q_i=q_{k-i-3}.
\]
Distinctness would force \(2i=k-3\pmod {10}\) for every \(i\).
The equations for \(i=0\) and \(i=1\) contradict one another.
Thus the branch-set stabilizer is trivial. An automorphism over
\(\mathbb P^1\) acts on the quadratic field
\(\mathbb C(x)[y]/(y^2-f(x))\) as \(y\mapsto y\) or \(y\mapsto-y\).
This proves \(\operatorname{Aut}(C)=\{1,\iota\}\).

We use the known universal-deformation chart for a stable smooth
curve, with its finite automorphism action. Precise primary
statements are Looijenga's Theorem 8.11 and Corollary 8.12,
together with the automorphism-action construction immediately
after Definition 8.9 \cite[pp.~46--47]{LooijengaTsinghua}.
The tangent space of the deformation base is \(H^1(C,T_C)\).
By Serre duality \cite[Remark 53.4.3]{StacksCurveDuality}, its dual is \(H^0(C,2K_C)\). We compute the
automorphism action on this latter space explicitly.

The seven quadratic differentials
\[
 x^k\left(\frac{dx}{y}\right)^2,\quad 0\le k\le6,
\]
are invariant under \(\iota\), while the two differentials
\[
 x^k\frac{dx^2}{y},\quad 0\le k\le1,
\]
are anti-invariant. They are regular at every finite branch point
by the parameter \(t\) above. At infinity their orders are
\(12-2k\) and \(3-2k\), respectively, so they are regular there
as well. Linear independence within each family follows from the
independence of the powers of \(x\), and independence between the
families follows from their opposite eigenvalues.
Riemann--Roch \cite[Lemma 53.5.2]{StacksCurveRR} gives \(h^0(2K_C)=3g-3=9\), so these nine forms
are a basis. The tangent representation therefore has a
seven-dimensional \(+1\) eigenspace and a two-dimensional
\(-1\) eigenspace.

For completeness, finite-group linearization here is given by
an actual local coordinate map. Let \(G=\operatorname{Aut}(C)\),
let \(z\) be any analytic coordinate map on the deformation
base centered at the fixed point, and let \(\rho(g)=dg_0\).
On a common \(G\)-invariant neighborhood, set
\[
 w(p)=\frac1{|G|}\sum_{g\in G}\rho(g)^{-1}z(gp).
\]
It has derivative the identity at \(0\), and
\(w(hp)=\rho(h)w(p)\). The analytic inverse function theorem
therefore identifies the deformation germ, equivariantly, with
its tangent representation. Passing to the actual finite quotient
in the coarse chart gives exactly
\(\mathbb C^7\times(\mathbb C^2/\{\pm1\})\).
The passage from the universal deformation to this coarse
quotient is the chart construction of
\cite[Theorem 9.13 and the following discussion, pp.~61--62]{LooijengaTsinghua},
restricted to its smooth-curve locus.

The quotient \(\mathbb C^2/\{\pm1\}\) is the open cone on
\(S^3/\{\pm1\}=\mathbb {RP}^3\). Indeed the map
\[
 [z]\longmapsto\bigl(\|z\|,[z/\|z\|]\bigr)
 \quad(z\ne0)
\]
has inverse \((r,[u])\mapsto[ru]\) and extends by the cone point.
For a cone \(C(L)\) with vertex \(v\), excision and radial
deformation of its punctured cone give
\[
 H_j(C(L),C(L)\setminus\{v\};\mathbb Z)
       \cong\widetilde H_{j-1}(L;\mathbb Z).
\]
The cellular chain complex of \(\mathbb {RP}^3\) has one copy of
\(\mathbb Z\) in each degree from \(0\) to \(3\), with differential
\(2\) in degree \(2\) and zero in degrees \(1\) and \(3\).
This is the cellular calculation in \cite[Example 2.42, p.~144]{HatcherAT}. Its positive reduced homology is \(\mathbb Z/2\) in degree \(1\)
and \(\mathbb Z\) in degree \(3\).
The product link can also be identified by an actual map.
Put \(L=\mathbb {RP}^3\) and give its cone the radial coordinate \(r\).
The link \(\|x\|^2+r^2=1\) in \(\mathbb R^{14}\times C(L)\)
is the image of
\[
 S^{13}*L\longrightarrow
 \{(x,[r,\ell]):\|x\|^2+r^2=1\},\qquad
 [u,\ell,t]\longmapsto
 \bigl(\sqrt{1-t}\,u,[\sqrt t,\ell]\bigr).
\]
The join relation forgets \(\ell\) at \(t=0\) and \(u\) at \(t=1\),
exactly as this formula requires. Its inverse reads \(t=r^2\),
\(u=x/\|x\|\) when \(x\ne0\), and \(\ell\) when \(r>0\),
with the prescribed endpoint identifications. It is a homeomorphism
by the compact-to-Hausdorff continuous-bijection criterion.
The fourteen-fold join of \(S^0\) maps to \(S^{13}\) by
\((\varepsilon_a,w_a)_{a=1}^{14}\mapsto
(\varepsilon_a\sqrt{w_a})_{a=1}^{14}\),
where \(\varepsilon_a\in\{-1,1\}\), \(w_a\ge0\), and
\(\sum_a w_a=1\). Its inverse uses \(w_a=u_a^2\) and the sign
of each nonzero \(u_a\); zero-weight signs are precisely the join
identifications. Associating a join differently regroups its
barycentric weights: a block of total weight \(s>0\) has internal
weights \(w_a/s\), and a block of weight zero is forgotten. These
formulas and their inverse ungrouping identify
\(S^{13}*L\) with the fourteen-fold unreduced suspension of \(L\).

We give the relative-pair map that computes the product. Put
\(L=\mathbb {RP}^3\), let \(CL\) be its closed cone of radius
\(1\), and set
\[
 P=D^{14}\times CL,\qquad
 A=(S^{13}\times CL)\cup(D^{14}\times L).
\]
For \((x,[r,\ell])\ne(0,v)\), put
\(u=\max\{\|x\|,r\}>0\). Multiplication of both \(x\) and
\(r\) by \((1-t)+t/u\) gives a deformation retraction of
\(P\setminus\{(0,v)\}\) onto \(A\), fixed on \(A\).
Excision identifies the local relative homology with
\(H_*(P,P\setminus\{(0,v)\};\mathbb Z)\); the inclusion of
pairs from \((P,A)\) induces the same groups. The relative
K\"unneth formula for the two CW pairs
\((D^{14},S^{13})\) and \((CL,L)\), with its quotient-chain
identification \cite[Theorem 3B.6 and the relative formula,
pp.~275--276]{HatcherAT}, now shifts the cone relative homology
by \(14\), because \(H_*(D^{14},S^{13};\mathbb Z)\) is free
of rank one in degree \(14\). This proves the asserted degrees
\(16\) and \(18\).

At an interior point of an \(18\)-manifold, local homology is
\(\mathbb Z\) in degree \(18\) alone. At a boundary or positive-depth
corner point it is zero in every degree, because the corresponding
link is a contractible hemisphere or orthant sector.
The local homology just computed is preserved by every
homeomorphism of pointed neighborhoods and has the additional
torsion group. This proves the topological obstruction.

Finally \(C\) is smooth, so \([C]\) lies in the open locus
\(\mathcal M_4\subset\overline{\mathcal M}_4\).
A blow-up or cut whose center lies in the complement restricts
to the identity over this open locus. The actual restriction map
therefore identifies its germ at \([C]\) with the same coarse
quotient germ, which proves the final assertion.
\end{proof}

\paragraph{The ordinary sheaf reconstruction comparison.}
\label{bv:i:ordinary-topos-dependency}
We retain the actual open intersections in the reconstruction of
Proposition~\ref{prop-synchronized-tubes}. For a simultaneous choice
\(\alpha=(N_i)\), its cover is
\(W_i^\alpha=N_i\setminus\bigcup_{i\nleq j}X_j\).
The maps in its descent diagram are the actual open inclusions
and their restriction functors. At a fixed \(\alpha\), the inverse
to restriction sends a compatible family \((F_i,g_{ij})\) to
\[
 O\longmapsto
 \left\{(s_i)\in\prod_i F_i(O\cap W_i^\alpha):
 g_{ij}(s_i|_{O\cap W_i^\alpha\cap W_j^\alpha})
 =s_j|_{O\cap W_i^\alpha\cap W_j^\alpha}\right\}.
\]
The sheaf axioms and the triple cocycle identify its restriction
with each \(F_i\), and the same formula glues every morphism.
Proposition~\ref{prop-ordinary-bicategorical-comparison} applies
this equivalence objectwise to inverse-image functors and their
natural transformations. Thus the augmented ordinary-topos
diagram has precisely the stated bicategorical universal property.
The common-stage proof in Proposition~\ref{prop-synchronized-tubes}
then gives, for every pro-target \(\mathcal Y\),
\[
 \operatorname{Hom}_{2\operatorname{Pro}(\mathbf{Top})}
   (\operatorname{const}\Sh(X),\mathcal Y)
 \simeq
 \mathop{\mathrm{bilim}}_{q\in\Delta_{\le2}}
 \operatorname{Hom}_{2\operatorname{Pro}(\mathbf{Top})}
   ((C_q^\alpha)_\alpha,\mathcal Y).
\]
This equivalence is induced by the same augmentation and all of its
actual intersection inclusions. The synchronized pro-coproducts
remain inside each \(C_q\). For a finite index set, the inverse
operations on ordered pairs and triples at the end of that proof
identify this diagram with the individual intersection diagram.

The incomplete tube diagram has the explicit restriction functor
of Proposition~\ref{prop-normal-map}; its specified compatible
family is outside that functor's essential image at every common
shrinking. The effect of applying shape before an ordinary
bicolimit is measured by the actual map
\(\Sigma BC_2\to *\) in Example~\ref{ex:ordinary-pushout-shape},
whose source has second integral homology \(C_2\) and whose target
has zero second homology. These computed comparisons specify the
information needed by the respective reconstruction statements.
The ordinary-topos dependency here is the one proved above for
sheaves of sets; the finite-type and hypercomplete sheaf comparisons
retain their precise scopes in Theorem~\ref{agdesc:finite}.
\space
\section{The intrinsic normal quotient and its geometric flag}
\label{sec:normal-flag-comparison}

We use the smooth tubular-neighborhood construction and dilation to
the normal derivative, with the exact normal maps supplied by
Grothendieck's incidence flag. The source dictionary is recorded
after the proof.

Let \(M\) be a second-countable smooth complex manifold and let
\(D_\alpha\), for \(\alpha\) in a finite set \(R\), be smooth complex
divisors meeting transversely near a smooth complex submanifold
\(B\subset Z=\bigcap_{\alpha\in R}D_\alpha\).
Work in an open neighborhood in which \(B\) is closed. Set
\[
 A=N_{B/Z},\qquad E=N_{B/M},\qquad
 Q=N_{Z/M}|_B=\bigoplus_{\alpha\in R}L_\alpha,
 \qquad q:E\longrightarrow Q.
\]
The summand map \(q_\alpha:E\to L_\alpha\) is induced by
\(TM|_B\to (TM/TD_\alpha)|_B\). All tubular maps below are smooth
real maps. Their normal derivatives use the displayed intrinsic
complex normal bundles.

The ordinary tubular-neighborhood construction and the deformation
of a tubular transition to its normal derivative are classical;
see Hirsch \cite[Chapter~4, \S5, Theorems~5.1--5.3,
pp.~109--113]{NCHirsch1976}. We specify the arrangement, parameter, and
orbifold compatibility of these constructions.

In addition, fix a finite nested chain of smooth complex submanifold germs
\[
 B=Y_0\subset Y_1\subset\cdots\subset Y_k=Z,
 \qquad F_i=N_{B/Y_i}=TY_i|_B/TB\subset A.
\]
For \(T\subseteq S\subseteq R\), put
\[
 \begin{aligned}
 M_S&=\bigcap_{\alpha\notin S}D_\alpha,&
 E_S&=q^{-1}\!\left(\bigoplus_{\alpha\in S}L_\alpha\right),\\
 E^*_{S,T}&=E_S\setminus\bigcup_{\alpha\in T}\ker q_\alpha,&
 Q_T^*&=\prod_{\alpha\in T}L_\alpha^\times,\\
 Y_{S,T}(U)&=(U\cap M_S)\setminus\bigcup_{\alpha\in T}D_\alpha.
 \end{aligned}
\]
The empty product is \(B\). The incidence order is
\((S,T)\preceq(S',T')\) for \(S\subseteq S'\) and
\(T'\subseteq T\). Its geometric maps are inclusions and its
quotient maps forget coordinates. Add the kernel objects \(F_i\),
the geometric germs \(Y_i\), their inclusions, and their maps to \(B\).
A kernel object punctured in a quotient direction is empty.
All this data retains the actual incidence branches.

\paragraph{Compact families and normalization.}
\label{bv:nc:compact-family-definition}
Let \(K\) be compact Hausdorff. A \(K\)-family of adapted normalized
tubular germs is represented by a parameter-preserving
homeomorphism between open neighborhoods of \(K\times B\) in
\(K\times E\) and \(K\times M\). Its maps and inverses are smooth
in the manifold variables, and all derivatives in those variables
are jointly continuous with the parameter. Every member fixes
\(B\), has identity derivative on \(E\), and takes
\(\ker q_\alpha\) to \(D_\alpha\) as germs. All preservation and normalization equalities hold as equalities of
family germs along \(K\times B\), on one common neighborhood there.
Representatives are identified after restriction to a common neighborhood
of \(K\times B\).

For a Hausdorff, second-countable proper \'{e}tale smooth orbifold,
the same definition is made in compatible finite-group charts.
The embedded suborbifold and its normal bundle have the specified
chart actions. A normalized tubular germ comes with the specified
identification of its restriction to \(B\) with the orbifold
identity; this identification includes the isotropy data.
Representatives are equivariant for the fixed chart actions.
Families and their inverses have the same joint regularity on charts.
The homotopy type of an orbifold means the realization of the nerve
of a presenting groupoid.

In this definition we also require every member to carry each
\(F_i\) to \(Y_i\). The corresponding divisor-incidence upper
terms are precisely the specified \(M_S\).

\begin{theorem}[The intrinsic normal-crossings comparison with its geometric flag]
\label{bv:nc:comparison}
For the preceding data there is a normalized smooth tubular germ
\(\tau:E\to M\) satisfying
\begin{equation}
 \tau^{-1}(Y_i)=F_i,\qquad
 \tau^{-1}(D_\alpha)=\ker q_\alpha,\qquad
 \tau^{-1}(M_S)=E_S=N_{B/M_S}
 \label{eq:nc:all-flag-preimages}
\end{equation}
as germs along \(B\). On every coordinate sector the actual
normal quotient gives an equivalence of prospace diagrams
\[
 \{\operatorname{Sing}Y_{S,T}(U)\}_{U\supset B}
 \simeq\operatorname{const}\operatorname{Sing}(E^*_{S,T})
 \xrightarrow{\operatorname{Sing}(q_T)}
 \operatorname{const}\operatorname{Sing}(Q_T^*).
\]
On a kernel object this is the comparison of its tubular germ
with \(F_i\), followed by \(F_i\to B\). The maps are natural
in the whole specified incidence diagram. Tubular choices have
explicit compact-family comparison homotopies and coherent higher
comparisons, retaining every displayed flag term.

The construction respects open base restriction, branch monodromy,
and proper étale orbifold charts with the specified identity and
isotropy on \(B\). For the full puncture it gives the intrinsic
quotient torus-bundle homotopy type; the rank-zero and empty cases
are included. An arbitrary extra upper immersion cannot be added
to this conclusion: the coordinate divisors in \(\mathbb C^2\)
and the parabola through their intersection give the obstruction
proved below.
\end{theorem}
\sourcecredit{\citet[pp.~112--113]{NCHirsch1976}.}

The proof constructs a tube preserving the actual nested kernel
immersions, adapts the quotient coordinates while fixing that
kernel, and contracts normalized transitions by intrinsic dilation.
We give the common-neighborhood and descent arguments explicitly.

\begin{proof}
\par\medskip\noindent\textbf{Common shrinking.}\enspace 
\label{bv:nc:common-shrinking}
Fix a smooth bundle norm on \(E\). Positive smooth radius functions
\(\epsilon:B\to\mathbb R_{>0}\) give a cofinal family
\[
 W_\epsilon=\{(b,v):\|v\|<\epsilon(b)\}
\]
of neighborhoods of the zero section. For an open neighborhood
\(\mathcal W\) of \(K\times B\) in \(K\times E\), one such radius
satisfies \(K\times W_\epsilon\subset\mathcal W\).
A continuous parameter family fixing \(B\) can, after such common
shrinking, be made to land in any specified target neighborhood
of \(B\). These assertions apply simultaneously to maps and inverses
in \hyperref[bv:nc:compact-family-definition]{the compact-family definition}.

For each \(b\), compactness of \(K\) gives a neighborhood of
\((b,0)\) whose product with \(K\) is contained in \(\mathcal W\).
Choose a locally finite base cover \(V_i\), radii \(a_i>0\),
and a subordinate smooth partition of unity \(\phi_i\), so that
the radius-\(a_i\) disk over \(V_i\) has this property. Set
\[
 \epsilon(b)=\frac12\sum_i\phi_i(b)a_i.
\]
At each \(b\), an active cover member has the largest of the finitely
many active radii. Its radius exceeds \(\epsilon(b)\), and its disk
over \(b\) lies in the prescribed neighborhood. This proves the
claim. Taking \(K\) to be a point proves cofinality.
Two radii have the common smaller positive smooth radius
\(\epsilon\epsilon'/(\epsilon+\epsilon')\).

For the assertion about images, apply the same construction to
the inverse image of the target neighborhood. For finitely many
requirements take a common smaller radius. The argument applies
to \(K\times[0,1]\), which is compact. On a proper \'{e}tale
orbifold use an invariant norm and invariant partitions of unity;
the same argument is made on the base orbit space and its charts.

\par\medskip\noindent\textbf{The embedding germ.}\enspace 
\label{bv:nc:embedding-germ}
Let \(f:W\to M\) be smooth on a neighborhood of the zero section of
\(E\), with \(f(b,0)=b\). Suppose its derivative along the zero
section is an isomorphism. Then \(f\) restricts to a diffeomorphism
between neighborhoods of \(B\).

The inverse function theorem first makes \(f\) a local
diffeomorphism on a neighborhood \(W_0\). Choose a nonnegative
proper smooth exhaustion \(h\) of \(M\). Shrink \(W_0\) so that
\[
 |h(f(b,v))-h(b)|<1.
\]
For each positive integer \(n\), the set
\(C_n=\{b\in B:h(b)\le n\}\) is compact. There is a number
\(\delta_n>0\) such that \(f\) is injective on the radius-\(\delta_n\)
disk over \(C_n\), and these disks lie in \(W_0\).
Indeed, failure for every radius would give distinct points
\((b_j,v_j)\), \((c_j,w_j)\) with the same image, with bases in
\(C_n\), and with both vectors tending to zero. A subsequence has
limits \(b,c\in C_n\). The equality of images gives \(b=c\).
Both points then lie in one inverse-function neighborhood, a
contradiction. Replace the \(\delta_n\) by decreasing positive
numbers.

Choose a positive smooth radius \(\epsilon\) such that
\[
 \epsilon(b)<\delta_{\lceil h(b)\rceil+4},
 \qquad W_\epsilon\subset W_0.
\]
Such a choice exists by locally finite shrinking, since the right
side has a positive local lower bound. Suppose two points in
\(W_\epsilon\), over \(b,c\), have the same image. Then
\(|h(b)-h(c)|<2\). Put
\(n=\max(1,\lceil\max(h(b),h(c))\rceil)\).
Both bases lie in \(C_n\), and both chosen radii are at most
\(\delta_n\). This contradicts injectivity on that compact-base
disk. Thus \(f|_{W_\epsilon}\) is injective. An injective local
diffeomorphism is a diffeomorphism onto its open image.

\par\medskip\noindent\textbf{The adapted tube preserving the kernel flag.}\enspace \label{bv:nc:adapted-germ}
For the quotient incidence directions, let \(D_\alpha\), for
\(\alpha\in R\), be the normal-crossings divisor branches whose
intersection is \(Z\). For a specified branch subset \(S\subseteq R\),
the corresponding actual divisor incidence is
\[
 M_S=\bigcap_{\alpha\notin S}D_\alpha .
 \]
Its normal subbundle is identified by the differential of the
defining sections:
\begin{equation}
 N_{B/M_S}
 =TM_S|_B/TB
 =\bigcap_{\alpha\notin S}\ker q_\alpha
 =q^{-1}\!\left(\bigoplus_{\alpha\in S}L_\alpha\right)
 =E_S.
 \label{eq:nc:upper-incidence-dictionary}
\end{equation}
Indeed, transversality gives
\(TM_S|_B=\bigcap_{\alpha\notin S}TD_\alpha|_B\).
The quotient \(TM|_B\to E\) has kernel \(TB\), which belongs
to every tangent space in that intersection; passing to the
quotient therefore gives the displayed equality.
Equation \eqref{eq:nc:upper-incidence-dictionary} is the dictionary for upper flag terms belonging
to the specified divisor incidences.

First construct an ordinary normalized tubular germ
\(\tau_0:E\to M\) preserving every member of the actual nested kernel chain, including \(Z\).
Locally, a finite nested chain of smooth submanifolds admits
coordinates in which all its members are coordinate subspaces.
This follows inductively: choose coordinates on the largest
member adapted to its next member, continue along the finite
chain, and extend the resulting coordinates to the ambient
manifold by the submanifold coordinate theorem.
The flat connection in such a chart preserves every \(TY_i\).
Affine combinations of these connections by a partition of
unity continue to preserve those tangent bundles. Thus there
is a connection for which every \(Y_i\) is totally geodesic.

Choose a complex-linear splitting \(j:E\to TM|_B\) of the
normal quotient and use its geodesic exponential.
For \(v\in F_i\), the equality \(F_i=TY_i|_B/TB\) implies
\(j(v)\in TY_i|_B\). Uniqueness of the geodesic equation shows
that the exponential maps \(F_i\) into \(Y_i\).
Its derivative along the zero section is
\((w,v)\mapsto w+jv\), an isomorphism.
The inverse function theorem, followed by variable-radius
shrinking, gives a diffeomorphism germ \(\tau_0\).
Restricting to each \(F_i\) has an isomorphic derivative and
the correct dimension; hence, after common shrinking,
\begin{equation}
 \tau_0^{-1}(Y_i)=F_i,\qquad
 \tau_0^{-1}(Z)=A.
 \label{eq:nc:ordinary-flag-tube}
\end{equation}
For a closed embedding on an incidence chart, the shrinking
is global along its base: a proper compact exhaustion first
gives an injectivity radius over each compact base set, and
a positive smooth minorant gives a radius function.
The embedding-germ argument above proves this global shrinking.
For a local immersion, perform this construction on its
specified embedding branches and retain their incidence
identifications.

Now choose the divisor line bundle with defining section
\((\mathcal L_\alpha,\sigma_\alpha)\) for each \(D_\alpha\).
The derivative of \(\sigma_\alpha\) identifies
\(\mathcal L_\alpha|_B\) with \(L_\alpha\).
Choose connections, and transport the value
\(\sigma_\alpha(\tau_0(v))\) back to \(B\) along
\(u\mapsto\tau_0(uv)\).
Write the result as \(z_\alpha(v)\in(L_\alpha)_{\pi v}\).
Choose a complex splitting \(s:Q\to E\), and define the
fiber-preserving germ
\begin{equation}
 F(v)=v-s(qv)+s\bigl(z(v)\bigr),
 \qquad z(v)=(z_\alpha(v))_{\alpha\in R}.
 \label{eq:nc:flag-coordinate-correction}
\end{equation}
It fixes the zero section and has identity vertical derivative
there, because \(Dz|_B=q\).

The crucial identity is an equality of maps on the entire
kernel germ:
\begin{equation}
 F|_A=\operatorname{id}_A.
 \label{eq:nc:correction-fixes-kernel}
\end{equation}
For \(v\in A\), \eqref{eq:nc:ordinary-flag-tube} gives \(\tau_0(v)\in Z\subset D_\alpha\)
for every \(\alpha\), so \(z(v)=0\). Also \(qv=0\).
Substitution in \eqref{eq:nc:flag-coordinate-correction} proves \eqref{eq:nc:correction-fixes-kernel}.
It follows that \(F\) and its inverse preserve each of the
specified \(F_i\), regardless of whether those bundles split
into lines.

To obtain a common domain for \(F^{-1}\), choose local
trivializations in which the vertical derivative of \(F\)
is within \(1/2\) of the identity. Integrating the derivative
along a fiber line segment gives
\begin{equation}
 \|F_b(v)-F_b(w)\|\ge\frac12\|v-w\|
 \label{eq:nc:fiber-injectivity}
\end{equation}
on a sufficiently small fiber ball.
A positive smooth radius function gives such balls on the
whole base chart. Distinct fibers remain distinct, since
\(F\) preserves the base. The local inverses therefore
assemble on the open image.
For a compact parameter family with joint map and inverse
representatives and jointly continuous manifold derivatives,
the derivative bounds hold uniformly on local base
neighborhoods. The same radius argument gives common
representatives for the maps and inverses.

Put
\begin{equation}
 \tau=\tau_0F^{-1}.
 \label{eq:nc:corrected-flag-tube}
\end{equation}
For every \(\alpha\), transport is a line isomorphism, so
\(\sigma_\alpha(\tau_0(v))=0\) is equivalent to
\(z_\alpha(v)=0\).
The definition of \(F\) gives \(q_\alpha F(v)=z_\alpha(v)\).
Thus \(\tau^{-1}(D_\alpha)=\ker q_\alpha\).
Equations \eqref{eq:nc:ordinary-flag-tube} and \eqref{eq:nc:correction-fixes-kernel} give \(\tau^{-1}(Y_i)=F_i\).
Taking intersections gives the final equality in \eqref{eq:nc:all-flag-preimages}.
Both factors in \eqref{eq:nc:corrected-flag-tube} have identity normal derivative,
so the germ is normalized.

Here is the enlarged incidence diagram explicitly.
For the already defined objects
\[
 E^*_{S,T}=
 E_S\setminus\bigcup_{\alpha\in T}\ker q_\alpha,
 \qquad T\subseteq S\subseteq R,
 \]
include all kernel objects \(F_i\).
Their geometric partners are the germs \(Y_i\).
The equality \(F_k=A=E_{\varnothing,\varnothing}\) is taken
with its actual identity map.
The additional arrows are \(F_i\hookrightarrow F_j\)
for \(i\le j\) and \(F_i\hookrightarrow E_{S,\varnothing}\)
for every \(S\); their geometric maps are the actual
inclusions \(Y_i\to Y_j\) and \(Y_i\to M_S\).
Puncturing a kernel object by any nonempty set of the quotient
branches gives the empty object, since \(Y_i\subset Z\) and
\(F_i\subset A\). These give the corresponding empty arrows.
The targets of the quotient diagram are \(Q_T^*\) on
\(E^*_{S,T}\), \(B\) on \(F_i\), and the empty space on those
empty objects. The maps are coordinate forgetting, identities
on \(B\), and the unique maps with empty source.
The quotient maps fit into the strict natural squares
\[
 \begin{array}{ccc}
 E^*_{S,T}&\lhook\joinrel\longrightarrow&E^*_{S',T'}\\
 \big\downarrow q_T&&\big\downarrow q_{T'}\\
 Q_T^*&\longrightarrow&Q_{T'}^*.
 \end{array}
\]
They are \(q_T\), the bundle projections
\(F_i\to B\), and the empty equivalences. Every square
commutes by these formulas.

On a cofinal radius system the actual geometric comparison
is \(\tau^{-1}\), followed by inclusion in the corresponding
bundle object and then the displayed quotient.
\label{bv:nc:radius-equivalence}
Multiplication by
\[
 \frac{1}{\sqrt{1+\|v\|^2/\epsilon(\pi v)^2}}
 \]
compresses the whole bundle into its radius neighborhood.
It preserves every \(F_i\), every \(E_S\), and every
nonvanishing condition. Interpolation with the scalar \(1\)
proves the radius inclusions are equivalences on the entire
enlarged diagram.
The quotient \(F_i\to B\) has zero section and scalar
contraction. Define \(s_T\) by including \(Q_T\) in \(Q\) with zero coordinates outside \(T\), followed by the chosen splitting \(s\).
On \(E^*_{S,T}\) the inverse is \(s_T\), with
homotopy \((1-u)v+u s_Tq_Tv\).
Thus all actual quotient maps in this enlarged diagram
are homotopy equivalences.

The inverse coherences can also be retained explicitly.
For a chain of nonempty diagram objects, write \(T_j\)
for its nonvanishing coordinates, taking \(T_j=\varnothing\)
on a kernel object. On barycentric coordinates
\((u_0,\ldots,u_n)\), use
\begin{equation}
 J(u,y)=
 s\left(\sum_{\alpha\in T_0}
       \left(\sum_{j:\alpha\in T_j}u_j\right)y_\alpha\right).
 \label{eq:nc:flag-inverse-coherences}
\end{equation}
A chain starting in a kernel object has \(T_0=\varnothing\),
so this is the zero section throughout. Every other nonempty
chain stays among the coordinate-sector objects.
For \(\alpha\in T_n\), its coefficient is \(1\).
The formula therefore lands in the final object; deleting
a stage sets its weight to zero, and a repeated stage merges
its weights. On the first face it factors through coordinate
forgetting. Its unit homotopy is
\((1-a)v+aJ(u,q_{T_0}v)\); on a kernel source this is scalar
contraction. The required final nonzero coordinates stay
fixed. Empty sources have the unique coherent maps.

\par\medskip\noindent\textbf{Normalized contraction and its coherences.}\enspace 
\label{bv:nc:normalized-contraction}
Let \(\mathcal G\) be the group of arrangement- and kernel-flag-preserving
diffeomorphism germs of \(E\) fixing \(B\) and inducing the
identity on its normal bundle. With the compact-family meaning
of \hyperref[bv:nc:compact-family-definition]{the compact-family definition}, it has the
contraction
\begin{equation}
 C_t(g)=\delta_{1/t}g\delta_t\quad(t>0),\qquad
 C_0(g)=\operatorname{id},\qquad
 \delta_t(b,v)=(b,tv).
 \label{eq:nc:dilation-contraction}
\end{equation}
It satisfies
\begin{equation}
 C_t(gh)=C_t(g)C_t(h),\qquad C_t(\operatorname{id})=\operatorname{id}.
 \label{eq:nc:composition-compatibility}
\end{equation}
For a fixed adapted normalized germ \(\tau_*\), the contraction
of all such tubular choices is
\begin{equation}
 (\tau,t)\longmapsto
 \tau_*\,C_t(\tau_*^{-1}\tau).
 \label{eq:nc:tubular-contraction}
\end{equation}
It supplies common representatives for compact parameter
families, coherent higher comparison homotopies, and homotopies
natural in the entire displayed incidence diagram and in open base restriction.

In local bundle coordinates write
\[
 g(b,v)=(\beta(b,v),\eta(b,v)).
\]
The normalization is
\(\beta(b,0)=b\), \(\eta(b,0)=0\), and
\(D_v\eta(b,0)=\operatorname{id}\).
A horizontal derivative \(D_v\beta(b,0)\) is allowed. The
normal component of \eqref{eq:nc:dilation-contraction} has the integral formula
\begin{equation}
 \frac{\eta(b,tv)}{t}
   =\int_0^1D_v\eta(b,st v)[v]\,ds.
 \label{eq:nc:hadamard-formula}
\end{equation}
It extends smoothly through \(t=0\), with value \(v\), while
the base component tends to \(b\). This is the local
dilation-to-derivative argument in Hirsch's proof of
Theorem~5.3 \cite[pp.~112--113]{NCHirsch1976}, here with the normal
derivative fixed to the identity.
The inverse is \(C_t(g^{-1})\) for positive \(t\); \eqref{eq:nc:hadamard-formula} extends
that inverse through zero as well.
Each map preserves every \(F_i\) and all zero and nonzero coordinate
conditions, because the dilations and \(g\) preserve them.

For a compact parameter family, all derivatives in \eqref{eq:nc:hadamard-formula} depend
jointly continuously on the parameters. The coordinate formulas
glue since dilation is intrinsic. \hyperref[bv:nc:common-shrinking]{the common-shrinking argument}
provides representatives for the maps and inverses, and for their
images in any further target neighborhood, uniformly over
\(K\times[0,1]\). This proves the family assertion.
Equation \eqref{eq:nc:composition-compatibility} is the conjugation identity for positive \(t\);
at zero both sides are the identity.

Every adapted normalized germ is uniquely \(\tau_*g\).
Equation \eqref{eq:nc:tubular-contraction} therefore gives the stated contraction and fixes
\(\tau_*\) throughout. Its higher compatibility can be described
without an unspecified choice of paths. For a compatible family
\(\gamma:\partial\Delta^n\to\mathcal T\), with \(n\ge1\), of tubular germs, extend
to the cone by
\begin{equation}
 [a,u]\longmapsto
 \tau_*\,C_a\bigl(\tau_*^{-1}\gamma(u)\bigr),
 \qquad 0\le a\le1,\quad u\in\partial\Delta^n.
 \label{eq:nc:coherence-cone}
\end{equation}
At \(a=1\) it is the prescribed boundary family, and at \(a=0\)
it is independent of \(u\). If \(c\) is the barycenter of
\(\Delta^n\), the map \([a,u]\mapsto(1-a)c+au\) identifies this
cone with \(\Delta^n\). The zero-dimensional choice is \(\tau_*\).
Compactness gives common neighborhood representatives.
Compatible face representatives first agree after one common
shrinking, so closed-face pasting gives the required boundary
family. Applying \eqref{eq:nc:coherence-cone} successively fills all higher boundaries
while retaining the already prescribed faces.

Here are the maps on the specified sectors and kernel germs.
On a cofinal tubular radius system, the comparison is the
restriction of \(\tau^{-1}\), followed by inclusion in
\(E^*_{S,T}\) and then \(q_T\).
The inclusion from a radius neighborhood is an equivalence,
with simultaneous inverse up to homotopy
\begin{equation}
 c_\epsilon(v)=
 \frac{v}{\sqrt{1+\|v\|^2/\epsilon(\pi v)^2}}.
 \label{eq:nc:compression}
\end{equation}
Its positive scalar factor interpolates with \(1\); on the
radius neighborhood the whole homotopy stays there. Every kernel term
is also preserved, since it is a linear subbundle.

\par\medskip\noindent\textbf{Radius inclusions and their coherent inverse comparisons.}\enspace
Fix the bundle norm already used and write
\[
 W_\epsilon=\{v\in E:\|v\|<\epsilon(\pi v)\},\qquad
 a_\epsilon(v)=
 \left(1+\frac{\|v\|^2}{\epsilon(\pi v)^2}\right)^{-1/2},
 \qquad c_\epsilon(v)=a_\epsilon(v)v.
\]
The same notation denotes the restrictions to any sector
\(E^*_{S,T}\) or kernel term \(F_i\). For positive smooth radii
\(\epsilon\le\eta\), let
\[
 i_{\epsilon,\eta}:W_\epsilon\hookrightarrow W_\eta,
 \qquad j_\epsilon:W_\epsilon\hookrightarrow E
\]
be the actual inclusions. They satisfy the strict equality
\begin{equation}
 j_\eta i_{\epsilon,\eta}=j_\epsilon.
 \label{eq:nf:radius-inclusion-natural}
\end{equation}
The maps \(c_\epsilon\) are inverse comparisons up to coherent homotopy.
Their compatibility as the radius varies is supplied by the following
explicit maps.

For a finite chain of positive smooth radius functions
\(\boldsymbol\epsilon=(\epsilon_0\le\cdots\le\epsilon_n)\), define
\begin{equation}
 R_{\boldsymbol\epsilon}:\Delta^n\times E\longrightarrow W_{\epsilon_n},
 \qquad
 R_{\boldsymbol\epsilon}(u,v)=
 \left(\sum_{j=0}^n u_j a_{\epsilon_j}(v)\right)v,
 \quad u_j\ge0,\quad\sum_{j=0}^n u_j=1.
 \label{eq:nf:radius-inverse-simplex}
\end{equation}
This is an actual map on the whole bundle. To prove the asserted target
bound, put \(r=\|v\|\) and \(b=\pi v\). Each summand satisfies
\[
 \|c_{\epsilon_j}(v)\|
 =\frac{r}{\sqrt{1+r^2/\epsilon_j(b)^2}}<\epsilon_j(b).
\]
The equality also holds at \(r=0\), with the strict inequality
\(0<\epsilon_j(b)\). Since all scalar factors are positive,
\begin{equation}
 \|R_{\boldsymbol\epsilon}(u,v)\|
 =\sum_{j=0}^n u_j\|c_{\epsilon_j}(v)\|
 <\sum_{j=0}^n u_j\epsilon_j(b)
 \le\epsilon_n(b).
 \label{eq:nf:radius-inverse-bound}
\end{equation}
At least one weight is positive, so the first inequality remains strict
on every simplex face. This proves that the image lies in the largest
radius disk throughout the simplex.

The scalar in \eqref{eq:nf:radius-inverse-simplex} is strictly positive and at most one.
Consequently \eqref{eq:nf:radius-inverse-simplex} preserves every specified linear subbundle,
every zero-coordinate condition, and every nonzero-coordinate condition.
It fixes the zero section. For a quotient sector its image satisfies
\[
 q_T R_{\boldsymbol\epsilon}(u,v)
   =\left(\sum_{j=0}^n u_j a_{\epsilon_j}(v)\right)q_T(v);
\]
the required coordinates therefore remain nonzero. On a kernel term the
bundle projection to \(B\) is unchanged. The same scalar formula on the
ambient bundle restricts to all inclusion arrows of the incidence diagram.

Here are all the face and degeneracy identities. Let
\(d_k\boldsymbol\epsilon\) be the chain with its \(k\)-th member omitted,
and let \(\delta_k:\Delta^{n-1}\to\Delta^n\) insert a zero in the
\(k\)-th weight. For \(k<n\),
\begin{equation}
 R_{\boldsymbol\epsilon}(\delta_k u,v)
   =R_{d_k\boldsymbol\epsilon}(u,v).
 \label{eq:nf:radius-inverse-faces}
\end{equation}
For the final face,
\begin{equation}
 R_{\boldsymbol\epsilon}(\delta_n u,v)
   =i_{\epsilon_{n-1},\epsilon_n}
      R_{d_n\boldsymbol\epsilon}(u,v).
 \label{eq:nf:radius-inverse-last-face}
\end{equation}
These equalities follow by removing the zero summand, with the displayed
inclusion recording the changed final target. If
\(s_k\boldsymbol\epsilon\) repeats \(\epsilon_k\), and
\(\sigma_k:\Delta^{n+1}\to\Delta^n\) adds the two adjacent weights,
then
\begin{equation}
 R_{s_k\boldsymbol\epsilon}(u,v)
   =R_{\boldsymbol\epsilon}(\sigma_k u,v).
 \label{eq:nf:radius-inverse-degeneracies}
\end{equation}
Indeed, the two repeated summands have the same scalar
\(a_{\epsilon_k}(v)\), so their coefficients add exactly.
For a one-object chain, \(R_{(\epsilon)}=c_\epsilon\).
For a two-object chain, \eqref{eq:nf:radius-inverse-simplex} is the path from
\(i_{\epsilon_0,\epsilon_1}c_{\epsilon_0}\) to \(c_{\epsilon_1}\).
Thus \eqref{eq:nf:radius-inverse-simplex}--\eqref{eq:nf:radius-inverse-degeneracies} give the complete simplexwise coherent naturality
of the inverse comparisons.

Both inverse homotopies have compatible formulas on all these simplices.
Set
\begin{equation}
 U_{\boldsymbol\epsilon}(a,u,v)=
 \left((1-a)\sum_{j=0}^n u_j a_{\epsilon_j}(v)+a\right)v,
 \qquad 0\le a\le1.
 \label{eq:nf:radius-coherent-units}
\end{equation}
For \(v\in E\), this is a homotopy from
\(j_{\epsilon_n}R_{\boldsymbol\epsilon}(u,v)\) to \(v\), through the
same sector or kernel term. For \(v\in W_{\epsilon_0}\), its norm is
at most \(\|v\|<\epsilon_0(\pi v)\le\epsilon_n(\pi v)\), so it is
a homotopy in \(W_{\epsilon_n}\) from
\(R_{\boldsymbol\epsilon}(u,j_{\epsilon_0}v)\) to
\(i_{\epsilon_0,\epsilon_n}v\). In particular, at a one-object chain
these are the two actual inverse homotopies for \(j_\epsilon\) and
\(c_\epsilon\). Formula \eqref{eq:nf:radius-coherent-units} obeys the same face and degeneracy
identities as \eqref{eq:nf:radius-inverse-simplex}, since it is affine in the same coefficients.
For a first face of a chain with varying source disk, the equality is
read after the source inclusion
\(i_{\epsilon_0,\epsilon_1}\); for the last face it is read after the
target inclusion in \eqref{eq:nf:radius-inverse-last-face}. These are literal equalities of the displayed
functions on their stated domains.

The norm square is smooth, so all these maps are smooth in the bundle
variables and in the simplex and homotopy parameters. They therefore
satisfy the required compact-family regularity. Their formulas restrict
to open base sets. Invariant norms and radius functions make the formulas
equivariant for branch permutations and finite chart groups, with every
group element retained on arrows. All their restrictions, inverse
homotopies, faces and degeneracies then descend as before.

It follows by these actual maps that the strictly natural radius
inclusions have coherent inverse comparisons on the full enlarged
incidence diagram. Composing with the same tubular inverse gives the
claimed coherent radius comparison of sector germs; composing with the
displayed quotient maps gives the corresponding quotient comparison.
Strict naturality with respect to shrinking is asserted in \eqref{eq:nf:radius-inclusion-natural} for the
inclusions. The radius-dependent inverse maps carry the coherent
naturality \eqref{eq:nf:radius-inverse-simplex}--\eqref{eq:nf:radius-coherent-units}.

\par\medskip\noindent\textbf{Explicit test of the removed strict inverse assertion.}\enspace
On the trivial complex line over a point, take \(\epsilon=1\),
\(\eta=2\), the usual norm, and \(v=1\). The displayed compression maps
give
\begin{equation}
 i_{1,2}c_1(1)=\frac1{\sqrt2},\qquad
 c_2(1)=\frac2{\sqrt5}.
 \label{eq:nf:radius-strict-test}
\end{equation}
Their squares are \(1/2\) and \(4/5\), respectively, so these images
are unequal. The point and the entire interpolation belong to the
punctured sector. Formula \eqref{eq:nf:radius-inverse-simplex} for this two-object chain supplies their
specified path inside \(W_2\). This calculation is the exact reason to
replace strict inverse naturality by the coherent formulas above.

For two choices put \(g=\tau_1^{-1}\tau_0\).
The actual comparison homotopy is
\begin{equation}
 x\longmapsto C_t(g)(\tau_0^{-1}x),
 \qquad
 x\longmapsto q_TC_t(g)(\tau_0^{-1}x)
 \label{eq:nc:comparison-homotopy}
\end{equation}
before and after the quotient. Its endpoints are the
\(\tau_0\) and \(\tau_1\) comparisons.
The same \(C_t(g)\) restricts to every sector and every kernel term; forgetting
coordinates commutes with the appropriate \(q_T\).
Hence \eqref{eq:nc:comparison-homotopy} is a homotopy of the displayed incidence squares.
The assertion uses these displayed maps and does not require
an equality \(q_TC_t(g)=q_T\).

Restriction to an open \(B'\subset B\) restricts the intrinsic
normal maps and the germs. A family fixing \(B\) maps a
sufficiently small common neighborhood of \(B'\) into the
restricted target, by \hyperref[bv:nc:common-shrinking]{the common-shrinking argument}.
All formulas then restrict literally.
Applying the sector-comparison construction to \eqref{eq:nc:coherence-cone} gives the
claimed higher homotopies of prospace diagrams.

\par\medskip\noindent\textbf{Branch and orbifold descent.}\enspace 
\label{bv:nc:branch-orbifold-descent}
The kernel-preserving connection, the normal splitting, and the
defining-section correction above are intrinsic on the specified
incidence charts. A branch relabelling permutes the divisor line
bundles and their sections and leaves the actual nested kernel
immersions unchanged. Choose the metrics and splittings invariant
under this finite action. The correction formula then commutes with
the permutations. Its exact kernel identity preserves each \(F_i\).

For precision, let \(\widetilde B\to B\) be the finite cover of
labellings. After the adapted germ \(\tau:W\to U\) is constructed,
put \(p=\pi_E\tau^{-1}:U\to B\) and define
\begin{equation}
 \widetilde U=U\times_B\widetilde B,\qquad
 \widetilde\tau:
 W\times_B\widetilde B\longrightarrow\widetilde U,\qquad
 (v,\widetilde b)\longmapsto(\tau(v),\widetilde b).
 \label{eq:nc:labelling-pullback}
\end{equation}
This is an actual equivariant lift of the adapted tubular map.
The equalities \eqref{eq:nc:all-flag-preimages} identify its labeled geometric branch
germs with the labeled hyperplanes of the pulled-back normal
bundle. Thus \eqref{eq:nc:labelling-pullback} provides both the extended cover and the
identification of the branches used on it.
An ordinary tubular projection \(p_0\) also extends the cover
by the pullback \(U\times_{p_0,B}\widetilde B\). Its precise
comparison with \eqref{eq:nc:labelling-pullback} is obtained as follows. Normalize its
tubular map \(\tau_0\), and apply \eqref{eq:nc:dilation-contraction} to
\(\tau_0^{-1}\tau\), without imposing the arrangement condition
on this particular transition. The same formula and proof
give a family \(\tau_t\) from \(\tau_0\) to \(\tau\).
After common shrinking put \(p_t=\pi_E\tau_t^{-1}\).
Lift the path \(t\mapsto p_t(x)\) uniquely to
\(\widetilde B\), starting at a specified point above \(p_0(x)\).
Its endpoint defines an isomorphism
\[
 U\times_{p_0,B}\widetilde B
 \longrightarrow U\times_{p_1,B}\widetilde B .
\]
Local evenly covered neighborhoods give continuity of this
map and its reverse-path inverse. The paths over \(B\) are
constant, so the isomorphism restricts to the identity there.
This identifies the extended cover with the cover carrying
the branch identification supplied by \eqref{eq:nc:all-flag-preimages} and \eqref{eq:nc:labelling-pullback}.
For a labeling \(\ell:R\to\{\text{local branches}\}\) and a
permutation \(\sigma\), the deck map is
\((\ell,v)\mapsto(\ell\circ\sigma^{-1},v)\).
The resulting action on the diagrams sends
\[
 (S,T)\longmapsto(\sigma S,\sigma T),\qquad
 E^*_{S,T}\longrightarrow E^*_{\sigma S,\sigma T},\qquad
 Q_T^*\longrightarrow Q_{\sigma T}^*.
 \]
The quotient, inclusion, and forgetting maps commute with
these actual permutation maps.
The dilations, \eqref{eq:nc:hadamard-formula}, and the contractions commute with them
as well. Metrics and positive radius functions can be chosen
invariant. Hence the full diagram and all its homotopies
descend along this finite covering. Local patterns are
retained in the associated incidence family; invariant
patterns give global objects.

For proper \'{e}tale orbifolds, finite averaging gives invariant
Hermitian metrics, normal splittings, and kernel-flag-preserving affine
connections in each chart. Averaging preserves the last
condition because the chart group preserves every specified kernel
immersion. Choose the divisor-line connections equivariantly as well.
An invariant partition of unity patches the connections:
chart functions are first averaged, and their locally finite
sum is normalized. The corresponding exponential maps, the intrinsic normal maps, and
the divisor-section correction commute with chart changes.
The inverse-function argument gives equivariant diffeomorphism
germs. The compact-base shrinking argument is unchanged on
the orbit space, using finitely many charts over each compact
set. It produces a single orbifold tubular germ.

The fixed normalization on \(B\), including its isotropy
identification, ensures that the transition maps are the
equivariant representatives used in \eqref{eq:nc:dilation-contraction}. There is also an
exact check on changes of representative. The unit arrows
of an \'{e}tale groupoid form an open submanifold of its arrow
manifold: the unit section is locally an inverse to the
\'{e}tale source map. A natural automorphism restricting to
the specified identity on \(B\) therefore takes values in
unit arrows on a neighborhood of \(B\), by continuity.
It is the identity as a relative germ. This verifies the
relative normalization used in the contraction, without
discarding any stabilizer in the orbifold itself.

\par\medskip\noindent\textbf{Action charts and a pattern's stabilizer.}\enspace
Let \(G\) be the finite chart group, acting on the specified branch labels
\(R\), and put \(p=(S,T)\). Write
\[
 G_p=\{g\in G:gS=S,\ gT=T\},\qquad
 X_p=E^*_{S,T},\qquad Z_p=Q_T^*.
\]
The ambient action gives the exact maps
\[
 g:X_p\longrightarrow X_{gp},\qquad
 g:Z_p\longrightarrow Z_{gp},
\]
where \(gp=(gS,gT)\); the second map also carries the pattern tag.
Each map has inverse \(g^{-1}\). On a fixed pattern the acting group is
therefore \(G_p\), and the quotient comparison is the actual map
\begin{equation}
 EG\times_{G_p}X_p\longrightarrow EG\times_{G_p}Z_p,
 \qquad [e,x]\longmapsto[e,q_Tx].
 \label{eq:nf:pattern-stabilizer-quotient}
\end{equation}
Here \(EG\) is a free contractible right \(G\)-space; its restriction is
also a free contractible right \(G_p\)-space. Thus the same model can be
used throughout these formulas.

The full chart group acts on the tagged orbit families
\[
 \mathcal X_{Gp}=\coprod_{p'\in Gp}X_{p'},\qquad
 \mathcal Z_{Gp}=\coprod_{p'\in Gp}Z_{p'}.
\]
The tags are retained even when two underlying geometric subsets overlap.
There are explicit \(G\)-equivariant isomorphisms
\begin{equation}
 \Theta_X:G\times_{G_p}X_p\longrightarrow\mathcal X_{Gp},
 \qquad [g,x]\longmapsto(gp,gx),
 \label{eq:nf:pattern-induced-family}
\end{equation}
and the same formula \(\Theta_Z\) for the quotient family.
We use the relation \([gh,x]=[g,hx]\) for \(h\in G_p\).
The displayed formula respects this relation, since
\((gh)p=gp\). Its inverse sends a tagged point \((p',x')\) to
\begin{equation}
 [g,g^{-1}x']\qquad\text{for any \(g\) with \(gp=p'\)}.
 \label{eq:nf:pattern-induced-inverse}
\end{equation}
Replacing \(g\) by \(gh\), with \(h\in G_p\), gives the same class,
so this is well-defined. On each component choose one such \(g\);
then \eqref{eq:nf:pattern-induced-family} and \eqref{eq:nf:pattern-induced-inverse} are smooth inverse maps. Equivariance is the
identity
\(\Theta_X([kg,x])=(kgp,kgx)=k\Theta_X([g,x])\).

The corresponding Borel comparison is the actual isomorphism
\begin{equation}
 EG\times_G(G\times_{G_p}X_p)
    \longrightarrow EG\times_{G_p}X_p,\qquad
 [e,[g,x]]\longmapsto[eg,x],
 \label{eq:nf:pattern-borel-isomorphism}
\end{equation}
with inverse
\begin{equation}
 [e,x]\longmapsto[e,[1,x]].
 \label{eq:nf:pattern-borel-inverse}
\end{equation}
The \(G\)-relation gives the same value from
\([ek,[g,x]]\) and \([e,[kg,x]]\). The \(G_p\)-relation gives the
same value from \([e,[gh,x]]\) and \([e,[g,hx]]\). The inverse is
well-defined for the same reason. Composing the two formulas gives the
identity; for the other composite use
\([eg,[1,x]]=[e,[g,x]]\).
Identical formulas apply to the quotient family. Under \eqref{eq:nf:pattern-induced-family}--\eqref{eq:nf:pattern-borel-inverse},
the comparison of the two full orbit families becomes precisely \eqref{eq:nf:pattern-stabilizer-quotient},
because both routes send a representative \([e,[g,x]]\) to
\([eg,q_Tx]\).

The splitting \(s:Q\to E\) may be chosen \(G\)-equivariantly.
Extension by zero from the coordinates in \(T\) is \(G_p\)-equivariant.
Consequently \(s_T:Z_p\to X_p\) and
\[
 H_u(x)=(1-u)x+u\,s_Tq_Tx
\]
are \(G_p\)-equivariant, with \(q_Ts_T=\operatorname{id}\).
The required coordinates remain fixed and nonzero, so these give the
actual inverse and inverse homotopies of \eqref{eq:nf:pattern-stabilizer-quotient}. Inducing them by
\(G\times_{G_p}(-)\) and using \eqref{eq:nf:pattern-induced-family}--\eqref{eq:nf:pattern-borel-inverse} gives the inverse and homotopies
for the full tagged orbit-family comparison. The formulas for sector
inverse coherences, radius homotopies and compact-family tubular
comparisons are equivariant for the same group actions and induce the
same orbit-family maps.

Isotropy is retained by these constructions. The stabilizer of the
tagged point \((p,x)\) is
\[
 \{h\in G_p:hx=x\}.
\]
The corresponding stabilizer at \((gp,gx)\) is its conjugate by \(g\).
On action groupoids the inclusion from the \(G_p\)-chart sends
\(x\) to \([1,x]\) and an arrow \(h\) to the arrow with that same label.
Every object \([g,x]\) is joined to \([1,x]\) by the arrow \(g\).
An arrow between two objects of the form \([1,x]\), \([1,y]\) has label
in \(G_p\), because it preserves their pattern tag; its endpoint equation
is \(y=hx\). This gives the actual equivalence of these presenting
groupoids, including ineffective arrows. The displayed Borel maps
realize its classifying-space comparison.

For the full pattern \(p=(R,R)\), one has \(G_p=G\), so \eqref{eq:nf:pattern-stabilizer-quotient} is the
original full-group formula. The same applies to every \(G\)-invariant
pattern. Kernel flag terms carry the full group action specified on
those invariant suborbifolds. General local patterns are represented
by \eqref{eq:nf:pattern-stabilizer-quotient} or, equivalently, by the full tagged orbit families, as required
by the associated incidence-family statement.

\par\medskip\noindent\textbf{Explicit test of the fixed-pattern action.}\enspace
Take \(M=\mathbb C^2\), \(B=Z=\{0\}\), its two coordinate divisors,
and \(G=\mathbb Z/2\) acting by
\[
 \gamma(x,y)=(y,x).
\]
For \(S=T=\{1\}\), the selected sector is
\[
 X_p=\{(x,0):x\ne0\}.
\]
Its point \((1,0)\) is sent to \((0,1)\), which belongs to
\(X_{\gamma p}\) and does not belong to \(X_p\).
Thus this ambient \(G\)-action does not restrict to an action on that
single selected sector. Its pattern stabilizer is the trivial subgroup.
The two tagged punctured axes, with the interchange action, are exactly
\(G\times_{G_p}X_p\) by \eqref{eq:nf:pattern-induced-family}. These maps exhibit the necessary pattern
tags and the precise action used in \eqref{eq:nf:pattern-stabilizer-quotient}--\eqref{eq:nf:pattern-borel-inverse}.

For \(T=\varnothing\), the quotient is \(E_S\to B\) and
the affine homotopy is contraction to the zero section.
For \(R=\varnothing\), one has \(Z=M\), \(Q=0_B\), and
\(E=A\); the comparison is the unpunctured tubular one.
For a point orbifold \([*/G]\) it reads
\(EG\times_G A\simeq BG\).
For \(B=\varnothing\), all bundle spaces are empty, and the
empty neighborhood is cofinal in the shrinking system.
These are the stated degenerate cases of the same maps.

Finally, invariant Hermitian norms identify the homotopy type
of \(Q^*\) with its unit-circle bundle by the deformation
\[
 (z_\alpha)\longmapsto
 \left(\left(1-u+\frac{u}{\|z_\alpha\|}\right)z_\alpha\right)_\alpha.
\]
It commutes with coordinate forgetting and branch permutations.
For norms \(h,h'\), the map between the unit-circle bundles is
\(z_\alpha\mapsto z_\alpha/\|z_\alpha\|_{h'}\);
these maps compose exactly for three norms. The rank-zero
torus fiber is the point \((S^1)^0\).
\par\medskip\noindent\textbf{Exact boundary of the geometric dictionary.}\enspace 
The actual nested kernel chain and \eqref{eq:nc:upper-incidence-dictionary} identify the flag terms covered by the
theorem. A general intermediate immersion above \(Z\)
does not, from its normal exact sequence alone, supply \eqref{eq:nc:upper-incidence-dictionary}.
There is an explicit obstruction to a universal statement
without that geometric identification. Let
\[
 M=\mathbb C^2,\quad B=Z=\{0\},\quad
 D_x=\{x=0\},\quad D_y=\{y=0\},\quad
 Y=\{y=x^2\}.
 \]
The normal subspace \(N_{B/Y}\subset N_{B/M}\) is the
\(x\)-axis, which is also the normal hyperplane belonging
to \(D_y\).
A tubular germ preserving the divisor arrangement must
take that hyperplane to \(D_y\); preserving the additional
geometric flag would require the same germ to take it to
\(Y\). These demands imply equality of the two image germs.
But \((t,t^2)\in Y\) lies outside \(D_y\) for every nonzero
small \(t\), so their image germs are unequal.
This proves the failure of that unspecified extension by
the exact required map.

\end{proof}

\paragraph{The original normal sequence and its indices.}
The filtration in cote \(147\), printed page \(172\), equation
\((282)\), has geometric terms: equation \((283)\) identifies them
with normal bundles of the indicated local immersions.
Equations \((285)\) and \((288)\), on printed pages \(172\)--\(173\),
give the normal sequences of composable local immersions
\cite[cote~147]{GrothCote147}.
We use the geometric sequence in \((288)\) to fix the order of its
terms:
\begin{equation}
 B\longrightarrow Z\longrightarrow M,\qquad
 0\longrightarrow A=N_{B/Z}
 \longrightarrow E=N_{B/M}
 \xrightarrow{q}Q=N_{Z/M}|_B\longrightarrow0.
 \label{eq:nc:geometric-flag-sequence}
\end{equation}
All constructions are on the specified local incidence branches.
Every finite chain of these local immersions becomes a chain of
embeddings on sufficiently small incidence charts. The incidence
chart and its branch identifications remain part of the objects.
The prime-indexed notation in \((286)\)--\((287)\) does not
consistently determine this order: with the rank annotations
of \((282)\) and the written prime inequality, its displayed
left term can have larger rank than its middle term.
Equation \eqref{eq:nc:geometric-flag-sequence} instead uses the actual maps
\[
 TZ|_B/TB\ \lhook\joinrel\longrightarrow\ TM|_B/TB
 \longrightarrow TM|_B/TZ|_B.
\]
The quotient rank is \(\operatorname{rank}E-\operatorname{rank}A\).
This formulation keeps the geometric sequence \((288)\) with the primes as in the manuscript.

The rank conflict has the following explicit normal-flag test.
For the inclusions
\(B=\{0\}\subset Z=\mathbb C\times\{0\}\subset M=\mathbb C^2\),
write \(\mathcal F_1=\mathbb C\subset\mathcal F_2=\mathbb C^2\).
The written choice \(d_0''=1<d_0'=2\) would require a linear
monomorphism \(\mathcal F_2\to\mathcal F_1\).
Every such linear map has the form \((x,y)\mapsto ax+by\).
For \((a,b)\ne(0,0)\), the nonzero vector \((-b,a)\) belongs
to its kernel; for \((a,b)=(0,0)\), its kernel is all of
\(\mathbb C^2\). Thus the displayed first arrow cannot be
injective with these written ranks and indices.
The actual tangent-quotient sequence for the specified immersions is
\[
 0\longrightarrow\mathbb C
 \xrightarrow{\ z\mapsto(z,0)\ }\mathbb C^2
 \xrightarrow{\ (x,y)\mapsto y\ }\mathbb C
 \longrightarrow0.
\]
Its first map identifies the kernel of its second, and its second
map is surjective. This is the concrete geometric sequence used by
the theorem. The index conflict and this exact replacement are
recorded without choosing an emendation of the handwritten primes.

Equations \((290)\)--\((291)\) are on printed page \(174\),
scan \(175\): their inverse-image puncture and additive
torsor are the actual maps \(E^*=q^{-1}(Q^*)\to Q^*\) used above.
The original discussion on printed page \(175\) qualifies its proposed
comparison and asks about its canonical ambiguity. The proved
comparison here is an equivalence of prospace diagrams with the
displayed coherent homotopies; no chosen neighborhood homeomorphism
is attributed to that discussion. The geometric dictionary retains
the actual kernel immersions and corresponding upper divisor
incidences. The explicit parabola example decides the broader all-upper-immersions reading; it does not decide which incidence class the manuscript intends.

\begin{correction}[the normal-sequence prime indices]
\label{corr:grothendieck-the-normal-sequence-prime-indices}
\findingfield{Source and version}{
Alexander Grothendieck, manuscript cote~147, pp.~172--175 \cite[cote~147]{GrothCote147}.
}

\findingfield{What the source states}{
equations (282)--(288), especially (286)--(287), printed pp.~172--173. With the rank annotations of (282), the written choice \(d_0''=1<d_0'=2\) in the prime-indexed sequence requires a monomorphism \(\mathcal F_2\to\mathcal F_1\), for \(\mathcal F_1=\mathbb C\subset\mathcal F_2=\mathbb C^2\).
}

\findingfield{Kind}{
inconsistent rank and prime assignment.
}

\findingfield{Evidence}{
For \(B=\{0\}\subset Z=\mathbb C\times\{0\}\subset M=\mathbb C^2\), every map \((x,y)\mapsto ax+by\) has the nonzero kernel vector \((-b,a)\) when \((a,b)\ne(0,0)\); the zero map has full kernel.
}

\findingfield{Repair}{
Use the geometric sequence (288), \(0\to N_{B/Z}\to N_{B/M}\to N_{Z/M}|_B\to0\), with maps \(TZ|_B/TB\to TM|_B/TB\to TM|_B/TZ|_B\). The example is \(z\mapsto(z,0)\), \((x,y)\mapsto y\). The intrinsic normal-flag comparison, geometric kernel immersions, puncture and torsor maps retain their printed scope. No emendation of the native primes or interpretation of an unspecified upper-immersion class is chosen.

See equation~\eqref{eq:nc:geometric-flag-sequence} (p.~\pageref{eq:nc:geometric-flag-sequence}); \ref{bv:nc:comparison} (p.~\pageref{bv:nc:comparison}).
}

\end{correction}
\sourcecredit{\citet[cote~147]{GrothCote147}.}

\space
\section{The full resolution of a coordinate link}\label{bv:rl:section}

A normal coordinate space with \(r\) independent complex parameters
has a coordinate-stratified spherical link.  Resolving that link
retains the angular variables at zero coordinates and the radial
ratios at all higher corners.  We compute the full resolved space,
its face projections, and its map back to the sphere.

The general boundary-fibration framework is described in
\cite[Definition 2, p.~251]{ALMP}, and its compact
Thom--Mather resolution theorem in
\cite[Theorem 6.3, pp.~48--49]{AlbinHodge}.
For conically smooth stratified spaces, the link and full unzip are
defined in \cite[Definitions 7.3.2--7.3.3, Corollary 7.3.7,
and Theorem 7.3.8, pp.~75--78]{AFTLocal}.
Here the comparison is supplied by explicit local coordinate maps;
every inverse, boundary projection, and homotopy used below is
written out.

\subsection{The coordinate sphere and the comparison maps}\label{bv:rl:s1}

Put \(E=\{1,\ldots,r\}\), where \(r\geq 1\). For a nonempty finite index set \(A\), write
\[
\Delta_A=\{(u_i)_{i\in A}:u_i\geq0,\ \sum_{i\in A}u_i=1\},
\qquad T^A=(S^1)^A.
\]
For \(\varnothing\neq J\subsetneq E\), the coordinate face
\[
F_J=\{u\in\Delta_E:u_j=0\text{ for every }j\in J\}
\]
has codimension \(|J|\). The construction blows up precisely the faces with \(2\leq |J|\leq r-1\), in decreasing order of \(|J|\), or equivalently increasing face dimension. At each later stage the center is the proper transform: the closure of the inverse image of the original face away from the preceding centers.

Let \(P_E\) denote the resulting space and let
\[
b:P_E\longrightarrow\Delta_E
\]
be the composite of the displayed radial blowdowns. Thus \(P_E=P_{r-1}\) when the radial factor is indexed by its dimension. The sphere map to be computed is
\[
\beta_E:T^E\times P_E\longrightarrow S^{2r-1},\qquad
\beta_E(\theta,p)_i=
\frac{b_i(p)\theta_i}{\bigl(\sum_{h\in E}b_h(p)^2\bigr)^{1/2}},
\]
where \(\theta_i\in S^1\). The denominator is positive because the nonnegative coordinates of \(b(p)\) sum to one.

The construction below produces a homeomorphism \(H:P_E\to Q\) onto a compact convex polytope. The map \(b\) is retained throughout. In coordinates on \(Q\), its expression is \(b\circ H^{-1}\), which is the expression used whenever the contraction is transferred back to \(P_E\).

\begin{theorem}[The full resolved coordinate link]\label{bv:rl:main}
The specified iterated radial blow-up \(P_E\) is a compact manifold
with corners, diffeomorphic to a simple convex polytope.  It has
a contraction \(C_t\) fixing an interior point \(p_*\).

The full recursive resolution of the coordinate-stratified sphere
\(S^{2r-1}\subset\mathbb C^E\), with all angular and radial-ratio
coordinates retained, is
\[
 \widetilde L_E=T^E\times P_E,\qquad
 \beta_E(\theta,p)_i=
 \frac{b_i(p)\theta_i}{\bigl(\sum_hb_h(p)^2\bigr)^{1/2}}.
\]
For \(\varnothing\neq J\subsetneq E\) and \(K=E\setminus J\),
its named boundary face is
\[
 H_J\cong\widetilde L_K\times\widetilde L_J,
 \qquad s_J:H_J\longrightarrow\widetilde L_K,
\]
with \(s_J\) the first projection, and
\(\beta_E|_{H_J}=\iota_K\beta_Ks_J\).
All nonempty face intersections are indexed by strict chains of
such subsets; their product coordinates make every composite source
projection the corresponding projection on the remaining factors.

The angular projection \(\pi:\widetilde L_E\to T^E\) has the
section \(\iota(\theta)=(\theta,p_*)\) and the based homotopy
\((\theta,p,t)\mapsto(\theta,C_t(p))\), so it is a based
homotopy equivalence.
For \(r=1\), the spherical map \(\beta_1\) is the identity of
the circle.  For \(r\geq2\), its induced map on fundamental groups is
\[
 (\beta_E)_*:\mathbb Z^r\longrightarrow0,\qquad
 (n_1,\ldots,n_r)\longmapsto0.
\]
Thus the displayed spherical blowdown is not a homotopy equivalence
when \(r\geq2\).
\end{theorem}
\sourcecredit{\citet{AlbinHodge}, \citet{ALMP}, \citet{AFTLocal}. ALMP Definition~2, printed~251; Albin arXiv~1603.04106v1 Theorem~6.3, printed~48--49; AFT arXiv~1409.0501v6 Definitions~7.3.2--7.3.3, Corollary~7.3.7 and Theorem~7.3.8, printed~75--78.}

The following constructions prove the theorem with the original
blowdown fixed throughout.

\subsection{The closed graph of one radial blow-up}\label{bv:rl:s2}

Let \(Q\) be a full-dimensional compact simple convex polytope in an affine space \(\mathbb R^n\). A simple polytope has exactly \(n\) facets through each vertex; consequently the defining covectors of the facets through any of its faces are independent. Let a face \(F\) of codimension \(k\) be defined by the vanishing of its \(k\) containing facets, indexed by a set \(J\):
\[
F=\{x\in Q:x_j(x)=0\ (j\in J)\}.
\]
The affine functions \(x_j\) are nonnegative on \(Q\), and each vanishes precisely on its specified facet. Set
\[
\rho(x)=\sum_{j\in J}x_j(x).
\]
The replacement space is
\begin{equation}\label{bv:rl:eq-2-1}
B_FQ=
\{(x,v)\in Q\times\Delta_J:
x_j(x)=\rho(x)v_j\text{ for every }j\in J\}.
\end{equation}
It is a closed subset of a compact Hausdorff space, hence compact and Hausdorff. Its blowdown is \((x,v)\mapsto x\). When \(\rho(x)>0\), the vector \(v\) is uniquely \(x_j(x)/\rho(x)\), so this map restricts to a homeomorphism over \(Q\setminus F\). Over \(F\), the entire simplex \(\Delta_J\) is retained.

Near a point of \(F\), use the independent functions \(x_j\), the other incident facet functions, and complementary affine coordinates as a corner chart. In that chart, \eqref{bv:rl:eq-2-1} is exactly the replacement
\[
x_j=\rho v_j,\qquad
\rho\geq0,\quad v_j\geq0,\quad\sum_{j\in J}v_j=1,
\]
with the remaining coordinates unchanged. Its inverse records the retained \(v\), the value \(\rho=\sum_jx_j\), and the remaining coordinates. Thus the topology of \eqref{bv:rl:eq-2-1} is the radial-replacement topology in the radial construction. The construction in Section~\ref{bv:rl:s4} also proves directly that every point over \(F\) is a limit of points with positive \(\rho\); in particular \eqref{bv:rl:eq-2-1} is the closure of the ratio graph over \(Q\setminus F\).
For \(k=1\), the direction simplex is the single point \(v_1=1\).
Consequently the maps
\[
 Q\longrightarrow B_FQ,\quad x\longmapsto(x,1),
 \qquad B_FQ\longrightarrow Q,\quad(x,1)\longmapsto x
\]
are inverse diffeomorphisms and the latter is the original blowdown.
Thus including a codimension-one radial face replacement has this
explicit identity comparison; the construction of \(P_E\) needs only
the centers of codimension at least two.

\subsection{Lifting diffeomorphisms through a face blow-up}\label{bv:rl:s3}

A lift is needed at every stage of the iteration. Let \(h:Q\to Q'\) be a diffeomorphism of manifolds with corners carrying each named facet to its corresponding facet. Suppose \(F\) and \(F'\) are corresponding faces, with defining functions \(x_j\) and \(y_j\). Near their corresponding facets,
\begin{equation}\label{bv:rl:eq-3-1}
y_j\circ h=a_jx_j
\end{equation}
for positive smooth functions \(a_j\). To justify this factorization in a corner chart, divide a smooth function vanishing at \(x_j=0\) by \(x_j\) using
\[
f(x_j,z)=x_j\int_0^1
\frac{\partial f}{\partial x_j}(t x_j,z)\,dt.
\]
The same division for \(h^{-1}\), followed by composition, shows that the transverse factors are nonzero at the facet. They are positive because \(h\) carries the inward half-space to the inward half-space. Away from that facet the ratio is already positive. These local factorizations agree because they are equal on the dense interior.

For \((x,v)\in B_FQ\), put
\[
A(x,v)=\sum_{j\in J}a_j(x)v_j,\qquad
v'_j=\frac{a_j(x)v_j}{A(x,v)}.
\]
The denominator is positive, and
\begin{equation}\label{bv:rl:eq-3-2}
\widetilde h(x,v)=(h(x),v')
\end{equation}
is a map to \(B_{F'}Q'\), since its new radial parameter is
\[
\rho'=\sum_jy_j(h(x))=\rho A(x,v).
\]
Formula \eqref{bv:rl:eq-3-2} is smooth in replacement coordinates even at \(\rho=0\). The formula obtained from \(h^{-1}\) is its inverse: the corresponding positive factors are reciprocal at corresponding points and the normalizing sums cancel. Thus \eqref{bv:rl:eq-3-2} is a face-preserving corner diffeomorphism, and its square with the two blowdowns commutes.

The same formula proves invariance under positive changes of the facet defining functions. We use this proved lift, rather than assuming that an arbitrary topological homeomorphism lifts through a radial blow-up.

\subsection{A simultaneous normal collar}\label{bv:rl:s4}

Write the complete facet inequalities of \(Q\) as \(\ell_a\geq0\), with \(\ell_j=x_j\) for \(j\in J\). For \(y\in F\), let \(K_y\) be the other facets through \(y\). Independence of the covectors for \(J\cup K_y\) supplies constant affine vector fields \(w_j^y\), for \(j\in J\), with
\begin{equation}\label{bv:rl:eq-4-1}
d x_i(w_j^y)=\delta_{ij}\quad(i\in J),\qquad
d\ell_a(w_j^y)=0\quad(a\in K_y).
\end{equation}
Choose a small ambient neighborhood \(U_y\) on which every facet function not vanishing at \(y\) is strictly positive. Compactness of \(F\) gives a finite such cover. A smooth partition of unity \(\lambda_y\), subordinate to these neighborhoods on a neighborhood \(N\) of \(F\), defines
\[
V_j=\sum_y\lambda_y w_j^y.
\]
Then \(d x_i(V_j)=\delta_{ij}\) on \(N\). For \(a\notin J\), there is a smooth function \(c_{aj}\) on \(N\) with
\begin{equation}\label{bv:rl:eq-4-2}
d\ell_a(V_j)=\ell_a c_{aj}.
\end{equation}
Indeed, the summand for a patch with \(a\in K_y\) is zero. On every other patch \(\ell_a>0\), so divide that summand by \(\ell_a\). The subordinate supports allow its smooth extension by zero outside the patch, and summing gives \(c_{aj}\).

For \(v\in\Delta_J\), define \(W_v=\sum_jv_jV_j\). Multiply these fields by a smooth compactly supported cutoff equal to one near a smaller neighborhood of \(F\), and extend them to the ambient affine space. The resulting fields have globally defined flows \(\phi_v^t\), depending smoothly on \(v\), the initial point, and \(t\). Only their behavior where the cutoff is one will be used.

There is a common number \(a>0\) for all the following flows. To check this explicitly, choose a small metric neighborhood of the compact set \(F\) whose closure lies where the cutoff is one, and choose a bound \(M\) for all the extended fields. The zero set of \(\rho\) on \(Q\) is \(F\), so compactness of \(Q\) implies that \(\{\rho\leq a\}\) lies in any prescribed neighborhood of \(F\) once \(a\) is small. Further decrease \(a\) so that a trajectory of length at most \(a\) moves by less than the remaining distance to the boundary of the cutoff-one neighborhood. This controls both forward trajectories starting on \(F\) and backward trajectories starting on \(\{\rho\leq a\}\).

On these trajectories, \eqref{bv:rl:eq-4-1} and \eqref{bv:rl:eq-4-2} give
\begin{equation}\label{bv:rl:eq-4-3}
x_j(\phi_v^t(x))=x_j(x)+t v_j,
\end{equation}
and
\begin{equation}\label{bv:rl:eq-4-4}
\ell_a(\phi_v^t(x))=
\ell_a(x)\exp\!\left(
\int_0^t\sum_jv_jc_{aj}(\phi_v^s(x))\,ds
\right)
\quad(a\notin J).
\end{equation}
In particular all other facet signs and zero sets are preserved, in both time directions. Starting at \(y\in F\) and taking \(0\leq t\leq a\) gives a point of \(Q\) with \(x_j=t v_j\) and \(\rho=t\). Conversely, for \(x\in Q\) with \(0<\rho(x)\leq a\), take \(v_j=x_j(x)/\rho(x)\). Flowing backward for time \(\rho(x)\) stays in \(Q\) and reaches \(F\).

Consequently
\begin{equation}\label{bv:rl:eq-4-5}
\Phi:F\times\Delta_J\times[0,a]\longrightarrow
(B_FQ)|_{\rho\leq a},\qquad
\Phi(y,v,t)=(\phi_v^t(y),v)
\end{equation}
has the actual inverse
\begin{equation}\label{bv:rl:eq-4-6}
(x,v)\longmapsto
\bigl(\phi_v^{-\rho(x)}(x),v,\rho(x)\bigr).
\end{equation}
These formulas are smooth in the replacement coordinates. They preserve every remaining named face by \eqref{bv:rl:eq-4-4}. Taking \(t\downarrow0\) in \eqref{bv:rl:eq-4-5} proves the graph-closure assertion in Section~\ref{bv:rl:s2}.

\subsection{The map to a convex truncation and its inverse}\label{bv:rl:s5}

Let \(m\) be the smallest positive value of \(\rho\) at a vertex of \(Q\) outside \(F\); it exists and is positive. Choose
\[
0<\epsilon<\min(a/4,m/2)
\]
and set \(Q_\epsilon=Q\cap\{\rho\geq\epsilon\}\). This is a compact convex polytope.

Choose a smooth function \(\psi:[0,a]\to[0,1]\) equal to zero on \([0,a/2]\) and equal to one near \(a\). Put
\begin{equation}\label{bv:rl:eq-5-1}
I=\int_0^a\psi(s)\,ds,\qquad
c=\frac{a-\epsilon-I}{a-I},\qquad
\vartheta(t)=\epsilon+ct+(1-c)\int_0^t\psi(s)\,ds.
\end{equation}
Here \(I\leq a/2\), so \(0<c<1\). We have
\[
\vartheta(0)=\epsilon,\quad
\vartheta(a)=a,\quad
\vartheta'(t)=c+(1-c)\psi(t)>0.
\]
Because the derivative is one near \(a\) and \(\vartheta(a)=a\), the function is exactly \(t\) near \(a\). It is therefore a smooth diffeomorphism from \([0,a]\) to \([\epsilon,a]\) that joins the identity smoothly at the outer end.

Define
\[
T_F:B_FQ\longrightarrow Q_\epsilon
\]
by
\begin{equation}\label{bv:rl:eq-5-2}
T_F\bigl(\Phi(y,v,t)\bigr)=\phi_v^{\vartheta(t)}(y)
\quad(0\leq t\leq a),
\end{equation}
and by the original point \(x\) where \(\rho(x)\geq a\). The two definitions agree on a neighborhood of their overlap. For \(q\in Q_\epsilon\) with \(s=\rho(q)\leq a\), its inverse is given by
\begin{equation}\label{bv:rl:eq-5-3}
v_j=\frac{x_j(q)}s,\quad
y=\phi_v^{-s}(q),\quad
t=\vartheta^{-1}(s),\quad
T_F^{-1}(q)=\Phi(y,v,t).
\end{equation}
Outside that collar the inverse is the unique positive-radius lift of \(q\). Formulas \eqref{bv:rl:eq-5-2} and \eqref{bv:rl:eq-5-3} prove continuity, bijectivity, and smoothness in the corner coordinates without an appeal to a classification theorem.

The front face \(t=0\) maps to the new facet \(\rho=\epsilon\). Its defining function pulls back to \(\vartheta(t)-\epsilon\), a positive smooth multiple of \(t\). For an original facet indexed by \(j\in J\), its proper transform is \(v_j=0\), and the target defining function pulls back to \(\vartheta(t)v_j\), again a positive smooth multiple. Every other facet is preserved by \eqref{bv:rl:eq-4-4}, with a positive smooth transverse factor. Thus \(T_F\) is a diffeomorphism respecting the complete facet labels and can be lifted at the next stage by Section~\ref{bv:rl:s3}.

At a point \(\Phi(y,v,0)\) of the front face, the original blowdown is \(y\), whereas \eqref{bv:rl:eq-5-2} is \(\phi_v^\epsilon(y)\). These are the precise two maps. Under this diffeomorphism the blowdown is the composite of \(T_F^{-1}\) and the original projection, as required.

\subsection{Simplicity and the surviving faces}\label{bv:rl:s6}

The choice \(\epsilon<m\) leaves every vertex outside \(F\) on the retained side and removes every vertex of \(F\). No old vertex lies on the new cutting hyperplane. A new vertex must lie where that hyperplane meets an edge of \(Q\). To see this, let the smallest old face containing the point in its relative interior have dimension \(d\). If \(d\geq2\), a single nonconstant affine equation leaves local dimension at least one. If the equation were constant on that face, it would equal its value at the vertices, contradicting the choice of \(\epsilon\). Thus \(d=1\).

Such an edge crosses the cutting hyperplane only when one endpoint lies in \(F\) and the other lies outside \(F\). At its crossing point there are \(n-1\) independent old incident facet covectors. The new covector \(d\rho\) is independent of them because \(\rho\) varies along that edge. Hence the new vertex is simple. The old retained vertices are still simple. This proves that \(Q_\epsilon\) is simple. It is full-dimensional since it contains interior points of \(Q\) with \(\rho>\epsilon\).

Let \(G\) be an old face not contained in \(F\). It has a vertex outside \(F\), so \(G\cap Q_\epsilon\) is nonempty and has the same dimension as \(G\). The face-preservation formulas in Section~\ref{bv:rl:s5} identify the proper transform of \(G\) exactly with \(G\cap Q_\epsilon\). For completeness, in the collar model the old facet equations defining \(G\) become \(v_j=0\) for the relevant \(j\in J\) and the remaining facet equations on \(y\). Every point satisfying them at \(t=0\) is approached through the same equations with \(t>0\), by \eqref{bv:rl:eq-4-4}. This proves equality with the proper transform, rather than merely containment in the indicated face.

At the prescribed stage of the iteration, a later original face has greater dimension than the current center, or is a distinct face of the same dimension. It is therefore never contained in the current center. Its transform remains a face of the new simple polytope. This proves inductively that every center required by the specified construction is available, with its full corner structure, at the moment it is used.

\subsection{Iteration and the order of disjoint centers}\label{bv:rl:s7}

Begin with the simple polytope \(Q_0=\Delta_E\). Suppose the blow-ups already made have been identified with a simple convex polytope \(Q_h\) by a diffeomorphism respecting all named faces and the proper transforms of the remaining centers. Lift that diffeomorphism through the next face blow-up by \eqref{bv:rl:eq-3-2}, and then apply \eqref{bv:rl:eq-5-2} to the corresponding face of \(Q_h\). Section~\ref{bv:rl:s6} proves the induction hypothesis for the next stage. After finitely many stages this gives
\begin{equation}\label{bv:rl:eq-7-1}
H:P_E\xrightarrow{\ \cong\ }Q_N,
\end{equation}
where \(Q_N\) is a compact full-dimensional simple convex polytope. Its inverse is the finite composite of the explicit inverse maps \eqref{bv:rl:eq-3-2} for \(h^{-1}\) and \eqref{bv:rl:eq-5-3}.

Here is also the exact reason for the stated freedom at equal face dimensions. For two distinct coordinate faces \(F_J\) and \(F_L\) of the same dimension, a nonempty intersection is \(F_{J\cup L}\), of smaller dimension. It has already been blown up. At that blow-up, a point of the proper transform of \(F_J\) has direction coordinates zero on \(J\), and a point of the proper transform of \(F_L\) has them zero on \(L\). A common point would have every coordinate in \(J\cup L\) zero, contrary to the sum-one equation. Thus the two transforms are disjoint. If their original intersection is empty, they remain disjoint under inverse image. Later blow-ups cannot join disjoint closed transforms.

More generally, this argument separates any two incomparable original coordinate faces when their smaller intersection is processed. The equations are unchanged by earlier nested radial replacements: they multiply shared normal coordinates by common nonnegative radial factors, and the new direction coordinates still satisfy their sum-one equation.

For disjoint centers, choose disjoint neighborhoods. In either processing order, the construction has the same unchanged complement and the same two replacement pieces, attached by the same positive-radius identifications. The identity on these three pieces gives a homeomorphism between the two orders and commutes with the blowdowns. This proves the order-independence needed in the radial construction.

The choices of neighborhoods, partitions, and small cuts in \eqref{bv:rl:eq-7-1} do not enter the definition of \(b\). The expression of that fixed map on \(Q_N\) is
\begin{equation}\label{bv:rl:eq-7-2}
b_H=b\circ H^{-1}:Q_N\to\Delta_E.
\end{equation}

\subsection{The contraction of the radial factor}\label{bv:rl:s8}

Let \(q_*\) be the average of all vertices of \(Q_N\). Each facet defining function is nonnegative on every vertex and positive at some vertex, so it is strictly positive at \(q_*\). Thus \(q_*\) is in the interior. Put \(p_*=H^{-1}(q_*)\). The formula
\begin{equation}\label{bv:rl:eq-8-1}
C_t(p)=H^{-1}\bigl((1-t)H(p)+tq_*\bigr),
\qquad 0\leq t\leq1,
\end{equation}
is a continuous contraction of \(P_E\) to \(p_*\), with
\[
C_0=\operatorname{id},\qquad C_1(p)=p_*,
\qquad C_t(p_*)=p_*.
\]
Every blown-up center lies in the boundary. Consequently the original blowdown restricts to a homeomorphism from the interior of \(P_E\) to the interior of \(\Delta_E\). In particular \(b_i(p_*)>0\) for every \(i\).

When \(r=1\), the simplex and \(P_E\) are a single point and \eqref{bv:rl:eq-8-1} is the constant contraction. When \(r=2\), there are no faces of codimension at least two to process, so \(P_E=\Delta_E\) is the interval, \(H\) may be the identity, and \eqref{bv:rl:eq-8-1} is its affine contraction to the midpoint. These cases use no missing center or empty simplex.

\subsection{Angular coordinates and spherical normalization}\label{bv:rl:s9}

Put
\[
\mathbb S^+_E=\{(t_i)_{i\in E}:t_i\geq0,\ \sum_it_i^2=1\}.
\]
The maps
\begin{equation}\label{bv:rl:eq-9-1}
\lambda:\Delta_E\to \mathbb S^+_E,\qquad
\lambda(u)=\frac{u}{\|u\|_2},
\qquad
\lambda^{-1}(t)=\frac{t}{\sum_it_i}
\end{equation}
are continuous and inverse to each other; both denominators are strictly positive. They preserve every coordinate zero set.

Before the further ratio blow-ups, retaining every angular coordinate gives the compact manifold with corners \(T^E\times\Delta_E\) and the map
\begin{equation}\label{bv:rl:eq-9-2}
\beta_E^0(\theta,u)_i=\lambda_i(u)\theta_i.
\end{equation}
It is surjective. Two points have the same image exactly when their simplex coordinates agree and their angular coordinates agree for every positive simplex coordinate. Thus the only identifications made by \eqref{bv:rl:eq-9-2} are the arbitrary angular choices at coordinates whose radii vanish. The induced map from this explicit quotient to the sphere is a continuous bijection from a compact space to a Hausdorff space, hence a homeomorphism.

Here are local coordinates verifying that \eqref{bv:rl:eq-9-2} is the angular resolution of the coordinate-zero stratification. Fix a proper nonempty set \(J\subset E\) and set \(K=E\setminus J\). The stratum having precisely the zero coordinates \(J\) is
\[
X_K^\circ=\{\eta\in S^{2|K|-1}:\eta_k\neq0\text{ for all }k\in K\}.
\]
For a point on that stratum, choose an open neighborhood \(B\) in \(X_K^\circ\), with all its coordinate moduli bounded below by a positive number after shrinking around the point. For \(w\in\mathbb C^J\) with \(\|w\|_2<\epsilon<1\), the actual normal chart is
\begin{equation}\label{bv:rl:eq-9-3}
(\eta,w)\longmapsto
\bigl(w,\sqrt{1-\|w\|_2^2}\,\eta\bigr)
\in\mathbb C^J\times\mathbb C^K.
\end{equation}
Its inverse is
\[
w=z_J,\qquad
\eta=\frac{z_K}{\|z_K\|_2}.
\]
Replace each \(w_j\) by \(t_j\theta_j\), with \(t_j\geq0\) and \(\theta_j\in S^1\), retaining \(\theta_j\) at \(t_j=0\). The coordinates in \(K\) have uniquely determined phases. This is precisely the local product of polar-coordinate replacements described globally by \eqref{bv:rl:eq-9-1} and \eqref{bv:rl:eq-9-2}.

Every radial face blow-up commutes with this torus product by a literal map of replacement spaces:
\begin{equation}\label{bv:rl:eq-9-4}
B_{T^E\times F}(T^E\times Q)
\longrightarrow T^E\times B_FQ,\qquad
((\theta,x),v)\longmapsto(\theta,(x,v)).
\end{equation}
The defining equations are identical and independent of \(\theta\), and the displayed map has the evident continuous inverse. Its square with the blowdowns commutes. Iterating \eqref{bv:rl:eq-9-4} proves that the space after all the specified ratio replacements is exactly \(T^E\times P_E\), with composite blowdown
\begin{equation}\label{bv:rl:eq-9-5}
\beta_E=\beta_E^0\circ(\operatorname{id}_{T^E}\times b).
\end{equation}
In particular the original formula in the specified construction is retained.

\subsection{Global ratio coordinates and explicit pivot charts}\label{bv:rl:s10}

The following coordinate model makes every recursive face map explicit. For each nonempty \(S\subseteq E\), write \(\Delta_S\) for its simplex, including one-point simplices when \(|S|=1\). On the interior of \(\Delta_E\), define
\[
R_S(u)_i=\frac{u_i}{\sum_{h\in S}u_h}\quad(i\in S).
\]
Let
\begin{equation}\label{bv:rl:eq-10-1}
\mathcal R_E=
\overline{\{(R_S(u))_{\varnothing\neq S\subseteq E}:
u\in\operatorname{int}\Delta_E\}}
\ \subseteq\
\prod_{\varnothing\neq S\subseteq E}\Delta_S .
\end{equation}
The factor \(S=E\) records \(u\) itself, and the singleton factors are constant. We identify the prescribed iterated blow-up with this model by explicit charts.

First choose an index \(\sigma_r\) for which \(u_{\sigma_r}>0\). These open sets cover the simplex. On this open set put \(x_i=u_i/u_{\sigma_r}\), for \(i\neq\sigma_r\). It is an actual corner chart with range \([0,\infty)^{r-1}\), inverse
\[
u_{\sigma_r}=\frac1{1+\sum_{i\neq\sigma_r}x_i},
\qquad
u_i=\frac{x_i}{1+\sum_{h\neq\sigma_r}x_h}.
\]
All centers whose zero-index set contains \(\sigma_r\) are absent from this chart. The first center present, when \(r-1\geq2\), is the origin of its full remaining orthant, indexed by \(A=E\setminus\{\sigma_r\}\).

For clarity, the projective chart of this one radial blow-up is as follows. On the open part of its direction simplex where \(v_p>0\), use
\[
q=x_p=\rho v_p,\qquad
y_i=\frac{v_i}{v_p}\quad(i\neq p).
\]
Its inverse is
\[
\rho=q\left(1+\sum_{i\neq p}y_i\right),\quad
v_p=\frac1{1+\sum_{i\neq p}y_i},\quad
v_i=\frac{y_i}{1+\sum_{h\neq p}y_h}.
\]
These are inverse smooth corner maps, including \(q=0\), and the blowdown is \(x_p=q\), \(x_i=q y_i\). The positive pivot sets \(v_p>0\) cover the direction simplex.

Choose the pivot \(p=\sigma_{r-1}\). In this chart, the proper transform of a remaining coordinate center with \(p\) among its zero indices is absent, since it would require \(v_p=0\). Every remaining center whose indices avoid \(p\) is exactly the coordinate face \(y_i=0\) for those indices, with the coordinate \(q\) free. Thus the remaining operations are the identical radial procedure on the smaller orthant in the variables \(y_i\), with a product factor \([0,\infty)\) for \(q\). Choose its next pivot \(\sigma_{r-2}\), and continue. The procedure stops with one ordinary nonnegative coordinate, since codimension-one faces are not blown up. Positive rescalings from the simplex coordinates to the displayed orthant coordinates lift by Section~\ref{bv:rl:s3} and commute with the original blowdown.

Consequently the iterated space is covered by charts indexed by permutations \(\sigma=(\sigma_1,\ldots,\sigma_r)\) of \(E\), with coordinates
\[
(t_1,\ldots,t_{r-1})\in[0,\infty)^{r-1}.
\]
In such a chart the fixed original blowdown is
\begin{equation}\label{bv:rl:eq-10-2}
b_{\sigma_i}(t)=
\frac{\prod_{h=i}^{r-1}t_h}{D(t)}
\quad(1\leq i\leq r),\qquad
D(t)=\sum_{a=1}^r\prod_{h=a}^{r-1}t_h,
\end{equation}
where an empty product equals one. This formula follows by substituting the successive equations \(x_i=q y_i\). In particular \(D(t)\geq1\). The coordinate hypersurface \(t_i=0\) is exactly the named face \(G_{\{\sigma_1,\ldots,\sigma_i\}}\): for \(i\geq2\) it is the front at that normal-center step, and for \(i=1\) it is the retained last coordinate facet. The charts cover because at every radial step some direction coordinate is positive, and at the initial step some simplex coordinate is positive.

Now fix a nonempty \(S\subseteq E\), and let \(m\) be the largest index with \(\sigma_m\in S\). The ratio \(R_S\) extends on this chart by the formula
\begin{equation}\label{bv:rl:eq-10-3}
(R_S(t))_{\sigma_i}=
\frac{\prod_{h=i}^{m-1}t_h}
{\displaystyle\sum_{\sigma_a\in S}\prod_{h=a}^{m-1}t_h}
\quad(\sigma_i\in S).
\end{equation}
The summand for \(a=m\) is one, so the denominator is everywhere positive. This is the exact cancellation of the common factor \(\prod_{h=m}^{r-1}t_h/D(t)\) in \eqref{bv:rl:eq-10-2}, justified by the displayed extension when that factor is zero. Formula \eqref{bv:rl:eq-10-3} is smooth and agrees with the original ratio wherever all coordinates are positive. The original simplex interior is dense in every chart because \(t_i>0\) is dense in the nonnegative orthant. The formulas therefore agree on all chart overlaps, giving global continuous maps \(R_S:P_E\to\Delta_S\).

They separate points. Indeed, the chart for \(\sigma\) is characterized by choosing the positive initial coordinate \((R_E)_{\sigma_r}\), and then the positive pivot coordinates
\[
(R_{\{\sigma_1,\ldots,\sigma_m\}})_{\sigma_m}>0
\quad(m=r-1,r-2,\ldots,2)
\]
at the successive steps. These are exactly the open pivot conditions in the explicit replacement charts. If two points have every ratio coordinate equal and one is in this chart, the same positive conditions place the other in the same chart. In that chart the adjacent pair ratios recover all the coordinates:
\begin{equation}\label{bv:rl:eq-10-4}
t_i=
\frac{(R_{\{\sigma_i,\sigma_{i+1}\}})_{\sigma_i}}
{(R_{\{\sigma_i,\sigma_{i+1}\}})_{\sigma_{i+1}}}
\quad(1\leq i<r),
\end{equation}
and the denominator equals \(1/(1+t_i)>0\). Thus the two points are equal. For \(r=1\) there are no such coordinates, and the assertion concerns a point.

The resulting map from the compact space \(P_E\) to the product in \eqref{bv:rl:eq-10-1} is injective. Its image is closed and contains the ratio graph of the original interior. Conversely, every point of \(P_E\) is a limit of interior points in its displayed chart, so its image belongs to the closure of that graph. Its image is exactly \(\mathcal R_E\). The continuous bijection to this Hausdorff space is a homeomorphism, and
\begin{equation}\label{bv:rl:eq-10-5}
R_E(p)=b(p).
\end{equation}
This identifies the compactification together with the fixed original blowdown. The proof supplies each local coordinate change rather than assuming an abstract identification with a known polytope.

\subsection{Boundary products and all source projections}\label{bv:rl:s11}

For \(\varnothing\neq J\subsetneq E\), let \(G_J\) be the radial boundary hypersurface indexed by the original face \(F_J\): it is the front face created at that center when \(|J|\geq2\), and the proper transform of the original facet when \(|J|=1\). Set \(K=E\setminus J\).

There is an actual homeomorphism
\begin{equation}\label{bv:rl:eq-11-1}
\Psi_J:P_K\times P_J\longrightarrow G_J.
\end{equation}
Here is its formula in the proved ratio coordinates. For \(a\in P_K\), \(v\in P_J\), and a nonempty \(S\subseteq E\), define the \(S\)-coordinate of \(\Psi_J(a,v)\) as follows:
\begin{equation}\label{bv:rl:eq-11-2}
R_S(\Psi_J(a,v))=
\begin{cases}
R_S(v),&S\subseteq J,\\[2mm]
\text{the vector }R_{S\cap K}(a)
\text{ on }S\cap K,\text{ with zeros on }S\cap J,
&S\cap K\neq\varnothing.
\end{cases}
\end{equation}
The two cases are exhaustive and disjoint.

We verify that these coordinates define exactly the indicated face. First take \(a\) and \(v\) in the interiors of their simplices. For \(0<t<1\), set
\begin{equation}\label{bv:rl:eq-11-3}
u_j(t)=t v_j\ (j\in J),\qquad
u_k(t)=(1-t)a_k\ (k\in K).
\end{equation}
Its ratios converge, as \(t\downarrow0\), to \eqref{bv:rl:eq-11-2}. This is exactly the open part of the specified front face: the base lies in the relative interior of \(F_J\), and the new direction has all coordinates positive. For \(|J|=1\), it is exactly the open part of the retained original facet.

The product of these two interiors is dense in \(P_K\times P_J\). Formula \eqref{bv:rl:eq-11-2} is continuous in all its finitely many simplex coordinates. Consequently its image lies in the closure of this open face, namely \(G_J\). To justify that the indicated open face is dense in \(G_J\), at its creation the front face is a product of the center with its full direction simplex. Subsequent centers meet it in its boundary faces; the replacement models \eqref{bv:rl:eq-2-1} and \eqref{bv:rl:eq-4-5} make the complement of these boundary faces dense after each replacement. Equivalently, Section~\ref{bv:rl:s7} identifies each named hypersurface with a facet of a convex polytope, whose relative interior is dense. Thus the compact image of \eqref{bv:rl:eq-11-2}, which contains the open face, is all of \(G_J\).

The map is injective, since its coordinates for \(S\subseteq K\) recover \(a\), and those for \(S\subseteq J\) recover \(v\), by the injectivity proved in Section~\ref{bv:rl:s10}. Its inverse is exactly the pair of these two coordinate collections. Hence \eqref{bv:rl:eq-11-1} is a homeomorphism with explicit continuous inverse.

The map \(\Psi_J\) is also a diffeomorphism of manifolds with corners.
Choose a pivot ordering of \(J\), followed by a pivot ordering of \(K\),
and concatenate them to an ordering of \(E\).
In the charts of Section~\ref{bv:rl:s10}, formula \eqref{bv:rl:eq-11-2} inserts the single
coordinate \(t_{|J|}=0\), retaining the pivot coordinates within each
block. Its inverse deletes that zero coordinate. The product charts
cover both factors, so these formulas prove smoothness of the map
and its inverse on the entire face.
For a longer chain, the same argument inserts zeros at the partial
sums \(|B_1|,\ldots,|B_1|+\cdots+|B_s|\).
Thus every map in \eqref{bv:rl:eq-11-5} is a corner diffeomorphism as well.

At the level of the original simplex, its formula is
\begin{equation}\label{bv:rl:eq-11-4}
b_j(\Psi_J(a,v))=0\ (j\in J),\qquad
b_k(\Psi_J(a,v))=b_K(a)_k\ (k\in K).
\end{equation}
The factor \(P_J\) is fully retained in the domain and is discarded by this face blowdown.

The intersections are equally explicit. Incomparable \(J,L\) give disjoint hypersurfaces: choose \(j\in J\setminus L\) and \(k\in L\setminus J\). Formula \eqref{bv:rl:eq-11-2} requires
\[
R_{\{j,k\}}|_{G_J}=(0,1),\qquad
R_{\{j,k\}}|_{G_L}=(1,0)
\]
in the order \((j,k)\). These equations cannot hold at one point.

For a strict chain
\[
\varnothing\neq J_1\subsetneq J_2\subsetneq\cdots
\subsetneq J_s\subsetneq E,
\]
put
\[
B_1=J_1,\quad B_h=J_h\setminus J_{h-1}\ (2\leq h\leq s),
\quad B_{s+1}=E\setminus J_s.
\]
Every block is nonempty. Repeated application of \eqref{bv:rl:eq-11-1} gives
\begin{equation}\label{bv:rl:eq-11-5}
G_{J_1}\cap\cdots\cap G_{J_s}
\cong \prod_{h=1}^{s+1}P_{B_h}.
\end{equation}
The formula is particularly simple: for a nonempty \(S\subseteq E\), let \(h\) be the largest block index with \(S\cap B_h\neq\varnothing\). The coordinate \(R_S\) is \(R_{S\cap B_h}\) of that factor, extended by zeros on all earlier blocks. This formula proves that the product identifications obtained in different parenthesizations are identical.

Adding the retained angular factors gives the resolved boundary
\begin{equation}\label{bv:rl:eq-11-6}
H_J=T^E\times G_J
\cong (T^K\times P_K)\times(T^J\times P_J).
\end{equation}
Define its source projection by
\begin{equation}\label{bv:rl:eq-11-7}
s_J(\theta_K,\theta_J,a,v)=(\theta_K,a).
\end{equation}
Its fiber, with its full coordinates, is \(T^J\times P_J\). Let
\(\iota_K:S^{2|K|-1}\to S^{2r-1}\) insert zeros in the coordinates \(J\).
Equations \eqref{bv:rl:eq-11-4} and the definition of \(\beta_E\) give the actual commuting identity
\begin{equation}\label{bv:rl:eq-11-8}
\beta_E|_{H_J}=\iota_K\circ\beta_K\circ s_J.
\end{equation}

On a nested intersection the source projections are literal projections on the block factors in \eqref{bv:rl:eq-11-5}, together with the corresponding angular factors. For example, if \(J_1\subsetneq J_2\), then on \(H_{J_1}\cap H_{J_2}\),
\begin{equation}\label{bv:rl:eq-11-9}
s_{J_2\setminus J_1}^{\,E\setminus J_1}\circ s_{J_1}
=s_{J_2},
\end{equation}
where the domain of the second projection is the appropriate boundary face in the first target. Both sides retain exactly the factors indexed by \(E\setminus J_2\). This proves the higher compatibility identities without changing any of the retained face maps.

These products verify the iterated boundary-fibration conditions
directly.  Put \(\widetilde L_A=T^A\times P_A\).
For \(J\subsetneq L\subsetneq E\), the common face has the coordinates
\begin{equation}\label{bv:rl:triple-boundary-product}
 H_J\cap H_L\cong
 \widetilde L_{E\setminus L}\times
 \widetilde L_{L\setminus J}\times\widetilde L_J.
\end{equation}
The restriction of \(s_J\) retains the first two factors, with their
specified boundary embedding in \(\widetilde L_{E\setminus J}\);
the restriction of \(s_L\) retains the first factor.
The \(s_J\)-fiber has dimension \(2|J|-1\), and the \(s_L\)-fiber
has dimension \(2|L|-1\).  The smaller fiber lies wholly in the
common face.  The larger fiber meets that face transversely in
\[
 \widetilde L_{L\setminus J}\times\widetilde L_J
 \longrightarrow \widetilde L_{L\setminus J},
\]
whose fibers are the smaller fibers.  Transversality here is the
coordinate assertion that the boundary coordinate within the larger
fiber is one of its pivot coordinates.
Each source projection is a smooth product bundle; its fibers are
coordinate submanifolds, and a base boundary defining function pulls
back to the same defining coordinate in the product.
Intersecting hypersurfaces always have comparable index sets, so
their fiber dimensions are distinct.  This verifies the conditions
of \cite[Definition 2, p.~251]{ALMP} with the displayed maps.
The projections are proper because the fibers are compact; in this
coordinate-link model their total spaces and bases are compact too.

\subsection{The recursive normal-link charts}\label{bv:rl:s12}

In the local chart \eqref{bv:rl:eq-9-3} above \(B\subseteq X_K^\circ\), write
\[
u_j=\rho v_j\quad(j\in J),\qquad
u_k=(1-\rho)a_k\quad(k\in K),
\]
where \(v\in\Delta_J\), \(a\in\operatorname{int}\Delta_K\), and \(0\leq\rho<1\). Put
\[
D=\bigl(\rho^2\|v\|_2^2+(1-\rho)^2\|a\|_2^2\bigr)^{1/2}.
\]
The sphere coordinates are exactly
\[
z_J=\frac{\rho}{D}(v_j\theta_j)_{j\in J},
\qquad
z_K=\frac{1-\rho}{D}(a_k\theta_k)_{k\in K}.
\]
Define
\[
R=\frac{\rho\|v\|_2}{D},\qquad
\omega=\frac{(v_j\theta_j)_{j\in J}}{\|v\|_2},\qquad
\eta=\frac{(a_k\theta_k)_{k\in K}}{\|a\|_2}.
\]
Then
\begin{equation}\label{bv:rl:eq-12-1}
(z_J,z_K)=\bigl(R\omega,\sqrt{1-R^2}\,\eta\bigr).
\end{equation}
For fixed \(a,v\), the inverse change of radial variable is
\begin{equation}\label{bv:rl:eq-12-2}
\rho=
\frac{R\|a\|_2}
{R\|a\|_2+\sqrt{1-R^2}\,\|v\|_2}
\quad(0\leq R<1).
\end{equation}
All denominators are positive. These equations supply the actual comparison between the simplex radial convention and the Euclidean normal radius, including the value zero. Near zero its transverse factor is positive.

Shrink the neighborhood around the chosen point of \(X_K^\circ\) so that no coordinate indexed by \(K\) vanishes. In this neighborhood the only coordinate centers present have their zero indices contained in \(J\). The angular replacement is the product polar replacement in the normal variables. The first relevant radial center, when \(|J|\geq2\), is the full normal zero face. Its radial blow-up records the direction simplex \(\Delta_J\). All later centers present are the proper coordinate faces of that direction simplex, processed in exactly the prescribed increasing face-dimension order. Thus their further replacement is \(P_J\). When \(|J|=1\), its direction simplex is a point and there are no such further centers.

Consequently the full resolved normal chart is
\begin{equation}\label{bv:rl:eq-12-3}
B\times[0,\epsilon)\times(T^J\times P_J),
\end{equation}
with map
\begin{equation}\label{bv:rl:eq-12-4}
(\eta,R,\theta_J,p_J)\longmapsto
\bigl(R\beta_J(\theta_J,p_J),\sqrt{1-R^2}\,\eta\bigr).
\end{equation}
Equations \eqref{bv:rl:eq-12-1} and \eqref{bv:rl:eq-12-2} are the explicit coordinate maps between this chart and the simplex-radial replacements. These charts are asserted over the indicated open stratum. At further faces of the base the compatible identifications are \eqref{bv:rl:eq-11-5}--\eqref{bv:rl:eq-11-9}, which retain the additional radial directions.

Induction on \(|E|\), beginning with the one-coordinate circle, now verifies the full recursive description. The normal link in \eqref{bv:rl:eq-9-3} is \(S^{2|J|-1}\) with its coordinate-zero stratification. Its retained resolution and blowdown are exactly \(T^J\times P_J\) and \(\beta_J\) by \eqref{bv:rl:eq-12-3} and \eqref{bv:rl:eq-12-4}. The resolved base of the corresponding global boundary is \(T^K\times P_K\), and its source map and blowdown are \eqref{bv:rl:eq-11-7} and \eqref{bv:rl:eq-11-8}. All smaller normal-link and base maps are covered by the same construction. Formula \eqref{bv:rl:eq-11-9} supplies the required compatibility at every nested intersection. Incomparable intersections are empty by the explicit ratio contradiction in Section~\ref{bv:rl:s11}. Therefore \((T^E\times P_E,\beta_E)\) is the full recursive coordinate-link resolution defined above, retaining every angular coordinate and every prescribed radial-ratio face.

The map \(\beta_E\) is continuous and proper because its domain is compact and the sphere is Hausdorff. It is surjective because each radial blowdown in \eqref{bv:rl:eq-2-1} is surjective and \eqref{bv:rl:eq-9-2} is surjective. On the interior of \(P_E\), its restriction is a homeomorphism to the locus with all complex coordinates nonzero. The inverse on that locus is
\begin{equation}\label{bv:rl:eq-12-5}
\theta_i=\frac{z_i}{|z_i|},\qquad
u_i=\frac{|z_i|}{\sum_h|z_h|},\qquad
p=(b|_{\operatorname{int}P_E})^{-1}(u).
\end{equation}
This states an actual restriction and inverse. The retained boundary remains present in the full source, and its maps are \eqref{bv:rl:eq-11-7}--\eqref{bv:rl:eq-11-8}.

\paragraph{The retained face over an open stratum.}
Let \(Y_K=\iota_K(X_K^\circ)\) be the stratum in the original
coordinate sphere, and let
\(\widetilde L_K^\circ=T^K\times\operatorname{int}P_K\).
The exact inverse image is
\begin{equation}\label{bv:rl:open-stratum-preimage}
 \beta_E^{-1}(Y_K)=s_J^{-1}(\widetilde L_K^\circ)\subset H_J,
 \qquad
 \overline{\beta_E^{-1}(Y_K)}=H_J.
\end{equation}
Indeed, positivity of every original coordinate in \(K\) forces
every mixed ratio to have the second value in \eqref{bv:rl:eq-11-2}.
The ratios supported within \(J\) retain an arbitrary point of
\(P_J\).  Conversely, \eqref{bv:rl:eq-11-4} sends exactly the indicated portion
of \(H_J\) to \(Y_K\).
Density of the interior of \(P_K\) proves the closure equality.
This is the closed-face convention in
\cite[Theorem 6.3(a)(ii)--(iii), p.~48]{AlbinHodge}.

The inclusion
\(H_J\hookrightarrow\beta_E^{-1}(\overline{Y_K})\) can be strict.
For the actual coordinate witness, take \(E=\{1,2,3\}\),
\(J=\{1\}\), and a point of \(G_{\{1,2\}}\) whose
\(\{1,2\}\)-ratio is \((1/2,1/2)\); its complementary
\(\{3\}\)-factor is a point.  Give every angular coordinate
the value \(1\).  Its original radial coordinates are
\((0,0,1)\), so its spherical image lies in
\(\overline{Y_{\{2,3\}}}\).  It is not in \(H_{\{1\}}\),
since that hypersurface requires
\(R_{\{1,2\}}=(0,1)\).
This specifies both the inclusion and a point outside its image.

\subsection{The torus comparison and the fundamental-group map}\label{bv:rl:s13}

Using the point \(p_*\) and the contraction \(C_t\) from Section~\ref{bv:rl:s8}, define
\begin{equation}\label{bv:rl:eq-13-1}
\pi:T^E\times P_E\to T^E,\quad \pi(\theta,p)=\theta,
\qquad
\iota:T^E\to T^E\times P_E,\quad \iota(\theta)=(\theta,p_*).
\end{equation}
Then \(\pi\iota=\operatorname{id}_{T^E}\), and
\begin{equation}\label{bv:rl:eq-13-2}
(\theta,p,t)\longmapsto(\theta,C_t(p))
\end{equation}
is a homotopy from the identity to \(\iota\pi\). Choose the angular basepoint \(\theta_*=(1,\ldots,1)\) and the resolved basepoint \((\theta_*,p_*)\). Formula \eqref{bv:rl:eq-13-2} fixes this basepoint for all \(t\). Thus \eqref{bv:rl:eq-13-1} gives based homotopy inverses, not merely a comparison of the groups.

The universal covering map
\[
\mathbb R^r\to T^E,\qquad
(s_i)\longmapsto(e^{2\pi i s_i})
\]
has contractible total space. Lifting a based loop identifies its homotopy class with the integer endpoint vector of its lift starting at zero. The coordinate circle loops have the standard basis endpoints. This gives
\begin{equation}\label{bv:rl:eq-13-3}
\pi_1(T^E\times P_E,(\theta_*,p_*))
\xrightarrow[\pi_*]{\ \cong\ }\mathbb Z^r.
\end{equation}
The domain is path connected because both its factors are path connected; the contraction proves this for \(P_E\).

For \(r=1\), we have \(P_E=\{1\}\) and \(b_1=1\), so
\[
\beta_1(\theta,1)=\theta.
\]
Under \eqref{bv:rl:eq-13-1}, the map is the circle identity, and its induced fundamental-group map is the identity of \(\mathbb Z\).

For \(r\geq2\), the target sphere has dimension \(N=2r-1\geq3\) and is simply connected. An explicit application of van Kampen uses the complements of its north and south poles: each is homeomorphic to \(\mathbb R^N\), and their intersection is homeomorphic to \(S^{N-1}\times\mathbb R\), which is path connected. The van Kampen pushout of the two trivial vertex groups is trivial. Thus
\[
\pi_1(S^{2r-1},z_*)=0,
\qquad z_*=\beta_E(\theta_*,p_*).
\]

There are also explicit based null-homotopies for the images of the generators, which identify the displayed morphism itself. Put
\[
a_i=\frac{b_i(p_*)}{\bigl(\sum_hb_h(p_*)^2\bigr)^{1/2}}>0,
\qquad \sum_i a_i^2=1.
\]
The \(j\)-th generator in \eqref{bv:rl:eq-13-3} is represented by the loop \(\gamma_j\) with \(p=p_*\), all phases equal to one except the \(j\)-th phase \(e^{2\pi i t}\). Its image has \(j\)-th coordinate \(a_je^{2\pi i t}\) and all other coordinates \(a_i\).

Choose \(k\neq j\). For \(w\) in the closed unit disc, define \(F_j(w)\in\mathbb C^E\) by
\begin{equation}\label{bv:rl:eq-13-4}
(F_j(w))_j=a_jw,\qquad
(F_j(w))_k=\sqrt{a_k^2+a_j^2(1-|w|^2)},\qquad
(F_j(w))_i=a_i\quad(i\neq j,k).
\end{equation}
Its squared norm is one, so it is a continuous map to the target sphere. On \(w=e^{2\pi i t}\) it equals \(\beta_E\gamma_j(t)\), and \(F_j(1)=z_*\). The formula
\begin{equation}\label{bv:rl:eq-13-5}
H_j(s,t)=F_j\bigl((1-s)e^{2\pi i t}+s\bigr)
\end{equation}
is therefore a based null-homotopy: its argument stays in the closed unit disc, the endpoints \(t=0,1\) are always \(1\), and at \(s=1\) it is constant at \(z_*\).

Thus the actual induced map is
\begin{equation}\label{bv:rl:eq-13-6}
(\beta_E)_*:\mathbb Z^r\longrightarrow 0,
\qquad (n_1,\ldots,n_r)\longmapsto0
\quad(r\geq2).
\end{equation}
The source group is nontrivial, as witnessed by any coordinate loop and its nonzero lifted endpoint. A homotopy equivalence induces an isomorphism on the fundamental group, so this displayed map \(\beta_E\) is not a homotopy equivalence for \(r\geq2\).

The two comparisons are related by the actual based homotopy
\begin{equation}\label{bv:rl:comparison-homotopy}
 B_t(\theta,p)=\beta_E(\theta,C_t(p)):
 \quad \beta_E\simeq(\beta_E\circ\iota)\circ\pi .
\end{equation}
For \(r\geq2\), the projection \(\pi\) is not injective:
choose two distinct interior points of \(\Delta_E\) and take
their unique interior lifts to \(P_E\), with the same angular
coordinate.  Their \(\pi\)-images agree and their spherical
images have distinct radial coordinates by \eqref{bv:rl:eq-9-1}.
The section, projection, and homotopies therefore describe
precisely which radial data are contracted, while \eqref{bv:rl:eq-11-7} retains
the prescribed face projections.

\subsection{Endpoint cases and completion of the proof}\label{bv:rl:s14}

The main assertion starts at \(r=1\); no zero-coordinate simplex or empty sphere is introduced. At \(r=1\) there are no boundary faces or blow-up centers, and the circle map is the identity. At \(r=2\) there are no codimension-two face centers, but the two retained simplex endpoints and both angular coordinates remain; Sections~\ref{bv:rl:s11}--\ref{bv:rl:s13} apply with one-point direction simplices. For every proper nonempty \(J\), both \(J\) and \(E\setminus J\) are nonempty, so all the face factors and normal-link maps displayed above exist. Every block in a strict chain is nonempty. Incomparable face intersections are empty by their incompatible pair-ratio equations, and no source map is assigned to a nonexistent intersection.

The only uses of compactness in the construction are explicit: compact simple polytopes supply finite facet covers, uniform collar widths for a fixed face, small truncation constants, and compact-to-Hausdorff homeomorphisms. The final contraction, torus projection, recursive face maps, and sphere blowdown are the displayed maps \eqref{bv:rl:eq-8-1}, \eqref{bv:rl:eq-13-1}, \eqref{bv:rl:eq-11-7}, and \eqref{bv:rl:eq-9-5}, respectively. All constructions use the stated simplex and its prescribed faces.

In a zero-node normal coordinate chart the vector space is
\(\mathbb C^0=\{0\}\).  Its unit sphere is empty, so there is
no outgoing normal boundary face.  This convention introduces
neither an empty-index simplex nor an additional value of \(P_E\).

\begin{proof}[Completion of the proof of Theorem~\ref{bv:rl:main}]
Sections~\ref{bv:rl:s2}--\ref{bv:rl:s7} construct the diffeomorphism
to a simple convex polytope through the explicit maps
\eqref{bv:rl:eq-3-2} and \eqref{bv:rl:eq-5-2}, with their inverses.
The contraction is \eqref{bv:rl:eq-8-1}.
Sections~\ref{bv:rl:s9}--\ref{bv:rl:s12} identify the retained
resolution and every recursive face map; the pivot charts and
ratio coordinates prove all the required identifications.
Finally, \eqref{bv:rl:eq-13-1}--\eqref{bv:rl:eq-13-6} give the
torus equivalence and compute the fundamental-group morphism
of the specified spherical map.  The endpoint cases are included
above.
\end{proof}
\space
\section{Proper Hurewicz maps with prescribed nonmanifold fibers}
\label{bv:sf:section}

The construction below gives the standard smooth and PL total
\(S^n\times S^1\) for every \(n\ge4\).  Its page in dimension four
is the specified Mazur manifold described in
\cite[author manuscript, physical pp.~2--3]{BVsfMazur2025}.
The stabilized disk in dimension five is proved by an explicit
relative circle isotopy and full transport of the attaching
neighborhood, followed by Milnor's cancellation theorem.
Every higher-dimensional page is constructed by spinning.
The quotient metric, controlled fiber maps, complete selection
space, smooth disk gluing, and all PL projection charts are
given below with their inverses.

\begin{theorem}[Singular maps on the standard sphere product]
\label{bv:sf:singular-maps}
For every \(n\ge4\) and every finite set \(B\subset S^1\),
there are a compact contractible smooth \(n\)-manifold \(W_n\)
with connected boundary \(H_n\) and \(\pi_1(H_n)\ne1\),
a smooth diffeomorphism \(\zeta_n:DW_n\to S^n\),
and a separately specified compatible PL sphere
identification of \(DW_n\).
The rounded \(W_n\times I\) is a standard smooth
\((n+1)\)-disk.  In dimension five the page is precisely
\[
 W_5=(W_4\times S^1)
           \cup_{D^3\times S^1}(D^3\times D^2),
 \qquad D^3\subset\partial W_4,
\]
with its stated corner rounding.

Write \(M=DW_n=W_+\cup_{H_n}W_-\).
Collapsing each \(W_+\times\{b\}\), \(b\in B\), to its
own point in \(M\times S^1\) gives a compact metrizable
space \(E\) and a proper surjective Hurewicz map
\(p:E\to S^1\).
Every fiber over \(S^1\setminus B\) is \(M\); every
fiber over \(B\) is \(Y_n=M/W_+\).
The space \(Y_n\) is a finite polyhedral integral
homology \(n\)-manifold homotopy equivalent to \(S^n\),
with exactly one nonmanifold point.
Its punctured cone neighborhoods have constant
nontrivial fundamental group and isomorphisms as
transition maps.

There are smooth and PL realizations \(E_{\rm sm}\)
and \(E_{\rm PL}\), diffeomorphic and PL isomorphic,
respectively, to the standard \(S^n\times S^1\).
There are homeomorphisms
\[
 \Phi_{\rm sm}:E_{\rm sm}\longrightarrow E,\qquad
 \Phi_{\rm PL}:E_{\rm PL}\longrightarrow E
\]
for which \(p_*=p\Phi_*\) is smooth or PL, respectively.
The smooth map has precisely one smooth critical point
over each \(b\in B\), and the PL map has precisely one
point without a PL projection chart over each such value.
There are no other critical points.
Every nonexceptional fiber is a standard smooth
or PL \(S^n\), respectively.
The composite \(\Phi_{\rm sm}^{-1}\Phi_{\rm PL}\)
intertwines the two maps, and the specified total-space
identifications put this conjugacy on the standard
products.  The covering homotopy property holds for
every topological parameter space.
At every value in \(B\) the maps fail local triviality.
For \(B=\varnothing\), the maps are the ordinary
product projections.
\end{theorem}
\sourcecredit{\citet[author manuscript, physical pp.~2--3]{BVsfMazur2025}.
For a one-point set \(B\), the existence of these smooth and PL maps is \cite[Theorem~1.1]{BVsfPostedV12026}.}

The accompanying double-suspension example is proved in
Theorems~\ref{bv:cm:suspension-factor} and
\ref{bv:cm:nonmanifold-fibres}, with the actual map
\(hJ:F\times\mathbb R\to S^5\setminus\{h(a_-),h(a_+)\}\).
The assertion about collective faces with nonmanifold
individual face spaces is proved, with its coordinate
collars, in Theorem~\ref{bv:cm:nonmanifold-faces}.
For a PL bundle chart \(F\times U\to p^{-1}(U)\), choose
a PL coordinate ball in the base \(U\).  Its product chart
identifies a neighborhood of each fiber point with a
neighborhood in \(F\times\mathbb R^{\dim U}\).
The generic link-cancellation proof in
Section~\ref{bv:cm:proof:6-2} then makes \(F\) a PL
manifold with boundary.  This use requires no incidence
system.  The full completed-system conclusions, including
incoming faces, vertical intersections, and compatible
smooth trivializations of all restricted source maps,
are those of Theorem~\ref{bv:cm:regular-sources}.
The smooth single-space assertion is recorded separately
to give its exact hypotheses and bundle morphism.

The PL factor criterion is also stated and proved by Ferry
\cite[Chapter 4, Theorem 4.2, Proposition 4.3 and Lemma 4.4,
p.~14]{BVsfFerryGeometric}.  For the following smooth
criterion, Goodwillie, Igusa, Malkiewich and Merling give
the proper-submersion bundle lemma
\cite[Definition 2.33, p.~21; Lemma 2.34 and proof,
p.~22]{BVsfGIMM2026}.  The coordinate change identifying
our hypotheses with their trivial-group, open-base local model is
\(\chi(u,z',z'')=(u,p(u,z',z''),z'')\).
The permutation \(\sigma(u,y,z'')=(u,z'',y)\) identifies
our displayed coordinate map with \(\sigma\chi\), with
inverse \(\chi^{-1}\sigma^{-1}\).  This gives the exact
specialization of their hypotheses to the all-strata
submersion used here.

\begin{corollary}[Proper smooth maps over an open base]
\label{bv:sf:regular-open-base}
Let \(p:N\to B\) be a proper smooth map from a smooth
manifold with corners to a smooth manifold without
boundary.  Suppose its restriction to every corner
stratum is a submersion.  Every fiber is a compact smooth
manifold with corners, and \(p\) is locally a smooth
product bundle whose trivializations preserve every
face and every face intersection.  Empty fibers have
empty local product neighborhoods.
\end{corollary}
\sourcecredit{\citet[Chapter 4, Theorem 4.2, Proposition 4.3 and Lemma 4.4,
p.~14]{BVsfFerryGeometric}; \citet[Definition 2.33, p.~21; Lemma 2.34 and proof,
p.~22]{BVsfGIMM2026}.}

\begin{proof}
These are the coordinate and flow constructions of
Section~\ref{bv:cm:proof:6}
for a single space, with no horizontal base faces.
Here is the specialization explicitly.  At a point with
corner coordinates \((u,v)\in[0,\infty)^k\times\mathbb R^\ell\),
put \(m=\dim B\).  Submersivity on the stratum \(u=0\)
gives an invertible \(m\times m\) minor using only
\(v\)-derivatives.  Reorder them to use \(v_1,\ldots,v_m\).
The map
\[
 (u,v)\longmapsto
 (u,v_{m+1},\ldots,v_\ell,p(u,v))
\]
has an invertible derivative on a neighborhood.  Its
ambient inverse-function chart and inverse preserve
the first \(k\) coordinates exactly, hence preserve
\(u_i\ge0\) and each \(u_i=0\).  The fixed last-coordinate
slices are the asserted corner charts on the fibers.

Over a base coordinate box solve
\[
 X_i=\sum_{j=1}^m a_{ij}(u,v)\partial_{v_j},\qquad
 dp(X_i)=\partial_i,\qquad 1\le i\le m.
\]
The invertible minor supplies the coefficients.
A partition of unity combines these local fields,
preserving both the projection equation and tangency
to every face.  Choose nested base boxes \(U\Subset V\)
with compact \(\overline V\) inside the coordinate domain,
centered at \(b_0=0\).  Properness makes
\(p^{-1}(\overline V)\) compact.  A lifted coordinate
segment in \(\overline V\) stays in this compact set,
so its integral curve exists for its full coordinate
time.  Ambient uniqueness preserves each zero face
and prevents an interior point from reaching that
face in finite time, by applying uniqueness backwards.
Write \(\phi_i^t\) for these flows.  The actual maps are
\[
 \begin{aligned}
 \Theta:p^{-1}(0)\times U&\longrightarrow p^{-1}(U),&
 \Theta(x,b)&=\phi_m^{b_m}\circ\cdots\circ\phi_1^{b_1}(x),\\
 \Theta^{-1}(y)&=\left(
 \phi_1^{-b_1}\circ\cdots\circ\phi_m^{-b_m}(y),b\right),&
 b&=p(y).
 \end{aligned}
\]
All intermediate projected points stay in the same box.
Reverse flow order gives both inverse identities, and
\(p\Theta(x,b)=b\).  Smooth dependence of flows gives
smoothness of both maps on every corner chart.
Each factor preserves every face, hence so do these
maps and their restrictions to all intersections.
If the reference fiber is empty, the compact image
\(p(p^{-1}(\overline V))\) excludes \(b_0\), so its
complement in \(V\) is a neighborhood with empty
inverse image.  This proves the last assertion as well.
\end{proof}

\subsection{Contractible pages with standard stabilized discs}
\label{bv:sf:alln:pages-section}

\begin{lemma}\label{bv:sf:alln:pages}
For every integer \(n\ge4\) there is a compact contractible smooth
\(n\)-manifold \(W_n\) with connected boundary \(H_n\),
with \(\pi_1(H_n)\ne1\), such that its rounded product with
an interval is diffeomorphic to the standard \((n+1)\)-disk.
The double \(DW_n\) is diffeomorphic to the standard \(S^n\).
\end{lemma}
\sourcecredit{\citet[author manuscript, physical pp.~2--3]{BVsfMazur2025}; \citet[pp.~79--80]{NCHirsch1976}; \citet[Theorem 5.4, p.~48]{BVsfMilnor1965}.}

\begin{proof}

We use the compact smooth contractible four-manifold described by
Mazur in his own retrospective account: a thickened two-disc is
attached to the boundary of $D^3\times S^1$ along a curve whose
class kills its fundamental-group generator, and the resulting
boundary is not simply connected
\cite[author manuscript, physical pp.~2--3]{BVsfMazur2025}.
Thus the page $A$ has one zero-handle, one one-handle and one
two-handle, and $\pi_1(\partial A)\ne1$.  The source's further
statement about its double is not needed to deduce the product
identification below.

\subsubsection{The relative isotopy of circles, with its finite parameter spaces}

Here is the exact general-position fact needed for the attaching
circle.  Let $N$ be a smooth four-manifold, let
$f_0,f_1:S^1\hookrightarrow N$ be smooth embeddings, and let
$F:S^1\times I\to N$ be a smooth homotopy between them, stationary
on collars of the two end times.  We construct a smooth isotopy
with the same end collars by perturbing $F$ only in the intervening
open band.  The primary input is the smooth parametric
transversality theorem of Hirsch, Chapter 3, Theorem 2.7,
printed pp.~79--80, including its proof by Sard's theorem
\cite[pp.~79--80]{NCHirsch1976}.
The resulting isotopy statement also appears explicitly in
Chapter 8, Section 1, Exercise 10, p.~183: in the present dimensions
its inequality is $1+4>2(1+1)$.

Choose a Riemannian metric on $N$.  On a neighborhood of the compact
image of $F$, the exponential map is defined on a uniform small
neighborhood of the zero section.  A finite collection of smooth
sections $v_j$ of $F^*TN$, supported in the open time band, gives
the actual finite-dimensional perturbation
\[
 F_\alpha(z)=\exp_{F(z)}\left(\sum_j\alpha_jv_j(z)\right),
 \qquad \alpha\in\mathbb R^q,
 \qquad z=(s,t)\in S^1\times I.                         \tag{P1}
\]
For parameters in a sufficiently small Euclidean ball, this is a
smooth family and is exactly $F$ on the prescribed end collars.

First remove the zero derivatives in the circle direction.
Let $\partial_s$ be the nonzero invariant vector field on $S^1$.
The relevant map is
\[
 J(\alpha,s,t)=
 \bigl(F_\alpha(s,t),dF_\alpha(\partial_s)\bigr)\in TN.   \tag{P2}
\]
The zero section of $TN$ has codimension four.  At a point
$z_0=(s_0,t_0)$ where $dF(\partial_s)=0$, choose a local coordinate
$s-s_0$, a local frame $e_1,\ldots,e_4$ for $F^*TN$, and a bump
function $\psi$ supported in that coordinate neighborhood and
equal to one near $z_0$.  Include the four sections
\[
 v_i(s,t)=\psi(s,t)(s-s_0)e_i(s,t),\qquad 1\le i\le4.
\]
They vanish at $z_0$, while their derivatives in the circle
direction give the four independent vectors $e_i(z_0)$.
Consequently their parameter derivatives in (P2) span the
normal space to the zero section at $(0,z_0)$.  The zero set
of the original derivative is compact and disjoint from the
end collars.  Finitely many such choices cover it.  Off their
neighborhood the original derivative is bounded away from zero
on the remaining compact set.  After shrinking the parameter
ball, the universal map (P2) is therefore transverse to the
zero section at all its intersections, and it has no new
intersections outside these neighborhoods.

Apply parametric transversality on the open middle band.  A
parameter can be chosen arbitrarily close to zero for which
$J_\alpha$ is transverse to the zero section.  Its domain has
dimension two and that section has codimension four; a
transverse inverse image is empty.  On the end collars the
maps are unchanged embeddings.  We have obtained a homotopy
$F^{(1)}$ whose circle derivative never vanishes.

This gives a uniform neighborhood of the circle diagonal on
which injectivity is stable under sufficiently small $C^1$
perturbations.  We justify this assertion.  At each $(s,t)$,
choose a coordinate chart on $N$ and a linear functional
$\ell$ on its coordinate space such that
$\partial_s(\ell F^{(1)})$ is strictly positive on a smaller
product neighborhood.  Compactness gives a finite collection
of these neighborhoods and a common positive lower bound
after restriction to smaller closed neighborhoods.  A Lebesgue
number for this finite cover gives $\delta>0$ such that two
circle parameters at distance less than $2\delta$, at the
same time, lie in one such monotonic coordinate interval.
For every sufficiently close $C^1$ perturbation the relevant
coordinate derivative remains positive and the image remains
in the chosen chart.  Equality of its two values is then
impossible for distinct parameters at distance less than
$2\delta$.

It remains to exclude distant double points.  On the end
collars the embeddings are fixed.  After choosing a smaller
closed middle interval $I_0\subset(0,1)$, all potentially
new distant double points lie in the compact set
\[
 K_\delta=
 \{(s,s',t):d_{S^1}(s,s')\ge\delta,\ t\in I_0\}.          \tag{P3}
\]
The map on its open ambient three-manifold is
\[
 E_\alpha(s,s',t)
 =\bigl(F^{(1)}_\alpha(s,t),F^{(1)}_\alpha(s',t)\bigr)
 \in N\times N.                                           \tag{P4}
\]
The diagonal of $N\times N$ has codimension four.  Near a
pair with $s\ne s'$, choose disjoint coordinate neighborhoods
of $(s,t)$ and $(s',t)$ in $S^1\times(0,1)$.
Four bump sections supported near the first point independently
vary its value through all tangent directions; four supported
near the second do so there.  Thus the eight parameter
derivatives of (P4) span $T(N\times N)$ at that pair.
Cover the compact collision set at parameter zero by finitely
many such choices and use their union in (P1).
Outside their neighborhood in $K_\delta$, the original pairs
have positive distance from the closed diagonal.  Smallness
of the parameter excludes new intersections there.
The universal map is transverse to the diagonal on an open
neighborhood of $K_\delta$, after a further shrinking of its
parameter ball.  Parametric transversality therefore gives
a parameter for which (P4) is transverse on this neighborhood.
Dimension three is less than codimension four, so there is
no double point on $K_\delta$.

Choose that parameter small enough to preserve the derivative
and uniform local injectivity already proved.  All distant
pairs in the middle are covered by (P3), all nearby pairs by
the monotonic coordinate neighborhoods, and the end collars
retain the original embeddings.  Each resulting map $F_t$ is
an injective immersion of the compact circle, hence an
embedding.  The track
\[
 \widehat F:S^1\times I\longrightarrow N\times I,
 \qquad \widehat F(s,t)=(F_t(s),t)                           \tag{P5}
\]
is injective.  Its differential is injective because its last
coordinate detects the time derivative, and the remaining
circle derivative is nonzero.  Compactness makes it an
embedding.  This verifies the actual smooth isotopy, including
the fixed end collars.  Only finite parameter spaces and the
displayed normal derivatives were used in the perturbations.

For the specific ambient manifold $S^1\times S^3$, the required
smooth homotopy is explicit.  Write the attaching circle as
$\gamma(s)=(\alpha(s),\beta(s))$, with the first component
of degree one.  The degree-zero map
$\alpha(e^{is})e^{-is}$ has a smooth periodic real argument
$a(s)$, so
\[
 \alpha_t(e^{is})=e^{i(s+(1-\rho(t))a(s))}.
\]
Here $\rho$ is smooth, zero near $0$ and one near $1$.
Choose a point $q\in S^3$ outside the image of the smooth
curve $\beta$ and a chosen point $p_0$.  Such a point exists
because a smooth one-dimensional image has measure zero in
the three-manifold, by Sard's theorem.  In stereographic
coordinates $\zeta:S^3\setminus\{q\}\to\mathbb R^3$, put
\[
 \beta_t(s)=\zeta^{-1}
 \bigl((1-\rho(t))\zeta(\beta(s))+\rho(t)\zeta(p_0)\bigr).
                                                               \tag{P6}
\]
The pair $(\alpha_t,\beta_t)$ joins $\gamma$ to
$\gamma_0(e^{is})=(e^{is},p_0)$ and is stationary at both
ends.  Applying the proved perturbation produces an isotopy
between these exact circles.

\subsubsection{The whole attaching neighborhood and handle cancellation}

The isotopy acts on the full attaching data through an ambient
diffeotopy.  Along (P5), prescribe the spatial vector field
\[
 v_t(F_t(s))=\partial_tF_t(s).
\]
Because (P5) is an embedded compact submanifold, tubular
coordinates and a partition of unity extend this spatial
field smoothly to $N\times I$, with compact support and
zero end-time collars.  Its time-dependent flow $A_t$
satisfies $A_0=\mathrm{id}$ and $A_t\gamma=F_t$, by uniqueness
of the differential equation.  The flow exists through the
whole interval, since $N=S^1\times S^3$ is compact.
This is also the precise construction in Hirsch's isotopy
extension theorem, Chapter 8, Theorem 1.3, p.~180
\cite[p.~180]{NCHirsch1976}.

Now take the product of the Mazur handlebody with $I$ and
round its corners compatibly with the attaching collars.
For each index $k$, the product handle pair is
\[
 \left(D^k\times(D^{4-k}\times I),
       S^{k-1}\times(D^{4-k}\times I)\right).
\]
A rounded product identification
$D^{4-k}\times I\cong D^{5-k}$ gives the five-dimensional
handle pair of the same index.  The zero- and one-handles
therefore form $S^1\times D^4$, and the two-handle attaches
along a framed circle in its boundary $S^1\times S^3$.
Van Kampen applied to the original four-dimensional handlebody
gives
\[
 \pi_1(A)\cong\mathbb Z/\langle[\gamma]\rangle.
\]
Contractibility makes $[\gamma]$ a generator.  Orient the
circle so that it is the positive one.  Its stabilized image
has the same degree in the first factor, so (P6) and (P1)--(P5)
apply.

Let $(y,u)$ be an inward collar of the boundary of
$S^1\times D^4$.  With a smooth function $\rho_1(u)$ equal
to one near $u=0$ and zero near the inner end, define
\[
 T(y,u)=(A_{\rho_1(u)}(y),u),
 \qquad T^{-1}(y,u)=(A_{\rho_1(u)}^{-1}(y),u).               \tag{P7}
\]
Extend by the identity off this collar.  These are inverse
diffeomorphisms of the whole one-handlebody.  If
$a:S^1\times D^3\hookrightarrow\partial(S^1\times D^4)$
is the full attaching map, the map equal to $T$ on the
one-handlebody and to the identity on the two-handle gives
the exact diffeomorphism of adjunction spaces
\[
 (S^1\times D^4)\cup_a(D^2\times D^3)
 \longrightarrow
 (S^1\times D^4)\cup_{T a}(D^2\times D^3).                 \tag{P8}
\]
On an attaching point $(s,z)$, the first side's representative
$a(s,z)$ maps to $T a(s,z)$, which is exactly the representative
specified by the second attachment.  Product collars give
the same equality on the smoothing neighborhoods; the inverse
uses $T^{-1}$ and the identity.  Thus the given normal framing
is transported in full.

The new attaching core is $S^1\times\{p_0\}$.  It meets the
one-handle belt sphere $\{s_0\}\times S^3$ transversely at
exactly $(s_0,p_0)$.  Milnor's First Cancellation Theorem 5.4,
printed p.~48, with the setup on pp.~45--47
\cite[Theorem 5.4, p.~48]{BVsfMilnor1965}, cancels the
consecutive index-one and index-two handles.  Its premise is
the single transverse intersection of the displayed attaching
and belt spheres.  The transported framing remains part of
the handle attachment; the cited theorem does not impose an
additional framing equation.  The remaining zero-handle is
the standard $D^5$.  We obtain an actual chosen diffeomorphism
\[
 \operatorname{round}(A\times I)\cong D^5.                  \tag{P9}
\]

\subsubsection{The spin construction in every higher dimension}

Set $W_4=A$.  Suppose $W_m$ is the constructed compact smooth
contractible $m$-manifold, $m\ge4$, with connected boundary
$H_m$ and $\pi_1(H_m)\ne1$.  Choose a smooth embedded closed
disc $D^{m-1}\subset H_m$ and define, with product collars
and rounded corners,
\[
 W_{m+1}=(W_m\times S^1)
       \cup_{D^{m-1}\times S^1}(D^{m-1}\times D^2).          \tag{P10}
\]
The first piece has fundamental group $\mathbb Z$ and the
homology of $S^1$.  Its intersection with the second piece
retracts onto the same $S^1$, and that inclusion induces the
identity on the circle generator and on its homology group.
The second piece is contractible.  Van Kampen gives
$\pi_1(W_{m+1})=\mathbb Z*_{\mathbb Z}1=1$.
The Mayer--Vietoris sequence gives zero reduced homology:
the degree-one map from the intersection is an isomorphism,
and the degree-zero map into the two connected pieces is
injective with cokernel $\mathbb Z$.
A compact smooth manifold has finite CW type.  For a simply
connected acyclic CW complex, the first nonzero homotopy
group would map isomorphically to the corresponding homology
group by Hurewicz; hence none exists.  Whitehead's theorem
applied to its map to a point proves contractibility.

Let $B_m=H_m\setminus\operatorname{int}D^{m-1}$.
The boundary of (P10) is the explicit gluing
\[
 H_{m+1}=(B_m\times S^1)
       \cup_{S^{m-2}\times S^1}(S^{m-2}\times D^2).          \tag{P11}
\]
Duality for the compact oriented contractible manifold
$W_m$ makes $H_m$ a connected integral homology sphere.
The complement of the interior of a disc in the connected
$(m-1)$-manifold is connected.  Since $m-2\ge2$,
van Kampen for $H_m=B_m\cup D^{m-1}$ gives
$\pi_1(B_m)\cong\pi_1(H_m)$.
In (P11), the second piece is simply connected and the
intersection contributes precisely the circle subgroup
of $\pi_1(B_m)\times\mathbb Z$.  Therefore
\[
 \pi_1(H_{m+1})
 =\bigl(\pi_1(B_m)\times\mathbb Z\bigr)/\langle\mathbb Z\rangle
 \cong\pi_1(H_m)\ne1.                                    \tag{P12}
\]
Both pieces and their intersection are connected, so $H_{m+1}$
is connected.  Duality for $W_{m+1}$ makes it an integral
homology $m$-sphere.

The rounded product $W_{m+1}\times I$ is contractible.
Its boundary consists of two copies of $W_{m+1}$ joined
by $H_{m+1}\times I$.  Thicken the halves to open subsets
which retract onto the two contractible copies, with connected
intersection retracting onto $H_{m+1}$.  Van Kampen gives
$1*_{\pi_1(H_{m+1})}1=1$ for that boundary group.
The product has dimension $m+2\ge6$.  Milnor's Proposition A
in Section 9, printed pp.~108--109
\cite[Proposition A, pp.~108--109]{BVsfMilnor1965}, identifies a compact
contractible smooth manifold of this dimension with simply
connected boundary as a standard disc.  All these premises
have just been verified.  Thus
\[
 \operatorname{round}(W_{m+1}\times I)\cong D^{m+2}.          \tag{P13}
\]

For every $n\ge4$, the product boundary is diffeomorphic to
the double $DW_n$.  Choose signed collars in the two halves.
The rounded product boundary inserts one additional interval
between these collars.  A smooth increasing parametrization
of this concatenated rounded arc, agreeing with the original
parameters near its two ends, gives the collar map; its inverse
uses the inverse interval parametrization.  Extend by the
identity on the two remaining interiors.  Restrict the chosen
disc diffeomorphism (P9) or (P13) to its boundary and compose
with this collar map.  This fixes a diffeomorphism
\[
 \zeta_n:DW_n\xrightarrow{\cong}S^n.                       \tag{P14}
\]
The construction supplies, for every $n\ge4$, a compact smooth
contractible page $W_n$, its connected non-simply-connected
homology-sphere boundary $H_n$, a standard stabilized disc,
and a specified standard smooth sphere $DW_n$.

\end{proof}

\subsection{A controlled quotient over any finite set of circle values}
\label{bv:sf:alln:quotient}

Fix $n\ge4$, its constructed page $W=W_n$, its double
$M=W_+\cup_H W_-$, and distinct prescribed values
$b_1,\ldots,b_k$ in the circle, with $k\ge1$.
Give \(S^1=\mathbb R/\mathbb Z\) the length metric
\[
 d_{S^1}([s],[t])=\min_{m\in\mathbb Z}|s-t-m|.
\]
Choose pairwise disjoint signed length-coordinate arcs at these
values, with \(b=b_j+t_j\) and \(t_j(b_j)=0\).
In particular \(d_{S^1}(b_j+t,b_j)\leq|t|\) and
\(d_{S^1}(b_j+t,b_j+t')\leq|t-t'|\).
In $Z=M\times S^1$ put
\[
 K_j=W_+\times\{b_j\},\qquad
 E=Z/(K_1,\ldots,K_k),\qquad Q:Z\longrightarrow E,           \tag{Q1}
\]
where each $K_j$ is one equivalence class, distinct classes
are not identified with each other, and all other classes
are singletons.  Projection is constant on every class,
so it induces the continuous surjection
\[
 p:E\longrightarrow S^1,\qquad pQ(x,b)=b.                  \tag{Q2}
\]

\begin{lemma}\label{bv:sf:alln:control}
The quotient map \(p:E\to S^1\) just defined is a Hurewicz
fibration for arbitrary topological parameter spaces.
Every exceptional fiber is \(Y=M/W_+\), an integral homology
\(n\)-manifold with precisely one nonmanifold point and
with the homotopy type of \(S^n\).
Its punctured cone neighborhoods have constant nontrivial
fundamental group with isomorphisms as transition maps.
\end{lemma}
\sourcecredit{\citet[pp.~373--374]{BVsfFerry1978}.}

\begin{proof}

\subsubsection{The metric and the actual fiber identifications}

Use the sum $d$ of a fixed compact Riemannian metric on $M$
and the circle length metric on $Z$.  For a chain of distinct
indices $i_1,\ldots,i_r$ define its route length from $z$ to
$z'$ to be
\[
 d(z,K_{i_1})+
 \sum_{\nu=1}^{r-1}d(K_{i_\nu},K_{i_{\nu+1}})
 +d(K_{i_r},z').
\]
Define $\bar d(Qz,Qz')$ to be the minimum of the direct
length $d(z,z')$ and all these finitely many route lengths,
where $1\le r\le k$.
Inside a collapsed class movement has zero cost.
If $z\in K_i$, every route from $z$ is no shorter than
the route allowed to start freely in $K_i$; conversely
the latter is among the displayed routes after inserting
$K_i$ at the start.  This proves independence of the
representative of a collapsed endpoint.
The same argument applies to the other endpoint.

To prove the triangle inequality, concatenate minimizing
routes through a middle representative.  Any segment
passing from one collapsed class to another through that
representative is no shorter than the direct distance
between the two compact classes.  Remove repetitions of
a class from the route, since such loops have nonnegative
cost and zero-cost movement is already permitted within
that class.  The resulting allowed route has length no
larger than the sum.  This proves the triangle inequality.
Disjoint compact classes have positive distance, and a
point outside their finite union has positive distance
from each.  A minimum of the finite list can therefore
be zero only for equal quotient classes.
Thus $\bar d$ is a metric.  Since $\bar d(Qz,Qz')\le d(z,z')$,
$Q$ is one-Lipschitz.  The induced map from the compact
quotient topology to this Hausdorff metric topology is
a continuous bijection, hence a homeomorphism.
In particular $E$ is compact, complete, separable and
metrizable, and $p$ is proper.

For $b\notin\{b_1,\ldots,b_k\}$, the map
\[
 j_b:M\xrightarrow{\cong}p^{-1}(b),\qquad j_b(x)=Q(x,b)     \tag{Q3}
\]
is a homeomorphism, with inverse reading the unchanged
$M$-coordinate.
At $b_j$ the fiber is the quotient $Y_j=M/W_+$, through
\[
 q_j:M\longrightarrow Y_j=p^{-1}(b_j),\qquad
 q_j(x)=Q(x,b_j).                                         \tag{Q4}
\]
An exterior collar $H\times[0,3a_0)$ identifies a neighborhood
of its collapsed point $v_j$ with the open cone
\[
 [h,u]\longmapsto q_j(h,u),\qquad
 \text{apex}\longmapsto v_j,\qquad 0\le u<a<a_0.            \tag{Q5}
\]
The inverse reads the collar point and its radius.
These neighborhoods form a basis, because any neighborhood
of the compact collapsed set in $M$ contains a sufficiently
short uniform exterior collar.  Away from $v_j$, the
fiber is the interior of $W_-$.

Trim a short collar from $W_-$, triangulate the remaining
compact manifold relative to its boundary, and attach
the finite cone on that boundary.  The map (Q5) gives a
homeomorphism of this finite polyhedron with $Y_j$.
Every finite polyhedron is a metric ANR; here is the
neighborhood retraction used for this fact.
Realize its finite complex as a subcomplex of a simplex,
and subdivide barycentrically.  On the open set where the
sum of the weights at vertices belonging to the subdivided
subcomplex is positive, normalize those weights and discard
the others.  In each subdivided simplex the retained
vertices form a face in that subcomplex, so these formulas
agree and define a continuous retraction.
Precompose with nearest-point projection onto the ambient
simplex to obtain a retraction of an open Euclidean
neighborhood.  For a closed embedding of the polyhedron
in any metric space, extend its finitely many Euclidean
coordinate functions by Tietze's theorem and pull back
that open neighborhood and its retraction.  This proves
the metric ANR property directly.  It applies to $M$ and
to every $Y_j$, so all fibers of $p$ are compact ANRs.

\subsubsection{The exceptional germ and its punctured neighborhoods}

Duality for the compact oriented contractible page gives
$H_i(H;\mathbb Z)=\mathbb Z$ for $i=0,n-1$ and zero otherwise.
Excision to (Q5), the contraction of the cone, and the long
exact sequence of its punctured pair give
\[
 H_i(Y_j,Y_j\setminus\{v_j\};\mathbb Z)
 \cong\widetilde H_{i-1}(H;\mathbb Z)
 =
 \begin{cases}\mathbb Z,&i=n,\\0,&i\ne n.\end{cases}        \tag{Q6}
\]
Other points have their smooth $n$-manifold charts.
Thus $Y_j$ is an integral homology $n$-manifold with
exactly the one possible nonmanifold point $v_j$.
Its punctured cone neighborhoods are $H\times(0,a)$.
Retraction to any chosen constant radius identifies
their fundamental groups with $\pi_1(H)\ne1$.
For $0<a'<a$, inclusion induces an isomorphism: under
these product identifications it is the identity on the
$H$ factor, with the path in the radial interval providing
the basepoint change.

If an interior Euclidean chart existed at $v_j$, a
punctured chart ball could be placed between two of
these punctured cone neighborhoods.  The inclusion
homomorphism would then factor through
$\pi_1(\mathbb R^n\setminus\{0\})=1$, since $n\ge4$.
It cannot at once be this zero homomorphism and an
isomorphism of the nontrivial group $\pi_1(H)$.
The local homology (Q6) also excludes a boundary point
or a corner point, whose local homology vanishes.
This proves that $v_j$ is a nonmanifold point and that
the displayed nontrivial group is constant in the
punctured neighborhood system.

\subsubsection{The inverse maps with controlled homotopies}

Fix a contraction $c:W_+\times I\to W_+$, with
$c(x,0)=x$ and $c(x,1)=w_0$.  For $0<a<a_0$ let
$U_a=W_+\cup(H\times[0,a])$.  Define $F^a_\theta:M\to M$
to be the identity outside $U_a$, to equal $c(-,\theta)$
on $W_+$, and on the exterior collar to be
\[
 F^a_\theta(h,u)=
 \begin{cases}
 c(h,\theta-2u/a),&0\le u\le a\theta/2,\\[2pt]
 \left(h,\dfrac{u-a\theta/2}{1-\theta/2}\right),
                  &a\theta/2\le u\le a.
 \end{cases}                                               \tag{Q7}
\]
At the moving join both values are $h$.
At $u=0$ the first branch matches the contraction on
the boundary, and at $u=a$ the second matches the identity.
Its denominator is at least one half.
At $\theta=0$ the first interval shrinks to zero and
the second formula is the identity.
These identities and compact-parameter continuity prove
joint continuity at every seam, including that shrinking
interval.  Every $F^a_\theta$ sends $U_a$ into $U_a$
and $W_+$ into $W_+$.

The final map is constant on $W_+$ and hence induces
$g_{j,a}:Y_j\to M$ with
\[
 g_{j,a}q_j=F^a_1.                                        \tag{Q8}
\]
It sends $v_j$ to $w_0$, the inner cone half to
$c(h,1-2u/a)$, the outer half to $(h,2u-a)$, and
is the identity elsewhere.
The full homotopy descends after composition with $q_j$:
\[
 G_{j,\theta}q_j=q_jF^a_\theta,\qquad
 G_{j,0}=\mathrm{id}_{Y_j},\qquad G_{j,1}=q_jg_{j,a}.       \tag{Q9}
\]
The product of $q_j$ with the homotopy interval is a
quotient map because its domain is compact and its
range Hausdorff; thus this descended family is jointly
continuous.

The compact fixed collar has a constant $C$ such that
$d_M(x,W_+)\le Ca$ for $x\in U_a$.
For signed times at $b_j$, the allowed route through
$K_j$ in the quotient metric gives
\[
 \bar d(Q(x,b_j+t),Q(x',b_j+t'))
 \le2Ca+|t|+|t'|\quad(x,x'\in U_a).                         \tag{Q10}
\]
Given $\varepsilon>0$, choose $a$ and $\delta>0$ with
$2Ca+2\delta<\varepsilon$ and with $|t|<\delta$ inside
the chosen arc, which contains no other prescribed value.
For $0<|t|<\delta$, the maps between the nearby and
central fibers are
\[
 f_{j,t}(j_{b_j+t}(x))=q_j(x),\qquad
 g_{j,t}(y)=j_{b_j+t}(g_{j,a}(y)).                          \tag{Q11}
\]
The first moves a point by at most $|t|$ through the
direct route with fixed $M$-coordinate.
The second has that bound outside the supported collar
and bound $2Ca+|t|$ inside it.
Their composites are
\[
 g_{j,t}f_{j,t}
 =j_{b_j+t}F^a_1j_{b_j+t}^{-1},\qquad
 f_{j,t}g_{j,t}=G_{j,1}.                                  \tag{Q12}
\]
The homotopies to the identities are exactly
$j_{b_j+t}F^a_\theta j_{b_j+t}^{-1}$ and $G_{j,\theta}$,
with their parameter reversed when starting at the
composite is desired.
Every supported track remains in the represented $U_a$.
Equation (Q10) bounds the diameter of each nearby-fiber
track by $2Ca+2|t|<\varepsilon$ and that of each central
track by $2Ca<\varepsilon$.  Outside the support the
tracks are constant.  Thus the two maps and both inverse
homotopies have the exact smallness required for strong
regularity at $b_j$.  At $t=0$ use the two identity maps.

At a value $b$ outside the finite prescribed set, take an
arc avoiding that set.  The identifications (Q3) give
transport maps $j_{b'}j_b^{-1}$ and $j_bj_{b'}^{-1}$.
Their composites are identities, their homotopies are
constant, and their movement is bounded by the circle
distance.  This verifies strong regularity there as well.
The quantified construction works at every $b_j$ because
its chosen coordinate arc excludes all the other values;
the other quotient classes only add possible shorter
routes to the metric (Q10).

\subsubsection{The Hurewicz conclusion}

Ferry's Theorem 1 states that a proper strongly regular
surjection between complete separable metric spaces, with
finite-dimensional base and compact ANR fibers, is a
Hurewicz fibration \cite[pp.~373--374]{BVsfFerry1978}.
Here the metric was explicitly constructed, the total
space and base are compact, the base has dimension one,
the fibers have the finite-polyhedron ANR verification,
and (Q7)--(Q12) verify strong regularity at every value.
Every premise is therefore satisfied, and
\[
 p:E\longrightarrow S^1
 \quad\text{has the covering homotopy property for every
 topological parameter space}.                           \tag{Q13}
\]
The complete-range selection correction for the particular
compact setting is proved in full in Section~\ref{bv:sf:alln:ferry-complete};
it retains the exact controlled maps above.

\end{proof}

\subsection{The smooth replacement on the standard product}
\label{bv:sf:alln:smooth}

Fix one of the pages $W=W_n$ of the preceding construction,
write $H=\partial W$, $M=DW$, and retain the chosen
diffeomorphism $\zeta_n:M\to S^n$ of (P14).
Let $W_+\subset M$ be the first half of the double.
Use a signed collar $H\times(-c,c)$ with coordinate $u$,
where $u\le0$ is in $W_+$.  Near a distinguished point of
the circle use a signed coordinate $t$ with that point at zero.
Put $K=W_+\times\{0\}\subset Z=M\times S^1$.

\subsubsection{The initial smooth disc in the old product}

Choose a smooth function $k:M\to[0,\infty)$ which vanishes
precisely on $W_+$, equals $e^{-1/u^2}$ in a short positive
collar, and is bounded below by a positive constant outside
that collar.  The zero extension at $u=0$ is smooth; a positive
cutoff continuation gives the function farther outside.
Take $a>0$ small enough that the region $k\le2a$ outside
$W_+$ lies entirely in this collar and $|t|\le2a$ lies in
the chosen signed circle coordinate.  Define
\[
 R(x,t)=\sqrt{k(x)^2+t^2},\qquad
 N=\{R\le a\},\qquad L=\{R=a\}.                          \tag{S1}
\]
The radius is continuous on the whole indicated neighborhood,
vanishes exactly on $K$, and is smooth off $K$.
At a positive level its derivative is nonzero: use the $t$
derivative if $t\ne0$, and $k'(u)>0$ if $t=0$.
Equivalently $N$ is the sublevel of the smooth function
$k^2+t^2$, at its regular value $a^2$.  It is a compact smooth
$(n+1)$-manifold with boundary $L$, and $K$ is in its interior.

We identify this particular $N$ with a rounded product
$W\times[-a,a]$ in all dimensions, including $n=4$.
Cut at an inner collar value $u=-d<0$.  In the cross-sectional
$(u,t)$-plane the remaining part of $N$ is the compact region
\[
 C=\{(u,t):u\ge-d, t^2+k(u)^2\le a^2\}.                   \tag{S2}
\]
It has two corners on the cut edge and a smooth remaining
boundary arc.  Choose the collar short enough that $u^2<4/3$
on its positive part.  There
\[
 \frac{d^2}{du^2}e^{-2/u^2}
 =4u^{-6}(4-3u^2)e^{-2/u^2}\ge0.
\]
Thus (S2) is convex, including the zero extension for $u\le0$.
Let $C_0$ be a convex cross-sectional rounding of the
rectangle $[-d,0]\times[-a,a]$, leaving the cut edge and a
neighborhood of its corners unchanged.  Choose the rounding
so that $C$ and $C_0$ agree near that edge.  Both contain
$o=(-d/2,0)$ in their interiors and are star-shaped about $o$.

Let $r_C(\theta)$ and $r_0(\theta)$ be their positive radial
boundary functions about $o$.  They are smooth except possibly
in the directions of the two unchanged corners, and agree on
open angular neighborhoods of all directions meeting the cut
edge and its ends.  Consequently
$d(\theta)=r_0(\theta)-r_C(\theta)$ is smooth on the entire
angular circle and is zero on those neighborhoods.
For $0\le v\le1$ put
$r_v=(1-v)r_C+v r_0$.
Choose a smooth function $\psi:(0,\infty)\to[0,1]$ supported
in $[1/2,2]$ and equal to one near one.  The time-dependent
spatial vector field in polar coordinates about $o$ is
\[
 X_v(o+\rho e^{i\theta})
 =\psi\bigl(\rho/r_v(\theta)\bigr)d(\theta)e^{i\theta},
 \qquad X_v(o)=0.                                         \tag{S3}
\]
It is smooth: it vanishes near $o$, and near the only
possibly nonsmooth angular directions it is identically zero
on an open sector.  Its support is compact.  The radial curve
$o+r_v(\theta)e^{i\theta}$ solves its differential equation,
because $\psi(1)=1$.  Uniqueness shows that the time-one
flow sends $\partial C$ to $\partial C_0$, fixes a neighborhood
of the cut edge, and fixes $o$.  It sends the bounded interior
component to the bounded interior component.  This gives a
diffeomorphism of the two regions with corners, fixed near
the cut edge.  Its inverse is the reverse-time flow.

Take its product with $H$ and use the identity on the remainder
of $W\times[-a,a]$.  The definitions coincide on a full
neighborhood of the cut, so they give a smooth diffeomorphism
\[
 N\xrightarrow{\cong}\operatorname{round}(W\times[-a,a]).
                                                               \tag{S4}
\]
Rescale the interval and use (P9) or (P13).  We obtain a
chosen diffeomorphism
\[
 F:D^{n+1}\xrightarrow{\cong}N,
 \qquad \chi=F|_{S^n}:S^n\xrightarrow{\cong}L.             \tag{S5}
\]
The boundary identification is this particular restriction.

\subsubsection{A radial flow and the exact height coordinate}

On the short signed collar use
\[
 V=t\partial_t+\frac{u^3}{2}\partial_u.                    \tag{S6}
\]
Continue the second summand smoothly inside $W_+$, using a
cutoff farther from its boundary, and extend the height
summand to a smooth vector field on the circle which agrees
with $t\partial_t$ on the relevant arc.  The resulting
field on the compact product is complete.  The base component
is tangent to $W_+$ at its boundary and preserves that
submanifold.  Wherever $0<k\le2a$ one has
$k'(u)=2k/u^3$; on $W_+$ both $k$ and $Vk$ are zero.
Hence near $N$, away from $K$,
\[
 Vk=k,\qquad Vt=t,\qquad VR=R.                            \tag{S7}
\]
For a small $\epsilon>0$, the map
\[
 \Theta:L\times(0,1+\epsilon)\longrightarrow
       \{0<R<a(1+\epsilon)\},
 \qquad \Theta(l,s)=\operatorname{Fl}^{V}_{\log s}(l)        \tag{S8}
\]
is a diffeomorphism.  In fact its inverse is
\[
 s=R(z)/a,\qquad l=\operatorname{Fl}^{V}_{-\log s}(z).       \tag{S9}
\]
The flow remains in the displayed region until the indicated
level is reached, by $VR=R$.  Equations (S7) verify both
inverse identities and the smoothness of these maps.
For $\tau=t|_L$ they also give
\[
 t(\Theta(l,s))=s\tau(l).                                 \tag{S10}
\]
At $t=0$ on $L$, the vector $\partial_t$ is tangent to $L$
and $d\tau(\partial_t)=1$.  In particular zero is a regular
value of $\tau$, and its inverse image is the copy
$h\mapsto((h,k^{-1}(a)),0)$ of $H$.

Let $Q:Z\to Z/K$ be the collapse.  The formula
\[
 [l,s]\longmapsto Q(\Theta(l,s)),\quad s>0,
 \qquad \text{apex}\longmapsto Q(K)                        \tag{S11}
\]
identifies $CL$ with $N/K$.  It is a bijection off the apex
by (S8)--(S9).  The compact sets $\{R\le as\}$ decrease to
$K$ as $s\downarrow0$, so their quotient images form a
shrinking neighborhood system of the collapsed point.
This proves continuity at the apex.  Compactness and the
Hausdorff quotient then prove that (S11) is a homeomorphism.

\subsubsection{The collar adjustment of the chosen disc parametrization}

We give the precise adjustment needed to glue the inserted
standard disc to the unchanged exterior smoothly.
There are two inward collars of $L$ in $N$:
\[
 c_0(l,s)=F((1-s)\chi^{-1}(l)),\qquad
 c_1(l,s)=\Theta(l,1-s),\qquad 0\le s<\delta.               \tag{S12}
\]
Both restrict to the identity on $L$ at $s=0$.
On a common smaller neighborhood of $L$, let $Y_i$ be the
vector field whose expression through $c_i$ is $\partial_s$.
Both point strictly inward on $L$.
For $v\in I$, the field $(1-v)Y_0+vY_1$ is also strictly
inward there.  Its flow from $L$, for a uniformly small
positive time $s$, gives a family of collars $c_v(l,s)$,
smooth in all variables, with endpoints (S12).
Uniformity follows from transversality at $s=0$, the inverse
function theorem and compactness of $L\times I$.

Define a spatial vector field in this varying collar by
\[
 Z_v(c_v(l,s))=\partial_v c_v(l,s).
\]
It is zero on $L$.  Multiply it by a smooth cutoff in $s$
which is one for $s\le\delta/3$ and zero for
$s\ge2\delta/3$, and extend by zero into the remainder of
$N$.  The map $(l,s,v)\mapsto(c_v(l,s),v)$ is a smooth
collar parametrization in the product with the parameter;
the cutoff vanishes before its end.  Thus the extension is
a smooth time-dependent vector field on $N$, tangent to its
boundary and identically zero there.
Let $K_v:N\to N$ be its flow with $K_0=\mathrm{id}$.
It is a diffeomorphism for every $v$, fixes $L$, and its
inverse is given by the reverse-time flow.  For
$s\le\delta/3$, uniqueness of the flow gives
\[
 K_vc_0(l,s)=c_v(l,s),\qquad K_1c_0(l,s)=c_1(l,s).          \tag{S13}
\]
This is the actual relative collar adjustment.  It is also
the vector-field mechanism of smooth collar uniqueness and
the isotopy-extension result in Hirsch, Chapter 8, Theorem 1.3, p.~180
\cite[p.~180]{NCHirsch1976}.

Put $F'=K_1F$.  Then
\[
 F'|_{S^n}=\chi,\qquad
 F'(ru)=\Theta(\chi(u),r)\quad\text{for }r\text{ near }1.
                                                               \tag{S14}
\]
Replace the interior of $N$ by a new standard disc and set
\[
 E_{\rm sm}=(Z\setminus\operatorname{int}N)\cup_\chi D^{n+1}.
\]
Give its seam the collar which uses $ru$ on the inserted
side and $\Theta(\chi(u),r)$ on the exterior side.
The global map
\[
 B_{\rm sm}:E_{\rm sm}\longrightarrow Z,\qquad
 B_{\rm sm}|_{Z\setminus\operatorname{int}N}=\mathrm{id},
 \qquad B_{\rm sm}|_{D^{n+1}}=F'                           \tag{S15}
\]
is a diffeomorphism.  On the seam, both descriptions are the
single smooth expression in (S14).  Its inverse is the
identity on the exterior and $F^{-1}K_1^{-1}$ on $N$;
the same collar identity checks its smoothness at the seam.
Composing with $\zeta_n\times\mathrm{id}$ gives the specified
diffeomorphism of this total space with the standard
$S^n\times S^1$.

\subsubsection{Flat smoothing, conjugacy, and regular smooth fibers}

Choose a smooth nondecreasing function $\lambda:I\to I$
equal to zero on $[0,1/4]$ and one on $[1/2,1]$.  Define
\[
 \eta(0)=0,\qquad
 \eta(r)=(1-\lambda(r))e^{-1/r^2}+\lambda(r)r,\quad r>0.
                                                               \tag{S16}
\]
For $0<r\le1$, $e^{-1/r^2}<r$.  Differentiation gives
\[
 \eta'(r)=(1-\lambda)2r^{-3}e^{-1/r^2}
           +\lambda+\lambda'(r)(r-e^{-1/r^2})>0.
\]
Thus $\eta$ is a homeomorphism of $I$, a diffeomorphism on
its positive part, flat at zero, and equal to $r$ near one.
Use the original circle projection on the exterior, and on
the inserted disc put
\[
 p_{\rm sm}(ru)=\eta(r)\tau(\chi(u)),\qquad p_{\rm sm}(0)=0.
                                                               \tag{S17}
\]
These are signed-coordinate expressions near the distinguished
circle point.  Equation (S10) and $\eta(r)=r$ near one make
the two formulas identical on a full smooth collar.

At the origin, the angular factor is smooth on the compact
sphere.  Cartesian derivatives of order $j$ of its homogeneous
degree-zero extension have bounds $C_jr^{-j}$.  The Leibniz
rule therefore bounds every fixed-order derivative of the
product near zero by $Cr^{-N}e^{-1/r^2}$ for some $N$.
These bounds, and the same bounds divided by $r$, tend to zero.
Induction using the difference quotient at zero proves that
all derivatives extend by zero.  Hence (S17) is smooth and
flat at the origin.
For $r>0$ and $\tau(\chi(u))\ne0$, its radial derivative
$\eta'(r)\tau(\chi(u))$ is nonzero.  When that height is zero,
the angular differential is nonzero because zero is a regular
value of $\tau$ and $\eta(r)>0$.  The exterior projection is
a submersion.  Exactly the disc origin is critical.

Define
\[
 A_{\rm sm}:E_{\rm sm}\setminus\{0\}\longrightarrow Z\setminus K
\]
to be the identity outside the replaced neighborhood and
\[
 A_{\rm sm}(ru)=\Theta(\chi(u),\eta(r))                    \tag{S18}
\]
inside it.  Its inverse on $N\setminus K$ reads
\[
 s=R(z)/a,\quad r=\eta^{-1}(s),\quad
 u=\chi^{-1}\bigl(\operatorname{Fl}^V_{-\log s}(z)\bigr).
                                                               \tag{S19}
\]
The collar identity and the positive-parameter flow formulas
show that these maps are inverse diffeomorphisms.
After adjoining the exceptional point, (S18) gives a
homeomorphism
\[
 \Phi_{\rm sm}:E_{\rm sm}\xrightarrow{\cong}Z/K,\qquad
 p\Phi_{\rm sm}=p_{\rm sm},                               \tag{S20}
\]
where $pQ(x,t)=t$.  Continuity and its inverse at the exceptional
point follow from (S11) and the radial homeomorphism $\eta$.

For every $t\ne0$, the map
\[
 M\longrightarrow p_{\rm sm}^{-1}(t),\qquad
 x\longmapsto A_{\rm sm}^{-1}(x,t)                         \tag{S21}
\]
is a diffeomorphism.  Its inverse is
$\operatorname{pr}_M A_{\rm sm}$ on the fiber.  The target
is a smooth submanifold because the differential is surjective
there.  This verifies the smooth type of each regular fiber
through the actual positive-radius maps.

Finally, on the standard product define
\[
 f_{\rm sm}=p_{\rm sm}B_{\rm sm}^{-1}
               (\zeta_n^{-1}\times\mathrm{id}):
 S^n\times S^1\longrightarrow S^1.                        \tag{S22}
\]
Its conjugacy to the quotient projection is
$\Phi_{\rm sm}B_{\rm sm}^{-1}(\zeta_n^{-1}\times\mathrm{id})$,
with inverse $(\zeta_n\times\mathrm{id})B_{\rm sm}
\Phi_{\rm sm}^{-1}$.
After the Hurewicz property of $p$ is established below, this
displayed homeomorphism transfers every lifting problem and
its solution to (S22).  The smooth critical point and the
diffeomorphisms of its regular fibers have already been
verified directly above.

\subsection{Compatible triangulations and the PL identifications actually used}
\label{bv:sf:alln:actual-PL}

We specify the triangulations needed for the PL construction.
The primary triangulation input is Whitehead's
Theorems 6--8 and the addendum to Theorem 6
\cite[pp.~821--823]{BVsfWhitehead1940}.
His convention is explicit: combinatorial equivalence means
the existence of simplicially isomorphic rectilinear
subdivisions \cite[p.~809, footnote 3]{BVsfWhitehead1940}.
Thus an equivalence gives an actual PL homeomorphism of the
two abstract polyhedra, by the affine maps on those subdivisions,
and its inverse is the affine inverse on each image simplex.
It need not be the identity of the underlying smooth manifold.
The bounded-manifold extension of Theorems 7--8 is given in
the last paragraph of p.~822 and first two paragraphs of p.~823.
The \(C^1\) and nondegeneracy conventions are those of
pp.~810, 814, and 815: on each simplex the map extends to a \(C^1\)
map with full-rank differential on its affine span.

\subsubsection{Preserving the prescribed product collar}

Choose a \(C^1\) triangulation \(q_H:|K_H|\to H\) by
Whitehead's Theorem 7.  The product with a finite subdivision
of a signed interval, triangulated by the usual prism
subdivision, gives the \(C^1\) complex
\[
 q_C:|K_H|\times[-2d,2d]\longrightarrow M,\qquad
 (h,u)\longmapsto c(q_H(h),u),
 \tag{T1}
\]
where \(c\) is the smooth collar.
The differential in a product simplex is the direct sum of
the differential on \(H\) and the independent collar direction;
in particular it is nondegenerate.  The map is a homeomorphism
onto the closed collar.  The prism subdivision and the levels
\(-d,0,d\) are included as subcomplexes.

Here is the application of the relative addendum, including
the open set that it preserves.  Put
\[
 V=c(H\times(-d,d)).
\]
Choose finitely many coordinate \(n\)-simplices covering the
compact set outside \(c(H\times(-3d/2,3d/2))\), enlarged
slightly if necessary, with every such simplex disjoint from
\(\overline V\).  The interiors of these simplices and the
interior of the collar complex cover \(M\).
In Whitehead's notation, the subcomplexes made of simplices
meeting \(\overline V\) have a nonsingular union: only the
single prescribed collar complex contributes there.
The addendum to Theorem 6 therefore gives the common
triangulating approximation while leaving that complex
unchanged in \(V\).  Choose the approximation sufficiently
small to retain the finite covering by interiors, as in the
proof of Theorem 7.  Its nonsingular union covers all of \(M\).
It is the required triangulation
\[
 q_M:|K_M|\longrightarrow M.
 \tag{T2}
\]
Its restriction to a smaller closed collar is exactly (T1).
Consequently \(W_+\), \(W_-\), the intermediate collar levels,
and every \(U_a\) with chosen subdivision level \(a<d\) are
subpolyhedra.  The maps \(c\), the coordinate \(u\), and the
product with the circle coordinate are PL for these structures.
Only finitely many \(a\)'s will be needed.  Subdividing the
interval at all of them at the start treats them simultaneously.
One may take the same width for all the local modifications.

For completeness, this argument uses a closed ambient \(M=DW\).
It does not need to extrapolate Whitehead's bounded-manifold
paragraph to an unproved assertion about prescribed corners.
The product \(N_0=U_a\times[-a,a]\), with its face products,
has the product triangulation inherited from (T2).

\subsubsection{The sphere map in the PL category}

Let \(q_S:|K_S|\to S^n\) be a standard compatible
triangulation of the smooth sphere, and retain the already
constructed diffeomorphism \(\zeta_n:M\to S^n\).
The map \(\zeta_n^{-1}q_S\) is another \(C^1\)
triangulation of the same smooth \(M\).
Whitehead's Theorem 8 supplies subdivisions and a simplicial
isomorphism
\[
 \sigma_M:|K_M|\longrightarrow|K_S|.
 \tag{T3}
\]
We choose this isomorphism once.  Define
\[
 u_M=(\zeta_n^{-1}q_S)\sigma_M q_M^{-1},\qquad
 \zeta_{n,\mathrm{PL}}=\zeta_nu_M
                    =q_S\sigma_Mq_M^{-1}.
 \tag{T4}
\]
The first map is an isomorphism from the PL structure (T2)
to the structure transported from \(q_S\) by \(\zeta_n^{-1}\).
The second is a PL homeomorphism from the actual collar
triangulation of \(M\) to the standard PL sphere.  Their
inverses are respectively
\[
 q_M\sigma_M^{-1}q_S^{-1}\zeta_n,\qquad
 q_M\sigma_M^{-1}q_S^{-1}.
 \tag{T5}
\]
These formulas verify both inverse identities.  The smooth
construction uses \(\zeta_n\); the PL construction uses (T4).
No assertion that \(\zeta_n\) itself is PL in (T2) is made.

\subsubsection{The product with corners and its rounded smooth disk}

We next justify a PL ball map of the actual product \(N_0\),
with its specified product triangulation.
Its only product corners occur at
\(H_a\times\{-a,a\}\).
In a collar of \(H_a\), a two-dimensional normal section is
a rectangle
\[
 C_0=[-e,a]\times[-a,a].
\]
Its edge \(u=-e\) is the cut where we join the unchanged
interior part of the product.  Round only the two corners
at \(u=a\), by a smooth convex arc tangent to the adjacent
edges; call the resulting convex section \(C_1\).
It agrees with \(C_0\) on a neighborhood of the cut edge
and of the two corners on that edge.  Choose an interior
point \(o\) near the cut, and write \(r_i(\theta)>0\)
for the radial functions of \(C_i\) about \(o\).
Subdivide the angular circle at the directions from \(o\)
to the vertices of \(C_0\).  On each resulting closed sector
\(r_0\) is smooth and positive.  The function \(r_1\) is
smooth near the altered corners; at every unaltered corner
the two radial functions agree on an angular neighborhood.
Thus \(r_1-r_0\) is sectorwise smooth, continuous across
the radial boundaries, and zero on an open set of
directions reaching the cut edge.

Put \(r_v=(1-v)r_0+vr_1\), and fix a smooth
\(\psi:[0,\infty)\to[0,1]\), equal to \(1\) near \(1\)
and zero on \([0,1/2]\cup[2,\infty)\).
On each sector use the time-dependent radial vector field
\[
 X_v(o+\rho e^{i\theta})
    =\psi(\rho/r_v(\theta))(r_1(\theta)-r_0(\theta))e^{i\theta}.
 \tag{T6}
\]
It is zero near \(o\), has compact support, and is smooth
on each closed sector with a smooth extension across that
sector's boundary.  Its values on a common radial boundary
agree and are tangent to that boundary.
Solve the scalar radial differential equation separately
on each fixed ray.  Its smooth positive-radius solution
is unique; the derivative with respect to the initial
radius solves the scalar variational equation and is
\(\exp(\int\partial_\rho X_v\,dv)>0\).
Consequently its time-one map is a homeomorphism of the
plane, a smooth diffeomorphism on each sector, fixing the
center neighborhood and the cut neighborhood.
The solution through the boundary radius is exactly
\(\rho(v)=r_v(\theta)\), because
\(\psi(r_v/r_v)=1\) and
\(\partial_vr_v=r_1-r_0\).
It therefore maps \(C_0\) onto \(C_1\).
The inverse is the time-reversed radial flow.

Take the product with the \(H\) coordinate and use the
identity beyond the cut.  We obtain an actual homeomorphism
\[
 \omega:N_0\longrightarrow R,
 \tag{T7}
\]
where \(R\) is the rounded product.  Subdivide the planar
rectangle by the finite radial sectors and use product
subdivisions with \(K_H\).
On every simplex, \(\omega q_{N_0}\) extends to a smooth
nondegenerate map into \(R\).  In a nonzero radial chart
the angular variable is unchanged and the radial
derivative is positive, as just calculated.  Across a
radial wall the two one-sided tangent sectors stay on
their respective angular sides; hence their tangent
images have disjoint interiors and common boundary.
At the two rounded corner images they fill a half-plane,
and at interior walls they fill the whole normal plane.
This also verifies the nonsingular-complex condition at
the subdivision walls.  The \(H\) derivative is
independent of these two directions.
Thus
\(\omega q_{N_0}:|K_{N_0}|\to R\) is a \(C^1\)
triangulation of the smooth manifold with boundary \(R\).

The rounded product \(R\) is a standard smooth disk.
Here the comparison with the stabilized page is explicit.
Choose an increasing smooth collar compression
\(\lambda:[-e,a]\to[-e,0]\), equal to the identity near
\(-e\), with positive derivative everywhere and affine
near \(a\).  For example choose a positive smooth function
equal to \(1\) near \(-e\), constant near \(a\), and with
integral \(e\), and integrate it starting at \(-e\).
The choice is possible by a sufficiently short region
where it equals \(1\) and adjusting the positive constant
on the rest.  Then
\[
 d_U(h,u)=(h,\lambda(u))
 \tag{T8}
\]
and the identity off the collar give a diffeomorphism
\(U_a\to W_+\).
Choose the rounding of \(W_+\times[-a,a]\) as the image
of the chosen rounding under \(d_U\times\operatorname{id}\);
affineness near the changed corners makes this a smooth
convex rounding there.  The restriction of
\(d_U\times\operatorname{id}\), followed by an affine
interval change and the stabilized-page disk
identification, is a diffeomorphism
\[
 d_R:R\longrightarrow D^{n+1}.
 \tag{T9}
\]
Its inverse is the inverse stabilized-page identification,
the inverse interval change, and
\(d_U^{-1}\times\operatorname{id}\), with
\(\lambda^{-1}\) in the collar.

\subsubsection{The chosen PL ball map}

Fix a convex standard polyhedral ball \(P\) centered at \(0\)
inside the unit ball, and triangulate its boundary.
There is a compatible \(C^1\) triangulation of the ordinary
smooth unit disk with this abstract polyhedron.
One direct parametrization is useful here.
Write \(x=rv\), \(v\in\partial P\), \(0<r\leq1\), and choose
a smooth nondecreasing \(\chi\), zero near \(0\) and one
near \(1\).  Define
\[
 q_D(rv)=r\bigl((1-\chi(r))+\chi(r)/\|v\|\bigr)v,
 \qquad q_D(0)=0.
 \tag{T10}
\]
It is the identity near \(0\), and maps each boundary
point radially onto the unit sphere.  Along a fixed ray
its norm is
\[
 R(r)=r\bigl((1-\chi(r))\|v\|+\chi(r)\bigr),\qquad
 R'(r)=(1-\chi(r))\|v\|+\chi(r)
             +r\chi'(r)(1-\|v\|)>0.
\]
Thus it is a homeomorphism with inverse obtained by the
unique increasing radial inverse \(R^{-1}\).
On a cone over each boundary simplex the parameter
\(r\) is an affine function, and away from \(0\) the
formula is smooth with nonzero radial derivative.
At \(0\) it is the identity on a neighborhood.
It is therefore simplexwise smooth and nondegenerate.
The unchanged angular coordinate verifies the tangent
sector matching at shared faces.  This proves the claimed
compatible \(C^1\) triangulation \(q_D:P\to D^{n+1}\).

Now \(d_R^{-1}q_D:P\to R\) and
\(\omega q_{N_0}:|K_{N_0}|\to R\) are two \(C^1\)
triangulations of the same compact smooth manifold with
boundary.  Apply the bounded-manifold uniqueness proved
on p.~823 of Whitehead to obtain subdivisions and a
simplicial isomorphism
\[
 \sigma_N:|K_{N_0}|\longrightarrow P.
\]
Choose
\[
 \mathfrak b=\sigma_Nq_{N_0}^{-1}:N_0\longrightarrow P,
 \qquad
 \mathfrak b^{-1}=q_{N_0}\sigma_N^{-1}.
 \tag{T11}
\]
This is the PL ball map actually used in the cone
replacement.  The formulas show the inverse without
declaring \(\omega\), \(d_R\), or a previously chosen
smooth disk map PL.  Its restriction to the boundary is
the chosen PL sphere map of \(L_0\).
The global cone extension below uses this same restriction,
so no relative boundary extension is needed in (T11).

\subsection{The PL replacement and its standard regular fibers}
\label{bv:sf:alln:PL}

Use the collar triangulation \(q_M\), the actual PL sphere map
\(\zeta_{n,\mathrm{PL}}\), and the chosen PL ball map
\(\mathfrak b\) constructed in Section~\ref{bv:sf:alln:actual-PL}.
Their inverse formulas are (T5) and (T11).
These are the fixed PL identifications throughout this section.

\subsubsection{The quotient cone with its explicit inverse}

For an exterior collar of width $a$, put
\[
 U_a=W_+\cup(H\times[0,a]),\qquad H_a=H\times\{a\},
 \qquad N_0=U_a\times[-a,a].
\]
Its boundary is
\[
 L_0=(U_a\times\{-a,a\})\cup(H_a\times[-a,a]).               \tag{L1}
\]
These are manifolds in the PL category.  Collar compression
gives an explicit PL homeomorphism $U_a\to W_+$: in a signed
collar send $[-a,a]$ linearly onto $[-a,0]$, use the identity
at the inner end, and extend by the identity off the collar.
The map \(\mathfrak b=\sigma_Nq_{N_0}^{-1}\) in (T11)
identifies this actual product \(N_0\) with the standard
polyhedral \((n+1)\)-ball \(P\).
Its inverse is \(q_{N_0}\sigma_N^{-1}\), and its boundary
restriction identifies \(L_0\) with the standard PL \(n\)-sphere.

For $r>0$ define $\varphi_r:U_a\to U_{ra}$ to be the identity
on $W_+$ and
\[
 \varphi_r(h,u)=(h,ru)\quad\text{on the exterior collar}.
\]
At $r=0$ send that collar to its base and keep $W_+$ fixed.
The family is jointly continuous.  For the quotient $Q:Z\to Z/K$
define
\[
 \Psi_0:CL_0\longrightarrow N_0/K,\qquad
 \Psi_0([((x,t),r)])=Q(\varphi_r(x),rt).                    \tag{L2}
\]
At $r=0$ all these values belong to the single collapsed
class.  The formulas agree on the two seams of (L1) and on
the base of the collar.  They therefore define a continuous
map on the cone.

For a point $(x,t)\in N_0\setminus K$, let $u_+(x)=0$ on
$W_+$ and $u_+(h,u)=u$ outside.  Its inverse coordinates are
\[
 r=\max\{|t|/a,u_+(x)/a\},\qquad
 \Psi_0^{-1}(Q(x,t))
 =\left[\left(\varphi_r^{-1}(x),t/r\right),r\right].        \tag{L3}
\]
Here $r>0$, and the maximum makes either the height equal
to $\pm a$ or the exterior collar coordinate equal to $a$.
Thus the indicated point belongs to $L_0$.
The inverse $\varphi_r^{-1}$ keeps $W_+$ fixed and divides
the positive collar coordinate by $r$.  Substitution in
(L2)--(L3) proves both inverse identities.  Continuity at
the apex follows from the compact-to-Hausdorff bijection.
At $r=1$ the boundary map is the identity.

Let
\[
 E_{\rm PL}=(Z\setminus\operatorname{int}N_0)\cup_{L_0}CL_0.
                                                               \tag{L4}
\]
The cone is a PL ball, and the two boundary collars match,
so (L4) is a closed PL manifold.  On the exterior use $Q$,
and on the cone use (L2).  They give a homeomorphism
\[
 \Phi_{\rm PL}:E_{\rm PL}\xrightarrow{\cong}Z/K.             \tag{L5}
\]
Its inverse is (L3) on the changed neighborhood and the
unchanged representative elsewhere.
Write $h=t|_{L_0}$.  Use the old circle projection on the
exterior and define the inserted map by
\[
 p_{\rm PL}([l,r])=r h(l),\qquad p_{\rm PL}(\text{apex})=0.
                                                               \tag{L6}
\]
Choose a finite triangulation on which $h$ is affine.
On a cone simplex, with its apex coordinate and base
coordinates $r\lambda_i$, this function is
$\sum_i(r\lambda_i)h(v_i)$, so it is affine.
It agrees with the exterior height at $r=1$.  The map is
PL and satisfies the exact equation
\[
 p\Phi_{\rm PL}=p_{\rm PL}.                                \tag{L7}
\]

\subsubsection{A PL isomorphism of the total space with the old product}

Put \(b=\mathfrak b:N_0\to P\), the map (T11), where \(P\)
is the chosen convex polyhedral \((n+1)\)-ball centered at
the origin.  Define
\[
 B_{\rm PL}:E_{\rm PL}\longrightarrow Z
\]
as the identity on the exterior and on the cone as
\[
 B_{\rm PL}([l,r])=b^{-1}(r b(l)).                           \tag{L8}
\]
The boundary equality is $b^{-1}(b(l))=l$.
Every nonzero $y\in P$ has a unique representation
$y=r v$, with $v\in\partial P$ and $0<r\le1$.
Thus the inverse on $N_0$ is
\[
 b^{-1}(y)\longmapsto[b^{-1}(v),r],
\]
and $b^{-1}(0)$ maps to the cone apex.
Coning the boundary triangulations gives a simplicial
description of (L8): the apex maps to $b^{-1}(0)$ after
the cone map into $P$, and each boundary simplex uses its
given PL map $b$.  This proves that (L8) and its inverse
are PL after the matching finite subdivisions.
Hence $B_{\rm PL}$ is a global PL homeomorphism.
The composite $(\zeta_{n,\mathrm{PL}}\times\mathrm{id})B_{\rm PL}$ identifies
the total space with the standard PL product $S^n\times S^1$.

\subsubsection{The slice-to-cap map at every nonzero level}

We verify the PL type of the fibers, including their gluing
to the unchanged exterior.  Let $0<|t_0|<a$ and put
$\epsilon=\operatorname{sign}(t_0)$ and $c=|t_0|$.
Use $h_\epsilon=\epsilon h$.  The part of the fiber in the
cone is
\[
 D_c=\{[l,r]:r h_\epsilon(l)=c\},
\]
and the corresponding cap of the boundary is
\[
 C_c=\{l\in L_0:h_\epsilon(l)\ge c\}.                       \tag{L9}
\]
The radial map $[l,r]\mapsto l$ has the inverse
$l\mapsto[l,c/h_\epsilon(l)]$.  We replace this projective
map by an actual PL map with the same boundary values.

For every simplex $\sigma$ of the triangulated $L_0$, take
the polytopes
\[
 P_\sigma=(\text{cone }\sigma)\cap\{r h_\epsilon=c\},
 \qquad Q_\sigma=\sigma\cap\{h_\epsilon\ge c\}.             \tag{L10}
\]
The nonempty polytopes form finite polytopal complexes;
intersections are their common faces.  Central projection
from the cone apex gives a projective bijection
$P_\sigma\to Q_\sigma$.
The affine face hyperplanes inherited from a face of
$\sigma$ correspond under this projection.  The remaining
face at $r=1$ corresponds to the cutting face
$h_\epsilon=c$.  Consequently the correspondence identifies
the entire face posets, consistently on common faces.

Subdivide both complexes barycentrically.  For every
nonempty face $F$ of a polytope on the left, send its
barycenter to the barycenter of the corresponding face
on the right.  Extend linearly on every simplex indexed
by an increasing chain of faces.  The face-poset
isomorphism shows that this defines a simplicial
isomorphism of the subdivisions, hence a PL homeomorphism
\[
 \beta_c:D_c\xrightarrow{\cong}_{\rm PL}C_c.                \tag{L11}
\]
On $r=1$, the corresponding faces are literally the same
cutting polytopes in $L_0$.  Their barycenters coincide, so
$\beta_c$ fixes this whole boundary pointwise.
Its inverse is the affine extension of the inverse
barycenter correspondence on the same chains.

The cap $C_c$ consists of the face $U_a\times\{\epsilon a\}$
and the side $H_a\times\{t:c\le\epsilon t\le a\}$.
It is a copy of $W_+$ with a longer exterior collar.
Give that collar the coordinate $s$ defined by
\[
 s=u\quad\text{on }((h,u),\epsilon a),\qquad
 s=2a-\epsilon t\quad\text{on }((h,a),t).                  \tag{L12}
\]
The two formulas agree at the common edge, where $s=a$.
The full range is $0\le s\le2a-c$.
Define
\[
 R_c:C_c\longrightarrow U_a
\]
to be the identity on $W_+$ in the cap face and to send
the longer collar to the old one by
\[
 R_c(h,s)=\left(h,\frac{a s}{2a-c}\right).                  \tag{L13}
\]
It is a PL homeomorphism.  Its inverse first sets
$s=(2a-c)u/a$; for $s\le a$ it uses the cap face
$((h,s),\epsilon a)$, and for $s\ge a$ it uses the side
$((h,a),\epsilon(2a-s))$.  These inverse branches agree
at $s=a$ and are affine in the collar coordinates.
The inner seam $s=0$ agrees with the identity on $W_+$.
At the outer boundary $s=2a-c$ the image is exactly
$(h,a)$, the boundary point of $U_a$ at original height
$t_0=\epsilon c$.

Therefore $R_c\beta_c$, followed by adjoining the height
$t_0$, identifies $D_c$ with $U_a\times\{t_0\}$ by a
PL map whose boundary agrees pointwise with the
unchanged exterior fiber.  Extend by the identity on
$(M\setminus\operatorname{int}U_a)\times\{t_0\}$.
This gives an actual PL homeomorphism
\[
 p_{\rm PL}^{-1}(t_0)\xrightarrow{\cong}_{\rm PL}M.         \tag{L14}
\]
Its inverse uses the inverse of $R_c$ and the inverse
barycenter correspondence on the replaced piece and
the identity outside.  At $|t_0|=a$ the cone slice is
already the cap face $U_a\times\{t_0\}$ and the map is
the identity there.  For levels outside $[-a,a]$ the
fiber is unchanged.  Thus every nonexceptional fiber
is the standard PL sphere, through (L14) and $\zeta_{n,\mathrm{PL}}$.

On the standard product the final PL map is
\[
 f_{\rm PL}=p_{\rm PL}B_{\rm PL}^{-1}
                 (\zeta_{n,\mathrm{PL}}^{-1}\times\mathrm{id}).          \tag{L15}
\]
Its conjugacy to the quotient projection is
$\Phi_{\rm PL}B_{\rm PL}^{-1}(\zeta_{n,\mathrm{PL}}^{-1}\times\mathrm{id})$,
with the inverse obtained by reversing these three actual
homeomorphisms.  Equation (L7) proves the intertwining.
The controlled quotient proof below supplies the Hurewicz
property transferred by this conjugacy.

\subsection{All PL projection charts away from the cone vertex}
\label{bv:sf:alln:PL-charts}

We prove that the local PL block has exactly one PL critical
point, where a regular point means a point admitting a PL
chart in which the map is projection onto a real coordinate.
Use \(N_0=U_a\times[-a,a]\), \(L_0=\partial N_0\),
and \(p_{\rm PL}([l,r])=r h(l)\) on \(CL_0\).
The coordinate on the base arc is centered at its exceptional
value; adding that value returns the circle map.

We first spell out the PL convention behind the weighted
coordinates.  If \(\psi:O\to\mathbb R^d\) is a local PL chart
of a piece of \(L_0\), its coned map is
\[
 [l,r]\longmapsto(r\psi(l),r).
 \tag{C1}
\]
On a subdivision on which \(\psi\) is affine, these are affine
functions of the coned barycentric coordinates.
The map is injective for \(r>0\).  Its inverse reads
\(l=\psi^{-1}(X/r)\) in cone notation; as a map to the coned
polyhedron it is the affine inverse on each image simplex.
It is therefore PL, although the notation for its base
representative contains a division.  At a point with
\(r_0>0\), a sufficiently small neighborhood of
\((r_0\psi(l_0),r_0)\) lies in the image of the relevant
open coned chart: the condition \(X/r\in\psi(O)\) is open.
This justifies shrinking to product neighborhoods in each
of the following displayed coordinates.

\subsubsection{Points with \(0<r<1\)}

On the interior of the cap \(U_a\times\{\epsilon a\}\),
\(\epsilon\in\{-1,1\}\), choose a PL chart \(\psi\) on
the interior of \(U_a\).  The coordinates and inverse are
\[
 [((x,\epsilon a),r)]
       \longmapsto (X,\lambda)=(r\psi(x),\epsilon ar),
 \qquad
 (X,\lambda)\longmapsto
 [((\psi^{-1}(X/r),\epsilon a),r)],\quad
 r=\epsilon\lambda/a .
 \tag{C2}
\]
Near a specified positive-radius cap point, \(0<r<1\)
and \(\psi^{-1}(X/r)\) stays in its chosen chart.
Both maps are PL by (C1), and the height is \(\lambda\).

On the interior of the side \(H_a\times(-a,a)\), choose
a local PL chart \(\psi:H\supset O\to\mathbb R^{n-1}\).
The coordinates are
\[
 [(((h,a),t),r)]\longmapsto
 (X,r,\lambda)=(r\psi(h),r,rt).
 \tag{C3}
\]
The inverse is
\([(( (\psi^{-1}(X/r),a),\lambda/r),r)]\).
The inequalities \(r>0\), \(r<1\), and \(|\lambda|<ar\)
hold on an open neighborhood of the given point.
The displayed coordinates are PL and make the map
projection onto \(\lambda\).  This includes every
zero-level point with \(0<r<1\).

At the common edge \(H_a\times\{\epsilon a\}\) of cap
and side, let \(\alpha\geq0\) be the inward boundary
collar coordinate in \(U_a\).  On the side set
\(\beta=\epsilon t-a\leq0\).  The boundary of the normal
quadrant \(\alpha\geq0,\ \beta\leq0\) is a line with
PL coordinate \(z\), given by
\[
 z=\alpha\quad\text{on the cap},\qquad
 z=\beta\quad\text{on the side}.
 \tag{C4}
\]
The inverse uses the cap point of inward coordinate \(z\)
when \(z\geq0\), and the side point of height
\(\epsilon(a+z)\) when \(z\leq0\).  These formulas agree
at zero.  They are PL, including that common point.
In this chart the boundary height satisfies
\(\epsilon t(l)=a+\min(z,0)\).
With \(X=r\psi(h)\), \(Z=rz\), and \(r>0\), define
\[
 (X,Z,r)\longmapsto
 (X,Z,\lambda),\qquad
 \lambda=\epsilon\bigl(ar+\min(Z,0)\bigr).
 \tag{C5}
\]
Its inverse has
\[
 r=\frac{\epsilon\lambda-\min(Z,0)}a,\qquad
 h=\psi^{-1}(X/r),\qquad z=Z/r,
 \tag{C6}
\]
followed by (C4) to read the boundary representative.
The change from \((X,Z,r)\) to \((X,Z,\lambda)\) and
its inverse are piecewise affine.  At a point with
\(0<r<1\), those inequalities persist on a sufficiently
small open coordinate neighborhood.  Equations
(C1) and (C4)--(C6) therefore give the requested PL
projection chart also at every interior cap--side edge.

\subsubsection{The seam \(r=1\)}

At an interior cap point, use (C2) for the inserted
side.  On the unchanged exterior use
\[
 (x,t)\longmapsto(\psi(x),t).
 \tag{C7}
\]
At \(r=1,t=\epsilon a\), the two formulas have
\(X=\psi(x)\) and \(\lambda=\epsilon a\).
Their images are the two adjoining sides of that
hyperplane, since \(\epsilon\lambda<a\) in the cone
and \(\epsilon\lambda>a\) in the exterior.
Their inverses are respectively (C2) and
\((X,\lambda)\mapsto(\psi^{-1}(X),\lambda)\).
They match on the hyperplane.  Restricting to a small
open product box therefore gives a PL chart with
height \(\lambda\).

At an interior side point, write \(u\) for the exterior
collar coordinate in \(M\), so the attaching side is
\(u=a\).  On the cone and exterior, respectively, use
\[
 \begin{split}
 [(((h,a),t),r)]&\longmapsto
       (X,v,\lambda)=(r\psi(h),a(1-r),rt),\\
 ((h,u),t)&\longmapsto
       (X,v,\lambda)=(\psi(h),a-u,t).
 \end{split}
 \tag{C8}
\]
At the seam \(v=0\) the expressions agree.
For \(v\geq0\) the inverse sets
\[
 r=1-v/a,\quad h=\psi^{-1}(X/r),\quad t=\lambda/r
\]
and returns the cone point.
For \(v\leq0\) it returns
\(((\psi^{-1}(X),a-v),\lambda)\) in the exterior.
The former inverse is PL in the weighted cone
coordinates (C1), and the latter is a PL product map.
The strict side inequality \(|t|<a\), together with
continuity and \(r\) near \(1\), permits a small open
product box crossing \(v=0\).
Both inverse branches agree there.  This is a PL
projection chart, and includes the zero level on the
side seam.

It remains to treat the cap--side corner at the seam.
Use \(\alpha,\beta\) from (C4), but allow both signs in
the ambient product chart.  The old block is the
quadrant \(\alpha\geq0,\beta\leq0\); its exterior is
the complement of the quadrant's interior.
In the cone collar put
\[
 A=r\alpha,\qquad B=r\beta,\qquad s=a(1-r).
\]
The two branches of its boundary representative are
\[
 A\geq0,\ B=0,\ s\geq0;\qquad
 A=0,\ B\leq0,\ s\geq0.
\]
Their common height satisfies
\(\epsilon p_{\rm PL}-a=B-s\).
The map of the normal section is
\[
 \alpha'=A+s,\qquad\beta'=B-s.
 \tag{C9}
\]
Its cap branch has \(\alpha'\geq-\beta'\);
its side branch has \(\alpha'\leq-\beta'\).
Together they cover \(\alpha'\geq0,\beta'\leq0\).
The inverse formulas are
\[
 \begin{array}{ll}
 s=-\beta',\quad A=\alpha'+\beta',\quad B=0,
       &\alpha'\geq-\beta',\\
 s=\alpha',\quad A=0,\quad B=\alpha'+\beta',
       &\alpha'\leq-\beta'.
 \end{array}
 \tag{C10}
\]
They agree on the dividing ray.
Recover \(r=1-s/a\); the unweighted boundary
coordinates are \(\alpha=A/r,\beta=B/r\).
Keep \(X=r\psi(h)\) as the remaining coordinate and
recover \(h=\psi^{-1}(X/r)\).
Thus (C9)--(C10), together with (C1), are PL maps with
the displayed inverse on a neighborhood where \(s<a\).
At \(s=0\) their restriction is the identity on the
old boundary, and \(X=\psi(h)\).
On the unchanged exterior use
\((h,\alpha,\beta)\mapsto(\psi(h),\alpha,\beta)\).
These maps and their inverses agree on both boundary
axes, so they give a PL chart across the whole corner.
The quadrant and its exterior fill a neighborhood of
the origin in the normal plane; hence the image contains
a full open product box.  In that box the actual map is
\[
 p_{\rm PL}=\epsilon(a+\beta').
 \tag{C11}
\]
This is projection after the affine base coordinate
change \(\beta'\mapsto\epsilon(a+\beta')\).
The same displayed formulas cover both signs through
the explicitly chosen \(\epsilon\).

All exterior points away from the attaching boundary
have the original product chart.
Equations (C2)--(C11) cover every positive-radius point
of the cone and every point of the seam.
At the vertex, the zero fiber has the cone neighborhood
on \(H=\partial W\) with nontrivial punctured
fundamental group proved above.  A PL projection chart
would give it a PL \(\mathbb R^n\) neighborhood, which
contradicts that calculation.
There is therefore exactly one PL critical point in
the block.  In the finite global construction the
blocks are disjoint, so these charts give exactly
one PL critical point above each prescribed \(b_j\)
and no other PL critical points.

\subsection{Any prescribed finite set of exceptional values}
\label{bv:sf:alln:finite}

Fix \(n\geq4\), the page \(W=W_n\) constructed above, and
\(M=DW\).  Retain the smooth diffeomorphism
\(\zeta_n:M\longrightarrow S^n\) and the separately chosen PL
homeomorphism \(\zeta_{n,\mathrm{PL}}:M\longrightarrow S^n\).
In both cases the circle is \(\mathbb R/\mathbb Z\), with its
usual smooth structure, its polygonal PL structure, and length
metric \(d([s],[t])=\min_{m\in\mathbb Z}|s-t-m|\).
Let
\[
 B=\{b_1,\ldots,b_k\}\subset\mathbb R/\mathbb Z.
\]
Choose \(\epsilon_j>0\) so that the closed arcs
\[
 A_j=\{b_j+t:|t|\leq2\epsilon_j\}
\]
are pairwise disjoint and each displayed coordinate is injective.
The map \(t\mapsto b_j+t\) and its inverse are the actual base
coordinates used below.  Set \(Z=M\times S^1\), and collapse the
pairwise disjoint compact sets
\[
 K_j=W_+\times\{b_j\}\qquad(1\leq j\leq k)
\]
individually.  Denote the quotient by \(E\), the quotient map by
\(Q:Z\to E\), and the quotient circle projection by \(p:E\to S^1\).
Section~\ref{bv:sf:alln:quotient} proves the full Hurewicz property of this
particular finite quotient, including the small homotopies
required by strong regularity.

\subsubsection{The complete smooth gluing map}

For each \(j\), choose the level parameter \(a_j>0\) small enough
that the smooth neighborhood \(N_j=\{R_j\leq a_j\}\) of \(K_j\)
lies in \(M\times\operatorname{int}A_j\), where
\[
 R_j(x,t)=\sqrt{k(x)^2+t^2}.
\]
Here \(t\) is the displayed coordinate centered at \(b_j\).
The earlier construction gives
\[
 L_j=\partial N_j,\quad
 F_j:D^{n+1}\longrightarrow N_j,\quad
 \chi_j=F_j|_{S^n},\quad
 \Theta_j(l,r)=\operatorname{Fl}^{V_j}_{\log r}(l).
 \tag{M1}
\]
The collar correction gives a diffeomorphism \(K_j^{\rm col}\)
of \(N_j\), equal to the identity on \(L_j\), such that
\[
 F'_j=K_j^{\rm col}F_j,\qquad
 F'_j(ru)=\Theta_j(\chi_j(u),r)\quad\text{for }r\text{ near }1.
 \tag{M2}
\]
The superscript distinguishes this diffeomorphism from the
collapsed subset \(K_j\).
All the neighborhoods in (M1) are disjoint.

Form the smooth manifold
\[
 E_{\rm sm}=
 \left(Z\setminus\bigcup_{j=1}^k\operatorname{int}N_j\right)
 \cup_{\chi_1,\ldots,\chi_k}
 \coprod_{j=1}^k D^{n+1}_j .
 \tag{M3}
\]
Its collar charts use \(r\) on the inserted disk and the
continuation of \(\Theta_j(l,r)\) to \(r>1\) on the exterior.
Define
\[
 B_{\rm sm}:E_{\rm sm}\longrightarrow Z,\qquad
 B_{\rm sm}(z)=z\text{ on the exterior},\quad
 B_{\rm sm}(y)=F'_j(y)\text{ on }D^{n+1}_j .
 \tag{M4}
\]
At \(y=u\in S^n\), (M4) has the common value
\(\chi_j(u)\), so it respects every gluing relation.
In the collar chart its two branches are the single expression
\(\Theta_j(\chi_j(u),r)\) by (M2).  Hence it is smooth at the
seam.  Its inverse is the identity off the \(N_j\) and is
\[
 B_{\rm sm}^{-1}(z)=F_j^{-1}(K_j^{\rm col})^{-1}(z)
 \quad(z\in N_j).
 \tag{M5}
\]
On a collar, (M5) takes \(\Theta_j(l,r)\) to
\(r\chi_j^{-1}(l)\), proving its smoothness at the seam.
Equations (M4)--(M5) compose to the identity on every piece.
Thus \(B_{\rm sm}\) is a global diffeomorphism, and
\[
 T_{\rm sm}=(\zeta_n\times\operatorname{id})B_{\rm sm}
       :E_{\rm sm}\xrightarrow{\ \cong\ }S^n\times S^1
 \tag{M6}
\]
is the required identification with the standard smooth product.
This construction uses the restriction of the already chosen
disk map \(F_j\); no extension of an independently chosen sphere
map is part of (M3).

Let \(\eta:[0,1]\to[0,1]\) be the flat strictly increasing
function constructed above, equal to \(r\) near \(1\), and put
\(\tau_j=t|_{L_j}\).  Define a smooth map to the circle by
\[
 p_{\rm sm}(z)=\operatorname{pr}_{S^1}(z)
       \text{ on the exterior},\qquad
 p_{\rm sm}(ru)=b_j+\eta(r)\tau_j(\chi_j(u))
       \text{ on }D_j^{n+1}.
 \tag{M7}
\]
The value at the center is \(b_j\).  Both branches of (M7)
have the same collar expression
\(b_j+r\tau_j(\chi_j(u))\), since \(\eta(r)=r\) there.
Flatness proves smoothness at each center, with zero
differential.  At positive radius the derivative is
\[
 d(p_{\rm sm}-b_j)
   =\eta'(r)\,\tau_j(\chi_j(u))\,dr
     +\eta(r)\,d(\tau_j\chi_j)_u .
 \tag{M8}
\]
If \(\tau_j(\chi_j(u))\ne0\), the radial term is nonzero.
If it is zero, the angular term is nonzero because \(0\) is
a regular value of \(\tau_j\), and \(\eta(r)>0\).
The exterior projection is a submersion.  Consequently the
critical set consists exactly of the \(k\) disk centers, with
pairwise distinct critical values \(B\).

On the complement of those centers define
\[
 A_{\rm sm}(z)=z\text{ on the exterior},\qquad
 A_{\rm sm}(ru)=\Theta_j(\chi_j(u),\eta(r)).
 \tag{M9}
\]
The formulas coincide near the seams.  They give a
diffeomorphism
\[
 A_{\rm sm}:E_{\rm sm}\setminus\{0_1,\ldots,0_k\}
      \longrightarrow Z\setminus\bigcup_jK_j .
\]
For \(z\in N_j\setminus K_j\), its inverse is the disk point
\[
 \eta^{-1}(R_j(z)/a_j)\,
 \chi_j^{-1}\!
 \left(\operatorname{Fl}^{V_j}_{-\log(R_j(z)/a_j)}(z)\right);
 \tag{M10}
\]
elsewhere it is the unchanged point.  Substitution in
(M9)--(M10) uses \(R_j(\Theta_j(l,s))=a_js\) and gives both
inverse identities.  The identity
\(\operatorname{pr}_{S^1}A_{\rm sm}=p_{\rm sm}\) follows from
the height identity for \(\Theta_j\).

The map \(QA_{\rm sm}\) extends to a map
\(\Phi_{\rm sm}:E_{\rm sm}\to E\) by \(0_j\mapsto Q(K_j)\).
Continuity there follows from the uniform shrinkage
\(\Theta_j(L_j,s)\to K_j\) in the quotient as \(s\to0\).
It is a bijection by (M10) and the descriptions of the collapsed
classes.  Its compact source and Hausdorff target make it a
homeomorphism, with \(p\Phi_{\rm sm}=p_{\rm sm}\).

For every \(b\notin B\) the actual regular-fiber diffeomorphism is
\[
 R_{{\rm sm},b}:S^n\longrightarrow p_{\rm sm}^{-1}(b),
 \qquad
 R_{{\rm sm},b}(x)
       =A_{\rm sm}^{-1}(\zeta_n^{-1}(x),b).
 \tag{M11}
\]
Its inverse is \(\zeta_n\operatorname{pr}_M A_{\rm sm}\).
The two formulas are smooth and compose to the identity.
This proves the standard smooth type of every regular fiber,
including levels that pass through one of the replacement
neighborhoods.

\subsubsection{The complete PL gluing map}

Choose product neighborhoods
\[
 N_{0j}=U_{a_j}\times[-a_j,a_j]\subset
 M\times\operatorname{int}A_j,\qquad L_{0j}=\partial N_{0j},
\]
with disjoint images, and use the triangulations and the
separately chosen PL ball maps
\(\mathfrak b_j:N_{0j}\to P_j\) justified above.
Each \(P_j\) is a convex polyhedral \((n+1)\)-ball with
an interior point designated \(0\).
The inserted PL manifold is
\[
 E_{\rm PL}=
 \left(Z\setminus\bigcup_j\operatorname{int}N_{0j}\right)
       \cup_{L_{01},\ldots,L_{0k}}\coprod_j CL_{0j}.
 \tag{M12}
\]
The identity on the exterior and
\[
 B_{\rm PL}([l,r])=\mathfrak b_j^{-1}(r\mathfrak b_j(l))
 \quad([l,r]\in CL_{0j})
 \tag{M13}
\]
give a PL homeomorphism \(B_{\rm PL}:E_{\rm PL}\to Z\).
Indeed choose a boundary subdivision on which
\(\mathfrak b_j|_{L_{0j}}\) is simplicial.
The map \([l,r]\mapsto r\mathfrak b_j(l)\) is affine on
its cone simplices.  Refine the target cone subdivision to a
common finite subdivision with a subdivision of \(P_j\) on
which \(\mathfrak b_j^{-1}\) is affine.  Pull that refinement
back through each affine cone simplex map and triangulate the
resulting finite polytopal intersections.  On every resulting
source simplex both factors of (M13) are affine.
This proves that their composite is PL, without assuming the
inverse ball map affine on the initial cones.  For \(y\in N_{0j}\setminus
\{\mathfrak b_j^{-1}(0)\}\), write uniquely
\(\mathfrak b_j(y)=rv\), where \(v\in\partial P_j\) and
\(0<r\leq1\).  The inverse is
\([\,\mathfrak b_j^{-1}(v),r\,]\), and the center is sent to
the cone vertex.  At \(r=1\) both maps are the identity on
the attaching boundary.  This verifies the inverse and the
seam, rather than choosing an extension of a boundary map.
Consequently
\[
 T_{\rm PL}=(\zeta_{n,\rm PL}\times\operatorname{id})B_{\rm PL}
       :E_{\rm PL}\xrightarrow{\ \cong_{\rm PL}\ }S^n\times S^1.
 \tag{M14}
\]

On the exterior let \(p_{\rm PL}\) be the circle projection,
and on the \(j\)-th cone put
\[
 p_{\rm PL}([l,r])=b_j+r h_j(l),\qquad h_j=t|_{L_{0j}}.
 \tag{M15}
\]
The coordinate \(h_j\) is affine on the chosen triangulation.
On the cone its extension is affine with vertex value zero,
so (M15) is PL, including its center.  The maps
\[
 [((x,t),r)]\longmapsto
 Q(\varphi_r(x),b_j+rt)
 \tag{M16}
\]
on the cones, together with \(Q\) on the exterior, give
\(\Phi_{\rm PL}:E_{\rm PL}\to E\).
The inverse coordinates on the \(j\)-th changed neighborhood are
exactly \(r=\max\{|t|/a_j,u_+(x)/a_j\}\) and
\([(\varphi_r^{-1}(x),t/r),r]\).
The center is the collapsed class.  These formulas prove
bijectivity; compactness and the quotient topology prove
continuity and inverse continuity.  Moreover
\(p\Phi_{\rm PL}=p_{\rm PL}\).

For a regular value \(b\), at most one of the disjoint arcs
contains \(b\).  If none does, its fiber is the unchanged \(M\).
Inside an arc, write \(b=b_j+t_0\) with \(t_0\ne0\).
For \(0<|t_0|<a_j\), the face-poset isomorphism
\(\beta_{|t_0|}\), followed by the collar compression
\(R_{|t_0|}\), gives the map from the changed part of the
fiber onto \(U_{a_j}\) proved in (L10)--(L14).  It is the
identity on the attaching \(H_{a_j}\), so adjoining the
identity of \(M\setminus\operatorname{int}U_{a_j}\) gives a
PL homeomorphism \(C_b:p_{\rm PL}^{-1}(b)\to M\).
Its inverse uses \(R_{|t_0|}^{-1}\), then
\(\beta_{|t_0|}^{-1}\), on \(U_{a_j}\), and is the identity
outside.  At \(|t_0|=a_j\) the changed part is the top or
bottom face and this formula is the displayed face
identification; at \(|t_0|>a_j\) no replacement meets the level.
Thus
\[
 \zeta_{n,\rm PL}C_b:p_{\rm PL}^{-1}(b)
          \xrightarrow{\ \cong_{\rm PL}\ }S^n
 \tag{M17}
\]
proves the standard PL type of every regular fiber.

\subsubsection{The two maps on the standard product and the exact lifting transfer}

Define
\[
 f_{\rm sm}=p_{\rm sm}T_{\rm sm}^{-1},\qquad
 f_{\rm PL}=p_{\rm PL}T_{\rm PL}^{-1}.
 \tag{M18}
\]
Their domains are the standard smooth and standard PL
\(S^n\times S^1\), respectively.  They are related by the
explicit source homeomorphism
\[
 C=T_{\rm sm}\Phi_{\rm sm}^{-1}\Phi_{\rm PL}T_{\rm PL}^{-1},
 \qquad
 C^{-1}=T_{\rm PL}\Phi_{\rm PL}^{-1}\Phi_{\rm sm}T_{\rm sm}^{-1}.
 \tag{M19}
\]
Cancellation of adjacent inverse factors gives both inverse
identities and \(f_{\rm sm}C=f_{\rm PL}\).
No smoothness or PL property of \(C\) is needed or asserted.
The standard-product maps to the quotient are
\[
 U_{\rm sm}=\Phi_{\rm sm}T_{\rm sm}^{-1},\qquad
 U_{\rm PL}=\Phi_{\rm PL}T_{\rm PL}^{-1}.
\]
For either choice \(U\), \(f=pU\).  Given any space \(D\),
an initial map \(g:D\to S^n\times S^1\), and a homotopy
\(H:D\times I\to S^1\) with \(H(d,0)=f(g(d))\),
the Hurewicz property of \(p\) supplies a lift
\(\widetilde H:D\times I\to E\) with initial map \(Ug\).
Then \(U^{-1}\widetilde H\) is continuous, starts at \(g\),
and has projection \(H\).  This is the full Hurewicz
property for each map in (M18), with no restriction on \(D\).
Their compact domains also make them proper.

For \(b_j\in B\), the fiber is the quotient \(M/W_+\)
through \(\Phi_{\rm sm}\) or \(\Phi_{\rm PL}\).
It has precisely one nonmanifold point: away from the
collapsed class, the quotient is the identity on the open
manifold \(M\setminus W_+\); at the class, its punctured
cone neighborhoods have fundamental group \(\pi_1(H)\ne1\),
as proved above.  Their local homology is that of
\(\mathbb R^n\), so half-space and corner charts are
excluded as well.  The constructed \(g_a,F_\theta,G_\theta\)
exhibit a homotopy equivalence of this fiber with \(M\),
hence with \(S^n\).
The smooth fiber has its one critical point at this
nonmanifold point.  The nonexceptional fibers are
standard in the respective categories by (M11) and (M17).

The exceptional values are exactly the values at which
local triviality fails even in the topological category.
Indeed a local trivialization over an arc containing \(b_j\)
would, by restricting that homeomorphism to a regular level
and to \(b_j\), give a homeomorphism from \(S^n\) to \(M/W_+\).
It would send a Euclidean chart to a chart at the singular
class, contradicting the punctured-neighborhood calculation.
Over the complement of \(B\), (M9) gives an explicit smooth
product structure for \(f_{\rm sm}\); transport by (M19)
gives a topological product structure for \(f_{\rm PL}\).

If \(B=\varnothing\), use the projection \(S^n\times S^1\to S^1\)
in both categories.  Its homotopy lift is
\((x(d),H(d,s))\) for initial map \(d\mapsto(x(d),H(d,0))\).
It has no exceptional values or smooth critical points.
This treats every finite prescribed set, including the empty set,
and completes the proof of Theorem~\ref{bv:sf:singular-maps}.

\subsection{The contractible-page cone construction below dimension four}
\label{bv:sf:alln:lowdim}

\begin{proposition}[Contractible-page collapse in dimensions at most three]
\label{bv:sf:low-dimensional-collapse}
Let \(W\) be a compact contractible smooth \(n\)-manifold with
boundary, where \(0\le n\le3\).  Form its double
\(M=DW=W_-\cup_{\partial W}W_+\), and let
\(q:M\to Q=M/W_+\) collapse the indicated copy to
\(p=q(W_+)\).  Both \(M\) and \(Q\) are compact topological
\(n\)-manifolds without boundary.
For \(1\le n\le3\), the boundary is homeomorphic to
\(S^{n-1}\), and the quotient collar at \(p\) has the
Euclidean chart (D2), with inverse (D3).
For \(n=0\), both spaces are discrete two-point spaces,
and the collapsed copy is already a singleton.
Thus the collapsed point of this construction is a manifold
point in each of these four dimensions.
\end{proposition}
\sourcecredit{\citet[Theorem 3.43, p.~254, with \(A=\varnothing\),
\(B=\partial W\), \(R=\mathbb Z\), \(k=n-i\)]{HatcherAT}; \citet[Chapter 9, Theorem 3.5, pp.~204--205]{NCHirsch1976}.}

\begin{proof}

For \(n=0\), a nonempty compact contractible zero-manifold
\(W\) is one point.  Its boundary is empty and its double
\(DW=W_+\amalg W_-\) is a two-point discrete space.
The collapsed copy \(W_+\) is already a singleton.
The quotient map is the identity on the two equivalence
classes, with inverse sending each class to its unique
point.  Each singleton neighborhood is a chart of
\(\mathbb R^0\), so this case produces no nonmanifold
point.

For \(1\leq n\leq3\), such a page is orientable and has nonempty
boundary \(H\).  Poincare--Lefschetz duality
\cite[Theorem 3.43, p.~254, with \(A=\varnothing\),
\(B=\partial W\), \(R=\mathbb Z\), \(k=n-i\)]{HatcherAT}
and the long exact sequence of \((W,H)\) give
\[
 \widetilde H_i(H;\mathbb Z)=
 \begin{cases}
 \mathbb Z,&i=n-1,\\
 0,&i\ne n-1.
 \end{cases}
 \tag{D1}
\]
To see this directly in positive dimensions, use
\(H_i(W,H)\cong H^{n-i}(W)\), which is \(\mathbb Z\) at
\(i=n\) and zero otherwise, and use the reduced exact
sequence with the contractibility of \(W\).
For \(n=1\), \(H\) is a compact zero-manifold, so (D1)
makes it exactly two points, with the displayed bijection
to \(S^0=\{-1,1\}\).
For \(n=2\), (D1) makes \(H\) a connected compact
one-manifold without boundary.  An oriented unit tangent
field has a flow defined for all time.  Each orbit is open,
and its complement is a union of open orbits; connectedness
makes a chosen orbit the whole \(H\).
The orbit map \(\mathbb R\to H\) is a local diffeomorphism.
Its stabilizer is a closed discrete subgroup of \(\mathbb R\).
It cannot be zero, since an injective surjective local
diffeomorphism would identify the compact \(H\) with
\(\mathbb R\).  Hence the stabilizer is \(L\mathbb Z\)
for a unique \(L>0\), and the induced map
\(\mathbb R/L\mathbb Z\to H\) is a diffeomorphism with
inverse given by the flow coordinate.  Composing its
inverse with \(t\mapsto\exp(2\pi i t/L)\) identifies \(H\)
with \(S^1\).
For \(n=3\), \(H\) is a connected orientable closed smooth
surface with Euler characteristic \(2\).  The classification
of orientable closed surfaces
\cite[Chapter 9, Theorem 3.5, pp.~204--205]{NCHirsch1976}
makes its genus zero and supplies a diffeomorphism
\(\alpha:H\to S^2\).

In all three cases choose the resulting homeomorphism
\(\alpha:H\to S^{n-1}\).  The actual cone chart is
\[
 \mathcal C:C_{[0,a)}H\longrightarrow B_a(0)\subset\mathbb R^n,
 \qquad
 \mathcal C([h,r])=r\alpha(h),\qquad
 \mathcal C(\text{vertex})=0.
 \tag{D2}
\]
Its inverse at \(x\ne0\) is
\[
 x\longmapsto
 \left[\alpha^{-1}\!\left(\frac{x}{\|x\|}\right),\|x\|\right],
 \tag{D3}
\]
with \(0\) sent to the vertex.  Compactness of \(H\)
means that every neighborhood of the vertex contains
\(H\times[0,\delta)\) before collapse; the norms in
(D2)--(D3) prove continuity at the two special points.
The formulas are inverse away from them and at them.
For \(n=1\), (D2) sends the two cone rays to the positive
and negative halves of \((-a,a)\).

Choose a collar \(c:H\times[0,a)\to W\), whose image is
open in \(W\); the existence used here is also stated in
\cite[Proposition 3.42, p.~253]{HatcherAT}.
Its two copies give a double-collar homeomorphism
\[
 \eta:H\times(-a,a)\longrightarrow M,\qquad
 \eta(h,t)=
 \begin{cases}c_-(h,-t),&t\le0,\\c_+(h,t),&t\ge0.
 \end{cases}
\]
The inverse reads the collar coordinate with the indicated
sign.  The maps agree on the seam and glue on their two
closed halves.  Their image is open by the quotient
definition of the double.  Combining \(\eta\) with the
boundary charts, and using the interior charts on either
copy, proves that \(M\) is a manifold without boundary.

The set \(U=W_+\cup c_-(H\times[0,a))\) is open in
\(M\) and saturated for \(q\), so \(q(U)\) is open in
\(Q\).  The actual cone identification is
\[
 J:C_{[0,a)}H\longrightarrow q(U),\qquad
 J([h,r])=q(c_-(h,r)),\quad J(\text{vertex})=p.
\]
It is continuous by the cone quotient property.  Its inverse
is induced on \(U\) by the constant vertex map on \(W_+\)
and \(c_-(h,r)\mapsto[h,r]\) on the other closed half.
Those maps agree on \(H\), hence glue continuously and
descend through \(q|_U\).  The two displayed maps are inverse
at positive radius and at the collapsed class.  Therefore
\(\mathcal C J^{-1}:q(U)\to B_a(0)\) is the promised
Euclidean chart, with inverse \(J\mathcal C^{-1}\).
If a chart onto all of \(\mathbb R^n\) is desired, compose
with \(x\mapsto x/(a-\|x\|)\); its inverse is
\(v\mapsto av/(1+\|v\|)\).

The restriction \(q|_{\operatorname{Int}W_-}\) is a
homeomorphism onto \(Q\setminus\{p\}\): this is an open
saturated subset with singleton equivalence classes, and
the inverse is its unchanged interior coordinate.
Both quotients are compact Hausdorff, since the relation
for the double is the diagonal together with the two
closed boundary graphs, and the relation for \(q\) is
\(\Delta_M\cup(W_+\times W_+)\).  For completeness, the
closed-relation quotient of a compact Hausdorff space is
Hausdorff: saturations of closed sets are compact
projections of the closed relation, and disjoint compact
classes have disjoint saturated neighborhoods obtained
by taking complements of those saturations.
The interior charts and the displayed double collar give
a countable base for \(M\); the open cover
\(Q\setminus\{p\},q(U)\) and its chart bases give one for
\(Q\).  This verifies all manifold axioms and compactness.
The conclusion uses only the boundary classification above.
\end{proof}

\subsubsection{The two complement components in Hirsch's surface induction}
\label{bv:sf:alln:sf-hirsch-component-supplement}

Hirsch proves the classification of compact connected orientable closed
surfaces in \emph{Differential Topology}, Chapter 9,
Theorem 3.5, pp.~204--205.  The following completes one case
of its printed induction.  On p.~205 the annular case caps the complement
of an annulus and then assigns one genus to the resulting surface.  That
complement can have two components.  The completed argument below uses
the model surfaces and disk isotopies of Sections 9.1 and 8.3, which precede
the classification theorem; it does not invoke that theorem to prove its
own inductive step.

Let $M$ and $f$ be the compact connected oriented surface and Morse
function in that induction, with $k>0$ saddles and distinct critical values.
Let $p$ be the lowest saddle, and choose a regular value $\beta>f(p)$
before the next critical value.  Let $V$ be the component containing $p$
of $f^{-1}(( -\infty,\beta])$.  More precisely, the boundary equality
needed here is
\[
 \partial V=V\cap f^{-1}(\beta);
\]
other components of the sublevel set need not belong to $V$.
Theorem 9.3.4 gives the disk or annulus alternative used by Hirsch.
We treat the annulus case, retaining a diffeomorphism
\[
 A:S^1\times[0,1]\longrightarrow V,
 \qquad a_i(z)=A(z,i),\quad i=0,1.
 \tag{H1}
\]
Put $C=M\setminus\operatorname{Int}V$, so that
$\partial C=a_0(S^1)\sqcup a_1(S^1)$.  Every component of $C$ meets
$\partial C$: a component with empty boundary would be both open in
$M$ and closed in $M$, contrary to connectedness and the nonempty
interior of $V$.  Components of the compact manifold $C$ are open in
$C$, and there are finitely many of them.  Consequently $C$ has either
one component, or two components each having one boundary circle.

\paragraph{The capped space and its Morse function.}
Attach two parameterized disks $D_i=\{w\in\mathbb C:|w|\leq1\}$ by
the displayed boundary maps:
\[
 M_0=(C\sqcup D_0\sqcup D_1)/
             \{e^{i\theta}\in D_i\sim a_i(e^{i\theta})\}.
 \tag{H2}
\]
The natural map of $C$ is an embedding, since this is a compact
Hausdorff adjunction.  Choose disjoint collars
$c_i:S^1\times[0,\delta)\to C$ with $c_i(z,0)=a_i(z)$ and
$f(c_i(z,t))=\beta+t$.  These are obtained by the flow of
$\nabla f/\|\nabla f\|^2$ near the regular level.  The smooth gluing
coordinate across the $i$th seam is $(z,t)$, with $t\geq0$ on $C$
and the point $(1+t)z\in D_i$ for $-\delta<t\leq0$.
Give each disk the orientation that extends the orientation on $C$.
This constructs a compact oriented smooth surface $M_0$, allowing
disconnectedness, with exactly the components of $C$.

Choose a smooth function $w:[0,1]\to[0,\infty)$ that equals
$2\kappa r$ near $r=0$, equals $1$ near $r=1$, and is positive for
$r>0$, where $\kappa>0$.  Positive interpolation on the intervening
compact interval constructs such a function.  Define
\[
 \phi(r)=\beta-\int_r^1w(u)\,du,
 \qquad f_0|_C=f|_C,
 \qquad f_0(rz\in D_i)=\phi(r).
 \tag{H3}
\]
Near the disk center, in its complex coordinate $\xi$, this is
$\phi(0)+\kappa|\xi|^2$, and near its
boundary it is $\beta+r-1$.  Thus (H3) is smooth in the stated seam
coordinates, has one nondegenerate minimum in each added disk, and
has no other new critical point.  Its saddles are precisely the
saddles of $f$ outside $V$, of which there are $k-1$ in total.
Small changes of the two minimum values, supported near their
centers and without introducing critical points, separate any
coinciding critical values when desired.  Each connected component
of $M_0$ therefore meets the induction hypothesis with fewer than
$k$ saddles.

\paragraph{The exact map that restores the annulus.}
Deleting the interiors of the two newly attached disks recovers $C$.
Define the adjunction space and map
\[
 \begin{gathered}
 R=(C\sqcup(S^1\times[0,1]))/
            \{(z,i)\sim a_i(z)\},\\
 \Psi:R\longrightarrow M,\\
 \Psi([x])=x\ (x\in C),\qquad
 \Psi([z,t])=A(z,t).
 \end{gathered}
 \tag{H4}
\]
The formulas agree on the identified boundary points.  They define a
continuous bijection from a compact space to the Hausdorff space
$M$, hence a homeomorphism.  Its inverse is $x\mapsto[x]$ on $C$
and $x\mapsto[A^{-1}(x)]$ on $V$; these formulas agree at the seams.
With collars pulled back from $M$, (H4) is a diffeomorphism.  Any
other smooth structures formed using smooth gluing collars give the
same diffeomorphism type by Hirsch 8.1.9 and 8.2.1--2, pp.~182,
184--185.  Thus the particular quotients in this comparison, as
well as the maps and their inverses, have been specified.

If $C$ is connected, $M_0$ is connected.  The induction gives a
model of genus $q$ for $M_0$.  Formula (H4) deletes the two disk
interiors and attaches one annulus, with the orientations inherited
from $M$.  It is exactly the handle attachment defining genus in
Hirsch 9.1, pp.~189--191.  Appending this attachment to the $q$
attachments defining $M_0$ gives genus $q+1$ for $M$.
Equivalently, choose the standard genus-$q$ model from the model
uniqueness in Section 9.1 and choose two further disjoint disks in
its remaining sphere part.  The two-disk isotopy theorem 8.3.2
sends the parameterized cap disks $D_0,D_1$ to those two disks
by an ambient diffeomorphism.  Their orientations are chosen as
in the original annulus attachment.  Conjugating both attaching
circles by this diffeomorphism gives the explicit standard
additional handle, without an assumption about the old cap
disks' positions.

If $C=C_0\sqcup C_1$, relabel so that $\partial C_i=a_i(S^1)$,
and put $M_i=C_i\cup_{a_i}D_i$.  The induction gives genera $q_i$
to these two connected surfaces.  Formula (H4) identifies $M$ with
the connected sum defined by deleting $\operatorname{Int}D_i$
from each $M_i$ and joining their boundary circles by the displayed
annulus.  The genus is $q_0+q_1$.  Here is a model-level verification
of that last assertion and of the maps it uses.

By the model uniqueness already established in Hirsch 9.1.4(c)
and the paragraph defining genus on p.~191, choose each genus-$q_i$
model as a sphere with $2q_i$ disjoint disk interiors deleted and
$q_i$ annuli attached in pairs.  Choose an additional disk in the
remaining sphere part.  Applied in this connected oriented model,
the disk-isotopy theorem 8.3.1, pp.~185--186, gives an ambient
diffeomorphism sending the image of the specified cap disk $D_i$
to this additional disk.  The disk parameterizations are chosen to
have the same orientation, as required in that theorem.  This
transports both the annulus gluing maps and the other handle
attaching maps by those diffeomorphisms.

There is no obstruction from a boundary-circle parameterization.
For completeness, an orientation preserving circle diffeomorphism
has a lift $F:\mathbb R\to\mathbb R$ with
$F(\theta+2\pi)=F(\theta)+2\pi$ and $F'>0$.  The lifts
$F_u=(1-u)F+u\operatorname{id}$ give an isotopy through such maps.
Choose a smooth $b:[0,1]\to[0,1]$ equal to $0$ near $0$ and
$1$ near $1$.  The disk map
\[
 rz\longmapsto r\exp\bigl(iF_{1-b(r)}(\theta)\bigr),
 \quad z=e^{i\theta},
 \tag{H5}
\]
is the identity near the center, equals the prescribed circle map
on the boundary, and is a diffeomorphism because it preserves $r$
and has positive angular derivative.  Its inverse fixes $r$ and
uses the inverse angular diffeomorphism at that $r$.  An orientation
reversing map is handled by composing (H5) with complex conjugation.
These are also the disk extensions used in Hirsch 8.3.3, pp.~186--187.

Perform the joining first on the two underlying spheres, before
deleting the $2q_i$ disks reserved for their handles.  Removing only
the additional disk from each sphere leaves two disks, which the
joining annulus connects.  In their disk and annulus parameters,
an explicit map of this base to $S^2\subset\mathbb R^3$ is
\[
 \begin{array}{ll}
 (r,e^{i\theta})\in D^2_0:
 & (\sin(\pi r/3)\cos\theta,
    \sin(\pi r/3)\sin\theta,\cos(\pi r/3)),\\
 (e^{i\theta},t)\in S^1\times[0,1]:
 & (\sin(\pi(1+t)/3)\cos\theta,
    \sin(\pi(1+t)/3)\sin\theta,
    \cos(\pi(1+t)/3)),\\
 (r,e^{i\theta})\in D^2_1:
 & (\sin(\pi r/3)\cos\theta,
    \sin(\pi r/3)\sin\theta,-\cos(\pi r/3)).
 \end{array}
 \tag{H6}
\]
After the disk extensions (H5), the circle parameters at both
seams agree.  The inverse of (H6) uses colatitude
$\alpha=\arccos z$: the north disk has $r=3\alpha/\pi$, the
middle annulus has $t=3\alpha/\pi-1$, and the south disk has
$r=3(\pi-\alpha)/\pi$, with the common angular coordinate.
At a pole the radial disk coordinate tends to zero, proving
continuity there.  Closed pasting proves continuity at both seams.
In fact these maps are smooth with smooth inverse in explicit
seam collars.  At the north seam use $y=r-1$ on the disk and
$y=t$ on the annulus; the colatitude on both sides is
$\pi/3+(\pi/3)y$.  At the south seam use $y=t-1$ on
the annulus and $y=1-r$ on the disk; on both sides it is
$2\pi/3+(\pi/3)y$.  At the poles,
$\sin(\pi r/3)/r$ and $\cos(\pi r/3)$ are smooth
functions of $r^2$, and the radial derivative is nonzero.
Thus (H6) is a diffeomorphism for these collar gluings.
For other smooth gluing collars, 8.1.9 changes the map only near
the seams and preserves the attaching disks away from them.
The disks for the remaining handles
are transported by this map.  On each handle annulus use its old
parameterization, with the attaching map conjugated by (H6).
The resulting piecewise maps agree on every attaching circle and
have the displayed piecewise inverses.  This identifies $M$ with
a sphere having exactly $q_0+q_1$ handles attached, as asserted.

\paragraph{A concrete instance of the omitted case.}
On the unit sphere let $f(x,y,z)=z+x^2$.  The south pole is its
minimum, the north pole is its saddle, and
$(\pm\sqrt3/2,0,1/2)$ are its two maxima.  Their respective
critical values are $-1,1,5/4$.  For $1<\beta<5/4$ put
$R=\sqrt{5/4-\beta}<1/2$.  Each closed component of
$\{f\geq\beta\}$ has the explicit disk chart
\[
 (y,u)\longmapsto
 \left(\pm\sqrt{1-y^2-(u+1/2)^2},\ y,\ u+1/2\right),
 \qquad y^2+u^2\leq R^2,
 \tag{H7}
\]
whose inverse is $(x,y,z)\mapsto(y,z-1/2)$.  The square root is
positive since $R<1/2$.  Thus the sublevel component $V$ is the
sphere minus the interiors of these two disks, an annulus; the
two-disk isotopy theorem 8.3.2 and the ordinary latitude cylinder
give its annulus parameterization.  Its complement $C$ has two
disk components.  Capping them gives $S^2\sqcup S^2$ and the
genus formula above gives $0+0=0$.
To impose distinct critical values, add a small smooth bump that
is constant near one maximum and supported in its superlevel
disk strictly above $\beta$.  On the compact support of its
derivative, $\|df\|$ has a positive minimum.  Choose the bump
coefficient so that its differential has norm less than half
that minimum and its absolute size is less than the positive
distance of the support's $f$-values from $\beta$.  No new
critical point is created, the two maximum values separate,
and $V$ and $C$ are unchanged.

Together these two branches complete the annular case
of Hirsch's printed induction.  In the application to
the boundary of a contractible three-dimensional page, the boundary
has Euler characteristic $2$, hence genus zero and a sphere
parameterization.  Only this surface conclusion is used; no
three-dimensional ball classification enters the quotient chart.

\subsection{A complete selection space in Ferry's argument}
\label{bv:sf:alln:ferry-complete}

We give the complete-range selection argument for the compact
map \(p:E\to S^1\) constructed here.  The two imported
selection and extension statements are precisely Ferry's
Theorem 2.4 and Proposition 2.5
\cite[pp.~374--375]{BVsfFerry1978}.  We prove the retraction-space
properties used in his Proposition 3.1
\cite[pp.~376--378]{BVsfFerry1978}, with the complete range specified.

\subsubsection{The range issue and the embedding}

Completeness of a range does not imply completeness of the
supremum metric on maps into an open subrange.
For \(f=\operatorname{id}_{\mathbb R}\), \(O=(0,1)\), and
\(T=[0,1]\), the constant maps \(c_m(t)=1/m\), \(m\geq2\),
are a Cauchy sequence in
\(\mathcal C(T,f^{-1}(O))\).
Their unique limit in \(\mathcal C(T,\mathbb R)\) is
the constant zero map, which is outside that subspace.
This tests exactly the open-range completeness inference
printed at p.~376; it does not refute the theorem's conclusion.

Give \(E\) its constructed compact quotient metric \(d_E\).
Choose a countable dense sequence \((e_i)\), and define
\[
 \iota:E\longrightarrow\mathcal Q=[0,1]^{\mathbb N},\qquad
 \iota(e)_i=\frac{d_E(e,e_i)}{1+d_E(e,e_i)}.
 \tag{F1}
\]
Distances to a dense set separate points: when \(e\ne e'\),
choose \(e_i\) within \(d_E(e,e')/3\) of \(e\).
The distances to that \(e_i\) differ, and the scalar
function in (F1) is strictly increasing.
Thus (F1) is a continuous injection.  Its compact source
and Hausdorff target make it an embedding.
Use the Hilbert cube metric
\[
 \rho(x,y)^2=\sum_{i\geq1}2^{-i}|x_i-y_i|^2.
\]
It induces the product topology and embeds \(\mathcal Q\)
as a compact convex subset of the corresponding weighted
Hilbert space.  Put
\(\widehat E=\iota(E)\), \(\widehat F_b=\iota(p^{-1}(b))\),
and \(\widehat p=p\iota^{-1}\).
Uniform continuity of \(\iota\) and its inverse transfers
all four strong-regularity estimates between \(d_E\) and
\(\rho\): a tolerance in either metric has a uniform
preimage tolerance in the other, applied pointwise to
each map and each homotopy track.

\subsubsection{A compact ANR containing the nearby fibers}

Fix \(b_0\in S^1\).  Since \(\widehat F_{b_0}\) is a
compact ANR, there is an open neighborhood \(O\) of it
in \(\mathcal Q\) and a retraction
\(r_0:O\to\widehat F_{b_0}\).
We can choose a compact ANR \(\mathcal M\) with
\[
 \widehat F_{b_0}\subset\operatorname{int}_{\mathcal Q}\mathcal M
       \subset\mathcal M\subset O.
 \tag{F2}
\]
Here is a concrete construction.
Compactness gives finitely many finite-coordinate cylinder
neighborhoods of \(\widehat F_{b_0}\) whose closures lie in \(O\).
Increase their common number of coordinates to \(m\).
Their union has the form
\(V\times[0,1]^{\{m+1,m+2,\ldots\}}\), with \(V\) open
in \([0,1]^m\), containing the projected compact fiber.
Choose a sufficiently fine finite cubical grid and a
union \(P\) of its closed cubes with the projected fiber
in the relative interior of \(P\), and \(P\subset V\).
Positive distance between that compact projection and
the complement of \(V\) gives this choice.
Then
\[
 \mathcal M=P\times[0,1]^{\{m+1,m+2,\ldots\}}.
\]
The finite polyhedron \(P\) is a metric ANR by the
neighborhood retraction proved earlier.
The Hilbert cube factor is an absolute retract for
metric spaces: extend its coordinate functions by the
Tietze extension theorem and clip each extension to
\([0,1]\).  This also proves that the displayed product
is an ANR.  Indeed for a closed embedding of the product
in a metric space, the \(P\) projection extends to a
neighborhood, the cube projection extends to the whole
space, and their product is a retraction on that
neighborhood.  Compactness of both factors proves
compactness of \(\mathcal M\).
The restriction of \(r_0\) to \(\mathcal M\) is a
retraction to \(\widehat F_{b_0}\).

There is an open base arc \(W\) about \(b_0\) with
\(\widehat p^{-1}(W)\subset\operatorname{int}_{\mathcal Q}\mathcal M\).
In fact the image under \(\widehat p\) of
\(\widehat E\setminus\operatorname{int}_{\mathcal Q}\mathcal M\)
is compact and excludes \(b_0\); take its complement
and then a smaller arc.
All fibers in \(W\) are therefore closed ANR subspaces
of the fixed compact ANR \(\mathcal M\).

We will use the following elementary small-path
construction for a compact ANR \(A\) in the Hilbert
space.  Take a retraction \(R_A:O_A\to A\) from an
open neighborhood.  For \(x,y\in A\) sufficiently
close set
\[
 c_A(x,y,s)=R_A((1-s)x+sy),\qquad 0\leq s\leq1.
 \tag{F3}
\]
For every \(\varepsilon>0\), compactness of the
diagonal of \(A\times A\), together with continuity
at \((x,x,s)\), gives a uniform closeness threshold
for which the entire segment lies in \(O_A\)
and the image path has diameter less than
\(\varepsilon\).
This follows by a finite subcover of the compact
set \(\{(x,x,s):x\in A,\ s\in I\}\).
The construction is continuous in all variables,
joins \(x\) to \(y\), and is stationary when \(x=y\).
It applies both to a fixed fiber and to \(\mathcal M\).

\subsubsection{Retractions onto nearby fibers}

Suppose \(b\in W\) and \(r:\mathcal M\to\widehat F_b\)
is a retraction.  We prove the precise approximation
used for lower semicontinuity.
Given a tolerance \(\varepsilon>0\), choose
\(\eta>0\) with \(7\eta<\varepsilon\).
For \(b'\) sufficiently close to \(b\), strong
regularity gives maps
\[
 g:\widehat F_b\to\widehat F_{b'},\qquad
 h:\widehat F_{b'}\to\widehat F_b,
 \tag{F4}
\]
both moving points less than \(\eta\), and inverse
homotopies whose displacement from the appropriate
identity is less than \(\eta\).
The tolerance in (F4) may be decreased further
without changing these inequalities.

Strong regularity also gives Hausdorff continuity
of the fibers in \(\rho\).  Each map between the
two fibers bounds one of the two directed
Hausdorff distances, so both tend to zero.
Since \(r(x)=x\) on the compact \(\widehat F_b\),
continuity of \(r\) on \(\mathcal M\) shows that
\(\rho(r(x),x)\to0\) uniformly as \(x\in\mathcal M\)
approaches \(\widehat F_b\).
Consequently we may arrange
\(\rho(r(x),x)<\eta\) for \(x\in\widehat F_{b'}\),
and arrange that the maps
\(r|_{\widehat F_{b'}}\) and \(h\) are close enough
for (F3), with \(A=\widehat F_b\), to give a
homotopy \(L_s\) between them of track diameter
less than \(\eta\).

On \(\widehat F_{b'}\) concatenate
\(gL_s\), from \(gr\) to \(gh\), with the
strong-regularity homotopy from \(gh\) to the
identity.  For the first part,
\[
 \rho(gL_s(x),gr(x))
 \leq \rho(gL_s(x),L_s(x))
      +\rho(L_s(x),r(x))+\rho(r(x),gr(x))
 <3\eta.
\]
For the second part, writing its value as \(J_s(x)\),
\[
 \rho(J_s(x),gr(x))
 \leq\rho(J_s(x),x)+\rho(x,r(x))
                       +\rho(r(x),gr(x))<3\eta.
\]
Thus every track of this concatenation has diameter
less than \(6\eta\).
The estimated homotopy extension theorem
\cite[Proposition 2.5, p.~375]{BVsfFerry1978}, applied to
the closed ANR pair
\((\mathcal M,\widehat F_{b'})\) and target
\(\widehat F_{b'}\), extends it from the initial
map \(gr:\mathcal M\to\widehat F_{b'}\).
The final extension is a map \(r'\) fixing
\(\widehat F_{b'}\) pointwise; its image lies in that
fiber, so it is a retraction.  The track estimate
and (F4) give
\[
 \rho_\infty(r',r)
 \leq\rho_\infty(r',gr)+\rho_\infty(gr,r)
 <6\eta+\eta<\varepsilon .
 \tag{F5}
\]
This construction works for every retraction \(r\)
onto every fiber under consideration.
Applied first to \(r_0\), it supplies retractions
onto all fibers in a smaller base neighborhood of
\(b_0\).

Choose a closed arc \(J\) in that smaller neighborhood,
with \(b_0\) in its circle interior, and put
\[
 \widehat E_J=\widehat p^{-1}(J).
\]
It is compact and contained in \(\mathcal M\).

\subsubsection{The complete retraction space}

The supremum metric makes
\(\mathcal C(\mathcal M,\widehat E_J)\) complete:
a uniform Cauchy sequence converges pointwise in
the complete compact range, uniformly to the
resulting map, and its uniform limit is continuous.
Let \(\mathcal H_J\) be the subspace of maps \(r\)
for which, for some \(b\in J\),
\[
 r(\mathcal M)\subset\widehat F_b,\qquad
 r|_{\widehat F_b}=\operatorname{id}.
 \tag{F6}
\]
The image of such a map is exactly that nonempty
fiber.  The value \(b\) is unique, and for a fixed
\(m_0\in\mathcal M\) the formula
\[
 q_J(r)=\widehat p(r(m_0))
 \tag{F7}
\]
defines a continuous map \(q_J:\mathcal H_J\to J\).
Every fiber of \(q_J\) is nonempty by the preceding
construction.

We verify that \(\mathcal H_J\) is closed.
Suppose \(r_i\in\mathcal H_J\) converges uniformly
to \(r:\mathcal M\to\widehat E_J\).
Equation (F7) gives
\(b_i=q_J(r_i)\to b=\widehat p(r(m_0))\in J\).
For every \(m\), passing to the limit in
\(\widehat p(r_i(m))=b_i\) proves
\(r(\mathcal M)\subset\widehat F_b\).
For \(x\in\widehat F_b\), Hausdorff continuity
supplies \(x_i\in\widehat F_{b_i}\) with \(x_i\to x\).
Then \(r_i(x_i)=x_i\), and
\[
 \rho(r(x),x)
 \leq \rho(r(x),r(x_i))
          +\rho_\infty(r,r_i)+\rho(x_i,x)\longrightarrow0.
 \tag{F8}
\]
Thus \(r(x)=x\), proving (F6).
The subspace is closed, hence complete.  It is also separable.
Indeed, \(\mathcal C(\mathcal M,[0,1])\) is separable for compact
metric \(\mathcal M\): use finite nets in \(\mathcal M\), rational
values, and the continuous piecewise-linear interpolation of distance
functions to obtain a countable dense family.  Approximation by a finite
number of coordinates in the Hilbert cube then shows that
\(\mathcal C(\mathcal M,\mathcal Q)\), with the uniform Hilbert-cube
metric, is separable.  Its metric subspace \(\mathcal H_J\) is separable
as well.  Thus the complete and separable convention on spaces in
Ferry's Section 2 is satisfied.
Equation (F5) proves lower semicontinuity of the
decomposition into the fibers of \(q_J\):
for any sequence \(b_i\to b\) and \(r\in q_J^{-1}(b)\),
choose successively the tolerances tending to zero
in (F5), giving \(r_i\in q_J^{-1}(b_i)\) with
\(r_i\to r\); the finitely many early terms can be
chosen using nonemptiness.

\subsubsection{The equi-local-connectedness estimates}

Fix \(r\in\mathcal H_J\), with \(q_J(r)=b\), and
\(\varepsilon>0\).
Choose \(0<\nu<\varepsilon/3\) so small that
\[
 x\in\mathcal M,\quad
 \rho(x,\widehat F_b)<\nu
       \ \Longrightarrow\ \rho(r(x),x)<\varepsilon/3.
 \tag{F9}
\]
This is possible by continuity at the compact
fiber on which \(r\) is the identity.
Use (F3) for \(\mathcal M\) to obtain a threshold
\(\delta_0>0\) for canonical paths with diameter
less than \(\nu/2\).
Choose
\[
 0<\delta<\min\{\nu/2,\varepsilon/6,\delta_0/2\}.
 \tag{F10}
\]
Let \(m\geq0\) and
\[
 k:S^m\longrightarrow
        B_\delta(r)\cap q_J^{-1}(b')
\]
be continuous.  Choose \(z_0\in S^m\).
The maps \(k(z)\) and \(k(z_0)\) are pointwise
\(2\delta\)-close, so define
\[
 K(z,x,s)=c_{\mathcal M}
                (k(z)(x),k(z_0)(x),s),\qquad
 L(z,x,s)=k(z_0)(K(z,x,s)).
 \tag{F11}
\]
Both functions are jointly continuous.
For \(x\in\widehat F_{b'}\), the two arguments of
\(c_{\mathcal M}\) are \(x\), so \(K(z,x,s)=x\)
and \(L(z,x,s)=x\).
Every value of \(L\) is in \(\widehat F_{b'}\).
Thus its adjoint is a homotopy through retractions
onto that fiber.
At \(s=0\),
\(k(z_0)(k(z)(x))=k(z)(x)\) because \(k(z)\)
has image in \(\widehat F_{b'}\);
at \(s=1\) it equals \(k(z_0)(x)\).
It contracts \(k\) to the constant retraction
\(k(z_0)\), and fixes that retraction at \(z=z_0\).

For every \(y\in\widehat F_{b'}\), the retraction
identity gives
\[
 \rho(y,\widehat F_b)
 \leq\rho(k(z_0)(y),r(y))<\delta.
\]
Also \(\rho(K(z,x,s),k(z_0)(x))<\nu/2\), so
\(K(z,x,s)\) is within \(\nu/2+\delta<\nu\)
of \(\widehat F_b\).
By (F9)--(F10),
\[
 \begin{aligned}
 \rho(L(z,x,s),r(x))
 &\leq \rho(k(z_0)(K),r(K))
        +\rho(r(K),K)+\rho(K,r(x))\\
 &<\delta+\varepsilon/3+\nu/2+\delta
 <\varepsilon .
 \end{aligned}
 \tag{F12}
\]
The supremum over \(x\) has the same bound.
Compactness of \(\mathcal M\) gives continuity
of the adjoint into the supremum function space.
Thus (F11) contracts every such sphere in
\(B_\varepsilon(r)\cap q_J^{-1}(b')\).
The choice of \(\delta\) is independent of \(m\).
This proves every equi-\(\mathrm{LC}^m\) condition
in Ferry's Definition 2.3.

\subsubsection{Selection, the actual lift, and arbitrary parameter spaces}

Ferry's stated selection theorem
\cite[Theorem 2.4, pp.~374--375]{BVsfFerry1978}
now applies to \(q_J\):
its domain is complete, the arc \(J\) is
finite dimensional and metrizable, and the
decomposition is lower semicontinuous and
equi-\(\mathrm{LC}^m\) for every \(m\).
It gives a section \(s\) over a relative
neighborhood of \(b_0\) in \(J\).
Restrict to an open circle neighborhood \(V\)
inside that neighborhood and inside
\(\operatorname{int}_{S^1}J\).

The embedding and fiber-preserving retraction are
\[
 \begin{aligned}
 j:E|_V&\longrightarrow\mathcal M\times V,
       &j(e)&=(\iota(e),p(e)),\\
 R:\mathcal M\times V&\longrightarrow j(E|_V),
       &R(m,b)&=(s(b)(m),b).
 \end{aligned}
 \tag{F13}
\]
The image condition in (F6) puts \(R(m,b)\) in
the stated target, and the retraction identity
in (F6) gives \(Rj=j\).
The inverse on \(j(E|_V)\) is
\((x,b)\mapsto\iota^{-1}(x)\).
For an arbitrary space \(D\), an initial map
\(e:D\to E|_V\), and a base homotopy
\(H:D\times I\to V\) with \(H(d,0)=p(e(d))\),
the local lift is explicitly
\[
 \widetilde H(d,t)
   =\iota^{-1}\bigl(s(H(d,t))(\iota(e(d)))\bigr).
 \tag{F14}
\]
Evaluation is continuous for the uniform topology
on maps from compact \(\mathcal M\); thus (F14)
is continuous.  It starts at \(e\), because the
selected retraction at \(H(d,0)\) fixes that
fiber, and its projection is \(H\).
This proves the local Hurewicz property with
all parameter spaces allowed.

The circle has a finite cover by these neighborhoods
and a subordinate partition of unity.
The local-to-global theorem for Hurewicz fibrations
used in Ferry's proof of Proposition 3.1
\cite[p.~376]{BVsfFerry1978} therefore gives the global
Hurewicz property.
One can also eliminate any parameter-space
convention in the source by the following exact
universal-domain argument.
With the uniform topology on \((S^1)^I\), put
\[
 \mathcal U=\{(e,\gamma)\in E\times(S^1)^I:
                          p(e)=\gamma(0)\}.
\]
It is a closed subspace of a complete separable
metric space.  The global metric lifting statement
applied to the initial map \((e,\gamma)\mapsto e\)
and homotopy \(((e,\gamma),t)\mapsto\gamma(t)\)
gives a continuous lift
\(\Lambda:\mathcal U\times I\to E\).
For arbitrary \(D,e,H\) as in a global lifting
problem, the map
\[
 D\longrightarrow\mathcal U,\qquad
 d\longmapsto(e(d),H(d,-))
\]
is continuous by the compact-open adjunction for
the locally compact interval.
The composite
\[
 (d,t)\longmapsto\Lambda(e(d),H(d,-),t)
 \tag{F15}
\]
has initial map \(e\) and projection \(H\).
This proves the full all-parameter-space
conclusion at the actual map \(p\).

\subsection{The two controls on the collapsed page}

\subsubsection{The disk page}

Take \(W=D^n\), \(n\ge1\), in the construction of
the central fiber.  Its double is \(S^n\).
The quotient by its positive half is
\[
 DW/W_+\cong D^n/\partial D^n.                     \tag{A11}
\]
The map is induced by the identity on the other
closed half; it sends the common boundary to
the collapsed point.  It is a continuous
bijection of compact Hausdorff spaces, hence
a homeomorphism.

An explicit homeomorphism from the latter
quotient to \(S^n\) sends an interior point
\(x\in D^n\) first to
\[
 z=\frac{x}{1-\|x\|}\in\mathbb R^n
\]
and then to
\[
 \left(\frac{2z}{1+\|z\|^2},
       \frac{\|z\|^2-1}{1+\|z\|^2}\right)\in S^n.
                                                               \tag{A12}
\]
Every point of \(\partial D^n\) goes to the
north pole \((0,1)\).  At the boundary the
norm of \(z\) tends to infinity, so (A12)
has the stated limit uniformly in direction.
The inverse away from the pole first uses
\(z=u/(1-v)\) on a sphere point \((u,v)\),
and then \(x=z/(1+\|z\|)\).
It extends to the collapsed boundary by
compactness.  These are inverse maps.

Locally at the collapsed point the cone chart
is the Euclidean map
\[
 [h,r]\longmapsto r h,\qquad h\in S^{n-1}.
                                                               \tag{A13}
\]
Thus the singularity test by a nontrivial
punctured local fundamental group is absent
for this page.  Nevertheless the height
construction \(p_{\rm sm}(ru)=\eta(r)\tau(\chi(u))\)
still has all derivatives zero at the
origin.  Away from the origin its radial
derivative is nonzero when \(\tau\ne0\),
and its angular derivative is nonzero on
\(\tau=0\), by the already verified boundary
height calculation.  It still has exactly
one smooth critical point.  Formulas
(A11)--(A13) prove directly that this
critical fiber is a manifold.

\subsubsection{The equatorial band}

For \(n\ge1\), use the suspension
presentation \(S^n=\Sigma S^{n-1}\) with
height \(t\in[-1,1]\), and fix \(0<c<1\).
Let \(A\) be its equatorial band
\(\{|t|\le c\}\).  The two closed caps
\(\{t\ge c\}\) and \(\{t\le-c\}\) are
closed \(n\)-balls.
Collapsing \(A\) sends the boundary of
each cap to one and the same point.
The quotient maps of the caps therefore
give a continuous bijection
\[
 S^n/A\xrightarrow{\cong}S^n\vee S^n .             \tag{A14}
\]
More explicitly, identify each cap with
\(D^n\), apply (A12) to its interior, and
send all of \(A\) to the wedge point.
These piecewise formulas agree on the
two cap boundaries.  They factor through
the displayed quotient and are inverse
to the maps of the two cap quotients.
Compactness and the Hausdorff wedge
topology prove the homeomorphism.

The cellular chain complex of a wedge of
two \(n\)-spheres has two \(n\)-cells with
zero boundary.  Consequently
\[
 \widetilde H_n(S^n/A;\mathbb Z)=\mathbb Z^2,
 \qquad
 \widetilde H_n(S^n;\mathbb Z)=\mathbb Z.             \tag{A15}
\]
Here is the actual fiber-transport argument
which prevents (A14) and \(S^n\) from being
fibers of a Hurewicz fibration over the
same connected circle.

For a Hurewicz map \(q:X\to S^1\), choose
a regular lifting function
\[
 \lambda:
   X\times_{S^1}(S^1)^I\longrightarrow X^I.
\]
Regular means that constant paths lift
constantly; its existence for metric
base is the precise lifting-function
theorem recalled in Ferry,
Definition 2.7 and the following sentence
\cite[p.~375]{BVsfFerry1978}.
For a path \(\gamma:b_0\to b_1\) define
\[
 T_\gamma(x)=\lambda(x,\gamma)(1),\qquad
 x\in q^{-1}(b_0).                                \tag{A16}
\]
It maps continuously to \(q^{-1}(b_1)\).

We verify its inverse up to homotopy.
For any continuously parametrized lift
\(\alpha_x\) of a fixed path \(\delta\),
with \(\alpha_x(0)=x\), set
\[
 K(x,s)=
 \lambda\bigl(\alpha_x(s),\delta_s\bigr)(1),
 \qquad
 \delta_s(t)=\delta(s+(1-s)t).                      \tag{A17}
\]
The required initial base equality is
\(q(\alpha_x(s))=\delta_s(0)\).
Every value of (A17) lies over
\(\delta(1)\).  Its ends are
\(K(x,0)=T_\delta(x)\) and
\(K(x,1)=\alpha_x(1)\), the latter by
regularity.  It is continuous by
the compact-open adjunction and
continuity of \(\lambda\).

Let \(\bar\gamma(t)=\gamma(1-t)\).
Lift \(\gamma*\bar\gamma\) by concatenating
the lift \(\lambda(x,\gamma)\) and
\(\lambda(T_\gamma(x),\bar\gamma)\),
each on half of the time interval.
Their joining value is \(T_\gamma(x)\),
so this is a continuous family of lifts.
Its endpoint is \(T_{\bar\gamma}T_\gamma(x)\).
Equation (A17) gives a homotopy over
\(b_0\) between this endpoint and
\(T_{\gamma*\bar\gamma}(x)\).
The family of base loops
\[
 \ell_s(t)=
 \gamma\!\left((1-s)\min\{2t,2-2t\}\right)
                                                               \tag{A18}
\]
runs from \(\gamma*\bar\gamma\) to the
constant path at \(b_0\).
The endpoints \(\lambda(x,\ell_s)(1)\)
give a homotopy from
\(T_{\gamma*\bar\gamma}\) to the identity.
Using \(\bar\gamma\) in place of
\(\gamma\) gives the other composite
\(T_\gamma T_{\bar\gamma}\simeq\mathrm{id}\).
Thus (A16) and \(T_{\bar\gamma}\) are
actual homotopy inverses.
The groups in (A15) are not isomorphic,
so these two candidate fibers cannot
occur in one Hurewicz fibration over
the circle.  This is the precise
obstruction for the equatorial-band
control; the controlled contraction
used for the contractible page has no
counterpart giving these fiber
equivalences.

\subsection{Two-stratum source data}
\label{bv:sf:deployment-proof}

\begin{corollary}[A deployment with nonmanifold source fibers]
\label{bv:sf:deployment}
For every \(n\ge4\), every nonempty finite \(B\subset S^1\),
and either the smooth or PL category, put
\[
 \Sigma_0=S^1,\quad
 \Sigma_1=(S^n\times S^1)\times[0,1],\quad
 \Sigma_{01}=(S^n\times S^1)\times\{0,1\}.
\]
Use the whole-boundary inclusion as target and the
constructed map \(f_*\) on each endpoint component as source.
The objects and arrow space are compact manifolds in the
indicated category.  The target has disjoint product collars,
and the source is proper, surjective and Hurewicz.
There are no strictly composable pairs of arrows or
higher flag faces, and \(\partial\Sigma_0=\varnothing\).
Over \(b\in B\) its fiber is \(Y_n\amalg Y_n\), whose
components have the proved nonmanifold germ.
Every other fiber is \(S^n\amalg S^n\), standard in
the indicated category.
Each component of the arrow space has one critical
point over each \(b\in B\), in the corresponding
smooth or PL projection-chart sense.
These data do not have manifold source fibers.
\end{corollary}
\sourcecredit{\citet{NCHirsch1976}, \citet{BVsfMilnor1965}, \citet{BVsfFerry1978}, \citet{BVsfHusch1976}, \citet{BVsfMazur2025}, \citet{BVsfWhitehead1940}. Husch 1976 pp.~155--156; Mazur 2025 scans~2--3; Milnor~5.4 p.~48 and PropositionA pp.~108--109; Hirsch pp.~79--80, 180, 183; Whitehead Theorems~6--8 pp.~821--823; Ferry 1978 pp.~373--378.}

\begin{proof}

Let \(f:T=S^n\times S^1\to S^1\) be either of the
smooth or PL maps already constructed, with at least
one prescribed exceptional value.  Define
\[
 \Sigma_0=S^1,\qquad
 \Sigma_1=T\times[0,1],\qquad
 H_0^1=T\times\{0,1\},\qquad
 s_{01}(e,i)=f(e),\qquad
 t_{01}(e,i)=(e,i).                                \tag{A19}
\]
These are compact manifolds in the asserted smooth
or PL category.  The target is the closed boundary
inclusion.  Its collars, on the two disjoint faces,
are
\[
 c_0(e,r)=(e,r),\qquad
 c_1(e,r)=(e,1-r),\qquad 0\le r<1/2.               \tag{A20}
\]
Their inverses read the first coordinate and either
\(r\) or \(1-r\); hence these are actual product
collars, with no unspecified collar identification.

The source is proper by compactness.
It is a Hurewicz fibration: for initial data
\(d\mapsto(e(d),i(d))\) and a base homotopy
\(G\), take a lift \(\widetilde G\) for \(f\)
with initial value \(e\), and use
\[
 (d,t)\longmapsto(\widetilde G(d,t),i(d)).
                                                               \tag{A21}
\]
Its fiber at \(b\) is
\(f^{-1}(b)\times\{0,1\}\).
An exceptional fiber therefore has two copies
of the proved nonmanifold cone germ.  The open
and closed component inclusion identifies each
of these germs with the original one; a manifold
chart in the disjoint union would restrict to a
chart in that component and contradict its
punctured-neighborhood calculation.

The corresponding two-stratum realization is
the quotient of
\(\Sigma_0\amalg\Sigma_1\) by
\[
 (e,0)\sim f(e),\qquad (e,1)\sim f(e).
                                                               \tag{A22}
\]
The equivalence relation is closed: on the
compact boundary its pairs are the inverse
image of the diagonal of \(S^1\) under
\((f,f)\), together with the two source graphs,
their inverses, and the diagonal on the whole
space.  These are finitely many closed sets.
The quotient is compact Hausdorff.
No two distinct points of \(\Sigma_0\) become
equivalent, so its image is an embedded bottom
circle.  On \(T\times(0,1)\) the quotient map
is one-to-one and gives a homeomorphism onto
the open complement of that circle:
the inverse image of the saturation of an
open interior subset is that same open
subset.  The resolved closure of this
upper stratum is precisely the specified
\(T\times[0,1]\), with the quotient map
on its boundary given by (A19).
There are only two labels, so there is no
chain of two strict incidence arrows to
supply any additional compatibility
condition.

For each endpoint component, the source is exactly the constructed
map \(f_*\), so its critical-point count is exactly the count in
Theorem~\ref{bv:sf:singular-maps}.  A source trivialization across
an exceptional value would identify its fiber with
\(S^n\amalg S^n\).  Restriction to connected components would
give \(Y_n\cong S^n\), contradicting the punctured-cone
fundamental-group calculation.  This verifies the asserted
failure of local triviality of the source as well.
\end{proof}

\begin{samepage}
\subsection*{A finite quotient of the auxiliary presentation}

Rolfsen records the presentation below for the boundary of the drawn
Mazur manifold in \cite[\S11E, Exercise~3, p.~356]{BVsfRolfsen2003}.
The following proposition verifies its finite quotient and the associated
finite count directly.

\begin{proposition}[The auxiliary alternating-group quotient]
\label{bv:sf:auxiliary-A7}
Let
\[
\Gamma=\langle x,y\mid y^5=x^7,\ y^4=x^2yx^2\rangle.
\]
The assignments
\[
x\longmapsto \sigma=(0\ 1\ 2\ 3\ 4\ 5\ 6),\qquad
y\longmapsto \tau=(0\ 3\ 1\ 4\ 2)
\]
define a surjective homomorphism \(\Gamma\to A_7\).
In particular \(\Gamma\ne1\).
For the fixed \(\sigma\), exactly \(14\) of the \(504\) five-cycles
\(\rho\in S_7\) satisfy \(\rho^4=\sigma^2\rho\sigma^2\).
\end{proposition}
\sourcecredit{\citet[\S11E, Exercise~3, p.~356]{BVsfRolfsen2003}.}

\end{samepage}

\begin{proof}
Compose permutations from right to left and identify their letters with
\(\mathbb Z/7\mathbb Z\).  The displayed permutations are even and satisfy
\[
\sigma^7=\tau^5=1,\qquad
\tau\sigma^2=(3\ 5)(4\ 6).
\]
Squaring the last equality gives
\(\tau\sigma^2\tau\sigma^2=1\), hence
\(\tau^{-1}=\sigma^2\tau\sigma^2\).
Since \(\tau^{-1}=\tau^4\), both relations hold, and the assignments
extend to a homomorphism \(\Gamma\to A_7\).

For surjectivity, direct evaluation on the seven letters gives
\[
\sigma^3\tau^{-2}\sigma^{-2}=(0\ 1\ 2).
\]
Indeed, the images of \(0,1,2,3,4,5,6\) under the left-hand side are
respectively \(1,2,0,3,4,5,6\).
Conjugation by powers of \(\sigma\) therefore puts every consecutive
three-cycle
\((i\ i+1\ i+2)\), for \(0\le i\le4\), in the image.

Here is a generation argument.  Every even permutation is a product of
three-cycles: pair its transpositions; two sharing a letter multiply to a
three-cycle, two equal transpositions cancel, and for four distinct
letters one has
\[
(a\ b)(c\ d)=(a\ b\ c)(b\ c\ d).
\]
The cycles \((0\ 1\ 2)\) and \((1\ 2\ 3)\) generate \(A_4\).
Conjugating the second by powers of the first, and taking inverses,
gives all three-cycles containing \(3\); the first and its inverse give
the remaining three-cycles.
For \(m\ge4\), \(A_m\) acts transitively on ordered pairs of distinct
letters: choose a permutation taking one ordered pair to the other,
and, if necessary, change its parity by transposing two remaining
letters.  Thus \(A_m\), together with
\((m-2\ m-1\ m)\), contains all three-cycles involving the new letter
\(m\), by conjugation.  It consequently generates \(A_{m+1}\).
Starting at \(A_4\), the displayed consecutive cycles generate
\(A_5\), \(A_6\), and \(A_7\).  The homomorphism is surjective, and its
image has order \(7!/2=2520\).

It remains to count the five-cycles.  For a five-cycle \(\rho\), the
required relation is equivalent to
\[
(\rho\sigma^2)^2=1,
\]
because \(\rho^4=\rho^{-1}\).  Put \(a=\rho\sigma^2\).
This is an even involution on seven letters.  It is not the identity,
since that would give \(\rho=\sigma^{-2}\), a seven-cycle.
Hence \(a\) is a product of exactly two disjoint transpositions.

Conversely write \(\rho=a\sigma^{-2}\).  A letter \(i\) is fixed by
\(\rho\) precisely when
\[
a(i-2)=i.
\]
A transposition of \(a\) contributes one fixed letter exactly when it
has the form \(\{j,j+2\}\); its reversed orientation cannot contribute
a second one, since \(4\ne0\) in \(\mathbb Z/7\mathbb Z\).
Since a five-cycle has exactly two fixed letters, both transpositions
of \(a\) must be edges in the seven-cycle whose edges are
\(\{j,j+2\}\).
They must also be vertex-disjoint.

Every unordered pair of vertex-disjoint edges gives such an \(a\).
The permutation \(a\sigma^{-2}\) is then even and has exactly two fixed
letters.  On the other five letters it has no fixed point.
The only partitions of five into cycle lengths at least two are
\(5\) and \(3+2\), and the latter has odd sign.  Thus
\(a\sigma^{-2}\) is a five-cycle.  We have proved a bijection between
the required five-cycles and pairs of disjoint edges of this
seven-cycle.
There are
\[
\binom72-7=14
\]
such pairs: among all pairs of edges, exactly seven share a vertex.
Finally, the total number of five-cycles in \(S_7\) is
\[
\binom75(5-1)!=21\cdot24=504.
\]
This proves both the finite count and the quotient assertion.
\end{proof}

\subsection{Exact comparisons with the cited constructions}

\subsubsection{The one-value quotient and its translated base value}

Fix the page \(W\subset M=DW\) used in the construction.
The one-value quotient in \cite{BVsfPostedV12026} is
\(E_0=(M\times S^1)/(W\times\{0\})\), with
\(p_0([x,t])=t\).  For a prescribed \(b_0\), the
translation \(T_{b_0}(x,t)=(x,t+b_0)\) carries its
collapsed class onto \(W\times\{b_0\}\).
It therefore induces the homeomorphism
\[
 \begin{aligned}
 \overline T_{b_0}:E_0&\longrightarrow E_{\{b_0\}},&
      [x,t]&\longmapsto[x,t+b_0],\\
 \overline T_{b_0}^{-1}:E_{\{b_0\}}&\longrightarrow E_0,&
      [x,s]&\longmapsto[x,s-b_0].
 \end{aligned}
\]
Continuity of each map follows from the quotient property;
substitution proves both inverse identities and
\(p_{\{b_0\}}\overline T_{b_0}=p_0+b_0\).
For \(b_0=0\) it is the identity of the quotient in (Q1).
Thus the one-value collapse and its fiber \(M/W\) are
literal instances of the finite construction, with the
standard total-space and regular-fiber maps supplied by
(S15), (M4)--(M19) and the projection charts (C1)--(C11).

\subsubsection{Closed one-forms and smooth homeomorphisms of bundle totals}

Farber and Sch\"utz prove that every nonzero real degree-one
cohomology class on a closed connected smooth manifold has a
smooth closed one-form representative with at most one zero
\cite[Theorem 1, author pp.~1--2]{BVsfFarberSchutz2006}.
The relation with our one-value smooth map is explicit.
Give \(S^1=\mathbb R/\mathbb Z\) its invariant form \(d\theta\)
of period one, and put
\[
 \omega=f_{\rm sm}^*d\theta.
\]
Then \(d\omega=0\).  Since \(d\theta:T_bS^1\to\mathbb R\)
is an isomorphism at each \(b\), the zero set of \(\omega\)
is exactly the critical set of \(f_{\rm sm}\).
Choose \(x_\#\in\operatorname{Int}W_-\) outside all the
replacement neighborhoods.  The loop
\(\lambda(t)=T_{\rm sm}(x_\#,t)\) lies in the unchanged
exterior and satisfies \(f_{\rm sm}\lambda(t)=t\).
Consequently \(\int_\lambda\omega=1\), so its class is
nonzero.  All periods are integral, since the integral
on any loop is the degree of its composite with
\(f_{\rm sm}\).

Conversely, an integral-period closed one-form on a connected
smooth manifold defines the circle-valued map
\[
 g_\omega(x)=\left[\int_{x_*}^{x}\omega\right]
           \in\mathbb R/\mathbb Z.
\]
Changing the path changes the integral by an integer.
On a coordinate ball a local primitive gives a smooth
representative, so the map is smooth and
\(g_\omega^*d\theta=\omega\).  For our pulled-back form,
lifting \(f_{\rm sm}\) along a path from \(x_*\) to \(x\)
and integrating its real derivative gives the identity
\[
 g_\omega(x)=f_{\rm sm}(x)-f_{\rm sm}(x_*).
\]
Thus the at-most-one-zero conclusion in this nonzero class
is already supplied by Farber--Sch\"utz.  The quotient
identifications (M4)--(M19), the fiber controls (Q7)--(Q12),
and the lifting construction (F13)--(F15) establish here
the stated standard total spaces, nonmanifold fiber, and
Hurewicz property.  Their author text, pp.~2 and 8,
attributes the integral-class case to Farber's earlier
Theorem 2.1; its Section 5 explicitly treats rank greater
than one.  We use the scope of their Theorem 1 and do not
reattribute the integral-case proof to that section.

Funar, Pintea and Zhang construct examples by a smooth
homeomorphism from a connected sum with an exotic sphere
to the total space of a smooth bundle
\cite[Proposition 4.1 and proof, p.~363]{BVsfFunarPinteaZhang2010}.
Their paper sets its dimension scope at
\(m\ge n\ge2\) on p.~355; no existence assertion from
that scope is being applied to a one-dimensional target.
For the actual maps in their proof, write
\[
 h:\Sigma^m\mathbin{\#}N^\#\longrightarrow N^\#,
 \qquad q:N^\#\longrightarrow N,\qquad f=qh.
\]
For each \(b\in N\), the maps
\[
 h_b=h|_{f^{-1}(b)}:f^{-1}(b)\longrightarrow q^{-1}(b),
 \qquad h_b^{-1}=h^{-1}|_{q^{-1}(b)}
\]
are inverse homeomorphisms.  A bundle chart
\(\vartheta:q^{-1}(U)\to U\times F\) yields the actual
chart \(\vartheta h:f^{-1}(U)\to U\times F\),
with inverse \(h^{-1}\vartheta^{-1}\), and its first
coordinate is exactly \(f\).  This proves the topological
local-product conclusion for their composed map directly.
In our family no homeomorphism \(Y_n\to S^n\) can be such
a fiber restriction.  Indeed its image near the cone point
would admit a punctured Euclidean ball between two
punctured cone neighborhoods.  The transition isomorphism
\(\pi_1(H_n)\to\pi_1(H_n)\) would then factor through
\(\pi_1(S^{n-1})=0\), contradicting
\(\pi_1(H_n)\ne1\).  These are the exact fiber morphisms
and the obstruction relating the two constructions.

\subsubsection{Husch's collapsed arc and the present collapsed page}

Husch's 1976 construction uses a noncellular arc
\(\alpha\subset S^n\), \(n\ge3\), and the quotient
\[
 Q_\alpha:S^n\times S^1\longrightarrow
 E_\alpha=(S^n\times S^1)/(\alpha\times\{0\}),
 \qquad p_\alpha Q_\alpha(x,t)=t .
                                                               \tag{R1}
\]
His total space is homeomorphic to \(S^n\times S^1\).
His lifting proof uses the Chapman--Ferry approximation input
stated on p.~155 to obtain a homeomorphism
\[
 \phi:S^n\times\mathcal Q\times S^1\times\mathcal Q
                  \xrightarrow{\cong}E_\alpha\times\mathcal Q,
 \qquad
 p_\alpha\mu\phi=\operatorname{pr}_{S^1},
                                                               \tag{R2}
\]
where \(\mathcal Q\) is the Hilbert cube and
\(\mu\) forgets its factor.  The implication for arbitrary
parameter spaces, as in his p.~156, is the following exact
map \cite[pp.~155--156]{BVsfHusch1976}.
Given \(h:D\to E_\alpha\) and
\(G:D\times I\to S^1\) with \(G(d,0)=p_\alpha h(d)\),
write
\[
 \phi^{-1}(h(d),0)
       =(a(d),b(d),G(d,0),c(d)).
\]
Then
\[
 \widetilde G(d,s)
       =\mu\phi(a(d),b(d),G(d,s),c(d))              \tag{R3}
\]
is continuous, starts at \(h\), and has projection \(G\).
The approximation statement producing (R2) is Husch's
cited approximation input, rather than inferred from the
homeomorphism type of the two total spaces alone.

There is also a specified map from this construction to
our one-value quotient in every dimension \(n\ge4\).
Use the chosen \(\zeta_n:M=DW_n\to S^n\).
Choose Husch's arc inside \(\operatorname{int}W_+\):
a noncellular arc in \(S^n\) misses a point and is compact
in the resulting stereographic \(\mathbb R^n\).
A translation and a sufficiently small positive dilation
carry it into a coordinate ball in
\(\zeta_n(\operatorname{int}W_+)\).
These affine maps extend over the point at infinity to
sphere homeomorphisms, and hence preserve noncellularity.
Pulling the arc back by \(\zeta_n\) makes
\(\alpha\subset\operatorname{int}W_+\subset M\).

Now take the quotients of the same \(Z=M\times S^1\).
The formula
\[
 \begin{aligned}
 R:E_\alpha&\longrightarrow E,\\
 R(Q_\alpha(x,t))&=Q(x,t),\\
 RQ_\alpha&=Q,\qquad pR=p_\alpha
 \end{aligned}                                                   \tag{R4}
\]
is well defined because \(\alpha\subset W_+\).
It is continuous by the quotient property of \(Q_\alpha\),
and is a proper surjection by compactness and the
Hausdorff property of \(E\).
For \(t\ne0\) the fiber map is the identity of \(M\)
under the specified product identifications.
At \(t=0\) it is
\[
 M/\alpha\longrightarrow M/W_+,\qquad
 [x]_\alpha\longmapsto[x]_{W_+}.                  \tag{R5}
\]
The subset \(Q_\alpha(W_+\times\{0\})\) is
homeomorphic to \(W_+/\alpha\), since the induced
map of that compact quotient into \(E_\alpha\)
is an injective continuous map into a Hausdorff space.
It is the only nonsingleton point inverse of \(R\).
There are at least two distinct points in
\(W_+\setminus\alpha\); their images in \(E_\alpha\)
are distinct but have the same image under \(R\).
Thus (R4) describes exactly the additional collapse.

The smooth and PL realizations receive the maps
\[
 \Phi_{\rm sm}^{-1}R:E_\alpha\to E_{\rm sm},
 \qquad
 \Phi_{\rm PL}^{-1}R:E_\alpha\to E_{\rm PL}.
                                                               \tag{R6}
\]
They commute with the circle maps.
The inverses already written for \(\Phi_{\rm sm}\)
and \(\Phi_{\rm PL}\) specify these maps on the
changed neighborhood; they take its collapsed class
to the inserted disk origin or cone vertex.
Composition with \(T_{\rm sm}\) or \(T_{\rm PL}\)
puts their targets on the standard product.
In particular the comparison relates quotient maps,
circle maps, and total spaces by displayed morphisms.

\subsubsection{The opening assertion and Theorem 1 in Husch's later paper}

The opening paragraph of \cite[p.~44]{BVsfHusch1978}
states local triviality and smooth manifold fibers
for a Hurewicz map between closed connected smooth
manifolds when the map itself is smooth.
The maps proved here test that literal assertion.

Choose one exceptional value \(b_0\).
Let \(\epsilon_0:Y=M/W_+\to f_{\rm sm}^{-1}(b_0)\)
and \(\epsilon_t:M\to f_{\rm sm}^{-1}(b_0+t)\)
be the homeomorphisms obtained by applying
\(U_{\rm sm}^{-1}\) to \(Q(x,b_0)\) and
\(Q(x,b_0+t)\), respectively.
The source is the closed connected standard
\(S^n\times S^1\), and the target is \(S^1\).
If a trivialization
\(\theta:f_{\rm sm}^{-1}(V)\to V\times F\)
existed over an arc \(V\) containing \(b_0\), define
\(\theta_b=\operatorname{pr}_F\circ
\theta|_{f_{\rm sm}^{-1}(b)}:f_{\rm sm}^{-1}(b)\to F\).
These fiber homeomorphisms would give
\[
 \epsilon_t^{-1}\theta_{b_0+t}^{-1}
             \theta_{b_0}\epsilon_0:
                Y\xrightarrow{\cong}M .          \tag{R7}
\]
Here \(t\ne0\) is chosen sufficiently small.
This homeomorphism would give a Euclidean chart
at the cone point of \(Y\), contradicting the
computed nontrivial punctured local fundamental
group.  Thus (R7) is the precise obstruction to
the opening assertion for these smooth maps.
With the added submersion hypothesis, the
proper smooth criterion in Section~\ref{bv:cm:proof:6-10}
supplies its ordered-flow bundle maps and their reverse-flow inverses.

Theorem 1 on the same page has a different
specified conclusion which we verify on the
same fibers.  In its notation it assumes a
Hurewicz map from a closed connected
\(m\)-dimensional CAT manifold onto an
\(r\)-dimensional TOP manifold, with
\(m-r\ge5\), and
\[
 \operatorname{Wh}(\pi_1F\oplus\mathbb Z^j)=0
                   \quad\text{for }0\le j\le r-1.
\]
It concludes that \(F\) has the homotopy type
of a closed CAT manifold of dimension \(m-r\).
In our family \(m=n+1\), \(r=1\).
For \(n\ge5\) its dimension condition holds,
and only \(j=0\) is tested.
The explicit quotient \(q:M\to Y\) and the
map \(g_a:Y\to M\), with homotopies
\[
 g_aq=F_1\simeq\mathrm{id}_M,\qquad
 qg_a=G_1\simeq\mathrm{id}_Y,                       \tag{R8}
\]
give \(\pi_1(Y)=\pi_1(M)=0\).
The vanishing of the Whitehead group for a
simply connected fiber is explicitly recalled
by Husch immediately after his theorem.
More directly, the actual homotopy equivalence
\[
 \zeta_n g_a:Y\longrightarrow S^n,\qquad
 q\zeta_n^{-1}:S^n\longrightarrow Y                \tag{R9}
\]
with the homotopies transported from (R8)
already realizes the theorem's conclusion.
For \(n=4\), the displayed dimension assumption
\(m-r\ge5\) is not met; (R9) still proves that
conclusion for this particular fiber.
Thus no inference from the failure of (R7)
is made against Theorem 1.

\subsubsection{Funar's page, its framing, and the differential of the radial formula}

Funar's Sections 2.1--2.3 describe framed fiber links,
pages of Poenaru--Mazur type, and subsequent gluing
\cite[pp.~3--5]{BVsfFunar2021}.
For \(k\ge2\) his Section 2.2 starts from a
contractible page \(F^{m-k}\) with nonsimply
connected boundary and a disk identification
\(F\times D^k\cong D^m\).
Its boundary is built from
\[
 \partial F\times D^k
       \quad\text{and}\quad F\times S^{k-1}.
\]
Away from \(\partial F\times\{0\}\), its map
to \(S^{k-1}\) is \(z/\|z\|\) on the first
piece and projection on the second.
The framing is the full map with both
coordinates,
\((h,z)\mapsto(h,z)\) in this specified tube.
For our circle case \(m=n+1\), \(k=1\).
The disk input in dimension \(m=5\) is
precisely the attaching-circle isotopy and
cancellation proved above; it is not obtained
by applying a smooth disk criterion whose
stated dimension starts at six.

Here is the radial map used in this paper,
together with its exact comparison to the
source formula.
Let \(K\subset S^{m-1}\) have a framed tube
\(K\times D^k\), and let
\(f_K:S^{m-1}\setminus K\to S^{k-1}\)
be the given smooth fiber map, equal to
\(z/\|z\|\) in the punctured tube.
Choose a smooth positive amplitude \(\rho\)
off \(K\), equal to \(\|z\|\) in an inner
tube and constant outside a larger tube.
In the annulus interpolate by
\((1-\chi(\|z\|))\|z\|+\chi(\|z\|)c\),
where \(c>0\) and the cutoff is supported
away from zero.  The result is positive
throughout that annulus.  The map
\[
 \tau=\rho f_K:S^{m-1}\longrightarrow\mathbb R^k
                                                               \tag{R10}
\]
extends smoothly by \(\tau(h,z)=z\)
on the inner tube.  In particular
\(\tau^{-1}(0)=K\) and its normal derivative
there is the identity.

With the strictly increasing, flat-at-zero
function \(\eta\) already constructed, set
\[
 \Psi(ru)=\eta(r)\tau(u)\quad(r>0),\qquad
 \Psi(0)=0.                                      \tag{R11}
\]
At every derivative order its Cartesian
derivatives near zero are bounded by
\(C r^{-N}e^{-1/r^2}\), since angular
differentiation contributes a power of
\(r^{-1}\) and radial differentiation of
the exponential contributes only further
powers.  These bounds tend to zero.
Induction using the difference quotient
at zero extends every derivative by zero.
Thus (R11) is smooth and flat at the origin.

For \(u\in K\) and \(r>0\), its normal
differential is \(\eta(r)\mathrm{id}_{\mathbb R^k}\).
For \(u\notin K\), write \(w=f_K(u)\) and
project target vectors to
\(w^\perp=T_wS^{k-1}\).  Differentiation gives
\[
 P_{w^\perp}D_u\Psi
       =\eta(r)\rho(u)D_uf_K,\qquad
 \partial_r\Psi=\eta'(r)\rho(u)w.                  \tag{R12}
\]
The first image is all \(w^\perp\),
and the second vector is a nonzero
multiple of \(w\).  These images span
\(\mathbb R^k\).  For \(k=1\) the
orthogonal complement is zero, and
the second vector already spans
\(\mathbb R\).  Therefore the origin
is the only critical point of (R11).

The source comparison with the unsmoothed
cone map \(c\tau(ru)=r\tau(u)\) is
\[
 H_\eta(ru)=\eta(r)u,\qquad
 H_\eta^{-1}(su)=\eta^{-1}(s)u,\qquad
 \Psi=c\tau H_\eta .                              \tag{R13}
\]
Both radial maps are continuous at zero,
are the identity near the boundary,
and are inverse diffeomorphisms off zero.
This identifies the zero fiber and the
angular map by actual source morphisms.

In the tube, the formula printed in
Funar's Section 2.1, p.~3, is
\[
 G(r,h,z)=\lambda(r\|z\|)\frac z{\|z\|},
 \qquad G(r,h,0)=0,                               \tag{R14}
\]
with \(\lambda\) flat at zero.
For fixed \(r_0>0\) and \(r\) near \(r_0\),
\[
 \frac{\|G(r,h,z)\|}{\|z\|}
 =r\,\frac{\lambda(r\|z\|)}{r\|z\|}
       \longrightarrow0
 \quad(z\to0)
\]
uniformly on a compact \(r\)-interval.
The map vanishes identically on \(z=0\)
in the \(r\) and \(h\) directions as well.
Hence its full differential at every
\((r_0,h,0)\) is zero.
By contrast (R11) in the inner tube is
\(\eta(r)z\), with normal derivative
\(\eta(r)\mathrm{id}\).
Off \(z=0\) their literal relation is
\[
 G(r,h,z)=
  \frac{\lambda(r\|z\|)}{\eta(r)\|z\|}
                      \,\Psi(r,h,z),             \tag{R15}
\]
and the multiplier tends to zero
at fixed positive radius as \(z\to0\).
Thus the rank claim for our realization
rests on (R12), with the degeneracy of
the printed formula explicitly accounted for.

There is the same chain-rule issue for
a target smoothing flat at zero of
the coned open-book map discussed after
Definition 1.2 in
\cite[p.~371]{BVsfKauffmanNeumann1977}.
At a positive-radius binding point,
\[
 D(\Lambda\circ cb)=D\Lambda_0\circ D(cb)=0.
\]
The open-book data still supply \(\tau\)
in (R10); the source radial map (R13)
is the specified realization here.

For the actual circle construction,
write \(L=\{k(x)^2+t^2=a^2\}\) and
\(\tau=t|_L\), and retain
\(\chi=F|_{S^n}:S^n\to L\).
Set \(\tau_0=\tau\chi\).
Let \(u_a=k^{-1}(a)\) in the positive
collar.  The binding and its framing
are the following concrete maps:
\[
 \begin{aligned}
 j_a:H&\longrightarrow L,&
 j_a(h)&=((h,u_a),0),\\
 K_0&=\tau_0^{-1}(0)
       =(\chi^{-1}j_a)(H),\\
 \kappa(h,z)
    &=\chi^{-1}
       \bigl((h,k^{-1}(\sqrt{a^2-z^2})),z\bigr)
       \quad (|z|\text{ small}).
 \end{aligned}                                                   \tag{R16}
\]
The inverse reads \(h\) and \(z\) from
\(\chi(u)\); the function \(k^{-1}\)
is smooth near \(a>0\).
Thus (R16) is a smooth tube and
\(\tau_0\kappa(h,z)=z\).
The angular map on its complement is
\(\tau_0/|\tau_0|:S^n\setminus K_0\to S^0\).
Each sign component is a bundle over
the corresponding one-point base.

Its compact page is the original \(W\)
with an exterior collar added.
To specify the identification also at
the page boundary, in a normal
\((u,t)\)-plane parametrize the upper
boundary arc \(k(u)^2+t^2=a^2,\ t\ge0\)
by arclength, using \(u\) itself on
the horizontal segment \(t=a,u<0\).
This is a smooth parameter to the
endpoint \(t=0\), because near that
endpoint the boundary is the smooth
graph \(u=k^{-1}(\sqrt{a^2-t^2})\)
with nonzero \(t\)-tangent.
It agrees with the old collar
coordinate near the inner cut.
Taking its product with \(H\) and
the identity on the interior of
\(W\) identifies the upper page
with \(W\) plus a finite collar;
the monotone collar compression
already used in (T8) maps it
diffeomorphically to \(W\).
On the lower page use
\(t=-\sqrt{a^2-k(u)^2}\), with the
same arclength prescription and
compression.  These maps prove
the page identification on both
points of \(S^0\).

Finally our smooth local formula is
exactly \(\eta(r)\tau_0(u)\).
The map
\[
 ru\longmapsto
 Q\bigl(\Theta(\chi(u),\eta(r))\bigr)               \tag{R17}
\]
off zero, with the collapsed class at
zero, is the already proved
homeomorphism \(\Phi_{\rm sm}\) on
the inserted disk.  Its inverse reads
\(s=R(z)/a\), \(r=\eta^{-1}(s)\), and
\(u=\chi^{-1}\operatorname{Fl}^{V}_{-\log s}(z)\).
This is the precise comparison of
the framed link, the flat radial map,
the collapsed page, and the global
circle map.

\subsubsection{The universal-cover conditions of Cacciatori and Pigola}

Theorem 1.1 of \cite{BVsfCacciatoriPigola2017} applies to a
Hurewicz map whose total space is aspherical, with
the local and finite-dimensional hypotheses there.
Part (a), for a locally contractible fiber, makes
the universal cover of the base acyclic over a
field.  Part (b), for a finite-CW fiber, gives the
stated vanishing in high degrees for the
null component of the based loop space.
Their Theorem 1.2 and Corollary 1.6 give related
finite-CW and smooth versions with their stated
additional hypotheses.  We evaluate these data
on the maps proved here.

The universal cover of the standard total
space is the explicit covering
\[
 \begin{aligned}
 \Pi:S^n\times\mathbb R&\longrightarrow S^n\times S^1,\\
 \Pi(x,t)&=(x,[t]).
 \end{aligned}                                                   \tag{R18}
\]
For \(n\ge4\) its domain is simply connected:
\(S^n\) is simply connected and so is \(\mathbb R\).
The homotopy
\[
 (x,t,s)\longmapsto(x,(1-s)t)
                                                               \tag{R19}
\]
retracts it to \(S^n\times\{0\}\).
In particular its \(n\)-th integral homology
is \(\mathbb Z\), so it is not contractible.
This directly computes the failure of
asphericity of the total space in the
cited hypothesis.

The universal cover of the base is
\(\mathbb R\to S^1,\ t\mapsto[t]\).
Its contraction \(t\mapsto(1-s)t\)
makes it acyclic over every field.
It is noncompact.  Thus the compact
universal-cover premise in their
Corollary 1.6 is also not met;
that corollary additionally states
both manifold dimensions to be at
least two, whereas our base has
dimension one.

There is a direct computation of the
other loop-space conclusion as well.
For a based circle loop \(\gamma\)
of winding number zero, take its
unique real lift \(\widetilde\gamma\)
with \(\widetilde\gamma(0)=0\);
then \(\widetilde\gamma(1)=0\).
Lifting is continuous in the
compact-open topology: cover the
image of a fixed path by evenly
covered arcs on finitely many
successive compact time intervals,
and use their local inverse branches
in sequence.  Nearby paths use
the same branches and their
adjacent integer shifts, yielding
uniformly nearby lifts.
The maps
\[
 (\gamma,s)(t)\longmapsto
       [(1-s)\widetilde\gamma(t)]                  \tag{R20}
\]
are therefore a continuous
contraction of \(\Omega_0S^1\).
The endpoint conditions hold at
both ends of \(I\) for every \(s\).
Thus its positive-degree homology
vanishes, including the degrees
in the cited conclusion.

All our fibers are finite
polyhedra and locally contractible,
and the exceptional fiber is
homotopy equivalent to \(S^n\)
by (R9).  Equations (R18)--(R20)
give the actual universal-cover
and loop-space comparisons.
They neither import an asphericity
hypothesis absent here nor assert
any separation of topics: the
cited conclusions on the circle
base are verified by the displayed
maps themselves.

\space
\section{Source collars, manifold fibers, and consequence margins}
\label{sec:consequence-margins}

\subsection{Conventions and actual incidence maps}
\label{bv:cm:proof:1}

The finite incidence systems use closed incoming subsets
$H_i^j\subset\Sigma_j$, target inclusions, and sources
$s_{ij}:H_i^j\to\Sigma_i$.  The full boundary is their union;
incomparable incoming subsets are disjoint.  For $i<j<k$, the
completed equations are
\[
s_{jk}^{-1}(H_i^j)=H_i^k\cap H_j^k,\qquad
s_{ik}=s_{ij}s_{jk}\quad\hbox{on this intersection}.
\]
The target collars are the specified commuting product collars of
the simultaneously active incoming subsets.  Source transversality
means the equality with the source on the zero slice times the
identity in these actual collar coordinates.  These are the original
incidence and cylindrical requirements~\cite[cote~150, scans~26--27, 31,
65--66]{GrothCote150}.

Write \(H_{i}^j\) for the specified closed incoming face in \(\Sigma_{j}\). For an increasing chain \(i_{0}<\cdots <i_{r}<j\), write

\(H_{i_{0},\cdots ,i_{r}}^j = H_{i_{0}}^j \cap \cdots  \cap H_{i_{r}}^j\).

Every displayed multiple intersection is the specified, labeled intersection, including the empty intersection when appropriate. The three-index terms in the requested formula are consequently

\(\Sigma_{kij}=H_{k}^j \cap H_{i}^j\) and \(\Sigma_{ikj}=H_{i}^j \cap H_{k}^j\).

The arrow corresponding to a point \(y \in H_{i}^j\) has source \(s_{ij}(y) \in \Sigma_{i}\) and target \(y \in \Sigma_{j}\). For \(i<j<k\), composable arrows are parametrized by \(y \in H_{j}^k\) satisfying \(s_{jk}(y) \in H_{i}^j\); the completed incidence equality identifies this parameter space with \(H_{i}^k \cap H_{j}^k\). Composition sends this parameter \(y\) to the arrow represented by the same point \(y \in H_{i}^k\). The equation \(s_{ik}(y)=s_{ij}(s_{jk}(y))\) verifies its source. Associativity follows pointwise: each iterated composite is the arrow with the original ultimate target and earliest label, and the repeated source equalities give its source. Identity arrows have the given object point as both source and target.

For any finite incidence system constructed in the next subsection, the order relation on the disjoint union of the objects consists of identity pairs and the pairs \((s_{ij}(y),y)\). Every strict relation increases the label. Each relation graph is closed because its domain is closed and the objects are Hausdorff. A finite union of these graphs is closed in the disjoint-union square. Thus the resulting partial order is an actual closed relation, with the transitivity just checked at the specified composition maps.

\subsection{Two noncompact maps and a compact smooth map}
\label{bv:cm:proof:2}

\begin{theorem}[Source collars and the completed incidence equations]
\label{bv:cm:source-collars}
For the finite completed incidence systems below, transverse target
collars and the completed source equations hold, while source product
collars fail for the smooth map $(x,t)\mapsto(xt,t)$ and for the PL map
$(x,t)\mapsto(\max(-t,\min(x,t)),t)$.  The objects are
$\Sigma_0=\{*\}$, $\Sigma_1=\mathbb R\times[0,\infty)$ and
$\Sigma_2=\mathbb R\times[0,\infty)^2$, with the faces specified below
and all other sources constant.  The compact smooth system on the
point, interval and square, with source $s_{12}(u,v)=u^2$ on the two
horizontal edges, has proper Hurewicz sources and fails smooth source
product-collar compatibility.  A local trivialization of the entire
specified face diagram over the base collar supplies compatible
source product collars by the displayed conjugation formula below.
\end{theorem}
\sourcecredit{\citet{GrothCote150}. Scans~26--027, 031, 039 margin, 062--063; the displayed source-collar equation and original incidence axioms.}

\label{bv:cm:source-collars:proof}

\subsubsection{Incidences, target collars, and the lower sets}
\label{bv:cm:proof:2-1}

For \(\Sigma_{1}=\mathbb{R}\times [0,\infty)\) and \(\Sigma_{2}=\mathbb{R}\times [0,\infty)^2\), put

\(H_{0}^1=\{t=0\}\), \(H_{1}^2=\{r=0\}\), and \(H_{0}^2=\{t=0\}\).

In either specified example the second coordinate of \(s_{12}(x,t,0)\) is \(t\). Therefore

\(s_{12}^{-1}(H_{0}^1)=\{t=r=0\}=H_{0}^2 \cap H_{1}^2\).

Both composites to the one-point object are the constant map, so the completed source equation also holds. The faces exhaust the ordinary boundaries. Their inclusions are closed embeddings; an inverse image of a compact set under any one of these inclusions is a closed subset of that compact set, hence compact. These are the required proper target embeddings.

Target collars are the literal coordinate maps obtained by allowing the vanishing coordinate \(t\) or \(r\) to vary in \([0,\epsilon)\). At a double intersection their simultaneous collar is \((x,a,b) \longmapsto  (x,a,b)\), with the relevant zero coordinates assigned to the face labels. The coordinate collar operations commute, and their inward directions are independent. This proves the stipulated target transversality at its actual charts.

For an object point of label 2, the only possible strict predecessors are the single label-1 point \(s_{12}(x,t,0)\) when \(r=0\), and the single label-0 point when \(t=0\). At \(t=r=0\), the former predecessor is \((0,0)\) in both maps, and it has the label-0 predecessor. Thus the lower set at the corner is the chain \(* < (0,0) < (x,0,0)\). Off that corner there is at most one strict predecessor. A label-1 point has the label-0 predecessor exactly at \(t=0\), and a label-0 point has none. Every lower interval is therefore a finite chain of length at most three, including its endpoint.

\subsubsection{Actual obstruction to a source product collar}
\label{bv:cm:proof:2-2}

The smooth source is

\(f(x,t)=(xt,t)\).

Its restriction to the full inverse image of the base boundary is the constant map \((x,0)\longmapsto (0,0)\). On \(t>0\), the map is injective, and the inverse on its image is explicitly \((y,t)\longmapsto (y/t,t)\). Its derivative there is the matrix

\(\begin{pmatrix}t&x\\0&1\end{pmatrix}\), with determinant \(t\).

Suppose a product collar for this source at a boundary point were supplied. Write the actual collar isomorphisms as \(c_{D}:U\times [0,\epsilon)\longrightarrow D\) and \(c_{B}:V\times [0,\epsilon)\longrightarrow B\), where \(U\) is an open interval in the source boundary and \(V\) is an open interval in the target boundary. The required equality is

\(f(c_D(u,a))=c_B(\left.f\right|_{\mathrm{boundary}}(u),a)=c_B((0,0),a)\).

For each fixed positive \(a\), all \(u \in U\) have the same image. Consequently this conjugated map, and hence \(f\), is not locally injective anywhere on that positive collar slice. But the collar image is open near the boundary and contains positive-\(t\) points, where the displayed inverse makes \(f\) locally injective. This contradiction is preserved by the actual collar isomorphisms. It proves the asserted failure; the derivative calculation also exhibits the rank change in smooth charts.

For the PL source, set

\(g(x,t)=(\max(-t,\min(x,t)),t)\).

On the three polyhedral regions \(x\le -t\), \(-t\le x\le t\), and \(x\ge t\), its first coordinate is respectively \(-t\), \(x\), and \(t\). These affine formulas agree on their common boundaries, so they define a continuous PL map. Its boundary restriction is again constant. Every collar neighborhood of \((0,0)\) contains points with \(t>0\) and \(|x|<t\). On that open wedge \(g(x,t)=(x,t)\), with identity inverse. A hypothetical product collar would, exactly as above, identify all distinct boundary parameters on each positive collar slice and would make \(g\) nowhere locally injective in the collar. The identity wedge contradicts that conclusion. This proves the PL claim using the actual map; the same conjugation argument applies to topological collar isomorphisms and supplies the asserted TOP example.

No properness or fibration property of these noncompact sources has been used or asserted.

\subsubsection{Compact smooth example}
\label{bv:cm:proof:2-3}

For the compact system, \(H_{1}^2\) is the disjoint union of the two horizontal closed edges and \(H_{0}^2\) is the disjoint union of the two vertical closed edges. Their intersection is the four vertices. Since \(u^2 \in \{0,1\}\) holds precisely for \(u \in \{0,1\}\), the inverse-image incidence equality is exactly the four-vertex equality. The maps to the point commute. The interval and square have the required full boundary decompositions. Their endpoint and coordinate edge collars are smooth; at vertices the two inward coordinate directions are independent and the collars commute.

The source \(s_{12}(u,v)=u^2\) has the global homeomorphism

\(\Phi:H_{1}^2 \longrightarrow  \{0,1\}\times [0,1]\), \(\Phi(u,v)=(v,u^2)\),

with inverse \(\Phi^{-1}(v,a)=(\sqrt{a},v)\). Under this homeomorphism its source is projection to \(a\). More explicitly, for any space \(X\), initial lift \(f(x)=(u(x),v(x))\), and base homotopy \(h:X\times I\longrightarrow [0,1]\) with \(h(x,0)=u(x)^2\), the map

\[
L(x,t)=(\sqrt{h(x,t)},v(x))
\]

is a continuous lift and agrees with \(f\) at \(t=0\). Thus this is a Hurewicz fibration. For each source to the point, a lift of the unique base homotopy is the initial map kept constant in time. Every source is proper because its domain is compact and its target Hausdorff.

At the lower endpoint on either horizontal edge, the differential of \(u \longmapsto  u^2\) is zero. For any smooth inward collar coordinate \(\alpha(a)\) in the domain, \(\alpha(0)=0\) and \(\alpha'(0)>0\); for any smooth target collar \(\beta(a)\), \(\beta(0)=0\) and \(\beta'(0)>0\). The claimed product-collar equation would be \(\alpha(a)^2=\beta(a)\), whose derivatives at zero give \(0=\beta'(0)\). This is impossible. The actual topological inverse is \(\sqrt{a}\); its failure to be a smooth inward collar at zero is directly measured by the preceding derivative identity. The conclusion asserted here is the failure in the smooth collar class.

\subsubsection{The stated sufficient diagram-triviality condition}
\label{bv:cm:proof:2-4}

Let \(c_{B}:B_{0}\times [0,\epsilon)^r \longrightarrow  B\) be a base corner collar. A local trivialization of the entire specified face diagram over this collar consists of isomorphisms \(\Phi_D\colon\left.D\right|_{c_B}\longrightarrow D_0\times[0,\epsilon)^r\), in the chosen category, that retain each face and satisfy, for every source in the diagram,

\(\Phi_{D'} s \Phi_{D}^{-1}(d,t)=(s_{0}(d),t)\).

Define the source collar by \(c_{D}(d,t)=\Phi_{D}^{-1}(d,t)\). Then the actual equality of maps is \(s c_{D} = c_{D'}(s_{0}\times \operatorname{id})\). Each coordinate subface is retained by the given diagram trivialization, so the equality also holds on every multiple intersection. These maps supply the required product-collar transversality in TOP, PL, or smooth when the isomorphisms are in that category. The source-collar conjugation uses precisely the whole-diagram triviality condition discussed in the original margin~\cite[cote~150, scan~39, margin]{GrothCote150}.

\subsection{The suspension, its singular point, and its stabilized manifold}
\label{bv:cm:proof:3}

\begin{theorem}[The suspension factor and its stabilization]
\label{bv:cm:suspension-factor}
Let $H$ be the Poincare homology three-sphere and put $F=\Sigma H$.
The space $F$ is a compact finite polyhedron with precisely its two
suspension vertices as nonmanifold points.  A double-suspension
homeomorphism $h:\Sigma F\to S^5$ restricts, through the explicit
map $J$ below, to a homeomorphism of $F\times\mathbb R$ onto the
sphere with the two outer vertices removed.  In particular,
$F\times\mathbb R$ is a topological five-manifold.
\end{theorem}
\sourcecredit{\citet{CMCannon1978}, \citet{GrothCote150}. Cannon Theorem~1.5 p.~833 and Corollary~3.6 p.~838; cote~150 scans~51, 063, 067; for the cone, complete source C3.04 and explicit suspension-coordinate maps.}

\label{bv:cm:suspension-factor:proof}

Let \(H\) be the specified Poincare homology three-sphere. The properties used here are that \(H\) is a compact triangulable smooth closed three-manifold, its reduced integral homology is \(\mathbb{Z}\) in degree three and zero elsewhere, and its fundamental group is nontrivial. These are the defining properties of the Poincare sphere used below.

Write

\[
F=(H\times[-1,1])/(H\times\{-1\}\ \text{collapsed},\ H\times\{1\}\ \text{collapsed})
\]

and let \(q\) denote the quotient map. A finite triangulation \(K\) of \(H\) gives the finite simplicial complex \(K*S^0\) realizing \(F\): the two cone simplices on each simplex of \(K\) map to the positive and negative halves of the suspension by their cone barycentric coordinate. The inverse reads that coordinate as the suspension coordinate and reads the normalized remaining barycentric coordinates in \(K\). These maps agree on the equatorial copy of \(K\), so they give the stated polyhedral realization. In particular, \(F\) is compact and a finite polyhedron.

Let \(v=q(H\times \{1\})\). For \(0<\epsilon<1\), its neighborhood

\[
U_{\epsilon}=q(H\times (1-\epsilon,1])
\]

is the open cone of radius \(\epsilon\) on \(H\), by the actual map \([h,r] \longmapsto  q(h,1-r)\), where \(0\le r<\epsilon\) and all \(r=0\) points are identified. The cone contracts by \([h,r] \longmapsto  [h,(1-\lambda)r]\). Its punctured cone is \(H\times (0,\epsilon)\) and deformation retracts to \(H\times \{\epsilon/2\}\) by

\((h,r,\lambda) \longmapsto  (h,(1-\lambda)r+\lambda \epsilon/2)\).

Consequently its local homology is

\(H_k(F,F\setminus\{v\};\mathbb Z)=H_k(U_\epsilon,U_\epsilon\setminus\{v\};\mathbb Z)=\widetilde H_{k-1}(H;\mathbb Z)\).

Here the first equality is excision and the second is the long exact sequence of the contractible cone pair. It is \(\mathbb{Z}\) in degree four and zero in every other degree. Thus a putative manifold chart at \(v\) would have dimension four and would be an interior chart: a boundary half-space point has zero local homology in every degree.

For \(0<\delta<\epsilon\), the inclusion of punctured cone neighborhoods induces the identity on \(\pi_{1}(H)\) under the displayed product retractions, hence an isomorphism of a nontrivial group. A four-dimensional Euclidean chart about \(v\) contains a smaller Euclidean ball \(W\) with

\[
U_{\delta} \subset W \subset U_{\epsilon}
\]

after shrinking \(\delta\); such nested neighborhoods exist because the cone neighborhoods are a neighborhood basis and the chart is open. But \(W\setminus \{v\}\) is simply connected, since its radial retraction is to \(S^3\). The inclusion \(U_{\delta}\setminus \{v\} \longrightarrow  U_{\epsilon}\setminus \{v\}\) factors through \(W\setminus \{v\}\) and would induce the zero homomorphism on fundamental groups. It cannot simultaneously induce the nontrivial-group isomorphism above. Thus \(v\) is a nonmanifold point. The identical argument applies to the other suspension point. Away from these two points, the quotient map is a homeomorphism from \(H\times (-1,1)\) onto its image and supplies ordinary four-manifold charts.

The double-suspension theorem~\cite[Theorem 1.5, p.~833]{CMCannon1978} supplies a homeomorphism

\(h:\Sigma F=\Sigma^2 H \longrightarrow  S^5\).

Let \(a_-\) and \(a_+\) be the outer suspension points of \(\Sigma F\). The map

\(J:F\times \mathbb{R} \longrightarrow  (\Sigma F)\setminus \{a_-,a_+\}\), \(J(z,u)=\left[z,\frac{2}{\pi}\arctan(u)\right]\),

is a homeomorphism, with inverse \([z,t]\longmapsto\left(z,\tan\frac{\pi t}{2}\right)\) for \(-1<t<1\). Hence the actual comparison is the restriction

\(h J:F\times \mathbb{R} \longrightarrow  S^5\setminus \{h(a_-),h(a_+)\}\).

It is a homeomorphism onto an open submanifold of \(S^5\). This proves that \(F\times \mathbb{R}\) is a topological five-manifold, with the manifold-factor conclusion also recorded in~\cite[Corollary 3.6, p.~838]{CMCannon1978}. Every use of stabilization below is a restriction of \(h J\), followed, when needed, by an ordinary coordinate chart of the sphere and by the displayed interval-coordinate changes. No abstract cancellation assertion is substituted for this map.

\subsection{A proper bundle with a nonmanifold fiber}
\label{bv:cm:proof:4}

\begin{theorem}[A proper bundle with nonmanifold fibers]
\label{bv:cm:nonmanifold-fibres}
With $F$ as in Theorem~\ref{bv:cm:suspension-factor}, let
$E=F\times S^1$, $\Sigma_0=S^1$, $\Sigma_1=E\times[0,1]$,
and $H_0^1=E\times\{0,1\}$.  The objects and the incoming face
are compact topological manifolds with their stated boundaries.
The source $((z,w),v)\mapsto w$ is a proper globally trivial
bundle whose fiber is $F\amalg F$ and therefore has nonmanifold
points.  The target inclusion has the displayed product collar.
\end{theorem}
\sourcecredit{\citet{CMCannon1978}, \citet{GrothCote150}. Cannon Theorem~1.5 p.~833 and Corollary~3.6 p.~838; cote~150 scans~51, 063, 067; for the cone, complete source C3.04 and explicit suspension-coordinate maps.}

\label{bv:cm:nonmanifold-fibres:proof}

For an open arc \(A\) in \(S^1\), choose an angular parametrization \(\theta:A\longrightarrow (\alpha,\beta)\). The function

\[
\rho(\theta)=\tan\left(\pi\left(\frac{\theta-\alpha}{\beta-\alpha}-\frac12\right)\right)
\]

is a homeomorphism from that interval to \(\mathbb{R}\), with the inverse obtained by \(\arctan\). Thus \(\operatorname{id}_{F}\times (\rho \theta)\) identifies \(F\times A\) with \(F\times \mathbb{R}\); composing with the restriction \(h J\) just constructed supplies topological five-manifold charts. These arc charts cover \(E=F\times S^1\). The space \(E\) is compact, Hausdorff, second countable, and without boundary.

Accordingly \(\Sigma_{0}=S^1\) is a compact one-manifold and \(\Sigma_{1}=E\times [0,1]\) is a compact six-manifold with boundary \(E\times \{0,1\}\). A boundary collar is \((e,v,r)\longmapsto (e,r)\) at \(v=0\) and \((e,v,r)\longmapsto (e,1-r)\) at \(v=1\), for \(0\le r<1/2\). The incoming face is the compact five-manifold \(E \amalg  E\) and its target inclusion is closed and proper.

The source on the face is

\(p:(F\times S^1)\times \{0,1\}\longrightarrow S^1\), \(p(z,w,v)=w\).

The global bundle isomorphism \(((z,w),v) \longmapsto  (w,(z,v))\) has inverse \((w,(z,v))\longmapsto ((z,w),v)\). Its fiber is precisely \(F\times \{0,1\}=F \amalg  F\). The product lift \((w(x,t),(z(x),v(x)))\) proves the Hurewicz lifting property as well, although local triviality already follows from the global displayed isomorphism. The map is proper by compactness. Each fiber has the nonmanifold points proved in Section~\ref{bv:cm:proof:3}. This verifies every asserted map in the claimed counterexample to automatic manifold fibers.

\subsection{A manifold ambient square with nonmanifold specified faces}
\label{bv:cm:proof:5}

\begin{theorem}[Nonmanifold specified faces in a manifold square]
\label{bv:cm:nonmanifold-faces}
Take $\Sigma_0=\{*\}$, $\Sigma_1=[0,1]$, and
$\Sigma_2=F\times[0,1]^2$.  Specify
$H_0^1=\{0,1\}$,
$H_1^2=F\times[0,1]\times\{0,1\}$, and
$H_0^2=F\times\{0,1\}\times[0,1]$; take
$s_{12}(z,u,v)=u$ and the remaining sources constant.
The objects are compact topological manifolds, the sources are
proper Hurewicz fibrations, and all indicated source and target
coordinate collars commute.  The intrinsic boundary of $\Sigma_2$
is $F\times\partial[0,1]^2$, a five-manifold.  Each specified
collective incoming face has components $F\times[0,1]$, which
fail to be manifolds with boundary at the suspension-vertex endpoints.
\end{theorem}
\sourcecredit{\citet{CMCannon1978}, \citet{GrothCote150}. Cannon Theorem~1.5 p.~833 and Corollary~3.6 p.~838; cote~150 scans~51, 063, 067; for the cone, complete source C3.04 and explicit suspension-coordinate maps.}

\label{bv:cm:nonmanifold-faces:proof}

\subsubsection{Explicit corner charts for the ambient space}
\label{bv:cm:proof:5-1}

For the quadrant \(Q=[0,\infty)^2\), define

\(T(r,s)=(r-s,\min(r,s)) \in \mathbb{R}\times [0,\infty)\).

Its inverse is

\(T^{-1}(a,b)=(a+b,b)\) for \(a\ge 0\), and \(T^{-1}(a,b)=(b,b-a)\) for \(a\le 0\).

The formulas agree at \(a=0\). They are continuous, piecewise linear, and inverse pointwise. The two axes are sent to the two half-lines of \(\mathbb{R}\times \{0\}\). Restricting to a small relative-open corner neighborhood in the square gives a homeomorphism to a relative-open neighborhood in the half-plane. At any of the other square corners, use the actual inward coordinates \(r=u\) or \(1-u\) and \(s=v\) or \(1-v\) before applying \(T\).

At a square interior point, the product is locally \(F\times \mathbb{R}\times \mathbb{R}\); apply \(h J\) to the first two factors. At an edge interior point, it is locally \(F\times \mathbb{R}\times [0,\infty)\); apply the same comparison to its first two factors. At a corner, use \(\operatorname{id}_{F}\times T\) first, and then \(h J\) on \(F\times \mathbb{R}\). These charts identify neighborhoods with open subsets of \(\mathbb{R}^6\) at interior points and of \(\mathbb{R}^5\times [0,\infty)\) at square boundary points. Their boundary coordinate vanishes exactly on \(F\times \partial[0,1]^2\). Therefore

\[
M=F\times [0,1]^2
\]

is a compact topological six-manifold with intrinsic boundary exactly \(F\times \partial[0,1]^2\).

For completeness, an actual perimeter map \(\mathbb{R}/4\mathbb{Z} \longrightarrow  \partial[0,1]^2\) is given on four consecutive unit intervals by

\(t \longmapsto  (t,0)\) for \(0\le t\le 1\);\\
\(t \longmapsto  (1,t-1)\) for \(1\le t\le 2\);\\
\(t \longmapsto  (3-t,1)\) for \(2\le t\le 3\);\\
\(t \longmapsto  (0,4-t)\) for \(3\le t\le 4\).

The endpoint values agree. This continuous bijection from a compact space to a Hausdorff space is a homeomorphism, with inverse equal to the respective edge parameter in these formulas. Composing with \(\mathbb{R}/4\mathbb{Z} \longrightarrow  S^1\), \(t\longmapsto \exp(\pi i t/2)\), identifies the whole boundary with \(F\times S^1\). Section~\ref{bv:cm:proof:4} gives its five-manifold charts.

\subsubsection{The system and all actual source lifts}
\label{bv:cm:proof:5-2}

Take the stated three objects and faces. The intersection of \(H_{1}^2=F\times [0,1]\times \{0,1\}\) and \(H_{0}^2=F\times \{0,1\}\times [0,1]\) is \(F\times \{0,1\}^2\). Since \(s_{12}(z,u,v)=u\), its inverse image of \(H_{0}^1=\{0,1\}\) is exactly this intersection. The other source equation is equality of constant maps. The faces exhaust the boundary of \(M\) just identified.

Every target inclusion is closed and proper. Its collar is the appropriate original square coordinate, for example \((z,u,0;r)\longmapsto (z,u,r)\) and \((z,u,1;r)\longmapsto (z,u,1-r)\) for \(H_{1}^2\). The analogous \(u\)-coordinate collars for \(H_{0}^2\) commute with these on double intersections. These are literal transverse product collars despite the failure of an incoming face to be a manifold.

The source \(s_{12}\) has the actual product isomorphism \((z,u,v)\longmapsto (u,(z,v))\). A homotopy of \(u\) lifts by keeping \(z\) and \(v\) constant. Sources to the point lift by keeping the entire initial map constant. The domains are compact, so all sources are proper Hurewicz fibrations. Over the endpoint collars of \([0,1]\), the map \(s_{12}\) is exactly the identity in the inward \(u\) coordinate; this verifies source-collar transversality without inference from the lifting property.

\subsubsection{Intrinsic boundary and the local obstruction on each specified face}
\label{bv:cm:proof:5-3}

Each connected component of either specified collective face is \(P=F\times [0,1]\). Its open-interval part is a five-manifold by the actual restriction of \(h J\) after an interval-to-\(\mathbb{R}\) coordinate change. Its local homology there is consequently \(\mathbb{Z}\) in degree five and zero elsewhere.

At a point \((z,0)\), choose a contractible neighborhood \(U\) of \(z\) in \(F\): a small cone neighborhood at a suspension point and an ordinary ball otherwise. For \(0<\epsilon<1\), both \(U\times [0,\epsilon)\) and its complement of \((z,0)\) are contractible. Here is an explicit contraction of the punctured product. Choose \(\delta \in (0,\epsilon)\). First move the interval coordinate by

\((w,t,\lambda)\longmapsto (w,(1-\lambda)t+\lambda \delta)\).

At positive \(\lambda\) the interval coordinate is positive, so the removed point is never met; at \(\lambda=0\) it is excluded by the domain. Then contract the \(U\) coordinate while keeping \(t=\delta\). The whole unpunctured product is contracted by the same neighborhood contraction and an interval contraction. The pair long exact sequence therefore gives zero local homology in all degrees at \((z,0)\). The coordinate \(1-t\) gives the same proof at \((z,1)\).

Thus the intrinsic homological boundary, namely the set of points at which the degree-five local homology vanishes, is exactly

\(B(P)=F\times \{0,1\}\).

If a neighborhood of \((v,0)\) at a suspension vertex \(v\) were a topological manifold chart, it would contain positive-interval-coordinate points, whose degree-five local homology forces that chart's dimension to be five. The zero local homology at \((v,0)\) then forces a boundary half-space chart there. The boundary of such a chart is an ordinary four-manifold, and local homology identifies its boundary points exactly with the intersection of that neighborhood and \(B(P)\). The map \(z\longmapsto (z,0)\) is a homeomorphism from a neighborhood of \(v\) in \(F\) onto that local boundary subset. It would give a four-manifold chart at \(v\), contradicting the explicit punctured-cone fundamental-group argument in Section~\ref{bv:cm:proof:3}. The same applies at the other three pairs consisting of a suspension vertex and an endpoint.

This proves that neither collective incoming face is a manifold with boundary, while identifying the actual intrinsic boundary subset at its endpoints. It also supplies the stated TOP cancellation counterexample by its explicit factors and maps: \(F\times [0,1]^2\) and its whole boundary are manifolds, while a specified transverse product-collared factor face \(F\times [0,1]\) has the obstruction just proved.

\subsection{Regular sources and labeled corners}
\label{bv:cm:proof:6}

\begin{theorem}[Regular sources and labeled corners]
\label{bv:cm:regular-sources}
Consider a finite completed incidence system of PL manifolds with
full boundary decomposition, disjoint incomparable faces, and
the specified transverse PL target collars.  Each incoming face
and every retained intersection has the labeled PL corner
structure derived below.  When each individual source is a PL
locally trivial bundle, its fibers and all their vertical face
intersections have the displayed corner structures and boundary
formulas.  Near each specified source point the source admits a
PL projection chart retaining every active horizontal and
vertical face label.

For smooth objects with the specified commuting transverse
ambient smooth target collars, proper smooth submersive sources,
and their horizontal product behavior, the corresponding
conclusions hold smoothly.  The finite restricted face diagram
admits compatible local trivializations over each sufficiently
small base corner box, given by the ordered flows below.
\end{theorem}
\sourcecredit{\citet{CMRourkeSanderson1972}, \citet{GrothCote150}. Rourke--Sanderson 1972 Section~1.8 p.~7, Lemma~1.10 p.~8, Exercise~2.21 p.~22, Section~2.22 and Proposition~2.23 pp.~23--24, Exercise~2.24(3)--(4) p.~24; Ehresmann Section~1 Proposition and Lemma p.~154; scans~65--67; Ferry Chapter~4 Theorem~4.2, Proposition~4.3, Lemma~4.4 with proof p.~14; GIMM v4 Definition~2.33 p.~21, Lemma~2.34 with proof p.~22.}

\label{bv:cm:regular-sources:proof}

\subsubsection{Exact scope and local-chart conventions}
\label{bv:cm:proof:6-1}

The regularity hypotheses have the following precise scope. First, the PL assumption is local triviality of \textbf{each individual source bundle}. It is not an assumption of a common trivialization of the whole incidence diagram. Second, smooth transverse target collars mean the commuting ambient smooth collar parametrizations with independent inward directions; equivalently, their ambient smooth boundary coordinates and commuting collar fields. The specified incoming faces are their zero subsets. Their manifold property is to be proved, not separately presumed.

The local PL corner meaning used here is the following exact one. At a point of a \(d\)-dimensional fiber lying in \(v\) specified vertical faces, there is a PL chart to an open subset of \(\mathbb{R}^{d-v}\times [0,\infty)^v\), carrying each of those individual faces, and each of their intersections, to the correspondingly indexed coordinate zero set. The same meaning is used for the incoming faces themselves. A PL source-bundle chart is the given isomorphism over a base neighborhood, with its actual source map equal to projection. The proofs below establish the labeled corner charts on every fiber and every vertical intersection. A subsequent finite local extension makes these charts vary over a base neighborhood near a fixed source point, with projection and every active horizontal and vertical label retained. This is a local chart of a neighborhood of that source point. No additional single PL trivialization of the entire fibers, all labeled faces, and all incidence source maps over an entire base neighborhood is asserted.

In the smooth case the local chart is stronger: the source itself is projection in coordinates that simultaneously carry all individual horizontal and vertical faces to their indexed coordinate zero sets. Properness will then give local trivializations, and compatible choices of lifts will make the entire finite diagram of the relevant restricted source maps commute with those trivializations.

\subsubsection{PL link cancellation, with its actual join map}
\label{bv:cm:proof:6-2}

The PL convention and manifold charts are those of~\cite[Section 1.8, p.~7]{CMRourkeSanderson1972}. Here is the precise elementary cancellation used. Let a locally finite polyhedron \(P\) have a point \(z\), and suppose a neighborhood of \((z,0)\) in \(P\times \mathbb{R}^a\) is a PL manifold with boundary. Choose a local finite triangulation with \(z\) a vertex and let \(L\) be its link. For \(a>0\), choose the usual finite triangulation of the cross-polytope sphere \(S^{a-1}\) in \(\mathbb{R}^a\). The conical local model for the product has link

\(L * S^{a-1}\).

The join conventions and simplex-link identities used here are those of~\cite[Section 2.22 and Proposition 2.23, pp.~23--24]{CMRourkeSanderson1972}. The comparison can be specified directly. If the two cone radii are \(r,t\ge 0\), use radius \(r+t\) in the cone on the join and join weights \(r/(r+t),t/(r+t)\) when \(r+t>0\). The inverse multiplies these join weights by the total radius. At zero this sends the pair of vertices to the cone vertex. On the cone over each product-simplex subdivision this is the linear identification of the separate, unnormalized barycentric coordinates; thus it is a PL homeomorphism of the conical germs. These formulas also verify the inverse and continuity on either zero-radius factor.

The PL link criterion~\cite[Exercise 2.21, p.~22; Exercise 2.24(3)--(4), p.~24]{CMRourkeSanderson1972} makes \(L*S^{a-1}\) a PL sphere or a PL ball. Choose a top-dimensional simplex \(\tau\) of \(S^{a-1}\). In the join triangulation its link is exactly

\(\operatorname{link}_{L*S^{a-1}}(\tau)=L*\operatorname{link}_{S^{a-1}}(\tau)=L\).

The link criterion for a simplex in a PL sphere or ball consequently makes \(L\) a PL sphere or ball. This proves the local manifold-with-boundary assertion for \(P\). The case \(a=0\) is the original assertion and needs no cancellation. We use the standard convention that the link of an isolated zero-dimensional manifold point is the empty sphere \(S^{-1}\).

Boundary detection is exact as well. A sphere joined to a sphere is a sphere; a ball joined to a sphere is a ball. These identifications can be made by the same cone-coordinate map, using standard simplicial sphere and ball models, and their dimensions add as \(\dim(K*L)=\dim K+\dim L+1\). Thus the product point is a boundary point exactly when the link \(L\) is a ball. In actual product notation,

\(\partial(P\times \mathbb{R}^a)=(\partial P)\times \mathbb{R}^a\).

For products of manifolds with boundary, the ordinary local models give

\(\partial(P\times Q)=(\partial P\times Q) \cup (P\times \partial Q)\).

At two boundary factors use the map \(T\) of Section~\ref{bv:cm:proof:5-1}. Its displayed coordinate formulas are PL. Repeating the same map handles any finite number of interval factors. These arguments justify every cancellation and boundary-product identity used below. They do not use the corresponding statement in TOP; the link criterion is applied in the PL structure actually supplied.

\subsubsection{Incoming faces and their precise boundary formula}
\label{bv:cm:proof:6-3}

Fix \(y \in \Sigma_{j}\). The active labels

\[
A(y)=\{a<j : y \in H_{a}^j\}
\]

form a chain, because incomparable labeled faces are disjoint. Finiteness and closedness let us shrink the neighborhood to avoid every inactive face. Put \(r=|A(y)|\). The transverse PL collars give a PL isomorphism of germs

\(C:P\times [0,\epsilon)^r \longrightarrow  U \subset \Sigma_{j}\),

with each active face equal to its indexed coordinate zero subset. Here \(P\) is a local polyhedral neighborhood in the intersection of all active faces; its manifold property has not been assumed. At a point with all collar coordinates positive, the full boundary decomposition places the image in the intrinsic interior of \(\Sigma_{j}\). A neighborhood there is a product of a neighborhood in \(P\) with \(\mathbb{R}^r\). Section~\ref{bv:cm:proof:6-2} cancels \(\mathbb{R}^r\) and shows that \(P\) is locally a PL manifold without boundary: a boundary point of \(P\) would make that positive-coordinate product point a boundary point of \(\Sigma_{j}\), contrary to the full boundary decomposition. A chosen PL chart \(P \longrightarrow  \mathbb{R}^{n_{j}-r}\), followed by \(C\), is therefore the actual labeled corner chart

\(\mathbb{R}^{n_{j}-r}\times [0,\epsilon)^r \longrightarrow  \Sigma_{j}\).

In this chart \(H_{i}^j\) is \(t_{i}=0\), and its intrinsic boundary is the union of the other active coordinate zero sets. The same statement holds for every multiple intersection by setting the corresponding coordinates to zero. Globally,

\(\partial H_{i}^j = \bigcup_{k<i}(H_{k}^j \cap H_{i}^j) \cup \bigcup_{i<k<j}(H_{i}^j \cap H_{k}^j)\).

An index incomparable with \(i\) contributes nothing by the stated disjointness. In the indexed notation this is exactly

\(\partial \Sigma_{ij} = \bigcup_{k<i} \Sigma_{kij} \cup \bigcup_{i<k<j} \Sigma_{ikj}\).

This argument requires the ambient PL manifolds, the full boundary decomposition, and the transverse PL target collars. It requires no source bundle.

For the smooth version, let the active boundary functions be \(\rho_{1},\cdots ,\rho_{r}\) and the commuting inward collar fields be \(V_{1},\cdots ,V_{r}\), with \(V_{a} \rho_{b}=\delta_{ab}\) in the product collar. Their independent differentials make the common zero subset a smooth submanifold by the smooth submersion theorem. Choosing coordinates \(z\) on that zero subset, the actual product map is the composition of the commuting collar flows,

\(C(z,t)=\operatorname{Fl}_{V_{r}}^{t_{r}} \cdots  \operatorname{Fl}_{V_{1}}^{t_{1}}(z)\).

Its derivative at \(t=0\) is the direct sum of the tangent space of the common zero subset and the independent inward fields, hence is invertible. Its local inverse is

\(y \longmapsto  (\operatorname{Fl}_{V_{1}}^{-\rho_{1}(y)} \cdots  \operatorname{Fl}_{V_{r}}^{-\rho_{r}(y)}(y), (\rho_{1}(y),\cdots ,\rho_{r}(y)))\).

The collar identities verify this inverse and show that the inward region is precisely \(t_{a}\ge 0\). The full boundary decomposition excludes additional boundary directions in the zero subset. This supplies the same smooth corner charts and the same intrinsic boundary formula. It proves the incoming-face assertion without any source hypothesis also in the smooth case.

\subsubsection{Individual PL fibers, including base points on boundary faces}
\label{bv:cm:proof:6-4}

Put \(p=s_{ij}:E=H_{i}^j \longrightarrow  B=\Sigma_{i}\). Fix a nonempty fiber \(Q_{x}=p^{-1}(x)\). Let \(L\) be the set of all active incoming labels at \(x\) in \(B\). Near \(x\), their intersection

\[
B_{L}=\bigcap_{l \in L} H_{l}^i
\]

is a manifold without boundary in its own local stratum; we have removed the inactive base faces. The completed incidence equations give the actual equality

\(p^{-1}(B_{L})=H_{i}^j \cap \bigcap_{l \in L} H_{l}^j\).

For \(L\) empty, these are simply the local interior part of \(B\) and its inverse image. The right-hand side is a PL manifold with corners by Section~\ref{bv:cm:proof:6-3}. Restrict a bundle isomorphism

\(\Phi:p^{-1}(U) \longrightarrow  U\times Q_{x}\), with \(\operatorname{pr}_{U} \Phi=p\),

to this inverse image. Since \(\Phi\) preserves projection, its exact restriction is an isomorphism to \((U \cap B_{L})\times Q_{x}\), with inverse the restriction of \(\Phi^{-1}\). In a neighborhood of \(x\) in \(B_{L}\) the first factor is Euclidean. Section~\ref{bv:cm:proof:6-2} therefore proves that \(Q_{x}\) is a PL manifold with boundary. Its dimension on the relevant local object components is

\(d_{ij}=n_{j}-1-n_{i}\).

The horizontal slice removes \(|L|\) dimensions from both the source face and the base, so this formula is unchanged at base corners.

Every horizontal face through a point of this fiber is one of the faces in \(L\), by the exact inverse-image incidence equality. In the intrinsic boundary of their common source intersection, the remaining faces are therefore precisely the intermediate-index faces. Applying the boundary-product test from Section~\ref{bv:cm:proof:6-2} to the restricted bundle chart yields the exact equality

\(\partial Q_{x} = \bigcup_{i<k<j}(Q_{x} \cap H_{k}^j)\).

This argument is needed at boundary base points: merely subtracting \(p^{-1}(\partial B)\) from the boundary of \(E\) would lose the whole fiber there. The horizontal-slice comparison just given proves the assertion at those points without that loss.

The displayed equality is intrinsic, so every bundle isomorphism carries the union of all these vertical fiber boundaries to \(U\times \partial Q_{x}\). It also carries each horizontal preimage \(p^{-1}(H_{l}^i)\) to \((U \cap H_{l}^i)\times Q_{x}\). Thus source-bundle charts separate the base-boundary and fiber-boundary factors at their actual projection map, including when the fiber lies over a base corner. The next two subsections retain every individual vertical label.

\subsubsection{All vertical intersections as explicit iterated pullbacks}
\label{bv:cm:proof:6-5}

Fix an increasing chain

\(i=i_{0}<i_{1}<\cdots <i_{r}<i_{r+1}=j\).

Define \(Z_{0}=\{x\} \subset \Sigma_{i}\). Inductively define

\(Z_{a+1}=s_{i_{a},i_{a+1}}^{-1}(Z_{a}) \subset H_{i_{a}}^{i_{a+1}}\).

The map to \(Z_{a}\) is the restriction of that individual source bundle. In an actual source-bundle chart it is exactly the projection

\((Z_{a} \cap U)\times Q_{i_{a},i_{a+1},z} \longrightarrow  Z_{a} \cap U\),

with the inverse inherited from the original bundle chart. Hence its total space is locally the product of the base manifold with boundary and the already established source fiber manifold with boundary. The product formula from Section~\ref{bv:cm:proof:6-2} makes \(Z_{a+1}\) a PL manifold with boundary. No composition-of-global-bundles theorem is required.

Repeated application of the completed incidence equality identifies the final space, pointwise, as

\(Z_{r+1}=Q_{x} \cap H_{i_{1}}^j \cap \cdots  \cap H_{i_{r}}^j\).

More explicitly, the comparison with the usual iterated fiber product sends a point \(y\) of this intersection to its successive sources \((z_{1},\cdots ,z_{r},y)\), where \(z_{a}=s_{i_{a},j}(y)\). All source equations in that tuple are the completed composition equations. The inverse is projection to the last coordinate \(y\). Both maps are PL and are inverse pointwise. This is the actual comparison used to identify every vertical intersection.

Its dimension is

\(\dim Z_{r+1}=\sum_{a=0}^r (n_{i_{a+1}}-1-n_{i_{a}})=n_{j}-n_{i}-r-1=d_{ij}-r\).

The boundary computation also proceeds without suppressing any labels. Inductively the boundary of \(Z_{a}\) is obtained by inserting a new label strictly between \(i\) and \(i_{a}\) and not already in the chain. Pulling this boundary back through the next source turns

\[
s_{i_{a},i_{a+1}}^{-1}(H_{k}^{i_{a}})
\]

into \(H_{k}^{i_{a+1}} \cap H_{i_{a}}^{i_{a+1}}\) by the completed incidence equation. The other part of the product boundary is the boundary of that source's fiber, which inserts exactly the labels \(i_{a}<k<i_{a+1}\) by Section~\ref{bv:cm:proof:6-4}. Their union is precisely all allowable insertions in the longer chain. Thus, writing \(Q_{x,A}=Q_{x} \cap \bigcap_{a \in A}H_{a}^j\) for any fixed nonempty vertical chain \(A\),

\(\partial Q_{x,A}=\bigcup_{i<k<j, k \notin A}(Q_{x,A} \cap H_{k}^j)\).

Terms with incompatible labels are empty. This proves the exact boundary formula on every multiple vertical intersection. It also proves that a horizontal label below \(i\) never contributes an intrinsic fiber boundary: it is already absorbed into the fixed base point and its horizontal slice.

\subsubsection{Labeled PL corner charts on each fiber: explicit extension of the links}
\label{bv:cm:proof:6-6}

Fix \(y \in Q_{x}\), let \(d=\dim Q_{x}\), and let \(V\) be its active vertical label set, with \(v=|V|\). Shrink to avoid every inactive vertical face. The results just proved show that for each subset \(S \subset V\),

\[
Q_{S}=Q_{x} \cap \bigcap_{a \in S} H_{a}^j
\]

is a PL manifold of dimension \(d-|S|\), with boundary exactly the union of its remaining indexed faces. In particular, \(Q_{V}\) has no boundary near \(y\). All these spaces are subpolyhedra: the source maps are PL, a point fiber is a subpolyhedron after local finite subdivision, and only finitely many face intersections are involved. Choose a common local triangulation with \(y\) a vertex. Let \(L_{S}\) be its link in \(Q_{S}\), including \(L_{\varnothing}\) for the whole fiber.

The PL link criterion gives a PL sphere \(L_{V}\) of dimension \(d-v-1\); for every proper subset \(S\), it gives a PL ball \(L_{S}\) of dimension \(d-|S|-1\). Their intersections and boundaries are the actual link equalities

\(L_{S} \cap L_{T}=L_{S \cup T}\) and \(\partial L_{S}=\bigcup_{a \in V\setminus S}L_{S \cup \{a\}}\).

These equalities follow by taking links in the finite union and intersection identities above. Nonemptiness of the deepest fiber intersection implies \(v\le d\); dimension \(-1\) uses the empty-sphere convention.

Here is a constructive simultaneous identification of this whole labeled link diagram. Choose any PL sphere isomorphism \(h_{V}:L_{V} \longrightarrow  K=S^{d-v-1}\). For a proper subset \(S\), the desired model is

\(L_{S}^*=K*\Delta_{V\setminus S}\),

where \(\Delta_{V\setminus S}\) is the simplex with vertices indexed by \(V\setminus S\), of dimension \(v-|S|-1\). Its boundary is the union of the corresponding models for \(S \cup \{a\}\). Construct \(h_{S}\) in decreasing order of \(|S|\). The maps already constructed on these boundary pieces agree on their intersections and therefore glue to a PL homeomorphism of \(\partial L_{S}\) onto \(\partial L_{S}^*\).

The following boundary extension is the coning construction of~\cite[Lemma 1.10, p.~8]{CMRourkeSanderson1972}. To extend it, choose PL ball isomorphisms from \(L_{S}\) and \(L_{S}^*\) to the same standard polyhedral ball \(D\), with its barycenter \(c\). The transported boundary map \(f:\partial D\longrightarrow \partial D\) extends by the explicit coning formula

\(A(f)(c+t(z-c))=c+t(f(z)-c)\), \(0\le t\le 1\), \(z \in \partial D\).

Its inverse is \(A(f^{-1})\). A subdivision on which \(f\) is simplicial, coned from \(c\), makes this formula PL. Conjugating \(A(f)\) by the two ball isomorphisms gives \(h_{S}\), with exactly the prescribed boundary restrictions. For a zero-dimensional ball this is the unique point map. This completes the finite recursion, including \(S=\varnothing\).

Coning \(h_{\varnothing}\) gives a PL chart of the fiber germ. The model cone on \(K*\Delta_{V}\) is identified with

\[
\mathbb{R}^{d-v}\times [0,\infty)^v
\]

by the cone-product map of Section~\ref{bv:cm:proof:6-2}: \(\operatorname{cone}(K)\) supplies the Euclidean factor, and the nonnegative coefficients of the vertices indexed by \(V\) supply the quadrant coordinates. The inverse reads those separate cone coordinates and their total radius. The construction carries each \(Q_{S}\) to precisely the coordinate zero set indexed by \(S\), because \(h_{S}\) was the restriction of every preceding extension. This proves the claimed manifold-with-corners structure on the fiber and on every vertical intersection, with all labels retained.

\subsubsection{Local PL projection charts on the retained intersections}
\label{bv:cm:proof:6-6a}

For the local extension below we first verify an additional local statement directly from the individual bundle charts. The restriction of \(p=s_{ij}\) to each vertical intersection \(E_{S}=H_{i}^j \cap \bigcap_{a \in S}H_{a}^j\) is locally a PL product map \textbf{at a specified point of its domain}. This does not assert a trivialization of its entire fiber.

For a single intermediate label \(k\), use the factorization

\(E_k=s_{kj}^{-1}(H_i^k)\xrightarrow{q_{kj}}H_i^k\xrightarrow{s_{ik}}\Sigma_i\).

The first map is the restriction of the bundle \(s_{kj}\) to its indicated base subpolyhedron. Its local bundle chart is an actual product \(W\times F_{q} \longrightarrow  q_{kj}^{-1}(W)\). The second map has a bundle chart. Shrink that chart about the intermediate point to a product \(U\times G\) contained in \(W\), where \(U\) is a base neighborhood and \(G\) a fiber neighborhood. If \(\chi:U\times G\longrightarrow W\) denotes this restricted second chart and \(\omega:W\times F_{q}\longrightarrow q_{kj}^{-1}(W)\) the first, the map

\[
(b,g,h) \longmapsto  \omega(\chi(b,g),h)
\]

is a local PL product chart for the composition, with its source equal to \(b\). Its inverse first applies \(\omega^{-1}\), then \(\chi^{-1}\) to the resulting base coordinate. Restrict \(h\) to a neighborhood of the given point when a smaller source neighborhood is needed. For several retained labels the same formula is iterated along their increasing chain, using the completed incidence identification of Section~\ref{bv:cm:proof:6-5}. This proves the claimed local product assertion for every \(E_{S}\), with its actual map and inverse.

At the reference base point, the fiber model of such a chart is a neighborhood in \(Q_{x,S}\). Compose the chart with its reference-fiber identification so that it is the identity on that reference fiber. The intrinsic fiber-boundary formula proved above shows that this ordinary local product chart carries the \textbf{union} of the remaining vertical faces to \(U\times \partial Q_{x,S}\). It also carries horizontal faces to the corresponding full base preimages. The individual vertical labels will now be retained by an explicit local extension.

\subsubsection{Extension through a PL collar: local projection and all labels together}
\label{bv:cm:proof:6-6b}

Fix the source point \(y\) and its finite active vertical set \(V\); all other faces have been excluded by shrinking. For \(S \subset V\), use \(E_{S}\) for the local intersection just defined and \(Q_{S}\) for its reference fiber at \(x\). We construct local charts

\[
\theta_{S}:U\times G_{S} \longrightarrow  E_{S}
\]

with \(G_{S}\) a neighborhood of \(y\) in \(Q_{S}\), such that \(p \theta_{S}(b,z)=b\), \(\theta_{S}(x,z)=z\), and the charts agree on every retained face intersection. All assertions are neighborhood assertions at \((x,y)\), so the finite construction permits one final common shrinking.

Begin with \(S=V\). There are no remaining vertical faces near \(y\) in \(E_{V}\), and Section~\ref{bv:cm:proof:6-6a} supplies its projection chart. Proceed in decreasing order of \(|S|\). Assume the charts on all proper supersets of \(S\) have been chosen compatibly and retain their remaining face labels. The vertical boundary of \(E_{S}\) is the union of those immediate larger intersections, and its reference fiber boundary is their corresponding union in \(Q_{S}\). Their charts glue to a PL isomorphism

\[
\theta_{\mathrm{boundary}}\colon U\times B_S\longrightarrow(\text{vertical boundary of }E_S)
\]

near \((x,y)\), where \(B_{S}\) is a neighborhood of \(y\) in \(\partial Q_{S}\).

Here is the precise gluing justification. Restrict to a common small reference-fiber neighborhood and common base neighborhood. On an intersection the two maps agree by the induction hypothesis. Each map retains all remaining faces, so a point in the image of one piece lying in another face has its preimage in the corresponding reference intersection, where the two charts coincide. Thus the images have matching overlaps, and the inverse maps also agree. The finitely many face pieces are closed in their union. The maps and inverses therefore glue continuously, and a common local finite subdivision makes them PL. Their union is a neighborhood in the vertical boundary: on each closed face the image is relatively open, and the matching-overlap property makes the complement a finite union of relatively closed complements. This proves local openness as well as injectivity and surjectivity onto that neighborhood.

Choose an ordinary local product chart \(\chi_{S}:U\times G \longrightarrow  E_{S}\) from Section~\ref{bv:cm:proof:6-6a}, adjusted to be the identity at \(b=x\). Its fiber \(G\) is a PL manifold with boundary. It maps the total vertical boundary to \(U\times \partial G\). Consequently the already chosen boundary chart gives a fiberwise PL isomorphism

\[
(b,z) \longmapsto  (b,h_{b}(z)) = \chi_{S}^{-1}(\theta_{\mathrm{boundary}}(b,z))
\]

between neighborhoods in \(U\times \partial G\), with \(h_{x}(z)=z\) after the reference identification. Choose a local PL boundary collar

\[
c:B'\times [0,\epsilon) \longrightarrow  G
\]

around \(y\), using an ordinary PL half-space chart of \(G\): in that chart \(c(z,t)\) is simply \((z,t)\). Both \(c\) and \(c^{-1}\) are therefore specified by that chart. Shrink \(B_{S}\) and \(U\) so that \(h_{b}(B_{S})\) lies in \(B'\). A fixed sufficiently small neighborhood works: first choose a compact smaller boundary neighborhood inside \(B'\), and then use continuity on its product with the reference base point and compactness to obtain a common base neighborhood. All previous charts may be restricted at the same time; there are only finitely many.

Define the extension on the collar neighborhood by the actual formula

\(\theta_{S}(b,c(z,t))=\chi_{S}(b,c(h_{b}(z),t))\).

It is PL and has source \(b\). Its inverse takes \(e\) to its coordinates \((b,w)=\chi_{S}^{-1}(e)\), then writes \((z',t)=c^{-1}(w)\), and returns

\((b,c(h_{b}^{-1}(z'),t))\).

Every map in this formula was already specified, and direct substitution verifies both inverse identities. The image is a neighborhood because the image of \((b,z)\longmapsto (b,h_{b}(z))\) is open in the boundary product and the collar converts its product with \([0,\epsilon)\) into an open neighborhood in the manifold with boundary. At \(t=0\) the extension is exactly \(\theta_{\mathrm{boundary}}\). All remaining vertical faces are contained in that boundary near \(y\), so this equality retains each one and all its intersections. The projection identity retains every horizontal face as its full base preimage.

This completes the finite downward induction to \(S=\varnothing\). Compose the resulting \(\theta_{\varnothing}\) with the labeled reference-fiber corner chart of Section~\ref{bv:cm:proof:6-6} and with a base corner chart. It gives a local PL source chart

\((u,t;\eta,\rho)\longrightarrow E\), with \(p(u,t;\eta,\rho)=(u,t)\),

where the individual horizontal faces are \(t_{h}=0\) and the individual vertical faces are \(\rho_{a}=0\). The inverse is the constructed product-chart inverse followed by the base and fiber chart inverses. The same construction gives the compatible local corner charts on every retained intersection. This establishes full local projection control at a fixed source point using only the individual-source hypotheses. It does not assert a common trivialization of the entire PL fibers and all inter-object source maps over one base neighborhood.

\subsubsection{Smooth regularity on every retained vertical intersection}
\label{bv:cm:proof:6-7}

The smooth incoming faces and their intersections have already been derived in Section~\ref{bv:cm:proof:6-3}. Every source is a proper smooth submersion with the specified product behavior on its horizontal faces. These are the smooth regularity hypotheses used in this argument.

For \(i<k<j\), the completed incidence equality is

\(V_{k}=H_{i}^j \cap H_{k}^j=s_{kj}^{-1}(H_{i}^k)\).

The product behavior on the horizontal face \(H_{i}^k\) identifies its full inverse image as the corresponding smooth zero subset, with the base inward coordinate copied identically. The restricted map

\[
q_{kj}=\left.s_{kj}\right|_{V_k}\colon V_k\longrightarrow H_i^k
\]

is a smooth submersion. One can also check its differential directly: for a tangent vector \(w\) in \(H_{i}^k\), surjectivity of \(d s_{kj}\) gives a lift; the target boundary functions vanish on \(w\), so their pullbacks vanish on that lift, which is therefore tangent to the full inverse image. The product coordinates verify the same assertion simultaneously at every corner. The restriction is proper because \(V_{k}\) is closed and the original source is proper.

On this face the actual source equation is

\(\left.s_{ij}\right|_{V_k}=s_{ik}q_{kj}\).

It is consequently a proper smooth submersion: the differential is the composite of two surjections, and inverse images of compact sets are compact under the composition. Repeating this pullback and composition argument along each retained chain proves the assertion on every multiple vertical intersection. The comparison maps and their inverses are exactly the successive-source tuple and last-coordinate projection described in Section~\ref{bv:cm:proof:6-5}.

\subsubsection{Smooth projection charts with horizontal and vertical coordinates}
\label{bv:cm:proof:6-8}

Fix \(y \in E=H_{i}^j\), with source \(x\), and let \(V\) be its active vertical labels. Let \(\rho_{a}\), \(a \in V\), be their ambient smooth boundary functions in \(E\). Let \((u,t)\) be a base corner chart at \(x\), with \(t\) the horizontal boundary coordinates. The functions \(t_{h} p\) are defining functions for the corresponding horizontal faces in \(E\), by the exact inverse-image equations and the horizontal product behavior.

Section~\ref{bv:cm:proof:6-7} says that \(dp\) restricted to the common tangent space \(\bigcap_{a \in V}\ker(d \rho_{a})\) is surjective onto the full tangent space of the base. The differentials \(d \rho_{a}\) are independent. Elementary linear algebra therefore makes

\[
d(p,\rho_{V}):T_{y} E \longrightarrow  T_{x} B \oplus  \mathbb{R}^v
\]

surjective: first prescribe the normal values using independent \(d \rho_{a}\), and then correct the base value by a vector in their common kernel. Choose additional coordinates \(\eta\) on the kernel. The smooth submersion theorem, applied in local smooth extensions across the corner, gives the actual local diffeomorphism

\(\Psi(y')=(u(p(y')),t(p(y')),\eta(y'),(\rho_{a}(y'))_{a \in V})\).

Its inverse is the unique local inverse supplied by its nonsingular derivative; substitution into the defining coordinate functions gives \(p \Psi^{-1}(u,t,\eta,\rho)=\kappa_{B}^{-1}(u,t)\). The inward region is exactly \(t_{h}\ge 0\) and \(\rho_{a}\ge 0\), by the boundary functions and their independent collar directions. Thus the source is projection in this corner chart, every individual horizontal face is its indexed \(t_{h}=0\) plane, and every individual vertical face is its indexed \(\rho_{a}=0\) plane.

The fiber is the fixed \((u,t)\) slice. Its intrinsic boundary consists exactly of the vertical coordinate zero sets. Every multiple vertical intersection is obtained by setting the corresponding \(\rho_{a}\) coordinates to zero. This proves the smooth manifold-with-corners fiber assertion, the exact fiber boundary formula, and full local projection control at every retained intersection.

\subsubsection{Compatible smooth lifts for the entire finite face diagram}
\label{bv:cm:proof:6-9}

For clarity, the construction below also proves compatibility with the restricted incidence source maps, beyond mere preservation of their domains. Fix a base label \(i\) and a small base corner chart \(U \subset \Sigma_{i}\). For each \(j>i\), put \(E_{j}=H_{i}^j \cap s_{ij}^{-1}(U)\) and \(p_j=\left.s_{ij}\right|_{E_j}\). For \(i<k<j\), the vertical face \(E_{k,j}=H_{i}^j \cap H_{k}^j \cap p_{j}^{-1}(U)\) has the restricted source \(q_{kj}:E_{k,j}\longrightarrow E_{k}\). All these maps and their restrictions to retained face intersections are the smooth submersions proved in Section~\ref{bv:cm:proof:6-7}.

Fix a base coordinate vector field \(Y\) on \(U\). We construct vector fields \(X_{j}\) on all \(E_{j}\), projecting to \(Y\), tangent to every vertical face, and satisfying

\(dq_{kj}(\left.X_j\right|_{E_{k,j}})=X_kq_{kj}\).

Process the finite object labels in an order extending the partial order. At stage \(j\), the lower fields \(X_{k}\) are already chosen compatibly. On an intersection of vertical faces with largest label \(k\), the constraint is to lift the restriction of \(X_{k}\) through \(q_{kj}\), while remaining tangent to that intersection. The appropriate restricted \(q_{kj}\) is a submersion. The target field is tangent to the required smaller faces because the previously chosen \(X_{k}\) is tangent to them. A smooth lift exists locally by a right inverse of a surjective differential, and globally by a smooth partition of unity. The constraints from smaller labels follow from the source-composition equation and the already established compatibility of the lower fields.

These lifts can be chosen to agree on all overlaps by the following explicit extension procedure. Within \(E_{j}\), choose the fields first on the deepest retained vertical intersections and then on intersections of successively smaller depth. At each stage, values already prescribed on the boundary intersections agree on their mutual intersections. Subtract any smooth lift of the required target field. The prescribed difference is a section of the kernel vector bundle of the current submersion. Such a section extends across a union of transverse coordinate faces as follows. In a local bundle frame, let \(g_{A}\) be its compatible component functions on each nonempty intersection indexed by \(A\), and let \(r_{A}\) set the collar coordinates indexed by \(A\) to zero. The formula

\[
G=\sum_{A\ne\varnothing}(-1)^{|A|+1}g_A r_A
\]

extends the prescribed section. Restricting to any one face cancels the terms in pairs and leaves exactly its prescribed value. It is smooth, and a partition of unity glues these local extensions; multiplying by a cutoff extends it by zero beyond the collar neighborhood. Adding this kernel-valued extension to the chosen lift enforces the already prescribed boundary values without changing its projection. At the last stage, use \(p_{j}:E_{j}\longrightarrow U\) itself and its kernel to extend from the union of all vertical faces to all of \(E_{j}\).

The resulting field is tangent to a vertical face because its restriction there was chosen as a vector field on that face. On an intersection with several active labels, the largest-label condition implies every smaller condition by the completed composition equations, exactly as above. This proves the stated compatibility globally on \(E_{j}\). Repeating for each base coordinate field gives compatible lifts \(X_{j,a}\) for the entire finite diagram. Horizontal-face behavior follows from \(dp_{j} X_{j,a}=Y_{a}\): those faces are precisely the corresponding full base preimages, so all tangent base directions remain tangent and each inward base coordinate has the prescribed inward derivative.

\subsubsection{Proper flows, the actual trivializations, and their inverses}
\label{bv:cm:proof:6-10}

The construction uses the horizontal lifting method of~\cite[Section 1, Proposition and Lemma, p.~154]{CMEhresmann1950}. That printed result concerns ordinary differentiable manifolds; the preceding corner, intersection, and diagram compatibility arguments supply the additional assertions used here. Choose nested base coordinate boxes with compact closure \(K\) inside the larger chart \(U\), and a reference base point \(x_{0}\). For a boundary coordinate of \(x_{0}\), the small box is a half-box based at zero. The properness of each \(p_{j}\) makes \(p_{j}^{-1}(K)\) compact. The finite family of compatible vector fields just constructed has local flows, and a flow segment whose projected coordinate segment lies in \(K\) cannot escape that compact inverse image. It cannot exit through a vertical face because the field is tangent there; uniqueness preserves each face. It cannot exit through an unintended horizontal face because its base projection is the prescribed coordinate segment, which stays in the base box. The standard continuation argument for smooth ordinary differential equations therefore gives these flows for the required coordinate times on every point of each fiber. All objects involved are finite in number, so one smaller box works for all of them.

For \(x\) in that smaller box, define \(\Phi_{j,x}\) by flowing from \(x_{0}\) to \(x\) in a fixed order of the base coordinates:

\(\Phi_{j,x}=\operatorname{Fl}_{X_{j,n}}^{x_{n}-(x_{0})_{n}} \cdots  \operatorname{Fl}_{X_{j,1}}^{x_{1}-(x_{0})_{1}}\).

Coordinate values here mean the chosen chart coordinates. The actual trivialization is

\(\Theta_{j}:p_{j}^{-1}(x_{0})\times U_{0} \longrightarrow  p_{j}^{-1}(U_{0})\), \(\Theta_{j}(z,x)=\Phi_{j,x}(z)\).

Its projection is exactly \(p_{j} \Theta_{j}(z,x)=x\). Its inverse is

\(y \longmapsto  (\Phi_{j,p_{j}(y)}^{-1}(y),p_{j}(y))\),

where \(\Phi^{-1}\) is the same flow sequence in reverse order with the times negated. The projected reverse coordinate path stays in the box, so the same compactness argument supplies this inverse on every point over the box. Smooth dependence of solutions on time and initial conditions makes both maps smooth, including their corner restrictions. No commutativity of the chosen lifts is required; the fixed ordered path and the reversed path give the inverse.

Every flow preserves each specified vertical face and each intersection. Moreover the differential relation from Section~\ref{bv:cm:proof:6-9} and uniqueness of flows give the actual identities

\[
q_{kj} \operatorname{Fl}_{X_{j,a}}^t=\operatorname{Fl}_{X_{k,a}}^t q_{kj}
\]

on their face domains, and therefore

\(q_{kj} \Theta_{j}(z,x)=\Theta_{k}(q_{kj}(z),x)\).

Thus these are compatible trivializations of the finite restricted face diagram, retaining its specified faces and source maps. Horizontal source equations to labels below \(i\) remain the actual completed identities \(s_{hj}=s_{hi} p_{j}\) on their horizontal domains, so the same projection control retains them as well.

When a reference fiber is empty, choose a compact base neighborhood \(K\) whose interior contains that base point. The image of the compact space \(p_{j}^{-1}(K)\) is compact and therefore closed in the Hausdorff base; it excludes the reference point. Its complement, intersected with the interior of \(K\), is a base neighborhood with empty inverse image. The empty product is the required local trivialization there. A finite common shrinking handles all empty members of the diagram. All boundary and intersection formulas hold with empty terms. This completes the regular-case assertions at the PL and smooth hypotheses and specifies exactly the chart and local-triviality scope used in each.

\subsection{Component order at the actual category maps}
\label{bv:cm:proof:7}

\begin{theorem}[The order on connected components]
\label{bv:cm:categorical-components}
Let a topological category have Hausdorff object and arrow spaces,
continuous identity and composition maps, Hurewicz source map,
and locally embedding target map.  Its connected object components
are open finite-dimensional manifolds with boundary or corners;
alternatively, the object and arrow spaces are locally finite PL
polyhedra, the connected object components are finite-dimensional,
and the local target embeddings are PL.  Each nonidentity arrow
has a target-embedding neighborhood whose image is locally nowhere
dense in its target component.  Every nonidentity arrow strictly
increases component dimension.  The existence of an arrow defines
a partial order on connected components.  An arrow whose endpoints
lie in one component is an identity, and every invertible arrow is
an identity.  Target properness is not a premise of this theorem.
\end{theorem}
\sourcecredit{\citet{CMBrouwer1911}, \citet{GrothCote150}. Brouwer 1911 pp.~305 and~313; scans~26--27, 31, 39, 62--63, 67, 70--71.}

\label{bv:cm:categorical-components:proof}

Let \(A\) and \(X\) denote the arrow and object spaces, and \(e:X\longrightarrow A\) the identity map. Write \(b\) for target and \(s\) for source. The maps satisfy \(b e=s e=\operatorname{id}_{X}\).

\subsubsection{Identity arrows form an open and closed subspace}
\label{bv:cm:proof:7-1}

The identity subspace is the equalizer of \(\operatorname{id}_{A}\) and \(e b\), so it is closed because \(A\) is Hausdorff. To prove that it is open, fix \(e(x)\) and choose an open neighborhood \(N\) on which \(b\) is injective. Put \(U=e^{-1}(N)\), an open neighborhood of \(x\). Then

\(N \cap b^{-1}(U)=e(U)\).

Indeed, for \(a\) on the left, both \(a\) and \(e(b(a))\) lie in \(N\) and have the same target; local injectivity gives their equality. The reverse containment is immediate. The left side is open in \(A\), proving the assertion. Consequently a continuous path of arrows starting at a nonidentity arrow stays among nonidentity arrows: the inverse images of the identity subspace and its complement partition the connected interval into disjoint open and closed subsets.

\begin{remark}[Additional consequence for a proper target]\label{bv:cm:proper-target-finite}
For a proper target, each target fiber is compact and is discrete because each point has a target-injective neighborhood. A compact discrete space is finite. This additional conclusion is separate from the component-order theorem, whose hypotheses and proof do not require target properness.
\end{remark}
\sourcecredit{\citet{GrothCote150}. The Stacks Project, Definition~5.12.1(1), Tag~005A, quasi-compactness by finite subcovers; Grothendieck scans~70--71, archive sheets~069--070, proper local-target hypothesis in the ordered-space context.}

\subsubsection{A small source section lying in a prescribed arrow chart}
\label{bv:cm:proof:7-2}

Let \(a\) have source \(x\). Suppose a source neighborhood has a convex coordinate model \(O\) in a Euclidean orthant, with coordinate of \(x\) equal to \(p\). Set

\(H(u,t)=\kappa^{-1}((1-t)p+t \kappa(u))\).

The Hurewicz property, applied with constant initial map \(u\longmapsto a\), supplies a lift \(L(u,t)\) with \(L(u,0)=a\) and \(s L=H\). Given any open arrow neighborhood \(N\) of \(a\), continuity at \((x,0)\) gives a smaller neighborhood \(W\) of \(x\) and a number \(\epsilon>0\) with \(L(W\times [0,\epsilon]) \subset N\). Fix \(0<t_{0}<\epsilon\). The affine contraction \(h_{t_{0}}=H(-,t_{0})\) is a homeomorphism of \(W\) onto a relatively open source neighborhood \(V\); its inverse is the explicit dilation

\(\kappa(u)=p+(\kappa(v)-p)/t_{0}\).

Define

\(\sigma(v)=L(h_{t_{0}}^{-1}(v),t_{0})\).

Then \(s \sigma=\operatorname{id}_{V}\) and \(\sigma(V) \subset N\). If \(\left.b\right|_N\) is an embedding, \(b \sigma\) is injective: equal targets give equal arrows in \(N\), and applying \(s\) then gives equal source points. It is a topological embedding onto its image because \(\sigma\) has the continuous inverse \(\left.s\right|_{\sigma(V)}\) and \(\left.b\right|_N\) is an embedding. This construction does not assume a lift of a constant path is stationary and does not assume the Hurewicz property produces a smooth or PL section.

\subsubsection{Strict dimension increase for manifold components}
\label{bv:cm:proof:7-3}

Let a strict arrow go from an \(n\)-dimensional component \(C\) to an \(m\)-dimensional component \(D\). Choose \(N\) around that arrow whose target embedding has locally nowhere-dense image and shrink it so the image lies in a target manifold chart in \(D\). Section~\ref{bv:cm:proof:7-2} supplies an embedding of an open source neighborhood into that image. Every nonempty relative-open neighborhood in an \(n\)-manifold with boundary or corners contains an ordinary open \(n\)-ball, including the singleton ball for \(n=0\).

For \(n>m\), compose that ball's injection into the target chart with the coordinate inclusion \(\mathbb{R}^m \longrightarrow  \mathbb{R}^n\) as the first \(m\) coordinates. Invariance of domain~\cite[pp.~305 and 313]{CMBrouwer1911} makes its image open in \(\mathbb{R}^n\), while it is contained in a proper coordinate subspace. This is impossible. For \(n=m>0\), the target chart is an open subset of an orthant in \(\mathbb{R}^m\); invariance of domain makes the embedded ball's coordinate image open in \(\mathbb{R}^m\). It is therefore a nonempty relatively open subset of \(D\) contained in the stated nowhere-dense target image, again impossible. For \(n=m=0\), a connected zero-dimensional manifold component is a single open point, and the nonempty target image is already relatively open, producing the same contradiction. Thus every strict arrow has

\(\dim C < \dim D\).

This proves directly that every nonidentity arrow joins distinct components. It also rules out a strict component cycle, with the actual component dimensions providing the strict integer inequalities around that cycle.

\subsubsection{The PL component argument, including its dimension step}
\label{bv:cm:proof:7-4}

For the PL clause the object components need not be pure-dimensional. Let \(n=\dim C\) and \(m=\dim D\); both are finite integers. A component of a locally finite polyhedron is locally path connected and, when connected, path connected. The latter follows because its path components are open and partition it. Choose a point \(x'\) in the relative interior of a maximal-dimensional simplex of \(C\); its local star contains an open neighborhood homeomorphic to an open \(n\)-ball because no larger simplex contains that simplex. A source path from \(s(a)\) to \(x'\) lifts from the strict arrow \(a\). The target of the lifted path remains in \(D\), by connectedness of the interval, and Section~\ref{bv:cm:proof:7-1} keeps every lifted arrow strict. Let \(a'\) be its endpoint.

Choose a PL target-embedding arrow chart at \(a'\) with locally nowhere-dense target image. Shrink inside the region where that rarity statement holds. Local finiteness supplies a compact finite polyhedral neighborhood \(P\) of \(a'\) whose relative interior is an arrow neighborhood and which is contained in the chosen chart. After subdividing its finitely many simplices, the PL embedding identifies \(b(P)\) with a finite subpolyhedron of the target, and a compatible local target subdivision makes it a subcomplex. Put \(d=\dim b(P)\).

There is no \(m\)-simplex in that image subcomplex. The relative interior of such a simplex would be open in the target \(m\)-dimensional polyhedron, since a compatible subdivision has no simplex of dimension larger than \(m\); a small open star of an interior point meets only that simplex. This would contradict local nowhere density. Consequently \(d\le m-1\). In particular, no nonempty such chart exists when \(m=0\).

Apply Section~\ref{bv:cm:proof:7-2} at \(a'\), taking its prescribed arrow neighborhood to be the interior of \(P\) and its source neighborhood inside the open \(n\)-ball. It gives a continuous injection of an open \(n\)-ball into the finite polyhedron \(b(P)\). Here is a proof, using invariance of domain, that this forces \(n\le d\). For \(n>0\), restrict to a closed smaller \(n\)-ball. Its inverse images of the finitely many closed simplices of \(b(P)\) form a finite closed cover. At least one has nonempty relative interior: a finite union of closed subsets with empty interior cannot contain a nonempty open set, as follows by successively choosing a nonempty open subset disjoint from each closed set. That relative interior contains an ordinary open \(n\)-ball. The map on this smaller ball lands in one simplex of dimension at most \(d\). If \(n>d\), compose with affine simplex coordinates and pad with zeros to obtain an injection into \(\mathbb{R}^n\) whose image lies in a proper coordinate subspace, contradicting invariance of domain. For \(n=0\), a nonempty polyhedron has dimension at least zero, giving the same inequality directly. Thus

\(\dim C=n\le d\le m-1<\dim D\).

The only lifting used here was continuous; the PL hypothesis was used exactly to make the locally rare target image a polyhedron of strictly smaller dimension. This proves strict dimension increase for every strict arrow also in the stated PL setting.

\subsubsection{Reflexivity, transitivity, and antisymmetry of the component relation}
\label{bv:cm:proof:7-5}

Define \(C\le D\) precisely when some arrow has source in \(C\) and target in \(D\). Identities prove reflexivity. For transitivity take arrows \(a:x\longrightarrow y\) with \(x \in C\), \(y \in D\), and \(d:z\longrightarrow w\) with \(z \in D\), \(w \in E\). Connected manifold or locally finite PL components are path connected as above, so choose a path \(\gamma\) in \(D\) from \(z\) to \(y\). The source Hurewicz property lifts it to an arrow path \(d_{t}\) with \(d_{0}=d\) and \(s(d_{t})=\gamma(t)\). The continuous target path stays in \(E\); its endpoint \(d_{1}\) has source exactly \(y\). Therefore the actual category composite \(d_{1} \circ a\) has source in \(C\) and target in \(E\), establishing \(C\le E\).

For distinct components \(C,D\), arrows exhibiting both \(C\le D\) and \(D\le C\) must be nonidentity arrows. Sections~\ref{bv:cm:proof:7-3} and~\ref{bv:cm:proof:7-4} would give both \(\dim C<\dim D\) and \(\dim D<\dim C\), an impossibility. This proves antisymmetry. The same strict-dimension statement proves that an arrow whose endpoints lie in one component is an identity. No uniqueness of arrows or thinness has been assumed. A nonidentity arrow cannot have an inverse because the inverse would force the opposite strict dimension inequality. Thus the invertible-arrow conclusion follows from the retained hypotheses themselves.

\subsection{The overwritten source in cote~150: the typed comparison}\label{bv:cm:native-067}

The original scan~67 (authorial page 29, scan archive sheet~66)\cite[cote~150, scan~67]{GrothCote150} contains an
overwritten source display, followed by the pieces $\Sigma_{ijk}$ with
$i<j<k$.  Its overwritten letters remain undecided here.  The display on the page reads
$s_{ij}:\Sigma_{i\,\text{[overwritten]}\,k}\longrightarrow\Sigma_j$, with an overwritten letter that is not resolved here.  The exact
maps in the completed incidence diagram determine the roles of the
triple pieces without making that palaeographic choice.

For fixed $i<j<k$, put
\[
 T=\Sigma_{ijk}=\Sigma_{ik}\cap\Sigma_{jk}
   =s_{jk}^{-1}(\Sigma_{ij}),
 \qquad q=\left.s_{jk}\right|_T:T\longrightarrow\Sigma_{ij}.
\]
Write $\iota_i:T\hookrightarrow\Sigma_{ik}$ and
$\iota_j:T\hookrightarrow\Sigma_{jk}$ for the two inclusions.
The actual identities are
\[
 s_{ik}\iota_i=s_{ij}q,
 \qquad
 s_{jk}\iota_j=b_{ij}q,
 \qquad
 \begin{array}{ccc}
 T&\xrightarrow{\ \iota_j\ }&\Sigma_{jk}\\
 {\scriptstyle q}\downarrow&&\downarrow{\scriptstyle s_{jk}}\\
 \Sigma_{ij}&\xrightarrow{\ b_{ij}\ }&\Sigma_j .
 \end{array}
 \quad\text{(cartesian).}
\]
Thus the inclusion into $\Sigma_{jk}$ is the full inverse image of the
incoming face $\Sigma_{ij}$ of its base $\Sigma_j$.  At a base point
$x\in\Sigma_{ij}$, its intersection with the source fiber is the whole
fiber:
\[
 T\cap s_{jk}^{-1}(x)=s_{jk}^{-1}(x).
\]
For the other inclusion, the intermediate label $j$ contributes the
piece $T\cap s_{ik}^{-1}(x)$ to the intrinsic boundary of the
$s_{ik}$-fiber over $x\in\Sigma_i$, under the regular hypotheses proved
in Theorem~\ref{bv:cm:regular-sources}. In those hypotheses the full formula is
\[
 \partial\bigl(s_{ik}^{-1}(x)\bigr)
   =\bigcup_{i<j<k}\left(\Sigma_{ijk}\cap s_{ik}^{-1}(x)\right).
\]
The two appearances of $T$ are related by $q$, $\iota_i$, and
$\iota_j$ above; the choice of source map determines which of these
boundary roles occurs.

Here is a compact nonempty diagram checking the distinction at its
actual fibers.  Take
\[
 \Sigma_0=\{*\},\qquad \Sigma_1=[0,1],\qquad
 \Sigma_2=[0,1]^2,
\]
\[
 \Sigma_{01}=\{0,1\},\quad
 \Sigma_{12}=[0,1]\times\{0,1\},\quad
 \Sigma_{02}=\{0,1\}\times[0,1],
 \qquad s_{12}(u,v)=u,
\]
with $s_{01}$ and $s_{02}$ constant to $*$.  The four-vertex set is
\[
 T=\Sigma_{012}=\{0,1\}^2=s_{12}^{-1}(\Sigma_{01}),
 \qquad q(u,v)=u.
\]
The square and interval give the specified coordinate collars and full
boundary decompositions; their source maps are proper product
submersions.  For $s_{12}$ over the endpoint $0$ one has
\[
 s_{12}^{-1}(0)=\{(0,0),(0,1)\},\qquad
 T\cap s_{12}^{-1}(0)=s_{12}^{-1}(0),\qquad
 \partial\bigl(s_{12}^{-1}(0)\bigr)=\varnothing.
\]
Indeed this fiber is a discrete zero-dimensional manifold, with the two
singleton charts.  For $s_{02}$ one has instead
\[
 s_{02}^{-1}(*)=\{0,1\}\times[0,1],\qquad
 \partial\bigl(s_{02}^{-1}(*)\bigr)=\{0,1\}^2=T,
\]
as verified by the two interval charts.  In particular, substituting
$s_{jk}$ while retaining the original triples $\Sigma_{ijk}$ with
$i<j<k$ as intrinsic fiber-boundary pieces would give a false equality
already for this diagram.

An actual simultaneous reindexing does permit the endpoint source to be
written with subscripts $jk$.  Let $\alpha$ be the order isomorphism
from the three-symbol chain $i<j<k$ to the fresh three-symbol chain
$j<\ell<k$, defined by
\[
 \alpha(i)=j,\qquad \alpha(j)=\ell,\qquad\alpha(k)=k.
\]
Define the reindexed diagram by
\[
 \Sigma'_{\alpha(a)}=\Sigma_a,\qquad
 \Sigma'_{\alpha(a),\alpha(b)}=\Sigma_{ab},\qquad
 s'_{\alpha(a),\alpha(b)}=s_{ab},\qquad
 b'_{\alpha(a),\alpha(b)}=b_{ab}.
\]
These are identities on the underlying spaces and maps with their
labels changed together.  They send the endpoint source
$s_{ik}:\Sigma_{ik}\to\Sigma_i$ to
$s'_{jk}:\Sigma'_{jk}\to\Sigma'_j$, and send its intermediate piece
$\Sigma_{ijk}$ to $\Sigma'_{j\ell k}$.  The resulting fiber-boundary
formula is therefore
\[
 \partial\bigl((s'_{jk})^{-1}(x)\bigr)
   =\bigcup_{j<\ell<k}
       \left(\Sigma'_{j\ell k}\cap(s'_{jk})^{-1}(x)\right).
\]
Equivalently, the order isomorphism $(i,j,k)\mapsto(a,c,b)$, with
$a<c<b$, gives the publication notation $s_{ab}$ and intermediate
pieces $\Sigma_{acb}$.

The simultaneous reindexing retains all spaces and maps through the
identity comparisons just displayed. The interval-square calculation
concerns changing the source while retaining the original triple indices.
It does not apply to the simultaneous reindexing. The overwritten original
letters remain unselected; the geometric claims are stated at the
explicitly typed source maps.

\subsection{The open cone and its prescribed cut}
\begin{theorem}[The cone chart and the radial cut]
\label{bv:cm:cone-cut}
Let \(H\) be the Poincare homology sphere used in
Theorem~\ref{bv:cm:suspension-factor}, and put \(F=\Sigma H\).
The open cone \(C_\infty F=(F\times[0,\infty))/(F\times\{0\})\)
is homeomorphic to \(\mathbb R^5\). Its vertex complement is a
topological \(5\)-manifold. Its prescribed radial cut is
\(F\times[0,\infty)\), with collapse \(\beta(z,r)=[z,r]\) and
product collar of \(F\times\{0\}\); this cut is not a manifold with boundary.
\end{theorem}
\sourcecredit{\citet{CMCannon1978}, \citet{GrothCote150}. Cannon Theorem~1.5 p.~833 and Corollary~3.6 p.~838; cote~150 scans~51, 063, 067; for the cone, complete source C3.04 and explicit suspension-coordinate maps.}

\begin{proof}
\label{bv:cm:cone-cut:proof}
Write \(a_-,a_+\) for the vertices of \(\Sigma F\).
Use the specified double-suspension homeomorphism
\(h:\Sigma F\to S^5\) of Theorem~\ref{bv:cm:suspension-factor}.
The map
\[
 J_c:C_\infty F\longrightarrow\Sigma F\setminus\{a_+\},
 \qquad J_c([z,r])=\left[z,\frac{r-1}{r+1}\right]
\]
has inverse \([z,t]\mapsto[z,(1+t)/(1-t)]\).
On positive radii these are inverse product coordinate changes.
At the vertex they are continuous as quotient maps: compactness of
\(F\) implies that every neighborhood of a collapsed slice contains
a uniform product neighborhood \(F\times[0,\epsilon)\), respectively
\(F\times[-1,-1+\epsilon)\). Indeed finitely many product neighborhoods
cover the compact slice. The two displayed scalar functions carry
such intervals into one another. This proves both inverse continuities
on the entire quotient.

Put \(p=h(a_+)\) and let \(e_6\) be the north pole. For \(p=e_6\)
put \(O=I\); otherwise put \(v=p-e_6\) and
\[
 O=I-\frac{2vv^{\mathsf T}}{\|v\|^2}.
\]
The rank-one projection \(vv^{\mathsf T}/\|v\|^2\) is symmetric
and idempotent, so \(O^{\mathsf T}O=I\) and \(O^2=I\).
Since \(v^{\mathsf T}p=1-p_6\) and \(\|v\|^2=2(1-p_6)\),
one has \(Op=e_6\).
Stereographic projection and its inverse are
\[
 \pi(x,u)=\frac{x}{1-u},\qquad
 \pi^{-1}(y)=\left(\frac{2y}{1+\|y\|^2},
                  \frac{\|y\|^2-1}{1+\|y\|^2}\right).
\]
Their direct substitution gives the identity in both orders.
Consequently
\[
 \Phi=\pi OhJ_c:C_\infty F\longrightarrow\mathbb R^5,\qquad
 \Phi^{-1}=J_c^{-1}h^{-1}O^{-1}\pi^{-1}
\]
are continuous inverses. Their restrictions identify the vertex
complements. Equivalently, on that complement the map
\((z,r)\mapsto(z,\log r)\), followed by the arctangent suspension
chart from Theorem~\ref{bv:cm:suspension-factor}, identifies it with
\(S^5\setminus\{h(a_-),h(a_+)\}\).

The cut and collapse are the specified product and the literal quotient
map \(\beta\). Its collar is \(((z,0),t)\mapsto(z,t)\).
The proof of Theorem~\ref{bv:cm:nonmanifold-faces} applies to an endpoint
germ of \(F\times[0,1]\). For every \(\epsilon>0\), the actual
comparison \((z,r)\mapsto(z,r/\epsilon)\), with inverse
\((z,t)\mapsto(z,\epsilon t)\), identifies \(F\times[0,\epsilon)\)
with \(F\times[0,1)\). It preserves the zero slice. Thus the same
local-homology boundary detection and the nonmanifold boundary
\(F\times\{0\}\) obstruct a manifold-with-boundary chart at its suspension
vertex. This proves the claimed property of the prescribed cut.
\end{proof}

The comparison with the retained boundary data also uses
retained-collar induction in Proposition~\ref{prop:bvgh-retained-collars},
the Boolean branches in Lemma~\ref{lem:bvgh-boolean-branches},
the corner criterion in Proposition~\ref{prop:bvgh-corner-criterion},
the regular products in Corollary~\ref{cor:bvgh-regular-products},
and the resolution dictionary in Proposition~\ref{prop:pc-resolution-dictionary}.
Their coordinate maps retain the specified boundaries and all branches.
The theorem above supplies the named TOP cone example at its actual
collapse and product collar.

\subsubsection{Comparison of the two suspension coordinates}
\label{bv:cm:cone:coordinate-comparison}
Use the common underlying suspension \(\Sigma F\), with vertices
\(a_-,a_+\). The two cone maps are
\[
 A([z,r])=[z,(1-r)/(1+r)],\qquad
 J_c([z,r])=[z,(r-1)/(r+1)].
\]
The suspension involution
\[
 \rho([z,t])=[z,-t],\qquad \rho^{-1}=\rho
\]
descends from the continuous product involution, including the collapsed
ends, and gives
\begin{equation}\label{bv:cm:cone:reflection}
 A=\rho J_c.
\end{equation}
The inverse radii of \(A\) and \(J_c\) are respectively
\((1-t)/(1+t)\) and \((1+t)/(1-t)\). Thus both maps have the
displayed inverse on their respective punctured suspensions.

Let \(h_A,h_R:\Sigma F\to S^5\) be two chosen double-suspension
homeomorphisms. Put \(p_A=h_A(a_-)\), \(q_A=h_A(a_+)\), and let
\(N\) be the north pole. Define \(R=I\) for \(p_A=N\); otherwise,
with \(v=p_A-N\), define
\[
 R=I-2vv^{\mathsf T}/\|v\|^2.
\]
The orthogonality and inverse calculation in the preceding proof gives
\(R^{-1}=R\) and \(Rp_A=N\). Let \(O\) be the corresponding map
for \(h_R(a_+)\). Use the displayed stereographic homeomorphism
for both \(\sigma\) and \(\pi\), put \(c_A=\sigma Rq_A\), and define
\(T_c(x)=x+c\). The two Euclidean cone charts are
\[
 \Phi=T_{-c_A}\sigma Rh_AA,\qquad K=\pi Oh_RJ_c.
\]
The first takes the cone vertex to zero. Their exact change of coordinates
and its inverse are
\begin{align}
 G&=T_{-c_A}\sigma Rh_A\rho h_R^{-1}O^{-1}\pi^{-1},
 \label{bv:cm:cone:coordinate-change}\\
 G^{-1}&=\pi Oh_R\rho h_A^{-1}R^{-1}\sigma^{-1}T_{c_A}.
 \label{bv:cm:cone:inverse-coordinate-change}
\end{align}
The excluded point \(h_R(a_+)\) is carried successively to \(a_+\),
\(a_-\), \(h_A(a_-)\), and the north pole. These formulas are therefore
defined on all of \(\mathbb R^5\). Consecutive inverse factors and
\(\rho^2=\mathrm{id}\) give the identity in both orders, and
Equation~\eqref{bv:cm:cone:reflection} gives
\[
 \Phi=GK.
\]
Put \(o=[z,0]\), which is independent of \(z\), and set \(c_R=K(o)\).
Translating the second chart to \(T_{-c_R}K\) changes the comparison to
\(GT_{c_R}\), with inverse \(T_{-c_R}G^{-1}\), by direct cancellation
of the two translations.

Both cuts have the same map \(\beta(z,r)=[z,r]\), whence
\[
 G(K\beta)=\Phi\beta.
\]
The comparison on \(F\times[0,\infty)\), on its zero slice, and on
its product collar is the identity. In particular the two nonmanifold
boundary points correspond pointwise.

\subsection{The consequence matrix and the original alternatives}
Raw fibrancy in this comparison means a proper Hurewicz source.
The positive PL conclusions use locally trivial PL source bundles;
the positive smooth conclusions use the proper submersions and
horizontal product conditions in Theorem~\ref{bv:cm:regular-sources}.
The source spaces, collars and exact comparison maps in each cited
proof supply the entries of the following table.
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.25\textwidth}p{.225\textwidth}p{.225\textwidth}p{.225\textwidth}}
Claim & TOP & PL & Smooth\\\hline\endhead
/051(d): manifold incoming faces from ambient manifold objects
& Example in Theorem~\ref{bv:cm:nonmanifold-faces}
& Theorem~\ref{bv:cm:regular-sources}
& Theorem~\ref{bv:cm:regular-sources}\\
/051(e), /063: manifold fibers and their boundaries under raw fibrancy
& Theorem~\ref{bv:cm:nonmanifold-fibres}
& Theorems~\ref{bv:sf:singular-maps}, \ref{bv:sf:deployment}
& Theorems~\ref{bv:sf:singular-maps}, \ref{bv:sf:deployment}\\
Same assertion with regular PL or smooth source
& The TOP bundle in Theorem~\ref{bv:cm:nonmanifold-fibres}
& Theorem~\ref{bv:cm:regular-sources}
& Theorem~\ref{bv:cm:regular-sources}\\
/062: source product collars from bare order and target-face axioms
& Theorem~\ref{bv:cm:source-collars}
& Theorem~\ref{bv:cm:source-collars}
& Theorem~\ref{bv:cm:source-collars}\\
/062: full face-diagram product trivializations
& Actual product collars in Theorem~\ref{bv:cm:source-collars}
& The same stated product construction
& The same stated product construction\\
/067: manifold faces and their boundaries from object manifoldness
& Theorem~\ref{bv:cm:nonmanifold-faces}
& Theorem~\ref{bv:cm:regular-sources}
& Theorem~\ref{bv:cm:regular-sources}\\
/070--071: ordered spaces with open path-connected components
& Theorem~\ref{thm:oc-component-order}
& Theorem~\ref{thm:oc-component-order}
& Theorem~\ref{thm:oc-component-order}\\
Arbitrary open finite-dimensional connected components
& Example~\ref{ex:oc-connected-collapse}
& Locally finite PL components are locally path connected
& Manifold components are locally path connected\\
\end{longtable}\endgroup
The exact horizontal and vertical boundary formulas, including every
retained intersection and empty fibers, are proved in
Theorem~\ref{bv:cm:regular-sources}. A horizontal piece is a full
base-face preimage; its intersection with a fiber over that face is
the whole fiber. Intermediate labels give the intrinsic fiber boundary.
The typed maps and simultaneous index change in the preceding original
comparison identify these roles; its interval-square test concerns
changing the source while retaining the old triple indices.

For the ordered-space addendum, Proposition~\ref{prop:oc-piece-injective}
gives the actual component-piece injection. Retain the closedness of
\(b\) required by Theorem~\ref{thm:oc-closed-embedding-criterion}.
For clopen components, \(A_{CD}=R\cap(C\times D)\) is closed in
\(E_D=b^{-1}(D)\); the restriction \(b_D:E_D\to D\) is closed,
since \(b_D(F_0\cap E_D)=b(F_0)\cap D\) for closed \(F_0\subset R\).
Its injective restriction to \(A_{CD}\) is therefore a closed embedding.
Images from incomparable incoming components are disjoint: a common
target would give two predecessors in its totally ordered lower interval,
making their components comparable. Theorem~\ref{bv:cm:categorical-components}
supplies the separate general-category argument and its strict
dimension increase at the actual source and target maps.

The overwritten original letters in /063 and /067 remain unselected.
For the literal self-transverse-target reading in /063, a nonempty
local collar \(c:U\times[0,\epsilon)\to D\) of all of a target chart
would satisfy \(c(x,0)=x\). For \(x\in U\), continuity puts
\(y=c(x,t)\) in \(U\) for some sufficiently small \(t>0\).
Then \(c(y,0)=y=c(x,t)\) contradicts injectivity. This reading forces
the strict arrow charts to be empty; the full incoming-boundary
condition then makes the object boundary empty as well.
The source reading used in the other assertions is typed by the actual
cartesian square and completed incidence formulas.

The /051(d) readings of deducing or separately requiring manifold
flag spaces also remain explicit. The first is tested by
Theorem~\ref{bv:cm:nonmanifold-faces}. For the additional flag-manifold
reading, the arrow spaces in Theorem~\ref{bv:cm:nonmanifold-fibres}
and Corollary~\ref{bv:sf:deployment} are themselves manifolds, so
their displayed nonmanifold fibers still test the stronger mixed claim.

\space
\section{Corrections to the neighborhood and path-space inputs}
\label{bv:tameness:corrections}

The component-union example is due to Hughes. The literal formula test and
the metric replacement were worked out after reading that source.

\subsection{The closed component union}
\begin{example}[Hughes's component-union obstruction]
\label{ex:bv:quinn-components}
There is a compact metric homotopically stratified space with two strata
and the full frontier condition, and a closed union \(K\) of components
of those strata, such that no neighborhood of \(K\) has a deformation
onto \(K\) relative to \(K\).
\end{example}
\sourcecredit{\citet{BVHughesStratified1999}. Hughes author pp.~3--5, 9, 16--19, 29--31; published pp.~367--369; Quinn p.~469.}

\begin{proof}
Put \(D=\{0\}\cup\{1/n:n\geq1\}\) and
\(X=(D\times[0,1])/(D\times\{0\})\), with cone vertex \(v\).
The map \(\iota([y,r])=(ry,r)\) is a continuous bijection onto a
subspace of \(\mathbb R^2\): its second coordinate determines \(r\),
and for \(r>0\) the first determines \(y\); at \(r=0\) there is one
quotient point. Compactness of its domain and the Hausdorff property
of its range make it a homeomorphism. It supplies the stated compact metric.

Use the strata \(S_0=\{v\}\) and
\(S_1=X\setminus\{v\}\cong D\times(0,1]\).
They are locally closed and \(\overline{S_1}=X\), so the closed
filtration and full frontier condition hold.
The map \(R([y,r],t)=[y,(1-t)r]\) is scalar multiplication under
\(\iota\); it is continuous, fixes \(v\), and keeps \(S_1\) in
itself for \(t<1\), ending at \(v\). This verifies pair tameness.
The map \(\operatorname{holink}(X,S_0)\to S_0\) has the full
homotopy lifting property: the base has one point, and every initial
lift extends constantly in the homotopy parameter.

Every connected subset of \(D\) is a singleton, because a connected
real subset with two distinct points contains an interval whereas
\(D\) contains no nontrivial interval. Projection to \(D\) therefore
shows that the components of \(S_1\) are exactly its individual rays.
The set
\[
 K=\{v\}\cup\{[0,r]:0<r\leq1\}
\]
is the closed vertical segment under \(\iota\), and is a union of
components of the two strata.

Fix \(r_0\in(0,1]\), and set \(x_0=[0,r_0]\),
\(x_n=[1/n,r_0]\). Then \(x_n\to x_0\), so every neighborhood
of \(K\) contains all sufficiently large \(x_n\).
Every path from \(x_n\) to \(K\) must visit \(v\): a path avoiding
\(v\) has continuous projection to \(D\), necessarily constant.
For a deformation \(h\) relative to \(K\), select visit times
\(t_n\) with \(h(x_n,t_n)=v\). A subsequence converges to
\(t\in[0,1]\), and continuity gives \(h(x_0,t)=v\).
The relative condition gives \(h(x_0,t)=x_0\ne v\), a contradiction.

For a nearly stratum-preserving deformation one also has a direct
endpoint test: the path from \(x_n\) stays on its ray before the
last time, so its only possible endpoint in \(K\) is \(v\).
Thus the endpoint map would send every \(x_n\) to \(v\) while fixing
\(x_0\), and would be discontinuous.
\end{proof}
This is the counterexample in Hughes, \S10
\cite[author pp.~29--31]{BVHughesStratified1999}. The whole-stratum
theorem there is Theorem~6.3, with his full frontier condition.
The displayed lower-incidence hypothesis in
\eqref{bv:c4:frontier} is retained literally in the present work.

\subsection{The literal path formula}
\begin{example}[Failure of the displayed Limbo formula]
\label{ex:bv:limbo-formula}
Write $I=[0,1]$ and $q(\omega)=\omega(0)$.  The exact premises are:
$X$ is a space, $Z$ is metric, $A\subset Z$ is closed;
$f:Z\to X^I$ and $h:Z\times I\to X$ are continuous with
$qf=h(-,0)$; each $f(a)$ for $a\in A$ is constant; and
\[
 \widetilde h:(Z\setminus A)\times[0,1)\longrightarrow X^I
\]
is continuous, satisfies $q\widetilde h=h$ on its domain, and
$\widetilde h(z,0)=f(z)$.
The statement asks for a continuous $u:(Z\setminus A)\times I\to I$
with $u(z,0)=1$ and $u^{-1}(0)=(Z\setminus A)\times\{1\}$,
and prescribes
\[
 \widehat h(z,s)(t)=
 \begin{cases}
 \widetilde h(z,s(1-t))(s u(z,1-t)+(1-s)t),&z\notin A,\ t>0,\\
 h(z,s(1-t)),&z\in A\text{ or }t=0.
 \end{cases}
\]
It asserts continuity into the compact-open path space.

There are data satisfying every premise for which the displayed formula is discontinuous for every allowed $u$.
\end{example}
\sourcecredit{\citet{BVHughesStratified1999}. Hughes author pp.~3--5, 9, 16--19, 29--31; published pp.~367--369; Quinn p.~469.}

\begin{proof}
Take $X=\mathbb R$, $Z=I$, $A=\{0\}$, $f(z)(t)=0$,
$h(z,s)=0$, and
\[
 \widetilde h(z,s)(t)=st/z\qquad(z>0,\ s<1).
\]
The first maps are constant, so all initial and constant-path
requirements hold.  The partial lift is continuous into the
uniform path metric, since near $z_0>0$ its uniform distance to
$\widetilde h(z_0,s_0)$ is $|s/z-s_0/z_0|$.
Its evaluation at zero is zero and its value at $s=0$ is $f(z)$.
Thus every premise is met, with metric target as well.

For every function $u$ taking values in $I$, even without
continuity or the additional endpoint constraints, substitution gives
\[
 \widehat h(z,1/2)(1/2)
 =\widetilde h(z,1/4)\bigl(u(z,1/2)/2+1/4\bigr)
 =\frac{u(z,1/2)}{8z}+\frac1{16z}
 \geq\frac1{16z}.
\]
At $z=0$ the prescribed second branch is zero.  Along $z_n=1/n$
the displayed values diverge.  Evaluation at path time $1/2$ is
continuous on $X^I$, so the prescribed $\widehat h$ is not continuous
for any permissible $u$.

The same obstruction has compact target: take $X=I$ and replace
the partial lift by $\min\{1,st/z\}$.  Its continuity, initial
identity, and evaluation identity follow in exactly the same way.
At $s=t=1/2$ the prescribed value is $1$ for $0<z\leq1/16$, whereas
the branch at $z=0$ is zero.  The failure therefore persists in a
compact metric target.  Giving $X$ its single-stratum partition
also meets the stratum-preserving premises of Addendum 8.2.

The proof's separate selection requirement is already impossible:
it asks for positive $N$ such that
\[
 \operatorname{diam}\widetilde h(z,t)([0,N(z,t)])
 <2\operatorname{diam}f(z)([0,t]),\qquad N(z,0)=1.
\]
At $t=0$ the right side is zero and the left side is nonnegative.
For the example above the right side is zero at every $t$.
Changing only this inequality cannot repair the output formula,
because the displayed substitution is independent of the selection.

For these data a full continuous lift nevertheless exists, namely
$\overline h(z,s)(t)=0$.  This example therefore disproves the
specified formula, and does not disprove the whole-stratum tameness
theorem.  That theorem must use a replacement construction; the
separate \texttt{LIMBO\_METRIC\_REPAIR.tex} supplies one in the metric
category, with all endpoints and continuity estimates proved.

There is a second literal target issue in Lemma 8.3 (author p.~19).
Its target adds only constant paths $L'$, but its displayed branch
over $A=f^{-1}(L')$ is $t\mapsto F(z,s(1-t))$, generally nonconstant.
For $X=L=\mathbb R$, $K=\varnothing$, a one-point parameter space,
$f=0$, and $F(s)=s$, all premises hold and $q':L'\to L$ is a
homeomorphism.  The printed output $t\mapsto s(1-t)$ is outside
$L'$ when $s>0$.  The full-time variant in the metric repair gives
the required constant-path branch instead.

\end{proof}

\subsection{Metric path extensions}
\begin{lemma}[Metric Limbo repair]
\label{lem:bv:metric-limbo}
Write $I=[0,1]$.  Give every path space the compact-open topology.
Let $X$ and $Z$ be metric spaces, let $A\subset Z$ be closed, and let
\[
 f:Z\longrightarrow X^I,\qquad h:Z\times I\longrightarrow X
\]
be continuous maps satisfying $f(z)(0)=h(z,0)$.  Suppose that $f(a)$ is
constant for every $a\in A$, and that a continuous map
\[
 P:(Z\setminus A)\times[0,1)\longrightarrow X^I
\]
has $P(z,r)(0)=h(z,r)$ and $P(z,0)=f(z)$.
We construct a continuous $H:Z\times I\longrightarrow X^I$ satisfying
\[
 \begin{gathered} H(z,0)=f(z),\quad H(z,s)(0)=h(z,s),\\
 H(z,s)(1)=f(z)(1),\quad
 H(a,s)(t)=h(a,s(1-t)).\end{gathered}            \tag{R1}
\]
\end{lemma}
\sourcecredit{\citet{BVHughesStratified1999}. Hughes author pp.~3--5, 9, 16--19, 29--31; published pp.~367--369; Quinn p.~469.}

\begin{proof}
\par\medskip\noindent\textit{A relative choice of a small positive parameter.}\enspace

Replace the metric on $X$ by the bounded compatible metric
$d=\min\{1,d_X\}$. The identity in both directions is a homeomorphism because the two balls of every radius strictly between zero and one coincide. Their induced compact-open path topologies therefore coincide. Define
\[
 D(z)=\operatorname{diam}_d f(z)(I),\qquad
 \delta(z)=\min\{1,d_Z(z,A)\}.
\]
When $A=\varnothing$, put $\delta=1$.  The function $D$ is continuous:
for the uniform path metric $d_\infty$ one has
$|\operatorname{diam}\alpha-\operatorname{diam}\beta|
\leq 2d_\infty(\alpha,\beta)$.  In particular $D(a)=0$ for $a\in A$.
On the metric space $B=(Z\setminus A)\times[0,1)$ put
\[
 \epsilon(z,r)=(1-r)(\delta(z)+2D(z))>0
\]
and
\[
 \Phi((z,r),v)=
 \max_{0\leq w\leq (1-r)v}d(P(z,r)(w),h(z,r)),\qquad 0\leq v\leq1.
                                                               \tag{R2}
\]
The function $\Phi$ is continuous.  One way to see this is to rewrite
the maximum as the maximum, over $u\in I$, of
$d(P(z,r)((1-r)vu),h(z,r))$; joint continuity and compactness of $I$
give continuity of the maximum.  It is nondecreasing in $v$, and
$\Phi(b,0)=0$.

For $n\geq0$ let
\[
 O_n=\{b\in B:\Phi(b,2^{-n})<\epsilon(b)\}.
\]
These open sets cover $B$.  Choose a locally finite partition of unity
$(\alpha_j)$ subordinate to an open refinement of this cover, with
an index $n(j)$ such that $\{\alpha_j>0\}\subset O_{n(j)}$.  Set
\[
 a(b)=\sum_j\alpha_j(b)2^{-n(j)}.
\]
Then $0<a\leq1$ and $\Phi(b,a(b))<\epsilon(b)$.  Indeed, at each point
only finitely many summands are nonzero; $a(b)$ is no greater than the
largest of their admissible parameters, and the set of admissible
parameters is an initial interval.

Let $C=(Z\setminus A)\times\{0\}$ and
$V=\{b:\Phi(b,1)<\epsilon(b)\}$.  The set $V$ is open and contains
the closed set $C$, since
\[
 \Phi((z,0),1)\leq D(z)<\delta(z)+2D(z)=\epsilon(z,0).
\]
Choose a continuous $\lambda:B\to I$ equal to $1$ on $C$ and $0$
on $B\setminus V$, using normality of the metric space $B$.  Put
\[
 \nu=\lambda+(1-\lambda)a,\qquad
 \mu(z,r)=(1-r)\nu(z,r).                         \tag{R3}
\]
At a point where $\lambda>0$, the parameter $1$ is admissible and so
is $\nu\leq1$; where $\lambda=0$, the parameter $\nu=a$ is admissible.
Consequently
\[
 \begin{gathered}
 0<\mu(z,r)\leq1-r\quad(r<1),\qquad \mu(z,0)=1,\\
 \max_{0\leq w\leq\mu(z,r)}
 d(P(z,r)(w),h(z,r))<\epsilon(z,r).              \tag{R4}
 \end{gathered}
\]
Extend $\mu$ to $(Z\setminus A)\times I$ by $\mu(z,1)=0$.
The inequality $0\leq\mu\leq1-r$ proves continuity at $r=1$.

\par\medskip\noindent\textit{The replacement formula and its continuity.}\enspace

For $r=s(1-t)$ set
\[
 H(z,s)(t)=
 \begin{cases}
 P(z,r)\bigl(t\mu(z,r)\bigr),&z\notin A,\ t>0,\\
 h(z,r),&z\in A\text{ or }t=0.
 \end{cases}                                                   \tag{R5}
\]
The first branch uses $r<1$, because $t>0$.  Its path parameter
$t\mu(z,r)$ is strictly positive and at most $1$.
For this branch (R4) gives the quantitative estimate
\[
 d(H(z,s)(t),h(z,s(1-t)))
 < (1-s(1-t))(\delta(z)+2D(z)).                 \tag{R6}
\]

We verify joint continuity of the adjoint on $Z\times I\times I$.
It is immediate away from $A$ and $t=0$.
At a point with $z=a\in A$, the error in (R6) tends to zero as
$z\to a$, uniformly in $s,t$, because $\delta(z)+2D(z)\to0$.
The second branch is continuous, so this proves continuity at every
point over $A$.

Consider a point $(z_0,s_0,0)$ with $z_0\notin A$ and $s_0<1$.
Near it, $(z,r)$ remains in the domain of $P$, and
$0\leq t\mu(z,r)\leq t\to0$.  Continuity of evaluation therefore
gives convergence to $P(z_0,s_0)(0)=h(z_0,s_0)$.
At $(z_0,1,0)$ with $z_0\notin A$, one has $r=s(1-t)\to1$ and
the right side of (R6) is bounded by $3(1-r)$; hence it tends to zero.
Continuity of $h$ again gives the required limit.
This covers all points.  Since $I$ is compact, continuity of the
adjoint implies continuity of $H$ into the compact-open path space.

At $s=0$, one has $r=0$, $\mu(z,0)=1$, and $P(z,0)=f(z)$, so the
first branch is $f(z)(t)$.  On $A$, the constant-path hypothesis
gives the same identity.  The identity at $t=0$ is part of the
definition.  At $t=1$, one again has $r=0$ and the first branch is
$f(z)(1)$; on $A$ it is $h(a,0)=f(a)(1)$.  Thus (R1) holds.

\par\medskip\noindent\textit{Stratum preservation, with no frontier hypothesis.}\enspace

Suppose $X$ is partitioned into strata, $f(z)$ has its positive-time
image in one stratum $S_{i(z)}$, and $P(z,r)$ has its positive-time
image in the same stratum $S_{i(z)}$ for every $r<1$.  Suppose also
that $s\mapsto h(a,s)$ stays in $S_{i(a)}$ for $a\in A$.
For $z\notin A$ and $t>0$, (R5) evaluates $P(z,r)$ at a strictly
positive parameter.  For $a\in A$, it evaluates $h(a,-)$.
Consequently
\[
 H(z,s)(t)\in S_{i(z)}\quad\text{for all }s\in I,\ t>0.
\]
This verifies the stratum conclusion of Hughes's Addendum 8.2 for
the replacement formula directly.  It uses no closure incidence
assumption.

\end{proof}
\begin{lemma}[Extension through constant paths]
\label{lem:bv:constant-path-extension}
Retain $X,Z,A,f,h$ from Lemma~\ref{lem:bv:metric-limbo}. Let $P$ be continuous on $(Z\setminus A)\times I$, with $P(z,0)=f(z)$ and $P(z,s)(0)=h(z,s)$. There is a continuous $G:Z\times I\to X^I$ satisfying $G(z,0)=f(z)$ and $G(z,s)(0)=h(z,s)$, with $G(a,s)$ the constant path at $h(a,s)$ for every $a\in A$. Off $A$, its positive-time values are obtained from $P(z,s)$ by a positive linear parameter change.
\end{lemma}
\sourcecredit{\citet{BVHughesStratified1999}. Hughes author pp.~3--5, 9, 16--19, 29--31; published pp.~367--369; Quinn p.~469.}

\begin{proof}
Repeat the selection above on
$B'=(Z\setminus A)\times I$, using
\[
 \epsilon'(z,s)=\delta(z)+2D(z),\qquad
 \Phi'((z,s),v)=\max_{0\leq w\leq v}
 d(P(z,s)(w),h(z,s)).
\]
The same relative construction gives a continuous
$\mu':B'\to(0,1]$ with $\mu'(z,0)=1$ and $\Phi'(b,\mu'(b))<\epsilon'(b)$.
Then
\[
 G(z,s)(t)=
 \begin{cases}
 P(z,s)(t\mu'(z,s)),&z\notin A,\\
 h(z,s),&z\in A
 \end{cases}                                                    \tag{R7}
\]
is continuous, satisfies $G(z,0)=f(z)$ and $G(z,s)(0)=h(z,s)$,
and is a constant path when $z\in A$.
Continuity over $A$ follows from the estimate
$d(G(z,s)(t),h(z,s))<\delta(z)+2D(z)$; elsewhere it is immediate.
Positive path parameters are preserved: $t\mu'(z,s)>0$ for $z\notin A$ and $t>0$. On $A$ the path is literally constant at $h(a,s)$.
\end{proof}
\space
\section{Closed unions of whole strata}
\label{bv:c4:whole-strata:section}

\begin{theorem}[Tameness and holink fibrations for whole strata]
\label{bv:c4:whole-strata}
Let $X$ be a metric space with a finite filtration by closed skeleta
$\varnothing=X^{-1}\subset X^0\subset\cdots\subset X^{n-1}=X$,
and nonempty original strata $S_i=X^i\setminus X^{i-1}$.
For every $i<j$, suppose $S_i$ is forward tame in $S_i\cup S_j$
and the ordinary holink evaluation
$\operatorname{holink}(S_i\cup S_j,S_i)\to S_i$ is a Hurewicz
fibration.  Then every closed union $Y$ of whole original strata
has an open neighborhood $V$ and a deformation $H:V\times I\to X$
which starts at inclusion, fixes $Y$ pointwise, ends in $Y$,
and satisfies $H(x,t)\in S_i$ for $x\in V\cap S_i$ and $t<1$.
Moreover $\operatorname{holink}(X,Y)\to Y$ is a stratified system
of Hurewicz fibrations for the induced closed filtration, with
genuine strong $q$-NDR data over its closed skeleta.
The same conclusion holds for a finite poset indexing with closed
lower unions and the stated pair hypotheses for comparable labels,
through the explicit linear-extension construction.
\end{theorem}
\sourcecredit{\citet{Quinn}, \citet{BVHughesStratified1999}, \citet{BVMaySigurdssonAuthor}. Quinn Definition 2.1 p.~451; Proposition 2.9(3) p.~460 and proof pp.~461--463; Definition 3.1 p.~469; Lemma 3.3 pp.~469--471 (corrected relative parameters p.~470). Hughes Lemma 5.2 author pp.~6--7. May-Sigurdsson 239-page author manuscript: Definition 1.1.1 and Proposition 1.1.2 pp.~8--10, Lemma 5.2.4 and Definition 5.2.5 pp.~64--65, Lemma 8.1.3 p.~103, Proposition 8.2.1(ii) pp.~104--105. Clapp Proposition~1.3 is the attribution in May--Sigurdsson Proposition~8.2.1(ii), author pp.~104--105; the manuscript bibliography identifies the original on author p.~231.}

The proof uses the pair conditions of
\cite[Definition~3.1, p.~469]{Quinn} and gives the reordering maps,
relative lifts, support conditions, and passage from metric parameter
spaces to Hurewicz lifting for arbitrary spaces. Its metric path
completion is Lemma~\ref{lem:bv:metric-limbo}; the full-time
constant-path variant is Lemma~\ref{lem:bv:constant-path-extension}.
The tests of the printed auxiliary formulas are in
Example~\ref{ex:bv:limbo-formula}.

The single-stratum step is the explicit neighborhood construction in
Section~\ref{bv:c4:whole-strata:III}. The comparison with
\cite[Proposition~2.9(3), p.~460; proof pp.~461--463]{Quinn}
keeps its base motion explicit. Section~\ref{bv:c4:whole-strata:V}
gives the maps between the two cylinder topologies, and
Section~\ref{bv:c4:whole-strata:VII} gives the relative parameter
correction used in the approximate-lifting input.

\subsection{The finite-filtration construction and induction}
\label{bv:c4:whole-strata:II}
\label{bv:c4:whole-strata:proof}

\subsubsection{Setting and the simultaneous induction}
\label{bv:c4:whole-strata:II.1}
Let $X$ be metric with a finite closed filtration
\begin{equation}
 \varnothing=X^{-1}\subset X^0\subset\cdots\subset X^{n-1}=X,
 \qquad S_i=X^i\setminus X^{i-1}\ne\varnothing.                 \label{bv:c4:whole-strata:eq:W1}
\end{equation}
For $i<j$, assume that $S_i$ is forward tame in $S_i\cup S_j$,
and that $\operatorname{holink}(S_i\cup S_j,S_i)\to S_i$ is a
Hurewicz fibration.  When there is no incidence, these conditions
hold by the identity on the clopen lower stratum and the empty
holink.  An all-or-nothing closure incidence condition is not
part of the setting.

The ordered induction has three assertions at each number $n$.
First, $T_n$ says that every closed union $Y$ of whole original
strata has an open neighborhood $V$ and a deformation
$H:V\times I\to X$ with $H_0$ the inclusion, $H(y,t)=y$ on
$Y\times I$, $H_1(V)\subset Y$, and
$H(x,t)\in S_i$ for $x\in V\cap S_i$ and $t<1$.
Second, $F_n$ says that for a single stratum $B$ closed in $X$,
$\operatorname{holink}(X,B)\to B$ is a Hurewicz fibration.
Third, $Q_n$ says that for every closed whole union $K$,
$q:\operatorname{holink}(X,K)\to K$ is a stratified system of
fibrations: it is Hurewicz over each original stratum of $K$,
and each closed skeleton $J$ is a $q$-NDR subset.  The latter
includes a strong deformation upstairs which fixes every path
in $q^{-1}(J)$ pointwise.

At a fixed $n$, the order is $T_n$, then $F_n$, then $Q_n$.
All other invocations are at strictly smaller numbers of
nonempty original strata.  The resulting statement is whole-stratum nearly stratum-preserving
forward tameness and the ordinary-holink system property in the
metric finite closed-skeleton setting.  The proof below supplies
the complete induction, including its single-stratum lifting step.

For a finite poset with closed lower unions, choose a linear
extension.  Each initial segment is a lower set, hence closed;
its differences are the given original strata.  For two initially
incomparable labels $a,b$, the closed lower unions indexed by
$\mathord\downarrow a$ and $\mathord\downarrow b$ contain
$S_a$ and $S_b$ respectively and exclude the other stratum.  Hence
$S_b\cap\overline{S_a}=S_a\cap\overline{S_b}=\varnothing$.
Both strata are clopen in their two-stratum union.  Whichever is
placed first has the identity taming on itself and an empty holink;
the latter is a Hurewicz fibration because an initial lift to its
empty total space forces the lifting domain to be empty.
Thus every newly ordered pair satisfies the required pair axioms.
The comparable pairs retain their given hypotheses, and the
underlying map is the identity on $X$.

\subsubsection{Closed-whole reordering and retained spaces}
\label{bv:c4:whole-strata:II.2}
Let $J$ be a closed union of whole strata.  List its strata first
in their old order and the remaining strata next in their old
order.  Initial unions are $J\cap X^i$ in the first block and
$J\cup X^i$ in the second, so they are closed.

An inverted pair has $S_i\not\subset J$, $S_j\subset J$, and
$i<j$ originally.  Closedness of $J$ gives
$S_i\cap\overline{S_j}=\varnothing$; closedness of $X^i$ gives
$S_j\cap\overline{S_i}=\varnothing$.  Thus both members are
clopen in their two-stratum union.  The newly lower member has
the identity taming on itself and an empty holink.  No continuous
path can start in one clopen part and immediately lie in the
other.  The empty map is a Hurewicz fibration, because any
lifting problem supplied with an initial lift has empty domain.
All other pairs retain their original hypotheses.  This verifies
the new filtration through the actual identity map of $X$.

Any union $L$ of whole strata inherits the closed filtration
$L\cap X^i$.  Each retained pair is exactly the original
$S_i\cup S_j$, with the same topology and maps.  Consequently
all pair hypotheses pass to $L$, including the deleted spaces
and retained unions used below.  No component splitting is used.

\subsubsection{Metric path completion and the Hurewicz convention}
\label{bv:c4:whole-strata:II.3}
We use Lemma~\ref{lem:bv:metric-limbo}. Its formula, off a closed
constant-path set and for $t>0$, is
\begin{equation}
 \widehat H(z,s)(t)=
 P(z,s(1-t))(t\mu(z,s(1-t))).                                  \label{bv:c4:whole-strata:eq:W2}
\end{equation}
On that set or at $t=0$, the formula is $h(z,s(1-t))$.
It starts at the given path, has initial endpoint $h(z,s)$,
keeps the original terminal endpoint, and preserves every
strictly positive path parameter.  Its estimate is
\begin{equation}
 d(\widehat H(z,s)(t),h(z,s(1-t)))
 <(1-s(1-t))(\delta(z)+2\operatorname{diam}f(z)).                \label{bv:c4:whole-strata:eq:W3}
\end{equation}

The following exactification keeps the given initial lift.
Take a metric parameter space $Z$.  For
$M=\operatorname{holink}(X,K)$ suppose
\[
 P:Z\times I\times[0,1)\to M,
 \quad P(z,0,a)=f(z),
\]
is an approximate lift, so $qP\cup F$ is continuous at $a=1$.
Use a bounded compatible metric and, for $t>0$, put
$\epsilon(z,t)=t+2\operatorname{diam}f(z)([0,t])$.
The relative positive-prefix selection, on
$Z\times I\times(0,1]$ relative to $s=0$, gives continuous
$\nu(z,s,t)\in(0,1]$ with $\nu(z,0,t)=1$ and
\begin{equation}
 \max_{0\leq v\leq t\nu(z,s,t)}
 d(P(z,s,1-t)(v),qP(z,s,1-t))<\epsilon(z,t).                    \label{bv:c4:whole-strata:eq:W4}
\end{equation}
The full prefix $t$ is admissible at $s=0$, since its oscillation
is at most $\operatorname{diam}f(z)([0,t])<\epsilon(z,t)$.
Set
\begin{equation}
 G(z,s)(t)=
 \begin{cases}
 P(z,s,1-t)(t\nu(z,s,t)),&t>0,\\
 F(z,s),&t=0.
 \end{cases}                                                    \label{bv:c4:whole-strata:eq:W5}
\end{equation}
At $t=0$, \eqref{bv:c4:whole-strata:eq:W4}, continuity of $qP\cup F$, and the locally
uniform convergence of the initial prefix diameters to zero
prove joint adjoint continuity.  At the other points evaluation
is continuous.  Positive path values remain outside $K$.
Thus $qG=F$ and $G(z,0)=f(z)$ exactly.

Metric parameter spaces suffice for full Hurewicz lifting.
For a continuous map $p:E\to B$ between metric spaces, the universal parameter space
\[
 U_p=\{(e,\gamma)\in E\times B^I:p(e)=\gamma(0)\}
\]
is metric.  Lift the projection $(e,\gamma)\mapsto e$ along
$((e,\gamma),s)\mapsto\gamma(s)$ there to obtain a continuous
lifting function $\Lambda$.  An arbitrary lifting problem
$(f,F)$ over a space $Z$ is the pullback along the exact map
\[
 z\longmapsto(f(z),F(z,-)).
\]
This map is continuous by the compact-open exponential law,
since $I$ is locally compact Hausdorff.  For stratum-preserving
base homotopies restrict the universal space to base paths
lying in one stratum; that subspace is still metric.

We use \cite[Lemma~3.3, pp.~469--471]{Quinn} for a stratified
system over a finite closed filtration: it supplies approximate
lifts of stratum-preserving base homotopies, with the given
initial lift.  Quinn's approximation parameter is $v\in(0,1]$
with limit $v=0$.  The actual transport to the parameter used here
is the homeomorphism $a\mapsto1-a$ from $[0,1)$ to $(0,1]$:
if his approximate lift is $G$, put
\[
 P(z,s,a)=G(z,s,1-a).
\]
Its continuous projection extension at $a=1$ is the given one
at $v=0$, and $P(z,0,a)=G(z,0,1-a)=f(z)$ retains the initial
lift exactly.  The two literal parameters in the relative passage
are corrected with their domains and boundary identities in Section~\ref{bv:c4:whole-strata:VII}.  Formula \eqref{bv:c4:whole-strata:eq:W5} makes these exact for the ordinary
holinks used below.  No preservation of separate positive-path
strata is asserted by this step; it preserves the complement
of the holink target, which is exactly the property used below.
On $[0,1)$, solve successively on
$[1-2^{-m},1-2^{-(m+1)}]$, $m\geq0$, each time starting at the
previous endpoint.  The solutions agree at their joins and are
continuous on the half-open interval.

\subsubsection{Pinching and strict extension}
\label{bv:c4:whole-strata:II.4}
Let $\varnothing\ne J\subset K\subset X$ be closed whole unions.
The inputs are a nearly stratum-preserving taming of $J$ in $K$,
a taming of $K\setminus J$ in $X\setminus J$, and the system
\begin{equation}
 q:\operatorname{holink}(X\setminus J,K\setminus J)
       \longrightarrow K\setminus J.                           \label{bv:c4:whole-strata:eq:W6}
\end{equation}
Their smaller-stratum counts are checked in Section~\ref{bv:c4:whole-strata:II.7}.

Extend the taming of $J$ to a homotopy $r:K\times I\to K$
by a time cutoff supported in its original domain and equal
to one on a neighborhood $V_J$ of $J$.  Explicitly use the
old homotopy at time $s\chi(k)$ in that domain and the identity
outside it.  Then $r_0=\mathrm{id}$, $r$ fixes $J$,
$r_1(V_J)\subset J$, and $r(k,s)$ stays in the original stratum
of $k$ whenever $s<1$.

Let $a:U\times I\to X\setminus J$ tame $K\setminus J$, with
$U$ open in $X\setminus J$.  The continuous function
$D_a(x)=\max_t d(a(x,t),x)$ vanishes on $K\setminus J$.
Restrict $U$ to the open set $D_a(x)<d(x,J)$.  It still contains
$K\setminus J$, and $a$ extends continuously by the identity
on $J$: its entire track is within $d(x,J)$ of $x$.
Set $Z=U\cup J$ and $p(x)=a(x,1)$ on $U$, $p(j)=j$.

The continuous family
$f(x)(t)=a(x,1-t)$ on $U$, $f(j)(t)=j$, is constant on the
closed subset $K\subset Z$, starts at $p(x)$, and ends at $x$.
For $x\in U\setminus K$ its positive part is outside $K$.
Lift $h(x,s)=r(p(x),s)$, $s<1$, from these paths through \eqref{bv:c4:whole-strata:eq:W6},
using \cite[Lemma~3.3, pp.~469--471]{Quinn} and \eqref{bv:c4:whole-strata:eq:W5}. Apply \eqref{bv:c4:whole-strata:eq:W2} with the constant-path
subset $K$.  The completed family satisfies
\begin{equation}
 \begin{split}
 &\widehat H(x,0)=f(x),\quad
 \widehat H(x,s)(0)=r(p(x),s),\quad
 \widehat H(x,s)(1)=x,\\
 &\widehat H(k,s)(t)=r(k,s(1-t)),\qquad
 \widehat H(x,s)(t)\in X\setminus K\quad(x\notin K,\ t>0).
 \end{split}                                                     \label{bv:c4:whole-strata:eq:W7}
\end{equation}

Choose continuous $\alpha:X\setminus J\to I$ equal to one on
$K\setminus J$, with support a closed subset of $U$.  Off $K$
put $\tau(x,s)=1-\alpha(x)s/(s+d(x,K))$.  It equals one at
$s=0$ or $\alpha=0$, and is strictly positive.  Define
\begin{equation}
 R(x,s)=
 \begin{cases}
 \widehat H(x,s)(\tau(x,s)),&x\in U\setminus K,\\
 r(x,s),&x\in K,\\
 x,&x\notin U\cup K.
 \end{cases}                                                     \label{bv:c4:whole-strata:eq:W8}
\end{equation}
The support condition gives continuity off $K\cup J$.  At
$k\in K\setminus J$, $s>0$, one has $\alpha(x)\to1$ and
$d(x,K)\to0$, hence $\tau\to0$ and the limit is $r(k,s)$.
At $(k,0)$ the limiting path is constant, so uniform convergence
of the whole paths gives the limit regardless of $\tau$.
At $j\in J$, all $\widehat H(j,s)$ are constant at $j$, and
the same compact-parameter argument works together with the
identity branch.  Consequently
\begin{equation}
 R_0=\mathrm{id},\quad R|K=r,\quad R|J=\mathrm{id},\quad
 R_s(X\setminus K)\subset X\setminus K\quad(s\in I).            \label{bv:c4:whole-strata:eq:W9}
\end{equation}
This is a strict extension relative to $(X,K)$ at every time.
No assertion about separate strata outside $K$ is made here.

\subsubsection{A genuine $q$-NDR lift}
\label{bv:c4:whole-strata:II.5}
For $q:\operatorname{holink}(X,K)\to K$, on $q^{-1}(V_J)$ set
$\sigma(\omega)=\min\{1,d(\omega(0),J)\}$.  For $\sigma>0$ put
\begin{equation}
 \widetilde r(\omega,s)(t)=
 R\left(\omega(t),s\max\{1-t/\sigma(\omega),0\}\right),        \label{bv:c4:whole-strata:eq:W10}
\end{equation}
and over $J$ leave $\omega$ unchanged.  Strictness in \eqref{bv:c4:whole-strata:eq:W9}
keeps every positive path time outside $K$.  Evaluation at zero
is $r(\omega(0),s)$; the homotopy starts at $\omega$, fixes all
of $q^{-1}(J)$ pointwise, and ends in $q^{-1}(J)$.

Near a path starting at $j\in J$, its modification is supported
in $t\leq\sigma(\omega)\to0$.  On that interval $\omega(t)\to j$.
The equality $R(j,u)=j$ for all $u\in I$ and compactness of $I$
give uniform convergence of the modified values.  The rest of
the path is unchanged.  This proves joint adjoint continuity
and hence path-space continuity.  Thus $(r,\widetilde r)$ are
the required strong $q$-NDR data.  Unqualified composition of
entire paths with $R_s$ would not give the fixing assertion;
the shrinking support in \eqref{bv:c4:whole-strata:eq:W10} supplies it.

\subsubsection{Both gluing maps when $X\setminus K$ is one stratum}
\label{bv:c4:whole-strata:II.6}
Suppose $X\setminus K=T$ is one original stratum, and let
$b:W\times I\to T\cup J$ tame $J$ in $T\cup J$, fixing $J$.
On the pinched domain where $p(x)\in V_J$, define
\begin{equation}
 c(x,t)=\widehat H(x,1)(1-t).                                  \label{bv:c4:whole-strata:eq:W11}
\end{equation}
It starts at $x$, ends in $J$, fixes $J$, equals $r(k,t)$ on
$K$, and stays in $T$ for $x\notin K$, $t<1$.  Write its
domain $U_c\cup J$ with $U_c$ open in $X\setminus J$.
It contains a neighborhood of $J$ in $K$, minus $J$.

Write $W=O_b\cap(T\cup J)$ with $O_b$ open in $X$ containing
$J$.  Shrink to an open $O\supset J$ such that
\begin{equation}
 O\subset O_b,\quad O\cap K\subset U_c\cup J,\quad
 c((O\cap U_c)\times I)\subset O_b.                            \label{bv:c4:whole-strata:eq:W12}
\end{equation}
For the last condition, the set whose whole $c$-track lies in
$O_b$ is a relative open neighborhood of $J$, by continuity
and compactness of the homotopy interval.

On $O\setminus J$, choose $a_0$ equal to one on a neighborhood
of $K\cap O\setminus J$, with support closed inside $U_c\cap O$.
Put $u=\min(1,2a_0)$ and $v=\min(1,2(1-a_0))$.  Then
$\max(u,v)=1$ and $v=0$ on a neighborhood of $K\setminus J$.
Use $C(x,t)=c(x,tu(x))$ on its support, extend by the identity
outside the support, and fix $J$.  Set
\begin{equation}
 S(x,t)=
 \begin{cases}
 b(C(x,t),tv(x)),&v(x)>0,\\
 C(x,t),&v(x)=0,
 \end{cases}
 \qquad S(j,t)=j.                                               \label{bv:c4:whole-strata:eq:W13}
\end{equation}
When $v>0$, the point starts in $T$ and \eqref{bv:c4:whole-strata:eq:W12} puts its entire
$C$-track in $W$, allowing a terminal point in $J$.  Thus the
formula is defined.  Support conditions give continuity off
$J$; near $K\setminus J$ the second branch holds on a whole
neighborhood.  Other joins use $b(-,0)=\mathrm{id}$.  At $J$,
both homotopies fix the limiting point for every time, so
compact-interval continuity applies even if $u,v$ do not
converge there.  At $t=1$ either $u=1$ or $v=1$, and the
output lies in $J$.  At $t<1$, both time arguments are less
than one.  Thus $S$ tames $J$ in $X$, equals $r$ on $K\cap O$,
and preserves each original stratum before terminal time.

For a taming of $K$ itself, use the original pinched $a$,
which fixes $K$.  Choose open $V\supset J$ with
\begin{equation}
 V\subset O,\qquad a((V\cap U)\times I)\subset O.               \label{bv:c4:whole-strata:eq:W14}
\end{equation}
Choose $\chi:X\to I$ equal to one on an open neighborhood
$V_0$ of $J$, with support closed inside $V$.  On
$X\setminus J$ choose $a_1$ equal to one on a neighborhood
of $K\setminus J$, with support closed inside $U$.  Set
\[
 u_1=\min(1,2a_1),\qquad v_1=\chi\min(1,2(1-a_1)).
\]
Let $A(x,t)=a(x,tu_1(x))$ on its support, extend by the
identity outside it, and fix $J$.  On the open neighborhood
$D=V_0\cup\{a_1>3/4\}$ of $K$, define
\begin{equation}
 T_K(x,t)=
 \begin{cases}
 S(A(x,t),tv_1(x)),&v_1(x)>0,\\
 A(x,t),&v_1(x)=0,
 \end{cases}
 \qquad T_K(j,t)=j.                                             \label{bv:c4:whole-strata:eq:W15}
\end{equation}
By \eqref{bv:c4:whole-strata:eq:W14}, the first branch is defined whenever $v_1>0$.
The same support and compact-interval arguments prove
continuity.  On $K\setminus J$, $a_1=1$ and $v_1=0$, so
$K$ is fixed.  Each point of $D$ either has $u_1=1$, or
lies in $V_0$ where $\max(u_1,v_1)=1$.  In the first case
the first deformation ends in $K$ and $S$ keeps $K$ inside
$K$; in the other case the second ends in $J$.  Thus
$T_K(D,1)\subset K$.  Before terminal time, both factors
keep points outside $K$ in the one stratum $T$.  This is
the required nearly stratum-preserving taming of $K$.

\subsubsection{The tameness induction and the penultimate case}
\label{bv:c4:whole-strata:II.7}
With one stratum everything is immediate.  With two, put
the desired closed whole target first by Section~\ref{bv:c4:whole-strata:II.2}; the
tameness and single-stratum fibration assertions are pair
hypotheses.  The base of its holink system has no nontrivial
lower skeleton.

Assume all three assertions for fewer than $n$ strata, and
put the nonempty proper closed whole union $Y$ first.
If at least two strata lie outside $Y$, choose the
penultimate skeleton $K$, so $Y\subsetneq K$ and
$X\setminus K$ is one stratum.  Apply \eqref{bv:c4:whole-strata:eq:W13} with $J=Y$.
The taming of $Y$ in $K$ uses $n-1$ strata.  The taming
and holink system for $K\setminus Y$ in $X\setminus Y$
use fewer than $n$, since $Y$ is nonempty.  The taming of
$Y$ in $(X\setminus K)\cup Y$ uses at most $n-1$, because
at least two strata were outside $Y$.  This proves $T_n$
for this target.

If exactly one stratum lies outside $Y$, put $K=Y$ and
let $J$ be its first stratum.  For $n>2$, $J$ is a proper
nonempty closed whole subset of $K$.  The taming of $J$
in $K$, the taming of $K\setminus J$ in $X\setminus J$,
and the system there all have at most $n-1$ strata.  The
taming of $J$ in $(X\setminus K)\cup J$ is a two-stratum
input.  Formula \eqref{bv:c4:whole-strata:eq:W15} proves tameness of $K=Y$.
This separate case prevents the circular count obtained
by putting $J=K$ in the other argument: then
$(X\setminus K)\cup J=X$ would have all $n$ strata.
The empty target has the empty neighborhood and the full
target the identity deformation.  This completes $T_n$
from the lower-stage systems.

\subsubsection{Exact triple-holink comparison}
\label{bv:c4:whole-strata:II.8}
Let $B$ be a closed original stratum, list it first, take
$C$ second, and set $Y=B\cup C$, which is closed.  Write
\[
 A=\operatorname{holink}(Y,B),\quad
 D=\operatorname{holink}((X\setminus Y)\cup B,B),\quad
 L=\operatorname{holink}(X\setminus B,C).
\]
The fibration $L\to C$ uses the smaller single-stratum
assertion; $A\to B$ is a pair fibration.  Hence
\begin{equation}
 E=\{(j,\gamma)\in L\times A:j(0)=\gamma(1)\}
          \longrightarrow A\longrightarrow B                  \label{bv:c4:whole-strata:eq:W16}
\end{equation}
is a composite of a pullback fibration and a fibration.

Let $Q$ be the metric space of continuous squares $F:I^2\to X$
with $F(0,0)\in B$, $F(u,0)\in C$ for $u>0$, and
$F(u,v)\in X\setminus Y$ for $v>0$.  It is Quinn's triple
holink, with its compact-open (uniform) topology.  Set
\begin{equation}
 e:Q\to E,\qquad e(F)=(F(1,-),F(-,0)).                         \label{bv:c4:whole-strata:eq:W17}
\end{equation}
For $(j,\gamma)\in E$, lift $\gamma(1-s)$ for $s<1$ through
$L\to C$, starting at $j$.  Apply \eqref{bv:c4:whole-strata:eq:W2} with empty
constant-path set and define
\begin{equation}
 v(j,\gamma)(u,t)=\widehat H((j,\gamma),1-u)(t).                \label{bv:c4:whole-strata:eq:W18}
\end{equation}
Its bottom is exactly $\gamma$, its right edge exactly $j$,
and every point with $t>0$ lies outside $Y$.  Thus $v:E\to Q$
is continuous with $ev=\mathrm{id}$, over $B$.

For the homotopy back, a given $F$ supplies the partial lift
$P_F(s)=F(1-s,-)$.  Compare it to the chosen lift with the
metric NDR parameter pair
$(Z_0,A_0)=(Q\times I_\lambda,Q\times\partial I_\lambda)$.
The prescribed relative domain is
\begin{equation}
 (Q\times\partial I_\lambda\times[0,1)_s)
 \cup(Q\times I_\lambda\times\{0\}_s).                       \label{bv:c4:whole-strata:eq:W18a}
\end{equation}
At $\lambda=0$ use $P_F(s)$, at $\lambda=1$ the chosen lift
for $e(F)$, and at $s=0$ use their common $j_F=F(1,-)$.
All project to $\gamma_F(1-s)$, $\gamma_F=F(-,0)$.
On each successive dyadic interval in $s<1$, use the
ordinary relative HLP of $L\to C$, prescribing the
already constructed bottom edge and both side edges.
This is exactly the single-partition specialization of
\cite[Lemma~5.2, author pp.~6--7]{BVHughesStratified1999} for the displayed metric
NDR pair; its two extra stratum conditions are automatic.
The resulting intervals agree at their boundaries and are
locally finite below one.  They give a continuous family
\begin{equation}
 \begin{gathered}
 J(F,s,0)=P_F(s),\qquad J(F,s,1)=P(e(F),s),\\
 J(F,0,\lambda)=j_F,\qquad qJ(F,s,\lambda)=\gamma_F(1-s).
 \end{gathered}                                                  \label{bv:c4:whole-strata:eq:W18b}
\end{equation}
Apply the metric repair to the entire family, with
parameter space $Q\times I_\lambda$.

At its first endpoint the repaired square is
\begin{equation}
 (u,t)\longmapsto
 F(u+(1-u)t,\ t\mu(F,0,(1-u)(1-t))).                            \label{bv:c4:whole-strata:eq:W19}
\end{equation}
It is joined to $F$ through the substitutions
\begin{equation}
 (u,t)\longmapsto
 \bigl(u+\theta(1-u)t,
 t((1-\theta)+\theta\mu(F,0,(1-u)(1-t)))\bigr).                 \label{bv:c4:whole-strata:eq:W20}
\end{equation}
These fix bottom and right edges, keep the second coordinate
positive for $t>0$, and are continuous at the corner because
$\mu$ extends by zero at its terminal parameter.  At the
other endpoint, interpolate linearly between its chosen
small parameter and the one used in \eqref{bv:c4:whole-strata:eq:W18}.  Both satisfy
the same estimate $(1-r)(1+2\operatorname{diam}j)$, are one
at initial lift time and zero at terminal lift time.  Their
convex combination is no larger than their larger, still
admissible, parameter for the same partial path.  The
estimate proves continuity at the corner throughout.
Thus there is an actual homotopy $H:Q\times I\to Q$ with
$H_0=\mathrm{id}$, $H_1=ve$, and $eH=e$.  In particular
the bottom and right restrictions are fixed throughout.

\subsubsection{Exact domination for the ordinary double cylinders}
\label{bv:c4:whole-strata:II.9}
In this subsection both cylinders have ordinary quotient
topology.  Write $a:Q\to A$ and $d:Q\to D$ for bottom
and left restriction and set
\begin{equation}
 P=A\cup_a(Q\times I)\cup_d D,\qquad
 P'=A\cup_{av}(E\times I)\cup_{dv}D.                           \label{bv:c4:whole-strata:eq:W23}
\end{equation}
The homotopy from Section~\ref{bv:c4:whole-strata:II.8} has $H(q,0)=q$, $H(q,1)=ve(q)$,
and $aH=a$.  Define maps which are the identity on $A,D$ by
\begin{equation}
 V([z,t])=[v(z),t],\qquad
 J_P([q,t])=
 \begin{cases}
 [e(q),2t],&t\leq1/2,\\
 dH(q,2-2t),&t\geq1/2.
 \end{cases}                                                    \label{bv:c4:whole-strata:eq:W23a}
\end{equation}
At zero the first branch attaches to $av e(q)=a(q)$; at
$1/2$ both values are $dv e(q)$; at one the second attaches
to $d(q)$.  Quotient descent and closed pasting prove
continuity.  The maps are over $B$.
Define, again fixing $A,D$,
\begin{equation}
 K_r([q,t])=
 \begin{cases}
 [H(q,r),t/(1-r/2)],&t\leq1-r/2,\\
 dH(q,2(1-t)),&t\geq1-r/2.
 \end{cases}                                                    \label{bv:c4:whole-strata:eq:W23b}
\end{equation}
The joining values are both $dH(q,r)$.  At $r=0$ the
second branch is used only at $t=1$ and agrees with
$d(q)$.  The attachment to $A$ is fixed by $aH=a$, and
the attachment to $D$ uses $H(q,0)=q$.  The homotopy
starts at the identity and ends at $VJ_P$.  Product with
the locally compact interval preserves the quotient
map, so the closed-pasting calculation gives an ordinary
continuous homotopy.  We have constructed exactly
$\mathrm{id}_P\simeq_B VJ_P$.  No inverse homotopy for
$J_PV$ is asserted or needed.

These are the cylinder maps used in Section~\ref{bv:c4:whole-strata:III}.  The lifting argument
there keeps the base motion of the neighborhood construction
explicit and does not import an unwritten fiberwise inverse.

\subsubsection{The verified ordinary-cylinder lifting input}
\label{bv:c4:whole-strata:II.10}
All three objects $A,E,D$ of $P'$ are Hurewicz fibrations
over $B$: $A$ is a pair fibration, $E$ is \eqref{bv:c4:whole-strata:eq:W16}, and $D$
uses the smaller $F_{n-1}$ assertion.
The pushout theorem
\cite[Proposition~8.2.1(ii), author pp.~104--105]{BVMaySigurdssonAuthor}
gives a pushout of ex-fibrations along a closed fiberwise
cofibration as an ex-fibration. May and Sigurdsson attribute
this result to Clapp, Proposition~1.3.

Use the ex-spaces
\[
 X_+=(E\times\{0,1\})\amalg B,\quad
 Y_+=(E\times I)\amalg B,\quad Z_+=A\amalg D\amalg B.
\]
Their projections are Hurewicz fibrations; their sections
are the clopen summand $B$ and have the trivial fiberwise
NDR data.  Attach endpoints by $av,dv$ and fix the section.
For the inclusion $X_+\to Y_+$ explicit fiberwise NDR
data keep $E$ fixed and use
\[
 u(t)=\min(1,3\min(t,1-t)),\qquad
 h(t,s)=(1-s)t+s\ell(t),
\]
where $\ell(t)=0$ for $t\leq1/3$, $\ell(t)=3t-1$ on
$[1/3,2/3]$, and $\ell(t)=1$ for $t\geq2/3$.
The endpoints are fixed; $u(t)<1$ implies that $h(t,1)$
is an endpoint.  On the added section use $u=0$ and
the identity.  This checks closedness and every
fiberwise cofibration premise in
\cite[Lemma~5.2.4 and Definition~5.2.5, author pp.~64--65; 
Lemma~8.1.3, author p.~103]{BVMaySigurdssonAuthor}. The pushout is exactly
$P'\amalg B$, with the evident quotient homeomorphism
on the four pieces.

The category consists of all $k$-spaces with weak Hausdorff base
\cite[Definition~1.1.1 and Proposition~1.1.2, author pp.~8--10]{BVMaySigurdssonAuthor}.  Our base is metric.  The ordinary quotient $P'$
is already a $k$-space: for its quotient map from the
metric coproduct $A\amalg(E\times I)\amalg D$, a subset
compactly closed downstairs has compactly closed,
hence closed, inverse image; the quotient criterion
then makes it closed downstairs.  Thus the stated
ordinary topology is already the categorical pushout
topology, without replacing points or neighborhoods.
The theorem gives the HLP for $k$-space parameter
domains.  A lifted path starting in the clopen summand
$P'$ stays there, so $P'\to B$ has that HLP.

\subsection{The neighborhood construction with its basepoint kept explicit}
\label{bv:c4:whole-strata:III}

\subsubsection{What the printed passage does and does not specify}
\label{bv:c4:whole-strata:III.1}
Quinn \cite[Proposition~2.9(3), p.~460; proof pp.~461--463]{Quinn}
asserts a fiber homotopy equivalence over the smallest closed set.
Its proof on p.~463 first
defines a map from a punctured neighborhood to a double cylinder
using the retraction tracks.  If that neighborhood map is denoted
$N$, its base at $x$ is the endpoint of the taming track.  Evaluating
a holink path $\gamma$ at a small positive parameter therefore gives
a base of the form $b(\gamma(\tau))$, not the displayed original
base $\gamma(0)$.  Merely making $\tau$ small does not establish
equality.  This identifies a missing step in that written passage;
it is not a counterexample to the whole proposition.

Here we construct the neighborhood map, its path-space homotopies,
and the ensuing exact lifting argument explicitly.  The outcome
needed in the finite-filtration induction is obtained directly.
No assertion of an unwritten fiberwise inverse is used.

\subsubsection{Inputs already available at the single-stratum step}
\label{bv:c4:whole-strata:III.2}
Use the notation of the finite-filtration proof.  The target $B$ is
one closed original stratum; $C$ is the next stratum; $Y=B\cup C$.
The ordered induction has already proved $T_n$, so $B$ has a
nearly stratum-preserving neighborhood taming in $X$.  The smaller
assertion $T_{n-1}$ supplies a taming of $C$ in $X\setminus B$.
The spaces
\[
 A=\operatorname{holink}(Y,B),\quad
 D=\operatorname{holink}((X\setminus Y)\cup B,B),\quad
 L=\operatorname{holink}(X\setminus B,C)
\]
and
\[
 E=L\times_C A,
 \qquad Q=\operatorname{holink}(X,Y,B)
\]
are those of Section~\ref{bv:c4:whole-strata:II.8}.  Its already proved maps $e:Q\to E$,
$v:E\to Q$ and homotopy $H:\mathrm{id}_Q\simeq ve$ fix the
bottom and right edges.  Let
\[
 P=A\cup(Q\times I)\cup D,\qquad
 P_E=A\cup(E\times I)\cup D
\]
have their ordinary quotient topologies.  The explicit maps
$V:P_E\to P$, $J_P:P\to P_E$, and homotopy
$K:\mathrm{id}_P\simeq VJ_P$ are the formulas \eqref{bv:c4:whole-strata:eq:W23a}--\eqref{bv:c4:whole-strata:eq:W23b}.
They fix $A,D$ and are over $B$.  The May--Sigurdsson argument
with the explicit fiberwise NDR interval proves the HLP for
$P_E\to B$ for $k$-space parameter domains.

Write $M=\operatorname{holink}(X,B)$.  There is an ordinary
continuous map
\begin{equation}
 c:P\longrightarrow M,
 \qquad c([F,\theta])(t)=F((1-\theta)t,\theta t),               \label{bv:c4:whole-strata:eq:N1}
\end{equation}
equal to inclusion on $A,D$.  The formula is continuous on
$Q\times I\times I$, has its endpoint restrictions equal to
the two attaching maps, and hence descends to the ordinary
quotient and then to $M$ by compact-open adjunction.
At every positive path time it avoids $B$.
In this argument \eqref{bv:c4:whole-strata:eq:N1} is used only on the ordinary quotient.
Put $i=cV:P_E\to M$; it is an actual map over $B$.

\subsubsection{Global pinching and the controlled squares}
\label{bv:c4:whole-strata:III.3}
Let $h:U\times I\to X\setminus B$ tame $C$, with $U$ open in
$X\setminus B$.  First restrict it by
\[
 \max_t d(h(x,t),x)<d(x,B).
\]
This still contains $C$ and makes the homotopy extend continuously
by the identity on $B$, including uniformly in its time variable.
Choose a continuous $\chi:X\setminus B\to I$ equal to one on a
closed neighborhood of $C$, with support a closed subset of $U$.
Define the global homotopy $\mathcal A:X\times I\to X$ by
\[
 \mathcal A(x,t)=h(x,t\chi(x))\quad(x\in U),
\]
and by the identity off its support and on $B$.  The support
condition proves continuity off $B$, and the displayed pinching
proves continuity at $B$.  It fixes $B\cup C$, keeps $X\setminus B$
in $X\setminus B$ at every time, and preserves each original
stratum for $t<1$.  Let $U_1$ be an open neighborhood of $C$ in
$X\setminus B$ on which $\chi=1$.

Choose $\lambda:X\setminus B\to I$ with
\begin{equation}
 \lambda^{-1}(0)=C,\qquad \lambda=1\text{ off }U_1.             \label{bv:c4:whole-strata:eq:N2}
\end{equation}
For example, when the complement of $U_1$ is nonempty, use the
ratio of the distance to $C$ to the sum of that distance and
the distance to $(X\setminus B)\setminus U_1$.  Its denominator
is positive everywhere.  For empty complement replace that
second distance by one.  Thus $\lambda<1$ implies $\chi=1$.

Reverse the taming of $B$: on an open neighborhood $O_B$ write
$\mathcal S(z,u)$ with $\mathcal S(z,1)=z$,
$\mathcal S(z,0)\in B$, fixing $B$, and staying in the original
stratum of $z$ whenever $u>0$.
Since $\mathcal A$ fixes $B$ and is continuous on the compact
time interval, there is an open neighborhood $W$ of $B$ such that
\begin{equation}
 \mathcal A(W\times I)\subset O_B.                             \label{bv:c4:whole-strata:eq:N3}
\end{equation}
For $x\in W$ set
\begin{equation}
 F_x(u,v)=\mathcal S(\mathcal A(x,1-v),u+v-uv),
 \quad b(x)=F_x(0,0),\quad \delta_x(t)=F_x(0,t).                \label{bv:c4:whole-strata:eq:N4}
\end{equation}
These are jointly continuous, $b:W\to B$ fixes $B$,
$\delta_x(1)=x$, and $\delta_x(0)=b(x)$.  For $x\in B$ the
whole square and path are constant at $x$.  For $x\notin B$,
every point of the square except its corner is outside $B$:
$\mathcal A(x,1-v)$ is outside $B$, and $u+v-uv>0$ off the
corner.  In particular every $\delta_x$, $x\notin B$, is in $M$.

When $\lambda(x)<1$, one has $\mathcal A(x,1)\in C$, so the
bottom edge $\gamma_x(u)=F_x(u,0)$ lies in $A$.
When $0<\lambda(x)<1$, the point $x$ is outside $Y$; for $v>0$
the time $1-v$ is less than one, so $\mathcal A(x,1-v)$ and
then $F_x(u,v)$ stay outside $Y$.  Thus $F_x\in Q$.
When $\lambda(x)>0$, the same argument gives $\delta_x\in D$.
These checks use the actual original strata, not full frontier.

\subsubsection{A continuous ordinary-cylinder neighborhood map}
\label{bv:c4:whole-strata:III.4}
Let $\kappa(r)=\min(1,\max(0,3r-1))$ and define
\begin{equation}
 N_o(x)=
 \begin{cases}
 \gamma_x\in A,&\lambda(x)\leq1/3,\\
 [F_x,3\lambda(x)-1]\in P,&1/3\leq\lambda(x)\leq2/3,\\
 \delta_x\in D,&\lambda(x)\geq2/3,
 \end{cases}
 \qquad x\in W\setminus B.                                   \label{bv:c4:whole-strata:eq:N5}
\end{equation}
All target conditions were proved in Section~\ref{bv:c4:whole-strata:III.3}.  At the first
joining parameter the cylinder attaches to the bottom edge;
at the second it attaches to the left edge.  Each branch is
continuous into its indicated metric piece, and the three
closed parameter regions cover $W\setminus B$.  Closed pasting
and quotient descent prove that $N_o$ is continuous into the
ordinary quotient $P$.  Its base is exactly
\begin{equation}
 p_PN_o(x)=b(x).                                               \label{bv:c4:whole-strata:eq:N6}
\end{equation}

For every $x\in W\setminus B$ and $\theta\in I$, even where
$F_x$ is not a triple-holink square, the ray
\begin{equation}
 \mathcal L_x(\theta)(t)=F_x((1-\theta)t,\theta t)              \label{bv:c4:whole-strata:eq:N7}
\end{equation}
is in $M$, by the corner-avoidance check after \eqref{bv:c4:whole-strata:eq:N4}.  It has
base $b(x)$.  The exact identities are
\begin{equation}
 \mathcal L_x(1)=\delta_x,\qquad
 \mathcal L_x(\kappa(\lambda(x)))=cN_o(x).                     \label{bv:c4:whole-strata:eq:N8}
\end{equation}
The first follows from the left edge; the second includes
both collapsed collars of \eqref{bv:c4:whole-strata:eq:N5}.

\subsubsection{The five explicit homotopies and their exact base}
\label{bv:c4:whole-strata:III.5}
Choose a continuous $\epsilon_0:M\to(0,1]$ such that
$\gamma([0,\epsilon_0(\gamma)])\subset W$.  Such a choice follows
from the same positive-prefix partition-of-unity argument:
each path starts in $B\subset W$, admissible prefix lengths
form a downward interval, and the compact-open metric makes
the admissibility conditions open.
For $0\leq a<1$, put
\begin{equation}
 \epsilon=\epsilon_a(\gamma)=(1-a)\epsilon_0(\gamma),
 \quad x=\gamma(\epsilon),\quad
 j_a(\gamma)=J_PN_o(x)\in P_E.                                \label{bv:c4:whole-strata:eq:N9}
\end{equation}
Then $p_Ej_a(\gamma)=b(x)$.  We construct a jointly continuous
homotopy $\mathcal V_a(\gamma,s)$ from $\gamma$ to $ij_a(\gamma)$
as five consecutive equal-length pieces.  In each piece $r$
runs from zero to one; the following displays its path at
path parameter $t$.
\begin{enumerate}
\item Truncate the original path:
\[
 \gamma(((1-r)+r\epsilon)t).
\]
\item Insert the continuous reverse-taming paths:
\[
 \delta_{\gamma(\epsilon t)}(1-r+rt).
\]
\item Move the parameter point out along the initial prefix:
\[
 \delta_{\gamma(\epsilon(r+(1-r)t))}(t).
\]
\item Follow the square rays back to the neighborhood map:
\[
 \mathcal L_x(1-r+r\kappa(\lambda(x)))(t).
\]
\item Apply the already constructed cylinder domination:
\[
 cK_r(N_o(x))(t).
\]
\end{enumerate}
The successive endpoint equalities are, in order,
$\gamma(\epsilon t)$,
$\delta_{\gamma(\epsilon t)}(t)$,
$\delta_x(t)$, and $cN_o(x)(t)$; hence the pieces fit exactly.
The first starts at $\gamma$, and the fifth ends at
$cVJ_PN_o(x)=ij_a(\gamma)$.

Each displayed path avoids $B$ at positive path time.  For
piece 2, the argument $1-r+rt$ is positive when $t>0$; for
piece 3 the argument of $\delta$ is positive and its parameter
point is outside $B$; pieces 4 and 5 were checked in \eqref{bv:c4:whole-strata:eq:N7}
and by the cylinder maps.  At $t=0$ the identities
$\delta_z(0)=b(z)$ and $\delta_b=\mathrm{const}_b$ give
joint continuity.  All parameter points of $\delta$ and $F$
lie in $W$ by the choice of $\epsilon_0$.
Compact-open adjunction and closed pasting therefore give
the stated continuous homotopy into $M$ for every $a<1$.

Its projection is not concealed.  With
$\ell(s)=\min(1,\max(0,5s-2))$, the exact formula is
\begin{equation}
 q\mathcal V_a(\gamma,s)
 =\beta_a(\gamma,s)
 :=b\bigl(\gamma(\epsilon_a(\gamma)\ell(s))\bigr).             \label{bv:c4:whole-strata:eq:N10}
\end{equation}
On the first two pieces this is $b(\gamma(0))=\gamma(0)$;
on the third it records the moving base; on the last two
it is the fixed base $b(\gamma(\epsilon))$.
The function \eqref{bv:c4:whole-strata:eq:N10} extends continuously at $a=1$ by
$\gamma(0)$, uniformly in $s$.  Indeed, for
$(\gamma,a)\to(\gamma_0,1)$, the evaluated path parameters
are bounded by $\epsilon_a(\gamma)\to0$, uniform convergence
of paths puts their values near $\gamma_0(0)$, and $b$ is
continuous and fixes $B$.  This is the precise control
which the printed inverse passage requires.

\subsubsection{Exact initial lifting with a vanishing base correction}
\label{bv:c4:whole-strata:III.6}
We now prove the Hurewicz conclusion for $q:M\to B$.
Use the universal metric space
\[
 \mathcal W=\{(\gamma,\omega)\in M\times B^I:
                       \gamma(0)=\omega(0)\}.
\]
For $w=(\gamma,\omega)$ and $a<1$, prescribe a base homotopy
in $B$ by first reversing \eqref{bv:c4:whole-strata:eq:N10}, then following $\omega$:
\begin{equation}
 G(w,a,r)=
 \begin{cases}
 \beta_a(\gamma,1-2r),&0\leq r\leq1/2,\\
 \omega(2r-1),&1/2\leq r\leq1.
 \end{cases}                                                    \label{bv:c4:whole-strata:eq:N11}
\end{equation}
The branches agree at $r=1/2$, and the initial value is
$p_Ej_a(\gamma)$.  The parameter space
$\mathcal W\times[0,1)$ is metric, so the verified
$k$-space HLP of $P_E\to B$ provides an ordinary continuous
lift
\begin{equation}
 \Lambda(w,a,r),\qquad
 \Lambda(w,a,0)=j_a(\gamma),\quad p_E\Lambda=G.                \label{bv:c4:whole-strata:eq:N12}
\end{equation}

Put $\eta_a=(1-a)/3$, so $0<\eta_a\leq1/3$.  Define a
homotopy into $M$ with its initial lift fixed exactly by
\begin{equation}
 U(w,t,a)=
 \begin{cases}
 \mathcal V_a(\gamma,t/\eta_a),&0\leq t\leq\eta_a,\\
 i\Lambda(w,a,(t-\eta_a)/(2\eta_a)),
                    &\eta_a\leq t\leq2\eta_a,\\
 i\Lambda\left(w,a,\frac12+
             \frac{t-2\eta_a}{2(1-2\eta_a)}\right),
                    &2\eta_a\leq t\leq1.
 \end{cases}                                                    \label{bv:c4:whole-strata:eq:N13}
\end{equation}
At the first join both values are $ij_a(\gamma)$; at the
second both use $i\Lambda(w,a,1/2)$.  Thus closed pasting
proves continuity for $a<1$, and $U(w,0,a)=\gamma$.
Its projected paths are respectively
\begin{equation}
 \beta_a(\gamma,t/\eta_a),\qquad
 \beta_a(\gamma,2-t/\eta_a),\qquad
 \omega\left(\frac{t-2\eta_a}{1-2\eta_a}\right).              \label{bv:c4:whole-strata:eq:N14}
\end{equation}
They extend jointly at $a=1$ to $\omega(t)$.
For a limiting $t>0$, eventually only the third branch
occurs and its argument tends to $t$.  At a limiting
$t=0$, the first two branches tend uniformly to
$\gamma(0)=\omega(0)$ by \eqref{bv:c4:whole-strata:eq:N10}, and the third branch's
argument tends to zero.  These checks also allow the
metric parameter $w$ to vary, by the joint continuity
already proved in \eqref{bv:c4:whole-strata:eq:N10} and of evaluation on $B^I$.

Therefore \eqref{bv:c4:whole-strata:eq:N13} is an approximate lift with its initial
map exactly fixed.  Formula \eqref{bv:c4:whole-strata:eq:W5}, with its proved
relative positive-prefix selection, turns it into an
ordinary continuous universal exact lift
$\widehat\Lambda:\mathcal W\times I\to M$ satisfying
\begin{equation}
 \widehat\Lambda((\gamma,\omega),0)=\gamma,
 \qquad q\widehat\Lambda((\gamma,\omega),t)=\omega(t).          \label{bv:c4:whole-strata:eq:N15}
\end{equation}
For an arbitrary space $Z$, initial lift $f:Z\to M$ and
base homotopy $F:Z\times I\to B$, the continuous map
$z\mapsto(f(z),F(z,-))$ to $\mathcal W$ pulls \eqref{bv:c4:whole-strata:eq:N15} back
to the required Hurewicz lift.  This completes $F_n$.

Every input to this construction was already proved at
the indicated stage: $T_n$ for $B$, $T_{n-1}$ for $C$,
$F_{n-1}$ for $L$ and $D$, and the original pair fibration
for $A$.  The explicit triple comparison, cylinder
domination, and May--Sigurdsson pushout provide the
remaining maps.  Thus the finite closed-skeleton
induction closes without importing an unconstructed
exact inverse from Quinn's final paragraph.

\subsubsection{Source-comparison conclusion}
\label{bv:c4:whole-strata:III.7}
The statement of Quinn 2.9(3) is stronger than the
literal small-parameter evaluation written in its
last paragraph establishes.  Equations \eqref{bv:c4:whole-strata:eq:N5}--\eqref{bv:c4:whole-strata:eq:N10}
make that neighborhood construction and its base
motion explicit.  Equations \eqref{bv:c4:whole-strata:eq:N11}--\eqref{bv:c4:whole-strata:eq:N15} prove the
lifting consequence needed here with an exact final
Hurewicz lift.  No counterexample to all of 2.9(3),
and no full proof of its asserted general fiber
homotopy equivalence, is claimed by this calculation.
The whole-stratum tameness theorem in the stated
metric finite closed-skeleton setting has its own
complete induction using these proved maps.

\subsection{Completion of the holink-system induction}
\label{bv:c4:whole-strata:IV}
For nonempty proper closed whole $K$ and a stratum
$S\subset K$, there is an exact equality of metric
path spaces
\begin{equation}
 q^{-1}(S)=\operatorname{holink}((X\setminus K)\cup S,S).         \label{bv:c4:whole-strata:eq:W24}
\end{equation}
Both sides consist of paths starting in $S$ and lying
outside $K$ at all positive times, with the same
uniform metric inherited from $X^I$.  The retained
space has at most $n$ strata, with equality only if
$K=S$, covered by $F_n$.  Otherwise a smaller
single-stratum assertion applies.  Thus the evaluation
is Hurewicz over every stratum of $K$.

For a nonempty proper closed skeleton $J\subset K$,
the taming of $J$ in $K$ has fewer than $n$ strata.
The taming and the system for $K\setminus J$ in
$X\setminus J$ also have fewer than $n$ strata.
Sections~\ref{bv:c4:whole-strata:II.4}--\ref{bv:c4:whole-strata:II.5} give genuine strong $q$-NDR data.
Empty and full skeletons are immediate.  This proves
$Q_n$, with $F_n$ supplied by the explicit construction in Section~\ref{bv:c4:whole-strata:III}.  If $K=X$,
the holink and the upstairs data are empty, and
the downstairs taming is $T_n$.

The order at each stage is therefore $T_n$, $F_n$, $Q_n$, and
every other invocation has strictly fewer original strata.
The induction proves both assertions of the theorem for every
finite metric closed-skeleton filtration under its stated pair
hypotheses.  No component splitting or all-or-nothing frontier
hypothesis has entered any of the constructions.

\subsection{Exact comparison of the two double-cylinder topologies}
\label{bv:c4:whole-strata:V}

Let $a:Q\to A$ and $d:Q\to D$ be continuous maps.  Write
$P_o=A\cup_a(Q\times I)\cup_d D$ for the ordinary quotient
double mapping cylinder.  Write $P_t$ for the same underlying
set with Quinn's topology: the open middle has the product
topology on $Q\times(0,1)$, and each end has the mapping-cylinder
topology specified by the endpoint projection and the radial
coordinate.  Thus near $A$ the relevant projection is
$[q,t]\mapsto(a(q),t)$, with $a\mapsto(a,0)$; near $D$ it is
$[q,t]\mapsto(d(q),1-t)$, with $d\mapsto(d,0)$.
These are the two copies of Definition 2.1 glued at their
ordinary product end, as in Quinn's homotopy pushout.

There is a continuous identity-on-points map
\[
 I:P_o\longrightarrow P_t.
\]
Indeed, its composite with the quotient map on $A$, $D$ and
$Q\times I$ is continuous.  At the left endpoint this follows
from continuity of $a$ and the radial coordinate; at the right
from continuity of $d$ and the complementary radial coordinate.
The quotient universal property gives $I$.

Define the fixed collar-collapse function
\[
 \kappa(t)=
 \begin{cases}
 0,&0\leq t\leq1/3,\\
 3t-1,&1/3\leq t\leq2/3,\\
 1,&2/3\leq t\leq1.
 \end{cases}
\]
Define $J:P_t\to P_o$ to be the identity on $A,D$ and
\begin{equation}
 J([q,t])=
 \begin{cases}
 a(q),&t\leq1/3,\\
 [q,3t-1],&1/3\leq t\leq2/3,\\
 d(q),&t\geq2/3.
 \end{cases}                                                    \label{bv:c4:whole-strata:eq:C1}
\end{equation}
The values agree at both joining parameters.
This map is continuous into the ordinary quotient, with no
compactness or properness assumption on $a$ or $d$.  On the
open collar consisting of $A$ and $t<1/3$, it factors through
the continuous endpoint projection to $A$, followed by the
inclusion into $P_o$.  The right collar has the same argument
with $D$.  On the open middle $Q\times(0,1)$, it is the
continuous composite $(q,t)\mapsto(q,\kappa(t))$ followed by
the ordinary quotient map.  These three open sets cover $P_t$,
so the local verifications prove continuity everywhere.

For $s\in I$ put
$r_s(t)=(1-s)t+s\kappa(t)$.  Keeping $A,D$ fixed, this gives
homotopies with the same coordinate formula on the two spaces:
\begin{equation}
 R^o_s([q,t])=[q,r_s(t)],\qquad
 R^t_s([q,t])=[q,r_s(t)].                                      \label{bv:c4:whole-strata:eq:C2}
\end{equation}
For $P_o$, continuity follows by the quotient universal
property and closed pasting: product of the quotient map with
the locally compact interval is a quotient map.

For $P_t$, continuity on the open middle follows by composing
the continuous map $(q,t,s)\mapsto(q,r_s(t))$ with the canonical
map $Q\times I\to P_t$.  At the left end, whenever $t<1/3$,
\[
 r_s(t)=(1-s)t\leq t
\]
uniformly for all $s$, and the $A$-projection remains $a(q)$.
For a basic neighborhood with $A$-projection in an open set
$U\subset A$ and radial coordinate less than $\epsilon$, its
preimage therefore contains the same endpoint projection
condition with $t<\min(\epsilon,1/3)$, uniformly in $s$.
This proves joint continuity at every point of $A\times I$.
At the right end, for $t>2/3$,
\[
 1-r_s(t)=(1-s)(1-t)\leq1-t,
\]
and the $D$-projection is unchanged; the identical argument
proves joint continuity on $D\times I$.

The endpoint identities are
\begin{equation}
 R^o_0=\mathrm{id}_{P_o},\quad R^o_1=JI,
 \qquad
 R^t_0=\mathrm{id}_{P_t},\quad R^t_1=IJ.                        \label{bv:c4:whole-strata:eq:C3}
\end{equation}
All maps and homotopies fix $A,D$ pointwise.  If the attaching
maps are over a common space $B$, the common $B$-coordinate is
unchanged in every formula.  Thus \eqref{bv:c4:whole-strata:eq:C1}--\eqref{bv:c4:whole-strata:eq:C3} are an actual
fiber homotopy equivalence of the two topological models,
relative to their outer pieces.

\subsubsection{The raw diagonal is not identified with the source map}
\label{bv:c4:whole-strata:V.1}
The ordinary-quotient map
$[F,\theta]\mapsto[t\mapsto F((1-\theta)t,\theta t)]$ is
continuous by quotient descent and path-space adjunction.
The same raw expression need not be continuous on $P_t$.
For an explicit test take $X=[0,\infty)^2$,
$Y=[0,\infty)\times\{0\}$, $B=\{(0,0)\}$, and
\[
 F_n(u,v)=(u,nv).
\]
These are triple-holink squares, all with the same bottom
edge $\gamma(u)=(u,0)$.  The cylinder points
$[F_n,1/n]$ converge to $\gamma$ at the left teardrop end.
The raw diagonal, evaluated at path time one, is
$(1-1/n,1)$ and does not converge to $\gamma(1)=(1,0)$.
Thus that expression does not define a continuous map on the projection-topology cylinder.
The positive proof above uses the raw diagonal only on the ordinary
quotient and constructs the lifting function through \eqref{bv:c4:whole-strata:eq:N5}--\eqref{bv:c4:whole-strata:eq:N15}.
It does not identify that formula with a map on Quinn's topology.

The projection topology is specified in
\cite[Definition~2.1, p.~451]{Quinn}; the source equivalence
statement and its proof are in
\cite[Proposition~2.9(3), p.~460; proof pp.~461--463]{Quinn}.

\subsection{Typed correction of the relative diagonal in Quinn Lemma 3.3}
\label{bv:c4:whole-strata:VII}

The relative construction occurs in
\cite[Lemma~3.3, pp.~469--471, relative passage p.~470]{Quinn}.
The printed expressions $\max\{s+t,1\}$ and
$s=\min\{j(a),1\}$ do not give the asserted relative construction.
The first can leave the time interval of $f$. The second can leave
the domain of $G$ and does not retain the prescribed lift on $j=0$.
The following gives the exact repair inside the source induction.

\subsubsection{Objects and domains at that inductive step}
\label{bv:c4:whole-strata:VII.1}
At this point of Quinn's induction the nonrelative, controlled
lifting construction has already been obtained for the target
filtration under consideration. It supplies a small homotopy
fixed at initial time, together with a lift of its final map.
Write $p:E\to Y$ for that stratified system, $f:A\times I\to Y$
for the base homotopy, and $j:A\to[0,\infty)$ for the continuous
function in the source. The prescribed partial lift is
\[
 \lambda:D\longrightarrow E,\qquad
 D=(A\times\{0\})\cup(\{a:j(a)<1\}\times I),
 \qquad p\lambda(a,u)=f(a,u).
\]
Here $D$ has the subspace topology of $A\times I$.
This uses precisely the open collar $j^{-1}([0,1))$ appearing
in the printed premises; no value of the partial lift at $j=1$
is required. If a partial lift is also supplied there, its
restriction to this $D$ is sufficient.

Define the reparametrized base homotopy on the full product
$D\times I$ by
\begin{equation}
 g((a,u),v)=f\bigl(a,\min\{u+v,1\}\bigr).
 \label{bv:c4:whole-strata:eq:Q3.1}
\end{equation}
Both $u$ and $v$ lie in $I$, and the displayed minimum lies in
$I$. The map is continuous, and $g((a,u),0)=f(a,u)=p\lambda(a,u)$.
The ``preserves strata within $\delta$'' requirement used on
Quinn p.~470 is inherited by this subarc: the source defines it
by requiring the whole arc to lie within $\delta$ of $Y^i$
whenever any one of its points lies in $Y^i$. Every arc of
\eqref{bv:c4:whole-strata:eq:Q3.1} is contained in the corresponding original arc of $f$.

Apply the nonrelative construction already available at this
inductive step to \eqref{bv:c4:whole-strata:eq:Q3.1}, with initial lift $\lambda$. Denote its
base homotopy by
\[
 g_\rho:D\times I\to Y\quad(0\leq\rho\leq1),
 \qquad g_0=g,
 \qquad g_\rho((a,u),0)=f(a,u),
\]
and its final lift by
\begin{equation}
 G:D\times I\to E,
 \qquad pG=g_1,
 \qquad G((a,u),0)=\lambda(a,u).
 \label{bv:c4:whole-strata:eq:Q3.2}
\end{equation}
This names the actual homotopy and lift supplied at that stage;
it does not import the relative assertion being proved.

\subsubsection{The continuous relative diagonal}
\label{bv:c4:whole-strata:VII.2}
Set
\begin{equation}
 s(a)=1-\min\{j(a),1\},\qquad
 \Delta(a,t)=\bigl((a,s(a)t),(1-s(a))t\bigr).
 \label{bv:c4:whole-strata:eq:Q3.3}
\end{equation}
This has its values in $D\times I$. Indeed, if $j(a)<1$,
the first pair belongs to $\{j<1\}\times I$. If $j(a)\geq1$,
then $s(a)=0$ and the first pair is $(a,0)\in D$.
The ambient coordinate map to $(A\times I)\times I$ is
continuous and has image in $D\times I$, so it is continuous
with the required subspace topology. In particular there is
no separate discontinuity at $j=1$: there $s(a)t=0$, and the
same coordinate formula supplies the limit from both sides.

Define
\begin{equation}
 F_\rho(a,t)=g_\rho(\Delta(a,t)),\qquad
 \widetilde F(a,t)=G(\Delta(a,t)).
 \label{bv:c4:whole-strata:eq:Q3.4}
\end{equation}
The equalities which prove every required boundary condition are
\begin{equation}
 \begin{aligned}
 F_0(a,t)
  &=f\bigl(a,\min\{s(a)t+(1-s(a))t,1\}\bigr)=f(a,t),\\
 p\widetilde F(a,t)&=F_1(a,t),\\
 F_\rho(a,0)&=f(a,0),\qquad
 \widetilde F(a,0)=\lambda(a,0).
 \end{aligned}
 \label{bv:c4:whole-strata:eq:Q3.5}
\end{equation}
For $j(a)=0$, one has $s(a)=1$ and
$\Delta(a,t)=((a,t),0)$. Hence, for every $\rho,t$,
\begin{equation}
 F_\rho(a,t)=f(a,t),\qquad
 \widetilde F(a,t)=\lambda(a,t).
 \label{bv:c4:whole-strata:eq:Q3.6}
\end{equation}
Thus \eqref{bv:c4:whole-strata:eq:Q3.4} is a homotopy relative to
$A\times\{0\}\cup j^{-1}(0)\times I$, and the final lift agrees
with the prescribed lift on exactly that relative subset.
Control estimates for the already constructed $g_\rho$ restrict
along the continuous diagonal \eqref{bv:c4:whole-strata:eq:Q3.3}; no new pointwise displacement
is introduced by this restriction. The comparison point at each
$(a,t)$ is precisely $g(\Delta(a,t))=f(a,t)$, not a different
time of the original path.

\subsubsection{Literal failure of the printed diagonal}
\label{bv:c4:whole-strata:VII.3}
Keeping instead $s(a)=\min\{j(a),1\}$ gives $s=1$ when $j>1$.
For $t>0$, $(a,st)=(a,t)$ then lies outside $D$, so the stated
evaluation of $G$ is undefined. At $j=0$ it gives $s=0$ and
evaluates $G((a,0),t)$, which is an arbitrary lifted deformation
of the initial value; the source has supplied no identity with
the prescribed value $\lambda(a,t)$. Replacing only the maximum
in \eqref{bv:c4:whole-strata:eq:Q3.1} would therefore leave this second defect.

The source's finite induction and its approximate-lifting
statement remain the imported result. The formulas above supply the
two explicit parameter corrections in its relative passage,
including their domains, continuity, initial conditions, exact
relative equality and preservation of the specified control.

\space

\chapter{Collar choices and concordances}
\label{ch-collar-choices-and-concordances}

Brown's finite gluing method constructs a collar from a finite local
atlas, and Coste's compatible definable triangulation gives disjoint
conical neighborhoods of finitely many marked points.
The space of parametrized strict collars contracts by a comparison
of whole finite parameter families. Coning contracts the automorphisms
of a compact cone fixing its base pointwise and its vertex. Radial
compression gives
a contraction of strict outer faces in the Hausdorff topology, together
with their enclosed cone images. Finally, finite PL subdivisions and
transfer over real closed fields identify every homotopy group of the
specified PL concordance spaces under coefficient extension.

The mechanisms of the proofs are the following.
\begin{enumerate}
\item Convex interpolation gives the interval-automorphism contraction,
and conjugation by dilation confines every moving cone point to a
subcone whose radius tends to zero
(Theorem~\ref{thm-concordance-fibrewise-cone-automorphisms}).
\item A uniform collar depth and an explicit insertion of a strip compare
each finite family of strict collars with one fixed collar
(Theorem~\ref{thm-concordance-parametrized-strict-collars}).
\item A piecewise affine radial map compresses the interval containing
an outer face to radius one. Explicit radial bounds control the
Hausdorff distances of both the face and the enclosed image
(Theorem~\ref{thm:hausdorff-outer-contraction} and
Propositions~\ref{prop:hausdorff-compact-orbit}--\ref{prop:hausdorff-field-orbit}).
\item A finite first-order description transfers simultaneous
triangulations to the smaller field. Paired conical extensions preserve
the parameter and cancel on the fixed boundary throughout the resulting
homotopy (Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}).
\item Brown's spindle modification aligns two collars on a common
neighborhood, after which separated open images permit finite gluing
(Theorem~\ref{thm-concordance-finite-local-collar-gluing}).
\item Upper barycentric-coordinate level sets are explicit cones, and
lowering that coordinate supplies their extended exterior collars
(Theorem~\ref{thm-concordance-strict-pointed-cones}).
\end{enumerate}

\section{Strict collar choices and their automorphisms}
\label{sec-concordance-strict-collar-choices}

We work in a fixed o-minimal expansion of a real closed field \(K\).
In the definable statements, a compact set means a closed bounded
definable set. All maps and all finite parameter families are definable.
A family of embeddings over a finite compact parameter polyhedron \(P\)
is an embedding of total spaces over \(P\), with a continuous definable
inverse on its image. Thus a condition on a family always includes the
corresponding condition on its total map.

For a closed definable pair \((X,B)\), a \emph{strict collar} is an
embedding
\[
 c:B\times[0,1]\longrightarrow X,\qquad c(b,0)=b,
\]
whose image \(c(B\times[0,1))\) is open in \(X\), and which extends
to a collar embedding on \(B\times[0,2]\). In a family the image of
the collar interior is open in \(X\times P\), and an extension is
required on the total parameter space. The extension is a witness to
strictness, not additional marked data.

The simplicial set \(\operatorname{Col}^{\mathrm{rig}}(X,B)\) has
these families over the affine simplex \(\Delta_K^q\) as its
\(q\)-simplices. Its operators are pullbacks along the affine simplex
maps. Contractibility of this simplicial set means contractibility of
its geometric realization. A finite simplex family is always interpreted
by its actual total maps, rather than by a set of unrelated pointwise
choices. We use the same convention for the simplicial groups below.

For a nonempty compact definable \(Y\subset K^N\), we use the
concrete cone
\[
 CY=\{(ry,r):y\in Y,\ 0<r\le1\}\cup\{0\},
 \qquad q:Y\times[0,1]\longrightarrow CY,\quad q(y,r)=(ry,r).
\]
Its vertex is \(o=0\), and its base is \(Y\times\{1\}\).
The quotient notation for this cone has the following precise meaning:
every continuous definable map \(f:Y\times[0,1]\to Z\) into an
affine definable space, constant on the bottom, factors uniquely as
\(\bar f q\) with \(\bar f\) continuous and definable. At positive
height, \(\bar f(a,r)=f(a/r,r)\). For continuity at the vertex,
write \(z_0\) for the constant value on the bottom. For each
\(\varepsilon>0\), the bad set
\(\{(y,r):\|f(y,r)-z_0\|_\infty\ge\varepsilon\}\)
is closed, bounded, definable, and disjoint from the bottom. Its
height has a positive minimum when the set is nonempty, by
\cite[Theorem~3.4 and Corollary~3.6, pp.~26--27]{CosteHardt}.
This proves continuity of \(\bar f\) at the vertex; surjectivity of
\(q\) proves uniqueness. All cone formulas below use this actual model.
We set \(C\varnothing=\{o\}\). A base-pointwise cone
automorphism fixes every point of this base and fixes \(o\).

For a definable homeomorphism \(a:Y\to Y'\) between nonempty
compact definable bases, the actual induced cone map is
\[
 C(a)(z,r)=(r a(z/r),r)\quad(r>0),\qquad C(a)(o)=o.
\tag{SC0}\label{eq:concordance-cone-transport}
\]
A bound \(L\ge1\) on \(Y'\) gives
\(\|C(a)(z,r)\|_\infty\le Lr\), so the map is continuous
at the vertex. The same argument with a bound on \(Y\) applies to
its inverse \(C(a^{-1})\). Direct substitution gives both inverse
identities and \(C(ab)=C(a)C(b)\) whenever the maps compose.
For total definable families with these same fixed compact bases,
the bound is independent of the parameter and proves total continuity.

\begin{theorem}[Fiberwise collar and base-pointwise cone automorphisms]
\label{thm-concordance-fibrewise-cone-automorphisms}
For every compact definable \(B\), the simplicial group of
automorphisms
\[
 (b,t)\longmapsto(b,h(b,t))\quad\hbox{of }B\times[0,1],
 \qquad h(b,0)=0,\quad h(b,1)=1,
\]
is contractible. For every compact definable \(Y\), the simplicial
group of base-pointwise cone automorphisms of \(CY\) is contractible.
Both contractions act on every stipulated finite parameter family and
are stationary at the identity.
\end{theorem}
\sourcecredit{\citet[Theorem~3.4 and Corollary~3.6, pp.~26--27]{CosteHardt}; \citet[Proposition~3.22(i) and its proof, pp.~37--38]{CMRourkeSanderson1972}.}

\begin{proof}
Let \(p\in P\) be the parameter of a family of the first kind.
Each map \(t\mapsto h_p(b,t)\) is strictly increasing: it is an
interval homeomorphism fixing both endpoints. Define
\[
 h_{p,s}(b,t)=(1-s)h_p(b,t)+st,\qquad 0\le s\le1.
\tag{SC1}
\]
For \(t<t'\), both differences in the convex combination are
positive. Thus \(h_{p,s}(b,-)\) is strictly increasing, retains the
two endpoints, and is onto the interval by the definable intermediate
value property. The inverse sends \((b,v,p,s)\) to the unique
\((b,t,p,s)\) satisfying
\[
 (1-s)h_p(b,t)+st=v.
\tag{SC2}
\]
Its graph is definable. The total map in (SC1), including \(p,s\),
is a continuous definable bijection of closed bounded definable sets,
and is a homeomorphism. To see the inverse-continuity assertion
directly in the definable category, the image of each closed definable
subset of its domain is closed and bounded by definable compactness;
the inverse therefore has closed inverse images of closed definable
sets. These compactness facts are the ones in
\cite[Theorem~3.4 and Corollary~3.6, pp.~26--27]{CosteHardt}.
This proves total inverse continuity. Formula (SC1) begins with the
given family, ends with the identity, and fixes the identity throughout.

For the cone assertion choose \(L\ge1\) with
\(\|y\|_\infty\le L\) on \(Y\). Write
\(D_s([y,r])=[y,sr]\). For \(s>0\) put
\[
 A_s(g_p)(x)=
 \begin{cases}
 D_sg_pD_s^{-1}(x),&x\in C_sY,\\
 x,&x\notin C_sY,
 \end{cases}
 \qquad A_0(g_p)=\operatorname{id}.
\tag{SC3}
\]
At radius \(s\) the first branch is the identity because \(g_p\)
fixes the base pointwise. It maps \(C_sY\) onto itself. The inverse
on that subcone is \(D_sg_p^{-1}D_s^{-1}\), and outside it is the
identity; hence it is exactly \(A_s(g_p^{-1})\). Both branches fix
the vertex. Away from \(s=0\), these formulas and the pasting at
radius \(s\) prove joint continuity in \((x,p,s)\).

In the embedded cone, every point of \(C_sY\) has norm at most
\(Ls\). Both the domain and image of the part on which (SC3) can
move a point lie in this subcone. Therefore
\[
 \|A_s(g_p)(x)-x\|_\infty\le2Ls
\tag{SC4}
\]
for every \(x,p\). The same estimate holds for the inverse.
It proves joint continuity at \(s=0\), uniformly in all parameter
values, over the ordered field as well as over the real numbers.
Now \(A_1(g_p)=g_p\), so \(A_{1-u}(g_p)\), \(0\le u\le1\),
is the required contraction. It is stationary when \(g_p\) is the
identity. This is the Alexander contraction on the embedded cone;
Alexander's coning method is described in
\cite[Proposition~3.22(i) and its proof, pp.~37--38]{CMRourkeSanderson1972}.
The uniform bound (SC4) supplies its asserted extension to whole finite
families over the ordered field. For the empty base the cone has one point and the group has one
element.

The formulas commute with every pullback of parameter simplices.
Triangulating a parameter prism \(\Delta_K^q\times[0,1]\) and
restricting the total maps to its affine simplex charts gives the
corresponding simplicial homotopies. Their restrictions agree on common
faces. They therefore induce the asserted contractions of the
geometric realizations.
\end{proof}

The role of the base and vertex markings has an exact description.
Fix a cone image \(C\) with distinguished vertex \(v\), and a
base-pointwise parametrization \(\psi_0:CY\to C\) satisfying
\(\psi_0(o)=v\). For another parametrization \(\psi\) carrying
the base onto the same base and satisfying \(\psi(o)=v\), put
\[
 h=\psi_0^{-1}\psi,\qquad a=h|_Y,
 \qquad k=h\,C(a^{-1}).
\tag{SC5}
\]
Then \(h(o)=\psi_0^{-1}(v)=o\), and \(C(a^{-1})(o)=o\).
Thus \(k\) fixes the base pointwise, fixes \(o\), and satisfies
\(h=kC(a)\). The two inverse maps
\[
 \psi\longmapsto(k,a),\qquad
 (k,a)\longmapsto\psi_0kC(a)
\tag{SC6}
\]
identify the vertex-preserving, setwise-base parametrization simplicial
set with
\[
\operatorname{Homeo}_{\mathrm{def}}(CY;Y\text{ pointwise},o)
\times\operatorname{Homeo}_{\mathrm{def}}(Y).
\]
The identities in both directions hold on total parameter spaces.
The contraction just proved acts on the first factor while leaving
the second fixed.

\begin{theorem}[Parametrized strict collars]
\label{thm-concordance-parametrized-strict-collars}
Let \((X,B)\) be a compact definable pair admitting a strict collar.
Then \(\operatorname{Col}^{\mathrm{rig}}(X,B)\), with the total
family convention above, is contractible.
\end{theorem}
\sourcecredit{\citet[Theorem~2 and its proof, pp.~123--124]{BVcArmstrong1970}; \citet[Theorem~4.5 and Lemma~4.6, pp.~346--347]{HatcherAT}.}

\begin{proof}
Fix one strict collar \(c\). We construct the comparison for an
arbitrary finite compact parameter family \(d_p\), \(p\in P\).
The collar-comparison method is due to Lashof as credited by Armstrong
\cite[Theorem~2 and its proof, pp.~123--124]{BVcArmstrong1970}.
The following finite formulas give the parameter maps and their
inverses for the stated definable spaces.

The inverse image under \((b,t,p)\mapsto d_p(b,t)\) of
\(c(B\times[0,1))\) is an open definable neighborhood of
\(B\times\{0\}\times P\). Its complement in the closed bounded
parameter product, when nonempty, has positive distance from that
bottom face. Choose \(0<\epsilon<1/2\) small enough that
\[
 d_p(B\times[0,2\epsilon])\subset c(B\times[0,1))
 \qquad(p\in P).
\tag{SC7}
\]
When the complement is empty any sufficiently small positive
\(\epsilon\) works. Define
\[
 k_p(b,t)=c^{-1}d_p(b,\epsilon t),\qquad 0\le t\le1.
\tag{SC8}
\]
This is a strict collar of the bottom in \(B\times[0,1]\), with
image disjoint from the top. Its extension to \(t\le2\) is given
by the same formula and (SC7). Its total inverse on the image is
obtained by restricting the inverse of \(d\), dividing its interval
coordinate by \(\epsilon\), and composing with \(c\).

For \(0\le s\le1\), define the interval-coordinate homeomorphism
\[
 F_s(b,t)=(b,(1+s)t-s):B\times[0,1]\longrightarrow B\times[-s,1],
 \qquad
 F_s^{-1}(b,u)=\left(b,\frac{u+s}{1+s}\right).
\tag{SC9}
\]
On its target cylinder define
\[
 \begin{aligned}
 G_{p,s}(b,u)&=k_p\left(b,\frac{u+s}{1+s}\right)
       &&(-s\le u\le0),\\
 G_{p,s}(k_p(b,v))&=k_p\left(b,\frac{v+s}{1+s}\right)
       &&(0\le v\le1),
 \end{aligned}
\tag{SC10}
\]
and use the identity outside the small collar in the nonnegative
cylinder. At \(u=0\) the first branch agrees with the second at
\(v=0\), because \(k_p(b,0)=(b,0)\). At \(v=1\) the second
branch agrees with the outside identity. These are the boundaries
between the three regions, by the collar-interior condition.

The first branch fills the small-collar levels
\([0,s/(1+s)]\); the second fills \([s/(1+s),1]\). The inverse
on a point \(k_p(b,w)\) is
\[
 G_{p,s}^{-1}(k_p(b,w))=
 \begin{cases}
 (b,(1+s)w-s),&0\le w\le s/(1+s),\\
 k_p(b,(1+s)w-s),&s/(1+s)\le w\le1,
 \end{cases}
\tag{SC11}
\]
and is the identity outside the small collar. At their joint the two
values are \((b,0)=k_p(b,0)\), and at the outer boundary they agree
with the outside identity. Substitution into (SC10) gives both inverse
identities on every branch. Pasting on the closed pieces of the total
parameter domains proves joint continuity of both maps, including
\(s=0\). Thus
\[
 K_{p,s}=G_{p,s}F_s,
 \qquad K_{p,s}^{-1}=F_s^{-1}G_{p,s}^{-1}
\tag{SC12}
\]
is a family of cylinder homeomorphisms fixing both ends. We have
\(K_{p,0}=\operatorname{id}\); at \(s=1\) and \(0\le t\le1/2\),
the first branch of (SC10), evaluated at \(2t-1\), gives
\[
 K_{p,1}(b,t)=k_p(b,t).
\tag{SC13}
\]

Define an ambient homeomorphism \(J_{p,s}\) of \(X\) by
\(cK_{p,s}c^{-1}\) on \(c(B\times[0,1])\) and by the identity
on \(X\setminus c(B\times[0,1))\). These are closed sets covering
\(X\); on their intersection the first map fixes the top and is
the identity. Its inverse uses \(K_{p,s}^{-1}\) on that same collar
and the identity outside. The same pasting on total parameter spaces
proves the family assertions. The bottom is fixed pointwise.

The following three paths of embeddings have matching endpoints:
\[
 \begin{aligned}
 c(b,(1-u/2)t),&\qquad 0\le u\le1,\\
 J_{p,s}(c(b,t/2)),&\qquad 0\le s\le1,\\
 d_p\bigl(b,(\epsilon/2+(1-\epsilon/2)u)t\bigr),
       &\qquad 0\le u\le1.
 \end{aligned}
\tag{SC14}
\]
The first goes from \(c\) to \(c_{1/2}\). At the endpoint of the
second, (SC8) and (SC13) give
\[
 J_{p,1}(c(b,t/2))=c(k_p(b,t/2))=d_p(b,\epsilon t/2),
\tag{SC15}
\]
which is the beginning of the third path. The third ends with \(d_p\).
Every embedding on the first and third paths extends to interval
length two using the corresponding original extension: all scale
factors lie in \((0,1]\). The middle path extends by applying the
ambient homeomorphism to the extension of \(c_{1/2}\). The open
collar-interior condition is preserved in each of these constructions,
on total parameter spaces. Concatenation proves that the entire
finite family is homotopic to the constant reference family.

We explain explicitly the finite simplicial application. A finite
collection of parameter simplices with matching faces gives a
continuous family by gluing their defining maps and inverses. The
openness of its collar interior follows on this finite closed cover
of the parameter space: the complements of the open collar interiors
are closed on each closed piece and their finite union is closed.
The uniform choice (SC7) can therefore be made for the glued family.
The formulas (SC8)--(SC15) use only its given collar maps on
\(0\le t\le1\), and so agree on every parameter face. A strict
extension on each original simplex witnesses the strictness of each
new simplex; extensions beyond the marked interval are not chosen
data and need not agree there. Restrict the formulas to a finite
prism triangulation of each parameter simplex times the homotopy
interval. This yields the actual compatible simplices of the
homotopy.

Any map from a finite sphere to a simplicial realization is homotopic
to a map through finitely many simplices, followed by such a finite
subdivision. The preceding construction nullhomotopes it. The
realization is nonempty, all its homotopy groups vanish, and a
simplicial realization is a CW complex. Whitehead's theorem
\cite[Theorem~4.5 and Lemma~4.6, pp.~346--347]{HatcherAT}, applied
to its map to a point, proves contractibility. For \(B=\varnothing\)
there is just one collar and the assertion holds directly.
\end{proof}

The formulas in (SC9)--(SC15) assert definable joint continuity with
the displayed inverses. Their use above does not require a jointly
PL isotopy: the product \((1+s)t\) in (SC9) is explicitly retained.
The coefficient-extension theorem below uses separately defined
jointly PL families and gives its own PL constructions.

\section{Finite local collar atlases over a real closed field}
\label{sec-concordance-finite-collar-gluing}

We give the finite maps behind Brown's collar-gluing argument
\cite[Lemmas~1--4, pp.~333--337]{BVcBrown1962}. Brown works with
metric spaces. The formulas below use distances between definable
sets, finitely many pastings, and affine changes of a collar coordinate.
We verify their inverses and continuity in the ordered-field topology.

\begin{theorem}[Finite definable collar atlases]
\label{thm-concordance-finite-local-collar-gluing}
Let \(K\) be a real closed field with a fixed o-minimal expansion,
let \(X\) be a definable subset of an affine space over \(K\),
and let \(B\subset X\) be closed and definable. Suppose finitely
many relatively open definable subsets \(U_i\subset B\) cover
\(B\), with definable homeomorphisms
\[
 h_i:U_i\times[0,1)\longrightarrow V_i\subset X,
 \qquad h_i(b,0)=b,
\]
onto open subsets \(V_i\) of \(X\). There is a definable open
collar \(h:B\times[0,1)\to X\). When \(X\) and \(B\)
are closed and bounded, its restriction after rescaling gives a
strict closed collar with a displayed extension to \([0,2]\).
\end{theorem}
\sourcecredit{\citet[Lemmas~1--4, pp.~333--337]{BVcBrown1962}.}

\begin{proof}
All distances in this proof are for the supremum norm on the
indicated affine space, restricted to its definable subspace. For
a definable \(A\subset M\), write
\[
 \delta_A^M(x)=
 \begin{cases}
 \min\{1,\inf_{a\in A}\|x-a\|_\infty\},&A\ne\varnothing,\\
 1,&A=\varnothing.
 \end{cases}
\tag{LG1}
\]
The infimum exists in \(K\): the set of distances is definable,
nonempty and bounded below, and a real closed o-minimal structure
is definably complete. The same formula, with its infimum expressed
by lower-bound quantifiers, proves definability. The triangle
inequality gives
\(\left|\delta_A^M(x)-\delta_A^M(y)\right|
\le\|x-y\|_\infty\), including the truncation at one.
Thus these functions are continuous. For a relatively open
\(O\subset M\), \(\delta_{M\setminus O}^M(x)>0\) at every
\(x\in O\), by its relative open-ball neighborhood. No compactness
of the underlying ordered-field topology is used here.

\paragraph{Compression to a product collar.}
Put \(J=[0,1)\) and \(Z=B\times J\). Suppose \(N\subset Z\)
is open, contains \(B\times\{0\}\), and
\(f:N\to X\) is a definable homeomorphism onto an open subset,
with \(f(b,0)=b\). Set
\[
 \gamma(b)=\tfrac14\delta_{Z\setminus N}^Z(b,0),\qquad
 T(b,t)=(b,t\gamma(b)).
\tag{LG2}
\]
Then \(0<\gamma(b)\le1/4\). The image
\(N_\gamma=\{(b,r):0\le r<\gamma(b)\}\) is open in \(Z\)
and lies in \(N\), because every such point has distance less
than \(\delta_{Z\setminus N}^Z(b,0)\) from \((b,0)\).
The inverse of \(T:B\times J\to N_\gamma\) is
\((b,r)\mapsto(b,r/\gamma(b))\), continuous since its denominator
is positive. Therefore \(fT\) is the desired open product collar.
This is the explicit compression in Brown's Lemma~1.

\paragraph{Spindles and their collapse.}
For an open \(U\subset B\), choose a continuous definable
\(\lambda:B\to[0,1/4]\) which is positive exactly on \(U\).
Its spindle is
\[
 S(U,\lambda)=\{(b,t)\in Z:b\in U,\ 0\le t<\lambda(b)\}.
\tag{LG3}
\]
It is open in \(Z\). Given an open \(O\subset Z\) containing
\(U\times\{0\}\), one possible height is
\[
 \lambda(b)=\tfrac14\min\{
       \delta_{B\setminus U}^B(b),
       \delta_{Z\setminus O}^Z(b,0)\}.
\tag{LG4}
\]
It has the required zero set, and its spindle lies in \(O\).
Define continuous maps on \(Z\) by
\[
 \pi_\lambda(b,t)=
 \begin{cases}
 (b,0),&0\le t\le\lambda(b)/2,\\
 (b,2t-\lambda(b)),&\lambda(b)/2\le t\le\lambda(b),\\
 (b,t),&t\ge\lambda(b),
 \end{cases}
\tag{LG5}
\]
and
\[
 \tau_\lambda(b,t)=
 \begin{cases}
 (b,(t+\lambda(b))/2),&0\le t\le\lambda(b),\\
 (b,t),&t\ge\lambda(b).
 \end{cases}
\tag{LG6}
\]
The formulas agree at every joint, including where \(\lambda=0\).
They give
\[
 \pi_\lambda\tau_\lambda=\operatorname{id}_Z,
 \qquad
 \tau_\lambda\pi_\lambda
       =\operatorname{id}\quad\hbox{on }Z\setminus S(U,\lambda/2).
\tag{LG7}
\]
Thus the restriction of \(\pi_\lambda\) to the last complement
is a homeomorphism onto \(Z\), with inverse \(\tau_\lambda\).
Both are the identity off \(S(U,\lambda)\). Equations (LG5)--(LG7)
are Brown's spindle collapse and the inverse of its restricted map.

\paragraph{Making a transition map the identity near a closed set.}
Let \(N\subset Z\) be a spindle over \(U\), and suppose
\(f:\overline N\to f(\overline N)\subset Z\) is a
homeomorphism which extends to a homeomorphism on an open
neighborhood of \(\overline N\). Suppose further that
\(f(b,0)=(b,0)\) for \(b\in\overline U\), with closures taken
relative to \(B\) or \(Z\). In particular \(f(N)\) is open.
Choose (LG4) for \(O=N\cap f(N)\). Then
\(S(U,\lambda)\subset N\cap f(N)\).

Write \(A_0=\overline N\cap\{t\le\lambda(b)/2\}\) and
\(A_1=\overline N\cap\{t\ge\lambda(b)/2\}\). They are
closed and cover \(\overline N\). On them define
\[
 f'(x)=
 \begin{cases}
 x,&x\in A_0,\\
 \tau_\lambda f\pi_\lambda(x),&x\in A_1.
 \end{cases}
\tag{LG8}
\]
The collapse \(\pi_\lambda\) maps \(A_1\) homeomorphically
onto \(\overline N\): all of its changes lie in the spindle
already contained in \(N\), and (LG7) gives the inverse there.
Similarly \(\tau_\lambda\) maps \(f(\overline N)\)
homeomorphically onto
\(f(\overline N)\cap\{t\ge\lambda(b)/2\}\), since
\(S(U,\lambda)\subset f(N)\). On the overlap in (LG8),
the point \((b,\lambda(b)/2)\) is collapsed to \((b,0)\),
fixed by \(f\), and returned to itself by \(\tau_\lambda\).
When \(\lambda(b)=0\), an overlap point in \(\overline N\)
has \(b\in\overline U\), so it too is fixed.

Here are the exact closed pieces for the inverse. Write
\[
 B_0=A_0=\overline{S(U,\lambda/2)},\qquad
 B_1=f(\overline N)\cap\{(b,t):t\ge\lambda(b)/2\}.
\tag{LG8a}
\]
The equality describing \(A_0\) follows from the continuity of
\(\lambda\), its positivity exactly on \(U\), and
\(S(U,\lambda)\subset N\). At a base point of \(U\), the
closure of the half-spindle has heights from zero to
\(\lambda(b)/2\); over \(\overline U\setminus U\) it has
only height zero, and over \(B\setminus\overline U\) it is empty.
For a point of \(B_0\) over \(U\), its height is strictly less
than \(\lambda(b)\), so it belongs to \(f(N)\). Over
\(\overline U\setminus U\), it is a bottom point fixed by
\(f\), hence belongs to \(f(\overline N)\). Thus \(B_0\)
and \(B_1\) are closed subsets of \(f(\overline N)\).
They cover that space: a point outside \(B_1\) has
\(t<\lambda(b)/2\), and therefore lies in the half-spindle.
Their intersection consists of the graph
\((b,\lambda(b)/2)\) for \(b\in U\), together with
\((\overline U\setminus U)\times\{0\}\).

Define
\[
 g(y)=
 \begin{cases}
 y,&y\in B_0,\\
 \tau_\lambda f^{-1}\pi_\lambda(y),&y\in B_1.
 \end{cases}
\tag{LG8b}
\]
On \(B_0\cap B_1\), the latter formula collapses to the
bottom point, which \(f^{-1}\) fixes, and returns to the
original point. This also holds at height zero on
\(\overline U\setminus U\). Hence the two branches agree.
The restrictions
\(\pi_\lambda:A_1\to\overline N\) and
\(\tau_\lambda:f(\overline N)\to B_1\) are the
homeomorphisms already established above. Consequently the
second branch in (LG8b) is exactly the inverse of
\(\tau_\lambda f\pi_\lambda:A_1\to B_1\).
The first branches are identities on \(A_0=B_0\), so
\(gf'=\operatorname{id}_{\overline N}\) and
\(f'g=\operatorname{id}_{f(\overline N)}\) on both pieces.
Closed pasting proves continuity of \(g\) and \(f'\).
In particular, the identity branch of the inverse has domain
\(B_0\), not the entire sublevel set
\(f(\overline N)\cap\{t\le\lambda(b)/2\}\): the latter
can contain bottom points over \(B\setminus\overline U\).
Thus \(f'\) is a homeomorphism with exactly the same image
as \(f\), and is the identity on \(S(U,\lambda/2)\). If \(x\in\overline N\setminus N\),
neither \(x\) nor \(f(x)\) belongs to \(S(U,\lambda)\),
because that spindle is contained in both \(N\) and \(f(N)\).
Consequently \(f'(x)=f(x)\). These are the three relative
properties required in Brown's Lemma~2.

\paragraph{Aligning two collars.}
Suppose \(U_1,U_2\subset B\) are open and carry open collars
\(h_i:U_i\times J\to X\). Let \(K_0\subset U_1\cap U_2\)
be closed in \(B\). Choose
\[
 U=\{b\in B:
  \delta_{K_0}^B(b)<\tfrac13\delta_{B\setminus(U_1\cap U_2)}^B(b)\}.
\tag{LG9}
\]
For \(K_0\ne\varnothing\), this gives
\(K_0\subset U\subset\overline U\subset U_1\cap U_2\).
Indeed a point of \(K_0\) has zero first distance and positive
second distance. On \(\overline U\) the non-strict inequality
holds; a point outside the overlap would force both distances to
vanish and hence belong to the closed set \(K_0\), a contradiction.
When \(K_0=\varnothing\), take \(U=\varnothing\).

The set
\[
 O=h_2^{-1}\bigl(h_1(U_1\times J)\bigr)\subset U_2\times J
\]
is open in \(Z\) and contains \(\overline U\times\{0\}\).
Set
\[
 \nu(b)=\tfrac14\min\{\delta_{B\setminus U}^B(b),
                         \delta_{Z\setminus O}^Z(b,0)\},
 \qquad N=S(U,\nu).
\tag{LG10}
\]
Then \(\overline N\subset O\). At a point with base in \(U\),
its height is at most \(\nu(b)\), which is strictly smaller than
the distance to \(Z\setminus O\); at a point over
\(\overline U\setminus U\), its height is zero and it lies
in \(O\) by construction. Thus
\[
 f=h_1^{-1}h_2:\overline N\longrightarrow Z
\tag{LG11}
\]
has exactly the hypotheses of the preceding modification; its
open extension is the same transition map on \(O\). Let \(f'\)
be (LG8), and write \(V=S(U,\lambda/2)\) for its identity
neighborhood. Modify the second collar by
\[
 h'_2(x)=
 \begin{cases}
 h_1f'(x),&x\in\overline N,\\
 h_2(x),&x\in(U_2\times J)\setminus N.
 \end{cases}
\tag{LG12}
\]
The two branches agree on \(\overline N\setminus N\) by
\(f'=f\). Also
\(h_1f'(\overline N)=h_1f(\overline N)=h_2(\overline N)\).
Its inverse on this image is \((f')^{-1}h_1^{-1}\), and on
\(h_2((U_2\times J)\setminus N)\) it is \(h_2^{-1}\).
They agree on their common boundary. Both domains and both image
domains are closed in the corresponding total spaces. These
identities prove that (LG12) is a homeomorphism onto exactly
\(h_2(U_2\times J)\), fixes the bottom, and satisfies
\[
 h'_2|_V=h_1|_V.
\tag{LG13}
\]
The neighborhood \(V\) contains \(K_0\times\{0\}\).
For \(K_0=\varnothing\), use the unchanged second collar and
\(V=\varnothing\). This realizes Brown's Lemma~3 with its
actual image and inverse.

\paragraph{The union of two collared opens.}
We may now replace \(B\) by \(U_1\cup U_2\). Put
\(d_i(b)=\delta_{B\setminus U_i}^B(b)\), and set
\[
 O_i=\{b\in B:3d_i(b)>d_1(b)+d_2(b)\}.
\tag{LG14}
\]
Their union is \(B\), since the larger of two positive-sum
numbers is at least half the sum. On \(\overline O_i\) the
non-strict inequality gives \(d_i>0\), so
\(\overline O_i\subset U_i\). Let
\[
 K_0=\overline O_1\cap\overline O_2,\qquad
 A_1=O_1\setminus\overline O_2,\qquad
 A_2=O_2\setminus\overline O_1.
\tag{LG15}
\]
The sets \(A_1,A_2\) are open in \(B\); together with \(K_0\)
they cover \(B\). A point of \(A_1\) is not in the closure
in \(X\) of \(A_2\), because it is in the relatively open
set \(O_1\) and \(A_2\) is disjoint from \(O_1\).
The reverse assertion also holds. Apply (LG9)--(LG13) to \(K_0\).
The following open subsets of \(X\) are disjoint:
\[
 \begin{aligned}
 W_1&=h_1(U_1\times J)\cap
   \{x:3\delta_{A_1}^X(x)<\delta_{A_2}^X(x)\},\\
 W_2&=h'_2(U_2\times J)\cap
   \{x:3\delta_{A_2}^X(x)<\delta_{A_1}^X(x)\}.
 \end{aligned}
\tag{LG16}
\]
They contain \(A_1,A_2\), respectively. Empty \(A_i\) cause
no problem with the convention (LG1).

Choose spindles \(V_1,V_2\) over \(A_1,A_2\) using (LG4),
small enough that \(h_1(V_1)\subset W_1\) and
\(h'_2(V_2)\subset W_2\). Explicitly the open sets used in
(LG4) are \(h_1^{-1}(W_1)\) and \((h'_2)^{-1}(W_2)\),
viewed as open subsets of \(Z\). Then
\(N_0=V_1\cup V_2\cup V\) is open in \(Z\) and contains
\(B\times\{0\}\). Define
\[
 H(x)=
 \begin{cases}
 h_1(x),&x\in V_1,\\
 h'_2(x),&x\in V_2,\\
 h_1(x)=h'_2(x),&x\in V.
 \end{cases}
\tag{LG17}
\]
The formulas agree on all overlaps by (LG13). Images of \(V_1\)
and \(V_2\) are disjoint by (LG16). If an image from \(V\)
equals one from \(V_i\), injectivity of the corresponding
collar implies equality of the original points. Hence \(H\) is
injective. Each image \(H(V_i)\) and \(H(V)\) is open in \(X\).
The inverse is \(h_1^{-1}\) on \(H(V_1)\cup H(V)\) and
\((h'_2)^{-1}\) on \(H(V_2)\); their values agree on overlaps
by that injectivity. Open pasting proves continuity of both \(H\)
and its inverse. It fixes the bottom pointwise. Applying (LG2)
to \(H:N_0\to X\) gives an open collar of \(U_1\cup U_2\).
This proves the finite two-set step, including disjoint opens.

\paragraph{Finite induction and the strict extension.}
Apply the two-set construction first to \(U_1,U_2\), then to
their union and \(U_3\), and continue through the given finite
list. Every intermediate domain is a definable open subset of the
original \(B\), and the two-set proof uses only its relative
topology, so each step has the required hypotheses. The final
collar is a definable homeomorphism
\(h:B\times[0,1)\to h(B\times[0,1))\), with open image.
No infinite union or limiting composition occurs.

When \(B\) is closed and bounded, put
\[
 c(b,t)=h(b,t/3)\quad(0\le t\le1),\qquad
 \widehat c(b,t)=h(b,t/3)\quad(0\le t\le2).
\tag{LG18}
\]
These are embeddings, and their inverses multiply the second
coordinate of \(h^{-1}\) by three. The image of \(c\) is
closed and bounded by definable compactness, while
\(c(B\times[0,1))=h(B\times[0,1/3))\) is open in \(X\).
The displayed \(\widehat c\) supplies the required exterior
extension. Thus \(c\) is a strict closed collar. For the empty
boundary use the empty collar throughout.
\end{proof}

\section{Strict cones at finitely many marked points}
\label{sec-concordance-strict-pointed-cones}

Here a compact definable set is a closed and bounded definable
subset of an affine space over the fixed real closed field \(K\).
The cone on a nonempty compact definable \(Y\subset K^m\) has the
concrete model
\[
 CY=\{(ty,t):y\in Y,\ 0<t\le1\}\cup\{(0,0)\}.
\tag{CN1}
\]
Its base is identified with \(Y\times\{1\}\), and its vertex is
\((0,0)\). Put \(C\varnothing=\{o\}\).

\begin{theorem}[Strict pointed cones]
\label{thm-concordance-strict-pointed-cones}
Every compact definable pointed space \((X,o)\) has a strict closed
conical neighborhood of \(o\). More generally, finitely many distinct
marked points have pairwise disjoint such neighborhoods. An isolated
marked point has the strict cone with empty outer face.
\end{theorem}
\sourcecredit{\citet[Theorem~4.4 and its proof, pp.~42--44]{CosteHardt}.}

\begin{proof}
Apply definable triangulation, compatibly with the finitely many
singleton marked sets
\cite[Theorem~4.4 and its proof, pp.~42--44]{CosteHardt}.
This gives a finite simplicial complex \(L\) and a definable
homeomorphism
\[
 \Phi:|L|_K\longrightarrow X
\tag{CN2}
\]
such that every marked point is the image of a vertex. Indeed a
singleton which is a union of images of open simplices must be
the image of one zero-dimensional simplex. We first work in
\(|L|_K\).

For a vertex \(v\), let \(\lambda_v\) be its barycentric coordinate
on every simplex containing \(v\), and let it be zero on the other
simplices. These formulas agree on their common faces. Thus
\(\lambda_v\) is a continuous piecewise affine function on
\(|L|_K\). Choose \(1/2<\epsilon<1\), and set
\[
 C_v=\{x:\lambda_v(x)\ge\epsilon\},\qquad
 Y_v=\{x:\lambda_v(x)=\epsilon\},\qquad
 E_v=\{x:\lambda_v(x)\le\epsilon\}.
\tag{CN3}
\]
The sets are closed and bounded. Also
\(C_v\setminus Y_v=\{\lambda_v>\epsilon\}\) is open in
\(|L|_K\) and contains \(v\).

When \(v\) is not isolated, define a map from (CN1) by
\[
 \psi_v(ty,t)=v+t(y-v)\quad(t>0),\qquad
 \psi_v(0,0)=v .
\tag{CN4}
\]
This is the restriction of the affine map
\((a,t)\mapsto v+a-tv\), and hence is continuous at the vertex
as well. Each segment from \(v\) to \(y\in Y_v\) lies in a
simplex containing \(v\), and
\[
 \lambda_v\bigl(v+t(y-v)\bigr)=1-t(1-\epsilon).
\tag{CN5}
\]
For \(x\in C_v\setminus\{v\}\), put
\[
 t(x)=\frac{1-\lambda_v(x)}{1-\epsilon},\qquad
 y(x)=v+\frac{x-v}{t(x)}.
\tag{CN6}
\]
Here \(0<t(x)\le1\), and barycentric coordinates in a simplex
containing \(x,v\) show that \(y(x)\) lies in that simplex and
has coordinate \(\epsilon\). Thus \(y(x)\in Y_v\). Equations
(CN5)--(CN6) prove both inverse identities. The inverse into
the concrete cone is
\[
 x\longmapsto
 \bigl(x-(1-t(x))v,t(x)\bigr).
\tag{CN7}
\]
This formula also has value \((0,0)\) at \(v\), and is continuous
there. It proves continuity of the inverse without dividing by a
quantity tending to zero. Therefore \(\psi_v:CY_v\to C_v\)
is a definable homeomorphism. At \(t=1\) it fixes the base.

An exterior collar of \(Y_v\) in \(E_v\) is given, with an
extension already included, by
\[
 \begin{split}
 \chi_v:Y_v\times[0,2]&\longrightarrow E_v,\\
 \chi_v(y,s)&=
 v+\left(1+\frac{\epsilon s}{4(1-\epsilon)}\right)(y-v).
 \end{split}
\tag{CN8}
\]
To check its domain, write \(y=\epsilon v+(1-\epsilon)z\)
in a simplex containing \(v\), where \(z\) lies in its face
opposite \(v\). Then
\[
 \chi_v(y,s)=
 \epsilon(1-s/4)v+
 \bigl(1-\epsilon+\epsilon s/4\bigr)z .
\tag{CN9}
\]
Both coefficients are nonnegative and sum to one for
\(0\le s\le2\). Thus the entire collar stays in that simplex.
Its image is exactly
\(\{\epsilon/2\le\lambda_v\le\epsilon\}\), and its inverse is
\[
 s(x)=\frac{4(\epsilon-\lambda_v(x))}{\epsilon},\qquad
 y(x)=v+
 \frac{x-v}{1+\epsilon s(x)/(4(1-\epsilon))}.
\tag{CN10}
\]
The denominators are positive, and substituting into (CN8)
gives \(x\); substituting (CN8) into (CN10) gives \((y,s)\).
These formulas give a continuous definable inverse. On
\(Y_v\times[0,1)\), its image is
\(\{3\epsilon/4<\lambda_v\le\epsilon\}\), which is open in
\(E_v\). Hence the restriction to \([0,1]\) is a strict
closed exterior collar, with the displayed extension to
\([0,2]\). Formula (CN8) is used as a definable formula;
no assertion that this product formula is jointly PL is needed.

If \(v\) is isolated, \(\lambda_v\) has value one at \(v\)
and zero elsewhere. Hence \(Y_v=\varnothing\), \(C_v=\{v\}\),
and \(C_v\setminus Y_v\) is open. The exterior collar is empty.
This is precisely the convention \(C\varnothing=\{o\}\).

For two different marked vertices \(v,w\), one has
\(\lambda_v+\lambda_w\le1\) on every simplex. Since
\(2\epsilon>1\), their sets \(C_v,C_w\) are disjoint.
The same choice of \(\epsilon\) therefore works for the whole
finite marked set.

Finally transport the neighborhoods by (CN2). The base-fixed
cone parametrization on the actual outer face
\(Y=\Phi(Y_v)\) is
\[
 (t y,t)\longmapsto
 \Phi\!\left(v+t\bigl(\Phi^{-1}(y)-v\bigr)\right),
\qquad y\in Y,
\tag{CN11}
\]
with the vertex sent to \(\Phi(v)\). It is the composition
\(\Phi\psi_v C(\Phi^{-1}|_Y)\). Its inverse is
\(C(\Phi|_{Y_v})\psi_v^{-1}\Phi^{-1}\), where all three
factors have the explicit domains and inverses above.
The exterior collar is
\(\Phi\chi_v(\Phi^{-1}|_Y\times\operatorname{id})\),
whose inverse is
\((\Phi|_{Y_v}\times\operatorname{id})\chi_v^{-1}\Phi^{-1}\).
These conjugations preserve the open-interior condition,
the closed images, and disjointness. This proves the theorem.
\end{proof}

\section{Hausdorff contraction of the strict outer faces}

The ambient space is the cone of radius two
\[
 X=C_2B=(B\times[0,2])/(B\times\{0\}),\qquad
 o=B\times\{0\},\qquad \rho([b,r])=r,
\]
where \(B\) is a nonempty closed compact PL manifold.  In particular this
includes the specified finite rational model of \(T^6\).  Fix any metric
on the compact space \(X\) inducing its cone topology.  A strict cone
image is the image \(C\) of a homeomorphism from \(C_1B\), carrying the
vertex to \(o\), with outer face \(F\subset B\times(0,2)\), such that
\(C\setminus F\) is open in \(X\) and \(F\) has the specified exterior
collar.  A PL image parametrization and PL collars in particular supply such
a topological strict image.  The spaces in this section retain these
images in the topological category; the contractions are asserted
in that category and, for the specified orbit, in the definable
category.  The outer face retains its actual subset, with no
parametrization chosen.

Write \(\mathscr H(B)\) for the space of these outer faces with the
Hausdorff metric on compact subsets of \(X\).  Write
\(\mathscr P(B)\) for the corresponding pairs \((C,F)\), with the
maximum of the two Hausdorff distances.  The standard objects are
\(Y=B\times\{1\}\) and \((C_1B,Y)\).
These topologies specify precisely the image-only meaning of the
question.  A parametrization of the total family is not part of either
space's definition.

\begin{theorem}\label{thm:hausdorff-outer-contraction}
The space \(\mathscr H(B)\) strongly deformation retracts to \(Y\).
The space \(\mathscr P(B)\) strongly deformation retracts to
\((C_1B,Y)\).  The same face contraction restricts to the orbit
\(\mathscr O(B)=\{g(Y):g\in\operatorname{Homeo}(X;\{o\},B\times\{2\}\text{ pointwise})\}\)
with its Hausdorff subspace topology.  Every loop
of the stipulated strict outer faces therefore has a Hausdorff
continuous disk filling by strict outer faces.  In particular the
rational semialgebraic six-torus face loops obtained from the shell
construction at the end of this section have such fillings.

For a finite semialgebraic input family in the specified ambient orbit,
the disk filling is semialgebraic over its coefficient field.  The
orbit and its corresponding pairs have the same contraction over every
real closed field, in every fixed o-minimal expansion, as proved below.
The assertion about all strict faces and pairs in the preceding
paragraph is an assertion over \(\mathbb R\).
\end{theorem}
\sourcecredit{\citet{CosteHardt}, \citet{HatcherAT}, \citet{C4MunkresTopology2000}. Hatcher pp.~126, 231, 252--253, for the homology of compact manifolds; Coste Theorem~3.4 and Corollary~3.6, pp.~26--27, for the definable orbit restriction.}

\subsection{The radial projection of every face is onto}

First, \(C\) does not meet the outer boundary \(B\times\{2\}\).
Indeed a point of that intersection would be outside \(F\), and hence
would have a neighborhood open in \(X\) homeomorphic to an open subset
of the positive interior of \(C_1B\).  The latter is a manifold without
boundary of dimension \(\dim B+1\).  The former has a boundary
half-space chart at the point.  These charts cannot be homeomorphic:
with coefficients \(\mathbb F_2\), their local homology in that
dimension is respectively \(\mathbb F_2\) and zero.  The first
calculation contracts a punctured ball radially onto its sphere; the
second contracts the punctured half-ball radially onto its closed
hemisphere, whose reduced homology is zero.  This computes the
obstruction at the specified point, using the local-homology maps in
\cite[Theorem~2.26 and following discussion, p.~126; Section~3.3,
pp.~231, 252--253]{HatcherAT}.

The boundary of \(C\) as a closed subset of \(X\) is contained in
\(F\), since \(C\setminus F\) is open.  For each \(b\in B\), the
radial path \(r\mapsto[b,r]\) starts in the interior of \(C\), because
\(o\in C\setminus F\), and ends outside \(C\).  It must therefore
meet \(F\).  For example, its initial interval in \(C\setminus F\)
has an endpoint in the closed set \(C\); that endpoint cannot remain
in its open interior, and is in \(F\).  Thus
\begin{equation}\label{eq:hausdorff-radial-onto}
 \operatorname{pr}_B(F)=B.
\end{equation}

Put
\[
 m(F)=\min_{x\in F}\rho(x),\qquad
 M(F)=\max_{x\in F}\rho(x).
\]
Compactness and the stated face location give
\(0<m(F)\le M(F)<2\).  On a radial interval below \(m(F)\), there
is no boundary of \(C\); membership in \(C\) cannot change along
that interval and starts true.  On an interval above \(M(F)\), it
starts false at radius two.  Consequently
\begin{equation}\label{eq:hausdorff-cone-bounds}
 C_{m(F)}B\subset C\subset C_{M(F)}B.
\end{equation}
In particular the following strict auxiliary levels are valid:
\[
 a(F)=\frac{m(F)}2\in(0,1),\qquad
 b(F)=1+\frac{M(F)}2\in(1,2),\qquad
 C_{a(F)}B\subset C\subset C_{b(F)}B.
\]

\subsection{An ambient map and its inverse at every nonterminal time}

For \(0<a<1<b<2\), \(u\in[0,1]\), set
\[
 a_u=(1-u)a+u,\qquad b_u=(1-u)b+u.
\]
Define \(\lambda_{a,b,u}:[0,2]\to[0,2]\) by
\begin{equation}\label{eq:hausdorff-lambda}
 \lambda_{a,b,u}(r)=
 \begin{cases}
 (a_u/a)r,&0\le r\le a,\\
 (1-u)r+u,&a\le r\le b,\\
 b_u+\dfrac{2-b_u}{2-b}(r-b),&b\le r\le2.
 \end{cases}
\end{equation}
The adjacent formulas take the common values \(a_u,b_u\) at their
joints.  They depend continuously on all four variables and fix
zero and two.  When \(u<1\), all three slopes are positive.  The
inverse is explicitly
\begin{equation}\label{eq:hausdorff-lambda-inverse}
 \lambda_{a,b,u}^{-1}(v)=
 \begin{cases}
 (a/a_u)v,&0\le v\le a_u,\\
 (v-u)/(1-u),&a_u\le v\le b_u,\\
 b+\dfrac{2-b}{2-b_u}(v-b_u),&b_u\le v\le2.
 \end{cases}
\end{equation}
The values agree at both joints, and direct substitution proves both
inverse identities.  Thus
\[
 \Psi_{a,b,u}([z,r])=[z,\lambda_{a,b,u}(r)]
\]
is an ambient homeomorphism of \(X\), fixing the vertex and the
outer boundary, for every \(u<1\).  At \(u=0\) it is the identity.
At \(u=1\) it is still a continuous map, with the entire radial
interval \([a,b]\) sent to radius one.

To check continuity at the vertex and in all parameters, embed
\(B\) as a bounded compact set in a Euclidean space and realize the
cone by \([z,r]\mapsto(rz,r)\).  On a compact neighborhood of any
parameter \((a,b,u)\) in the specified domain, the first slope
\(a_u/a\) is bounded.  Therefore its value at radius \(r\) tends to
zero uniformly as \(r\to0\).  The preceding piecewise formulas give
continuity away from the vertex.  This proves continuity on the full
product of parameters with \(X\).

The radial formulas are semialgebraic on a finite semialgebraic
model of \(B\), including in geometric cone coordinates: away from
the vertex the angular coordinate is recovered by division by the
positive radius.  They preserve semialgebraic objects and semialgebraic
collars.  No assertion of piecewise linearity in geometric cone
coordinates or jointly in the deformation parameter is made.

\subsection{The contractions and their Hausdorff continuity}

Define
\begin{align}
 \mathcal H(F,u)&=\Psi_{a(F),b(F),u}(F),\label{eq:hausdorff-face-homotopy}\\
 \mathcal K((C,F),u)&=
 \bigl(\Psi_{a(F),b(F),u}(C),\mathcal H(F,u)\bigr).
 \label{eq:hausdorff-pair-homotopy}
\end{align}
For \(u<1\), the ambient homeomorphism carries the given cone
parametrization and both collars to ones for the new pair.  Therefore
the images are strict cone images.  Semialgebraic initial data
remain semialgebraic by the displayed formulas.  The marked
outer face still lies in \(B\times(0,2)\).

Since every point of \(F\) has radius in \([a(F),b(F)]\),
\begin{equation}\label{eq:hausdorff-face-formula}
 \mathcal H(F,u)=
 \{[z,(1-u)r+u]:[z,r]\in F\}.
\end{equation}
By~\eqref{eq:hausdorff-radial-onto}, this is exactly \(Y\) at
\(u=1\).  By~\eqref{eq:hausdorff-cone-bounds}, every point of \(C\)
has radius at most \(b(F)\), and therefore its image at \(u=1\) has
radius at most one.  The subcone \(C_{a(F)}B\), contained in \(C\),
maps onto all of \(C_1B\), by the first branch of
\eqref{eq:hausdorff-lambda}.  Hence
\[
 \Psi_{a(F),b(F),1}(C)=C_1B.
\]
The endpoint pair is strict, with its standard exterior collar.

For completeness, extrema of the continuous radius function are
continuous in the Hausdorff metric: uniform continuity of \(\rho\)
on compact \(X\) implies that a Hausdorff distance less than
\(\delta\) changes either extremum by at most the corresponding
modulus of continuity.  Thus \(a(F),b(F)\) are continuous.

A continuous map on a compact space induces a continuous map on
nonempty compact subsets by taking images.  In the parameter-dependent
case used here, this follows directly from uniform continuity on a
compact neighborhood of the parameter: for each \(x\) in one compact
set choose a nearby point in the other, and bound their image distance
by the common modulus; apply the same argument with the sets reversed.
Apply this observation to the jointly continuous family \(\Psi\).
It proves joint Hausdorff continuity in \((F,u)\), and in
\((C,F,u)\), including \(u=1\).  Only a local compact parameter
neighborhood is required, so no global lower bound on \(m(F)\) over
all of \(\mathscr H(B)\) is being assumed.

At \(u=0\), both maps are the identity.  At the terminal time, both
are constant at the specified standard object.  Finally
\(\lambda_{a,b,u}(1)=1\); consequently \(Y\) is fixed for every
\(u\), and its bounded cone \(C_1B\) is carried onto itself.  This
proves the strong deformation retract assertions.  For a face
\(F=g(Y)\) in the specified ambient orbit and \(u<1\), its new
face is \(\Psi_{a(F),b(F),u}g(Y)\), which belongs to the same
orbit because the displayed ambient homeomorphism fixes the vertex
and outer base.  The endpoint is \(Y\) itself.  This proves the
claimed restriction to \(\mathscr O(B)\).

\subsection{Disk fillings of outer-face loops}

Let \(\ell:S^1\to\mathscr H(B)\) be any continuous outer-face
loop.  Regard the closed disk as
\(D^2=(S^1\times[0,1])/(S^1\times\{0\})\).  The actual filling is
\begin{equation}\label{eq:hausdorff-loop-disk}
 \mathcal D([z,t])=\mathcal H(\ell(z),1-t).
\end{equation}
At \(t=1\) it is the prescribed boundary loop.  At \(t=0\) it is
\(Y\), independent of \(z\), so the continuous map on the product
descends to the disk quotient.  Every value is a strict outer face,
and the pair version gives the corresponding strict cone images.
Thus the disk restriction is exactly the prescribed loop.

For an entirely semialgebraic parameter formula, represent the loop
on the boundary of \([-1,1]^2\) by its rational polygonal
parametrization.  For \(v\ne0\), put
\[
 t=\|v\|_\infty,\qquad z=v/t,
\]
and use~\eqref{eq:hausdorff-loop-disk}; assign \(Y\) at \(v=0\).
Maxima, minima and the piecewise rational formulas above are definable;
for semialgebraic input they are semialgebraic over the same field.
For the orbit over a real closed field, the endpoint estimates and
all nonterminal continuity assertions are established by the rational
inequalities below.  In particular no ordinary compactness assertion
for a non-Archimedean closed bounded set is used.

\subsection{The actual comparison to the parametrized-face topology}

Let \(\operatorname{Emb}_{\mathscr H}(B,X)\) be the embeddings
whose images belong to \(\mathscr H(B)\), with the compact-open
topology. Let \(\mathscr Q(B)\) be its quotient by equality of
images, with the quotient topology.  The identity on the actual faces defines a continuous map
\[
 \jmath:\mathscr Q(B)\longrightarrow\mathscr H(B).
\]
Indeed for embeddings \(f,g:B\to X\),
\[
 d_H(f(B),g(B))\le\sup_{b\in B}d(f(b),g(b)).
\]
Taking the infimum over reparametrizations gives the quotient-metric
version, and the quotient universal property proves continuity.
The displayed contraction proves that every based homotopy group of
\(\mathscr H(B)\) vanishes.  In particular \(\jmath\) sends the
specified loop to the explicit nullhomotopy
\eqref{eq:hausdorff-loop-disk}.  The construction makes no assertion
of a joint parametrization or joint inverse for the disk family.
Its candidate ambient inverse on the middle radial interval has
factor \(1/(1-u)\), exactly as
\eqref{eq:hausdorff-lambda-inverse} displays.  The terminal image map is
allowed to collapse radial thickness because these are image-only
Hausdorff topologies.

\subsection{The ambient orbit for an arbitrary compact metric base}

For this paragraph let \(B\) be any nonempty compact metrizable space.
Give \(X=C_2B\) its quotient topology and any compatible metric.
Let \(G\) be the homeomorphisms fixing the vertex and the outer base
pointwise.  Put
\[
 \mathscr O(B)=\{g(Y):g\in G\},\qquad
 \mathscr O_2(B)=\{(g(C_1B),g(Y)):g\in G\}.
\]
Both spaces have their indicated Hausdorff subspace metrics.

\begin{proposition}\label{prop:hausdorff-compact-orbit}
The maps \(\mathcal H\) and \(\mathcal K\) above are strong
contractions of \(\mathscr O(B)\) and \(\mathscr O_2(B)\) to the
standard face and pair.
\end{proposition}
\sourcecredit{\citet[Theorem~22.2, p.~142; Theorems~26.2--26.3 and~26.5--26.7, pp.~165--168;
Lemma~26.8, p.~168; Theorems~27.4 and~27.6, pp.~174,176]{C4MunkresTopology2000}.}

\begin{proof}
We use Munkres's quotient and compactness results for the cone and
image-space continuity arguments
\cite[Theorem~22.2, p.~142; Theorems~26.2--26.3 and~26.5--26.7, pp.~165--168;
Lemma~26.8, p.~168; Theorems~27.4 and~27.6, pp.~174,176]{C4MunkresTopology2000}.
The radial maps and their inverses are the displayed formulas.
For \(C=g(C_1B)\), injectivity and the identity restriction to the
outer base give \(C\cap(B\times\{2\})=\varnothing\): a point in
that intersection would have its unique inverse both in \(C_1B\)
and in \(B\times\{2\}\).  Also
\[
 \partial_X C=g(\partial_X C_1B)=g(Y)=F,
 \qquad o\in\operatorname{int}_X C.
\]
Here \(\partial_X C_1B=Y\) follows directly from the radius
coordinate: radii less than one form its interior, and each point
of radius one has points of radii on both sides in every
neighborhood.  Each radial path must therefore meet \(F\).
The arguments for \(m,M\), the subcone bounds, and the positive
slopes apply without change to these explicitly identified sets.

For completeness, continuity of \(\Psi\) at the vertex requires
no Euclidean embedding of \(B\).  Every neighborhood of the
vertex contains a subcone \(C_\varepsilon B\).  Indeed its inverse
image under the cone quotient is an open set containing the compact
set \(B\times\{0\}\); a finite product-neighborhood cover gives
one \(\varepsilon>0\).  In a neighborhood of each fixed parameter
\((a,b,u)\), the first radial slope is bounded by one constant.
The image of \(C_\delta B\) is thus in \(C_\varepsilon B\) when
\(\delta\) is small enough, uniformly in those parameters.
Away from the vertex the coordinates are product coordinates.
This proves joint continuity.  The real compact Hausdorff argument
already given proves continuity of the image maps.

For \(u<1\), both images are represented by the single ambient
homeomorphism \(\Psi_{a(F),b(F),u}\circ g\in G\); at \(u=1\)
they are the standard objects.  Thus all values stay in the stated
orbits.  The endpoint and fixed-object identities proved above
complete both strong contractions.
\end{proof}

\subsection{Definable orbit and quantitative continuity over a field}

Let \(R\) be a real closed field with a fixed o-minimal expansion,
and let \(B\subset R^N\) be nonempty, closed, bounded, and definable.
Realize the cone as the following actual subset of \(R^{N+1}\):
\[
 X=\{(rb,r):b\in B,\ 0<r\le2\}\cup\{0\}.
\]
Give it the supremum norm metric.  Choose
\(L\ge1\) with \(\|b\|_\infty\le L\) on \(B\).
The sets \(C_sB\) and \(Y\) have their previous radial meanings.
The definable ambient orbit uses definable homeomorphisms of \(X\)
fixing zero and \(B\times\{2\}\) in these coordinates.  Its pair
orbit retains \((g(C_1B),g(Y))\).

Continuous definable real-valued functions on nonempty closed bounded
definable sets attain their extrema.  A definable set definably
homeomorphic to a closed bounded definable set is itself closed and bounded.  These facts follow from
\cite[Theorem~3.4 and Corollary~3.6, pp.~26--27]{CosteHardt}.
For the minimum, o-minimality gives an infimum of a nonempty bounded
definable subset of \(R\), and closedness puts that infimum in the
set.  Applying the same fact to distances also gives attained
nearest-point distances between nonempty closed bounded definable
sets.  These facts define the Hausdorff metric used here.

\begin{proposition}\label{prop:hausdorff-field-orbit}
The displayed radial maps strongly contract the definable orbit and
its pair orbit in their Hausdorff metrics.  Applied to a definable
Hausdorff continuous finite-dimensional input family, the resulting
family is definable and jointly Hausdorff continuous.  Semialgebraic
input gives semialgebraic output over the same coefficient field.
\end{proposition}
\sourcecredit{\citet[Theorem~3.4 and Corollary~3.6, pp.~26--27]{CosteHardt}.}

\begin{proof}
The orbit proof of exclusion of the outer base and the identity
\(\partial_X g(C_1B)=g(Y)\) use only the homeomorphism and its inverse,
so are valid over \(R\).  The ray-crossing argument uses definable
connectedness: a definable subset of an interval which is both open
and closed, and nonempty, is the whole interval.  This follows from
the finite-interval description of definable subsets of the line.
The radial inverse image of \(C\), if it changed membership without
meeting \(F\), would violate precisely this fact.  Thus projection
\(F\to B\) is onto, and
\[
 0<m(F)\le M(F)<2,\qquad C_{m(F)}B\subset C\subset C_{M(F)}B.
\]
All formulas for \(a,b,\lambda\) and its nonterminal inverse are
therefore defined over \(R\).  They prove that every nonterminal
image is represented by the definable homeomorphism \(\Psi g\),
and prove both endpoint identities.

Here is a quantitative proof of their joint continuity.  For
\(r\in[0,2]\) put \(v_+=\max(v,0)\), and set
\begin{align}
 A(a,b,r)&=\frac1{\max(a,r)}+
       \frac{(r-b)_+}{\max(r,b)(2-b)},\label{eq:orbit-factor-A}\\
 k(a,b,u,r)&=(1-u)+uA(a,b,r).\label{eq:orbit-factor-k}
\end{align}
Then for \(x=(q,r)=(rb,r)\) the map is exactly
\[
 \Psi_{a,b,u}(q,r)=(k(a,b,u,r)q,\ k(a,b,u,r)r).
\]
For \(r\le a\), its factor is \((1-u)+u/a\); for
\(a\le r\le b\), multiplying the factor by \(r\) gives
\((1-u)r+u\); for \(b\le r\), it gives
\((1-u)r+u+u(r-b)/(2-b)\).  These are the three earlier branches,
including the continuous value at \(r=0\).

Fix positive \(\alpha,\beta\) and restrict to
\(a\ge\alpha\), \(2-b\ge\beta\), still with \(0<a<1<b<2\).
For two sets of parameters and points write
\[
 e=\max\{|a-a'|,|b-b'|,|u-u'|,|r-r'|,\|q-q'\|_\infty\}.
\]
The maxima in the denominators change by at most \(e\), the
positive numerator changes by at most \(2e\), and
\[
 \bigl|\max(r,b)(2-b)-\max(r',b')(2-b')\bigr|\le4e.
\]
The two factors \(\max(r,b)\) and \(\max(r',b')\) are at least
one; both product denominators are therefore at least \(\beta\).
The numerator is at most two.  Subtracting the fractions gives
\[
 |A-A'|\le
 \left(\alpha^{-2}+2\beta^{-1}+8\beta^{-2}\right)e,
 \qquad 0\le A\le\alpha^{-1}+2\beta^{-1}.
\]
Consequently, with
\[
 K_1=1+\alpha^{-1}+2\beta^{-1},\qquad
 K_2=1+\alpha^{-1}+4\beta^{-1}+\alpha^{-2}+8\beta^{-2},
\]
we have \(|k|\le K_1\) and \(|k-k'|\le K_2e\).
Since \(\|q'\|_\infty\le2L\) and \(r'\le2\),
\begin{equation}\label{eq:orbit-field-lipschitz}
 \|\Psi_{a,b,u}(q,r)-\Psi_{a',b',u'}(q',r')\|_\infty
 \le (K_1+2LK_2)e.
\end{equation}
Every inequality is an ordered-field inequality between the displayed
rational expressions.

For faces, the radius coordinate is one-Lipschitz in the cone metric.
Thus
\[
 |m(F)-m(F')|\le d_H(F,F'),\qquad
 |M(F)-M(F')|\le d_H(F,F').
\]
In a sufficiently small Hausdorff neighborhood of each fixed face,
\(a(F)\) and \(2-b(F)\) have positive lower bounds \(\alpha,\beta\).
For each point of one input set choose an attained nearest point of
the other set and apply~\eqref{eq:orbit-field-lipschitz}; then reverse
the two sets.  This proves the Hausdorff estimate for images, jointly
with \(u\), and proves the pair estimate by applying the same
argument to its two retained sets.  It proves continuity at all times,
including the terminal time, without an Archimedean compactness step.

There is also a parameter-free bound at the terminal time.  Put
\(u=1-t\).  Every face point has image radius \(1-t+tr\), so
\[
 |(1-t+tr)-1|\le t\qquad(0<r<2).
\]
Surjectivity of its angular projection, in both directions of the
Hausdorff comparison, gives
\begin{equation}\label{eq:orbit-field-endpoint}
 d_H(\mathcal H(F,1-t),Y)\le Lt.
\end{equation}
For pairs the image of \(C\) contains \(C_{a_{1-t}}B\) and is
contained in \(C_{b_{1-t}}B\), where
\(1-t\le a_{1-t}\le1\le b_{1-t}\le1+t\).
To compare a point with the standard cone, truncate its radius at one;
to compare a point of the standard cone with the image, truncate its
radius at \(a_{1-t}\).  Each displacement is at most \(Lt\).
Therefore
\begin{equation}\label{eq:orbit-field-pair-endpoint}
 d_H(\Psi_{a,b,1-t}(C),C_1B)\le Lt.
\end{equation}
These bounds are uniform over the entire orbit.

Finally all operations are field operations, order comparisons,
extrema of definable families, and images under definable maps.
They preserve definability, and in the semialgebraic setting preserve
the coefficient field.  The images lie in the same orbit for \(u<1\)
and in the standard orbit at \(u=1\).  The standard face and pair
are fixed at every time, proving the proposition.
\end{proof}

\subsection{The exact ambient orbit of a shell loop}

Let \(p:B\times[1,2]\to B\times[1,2]\) be a homeomorphism
preserving the inner face and fixing the outer face pointwise.
Define its inner restriction \(a:B\to B\) by
\(p(b,1)=(a(b),1)\). On the cone of radius two put
\[
 h([b,r])=
 \begin{cases}
 [a(b),r],&0\le r\le1,\\
 p(b,r),&1\le r\le2.
 \end{cases}
\tag{HC1}
\]
The two branches agree at radius one. The inverse uses the cone of
\(a^{-1}\) on the first region and \(p^{-1}\) on the second.
They agree on their interface and are continuous at the vertex.
Thus \(h\) is an ambient homeomorphism fixing the vertex and outer
base and preserving \(C_1B\) and \(Y\) setwise.

For \(0<s\le1\), let \(D_s([b,r])=[b,sr]\) and define
\[
 g_s(x)=
 \begin{cases}
 D_s h D_s^{-1}(x),&x\in C_{2s}B,\\
 x,&x\notin C_{2s}B,
 \end{cases}
 \qquad g_0=\operatorname{id}.
\tag{HC2}
\]
Its inverse uses \(h^{-1}\) in place of \(h\). The maps agree
at radius \(2s\), because \(h\) fixes the outer base. The only
moving points and their images have radius at most \(2s\). For
a compact metric base, every neighborhood of the vertex contains
a subcone, by the finite product-neighborhood argument above; this
proves total continuity of \(g_s\) and its inverse at \(s=0\).
In the embedded definable cone their norms are at most \(2Ls\),
so the displacement bound \(4Ls\) proves that same continuity over
every real closed field. All nonzero-parameter assertions follow
by pasting the two explicit branches.

We have \(g_0(Y)=Y=g_1(Y)\) and
\(g_0(C_1B)=C_1B=g_1(C_1B)\). Consequently
\[
 \ell(s)=g_s(Y),\qquad
 \ell_2(s)=(g_s(C_1B),g_s(Y))
\tag{HC3}
\]
are loops in precisely the face and pair orbits contracted above.
The map \(g_s\) itself supplies their ambient representatives.
A finite rational PL shell map on a finite rational model of
\(B=T^6\) supplies rational semialgebraic maps \(h,g_s\) and
their total inverses through (HC1)--(HC2). The cone coordinates
in (HC1) are interpreted in the embedded cone by multiplication
and division by the positive radius; their extensions at the vertex
were just proved continuous.

Here is an explicit parameter identification for the disk filling.
The following map descends from \([0,1]\) with its endpoints
identified to a PL homeomorphism onto \(\partial[-1,1]^2\):
\[
 \zeta(s)=
 \begin{cases}
 (-1+8s,-1),&0\le s\le1/4,\\
 (1,-3+8s),&1/4\le s\le1/2,\\
 (5-8s,1),&1/2\le s\le3/4,\\
 (-1,7-8s),&3/4\le s\le1.
 \end{cases}
\tag{HC4}
\]
The four inverse affine coordinates on the corresponding edges are
\((x+1)/8\), \((y+3)/8\), \((5-x)/8\), and \((7-y)/8\).
They agree at the intervening corners; at \((-1,-1)\) their
values zero and one represent the same point. Thus
\(\bar\ell(\zeta(s))=\ell(s)\) and the analogous pair formula
are well-defined continuous loops, with the same definability and
coefficient field as the input.

On the square disk, for \(v\ne0\), put
\(t=\|v\|_\infty\) and \(z=v/t\). Define
\[
 \mathcal D(v)=\mathcal H(\bar\ell(z),1-t),\qquad
 \mathcal D(0)=Y.
\tag{HC5}
\]
For pairs use \(\mathcal K(\bar\ell_2(z),1-t)\) and the
standard pair at zero. Equations~\eqref{eq:orbit-field-endpoint}
and~\eqref{eq:orbit-field-pair-endpoint} bound the distance from
the respective central values by \(Lt\), uniformly in \(z\).
They prove continuity at zero over every real closed field. At
nonzero points continuity follows from
\eqref{eq:orbit-field-lipschitz} and the input loop. At \(t=1\)
the radial map is the identity, so (HC5) restricts exactly to
\(\bar\ell\), and its pair version restricts to
\(\bar\ell_2\). This gives the asserted semialgebraic fillings
of these specific shell loops, including the six-torus construction.

\section{All PL concordance homotopy groups under coefficient extension}
\label{sec-concordance-pl-coefficient-extension}

We use the subdivision constructions of Rourke--Sanderson
\cite[Theorems~2.14--2.15 and Lemmas~2.16--2.17, pp.~17--19]{CMRourkeSanderson1972}
and quantifier elimination for real closed fields
\cite[Theorems~2.94 and~2.98, Section~2.5.1, pp.~80--81]{BasuPollackRoy2016Online}.
Shiota's finite-diagram comparison and relative PL homotopy and
isotopy comparison use the same subdivision and vertex-matching
constructions \cite[Lemmas~1.1--1.2, pp.~2--5]{Shiota2010PL}.
In the relative argument below, the identities (CE7) remove the common
parameter reparametrization, and the paired extension (CE4) makes the
two coordinate changes agree on the prescribed boundary at every time.
We keep the parameter projection and that boundary throughout.

Let \(F\subset K\) be an extension of ordered real closed fields.
Let \(B\) be a closed compact PL manifold specified by a finite
polyhedral complex over \(F\), and put
\(Z=B\times[0,1]\), \(A=B\times\{0\}\), and
\(T=B\times\{1\}\).
For an ordered field \(E\) containing \(F\), define
\(\mathcal P_E(B)_q\) to be the group of PL homeomorphisms
\[
 h:Z_E\times\Delta_E^q\longrightarrow Z_E\times\Delta_E^q
\]
which preserve the parameter coordinate, fix
\(A_E\times\Delta_E^q\) pointwise, and preserve
\(T_E\times\Delta_E^q\) setwise. Both the map and its inverse
are jointly PL. An affine simplicial operator on the parameter
acts by pulling back this family. Pullback commutes with composition
and inverse, so these groups form a simplicial group.
Extension of the finitely many affine pieces defines the simplicial
homomorphism
\[
 e_{F,K}:\mathcal P_F(B)\longrightarrow\mathcal P_K(B_K).
\tag{CE1}
\]

\begin{theorem}[PL concordance and extension of real closed fields]
\label{thm-concordance-pl-all-homotopy-coefficients}
The map \(e_{F,K}\) is a weak equivalence. It induces an isomorphism
on components and on every homotopy group, with the group operations
induced by composition. A fixed finite abstract PL manifold therefore
has the same concordance homotopy type over any two real closed fields,
through the two coefficient-extension maps from its realization over
the real algebraic numbers.
\end{theorem}
\sourcecredit{\citet[Proposition~3.22 and Corollary~3.23, pp.~37--38]{CMRourkeSanderson1972}.
The theorem is also \cite[Theorem~1.1 and Proposition~3.1]{IVA_PLComparison2026}.}

\begin{proof}
We use conical extension cell by cell, as in
\cite[Proposition~3.22 and Corollary~3.23, pp.~37--38]{CMRourkeSanderson1972}.
The following relative construction also retains the entire parameter
projection and permits paired extensions with a common restriction.
Let \(\mathcal C\) be a finite complex of convex cells with underlying
polyhedron \(Y\), let \(Q\) be a finite parameter polyhedron, and
let \(D\) be a union of product cells in \(Y\times Q\), closed
under taking faces. Suppose a PL homeomorphism of \(D\) preserves
the parameter and every product cell in its domain. We extend it to
all product cells. We order the cells by total dimension. At a cell
\(C=\sigma\times\tau\) not yet treated, its entire boundary has
already been treated. Choose an interior point
\(c=(c_\sigma,c_\tau)\). For \(z\in\partial C\) and
\(0\leq t\leq1\), define
\[
 \overline H\bigl(c+t(z-c)\bigr)
       =c+t\bigl(H(z)-c\bigr).
\tag{CE2}
\]
We set \(\overline H(c)=c\). A zero-dimensional cell has its
unique point map. Every noncentral point of a positive-dimensional
cell \(C\) has a unique such expression.
This follows by intersecting its ray from \(c\) with the finitely
many supporting inequalities of \(C\): the last permitted ray
parameter is the minimum of their finite list of positive bounds.
The inverse is given by the same formula with \(H^{-1}\).
Triangulate \(\partial C\) so that \(H\) is linear on each simplex,
and cone its triangulation to \(c\). The displayed extension is
linear on every coned simplex. Its parameter coordinate is
\[
 (1-t)c_\tau+t\operatorname{pr}_Q H(z)
       =(1-t)c_\tau+t\operatorname{pr}_Q z.
\tag{CE3}
\]
Thus it is exactly the original parameter coordinate. The extensions
agree on common faces, since they leave the prescribed boundary
unchanged. This finite construction works over every ordered field.

We will also use a paired relative form. Suppose \(u_0,v_0\) are
cell-preserving, parameter-preserving PL homeomorphisms of
\(Y\times P\) and agree on a specified union \(D\) of product
cells. Apply the construction to the parameter \(P\times[0,1]\).
Prescribe the identity at the new parameter value zero and the
common restriction of \(u_0,v_0\) on \(D\) at value one.
First extend on \(D\times[0,1]\). Then extend separately on the
remaining product cells, using \(u_0\) and \(v_0\) at value one.
We obtain jointly PL families \(U_s,V_s\) with
\[
 U_0=V_0=\mathrm{id},\qquad
 U_1=u_0,\quad V_1=v_0,\qquad
 U_s|_D=V_s|_D.
\tag{CE4}
\]
Their restrictions to every parameter value
are homeomorphisms because the total extensions preserve that value
and their total inverses do so as well.

We now prove surjectivity. Fix a degree \(q\geq0\), put
\(P=\Delta^q\), and take a PL family \(h\) over \(K\), equal
to the identity on \(Z_K\times\partial P_K\). For \(q=0\)
this last requirement is empty. Fix convex cell complexes over
\(F\) on \(Z\) and \(P\), containing \(A,T\) and the
parameter faces. Apply simultaneous subdivision to the one-way chain
\[
 Z_K\times P_K\xrightarrow{h}Z_K\times P_K
                         \xrightarrow{\operatorname{pr}_P}P_K.
\tag{CE5}
\]
The two occurrences of the total space are two vertices of this
chain. Rourke--Sanderson's proof makes all maps simplicial after
subdivision and permits refinement of each of the specified fixed
cell complexes. It uses finite intersections, inverse images of
convex cells under affine maps, and triangulation by ordered vertices;
these constructions and their proofs hold over \(K\).
Write the resulting complexes as \(M,N,L\). Since \(h\) is a
homeomorphism and is simplicial, it induces an isomorphism of the
abstract complexes \(M\) and \(N\). On
\[
 D=(A_K\times P_K)\cup(Z_K\times\partial P_K)
\]
the map \(h\) is the identity. The restrictions of \(M,N\) to
\(D\) therefore coincide, including their vertex coordinates.

Retain these abstract complexes, their abstract maps, and the carrier
in each fixed product cell of every simplex. Treat the vertex
coordinates as finitely many variables. We impose the following
finite first-order conditions over \(F\): every listed simplex is
affinely independent; intersections of two simplices are their listed
common faces; the simplices in each carrier cover exactly that fixed
cell; the source and target vertex maps realize the fixed abstract
isomorphism; and the projections of a vertex and its corresponding
target vertex are the prescribed vertex of \(L\). On \(D\) we
also impose equality of the corresponding source and target vertex
coordinates. Membership in any simplex is expressed by the existence
of barycentric coordinates. Coverage and intersection are therefore
finite formulas in ordered-field arithmetic, with quantifiers
allowed. The complexes \(M,N,L\) provide a solution in \(K\).

Quantifier elimination implies \(F\preccurlyeq K\): a formula with
parameters in \(F\) is equivalent to a Boolean combination of
polynomial equalities and inequalities with those parameters, and
their truth is preserved by the ordered field inclusion. The finite
configuration therefore has a solution over \(F\). Denote it by
\(M',N',L'\). Its abstract isomorphism gives a PL family \(h_F\)
over \(F\) with precisely the required bottom and parameter-boundary
conditions. Its top is preserved, since the original top is a union
of carriers mapped to top carriers.

The matching-vertex maps give PL homeomorphisms over \(K\)
\[
 u:M\longrightarrow M',\qquad v:N\longrightarrow N',\qquad
 \beta:L\longrightarrow L',\qquad h_F=vhu^{-1}.
\tag{CE6}
\]
Each preserves its fixed carrier cells. On a simplex with vertices
\(x_i\), the projection of \(\sum_i\lambda_i x_i\) is
\(\sum_i\lambda_i\operatorname{pr}_P x_i\). These projected
vertices lie in one simplex of \(L\), where \(\beta\) is affine.
The imposed vertex equations consequently give the identities on
the entire total space
\[
 \operatorname{pr}_P u=\beta\operatorname{pr}_P,
 \qquad\operatorname{pr}_P v=\beta\operatorname{pr}_P.
\tag{CE7}
\]
Set
\[
 \widetilde u=(\mathrm{id}_Z\times\beta^{-1})u,
 \qquad\widetilde v=(\mathrm{id}_Z\times\beta^{-1})v.
\tag{CE8}
\]
These maps preserve the parameter pointwise and every fixed product
cell. They agree on \(D\). Apply the paired construction (CE4),
with input \(\widetilde u,\widetilde v\), and denote its paths by
\(U_s,V_s\). Then
\[
 H_s=V_s h U_s^{-1}
\tag{CE9}
\]
is a jointly PL family over \(P\times[0,1]\), fixed on the
bottom and equal to the identity on the parameter boundary. The
boundary equality follows from \(h|_D=\mathrm{id}\) and
\(U_s|_D=V_s|_D\), and each of these maps preserves \(D\).
The initial family is \(h\), and the final one is
\[
 (\mathrm{id}_Z\times\beta^{-1})h_F
                    (\mathrm{id}_Z\times\beta).
\tag{CE10}
\]
Apply (CE2) to the cell-preserving map \(\beta\) to obtain a
jointly PL isotopy \(\beta_s\) from the identity to \(\beta\),
preserving every fixed parameter face. The families
\((\mathrm{id}_Z\times\beta_s^{-1})h_F
 (\mathrm{id}_Z\times\beta_s)\) join \(h_F\) to (CE10) and
retain the same boundary conditions. Reversing this last path proves
that \(h\) and the coefficient extension of \(h_F\) represent
the same homotopy class.

For injectivity, take a based family over \(F\) and a nullhomotopy
over \(K\). A finite triangulation of the graph of that total
nullhomotopy, together with its inverse, gives finite configuration
data as above. Add the requirement that its boundary graph equal
the prescribed \(F\)-family at one end and the identity on the
remaining prescribed faces. Equality to these given finite PL
graphs is a first-order condition over \(F\), expressed pointwise
by their finite barycentric formulas. Include parameter preservation,
the bottom identity and preservation of the top. Transfer gives a
PL nullhomotopy over \(F\) with exactly this boundary graph. The
same argument transfers a path between two vertices. Thus (CE1) is
injective on every homotopy group and on components.

Simplicial groups are Kan. Their homotopy classes are represented
by simplices with the stated identity faces; jointly PL homotopies
on a product with an interval yield simplicial homotopies as follows.
The standard prism triangulation of \(\Delta^q\times[0,1]\)
leaves both end simplexes unsubdivided. Restriction to each of its
affine simplex charts gives a simplex of \(\mathcal P_E(B)\);
these restrictions agree on common faces and keep the prescribed
identity faces. Conversely finitely many simplices in such a
homotopy glue, together with their inverses, to one finite PL family. The preceding
surjectivity and injectivity therefore compute their actual
homotopy groups. Translation by any vertex identifies its based
homotopy groups with those at the identity. Because (CE1) is a
simplicial homomorphism, the resulting bijections preserve the
group operations. This proves the weak equivalence.

Finally let \(\mathbb A\) be the ordered field of real algebraic
numbers. It embeds as an ordered real closed subfield in every real
closed field. Realize the vertices of the fixed abstract complex
as distinct standard basis vectors, obtaining a rational polyhedron
\(B_{\mathbb A}\). For fields \(E_1,E_2\), the actual zigzag is
\[
 \mathcal P_{E_1}(B_{E_1})
 \xleftarrow{\ e_{\mathbb A,E_1}\ }
 \mathcal P_{\mathbb A}(B_{\mathbb A})
 \xrightarrow{\ e_{\mathbb A,E_2}\ }
 \mathcal P_{E_2}(B_{E_2}).
\tag{CE11}
\]
A given geometric realization of that same abstract complex is
identified with the standard-basis realization by the map affine
on each simplex sending each standard vertex to its given vertex.
This map and its simplexwise inverse are PL. Conjugating a family
by its product with the identity on the interval and parameter
gives the corresponding simplicial-group isomorphism. This supplies
the comparison for every indicated realization.
\end{proof}
\space
\section{Coefficient models for concordance}
\label{sec:concordance-coefficient-models}

\subsection{Elementary extensions and marked definable automorphisms}

Let $\mathcal M\preccurlyeq\mathcal N$ be an elementary extension of
o-minimal structures in the same language, both expanding real closed
fields.  Definability over either structure permits all of its
parameters.  For a closed bounded definable set $D\subset M^n$, let
$\mathcal S$ be a finite list of definable subsets of $D$, with each
subset designated either setwise preserved or pointwise fixed.  The
marked subsets need not be closed.  Write
\[
 G_{\mathcal M}(D;\mathcal S)
   =\operatorname{Aut}_{\mathrm{def},\mathcal M}(D;\mathcal S)
\]
for the simplicial group whose $q$-simplices are definable
homeomorphisms of $D\times\Delta^q_M$ preserving the entire parameter
projection and satisfying the designated conditions on
$S\times\Delta^q_M$ for every $S\in\mathcal S$.  Both the total map
and its inverse are jointly continuous.  Faces and degeneracies are
affine parameter pullbacks, and multiplication is composition.

\begin{theorem}\label{thm-concordance-elementary-extension}
Extension of defining formulas induces a weak equivalence
\[
 G_{\mathcal M}(D;\mathcal S)
 \longrightarrow
 G_{\mathcal N}(D_{\mathcal N};\mathcal S_{\mathcal N}).
\]
This includes the empty set, for which both groups are trivial.
In particular, for any closed bounded definable manifold $B$ over
$\mathcal M$, it gives a weak equivalence
\[
 P_{\mathrm{def},\mathcal M}(B)
 \longrightarrow P_{\mathrm{def},\mathcal N}(B_{\mathcal N}),
\]
where the bottom of $B\times[0,1]$ is fixed pointwise and its free
top is preserved setwise.

If $B$ is the rational realization of a finite abstract closed PL
manifold, the square with the PL
coefficient-extension map commutes.  In each homotopy degree,
injectivity, surjectivity, or bijectivity of the PL-to-definable
comparison over $\mathcal M$ is equivalent to the corresponding
property over $\mathcal N$.  Thus the comparison is a weak
equivalence over one structure exactly when it is so over the other.
\end{theorem}
\sourcecredit{\citet{CosteHardt}, \citet{May1967Simplicial}. Coste, Theorem 5.22 pp.~62--63; Theorem 2.10 p.~19; Proposition 2.5 pp.~18--19; Theorems 3.2 and 3.4 pp.~26--27. May, Theorem 17.1 and Propositions 17.2--17.4 pp.~67--69.}

The coefficient movement in the proof is a definable family of
homeomorphisms.  The following lemma supplies its joint continuity
from definable Hardt triviality and cell decomposition.

\begin{lemma}\label{lem-concordance-coefficient-cells}
Fix a nonempty closed bounded definable set $E$ over $\mathcal M$
and a formula $\varphi(a;x,y)$ with fixed parameters in
$\mathcal M$.  Let $T$ be the definable set of tuples $a$ for which
the formula defines a homeomorphism $h_a:E\to E$ satisfying any
specified finite list of first-order conditions.  There is a finite
partition of $T$ into cells defined over $\mathcal M$ such that
both maps
\[
 (a,x)\longmapsto h_a(x),\qquad
 (a,x)\longmapsto h_a^{-1}(x)
\]
are jointly continuous on every cell times $E$.  The same partition
and continuity assertions hold after elementary extension.
\end{lemma}
\sourcecredit{\citet[Theorem~5.22, pp.~62--63; Theorem~2.10, p.~19]{CosteHardt}.}

\begin{proof}
Homeomorphism validity is first order: functionality and bijectivity
are first-order graph conditions, and continuity of the map and its
inverse are expressed by epsilon--delta formulas in all coordinates.
Thus the stated set $T$ is definable; quantifier elimination for the
o-minimal theory is not required.

Consider the graph family
\[
 \Gamma=\{(a,x,y):a\in T,\ x,y\in E,\ \varphi(a;x,y)\}.
\]
Definable Hardt triviality, followed by cell decomposition of the
base, gives a finite cell partition with a trivialization over each
cell.  The precise classical inputs are
\cite[Theorem~5.22, pp.~62--63; Theorem~2.10, p.~19]{CosteHardt}.
These statements apply to a fixed o-minimal expansion of an arbitrary
real closed field; the graph family need not be proper over its base.
Choose $a_0\in C(M)$ for a nonempty cell $C$.  By identifying the
trivializing fiber with the fiber at $a_0$, write the trivialization as
\[
 \theta:C\times\Gamma_{a_0}\xrightarrow{\ \cong\ }\Gamma|_C
\]
over $C$.  The set $\Gamma_{a_0}$ is closed and bounded, since it is
the graph of a continuous map from the closed bounded set $E$ to itself.

Compose $\theta$ with the projection to the input coordinate.  The
result is a continuous definable bijection
\[
 J:C\times\Gamma_{a_0}\longrightarrow C\times E.
\]
We verify inverse continuity without using ordinary compactness of
a non-Archimedean field.  If $J^{-1}$ were discontinuous at
$z=(a,x)$, there would be $\epsilon>0$ such that $z$ lies in the
closure of the definable set of points $z'$ with
$\|J^{-1}(z')-J^{-1}(z)\|\geq\epsilon$.
Definable curve selection provides a curve $z(t)$ in this set tending
to $z$ as $t\downarrow0$.  Write
$J^{-1}(z(t))=(a(t),\gamma(t))$.  Its first coordinate tends to $a$,
and its second lies in the closed bounded set $\Gamma_{a_0}$.
Coordinatewise monotonicity gives a limit
$\gamma\in\Gamma_{a_0}$: bounded definable one-variable functions
have finite one-sided limits, and closedness retains the limit in
the set.  Continuity of $J$ gives $J(a,\gamma)=z$.  Bijectivity
then identifies $(a,\gamma)$ with $J^{-1}(z)$, contradicting the
chosen distance bound.  The curve-selection and definable-compactness
inputs are \cite[Theorems~3.2 and~3.4, pp.~26--27]{CosteHardt}.

Consequently the output projection of $\theta J^{-1}$ is joint
continuous evaluation on $C\times E$.  Repeating the argument with
the input and output interchanged proves joint inverse evaluation.
All the objects just constructed and their continuity assertions are
defined over $\mathcal M$.  Elementarity transfers them to
$\mathcal N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-concordance-elementary-extension}]
The empty case is immediate, so suppose $D$ is nonempty.
If two graph formulas define the same map over $\mathcal M$, the
sentence asserting their equality remains true over $\mathcal N$.
Functionality, bijectivity, joint continuity in both directions,
parameter preservation, and the marked conditions are first order.
For a setwise mark the condition is equality of its image with that
mark, equivalently membership in the mark if and only if the image
belongs to it.  Thus no closedness assumption on the marks enters.
Composition, graph reversal for inversion, and affine pullback
commute with interpretation.  This proves that the extension map
is a well-defined homomorphism of simplicial groups.

We use the classical finite-simplex description of their homotopy
groups.  For a simplicial group $G$, put
\[
 N_qG=\bigcap_{i=1}^q\ker d_i,\qquad
 Z_qG=\bigcap_{i=0}^q\ker d_i\quad(q\geq1),\qquad Z_0G=G_0.
\]
Then $\pi_q(|G|,1)=Z_qG/d_0N_{q+1}G$, including the component
group for $q=0$.  Simplicial groups are Kan; the multiplication and
normal-boundary assertions needed for this formula are the classical
results in \cite[Theorem~17.1 and Propositions~17.2--17.4,
pp.~67--69]{May1967Simplicial}.  May uses the last face as boundary.
For the first-face convention displayed here, apply his construction to
$G^{\mathrm{rev}}$, whose faces and degeneracies in degree $q$ are
$d'_i=d_{q-i}$ and $s'_i=s_{q-i}$.  The map on realizations
$[g,(t_0,\ldots,t_q)]\mapsto[g,(t_q,\ldots,t_0)]$ identifies
$|G^{\mathrm{rev}}|$ with $|G|$ and carries his Moore subgroup and
boundary to $N_qG$ and $d_0$ above.  In particular, a positive-degree
class has a single simplex representative equal to the identity
on every face.

\medskip\noindent\textit{Surjectivity.}
Take such a representative $h$ over $\mathcal N$ in degree $q$,
where $q=0$ is allowed.  Regard it as a homeomorphism of the closed
bounded set $E=D\times\Delta^q$.  Choose one graph formula for $h$
and replace its finitely many additional parameters by variables
$a$.  In the coefficient set $T$ impose parameter preservation, all
marked conditions, and, when $q\geq1$, the identity on every face
of $D\times\Delta^q$.  These are finite first-order requirements.
The tuple defining $h$ belongs to $C(N)$ for one cell of the
partition in Lemma~\ref{lem-concordance-coefficient-cells}.

Every such cell is definably homeomorphic over $\mathcal M$ to
$M^d$ for its dimension $d$
\cite[Proposition~2.5, pp.~18--19]{CosteHardt}.
Choose $a_0\in C(M)$ and, in the extended coordinate chart, join
the tuple defining $h$ to $a_0$ by a straight segment.  Pulling back
the joint evaluation and inverse evaluation along this definable
path gives a total homeomorphism on
$D\times\Delta^q\times[0,1]$, preserving all parameters and the
required marks and fixing $D\times\partial\Delta^q\times[0,1]$.
At the last endpoint it is the extension of a simplex over
$\mathcal M$.  Use the standard ordered triangulation of $\Delta^q\times[0,1]$.
Its maximal simplex indexed by $i$, $0\le i\le q$, has ordered
vertices
\[
 (v_0,0),\ldots,(v_i,0),(v_i,1),\ldots,(v_q,1).
\]
Pull the total family back along the affine map from $\Delta^{q+1}$
onto each of these simplices, retaining its new parameter coordinate.
The pullbacks agree on shared faces because they are restrictions of
the same family.  The endpoint faces are the two given simplices and
the lateral faces are the identity.  These are the nondegenerate
simplices of the simplicial homotopy on $\Delta[q]\times\Delta[1]$;
the inverse family restricts along exactly the same maps.  For $q=0$ it is simply
a path between the two vertices.  Thus the two representatives have
the same homotopy class, proving surjectivity in every degree.

\medskip\noindent\textit{Injectivity.}
Let $h\in Z_qG_{\mathcal M}$ have trivial image in the homotopy
group over $\mathcal N$.  The displayed Moore description gives
$w\in N_{q+1}G_{\mathcal N}$ with $d_0w=h_{\mathcal N}$.
Choose one formula for the graph of $w$ and replace its extra
parameters by a finite variable tuple.  Being a valid marked total
homeomorphism, satisfying $d_iw=1$ for $1\leq i\leq q+1$, and
satisfying $d_0w=h$ are one first-order condition with parameters
in $\mathcal M$.  The condition is satisfiable in $\mathcal N$,
hence in $\mathcal M$.  Its solution is a simplex
$w_0\in N_{q+1}G_{\mathcal M}$ with $d_0w_0=h$.  This proves
injectivity, also for $q=0$.  Translation deals with every other
base component.  The extension map is therefore a weak equivalence.

Apply this result with $D=B\times[0,1]$ and the two marked ends to
obtain the concordance assertion.  For a finite rational PL model,
extending a PL map and extending its definable graph give exactly
the same map.  The resulting square commutes, and its PL vertical
map is a weak equivalence by Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}.  Its other
vertical map has just been proved to be a weak equivalence.
The assertions about each comparison homomorphism follow.
\end{proof}

\begin{corollary}\label{cor-concordance-complete-theory}
Fix a complete o-minimal theory in the given language having a real
model, and a rational realization $B$ of a finite abstract closed PL
manifold.  The degreewise
injectivity, surjectivity, and bijectivity properties of its
PL-to-definable concordance comparison are the same over all models
of that theory, including the real model.
\end{corollary}
\sourcecredit{\citet[Theorem~1.10, p.~4;
Exercise~3.18, p.~24]{Henson2010ModelTheory}.}

\begin{proof}
Two models of a complete theory have elementary embeddings into a
common model.  Indeed, place their elementary diagrams in disjoint
sets of added constants.  A finite part of either diagram is the
instance of an existential sentence consistent with the complete
theory, hence implied by it.  The two finite parts can therefore be
realized simultaneously.  Compactness gives the common model and
the elementary embeddings \cite[Theorem~1.10, p.~4;
Exercise~3.18, p.~24]{Henson2010ModelTheory}.  The rational PL model is preserved by
both embeddings.  Applying the theorem to the resulting zigzag
proves the assertion.
\end{proof}

The reference to a real model specifies the models covered by the
last comparison.  In the language of
ordered fields with one named constant, the complete theory of a
real closed field containing a named positive infinite element is
o-minimal but has no real model.  Thus the example has no real comparison map to which the corollary
could refer.  The asserted invariance transports each established
comparison property through the displayed commuting squares.

\begin{corollary}\label{cor-concordance-countable-model}
If the language is countable, the marked automorphism group in
Theorem~\ref{thm-concordance-elementary-extension} has a
countable simplicial group as a weak model.
\end{corollary}
\sourcecredit{\citet[Theorem~3.8, pp.~19--20;
Theorem~6.1 and proof, p.~35]{Henson2010ModelTheory}.}

\begin{proof}
Start with the finitely many parameters defining $D$ and its marks.
Repeatedly close a countable set under the language's functions and
adjoin a witness to every existential formula with parameters in
the current set which is true in $\mathcal M$.  The union of this
countable sequence is a countable elementary substructure by the
Tarski--Vaught criterion \cite[Theorem~3.8, pp.~19--20;
Theorem~6.1 and proof, p.~35]{Henson2010ModelTheory}.  The set and its marks are defined over it,
and the assertion that $D$ is closed and bounded transfers.  There are only
countably many formulas and finite parameter tuples in each
simplicial degree.  The theorem applied to this elementary
substructure proves the claim.
\end{proof}

The countable-model conclusion concerns cardinality.  Its construction
alone does not provide a decision procedure for the elementary diagram.
For an explicit obstruction, choose $\alpha\in(0,1)\subset\mathbb R$
whose lower rational cut is not computable, and expand the language of
ordered fields by one constant $a$, interpreted as $\alpha$.  Such an
$\alpha$ exists because there are only countably many algorithms and
uncountably many distinct real cuts.  The language is countable and
the structure is o-minimal.  Any elementary substructure containing
$a$ satisfies, for integers $m$ and positive integers $n$,
\[
 \overline m<\overline n\,a
 \quad\Longleftrightarrow\quad m/n<\alpha,
\]
where bars denote the corresponding signed integer terms in the
ordered-ring language.  The map $(m,n)\mapsto
(\overline m<\overline n\,a)$ is computable and needs no inverse
function symbol.  A decision procedure for the elementary diagram,
applied to these sentences, would therefore decide the lower cut.
This contradicts the choice of $\alpha$.  The witness-closing construction
therefore supplies a countable weak model without supplying an effective
elementary diagram; the argument makes no assertion excluding a separate
effective construction of a homotopy model.
\space
\section{Mapping-cylinder neighborhoods and boundary fibers}
\label{sec:concordance-mapping-neighborhoods}

\subsection{Mapping cylinders around a definable zero locus}
\label{subsec-concordance-mapping-cylinder-neighborhoods}
Mapping-cylinder neighborhoods of closed semialgebraic sets over real
closed fields are classical.  Delfs and Knebusch prove their existence
in locally complete ambient spaces
\cite[Theorem~2, p.~48; \S3, pp.~63--65]{DelfsKnebusch1984Retractions};
their Proposition~4.1, p.~66, also gives relative homotopy uniqueness
of extensions.  The construction below records the compact definable
version from scalar triangulation, with the specified outer face,
the continuation of a prescribed strict tube, and the empty cases
made explicit.

Let $K$ be a real closed field with a fixed o-minimal expansion.
Compactness in this subsection means definable compactness, equivalently
closedness and boundedness for the affine definable sets used here.
For a continuous definable map $\varphi:B\to Y$, put
\[
 M_\varphi=(B\times[0,1]\amalg Y)/((b,0)\sim\varphi(b)).
\]
For closed bounded \(B,Y\), we use the affine definable realization
\[
 \{(tb,\varphi(b),t):b\in B,\ 0\le t\le1\}
       \ \cup\ \{(0,y,0):y\in Y\}.
\]
The displayed quotient map is definably closed: the image of each
closed definable subset of its closed bounded domain is closed.
Consequently every continuous definable map constant on its fibers
descends continuously, since the inverse image of a closed definable
set is the closed image of its inverse image upstairs. The same
argument after taking a product with any closed bounded definable
parameter space proves the universal property for total families.
This specifies the quotient and its continuity convention over every
real closed field used below.
An \emph{admissible mapping-cylinder description} of a pair $(V,B)$
with core $Y$ identifies $M_\varphi$ with $V$, is the identity on $Y$,
and identifies $(b,1)$ with the specified point $b$ of the outer face.
The last convention fixes the domain of the attaching map.

\begin{theorem}[Mapping-cylinder descriptions of strict tubes]
\label{thm-concordance-mapping-cylinder-neighborhoods}
Let $X\subset K^n$ be closed and bounded, and let
$f:X\to K_{\ge0}$ be continuous and definable.  Put $Y=f^{-1}(0)$.
For all sufficiently small $\epsilon>0$, the sublevel set
$V_\epsilon=f^{-1}([0,\epsilon])$ admits an admissible
mapping-cylinder description with outer face
$B_\epsilon=f^{-1}(\epsilon)$.  It is a neighborhood of $Y$ in
$X$, and the displayed product structure off $Y$ extends across
$B_\epsilon$ to an exterior collar.  Its pointed quotient by $Y$
is a rigid cone.

More generally, let $V\subset X$ be a closed strict tube about $Y$ whose
pointed quotient by $Y$ has a specified definable rigid-cone
description with base $B$.  Then $(V,B)$ admits an admissible
mapping-cylinder description, possibly different from the initial
cone description.  For a fixed $(V,B,Y)$, all attaching maps
$B\to Y$ obtained from admissible descriptions are definably homotopic.
\end{theorem}
\sourcecredit{\citet[Theorem~2.2(1), p.~6]{Shiota2010PL}.}

In the second assertion, the quotient-cone data give a continuous
definable radius $\rho:V\to[0,1]$, with $\rho^{-1}(0)=Y$, and a
specified definable homeomorphism
\[
 e:B\times(0,1]\longrightarrow V\setminus Y,
 \qquad \rho(e(b,t))=t,\qquad e(b,1)=b.
\]
The strict tube also includes an exterior collar of its specified
outer face. Since $V$ is closed in $X$, it is closed and bounded.
These are the data used in the construction below.
\begin{proof}
The triangulation theorem for a continuous definable scalar
function on a compact definable set
\cite[Theorem~2.2(1), p.~6]{Shiota2010PL} gives a finite polyhedron
$P$, a definable homeomorphism $h:P\to X$, and a nonnegative
piecewise affine function $g=f\circ h$.  Choose a triangulation
on which $g$ is affine on every simplex.  Its zero locus $Z$ is
the subcomplex consisting of faces spanned by zero-valued vertices.
If any positive vertex values occur, choose $\epsilon>0$ with
$2\epsilon$ smaller than all of them.

On a simplex having both zero and positive vertices, write the
barycentric coordinates of $x$ as $(\lambda_v)_v$, and put
\[
 a(x)=\sum_{g(v)=0}\lambda_v,
 \qquad
 y(x)=\frac{1}{a(x)}\sum_{g(v)=0}\lambda_vv.
\]
Whenever $0<g(x)\le2\epsilon$, both the zero and positive
coordinate sums are nonzero.  Indeed
\[
 g(x)=\sum_{g(v)>0}\lambda_vg(v)
   >2\epsilon\sum_{g(v)>0}\lambda_v,
\]
so the latter sum is less than one.  Simplices with only positive
vertices do not meet this sublevel set.  Thus $y(x)$ is defined
there and is continuous across simplex faces: coordinates of
vertices outside a common face are zero, leaving the same formula.

Let $L=g^{-1}(\epsilon)$ and set $\varphi(b)=y(b)$ for $b\in L$.
For $0\le t\le1$ define
\[
 \Psi(b,t)=\varphi(b)+t\bigl(b-\varphi(b)\bigr).
\]
This lies in the simplex containing $b$ and satisfies
$g(\Psi(b,t))=t\epsilon$.  Together with the identity on $Z$,
it defines a continuous definable map $M_\varphi\to g^{-1}([0,\epsilon])$.
For a point $x$ with $r=g(x)>0$, the inverse follows the same
segment to height $\epsilon$:
\[
 b=y(x)+\frac{\epsilon}{r}\bigl(x-y(x)\bigr),
 \qquad t=r/\epsilon.
\]
The total positive barycentric weight of $b$ is
$\epsilon/g(z)<1$, where $z$ is the normalized positive-face
component of $x$; hence $b$ remains in that simplex.  The normalized
zero-face component stays equal to $y(x)$, so these formulas are
mutual inverses off $Z$.  On $Z$ the mapping-cylinder equivalence
relation gives exactly the identity.  A continuous definable
bijection from a closed bounded definable model of this mapping
cylinder to the Hausdorff set $g^{-1}([0,\epsilon])$ is a
homeomorphism.  For example, a closed bounded model is supplied
by $(tb,\varphi(b),t)$ together with $(0,y,0)$ for $y\in Z$.
In this affine model the map just constructed is literally
\[
                  (u,y,t)\longmapsto u+(1-t)y,
\]
so its continuity on the collapsed level is direct.  The model
also has the required universal property for definable families.
The map from the disjoint union $L\times[0,1]\amalg Z$ onto this
model is a continuous definable surjection from a closed bounded
set.  After product with any definable parameter set $T$, it
takes closed definable sets to relatively closed sets: this is
the closed-projection property for a closed bounded definable
factor.  A definable map constant on its fibers therefore
descends continuously, also with parameter $T$.  This verifies
the quotient construction used in the subsequent homotopies.

The same segments continue to height $2\epsilon$: the positive
vertex values are larger than that height, so the same inverse
formula applies.  Consequently
\[
 L\times(0,2\epsilon]\longrightarrow g^{-1}((0,2\epsilon]),
 \qquad (b,r)\longmapsto
 \varphi(b)+(r/\epsilon)(b-\varphi(b))
\]
is a definable product description.  It provides both the inner
collar and the exterior collar at height $\epsilon$.
The set $g^{-1}([0,\epsilon))$ is open in $P$ and contains $Z$,
so this is a neighborhood of the core.  Transport by $h$ proves
the first assertions.  Collapsing the core of a mapping cylinder
gives the cone on its outer face.

The exceptional cases are included.  Components contained in $Z$
need no outer-face preimage.  If $Y=X$, take $B_\epsilon=\varnothing$
and the mapping cylinder $Y$.  If $Y=\varnothing$, then either
$X=\varnothing$ or $f$ has a positive minimum; choose $\epsilon$
below that minimum and the neighborhood and outer face are empty.
For quotients use the pointed convention $X/\varnothing=X\amalg\{o\}$,
so the empty-neighborhood quotient is the cone on the empty set.

For the prescribed strict tube, its cone radius pulls back to a
continuous definable function $\rho:V\to[0,1]$ with zero set $Y$.
The given rigid cone identifies $V\setminus Y$ with
$B\times(0,1]$, preserving $\rho$.  Apply the construction just
proved to obtain an admissible mapping cylinder below a small
height $\eta>0$.  Let $j:B\to\rho^{-1}(\eta)$ be the restriction
of the given positive-radius product.  Transport the new attaching
map along $j$.  Below height $\eta$, use the new mapping cylinder
with radial coordinate rescaled by $\eta$; above height $\eta$,
use the original product.  Both formulas equal $j(b)$ on the
common level.  They glue to a continuous definable bijection
$M_\varphi\to V$ that is the identity on the core and outer face,
and definable compactness again makes it a homeomorphism.
This proves the assertion without requiring the original cone
rays to extend continuously to individual points of $Y$.

Finally, two admissible descriptions give strong definable
deformation retractions $H_i:V\times[0,1]\to V$ onto $Y$,
with final retractions $r_i:V\to Y$.  The homotopy
\[
 (x,s)\longmapsto r_0(H_1(x,s))
\]
runs from $r_0$ to $r_1$ and fixes $Y$ pointwise, since
$r_0|_Y$ is the identity.  Its restriction to the fixed outer
face $B$ joins the two attaching maps.  This proves independence
of their homotopy class; it makes no assertion that the space of
descriptions is contractible.
\end{proof}

\subsection{Attachment fibers at a boundary core}

Lacher characterizes a finite-dimensional compact metric space as
cell-like by the $UV^\infty$ property of an embedding in an ENR
\cite[Theorem~1.1, p.~719]{Lacher1969CellLike}.  The boundary chart
below supplies this property for each attachment fiber.  Definable
triangulation then gives an actual contraction inside the fiber.
For an arbitrary o-minimal real closed field, all compactness,
homotopies, and manifold charts in the definable assertion have
their definable meanings.

\begin{theorem}\label{thm-concordance-boundary-attachment-fibres}
Let $V$ be a closed bounded definable manifold with boundary, let
$Y$ be a union of boundary components, and let $B$ be a closed
bounded definable set.  Suppose that a continuous definable map
\[
 q:B\times[0,1]\longrightarrow V
\]
satisfies $q(b,0)=\varphi(b)\in Y$ and restricts to a homeomorphism
$B\times(0,1]\longrightarrow V\setminus Y$.  Then $\varphi$ is
onto and each fiber $\varphi^{-1}(y)$ is definably contractible.

Over $\mathbb R$, suppose instead that $V$ is a compact topological
manifold with boundary and $B$ is a compact metric ANR, with the
same continuous-map hypotheses.  Then every fiber of $\varphi$ is
cell-like.  In the definable case over $\mathbb R$, these fibers
are contractible finite polyhedra up to definable homeomorphism.
\end{theorem}
\sourcecredit{\citet[Theorem~1.1, p.~719]{Lacher1969CellLike}; \citet[Theorem~2.2(1), p.~6]{Shiota2010PL}.}

\begin{proof}
The image of $q$ is closed and contains the dense set
$V\setminus Y$, so $q$ and $\varphi$ are onto.  

Fix $y\in Y$, put $F=\varphi^{-1}(y)$, and let $O$ be an open
neighborhood of $F$ in $B$, definable in the definable case.
The closed image $\varphi(B\setminus O)$ avoids $y$.  Choose an
open neighborhood $U$ of $y$ in $Y$ such that
$\varphi^{-1}(U)\subset O$.  For $0<\epsilon<1$, the set
\[
 N=U\ \cup\ q\bigl(\varphi^{-1}(U)\times[0,\epsilon)\bigr)
\]
is open in $V$. Indeed, its complement is the image under $q$ of
the closed bounded set
\[
 \bigl((B\setminus\varphi^{-1}(U))\times[0,1]\bigr)
 \ \cup\ \bigl(B\times[\epsilon,1]\bigr).
\]
That image is closed, also in the definable setting over an
arbitrary real closed field.  Choose a boundary half-ball $W$ about $y$ contained in $N$.
Because $Y$ is a union of boundary components, we may choose this
chart so that $W\cap Y$ is its whole flat boundary.  The set
$W\setminus Y$ is then homeomorphic to a convex open half-ball.
In particular, it has a contraction within itself, definable when
the data are definable.

There exists $0<\delta<\epsilon$ with
$q(F\times\{\delta\})\subset W\setminus Y$.  Indeed, the set
\[
 C=\{(b,t)\in F\times[0,1]:q(b,t)\notin W\}
\]
is compact and its projection to $[0,1]$ is closed and avoids zero.
Thus it is disjoint from an initial interval $[0,\delta]$ after
decreasing $\delta$.  This proof also applies to definably compact
sets and definable projections.

The open set
\[
 O_0=\{b\in B:q(b,\delta)\in W\}
\]
contains $F$.  Since $W\setminus Y\subset N\setminus Y$ and $q$
is injective at positive radius, $O_0\subset\varphi^{-1}(U)\subset O$.
Apply a contraction of $W\setminus Y$ to $q(b,\delta)$, and then
compose with
\[
 W\setminus Y\xrightarrow{\ q^{-1}\ }
 \varphi^{-1}(U)\times(0,\epsilon)
 \xrightarrow{\operatorname{pr}_B}\varphi^{-1}(U)\subset O.
\]
This is a nullhomotopy of the inclusion $O_0\hookrightarrow O$.
Its restriction is a contraction of $F$ inside $O$.

For the definable assertion, triangulate the compact pair $(B,F)$
using \cite[Theorem~2.2(1), p.~6]{Shiota2010PL}, and take a barycentric
subdivision.  Write the resulting pair as $(|K|,|L|)$, with $L$ a
full subcomplex of $K$.  If $a_v(x)$ denotes the global barycentric
coordinate of a vertex $v$ of $K$, put
\[
 O_L=\left\{x\in|K|:\sum_{v\in L}a_v(x)>0\right\},\qquad
 r(x)=\frac{\sum_{v\in L}a_v(x)v}{\sum_{v\in L}a_v(x)}.
\]
The vertices from $L$ having positive coordinates at $x$ span a
face in $L$, by fullness.  Hence $r$ is a continuous semialgebraic
retraction $O_L\longrightarrow|L|$.  The segment from $x$ to $r(x)$
stays in a simplex containing $x$.  Transport the retraction to
a definable neighborhood of $F$ in $B$, use the contraction of $F$
inside that neighborhood just constructed, and compose with the
retraction.  This contracts $F$ inside itself.

In the real topological case, the neighborhood construction proves
that $F\subset B$ has property $UV^\infty$: every neighborhood of $F$
in $B$ contains a smaller neighborhood whose inclusion in the first
is nullhomotopic.  We supply the Euclidean neighborhood-retract data
for this particular copy of $B$.  First,
\[
 j:B\longrightarrow V,\qquad j(b)=q(b,1/2),
\]
is an embedding, by restriction of the given product homeomorphism.
Choose finitely many manifold charts $\phi_i:U_i\to H_i$, with $H_i$
open in Euclidean space or in its closed half-space.  Compactness and
normality give a partition of unity $(\rho_i)$ subordinate to these
charts, with each support compactly contained in $U_i$.  If $n_i$ is
the chart dimension, put
\[
 J:V\longrightarrow\mathbb R^{\sum_i(n_i+1)},\qquad
 J(x)=\bigl(\rho_i(x),\rho_i(x)\phi_i(x)\bigr)_i,
\]
extending each product by zero outside $U_i$.  Each coordinate is
continuous: the support lies in its chart and the chart is bounded
on this compact support.  Some $\rho_i(x)$ is positive.  If
$J(x)=J(x')$, its equal positive coordinate at $x'$ allows division
of the corresponding chart coordinates, giving
$\phi_i(x)=\phi_i(x')$ and hence $x=x'$.  Thus $J$ is a continuous
injection of a compact space into a Hausdorff space, and is a
homeomorphism onto its image.  The composite
\[
 \iota=Jj:B\hookrightarrow\mathbb R^{\sum_i(n_i+1)}
\]
is therefore a closed Euclidean embedding.

The metric ANR property applied to this closed embedding gives an
open neighborhood $U$ of $\iota(B)$ and a retraction
$r:U\to\iota(B)$.  Equivalently, $\iota^{-1}r:U\to B$ satisfies
$(\iota^{-1}r)\iota=1_B$.  Hence $B$ is an ENR with specified
embedding and retraction, and $F$ is finite dimensional as a compact
subset of this Euclidean space.  Apply Lacher's characterization to
the embedding $F\hookrightarrow B$ and its $UV^\infty$ neighborhoods
\cite[Theorem~1.1, p.~719]{Lacher1969CellLike}.  It follows that $F$
is cell-like.  This uses the ANR property of $B$; all the neighborhood
homotopies of $F$ were constructed above from the given map $q$.
\end{proof}

\space
\section{The quotient of collar parametrizations}
\label{sec:collar-quotient-comparison}

We retain the definable total-family convention of
Section~\ref{sec-concordance-strict-collar-choices}. Write
\(P(B)\) for the simplicial group of homeomorphisms of
\(B\times[0,1]\) fixing the bottom pointwise and preserving the top
setwise. Write \(E=\operatorname{Col}^{\mathrm{rig}}(X,B)\).
The simplicial set \(U\) records the image of a collar and its
outer face, with a parametrization over the whole simplex required
to exist. The parametrization is not part of the recorded simplex.
The requirement concerns a single total map on that simplex.
The doubled witness is itself a collar: its image on \(B\times[0,2)\) is open in the ambient space, and in a family this openness holds in the total space over the parameter simplex. The witness is not added to the recorded data. All later uses of an extended product collar have this convention.

\begin{proposition}[The actual collar quotient]
\label{prop:collar-actual-quotient}
For a compact definable pair admitting a strict collar, composition
defines a free simplicial right action of \(P(B)\) on \(E\),
and the map recording the collar image and outer face induces an
isomorphism of simplicial sets \(E/P(B)\cong U\). There is a
natural zigzag of weak equivalences
\[
 U\ \longleftarrow\ \operatorname{diag}N(E\mathbin{//}P(B))
       \ \longrightarrow\ BP(B).
\]
In particular \(\pi_1(|U|)\cong\pi_0P(B)\).
\end{proposition}
\sourcecredit{\citet{BVcJardineLecture8}.}

\begin{proof}
The classifying-space argument is the free-action construction in
Jardine, Lecture~8, Lemma~21.1 and the following example,
pp.~6--7 \cite{BVcJardineLecture8}; we apply its two simplicial
directions to the actual total maps of collars.
For \(d\in E_q\) and \(g\in P(B)_q\), the composite \(dg\)
is a collar on the same image and with the same outer face. To
verify strictness, let \(g_1\) be the top-face map. Extend \(g\)
past height one by \((b,t)\mapsto(g_1(b),t)\), and compose
with any doubled-interval extension of \(d\). The two formulas
agree at height one, with their inverses, and paste on closed
pieces of the total parameter space. The open collar interior
is unchanged. This proves that composition is an action on the
specified simplices.

For collars \(d,e\) giving the same image and outer face,
\(g=d^{-1}e\) is the unique total homeomorphism fixing the bottom
and preserving the top. Thus each fiber of \(E_q\to U_q\)
is one free orbit. Pullback commutes with the transition formula,
which proves the stated isomorphism of simplicial sets.

In bidegree \((p,q)\), the nerve of the action groupoid is
\(E_q\times P(B)_q^p\). For fixed \(q\), an orbit is a
groupoid having exactly one morphism between each ordered pair
of objects; its nerve contracts to any of its objects. The map
from this nerve to the discrete set \(U_q\) is therefore a
weak equivalence. In the other direction, projection to
\(P(B)^p\) is a weak equivalence because \(E\) is
contractible by Theorem~\ref{thm-concordance-parametrized-strict-collars}.
Jardine's diagonal lemma applies in each direction and gives
the two displayed maps. The universal simplicial group bundle
identifies \(\pi_1 BP(B)\) with \(\pi_0P(B)\).
For \(B=\varnothing\), all three spaces are points, as the
same formulas show.
\end{proof}

\section{Affine models for attachment and collapse}
\label{sec:affine-collar-gluing}

We first make the quotients in the comparison explicit. A closed
bounded definable set and all its images below are interpreted
in the fixed real closed field. The closed-image statement used
here is Coste's Theorem~3.4 and Corollary~3.6
\cite{CosteHardt}.

\begin{lemma}[Finite marked collapse]
\label{lem:collar-finite-affine-collapse}
Let \(B_1,\ldots,B_m\) be pairwise disjoint nonempty closed
definable subsets of a compact definable affine set \(X\).
There is a compact affine definable quotient \(QX\) whose
fibers are precisely the sets \(B_i\) and the singleton points
outside their union. A continuous definable map out of \(X\)
constant on each \(B_i\) factors uniquely and continuously
through this quotient. For this fixed quotient, its product with any compact definable
parameter space has the same factorization property for total
continuous definable maps. An empty labeled
piece is represented by adjoining an isolated labeled point.
\end{lemma}
\sourcecredit{\citet{CosteHardt}.}

\begin{proof}
Put \(d_i(x)=\operatorname{dist}(x,B_i)\),
\(\rho(x)=\min_i d_i(x)\), and
\[
 w_i(x)=\frac{\prod_{j\ne i}d_j(x)}
                  {\sum_{k=1}^m\prod_{j\ne k}d_j(x)}.
\]
Empty products equal one. Disjointness implies that at most one
\(d_i(x)\) vanishes, so the denominator is positive. Define
\[
 q(x)=\bigl(\rho(x)x,\rho(x),w_1(x),\ldots,w_m(x)\bigr),
 \qquad QX=q(X).
\]
On \(B_i\) the value is \((0,0,e_i)\). Away from their
union the second coordinate is positive and recovers \(x\)
by division. These observations identify every fiber. The image
is closed bounded and definable, and its inverse off the marked
points is continuous.

Let \(f:X\to Z\) be continuous and definable, with constant
value \(z_i\) on \(B_i\), where \(Z\) is affine. The
set-theoretic factorization is unique and definable. For any
\(\varepsilon>0\), the closed bounded set
\(A_{i,\varepsilon}=\{x:\|f(x)-z_i\|\ge\varepsilon\}\)
has closed image under \(q\), and this image avoids
\(q(B_i)\). A sufficiently small ball about \(q(B_i)\)
therefore avoids that image. This proves continuity at the
marked point; continuity elsewhere follows from division.
For families replace \(q\) by \(q\times\mathrm{id}_P\).
Its domain is still closed bounded, its fibers are the required
ones, and the same closed-image argument at each point of the
target proves total continuity. Finite isolated points can be
adjoined in additional affine coordinates, which proves the
empty-piece convention. The quotient for a permutation of the
labels has the canonical coordinate-permutation homeomorphism;
its inverse is the opposite permutation.
\end{proof}

For one marked piece, attaching a collar has the literal model
\[
 FX=(X\times\{0\})\cup(B\times[-1,0])\subset K^{n+1},
\]
with new boundary \(B\times\{-1\}\). Attaching a cone has
the model
\[
 KX=(X\times\{1\})\cup
       \{(tb,t):b\in B,\ 0\le t\le1\}.
\]
For an empty base we adjoin the isolated vertex. The common
face in each union is exactly the prescribed gluing face.
An existing collar of \(B\) in \(X\) extends the new
collar or cone beyond that face. These are finite closed unions
of affine definable sets, so maps agreeing on the common face,
and their displayed inverses, paste continuously. Using separate
coordinate directions gives the finite labeled versions. Explicitly,
the multi-collar model is
\((X\times\{0\})\cup\bigcup_i\{(b,t e_i):b\in B_i,-1\le t\le0\}\),
and the multi-cone model is
\[
 (X\times\{0\})\cup
 \bigcup_i\{(t b,(1-t)e_i):b\in B_i,\ 0\le t\le1\}.
\]
The coordinate vectors distinguish the pieces away from their
attachment faces; the closed-piece pasting argument therefore
applies to each formula and its inverse.

Let \(\mathcal B\) be the simplicial groupoid of compact
definable pairs with a closed labeled boundary admitting a
strict collar; the collar is not chosen. Morphisms are
homeomorphisms of pairs. For several labels require disjoint
strict collar neighborhoods. Such neighborhoods can be obtained
from any finite collection of disjoint compact boundary pieces
by shrinking the available collars. For nonempty pieces choose
\(\delta>0\) with \(3\delta<\operatorname{dist}(B_i,B_j)\)
for every distinct pair. Definable uniform continuity of the
finitely many maps \(c_i\) supplies \(\epsilon_i>0\)
such that \(c_i(B_i\times[0,2\epsilon_i])\) lies in
the \(\delta\)-neighborhood of \(B_i\). These neighborhoods
are pairwise disjoint. The collars
\((b,t)\mapsto c_i(b,\epsilon_i t)\) and their
doubled-interval extensions give the required marked neighborhoods.

Write \(\mathcal C^{\mathrm{rig}}\) for pairs with a chosen
strict collar \(c\), with morphisms satisfying
\(f c(b,t)=c'(f_B(b),t)\). Write
\(\mathcal D^{\mathrm{rig}}\) for pointed spaces with a
chosen strict cone and its parametrization from the cone on its
actual outer face; its morphisms satisfy the analogous radial
formula. In \(\mathcal D\) the cone image, vertex and actual
outer face are retained, and the parametrization is forgotten.
All mapping simplices are the total families specified earlier.

\begin{theorem}[The rigid attachment comparisons]
\label{thm:collar-rigid-attachment-equivalences}
Attachment defines enriched equivalences
\[
 \mathcal B\xrightarrow{F}\mathcal C^{\mathrm{rig}},
 \qquad
 \mathcal B\xrightarrow{K}\mathcal D^{\mathrm{rig}}.
\]
They induce actual isomorphisms on the indicated simplicial
mapping spaces. Collapsing the inner boundary defines an
enriched equivalence
\(\mathcal C^{\mathrm{rig}}\to\mathcal D^{\mathrm{rig}}\).
Forgetting the cone parametrization defines an essentially
surjective functor
\(\mathcal D^{\mathrm{rig}}\to\mathcal D\)
that is a weak equivalence on every mapping space. These
statements include finite labeled families and empty pieces.
\end{theorem}
\sourcecredit{\citet{CosteHardt}. Coste Theorem~3.4 and Corollary~3.6 pp.~26--27; Brown Lemmas~1--4 pp.~333--337; Hatcher PropositionA.1 p.~520 and the explicit Alexander formulas in this chapter.}

\begin{proof}
The geometric method is cutting at the marked outer face and
reattaching the explicit product or cone. The only homotopy
step is the base-pointwise Alexander contraction of
Theorem~\ref{thm-concordance-fibrewise-cone-automorphisms}.

For a collar or cone image \(C\) with outer face \(D\),
let \(E=Z\setminus(C\setminus D)\). Strictness makes
\(E\) a closed compact definable exterior with a collar
along \(D\). The exterior construction is inverse to
attachment: on an attached object it recovers \((X,B)\),
and on any rigid object the chosen parametrization identifies
the reattached object with \(Z\). A map of exteriors
\(h:E\to E'\) extends on the added product by
\((d,t)\mapsto(h_D(d),t)\), and on the added cone by
\([d,t]\mapsto[h_D(d),t]\). Its inverse is obtained
from \(h^{-1}\) by the same formulas. Restriction and
extension are inverse on each whole parameter simplex.
They preserve composition because the boundary maps compose,
and they commute with pullback because the formulas do not
change the parameter. This proves the two enriched equivalences
and their natural comparison isomorphisms.

For collapse, apply Lemma~\ref{lem:collar-finite-affine-collapse}
to the inner boundary. On a collar \(c:B\times[0,1]\to Z\),
put \(d=c(b,1)\). Its quotient is identified with the attached
cone on the exterior by
\[
 q(c(b,t))\longmapsto[d,t],\qquad
 q(x)\longmapsto x\quad(x\in E).
\]
At height zero the first formula has one value, and at height
one it agrees with the exterior formula. The inverse sends
\([d,t]\) to \(q(c(b,t))\) and is \(q\) on the
exterior. The quotient lemma and closed pasting prove both
maps continuous on total parameter spaces. The inverse
blow-up attaches \(D\times[0,1]\) to the same exterior.
The formulas just given identify both composites with their
starting objects; on a morphism the same boundary map is used
throughout. Thus both naturality identities and both inverse
identities hold as equalities of the actual maps.

Fix two rigidified cone objects, with parametrizations
\(\psi:CD\to C\) and \(\psi':CD'\to C'\).
For an unrigidified morphism \(f\), let \(a=f|_D\) and
define \(N(f)\) to equal \(f\) on the exterior and
\(\psi'C(a)\psi^{-1}\) on the cone. The formulas and
their inverses agree at the outer face. Thus \(N(f)\) is
rigidified, and \(N(fg)=N(f)N(g)\) by the exterior and
radial formulas. The map \(k=N(f)^{-1}f\) is the identity
outside \(C\) and fixes its base and vertex. Let \(A_s(k)\)
be its Alexander contraction, with \(A_0(k)=\mathrm{id}\)
and \(A_1(k)=k\), extended by the identity on the exterior.
Then \(N(f)A_s(k)\) joins \(N(f)\) to \(f\), and
is stationary when \(f\) was rigidified. Dilation commutes
with every cone map \(C(a)\), so all these formulas respect
the boundary maps and the simplex pullbacks. They supply a
deformation retraction on each mapping space. Every cone
object has a parametrization by its definition, proving
essential surjectivity.

For finitely many disjoint marked neighborhoods, all the
constructions take place separately on their closed pieces
and agree with the exterior map on each outer face. They
therefore paste, with the same inverse formulas. An isolated
vertex cuts to an empty boundary; reattaching it returns that
vertex. This verifies the empty case as well.
\end{proof}

\section{The automorphism fiber of collapse}

For a compact definable \(B\), let \(A=\operatorname{Homeo}_{\rm def}(B)\),
let \(J\) be the simplicial group of homeomorphisms of
\(B\times[0,1]\) preserving both ends setwise, and let
\(H\) be the group of automorphisms of \(CB\) fixing
the vertex and preserving its actual base setwise. Collapse
of the bottom defines a homomorphism \(Q:J\to H\).
All groups here have the total-family simplices already specified.

\begin{proposition}[Fiber of the collapse morphism]
\label{prop:collar-collapse-automorphism-fibre}
The homotopy fiber of the actual simplicial map \(Q:J\to H\)
at the identity has weak homotopy type \(P(B)\). This comparison
respects the top evaluation maps and the group sections supplied
by product extension and coning.
\end{proposition}
\sourcecredit{\citet{GoerssJardine}. Goerss--Jardine V.2 pp.~262--269; Hatcher Theorem~4.5 and Lemma~4.6 pp.~346--347; Alexander contraction proved explicitly in this chapter.}

\begin{proof}
Let \(P^{\rm top}(B)\) be the kernel of top evaluation
\(J\to A\), and let \(H_0\) be the kernel of base
evaluation \(H\to A\). The sections are
\(L(a)(b,t)=(a(b),t)\) and \(C(a)\), respectively.
The actual isomorphisms of underlying simplicial spaces are
\[
 (p,a)\longmapsto pL(a),\qquad
 (k,a)\longmapsto kC(a).
\]
The inverse coordinates are
\(j\mapsto(jL(j|_1)^{-1},j|_1)\) and the same formula
with \(C\) for \(h\). Composition in the first coordinates is
\[
 (p,a)(p',a')=
 \bigl(pL(a)p'L(a)^{-1},aa'\bigr),
\]
and the second has the identical formula with \(L\) replaced
by \(C\). Collapse intertwines these sections, so in these
coordinates it is \((p,a)\mapsto(Q(p),a)\).

The Alexander contraction makes \(H_0\) contractible. The
mapping-path model for the homotopy fiber of \(Q\) is therefore
the product of the homotopy fiber of
\(P^{\rm top}(B)\to H_0\) with the homotopy fiber of
\(\mathrm{id}_A\). The second factor is contractible.
In the first factor, projection to \(P^{\rm top}(B)\)
has fiber the loop space of the contractible space \(H_0\),
and is a weak equivalence. Equivalently, insert the Alexander
path from \(Q(p)\) to the identity to obtain its section;
contraction of the path-space fibers gives the inverse on
homotopy groups. Finally interval reversal
\(R(b,t)=(b,1-t)\) induces the group isomorphism
\(p\mapsto RpR\) from \(P(B)\) to \(P^{\rm top}(B)\).
These are the asserted maps and inverse comparisons.
\end{proof}

The same method gives the categorical choice fiber while retaining
the outer boundary explicitly. Give the cone radius two and let
\(H\) preserve its vertex and its radius-two base. Let
\(J\subset H\) preserve its radius-one subcone. Evaluation
on the outer base splits both groups over \(A\).

\begin{proposition}[The derived choice of a marked subcone]
\label{prop:collar-derived-subcone-fibre}
For these marked groups, the homotopy fiber of \(BJ\to BH\)
is weakly equivalent to \(BP(B)\), and is connected.
\end{proposition}
\sourcecredit{\citet[Corollary~V.2.7, pp.~263--264]{GoerssJardine}.}

\begin{proof}
Write \(J_0,H_0\) for the outer-base-fixed kernels. The
group \(H_0\) is Alexander-contractible. Restriction of
\(J_0\) to the shell \(B\times[1,2]\) is a split
surjection onto its top-fixed homeomorphism group. A section
extends the inner-face map by its cone on the radius-one
subcone. The kernel consists of base-pointwise and vertex-fixed
automorphisms of that subcone, and contracts by Alexander's
formula. The two split decompositions are actual product
decompositions of simplicial spaces. Restriction therefore
gives \(J_0\simeq P(B)\), after reversing and rescaling
the shell coordinate. The map \(BH\to BA\) is a weak
equivalence, while the split group sequence for \(J\to A\)
identifies the homotopy fiber of \(BJ\to BA\) with
\(BJ_0\). This proves the claimed fiber. Its model \(BJ_0\)
is connected. In the components of the corresponding simplicial
groupoids, these classifying spaces are the automorphism-group
classifying spaces, so this is also the indicated derived
choice fiber of the forgetful functor.

Here are explicit maps for the classifying-fiber identification.
For a degreewise surjection of simplicial groups
\(\pi:G_1\to G_2\) with kernel \(K_0\), the homogeneous
bar constructions give a pullback square
\[
\begin{array}{ccc}
 EG_1/K_0&\longrightarrow&EG_2\\
 \downarrow&&\downarrow\\
 BG_1&\xrightarrow{B\pi}&BG_2.
\end{array}
\]
Indeed, a tuple above the orbit of a tuple in \(G_1\) differs
from its image in \(G_2\) by a common right multiplier.
Surjectivity lifts this multiplier, uniquely modulo \(K_0\).
The universal free bundle on the right is a Kan fibration\cite[Corollary~V.2.7, pp.~263--264]{GoerssJardine},
and its total space is contractible. The map
\(BK_0\to EG_1/K_0\) induced by \(EK_0\to EG_1\)
is a weak equivalence by the free-action argument of
Proposition~\ref{prop:collar-actual-quotient}.
This gives the kernel-to-fiber map for \(J\to A\).

More directly, reverse and rescale the shell coordinate to
send \(p\in P(B)\) to a top-fixed shell map, and extend its
inner-face map conically. Denote the resulting homomorphism
\(P(B)\to J_0\subset J\) by \(\sigma\).
The composite into \(H\) lies in \(H_0\). Its reversed
Alexander contraction supplies a nullhomotopy of
\(B\sigma:BP(B)\to BH\): at each contraction time the
formula is conjugation on the shrunken cone and the identity
outside, hence preserves products. Apply that formula to each
entry of a bar simplex. Thus \(B\sigma\), together with this
specified nullhomotopy, defines an actual map
\[
 BP(B)\longrightarrow\operatorname{hofib}(BJ\longrightarrow BH).
\]
Under the square over \(BA\) this map is the preceding
kernel-to-fiber equivalence, composed with the split shell
equivalence \(BP(B)\to BJ_0\). It is therefore a weak
equivalence, with the claimed connected source.
\end{proof}

\section{Naturality of absorption}

Let \(U\) forget the chosen attached collar and \(V\) forget
the chosen attached cone. Let \(Q\) collapse the original
boundary to a marked point. The two absorption comparisons
have a precise naturality requirement.

\begin{proposition}[The absorption maps and their naturality domain]
\label{prop:collar-absorption-naturality}
On \(\mathcal B\) with all pair homeomorphisms, there is
no natural isomorphism \(UF\Rightarrow\mathrm{id}\),
and no natural isomorphism \(VK\Rightarrow Q\).
For pairs with a chosen extended collar
\(c:B\times[0,2]\hookrightarrow X\), and morphisms
preserving its product coordinates, both natural isomorphisms
exist. The second is the quotient of the first by the
respective inner boundaries.
\end{proposition}
\sourcecredit{\citet{CosteHardt}. Coste Theorem~3.4 and Corollary~3.6, pp.~26--27; Armstrong Theorem~2, pp.~123--124; the collar coordinates are constructed in the proof.}

\begin{proof}
Take \(X=[0,1]\) with \(B=\{0\}\). Every increasing
piecewise affine self-homeomorphism fixes both endpoints;
for every interior point there is such a map moving that
point. Their common fixed set is therefore exactly \(\{0,1\}\).
All their extensions under \(F\) fix the entire newly
attached interval pointwise. Naturality would send that
interval injectively into the common fixed set, which is
impossible. The same argument applies to \(K\): coning
the map on a one-point boundary fixes the whole attached
cone interval, and \(QX\) is the original interval with
its left endpoint marked. This proves both asserted failures
by the actual action on this object.

For the category with extended collars, use its coordinate
\(t\in[-1,2]\) on the union of the attached collar with
the chosen one, and define
\[
 \alpha_X(b,t)=c\bigl(b,2(t+1)/3\bigr).
\]
Outside that extended collar use the identity. At \(t=2\)
the formulas agree, and the inverse coordinate is
\(t=3u/2-1\). Thus \(\alpha_X\) is a total
homeomorphism taking the new boundary to the old one.
For a product-preserving map \(f\), both composites in
\(f\alpha_X=\alpha_{X'}UF(f)\) have the formula
\(c'(f_B(b),2(t+1)/3)\) on this region and \(f\)
on the exterior. This proves strict naturality, also for
simplex families.

Quotient the source by its new boundary and the target by
its old boundary. The first quotient is the attached-cone
space \(KX\), using the explicit gluing models above;
the second is \(QX\). The quotient lemma gives an
isomorphism \(\beta_X:VKX\to QX\) satisfying
\(q_X\alpha_X=\beta_X q_{UF X}\), with the source
quotient identified with \(KX\). Factoring the already
proved naturality square through these surjections proves
the naturality square for \(\beta\), with the same
identity for their inverses. Separate disjoint collar
coordinates give the finite labeled version. For an empty
piece the first map is the identity and the second fixes
the adjoined isolated vertex.
\end{proof}

\space
\section{Compact charts and their marked boundaries}
\label{sec:concordance-compact-charts}

\subsection{Compact marked charts}

\begin{lemma}[Compact marked charts and boundary preservation]
\label{lem-concordance-compact-marked-charts}
Let $P$ be a compact polyhedron over an o-minimal real closed field.
A definable manifold chart at a point $p\in P$ gives a PL manifold
chart at $p$ in the existing PL structure on $P$.
For a boundary chart the conclusion respects its marked boundary.
Consequently a definable homeomorphism between compact definable
manifolds with boundary preserves their boundaries.
\end{lemma}
\sourcecredit{\citet[Theorem~2.1 and the paragraph before Theorem~2.2, author pp.~5--6]{Shiota2010PL}.}

\begin{proof}
Let $R$ be an o-minimal real closed field and let $P$ be a finite
polyhedron with its specified PL structure. Suppose that a definable
chart at $p$ identifies a relatively open neighborhood $U\subset P$
with an open subset of $R^n$ or of
$H^n=\{(x_1,\ldots,x_n):x_n\geq0\}$. In the second case the chart
marks the inverse image of $\partial H^n$. We construct a PL chart
in the existing structure and identify its boundary with this mark.

The inputs from the literature are the ambient definable triangulation theorem and compact marked Hauptvermutung in \cite[Theorem~2.1 and the paragraph before Theorem~2.2, author pp.~5--6]{Shiota2010PL}. In particular no approximation assertion about
the original homeomorphism is used. Finite simplicial homology below
has coefficients $\mathbb F_2$ and is computed from finite links;
its definition works over every ordered field.

Translate the chart so that $p$ maps to $0$. Choose a closed small
box $D$ about $0$ in the interior case. In the boundary case choose
$D=[-a,a]^{n-1}\times[0,a]$, with $a>0$, contained in the chart image,
and put $F=[-a,a]^{n-1}\times\{0\}$. The inverse image
$Q=h^{-1}(D)$ is definably compact and contains a neighborhood of
$p$ in $P$. Indeed a smaller open box, or relatively open half-box,
around $0$ has inverse image open in $U$ and hence in $P$.
In the boundary case put $A=h^{-1}(F)$.

Subdivide the specified finite triangulation of $P$ so that $p$ is
a vertex. The ambient triangulation theorem supplies a definable
self-homeomorphism $\tau:P\longrightarrow P$ preserving every
simplex of this subdivision, such that
$Q'=\tau^{-1}(Q)$ and, in the boundary case,
$A'=\tau^{-1}(A)$ are subpolyhedra of a common finite subdivision.
Since $\{p\}$ is a simplex, $\tau(p)=p$. The restriction gives the
explicit definable homeomorphism of compact marked polyhedra
\[
 (Q',A',\{p\})\xrightarrow{\ h\tau\ }(D,F,\{0\});
\]
omit $A',F$ in the interior case. Shiota's compact marked
Hauptvermutung gives a PL homeomorphism
$v:Q'\longrightarrow D$ with $v(p)=0$ and $v(A')=F$ when those
marks are present. Here $Q'$ has the subpolyhedron structure of the
original $P$. The existence of $v$ is precisely the conclusion of
that named theorem; $v$ is not asserted equal to $h\tau$.

Let $O$ be the relative interior of $D$ after removal of its
artificial outer faces: $O=(-a,a)^n$ in the interior case, and
$O=(-a,a)^{n-1}\times[0,a)$ in the boundary case. Set
\[
 V=\operatorname{int}_P(Q')\cap v^{-1}(O).
\]
This is an open neighborhood of $p$ in $P$. Its image $v(V)$ is open
in $R^n$ or $H^n$, respectively: the first factor is open in $Q'$
and $v$ is a homeomorphism of $Q'$ onto $D$, while $O$ is open in
the indicated model space. Consequently $v|_V$ is a PL chart in
the specified PL structure. This already establishes the asserted
local PL manifold structure without identifying its marked face.

We now prove that its face agrees with the original mark. This
step is necessary because the ambient triangulation may have moved
$A$. At every point $q$ of the original chart use the construction
just given with $q$ as marked vertex and with a sufficiently small
closed box centered at $h(q)$. Choose the whole box in the interior
when $h(q)\notin\partial H^n$, and a half-box when
$h(q)\in\partial H^n$. It produces a subpolyhedron neighborhood
$Q'_q\subset P$ and a pointed PL homeomorphism to a closed box or
half-box, centered at the distinguished point. The inclusion of
this subpolyhedron neighborhood and finite PL excision identify
the local simplicial homology of $P$ at $q$ with that of this
pointed box. More explicitly, subdivide to make $q$ a vertex and
take a closed star lying in the neighborhood. The finite relative complex $C_*(\operatorname{st}(q),\operatorname{lk}(q);\mathbb F_2)$ is the shifted augmented link complex: on a cone simplex the identification is $q*\sigma\mapsto\sigma$, with the boundary signs prescribed by that cone ordering. Excision and the radial retraction of the punctured star onto its link identify this finite pair with the local group. The pointed PL map induces the chain comparison after common subdivision. Thus the comparison is effected by inclusion,
subdivision, and the chain map of this pointed PL homeomorphism.

For an interior box its link is a PL $(n-1)$-sphere, and for a
half-box at its flat face its link is a PL $(n-1)$-ball. The
augmented simplicial chain complexes therefore give
\[
 H_n^{\mathrm{PL}}(P,P\setminus\{q\};\mathbb F_2)
 =\begin{cases}\mathbb F_2,&h(q)\notin\partial H^n,\\
                  0,&h(q)\in\partial H^n.
   \end{cases}
\]
The notation denotes the local link calculation just described,
so it makes no appeal to ordinary singular simplices on a
non-Archimedean order topology. For $n=0$, the local group is
$H_0=\mathbb F_2$ and the boundary is empty.

Apply the same finite link calculation directly to the new PL
chart $v|_V$. It identifies the zero locus of this local group
with $v^{-1}(\partial H^n)$. On $V\cap U$ the preceding displayed
formula identifies that very locus with the original marked
boundary $h^{-1}(\partial H^n)$. Shrinking to $V\cap U$ proves
the required equality of the two marks, by the explicit local
homology comparison maps. No assertion that $\tau(A)=A$ is needed.

Finally let $f:M\longrightarrow N$ be a definable homeomorphism
of compact definable manifolds with boundary. Choose finite
definable triangulations $a:P\to M$ and $b:Q\to N$. Pulling the
charts back gives definable charts on these finite polyhedra, so
the preceding construction proves that their existing PL
structures are manifold structures, with boundary loci exactly
$a^{-1}(\partial M)$ and $b^{-1}(\partial N)$. For each $p\in P$
write $q=b^{-1}fa(p)$. Apply compact marked Hauptvermutung to the
definable homeomorphism
\[
 (P,\{p\})\xrightarrow{\ b^{-1}fa\ }(Q,\{q\}).
\]
The resulting pointed PL homeomorphism $u_p$ induces an
isomorphism of the finite local link homology groups at $p$ and
$q$, by its simplicial chain map after subdivision. It also
preserves the local dimension. The two displayed local-group
calculations show
$p\in a^{-1}(\partial M)$ exactly when
$q\in b^{-1}(\partial N)$.
As $q=b^{-1}fa(p)$, this is $f(\partial M)=\partial N$.
The maps $u_p$ are auxiliary pointed PL homeomorphisms; the
assertion about the original $f$ follows point by point from their
specified source and target marks.
\end{proof}
\space
\section{Concordance comparison and coefficient transport}

\begin{theorem}[Concordance comparison and coefficient transport]
\label{thm-concordance-component-comparison}
Let $K$ be a real closed field with an o-minimal expansion, and let
$B$ be a closed definable manifold, with closedness including definable
compactness. Choose a finite PL manifold model $|L|_K$ and a definable
homeomorphism $u:|L|_K\to B$. In this statement $P_{\rm PL}(B;K)$
means $P_{\rm PL}(|L|_K)$, and its map to $P_{\rm def}(B;K)$ is
\[
 i_u(h)=(u\times\operatorname{id}_I)\,h\,
                  (u\times\operatorname{id}_I)^{-1}.
 \tag{CC0}
\]
A concordance fixes the bottom pointwise and preserves the free top
setwise. All simplices preserve their entire parameter simplex;
PL families are jointly PL. The actual simplicial homomorphism (CC0)
induces a group isomorphism
\[
 \pi_0P_{\rm PL}(B;K)\xrightarrow{\ \simeq\ }
 \pi_0P_{\rm def}(B;K).
 \tag{CC1}
\]
For a fixed finite abstract model, extending the real closed field of
coefficients induces isomorphisms on these PL component groups.

Over $\mathbb R$, when every component of $|L|_{\mathbb R}$ has
dimension at least five, the actual forgetful map of simplicial groups
\[
 P_{\rm PL}(|L|_{\mathbb R})
       \longrightarrow P_{\rm TOP}(|L|_{\mathbb R})
 \tag{CC2}
\]
is a weak equivalence, in every degree and on every component.
Thus, for any $K$, the chosen finite model and its real realization
also identify the definable component group in (CC1) with the TOP
component group of that realization in this dimension range.
\end{theorem}
\sourcecredit{\citet{Shiota2010PL}; \citet[Remark~4.7, p.~1747]{C3GoodwillieKrannichKupers2024}.
Its component isomorphism and its coefficient transport are also \cite[Theorem~1.1]{IVA_PLComparison2026}.}

\begin{proof}
\emph{1. The component map and its relative conditions.}
Conjugation by $u\times\operatorname{id}_I$ is an isomorphism of
the definable concordance groups. We may therefore work on the
polyhedron $X=|L|_K\times I$, with
$A=|L|_K\times\{0\}$ and $T=|L|_K\times\{1\}$.
Choose a finite triangulation of $(X,A,T)$. Write $G_{\rm PL}$ and
$G_{\rm def}$ for the homeomorphisms of $X$ fixing $A$ pointwise
and preserving $T$. A simplex of the concordance group is a family
of these homeomorphisms preserving the simplex parameter. Hence
$\pi_0$ is the group of relative isotopy classes; any finite chain
of paths is concatenated by linear reparametrizations of intervals.
The inclusion $i:G_{\rm PL}\to G_{\rm def}$ preserves composition
and inversion. Conjugating this inclusion gives (CC0).

We use Shiota's relative triangulation results: the complement to
Theorem~2.1, Theorem~2.2(3) and its complement, and the relative
isotopy proof of Lemma~3.3, pp.~43--46 \cite{Shiota2010PL}.
The fixed subpolyhedra, preserved subpolyhedra and parameter
endpoints are finite marked data in these statements. We give the
relative corrections that produce homeomorphisms and isotopies
through homeomorphisms in the present application.

Take $f\in G_{\rm def}$. Simultaneous triangulation of the images
of the simplexes, with the markings $A,T$, first provides an ambient
isotopy $\pi_t$ making these images polyhedral. Its correction on
$A$ is $\tau_t=f^{-1}\pi_t f|_A$. It preserves the cells of the
triangulation of $A$. Extend it cell by cell to an isotopy
$\widetilde\tau_t$ of $X$ preserving the cells. Then
\[
 f_t=\pi_t f\widetilde\tau_t^{-1},\qquad
 f_t|_A=\pi_t f(f^{-1}\pi_t f)^{-1}|_A=f|_A,
 \tag{CC3}
\]
and the final images of the simplexes are polyhedral. These are
the relative Alexander extensions in the cited proof; an explicit
parameter-preserving extension is given below. Replace $f$ by
this final map.

The complement to Theorem~2.1 now gives an isotopy $\omega_t$
from $f$ to a PL homeomorphism, with
$\omega_t(\sigma)=f(\sigma)$ for every cell $\sigma$.
On $A$, $\xi=\omega_1^{-1}f$ is PL and preserves every cell.
Let $\widetilde\xi:X\to X$ be its cell-preserving PL extension.
Prescribe the following map on the partial boundary of the
parameter cylinder:
\[
 \Xi(x,0)=(x,0),\qquad
 \Xi(a,t)=(\omega_t^{-1}f(a),t),\qquad
 \Xi(x,1)=(\widetilde\xi(x),1).
 \tag{CC4}
\]
The prescriptions agree on their intersections. Extending cell
by cell gives a definable homeomorphism of $X\times I$ preserving
the parameter and every cell prism. Write
$\Xi(x,t)=(\Xi_t(x),t)$. The family
\[
 \eta_t=\omega_t\Xi_t
 \quad\text{satisfies}\quad
 \eta_t|_A=f|_A,\quad \eta_0=f,\quad
 \eta_1=\omega_1\widetilde\xi\in G_{\rm PL}.
 \tag{CC5}
\]
The markings include $T$, so this family also preserves the top.
This proves surjectivity of $\pi_0i$.

For injectivity, take $f_0,f_1\in G_{\rm PL}$ and a definable
isotopy $F(x,t)=(F_t(x),t)$ relative to $A$ between them. A PL
reparametrization makes it constant near the two parameter endpoints.
Apply Theorem~2.2(3) to the time projection, with the finite family
of images $F(\sigma\times I)$. The ambient modification preserves
this projection and is the identity near the parameter endpoints.
The correction (CC3), relative to $A\times I$ and the endpoints,
retains these conditions. Thus every prism has polyhedral image.

Treat the simplexes $\sigma$ in increasing dimension. The family
is already PL on the proper faces of $\sigma\times I$ and on its
two temporal faces. The complement to Theorem~2.2 gives a PL
homeomorphism
\[
 \omega:\sigma\times I\longrightarrow F(\sigma\times I)
\]
which preserves the time projection and the images of these faces.
On the entire prism boundary, $\xi=\omega^{-1}F$ is PL and
preserves height. The required extension has an explicit formula.
For the convex prism $Q=\sigma\times I$, put
$c=(\operatorname{bar}(\sigma),1/2)$. Every point other than $c$
has a unique expression $(1-r)c+rz$, with $z\in\partial Q$ and
$0<r\leq1$. For a homeomorphism $\xi$ of $\partial Q$, set
\[
 E_\xi(c)=c,\qquad
 E_\xi((1-r)c+rz)=(1-r)c+r\xi(z).
 \tag{CC6}
\]
Its inverse is $E_{\xi^{-1}}$. Cone a boundary triangulation on
which $\xi$ is affine from $c$; the resulting formula is affine
on every cone simplex. Thus $E_\xi$ is PL. If $p\xi(z)=p(z)$,
the affine formula for $p$ gives $pE_\xi(x)=p(x)$. This extension
is therefore jointly PL and time-preserving. For definable boundary
data the same formula gives a definable extension. Applying it to
whole prisms also gives the extension used in (CC4).

Replace $\omega$ by $\omega E_\xi$. It now agrees with $F$ on
the entire prism boundary, so the new $\xi=\omega^{-1}F$ is the
identity there. Extend it to coface prisms by (CC6), using the
identity on the other faces and outside the star of $\sigma$.
This gives a definable homeomorphism $\Xi$ of $X\times I$,
preserving time and fixed on $A\times I$ and the two endpoints.
Then $F\Xi^{-1}$ equals $\omega$ on $\sigma\times I$ and
preserves the part already made PL. The finite induction gives
a jointly PL family from $f_0$ to $f_1$, relative to $A$ and
preserving $T$. Each modification is a composition of
parameter-preserving homeomorphisms, so every slice is a
homeomorphism. This proves injectivity of $\pi_0i$. Since $i$
is a group homomorphism, the component bijection is a group
isomorphism. Conjugation by the chosen definable $u$ proves (CC1)
for the original $B$.

\emph{2. Coefficient transport and its actual maps.}
Realize the finite abstract complex $L$ using standard basis
vertices, hence over the rationals. Let $k$ be the real closed
field of real algebraic numbers, with its ordered embeddings in
$K$ and $\mathbb R$. Extending the finitely many affine pieces
gives simplicial homomorphisms
\[
 e_E:P_{\rm PL}(|L|_k)\longrightarrow P_{\rm PL}(|L|_E)
       \qquad(E=K,\mathbb R).
 \tag{CC7}
\]
Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients} proves
that these actual coefficient-extension maps are weak equivalences,
with the group operations induced by composition. In particular
$(e_E)_*$ is a group isomorphism on $\pi_0$. The transport from
$K$ to $\mathbb R$ used here is exactly
$(e_{\mathbb R})_*(e_K)_*^{-1}$. On the definable group of $B$,
precompose it with $(i_u)_*^{-1}$. This specifies every comparison
map and the chosen model on which it depends.

\emph{3. The PL--TOP map in every degree.}
We use the following result from the literature: for every PL manifold
$M$ of dimension at least five, the forgetful map
$C^{\rm PL}(M)\to C^{\rm Top}(M)$ is a weak equivalence.
Goodwillie--Krannich--Kupers state it in
\cite[Remark~4.7, p.~1747]{C3GoodwillieKrannichKupers2024},
referring to Burghelea--Lashof, Theorem~6.2. Their definition of
$C^{\rm Top}(M)$ in Section~4.2, p.~1745, fixes a neighborhood of
$M\times\{0\}\cup\partial M\times I$. The PL model uses jointly
PL families preserving the parameter simplex. This input concerns
the actual forgetful map and all its homotopy groups. Our real
model is closed, so its spatial boundary is empty. We compare
the neighborhood condition exactly with our pointwise condition
on the bottom.

Write $B_0=|L|_{\mathbb R}$. For $0\leq s\leq1/4$, define
mutually inverse PL homeomorphisms
\[
 \lambda_s(t)=\min\{t+s,(1+t)/2\}:I\longrightarrow[s,1],
 \qquad
 \mu_s(v)=\max\{v-s,2v-1\}:[s,1]\longrightarrow I.
 \tag{CC8}
\]
The two affine pieces meet at $t=1-2s$, or equivalently at $v=1-s$,
which verifies the inverse formula. For a bottom-fixed homeomorphism
$h$ of $B_0\times I$, let $L_s=\operatorname{id}_{B_0}\times\lambda_s$
and set
\[
 H_s(h)(b,v)=
 \begin{cases}
  (b,v),&0\leq v\leq s,\\
  L_s h L_s^{-1}(b,v),&s\leq v\leq1.
 \end{cases}
 \tag{CC9}
\]
At $v=s$, $L_s^{-1}(b,s)=(b,0)$ and $h(b,0)=(b,0)$, so the
formulas agree. Moreover $H_s(h)^{-1}=H_s(h^{-1})$,
$H_0(h)=h$ and $H_s(\operatorname{id})=\operatorname{id}$.
For each $s$, the map $H_s$ preserves composition, by conjugation
on the upper cylinder and the identity on the lower cylinder.

We check continuity with parameters. The maps $L_s$ and $L_s^{-1}$
are jointly continuous on their closed domains. Near $v=0,s=0$,
\[
 0\leq\mu_s(v)\leq v,\qquad
 0\leq\lambda_s(t)-t\leq s.
\]
For a continuous family of $h$ on a compact parameter space,
uniform continuity of $h$ and $h^{-1}$, together with their fixed
restriction to the bottom, makes the two pieces of (CC9) uniformly
close to the identity near the moving seam. Hence (CC9) is jointly
continuous, including at $s=0$, in the compact-open topology.
This applies to every family on a parameter simplex.

For a jointly PL family $h$, the maps
$(s,t)\mapsto(s,\lambda_s(t))$ and
$(s,v)\mapsto(s,\mu_s(v))$ are PL: they are affine on the two
polyhedral regions specified by their respective inequalities.
Compose with $h$ and paste along $v=s$. A finite subdivision gives
a jointly PL family. The construction commutes with restrictions
of parameters and fixes every parameter face on which the given
family is the identity.

At $s=1/4$, (CC9) fixes the collar $B_0\times[0,1/4]$. If $h$
already fixes $B_0\times[0,\varepsilon]$, every $H_s(h)$ fixes
that same collar: for $s\leq v\leq\varepsilon$, one has
$\mu_s(v)\leq v\leq\varepsilon$. Thus the homotopy $H_s$
preserves the subgroup fixing a bottom collar germ. Its inclusion
in the group fixing the bottom pointwise has $H_{1/4}$ as an
inverse up to homotopy, in both categories and relative to
parameter faces. It therefore induces a weak equivalence of
their simplicial models.

The square consisting of these two germ inclusions and the two
PL--TOP forgetful maps commutes strictly: all its arrows retain
the same underlying family. Remark~4.7 and the two vertical weak
equivalences prove (CC2) in every degree. The upper end remains
free in (CC8)--(CC9), as it does in the cited input.

Finally, a bottom-fixed concordance cannot permute the components
of the cylinder: each contains its bottom component, fixed
pointwise. A finite disjoint union therefore gives the finite
product of the groups just considered. The conclusions apply
component by component. Combining $(i_u)_*$, the component maps
in (CC7), and $\pi_0$ of (CC2) gives the final isomorphism.
\end{proof}

\paragraph{Scope of the constructed maps.}
The definable map in (CC1) is (CC0) over a fixed field; its proved
property is a component group isomorphism. The weak equivalence
in every degree asserted here is the real map (CC2). Transport
from a field $K$ to $\mathbb R$ uses the maps (CC7) on PL classes
and the specified conjugation by $u$, followed by the stated
component comparisons.
\space
\nocite{BLI,BurgheleaLashofRothenberg1975}

\section{Components from dimension six}
We first identify the stable component invariant, independently of the torus calculation. In this section $M$ is a compact connected PL manifold, and $P(M)$ fixes $M\times0\cup\partial M\times I$ pointwise. For a finite homotopy type $K$, Waldhausen's group $\pi_2\operatorname{Wh}^{\rm PL}(K)$ is defined by the homotopy cofiber of assembly
\[
 A(*)\wedge K_+\longrightarrow A(K)\longrightarrow
        \operatorname{Wh}^{\rm PL}(K).
\]
Here $A$ is the algebraic $K$-theory spectrum of spaces. Thus the right side below has a definition for arbitrary finite complexes, including their skeleta.

Theorem~\ref{thm-concordance-stabilization} and Proposition~\ref{prop-concordance-five-stable} come
from Theorem~8.1 and Proposition~8.2 of \cite{IVA_Collars2026}, where they are proved.
\begin{theorem}\label{thm-concordance-stabilization}
If $\dim M\ge6$, positive stabilization and the parametrized $h$-cobordism theorem induce an isomorphism
\[
   \pi_0P_{\rm PL}(M)\xrightarrow{\cong}\pi_2\operatorname{Wh}^{\rm PL}(M).
\]
For any chosen finite triangulation $K$ of $M$, its three-skeleton computes the group on the right. Finite definable PL models of $M$ over any real closed field give the same component group. The assertion also applies to nonsmoothable $M$.
\end{theorem}
\sourcecredit{\citet[\S8.a, Theorem 8.a.2]{Igu}; \citet[Theorem 3.1]{Igu3}; \citet[Part I, p.~9]{HW}; \citet[Corollary 2.7]{C3Jahren2010}; \citet[Lemma 2.13]{GN}; \citet[Theorems 6.1--6.2]{BurgheleaLashof1974II}; \citet[Definitions 1.3.2, 1.3.4]{C3WaldhausenJahrenRognes2013}; \citet[Corollary 5.2]{HatCon}; \citet[Proposition 6.9 and pp.~82--83]{CMRourkeSanderson1972}; \citet[Essay IV, Appendix B, pp.~210--211]{KirbySiebenmann1977}.}

The reduction to a smooth neighborhood of a three-skeleton is due to Pedersen and is described by Hatcher \cite[\S3, after Theorem 3.1]{HatCon}. We spell out how the corrected obstruction sequence gives injectivity at the six-dimensional endpoint.

\begin{proof}
For a connected space $Z$ put $\pi=\pi_1Z$ and
\[
 D(Z)=\operatorname{Wh}_1^+(\pi;\mathbb F_2\oplus\pi_2Z)
     =\big((\mathbb F_2\oplus\pi_2Z)[\pi]/(\mathbb F_2\oplus\pi_2Z)[1]\big)_\pi .
\]
The subscript means coinvariants for the diagonal action, with conjugation on group elements. Let $J(Z)$ be the image of Igusa's corrected map from $K_3(\mathbb Z[\pi])$ to $D(Z)$, including its framing coordinate. For $M$ smooth of dimension at least six Igusa gives an exact sequence of groups
\[
 0\longrightarrow D(M)/J(M)\longrightarrow \pi_0P_{\rm Diff}(M)
       \longrightarrow\operatorname{Wh}_2(\pi)\longrightarrow0
\]
\cite[\S8.a, Theorem 8.a.2]{Igu}, \cite[Theorem 3.1]{Igu3}.
For a nonempty boundary, Hatcher--Wagoner \cite[Part I, p.~9]{HW} allow a side isotopy $a_t$ starting at the identity. Use an inward smooth collar $(x,r)$ and a smooth cutoff $\rho(r)$ equal to one at the boundary and zero near the inner edge of the collar. Postcompose a concordance by the diffeomorphism $(x,r,t)\mapsto(a_{u\rho(r)t}^{-1}(x),r,t)$ on the collar, extended by the identity, for $u$ from zero to one. At $u=1$ the side is fixed. The bottom stays fixed, and maps already fixed on the side are stationary throughout. This continuous normalization applies also to isotopies of concordances. The realizing handles are supported in the interior.

Both outside groups for $M$ and for $M\times I$ identify under projection. The naturality of the full $J$ is also seen in Jahren's stable sequence \cite[Corollary 2.7]{C3Jahren2010}. For the middle arrow use positive suspension with normalized end collars. Its bending coordinates are fixed once for all maps, so it respects composition. The critical points and labeled handle slides giving the first obstruction survive positive suspension, with the same signs \cite[Part I, Chapter I, \S5 and Chapter IV, \S1, p.~130]{HW}. For the second obstruction the positive quadratic coordinate gives the same transverse intersection curves with their transported framings, group labels and sphere classes. Equivalently the signed marked-lens invariant $(-1)^k\lambda_0$ commutes with positive suspension, which preserves the lower handle index $k$ \cite[\S4.2]{Igu3}. Thus the kernel isomorphisms furnished by the second obstruction commute as well. Both squares are stated in \cite[Lemma 2.13]{GN}. Exactness makes the middle vertical arrow an isomorphism. Iteration gives the stable smooth group. The component map \(\kappa_M=a_*^{-1}b_*\) in (PDC1)--(PDC3), obtained from Burghelea--Lashof \cite[Theorems 6.1--6.2]{BurgheleaLashof1974II}, is a group isomorphism between the smooth and jointly PL component groups. The displayed PD paths commute with the maps to TOP, and (PDC4)--(PDC5) compare the two positive bends. Hence it commutes with stabilization into the six-dimensional target, and PL stabilization is an isomorphism on smoothable $M$.

We need two naturality facts when $M$ has no smoothing. The cofibers of the factorization of the unit through assembly give a natural sequence of spectra
\[
 \operatorname{Wh}^{\rm Diff}(*)\wedge Z_+
 \longrightarrow \operatorname{Wh}^{\rm Diff}(Z)
 \longrightarrow \operatorname{Wh}^{\rm PL}(Z)
\]
\cite[Definitions 1.3.2, 1.3.4]{C3WaldhausenJahrenRognes2013}. The first spectrum vanishes on homotopy groups through degree two: for $Z=*$ the groups in degrees zero and one of the smooth Whitehead spectrum vanish by rank and $\operatorname{Wh}_1(1)=0$. Its group in degree two is the stable component group of the disk, zero by the simply connected pseudo-isotopy theorem (or the smooth exact sequence above). The finite-cell filtration proves the assertion after smashing with $Z_+$. Consequently the smooth and PL Whitehead groups agree naturally in degree two. Jahren's functorial stable exact sequence has successive terms $\operatorname{Wh}_3(\pi)$, $D(Z)$, $\pi_2\operatorname{Wh}^{\rm Diff}(Z)$, $\operatorname{Wh}_2(\pi)$ and $0$. A three-connected map induces isomorphisms on the outside groups and on $D$, hence on the middle group by exactness. It follows that the degree-two PL Whitehead group is invariant under three-connected maps. Equivalently, the stable concordance functor takes a three-connected inclusion to a one-connected map by Hatcher \cite[Corollary 5.2]{HatCon}.

Take an absolute handle decomposition in increasing index and a compact codimension-zero neighborhood $N$ of the stage of handles through index three. Push the construction into the interior by a boundary collar if necessary. The triangulation handle decomposition and its dual are described in \cite[Proposition 6.9 and pp.~82--83]{CMRourkeSanderson1972}. The remaining handles have index at least four, so $N$ is connected and $N\to M$ is three-connected. The handles of $N$ relative to $\partial N$ have index at least $n-3\ge3$, giving $\pi_i(\partial N)\cong\pi_i(N)$ for $i=0,1$. The core has homotopy dimension at most three. It is smoothable: in the classical handle-by-handle smoothing theorem the obstruction to extending a smoothing over an index-$k$ handle lies in the group of smoothings of the $(k-1)$-sphere. For $k\le3$ these groups vanish. A collared handlebody realization gives the compatible smoothing up to its boundary \cite[Essay IV, Appendix B, pp.~210--211]{KirbySiebenmann1977}.

The PL disjunction theorem \cite[Theorem 3.3, reproducing Burghelea--Lashof--Rothenberg Theorem $3.1\prime$]{GN} of Burghelea--Lashof--Rothenberg implies that extension by the identity from $N$ to $M$ is onto on components. Indeed its connectivity bound is $\min(2r-3,r+k-2,r+2)$ for $N$ $k$-connected and $N\to M$ $r$-connected, with $r\le n-4$. Take $r=2$ and $k=0$, giving zero. Here the relative groups of the inclusion mean $\pi_i(M,N)$, or equivalently the groups of its mapping-cylinder pair. The ambient-boundary alternative $r\le n-3$ is not used: $r=2\le n-4$ holds for every $n\ge6$.

Let $s_Y$ denote stabilization followed by the stable parametrized $h$-cobordism isomorphism \cite[Theorem 0.1, Definition 1.1.3(b), Remark 1.1.11]{C3WaldhausenJahrenRognes2013}. Its covariant map for a codimension-zero inclusion $j$ pushes a collared $h$-cobordism out along $j$. On automorphisms of the trivial cobordism this extends by the identity. Stabilization can use the same bending coordinates on the submanifold and on the ambient manifold. Therefore
\[
 s_M\circ\operatorname{ext}_j =
       (\pi_2\operatorname{Wh}^{\rm PL}(j))\circ s_N.
\]
Write $E(j)=\pi_2\operatorname{Wh}^{\rm PL}(j)$ and
$T=E(j)s_N$. The map $T$ is an isomorphism by the smoothable case
and three-connectivity. Define the actual inverse candidate
\[
 u=\operatorname{ext}_jT^{-1}:
 \pi_2\operatorname{Wh}^{\rm PL}(M)\longrightarrow\pi_0P_{\rm PL}(M).
 \tag{SC1}
\]
The commuting square gives $s_Mu=\operatorname{id}$.
For $x\in\pi_0P_{\rm PL}(N)$ it also gives
$u s_M\operatorname{ext}_j(x)=\operatorname{ext}_j(x)$.
Surjectivity of $\operatorname{ext}_j$ now yields
$u s_M=\operatorname{id}$. Thus $s_M$ is an isomorphism, and
$\operatorname{ext}_j=uT$ is an isomorphism as well.

For a chosen triangulation $h:|K|\to M$, the relative cells of
$|K|$ over $|K^{(3)}|$ have dimension at least four. Hence
$j_K:|K^{(3)}|\hookrightarrow|K|$ is three-connected. The explicit
computing isomorphism is
$\pi_2\operatorname{Wh}^{\rm PL}(h j_K)$, followed, when an
unstable group is wanted, by $s_M^{-1}$.

For finite real closed field models, use the actual coefficient
extension maps of Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}
and the relative isotopy construction in the proof of
Theorem~\ref{thm-concordance-component-comparison}. The fixed
subpolyhedron in that construction is now
$M\times\{0\}\cup\partial M\times I$, and the marked free face
is $M\times\{1\}$. Every conical correction preserves these finite
marks and fixes the prescribed subpolyhedron pointwise. This gives
the asserted definable component comparison, including the side
condition.
\end{proof}

\begin{proposition}\label{prop-concordance-five-stable}
For a compact connected smooth or PL five-manifold $M$, possibly with boundary, positive stabilization $\pi_0P(M)\to\pi_0P(M\times I)$ is onto. Its target is the stable component group. This also holds for the definable interpretation of any finite PL model over an o-minimal real closed field.
\end{proposition}
\sourcecredit{\citet[Part I, Chapter VI, Theorem 2, p.~213]{HW}; \citet[\S4.2]{Igu3}; \citet[Th\'eor\`eme I]{CerfPI}; \citet[Essay I, p.~39; Essay IV, Theorem 3.1]{KirbySiebenmann1977}; \citet[Theorem 6.1]{BurgheleaLashof1974II}.}

\begin{proof}
Write $s$ for positive stabilization and $\Sigma$ for the first Hatcher--Wagoner obstruction. In dimension five every element of $\operatorname{Wh}_2(\pi_1M)$ is realized: the elementary matrix word representing it can be realized by handle slides, and the resulting identity intersection matrix permits cancellation \cite[Part I, Chapter VI, Theorem 2, p.~213]{HW}. Suspension preserves this word \cite[Part I, p.~130]{HW}. In dimension six Theorem~\ref{thm-concordance-stabilization} and its smooth proof give the corrected kernel of $\Sigma$: the map of marked lenses sends $D(M)/J(M)$ isomorphically onto that kernel. We show that every such marked class has a representative suspended from dimension five.

Choose a representative of a coefficient in $(\mathbb Z/2\oplus\pi_2M)[\pi_1M]$. Hatcher--Wagoner \cite[Part I, Chapter VII, Proposition 5, pp.~227--228]{HW} construct the requisite lens with critical indices $i,i+1$ in the range $3\le i\le n-2$. For $n=5$ use $i=3$. For one group label the two cancellations differ by the choice of Whitney disk, which prescribes its $\pi_2M$-coordinate. At the endpoint $n-i=2$ the free framing has only one direction. Instead one changes the inward normal along the Whitney arc: its choices have parameter group $\pi_1S^1=\mathbb Z$, whose image in stable $\pi_1O=\mathbb Z/2$ realizes either framing. Iterating gives the chosen finite coefficient sum. Positive suspension preserves the lower index and adds a trivial normal direction; thus on the signed marked invariant it gives the same coefficient, including the framing, by \cite[\S4.2]{Igu3}. Its class in the six-dimensional corrected quotient is exactly the class of the suspended concordance. All these operations take place in the interior and preserve the side marking.

For $y\in\pi_0P_{\rm Diff}(M\times I)$, first lift $\Sigma(y)$ to a class $x$ in dimension five. The difference $y\,s(x)^{-1}$ belongs to the kernel just realized. Multiplying its five-dimensional lift by $x$ lifts $y$. Subsequent stabilizations are isomorphisms by Theorem~\ref{thm-concordance-stabilization}. In the closed simply connected smooth case Cerf's pseudo-isotopy theorem already gives connectedness in dimension five \cite[Th\'eor\`eme I]{CerfPI}.

A PL five-manifold admits a smoothing. For the interior this follows from the stable tangent reduction through $\mathrm{PL}/O$, which is 6-connected, and the dimension-five product structure theorem; for a PL boundary use its compatible dimension-four smoothing and the relative theorem on the collared manifold \cite[Essay I, p.~39; Essay IV, Theorem 3.1]{KirbySiebenmann1977}. The comparison on smooth and PL components in Burghelea--Lashof \cite[Theorem 6.1]{BurgheleaLashof1974II} respects composition through the common triangulated model. Both positive bends agree on TOP components: their coordinates on the bending disk differ by a homeomorphism preserving each marked boundary arc and its orientation. Isotope the arc parametrizations to the identity, extend radially to the disk and contract the remaining boundary-fixed homeomorphism by the Alexander trick. The two induced maps into the six-dimensional target thus agree after comparison to TOP, which is injective there by \cite[Theorem 6.2]{BurgheleaLashof1974II}. This transports surjectivity to PL. The rational PL bending model and the coefficient-extension maps of Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients} transport stabilization to the finite field models. The same relative construction from Theorem~\ref{thm-concordance-component-comparison}, with the bottom and entire side fixed, transports their component groups to the definable model. The calculation uses realization in dimension five and the corrected kernel in dimension six; determining the unstable kernel in dimension five remains a separate problem.
\end{proof}

\section{Smooth and PL components: endpoint conventions}

The component comparison used above passes through the space of
piecewise differentiable maps.  Its domains are important because a
smooth self-map need not itself be PL in a fixed triangulation.
For the rounded pair
\[
 X=M\times I,\qquad A=M\times0\cup\partial M\times I,
\]
choose a compatible triangulation \(\tau:|X|\to X\), with
\(\tau^{-1}A\) a subcomplex.  Write \(PD_\tau(X,A)\) for the
relative piecewise differentiable model whose maps agree with
\(\tau\) on that subcomplex.  Burghelea--Lashof I, p.~2 and
Theorem 1.1(c), p.~8, supplies the triangulated comparison
\[
 a:\operatorname{Aut}_{\mathrm{PL}}(|X|\operatorname{rel}\tau^{-1}A)\longrightarrow PD_\tau(X,A),
       \quad a(p)=\tau p,
\]
\[
 b:\operatorname{Aut}_{\mathrm{Diff}}(X\operatorname{rel}A)\longrightarrow PD_\tau(X,A),
       \quad b(g)=g\tau. \tag{PDC1}
\]
The first map induces a component bijection; the relative PL-to-PD comparison is also stated in Burghelea--Lashof--Rothenberg, Appendix I, Proposition 2.10, printed p.~120. Here the automorphism groups act on the displayed cylinder $X$ itself; no additional cylinder factor is introduced. Burghelea--Lashof II,
Theorem 6.1, gives the corresponding component bijection for the
second map in the concordance setting.  Define
\[
 \kappa_M=a_*^{-1}b_* ,\qquad
 \kappa_M^{-1}=b_*^{-1}a_* . \tag{PDC2}
\]
The two composites are identities by cancellation of these specified
bijections.

There is a direct check of the composition law.  Let \(p_i\)
represent \(\kappa_M[g_i]\), and choose relative PD paths joining
\(g_i\tau\) to \(\tau p_i\).  Postcompose the path for \(g_2\)
by the smooth map \(g_1\), then precompose the path for \(g_1\)
by the PL map \(p_2\).  The resulting relative PD path is
\[
       g_1g_2\tau\leadsto g_1\tau p_2\leadsto\tau p_1p_2.
       \tag{PDC3}
\]
Both operations preserve the PD condition.  Hence
\(\kappa_M[g_1g_2]=[p_1p_2]\).  The continuous map $v:PD_\tau(X,A)\to\operatorname{Aut}_{\mathrm{TOP}}(X\operatorname{rel}A)$ is $v(\sigma)=\sigma\tau^{-1}$. Thus $v(a(p))=\tau p\tau^{-1}$ and $v(b(g))=g$. Applying $v$ to the same paths gives TOP isotopies and proves that (PDC2) commutes with these actual forgetful component maps.

\subsection{The comparison of the two positive bends}

The smooth and PL positive bends use marked parameter disks.  Their
coordinate change is an orientation-preserving homeomorphism \(h\)
of a disk preserving each marked boundary arc.  On each oriented arc,
interpolate its increasing boundary coordinate map by
\[
                  b_u(t)=(1-u)b_0(t)+ut. \tag{PDC4}
\]
It fixes the endpoints and remains strictly increasing.  These
formulas paste on the boundary circle.  In unit disk coordinates let
\(K_u(rz)=r b_u(z)\).  The path
\(K_uK_0^{-1}h\) joins \(h\) to the boundary-fixed map
\(g=K_0^{-1}h\).  Its inverse is
\(h^{-1}K_0K_u^{-1}\), so it is an actual isotopy.

The remaining boundary-fixed map has the Alexander isotopy
\[
 A_s(g)(x)=
 \begin{cases}s g(x/s),&|x|\le s,\ s>0,\\
 x,&|x|\ge s,
 \end{cases}
 \qquad A_0(g)=\mathrm{id}. \tag{PDC5}
\]
The inverse is given by \(g^{-1}\) in the same formula.  Both
displacements are at most \(2s\), proving joint continuity at zero.
The boundary values match on \(|x|=s\).  Reversing this path and
concatenating with (PDC4) joins the two bends through maps preserving
the marked arcs.  Conjugation by the product of this isotopy with
\(M\) preserves fixation on the bottom and spatial side.  The bends
therefore give equal maps on TOP components.  Injectivity of the
PL-to-TOP component map for the six-dimensional target, supplied by
Burghelea--Lashof II, Theorem 6.2, gives the commuting square with
\(\kappa_M\) and \(\kappa_{M\times I}\) used in five-dimensional
surjectivity.

\subsection{Relative smoothing at the five-dimensional boundary}

For a compact PL five-manifold the relative smoothing step also
has explicit domains.  Choose a compatible smoothing of its
four-dimensional boundary, as in Kirby--Siebenmann, Essay I,
pp.~38--39, and the product germ on a collar.  Attach an exterior
collar to obtain an open five-manifold and include the boundary
in the fixed closed subset \(C\).  This is the passage of Essay IV,
Proposition 2.1, pp.~164--165.  A stable tangent lift relative to
that germ has obstructions in
\[
              H^{q+1}(M,C;\pi_q(\mathrm{PL}/O)). \tag{PDC6}
\]
The fiber \(\mathrm{PL}/O\) is 6-connected; the source states the
equivalent 7-connectivity of \(BDIFF\to BPL\) on p.~199.
Every possible obstruction on this five-dimensional relative
complex therefore vanishes.  The relative product structure theorem,
Essay IV, Theorem 3.1, p.~166, realizes the lift on the open manifold
with the fixed germ.  Absorbing the exterior collar gives the
compatible smoothing of \(M\) relative to its boundary collar.
Essay IV, Theorem 10.1, p.~194, records precisely this boundary
condition when \(m=5\), and pp.~195--196 give the lifting/structure
correspondence.  Thus the use of (PDC1) for a PL five-manifold
has the required relative smoothing.

\subsection{Two exact primary-source formula comparisons}

Armstrong's Theorem 2, pp.~123--124, credits Lashof's collar
uniqueness argument.  Its displayed depth change and inverse are
\[
 F_s(x,t)=(x,(1+s)t-s),\qquad
 F_s^{-1}(x,u)=\left(x,\frac{u+s}{1+s}\right). \tag{PDC7}
\]
These give the topological isotopy in the stated theorem.  The
mixed derivative of the second coordinate of \(F_s\) with respect
to \(s,t\) is \(1\).  A function affine on an open simplex has
zero mixed derivative there.  No finite triangulation can therefore
make this particular formula jointly PL on an open parameter-depth
rectangle.  The strip formula used in the collar proof has instead
\(\lambda_s(r)=\min(r+as,(1+r)/2)\) and inverse
\(\max(v-as,2v-1)\).  These are jointly PL on their indicated
polyhedral domains and give the actual parametric replacement.

At the five-dimensional framing endpoint the human proof already
contains the necessary normal variation.  Hatcher--Wagoner I,
VII.5, p.~228, varies the inward normal through \(\pi_1S^1\)
and then maps it to \(\pi_1O\cong\mathbb Z/2\).  The residual
extension group at \(n=5,i=3\) is
\(\pi_1(O(3)/O(2))\).  The map
\[
                        [A]\longmapsto Ae_3 \tag{PDC8}
\]
identifies \(O(3)/O(2)\) with \(S^2\): the stabilizer of
\(e_3\) is the embedded \(O(2)\), and the inverse sends a unit
vector to the coset of any orthogonal matrix with that last column.
It is a homeomorphism by compactness and the Hausdorff property, so
the group vanishes.  The proof of five-dimensional surjectivity
uses this printed realization and the unchanged-index positive
suspension; it does not replace it by a new framing theorem.

\paragraph{Finite homotopy models.}
Let $M$ be as in Theorem~\ref{thm-concordance-stabilization}, and let
$e:|K|\to M$ be a chosen homotopy equivalence from a connected finite
simplicial complex.  Write
\[
 s_M:\pi_0P_{\rm PL}(M)\longrightarrow
             \pi_2\operatorname{Wh}^{\rm PL}(M),\qquad
 \chi_K:E(K)\longrightarrow
             \pi_2\operatorname{Wh}^{\rm PL}(|K|)
\]
for the stabilization isomorphism and the cycle-presentation
isomorphism of Corollary~\ref{cor-concordance-cycle-presentation}.
The requested presentation for the specified model is the composite
\[
 \chi_K^{-1}\,
 \bigl(\pi_2\operatorname{Wh}^{\rm PL}(e)\bigr)^{-1}\,s_M.
\]
A chosen homotopy inverse of $e$ induces the inverse of the middle
map: the two homotopies to the identity induce the two identity
homomorphisms on the Whitehead groups.  For a specified triangulation
$h:|K|\to M$, put $j:|K^{(3)}|\hookrightarrow|K|$.  The explicit
three-skeleton presentation is instead
\[
 \chi_{K^{(3)}}^{-1}\,
 \bigl(\pi_2\operatorname{Wh}^{\rm PL}(h j)\bigr)^{-1}\,s_M.
\]
The inverse exists by the three-connected-map argument in the proof
of Theorem~\ref{thm-concordance-stabilization}.  In terms of the
cycle models, the isomorphism from the chosen skeleton is
\[
 E(j)=\chi_K^{-1}
       \bigl(\pi_2\operatorname{Wh}^{\rm PL}(j)\bigr)
       \chi_{K^{(3)}}:E(K^{(3)})\longrightarrow E(K).
\]
The functorial monomial square in the cycle-presentation proof gives
this same map on the finite-support cycle quotient.  Thus these
formulas specify the model and skeleton transports, including their
composition laws.  For smooth $M$ of dimension at least six the
positive-suspension isomorphism used above is the actual map
$\sigma^+_*:\pi_0P_{\rm Diff}(M)\to
\pi_0P_{\rm Diff}(M\times I)$ proved in the first part of that
theorem.  The PD comparison then supplies the smoothable PL clause.
The assertion for arbitrary PL manifolds of dimensions six and seven
also follows directly from the all-PL stabilization theorem.

\paragraph{Finite disjoint products.}
Let $M=\coprod_{\alpha=1}^r M_\alpha$ be a finite disjoint union of
compact connected manifolds, each of dimension at least six.
Bottom fixation forces every concordance to preserve each connected
component $M_\alpha\times I$: it contains the fixed nonempty set
$M_\alpha\times\{0\}$.  Restriction and disjoint union therefore give
mutually inverse homomorphisms
\[
 \rho:P_{\rm PL}(M)\longrightarrow
          \prod_{\alpha=1}^r P_{\rm PL}(M_\alpha),
 \quad \rho(g)=(g|_{M_\alpha\times I})_\alpha,
 \qquad
 \upsilon((g_\alpha)_\alpha)=\coprod_\alpha g_\alpha .
\]
Both composites are the identity as actual maps.  Restriction takes
every permitted isotopy to componentwise isotopies.  Conversely the
finite disjoint union of componentwise isotopies is a permitted
isotopy: all pieces are closed and open, and in the PL interpretation
the finitely many parameter subdivisions admit a common refinement.
The same formulas apply to definable families and to smooth families.
Consequently these maps induce inverse group isomorphisms on
components, and the presentations above give
\[
 \pi_0P_{\rm PL}(M)\cong
        \prod_{\alpha=1}^r E(K_\alpha)
\]
for any chosen finite homotopy models $K_\alpha$.
For a finite model over a real closed field, the same argument uses
its definably connected simplicial components.  The coefficient-extension
maps and the relative PL--definable component comparison used above
commute with these restrictions and disjoint unions.  They therefore
give exactly the same finite product, in every fixed o-minimal
expansion, with the entire bottom and side fixed.  The empty union
gives the one-element group, since its only self-map is the empty map.
\space

\subsection{Torus concordance components}
For PL concordances use the finite triangulated model and jointly PL
parameter maps.  A chosen semialgebraic triangulation homeomorphism
\(u:|L|\to(S^1)^d\) transports a concordance by the actual conjugation
\((u\times1)h(u\times1)^{-1}\), as in
Theorem~\ref{thm-concordance-component-comparison}.  This specifies the
PL structure when the round semialgebraic realization is used.  The
bottom is fixed pointwise, the top is free and preserved setwise, and
total parameter maps and their inverses are jointly continuous.

\begin{theorem}[A fully explicit nonzero concordance group]\label{thm-concordance-torus-components}
First let $B=(S^1)^d$, $d\geq6$, be the ordinary real torus with
its finite semialgebraic PL model. For $\mathrm{CAT}=\mathrm{PL}$ or
$\mathrm{TOP}$, put
\[
 P_{\mathrm{CAT}}(B)=
 \operatorname{Homeo}_{\mathrm{CAT}}(B\times[0,1]\,;B\times\{0\}).
\]
Then
\[
 \pi_0P_{\mathrm{CAT}}(B)
 \cong \mathbb F_2[t_1^{\pm1},\ldots,t_d^{\pm1}]/\mathbb F_2\{1\}
 =\bigoplus_{v\in\mathbb Z^d\setminus\{0\}}\mathbb F_2.
\]
The same component computation holds for definable concordances of this
model in every o-minimal expansion of a real closed field. In particular
we may take $B=(S^1)^6\subset K^{12}$, given by the six equations
$x_i^2+y_i^2=1$.
\end{theorem}
\sourcecredit{\citet[Section~2, pp.~247--250]{C3Jahren2010}; \citet[Chapter~V, Theorem~6.3 and Corollary~6.3.1, p.~40]{C3WeibelKBook2013}; \citet[Theorem~0.1 and Remark~1.1.11]{C3WaldhausenJahrenRognes2013}.}

\begin{proof}
We compute the corrected stable group before applying stabilization.
Put $\pi=\mathbb Z^d$, $R_d=\mathbb Z[\pi]$
and write $t_1,\ldots,t_d$ for its Laurent generators. Let
\[
 a_q:\pi_q^{\rm S}((T^d)_+)\longrightarrow K_q(R_d)
 \tag{TC1}
\]
be the monomial assembly map. Concretely, it is induced by the
homomorphisms
\[
 \pi^m\rtimes\Sigma_m\longrightarrow GL_m(R_d)
\]
which send a labeled permutation to its monomial matrix, followed
by group completion and the plus construction. These are precisely
the maps used in Jahren's basic diagram
\cite[Section~2, pp.~247--250]{C3Jahren2010}. In particular, its
two Whitehead quotients are
\[
 \operatorname{Wh}_2(\pi)=\operatorname{coker}(a_2),\qquad
 \operatorname{Wh}_3(\pi)=
 \frac{K_3(R_d)}{\operatorname{im}K_3(\mathbb Z)+\operatorname{im}a_3}.
 \tag{TC2}
\]
The constant-ring map in the second denominator is induced by
$\mathbb Z\hookrightarrow R_d$.

The Laurent fundamental theorem for regular noetherian rings gives
\[
 K_q(R_d)=
 \bigoplus_{\substack{S\subseteq\{1,\ldots,d\}\\ |S|\leq q}}
 K_{q-|S|}(\mathbb Z)\prod_{i\in S}[t_i],
 \qquad q=2,3.
 \tag{TC3}
\]
Here an ordered product of the degree-one classes $[t_i]$ specifies
the splitting maps. This follows by iterating
\cite[Chapter~V, Theorem~6.3 and Corollary~6.3.1, p.~40]{C3WeibelKBook2013};
regularity eliminates the nil terms and negative terms. The splitting
is specified by these multiplication maps.

We now check which summands lie in (TC1). The inclusion of the
constant permutation matrices sends the stable Hopf element
$\eta\in\pi_1^{\rm S}(S^0)$ to $[-1]\in K_1(\mathbb Z)$ and
preserves products
\cite[Chapter~IV, Exercise~1.12, p.~15]{C3WeibelKBook2013}.
Thus $\eta^2$ maps to $\{-1,-1\}$, which generates
$K_2(\mathbb Z)=\mathbb Z/2$
\cite[Chapter~III, Example~5.2.2, p.~36]{C3WeibelKBook2013}.
Also $K_1(\mathbb Z)=\{\pm1\}$ and $K_0(\mathbb Z)=\mathbb Z$,
with generators $[-1]$ and $1$, respectively.

Let $e_i\in\pi_1^{\rm S}((T^d)_+)$ be the reduced stable class
of the $i$th coordinate circle. Its image under (TC1) is $[t_i]$:
on that circle the monomial map is the one-by-one representation
$\mathbb Z\to GL_1(R_d)$ sending $1$ to $t_i$. Removing the
constant stable summand removes its augmentation component.
External products followed by the multiplication of $T^d$ give
the products of these stable classes. Their compatibility with
(TC1) follows already on matrices: tensoring the labeled
permutations $(\sigma;(a_i))$ and $(\tau;(b_j))$ gives
$(\sigma\times\tau;(a_i b_j))$, whose monomial matrix is the
Kronecker product of the original matrices. The group is abelian,
so this uses the multiplication $T^d\times T^d\to T^d$ and the
ordinary product in $K_*(R_d)$. Group completion preserves this
commutative product diagram.

For $q=2$, the three kinds of summands in (TC3) are generated by
the images of
\[
 \eta^2,\qquad \eta e_i,\qquad e_i e_j\quad(i<j).
 \tag{TC4}
\]
Their images are, respectively,
$\{-1,-1\}$, $[-1][t_i]$ and $[t_i][t_j]$.
Consequently $a_2$ is onto and $\operatorname{Wh}_2(\pi)=0$.
For $q=3$, every nonconstant summand is generated by the images of
\[
 \eta^2e_i,\qquad \eta e_i e_j,\qquad
 e_i e_j e_k\quad(i<j<k).
 \tag{TC5}
\]
The remaining summand is exactly the image of $K_3(\mathbb Z)$
in (TC2). Hence $\operatorname{Wh}_3(\pi)=0$ as well.

Jahren's functorial corrected sequence
\cite[Corollary~2.7, p.~250]{C3Jahren2010} is
\[
 \begin{gathered}
 \operatorname{Wh}_3(\pi)\longrightarrow
 D(T^d)\longrightarrow
 \pi_2\operatorname{Wh}^{\rm Diff}(T^d)
 \longrightarrow\operatorname{Wh}_2(\pi)\longrightarrow0,\\
 D(Z)=\left(
 \frac{(\mathbb Z/2\oplus\pi_2Z)[\pi_1Z]}
 {(\mathbb Z/2\oplus\pi_2Z)[1]}
 \right)_{\pi_1Z}.
 \end{gathered}
 \tag{TC6}
\]
Its left arrow incorporates the corrected obstruction, including
the framing term. By (TC2)--(TC5), the actual middle map in (TC6)
is an isomorphism for $T^d$. Since $\pi_2T^d=0$ and conjugation
in $\mathbb Z^d$ is trivial, it identifies the stable group with
\[
 D(T^d)=\mathbb F_2[\mathbb Z^d]/\mathbb F_2[1]
       =\bigoplus_{0\ne v\in\mathbb Z^d}\mathbb F_2.
 \tag{TC7}
\]
Every element is a finite sum of the displayed labeled basis vectors.

For $d\geq6$, Theorem~\ref{thm-concordance-stabilization} identifies
the actual unstable PL component group with its stable Whitehead
group. The natural smooth-to-PL Whitehead cofiber map in that proof
is an isomorphism in degree two, so (TC6)--(TC7) compute this target.
The smooth component group is transported through the explicit
span $\operatorname{Diff}\xrightarrow{b}PD_\tau
\xleftarrow{a}\operatorname{PL}$ and the group isomorphism
$a_*^{-1}b_*$ in (PDC1)--(PDC3). Theorem~\ref{thm-concordance-component-comparison}
supplies the actual real PL--TOP forgetful map and the definable
component map on a chosen finite model. Finally the coefficient
maps of Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}
transport the result to every real closed field. All these maps
respect composition, as do the stable parametrized $h$-cobordism
maps \cite[Theorem~0.1 and Remark~1.1.11]{C3WaldhausenJahrenRognes2013}.
This proves the asserted torus component group with its group law.
\end{proof}
\space

\subsection{Finite cycle presentations of stable concordance components}
\label{subsec-concordance-cycle-presentation}

The component law can be retained in an integral chain presentation.
Throughout this subsection, a concordance of a manifold with boundary
fixes the bottom and the entire spatial side pointwise and leaves the
top free.  Stabilization is the positive suspension used in
Theorem~\ref{thm-concordance-stabilization}.

\begin{corollary}\label{cor-concordance-cycle-presentation}
Let $K$ be a connected finite simplicial homotopy model of a compact
PL manifold $M$, with a chosen homotopy equivalence.  Choose a
simplicial loop group $L$ for $K$ and put $R=\Sigma^\infty_+L$.
Let $C$ be the telescope, under adjoining an identity summand, of
$B\operatorname{hAut}_R(R^{\vee n})$, where the homotopy automorphisms
are derived automorphisms of finite free right $R$-modules.
Let $D$ be the analogous telescope of $B(L^n\rtimes\Sigma_n)$,
and let $f:D\to C$ be the monomial map.  These objects admit compatible
countable simplicial models.  Superscript $\mathrm{ab}$ denotes the
connected cover belonging to the commutator subgroup of the
fundamental group, with the based lift of $f$.

The stable component group, with its composition operation, has the
countable presentation
\[
 E(K)=
 \frac{Z_2(C^{\mathrm{ab}};\mathbb Z)}
 {\partial C_3(C^{\mathrm{ab}};\mathbb Z)
       +(f^{\mathrm{ab}})_\#Z_2(D^{\mathrm{ab}};\mathbb Z)}.
 \tag{CP1}
\]
All chains here are normalized integral simplicial chains of finite
support.  This presents the unstable PL component group when
$\dim M\ge6$ and the stable target reached from dimension five.
It also presents stable smooth concordance components and stable
definable components of the stipulated finite PL field models.

In the ordinary finite-cell model described below, the same group is
represented by the strict span $C_0\xleftarrow{q}Z\xrightarrow{p}D$,
with $p$ a weak equivalence, and has the literal presentation
\[
 E_0(K)=
 \frac{Z_2(C_0^{\mathrm{ab}};\mathbb Z)}
 {\partial C_3(C_0^{\mathrm{ab}};\mathbb Z)
       +(q^{\mathrm{ab}})_\#Z_2(Z^{\mathrm{ab}};\mathbb Z)}.
 \tag{CP2}
\]
The map induced by the constant-family comparison $J_C:C_0\to C$
is an isomorphism $E_0(K)\to E(K)$.  Finite cycles and their zero
witnesses can be translated in both directions as in (B21)--(B23).
This supplies a presentation and positive witness searches; it does
not assert a decision procedure for the zero class.
\end{corollary}
\sourcecredit{\citet[Proposition~1.1 and its proof, pp.~1--7]{Gri}; \citet[p.~247]{C3Jahren2010}; \citet[pp.~15--18]{C3WaldhausenJahrenRognes2013}.}

\begin{proof}
\textit{The actual group-completion maps.}
Write $H_n=\operatorname{hAut}_R(R^{\vee n})$ and
$W_n=L^n\rtimes\Sigma_n$.  Block sum defines the monoids
\[
 \mathcal M_H=\coprod_{n\ge0}BH_n,
 \qquad \mathcal M_W=\coprod_{n\ge0}BW_n.
\]
Every bar space is connected, so the component monoid in each case
is $\mathbb N$, recorded by rank.  The permutation interchanging two
blocks conjugates the first block-sum map to the reversed one.
This conjugation has an explicit bar homotopy to the identity:
the permutation is the component of a natural transformation of
one-object categories, and its nerve homotopy inserts that component
at each place in a composable string.  Thus the two products are
homotopic and rank classes are central in the integral Pontryagin
ring.  Centrality supplies both right-denominator conditions:
$as=sa$ gives the common right fraction, and $sa=0$ implies $as=0$.
Successive rank-one identity summands are cofinal, because a rank
$r$ divides the product of $r$ successive such summands.
Gritschacher's acyclic group-completion theorem therefore applies
\cite[Proposition~1.1 and its proof, pp.~1--7]{Gri}.
The rank-zero components of the full telescopes are the connected
telescopes $C,D$ used here.

The spherical group-ring and labeled permutation models give the
based maps
\[
 \alpha_C:C\longrightarrow A(K)_0,
 \qquad \alpha_D:D\longrightarrow Q_0(K_+),
 \qquad
 \alpha_C f\simeq u\alpha_D,
 \tag{CP3}
\]
where $Q(K_+)=\Omega^\infty\Sigma^\infty K_+$ and
$u:Q(K_+)\to A(K)$ is assembly after the sphere unit.
The group-completion identifications are the human theorem inputs
in \cite[p.~247]{C3Jahren2010} and \cite[pp.~15--18]{C3WaldhausenJahrenRognes2013}; the finite-free
module comparison with the matrix model is given in
\S\ref{subsec-cycle-matrix-unit}.  In particular its formulas
(M8)--(M15) verify the square (CP3) for the actual monomial action,
including the right-module convention, rather than identifying only
the homotopy types of the four spaces.  Both $\alpha_C$ and
$\alpha_D$ are acyclic by the preceding application of
\cite{Gri}.  Only the free-rank zero components are used; no
identification of free ranks with arbitrary projective $K_0$
classes is required.

\medskip\noindent\textit{Commutator covers and the exact cokernel.}
For either $Y=C,D$, let $T$ be its corresponding target in (CP3).
The target is a component of a grouplike homotopy-commutative space,
so $\pi_1T$ is abelian.  Since $H_1(Y)\to H_1(T)$ is an
isomorphism, the map on fundamental groups is exactly
\[
 \pi_1Y\longrightarrow(\pi_1Y)_{\mathrm{ab}}
                     \xrightarrow{\cong}\pi_1T.
\]
Consequently the pullback of $\widetilde T\to T$ is the connected
commutator cover $Y^{\mathrm{ab}}$.  Acyclicity applied to the
regular local system $\mathbb Z[\pi_1T]$ says that the lifted map
$Y^{\mathrm{ab}}\to\widetilde T$ is an integral homology
isomorphism.  Hurewicz on the simply connected target cover gives
natural isomorphisms
\[
 \theta_C:H_2(C^{\mathrm{ab}})\xrightarrow{\cong}\pi_2A(K),
 \qquad
 \theta_D:H_2(D^{\mathrm{ab}})\xrightarrow{\cong}\pi_2Q(K_+).
 \tag{CP4}
\]
The based homotopy in (CP3) lifts, and hence
$\theta_C(f^{\mathrm{ab}})_*=u_*\theta_D$.
The source commutator covers have not been assumed simply connected.

The split unit theorem identifies the map $u$ in a split sequence
\[
 Q(K_+)\xrightarrow{u}A(K)
       \xrightarrow{v}\operatorname{Wh}^{\mathrm{Diff}}(K),
 \qquad
 A(K)\simeq Q(K_+)\times\operatorname{Wh}^{\mathrm{Diff}}(K).
\]
This is the split unit of \cite[\S2, pp.~247--248]{C3Jahren2010}.
It follows that the map
\[
 [c]\longmapsto v_*\theta_C([c])
 \tag{CP5}
\]
is an isomorphism from (CP1) to
$\pi_2\operatorname{Wh}^{\mathrm{Diff}}(K)$.
Indeed, quotienting the numerator of (CP1) by three-boundaries first
gives $H_2(C^{\mathrm{ab}})$, and its remaining subgroup is exactly
the image of $H_2(D^{\mathrm{ab}})$.  Equations (CP3)--(CP4)
carry that image to the image of $u_*$; the split sequence makes
its cokernel precisely the displayed Whitehead group.  This proves
both injectivity and surjectivity of (CP5).

\medskip\noindent\textit{Concordance composition and stabilization.}
The stable parametrized $h$-cobordism theorem and the product
component description give based maps and equivalences
\[
 \operatorname*{colim}_s\pi_0P_{\mathrm{CAT}}(M\times I^s)
 \xrightarrow{\cong}
 \pi_1\mathcal H^{\mathrm{CAT}}(M)
 \xrightarrow{\cong}
 \pi_2\operatorname{Wh}^{\mathrm{CAT}}(M),
 \tag{CP6}
\]
for $\mathrm{CAT}=\mathrm{Diff},\mathrm{PL}$
\cite[Theorem~0.1, pp.~2--3; Remark~1.1.11 and (1.1.12), p.~12]{C3WaldhausenJahrenRognes2013}.
The first map uses the classifying space of the bottom-and-side-fixed
concordance group.  In its bar construction the two-simplex labeled
$(g,h)$ identifies the two successive edges with the edge labeled
by their product.  Thus this map sends composition to loop
multiplication.  Product with the interval respects composition;
the chosen positive bend gives the stated positive suspension.
Every sphere and every homotopy in a mapping telescope factors
through finitely many stages, which proves the colimit formula in
(CP6).  Its final map is induced by a based equivalence and therefore
preserves the group operation.

The actual cofiber comparison
$\operatorname{Wh}^{\mathrm{Diff}}(K)\to
 \operatorname{Wh}^{\mathrm{PL}}(K)$ is an isomorphism on $\pi_2$
by the coefficient-spectrum argument in
Theorem~\ref{thm-concordance-stabilization}.  Combining this map,
(CP5), (CP6), and the chosen homotopy equivalence $M\simeq K$
proves the stable PL assertion and the stable smooth assertion.
The same theorem gives the unstable PL assertion in dimension at
least six; Proposition~\ref{prop-concordance-five-stable} gives the
surjective map to this stable target in dimension five.  Relative
coefficient extension and the relative definable component comparison,
with the bottom and entire side among the fixed subpolyhedra, commute
with the finite positive suspension construction.  They therefore
give the stated finite-model stable definable assertion, as in the
proof of Theorem~\ref{thm-concordance-stabilization}.

\medskip\noindent\textit{Finite models and countability.}
The constructions in \S\ref{subsec-cycle-finite-codes} give countable
simplicial models throughout: the loop group consists of finite words;
finite cell modules, their generator images, finite hammocks, finite
bars, and countable telescopes have countably many codes.  The relative
finite-factorization proof in \S\ref{subsec-cycle-localization}
identifies these actual finite mapping spaces with the derived ones.
The ordinary/enriched functors in \S\ref{subsec-cycle-bridge} produce
$J_C$ and the strict span in (B19).  Their cover lifts give
\[
 (J_C^{\mathrm{ab}})_*(q^{\mathrm{ab}})_*
   =(f^{\mathrm{ab}})_*(p^{\mathrm{ab}})_*.
\]
Both $J_C$ and $p$ lift to weak equivalences of the commutator covers.
Thus this equality proves that (CP2) maps isomorphically to (CP1),
with the explicit inverse and both zero-witness translations of
(B21)--(B23).

A countable simplicial set has countable fundamental and deck groups,
so these covers and their finite-support chain groups are countable.
For a presentation without choosing a basis of the cycle subgroup,
use one generator $[z]$ for every finite two-cycle, impose
$[z]+[w]=[z+w]$, and kill $[\partial b]$ and $[f_\#^{\mathrm{ab}}v]$
for every finite three-chain $b$ and finite two-cycle $v$.
The additivity relations identify the first presentation with the
cycle group itself; the other two families impose exactly the
denominator of (CP1).  All asserted group laws and all relations
are therefore retained.
\end{proof}

\subsection{Finite simplex codes for the cycle presentation}
\label{subsec-cycle-finite-codes}

The chain presentation in Corollary~\ref{cor-concordance-cycle-presentation}
can be made literal as follows.  Let \(K\) be a finite connected
simplicial complex and choose a maximal tree \(T\subset K^{(1)}\).
Let \(q_K:K\to X=K/T\) be the simplicial quotient.  This map is a
based homotopy equivalence with the following explicit inverse data.
Contract \(T\) to its base vertex and extend this contraction using
the cofibration \(T\subset K\) to \(H:K\times I\to K\), with
\(H_0=1_K\).  Since \(H_1\) is constant on \(T\), it factors as
\(r_Kq_K\) for a map \(r_K:X\to K\).  The homotopy \(H\) gives
\(r_Kq_K\simeq1_K\), and every \(q_KH_t\) is constant on \(T\),
so it descends to \(q_Kr_K\simeq1_X\).  The quotient and its product
with the interval supply the continuity of these descended maps.
The reduced finite simplicial set \(X\) need not be Kan.  Its loop
group has
\[
 G(X)_q=F(X_{q+1})/\langle[s_0x]=1\rangle,
\]
\[
 d_0[x]=[d_1x][d_0x]^{-1},\quad
 d_i[x]=[d_{i+1}x]\ (i>0),\quad s_i[x]=[s_{i+1}x]. \tag{FC1}
\]
These are finite word operations.  The loop-space comparison is
Goerss--Jardine, V.5, formula (5.1), p.~276, Theorem 5.10 and
Corollary 5.11, p.~285, together with Proposition 6.3 and
Corollary 6.4, pp.~286--287, for the reduced models that are not Kan
\cite{GoerssJardine}.  More explicitly, \(X\to\operatorname{Ex}^{\infty}X\)
is a weak equivalence preserving its single vertex; Proposition V.6.3
makes \(G(X)\to G(\operatorname{Ex}^{\infty}X)\) a weak equivalence,
and Corollary V.5.11 then applies to the reduced Kan target.  Put \(R=\Sigma^\infty_+G(X)\).

Use right \(R\)-modules in simplicial symmetric spectra.  Retain
finite cell presentations built from
\[
 F_j\partial\Delta[q]_+\wedge R\longrightarrow
 F_j\Delta[q]_+\wedge R. \tag{FC2}
\]
A morphism is specified by the images of the finitely many cell
generators, with their finite attaching relations.  For negative
arrows retain finite stable-equivalence certificates: finite
extensions by free-module images of the generating stable acyclic
cofibrations, finite cylinders, and finite inverse diagrams with
recorded homotopies.  The generating stable acyclic set is
\[
 J=FI_\Lambda\cup\{c_j\mathbin\square i\}, \tag{FC3}
\]
where \(c_j\) is the mapping-cylinder cofibration for the
stabilization map and \(i\) is a boundary inclusion.  The source
spectra and targets in this description are finite cell.  These are
the generators of Hovey--Shipley--Smith, Definition 3.4.9,
pp.~181--182 \cite{HSS}, transferred to modules by Schwede--Shipley,
Theorem 4.1(1), p.~499, and its proof on p.~505 \cite{SS}.  Applying the
left-module formulation to \(R^{\mathrm{op}}\), then using the
symmetry of smash product, gives the displayed right-module domains.

Here is why finite certificates suffice for the derived maps used
in the presentation.  A fibrant replacement of a finite cell module
is built by the stated acyclic cells in countably many stages.
A map from a finite cell module, or its tensor with a finite
simplicial parameter complex, uses finitely many cells at a finite
stage.  Each of their attaching maps uses finitely many earlier
cells.  Closing this finite list under attaching dependencies,
inductively through the finitely many involved stages, gives a finite
relative acyclic cell extension.  The factorization works for a
finite list of maps and homotopies simultaneously.  In particular,
an inverse and both inverse homotopies of a stable equivalence
between finite cell modules have such finite factorizations.
Conversely the specified acyclic cells and cylinder equivalences
are stable equivalences.  This describes certificates when they
exist; it does not decide their nonexistence.

Take the hammock localization of this category, reducing all-identity
columns in the finite diagrams.  Dwyer--Kan, Definition 3.1,
pp.~430--431, requires all vertical arrows and all leftward arrows
to be weak arrows; directions are constant within each column and
alternate across columns.  Faces delete rows and degeneracies repeat
rows, followed by the reductions.  Proposition 4.4 and Application
4.6, p.~432 \cite{DKFunctions}, identify these function complexes with derived mapping
spaces.  The simultaneous finite factorization just given supplies
representatives for finite spheres, their homotopies, and their
nullhomotopies in that comparison.  Thus restricting to the finite
presentations preserves the stated comparison on homotopy groups.

Let \(H_n^0\) be the invertible components of the resulting
ordinary hammock endomorphism monoid of \(R^{\vee n}\).
Membership has a finite inverse diagram and paths to both identities.
Composition concatenates the finite hammock columns and reduces
identity columns.  Direct sum uses tagged summands, so its formulas
commute with composition.  Set
\[
 C_0=\operatorname*{hocolim}_n BH_n^0,
 \qquad D=\operatorname*{hocolim}_nB(G(X)^n\rtimes\Sigma_n).
 \tag{FC4}
\]
To give the monomial map strictly in every positive simplicial
degree, use the enriched finite categories and their diagonal
hammock model \(C_\Delta\) constructed in (B1)--(B18).
The two actual simplicial maps are
\[
             J_C:C_0\longrightarrow C_\Delta,
             \qquad f_\Delta:D\longrightarrow C_\Delta.
\]
Here \(J_C\) is a weak equivalence; \(f_\Delta\) is left
multiplication on each free right summand followed by the specified
permutation, with the parameter retained.  The strict span
\(C_0\xleftarrow{q}Z\xrightarrow{p}D\) of (B19) has
\(p\) a weak equivalence and the specified homotopy
\(J_Cq\simeq f_\Delta p\) after the displayed Kan replacement.
The complete construction and both homology translations are
(B19)--(B23).

For precision, the abelian cover also has a simplex code.  In a
one-vertex connected simplicial model \(Y\) put
\(L_Y=C_1(Y;\mathbb Z)/\partial C_2(Y;\mathbb Z)\).  A
simplex of \(Y^{\mathrm{ab}}\) is \((a,\sigma)\), with
\(a\in L_Y\), and
\[
 d_0(a,\sigma)=(a+[\sigma|[0,1]],d_0\sigma),\qquad
 d_i(a,\sigma)=(a,d_i\sigma)\quad(i>0). \tag{FC5}
\]
Degeneracies preserve \(a\).  The relation
\([01]+[12]=[02]\) on a two-simplex verifies the two first-face
identities; the remaining identities are those of \(Y\).  For a
telescope with more than one vertex, fix paths in a maximal tree
and use the corresponding based edge labels.  The resulting cover
is the connected cover for
\(\ker(\pi_1Y\to H_1(Y;\mathbb Z))\), and the based maps \(J_C,f_\Delta,p,q\) induce the corresponding based
maps of these covers.

All chains in
\[
 E(K)=Z_2(C_0^{\mathrm{ab}})\big/
 \bigl(\partial C_3(C_0^{\mathrm{ab}})
             +q_*^{\mathrm{ab}}Z_2(Z^{\mathrm{ab}})\bigr) \tag{FC6}
\]
have finite support.  One may equivalently use a generator for every
finite two-cycle, impose additivity, and kill the displayed two
kinds of relations.  Its comparison with the derived monomial
quotient sends \([c]\) to \([J_{C\#}^{\mathrm{ab}}c]\).
The inverse is the finite homology lift (B21); (B19d) and
(B22)--(B23) show that each monomial relation is carried to the
other quotient and that the two composites are the identity.
This is the finite-code model in which the following reduction
outputs its cycles.  These actual inverse maps preserve the full
monomial quotient and stable composition law, without choosing
a splitting of the two obstruction sequence.

\subsection{The ordinary finite model and its strict monomial span}
\label{subsec-cycle-bridge}

We retain the ordinary finite-cell hammock model and give the actual
comparison with the enriched model, together with strict simplicial
maps and finite translations of cycles and their zero witnesses.

\subsubsection{The categories and finite tensor operations}

Write \(R=\Sigma^\infty_+G(X)\).  Let \(\mathcal F_0\) be the ordinary
category whose objects are the specified finite cell presentations of
cofibrant right \(R\)-modules, including their finite simplicial
tensors and the finite acyclic extensions constructed below.
Let \(\mathcal W_0\) be its stable equivalences, with the stipulated
finite inverse certificates when a certificate is required as part of
an effective input.

For each \(q\ge0\), define a category \(\mathcal F_q\) with the same
objects and with
\[
 \mathcal F_q(P,Q)
 =\operatorname{Map}_R(P,Q)_q
 =\operatorname{Hom}_R(P\wedge\Delta[q]_+,Q).
 \tag{B1}
\]
Composition uses the diagonal of \(\Delta[q]\).  A morphism belongs
to \(\mathcal W_q\) exactly when its vertex maps are stable
equivalences.  It suffices to check one vertex: the inclusions of
vertices into \(P\wedge\Delta[q]_+\) are simplicial homotopy
equivalences, so the two-out-of-three property proves the assertion
for every other vertex.  The simplicial operators are restriction of
the parameter.  The object \(P\wedge\Delta[q]_+\) is finite cell:
each generating cell is tensored with a finite simplicial set, and
the finite product triangulations give finitely many cells.

Each degree of each module in this construction is countable.
A morphism out of a finite cell presentation is specified by
finitely many images of its cell generators, subject to their
attaching equations.  Thus the sets of objects, morphisms, and
finite hammock diagrams remain countable in every displayed degree.

\subsubsection{Actual inverse functors in each parameter degree}

The constant-family functor is
\[
 I_q:\mathcal F_0\longrightarrow\mathcal F_q.
 \tag{B2}
\]
Define a functor in the other direction by
\[
 T_q(P)=P\wedge\Delta[q]_+.
\]
For \(f:P\wedge\Delta[q]_+\to Q\), its image is
\[
 T_q(f):
 P\wedge\Delta[q]_+
 \xrightarrow{\ \mathrm{id}\wedge\operatorname{diag}\ }
 P\wedge\Delta[q]_+\wedge\Delta[q]_+
 \xrightarrow{\ f\wedge\mathrm{id}\ }
 Q\wedge\Delta[q]_+.
 \tag{B3}
\]
In the notation for a parameter family this is
\[
 T_q(f)(x,t)=(f_t(x),t).
\]
Coassociativity of the diagonal proves
\[
 T_q(g\circ f)=T_q(g)\circ T_q(f),
 \qquad T_q(\mathrm{id})=\mathrm{id}.
 \tag{B4}
\]
Let \(p_P:P\wedge\Delta[q]_+\to P\) denote projection.  We have the
exact identity \(p_QT_q(f)=f\).  Projection and every vertex
inclusion are homotopy equivalences.  Thus \(T_q\) sends
\(\mathcal W_q\) into \(\mathcal W_0\).

There are two explicit natural transformations:
\[
 \varepsilon:T_qI_q\Longrightarrow\mathrm{id}_{\mathcal F_0},
 \qquad \varepsilon_P=p_P,
 \tag{B5}
\]
and
\[
 \eta:\mathrm{id}_{\mathcal F_q}\Longrightarrow I_qT_q.
 \tag{B6}
\]
The component \(\eta_P\) is the \(q\)-simplex represented by the
identity map \(P\wedge\Delta[q]_+\to P\wedge\Delta[q]_+\).
Its value at a parameter \(t\) is \(x\mapsto(x,t)\).
Its naturality is the literal equality
\[
 I_qT_q(f)\circ\eta_P=\eta_Q\circ f,
 \tag{B7}
\]
whose two sides both take \((x,t)\) to \((f_t(x),t)\).
All components of (B5) and (B6) are in the corresponding weak
subcategory.

Consequently these transformations induce inverse equivalences on
hammock localizations.  At fixed objects \(P,Q\), an explicit
inverse on a hammock \(h\) in \(L^H(\mathcal F_q,\mathcal W_q)\) is
\[
 r_q(h)=p_Q\,T_q(h)\,p_P^{-1}
 \in L^H(\mathcal F_0,\mathcal W_0)(P,Q).
 \tag{B8}
\]
The notation \(p_P^{-1}\) means the leftward weak arrow in the
hammock
\[
 P\xleftarrow{\ p_P\ }P\wedge\Delta[q]_+;
\]
it does not ask for a point-set inverse to projection.  The
transformations (B5) and (B6) insert finite vertical weak arrows
in the hammocks.  They give the two homotopies from the composites
to the identity, with exactly the endpoints in (B8).
Thus this argument applies to the finite category itself; it does
not apply a model-category theorem to a category incorrectly
assumed to have fibrant replacements among its finite objects.

\subsubsection{Compatibility between parameter degrees}

For \(\alpha:[p]\to[q]\), the maps
\[
 \tau_{\alpha,P}=\mathrm{id}_P\wedge\alpha:
 P\wedge\Delta[p]_+\longrightarrow P\wedge\Delta[q]_+
 \tag{B9}
\]
are weak equivalences.  They satisfy
\[
 T_q(f)\tau_{\alpha,P}
 =\tau_{\alpha,Q}T_p(\alpha^*f),
 \qquad
 p_{P,q}\tau_{\alpha,P}=p_{P,p}.
 \tag{B10}
\]
For composable order maps,
\[
 \tau_{\alpha\beta,P}
 =\tau_{\alpha,P}\tau_{\beta,P}.
 \tag{B11}
\]
These are identities of actual maps.  They supply the finite
hammock prisms comparing the inverse maps \(r_p,r_q\), including
all higher coherences obtained from strings of order maps.

In particular the constant-family maps, which are strictly
compatible with every simplicial operator, give the actual
simplicial functor
\[
 J:L^H(\mathcal F_0,\mathcal W_0)
 \longrightarrow
 \operatorname{diag}_{q}L^H(\mathcal F_q,\mathcal W_q).
 \tag{B12}
\]
For each \(q\), (B5)--(B8) show that its map of mapping spaces
in that parameter degree is a weak equivalence.  Taking the
diagonal preserves these weak equivalences.  One way to see the
last assertion is to realize in the hammock direction first:
the result is a degreewise weak equivalence of simplicial spaces
arising from bisimplicial sets, whose skeletal realizations attach
the degeneracy subcomplexes by cofibrations.  Induction on the
skeleta and passage to their union prove the assertion.

The inverse homotopies are concretely represented by (B5)--(B11).
For any finite collection of simplices, only finitely many tensors,
maps, and prisms enter.  Block sums commute with these constructions
under the canonical maps
\[
 (P\vee Q)\wedge\Delta[q]_+
 \longleftrightarrow
 (P\wedge\Delta[q]_+)\vee(Q\wedge\Delta[q]_+).
 \tag{B13}
\]
The forward map uses the two summand inclusions, and the inverse
uses the corresponding inclusions into \((P\vee Q)\wedge\Delta[q]_+\);
both compositions are identities on each summand.  Presentations
with summand tags make these identifications literal.

\subsubsection{The exact monomial morphism}

Let \(P_n=R^{\vee n}\), with basis symbols \(e_1,\ldots,e_n\).
Use the semidirect product convention
\[
 (g,\sigma)(h,\tau)
 =\bigl((g_i h_{\sigma^{-1}i})_{i=1}^n,\sigma\tau\bigr).
 \tag{B14}
\]
For \(g=(g_1,\ldots,g_n)\in G(X)_q^n\), define the parameter
family of right-module automorphisms
\[
 \mu_q(g,\sigma)_t(e_j a)
   =e_{\sigma(j)}\,g_{\sigma(j)}(t)\,a.
 \tag{B15}
\]
Left multiplication by the indicated group element is a map of
right modules.  The simplicial group multiplication supplies
(B15) as an actual map \(P_n\wedge\Delta[q]_+\to P_n\).
On the generator \(e_j a\), the composite of the maps for
\((g,\sigma)\) and \((h,\tau)\) is
\[
 e_{\sigma\tau(j)}
    g_{\sigma\tau(j)}(t)h_{\tau(j)}(t)a,
\]
which is exactly (B15) for their product in (B14).
The inverse sends
\[
 e_j a\longmapsto
 e_{\sigma^{-1}(j)}g_j(t)^{-1}a.
 \tag{B16}
\]
Substitution proves both inverse identities.  Faces, degeneracies,
and adjoining an identity summand commute with these formulas.

The map from the enriched category into its diagonal hammock
localization sends a \(q\)-simplex to the width-\(q\) hammock with
that same family repeated in every row and identity vertical
arrows.  It is a simplicial functor.  Thus (B15) defines the
literal simplicial monoid map
\[
 W_n=G(X)^n\rtimes\Sigma_n
 \longrightarrow H_n^\Delta.
 \tag{B17}
\]
Here \(H_n^\Delta\) consists of the invertible components of the
endomorphism space in the target of (B12).

The original ordinary model \(H_n^0\) maps to \(H_n^\Delta\) by
(B12), as a weak equivalence of simplicial monoids.  Its inverse
comparison sends a monomial parameter family to the finite
ordinary hammock
\[
 P_n\xleftarrow{\ p\ }P_n\wedge\Delta[q]_+
 \xrightarrow{\ T_q(\mu_q(g,\sigma))\ }
 P_n\wedge\Delta[q]_+
 \xrightarrow{\ p\ }P_n.
 \tag{B18}
\]
The middle map preserves the parameter and has inverse obtained
from (B16).  The parameter restrictions and the multiplicative
coherences are exactly the prisms (B5)--(B11); cancellation of a
projection with its inverse is represented by the corresponding
vertical weak-arrow hammock.  This spells out the monomial map
in the ordinary derived model instead of treating a positive
degree family as an ordinary degree-zero arrow.

Taking bar constructions, then the rank telescope, gives the
comparison \(J_C:C_0\to C_\Delta\) as a weak equivalence.
The coherent inverse hammocks above are not by themselves a
strict simplicial map \(D\to C_0\).  We now provide a strict span,
retaining \(C_0\), \(C_\Delta\), \(D\), \(J_C\), and \(f_\Delta\).

\subsubsection{A strict span for the monomial map}

Let \(\mathcal K=\operatorname{Ex}^{\infty}C_\Delta\), with its natural
weak equivalence \(\epsilon_\Delta:C_\Delta\to \mathcal K\).
The iterated \(\operatorname{Ex}\) construction gives a countable
Kan complex.  A simplex in \(\mathcal K\) has a representative at some
finite \(\operatorname{Ex}\) stage.  Its faces and degeneracies
are obtained by the same finite subdivisions and restrictions.
Put
\[
 a=\epsilon_\Delta J_C:C_0\to \mathcal K,\qquad
 b=\epsilon_\Delta f_\Delta:D\to \mathcal K.
\]
Define the simplicial set and its two projections by
\[
 Z=(C_0\times D)\times_{\mathcal K\times \mathcal K}\mathcal K^{\Delta[1]},
 \qquad
 q:Z\to C_0,\quad p:Z\to D.
 \tag{B19}
\]
The endpoint map used here is \((\operatorname{ev}_0,
\operatorname{ev}_1)\), and the other map to \(\mathcal K\times \mathcal K\)
is \((a,b)\).  Concretely a \(k\)-simplex of \(Z\) is a triple
\[
 (c,d,\gamma),\qquad
 \gamma:\Delta[k]\times\Delta[1]\to \mathcal K,\qquad
 \gamma|_0=a(c),\quad\gamma|_1=b(d).
 \tag{B19a}
\]
The projections forget the other two entries.  Every item is
finite data: the parameter product is finite, so the path has
a representative at one finite \(\operatorname{Ex}\) stage.
Restriction of this triple defines every face and degeneracy.
The basepoint is the two given basepoints with the constant path.

Here is a direct verification that \(p\) is a weak equivalence.
Set \(A=\operatorname{Ex}^{\infty}C_0\),
\(E=\operatorname{Ex}^{\infty}D\), and define the maps explicitly by
\[
 \widehat a=\operatorname{Ex}^{\infty}J_C:A\to \mathcal K,
 \qquad
 \widehat b=\operatorname{Ex}^{\infty}f_\Delta:E\to \mathcal K.
\]
Their common codomain is
\(\mathcal K=\operatorname{Ex}^{\infty}C_\Delta\).
Naturality of the unit gives the strict identities
\(\widehat a\epsilon_{C_0}=a\) and
\(\widehat b\epsilon_D=b\).
All three complexes are Kan, and \(\widehat a\) is a weak
equivalence by (B12).  Define
\[
 Z_f=(A\times E)\times_{\mathcal K\times \mathcal K}\mathcal K^{\Delta[1]}.
\]
The space
\[
 P(\widehat a)=A\times_{\mathcal K,\operatorname{ev}_0}\mathcal K^{\Delta[1]}
\]
projects to \(A\) by a trivial Kan fibration, because
\(\{0\}\hookrightarrow\Delta[1]\) is a trivial cofibration.
Its endpoint-one map to \(\mathcal K\) is a Kan fibration: factor it
through the pullback of the endpoint fibration over \(A\times \mathcal K\),
then use that \(A\) is Kan.  This endpoint-one map is homotopic
to \(\widehat a\) composed with the projection to \(A\);
therefore it is also a weak equivalence.  It is a trivial Kan
fibration.  Pulling it back along \(\widehat b\) proves that
\(Z_f\to E\) is a trivial Kan fibration.

The map \(Z_f\to A\times E\) is the pullback of the endpoint
Kan fibration.  Naturality of \(\epsilon\) identifies \(Z\)
with its pullback along
\(C_0\times D\to A\times E\), which is a weak equivalence.
Pullback of a weak equivalence along a Kan fibration is a weak
equivalence.  Thus \(Z\to Z_f\) is a weak equivalence.
The commuting square with \(D\to E\) now proves
\[
                 p:Z\xrightarrow{\ \sim\ }D.
 \tag{B19b}
\]
This argument uses the usual pullback property of Kan fibrations;
it does not assert that \(p\) itself is a Kan fibration.

Evaluation of the path in (B19a) is a specified based homotopy
\[
 \epsilon_\Delta J_C q
       \simeq \epsilon_\Delta f_\Delta p.
 \tag{B19c}
\]
Since \(p\) is a based weak equivalence, its lift to the
abelian covers is also a weak equivalence.  The path homotopy
lifts to those covers, since it is based and both endpoint maps
carry commutators to commutators.  On second homology, cancellation
of the isomorphism induced by \(\epsilon_\Delta\) gives
\[
 (J_C^{\mathrm{ab}})_*(q^{\mathrm{ab}})_*
  =(f_\Delta^{\mathrm{ab}})_*(p^{\mathrm{ab}})_*.
 \tag{B19d}
\]
The exact ordinary monomial homomorphism is therefore represented
by the strict span
\[
 H_2(D^{\mathrm{ab}})
 \xleftarrow[\cong]{(p^{\mathrm{ab}})_*}
 H_2(Z^{\mathrm{ab}})
 \xrightarrow{(q^{\mathrm{ab}})_*}
 H_2(C_0^{\mathrm{ab}}).
 \tag{B19e}
\]
Its image is precisely the inverse image under \(J_C\) of the
enriched monomial image.  Consequently the ordinary quotient
can be written literally as
\[
 \frac{Z_2(C_0^{\mathrm{ab}})}
 {\partial C_3(C_0^{\mathrm{ab}})
            +(q^{\mathrm{ab}})_* Z_2(Z^{\mathrm{ab}})}.
 \tag{B19f}
\]
It is the quotient by the original derived monomial image.
The use of \(Z\) specifies that image by strict simplicial maps
and a weak-equivalence projection; no unexplained strict
rectification \(f_0:D\to C_0\) is claimed.

\subsubsection{Finite cycle and certificate translations}

The based weak equivalence \(J_C\) induces an isomorphism on
fundamental groups.  Its lift
\[
 J_C^{\mathrm{ab}}:C_0^{\mathrm{ab}}
          \longrightarrow C_\Delta^{\mathrm{ab}}
 \tag{B20}
\]
is a weak equivalence.  Its explicit forward action sends each
ordinary hammock to its constant family and sends each deck
label by the induced homomorphism on abelianized edge groups.
A finite witness that two labels agree is a finite two-chain;
the same map sends it to the corresponding witness.

The inverse on homology can be evaluated using finite witnesses.
Given a finite cycle \(z_\Delta\), enumerate finite ordinary
two-cycles \(z_0\) and finite enriched three-chains \(b\), with
their finite label-equality and cycle certificates, until
\[
 J_{C\#}^{\mathrm{ab}}z_0-z_\Delta=\partial b.
 \tag{B21}
\]
Such a pair exists by the surjectivity on \(H_2\) proved from
(B12).  Hence this search terminates.  Given a finite certificate
that \(J_{C\#}^{\mathrm{ab}}z_0\) is a boundary, injectivity on
\(H_2\) proves the existence of a finite ordinary three-chain
with boundary \(z_0\); enumerating these witnesses terminates as
well.  All checks are finite diagram or finite chain checks.
An equality of deck labels is carried with an explicit
two-boundary witness rather than presumed decidable without one.

For a monomial cycle \(w\) in \(D^{\mathrm{ab}}\), enumerate
finite cycles \(z_Z\) in \(Z^{\mathrm{ab}}\) and finite
three-chains \(b_D\) in \(D^{\mathrm{ab}}\), with their
certificates, until
\[
 p_\#^{\mathrm{ab}}z_Z-w=\partial b_D.
 \tag{B22}
\]
The search terminates by (B19b).  Put \(v_0=q_\#^{\mathrm{ab}}z_Z\).
The path homotopy (B19c) has the ordinary finite prism-chain
operator.  Applied to \(z_Z\), together with \(b_D\), it gives a
boundary witness for the equality of their two images in \(\mathcal K\).
The weak equivalence \(C_\Delta\to \mathcal K\) implies the existence of
a finite witness already in \(C_\Delta^{\mathrm{ab}}\);
enumerating such witnesses terminates.  Hence we obtain
\[
 J_{C\#}^{\mathrm{ab}}v_0-f_{\Delta\#}^{\mathrm{ab}}w
             =\partial b_w
 \tag{B22a}
\]
with a finite \(b_w\).
Different choices yield ordinary images differing by a boundary,
because \(p_*\) is an isomorphism and (B19d) holds.
Addition is respected for the same reason, with a finite
ordinary boundary witness for the difference of any two chosen
lifts of a sum.

A zero certificate
\[
 z_\Delta=\partial b+f_{\Delta\#}^{\mathrm{ab}}w
\]
translates back as follows.  Obtain \(z_0\) using (B21), and
\(z_Z,v_0\) using (B22).  The image of \(z_0-v_0\) under (B20)
is a boundary by (B22a).  Injectivity in (B20) and the terminating
boundary search therefore give a finite \(b_0\) with
\[
                 z_0=\partial b_0+q_\#^{\mathrm{ab}}z_Z.
 \tag{B23}
\]
This is exactly a zero witness in the literal quotient (B19f).
Conversely, an ordinary zero witness of this form maps to a
zero witness in the enriched quotient: take
\(w=p_\#^{\mathrm{ab}}z_Z\), and use the finite prism certificate
from (B19c), transferred back from \(\mathcal K\) as above.
Thus the two quotient presentations have inverse homomorphisms,
including translations of zero witnesses in both directions.

The searches require only positive certificates.  A stable weak
arrow carries a finite inverse diagram and the two inverse
homotopies, and an equality in the abelianized edge group carries
a finite two-boundary witness.  Commutativity of a finite diagram
is checked on its finite cell generators.  In the finite cell
models the underlying simplices are represented by their cell,
simplex and group-word labels; the finitely many attaching
instructions reduce boundary labels to preceding cells.
Thus checking a proposed finite witness terminates.
No negative test for a stable equivalence or a non-boundary is
introduced.  The weak-equivalence proofs, which precede these
searches, guarantee that the enumerated positive witnesses exist.

\subsection{Finite cells, finite certificates, and derived mapping spaces}
\label{subsec-cycle-localization}

Consider the inclusion of the ordinary finite-cell
relative category \((\mathcal F_0,\mathcal W_0)\) in the model
category \(\mathcal M\) of right
\(R=\Sigma^\infty_+G(X)\)-modules.  The ordinary/enriched comparison above provides the parameterized
finite diagrams needed below.

\subsubsection{The precise model-category inputs}

Hovey--Shipley--Smith, Theorem~3.4.4 and Definition~3.4.9,
printed pages~180--182 \cite{HSS}, supply the stable model structure and
the generating stable acyclic cofibrations
\[
 J=FI_\Lambda\cup\{c_j\square i\}.
 \tag{F1}
\]
Here \(i\) is a simplicial boundary inclusion and
\[
 F_{j+1}S^1\xrightarrow{c_j}C\lambda_j
       \xrightarrow{r_j}F_jS^0
\]
is the stated mapping-cylinder factorization.
Lemma~3.4.10 proves that \(c_j\) is a stable acyclic cofibration.
Corollary~3.4.16, printed page~184, identifies the \(J\)-injective
maps with the stable fibrations.  The explicit mapping-cylinder
construction shows that the domains and codomains in (F1) are
finite cell spectra.

Schwede--Shipley, Theorem~4.1(1), printed page~499, and its proof
on page~505 \cite{SS} transfer this structure to modules.  For right
modules one applies the left-module assertion to \(R^{\mathrm{op}}\);
the symmetry identifies the free objects with \(F_jK\wedge R\),
or equivalently \(R\wedge F_jK\) with right action on the first
factor.  Hovey--Shipley--Smith, Corollary~5.4.2, printed page~202,
states this module structure directly.  Their Theorem~5.4.1 and
its printed proof verify the monoid-axiom input.
No commutativity of \(R\) is used for this module category.

All finite cell objects are cofibrant.  Their tensors with a
finite simplicial set remain finite cell.  The end inclusions
in \(P\wedge\Delta[1]_+\) are finite cofibrations, and its
projection to \(P\) is a simplicial homotopy equivalence.
Finite pushouts of relative \(J\)-cell extensions remain finite
relative \(J\)-cell extensions.

\subsubsection{A relative finite factorization}

Construct a functorial fibrant replacement
\[
 j_Q:Q\longrightarrow Q_\infty
       =\operatorname*{colim}_{s<\omega}Q_s
 \tag{F2}
\]
by attaching, at each stage, the free-module cells in all lifting
problems for (F1).  There are countably many of these problems:
each domain is finite cell and each target stage is countable.
The domains are finitely presentable in modules, so every
lifting problem into the union occurs at a finite stage.
The union is therefore fibrant, by the stated characterization
of \(J\)-injectives.

Let \(P\) be finite cell and \(T\) a finite simplicial parameter
set.  A map
\[
                 P\wedge T_+\longrightarrow Q_\infty
 \tag{F3}
\]
uses finitely many images of cell generators.  Those images
belong to one finite stage of (F2) and use finitely many attached
cells there.  Each of the finitely many attaching maps of those
cells uses finitely many cells at earlier stages.  Induction
down these finitely many stages gives a finite collection closed
under attaching dependencies.  Thus (F3) factors through a
finite relative \(J\)-cell extension \(Q\hookrightarrow U\).

This argument is relative: a specified finite collection already
retained in \(U\) can be included before taking closure.  It also
handles a finite collection of maps, homotopies, and higher
homotopies simultaneously, by using the finite union of their
parameter sets and of their required cells.  Their common
restrictions remain equal as actual maps, because all
factorizations are through subobjects of the same (F2).

\subsubsection{The exact weak-equivalence certificate}

For a stable equivalence \(f:P\to Q\) between finite cell objects,
choose an inverse in the ambient homotopy category.  Cofibrancy
of \(P,Q\) and fibrancy of \(P_\infty,Q_\infty\) represent it by
a map \(h:Q\to P_\infty\) and simplicial homotopies
\[
 hf\simeq j_P,\qquad f_\infty h\simeq j_Q,
 \tag{F4}
\]
where the functorial fibrant replacement satisfies the exact
identity \(f_\infty j_P=j_Qf\).
Apply the relative finite factorization first to \(h\) and the
first homotopy, obtaining \(u:P\hookrightarrow U\).  Apply it
next to \(f_\infty|_U\) and the second homotopy, obtaining
\(v:Q\hookrightarrow V\).  The resulting finite data are
\[
 h:Q\to U,\quad g:U\to V,\quad gu=vf,
 \qquad hf\simeq u,\quad gh\simeq v,
 \tag{F5}
\]
with both homotopies on finite cylinders and with \(u,v\)
finite relative \(J\)-cell extensions.

These data also verify the implication in the other direction.
In the homotopy category the map \(u^{-1}h\) is a left inverse
of \(f\).  Moreover
\[
 v f u^{-1}h=g h=v,
\]
so it is a right inverse as well.  The model-category
characterization of weak equivalences by homotopy-category
isomorphisms now shows that a map carrying (F5) is a stable
equivalence.  Thus (F5) is an exact finite positive certificate,
not a test for nonexistence of an inverse.

\subsubsection{Full faithfulness of the finite localization}

The actual comparison is induced by inclusion:
\[
 L^H(\mathcal F_0,\mathcal W_0)(P,Q)
   \longrightarrow L^H(\mathcal M,\mathcal W)(P,Q)
   \simeq\operatorname{Map}_R(P,Q_\infty).
 \tag{F6}
\]
Dwyer--Kan, Proposition~4.4, Corollary~4.7 and Proposition~4.8,
printed page~432 \cite{DKFunctions}, identify the target in the ambient simplicial
model category.  Their proofs in Sections~7--8 concern that
model category.  The restriction to finite objects is checked
here, rather than attributed to a different hypothesis in their
statement.

First, a finite simplicial family in the right-hand mapping
space factors through some finite \(Q\hookrightarrow U\) by
(F3).  Its finite roof
\[
                       P\longrightarrow U\longleftarrow Q
 \tag{F7}
\]
represents the same family in the enriched finite localization.
The explicit functors \(I_q,T_q\) and their weak natural
transformations in the companion bridge return this family to
the ordinary finite localization.  This proves surjectivity on
the homotopy groups in (F6), including components.

For completeness, the finite reduction of a general hammock
uses the following data, all of which remain finite.  Replace
the inverse of each weak arrow \(f\) by the roof represented by
(F5), namely \(Q\to U\leftarrow P\).  Compose two successive
roofs by the pushout
\[
 (P\to U\leftarrow Q),\quad(Q\to V\leftarrow S)
 \quad\longmapsto\quad
 P\to U\cup_Q V\leftarrow S .
 \tag{F8}
\]
The denominator \(S\to U\cup_QV\) is the composite of the
given finite acyclic extension \(S\to V\) and the pushout
of \(Q\to U\).  It is therefore again a finite acyclic
extension.  The two homotopies in (F5), represented by finite
cylinders, give the required hammock comparisons with the
unreduced strings.  The comparison for (F8) is the explicit
width-one hammock with rows
\[
\begin{array}{ccccccccc}
 P&\longrightarrow&U&\longleftarrow&Q&\longrightarrow&V&\longleftarrow&S\\
 \big\Vert&&\big\Vert&&\big\downarrow&&\big\downarrow&&\big\Vert\\
 P&\longrightarrow&U&\xleftarrow{1}&U&\longrightarrow&U\cup_QV&\longleftarrow&S.
\end{array}
\]
The two nonidentity vertical arrows are
\(Q\hookrightarrow U\) and
\(V\hookrightarrow U\cup_QV\).  Both are finite relative
acyclic cell extensions; every square commutes by the
pushout identity.  Reducing the identity column in the
second row gives exactly the composed roof in (F8).

These reductions can be made coherently over a finite simplicial
parameter complex.  The relevant choice space for inverting a
weak arrow \(f:P\to Q\) is
\[
 \operatorname{hofib}_{j_P}
 \bigl(f^*:\operatorname{Map}_R(Q,P_\infty)
                 \to\operatorname{Map}_R(P,P_\infty)\bigr).
 \tag{F9}
\]
It is contractible: \(f^*\) is a weak equivalence of Kan
mapping spaces, since both sources are cofibrant and the
target is fibrant.  Use the mapping-path model for the
homotopy fiber, so a point consists of \(h\) and a path
\(H:hf\simeq j_P\).

The compatible second inverse homotopy is chosen as follows.
Set
\[
 F_Q=\operatorname{hofib}_{j_Qf}
 \bigl(f^*:\operatorname{Map}_R(Q,Q_\infty)
             \longrightarrow\operatorname{Map}_R(P,Q_\infty)\bigr).
 \tag{F9a}
\]
This is again a contractible Kan complex.  It contains the
specified points
\[
 (f_\infty h,f_\infty H),\qquad (j_Q,\mathrm{const}_{j_Qf}),
\]
because \(f_\infty j_P=j_Qf\).  The space of paths between
these two points is a nonempty contractible Kan complex:
endpoint evaluation from \(F_Q^{\Delta[1]}\) to
\(F_Q\times F_Q\) is a trivial Kan fibration.
Such a path gives both a homotopy
\(f_\infty h\simeq j_Q\) and its compatibility
\(2\)-homotopy with \(H\).  For a varying first choice
\((h,H)\), these path spaces are the pullback of that same
trivial Kan fibration.  Thus prescribed compatible choices
on any finite parameter subcomplex extend over the whole
finite complex.  Repeating the endpoint-path construction
supplies the higher compatibility data relative to all
previously specified faces.  These are actual maps with
finite simplicial parameter domains.  The relative form
of (F3) retains the complete finite collection in finite
extensions without changing its restrictions.

The roofs (F7) can be compared in the fixed \(Q_\infty\).
For \(Q\hookrightarrow U\) a finite acyclic extension, the
space of extensions of \(j_Q\) from \(Q\) to \(U\) is the
fiber of the trivial Kan fibration
\[
 \operatorname{Map}_R(U,Q_\infty)
     \longrightarrow\operatorname{Map}_R(Q,Q_\infty).
 \tag{F10}
\]
It is contractible.  In particular, for a refinement
\(r:U\to V\) fixing \(Q\), the extensions \(e_U\) and
\(e_Vr\) belong to this same fiber for \(U\).  Choose a
path there.  For a chain
\(U_0\to U_1\to\cdots\to U_k\), the paths and higher
choices on its proper faces give a compatible boundary
in the fiber for \(U_0\); the Kan complex is contractible,
so this boundary extends.  Induction on the dimension of
chains gives the comparison prisms, retaining the choices
on the prescribed faces; identity refinements have the
constant choices.  On a finite parameter subcomplex only
finitely many such chains and choices occur.  This makes
the compatible extensions of that finite family actual
finite simplicial data.  They factor through a common
finite part of \(Q_\infty\) by (F3).  Every resulting refinement map is a weak
equivalence: its restriction to \(Q\) is the prescribed
acyclic inclusion, and two-out-of-three applies.
These refinements give finite hammock homotopies.

Now take a finite representative of a homotopy-group element
on the left of (F6) whose image is zero.  Use (F5)--(F10)
to reduce this representative and its finite coherence
data to the mapping-space description.  Its nullhomotopy
there is a map with finite simplicial parameter domain.
The relative factorization (F3), including the data on its
boundary, places that nullhomotopy in one finite acyclic
extension.  The finite hammock prisms just described and
the ordinary/enriched bridge then give a nullhomotopy on
the left of (F6).  This proves injectivity on each homotopy
group.  The same relative argument handles a homotopy
between two representatives and arbitrary chosen basepoints.

Thus the inclusion in (F6) is fully faithful on the derived
mapping spaces of finite cell objects.  In particular its
invertible endomorphism components are precisely the
homotopy automorphism spaces of the free modules \(R^{\vee n}\).
Composition is carried by the inclusion functor itself.
The comparison therefore preserves the endomorphism monoids,
their block sums, and the explicit monomial map after the
strict span in the companion text.

\subsection{The free-module, matrix, and monomial comparison}
\label{subsec-cycle-matrix-unit}

The finite localization and the ordinary/enriched span identify the
fixed free-module models.  We now compare their entries, composition,
and monomial action with the spherical matrix model.

\subsubsection{The exact human matrix model}

Waldhausen, \emph{Algebraic K-theory of topological spaces I},
printed page~41, defines the matrix object of a ring up to homotopy
to have underlying space the product of \(n^2\) copies of that
ring.  Its multiplication is matrix multiplication with the additive,
multiplicative, and distributivity coherences of the ring.  The
general linear object is the union of components whose images in
\(M_n(\pi_0R)\) are invertible.  Page~42 uses
\[
 Q[G]=\operatorname*{colim}_k\Omega^k\Sigma^k|G|_+
\]
as the spherical group ring space.  Lemma~2.1 on page~42 identifies the free suspended-object model
with this matrix model and explicitly preserves composition.
We use this theorem at its stated scope \cite[pp.~41--42, Lemma~2.1]{C3Waldhausen1978}.

Jahren \cite[p.~247]{C3Jahren2010} uses the group-completion version of this model
and states that its monomial inclusion gives
\(Q(|K|_+)\to A(|K|)\).  Waldhausen--Jahren--Rognes \cite[pp.~15--16]{C3WaldhausenJahrenRognes2013} identifies the
spherical group-ring definition with \(A(K)\).  The comparison
below verifies the particular free-module objects, entry maps,
composition, and monomial inclusion used in those statements.

\subsubsection{An actual entry map with contractible fibers}

Keep \(R=\Sigma^\infty_+G(X)\) and write
\(P_n=\bigvee_{j=1}^nR\), as a right \(R\)-module.
Choose a stable acyclic cofibration
\(\eta:R\hookrightarrow R_f\) with fibrant target.  Its source
is cofibrant, so \(R_f\) is also cofibrant.  Set
\[
 V=\operatorname{Map}_R(R,R_f)=\Omega^\infty R_f.
\tag{M1}
\]
This is the derived infinite loop space of the suspension spectrum
of \(G(X)_+\), hence a model of the displayed \(Q[G(X)]\).
The identification is the free-module adjunction, evaluated on
the single generator of \(R\); it respects the scalar action.

The map from the finite wedge \(P_n\) to the finite product
\(R_f^n\) sends the \(j\)-th summand by \(\eta\) to the
\(j\)-th factor and by zero to the other factors.  It is a stable
equivalence.  Indeed the wedge computes the homotopy coproduct
of the cofibrant summands, the product computes the homotopy
product of the fibrant factors, and these finite objects are
biproducts in the stable module category.  The biproduct assertion
follows from the split cofiber sequence
\(A\to A\vee B\to B\): stability turns it into the split
fiber sequence, and the two projections give its inverse product
map.  Induction gives the assertion for every finite number of
summands.

Factor that specified map as
\[
 P_n\xrightarrow{i_n}Q_n\xrightarrow{q_n}R_f^n,
\tag{M2}
\]
where \(i_n\) is an acyclic cofibration and \(q_n\) is an
acyclic fibration.  The objects \(Q_n\) are cofibrant and
fibrant.  Let \(\iota_j:R\to P_m\) be the summand inclusions,
and let \(p_i:Q_n\to R_f\) be the components of \(q_n\).
There is the actual simplicial map
\[
 \rho_{mn}:\operatorname{Map}_R(Q_m,Q_n)\longrightarrow V^{nm},
 \qquad
 \rho_{mn}(F)_{ij}=p_i F i_m\iota_j.
\tag{M3}
\]
It factors as restriction along \(i_m\), followed by application
of \(q_n\):
\[
 \operatorname{Map}_R(Q_m,Q_n)
 \longrightarrow\operatorname{Map}_R(P_m,Q_n)
 \longrightarrow\operatorname{Map}_R(P_m,R_f^n)=V^{nm}.
\]
Both arrows are trivial Kan fibrations, by the simplicial
model-category mapping axiom.  For the first arrow the source
map is the acyclic cofibration \(i_m\) and the target is
fibrant; for the second the source \(P_m\) is cofibrant and
the target map is the acyclic fibration \(q_n\).
Thus (M3) is a trivial Kan fibration, with nonempty contractible
fibers.  This proves the mapping-space comparison, rather than
only its effect on components.

\subsubsection{Reconstruction and its coherent inverse identities}

For each inclusion \(\iota_j:R\to P_n\), extend
\(i_n\iota_j:R\to Q_n\) across \(\eta:R\hookrightarrow R_f\).
The resulting map \(J_j:R_f\to Q_n\) satisfies
\[
                    J_j\eta=i_n\iota_j.
\tag{M4}
\]
The space of extensions is the fiber of the trivial Kan fibration
\(\operatorname{Map}_R(R_f,Q_n)\to\operatorname{Map}_R(R,Q_n)\).
In particular the extensions can be made coherently over all
specified finite parameter subcomplexes.

The composites \(p_iJ_j\) and \(\delta_{ij}1_{R_f}\) have
the same restriction along \(\eta\).  Their paths and all
higher comparisons can therefore be chosen in that same type
of contractible fiber.  Moreover the derived sum of maps gives
\[
 p_iJ_j\simeq\delta_{ij}1_{R_f},\qquad
             \sum_jJ_jp_j\simeq1_{Q_n}.
\tag{M5}
\]
For the second identity restrict along \(i_n\).  On the
\(k\)-th summand all terms are zero except the \(k\)-th,
which is \(i_n\iota_k\) by (M4).  The wedge mapping property
gives the desired comparison on \(P_n\).  It lifts to the
comparison on \(Q_n\) because restriction along \(i_n\)
is the trivial Kan fibration in (M3).

Here the sums are the infinite loop addition in the derived
mapping spectra of modules.  They carry the associative,
commutative, and distributive homotopies of those mapping
spectra.  To specify the additional comparisons just used,
one retains the chosen restrictions on a finite parameter
subcomplex and lifts against the corresponding trivial Kan
fibration.  For a string of compositions, its proper faces
are the already chosen shorter-string comparisons; their
common restrictions agree.  The union of those faces is a
cofibration, so the next comparison extends.  The same
construction fixes the identity and degenerate strings on
their prescribed faces.  This explicitly supplies all
finite composition coherences, not only the two identities
in the homotopy category.

An entry \(a_{ij}\in V\) lifts across
\(\operatorname{Map}_R(R_f,R_f)\to V\) to an endomorphism
\(\widetilde a_{ij}\) of \(R_f\).  A reconstruction of the
matrix \(a\), in the derived mapping space, is
\[
             a\longmapsto\sum_{i,j}J_i\widetilde a_{ij}p_j.
\tag{M6}
\]
The first identity in (M5) shows that its entries are homotopic
to the prescribed \(a_{ij}\).  The second shows that applying
(M6) to the entries of \(F\) returns \(F\) up to homotopy.
All these homotopies are the compatible ones above.  Equivalently,
one may choose the inverse section of the trivial Kan fibration
(M3); (M6) specifies its value up to its contractible fiber.

\subsubsection{Multiplication, units, and stabilization}

For \(F:Q_n\to Q_p\) and \(G:Q_m\to Q_n\), inserting
the second identity in (M5) yields the entrywise formula
\[
 (FG)_{ij}\simeq\sum_{k=1}^n F_{ik}G_{kj}.
\tag{M7}
\]
The multiplication in an entry is composition of the lifted
right-module endomorphisms of \(R_f\).  For the free module
\(R\) this is multiplication in the indicated order: the
map determined by \(a\) is left multiplication \(x\mapsto ax\),
and its composite with the map determined by \(b\) sends
\(x\) to \((ab)x\).  Transport along \(\eta\) gives this
same ring structure on (M1).  More explicitly, extensions
\(L_a,L_b\) satisfying
\(L_a\eta=\eta\ell_a\) and
\(L_b\eta=\eta\ell_b\) have
\(L_aL_b\eta=\eta\ell_{ab}\); the paths comparing this
composite with a chosen extension for \(ab\) lie in the
contractible restriction fiber.  Higher such identities use
the same relative lifts.  Thus the spherical multiplication
and its matrix multiplication have the actual specified
comparison, with their coherences.

For completeness, the multiplication comparison extends to all
stable classes by the following strict spectral diagram.  The
right-module category is tensored and enriched over symmetric
spectra.  Its spectral mapping axiom follows directly from the
transferred generators: for a generating module cofibration
\(j\wedge R\) and a spectrum cofibration \(u\), their pushout
product is \((u\square j)\wedge R\).  HSS, Corollary~5.3.8
and Corollary~5.3.9, printed page~201, give the required
cofibration and acyclicity assertions in spectra; the free-module
functor is left Quillen by Corollary~5.4.2, page~202.
Closure under pushouts, transfinite compositions, and retracts
then proves the axiom for all module cofibrations.  Applying
it to an acyclic module cofibration and a fibrant target gives
a trivial fibration of mapping spectra.  This argument uses
the enrichment over spectra, without requiring a commutative
multiplication on \(R\).

Define the spectrum of strictly commuting endomorphism pairs
\[
 \mathscr E_\eta=
 \bigl\{(a,b)\in
   \underline{\operatorname{End}}_R(R)\times
   \underline{\operatorname{End}}_R(R_f):
                      \eta a=b\eta\bigr\}.
 \tag{M7a}
\]
The displayed equality means the equalizer of the two maps to
\(\underline{\operatorname{Hom}}_R(R,R_f)\), hence defines an
actual spectrum.  It is closed under composition:
\(\eta aa'=b\eta a'=bb'\eta\), and it contains the pair of
identity endomorphisms.  Thus it is an associative unital
ring spectrum, and both projections are ring-spectrum maps.
The first projection is the pullback of
\[
 \underline{\operatorname{End}}_R(R_f)
   \longrightarrow\underline{\operatorname{Hom}}_R(R,R_f)
                         \cong R_f
\]
induced by restriction along \(\eta\).  By the just verified
spectral mapping axiom, this is a trivial fibration.  Therefore
the first projection is a trivial fibration as well.  The other
projection is a stable equivalence by the strict equation
\[
 \operatorname{res}\,\operatorname{pr}_2
                    =\eta\operatorname{pr}_1:
                           \mathscr E_\eta\longrightarrow R_f
\]
and two-out-of-three: the restriction, \(\eta\), and the first
projection are already stable equivalences.  Evaluation on the
free generator identifies
\(\underline{\operatorname{End}}_R(R)\cong R\) as ring spectra;
composition is left multiplication in the order checked above.
We have obtained the actual zigzag
\[
 R\xleftarrow{\ \sim\ }\mathscr E_\eta
       \xrightarrow{\ \sim\ }
           \underline{\operatorname{End}}_R(R_f).
 \tag{M7b}
\]
HSS, Corollary~5.4.3 with sphere-spectrum base, printed page~202,
provides the ring-spectrum model structure in which these are
weak equivalences.  Its derived infinite loop spaces therefore
identify the full multiplication and all its homotopies, including
higher stable classes.  The entry reconstruction (M6) and formula
(M7) now use exactly this rank-one ring comparison.  The element
calculation preceding (M7a) additionally specifies its agreement
with the given group labels and scalar unit; it is not the sole
justification for the derived ring comparison.

Under (M3) the identity has diagonal entries \(\eta(1)\)
and zero off the diagonal.  Formula (M7) and the coherent
identities (M5) show that an endomorphism is invertible
exactly when its matrix component is invertible in
\(M_n(\pi_0V)\).  On components the inverse is (M6)
applied to the inverse matrix; the two products are the
identity by (M7).  A morphism of cofibrant-fibrant modules
is a weak equivalence exactly when its class is invertible
in the homotopy category.  These are precisely the
components retained in both automorphism models.

The finite biproduct comparisons also identify block sums:
the entries of \(F\oplus G\) are the two diagonal blocks
with zero cross terms.  The reconstruction (M6) returns
that same block map.  Adjoining an identity block gives
the same stabilization on both sides.  The block
permutation is the matrix with the corresponding unit
entries.  Its conjugation is the specified interchange
of the two blocks.

The strict category of the \(Q_n\) and its mapping spaces
therefore realizes the matrix objects of Waldhausen page~41,
with (M3) as its entry comparison and (M6) as its coherent
inverse.  The classifying spaces used here are the bars of
these actual endomorphism monoids.  This supplies a choice
of classifying model for the coherent matrix multiplication;
it does not pretend that (M3) is a strict homomorphism for
an independently chosen point-set matrix multiplication.
The coherent comparison is realized by its finite composition
strings with the preceding face-compatible lifts.  The
skeletal filtration of the bar then preserves the weak
equivalences of its mapping spaces.  Consequently the
block-sum group completion is the spherical matrix
group-completion model of Jahren page~247.

\subsubsection{The monomial square}

For \((g,\sigma)\in G(X)^n\rtimes\Sigma_n\) let
\(\mu(g,\sigma):P_n\to P_n\) be the actual action
\[
          e_jx\longmapsto e_{\sigma(j)}g_{\sigma(j)}x.
\tag{M8}
\]
Extend \(i_n\mu\) across \(i_n\) to \(F_\mu:Q_n\to Q_n\).
The extension space is the fiber of restriction in (M3).
Its entry is exactly
\[
 (\rho_{nn}F_\mu)_{ij}=
 \begin{cases}
   \eta(g_i),&i=\sigma(j),\\
   0,&i\ne\sigma(j).
 \end{cases}
\tag{M9}
\]
This is an equality before taking a homotopy class, since
\(F_\mu i_n=i_n\mu\) and (M2) has the prescribed composite.
The product of two extensions and the extension of the product
have the same restriction to \(P_n\).  Their comparison, and
all simplicial, multiplicative, and stabilization comparisons,
are chosen in the same contractible fibers.  The inverse in
(M8) is
\(e_jx\mapsto e_{\sigma^{-1}(j)}g_j^{-1}x\), so every such
extension lies in the invertible components.

Equation (M9) is the monomial inclusion printed in Jahren,
page~247.  Thus its group completion is the same unit used
in the cofiber definition of \(\operatorname{Wh}^{\rm Diff}\).
Combined with the already strict span (B19), it identifies
the exact monomial image on second homology in the fixed
ordinary finite model.  No arbitrary choice of an abstract
group isomorphism is used to identify that image.

\subsubsection{The left/right convention in the 1978 auxiliary category}

Waldhausen's auxiliary category \(\mathcal S(G)\), printed
page~42, uses pointed left \(G\)-sets.  Our free modules are
right modules.  Here are actual mutually inverse conversion
functors.  A right \(G\)-set \(Y\) becomes a left \(G\)-set
by
\[
             g\cdot y=y\cdot g^{-1};
\]
a left \(G\)-set becomes a right one by
\[
             y\cdot g=g^{-1}\cdot y.
\tag{M10}
\]
Both functors leave underlying maps unchanged.  For example,
\(g\cdot(h\cdot y)=y\cdot h^{-1}g^{-1}
=y\cdot(gh)^{-1}\), which proves the left action law.
Applying the two rules successively recovers the original
action exactly.  They preserve pointed objects, equivariant
maps, weak equivalences, suspensions, and finite coproducts.
They commute with simplicial faces and degeneracies because
inversion is a map of simplicial sets and a homomorphism
\(G\to G^{\rm op}\).

There is also an exact associated-space comparison.  For a
right principal \(G\)-space \(E\) and a right \(G\)-space
\(Y\), let \(T(Y)\) denote the converted left space.
Then
\[
 E\times_G T(Y)\longrightarrow (E\times Y)/G,
                    \qquad [e,y]\longmapsto[e,y],
\tag{M11}
\]
is a homeomorphism, with identity-on-representatives inverse;
on the right the action is the diagonal right action.
Indeed \((eg,y)\sim(e,yg^{-1})\) is exactly the same relation
as \((e,y)\sim(eg,yg)\).  The maps to the principal quotient
base agree.  This identifies the relative homotopy-type
condition in the auxiliary left-space category with its
right-space version, with no change to the base.

Write a free right coordinate as \(e_jx\) and a free left
coordinate as \(x e_j\).  The conversion isomorphism is
\[
        I(e_jx)=x^{-1}e_j,\qquad I^{-1}(x e_j)=e_jx^{-1}.
\tag{M12}
\]
Conjugating (M8) by this isomorphism gives the left-equivariant
map
\[
       x e_j\longmapsto xg_{\sigma(j)}^{-1}e_{\sigma(j)}.
\tag{M13}
\]
Thus the free left coefficient is \(g_i^{-1}\) in the
\((i,\sigma^{-1}i)\) entry.  Its composition law is also
explicit: composing the map for \((g,\sigma)\) after the
map for \((h,\tau)\) gives coefficient
\[
 h_{\sigma^{-1}i}^{-1}g_i^{-1}
                 =(g_i h_{\sigma^{-1}i})^{-1}
\]
in output summand \(i\).  This is (M13) for the product
convention already fixed in (M8).

At the spectral level inversion induces the strict
associative-ring isomorphism
\[
 \jmath:\Sigma^\infty_+G\xrightarrow{\cong}
                  (\Sigma^\infty_+G)^{\rm op},
           \qquad g\longmapsto g^{-1},\qquad\jmath^2=1.
\tag{M14}
\]
The opposite multiplication is explicitly
\(\mu_{R^{\rm op}}=\mu_R\circ\tau_{R,R}\), where
\(\tau\) is the symmetry of spectra.  Thus (M14) is the
full ring-spectrum isomorphism.  For homogeneous classes
\(\alpha\in\pi_aR\), \(\beta\in\pi_bR\), it gives
\[
 \jmath_*(\alpha\beta)
       =(-1)^{ab}\jmath_*(\beta)\jmath_*(\alpha).
\]
The coefficient formulas (M13) and (M15) below concern
ordinary morphisms and their simplicial parameters; on
homogeneous graded products this same symmetry supplies
the displayed sign.  No degree-zero identification is
being substituted for the spectral comparison.
A right module is converted to a left one by
\(r\cdot m=m\cdot\jmath(r)\); the inverse has the analogous
formula.  The free-cell isomorphism (M12) extends by
\(e_jr\mapsto\jmath(r)e_j\).  It identifies the free module
cells, their cylinders, and their weak-equivalence diagrams.

For left-linear maps in column notation, entries compose as
\[
 (A\circ B)_{ij}=\sum_k B_{kj}A_{ik},
\]
which is matrix multiplication over \(R^{\rm op}\).
Applying \(\jmath^{-1}\) entrywise gives
\[
 \jmath^{-1}\bigl((A\circ B)_{ij}\bigr)
   =\sum_k\jmath^{-1}(A_{ik})\jmath^{-1}(B_{kj}).
\tag{M15}
\]
It therefore gives the ordinary matrix multiplication over
\(R\) used in (M7).  Applied to (M13), it changes the entry
\(g_i^{-1}\) back to \(g_i\).  The resulting monomial
matrix is exactly (M9), hence the convention of the unit
specified by Jahren on page~247.

The conversion is covariant on equivariant maps.  Consequently
its bar map preserves the order of a string:
\((f_1,\ldots,f_k)\mapsto(If_1I^{-1},\ldots,If_kI^{-1})\).
For each inner face the equality
\(I(f_if_{i+1})I^{-1}
 =(If_iI^{-1})(If_{i+1}I^{-1})\) proves compatibility;
the outer faces delete the same entry, and degeneracies
insert the same identity.  The inverse conversion has the
inverse bar map.  Thus no reversal of bar strings occurs
with the actual conversion (M10)--(M15).  The opposite
coefficient convention has already been accounted for by
\(\jmath\), rather than left implicit in a bar identification.

\subsubsection{Naturality and limits of this comparison}

A map of reduced loop-group models induces a map of spherical
group rings.  Extension of scalars sends \(P_n\) to the
corresponding free module of rank \(n\), sends a basis entry
to its image, and sends (M8) to the same formula with the
image group elements.  It sends the finite cell, cylinder,
and acyclic-cell diagrams of the earlier bridge to their
corresponding diagrams.  Hence the comparisons are natural
on the resulting derived maps.  Different fibrant choices
give the same comparisons up to the contractible relative
choices already described; on the resulting homology and
homotopy groups the maps are natural homomorphisms.

This proves the free-module/matrix and unit transport needed
for the complete two-cycle cokernel comparison.  It imports
the stated human identifications of their group completion
with \(A(K)\), and the split unit, at the exact pages read.
It does not claim to prove the Barratt--Priddy--Quillen--Segal
or stable parametrized h-cobordism theorems from their definitions.
The finite cycle translations used here are the positive searches
already proved in (B21)--(B23).
\space
\section{The complete comparison diagram}
\label{sec:collar-eleven-arrows}

We use \(\mathcal C\) for the groupoid retaining a collar image and
its actual outer face, with its product parametrization forgotten.
Let \(\mathcal E\) denote compact definable spaces with the labeled
points, and with no chosen cone neighborhoods. An equivalence here
means essential surjectivity on the homotopy category together with
weak equivalences on all simplicial mapping spaces. This states the
precise meaning used for every arrow below.

\begin{lemma}[The intrinsic outer face of the torus cone]
\label{lem:collar-intrinsic-outer-face}
Let \(B\) be a finite PL realization of \(T^6\) over a real
closed field with an o-minimal expansion. Every definable
self-homeomorphism of \(C_2B\) preserves its radius-two base.
In particular the outer-base condition in
Proposition~\ref{prop:collar-derived-subcone-fibre} is automatic
for a vertex-preserving automorphism of this cone.
\end{lemma}
\sourcecredit{\citet[Theorem~2.1, p.~5]{Shiota2010PL}.}

\begin{proof}
For a finite polyhedron with a marked point, its local homology
can be computed by making that point a vertex and taking the
reduced simplicial homology of its link, shifted by one. The
computation is unchanged under a PL homeomorphism of the marked
pairs: subdivide the finite source and target so that the map
is simplicial and use the induced map of the local relative
simplicial chain complexes. Passing to a further subdivision
induces the usual subdivision chain equivalence. This description
uses finite simplicial chains and so applies over the ordered
field as well as over \(\mathbb R\).

A definable homeomorphism carrying \(x\) to \(y\) gives a
PL homeomorphism of the two compact pairs
\((C_2B,\{x\})\) and \((C_2B,\{y\})\), by Shiota's
relative o-minimal Hauptvermutung
\cite[Theorem~2.1, p.~5]{Shiota2010PL}. Single points are compact
polyhedra after subdivision, so these are precisely pairs to
which that theorem applies. Consequently their local simplicial
homology groups agree. No PL approximation of the original
homeomorphism is asserted or needed for this implication.

At a point of \(B\times(0,2)\) the link is a PL
\(6\)-sphere, so local homology in degree seven with
\(\mathbb F_2\) coefficients is \(\mathbb F_2\).
At a point of \(B\times\{2\}\) the link is a PL
\(6\)-ball, and the same group is zero. At the cone vertex
it is \(\widetilde H_6(T^6;\mathbb F_2)=\mathbb F_2\),
the top class of the product of six circles. These link
computations follow directly from the product and cone
triangulations. Thus the radius-two base is exactly the set
where that local group vanishes. The invariance just proved
shows that the homeomorphism preserves this set; applying it
also to the inverse proves equality of the images.
\end{proof}

For the torus cone, Proposition~\ref{prop:collar-derived-subcone-fibre}
therefore computes the component of the standard object in the
actual derived choice space over \(\mathcal E\), without adding
an outer-face mark to \(\mathcal E\). Its model is \(BP(B)\).
The rigid cone comparison in
Theorem~\ref{thm:collar-rigid-attachment-equivalences} commutes
with forgetting to \(\mathcal E\), so the same derived fiber
is obtained with rigid cone coordinates. For a fixed cone with
its base fixed pointwise, its rigidification group instead has
the explicit Alexander contraction from
Theorem~\ref{thm-concordance-fibrewise-cone-automorphisms}.
These statements specify the maps whose fibers are being computed.

\begin{theorem}[The eleven attachment, collapse and forgetful arrows]
\label{thm-concordance-eleven-arrows}
The eleven functors below have the indicated outcomes. The two
occurrences of \(\mathcal B\) retain their positions in the
diagram; the functor between them is the identity. Each of the
six failures is witnessed by the object with one boundary piece
\(B=T^6\), over every real closed field under the definable
conventions of this chapter.
\begin{center}
\begin{tabular}{p{.63\linewidth}p{.25\linewidth}}
\toprule
Functor & Outcome\\
\midrule
Upper \(\mathcal B\to\mathcal C^{\mathrm{rig}}\), attach a collar
  & equivalence\\
Upper \(\mathcal B\to\mathcal D^{\mathrm{rig}}\), attach a cone
  & equivalence\\
Upper \(\mathcal B\to\) lower \(\mathcal B\), identity
  & equivalence\\
Upper \(\mathcal B\to\mathcal E\), collapse the boundary
  & fails\\
\(\mathcal C^{\mathrm{rig}}\to\mathcal D^{\mathrm{rig}}\), collapse
  & equivalence\\
\(\mathcal C^{\mathrm{rig}}\to\mathcal C\), forget product coordinates
  & fails\\
\(\mathcal D^{\mathrm{rig}}\to\mathcal D\), forget cone coordinates
  & equivalence\\
\(\mathcal C\to\mathcal D\), collapse
  & fails\\
\(\mathcal C\to\mathcal B\), forget the collar
  & fails\\
\(\mathcal D\to\mathcal E\), forget the cone
  & fails\\
Lower \(\mathcal B\to\mathcal E\), collapse the boundary
  & fails\\
\bottomrule
\end{tabular}
\end{center}
Here failure means failure of this functor to be an equivalence
in general. The assertions extend to finite labeled pairs by
keeping every other piece fixed. Empty pieces have exactly the
isolated-point conventions of the preceding constructions.
\end{theorem}
\sourcecredit{\citet{Shiota2010PL}. Shiota Theorem~2.1 p.~5; Goerss--Jardine Proposition~IV.1.7 pp.~198--200 and V.2 pp.~262--269; Hatcher--Wagoner I pp.~11--12, 103--104, 213, 227--228; Igusa Theorem~8.a.2 pp.~149--150; Jahren Theorem~3.1 p.~250, through the torus theorem and the explicit maps of this chapter.}

\begin{proof}
The four attachment and rigid-cone equivalences are
Theorem~\ref{thm:collar-rigid-attachment-equivalences}; the
identity gives the fifth. We verify the six failures with the
actual maps. The component calculation
Theorem~\ref{thm-concordance-torus-components} gives
\[
 \pi_0P(T^6)\cong
 \mathbb F_2[\mathbb Z^6]/\mathbb F_2\{1\}\ne0.
\tag{CA1}
\]
For example, the basis vector of the first standard generator
has nonzero class. Only this established nonzero group is
needed in the following obstruction arguments.

Take the pair \((B\times[0,1],B\times\{0\})\).
Its self-homeomorphisms preserve the other boundary component:
the full manifold boundary is intrinsic, and preservation of
the bottom leaves precisely the top. Over any of our fields this
also follows from the marked-pair local-homology argument in
the preceding lemma. The collapsed target is \(CB\), whose
self-homeomorphisms fixing the vertex preserve its base by that
lemma. Thus the mapping-space map of boundary collapse is
exactly the homomorphism in
Proposition~\ref{prop:collar-collapse-automorphism-fibre}.
Its homotopy fiber is \(P(B)\), with nonzero component group
by (CA1). This proves both separately positioned failures
\(\mathcal B\to\mathcal E\).

Forgetting a cone has, at the standard radius-one cone in
\(C_2B\), the derived fiber \(BP(B)\) proved above. Its
fundamental group is \(\pi_0P(B)\ne0\). An equivalence
of simplicial groupoids induces a weak equivalence on their
classifying spaces and hence weakly contractible derived
fibers. This particular computed fiber therefore proves the
failure of \(\mathcal D\to\mathcal E\). Equivalently,
on the component of that object the map is \(BJ\to BH\)
and its homotopy fiber is the displayed noncontractible space.

It remains to examine the three collar arrows. Let
\(X=B\times[0,2]\), with boundary at height zero and chosen
collar \(B\times[0,1]\). Write \(J_c\) for the collar-image
preserving automorphism group and put
\[
 G_+=\operatorname{Homeo}_{\rm def}
       (B\times[1,2];B\times\{1\}\text{ setwise}).
\]
The other boundary of the shell is then preserved as well.
Restriction \(r:J_c\to G_+\) is a split surjection.
For \(g\in G_+\), its section \(s(g)\) equals \(g\)
on the shell and is \((b,t)\mapsto(g_1(b),t)\) on
\(B\times[0,1]\). The inverse is the same formula for
\(g^{-1}\); both closed pieces agree at height one. Its
kernel \(K_c\) consists of the lower-cylinder maps fixed
on its top and extended by the identity on the shell. Interval
reversal identifies \(K_c\) with \(P(B)\). Explicit
inverse simplicial-space coordinates are
\[
 K_c\times G_+\longrightarrow J_c,
 \quad(p,g)\longmapsto p\,s(g),
 \qquad j\longmapsto\bigl(j\,s(rj)^{-1},rj\bigr).
\tag{CA2}
\]
The rigid-collar automorphism group is exactly \(s(G_+)\).
In (CA2) its inclusion is \(g\mapsto(1,g)\), which misses
the component of \((p,1)\) for any nonidentity component
\([p]\in\pi_0P(B)\). This proves the failure of
\(\mathcal C^{\mathrm{rig}}\to\mathcal C\).

Let \(H_c\) be all automorphisms of the pair
\((X,B\times\{0\})\). The inclusion
\(s(G_+)\hookrightarrow H_c\) is a homotopy equivalence
by the following actual homotopy. Write
\(h=L(a)p\), where \(a=h|_{B\times\{0\}}\),
\(L(a)(b,t)=(a(b),t)\), and \(p=L(a)^{-1}h\) fixes
the bottom pointwise. For \(0\le u\le1\), put
\[
 D_u(b,t)=\bigl(b,u+(2-u)t/2\bigr)
\]
and define \(p_u\) to be the identity below height \(u\)
and \(D_upD_u^{-1}\) above it. At height \(u\) these
formulas agree because \(p\) fixes the bottom. On the total
closed subsets \(t\le u\) and \(t\ge u\), closed
pasting proves joint continuity, including \(u=0\); the
inverse uses \(p^{-1}\) in the same formula. Since \(2-u\)
is bounded below by one, no inverse denominator degenerates.
Thus \(h_u=L(a)p_u\) is a total definable homotopy from
\(h\) into \(s(G_+)\). When \(h\) already lies in that
subgroup, \(p\) is the identity below height one, and its
compressed version remains the identity there for every \(u\).
Restriction of the homotopy to the subgroup stays within it.
The endpoint map and inclusion are therefore homotopy inverses.

The composite \(s(G_+)\hookrightarrow J_c\hookrightarrow H_c\)
is this homotopy equivalence. The first map misses components
as just proved. The second map consequently cannot be a weak
equivalence, by the two-out-of-three property. It is the
mapping-space map of \(\mathcal C\to\mathcal B\), proving
that failure with the specified source object.

Finally collapse the lower boundary of this same cylinder.
Restriction of the resulting small-cone-preserving group to
the unchanged shell gives a split map to \(G_+\): the
section cones the inner-face map, and its kernel \(K_d\)
fixes the small cone's vertex and base pointwise. Its explicit
Alexander contraction makes \(K_d\) contractible. The
collapse map in the product coordinates just constructed is
\[
 K_c\times G_+\longrightarrow K_d\times G_+,
             \qquad(p,g)\longmapsto(Q(p),g).
\tag{CA3}
\]
The homotopy-fiber argument of
Proposition~\ref{prop:collar-collapse-automorphism-fibre} now
identifies its fiber with \(K_c\cong P(B)\).
This proves the failure of \(\mathcal C\to\mathcal D\).
Each proof fixes all other labeled pieces, so the same
witnesses work in the stated finite labeled variants.
\end{proof}
\space

\section{The maps used in the stable reduction}

We use the component convention of Theorem~\ref{thm-concordance-stabilization}:
a concordance fixes the bottom and the entire side pointwise, while
the top is free.  We write $E(X)$ for the finite two-cycle presentation
of Corollary~\ref{cor-concordance-cycle-presentation}, transported along
a specified finite homotopy model when necessary.  Its morphisms are
the morphisms induced by extension of scalars and the based maps of
abelian covers described below.  This specifies the maps, as well as
the groups, in the three statements used for the reduction.

\begin{lemma}\label{lem-concordance-three-connected-models}
Every based three-connected map $a:X\longrightarrow Y$ of connected
finite CW homotopy types induces an isomorphism
\[
                         E(a):E(X)\xrightarrow{\ \cong\ }E(Y).
\]
In particular, a homotopy equivalence induces an isomorphism, and the
inclusion of the specified three-skeleton of a connected finite
simplicial complex induces
\[
                         E(K^{(3)})\xrightarrow{\ \cong\ }E(K).
\]
\end{lemma}
\sourcecredit{The finite-cell comparisons are Corollary~\ref{cor-concordance-cycle-presentation}; the facts on the loop group are \citet[V.5, (5.1), p.~276; Theorem~5.10 and Corollary~5.11, p.~285; Proposition~6.3 and Corollary~6.4, pp.~286--287]{GoerssJardine}.}

\begin{proof}
Choose based simplicial homotopy models and their Kan loop groups
$G_X,G_Y$.  A simplicial replacement of $a$ induces
$G(a):G_X\longrightarrow G_Y$; different based homotopic choices give
the homotopic derived maps used here.  The loop-group comparison
identifies this with $\Omega a$.  Thus it is two-connected and
induces the prescribed isomorphism on component groups
$\pi_1X\longrightarrow\pi_1Y$.  Put
\[
 R_X=\Sigma^\infty_+G_X,\qquad R_Y=\Sigma^\infty_+G_Y,
 \qquad \alpha=\Sigma^\infty_+G(a).
\]
The map $\alpha$ is two-connected.  To see the connectivity bound
without an assumption that the loop spaces are connected, use their
bijection of components and a relative CW replacement on each
component: the relative cells have dimension at least three.
Their suspension spectra have no relative stable homotopy in degrees
less than three.  Also
\[
              \pi_0 R_X=\mathbb Z[\pi_1X]
                \xrightarrow{\cong}\mathbb Z[\pi_1Y]=\pi_0R_Y.
\tag{SA1}
\]

Here is the actual map on the finite-rank models.  For right modules
it is derived extension of scalars
\[
             V\longmapsto V\wedge^{\mathbb L}_{R_X}R_Y.
\tag{SA2}
\]
It takes $R_X^{\vee r}$ to $R_Y^{\vee r}$.  The derived endomorphism
spectrum of a finite free module is a finite matrix spectrum:
\[
 \mathbb R\operatorname{End}_{R_X}(R_X^{\vee r})
             \simeq\prod_{1\le i,j\le r}R_X.
\]
Under this equivalence (SA2) applies $\alpha$ to each matrix entry.
Consequently its map on underlying infinite loop spaces is
two-connected, and (SA1) identifies the invertible components of
their degree-zero matrix rings.  Restricting to these components
therefore gives a two-connected map of the homotopy-automorphism
monoids $H_r(X)\longrightarrow H_r(Y)$.  These monoids are grouplike.
Their bar map is three-connected: the equivalences
$H_r\simeq\Omega BH_r$ identify its homotopy groups with those of
the preceding map, with the index shifted by one.

The monomial map is equally explicit.  Write
$W_r(X)=G_X^r\rtimes\Sigma_r$.  It sends
\[
 (g_1,\ldots,g_r;\sigma)\longmapsto
       (G(a)g_1,\ldots,G(a)g_r;\sigma).
\tag{SA3}
\]
On each permutation component this is the finite product of the
two-connected loop-group map.  Thus $BW_r(X)\to BW_r(Y)$ is
three-connected.  The square with the monomial inclusions commutes:
left multiplication by $g_i$ on a free right summand is carried by
(SA2) to left multiplication by $G(a)g_i$, and the permutation of
the tagged summands remains $\sigma$.  The maps also commute with
adding the identity summand.

Let $C_X=\operatorname*{hocolim}_r BH_r(X)$ and
$D_X=\operatorname*{hocolim}_r BW_r(X)$, and define $C_Y,D_Y$
likewise.  The resulting maps $C_a,D_a$ are three-connected.
Indeed a map from a finite sphere or a homotopy between such maps
into a telescope lies in a bounded part of the telescope, which
deformation retracts onto a finite stage; the finite-rank
connectivity assertions give the required isomorphisms and
surjection after passage to the direct limit.

For completeness, the lift to the specified connected abelian cover
is also a map, not a choice of an abstract cover isomorphism.  In
the edge model of a based connected simplicial set $T$, let
$L_T=H_1(T;\mathbb Z)$.  On a simplex code $(\ell,\tau)$ the map
induced by a based simplicial map $f:T\to T'$ is
\[
           (\ell,\tau)\longmapsto(L_f\ell,f\tau).
\tag{SA4}
\]
It commutes with the first face because
$L_f[\tau|[0,1]]=[f\tau|[0,1]]$; it plainly commutes with every
other face and degeneracy.  For a telescope, the fixed tree paths
give these same based edge labels.  Since $C_a$ and $D_a$ identify
fundamental groups and their abelianization kernels, the lifted
maps of connected covers are three-connected.  Covering projection
identifies all homotopy groups in degrees at least two; on degree
one the lifted map is the restriction to the identified kernels.
The lifted maps induce isomorphisms on integral second homology.
For example, replace the lifted map by a relative CW model.  Its
three-connectivity permits relative cells only in dimensions at
least four, so the relative cellular chain complex has no terms
in degrees at most three.  This argument does not require the
abelian covers to be simply connected.

The derived presentation of $E$ is the cokernel of
$H_2(D^{\mathrm{ab}})\to H_2(C^{\mathrm{ab}})$.  The two vertical
homology maps just proved to be isomorphisms form a commutative
square with the monomial maps, and hence induce an isomorphism of
these cokernels.  In the ordinary finite model of
Corollary~\ref{cor-concordance-cycle-presentation}, extension of
scalars applies to every finite cell, cylinder and hammock arrow.
It also applies to the enriched comparison and to its functorial
mapping-path span.  Formula (SA4) then gives the map on every
finite chain.  The two explicit homology translations in that
corollary commute with these maps, so the cokernel homomorphism
is precisely $E(a)$ on the printed finite presentation.

A homotopy equivalence is three-connected.  The relative cells of
$(K,K^{(3)})$ have dimension at least four, so its inclusion is
three-connected.  These observations prove the last two claims.
\end{proof}

\begin{lemma}\label{lem-concordance-smoothable-handle-core}
Let $M$ be a compact connected PL manifold of dimension $n\ge6$.
There is a compact connected smoothable codimension-zero PL
submanifold $j:N\hookrightarrow\operatorname{int}M$ with a finite
CW homotopy model of dimension at most three, such that
\[
             \pi_i(M,N)=0\quad(i\le3),\qquad
             \pi_i(\partial N)\xrightarrow{\cong}\pi_i(N)
                       \quad(i=0,1).
\]
The assertion imposes no smoothing on $M$ or prescribed smoothing
on $\partial N$.
\end{lemma}
\sourcecredit{\citet[Proposition~6.9 and the following discussion,
pp.~82--83]{CMRourkeSanderson1972}; \citet{KirbySiebenmann1977}.}

\begin{proof}
Use the finite absolute PL handle decomposition obtained from a
finite combinatorial triangulation, with the handles in increasing
index order.  A simplex of dimension $k$ supplies a handle of
index $k$; the union through index three has a finite core with
cells only in dimensions zero through three
\cite[Proposition~6.9 and the following discussion,
pp.~82--83]{CMRourkeSanderson1972}.
Let $N_0$ be a collared stage after these handles.

When $\partial M\ne\varnothing$, choose a PL inward collar
$c:\partial M\times[0,2]\to M$ and $0<\varepsilon<1$.
On this collar define
\[
 e(c(x,t))=c\bigl(x,\varepsilon+(1-\varepsilon/2)t\bigr),
 \qquad 0\le t\le2,
\tag{SA5}
\]
and put $e=\operatorname{id}$ outside it.  The two formulas agree
at $t=2$.  The increasing affine function in (SA5) shows that
$e$ is a PL embedding with compact image inside $\operatorname{int}M$.
Replacing $\varepsilon$ by $u\varepsilon$, $0\le u\le1$, supplies
a homotopy of embeddings from the identity to $e$ as maps to $M$.
Set $N=e(N_0)$.  When $M$ is closed set $N=N_0$.  In either case
the pair is obtained, up to the displayed homotopy equivalence of
pairs, by attaching handles of index at least four to $N$.
Consequently $\pi_i(M,N)=0$ for $i\le3$.  Such attachments do not
join components; since $M$ is connected, $N$ is connected.

Turn the handles of $N$ upside down, now relative to its entire
boundary.  Their indices are at least $n-3\ge3$, by the duality
construction in the same source, p.~82.  Attaching these handles
changes neither the number of components nor the fundamental
group.  This proves both asserted isomorphisms from $\partial N$.

To obtain a compatible smoothing, start with the standard
smoothings on the zero-handles and extend them handle by handle.
The local product-structure and concordance-isotopy theorems
reduce extension over an index-$k$ PL handle to the class of the
smoothing on its attaching $(k-1)$-sphere.  This is the classical
handle-by-handle argument of Hirsch, explicitly recalled by
Kirby--Siebenmann, Essay~IV, Appendix~B, p.~211
\cite{KirbySiebenmann1977}.  Here $k\le3$, and the groups of
smoothings of these zero-, one- and two-spheres vanish.  Thus the
extension exists at each of the finitely many stages.  Retain
collars during the construction and round the smooth corners;
the result is a smoothing of the compact handlebody including
its boundary.  Transport this smoothing by $e$ when (SA5) was
used.  This construction proves smoothability of the particular
interior core, without requiring an extension to the other
handles of $M$.
\end{proof}

\begin{proposition}\label{prop-concordance-stable-extension-square}
For every codimension-zero PL embedding
$j:N\hookrightarrow\operatorname{int}M$ of compact PL manifolds,
extension by the identity defines a simplicial group homomorphism
$\operatorname{ext}_j:P_{\mathrm{PL}}(N)\to P_{\mathrm{PL}}(M)$.
For connected $N,M$, let $s_X:\pi_0P_{\mathrm{PL}}(X)\to E(X)$
be positive stabilization followed by the natural stable
comparison.  Then
\[
\begin{array}{ccc}
\pi_0P_{\mathrm{PL}}(N)&\xrightarrow{\ (\operatorname{ext}_j)_*\ }&
                 \pi_0P_{\mathrm{PL}}(M)\\[2pt]
{\scriptstyle s_N}\downarrow&&\downarrow{\scriptstyle s_M}\\[2pt]
E(N)&\xrightarrow{\ E(j)\ }&E(M)
\end{array}
\tag{SA6}
\]
commutes.  This statement has no dimension or smoothability
restriction.  For disconnected manifolds the same square uses
the corresponding finite products and the maps of components
induced by $j$.
\end{proposition}
\sourcecredit{\citet{C3WaldhausenJahrenRognes2013}.}

\begin{proof}
We first identify $N$ with $j(N)$ using $j$; explicitly the
concordance on this image is
$(j\times\operatorname{id}_I)h(j\times\operatorname{id}_I)^{-1}$.
For a parameter simplex, the full formula is
\[
 \operatorname{ext}_j(h)(p,x,t)=
 \begin{cases}
 (p,(j\times\operatorname{id}_I)h_p
                     (j\times\operatorname{id}_I)^{-1}(x,t)),
                                      &x\in j(N),\\
 (p,x,t),&x\in M\setminus\operatorname{int}j(N).
 \end{cases}
\tag{SA7}
\]
On the common boundary the two formulas agree pointwise.  Finite
common subdivisions give a jointly PL map on the whole product.
The same piecewise formula with $h^{-1}$ proves that its inverse
is jointly PL.  It fixes the bottom and the side, and it preserves
the parameter.  Restriction or repetition of a parameter face,
composition and inversion all commute with (SA7).  This proves
the asserted simplicial homomorphism.

The natural geometric map used by the stable comparison is
explicitly available in the collared $h$-cobordism model.  A
collared cobordism $(W,c)$ on $N$ is sent to
\[
                  M\times I\ \cup_{N\times I}\ W,
\tag{SA8}
\]
where $N\times I\to W$ is the specified collar and the other
map is $j\times\operatorname{id}_I$.  This is precisely
Waldhausen--Jahren--Rognes, Definition~1.1.3(b), pp.~8--9
\cite{C3WaldhausenJahrenRognes2013}.  On automorphisms of the product cobordism (SA8)
is (SA7).  Their Remark~1.1.11 and formula~(1.1.12), p.~12,
identify the product component with $BP_{\mathrm{PL}}(N)$.
The stated convention there fixes the complement of the top in
the whole boundary pointwise, so it fixes exactly our bottom
and side.  Under this identification the induced homomorphism
on fundamental groups is $(\operatorname{ext}_j)_*$, with the
composition group law.

Stabilization of a collared cobordism is product with an interval,
and (SA8) commutes with that product.  At the concordance level
choose collared representatives and the same positive bending
of the two interval coordinates.  Formula (SA7) then makes
the two stabilized representatives equal on $j(N)$ and equal
to the identity off $j(N)$.  This also works for parameter
families.  Passing to stabilization therefore preserves this
specific extension map.

The stable parametrized $h$-cobordism equivalence is natural for
(SA8), by the same source, Theorems~0.1 and~1.1.8.  It gives
the commuting square first with lower row
\[
 \pi_2\operatorname{Wh}^{\mathrm{PL}}(N)
       \xrightarrow{\ \pi_2\operatorname{Wh}^{\mathrm{PL}}(j)\ }
 \pi_2\operatorname{Wh}^{\mathrm{PL}}(M).
\tag{SA9}
\]
In retractive spaces the map is pushout along $j$; in free
spherical-group-ring modules it is (SA2), now for the loop map
of $j$.  These agree under the natural comparison used in
Corollary~\ref{cor-concordance-cycle-presentation}.  In particular,
they commute with the monomial inclusion (SA3), the rank maps,
and the cover lift (SA4).

One can also check explicitly the passage through the smooth
Whitehead group in that comparison.  The factorization of the
unit through assembly gives the natural cofiber sequence
\[
 \operatorname{Wh}^{\mathrm{Diff}}(*)\wedge X_+
       \longrightarrow\operatorname{Wh}^{\mathrm{Diff}}(X)
       \longrightarrow\operatorname{Wh}^{\mathrm{PL}}(X),
\tag{SA10}
\]
using the exact cofibers of Definitions~1.3.2 and~1.3.4,
pp.~17--18 of \cite{C3WaldhausenJahrenRognes2013}.  As established in the proof of
Theorem~\ref{thm-concordance-stabilization}, the first term
vanishes in degrees at most two for finite $X$.  The resulting
isomorphism on degree two and its inverse are natural for $j$.
Combining that inverse with the stated finite homology
translations identifies (SA9) with $E(j)$, including the
case of nonsmoothable $M$.  This proves (SA6).

Finally, the bottom fixation makes every component of $N\times I$
invariant under a concordance.  Thus its group is the product
of the groups for the components of $N$.  Distinct component
images under $j$ have disjoint support; their extensions commute,
and their product is (SA7).  Pushout (SA8) and the finite direct
sum of retractive objects give these same product maps.  This
proves the disconnected assertion.
\end{proof}

\subsection{A neighborhood of the chosen three-skeleton}

\begin{proposition}\label{prop-concordance-chosen-skeleton-neighborhood}
Let $M$ be a compact connected PL $n$-manifold, $n\geq7$, and let $K$
triangulate $M$.  There is a smoothable compact PL submanifold
$N\subset\operatorname{int}M$ of dimension $n$, homotopy equivalent to
$K^{(3)}$, such that extension by the identity induces an isomorphism
\[
 \pi_0P_{\mathrm{PL}}(N)\xrightarrow{\ \cong\ }
 \pi_0P_{\mathrm{PL}}(M).
\]
Consequently, if $n\geq9$, this group is the countable group
$E(K^{(3)})$ of Corollary~\ref{cor-concordance-cycle-presentation}.
\end{proposition}
\sourcecredit{\citet[Proposition~3.10 and Theorem~3.11,
pp.~34--35]{CMRourkeSanderson1972}; \citet[Essay~I, p.~39; Essay~IV, Appendix~B, p.~211]{KirbySiebenmann1977}; \citet[Theorem~3.1$'$]{BurgheleaLashofRothenberg1975}; \citet[Theorem~3.3, p.~17]{GN}.}

\begin{proof}
First move the chosen skeleton away from the boundary.  In a PL collar
$\partial M\times[0,2]$, replace the collar coordinate $t$ by
$\varepsilon+(1-\varepsilon/2)t$, with $0<\varepsilon<1$; outside the
collar use the identity.  This gives an embedding $e:M\to\operatorname{int}M$
homotopic to the identity as a map to $M$.  If $M$ is closed, take
$e=\operatorname{id}$.  Put $L=e(|K^{(3)}|)$ and choose a small closed
PL regular neighborhood $N$ of $L$.  The regular-neighborhood results of
Rourke and Sanderson give a compact manifold with boundary, lying in
$\operatorname{int}M$ \cite[Proposition~3.10 and Theorem~3.11,
pp.~34--35]{CMRourkeSanderson1972}.

We spell out the two relevant deformation retractions.  After a suitable
derived subdivision, make $L$ a full subcomplex and let $\lambda$ be the
sum of the barycentric coordinates belonging to vertices of $L$.
One can take $N=\{\lambda\geq1/2\}$, with
$L=\{\lambda=1\}$ and $\partial N=\{\lambda=1/2\}$.
Increasing $\lambda$ to $1$ along the corresponding simplex segments
retracts $N$ onto $L$.  On $N\setminus L$, decreasing $\lambda$ to $1/2$
retracts onto $\partial N$.  These formulas agree on common simplicial
faces.  Attaching the simplices of $K$ of dimension at least four shows
that $L\to M$, and hence $N\to M$, is three-connected:
\[
                  \pi_i(M,N)=0\qquad (i\leq3).
\]

The map $\partial N\to N$ induces isomorphisms on $\pi_0$ and $\pi_1$.
Indeed, general position moves paths and loops off $L$, since
$1+3<n$.  The retraction of $N\setminus L$ then puts them in the
boundary.  For injectivity on $\pi_1$, represent a boundary loop by a PL
embedded circle and use a collar on $\partial N$ to fix the boundary of
a null-homotopy.  Relative general position moves the interior of its
two-dimensional disk off $L$, because $2+3<n$; retracting then gives a
null-homotopy in $\partial N$.  The required relative statements are
Rourke--Sanderson's Theorems~5.3 and~5.4, with their proofs on
pp.~61--62 \cite{CMRourkeSanderson1972}.

The usual simplex-thickening handle construction gives $N$ handles only
in indices zero through three; see
\cite[Proposition~6.9 and proof, pp.~82--83]{CMRourkeSanderson1972}.
The classical PL--DIFF handle-extension argument identifies the
obstruction at a $j$-handle with a smooth twisted $(j-1)$-sphere.
These low-dimensional obstruction groups vanish, so $N$ admits a
compatible smoothing
\cite[Essay~I, p.~39; Essay~IV, Appendix~B, p.~211]{KirbySiebenmann1977}.

Concretely the extension sends $h:N\times I\to N\times I$ to
$\widetilde h:M\times I\to M\times I$ defined as $h$ on
$N\times I$ and the identity on $(M\setminus\operatorname{int}N)\times I$.
The two formulas agree on $\partial N\times I$, since that side is fixed.
The same gluing defines the inverse from $h^{-1}$ and works on every
joint parameter family.  This gives the homomorphism in the statement,
not just an abstract identification of two groups.

We now use the concordance form of the
Burghelea--Lashof--Rothenberg localization theorem
\cite[Theorem~3.1$'$]{BurgheleaLashofRothenberg1975}; its precise PL
statement is also recorded in
\cite[Theorem~3.3, p.~17]{GN}.
For $W^n\subset\operatorname{int}V^n$, assume that
$\partial W\to W$ is an isomorphism on $\pi_0,\pi_1$,
$\pi_i(V,W)=0$ for $i\leq r$, and $W$ is $k$-connected, where
$0\leq k\leq r\leq n-4$.  The extension map of PL concordance spaces
has vanishing relative homotopy groups through degree
\[
                  \min(2r-3,r+k-2,r+2).
\]
For our $N\subset M$, take $r=3$ and $k=0$.  The bound is one,
and $3\leq n-4$ is exactly the dimension condition used here.
Thus the extension map induces a bijection on components.  It preserves
composition, so this bijection is a group isomorphism.
If $n\geq9$, apply
Corollary~\ref{cor-concordance-cycle-presentation} to the smoothable
$N$.  The retraction $N\to L$ and the inverse of
$e:|K^{(3)}|\to L$ give its chosen homotopy equivalence with
$K^{(3)}$.  The induced map $E(N)\to E(K^{(3)})$, composed with
the inverse of the displayed extension isomorphism and the stable
comparison for $N$, is the asserted identification.
\end{proof}

\subsection{Standard spheres and simply connected three-manifolds}

The standard-sphere calculation is a consequence of the classical
unstable PL bundle comparison.  It concerns the jointly PL concordance
group, with the bottom fixed and the top free.

\begin{theorem}\label{thm-concordance-standard-sphere-components}
For every standard PL sphere of dimension $n\geq2$,
\[
                    \pi_0P_{\mathrm{PL}}(S^n)=0.
\]
The same holds for its stipulated definable models over every real
closed field.  In particular, this includes the standard three- and
four-spheres.
\end{theorem}
\sourcecredit{\citet[Section~6, equation~(1), p.~43]{BurgheleaLashof1974II}; \citet[Theorem~1 and definitions, pp.~243--244]{KuiperLashof1966II}; \citet[Annex~C, calculation following Theorem~5.4, p.~318]{KirbySiebenmann1977}.}

\begin{proof}
Put $X_j=\mathrm{PL}_j/\mathrm O_j$, where $\mathrm{PL}_j$ is the
simplicial group of germs at the origin.  These are the unstable
spaces.  The sphere calculation of Burghelea and Lashof gives
\begin{equation}\label{eq-concordance-sphere-fibre}
 P_{\mathrm{PL}}(S^n)\simeq
 E(X_{n+1},X_n)
 =\operatorname{hofib}_{*}(X_n\longrightarrow X_{n+1});
\end{equation}
see \cite[Section~6, equation~(1), p.~43]{BurgheleaLashof1974II}.
Here a point of $E(X_{n+1},X_n)$ consists of $x\in X_n$ and a path
in $X_{n+1}$ from its basepoint to the image of $x$.

For clarity, this comparison uses the PL bundle fibration
\[
 \mathrm{PL}_n\longrightarrow\mathrm{PL}_{n+1}
       \longrightarrow S^n\times BP_{\mathrm{PL}}(S^n)
\]
and its comparison with the orthogonal sphere fibration; see
\cite[Proposition~5.3 and the preceding paragraph, p.~38]
{BurgheleaLashof1974II}.  The underlying exact sequence in
\cite[Theorem~1 and definitions, pp.~243--244]{KuiperLashof1966II}
has no high-dimensional stability hypothesis.  Its parameter simplices
are PL bundle isomorphisms on the entire parameter product, and its
sphere concordances fix the bottom pointwise while leaving the top
free.  On compact products these are precisely the finite, jointly PL
families used here.

The low-degree stabilization formula is
\[
 \pi_i(X_j)\xrightarrow{\ \cong\ }
       \pi_i(\mathrm{PL}/\mathrm O)\qquad(i<j),
\]
as recorded in \cite[Section~5, formula~(3), p.~37]
{BurgheleaLashof1974II}.  The stable space is connected and its
homotopy groups vanish through degree six
\cite[Annex~C, calculation following Theorem~5.4, p.~318]
{KirbySiebenmann1977}.  Consequently, for every $n\geq2$,
\[
                 \pi_0X_n=0,
                 \qquad \pi_1X_{n+1}=0.
\]
The component part of the homotopy-fiber sequence is
\[
 \pi_1X_{n+1}\longrightarrow
 \pi_0P_{\mathrm{PL}}(S^n)\longrightarrow\pi_0X_n.
\]
Exactness, including the fundamental-group action on fiber
components, now makes the middle pointed set a singleton.  This
proves that the component group is trivial; compatibility of
\eqref{eq-concordance-sphere-fibre} with a chosen multiplication is
unnecessary for this conclusion.

Finally, Theorems~\ref{thm-concordance-pl-all-homotopy-coefficients} and~\ref{thm-concordance-component-comparison} transfer the
finite PL calculation and its fixed-bottom condition to the
stipulated definable models over every real closed field.
\end{proof}

The low-degree formula used here is separate from the stronger
high-dimensional range of Burghelea--Lashof Theorem~5.1.
The smooth-to-PL component comparison is not needed in base
dimensions three and four.  The theorem asserts nothing about
general closed manifolds in those dimensions.

\begin{corollary}\label{cor-concordance-simply-connected-three}
Let $M$ be a closed connected simply connected PL three-manifold.
Then $\pi_0P_{\mathrm{PL}}(M)=0$.  The corresponding component group
also vanishes for every closed definably simply connected definable
three-manifold, with its stipulated PL model, over every real closed
field and in every fixed o-minimal expansion.
\end{corollary}
\sourcecredit{\citet[Essay~I, p.~39]{KirbySiebenmann1977}; \citet[Section~1.4, p.~3]{Perelman2003Extinction}; \citet[Approximation Theorem, p.~34; proof in Section~9,
pp.~75--79]{Shalen1984}; \citet[arXiv version~1, Corollary~4.3, p.~10]{BaroOtero2008v1}.}

\begin{proof}
A PL three-manifold has a compatible smoothing
\cite[Essay~I, p.~39]{KirbySiebenmann1977}.  The resulting smooth
manifold is orientable because it is simply connected.  Perelman's
elliptization conclusion identifies a closed three-manifold with
finite fundamental group as a spherical space form
\cite[Section~1.4, p.~3]{Perelman2003Extinction}.  Here the covering
group is trivial, so there is a homeomorphism $h:M\to S^3$.

To compare the given PL structures, apply Shalen's approximation
theorem \cite[Approximation Theorem, p.~34; proof in Section~9,
pp.~75--79]{Shalen1984}.  Since both boundaries are empty, it gives a
PL embedding $q:M\to S^3$ with no additional boundary condition.
Its image is open by invariance of domain and closed by compactness.
The sphere is connected, so $q$ is onto and is a PL homeomorphism.
Conjugation by $q\times\mathrm{id}_I$, also on every total parameter
product, identifies the two jointly PL concordance simplicial groups.
Theorem~\ref{thm-concordance-standard-sphere-components} therefore applies.

For the definable assertion, realize the finite abstract PL model
with rational vertices and choose one vertex as basepoint.  This is
a pointed semialgebraic set defined without parameters.
Baro--Otero's comparison identifies the o-minimal fundamental group
over the given field with the classical fundamental group of the
real realization
\cite[arXiv version~1, Corollary~4.3, p.~10]{BaroOtero2008v1}.
Thus that real PL three-manifold is simply connected.  Apply the
real calculation, then the relative component and field comparisons
of Theorems~\ref{thm-concordance-component-comparison} and~\ref{thm-concordance-pl-all-homotopy-coefficients}.  They preserve the
fixed-bottom convention and composition.
\end{proof}

\begin{theorem}[The projective plane]\label{thm-concordance-projective-plane-components}
For the standard PL projective plane,
\[
                  \pi_0P_{\mathrm{PL}}(\mathbb{RP}^2)=0.
\]
The same holds for its stipulated definable models over every real
closed field.
\end{theorem}
\sourcecredit{\citet[Theorem~6.4(a), p.~101]{Epstein1966}; \citet[Section~4.1 and Lemma~4.1.1, p.~110]{KalliongisMcCullough1992}; \citet[Chapter~I, Section~1, pp.~7--9]{Laudenbach1974}.}

\begin{proof}
Put $B=\mathbb{RP}^2$ and let $h\in P_{\mathrm{PL}}(B)$.
Its upper restriction $\phi$ is homotopic to the identity, through
$(x,t)\mapsto\operatorname{pr}_B h(x,t)$.
Epstein's surface theorem
\cite[Theorem~6.4(a), p.~101]{Epstein1966}
provides a jointly PL isotopy $a_u$ from the identity to $\phi$.
The total inverse isotopy is PL.  With
$r(s,t)=\max(0,s+t-1)$, define
\[
                     F_s(x,t)=(a_{r(s,t)}^{-1}(x),t).
\]
This is a jointly PL family, with inverse obtained by replacing
$a^{-1}$ by $a$.  It starts at the identity and fixes the bottom.
At $s=1$ it has upper restriction $\phi^{-1}$, so
$h'=F_1h$ fixes both ends.

Kalliongis--McCullough prove that the relative homeotopy classes of
$B\times I$, with both ends fixed, are generated by rotation loops
\cite[Section~4.1 and Lemma~4.1.1, p.~110]{KalliongisMcCullough1992}.
Thus $h'$ is TOP isotopic relative to both ends to a map
\[
                  R(x,t)=(\rho(t)x,t),
\]
where $\rho:I\to SO(3)$ is a based loop acting on projective lines.
The generating conclusion suffices here.  Once the upper end is
free, the formula
\[
                  R_s(x,t)=(\rho((1-s)t)x,t)
\]
contracts $R$ through bottom-fixed TOP homeomorphisms.
This formula is used in TOP.

The three-dimensional PL--TOP comparison
\cite[Chapter~I, Section~1, pp.~7--9]{Laudenbach1974}
therefore gives a jointly PL isotopy $H_s$ from $h'$ to the identity.
It preserves each boundary component.  If $b_s$ is its restriction
to the bottom, then
\[
                  \widehat H_s=(b_s^{-1}\times\operatorname{id}_I)H_s
\]
is jointly PL and fixes that bottom pointwise.  To verify the
parameter assertion, invert the total PL boundary homeomorphism,
take its product with the remaining interval, and compose with
the total $H$-map.  Both endpoints have bottom restriction equal
to the identity, so they remain $h'$ and the identity.
Concatenating this path with $F_sh$, using a piecewise affine
reparameterization, proves the PL statement.
Theorems~\ref{thm-concordance-component-comparison} and~\ref{thm-concordance-pl-all-homotopy-coefficients} transfer the same
fixed-bottom component calculation to the stipulated definable
models over every real closed field.
\end{proof}

\subsection{Vanishing components for balls and specified surfaces}

\begin{theorem}\label{thm-concordance-low-components}
With the bottom and side boundary fixed and the upper face free,
\[
                         \pi_0P_{\mathrm{PL}}(B)=0
\]
in each of the following cases: a compact manifold of dimension zero
or one; a PL ball of any dimension; a compact connected orientable surface other
than $S^2$; or a closed connected nonorientable surface other than
$\mathbb{RP}^2$.  The assertion also holds for finite disjoint unions
of these manifolds and for their stipulated definable models over every
real closed field.
The two exceptional closed surfaces are treated immediately below.
The listed nonorientable clause concerns closed surfaces.
\end{theorem}
\sourcecredit{\citet[Theorem~5.2, pp.~95--96]{Epstein1966}; \citet[pp.~56 and~65]{Waldhausen1968}; \citet[Chapter~II, Definitions~1.2--1.5, pp.~15--17]{Laudenbach1974}.}

\begin{proof}
We will combine PL isotopies by means of the piecewise linear function
\[
              r(s,t)=\max(0,s+t-1)\qquad(s,t\in I).
\]
It vanishes on the bottom and left edges, and restricts to $t$ and $s$
on the right and top edges.  Composition with this function keeps total
parameter maps PL; the product $st$ would not have that property.

\emph{Balls.}
Let $h\in P_{\mathrm{PL}}(D^m)$, and denote its upper-face restriction
by $a$.  This homeomorphism fixes $\partial D^m$.  There is a jointly
PL Alexander isotopy $a_u$ from the identity to $a^{-1}$ relative to
that boundary \cite[Theorem~5.2, pp.~95--96]{Epstein1966}.
One can see joint PL regularity directly on $D^m=[-1,1]^m$:
\[
 a_u(x)=
 \begin{cases}
  u\,a^{-1}(x/u),&\lVert x\rVert_\infty\leq u,\quad u>0,\\
  x,&\lVert x\rVert_\infty\geq u,
 \end{cases}
 \qquad a_0(x)=x.
\]
On a cell where $a^{-1}(y)=Ay+b$, the first expression is $Ax+ub$.
Its domain is the cone over that cell at height one.  These finitely
many cones and the outer region give a finite PL map; the formulas
match because $a$ fixes the boundary.  The analogous construction with
$a$ gives the inverse family.

The family
\[
              A_s(x,t)=(a_{r(s,t)}(x),t)
\]
starts at the identity and consists of concordances.  Its endpoint
makes $A_1h$ fix the whole boundary of the PL ball $D^m\times I$.
A second Alexander isotopy, now relative to that whole boundary,
connects $A_1h$ to the identity.  Concatenation proves the assertion for
balls, including dimension zero.

\emph{The circle.}
The only remaining connected one-manifold is $S^1$.  A concordance
of the annulus $S^1\times I$ has an orientation-preserving upper
restriction.  This circle homeomorphism admits a jointly PL isotopy
to the identity.  For an explicit construction, lift it to an
increasing PL map $a:\mathbb R\to\mathbb R$ with
$a(x+1)=a(x)+1$.  Subdivide one period at its breakpoints, triangulate
each resulting rectangle in the parameter strip, and extend the
bottom identity and the top map affinely on those triangles.  On each
horizontal piece, the slope is either $1$ or the positive slope of
$a$ on the corresponding interval.  Each horizontal slice is therefore
increasing, and periodicity makes the construction descend to the
circle.  Using $r(s,t)$ as above adjusts the upper restriction without
moving the bottom.

We may consequently assume that a given annulus concordance $h$ fixes
both boundary circles.  Let $\alpha=\{0\}\times I$.  Its image has an
integer winding $k$ relative to the endpoints, measured in
$\mathbb R\times I$.  The homeomorphism
\[
                   T_{-k}([x],t)=([x-kt],t)
\]
removes that winding and itself lies in the identity component of the
concordance group, by
\[
                   T_{-k,s}([x],t)=([x-kr(s,t)],t).
\]
The upper circle is allowed to move during this isotopy.  The adjusted
arc is homotopic to $\alpha$ relative to its endpoints, so Epstein's
relative arc theorem supplies a PL ambient isotopy fixed on both
boundary circles carrying it to $\alpha$
\cite[Theorem~3.1 and proof, pp.~89--90]{Epstein1966}.
Correcting the arc image does not yet fix its parameterization.
In a rectangular neighborhood $(t,z)\in I\times[-1,1]$ of the arc,
let $\lambda$ be the remaining interval homeomorphism and choose
a jointly PL interval isotopy $c_s$ from the identity to
$\lambda^{-1}$, fixed at both endpoints. The family
\[
 \Phi_s(t,z)=\bigl(c_{\max(0,s-|z|)}(t),z\bigr)
\]
is jointly PL, fixes the rectangle boundary, and extends by the
identity outside the rectangle. Its inverse uses the inverse
interval family. At its endpoint it corrects the central arc
pointwise; this is the regular-neighborhood step in the argument
on p.~91 of the same source.

The annular map is orientation preserving, so after this correction
it preserves the two sides of the arc. Cutting along the arc gives
a disk homeomorphism fixed on each copy of the cut arc and on the
remaining boundary. Its relative Alexander isotopy descends when
the two cut edges are glued. Thus a winding number does not survive
when the upper face is free.

\emph{Orientable surfaces.}
Let $F$ be compact, connected, orientable, and different from $S^2$.
Waldhausen works in the PL category and imposes exactly these surface
hypotheses in his product-line-bundle section
\cite[pp.~56 and~65]{Waldhausen1968}.
His Lemma~3.5, including its proof on p.~69, changes a
bottom-and-side-fixed homeomorphism of $F\times I$ by an isotopy
constant on the full boundary into a level-preserving map
\[
                         (x,t)\longmapsto(h_t(x),t).
\]
Here $h_0=\operatorname{id}$ and every $h_t$ fixes $\partial F$.
The jointly PL family
\[
                         (x,t,s)\longmapsto(h_{r(s,t)}(x),t,s)
\]
joins the identity to this level-preserving concordance.  Its inverse
uses the inverse level-preserving family.  This proves the orientable
surface clause.

\emph{Closed nonorientable surfaces.}
Now let $F$ be closed, nonorientable, and different from
$\mathbb{RP}^2$, and put $V=F\times I$.
We verify the hypotheses of the nonorientable three-manifold theorem.
The universal cover of $F$ is the plane and $\pi_1F$ is torsion free
\cite[Corollary~1.8, pp.~85--86; Lemma~4.3, p.~92]{Epstein1966}.
Thus the universal cover of $V$ is $\mathbb R^2\times I$.
A PL sphere in the interior lifts to a sphere bounding a PL ball in
this slab.  Distinct translates of its lifted sphere are disjoint,
so their bounded balls are either disjoint or nested.  Proper
discontinuity and infinite order of a nonidentity deck transformation
exclude nesting: after possibly taking its inverse, its iterates would
put an infinite orbit in one compact ball.  The ball therefore projects
injectively to $V$.  This proves irreducibility.

A two-sided embedded $\mathbb{RP}^2$ in $V$ would lift to the
orientable slab, since its fundamental group maps trivially to the
torsion-free group $\pi_1V$.  A two-sided surface in an orientable
three-manifold is orientable, a contradiction.
The middle surface $F\times\{1/2\}$ is two-sided and
$\pi_1$-injective.  It cannot bound a contractible submanifold because
its nontrivial fundamental group injects into that of $V$.
Consequently $V$ is $\mathbb{RP}^2$-irreducible and sufficiently large
in the precise sense of
\cite[Chapter~II, Definitions~1.2--1.5, pp.~15--17]{Laudenbach1974}.

Write a concordance as $h(x,t)=(u(x,t),v(x,t))$.  It is properly
homotopic to the identity in the boundary-pair sense: first change the
second coordinate by
\[
             (x,t)\longmapsto
             \bigl(u(x,t),(1-s)v(x,t)+st\bigr),
\]
and then change the first coordinate by
\[
             (x,t)\longmapsto\bigl(u(x,(1-s)t),t\bigr).
\]
Throughout these homotopies each boundary component maps to itself and
interior points map to the interior.  These are homotopies of maps;
there is no claim that their intermediate maps are homeomorphisms.

Laudenbach's Theorem~II.6.1 and proof, pp.~46--47, turn this proper
homotopy class into an isotopy class.  To use its smooth formulation
for the given PL endpoints, use the category comparisons in
Chapter~I, Section~1, pp.~7--9: a PL homeomorphism is TOP isotopic to
a smooth one, and the map from PL to TOP isotopy classes is
injective.  Composing the TOP isotopies and then applying this
injectivity gives a jointly PL isotopy $H_s$ from $h$ to the identity.
This argument does not require an auxiliary smooth map to be PL in a
fixed triangulation.

Finally enforce the fixed bottom.  Each $H_s$ preserves the two boundary
components individually.  Write $b_s$ for its restriction to the
bottom, identified with $F$, and replace it by
\[
                   \widehat H_s=(b_s^{-1}\times\operatorname{id}_I)H_s.
\]
The inverse of the total PL boundary family is PL, so this remains a
jointly PL isotopy.  It fixes the bottom, and its endpoints remain $h$
and the identity because $b_0=b_1=\operatorname{id}$.

The fixed bottom also prevents permutations of connected components.
Finite disjoint unions therefore give products.  For transport to the definable category, put
$X=B\times I$, $A=(B\times\{0\})\cup(\partial B\times I)$,
and $T=B\times\{1\}$.  The source-to-target map is the inclusion
of the PL homeomorphisms of $(X,A,T)$ into the definable ones, fixing
$A$ pointwise and preserving $T$.  The proof of
Theorem~\ref{thm-concordance-component-comparison}, steps~1--2,
applies to this precise finite marked pair: its relative corrections
(CC3)--(CC6) use only compactness, a finite triangulation and the fixed
subpolyhedron $A$.  They preserve $A$ even where the side and bottom
meet.  They give surjectivity by straightening a definable
homeomorphism relative to $A$, and injectivity by straightening a
parameter-preserving isotopy relative to $A\times I$ and its two
ends.  The coefficient maps extend the same finite marked graph.
Hence that inclusion and coefficient extension induce component
isomorphisms for this boundary convention as well.  Applying them to
the real PL calculation proves the stated all-field assertions.
\end{proof}

\begin{corollary}\label{cor-concordance-all-closed-surfaces}
For every closed PL surface, the bottom-fixed, top-free concordance
component group is zero. This includes disconnected surfaces and
their stipulated definable models over every real closed field.
\end{corollary}
\sourcecredit{The setting is that of Theorems~\ref{thm-concordance-low-components}, \ref{thm-concordance-projective-plane-components} and~\ref{thm-concordance-standard-sphere-components}.}

\begin{proof}
Every connected closed surface is orientable or nonorientable.
The preceding theorem covers all such surfaces except $S^2$ and
$\mathbb{RP}^2$. Theorems~\ref{thm-concordance-standard-sphere-components}
and~\ref{thm-concordance-projective-plane-components} give those two cases.
The fixed bottom makes a finite disjoint union a product on both
groups and component relations.
\end{proof}

\subsection{Closed simply connected five-manifolds}

\begin{theorem}[Cerf's theorem and the PL component comparison]
\label{thm-concordance-simply-connected-five}
Let $M$ be a closed connected PL five-manifold with $\pi_1M=0$.
Then
\[
                         \pi_0P_{\mathrm{PL}}(M)=0.
\]
The corresponding component group of every stipulated definable model
over a real closed field is also zero.  There is no restriction on
$\pi_2M$.
\end{theorem}
\sourcecredit{\citet[Essay~IV, Appendix~B, p.~211]{KirbySiebenmann1977}; \citet[Introduction, Definition~2 and Theorem~0, pp.~7--8]{CerfPI}; \citet[Appendix~I, Proposition~2.10 and proof, p.~120]{BurgheleaLashofRothenberg1975}; \citet[Theorem~6.1 and proof, pp.~41--43]{BurgheleaLashof1974II}.}

\begin{proof}
First choose a compatible smoothing of $M$.  The smoothing
obstruction for a PL handle of index $k$ lies in the twisted-sphere
group $\Gamma_{k-1}$
\cite[Essay~IV, Appendix~B, p.~211]{KirbySiebenmann1977}.
The low-dimensional compatible-smoothing results and
$\Gamma_4=0$ remove every such obstruction for $k\le5$
\cite[Essay~I, p.~39; Essay~IV, p.~200]{KirbySiebenmann1977}.
There is no prescribed boundary smoothing to extend, since $M$ is
closed.  Denote the resulting smooth manifold by $M^{\mathrm{sm}}$.
It is still simply connected.

Cerf's full pseudoisotopy theorem says that the group of
diffeomorphisms of $V\times I$ fixing $V\times\{0\}$ is connected
when $V$ is closed, smooth, simply connected, and
$\dim V\ge5$
\cite[Introduction, Definition~2 and Theorem~0, pp.~7--8]{CerfPI}.
The theorem concerns the whole pseudoisotopy group.
That group is locally path connected: in a product metric near
the boundary, a sufficiently small local-addition chart consists
of small smooth vector fields tangent to the boundary and zero
on the bottom.  Scaling such a field to zero stays in this chart.
Consequently
\[
                        \pi_0P_{\mathrm{Diff}}(M^{\mathrm{sm}})=0.
\]

Choose a compatible differentiable triangulation
$\tau:|L|\longrightarrow M^{\mathrm{sm}}\times I$, including the
bottom and the upper boundary as subcomplexes.  The common comparison
space $\operatorname{PD}_{\tau}$ consists of piecewise differentiable
homeomorphisms from $|L|$ to the smooth cylinder with the prescribed
bottom restriction $\tau$; the top is free.  The two actual maps are
\[
\begin{aligned}
 b:P_{\mathrm{Diff}}(M^{\mathrm{sm}})&\longrightarrow
        \operatorname{PD}_{\tau},&g&\longmapsto g\tau,\
 a:P_{\mathrm{PL}}(M)&\longrightarrow
        \operatorname{PD}_{\tau},&p&\longmapsto\tau p.
\end{aligned}
\]
The relative parameter-preserving approximation of
Burghelea--Lashof--Rothenberg
\cite[Appendix~I, Proposition~2.10 and proof, p.~120]
{BurgheleaLashofRothenberg1975} makes $a$ an isomorphism on
components.  The differentiable comparison in
\cite[Theorem~6.1 and proof, pp.~41--43]{BurgheleaLashof1974II}
makes $b$ an isomorphism on components in the present dimension;
the endpoint five is included by the bound $k\geq5$ in
Theorem~5.1(a), p.~37.  Thus the map on components used here is
exactly $a_*^{-1}b_*$.  Both maps use the same fixed-bottom and
free-top marking.  Since the source of $b_*$ has one component,
so does the target of $a_*^{-1}b_*$, which proves the PL assertion.

Finally, the relative component comparison and finite PL
coefficient transfer in
Theorems~\ref{thm-concordance-component-comparison} and~\ref{thm-concordance-pl-all-homotopy-coefficients} preserve the fixed
bottom and the group law.  They give the asserted result for
the stipulated definable models over every real closed field.
\end{proof}

\subsection{Effective countable concordance models}

Classical decision procedures over real closed fields and the Moore
description of simplicial-group homotopy give an effective version of
the finite-model comparisons.  The output is a complete countable
presentation; it need not solve the word problem.

\begin{theorem}\label{thm-concordance-effective-countable-models}
Given an ordered finite simplex list for a finite abstract complex $K$
whose realization is a closed PL manifold, one can construct countable
simplicial groups $G^{\mathrm{PL}}(K)$ and $G^{\mathrm{SA}}(K)$ with
the following properties.  Their simplices have finite integer codes;
validity, equality and degeneracy are decidable.  All group operations,
faces and degeneracies are computable by terminating algorithms, as
is a simplicial homomorphism
\[
                   G^{\mathrm{PL}}(K)\longrightarrow G^{\mathrm{SA}}(K).
\]
For every real closed field $R$ the groups, interpreted over the real
algebraic numbers, give weak equivalences
\[
 \begin{aligned}
 G^{\mathrm{PL}}(K)&\longrightarrow P_{\mathrm{PL},R}(|K|_R),\\
 G^{\mathrm{SA}}(K)&\longrightarrow P_{\mathrm{SA},R}(|K|_R).
 \end{aligned}
\]
In these concordance groups the total map preserves its entire
parameter simplex, fixes the bottom pointwise, and preserves the
free top setwise; the map and its inverse are jointly continuous.

Uniformly in $K$ and $r\geq0$, an algorithm enumerates a complete
countable group presentation of each of these homotopy groups.
For $r\geq1$ it can instead enumerate a countable integer relation
matrix for the resulting abelian group, based at the identity.
Translation gives the homotopy groups at other components.

For every o-minimal expansion of a real closed field $R$, the
presentation in degree zero of $G^{\mathrm{PL}}(K)$ also presents
$\pi_0P_{\mathrm{def},R}(|K|_R)$.  For the real realization of
$K$, when every component has dimension at least five, its
presentations in every degree also present
$\pi_rP_{\mathrm{TOP}}(|K|_{\mathbb R})$.

The empty complex gives the constant one-element simplicial group.
The manifold condition is a promise on the input; no recognition
algorithm for closed PL manifolds is asserted.  The presentations
need not be finite, and no terminating word problem, invariant-factor
calculation or complexity bound is claimed.
\end{theorem}
\sourcecredit{\citet[online revision of 26 June 2016, Theorem~2.62, p.~62;
Algorithm~14.16, pp.~586--587; Algorithm~14.21 and Theorem~14.22,
pp.~591--593]{BasuPollackRoy2016Online}; \citet[Theorem~17.1, pp.~67--68; both propositions numbered~17.3,
pp.~68--69; Proposition~17.4, p.~69]{May1967Simplicial}.}

\begin{proof}
Let $F=\mathbb Q^{\mathrm{rc}}$.  Realize the ordered vertices of $K$
as distinct standard basis vectors, and put
\[
 B=|K|_F,\qquad Z=B\times[0,1],\qquad
 A=B\times\{0\},\qquad T=B\times\{1\}.
\]
These are finite rational polyhedra.  A $q$-simplex will be described
by a graph in the variables $(z,z',t)$, with $z,z'\in Z$ and
$t\in\Delta^q_F$.  The repeated parameter is implicit: its total
map is $(z,t)\mapsto(z',t)$.

\medskip\noindent\textit{Effective scalar and formula operations.}
Represent an element of $F$ by a nonzero integer polynomial and a
rational open interval containing exactly one of its real roots,
with neither endpoint a root.  Such codes are enumerable and their
validity is decidable by Sturm's theorem.  A finite list of algebraic
constants can alternatively be replaced in any formula by variables
subject to their root and isolating-interval conditions.  These
conditions have unique solutions.  Decision and quantifier
elimination over the rational coefficients therefore decide equality,
order and all first-order tests with the encoded constants.
To compute a scalar sum, product or inverse of a nonzero scalar,
enumerate valid scalar codes and test the appropriate equality; a
code exists and the search terminates.  These are classical effective
procedures; the exact locators used here are
\cite[online revision of 26 June 2016, Theorem~2.62, p.~62;
Algorithm~14.16, pp.~586--587; Algorithm~14.21 and Theorem~14.22,
pp.~591--593]{BasuPollackRoy2016Online}.

We also use the elementary linear version of elimination.  Put a
Boolean combination of affine equalities and inequalities in
disjunctive normal form.  Equalities with a nonzero eliminated
coefficient allow substitution.  In the other cases the inequalities
give finitely many upper and lower bounds for that variable.  Existence
means that every lower bound is at most every upper bound, strictly
so whenever either bound was strict.  With no bound on one side
there is no additional condition.  This eliminates one existential
variable; negation handles universal quantifiers.  Repetition gives
a terminating linear decision and elimination procedure over $F$.

\medskip\noindent\textit{PL graphs and their validity.}
A raw PL code is a finite list of closed simplices in the graph
coordinates, with vertices in $F$ and with affine independence
checked.  It describes the union $\Gamma$ of these simplices.
Barycentric coordinates express membership by a linear formula.
Require the following five decidable properties:
\begin{enumerate}
\item $\Gamma\subset Z\times Z\times\Delta^q_F$;
\item for each $(z,t)\in Z\times\Delta^q_F$ there is exactly one
      $z'$ with $(z,z',t)\in\Gamma$;
\item for each $(z',t)\in Z\times\Delta^q_F$ there is exactly one
      $z$ with $(z,z',t)\in\Gamma$;
\item $(z,z,t)\in\Gamma$ for every $z\in A$ and $t\in\Delta^q_F$;
\item on $\Gamma$, $z\in T$ if and only if $z'\in T$.
\end{enumerate}
All these statements are linear first-order sentences.  Equality
of two coded graphs is a linear sentence as well.

The two graph projections of a valid code are PL homeomorphisms.
Indeed, each is injective on each graph simplex, hence on its affine
hull: a nonzero kernel direction there would give two distinct points
in the relative interior with the same image.  Its inverse on the
projected simplex is therefore affine.  The projected simplices are
closed, form a finite cover, and their inverses agree on intersections.
Finite closed pasting gives continuity of both total maps over $F$.
The finite polyhedral family has a compatible triangulation over $F$:
intersect the finitely many face hyperplanes, then triangulate the
resulting polyhedral cells compatibly, for instance by their face
barycenters.  Thus the map and its inverse are jointly PL.  This
argument uses no ordinary compactness assertion for the ordered field.
Conversely, every jointly PL concordance on the total product has a
finite graph triangulation of this kind, so the raw codes represent
exactly $P_{\mathrm{PL},F}(B)_q$.

Encode the finite strings in a fixed finite alphabet and order them
first by length and then lexicographically.  Replace a valid raw code
by the first valid code in this order defining its graph.  It is
enough to examine its finitely many predecessors.  Validity and
graph equality make this a terminating canonicalization algorithm;
the canonical codes themselves form a decidable set.  They give
$G^{\mathrm{PL}}(K)_q$.

For multiplication, form the linear graph formula
\[
  \exists w\;\bigl(\Gamma_2(z,w,t)\ \wedge\ \Gamma_1(w,z',t)\bigr).
\]
For inversion interchange $z$ and $z'$.  For a simplicial operator
$\alpha:\Delta^p_F\to\Delta^q_F$, substitute $\alpha(t)$ for the
parameter in the graph.  These operations are effective on formulas.
They describe jointly PL homeomorphisms: finite PL compositions,
inverses and these affine parameter pullbacks admit finite compatible
polyhedral subdivisions.  Enumerate valid raw codes and compare their
graphs with the resulting formula until equality holds, then
canonicalize.  Existence of such a graph code proves termination.
The identity has its diagonal graph code.  Consequently all operations
are total on valid inputs; an invalid input can be recognized and
rejected first.  Because the canonical graphs are actual maps,
the group and simplicial identities hold exactly on their codes.

\medskip\noindent\textit{Semialgebraic graphs.}
A raw SA code is a finite Boolean formula in polynomial equalities
and inequalities over the encoded field $F$.  Impose the same five
conditions and, in addition, continuity of the two total maps.
For example, the forward condition is the first-order sentence
\[
\begin{split}
 \forall (z,z',t)\in\Gamma\ \forall\varepsilon>0\ \exists\delta>0\
 \ \forall(w,w',u)\in\Gamma:\qquad\qquad\qquad\quad\\
 \|(w,u)-(z,t)\|^2<\delta^2
 \ \Longrightarrow\
 \|(w',u)-(z',t)\|^2<\varepsilon^2.
\end{split}
\]
Interchanging the source and target variables gives the inverse
condition.  This tests continuity in the parameter as well as in
the fiber.  Polynomial quantifier elimination decides all these
sentences and equality of two graphs.  Hence the same finite-predecessor
canonicalization gives a decidable set $G^{\mathrm{SA}}(K)_q$.
Every semialgebraic concordance gives such a graph and conversely.

Composition, inversion and parameter substitution are the same graph
operations as above.  Quantifier elimination puts their formulas in
the permitted raw form, after which canonicalization is effective.
These give the group and simplicial operations.  A PL graph has an
effective semialgebraic formula, so canonicalizing that formula gives
the required computable simplicial homomorphism.  In fact the two
constructed simplicial groups are coded copies of the respective
concordance groups over $F$.  Their asserted weak comparisons with
other real closed fields are exactly Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients} and
Theorem~\ref{thm-concordance-elementary-extension}.  For the latter,
use the pure language of ordered fields.  Quantifier elimination for
real closed fields makes the canonical embedding $F\hookrightarrow R$
elementary; the bottom and top are the two marks in that theorem.

For the further component assertion, use the actual composite
\[
 G^{\mathrm{PL}}(K)\longrightarrow P_{\mathrm{PL},R}(|K|_R)
                 \longrightarrow P_{\mathrm{def},R}(|K|_R).
\]
The first map is the coefficient extension just proved to be a
weak equivalence.  The second is inclusion of the same total maps;
its homomorphism on components is the isomorphism of
Theorem~\ref{thm-concordance-component-comparison}.  Hence the
degree-zero presentation below presents exactly the stated
definable component group.  Over the real field, when all
components have dimension at least five, use instead
\[
 G^{\mathrm{PL}}(K)\longrightarrow P_{\mathrm{PL},\mathbb R}(|K|_{\mathbb R})
                 \longrightarrow P_{\mathrm{TOP}}(|K|_{\mathbb R}).
\]
The second map is the actual forgetful homomorphism, and is a
weak equivalence by the same comparison theorem.  This composite
therefore identifies all the presented homotopy groups with the
asserted TOP groups.

Degeneracy is also decidable in either model.  A $q$-simplex $a$,
with $q>0$, is degenerate precisely when
\[
                   a=s_i d_i a\quad\text{for some }0\leq i<q.
\]
If $a=s_i b$, the identity $d_i s_i b=b$ gives the displayed test;
the converse is immediate.  A degeneracy composite lies in the
image of some single $s_i$, and there are only finitely many indices
to test.  No zero-simplex is degenerate.

\medskip\noindent\textit{Complete homotopy presentations.}
Let $G$ be either coded simplicial group, and let $1$ denote the
identity in each degree.  Define decidable sets
\[
\begin{aligned}
 Z_0&=G_0,\\
 Z_r&=\{a\in G_r:d_i a=1\text{ for }0\leq i\leq r\}
                    \quad(r\geq1),\\
 N_{r+1}&=\{u\in G_{r+1}:d_i u=1\text{ for }1\leq i\leq r+1\}
                    \quad(r\geq0).
\end{aligned}
\]
The simplicial identities show $d_0N_{r+1}\subset Z_r$.
Conjugating $u\in N_{r+1}$ by $s_0a$, for $a\in Z_r$, stays in
$N_{r+1}$ and sends its first face to $a(d_0u)a^{-1}$.
Thus the image is a normal subgroup of $Z_r$.

The classical Moore description gives
\[
                 \pi_r(G,1)=Z_r/d_0N_{r+1},\qquad r\geq0,
\]
where degree zero means the component group.  For clarity about
conventions, May uses the last face: see
\cite[Theorem~17.1, pp.~67--68; both propositions numbered~17.3,
pp.~68--69; Proposition~17.4, p.~69]{May1967Simplicial}.
In the first-face convention an elementary homotopy from a cycle
$y$ to a cycle $x$ has a simplex $v$ with $d_0v=x$, $d_1v=y$,
and all remaining faces equal to $1$.  Then
$u=v(s_0y)^{-1}$ lies in $N_{r+1}$ and $d_0u=xy^{-1}$.
Conversely such a $u$ gives $v=u(s_0y)$.  Simplicial groups are
Kan, so this is precisely the usual cycle homotopy relation.
Multiplication of cycles gives the homotopy-group operation;
May's Proposition~17.2, p.~68, records this identification.
Theorem~16.6, p.~65, identifies these with the homotopy groups
of the realization.

Now enumerate the presentation
\[
 \left\langle x_a\ (a\in Z_r)\ \middle|\
 x_1=1,\quad x_ax_b=x_{ab}\ (a,b\in Z_r),\quad
 x_{d_0u}=1\ (u\in N_{r+1})\right\rangle.
\]
All generator and relator indices use the decidable tests and
terminating operations already constructed.  Enumerate canonical
codes and dovetail pairs to enumerate every displayed relator.
The multiplication-table relations present $Z_r$ itself: the
assignments $x_a\mapsto a$ and $a\mapsto x_a$ are inverse
homomorphisms.  The boundary relations then quotient by exactly
the normal subgroup $d_0N_{r+1}$.  This proves completeness of the
presentation, not merely a surjection onto the desired group.

For $r\geq1$ this quotient is abelian, including $r=1$; this is
the first Proposition~17.3 on May's p.~68.  Therefore the equivalent
abelian presentation has free generators $e_a$ and relation rows
\[
                   e_1,\qquad e_a+e_b-e_{ab},\qquad e_{d_0u}.
\]
Every row has finite support and the rows can be enumerated uniformly.
This gives the asserted countable integer relation matrix.  The
boundary image is recursively enumerable; deciding membership in it
has not been used or asserted.

For a vertex $g$ of either simplicial group, let $g_q$ be its
constant degenerate $q$-simplex.  The maps
$L_g(x)=g_qx$, with inverse $L_{g^{-1}}$, form a simplicial-set
isomorphism carrying the identity vertex to $g$.  They induce
the stated identifications of homotopy groups at other base
components and commute with every displayed comparison map.

The construction preserves components of a disconnected base because
its bottom is fixed.  Restriction to its components, with inverse given
by disjoint union of the homeomorphisms, is an isomorphism of
simplicial groups in both coded models and after coefficient extension.
For an empty base
use the one-element group in every degree.  This completes the
construction and all the assertions.
\end{proof}

The theorem constructs a computable PL-to-SA map but does not use that
map as an additional higher-comparison theorem.  Its full-space
identifications are the separately established coefficient comparisons.

\begin{corollary}[Algebraic coefficients for PL concordance components]
\label{cor-concordance-algebraic-component-representatives}
Let $B$ be the rational realization of a finite abstract closed PL
manifold.  Every component of its real PL concordance simplicial
group contains a finite PL concordance defined over the real algebraic
numbers.
\end{corollary}
\sourcecredit{The setting is that of Theorems~\ref{thm-concordance-pl-all-homotopy-coefficients} and~\ref{thm-concordance-effective-countable-models}.}

\begin{proof}
The coefficient-extension map
$P_{\mathrm{PL},\mathbb Q^{\mathrm{rc}}}(B)
 \to P_{\mathrm{PL},\mathbb R}(B_{\mathbb R})$
is a weak equivalence by
Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}.
Surjectivity of its degree-zero homomorphism gives a preimage class;
a vertex representing that class has a finite graph triangulation
over $\mathbb Q^{\mathrm{rc}}$ by the construction above.  Its
coefficient extension is the required representative.
\end{proof}

\subsection{Real PL--TOP comparison in dimensions at most two}

The following comparison is a consequence of the classical joint-family
theorems for three-manifolds and the classical annulus calculation.
The component conventions in those inputs require attention because
the concordance groups here contain all components.

\begin{theorem}\label{thm-concordance-low-dimensional-comparison}
Let $B$ be a compact real PL manifold without boundary, every component
of which has dimension at most two.  The natural map
\[
 P_{\mathrm{PL}}(B)\longrightarrow
 \operatorname{Sing}P_{\mathrm{TOP}}(B)
\]
is a weak equivalence.  The source uses jointly PL homeomorphisms on
the whole product with a parameter simplex.  The target is the singular
complex of the compact-open topological concordance group.  In both
categories the bottom is fixed pointwise and the top is free.

If every component of $B$ has dimension zero or one, both concordance
objects are weakly contractible.  For every closed real PL surface $F$
there is also a weak equivalence on the full automorphism groups
\[
 \operatorname{Aut}_{\mathrm{PL}}(F)
 \longrightarrow \operatorname{Sing}\operatorname{Homeo}(F).
\]
Orientable and nonorientable surfaces are included.  The empty base
gives the constant one-element simplicial group.
\end{theorem}
\sourcecredit{\citet[\S0.2, p.~208]{Hamstrom1974}; \citet[Chapter~I, \S1, Theorem~1.1, p.~7]{Laudenbach1974}; \citet[Corollary~1.1]{EdwardsKirby1971}; \citet[Chapter~III, Definition~0.1, p.~19]{Scott1968}; \citet[Theorem~3.1 and proof, pp.~89--90]{Epstein1966}; \citet[Lemma~2.1(ii), p.~2, and proof, p.~3, author version]{Yagasaki2000}.}

\begin{proof}
For a compact PL manifold $N$, write $\mathcal H_{\mathrm{PL}}(N)$
for the simplicial group of all parameter-preserving joint PL
homeomorphisms of $N\times\Delta^q$, and write
$\mathcal H_{\mathrm{TOP}}(N)=\operatorname{Sing}\operatorname{Homeo}(N)$.
There is no restriction to orientation-preserving maps or to one
component in this notation.

\medskip\noindent\textit{The classical three-manifold comparison.}
Hamstrom allows compact manifolds with boundary and defines her
$\operatorname{Top}(N)$ to be the identity component
\cite[\S0.2, p.~208]{Hamstrom1974}.  Her PL convention is the
semisimplicial complex of joint PL maps on the total parameter
product, with homotopies preserving both the simplex and homotopy
parameters \cite[\S2.1, p.~222]{Hamstrom1974}.  Thus her finite
representatives and relative homotopies compute precisely the
positive homotopy groups of the simplicial group used here.  Her
Theorem~3.1.2, including its proof, gives the natural isomorphisms
\[
 \pi_j\mathcal H_{\mathrm{PL}}(N)
   \xrightarrow{\ \cong\ }
 \pi_j\mathcal H_{\mathrm{TOP}}(N),\qquad j\geq1,\quad\dim N=3,
\]
at the identity \cite[pp.~225--226]{Hamstrom1974}.

Here is the additional component argument.  The Moise--Bing
approximation theorem approximates every homeomorphism of a compact
PL three-manifold by PL homeomorphisms; its all-homeomorphism
formulation appears in
\cite[Chapter~I, \S1, Theorem~1.1, p.~7]{Laudenbach1974}.
Local contractibility of the TOP homeomorphism group
\cite[Corollary~1.1]{EdwardsKirby1971} implies that a sufficiently
close approximation is TOP-isotopic to the original homeomorphism.
Thus every TOP component contains a PL vertex.

For injectivity on components, suppose a TOP isotopy joins two PL
vertices.  Right multiplication by the inverse of its initial vertex
reduces to an isotopy $h_t$ starting at the identity.  Joint PL local
$0$-connectedness gives a $\delta>0$ such that every PL vertex in the
TOP identity component whose uniform distance from the identity is
less than $\delta$ admits a joint PL isotopy to the identity
\cite[Theorem~2.3.1, p.~224, with \S2.1]{Hamstrom1974}.
Subdivide the parameter interval so finely that consecutive values
of $h_t$ have uniform distance less than $\delta/3$.  Approximate
these values by PL maps $g_i$, preserving the two PL endpoints,
with errors less than $\delta/3$ and small enough that each $g_i$
is TOP-isotopic to its corresponding value of $h_t$.  The approximations
therefore belong to the TOP identity component and satisfy
\[
 d(g_{i+1}g_i^{-1},1)=d(g_{i+1},g_i)<\delta.
\]
The local joint PL isotopies of these differences, right-multiplied
by $g_i$, join consecutive approximations.  Their finite concatenation
is jointly PL.  Multiplying back by the initial vertex proves
injectivity on components.  Translation by a PL representative in
each component extends the positive-degree comparison there.  Hence
\begin{equation}\label{eq-concordance-three-manifold-automorphisms}
 \mathcal H_{\mathrm{PL}}(N)\longrightarrow
 \mathcal H_{\mathrm{TOP}}(N)
 \quad\text{is a weak equivalence when }\dim N=3.
\end{equation}

\medskip\noindent\textit{A product decomposition for surface cylinders.}
First let $F$ be connected and closed, and put $N=F\times I$.
For either category let $\mathcal A(F)\subset\mathcal H(N)$ be the
subgroup preserving the bottom boundary component setwise.  A path
cannot change the permutation of the two boundary components.
Thus $\mathcal A(F)$ is a union of entire components, and
\eqref{eq-concordance-three-manifold-automorphisms} restricts to
a weak equivalence on these subgroups.

Bottom restriction $r:\mathcal A(F)\to\mathcal H(F)$ has the
product section $s(a)(x,u)=(a(x),u)$.  There is a literal product
decomposition of the underlying simplicial sets,
\begin{equation}\label{eq-concordance-bottom-setwise-product}
 \begin{aligned}
 \mathcal A(F)&\longrightarrow P(F)\times\mathcal H(F),&
 h&\longmapsto\bigl(hs(rh)^{-1},rh\bigr),\\
 P(F)\times\mathcal H(F)&\longrightarrow\mathcal A(F),&
 (p,a)&\longmapsto ps(a).
 \end{aligned}
\end{equation}
The formulas are inverse and preserve all parameters.  Joint PL
maps have joint PL inverses; in TOP, composition and inversion are
continuous on the compact-domain homeomorphism group.  Thus the TOP
formula is also a product decomposition of the underlying topological
spaces.  The multiplication law is a semidirect product, which does
not affect this underlying product decomposition.

Under \eqref{eq-concordance-bottom-setwise-product}, the natural
comparison is the product of the concordance comparison and the
automorphism comparison for $F$.  A product of two maps between
nonempty spaces is a weak equivalence only if each factor is one:
bijectivity on the product of component sets implies bijectivity
on each set, and the product decomposition of the based homotopy
groups gives the positive-degree assertion.  Both factors are
nonempty because they contain the identity.  This proves the two
surface assertions for connected $F$.

\medskip\noindent\textit{The circle: positive PL homotopy groups.}
Scott's original definition uses joint PL homeomorphisms on
$\Delta^q\times N$ preserving its parameter projection, with the
usual faces and degeneracies
\cite[Chapter~III, Definition~0.1, p.~19]{Scott1968}.
For the annulus, his natural evaluation map at an interior point
induces isomorphisms
\[
 \pi_j\mathcal H_{\mathrm{PL}}(S^1\times I)
   \longrightarrow\pi_j(S^1\times I),\qquad j\geq1
\]
\cite[Chapter~IV, Theorem~3.1(b)(iii), p.~51,
and its annulus proof, p.~53]{Scott1968}.
Move the evaluation point along a path to the bottom circle.  Evaluating
along this path is a homotopy, with the corresponding basepoint
transport.  Bottom evaluation therefore induces the same
isomorphisms.  Evaluation for $\mathcal H_{\mathrm{PL}}(S^1)$
induces isomorphisms in positive degrees as well: the natural PL
rotation circle is a homotopy equivalence and evaluates with degree
one \cite[Theorem~2.2.4 and proof, pp.~223--224]{Hamstrom1974}.
Since the bottom circle includes into the annulus by a homotopy
equivalence, the evaluation square shows that bottom restriction
induces isomorphisms on every positive homotopy group.
Apply \eqref{eq-concordance-bottom-setwise-product} to the annulus.
Its first factor $P_{\mathrm{PL}}(S^1)$ has zero positive homotopy
groups.

\medskip\noindent\textit{The circle: components.}
We give the component argument explicitly.  An annulus homeomorphism
fixed on the bottom is orientation preserving.  Indeed, naturality of
the boundary map from its relative fundamental class shows that its
orientation sign equals the degree on each boundary circle; the bottom
degree is one.  Its upper restriction therefore has degree one as well.  Every
orientation-preserving PL circle map has a joint PL isotopy to the
identity.  To construct one, lift it to an increasing PL map
$a:\mathbb R\to\mathbb R$ with $a(x+1)=a(x)+1$, subdivide one
period at all breakpoints, and triangulate each parameter rectangle.
Interpolate the identity on its lower edge and $a$ on its upper
edge affinely on the two triangles.  The spatial slope on either
triangle is respectively $1$ or the positive slope of $a$ on that
interval.  Consequently every horizontal slice is increasing.
The endpoint values respect translation by one, so the finite
joint PL construction descends to the circle.

Set $\rho(s,t)=\min\{s,t\}$.  If $b_s$ is a joint PL isotopy from
the identity to the inverse of the upper restriction, the family
\[
                    (x,t)\longmapsto(b_{\rho(s,t)}(x),t)
\]
is a joint PL concordance isotopy starting at the identity.  Composing
with its endpoint makes the given concordance fix both boundary
circles.  For $\alpha=\{0\}\times I$, the image of $\alpha$ then
has an integer winding $k$ relative to its endpoints in the universal
cover $\mathbb R\times I$.  Composing with
\[
 T_{-k}([x],t)=([x-kt],t)
\]
removes that winding.  This twist lies in the identity component
of the bottom-fixed concordance group, by the joint PL family
$([x],t)\mapsto([x-k\rho(s,t)],t)$.  The upper circle may move
during this family, as the definition permits.

The adjusted arc is homotopic to $\alpha$ relative to its endpoints.
Epstein's relative arc theorem gives a PL ambient isotopy fixed on
both boundary circles which carries the adjusted arc to $\alpha$
\cite[Theorem~3.1 and proof, pp.~89--90]{Epstein1966}.
To correct its parametrization, let $u:I\to I$ be the restriction
on the now setwise fixed arc, and choose a joint PL isotopy $b_s$
from the identity to $u^{-1}$ relative to the endpoints.  In a PL
strip $[-1,1]\times I$ about the arc, the family
\[
 (x,t)\longmapsto\bigl(x,b_{\min\{s,1-|x|\}}(t)\bigr)
\]
fixes the strip boundary and extends by the identity outside it.
At time one its restriction to the central arc is $u^{-1}$.
The formula and its inverse are jointly PL, so postcomposition
makes the arc pointwise fixed.
The adjusted annulus map is still orientation preserving, so it preserves
each of the two local sides of this pointwise fixed arc.  Consequently the
cut-open disk map fixes both copies of the arc pointwise, as well as the
rest of its boundary.
The PL Alexander isotopy of this disk map descends to the annulus
\cite[Theorem~5.2 and proof, pp.~95--96]{Epstein1966}.
This proves $\pi_0P_{\mathrm{PL}}(S^1)=0$ and hence weak
contractibility of the PL concordance group.

\medskip\noindent\textit{The TOP annulus.}
Yagasaki's compact-surface lemma implies that the identity component
of $\operatorname{Homeo}(S^1\times I\ \mathrm{rel}\ S^1\times\{0\})$
is contractible
\cite[Lemma~2.1(ii), p.~2, and proof, p.~3, author version]{Yagasaki2000}.
To check that this is the whole group, take a TOP concordance $h$.
Epstein's approximation isotopy changes it to a PL homeomorphism
$g$ \cite[Theorem~A4 and proof, p.~107]{Epstein1966}; one may choose
any fixed bottom point for the theorem's basepoint.  During that
isotopy $h_t$, the bottom boundary component remains the bottom
component.  If $a_t$ is its bottom restriction, the corrected isotopy
\[
                   (a_t^{-1}\times\operatorname{id}_I)h_t
\]
is fixed on the bottom, starts at $h$, and ends at a PL concordance.
The preceding PL component argument joins that endpoint to the
identity.  Thus the TOP concordance group is connected and equals
its contractible identity component.  The comparison for $S^1$
is now a weak equivalence between weakly contractible objects.

\medskip\noindent\textit{Points and finite disjoint unions.}
For a point, the TOP concordance group is the group of increasing
interval homeomorphisms fixing both endpoints.  Linear interpolation
with the identity contracts it continuously.  In the PL category,
use the joint parameter-preserving Alexander construction
\cite[Theorem~2.2.1 and proof, p.~223]{Hamstrom1974}.
More explicitly, represent a homotopy class by a joint PL map
$h:D\to D$, where $D=\Delta^q\times I$, which preserves the simplex
coordinate and is the identity on $\partial D$.
Let $a$ be the simplex barycenter, put $p=(a,\tfrac12,0)$ in $D\times I$,
and let $C=p*(D\times\{1\})$.  On this cone define
\[
 \widehat h\bigl((1-\lambda)p+\lambda(z,1)\bigr)
   =(1-\lambda)p+\lambda(h(z),1),
 \qquad 0\leq\lambda\leq1,
\]
and extend by the identity outside $C$.  The formula is the identity
on the lateral boundary because $h$ fixes $\partial D$.
Coning a finite triangulation for $h$ makes the extension jointly PL;
coning $h^{-1}$ gives its inverse.  The homotopy coordinate is $\lambda$.
For $z=(u,x)$, the simplex coordinate is
$(1-\lambda)a+\lambda u$ on both sides of the formula, so both
parameters are preserved.  The extension is the identity at time zero
and equals $h$ at time one.  This also applies when $q=0$ and proves
weak contractibility without bilinear interpolation.

A compact manifold has finitely many connected components, and a
bottom-fixed concordance preserves the cylinder of each one.
Both concordance objects are therefore finite products of their
component objects, even when the dimensions differ.  This proves
the stated comparison and weak contractibility for disconnected
bases and includes the empty product.  For a disconnected closed
surface, the same componentwise argument proves the automorphism
comparison on the component-preserving subgroup.  Other components
are indexed by permutations between homeomorphic surface components.
For a homeomorphism between two surface components, apply Moise--Bing
approximation to its product with $\operatorname{id}_I$.  A sufficiently
close PL approximation still carries the bottom boundary to the bottom
boundary; its restriction is a PL homeomorphism of the two surfaces.
Thus all realized permutations have PL representatives.  Translation
by those representatives gives the comparison on the full groups.
\end{proof}

\begin{corollary}\label{cor-concordance-effective-low-dimensional-top}
Given an ordered finite abstract simplex list promised to realize a
closed PL manifold whose components have dimension at most two,
there is an effective countable simplicial weak model for its real
TOP concordance space.  Its codes have decidable validity, equality
and degeneracy, and computable group and simplicial operations.
Uniformly in the input and the homotopy degree, a complete countable
group presentation can be enumerated; in positive degrees this may
be an integer relation matrix for the abelian homotopy group.
No terminating word problem or manifold-recognition algorithm is
asserted.
\end{corollary}
\sourcecredit{The setting is that of Theorems~\ref{thm-concordance-low-dimensional-comparison} and~\ref{thm-concordance-effective-countable-models}, with the sources cited there.}

\begin{proof}
Compose the weak model in
Theorem~\ref{thm-concordance-effective-countable-models} with
Theorem~\ref{thm-concordance-low-dimensional-comparison}.
The codes and presentations remain the same; only their
identification with the real TOP homotopy groups is added.
\end{proof}

\subsection{Boundary bundles and mapping-cylinder parametrizations}
\label{subsec-concordance-boundary-bundle-rulings}
All spaces and maps in this subsection are definable in the fixed
o-minimal expansion of a real closed field $K$, and the objects are
closed and bounded.  A bordant pair $(E,B)$ has a collared boundary
subset $B$.  A boundary-bundle object consists of $(E,B)$, a core
space $Y$, and a specified locally trivial definable bundle
$\varphi:B\to Y$.  Its morphisms are homeomorphisms of the pairs
and of the cores whose boundary restrictions satisfy the bundle
square.  The unrigidified collapse identifies each boundary fiber
with its point in $Y$ and remembers only the resulting pair $(X,Y)$.

Collapsing a fiber can lose the limiting directions needed to lift a
homeomorphism back to the boundary. Specifying the product
parametrization makes the extension of a boundary-compatible map
unique; cutting off the open inner tube then gives the inverse
construction.

\begin{theorem}[Boundary collapse and product parametrizations]
\label{thm-concordance-boundary-bundle-parametrizations}
The unrigidified collapse functor is not full as an ordinary functor,
already for a one-point core.  In the stipulated definable simplicial
categories it also fails to be a Dwyer--Kan equivalence.

For the corrected target, an object consists of closed bounded definable sets
$(X,Y,V,B)$ with $Y\subset V\subset X$ and
$B\subset V\setminus Y$, a specified locally trivial definable bundle
$\varphi:B\to Y$, and a specified homeomorphism
$\eta:M_\varphi\to V$ that is the identity on the core $Y$ and
identifies $B\times\{1\}$ with the outer face $B$.
Require that $V\setminus B$ be open in $X$ and that $B$ have an
exterior collar in $X\setminus(V\setminus B)$.
A target morphism preserves these marked sets and the full
presentation: on the tube it has the form
\[
 [b,t]\longmapsto[h_B(b),t],
 \qquad h_Y\varphi=\varphi'h_B,
 \qquad 0<t\leq1.
\]
Here $h_B$ is its restriction to the outer face and $h_Y$ its
restriction to the core.
With these object data and morphisms, attachment
\[
 (E,B,Y,\varphi)\longmapsto E\cup_B M_\varphi
\]
is an equivalence and induces isomorphisms of the definable
simplicial mapping spaces.
\end{theorem}
\begin{proof}
For ordinary fullness take $Q=[-1,1]^2$, $B=\partial Q$, and
the cylinder $B\times[0,1]$ with its inner boundary collapsed to
one point.  The quotient is $Q$, with quotient map
\[
 q(b,t)=tb.
\]
The semialgebraic homeomorphism
$h:Q\to Q$, $h(x,y)=(x,y^3)$, fixes the distinguished point.
Any lift to a cylinder homeomorphism is forced away from the
inner boundary, because $q$ is a homeomorphism there.
On the right edge, for $b=(1,s)$ and $t>0$, the forced lift is
\[
 ((1,s),t)\longmapsto((1,t^2s^3),t).
\]
Indeed the maximum norm of $(t,t^3s^3)$ is $t$.
Continuity at $t=0$ would send every point of that inner edge to
the same point $((1,0),0)$, which excludes a homeomorphism.
The argument uses polynomial identities and order inequalities,
so it works over every $K$ as stated.

The square homeomorphism is itself joined to the identity by
\[
 h_u(x,y)=\bigl(x,(1-u)y+uy^3\bigr),\qquad0\le u\le1.
\]
Each map in this definable family is a homeomorphism: its second
coordinate is strictly increasing from $-1$ to $1$.
For the enriched conclusion we use the six-torus obstruction of
Proposition~\ref{prop:collar-collapse-automorphism-fibre}.  Here the boundary bundle over a point is
automatically locally trivial, and equisingularity along that core
places no additional restriction.  To recall the precise mapping
space comparison, put $T=(S^1)^6$ and
\[
 \begin{split}
 G&=\operatorname{Homeo}_{\rm def}
       (T\times I;T\times\{0\}\text{ setwise}),\\
 H&=\operatorname{Homeo}_{\rm def}(CT;o).
 \end{split}
\]
Lemma~\ref{lem:collar-intrinsic-outer-face} shows that every
vertex-preserving automorphism of this torus cone preserves its
actual outer face.  The bottom-preserving cylinder maps preserve
the other manifold boundary component as well.  Thus restriction
to the outer boundary maps both groups to
$\operatorname{Homeo}_{\rm def}(T)$ and has sections given by
constant extension and by coning.  These sections identify the
underlying simplicial spaces with the product of the restriction
kernel and $\operatorname{Homeo}_{\rm def}(T)$.  The kernel for
$G$ is the group fixing the upper boundary, which becomes
$P_{\rm def}(T)$ after interval reversal.  The kernel for $H$
fixes the base and vertex and contracts by
Theorem~\ref{thm-concordance-fibrewise-cone-automorphisms}.  Boundary collapse commutes with these
restriction maps.  Its homotopy fiber is therefore
$P_{\rm def}(T)$, whose component group is nonzero by
Theorem~\ref{thm-concordance-torus-components}.  Thus the induced mapping-space map is
not a weak equivalence.  This is the required Dwyer--Kan obstruction
inside the one-point-core subcategory.

For the positive assertion attach the full mapping cylinder along
its outer face.  The product collar on the exterior side comes
from the bordant pair; the mapping-cylinder side supplies the
inner product and its limiting core.  Thus the specified tube is
strict.  Local triviality of $\varphi$ identifies its neighborhood
of the core, locally over $Y$, with the product of an open subset
of $Y$ and the cone on the bundle fiber.

Conversely, from a target object $(X,Y,V,B)$ with the stipulated
strict mapping-cylinder description recover the exterior
\[
 E=X\setminus(V\setminus B).
\]
The complement is closed, because $V\setminus B$ is the open
inner part of the strict tube.  Its outer collar makes $(E,B)$
a bordant pair.  Reattaching $M_\varphi$ reconstructs the original
target with its given markings and parametrization.

A resolved morphism $(h_E,h_Y)$ has boundary restriction $h_B$.
It extends to the tube by the displayed product formula, and to
the core by $h_Y$.  At $t=0$ the compatibility equation
$h_Y\varphi=\varphi'h_B$ makes this well-defined and continuous
on the quotient.  At $t=1$ it agrees with $h_E$ on the glued
outer face.  Applying the same construction to the inverse data
proves that the extension is a homeomorphism.  A target morphism
with the stipulated product formula restricts to exactly those
resolved maps, so restriction and extension are inverse on
morphism sets and commute with composition.

The same formulas apply to a joint definable family over every
standard simplex $\Delta^p_K$.  Continuity at the core can also
be checked in the closed bounded model consisting of the points
$(tb,\varphi(b),t)$ together with the entire core copy
$\{(0,y,0):y\in Y\}$. The output first coordinates are $t h_B(b)$,
with $h_B$ uniformly bounded, and the core coordinate is
$h_Y(\varphi(b))$, with the parameter included in both maps.
These formulas are jointly continuous at $t=0$.  Gluing along
the closed outer face gives the required family, and the same
argument applies to the inverse.  Parameter pullback leaves
the formulas unchanged.
Thus extension and restriction commute with faces and
degeneracies and are inverse on the simplicial mapping spaces.
If $B$ is empty, the construction is the disjoint union $E\amalg Y$,
and the same restriction and extension statements hold.

The full product condition is necessary for this particular
inverse construction.  For instance, with $B=[-1,1]$ and
one-point core, put $a(t)=t(1-t)$.  The map
\[
 [b,t]\longmapsto
 [(1-a(t))b+a(t)b^3,t]
\]
is a definable radius-preserving tube automorphism, equal to the
identity on its outer face and core, and nonidentity inside.
Strict monotonicity in $b$ and the cone topology give its
continuous inverse.  It extends by the identity on the exterior.
Consequently retaining only the radius would leave distinct
target morphisms with the same resolved restriction.
\end{proof}

\section{Outer-face topology and its concordance stabilizer}

The proof uses the supported compact-family extension theorem of
Chernavskii, the completely regular bundle-recognition theorem of
Hamstrom and Dyer as stated by Chapman--Ferry, and the local
contractibility theorem of Edwards and Kirby. The maps of the two
orbit spaces and their different stabilizers are given below;
the two conclusions are related by forgetting the face
parametrization.

Let $B$ be a closed connected PL manifold of dimension $d\geq4$.
Write $X=C_2B$ for the cone with radial interval $[0,2]$, let $o$ be
its vertex, and put $C=C_1B$ and $Y_*=B\times\{1\}$.
A strict cone neighborhood $(D,Y)$ has a closed cone image $D\subset X$,
an outer face $Y\subset B\times(0,2)$, a homeomorphism $CY\to D$
fixing the base and taking the vertex to $o$, an open deleted-face
part $D\setminus Y$, and an exterior collar of $Y$.
The cone chart and exterior collar give an interior and an exterior
collar, so $Y$ is two-sided and locally flat.
The cone chart is required to exist but is not retained in the object.

The face determines its cone image: $D\setminus Y$ is the connected
component of $o$ in $X\setminus Y$, since it is connected and both
open and closed there, and $D=\overline{D\setminus Y}$.
We give outer faces the subspace topology in
\[
 \operatorname{Emb}_{\mathrm{lf}}(B,B\times(0,2))
       /\operatorname{Homeo}(B),
\]
where embeddings have the compact-open topology and the action is by
precomposition.  This topology is specified before any choice of
parameterization is forgotten.

A local joint face witness over a parameter neighborhood $U$ is a
homeomorphism
\[
 B\times U\longrightarrow
       \{(p,y):p\in U,\ y\in Y_p\}
\]
over $U$, with jointly continuous forward and inverse maps.
In a semialgebraic family these maps are semialgebraic.
A finite semialgebraic simplex filling consists of a finite
triangulated parameter disk, semialgebraic cone and face families
on its closed simplices, and a joint semialgebraic face witness
on each simplex.  Cone and face images agree on common parameter
faces and equal the prescribed loop on the boundary of the disk.
The witness parameterizations need not agree and are not retained.
Over a real closed field the cone charts, collar witnesses, and
their inverses are also required to be semialgebraic; ``compact''
means closed and bounded.  This finite convention imposes no
retained radial ruling and invokes no topological finite-subcover
property.

Put
\[
 P_{\mathrm{TOP}}(B)=
 \operatorname{Homeo}(B\times[1,2]\ \mathrm{rel}\ B\times\{2\}).
\]
Interval reversal identifies this with the usual pseudoisotopy group.

\begin{theorem}[Outer faces with local joint witnesses]\label{thm-concordance-joint-witness-outer-faces}
The component $\mathcal W$ of the standard cone in this outer-face
space has weak homotopy type $BP_{\mathrm{TOP}}(B)$.
For $B=T^6$ there is a semialgebraic loop of strict cones that does
not bound a real definable family with local joint face witnesses.
The loop can be defined over $\mathbb Q$, and over every real closed
field it has no finite semialgebraic simplex filling with the
specified witnesses.

If a parameterization $B\to Y$ is retained, the component of the
standard parameterized face instead has weak homotopy type
\[
 B\operatorname{Homeo}
       (B\times[1,2]\ \mathrm{rel}\ B\times\{1,2\}).
\]
\end{theorem}
\sourcecredit{\citet[Proposition~7.1 and preceding definition, p.~605]{ChapmanFerry1979}; \citet[Corollary~1.1, p.~63]{EdwardsKirby1971}; \citet[Theorem~1, pp.~1247--1248; covering-isotopy theorem,
p.~1250]{Chernavskii1969}; \citet[Theorem~5.22, pp.~62--63]{CosteHardt}; \citet[Algorithm~14.21 and Theorem~14.22, pp.~591--593]{BasuPollackRoy2016Online}.}

\begin{proof}
\emph{The quotient metric and finite-parameter face bundles.}
Let $E$ be the space of embeddings occurring as strict outer faces,
and let $U=E/\operatorname{Homeo}(B)$.
Fix a compatible metric $d_X$ on the compact cone.
The compact-open topology on $E$ is the topology of
$d_\infty(e,f)=\sup_{b\in B}d_X(e(b),f(b))$.
Precomposition acts by isometries, and
\[
 \delta([e],[f])=
 \inf_{a\in\operatorname{Homeo}(B)}
       \sup_{b\in B}d_X(e(b),f(a(b)))
\]
induces the quotient topology.
Indeed, inverse images of $\delta$-balls are unions of uniform balls;
conversely, an open saturated set containing $e$ contains a uniform
ball about $e$, whose quotient contains the corresponding
$\delta$-ball.  This is a metric: the Hausdorff distance between
$e(B)$ and $f(B)$ is bounded by $\delta$, and equal images differ by
a homeomorphism of $B$.

Let $P$ be a compact finite-dimensional metric space and let
$p\mapsto Y_p$ be a continuous map $P\to U$.  Its total face space
\[
 Z=\{(p,x)\in P\times X:x\in Y_p\}
\]
is closed in $P\times X$.  If $(p_i,x_i)\to(p,x)$ with
$x_i\in Y_{p_i}$, quotient-metric continuity implies Hausdorff
convergence to $Y_p$, and hence $x\in Y_p$.
Thus $Z$ is compact and its projection to $P$ is proper.
For any $p$ and $\varepsilon>0$, sufficiently close $q$ satisfy
$d_P(p,q)<\varepsilon/2$ and $\delta(Y_p,Y_q)<\varepsilon/2$.
The latter inequality supplies a homeomorphism between the two
fibers moving every point by less than $\varepsilon/2$ in $X$,
and therefore by less than $\varepsilon$ in $Z$ with its product
metric.  The projection is completely regular.

The completely regular mapping theorem of Hamstrom and Dyer,
as stated by Chapman--Ferry
\cite[Proposition~7.1 and preceding definition, p.~605]{ChapmanFerry1979}
now applies.  Its base is locally finite-dimensional, its projection
is proper, and the homeomorphism group of the closed manifold fiber
is locally contractible by
\cite[Corollary~1.1, p.~63]{EdwardsKirby1971}.
Consequently $Z\to P$ is a locally trivial $B$-bundle.
In particular, a quotient family over a disk has a joint face
parameterization.  Over $D^k\times I$ a trivialization can be made
to extend any prescribed bottom parameterization: its discrepancy
at $t=0$ is a continuous map $D^k\to\operatorname{Homeo}(B)$,
and precomposition by that map, held constant in $t$, gives the
required correction.  Thus $E\to U$ has the Serre lifting property.
Only finite-dimensional compact parameter bases have been used.

\emph{The ambient action.}
Consider
\[
 G=\operatorname{Homeo}
       (X\ \mathrm{rel}\ \{o\}\cup B\times\{2\}).
\]
This group is contractible.  If $s_t:X\to C_{2t}B$ denotes radial
scaling, set, for $t>0$,
\[
 A_t(g)(x)=
 \begin{cases}
  s_tg s_t^{-1}(x),&x\in C_{2t}B,\\
  x,&x\notin C_{2t}B,
 \end{cases}
 \qquad A_0(g)=1.
\]
The formulas agree on the joining face because $g$ fixes the outer
base.  The inverse is $A_t(g^{-1})$.
At $t=0$ the displacement of both maps is bounded, uniformly in
$g$, by the diameter of $C_{2t}B$, which tends to zero in a conical
metric.  This proves continuity of the Alexander contraction,
including its dependence on $g$.

We use the compact-family extension theorem of
\cite[Theorem~1, pp.~1247--1248; covering-isotopy theorem,
p.~1250]{Chernavskii1969}.
In that theorem a compact family is jointly continuous and each
fiber embedding is locally flat; a locally flat total parameter
track is not an additional hypothesis.
Here the source is compact, the ambient manifold $B\times(0,2)$
has dimension $d+1\geq5$, and the codimension is one, hence differs
from two.  The local complementary simple-connectivity condition
in the small-extension theorem holds in a local flat chart.
Its displacement control function can vanish off a neighborhood
of the embedded source.  The extension of a compact parameter
family can therefore be supported in a compact annulus containing
its trace, and extends by the identity to an element of $G$.

The small-extension part also shows that every ambient orbit in
$E$ and in $U$ is open, and that its orbit map from $G$ is open.
For a prescribed identity neighborhood in $G$, choose the ambient
push small enough in both the forward and inverse uniform metrics.
Uniformly close parameterized embeddings then lie in its orbit
image; after reparameterization the same holds in the quotient.
Every orbit is connected, since $G$ is contractible, and so the
orbits are exactly the connected components.
Write $E_0$ and $U_0=\mathcal W$ for the standard components.

The map $G\to E_0$, $g\mapsto g|_{Y_*}$, is a Serre fibration.
Indeed, a family over $D^k\times I$ extends by the compact-family
theorem to a continuous family of ambient maps.  If $g(z,t)$ is
one such lift and $g_0(z)$ is the prescribed bottom lift, then
\[
 \widetilde g(z,t)=g(z,t)g(z,0)^{-1}g_0(z)
\]
has the prescribed initial value and still induces the same face
parameterization, since the right-hand correction fixes $Y_*$
pointwise.  The lifting property of $E\to U$ restricts to
$E_0\to U_0$, since lifted paths remain in their component.
It follows that $G\to U_0$ is a Serre fibration as well.

\emph{The two stabilizers.}
Let $H\subset G$ preserve $Y_*$ setwise, and let $H^{\mathrm{pt}}$
fix it pointwise.  The open orbit maps identify
$U_0=G/H$ and $E_0=G/H^{\mathrm{pt}}$ as topological quotients.
Put
\[
 A=\operatorname{Homeo}(C\ \mathrm{rel}\ \{o\}\cup Y_*),
 \qquad
 Q=\operatorname{Homeo}
       (B\times[1,2]\ \mathrm{rel}\ B\times\{1,2\}).
\]
Restriction to the outer shell gives a split group homomorphism
$H\to P_{\mathrm{TOP}}(B)$.  Its section extends the inner-end
boundary map conically over $C$, and its kernel is $A$.
Thus $H\cong A\rtimes P_{\mathrm{TOP}}(B)$, with a product
decomposition of the underlying spaces.  The group $A$ has the
same Alexander contraction.  For the pointwise stabilizer,
independent restrictions to the cone and shell give
$H^{\mathrm{pt}}\cong A\times Q$.

The principal Serre fibrations with contractible total group now
give
\[
 U_0\simeq_w BH\simeq_w BP_{\mathrm{TOP}}(B),
 \qquad
 E_0\simeq_w BH^{\mathrm{pt}}\simeq_w BQ.
\]
One may obtain the classifying-space conclusion directly on
singular simplicial sets: every simplex in the quotient lifts,
and two lifts differ by a unique continuous simplex in the
stabilizer.  The quotient of the contractible singular total
group therefore has the stabilizer's classifying weak type.
This uses no global section over the infinite-dimensional
quotient.
The forgetful map $E_0\to U_0$ is induced by the actual
inclusion $H^{\mathrm{pt}}\hookrightarrow H$.  In the
displayed coordinates it sends $(a,q)\in A\times Q$ to
$a\,s(q)\in A\rtimes P_{\mathrm{TOP}}(B)$, where $s$
is the conical section of shell restriction.  Hence its map on
the classifying models is, after the contractible $A$-factors
are removed, the map $BQ\to BP_{\mathrm{TOP}}(B)$ induced
by the inclusion of shell homeomorphisms fixed at both ends.

\emph{A rational semialgebraic essential loop.}
For $B=T^6$, the classical torus component calculation gives
\[
 \pi_0P_{\mathrm{PL}}(B)
       \cong\mathbb F_2[\mathbb Z^6]/\mathbb F_2[0]\ne0,
\]
and these classes survive in $P_{\mathrm{TOP}}(B)$, by
Theorems~\ref{thm-concordance-torus-components} and
\ref{thm-concordance-component-comparison}.
Choose a nonzero PL representative $p$ on the shell, fixed at its
outer end.  Use a rational finite PL model of the torus and a
rational PL product identification of the shell.

The representative may be chosen with rational PL coefficients.
Fix a rational triangulation of the shell with its fixed end as
a subcomplex. Choose source and target subdivisions on which
$p$ is simplicial. Since $p$ is the identity on the fixed end,
their restrictions there can be made the same by a common
refinement, extended to the two subdivisions. Each subdivision
vertex has a unique smallest carrier in the fixed rational
triangulation. Perturb it to a sufficiently close rational point
in the relative interior of that carrier. On the fixed end use
exactly the same motion for the source and target vertices.
The two perturbation maps need not fix each boundary vertex;
their restrictions to the whole fixed end are equal.

Here is the finite stability check for these vertex motions.
For each top-dimensional simplex in a carrier, its oriented
volume is nonzero and keeps its sign for all sufficiently small
perturbations. There are finitely many such conditions. Induct
on the carrier dimension: the boundary triangulations remain
homeomorphic by the induction hypothesis, while the piecewise
affine map of a carrier into itself has degree one relative to
that boundary and has the same positive local orientation on
each of its maximal simplices. Consequently their interiors
have disjoint images and cover the carrier, with their common
faces retained; the map is a homeomorphism. The zero-dimensional
start is immediate. The finite signed-volume inequalities can
be required for the entire straight motion to the perturbed
vertices. They give continuous paths of PL homeomorphisms
$\alpha_s,\beta_s$ of the shell, starting at the identity.
Their equal boundary restrictions make
$\beta_s p\alpha_s^{-1}$ fix the end throughout. At the
endpoint it is simplicial between rational triangulations, so
has rational affine pieces. This explicit path preserves its
nonzero TOP component. Replace $p$ by that endpoint.

Cone the free-end map of $p$ to obtain a rational PL element
$h\in H$, and set
\[
 g_t=A_t(h),\qquad C_t=g_t(C),\qquad Y_t=g_t(Y_*).
\]
The images form a loop because $g_0=1$ and $g_1=h\in H$.
The family is semialgebraic over $\mathbb Q$: on an affine piece
of $h$, the scaled expression $t\,h(x/t)$ is affine in $(x,t)$,
and its piece conditions are homogeneous linear inequalities.
The inverse has the same finite form using $h^{-1}$.
Transporting the standard cone chart and collar supplies joint
semialgebraic witnesses on the parameter interval.
If $k=h|_{Y_*}$, a witness across the circle seam is given
on its positive half by $g_t|_{Y_*}$ and on its negative half,
written $t=1+s$, by $g_{1+s}|_{Y_*}k^{-1}$. Both tend to the
identity parametrization at the seam. Their inverses are the
corresponding restrictions of $g_t^{-1}$, with the factor $k$
on the negative half, so they too paste continuously. Thus this
is a joint local witness across the identified endpoints.

The boundary homomorphism
$\pi_1(U_0)\to\pi_0(H)$ sends this loop to $[h]$, up to inverse.
Shell restriction sends it to the chosen nonzero class $[p]$.
Hence the loop is nonzero in $\pi_1(U_0)$.

\emph{Real fillings.}
A real family with local joint face witnesses gives a continuous
map to $U$: compactness of $B$ turns each total-space witness into
a continuous map to $E$, and equality of images glues the quotient
maps on overlaps.  A disk filling would therefore nullhomotope the
essential loop.  This excludes the asserted real definable fillings;
the argument applies to every continuous filling with these
witnesses.  No conclusion about Hausdorff-only image families is
being used.

\emph{Finite simplex fillings over real closed fields.}
Suppose such a filling exists over a real closed field $F$.
Its finitely many simplex families already supply finite graph
formulas for the joint face witnesses and their inverses.
To retain strictness under transfer, we first produce finitely
many graph formulas for cone and collar witnesses.

On each closed parameter simplex $\sigma$, apply the finite-subset
form of semialgebraic triviality to $X\times\sigma\to\sigma$,
compatible with the total cone and face families,
$\{o\}\times\sigma$, and $(B\times\{2\})\times\sigma$
\cite[Theorem~5.22, pp.~62--63]{CosteHardt}.
There is a finite semialgebraic partition into pieces $T_j$ with
ambient-pair trivializations.  Choose one parameter in each
nonempty piece and one semialgebraic cone chart and exterior
collar for its fiber.  Transport these along the trivialization.
If $a_z$ is its ambient map and $\phi_j:CY_j\to C_j$ the chosen
cone chart, the transported chart is
\[
 [y,r]\longmapsto a_z\phi_j([a_z^{-1}(y),r]).
\]
It fixes its base and vertex; the same conjugation transports
the collar.  These joint maps and their inverses are semialgebraic
on their indicated pieces.  They need not agree across pieces,
since they witness strictness and are not part of the object.
The construction uses a finite partition theorem, not a finite
subcover of a non-Archimedean topological space.

Fix finite polynomial formulas for all these sets and maps,
and collect their coefficients into one finite tuple $c$.
The parameter complex may be replaced by the rational realization
of its finite abstract triangulation, retaining the graph of its
boundary identification as part of this finite datum.
For these fixed formulas, being graphs of mutually inverse maps,
continuity, preservation of base coordinates, closedness and
boundedness of cone fibers, openness of their deleted-face parts,
the cone and collar identities, and equality of images on common
faces and on the boundary are first-order conditions.
Continuity is the epsilon--delta formula with the domain
predicates included.  The cone domain can be represented by
\[
 \{(ry,r):y\in Y,\ 0<r\leq1\}\cup\{0\},
\]
so no quotient sort is required.  In particular, no unrestricted
quantification over all semialgebraic chart formulas occurs.

All coefficients of the fixed torus, cone, and loop are rational.
Thus the existence of this finite-format filling is a sentence
$\exists c\,\Phi(c)$ over $\mathbb Q$.
Transfer for real closed fields makes it true over $\mathbb R$
\cite[Algorithm~14.21 and Theorem~14.22, pp.~591--593]{BasuPollackRoy2016Online}.
The resulting real datum gives a continuous quotient map on each
closed parameter simplex.  Their image agreement and the finite
closed-simplex pasting lemma give a continuous disk in $U$ with
the prescribed boundary loop, contrary to the preceding paragraph.
This proves the field-independent non-filling assertion.
\end{proof}

\section{The fiber dimension at a singular core}

An admissible mapping-cylinder description of a strict tube
$(V,Y,B)$ is a definable homeomorphism
\[
 \bigl(B\times[0,1]\amalg Y\bigr)/((b,0)\sim\varphi(b))
                  \longrightarrow V
\]
that is the identity on the specified core $Y$ and takes $(b,1)$
to the named point $b$ of the outer face. Here $V$ is closed and
bounded, $V\setminus B$ is an open neighborhood of $Y$ in $X$,
and $B$ has an exterior collar. Its map on the cylinder is
$q:B\times I\to V$, with positive restriction a homeomorphism
onto $V\setminus Y$. These definitions are used over an arbitrary
o-minimal real closed field $K$.

\begin{proposition}[A positive-dimensional fiber forced by a singular core]
\label{prop-concordance-attachment}
There is a compact nowhere dense semialgebraic subset
$Y\subset S^3$, with $Y\subset\overline{S^3\setminus Y}$,
and a point $p\in Y$, for which every admissible description
of a strict tube satisfies
\[
 \dim\varphi^{-1}(p)>0,
 \qquad \dim_p S^3-\dim_pY-1=0.
 \tag{SF1}
\]
The example admits an admissible strict tube. Thus the equality
\[
       \dim\varphi^{-1}(y)=\dim_yX-\dim_yY-1
 \tag{SF2}
\]
cannot always be imposed. It holds for the link projection of
a locally trivial conical bundle over a pure-dimensional manifold.
It also holds throughout the derived strict-cone choice component
of the vertex in $C(T^6)$, whose fundamental group is
$\bigoplus_{0\ne v\in\mathbb Z^6}\mathbb F_2$.
In particular, (SF2) does not make that derived component
contractible.
\end{proposition}
\sourcecredit{\citet[Corollary~3.4 and proof, author p.~8]{BaroOtero2008v1}.}

\begin{proof}
In a stereographic coordinate chart $K^3$ of $S^3$, put
\[
 D=\{(x,y,0):x^2+y^2\le1\},\qquad
 L=\{(0,0,z):0\le z\le1\},\qquad
 Y=D\cup L,
 \quad p=(0,0,0).
\]
Inverse stereographic projection carries this closed bounded set
to a compact semialgebraic subset of $S^3$. Its interior is empty,
and every point is approached by its complement. At $p$ its
local dimension is two, while that of $S^3$ is three.

Let $q:B\times I\to V$ be any admissible description. The
closed image of $q$ contains $V\setminus Y$, dense in $V$.
Consequently $q$ and $\varphi$ are onto. Suppose that
$F=\varphi^{-1}(p)$ has dimension zero. It is then nonempty
and finite. Choose a coordinate ball $W$ about $p$ of radius
less than one, with closure in $V\setminus B$. Compatible
finite triangulation of $(B,F)$ makes every $f\in F$ a vertex.
For constants $c_f>1/2$ sufficiently close to one, the sets
\[
                   N_f=\{\lambda_f>c_f\}
\]
are disjoint open neighborhoods of these vertices. Linear
contraction to $f$ in each simplex contracts $N_f$ within itself;
the formulas agree on common faces. Transport these neighborhoods
and contractions through the definable triangulation of $B$.
Continuity at the finitely many $(f,0)$ lets us shrink the $N_f$
and choose $\delta>0$ with
\[
                   q(N_f\times[0,\delta])\subset W.
 \tag{SF3}
\]
The complement of $\bigcup_fN_f\times[0,\delta)$ in
$B\times I$ is closed and bounded, and its image misses $p$.
The closed-image property therefore gives a smaller coordinate
ball $W'$ about $p$ such that
\[
          q^{-1}(W')\subset\bigcup_fN_f\times[0,\delta).
 \tag{SF4}
\]
All these choices use definable compactness, including when
$\delta$ is infinitesimal.

Choose $a,h>0$ small enough that the circle
\[
 \gamma:S^1_K\longrightarrow W'\setminus Y,
                   \qquad\gamma(u,v)=(au,av,h)
\]
lies in $W'$. Its lift by the positive inverse of $q$ lies in
one $N_f\times(0,\delta)$: the circle is definably connected,
and the finitely many pieces are disjoint and relatively open
and closed in their union. This product contracts by the displayed
contraction of $N_f$ and linear contraction of the interval to
$\delta/2$. By (SF3), composition with $q$ gives a definable
null-homotopy of $\gamma$ in $W\setminus Y$.

The plane section $W\cap\{z=0\}$ lies in $D$. The connected
image of this homotopy stays above that plane, and the segment
$L$ removes the entire vertical axis in this upper half-ball.
The semialgebraic angular projection
\[
 A_+(x,y,z)=\frac{(x,y)}{\sqrt{x^2+y^2}}
\]
is therefore defined throughout the homotopy. It satisfies
$A_+\gamma=\operatorname{id}_{S^1_K}$. This would make the
identity of the circle definably homotopic to a constant.
The comparison of Baro and Otero
\cite[Corollary~3.4 and proof, author p.~8]{BaroOtero2008v1}
identifies this homotopy set with the classical one. Its map is
the composite of the inverse classical-real-algebraic comparison,
coefficient extension to $K$, and the inclusion
$[f]_{\rm SA}\mapsto[f]_{\rm def}$. Each step preserves the
identity and constant maps. In the classical circle, their maps
on $H_1(S^1;\mathbb Z)=\mathbb Z$ are respectively the identity
and zero, so they cannot be homotopic. This contradiction proves
(SF1) over every stipulated field and expansion. No manifold
hypothesis on $B$ was used.

We give an actual strict tube for the example. Choose a finite
semialgebraic triangulation of $(S^3,Y)$ and barycentrically
subdivide so that the core is a full subcomplex $A$ of the
ambient finite complex $K_0$. Write
\[
 w(x)=\sum_{v\in A}\lambda_v(x),\qquad
 V=\{w\ge1/2\},\qquad B=\{w=1/2\}.
\]
Fullness gives $w^{-1}(1)=|A|$, and $V\setminus B$ is an
open neighborhood of the core. For $b\in B$, put
\[
 a(b)=2\sum_{v\in A}\lambda_v(b)v,
 \qquad c(b)=2\sum_{v\notin A}\lambda_v(b)v,
 \qquad b=\frac{a(b)+c(b)}2.
\]
Set
\[
 q(b,t)=(1-t/2)a(b)+(t/2)c(b),
 \qquad \varphi(b)=a(b),\qquad 0\le t\le1.
 \tag{SF5}
\]
The two normalized points lie in faces of one simplex, and
these formulas agree on common faces. For
$x\in V\setminus|A|$, recover
\[
 a=\frac{\sum_{v\in A}\lambda_v(x)v}{w(x)},\qquad
 c=\frac{\sum_{v\notin A}\lambda_v(x)v}{1-w(x)},\qquad
 q^{-1}(x)=\left(\frac{a+c}{2},2(1-w(x))\right).
 \tag{SF6}
\]
Thus the positive restriction is a semialgebraic homeomorphism.
Every simplex of the nowhere dense core lies in a coface with
a noncore vertex, so every core point is $a(b)$ for some $b$.
The map on $B\times I\amalg|A|$ identifies exactly the bottom
points required by $\varphi$ and is the identity on the separate
core. The finite affine mapping-cylinder model is closed and
bounded; the induced continuous bijection to $V$ is a definable
homeomorphism by the closed-image property. This proves the
required quotient identification. The same formula (SF5) for
$0<t<2$, with inverse (SF6), maps onto $\{0<w<1\}$.
Its part $t>1$ is an exterior collar of $B$. Transport through
the chosen triangulation gives the asserted strict tube in $S^3$.

For the positive conical assertion, a local chart is
$U\times CL$, where $U$ is open in a pure $d$-dimensional
manifold and the core is $U$ times the vertex. Its link
projection is the actual map $U\times L\to U$.
For nonempty $L$ the ambient local dimension at the core is
$d+\dim L+1$ and the fiber dimension is $\dim L$, giving
(SF2). The conventions $C\varnothing=\{\text{vertex}\}$
and $\dim\varnothing=-1$ give the same equality for an empty
link.

Finally take the vertex core of $C_2(T^6)$. For every strict
conical neighborhood its punctured open part is an open
seven-dimensional definable manifold and is homeomorphic to
$B\times(0,1)$. Hence $\dim B=6$. The sole attachment fiber
is all of $B$, and the local dimensions at the core are seven
and zero, so (SF2) holds for every such object. It places no
further restriction on their ambient pointed morphisms.
Lemma~\ref{lem:collar-intrinsic-outer-face} shows that the outer
base is automatically preserved. Proposition~\ref{prop:collar-derived-subcone-fibre}
therefore applies to the actual forgetful map of these groupoids,
and identifies the component of its classifying-space homotopy
fiber with $BP_{\rm def}(T^6)$. The restriction-to-shell and
cone-extension maps in that proposition give this comparison.
Its fundamental group is $\pi_0P_{\rm def}(T^6)$, computed in
Theorem~\ref{thm-concordance-torus-components} as the nonzero
group displayed in the statement. Because every object of this
component satisfies (SF2), the same component and morphisms
remain in the numerically constrained choice space. This proves
the final assertion through the specified forgetful map.
\end{proof}

\section{Components of attachments on a fixed cylinder}

Let $Y$ be a closed bounded definable manifold without boundary,
over a real closed field with an o-minimal expansion.  Put
\[
 X=Y\times[0,2],\quad V=Y\times[0,1],\quad
 Y_0=Y\times\{0\},\quad B=Y\times\{1\}.
\]
An admissible parametrization is a continuous definable map
$q:V\to V$ fixing $B$ pointwise, sending $Y_0$ into itself,
and restricting to a homeomorphism of $V\setminus Y_0$ onto
itself.  Write $q(y,0)=(\varphi(y),0)$.  A parameter simplex
means a jointly continuous definable total map preserving the
parameter and satisfying these conditions in every fiber.
The named points of $B$ and of the core copy $Y_0$ are fixed
in the mapping-cylinder identification; the bottom map $\varphi$
is part of the parametrization.

\begin{corollary}[The numerical fiber condition on a fixed tube]
\label{cor-concordance-finite-attachment}
The simplicial space of admissible parametrizations satisfying
\[
       \dim\varphi^{-1}(y)
              =\dim_{(y,0)}X-\dim_yY-1=0
              \qquad(y\in Y)
\tag{UA1}
\]
is naturally isomorphic, by interval reversal, to
$P_{\mathrm{def}}(Y)$.  The latter fixes the bottom pointwise
and leaves the top free.  For $Y=T^6$ its component group is
\[
               \bigoplus_{0\ne v\in\mathbb Z^6}\mathbb F_2.
\]
Thus (UA1) gives a space of choices that is neither connected
nor contractible, with this tube and its outer-face
identification held fixed.  The assertion includes the empty
base and disconnected bases.
\end{corollary}
\sourcecredit{The setting is that of Theorems~\ref{thm-concordance-boundary-attachment-fibres} and~\ref{thm-concordance-torus-components} and Lemma~\ref{lem-concordance-compact-marked-charts}; the interval reversal is \(J(y,t)=(y,1-t)\).}

\begin{proof}
The local product chart gives
$\dim_{(y,0)}X=\dim_yY+1$ and
$\dim_{(y,1)}B=\dim_yY$.  In particular for a pure
$d$-dimensional base, $\dim X=d+1$ and $\dim B=d$.
The boundary-fiber theorem
\ref{thm-concordance-boundary-attachment-fibres} shows that
every fiber of $\varphi$ is nonempty and definably
contractible.  A zero-dimensional definable set is finite,
and a nonempty finite definably connected set has one point.
Consequently (UA1) makes $\varphi$ bijective.  The positive
part of $q$ is already a homeomorphism and has no points in
the core, so $q$ is a continuous definable bijection of a
closed bounded set and is a homeomorphism.

Conversely a definable homeomorphism of $V$ fixing $B$
preserves its whole manifold boundary by
Lemma~\ref{lem-concordance-compact-marked-charts}.  Bijectivity
and fixation of every point of $B$ then force the other
boundary, $Y_0$, to be preserved.  Its bottom map is a
homeomorphism and every fiber is a singleton.  This reasoning
does not require $Y$ to be connected.  For a family on a closed
parameter simplex $\Delta$, the total map
\[
       (p,y,t)\longmapsto(p,q_p(y,t))
\]
is a continuous definable bijection of the closed bounded set
$\Delta\times V$, so its inverse is jointly continuous and
definable.  Thus the numerical subspace is the top-fixed
simplicial homeomorphism group, on its actual simplices.

Set $J(y,t)=(y,1-t)$.  The required map and its inverse are
both the formula
\[
                       q\longmapsto JqJ.
\tag{UA2}
\]
Conjugation exchanges the fixed top and fixed bottom,
commutes with every parameter pullback, and satisfies
$J(q_1q_2)J=(Jq_1J)(Jq_2J)$.  The two composites are
identities since $J^2=1$.  This is the asserted natural
isomorphism of simplicial groups.  The torus formula follows
from Theorem~\ref{thm-concordance-torus-components}.  For the
empty base both groups have one element in each degree.
\end{proof}

We next allow arbitrary bottom fibers, retaining the same core,
outer face and positive-part condition.  Here the field is
$\mathbb R$ and the maps initially are all continuous maps.
For a closed connected topological manifold $Y$ set
\[
 G=\operatorname{Homeo}(Y\times I\ \mathrm{rel}\ Y\times\{1\}),
\]
and let $\mathcal R\subset C(V,V)$ consist of the continuous
maps fixing $B$, taking $Y_0$ into $Y_0$, and giving a
homeomorphism of $V\setminus Y_0$ onto itself.  The topology
is compact-open.  The set $\mathcal R$ is a monoid under
composition and contains $G$.

\begin{theorem}[Ordinary components with unrestricted bottom fibers]
\label{thm-unrestricted-attachment-components}
For every closed connected topological manifold $Y$ of
dimension $d\ge5$, there is a locally constant map
\[
          \lambda:\mathcal R\longrightarrow\pi_0G,
                  \qquad \lambda(g)=[g]\quad(g\in G),
\tag{UA3}
\]
where $\pi_0G$ is discrete.  Every $q\in\mathcal R$ admits
a continuous path $\gamma:[0,1]\to\mathcal R$ such that
\[
            \gamma(0)=q,\qquad\gamma(t)\in G\quad(t>0).
\tag{UA4}
\]
Inclusion induces an isomorphism of component monoids
\[
                     \pi_0G\xrightarrow{\ \cong\ }\pi_0\mathcal R,
\tag{UA5}
\]
whose inverse is induced by $\lambda$.

For the fixed real six-torus this group is
$\bigoplus_{0\ne v\in\mathbb Z^6}\mathbb F_2$.
There are two fixed finite PL parametrizations over the real
algebraic numbers in distinct components.  They cannot be
joined by a jointly continuous definable family in any
o-minimal expansion of $\mathbb R$, or by a semialgebraic
family over any real closed field.  All these assertions keep
the tube, the core copy and its outer-face identification fixed.
\end{theorem}
\sourcecredit{\citet{EdwardsKirby1971}; \citet{Siebenmann1972Approximation}.}

\begin{proof}
Fix a metric on the compact $Y$, and use the maximum product
metric on $V=Y\times I$.  The compact-open topology on
$C(V,V)$ is given by the uniform distance $d_\infty$.
For homeomorphisms the exact right-translation identity is
\[
 d_\infty(hg^{-1},\operatorname{id})=d_\infty(h,g).
\tag{UA6}
\]
It follows simply by substituting $x=g(y)$ into the supremum.

The homeomorphism group of the compact manifold with boundary
$V$ is locally contractible, by Edwards--Kirby,
Corollary~1.1, p.~63, with proof on p.~77
\cite{EdwardsKirby1971}.  We give the passage to the particular
marking used here.  Its subgroup $H$ preserving both boundary
components is open.  For $h\in H$ write
$h(y,1)=(a_h(y),1)$ and put
\[
                  R(h)=(a_h^{-1}\times\operatorname{id}_I)h.
\tag{UA7}
\]
Restriction, inversion and composition are continuous in
the homeomorphism-group topology.  Thus $R:H\to G$ is a
continuous retraction.  Restrict a small ambient local
contraction to $G$ and compose it with $R$.
This gives the following controlled path property: for each
$\epsilon>0$ there is $\delta>0$ such that every element of
$G$ within $\delta$ of the identity is joined to the identity
inside its $\epsilon$-ball.  Continuity of $R$ permits the
image to lie in the prescribed ball.  If a chosen contraction
does not keep the identity stationary, concatenate the path
it assigns to the identity in reverse.  Both paths remain in
that ball after the initial neighborhood is reduced.

We next prove $\mathcal R\subset\overline G$ in $C(V,V)$.
For $q\in\mathcal R$, compactness and density of
$V\setminus Y_0$ show that $q$ is onto, and hence that its
bottom map is onto.  The real part of
Theorem~\ref{thm-concordance-boundary-attachment-fibres} applies:
the compact manifold $Y$ is an ANR, and every bottom fiber
is cell-like.  All other fibers of $q$ are singletons.
Thus $q$ is a proper cell-like map of the compact
$(d+1)$-manifold $V$, and its restriction to the entire
boundary is cell-like as well, being that bottom map on
$Y_0$ and the identity on $B$.

Siebenmann's Approximation Theorem~A(a), p.~271
\cite{Siebenmann1972Approximation}, now applies.  Its
condition~(a) excludes dimensions $3,4,5$; our dimension
$d+1\ge6$ meets it.  Thus for every $\eta>0$ there is a
homeomorphism $h:V\to V$ with $d_\infty(h,q)<\eta$.
Take $\eta<1/2$.  The two boundary components are at distance
one, and a manifold homeomorphism permutes them.  Closeness
to the identity on $B$ forces $h(B)=B$, and then
$h(Y_0)=Y_0$.  In particular $h\in H$ and
$d_\infty(a_h,\operatorname{id}_Y)<\eta$.  Surjectivity
of $a_h$ gives
\[
 d_\infty(a_h^{-1},\operatorname{id}_Y)
           =d_\infty(a_h,\operatorname{id}_Y)<\eta.
\]
The product metric therefore gives
$d_\infty(R(h),q)<2\eta$.  Since $R(h)\in G$, this proves
the asserted density while keeping the top exactly fixed.

Choose $\rho>0$ so that every element of $G$ at distance
less than $\rho$ from the identity is in its identity path
component.  By (UA6), any two elements of $G$ within
$\rho$ are in the same component.  For $q\in\mathcal R$,
choose $g\in G$ with $d_\infty(g,q)<\rho/4$ and define
$\lambda(q)=[g]$.  Two such choices are within $\rho/2$
of one another, so the definition is independent of the
choice.  If $d_\infty(q,q')<\rho/4$, approximants to $q$
and $q'$ are within $3\rho/4$, showing
$\lambda(q)=\lambda(q')$.  This proves (UA3), including
its asserted value on $G$.  Every path in $\mathcal R$
has constant $\lambda$, proving injectivity in (UA5).

To prove (UA4), for $n\ge1$ put $\epsilon_n=2^{-n}$,
choose $\delta_n>0$ by the controlled path property, and put
\[
       \eta_n=\min\{2^{-n},\delta_1/4,\ldots,\delta_n/4\}.
\]
Choose $g_n\in G$ with $d_\infty(g_n,q)<\eta_n$.
Then (UA6) gives
\[
 d_\infty(g_{n+1}g_n^{-1},\operatorname{id})
           =d_\infty(g_{n+1},g_n)<\delta_n/2.
\]
Take a path $u_n$ from $g_{n+1}g_n^{-1}$ to the identity
inside the $\epsilon_n$-ball of $G$ and set
$\alpha_n(s)=u_n(s)g_n$.  It runs from $g_{n+1}$ to
$g_n$ and remains within $\epsilon_n$ of $g_n$.
Define the actual path by
\[
 \gamma(t)=\alpha_n(2^nt-1)
       \quad\bigl(2^{-n}\le t\le2^{-(n-1)}\bigr),
       \qquad\gamma(0)=q.
\tag{UA8}
\]
The formulas agree at the successive endpoints.  On the
$n$th interval,
$d_\infty(\gamma(t),q)<\epsilon_n+\eta_n\le2^{1-n}$,
which proves continuity at zero.  All positive-time maps
are homeomorphisms fixing the top.  This is the limiting
isotopy mechanism in the Complement to Siebenmann's
Theorem~A, p.~272, with (UA7) enforcing the prescribed mark.
Compactness of $V$ makes it a jointly continuous real family.
It proves surjectivity in (UA5).  Composition of maps on a
compact space is continuous and preserves the three defining
conditions of $\mathcal R$.  Inclusion is a monoid
homomorphism; the bijection just proved is therefore a
monoid isomorphism, and $\lambda$ induces its inverse.

For $Y=T^6$, (UA2) is also the topological group isomorphism
from $G$ to the ordinary bottom-fixed concordance group.
Theorem~\ref{thm-concordance-torus-components} computes its
component group and the actual PL--TOP comparison of
Theorem~\ref{thm-concordance-component-comparison} supplies
a finite PL representative of any chosen nonzero class.
Corollary~\ref{cor-concordance-algebraic-component-representatives}
allows one to choose a representative $p$ over
$F=\mathbb Q^{\mathrm{rc}}$ on a fixed rational finite
torus model.  Reverse its interval to make it top-fixed.
The two fixed maps $\operatorname{id},p$ have different
$\lambda$-values.  A real jointly continuous definable
family between them would be an ordinary compact-open
path and would contradict (UA3).  Finitely many such
one-simplices can also be concatenated by finitely many
affine changes of parameter, so they cannot join the two
components in the definable simplicial space.

Finally fix these same endpoint graphs over $F$.  A proposed
semialgebraic family over any real closed field $K$ has
a finite graph formula with finitely many additional
coefficients $c$.  For that formula, the assertion that
it gives a function, is jointly continuous, has the specified
endpoints, fixes $B$, preserves $Y_0$, and is a
homeomorphism of the complement in each slice is a
first-order formula $\Phi(c)$ over $F$.  Bijectivity and
the epsilon--delta condition on the inverse graph express
the last assertion explicitly.  Real closed field
quantifier elimination makes both canonical embeddings
$F\hookrightarrow K$ and $F\hookrightarrow\mathbb R$
elementary.  Consequently $\exists c\,\Phi(c)$ would
give a real semialgebraic path with these same endpoints,
contradicting (UA3).  This proves precisely the claimed
all-field semialgebraic and real o-minimal statements.
\end{proof}

The remaining definable approximation question concerns the
actual inclusion $G_{\mathrm{def}}\to\mathcal R_{\mathrm{def}}$:
is it onto on definable path components for a fixed cylinder,
and can a definable $q$ be joined to it by a definable version
of (UA4)?  The proof above establishes the ordinary real
statement.  Formula (UA8) uses countably many separately
chosen approximants and paths.  Moreover in a non-Archimedean
real closed field a positive infinitesimal $t$ is smaller
than every $2^{-n}$, so none of its interval formulas
assigns a value at that $t$.  Thus (UA8) itself supplies
no such definable homotopy.  A finite definable construction
preserving the fixed top and the positive-part
homeomorphism condition is the missing argument.  The
question and this precise obstruction are also recorded
in Section~\ref{sec-concordance-open-questions}.

\space
\section{Finite manifold models for certified cycles}
\label{sec-concordance-uniform-manifold-model}

Gale's supporting-polynomial construction supplies the retained embedding
of a presentation polyhedron, and Rourke--Sanderson's regular-neighborhood
theorem supplies its compact manifold thickening
\cite[Theorem~1 and proof, p.~226]{C3Gale1963}
\cite[pp.~32--34, Proposition~3.10]{CMRourkeSanderson1972}.
Nabutovsky--Weinberger's word reductions already use a regular sphere
coefficient module; the explicit module comparison with that construction
is given at the end of this section's cycle calculation
\cite[Proposition~0.1 and construction, author p.~1]{C3NWHomeo}
\cite[\S\S15 and 17.3, author pp.~33 and 38--39]{C3NWFractal}.
We give the finite ordinary-hammock cycles and all validity certificates,
then prove that their classes encode every word of the input presentation.
The fixed undecidable example uses Boone's Result~a
\cite[p.~1061]{C3Boone1958}.

Throughout, the finite-cell model, its full monomial quotient, and its
natural stable comparison are those of
Corollary~\ref{cor-concordance-cycle-presentation} and
Subsections~\ref{subsec-cycle-finite-codes}--\ref{subsec-cycle-matrix-unit}.
For a finite pointed polyhedron with a specified triangulation and maximal
tree, its notation for the finite model means the reduced simplicial
quotient by that tree, as specified in (FC1). The quotient map is a
homotopy equivalence, and the stated natural comparison transports its
group by that actual map.

We make a single finite polyhedral choice for the group presentation,
the new sphere, and the compact manifold.  The retained triangulation
of that polyhedron is preserved when the ambient neighborhood is
constructed.  Consequently its loop-group map into the manifold model
is an actual simplicial map, with a computable action on every code.

\subsection{A finite polyhedral presentation complex}

Given a finite presentation, represent each generator by a three-edge
polygonal circle in a common finite graph \(\Gamma\).  The circles
share only the base vertex.  A relator gives a finite edge path in
this graph, traversing three edges for each letter.  Attach its disk
as a fan of triangles from one new central vertex.  Each radial edge
is indexed by its occurrence on the relator polygon, even when two
occurrences have the same image vertex in \(\Gamma\).

Every closed fan triangle embeds in the resulting adjunction space:
its boundary edge has distinct endpoints in \(\Gamma\), its central
vertex is new, and its two radial edges have distinct endpoints there.
Its interior has no further identifications.  Two such closed cells
meet in a union of their faces.  Thus the construction is a finite
regular cell complex.  An empty relator is represented by an extra
triangulated two-sphere at the base vertex.  This handles all finite
presentations, including the case with no relators.

There is a concrete finite triangulation.  Give each cell its
barycenter in its characteristic segment or triangle.  The vertices
of the new abstract complex are the cells, and its simplexes are
strict chains of faces.  Map such a simplex affinely to the
corresponding barycentric simplex in the largest characteristic
cell.  The maps coincide on common faces.  On each closed cell they
are exactly its usual barycentric triangulation, and have the
piecewise affine inverse on these regions.  Pasting gives a
homeomorphism to the adjunction space.  Call the resulting finite
simplicial complex \(A\).  The original generator loops are now
explicit finite edge paths in \(A\).  Van Kampen identifies their
fundamental group presentation with the given presentation, since
precisely the relator disks were attached; the subdivisions only
replace each displayed characteristic disk by the just specified
homeomorphic triangulation.

Set
\[
                  K=A\vee\partial\Delta[3], \tag{PM1}
\]
identifying a chosen vertex of \(A\) with vertex \(v_0\) of
the tetrahedral sphere.  Choose a maximal tree \(T_A\) in
\(A^{(1)}\), and enlarge it by the three sphere edges \(e_{01}\),
\(e_{02}\), \(e_{03}\).  The result is a maximal tree
\(T_K\) of \(K^{(1)}\).  The reduced finite simplicial model
used from now on is exactly
\[
                              X=K/T_K. \tag{PM2}
\]
Each input word becomes a word \(\widehat w\in G(X)_0\) by
following the corresponding subdivided generator paths, replacing
tree edges by the identity, and using the inverse letter for an
edge traversed against its orientation.  These are finite free-group
operations.  They do not decide relations in \(\pi_1K\).

\subsection{A literal primitive word for the new sphere}

In the sphere summand of (PM2), use the following notation for
loop-group generators:
\[
 x=[12],\quad y=[13],\quad z=[23]\in G(X)_0,
\]
\[
 A_2=[012],\quad B_2=[013],\quad C_2=[023],\quad D_2=[123]
                                         \in G(X)_1.
\]
The subscript distinguishes these letters from the presentation
complex.  With the actual convention (FC1), their faces are
\[
\begin{array}{c|cccc}
       &A_2&B_2&C_2&D_2\\\hline
 d_0&x^{-1}&y^{-1}&z^{-1}&yz^{-1}\\
 d_1&1&1&1&x.
\end{array} \tag{PM3}
\]
Define the finite word
\[
            \eta=B_2D_2C_2^{-1}(s_0x)^{-1}A_2^{-1}.
            \tag{PM4}
\]
The two face calculations, as equalities in free groups, are
\[
 d_0\eta=y^{-1}(yz^{-1})z x^{-1}x=1,\qquad
 d_1\eta=1\cdot x\cdot1\cdot x^{-1}\cdot1=1.
 \tag{PM5}
\]
Hence \(\eta\) is an actual simplicial loop in \(G(X)\).

Here is an explicit primitivity and orientation check.  Let
\(X_S=(\partial\Delta[3])/\{e_{01},e_{02},e_{03}\}\)
be the reduced sphere subobject.  The three faces \(012,013,023\)
form the closed star disk of \(v_0\) in \(\partial\Delta[3]\),
before the quotient by the three-edge tree.  Collapsing the image
of that disk in \(X_S\) defines the actual simplicial quotient
\[
 q:X_S\longrightarrow Q=\Delta[2]/\partial\Delta[2]. \tag{PM6}
\]
It sends \(A_2,B_2,C_2\) and all the edges \(x,y,z\) to the
basepoint, while it sends \(D_2\) to the unique two-simplex
\(\sigma\) of \(Q\).  Consequently
\[
                         G(q)(\eta)=[\sigma]. \tag{PM7}
\]
The oriented normalized fundamental cycle is
\[
                  c=[123]-[023]+[013]-[012],
                     \qquad q_*(c)=[\sigma]. \tag{PM8}
\]
Collapsing the tree first leaves the same second homology group:
the relative cellular complex of the sphere and its tree has this
single fundamental class.  It also leaves the space simply
connected, by van Kampen applied to the tree quotient.  Thus both
\(X_S\) and \(Q\) are simply connected, and Hurewicz gives
isomorphisms from their second homotopy groups to their second
homology groups.  The exact chain calculation (PM8) shows that
\(\pi_2(q)\) is an isomorphism carrying the chosen positive
fundamental class to that of \(\sigma\).

To identify the loop-group class, use the actual adjunction map
of Goerss--Jardine, V.5, Lemma 5.3, p.~277 \cite[V.5, Lemma~5.3, p.~277; V.6, Proposition~6.3 and Corollary~6.4, pp.~286--287]{GoerssJardine}:
\[
 \iota_Y:Y\longrightarrow\overline W G(Y),\qquad
 s\longmapsto([s],[d_0s],\ldots,[d_0^{n-1}s])
                                      \quad(s\in Y_n). \tag{PM9}
\]
For every reduced simplicial set this is a weak equivalence by
V.6, Proposition 6.3 and Corollary 6.4, pp.~286--287.  The reduced
models here need not be Kan.  The universal principal fibration
\(G(Y)\to W G(Y)\to\overline W G(Y)\) has contractible total
space: V.4, Lemma 4.6, p.~274 gives the extra degeneracy
\((g_n,\ldots,g_0)\mapsto(1,g_n,\ldots,g_0)\).  Its boundary
isomorphism therefore gives the specified natural map
\[
 \Theta_Y=\partial\,\pi_2(\iota_Y):
                   \pi_2(Y)\xrightarrow{\cong}\pi_1G(Y). \tag{PM10}
\]
Choose its boundary convention to read the \(d_0\) face of a
lift whose other faces are constant.  For \(Y=Q\), (PM9) sends
\(\sigma\) to \(([\sigma],1)\).  The simplex
\((1,[\sigma],1)\in W G(Q)_2\) lifts it and has
\[
 d_0(1,[\sigma],1)=([\sigma],1),\qquad
 d_1(1,[\sigma],1)=d_2(1,[\sigma],1)=(1,1).
 \tag{PM11}
\]
Its first face lies in the fiber and is exactly the loop
\([\sigma]\).  Thus \(\Theta_Q[\sigma]=[[\sigma]]\).
Naturality of (PM10), (PM7), and the isomorphism \(\pi_2(q)\)
now prove
\[
                            [\eta]=\Theta_{X_S}[c]. \tag{PM12}
\]
In particular this loop is primitive, with the sign fixed by the
explicit cycle (PM8) and the boundary convention (PM11).  Under the
opposite boundary convention both sides are negated; the inverse
comparison is the same map \(u\mapsto-u\) on the cyclic group.

The inclusion \(X_S\to X\) gives the new sphere generator in
\(\pi_2K\).  In the universal cover, its translated lifts have
the regular action \(\tau\eta_a=\eta_{\tau a}\).  Hence the
module splitting (E2) uses \(\eta_1=[\eta]\), now with a literal
word in the same polyhedral model that will be embedded below.
In (E14) use this word (PM4), so
\(\gamma_w=\eta s_0\widehat w\) has the required faces.

\subsection{An ambient triangulation retaining every simplex of \(K\)}

Number the vertices of \(K\) by distinct positive integers and
send vertex \(a\) to
\[
                   p_a=(a,a^2,\ldots,a^9)\in\mathbb Q^9.
                   \tag{PM13}
\]
Add unused vertices of this form until at least ten are present.
Any ten are affinely independent by the Vandermonde determinant.
For each simplex \(\sigma\) of \(K\), which has at most three
vertices, the polynomial
\[
                         P_\sigma(t)=\prod_{a\in\sigma}(t-a)^2
                         \tag{PM14}
\]
has degree at most six.  Its coefficients define an affine
functional on \(\mathbb R^9\), whose value at \(p_t\) is
\(P_\sigma(t)\).  It is zero on the vertices of \(\sigma\)
and strictly positive on all other retained vertices.  Thus
\(e(\sigma)=\operatorname{conv}\{p_a:a\in\sigma\}\) is an
exposed face of their full-dimensional convex hull \(P\).
All the specified simplices of \(K\) therefore embed as an actual
subcomplex of \(\partial P\), with their original triangulation.
This supporting-polynomial construction is Gale's proof of
neighborliness \cite[Section~1, Theorem~1 and its proof, p.~226]{C3Gale1963}.
To give the exact comparison of ambient dimensions, put
\(k=\#\sigma\) and let
\(\pi_{2k}:\mathbb R^9\to\mathbb R^{2k}\) retain the first
\(2k\) coordinates.  Gale's affine functional on the moment curve
\((t,t^2,\ldots,t^{2k})\), composed with \(\pi_{2k}\),
has value \(P_\sigma(t)\) on \(p_t\).  It is precisely the
affine functional used in (PM14), with zero coefficients on the
remaining coordinates.

The facets of \(P\) have exactly nine vertices, since ten vertices
cannot lie in an affine hyperplane.  Hence these facets are
simplices.  Choose the rational interior point \(p_0\) equal to
the average of all vertices, and put \(Q_9=2P-p_0\).  Every
facet inequality is strict on \(P\) when viewed as the expanded
inequality for \(Q_9\), so \(P\subset\operatorname{int}Q_9\).
Cone each facet of \(P\) to \(p_0\) to triangulate its interior.
For a facet \(\sigma\), its radial frustum in the outer shell is
\[
                     \operatorname{conv}(\sigma,2\sigma-p_0).
                     \tag{PM15}
\]
These convex cells meet along the analogous cells on common faces
and cover \(Q_9\setminus\operatorname{int}P\), by following the
unique ray from \(p_0\) to its intersection with \(\partial P\).
Triangulate this finite rational polyhedral complex by one global
pulling order on its vertices.  Explicitly, in each convex cell
cone its least vertex to the triangulated facets not containing it,
and continue by dimension.  The facets use the same induced order,
so their triangulations agree on intersections.  A simplex face is
unchanged by this operation.  Thus this is a finite rational
triangulation \(T_0\) of \(Q_9\) that retains \(e(K)\) without
subdivision.

Make the retained subcomplex full without changing it.  Recursively
by dimension, leave every simplex in \(e(K)\) untouched.  In each
other simplex insert its rational interior barycenter and cone it
to the subdivision already chosen on its boundary.  The resulting
relative derived triangulation \(T_1\) is compatible on faces.
Every new simplex outside \(e(K)\) contains a barycenter outside
\(e(K)\); therefore a simplex whose vertices all belong to
\(e(K)\) already belongs to it.  This proves fullness while
preserving its actual original simplices.

\subsection{The manifold and the exact deformation maps}

Let \(\lambda_v\) be the barycentric vertex functions of
\(T_1\), and set
\[
 w(x)=\sum_{v\in e(K)}\lambda_v(x),\qquad
                         N=\{x\in Q_9:w(x)\ge1/2\}. \tag{PM16}
\]
This is the epsilon regular neighborhood of the full subcomplex.
Rourke--Sanderson, pp.~32--34, defines these neighborhoods and
proves in Proposition 3.10 that it is a compact PL nine-manifold;
its boundary is \(w=1/2\) \cite[Proposition~3.10, p.~34]{CMRourkeSanderson1972}.  It lies in the interior of \(Q_9\),
since every boundary simplex has all its vertex values equal to zero.
All its cuts and vertices are rational.  Pulling triangulations of
the cut cells again retain the untouched simplex faces of \(e(K)\).
We henceforth use this triangulation of \(N\), so that
\(j:K\to N\), \(j=e\), is a literal simplicial inclusion.

On \(N\), define
\[
 r_0(x)=\frac{\sum_{v\in e(K)}\lambda_v(x)v}{w(x)},\qquad
 r=e^{-1}r_0,
 \qquad H(x,t)=(1-t)x+tr_0(x). \tag{PM17}
\]
The denominator is at least \(1/2\).  Fullness puts \(r_0(x)\)
in the \(e(K)\)-face of every simplex containing \(x\).
The expressions coincide on common faces.  The homotopy stays in
that simplex, and
\[
                 1-w(H(x,t))=(1-t)(1-w(x))\le1/2. \tag{PM18}
\]
Thus it stays in \(N\).  It is fixed on \(e(K)\), and gives
\[
                  rj=\mathrm{id}_K,\qquad
                  H:\mathrm{id}_N\simeq jr\quad\text{rel }e(K).
                  \tag{PM19}
\]
Every point is joined by \(H\) to the connected set \(e(K)\),
so \(N\) is connected.

\subsection{The literal forward chain map and the actual inverse on groups}

Choose the global vertex order of \(N\) to restrict to the order
already used on \(K\).  Extend \(T_K\) to a maximal tree
\(T_N\) of \(N^{(1)}\) by successively adding an edge to a new
vertex.  Since \(T_K\) already spans all vertices of \(K\),
this procedure adds no further edge of \(K\).  Consequently
\[
 \overline j:K/T_K\longrightarrow N/T_N \tag{PM20}
\]
is an actual simplicial inclusion.  Its loop-group map sends a
free generator \([\alpha]\) to \([\overline j(\alpha)]\),
with all face and degeneracy identities inherited from (FC1).
Extension of scalars along
\(\Sigma^\infty_+G(\overline j)\) sends each finite free cell,
its attaching map, each horn certificate, and each hammock to the
same finite diagram with these image coefficients.  On bars and
abelian-cover codes it therefore gives the computable forward map
\[
                  j_\#:C_*(C_K^{\mathrm{ab}})
                              \longrightarrow C_*(C_N^{\mathrm{ab}}).
                              \tag{PM21}
\]
It preserves all zero-deck certificates of (E22).  This is the
literal algorithmic map applied to \(z_w\).

For the inverse on the presented groups, let
\(\Psi_Z:E(Z)\to\pi_2\mathrm{Wh}^{\mathrm{Diff}}(Z)\)
be the natural comparison constructed for the finite model.
Use the actual continuous retraction (PM17) to define
\[
 E(r)=\Psi_K^{-1}\,\pi_2\mathrm{Wh}^{\mathrm{Diff}}(r)\,\Psi_N.
 \tag{PM22}
\]
This formula does not assert that \(r\) descends simplicially
through the two chosen trees.  Naturality for the literal inclusion
(PM20) and the actual maps (PM19) give
\[
               E(r)E(j)=\mathrm{id}_{E(K)},\qquad
               E(j)E(r)=\mathrm{id}_{E(N)}. \tag{PM23}
\]
Thus the forward computed cycle satisfies
\[
                      [j_\#z_w]=0\quad\Longleftrightarrow\quad[z_w]=0.
                      \tag{PM24}
\]
The stable PL comparison then identifies this group with the
stable component group of the displayed compact PL nine-manifold.
Only the forward chain map needs to be computed in the word
reduction, and that map was given literally in (PM20)--(PM21).

\section{Certified cycles encode every finite group presentation}\label{sec-concordance-uniform-certified-cycles}

We use the finite-cell model (FC1)--(FC6) in Subsection~\ref{subsec-cycle-finite-codes}.
For a connected finite pointed
simplicial model \(K\), let \(G=G(K)\) be its Kan loop group and
\(R=\Sigma^\infty_+G\) its spherical group ring.  The monoids
\(H_n^0\) use the ordinary finite-cell hammock model (FC2)--(FC4); the negative arrows have finite
stable-equivalence certificates.  Let
\[
 C=C_0=\operatorname*{hocolim}_n BH_n^0,\qquad
 D=\operatorname*{hocolim}_n B(G^n\rtimes\Sigma_n).
\]
Use the strict span \(C_0\xleftarrow{q}Z\xrightarrow{p}D\)
constructed in (B19).  On homology the ordinary monomial morphism is
\[
 \mathfrak f_0=(q^{\mathrm{ab}})_*
                 \bigl((p^{\mathrm{ab}})_*\bigr)^{-1},\qquad
 (J_C^{\mathrm{ab}})_*(q^{\mathrm{ab}})_*
     =(f_\Delta^{\mathrm{ab}})_*(p^{\mathrm{ab}})_*.
\]
The second identity is (B19d), with its finite prism and boundary
witnesses in (B21)--(B23). These specified morphisms give the full
monomial image in the ordinary model.
The ordinary stable presentation is
\[
 E(K)=Z_2(C^{\mathrm{ab}})\big/
 \bigl(\partial C_3(C^{\mathrm{ab}})+q^{\mathrm{ab}}_*Z_2(Z^{\mathrm{ab}})\bigr).
 \tag{E1}
\]
Here a chain has finite support.  A simplex of the abelian cover is
encoded as \((a,\sigma)\), where \(a\) is a finite word in the
abelian deck-group presentation and \(\sigma\) a finite simplex
code.  The output constructed below always uses the literal zero
word \(a=0\); every deck equality needed to verify its boundary has
an explicitly enumerated finite certificate.  The comparison
\([c]\mapsto[J_{C\#}^{\mathrm{ab}}c]\) with the enriched
derived monomial quotient, and its finite inverse, are (B19d) and
(B21)--(B23).  Thus (E1) retains that full quotient through
specified inverse homomorphisms.

\begin{theorem}[Uniform certified-cycle reduction]\label{thm-concordance-effective-two-cycles}
From a finite group presentation \(\mathcal P\), one can
effectively construct a compact connected PL nine-manifold with boundary
\(N_{\mathcal P}\), a finite triangulation and maximal tree for
it, and an algorithm which sends each word \(w\) in the
generators of \(\mathcal P\) to a finite normalized two-cycle
\[
          z_w^N\in Z_2(C_0(N_{\mathcal P})^{\mathrm{ab}};\mathbb Z).
\]
The output includes finite certificates for its weak arrows and
for every deck-label equality used in its boundary calculation.
For the literal quotient (E1),
\[
 [z_w^N]=0\text{ in }E(N_{\mathcal P})
       \quad\Longleftrightarrow\quad
 w=1\text{ in the group presented by }\mathcal P.
\]
The natural comparison identifies this quotient, with its group
law, with \(\pi_0P_{\mathrm{PL}}(N_{\mathcal P})\).
There is consequently one fixed compact connected PL
nine-manifold with boundary for which no algorithm decides zero for all valid
finite two-cycle codes in this presentation, even when the stated
finite validity certificates accompany the input.
\end{theorem}
\sourcecredit{\citet[Result~a, p.~1061]{C3Boone1958}.}

\subsection{The new summand after adjoining a two-sphere}

Let \(A\) be the finite polyhedral presentation complex constructed
above, and use the single chosen polyhedron
\(K=A\vee\partial\Delta[3]\) and its reduced simplicial model
\(X=K/T_K\) from (PM1)--(PM2).  This is the same retained polyhedron
and the same tree used in the literal inclusion (PM20).  The
primitive sphere loop is the word (PM4), with its sign and
primitivity proved by (PM6)--(PM12).  Let
\(\pi=\pi_1A=\pi_1K\), with the equality given by the inclusion
\(i:A\hookrightarrow K\) and the retraction collapsing the added
sphere.

The cover of \(K\) formed by attaching a copy \(S^2_a\) at each
lift of the wedge vertex in \(\widetilde A\), indexed by \(a\in\pi\),
is simply connected, covers \(K\), and has the specified deck action.
It is therefore \(\widetilde K\).  In its cellular chain complex
the new two-cells have zero boundary; no new three-cells occur.
Consequently the inclusion and projection of chain complexes give
\[
 H_2(\widetilde K;\mathbb Z)
 =H_2(\widetilde A;\mathbb Z)\oplus\bigoplus_{a\in\pi}\mathbb Z\eta_a.
\]
The based Hurewicz isomorphisms for the simply connected covers
commute with deck transformations.  Thus this is the explicit module
splitting
\[
 \pi_2K=\pi_2A\oplus\mathbb Z[\pi],\qquad
 \tau\eta_a=\eta_{\tau a}. \tag{E2}
\]
The two maps in the splitting are induced by \(i\) and its wedge
retraction, and by the oriented lifts of the new sphere.  No
asphericity assumption on \(A\) is used.

To keep its notation separate from the monomial space, write the coefficient quotient as
\[
 \mathcal D(X)=H_0\bigl(\pi_1X;(\pi_2X\oplus\mathbb Z/2)[\pi_1X]\bigr)
 \big/
 H_0\bigl(\pi_1X;(\pi_2X\oplus\mathbb Z/2)[1]\bigr).
\]
The action on a coefficient and its label is
\[
 \tau\cdot(\beta,\epsilon)[g]
       =(\tau\beta,\epsilon)[\tau g\tau^{-1}]. \tag{E3}
\]
This is the action calculated by Jahren, \emph{Pseudoisotopies and the
B\"okstedt trace}, Geometriae Dedicata 148 (2010), pp.~248--249,
equation~(4) and the following calculation.  His Definition~2.6 and
Corollary~2.7, p.~250, give the functorial exact sequence \cite[Definition~2.6 and Corollary~2.7, p.~250]{C3Jahren2010}
\begin{equation}
\begin{aligned}
 \pi_3\operatorname{Wh}^{\mathrm{Diff}}(X)&\longrightarrow
 \operatorname{Wh}_3(\pi_1X)\xrightarrow{\chi_X}\mathcal D(X)
 \xrightarrow{\theta_X}\pi_2\operatorname{Wh}^{\mathrm{Diff}}(X)\\
 &\longrightarrow\operatorname{Wh}_2(\pi_1X)\longrightarrow0.
\end{aligned}\tag{E4}
\end{equation}
The full map \(\chi_X\) is retained throughout.

The splitting (E2) gives a direct sum in (E3).  The new summand before
killing the identity label is the free abelian group on pairs
\((a,g)\in\pi\times\pi\), modulo
\((a,g)\sim(\tau a,\tau g\tau^{-1})\).  Its explicit orbit map is
\[
 [(a,g)]\longmapsto a^{-1}ga,
 \qquad h\longmapsto[(1,h)]. \tag{E5}
\]
Both composites are the identity: to check the second, act on
\((a,g)\) by \(a^{-1}\).  The identity-label subgroup consists
exactly of the generator indexed by \(1\).  We obtain
\[
 \mathcal D(K)=\mathcal D(A)\oplus\mathbb Z[\pi\setminus\{1\}]. \tag{E6}
\]
Naturality of (E4) for \(i\), with its identity map on \(\pi\),
gives the equality of homomorphisms
\[
 \chi_K=\mathcal D(i)\chi_A,
 \qquad \operatorname{im}\chi_K=\mathcal D(i)(\operatorname{im}\chi_A).
 \tag{E7}
\]
Thus the entire image, including its framing contribution, belongs to
the old summand.  Exactness gives an injection
\[
 \mathbb Z[\pi\setminus\{1\}]\hookrightarrow
 \pi_2\operatorname{Wh}^{\mathrm{Diff}}(K)\cong E(K). \tag{E8}
\]
In particular the coefficient \(\eta_1[g]\) maps to zero exactly
when \(g=1\).  The last isomorphism is the natural unit/monomial
comparison of Corollary~\ref{cor-concordance-cycle-presentation}; we next construct the
cycle representing this particular coefficient in that comparison.

\subsection{The literal bar-chain formula and its deck certificates}

Let \(H\) be a simplicial monoid with unit \(1\), and use the
bisimplicial nerve \(B_{p,q}H=H_q^p\), followed by the diagonal.
For an edge \(u\in H_1\), put \(x=d_1u\), \(y=d_0u\).  Define
\[
 A(u)=(s_0u,1)\in H_2^2,\qquad
 B(u)=(1,s_1u)\in H_2^2,\qquad Z(u)=A(u)-B(u). \tag{E9}
\]
Here the units in the pairs are units of \(H_2\).  The three
faces of each diagonal two-simplex are
\[
\begin{array}{c|ccc}
 &d_0&d_1&d_2\\\hline
 A(u)&1&u&s_0x\\
 B(u)&s_0y&u&1.
\end{array} \tag{E10}
\]
Consequently, in normalized chains,
\[
 \partial Z(u)=[s_0x]-[s_0y]. \tag{E11}
\]
For a finite edge-cycle \(c=\sum_j n_j u_j\) of \(H\), (E11)
therefore proves that \(Z(c)=\sum_jn_jZ(u_j)\) is a two-cycle of
\(BH\).

Suppose every vertex of these edges comes with an explicit finite
edge path to \(1\) in \(H\).  Applying (E11) to each successive
edge on that path gives a finite boundary certificate that its
one-simplex \([s_0x]\) has zero class in
\(C_1(BH)/\partial C_2(BH)\).  The edge \(s_01\) is degenerate.
Thus every such vertex contributes the zero deck element.  Since
the first edge of \(A(u)\) is \(s_0x\), and that of \(B(u)\)
is the unit, both two-simplices lift with initial deck coordinate
zero.  The face formula
\[
 d_0(a,\sigma)=(a+[\sigma|[0,1]],d_0\sigma)
\]
therefore gives precisely the lifted version of (E11).  It follows
that
\[
 \widetilde Z(c)=\sum_jn_j\bigl((0,A(u_j))-(0,B(u_j))\bigr)
       \in Z_2((BH)^{\mathrm{ab}}). \tag{E12}
\]
This verification uses the finite path certificates, not an algorithm
for equality of arbitrary elements of the deck group.  After inclusion
of \(BH_1\) into the telescope \(C\), the same certificates and the
same formula prove that (E12) is a cycle in \(C^{\mathrm{ab}}\).

Formula (E9) is the two-shuffle triangulation of the bar interval
times the interval of \(u\).  Its boundary computation (E10)
identifies it with the bar suspension of the edge-cycle.  In
particular, for a loop at the unit it represents the composite
\[
 \pi_1(H,1)\longrightarrow\pi_2(BH,*)
       \longrightarrow H_2((BH)^{\mathrm{ab}};\mathbb Z). \tag{E13}
\]
The convention in (E9) fixes the sign of this suspension.  Reversing
that convention multiplies every output by \(-1\), an isomorphism
whose inverse is itself, and has no effect on the zero test below.

\subsection{A word produces a finite family of stable module maps}

Use the literal primitive loop \(\eta\in G(X)_1\) of (PM4).
The two identities \(d_0\eta=d_1\eta=e\) were checked in (PM5).
Given a word \(w\) in the generators of
\(\pi\), form the same word \(\widehat w\in G_0\).  This is an
operation in a free group, before quotienting by the relations of
\(\pi\), and is computable.  Set
\[
 \gamma_w=\eta\,s_0\widehat w\in G_1,
 \qquad d_0\gamma_w=d_1\gamma_w=\widehat w. \tag{E14}
\]
Right multiplication by \(\widehat w^{-1}\) carries this based
loop to \(\eta\).  Thus in Jahren's right-translation convention
on p.~248 it has coefficient \(\eta_1\) and label \([w]\in\pi\).

Here is a finite construction of the corresponding unit loop.  In
\(|R_1|=|S^1\wedge G_+|\), write
\[
 E(r)=[r,e],\qquad W(r)=[r,\widehat w],\qquad
 V_t(r)=[r,|\gamma_w|(t)],\quad 0\le r,t\le1.
\]
All these are based loops in the suspension coordinate, and
\(V_0=V_1=W\).  Concatenation in that coordinate gives
\[
 F_t=E*V_t*W^{-1}. \tag{E15}
\]
Its endpoints are the same loop \(E*W*W^{-1}\).  The backtracking
portion has the following explicit contraction:
\[
 Q_s(r)=W\bigl(\min(2r,2-2r,1-s)\bigr),\qquad0\le s,r\le1.
 \tag{E16}
\]
At \(s=0\) it traverses \(W\) and then \(W^{-1}\); at \(s=1\)
it is constant.  Retain the first third of the interval for \(E\)
and apply (E16) on the remaining two thirds.  The resulting final
loop is \(E\) compressed to the first third, followed by the
constant loop.  The reparametrizations
\[
 P_s(r)=E\bigl(\min(r/(1-2s/3),1)\bigr) \tag{E17}
\]
join \(E\) to that compressed loop.  Their denominator is at least
\(1/3\).  Concatenating the path (E17), the reverse of (E16), the
loop (E15), (E16), and the reverse of (E17) gives a based loop of
maps \(S^1\to|R_1|\), whose initial and final maps are exactly
\(E\).  Make it constant on a short initial and final parameter
collar by a fixed rational piecewise linear time reparametrization.

\subsection{The literal simplicial unit family and its finite certificates}

All the maps in this section have values in the literal simplicial
set \(R_1=S^1\wedge G_+\).  Set
\(C_1=\Delta[1]/\partial\Delta[1]\), with its unique vertex
and nondegenerate edge.  For a vertex \(a\in G_0\), write
\(W_a:C_1\to R_1\) for the map whose edge is the smash of the
circle edge with \(s_0a\).  Put \(E=W_e\) and
\(W=W_{\widehat w}\).  The simplicial edge
\(\gamma_w\in G_1\) in (E14) gives the actual simplicial map
\[
 \Delta[1]\times\Delta[1]\longrightarrow R_1,
 \qquad (r,t)\longmapsto[\overline r,\gamma_w(t)], \tag{SC1}
\]
where \(\overline r\) denotes the quotient map to \(C_1\).
This notation means the product of two specified simplicial maps,
followed by the smash quotient; it is not merely a formula on
geometric realizations.

\subsubsection{The domain circle and the three bands}

Let \(S=\partial\Delta[2]\), pointed at vertex \(v_0\).
Write its oriented edges as
\[
 a=e_{01}:v_0\to v_1,\qquad
 b=e_{12}:v_1\to v_2,\qquad
 c=e_{02}:v_0\to v_2.
\]
Define
\(F:S\wedge\Delta[1]_+\to R_1\) by the following maps on its
three edge products:
\[
 \begin{array}{c|c}
 a\times\Delta[1]&E(\overline r)\\
 b\times\Delta[1]&[\overline r,\gamma_w(t)]\\
 c\times\Delta[1]&W(\overline r).
 \end{array} \tag{SC2}
\]
At every endpoint of an edge the circle coordinate is the basepoint.
Thus the three maps agree on all vertex products and define an
actual pointed simplicial map.  Its two parameter restrictions are
literally the same map \(\lambda_S:S\to R_1\): they send
\(a\) to \(E\), and both \(b,c\) to \(W\).  The positively
oriented geometric traversal \(a+b-c\) has value
\(E*V_t*W^{-1}\).  This is exactly (E15), using one third of
the traversal for each edge.  No triangulation of the target or
return map to \(R_1\) has entered the construction.

The free-spectrum and free-right-module adjunction therefore gives
\[
 P_S=F_1S\wedge R,\qquad
 \lambda:P_S\to R,\qquad
 f:P_S\otimes\Delta[1]\to R,
              \qquad f|_{\{0,1\}}=\lambda. \tag{E18}
\]
We now give a finite certificate for the weak arrow \(\lambda\).
In particular its use as the left arrow of a hammock is justified
by finite diagrams in this very model.

\subsubsection{The triangle that cancels the returning edge}

Adjoin to \(S\) an additional edge
\(a':v_0\to v_1\) and a two-simplex \(\tau\) with faces
\[
                 d_0\tau=b,\qquad d_1\tau=c,
                 \qquad d_2\tau=a'. \tag{SC3}
\]
Call the resulting finite pointed simplicial set \(T\).
The inclusion \(i:S\to T\) is the pushout of
\(\Lambda^2_2\hookrightarrow\Delta[2]\): its two existing
faces are exactly \(b,c\).  The original edge \(a\) is retained
as a distinct edge; it is not identified with \(a'\).

Let \(S_0\subset T\) be the two-edge circle with edges
\(a,a'\) and vertices \(v_0,v_1\).  Its inclusion
\(i_0:S_0\to T\) is also a finite composition of horn
extensions.  First add \(v_2\) and \(c:v_0\to v_2\) by
\(\Lambda^1_0\hookrightarrow\Delta[1]\), which retains the
initial vertex.  Then attach \(\tau\) along the faces
\(c,a'\), adding \(b\), by
\(\Lambda^2_0\hookrightarrow\Delta[2]\).

There is a simplicial map \(u:T\to R_1\) given by
\[
 u(a)=E,\quad u(b)=u(c)=W,\quad u(a')=*,\quad
                             u(\tau)=s_0W. \tag{SC4}
\]
Its face equations follow from
\[
             d_0s_0W=W,\quad d_1s_0W=W,
             \quad d_2s_0W=s_0d_1W=*.
\]
Consequently \(ui=\lambda_S\), and \(ui_0\) is the map
which is \(E\) on \(a\) and constant on \(a'\).
This checks precisely how the edge carrying \(E\) survives the
triangle with its third edge degenerate.

\subsubsection{A second finite span to the minimal circle}

The quotient collapsing \(a'\) in \(S_0\) is \(C_1\), but
we do not assume a simplicial inverse to that quotient.  Instead
construct a finite simplicial set \(U\) with a circle
\(C_1\subset U\), as follows.  Starting with \(S_0\), adjoin
an edge \(r:v_1\to v_0\) and a two-simplex \(\tau_r\) with
\[
 d_0\tau_r=r,\qquad d_1\tau_r=s_0v_0,
                      \qquad d_2\tau_r=a'. \tag{SC5}
\]
This is the horn extension \(\Lambda^2_0\).  Next adjoin a
loop edge \(\ell:v_0\to v_0\) and a two-simplex
\(\tau_a\) with
\[
 d_0\tau_a=r,\qquad d_1\tau_a=\ell,
                      \qquad d_2\tau_a=a. \tag{SC6}
\]
This is \(\Lambda^2_1\).  Thus
\(j_0:S_0\hookrightarrow U\) is a composition of two finite
horn extensions.

Starting instead with the one-vertex circle whose edge is \(\ell\)
gives the same \(U\).  Add \(v_1\) and \(r:v_1\to v_0\)
by \(\Lambda^1_1\hookrightarrow\Delta[1]\), which retains
the terminal vertex \(v_0\).  Add \(\tau_a\) along its faces
\(r,\ell\), adjoining \(a\), by \(\Lambda^2_2\).  Then
add \(\tau_r\) along \(r,s_0v_0\), adjoining \(a'\), by
\(\Lambda^2_2\).  This proves directly that
\(j_1:C_1\hookrightarrow U\) is a finite composition of horn
extensions as well.  In these assertions the convention is
\(\Lambda^n_k=\bigcup_{i\ne k}d_i\Delta[n-1]\); the faces
(SC5)--(SC6) verify every index.

Define \(v:U\to R_1\) by
\[
 v(a)=v(\ell)=E,\quad v(a')=v(r)=*,\quad
       v(\tau_r)=*,\qquad v(\tau_a)=s_1E. \tag{SC7}
\]
Here
\(d_0s_1E=s_0d_0E=*\), \(d_1s_1E=E\), and
\(d_2s_1E=E\).  Thus all faces match, and the exact equalities
of maps are
\[
              ui_0=vj_0,\qquad vj_1=E:C_1\to R_1.
              \tag{SC8}
\]
The two spans are now fully specified:
\[
                 S\xrightarrow{i}T\xleftarrow{i_0}S_0
                    \xrightarrow{j_0}U\xleftarrow{j_1}C_1.
                    \tag{SC9}
\]
Each of their four arrows is a specified finite sequence of horns.

\subsubsection{The module certificate and its inverse word}

For a finite pointed simplicial set \(Z\), put
\(P_Z=F_1Z\wedge R\).  Apply this functor to (SC9), keeping
the same letters for the resulting module arrows.  Each horn
extension becomes a pushout of a free-module generating acyclic
cofibration of type \(FI_\Lambda\) in (FC3).
The standard map
\[
          \lambda_0:P_{C_1}=F_1S^1\wedge R\longrightarrow R
\]
has the finite Hovey--Shipley--Smith factorization
\(\lambda_0=(r_0\wedge R)(c_0\wedge R)\), described below:
\(c_0\wedge R\) is a specified generating acyclic map and
\(r_0\wedge R\) has its finite cylinder retraction certificate.
The adjoints of \(u,v\) in (SC4), (SC7), denoted by the same
letters, satisfy
\[
                  ui=\lambda,\qquad ui_0=vj_0,
                  \qquad vj_1=\lambda_0. \tag{SC10}
\]
They are actual equalities of right-module maps.

In the localization at these finite weak arrows, (SC10) gives
\[
 \lambda=\lambda_0j_1^{-1}j_0i_0^{-1}i,\qquad
 \mu=i^{-1}i_0j_0^{-1}j_1\lambda_0^{-1}:R\longrightarrow P_S.
 \tag{SC11}
\]
Every inverse in this expression is an inverse of one of the
explicitly certified arrows.  Substitution and cancellation give
\(\mu\lambda=\mathrm{id}_{P_S}\) and
\(\lambda\mu=\mathrm{id}_R\).  These cancellations, together
with the commuting triangles (SC10), are finite inverse diagrams;
they are a certificate in the finite-cell model, not an existence
claim for an unrecorded inverse.  Equivalently, two-out-of-three
along the two finite spans first proves that \(v\), then
\(ui_0\), then \(u\), then \(\lambda\) are weak maps.
All objects, arrows, and elementary weak certificates in this
argument have been given finite codes.

\subsubsection{The basepoint path and the geometric unit formula}

For clarity the triangle certificate can also be compared to the
explicit geometric cancellation (E16).  In barycentric coordinates
\((t_0,t_1,t_2)\) on \(\tau\), realization of (SC4) has value
\(W(t_2)\).  The boundary traversal from \(v_1\) through
\(v_2\) to \(v_0\) has
\(t_2=\min(2r,2-2r)\).  Linear deformation of that path to the
edge \(a'\), with its endpoints fixed, gives
\[
              W\bigl((1-s)\min(2r,2-2r)\bigr). \tag{SC12}
\]
The continuous two-parameter homotopy
\[
 W\!\left((1-h)\min(2r,2-2r,1-s)
           +h(1-s)\min(2r,2-2r)\right),\quad 0\le h\le1,
 \tag{SC13}
\]
joins (E16) to (SC12), relative to \(s=0,1\) and \(r=0,1\).
The argument of \(W\) lies in \([0,1]\) throughout.  The edge
\(a\) remains fixed as \(E\).  The second span carries only
this \(E\) and constant edges; the geometric reparametrization
to the single circle is (E17).  Hence the basepoint comparison
encoded by (SC9)--(SC11) gives the same reduced unit-loop class
as the explicit cancellation used for (E15), through the displayed
relative homotopy.

In the derived endomorphism space the loop is obtained by
precomposing \(f_t\) with the actual inverse word \(\mu\).
The path from the endpoint roof
\((R\leftarrow P_S\xrightarrow{\lambda}R)\) to the identity
roof is the height-one hammock with vertical arrow \(\lambda\),
whose finite certificate is (SC11).  Thus its basepoint is the
identity unit with the prescribed path.  Its reduced additive
coefficient remains \(\gamma_w-\widehat w\), in the orientation
\(a+b-c\).  This is the coefficient \(\eta_1[w]\) in (E24).

The whole construction is effective by finite free-group word
operations, products of finite simplicial sets, the eight horn
attachments in (SC9), and the fixed standard stabilization
certificate.  It uses neither a decision whether \(w=1\) in
\(\pi\), nor a chosen inverse from a homotopy-group isomorphism,
nor a geometric triangulation whose map back to \(R_1\) is
unspecified.

\subsection{The finite stabilization certificate}

Write
\[
 \lambda_0:F_1S^1\longrightarrow F_0S^0
\]
for the adjoint of the identity of \(S^1\).  This is exactly the map
in Hovey--Shipley--Smith, \emph{Symmetric spectra}, Definition 3.4.9,
printed page 181 \cite[Definition~3.4.9, p.~181]{HSS}. Its stable-equivalence property is computed in
Example 3.1.10, page 169.  The source then supplies the factorization
\[
 F_1S^1\xrightarrow{c_0}C\lambda_0
       \xrightarrow{r_0}F_0S^0,
 \qquad \lambda_0=r_0c_0.
\]
Construction 3.1.7, page 168, defines the cylinder by its actual
pushout, defines a section \(s_0:F_0S^0\to C\lambda_0\), and
states the exact identities and homotopy
\[
 r_0s_0=\mathrm{id},\qquad s_0r_0\simeq\mathrm{id}.
\]
Lemma 3.4.10 and its proof on page 182 show that \(c_0\) is a
stable trivial cofibration and exhibit its finite pushout
construction.  The source objects are finite cell spectra: the
sphere and the level-one free circle are finite cell, and this
cylinder is built using the finite simplicial interval and a finite
pushout.

There is a particularly short certificate in the exact generating
set specified in Subsection~\ref{subsec-cycle-finite-codes}.  Definition 3.3.2(2), page
178, includes the boundary map in degree zero:
\[
 j_0:\partial\Delta[0]_+\longrightarrow\Delta[0]_+
       \;=\;(*\longrightarrow S^0).
\]
Consequently the pushout-product identification is
\[
 c_0\mathbin\square j_0=c_0,
\]
using the canonical unit identifications.  Definition 3.4.9 includes
\(c_0\square j_0\) in \(K_0\subset J\).  Thus this is one
specified generating acyclic map, rather than an appeal to an
unspecified factorization of \(\lambda_0\).

For right modules, use the free-module functor
\(T_R(Q)=Q\wedge R\), or equivalently the left-module theorem
for \(R^{\mathrm{op}}\) followed by the symmetry of the ambient
smash product.  Schwede--Shipley, \emph{Algebras and modules in
monoidal model categories}, Theorem 4.1(1), printed page 499 \cite[Theorem~4.1(1), p.~499; proof p.~505]{SS}, gives
the transferred module model structure.  Its proof on page 505
identifies the generating acyclic maps as the free-module images of
the original generating acyclic maps.  The exact factorization is
therefore
\[
 F_1S^1\wedge R
 \xrightarrow{c_0\wedge\mathrm{id}_R}
 C\lambda_0\wedge R
 \xrightarrow{r_0\wedge\mathrm{id}_R}
 F_0S^0\wedge R\cong R.
\]
Its first arrow is the admitted finite generating acyclic extension.
The second retains the section and finite cylinder homotopy after
smashing with \(R\).  This gives the finite certificate required
for the standard stabilization arrow in (E18).

The certificate for the actual domain circle \(S=\partial\Delta[2]\)
is (SC9)--(SC11).  Each arrow in those spans is a recorded finite
horn extension, and the last arrow is precisely the standard
stabilization certified here.  Their commuting triangles retain
the literal endpoint map of (E18).

\subsection{Cylinder arrows and the precise hammock diagrams}

Put \(P=F_1S\wedge R\), and let
\[
 p:P\otimes\Delta[1]\longrightarrow P,
 \qquad i_\varepsilon:P\longrightarrow P\otimes\Delta[1]
 \quad(\varepsilon=0,1)
\]
be projection and endpoint inclusion.  These have
\(p i_\varepsilon=\mathrm{id}_P\).  The monotone maps on the
ordered interval
\[
 (s,t)\longmapsto\min(s,t),\qquad
 (s,t)\longmapsto\max(s,t)
\]
define simplicial homotopies between the identity interval map and
its endpoint constants, with the indicated endpoint fixed.
Tensoring with \(P\) gives explicit finite homotopies between
\(i_\varepsilon p\) and the identity.  Thus these arrows have the
finite cylinder certificates specified in Subsection~\ref{subsec-cycle-localization}.  They
remain maps of right \(R\)-modules.

For a parameter edge with endpoint maps \(f_i^0,f_i^1:P\to R\)
and total map \(f_i:P\otimes\Delta[1]\to R\), the actual diagrams
are
\[
 \begin{array}{ccccc}
 R&\xleftarrow{\lambda}&P&\xrightarrow{f_i^\varepsilon}&R\\
 \big\Vert&&\big\downarrow i_\varepsilon&&\big\Vert\\
 R&\xleftarrow{\lambda p}&P\otimes\Delta[1]
     &\xrightarrow{f_i}&R.
 \end{array}
\]
The left square commutes because \(p i_\varepsilon=\mathrm{id}\),
and the right square commutes because
\(f_i i_\varepsilon=f_i^\varepsilon\).  Both left arrows are weak
arrows with the explicit certificates just specified.  All vertical
arrows are weak.  The two horizontal columns have opposite
directions, exactly as required for a height-one hammock.

Dwyer--Kan, \emph{Function complexes in homotopical algebra},
Definition 3.1, printed pages 430--431 \cite[Definition~3.1, pp.~430--431]{DKFunctions}, is the exact primary
comparison.  It requires all vertical arrows to be in \(W\), all
leftward horizontal arrows to be in \(W\), equal directions within
a column, and alternating directions between columns.  It defines
faces by deleting rows and degeneracies by repeating rows, followed
by the stated reductions.  The displayed diagram meets each of
these conditions.  Its face obtained by deleting the top row is
\(b_i\), and the other face is \(a_i\) or \(a_{i+1}\), giving
\[
 \partial e_i^0=b_i-a_i,
 \qquad \partial e_i^1=b_i-a_{i+1}.
\]
Any all-identity column is removed by the source's explicit reduction
rule; retaining unreduced diagrams as finite intermediate codes does
not change these faces after reduction.

At the common endpoint, both maps of the roof are \(\lambda\).
The additional diagram is
\[
 \begin{array}{ccccc}
 R&\xleftarrow{\lambda}&P&\xrightarrow{\lambda}&R\\
 \big\Vert&&\big\downarrow\lambda&&\big\Vert\\
 R&\xleftarrow{\mathrm{id}}&R&\xrightarrow{\mathrm{id}}&R.
 \end{array}
\]
It is another allowed height-one hammock, ending at the identity
roof after reduction.  The finite chain of these edges gives paths
from every \(a_i,b_i\) to that identity.  Thus the claimed
membership in the identity, hence invertible, component is certified
by actual paths.  No general invertibility test for group-ring
objects is being substituted for these paths.

\subsection{Encoding the family as a cycle in the specified hammock model}

For the literal family (E18), take \(J=\Delta[1]\),
\(P=P_S\), and \(N=1\).  Write its vertices as \(0,1\)
and its single edge restriction as \(f_0=f:P\otimes\Delta[1]\to R\).  The roofs
\[
 a_i=(R\xleftarrow{\lambda}P\xrightarrow{f|_i}R),\qquad
 b_i=(R\xleftarrow{\lambda p}P\otimes\Delta^1
                   \xrightarrow{f_i}R) \tag{E19}
\]
are finite zero-simplices of the hammock endomorphism space of
\(R\), where \(p\) is cylinder projection.  Inclusion at either
end of the cylinder gives a commuting height-one hammock:
\[
 e_i^0:a_i\longrightarrow b_i,
 \qquad e_i^1:a_{i+1}\longrightarrow b_i. \tag{E20}
\]
Its vertical nonidentity arrow is the corresponding endpoint
inclusion \(P\to P\otimes\Delta^1\).  Projection and endpoint
inclusions are finite homotopy equivalences with their standard
cylinder contractions.  The left arrows in (E19) are therefore
allowed negative arrows with explicit certificates.  The right
squares commute because \(f_i\) restricts to its endpoint maps;
the left squares commute because \(p\) restricts to the identity.

Since \(a_0=a_N=(R\leftarrow P\to R)\) has both maps equal to
\(\lambda\), the vertical map \(\lambda:P\to R\) supplies a
height-one hammock from \(a_0\) to the identity roof.  The edges
(E20) then supply finite paths from every \(a_i,b_i\) to the
identity.  Consequently all these simplices belong to \(H_1\),
the invertible component submonoid required in the presentation.
This membership has been certified by finite paths, rather than
by a test for invertibility of arbitrary group-ring elements.

The finite chain
\[
 c_w=\sum_{i=0}^{N-1}(e_i^0-e_i^1)\in C_1(H_1)
 \tag{E21}
\]
has boundary
\[
 \partial c_w=\sum_i\bigl((b_i-a_i)-(b_i-a_{i+1})\bigr)
             =a_N-a_0=0.
\]
Apply (E12), include the rank-one bar into the telescope, and define
\[
 z_w=\widetilde Z(c_w)\in Z_2(C^{\mathrm{ab}}). \tag{E22}
\]
This is the promised finite cycle.  Equations (E9), (E19), and (E20)
give every simplex code occurring in it.  Formula (E11), using the
finite paths just described, gives every zero-deck certificate
needed by its boundary calculation.  There is no search for a
vanishing certificate of the input word at any stage.

\subsection{Identification of the coefficient and the zero test}

Jahren's Remark~2.2, p.~249, uses the component
\(Q_1(G)=1+Q_0(G)\) of the identity in the rank-one units.
The actual maps are
\[
 Q_1(G)\longrightarrow\widetilde{GL}_1(QG),\qquad
 BQ_1(G)\longrightarrow F\longrightarrow A(K),
 \tag{E23}
\]
where \(F\) is the homotopy fiber of linearization.  The preceding
calculation on pp.~248--249 identifies the induced map on
\(\pi_2\) with the coinvariant map from
\(\pi_1Q_0(G)\); Lemma~2.3, p.~249, identifies the subspace
coming from the unit with the identity-label summand.
Our roofs (E18)--(E20) are the stable-module representation of the
rank-one loop (E15) with its explicitly fixed basepoint.  Their
comparison with (E23) is given by extension of a stable map
\(S^0\to R\) to the free right module, using the inverse of the
stabilization equivalence \(\lambda\).  Cylinder homotopies give
exactly the height-one hammocks (E20).  Thus their loop is the
specified loop of units under the derived-map comparison, not a
chosen inverse of an abstract isomorphism of groups.

By (E14), the class in \(\pi_1Q_0(G)\) is the stabilization of the
new sphere loop in component \([w]\), translated by subtracting
its basepoint.  Its reduced coefficient is \(\eta_1[w]\), with
no stable \(\mathbb Z/2\) sphere summand.  To check the latter
claim through its actual map, apply \(G\to\pi_0G\).  The edge
\(\gamma_w\) becomes the constant edge at \([w]\), so its reduced
stabilization \(\gamma_w-\widehat w\) maps to zero.  The induced
map \(\pi_1QG\to\pi_1Q(\pi_0G)\) is exactly projection onto
\(H_0(G;\mathbb Z/2)\) in Jahren's natural splitting (4).
Thus the framed summand of this particular representative is zero.  The bar-chain calculation
(E9)--(E13) therefore sends (E22) through the presentation
comparison (E1) to
\[
 [z_w]=\theta_K(\eta_1[w]) \tag{E24}
\]
with the bar orientation convention fixed in (E9).  Using the
opposite conventional orientation changes both sides by the
explicit automorphism \(x\mapsto-x\).

Combining (E24) with the injection (E8) proves the exact equivalence
\[
                         [z_w]=0\text{ in }E(K)
                         \quad\Longleftrightarrow\quad [w]=1\text{ in }\pi.
 \tag{E25}
\]
Every arrow from the input word to the chain in (E22) was specified
as a terminating finite construction.  This is an effective many-one
reduction from the word problem of any fixed finite presentation to
the zero problem in its finite-support two-cycle presentation for
\(K=A\vee S^2\).  Taking a fixed finite presentation with undecidable
word problem gives an undecidable zero problem for this one fixed
\(E(K)\); hence no uniform equality algorithm for the stated class
of finite homotopy models exists.  The use of such a presentation
is Boone's Result~a in \emph{The word problem}, Proceedings of the
National Academy of Sciences 44 (1958), 1061--1065, p.~1061,
DOI 10.1073/pnas.44.10.1061.  The theorem supplies the one fixed
finite presentation; no decision procedure for recognizing which
presentations have this property is required.

The compact PL nine-manifold and its homotopy-equivalence maps are
(PM13)--(PM19).  Its literal forward chain map and the exact inverse
on presented groups are (PM20)--(PM24), so the same zero test applies
to the actually computed cycle \(j_\#z_w\).

\begin{proof}[Proof of Theorem~\ref{thm-concordance-effective-two-cycles}]
The finite complex \(A\), its wedged tetrahedral sphere, the
embedding retaining its simplices, and the triangulated
nine-manifold \(N_{\mathcal P}\) are given by (PM1)--(PM19).
Each step uses finite cell incidences and rational arithmetic.
The maps \(j,r\) satisfy \(rj=\mathrm{id}\) and
\(jr\simeq\mathrm{id}\) through the displayed homotopy.
The extended maximal tree makes \(\overline j\) an actual
simplicial map of the retained reduced models.  Thus (PM20)--(PM22)
give a computable chain map \(j_\#\), including its action on
every finite horn, hammock and deck certificate.  Put
\(z_w^N=j_\#z_w\), with \(z_w\) defined by (E14)--(E22).
The finite constructions (SC1)--(SC13) and the bar boundary
calculation (E9)--(E13) supply all the asserted validity data.

The new regular summand in (E2), the orbit isomorphism (E5), and
the naturality identity (E7) inject
\(\mathbb Z[\pi\setminus\{1\}]\) into the full corrected
coefficient quotient.  Equations (E23)--(E24) identify the actual
cycle with \(\theta_K(\eta_1[w])\), with zero framing
coordinate.  The inverse maps between the ordinary and enriched
quotients are (B19d) and (B21)--(B23), so this identity holds
in the literal quotient (E1).  It follows that \([z_w]=0\)
is equivalent to \(w=1\).

The maps on presented groups induced by \(j\) and \(r\) are
(PM23)--(PM24).  Their two composites are the identity, by the
specified retraction and homotopy and the natural Whitehead
comparison.  Hence \([j_\#z_w]=0\) is equivalent to
\([z_w]=0\).  The dimension-nine case of
Theorem~\ref{thm-concordance-stabilization} identifies this group
with \(\pi_0P_{\mathrm{PL}}(N_{\mathcal P})\).

Finally choose Boone's one fixed finite presentation with
undecidable word problem \cite[Result~a, p.~1061]{C3Boone1958}.
A zero-decision algorithm for the valid cycle codes of its fixed
\(N_{\mathcal P}\), composed with the terminating construction
\(w\mapsto z_w^N\), would decide that word problem.  This
contradicts the stated property of the fixed presentation.
\end{proof}

\subsection{The regular coefficient and prior human word reductions}

Nabutovsky--Weinberger, \emph{Algorithmic Aspects of Homeomorphism
Problems}, Proposition 0.1 and its construction on the first page of the author preprint \cite[Proposition~0.1 and its construction, author p.~1]{C3NWHomeo}, adjoin a sphere-product summand with regular
coefficient module \(\mathbb Z[\pi]\), then use surgery on the
word coefficient \((g-2e)\eta_e\).  Their displayed resulting
module is \(\mathbb Z[\pi]/\mathbb Z[\pi](g-2e)\).
Their method already uses the regular sphere coefficient and a
reduction of the group word problem to a geometric problem.

The common coefficient has an explicit comparison.  Write their
sphere lifts as \(\eta_a^{\mathrm{NW}}\), and those in (E2) as
\(\eta_a^K\).  Define
\[
 I\!\left(\sum_a n_a\eta_a^{\mathrm{NW}}\right)
       =\sum_a n_a\eta_a^K,\qquad
 I^{-1}\!\left(\sum_a n_a\eta_a^K\right)
       =\sum_a n_a\eta_a^{\mathrm{NW}}.
\]
Both composites fix every basis vector, and
\(I(\tau\eta_a^{\mathrm{NW}})=\eta_{\tau a}^K
=\tau I(\eta_a^{\mathrm{NW}})\).  Thus this is the specified
\(\mathbb Z[\pi]\)-module isomorphism.  For (E2), the inclusion
\(A\to K\) and the retraction \(K\to A\) retain the old summand
and make the naturality identity (E7) available.  On the new labeled
coinvariants the actual additional maps are
\[
 [\eta_a^K[g]]\longmapsto[a^{-1}ga],\qquad
 [h]\longmapsto[\eta_e^K[h]],
\]
whose inverse identities were verified in (E5).  The subsequent
morphism is \(\theta_K\), with literal representative (E22) and
identity (E24).  These formulas specify the continuation to this
particular two-cycle presentation.

Nabutovsky--Weinberger also give word-dependent higher-cycle
vanishing tests in \emph{The Fractal Nature of Riem/Diff I}, the
fifty-page author version, sections 15 and 17.3, pp.~33 and 38--39 \cite[\S\S15 and 17.3, author pp.~33 and 38--39]{C3NWFractal}.
Their regular-coefficient and word-to-cycle methods retain that
human credit.  The finite-cell, hammock, bar and abelian-cover
formulas (E9)--(E24) are the particular chain construction proved here.
\space
\section{Higher comparison over every o-minimal real closed field}
\label{sec-concordance-all-field-higher-comparison}

Barton--Commelin provide the all-field closed-by-proper pushouts
and homotopy extension used in the compact resolution
\cite[Propositions~6.17, 8.5--8.6, 9.28 and 9.31,
pp.~29--30, 47--48, 60 and 63--64]{BartonCommelin2021}.
Kocel-Cynk--Paw{\l}ucki--Valette supply the generic
\(\mathcal C^1\) boundary-extension input
\cite[Lemma~2.4 and its proof, pp.~102--103]{KocelCynkPawluckiValette2019}.
Mn\"ev's finite PL configurations, colorings and full-product
coning provide the geometric framework
\cite[Propositions~4--5, Lemma~3, Propositions~25--26,
35--36 and 57, and Lemmas~6 and 8]{Mnev2007Fragmentation}.
Shiota's Hauptvermutung identifies compact polyhedra with a
finite list of specified subpolyhedra
\cite[Theorem~2.1, p.~5]{Shiota2010PL}.
The marked splitting, the finite coordinate clocks, the compact
metric resolution, the explicit graph deformation, and the exact
relative all-field assembly are proved below. In particular, the
extension of the coloring argument to definable input is verified
by its inverse-image identities.

Write \(I=[0,1]\), \(N=B\times I\), \(A_0=B\times\{0\}\)
and \(A_1=B\times\{1\}\). A \(q\)-simplex of
\(P_{\rm def}(B)\) is a continuous definable homeomorphism
\[
 N\times\Delta^q\longrightarrow N\times\Delta^q,\qquad
             (x,p)\longmapsto(U_p(x),p),
\]
fixing \(A_0\times\Delta^q\) pointwise and preserving
\(A_1\times\Delta^q\). Its inverse is continuous and definable.
The subgroup \(P_{\rm PL}(B)\) consists of the jointly PL total
maps. Faces and degeneracies are pullbacks along the affine
simplex maps. Compact means closed, bounded and definable.
An ordinary integer means an integer in the external finite
combinatorial indexing, interpreted in the field.

We use cube representatives as well. The Moore description of
a simplicial group represents a class by a simplex whose faces
are the identity; its nullhomotopy is a simplex with the given
cycle on one face and the identity on the others
\cite[Theorem~16.6, p.~65; Theorem~17.1 and
Propositions~17.2--17.4, pp.~67--69]{May1967Simplicial}.
Choose fixed finite rational PL ball charts
\(\eta_k:I^k\to\Delta^k\) carrying boundary to boundary.
For a nullhomotopy choose the next chart as a map of pairs:
it carries the initial cube face to the distinguished simplex
face and agrees there with the chosen \(\eta_k\). To make this
choice, extend the boundary map across the complementary boundary
balls using fixed PL ball charts and coning, then cone the entire
boundary from interior points. All these standard polyhedral
balls and finite subdivisions are rational.
The actual pullback is
\[
        \widetilde U(x,p)=U(x,\eta_k(p)),\qquad
        (x,p)\longmapsto(\widetilde U(x,p),p).
\]
Pullback by \(\eta_k^{-1}\) is its inverse. Restricting to the
finite simplices of either PL chart and gluing along their common
faces gives the same simplicial family. Thus a based cube is
the identity on its whole parameter boundary, and a filling
prescribes its cycle on the initial face and the identity on
the other faces. These pullbacks preserve the full parameter
projection, every spatial mark, and both jointly PL and definable
total-family conditions.

\begin{theorem}[All-field PL--definable comparison]
\label{thm-concordance-pl-definable-all-fields}
Let \(M\) be any fixed o-minimal expansion of a real closed field,
and let \(B\) be a closed compact PL manifold over that field.
The inclusion of the simplicial concordance groups
\begin{equation}
                 P_{\mathrm{PL}}(B)\longrightarrow
                 P_{\mathrm{def}}(B)
 \label{eq:pl-def-115}
\end{equation}
is a weak equivalence. In particular it induces a bijection on
components and isomorphisms on every positive homotopy group at
every basepoint. Both groups use finite total parameter families;
the PL families are jointly PL, the definable families jointly
continuous and definable, and every map preserves the full
parameter projection and fixes the bottom pointwise.
\end{theorem}
\sourcecredit{\citet[Theorem~16.6, p.~65; Theorem~17.1 and
Propositions~17.2--17.4, pp.~67--69]{May1967Simplicial}.
The theorem is also \cite[Theorem~1.1]{IVA_PLComparison2026}, where \(B\) may also have boundary.}

\paragraph{Proof organization.}
First factor a family into two spatially Lipschitz families using
finite variation clocks. Resolve the graph family by finitely many
compact parameter cubes and a finite fiberwise join, retaining the
literal parameter boundary. A fixed-point formula then replaces
parameter variation by variation supported in finite small balls.
Split those balls along the marked seams and obtain literal
product prisms. A common ambient change and full-product coning
give the PL endpoint while preserving all parameters.
For injectivity, the coefficient comparison
Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}
first makes the exact PL boundary algebraic; this supplies the
ordinary-integer bounds needed by the relative all-field construction.

\subsection{Finite variation and marked spatial factors}
Lemmas~\ref{lem-concordance-finite-spatial-regularization}, \ref{lem-concordance-compact-metric-resolution}
and~\ref{lem-concordance-finite-join-resolution} come from Theorems~3.1 and~1.1 and the first part of
Theorem~4.1 of \cite{IVA_LipschitzResolutions2026}, where they are proved, together with the first
assertion of Proposition~\ref{prop-concordance-relative-hausdorff-regularization}.
\begin{lemma}[Finite spatial regularization with fixed marks]\label{lem-concordance-finite-spatial-regularization}
Let $M$ be an o-minimal real closed field, let $X$ be a compact
finite PL polyhedron, and fix finitely many marked subpolyhedra.
Let $P=[0,1]^k$ and let $U_p:X\to X$ be a jointly continuous
definable family of homeomorphisms preserving the marks and
equal to the identity for $p\in\partial P$. There are jointly
continuous definable families of homeomorphisms $r_p,s_p$,
preserving the marks and equal to the identity on $\partial P$,
such that
\begin{equation}
 U_p=s_pr_p^{-1},
 \label{eq:pl-def-1}
\end{equation}
and both families have one common uniform spatial Lipschitz
bound. If $U$ fixes a marked subpolyhedron pointwise, both factors
fix it pointwise. The construction uses any fixed finite
target dimension.

\end{lemma}
\sourcecredit{Coste supplies o-minimal monotonicity and the uniform finite and compactness inputs: \citet[Theorem~2.1 and proof, pp.~15--17; Theorems~2.9--2.10, p.~19; Theorem~4.4 and proof, pp.~42--44]{CosteHardt}. The marked variation clocks and factorization are constructed and proved here.}

\begin{proof}
Use maximum norms.

\textbf{Finite variation and its stability.}\quad
For a definable family of continuous scalar functions on
$[0,1]$, o-minimal monotonicity gives an ordinary finite
uniform bound $N$ for the number of monotonicity intervals.
For each member $f$ and $0\le t\le1$ its variation is exactly
\begin{equation}
 V_f(t)=
 \max_{0=t_0\le t_1\le\cdots\le t_N=t}
       \sum_{\nu=1}^N|f(t_\nu)-f(t_{\nu-1})|.
 \label{eq:pl-def-2}
\end{equation}
Repeated partition points are allowed. A partition by the
monotonicity intervals realizes the ordinary variation, so
the displayed finite maximum is exact. It is definable,
and its maximum exists by definable compactness. Comparison
on the same partition gives
\begin{equation}
 |V_f(t)-V_g(t)|\le2N\|f-g\|_\infty.
 \label{eq:pl-def-3}
\end{equation}
For a finite vector of $d$ scalar functions, sum their
variations; the comparison constant is then $2dN$.
Variation is additive on adjacent intervals, and hence
\begin{equation}
 \|f(v)-f(u)\|_\infty\le V_f(v)-V_f(u)
 \quad(0\le u\le v\le1).
 \label{eq:pl-def-4}
\end{equation}
The variation depends jointly continuously on the parameters
and on $t$. To check the endpoint variable, apply \eqref{eq:pl-def-3}
to the rescaled lines $z\mapsto f(tz)$ on the fixed unit
interval. Definable uniform continuity on a compact product
gives the required uniform convergence of these lines.
These arguments work over every o-minimal real closed field.

\textbf{The mixed coordinate-clock induction.}\quad
Let $C=[0,1]^n$, and let
$E:C\times P\to[0,1]^a$ be any continuous definable vector
map. Begin with
\[
 \chi^0_p=\mathrm{id}_C,\qquad
 F^0(x,p)=(x,E(x,p)).
\]
At stage $i$, suppose the vector
$F^{i-1}=(\chi^{i-1},E\chi^{i-1})$ is uniformly Lipschitz
in every already processed coordinate $x_j$, $j<i$.
Fix the other coordinates and $p$ as a profile $b$, and
write $f_b(t)$ for its $i$th coordinate line. Define
\begin{equation}
 A_b(t)=t+V_{f_b}(t),\qquad
 D_b=A_b(1),\qquad
 \xi_b(u)=A_b^{-1}(D_bu).
 \label{eq:pl-def-5}
\end{equation}
The function $A_b$ is continuous and strictly increasing;
$A_b(v)-A_b(u)\ge v-u$. Its inverse exists and depends
jointly continuously on the profile. Replace $x_i$ by
$\xi_b(x_i)$, leaving all other coordinates and $p$ fixed,
to obtain a parameter-preserving homeomorphism $\Psi_i$.
Its inverse changes that coordinate to $A_b(x_i)/D_b$.
Both maps preserve each coordinate face. Set
\[
 \chi^i=\chi^{i-1}\Psi_i,\qquad
 F^i=F^{i-1}\Psi_i.
\]

Here is the needed mixed estimate. Let two profiles $b,c$
differ in a previously processed coordinate by $\delta$,
with old Lipschitz bound $K$. If the vector has $d$
components and its line monotonicity bound is $N$, put
$C_0=2dN$. Formula \eqref{eq:pl-def-3} gives
\[
 \sup_t|A_b(t)-A_c(t)|\le C_0K\delta,\qquad
 |D_b-D_c|\le C_0K\delta.
\]
For $h=\xi_b(u)$ and $h'=\xi_c(u)$,
\[
 |A_c(h)-A_c(h')|\le2C_0K\delta.
\]
Using \eqref{eq:pl-def-4} to control the change along the old line,
rather than assuming that line was Lipschitz, yields
\begin{equation}
 \|f_b(h)-f_c(h')\|_\infty
       \le(1+2C_0)K\delta.
 \label{eq:pl-def-6}
\end{equation}
For a change in the new coordinate $u$,
\begin{equation}
 \|f_b(\xi_b(u))-f_b(\xi_b(u'))\|_\infty
       \le D_b|u-u'|.
 \label{eq:pl-def-7}
\end{equation}
The heights $D_b$ have a uniform bound by finite variation
and bounded coordinate ranges. Thus the induction preserves
all earlier coordinate estimates and adds the new one.
After $n$ stages, changing coordinates one at a time proves
uniform global spatial Lipschitz bounds for both $\chi$
and $E\chi$. The evolving domain map is included in the
vector throughout; omitting it would not prove a bound
for the first factor.

If all vector components have standard bounded ranges,
these final constants have standard integer bounds.
Each line variation is bounded by its range times the
ordinary finite monotonicity count. Equations \eqref{eq:pl-def-6}--\eqref{eq:pl-def-7}
then involve only finitely many ordinary numerical operations.
In particular this conclusion holds on a fixed standard
unit-cube model. No integer is chosen larger than an
arbitrary infinite field element.

If $E_p=\mathrm{id}_C$ for $p\in\partial P$ and $a=n$,
then on this boundary the evolving vector is $(x,x)$.
Each processed line has variation $2t$, so $A_b(t)=3t$,
$D_b=3$, and $\xi_b(u)=u$. Hence every clock fixes the
parameter boundary pointwise.

\textbf{A PL cubical model with all marks.}\quad
Triangulate $X$ compatibly with the finite marks and number
the vertices by $1,\ldots,v$. For the standard realization
of the abstract complex $K$, set
\begin{equation}
 Q=\{z\in[0,1]^v:
       \operatorname{supp}(z)\in K,\ \max_i z_i=1\}.
 \label{eq:pl-def-8}
\end{equation}
It is the finite union of the coordinate faces
$z_i=1$, $z_j=0$ for $j\notin\sigma$, where
$\sigma\in K$ and $i\in\sigma$. A marked subcomplex is
the corresponding union of such faces.

There is a PL homeomorphism $b:X\to Q$ preserving these
marks. On the barycentric subdivision of the standard
realization, send the barycenter of $\sigma$ to its
characteristic vector $\mathbf1_\sigma$ and extend
affinely over chains. These chains give the usual
monotone-coordinate triangulations of the displayed
coordinate faces, and agree on their intersections.
They triangulate all of $Q$. Thus this is a finite
PL homeomorphism. One may check the underlying topology
also by $z\mapsto z/\sum z_i$ and
$\lambda\mapsto\lambda/\max\lambda_i$, but those rational
maps are not the conjugacy used here. The map $b$
and its inverse are Lipschitz on their finite polyhedra.

\textbf{Extending a vector map, not homeomorphisms.}\quad
Conjugate $U$ to $U^Q$ on $Q$. On the closed polyhedral
subcomplex
\[
 Z=(Q\times P)\cup(C\times\partial P),
 \qquad C=[0,1]^v,
\]
prescribe $U^Q$ on the first piece and the identity on the
second. The prescriptions agree and define a continuous
definable map $E_0:Z\to C$.

Take a finite compatible triangulation of $C\times P$ and
barycentrically subdivide so that $Z$ is full. On a simplex,
let $\alpha(w)$ be the sum of its barycentric weights at
vertices lying in $Z$. If $\alpha>0$, let $q(w)$ be the
normalized barycentric sum of those vertices. Fullness
ensures $q(w)\in Z$. For a fixed $c\in C$, put
\begin{equation}
 E(w)=\alpha(w)E_0(q(w))+(1-\alpha(w))c
      \quad(\alpha(w)>0),\qquad E(w)=c\quad(\alpha(w)=0).
 \label{eq:pl-def-9}
\end{equation}
The formulas agree on shared faces and extend $E_0$.
They are continuous at $\alpha=0$ because $E_0$ is bounded;
their values lie in the convex cube $C$.

Apply the coordinate clocks to this vector map. They
preserve every coordinate face, hence $Q$ and every mark.
Their restrictions to $Q$ are homeomorphisms. Define
\begin{equation}
 r_p=b^{-1}\chi_pb,\qquad s_p=U_pr_p.
 \label{eq:pl-def-10}
\end{equation}
Since $E=U^Q$ on $Q$, the spatial bounds for $\chi$ and
$E\chi$ give the required bounds for $r,s$ after fixed
PL conjugation. They satisfy \eqref{eq:pl-def-1}, preserve all marks,
and are identity on the parameter boundary. If $U$ fixes a mark pointwise, then on every coordinate face of
that mark the extension $E$ is the identity.  Inductively, the evolving
vector on the face is $(\mathrm{id},\mathrm{id})$.  Along any coordinate
free on that face its variation is $2t$, hence its normalized clock is
$(t+2t)/3=t$.  A coordinate fixed by the face stays at its endpoint.
Every clock therefore fixes the face pointwise.  Thus $r=s=\mathrm{id}$
on every pointwise fixed mark.
The total maps and their inverses are jointly continuous;
this also follows from the continuous bijection of compact
definable products. This proves the factorization.

\end{proof}

\subsection{Finite compact metric resolutions}
\begin{lemma}[A uniform spatial family has a finite compact Lipschitz parameter resolution]\label{lem-concordance-compact-metric-resolution}
Let \(M\) be an arbitrary o-minimal expansion of a real closed field, let
\(P\subset[0,1]^k\) be a nonempty compact definable set, and let
\[
 F:P\times[0,1]^n\longrightarrow[0,1]^r
\]
be continuous and definable. Use maximum norms. Suppose
\begin{equation}
 \|F(p,x)-F(p,x')\|_\infty\le K_0\|x-x'\|_\infty
 \quad(p\in P,\ x,x'\in[0,1]^n)
 \label{eq:pl-def-39}
\end{equation}
for some \(K_0\in M_{\ge0}\). There are standard integers
\(J,D,C_\phi,C\), a compact set
\[
 K=\{1,\ldots,J\}\times[0,1]^D,
\]
and a continuous definable surjection \(\phi:K\to P\), such that
\(\phi\) is \(C_\phi\)-Lipschitz and
\begin{equation}
 (z,x)\longmapsto F(\phi(z),x)
 \quad\hbox{is }C(1+K_0)\hbox{-Lipschitz}.
 \label{eq:pl-def-40}
\end{equation}
The standard integers may depend on the given definable family; no
uniformity across all formulas or all parameter values of an additional
unfixed family is claimed.

Consequently every Hausdorff-continuous definable family of nonempty
compact subsets \(C_p\subset[0,1]^n\), with compact definable parameter
set \(P\subset[0,1]^k\), has a compact Lipschitz resolution with standard
integer projection and Hausdorff constants.
\end{lemma}
\sourcecredit{\citet{KocelCynkPawluckiValette2019}.}

\begin{proof}
The only external differentiable input is the generic
\(\mathcal C^1\) boundary-extension claim in the proof of Lemma 2.4 of
Kocel-Cynk--Pawlucki--Valette \cite{KocelCynkPawluckiValette2019},
printed pp.~102--103, DOI \(10.4153/CMB-2018-030-x\).
Its introduction, printed p.~99, explicitly permits any o-minimal
expansion of any real closed field. The claim says that a definable
\(\mathcal C^1\) scalar function on \(W\times(0,1)\), where \(W\) is
open, with bounded derivative in the last variable, extends
\(\mathcal C^1\) to \(W\times[0,1)\) after deleting a closed nowhere
dense subset of the boundary parameter set \(W\). We use this claim,
not an unproved all-field extension of the 2014 Hausdorff-resolution
theorem. We supply the needed version with a nonsmooth exceptional
set explicitly.

\textbf{Generic bounded parameter gradients.}
Let \(U\subset M^d\) be open and definable, and let
\(H:U\times[0,1]^n\to[0,1]^r\) be continuous and definable with the
uniform spatial bound \eqref{eq:pl-def-39}. Choose an open dense definable subset
\(\mathcal D\subset U\times(0,1)^n\) on which all components of \(H\)
are \(\mathcal C^1\). By dimension of fibers, after removing a closed
nowhere dense subset of \(U\), each fiber
\(\mathcal D_t\) is dense in \((0,1)^n\).
We claim that, after deleting a further closed nowhere dense subset,
all the sets
\begin{equation}
 \left\{\frac{\partial H_j}{\partial t_i}(t,x):
                   x\in\mathcal D_t\right\}
 \quad(1\le i\le d,\ 1\le j\le r)
 \label{eq:pl-def-41}
\end{equation}
are bounded.

It suffices to rule out an open parameter set \(W\) where one of
these sets is unbounded. Definable choice, followed by a finite
\(\mathcal C^1\) cell decomposition with the parameter coordinates
first, gives, after shrinking \(W\), a definable \(\mathcal C^1\) map
\(\alpha(t,s)\) on \(0<s<\epsilon(t)\), with
\((t,\alpha(t,s))\in\mathcal D\), whose selected parameter derivative
has absolute value tending to infinity as \(s\to0\).
For example, choose its absolute value greater than \(1/s\) before
the cell refinement. The bounded curve \(\alpha(t,s)\) has a
definable limit \(a(t)\in[0,1]^n\); shrink \(W\) so \(a\) is
\(\mathcal C^1\).

After one more finite refinement, one spatial coordinate
\(\alpha_l\) has nonzero \(s\)-derivative of fixed sign and dominates
all the other absolute \(s\)-derivatives. Such a nonzero coordinate
exists, since an eventually constant curve could not carry a
derivative tending to infinity. Write
\[
 v=\varepsilon_l(\alpha_l(t,s)-a_l(t))>0,
 \qquad \varepsilon_l\in\{1,-1\}.
\]
Inverting this coordinate gives a \(\mathcal C^1\) map
\(\widetilde\alpha(t,v)\) for \(0<v<\beta(t)\), with \(\beta>0\)
definable and \(\mathcal C^1\), and
\[
 \left|\frac{\partial\widetilde\alpha_i}{\partial v}\right|
 \le1\quad(1\le i\le n).
\]
Set \(b(t)=\beta(t)/(2(1+\beta(t)))\) and
\(\gamma(t,u)=\widetilde\alpha(t,b(t)u)\), \(0<u<1\).
Then \(|\partial\gamma_i/\partial u|\le1\), the image still lies in
\(\mathcal D\), and the selected parameter derivative still tends
to infinity at \(u=0\). Apply the cited generic boundary-extension
claim to every component of \(\gamma\). They extend
\(\mathcal C^1\) at generic boundary parameters. The function
\(h(t,u)=H_j(t,\gamma(t,u))\) is \(\mathcal C^1\), and
\[
 \left|\frac{\partial h}{\partial u}\right|\le nK_0.
\]
Apply the same claim to \(h\). At a parameter where all these
extensions are \(\mathcal C^1\), the chain rule gives
\begin{equation}
 \frac{\partial H_j}{\partial t_i}(t,\gamma(t,u))
 =
 \frac{\partial h}{\partial t_i}(t,u)
 -\sum_{\nu=1}^n
   \frac{\partial H_j}{\partial x_\nu}(t,\gamma(t,u))
   \frac{\partial\gamma_\nu}{\partial t_i}(t,u).
 \label{eq:pl-def-42}
\end{equation}
Every term on the right is bounded as \(u\to0\): the spatial
partials have absolute value at most \(K_0\), and the other
partials extend continuously. This contradicts the choice of
\(\gamma\), proving the claim. All bad-parameter sets are definable;
a definable set with empty interior has nowhere dense closure,
which gives the asserted closed exceptional set. When \(n=0\),
there is no spatial supremum, and the assertion follows directly
from generic \(\mathcal C^1\) regularity.

\textbf{A finite norming collection of parameter gradients.}
On a good open parameter set, define
\[
 \mathcal G_t=
 \{e_1,\ldots,e_d\}
 \ \cup
 \{\nabla_tH_j(t,x):x\in\mathcal D_t,\ 1\le j\le r\}.
\]
For each \(t\), this is a bounded definable subset of \(M^d\).
The number
\[
 A(t)=\sup\{|\det(g_1,\ldots,g_d)|:g_i\in\mathcal G_t\}
\]
is finite and at least \(1\). Definable choice supplies an ordered
tuple \(g_1(t),\ldots,g_d(t)\in\mathcal G_t\) with
\begin{equation}
 |\det(g_1(t),\ldots,g_d(t))|>\tfrac12 A(t).
 \label{eq:pl-def-43}
\end{equation}
For every \(g\in\mathcal G_t\), Cramer's rule then gives
\begin{equation}
 g=\sum_{i=1}^d c_i g_i(t),\qquad |c_i|\le2.
 \label{eq:pl-def-44}
\end{equation}
Indeed, each numerator determinant replaces one selected vector
by another member of \(\mathcal G_t\), so is at most \(A(t)\).

Choose witnesses for the selected gradients. After a finite
parameter refinement, each selected vector is either a fixed
basis vector \(e_l\), or
\(\nabla_tH_{j_i}(t,\lambda_i(t))\), where
\((t,\lambda_i(t))\in\mathcal D\). Off a lower-dimensional
parameter set the \(\lambda_i\) are \(\mathcal C^1\), and the
finite labels \(j_i,l\) are fixed. In the second case put
\(h_i(t)=H_{j_i}(t,\lambda_i(t))\). In the basis-vector case put
\(\lambda_i(t)=0\) and \(h_i(t)=t_l\).
For a differentiable parameter curve \(t=t(u)\), these choices
give the exact formulas
\begin{equation}
 \begin{aligned}
 g_i(t)\cdot\partial_{u_\nu}t
 &=\partial_{u_\nu}h_i
   -\nabla_xH_{j_i}(t,\lambda_i(t))
                  \cdot\partial_{u_\nu}\lambda_i
      &&\text{for a function witness},\\
 g_i(t)\cdot\partial_{u_\nu}t
 &=\partial_{u_\nu}t_l
      &&\text{for a basis witness}.
 \end{aligned}
 \label{eq:pl-def-45}
\end{equation}
Thus it suffices to control the finitely many bounded coordinate
functions \(t,\lambda_i,h_i\); no bound on the size of the original
parameter gradients is required.

\textbf{Standard bounds from the finite coordinate clocks.}
We record the quantitative part of Lemma~\ref{lem-concordance-finite-spatial-regularization} that is used here.
If \(q_0:[0,1]^e\to[0,1]^a\) is continuous and definable, there is
a definable homeomorphism \(\chi\) of the source cube, preserving
every coordinate face, for which \(q=q_0\chi\) is Lipschitz with
a standard integer constant \(L_q\). Apply the coordinate clocks
to \((\operatorname{id},q_0)\). Every component stays in \([0,1]\).
At a stage with \(N\) monotonicity pieces and \(a+e\) components,
the total variation is at most \((a+e)N\), so the new coordinate
bound is at most \(1+(a+e)N\). Previously obtained bounds are
multiplied by at most \(1+4(a+e)N\), by the variation comparison
in Lemma~\ref{lem-concordance-finite-spatial-regularization}. The number of stages and all monotonicity counts are
ordinary finite integers. Starting from the first coordinate
bound therefore gives a standard integer bound. This assertion
does not rely on the field being Archimedean and does not claim
that a field-valued Lipschitz constant can always be rounded to
a standard integer.

\textbf{Resolving one parameter stratum.}
We prove by induction on dimension a slightly stronger statement:
for every definable \(S\subset P\), finitely many compact cube
charts have images in \(\overline S\), cover \(S\), have standard
Lipschitz projection constants, and have pulled \(F\) satisfying
\eqref{eq:pl-def-40}. Zero-dimensional sets are finite; constant charts work,
with spatial bound \(K_0\). The empty set needs no charts.

Decompose a positive-dimensional \(S\) into finitely many
\(\mathcal C^1\) cells. Lower-dimensional cells are covered by
induction. A cell of dimension \(d\) has a definable
\(\mathcal C^1\) parametrization
\[
 p:(0,1)^d\longrightarrow S_0
\]
which is a diffeomorphism onto that cell. Its image is bounded
in \([0,1]^k\), although its derivatives need not be bounded.
Apply the preceding arguments to \(H(t,x)=F(p(t),x)\).
Remove the lower-dimensional exceptional parameter set and
refine so all selected witnesses and their finite labels have
the stated regularity. The images under \(p\) of the removed
sets have dimension less than \(d\), so induction will cover
them.

On each remaining open parameter piece \(W\), form the bounded
graph
\begin{equation}
 \Gamma_\Phi=
 \{(t,p(t),\lambda_1(t),\ldots,\lambda_d(t),
                    h_1(t),\ldots,h_d(t)):t\in W\}.
 \label{eq:pl-def-46}
\end{equation}
All its coordinates belong to unit cubes. Triangulate the compact
closure \(\overline{\Gamma_\Phi}\) compatibly with
\(\Gamma_\Phi\). Take the closures of all simplices whose relative
interiors are mapped into \(\Gamma_\Phi\). These finitely many
closed simplices cover \(\overline{\Gamma_\Phi}\): a compatible
finite triangulation represents the graph by a union of open
simplices, and its closure is the union of their closed
simplices. Parametrize each such closed \(e\)-simplex by a fixed
PL homeomorphism from \([0,1]^e\), and compose with the definable
triangulation map. Apply the preceding coordinate-clock
construction to this finite vector map. The resulting chart
\[
 q:[0,1]^e\longrightarrow\overline{\Gamma_\Phi}
\]
is Lipschitz with a standard integer constant \(L_q\), has the
same image as before, and maps its cube interior into
\(\Gamma_\Phi\). Let \(\phi_q\) be its \(p\)-coordinate.
Its image lies in \(\overline{S_0}\subset P\), and it is
\(L_q\)-Lipschitz.

\textbf{Controlling the entire pulled spatial family.}
Set \(\widetilde F(u,x)=F(\phi_q(u),x)\). This is continuous on
the compact product cube. On the cube interior the coordinate
relations \eqref{eq:pl-def-46} hold. The chart \(q\) is \(\mathcal C^1\) on
a dense open subset. Moreover, for every good \(t\), the spatial
exceptional fiber \((0,1)^n\setminus\mathcal D_t\) has dimension
less than \(n\). Thus its pullback under \(u\mapsto t(u)\) has
dimension less than \(e+n\), by dimension of fibers. On a dense
open subset of the product cube the chart and the composed
function are therefore \(\mathcal C^1\), and all formulas
\eqref{eq:pl-def-44}--\eqref{eq:pl-def-45} apply.

Each coordinate derivative of \(q\) is bounded by \(L_q\).
For a selected function witness, \eqref{eq:pl-def-45} gives
\[
 |g_i(t(u))\cdot\partial_{u_\nu}t|
       \le L_q(1+nK_0);
\]
for a basis witness the bound \(L_q\) suffices. Hence, for every
scalar component of the pulled family,
\begin{equation}
 \left|\frac{\partial\widetilde F_j}{\partial u_\nu}\right|
 \le 2d L_q(1+nK_0),\qquad
 \left|\frac{\partial\widetilde F_j}{\partial x_\mu}\right|
 \le K_0
 \label{eq:pl-def-47}
\end{equation}
on that dense open subset. This remains valid for a chart
simplex of dimension \(e<d\); the spatial exceptional-fiber
bound was imposed for every parameter of \(W\), not merely
for generic parameters of the ambient \(d\)-space.

For clarity, bounded derivatives on such a dense open set imply
the required global Lipschitz bound here. A continuous definable
scalar function on a convex cube, with all coordinate derivatives
bounded on a dense open subset, is Lipschitz with the sum of
those bounds. Given an interior segment direction, project the
lower-dimensional bad set along that direction. Outside a
lower-dimensional set of parallel offsets, a parallel segment
meets the bad set in finitely many points, by dimension of
fibers. Split at those finitely many points, apply the Mean
Value Theorem on the good open intervals, and use continuity
at the splitting points. Arbitrarily small such parallel
translations exist. Pass to the given segment by continuity,
and then to boundary endpoints by interior approximation.
Every partition in this argument is finite and definable;
neither integration nor an ordinary finite mesh is used.
Applying this argument componentwise to \eqref{eq:pl-def-47} proves a
Lipschitz bound
\[
 C_q(1+K_0)
\]
with a standard integer \(C_q\), for example any standard
integer at least \(2edL_q(n+1)+n+1\).

This produces the required charts over \(W\), and the
lower-dimensional induction covers all removed parameter
sets. All resulting images remain in \(\overline S\).
For \(S=P\), their union is therefore exactly \(P\).
Pad lower-dimensional source cubes by unused coordinates to
one common dimension \(D\), and put the finitely many charts
on the distinct integer tags \(1,\ldots,J\). Between different
tags the source distance is at least \(1\), whereas all
projection and function values lie in unit cubes. The
within-chart constants thus give global standard constants
\(C_\phi,C\) as in \eqref{eq:pl-def-40}. This proves the first assertion.

\textbf{Compact-set families and the relative consequence.}
For \(C_p\subset[0,1]^n\), define
\[
 F(p,x)=\operatorname{dist}_\infty(x,C_p),
 \qquad x\in[0,1]^n.
\]
The distance is a definable minimum, belongs to \([0,1]\), is
\(1\)-Lipschitz in \(x\), and is jointly continuous by Hausdorff
continuity of the original family. For nonempty compact
\(A,B\subset[0,1]^n\),
\begin{equation}
 d_H(A,B)=
 \sup_{x\in[0,1]^n}
 |\operatorname{dist}_\infty(x,A)
             -\operatorname{dist}_\infty(x,B)|.
 \label{eq:pl-def-48}
\end{equation}
The upper inequality is the triangle inequality; the reverse
inequality is obtained by evaluating at a point of \(A\) or
\(B\) attaining the directed Hausdorff distance. These
maxima exist by definable compactness. Applying \eqref{eq:pl-def-40} with
\(K_0=1\) and then \eqref{eq:pl-def-48} gives a compact resolution with
standard Hausdorff and projection constants.
\end{proof}

\subsection{Finite joins and the exact parameter boundary}
\begin{lemma}[A universal finite-join resolution]\label{lem-concordance-finite-join-resolution}
Let \(M\) be any o-minimal expansion of a real closed field. All sets, maps, homotopies, compactness assertions, and products below are definable over \(M\). Here compact means definably compact. Let \(f:K\to Y\) be a continuous surjection between compact definable sets. If \(Y\ne\varnothing\) and \(d=\dim Y\), there are a compact definable set \(R\), a continuous surjection \(q:R\to Y\), an integer \(1\le m\le d+1\), and a continuous map
\begin{equation}
 \ell:R\longrightarrow J_m(f),\qquad \pi\ell=q,
 \label{eq:pl-def-29}
\end{equation}
where \(J_m(f)\) is the labeled \(m\)-fold fiberwise join of \(f\). The map \(q\) is universally a definable homotopy equivalence: for every continuous map \(T\to Y\) from a compact definable set, \(R\times_YT\to T\) is a definable homotopy equivalence.

If \(Z\subset Y\) is closed and \(b:Z\to J_a(f)\) is a continuous section of its join projection, the resolution can be enlarged to a compact \(R'\) containing \(Z\) as a closed subspace, with \(q'|_Z=\operatorname{id}_Z\), a universal homotopy equivalence \(q':R'\to Y\), and a map
\begin{equation}
 \ell':R'\longrightarrow J_{m+a}(f),\qquad
 \pi\ell'=q',\qquad \ell'|_Z=b
 \label{eq:pl-def-30}
\end{equation}
(the last equality uses the last \(a\) slots). In particular, for \(Y=P=[0,1]^k\), \(Z=\partial P\), there is a continuous definable \(w:P\to J_{m+a}(f)\) with \(w|_{\partial P}=b\), and \(\pi w\) is definably homotopic to \(\operatorname{id}_P\) relative to \(\partial P\).
\end{lemma}
\sourcecredit{\citet{BartonCommelin2021}.}

\begin{proof}
We use only finite constructions. The required all-field topology is provided by Barton--Commelin \cite{BartonCommelin2021}: Proposition 6.17, printed p.~29, gives existence and pullback stability of closed-by-proper pushouts; Propositions 8.5--8.6, pp.~47--48, give the homotopy extension property for closed embeddings of compact definable sets and the resulting cofibration category, whose weak equivalences are definable homotopy equivalences; Proposition 9.28, p.~60, gives a finite closed splitting filtration for every surjective definable map; Proposition 9.31, p.~63, identifies the proper pushout square used below. No ordinary finite subcover or subdivision by an infinitesimal mesh is invoked.

\textbf{Finite mapping-cylinder facts.}
For maps \(A\xrightarrow{a}E\) and \(A\xrightarrow{b}F\) between compact definable sets, write
\begin{equation}
 D(E\leftarrow A\to F)=
 E\ \cup_a\ (A\times[0,1])\ \cup_b\ F
 \label{eq:pl-def-31}
\end{equation}
for their double mapping cylinder. It is a compact definable space and can be realized as a closed bounded definable set. For completeness, after embedding the three sets in finite coordinate spaces, map the cylinder point \((x,t)\) to
\begin{equation}
 ((1-t)a(x),\,t b(x),\,t(1-t)x,\,t).
 \label{eq:pl-def-32}
\end{equation}
Include the endpoint copies \((e,0,0,0)\), \(e\in E\), and \((0,z,0,1)\), \(z\in F\). For \(0<t<1\), the third coordinate recovers \(x\); at the two ends exactly the identifications in \eqref{eq:pl-def-31} occur. The image is compact and definable, and the induced proper quotient is the required realization. Equivalently, \eqref{eq:pl-def-31} is formed by two closed-by-proper pushouts.

We use two finite homotopy-pushout facts. An objectwise homotopy equivalence between two spans induces a homotopy equivalence of their double mapping cylinders. Also, if \(A\to E\) is a closed embedding, the canonical map from \eqref{eq:pl-def-31} to the ordinary pushout \(E\cup_AF\) is a homotopy equivalence. These are the gluing consequences of the cofibration category in Proposition 8.6: replace a leg by its mapping cylinder, whose free endpoint is a closed cofibration, and apply the gluing lemma for cofibrations. Thus these facts concern finite definable mapping cylinders, not ordinary topological realizations. They also apply after any compact definable base change. Indeed, each of the two endpoint pushouts in \eqref{eq:pl-def-31} is pullback-stable by Proposition 6.17, and a closed embedding remains a closed embedding after base change.

\textbf{The labeled join.}
Embed \(K\) in some \(M^N\). Define \(J_m(f)\) as the image of
\begin{equation}
 \{(s_1,\ldots,s_m)\in K^m:f(s_1)=\cdots=f(s_m)\}
          \times\Delta^{m-1}
 \longrightarrow M^{m(N+1)},\qquad
 (s,t)\longmapsto(t_i,t_i s_i)_{i=1}^m.
 \label{eq:pl-def-33}
\end{equation}
It is compact and definable. A zero-weight slot forgets its \(s_i\). Conversely, any such inactive slots can be completed using one active slot, so this model is exactly the labeled fiberwise join. Its projection \(\pi\) takes the common value \(f(s_i)\) of an active slot. The quotient construction makes \(\pi\) continuous. Adding zero-weight slots gives the usual inclusions among the joins.

\textbf{Induction constructing a universal resolution.}
If \(Y=\varnothing\), then \(K=\varnothing\); use \(R=\varnothing\) and the unique maps. If \(Y\) is nonempty of dimension zero, it is finite; choose one point of each fiber and take \(R=Y\), \(q=\operatorname{id}\), \(m=1\). This case is universal under every base change.

For the induction step, a definable choice section of \(f\) is continuous on a relatively open set \(U\subset Y\) whose closed complement \(C\) has dimension less than \(\dim Y\). This is precisely the dimension-dropping step in Proposition 9.28. Set \(K_C=f^{-1}(C)\) and
\begin{equation}
 E=\overline{s(U)}^{\,K}\cup K_C,\qquad
 A=E\cap K_C=K_C.
 \label{eq:pl-def-34}
\end{equation}
The addition of \(K_C\) avoids needing a separate density assertion. The restriction \(E\to Y\) is proper and onto, and is a homeomorphism over \(U\): the graph of the continuous section is closed over the relatively open set \(U\). Thus the square
\begin{equation}
 \begin{matrix}
 A&\longrightarrow&E\\
 \downarrow&&\downarrow\\
 C&\longrightarrow&Y
 \end{matrix}
 \label{eq:pl-def-35}
\end{equation}
is a pullback and a pushout by Proposition 9.31. The upper arrow is a closed embedding.

If \(C=\varnothing\), simply take \(R=E\), \(q=f|_E\), \(m=1\). Otherwise apply the induction hypothesis to \(K_C\to C\), obtaining
\[
 q_C:R_C\to C,\qquad
 \ell_C:R_C\to J_{m_C}(K_C\to C),\qquad
 m_C\le\dim C+1.
\]
Put \(A'=A\times_CR_C\), and form
\begin{equation}
 R=D(E\leftarrow A'\to R_C).
 \label{eq:pl-def-36}
\end{equation}
All three pieces map to \(Y\), with a common value on each cylinder line; hence they define \(q:R\to Y\). The projection \(A'\to A\) is a homotopy equivalence by the \emph{universal} induction hypothesis. Therefore the map of spans from \eqref{eq:pl-def-36} to \(E\leftarrow A\to C\) is an objectwise homotopy equivalence. The first mapping-cylinder fact compares their double mapping cylinders, and the second compares the latter with \eqref{eq:pl-def-35}. It follows that \(q\) is a homotopy equivalence.

Here is the full universality check. Given compact \(T\to Y\), append a subscript \(T\) to each base change. Pullback stability of the two endpoint pushouts identifies \(R\times_YT\), as a definable space, with
\[
 D(E_T\leftarrow A'_T\to (R_C)_T).
\]
The maps \(A'_T\to A_T\) and \((R_C)_T\to C_T\) are base changes of \(q_C\), so are homotopy equivalences. The map \(A_T\to E_T\) is still a closed embedding, and \eqref{eq:pl-def-35} remains a pushout with lower-right corner \(T\). The same two finite mapping-cylinder facts therefore show \(R\times_YT\to T\) is a homotopy equivalence. No density or section assertion about \(U_T\) is required.

To define \(\ell\), use the point \(e\in E\subset K\) in the first slot on the \(E\)-piece, and use \(\ell_C(r)\) in the remaining \(m_C\) slots on the \(R_C\)-piece. On a cylinder point \((a,r,t)\), with \(f(a)=q_C(r)\), give the first slot weight \(1-t\), and multiply every weight of \(\ell_C(r)\) by \(t\). These points lie in one common fiber. The formula agrees with the endpoint values, so descends to a continuous definable map \(R\to J_{m_C+1}(f)\) over \(Y\). Since \(m_C+1\le d+1\), this completes the induction.

\textbf{A prescribed section on a closed boundary.}
Given \(Z\subset Y\) and \(b\) as in \eqref{eq:pl-def-30}, set \(R_Z=R\times_YZ\). It is closed in \(R\), and \(R_Z\to Z\) is a homotopy equivalence by universality. Form
\begin{equation}
 R'=D(R\leftarrow R_Z\to Z).
 \label{eq:pl-def-37}
\end{equation}
The inclusion \(R\to R'\) is a homotopy equivalence: compare \eqref{eq:pl-def-37} to the double mapping cylinder \(D(R\leftarrow R_Z\to R_Z)\), which retracts onto \(R\), using the homotopy equivalence \(R_Z\to Z\). Thus \(q':R'\to Y\) is a homotopy equivalence by two-out-of-three. The identical argument after compact base change shows it is universal. The endpoint copy \(Z\subset R'\) is a closed embedding and \(q'|_Z=\operatorname{id}\).

Map \(R\) to the first \(m\) join slots by \(\ell\), and \(Z\) to the last \(a\) slots by \(b\). On \(R_Z\times I\), multiply the first weights by \(1-t\) and the last weights by \(t\). Again all active slots have the same base value, so this defines \(\ell'\) over \(Y\).

When \(Y=P\) and \(Z=\partial P\), choose a definable homotopy inverse \(v:P\to R'\), together with a homotopy \(v q'\simeq\operatorname{id}_{R'}\). Its restriction to the endpoint copy of \(\partial P\) is a homotopy from \(v|_{\partial P}\) to that inclusion. Apply the definable homotopy extension property of \(\partial P\subset P\) to change \(v\) to \(u:P\to R'\) with \(u|_{\partial P}\) exactly the endpoint inclusion. Set \(w=\ell'u\). Then \(w|_{\partial P}=b\), while \(\pi w=q'u\) fixes \(\partial P\). Because \(P\) is convex, the straight homotopy from \(\operatorname{id}_P\) to \(q'u\) remains in \(P\) and fixes \(\partial P\). We do not assert that \(w\) is a strict interior lift of \(\operatorname{id}_P\).
\end{proof}

\begin{proposition}[Exact relative Hausdorff regularization]
\label{prop-concordance-relative-hausdorff-regularization}
Let \(M\) be a fixed o-minimal expansion of a real closed field.
Let \(P=[0,1]^k\) and let \(C_p\) be a bounded Hausdorff-continuous
definable family of nonempty compact subsets of a fixed \(M^n\).
Assume its restriction to \(\partial P\) is Hausdorff-Lipschitz.
There is a definable Lipschitz map \(g:P\to P\), equal to the identity
on \(\partial P\), for which \(p\mapsto C_{g(p)}\) is
Hausdorff-Lipschitz. The homotopy
\[
                  (p,u)\longmapsto(1-u)p+u g(p)
\]
remains in \(P\) and fixes \(\partial P\).
For families \(C_p\subset[0,1]^n\) whose boundary Hausdorff
constant is bounded by an ordinary integer, the Lipschitz constants
of \(g\) and of \(C_g\) can both be bounded by ordinary integers.
\end{proposition}
\sourcecredit{\citet[Propositions~6.17, 8.5--8.6, 9.28 and 9.31,
pp.~29--30, 47--48, 60 and 63--64]{BartonCommelin2021}; \citet[Lemma~2.4 and its proof, pp.~102--103]{KocelCynkPawluckiValette2019}.}

\begin{proof}
Use maximum norms. First place the bounded spatial family in a
unit cube by one affine dilation. Its scale is allowed to be a field
element. Lemma~\ref{lem-concordance-compact-metric-resolution},
applied to the distance family, supplies a compact Lipschitz
resolution \(\phi:K\to P\) whose pulled compact-set family is
Hausdorff-Lipschitz. For the ordinary-integer assertion no such
dilation is needed. Add to \(K\) a positively separated tagged copy of \(\partial P\); map that copy to \(\partial P\) by the identity and assign its original family \(C_p\). Boundedness, positive separation, and the assumed boundary Lipschitz estimate make both the resulting projection \(\phi^+:K^+\to P\) and its pulled-back compact-set family globally Lipschitz. The boundary section into one join slot is affine in \(p\) in the coordinates \eqref{eq:pl-def-33}.

For any finite \(m\), both the projection and the pulled-back family on \(J_m(\phi^+)\) are Lipschitz in its actual Euclidean coordinates. Here is the estimate. Let \(M_0=\max_{s\in K^+}\|s\|_\infty\). For two join points \(z=(t_i,v_i)\), \(z'=(t_i',v_i')\), put \(\delta=\|z-z'\|_\infty\). If \(\delta<1/(2m)\), choose \(t_i\ge1/m\). Then \(t_i'>0\), and
\begin{equation}
 \left\|\frac{v_i}{t_i}-\frac{v_i'}{t_i'}\right\|_\infty
 \le m(1+M_0)\delta.
 \label{eq:pl-def-38}
\end{equation}
Evaluate the projection or the compact-set family on this active slot. For \(\delta\ge1/(2m)\), use the bounded diameter of \(P\), respectively a bound for all Hausdorff distances of the family. This proves a global Lipschitz estimate without selecting slots continuously.

The preceding relative construction supplies a continuous definable \(w:P\to J_m(\phi^+)\) with the literal affine boundary value \(b\), for some finite \(m\le k+2\). We now make \(w\) Lipschitz without any subdivision argument. Apply the total-variation coordinate-clock construction of Lemma~\ref{lem-concordance-finite-spatial-regularization} to the finite-dimensional vector map \((\operatorname{id}_P,w)\). That construction applies to any finite target dimension: its proof uses only a finite maximum formula for variation, uniform o-minimal monotonicity, and the estimate
\[
 |\operatorname{Var}(h)-\operatorname{Var}(h')|
       \le 2N\|h-h'\|_\infty
\]
for scalar line functions with at most \(N\) monotonicity intervals. It gives a definable homeomorphism \(\chi:P\to P\) preserving every coordinate face such that \(w\chi\) is globally Lipschitz.

In this application \(\chi\) fixes the boundary pointwise. At each stage, a processed coordinate line contained in a boundary face has \(w=b\), which is affine. Its summed coordinate variation is therefore \(ct\) for a constant \(c\) on that line, and the normalized clock \((t+ct)/(1+c)\) is exactly \(t\). A boundary face which fixes the processed coordinate is fixed because the interval clock fixes its two endpoints. Induction preserves the affine boundary values at every stage. This argument is valid over every real closed field.

Finally put \(g=\pi w\chi\). The join estimates make \(g\) Lipschitz and make \(C_g\) Hausdorff-Lipschitz. Its boundary value is the identity. The convex relative homotopy completes the proof. If the parameter cube has dimension zero the assertion is immediate, and empty spatial families, when separately allowed, have their unique trivial regularization.

For the quantitative assertion, the preceding resolution consists of
finitely many integer-tagged unit cubes. Choose the added boundary
tag to be an ordinary integer larger than all the old tags. Its
projection has bound one, and its Hausdorff bound is an ordinary
integer by the stated boundary hypothesis. There are at most \(k+2\)
join slots, all with coordinates bounded by an ordinary integer.
The displayed active-slot and far-pair bounds are therefore ordinary
integer bounds. Divide the coordinate vector of \(w\) by a common
ordinary integer to place it in a unit cube before applying the
clocks. The finite-variation proof bounds every stage by the number
of coordinates times an ordinary finite monotonicity count. Its
new-coordinate and old-coordinate estimates thus give ordinary
integer constants. Multiplying back by the chosen integer preserves
that conclusion. The affine boundary values remain affine under
this dilation, so the exact boundary argument above still applies.
\end{proof}

\subsection{Forward graph deformation and marked prisms}
\begin{lemma}[A precise regularization criterion for higher PL comparison]\label{lem-concordance-forward-parameter-straightening}
Fix an o-minimal expansion of the real field. Let \(B\) be a compact
closed PL manifold, put \(N=B\times I\), and let \(k\geq1\).
A class in \(\pi_kP_{\mathrm{def}}(B)\) belongs to the image of
\begin{equation}
 \pi_kP_{\mathrm{PL}}(B)\longrightarrow\pi_kP_{\mathrm{def}}(B)
 \label{eq:pl-def-80}
\end{equation}
if and only if it has a based definable representative
\(U:N\times P\to N\), \(P=[0,1]^k\), for which a constant \(L<\infty\)
satisfies
\begin{equation}
 \|U_p(x)-U_q(x)\|_\infty\leq L\|p-q\|_\infty
 \quad(x\in N,\ p,q\in P).
 \label{eq:pl-def-81}
\end{equation}
Here \(U_p\) fixes \(B\times\{0\}\) pointwise, preserves the top end,
and \(U_p=\operatorname{id}\) for \(p\in\partial P\).
Only the forward parameter estimate is assumed.
In particular, real semialgebraic
\(\pi_2P_{\mathrm{PL}}(T^6)\to\pi_2P_{\mathrm{SA}}(T^6)\)
is surjective exactly when each based semialgebraic two-cube is based
semialgebraically homotopic to one satisfying \eqref{eq:pl-def-81}.
This criterion does not itself assert existence of such representatives.
\end{lemma}
\sourcecredit{\citet[Proposition~57, pp.~89--90]{Mnev2007Fragmentation}; \citet[Theorem~2.1, p.~5]{Shiota2010PL}.}

\begin{proof}
All metrics in this proof are maximum norms in fixed finite PL models.
Changes of such models multiply real Lipschitz constants by finite
constants. We give the finite construction, including its relative
boundary conventions; we do not assume a parametric Hauptvermutung.

\textbf{A definable fixed-point fact.}\quad
If \(T:[0,1]^a\to[0,1]^a\) is continuous and definable and has
contraction constant \(c<1\), it has one fixed point. Indeed,
\(\|T(t)-t\|_\infty\) has a minimum \(m\). At a minimizing \(t_0\),
the assumption \(m>0\) would give
\[
 \|T(T(t_0))-T(t_0)\|_\infty\leq cm<m.
\]
Uniqueness follows from the contraction estimate. If \(t,t'\) are
the fixed points for \(T,T'\) with a common contraction bound, then
\begin{equation}
 \|t-t'\|_\infty\leq
 (1-c)^{-1}\sup_z\|T(z)-T'(z)\|_\infty.
 \label{eq:pl-def-82}
\end{equation}
Consequently a jointly continuous definable family of such maps has
a jointly continuous definable fixed point. Definability follows from
uniqueness; continuity follows from \eqref{eq:pl-def-82} and uniform continuity on
the compact variable cube, locally in the other variables. This proof
uses a minimum, not an infinite limiting iteration.

\textbf{The double and the finite Hudson functions.}\quad
For a connected positive-dimensional \(B\), double \(N\) along its two
ends, obtaining the closed PL manifold
\[
 X=N^+\cup N^-\cong B\times S^1.
\]
Write \(A_0,A_1\) for the disjoint seams. Reflect \(U\) to the second
half. The resulting family \(V\) preserves \(N^\pm,A_0,A_1\), fixes
\(A_0\) pointwise, and is the identity on \(\partial P\).
The fixed PL reflection changes \eqref{eq:pl-def-81} by only a finite factor.

Choose a finite marked PL ball complex \(Q\), with all four
marks as subcomplexes, and a triangulation \(K_0\) refining
\(\operatorname{sd}Q\). Choose a sufficiently deep barycentric
subdivision \(L=\operatorname{sd}_iK_0\), with \(i\) at least
the bound in Mn\"ev's small-ball separation for configurations
of at most \(k\) stars
\cite[Proposition~57, pp.~89--90]{Mnev2007Fragmentation}.
The supports will be stars of \(L\), and the containing balls
will be consistent with \(K_0\). These spatial choices precede
the number of time levels. Enumerate the vertices of \(L\) as
\(v_1,\ldots,v_\nu\), and let \(\lambda_i\) be their continuous
PL barycentric functions.
For an integer \(M>0\), use the sequence
\begin{equation}
 f^{a\nu+i}(y)=\frac aM+
        \frac1M\sum_{j=1}^{i}\lambda_j(y),
 \quad 0\leq a<M,\quad0\leq i\leq\nu .
 \label{eq:pl-def-83}
\end{equation}
The coincident values at successive block ends are identified.
There are \(R=M\nu+1\) values, with
\[
 0=f^0\leq f^1\leq\cdots\leq f^{R-1}=1.
\]
Each consecutive difference is supported in one closed vertex star.
The spatial Lipschitz constants of all \(f^j\) are bounded by
\(M^{-1}\sum_i\operatorname{Lip}(\lambda_i)\).
Choose \(M\) so that this common bound \(c\) satisfies \(cL<1\).
This is legitimate over the real field. The later all-field version
must separately justify a standard bound before choosing this integer.

\textbf{An explicit graph deformation.}\quad
For \(0\leq v\leq1\) and \(0\leq q\leq T_v\), put
\begin{equation}
 \rho_{y,v}(q)=
   \min_{0\leq j<R}\max\{f^j(y),q-2jv\},
 \qquad T_v=1+2(R-1)v.
 \label{eq:pl-def-84}
\end{equation}
These are finite PL formulas. The values lie in \([0,1]\);
\(\rho_{y,v}(0)=0\), \(\rho_{y,v}(T_v)=1\),
and \(\rho_{y,0}(q)=q\) for \(0\leq q\leq1\).
They have spatial Lipschitz bound \(c\).
For \((x,p,v)\in X\times P\times I\), solve
\begin{equation}
 t_i=\rho_{V_t(x),v}(T_vp_i),\qquad 1\leq i\leq k,
 \qquad H_{p,v}(x)=V_t(x).
 \label{eq:pl-def-85}
\end{equation}
The right side is a contraction in \(t\) with constant \(cL<1\).
The fixed-point fact supplies unique joint continuous definable
solutions. Moreover
\begin{equation}
 H_{p,v}^{-1}(y)=
 V^{-1}_{(\rho_{y,v}(T_vp_i))_{i=1}^k}(y).
 \label{eq:pl-def-86}
\end{equation}
For this formula the proposed parameter vector is exactly the vector
required in \eqref{eq:pl-def-85}; uniqueness verifies both inverse identities.
The total family inverse is jointly continuous, since its
total map is a continuous bijection of compact spaces. Thus \eqref{eq:pl-def-86}
also proves joint continuity of the inverse family.

We have \(H_{p,0}=V_p\). The deformed maps preserve the halves and
seams. On \(A_0\), every \(V_t\) is the identity, so \(H\) is also
the identity. If a coordinate of \(p\) is an endpoint, the same
coordinate of \(t\) is that endpoint. Thus on every parameter boundary
face \(V_t=\operatorname{id}\), and the deformation is based.
No estimate for \(V^{-1}\) in the parameter variable has entered.

\textbf{Finite support labels at the terminal time.}\quad
Set \(D=2R-1\), and at \(v=1\) write \(q_i=Dp_i\).
For each moving band
\(2j\leq q_i\leq2j+1\), \(0\leq j<R-1\), formula \eqref{eq:pl-def-84} is
\begin{equation}
 \rho_{y,1}(q_i)=
 \min\{f^{j+1}(y),\max\{f^j(y),q_i-2j\}\}.
 \label{eq:pl-def-87}
\end{equation}
On the next plateau it equals \(f^{j+1}(y)\).
The last index contributes only the final constant plateau.
Within an interval meeting at most one moving band, the value in
\eqref{eq:pl-def-87} is independent of \(q_i\) outside the star supporting
\(f^{j+1}-f^j\).

Cover the finite interval \([0,D]\) by finitely many relatively open
PL intervals, each meeting at most one moving band. Take their
coordinate products and all nonempty intersections. Each is a box.
For such a box \(E_a\), let \(S_a\) be its actual list of moving-band
support stars, one for each active coordinate; repetitions are harmless.
It has at most \(k\) members. Crucially, the label of an intersection
is computed from the bands met by that intersection, rather than
by taking the union of the original box labels. Hence
\begin{equation}
 E_a\subset E_b\quad\Longrightarrow\quad S_a\subset S_b .
 \label{eq:pl-def-88}
\end{equation}
Formula \eqref{eq:pl-def-86} is pointwise independent of \(p\in E_a/D\) outside
the union \(J_a\) of the stars in \(S_a\). These are finite support
data depending only on \(L,M,k\), not on the individual values of \(V\).
They are the open PL parameter topology and monotone support
presheaf used in the finite construction.

Apply Mn\"ev's Proposition~57 to the baseline \(K_0\)
and the stars of its deep subdivision \(L\). It replaces configurations of at most \(k\) small
stars by compatible configurations of pairwise disjoint conic PL balls
containing those stars. Its natural transformation is in the covering
order. We retain the entire finite indexing poset, including indices
with repeated labels, and make the inclusions strict by the following
finite version of the conic enlargement used in Proposition~35,
pp.~61--62. Start with maximal indices and enlarge their balls slightly,
keeping the balls in each configuration disjoint and consistent with
the fixed triangulation. Proceed in decreasing rank. At a lower
index each old ball is compactly contained in the already enlarged
higher balls that contain it. A sufficiently small conic enlargement
stays in all of these interiors and retains disjointness within the
lower configuration. The finitely many requirements can be imposed
simultaneously. This gives strict containment for proper indexing
relations. We use this explicit extension of the conic construction;
we do not apply Proposition~35 to a map lacking its strictness
hypothesis.

Write \(\xi_a\) for the resulting configurations. Outside their union,
the inverse family is pointwise constant on the corresponding box.
Continuity gives pointwise constancy on the boundaries as well.
Relative to one fixed parameter in the connected box, the resulting
homeomorphisms fix the complement and the boundaries of the disjoint
balls. They preserve each ball: the possible permutation of finitely
many ball interiors is locally constant in the parameter and starts
at the identity. Thus the inverse image of every ball is constant.
This is the configuration-prismaticity needed below.

\textbf{A split marked coarsening.}\quad
The preceding separation must respect the boundary of \(N\); applying
an unmarked closed-manifold statement and then restricting would not
suffice. In the present application the input coloring is constant:
\(Q(\lambda)=Q\) for every index to which Proposition~36 is applied.
Thus the marked \(Q\) and the requirement \(K_0\preceq\operatorname{sd}Q\)
were fixed before \(M\) and \(\xi\) were chosen. The rank construction
below produces new subdivision complexes, but it does not require
choosing \(K_0\) or \(L\) again or making it refine those new complexes.
All input cells already respect \(N^\pm,A_0,A_1\).
Mn\"ev's Proposition~36, pp.~62--63, supplies its conic-star
construction and the incidence property that a consistent ball
centered at \(b\) meets a \(Q(\lambda)\)-cell only when that cell
contains \(b\). A ball meeting a seam must therefore have its center
in that seam and cannot meet both disjoint seams.
Here is the finite marked-pair identification. Let \(D\) be
such a conic ball with center \(b\) on the seam \(A\). Its
intersections with the \(Q\)-cells containing \(b\) are conic;
hence \(D\cap A\) is invariant under radial compression about
\(b\). Choose a local flat PL chart of the pair at \(b\),
sending \(b\) to \(0\), the seam to the coordinate hyperplane,
and the two halves to the two half-spaces. Subdivide its finite
PL descriptions at \(b\). Choose a positive \(\varepsilon\) so
small that \(b+\varepsilon(D-b)\) lies in the resulting conical
chart neighborhood. The map
\[
                 x\longmapsto b+\varepsilon(x-b)
\]
preserves the marked pair. The chart is linear on the cones of
its finite local fan, so its image is a star-shaped polyhedral
ball whose intersection with the coordinate hyperplane is
radial. Refine the cones over its boundary faces together with
the cones over the faces of a centered cube and the coordinate
hyperplane. Triangulate this finite common fan. On each cone
send its boundary vertices, along their common rays, to the
corresponding cube-boundary vertices and extend affinely from
the center. The simplex maps agree on shared faces and give
inverse PL maps. They preserve the coordinate hyperplane and
its two sides. Composition therefore identifies
\((D,D\cap A,D\cap N^+,D\cap N^-)\) with a cube, its
equatorial disk and its two closed half-cubes.
This proves the local-pair assertion used here from conic-star
invariance and local flatness; it is our marked adaptation of
Proposition~36.

In the coarsening construction of Lemma~6, pp.~63--65, replace a
crossing ball's single interior cell by the two half-ball interiors
and the middle-disk interior, retaining their refined boundary cells.
For a ball avoiding the marks use the original single interior cell.
Every new closed cell is a PL ball; its boundary is a union of the
retained cells. The fine complex refines this split complex because
it already respects the marks. This is a split marked coarsening,
not the unchanged inscribed-ball conclusion of Lemma~6.

The decreasing-rank proof is still finite. At a given rank triangulate
each boundary compatibly with its equatorial disk; extend that boundary
triangulation to the complement, refining the original target cells,
the previously constructed higher-rank subdivisions, and the fixed
marks. The interiors of the present balls are left unchanged.
For nested balls, intersection with the same global half or seam
preserves every inclusion, so their split cells have the required
refinement incidence. This is precisely the comparison needed in
the final step of the proof of Lemma~6.

There is also a direct check of prismaticity after splitting. If \(A\)
is a seam or a half, mark preservation gives
\begin{equation}
 H_p^{-1}(D_0\cap A)=H_p^{-1}(D_0)\cap A
 \label{eq:pl-def-89}
\end{equation}
for every configuration ball \(D_0\). Thus the split interiors have
constant inverse images. Arbitrary chosen boundary subcells have
constant inverse images because the inverse is pointwise constant
on the ball boundary. That last assertion follows from constancy on
the exterior and continuity; the other balls have positive separation.
No assertion about connected components of a split preimage is needed.

\textbf{From the configurations to literal product prisms.}\quad
Apply the finite procedure in the proof of Mn\"ev's Lemma~8,
pp.~67--68, with no auxiliary \(G_i\), with \(Z=\varnothing\), and
with a constant marked initial target coloring.
Here is the assembly, so that its use does not conceal a new
approximation step. Replace the finite open PL parameter topology
by a strict closed PL approximation (Proposition~26). Strengthen it
with the closed-cell topology of a finite triangulation of \(P\).
Proposition~25 realizes the resulting finite order data on an order
complex, simultaneously recording the target coloring and \(\xi\).
On that order complex perform the decreasing-rank split construction
above, obtaining the two natural transformations consisting of a
subdivision and a coarsening. Paste their two mapping-cylinder
colorings as in Step~4 of Lemma~8. Restrict the resulting coloring
to its terminal copy of \(P\).

All choices just listed use only the finite target coloring,
configuration presheaf, and parameter topology. Their validity for
the present definable input follows from the inverse-image
constancies \eqref{eq:pl-def-86}--\eqref{eq:pl-def-89}: the construction never approximates
the input maps or differentiates them. Thus the same proof gives a
finite terminal coloring for this definable homeomorphism family.
If several families have the same data and constancies, the choices
may literally be made once for all of them.

The resulting target prisms are the products \(C\times\sigma\) of
Proposition~4, p.~21. Equation~(11) and Proposition~5, pp.~22--23,
identify their full inverse images with
\begin{equation}
 H^{-1}(C\times\sigma)=D_C^\sigma\times\sigma,
 \label{eq:pl-def-90}
\end{equation}
where \(D_C^\sigma\) is independent of the parameter on the entire
closed simplex \(\sigma\). These are finite ball complexes.
The spatial cells in the source are at this stage definable balls.
The whole boundary of each product is a union of proper lower
dimensional prisms; on a lower parameter face its spatial
decomposition may be refined. This causes no omission of boundary
data in the induction below. The marks are unions of these prisms.

\textbf{One ambient change makes the spatial cells PL.}\quad
List all terminal target spatial cells \(\{C_\alpha\}\).
Choose a finite PL triangulation \(Q^\ast\) compatible with every
\(C_\alpha\) and all marks. In the relative use below also require
compatibility with every spatial source cell occurring on the
prescribed jointly PL parameter boundary. Such a source cell is
polyhedral: its inverse-image description is constant on a closed
parameter simplex, so evaluate it at one parameter of that simplex.
Take the finite family of all remaining source spatial cell closures
and all cells of \(Q^\ast\).
A compatible definable triangulation
\(\tau:|K'|\to X\) makes every preimage in this list polyhedral.
Apply the finite-marked Hauptvermutung
\cite[Theorem~2.1, p.~5]{Shiota2010PL} to the compact polyhedra
with marks \(\tau^{-1}(Q^\ast_j)\) and \(Q^\ast_j\).
It gives a PL homeomorphism \(a:|K'|\to X\) with
\(a(\tau^{-1}(Q^\ast_j))=Q^\ast_j\). Hence
\begin{equation}
 \phi=\tau a^{-1},\qquad
 \phi(Q^\ast_j)=Q^\ast_j,\qquad
 \phi^{-1}(D)=a(\tau^{-1}(D)).
 \label{eq:pl-def-91}
\end{equation}
The last set is a subpolyhedron for every source spatial cell.
The same marked theorem applied to its definable ball chart and
boundary makes it a PL ball. Because each terminal target cell and
each prescribed boundary source cell is a union of \(Q^\ast\)-cells,
\[
 \phi^{-1}(C_\alpha)=C_\alpha,\qquad
 \phi^{-1}(D_\beta^\partial)=D_\beta^\partial .
\]
Thus common conjugation makes both spatial sides of every terminal
prism PL and retains its exact prescribed boundary correspondence.

The cell-preserving map \(\phi\) is definably isotopic to the identity,
preserving every \(Q^\ast_j\). This follows from the finite cellular
extension construction in the next paragraph, with the parameter
space a point and PL endpoint the identity. It is not an appeal to
an unstated ambient isotopy complement of Hauptvermutung.
Conjugating \(H\) along this isotopy preserves the parameter boundary
identity and the pointwise bottom identity. Call the resulting
terminal family \(W\).

\textbf{Finite endpoint extension by total product coning.}\quad
Construct a PL map \(G\) with the same product-prism correspondence
as \(W\), by increasing total dimension. Prescribe the identity
first on
\[
 E=(A_0\times P)\cup(X\times\partial P).
\]
This is a subcomplex, and identity is the required correspondence
there. For a remaining source prism \(D_0\times\sigma\), all of
\[
 (\partial D_0\times\sigma)\cup(D_0\times\partial\sigma)
       =\partial(D_0\times\sigma)
\]
is already assigned. Make compatible finite boundary subdivisions
so that this prescribed boundary map is PL on the displayed products;
previous maps themselves are unchanged. Choose fixed PL charts of
\(D_0\) and the target spatial ball \(C\) to convex PL balls.
Cone the entire product boundary from centers
\((d_0,b_\sigma)\) and \((c_0,b_\sigma)\), using a common base
barycenter. The extension is a PL homeomorphism. It preserves the
base projection exactly, since corresponding cone segments have
parameter \((1-u)b_\sigma+up\).
This is the full-boundary extension in Mn\"ev's Lemma~3,
proof Steps~2--3, pp.~24--25. Coning only the spatial boundary
with a parameter-dependent formula is not substituted for this
total-product construction.
Finite pasting yields the desired jointly PL \(G\).

\textbf{Relative definable straightening of the remaining cellular map.}\quad
Set \(K=G^{-1}W\). It preserves each source prism and equals the
identity on \(E\). Construct a homotopy \(K\to\operatorname{id}\)
by increasing total prism dimension, relative to \(E\).
For one spatial ball \(C\) and base simplex \(\sigma\), put
\(D_1=\sigma\times I\), where the extra coordinate is homotopy time.
The already assigned face homotopies, initial \(K\), and final identity
give compatible data on
\begin{equation}
 (\partial C\times D_1)\cup(C\times\partial D_1).
 \label{eq:pl-def-92}
\end{equation}
Use fixed PL ball charts to centered cubes. The prescribed spatial
boundary homeomorphisms extend radially to homeomorphisms \(R_p\)
of the whole spatial cube for every \(p\in D_1\).
For \(p\in\partial D_1\), divide the prescribed whole-ball map by
\(R_p\), obtaining a homeomorphism \(Q_p\) fixing the spatial boundary.
Identify the parameter ball \(D_1\) with a centered cube. Write
\(p=ru\), \(r=\|p\|_\infty\), \(u\in\partial D_1\), when \(r>0\).
The formula
\begin{equation}
 A_r(Q_u)(x)=
 \begin{cases}
   rQ_u(x/r),&\|x\|_\infty\leq r,\quad r>0,\\
   x,&\|x\|_\infty\geq r,
 \end{cases}
 \qquad A_0=\operatorname{id}
 \label{eq:pl-def-93}
\end{equation}
is a homeomorphism fixing the spatial boundary; the two formulas
agree where they overlap. Its displacement is at most \(2r\),
so it is jointly continuous at the parameter center even though
\(u\) is undefined there. The family \(R_pA_r(Q_u)\), with value
\(R_0\) at the center, extends all of \eqref{eq:pl-def-92}. It is definable,
and all inverse families are continuous by the same formulas
or the compact total-map argument.
Finite pasting proves the relative homotopy.

This extension argument also establishes the earlier isotopy of
\(\phi\) to the identity, by applying it successively to the cells
of \(Q^\ast\). No spatial or parameter smoothness is used.
Multiplying the constructed homotopy by \(G\) joins \(W\) to \(G\)
while preserving the marks and \(E\). Concatenate the graph
deformation and the conjugation homotopy, and restrict from \(X\)
to \(N^+\). This proves the sufficient direction of \eqref{eq:pl-def-80}.

\textbf{Converse and degenerate cases.}\quad
A jointly PL map on a compact real polyhedron is globally Lipschitz
in fixed PL coordinates, hence satisfies \eqref{eq:pl-def-81}. A class in the
comparison image therefore has such a representative.
For disconnected \(B\), basedness and connectedness of \(P\) force
each component to remain fixed; apply the construction on finitely
many positive-dimensional components and paste.
For a point component, the concordance is an increasing homeomorphism
of the interval fixing its ends. The convex homotopy
\((1-t)U_p(x)+tx\) is again such a homeomorphism, is based, and ends
at the PL identity. Empty bases have only their empty maps.
These observations complete all cases and the stated named
\(T^6,\pi_2\) criterion.
\end{proof}

\subsection{Exact relative PL boundary values}
\begin{lemma}[Relative PL filling in every real base dimension]\label{lem-concordance-exact-relative-pl-filling}
Fix an o-minimal expansion of $\mathbb R$, a closed compact PL
manifold $B$, and $N=B\times I$. Let $P=[0,1]^m$, $m\ge1$,
and let $U_p:N\to N$ be a jointly continuous definable family
of homeomorphisms fixing $A_0=B\times\{0\}$ pointwise and
preserving $A_1=B\times\{1\}$ setwise. If its restriction to
$N\times\partial P$ is jointly PL, there is a jointly PL
family $W$ with the same spatial constraints and
\begin{equation}
 W_p=U_p\quad(p\in\partial P).
 \label{eq:pl-def-94}
\end{equation}
Consequently $P_{\rm PL}(B)\to P_{\rm def}(B)$ is a weak
equivalence for every such real $B$, including dimensions
three and four. This does not identify its comparison with
the whole ordinary TOP concordance space.
\end{lemma}
\sourcecredit{\citet[Propositions~6.17, 8.5--8.6, 9.28 and 9.31,
pp.~29--30, 47--48, 60 and 63--64]{BartonCommelin2021}; \citet[Lemma~2.4 and its proof, pp.~102--103]{KocelCynkPawluckiValette2019}; \citet[Propositions~4--5, Lemma~3, Propositions~25--26,
35--36 and 57, and Lemmas~6 and 8]{Mnev2007Fragmentation}; \citet[Theorem~2.1, p.~5]{Shiota2010PL}.}

\begin{proof}
The first, spatial-clock part works over every o-minimal real
closed field. The later use of the relative regularization consequence of the compact resolution theorem and the finite mesh in
the fragmentation part is over the real field.

\textbf{PL normalization of variation clocks.}\quad
For a fixed $D>3$, define, on $1\le d\le D$, $0\le v\le d$,
\begin{equation}
 T_D(d,v)=
 \begin{cases}
 \min\{v,1+(v-d)/3\},&1\le d\le3,\\
 \min\{v/3,1+(v-d)/D\},&3\le d\le D.
 \end{cases}
 \label{eq:pl-def-95}
\end{equation}
Both formulas equal $v/3$ at $d=3$. For fixed $d$ this is a
strictly increasing PL homeomorphism $[0,d]\to[0,1]$.
Its vertical slopes lie in $[1/D,1]$. It is globally
$1$-Lipschitz in the maximum norm: every affine gradient
has sum of absolute coefficients at most1, and its domain
is a convex trapezoid. In particular,
\begin{equation}
 |v-v'|\le D|T_D(d,v)-T_D(d,v')|.
 \label{eq:pl-def-96}
\end{equation}
At one coordinate stage of Lemma~\ref{lem-concordance-finite-spatial-regularization} choose
$D>\max\{3,\sup_b A_b(1)\}$ and use the inverse of
\begin{equation}
 \tau_b(t)=T_D(A_b(1),A_b(t))
 \label{eq:pl-def-97}
\end{equation}
in place of the normalized raw clock. If $A_b(t)=3t$,
this clock is exactly the identity.

Here is the full mixed estimate. If two profiles $b,c$
differ by $\delta$ in a previously processed coordinate,
with old bound $K$, variation comparison gives
\[
 \sup_t|A_b(t)-A_c(t)|,\quad |A_b(1)-A_c(1)|
       \le C_0K\delta,\qquad C_0=2d_0N,
\]
where $d_0$ is the number of vector components and $N$ the
line monotonicity bound. Thus
$\sup_t|\tau_b(t)-\tau_c(t)|\le C_0K\delta$.
For $h=\tau_b^{-1}(u)$, $h'=\tau_c^{-1}(u)$,
\begin{equation}
 |A_c(h)-A_c(h')|
 \le D|\tau_c(h)-\tau_c(h')|
 \le DC_0K\delta.
 \label{eq:pl-def-98}
\end{equation}
The old-coordinate output bound is therefore
$(1+DC_0)K$, and the new-coordinate bound is $D$.
Including the evolving domain map among the vector
components, exactly as in Lemma~\ref{lem-concordance-finite-spatial-regularization}, proves uniform spatial
Lipschitz bounds for both final factors.

If a vector input is jointly PL on a parameter subpolyhedron,
its line variation is jointly PL there. Its exact finite
maximum formula uses linear constraints on the partition
points, sums, absolute values, and finite piecewise-affine
evaluation. Linear quantifier elimination gives a semilinear
graph for the maximum. Its continuity, proved in Lemma~\ref{lem-concordance-finite-spatial-regularization},
therefore makes it a finite PL function. Hence the raw
clock, its endpoint height, \eqref{eq:pl-def-97}, and the inverse total
clock are jointly PL on this parameter part. The inverse
is PL because it is the inverse of a PL homeomorphism of
the compact polyhedral product. Induction preserves this
property for every stage and both final factors.

The same argument respects coefficient fields. If boundary
data are PL over a subfield and $D$ belongs to that field,
all these boundary functions and inverses are PL over it.
On a unit-cube vector model one may choose $D$ to be a
standard integer larger than $3$ and $1+d_0N$.
This quantitative refinement is used later in Theorem~\ref{thm-concordance-pl-definable-all-fields}.

\textbf{Boundary factors and the fixed bottom.}\quad
Use the PL cubical map $b:N\to Q\subset C=[0,1]^n$
of Lemma~\ref{lem-concordance-finite-spatial-regularization}, compatible with both spatial ends. Thus
$U^Q=bUb^{-1}$ is jointly PL on $Q\times\partial P$.
Extend that restriction to a jointly PL vector map
$E_\partial:C\times\partial P\to C$: triangulate compatibly,
retain the prescribed vertex values, assign a fixed point
of $C$ at the other vertices, and extend affinely.
This is a vector extension, not a homeomorphic extension.

On $(Q\times P)\cup(C\times\partial P)$ prescribe $U^Q$
and $E_\partial$. The prescriptions agree. The explicit
full-subcomplex formula of Lemma~\ref{lem-concordance-finite-spatial-regularization} gives a continuous definable
extension $E:C\times P\to C$. Apply \eqref{eq:pl-def-97} coordinatewise
to $(\mathrm{id},E)$. Restrict the resulting map to $Q$
and conjugate back. We obtain
\begin{equation}
 U=s r^{-1},
 \label{eq:pl-def-99}
\end{equation}
with uniform spatial Lipschitz bounds, with both factors
jointly PL on the parameter boundary, and preserving both
end marks.

The factors individually fix the bottom. It is a union
of coordinate faces on which $E=\mathrm{id}$. Inductively,
on a free coordinate line within such a face the evolving
vector is $(\mathrm{id},\mathrm{id})$, so its variation is
$2t$ and its raw clock is $3t$. Formula \eqref{eq:pl-def-97} is then
identity. A coordinate fixed by the face is an endpoint
and remains fixed. Thus every clock is pointwise identity
on every bottom face, and $r=s=\mathrm{id}$ on $A_0$.

The tagged graph family of these two factors has
Hausdorff-Lipschitz boundary, since its boundary maps are
jointly PL on a compact polyhedron. The exact relative
regularization consequence of Proposition~\ref{prop-concordance-relative-hausdorff-regularization} gives $g:P\to P$, equal to identity on
the parameter boundary, with both pulled graph families
Hausdorff-Lipschitz. Their spatial bounds and the graph
matching estimate proved immediately below give uniform forward parameter
Lipschitz bounds for
\begin{equation}
 \bar r=r\circ g,\qquad \bar s=s\circ g.
 \label{eq:pl-def-100}
\end{equation}
They are individually bottom-fixed and their parameter
boundary values remain exactly those of $r,s$.
Here is the graph estimate used at this point. If $f_p,f_q$ have
common spatial Lipschitz constant $K$ and their compact graphs have
Hausdorff distance $\delta$, then for every $x$ a minimizing graph
point $(x',f_q(x'))$ satisfies
\[
 \|x-x'\|_\infty\le\delta,\qquad
 \|f_p(x)-f_q(x')\|_\infty\le\delta.
\]
Consequently
\[
 \|f_p(x)-f_q(x)\|_\infty
 \le\delta+K\|x'-x\|_\infty\le(1+K)\delta.
\]
This applies separately to the two tagged graph components.

\textbf{The extension-only relative fragmentation assertion.}\quad
We prove the assertion needed for each factor: a definable
concordance family $V$ which is uniformly forward
parameter-Lipschitz and jointly PL on $\partial P$ has
a jointly PL filling of that prescribed boundary.
No PL filling is assumed, and the intervening deformation
need not be fixed on the parameter boundary.

Double $N$ to $X=B\times S^1$, mark both halves and both
seams, and reflect $V$. Choose the Hudson functions and
finite target data of Lemma~\ref{lem-concordance-forward-parameter-straightening} with $cL<1$. The fixed-point
and terminal support arguments use this inequality and
the spatial marks, not the identity value on parameter
faces. For the boundary track there is a necessary
normalization refinement. Put
\[
 \rho_{y,v}(q)=\min_{0\le j<R}\max\{f^j(y),q-2jv\},
 \quad T_v=1+2(R-1)v,\quad D=2R-1,
\]
and use
\begin{equation}
 \Lambda(v,p)=\max\{p,D(p-1)+T_v\}.
 \label{eq:pl-def-101}
\end{equation}
This is the jointly PL inverse, in the vertical coordinate,
of $(d,q)\mapsto(d,\min\{q,1+(q-d)/D\})$.
For fixed $v$ it takes $[0,1]$ homeomorphically to
$[0,T_v]$, and
\[
 \Lambda(0,p)=p,\quad\Lambda(1,p)=Dp,\quad
 \Lambda(v,0)=0,\quad\Lambda(v,1)=T_v.
\]
Use the fixed-point construction
\begin{equation}
 t_i=\rho_{V_t(x),v}(\Lambda(v,p_i)),\qquad
 H_{p,v}(x)=V_t(x).
 \label{eq:pl-def-102}
\end{equation}
Its contraction constant is unchanged. Its inverse is
\begin{equation}
 H_{p,v}^{-1}(y)=
 V^{-1}_{(\rho_{y,v}(\Lambda(v,p_i)))_i}(y).
 \label{eq:pl-def-103}
\end{equation}
Initial and terminal maps agree with those of Lemma~\ref{lem-concordance-forward-parameter-straightening}, since
the normalizations agree at $v=0,1$. In particular all
terminal support labels, strictification, and marked ball
coarsenings are unchanged.

The WHOLE parameter-boundary track is jointly PL.
If $p_i$ is0 or~1, the corresponding coordinate in \eqref{eq:pl-def-103}
is that same endpoint. Thus the formula evaluates the
given jointly PL boundary inverse of $V$. Both $\rho$
and $\Lambda$ are jointly PL, so their composition with
that inverse is PL. The total boundary inverse map is a
PL homeomorphism, hence its inverse $H$ is PL as well.
This proves the assertion without treating the original
bilinear normalization $T_vp_i$ as PL.

\textbf{Prescribing the boundary in the PL endpoint.}\quad
Write $H=H_{-,1}$. The finite construction of Lemma~\ref{lem-concordance-forward-parameter-straightening} gives
source and target prism decompositions over a triangulation
of $P$ compatible with $\partial P$, with cells
\begin{equation}
 D_\sigma\times\sigma\longrightarrow C_\sigma\times\sigma.
 \label{eq:pl-def-104}
\end{equation}
These are literal products over the entire closed simplex:
Mn\"ev's Proposition~4, p.~21, describes the target cells;
equation~(11) and Proposition~5, pp.~22--23, give
\[
 H^{-1}(C\times\sigma)=H_{v_\sigma}^{-1}(C)\times\sigma.
\]
Thus each source spatial cell is fixed over the simplex.
All product boundaries are unions of proper lower-total-
dimensional prisms. Over a proper parameter face, spatial
cells may refine $D_\sigma$; the boundary conclusion is
unchanged. All spatial marks are subcomplexes.

On the parameter boundary, source spatial cells are
already PL: $D_\sigma=H_p^{-1}(C_\sigma)$ for any
$p\in\sigma$, and $H_p$ is PL there. Choose the fixed
target PL spatial complex to refine all target cells,
all these boundary source cells, and all marks.
Compatible triangulation and marked Hauptvermutung give
a definable homeomorphism $\phi$ preserving every one of
these PL cells setwise, with all other source cells PL
after taking inverse images.

The conjugate $\phi^{-1}H\phi$ has PL prism decompositions.
On a parameter-boundary prism, its source and target sets
are still the original $D_\sigma,C_\sigma$. Therefore
the original map $H|_{\partial P}$ is a jointly PL
cellular map with exactly the required correspondence.
Prescribe it on $X\times\partial P$ and prescribe identity
on $A_0\times P$. They agree on their intersection.
For the bottom correspondence, any target cell
$C\subset A_0$ has source $H_p^{-1}(C)=C$ because $H$
fixes the bottom pointwise, and $\phi$ preserves this
target cell. Thus the converted source is still $C$.

Rename each converted source cell $\phi^{-1}(D_\sigma)$
as $D_\sigma$. It is a PL ball: it is polyhedral and
definably homeomorphic, as a pair with boundary, to its
target ball; marked Hauptvermutung supplies a PL ball
chart. Products and incidence are retained by conjugation.

Order the unassigned prisms by total dimension. All of
\[
 \partial(D_\sigma\times\sigma)
 =(\partial D_\sigma\times\sigma)\cup
                      (D_\sigma\times\partial\sigma)
\]
has already been assigned a PL boundary homeomorphism
preserving the parameter. Choose compatible finite
subdivisions making it simplicial; refinements of earlier
triangulations change no assigned map or cell set.
Use fixed spatial PL charts to convex balls and cone
the whole product boundary from $(d_0,b_\sigma)$ to
$(c_0,b_\sigma)$. The same base barycenter is used in
both balls. This is a PL homeomorphism and preserves
the parameter exactly: the base of corresponding points
is $(1-u)b_\sigma+up$. This is Mn\"ev's Lemma~3,
proof Steps~2--3, pp.~24--25, not separate radial scaling
of a parameterized spatial map.
Finite induction gives a jointly PL family $G$, with
$G|_{\partial P}=H|_{\partial P}$, fixing the bottom
and preserving every mark. Restrict to the original half.

\textbf{Restoring the initial boundary by a PL collar.}\quad
Choose an affine inner cube $P_{\rm in}$ and a fixed PL
collar
\[
 c:\partial P\times I\longrightarrow
                    P\setminus\operatorname{int}P_{\rm in},
\]
whose inner edge is the corresponding affine copy of
$\partial P$ and whose outer edge is $\partial P$.
It can be made by triangulating the finite boundary
simplex prisms between homothetic cubes; no bilinear
radial formula is asserted to be PL.
Place a rescaled copy of $G$ on $P_{\rm in}$ and put
$H_{z,1-u}$ at $c(z,u)$. At the inner edge these agree
because $G_z=H_{z,1}$; at the outer edge the value is
$V_z$. The track was proved jointly PL, so this is
a jointly PL filling with exactly the initial boundary.
It retains the bottom and top constraints.

Apply the extension-only assertion separately to
$\bar r,\bar s$. It gives PL families $R,S$ with
boundary values $r,s$, respectively. Their quotient
$W=SR^{-1}$ is jointly PL, bottom-fixed, top-preserving,
and has boundary value $sr^{-1}=U$. This proves \eqref{eq:pl-def-94}.

A based jointly PL $k$-cube nullhomotopic through based
definable concordances has a definable filling on a
$(k+1)$-cube with PL full boundary: the original cube
on one face and identity on the others. Formula \eqref{eq:pl-def-94}
gives a PL nullhomotopy. Hence comparison is injective
on every positive homotopy group. For surjectivity, factor a based
family as $U=sr^{-1}$ by
Lemma~\ref{lem-concordance-finite-spatial-regularization}.
Proposition~\ref{prop-concordance-relative-hausdorff-regularization}
applied to its two tagged graph families gives a map $g$ fixing the
parameter boundary and Hausdorff-Lipschitz pulled graphs. The graph
estimate just proved makes $r\circ g$ and $s\circ g$ forward
parameter-Lipschitz. Lemma~\ref{lem-concordance-forward-parameter-straightening}
joins each of these based factors to a jointly PL family; taking the
quotient of those two homotopies joins $U\circ g$ to a jointly PL
family. The homotopy $U_{(1-t)p+t g(p)}$ joins $U$ to $U\circ g$
while fixing the parameter boundary and bottom. This proves
surjectivity. Theorem~\ref{thm-concordance-component-comparison}
gives the component bijection.
PL translation handles all base components.
Empty, disconnected and zero-dimensional bases are
treated as in the preceding marked constructions.
\end{proof}

\subsection{Standard bounds and all-field surjectivity}
\begin{proposition}[Higher surjectivity over every fixed o-minimal real closed field]\label{prop-concordance-all-field-higher-surjectivity}
Let $M$ be any fixed o-minimal expansion of a real closed field,
let $B$ be a closed compact PL manifold over $M$, and put
$N=B\times I$. Then
\begin{equation}
 \pi_k P_{\mathrm{PL}}(B)\longrightarrow
 \pi_k P_{\mathrm{def}}(B)
 \quad\hbox{is surjective for every }k\geq1.
 \label{eq:pl-def-105}
\end{equation}
Together with Theorem~\ref{thm-concordance-component-comparison} this gives the component bijection and
surjectivity in every positive degree. This statement does not
assert injectivity in positive degrees over an arbitrary
nonreal model.

The sufficient regularity criterion of Lemma~\ref{lem-concordance-forward-parameter-straightening} is valid over $M$ on a fixed standard PL model when the forward parameter Lipschitz bound is bounded by an ordinary finite integer. No metric bound on the inverse is required.
\end{proposition}
\sourcecredit{\citet[Propositions~6.17, 8.5--8.6, 9.28 and 9.31,
pp.~29--30, 47--48, 60 and 63--64]{BartonCommelin2021}; \citet[Lemma~2.4 and its proof, pp.~102--103]{KocelCynkPawluckiValette2019}; \citet[Propositions~4--5, Lemma~3, Propositions~25--26,
35--36 and 57, and Lemmas~6 and 8]{Mnev2007Fragmentation}; \citet[Theorem~2.1, p.~5]{Shiota2010PL}.}

\begin{proof}
Throughout this proof a \emph{standard bound} means a bound by
an ordinary integer, viewed in $M$. It does not mean merely
the existence of an element of $M$ bounding a function.
All simplicial complexes, posets, lists, and inductions below
are finite in the ordinary sense.
All coordinate and Hausdorff estimates use the maximum norm.

\textbf{The standard spatial model.}\quad
Choose a finite triangulation of $B$ and replace it by the
standard realization of its abstract simplicial complex,
with the vertices taken among the standard basis vectors.
The vertex correspondence is a PL homeomorphism over $M$,
so conjugation by its product with $\mathrm{id}_I$ identifies
the PL and definable concordance problems. All subsequent
metric estimates are taken on this standard model.

The real-algebraic realization is a closed PL manifold as well.
Indeed, the finite PL sphere or ball charts for the links in
the given realization have finite triangulations and affine
descriptors. Fixing those descriptors makes their existence
a first-order statement in real closed fields; the statement
holds over $M$, hence over the real algebraic numbers. This
uses finite PL chart certificates, not a comparison of
parameterized PL homotopies. Fix such charts once and for all.
The product $N$, its double $X=B\times S^1$, the two halves,
and the seams $A_0,A_1$ therefore have fixed standard finite
PL models. Any finite Lipschitz constants of maps with these
fixed real-algebraic PL descriptors have standard bounds.

We also use the cubical PL model of Lemma~\ref{lem-concordance-finite-spatial-regularization}. Explicitly, the
barycenter of a face $\sigma$ in the barycentric subdivision
is sent to its characteristic vector $\mathbf1_\sigma$.
The resulting affine maps on chains triangulate
\[
 Q=\{x\in[0,1]^v:
          \operatorname{supp}(x)\in K,\ \max_i x_i=1\}.
\]
Thus the conjugating map is PL, has standard Lipschitz bounds
in both directions, and takes every marked subcomplex to a
union of coordinate faces.

\textbf{Definable contractions require no completeness theorem.}\quad
Let $T:[0,1]^a\to[0,1]^a$ be continuous and definable, with
\[
 \|T(t)-T(t')\|_\infty\le c\|t-t'\|_\infty,\qquad c<1.
\]
The definable continuous residual
$r(t)=\|T(t)-t\|_\infty$ attains its minimum $m$ by definable
compactness. If $m>0$ and $t_0$ realizes it, then
\[
 r(T(t_0))
 =\|T(T(t_0))-T(t_0)\|_\infty
 \le c\,r(t_0)<m,
\]
a contradiction. Hence $T$ has a fixed point; contraction
makes it unique. For fixed points of $T$ and $T'$,
\begin{equation}
 \|t-t'\|_\infty
 \le (1-c)^{-1}\sup_z\|T(z)-T'(z)\|_\infty.
 \label{eq:pl-def-106}
\end{equation}
Consequently the fixed point is definable and varies
continuously in any jointly continuous definable compact
family with a common contraction constant. Definable uniform
continuity supplies the required local uniform convergence
in \eqref{eq:pl-def-106}. No infinite iteration or ordinary Banach
completeness is used.

\textbf{Finite target choices with standard bounds.}\quad
Consider first one forward parameter-Lipschitz family $V$
on the standard model, with bound $L\in\mathbb N$.
The auxiliary choices in Lemma~\ref{lem-concordance-forward-parameter-straightening} can be made independently of
$V$ and entirely on the fixed standard target geometry.
Fix the initial marked complex \(Q\), a triangulation
\(K_0\preceq\operatorname{sd}Q\), and a sufficiently deep
subdivision \(L\) for the at-most-\(k\)-star separation, in
that order. Use the stars and barycentric coordinate functions
of \(L\) for the Hudson sequence
\[
 0=f^0\le f^1\le\cdots\le f^{R-1}=1.
\]
Consecutive differences are supported in prescribed vertex
stars. Subdividing the unit rise into an ordinary finite
number of increments makes the common spatial Lipschitz
constant $c$ of the functions satisfy $cL<1$.
The needed number of increments is an ordinary integer
because the original geometric constants and $L$ have
standard bounds. This is the step that cannot be justified
for an unrestricted infinite element $L\in M$.

All subsequent finite target data in Lemma~\ref{lem-concordance-forward-parameter-straightening} depend only on
this sequence, the standard spatial model, and the parameter
dimension: the interval boxes, support-label poset, small
conic ball configurations, strict enlargements, marked
coarsenings, and the target coloring of Mn\"ev's Lemma~8
with its unprescribed parameter part. They can be fixed over
the real algebraic numbers and then interpreted in $M$.
One precise way to make this assertion is to perform the
finite pure PL construction over the reals, retain its
finite combinatorial types and affine descriptors, and
express all incidences, strict inclusions, ball charts, and
compatibilities by their finite semialgebraic certificates.
Real-closed-field completeness then supplies the same
certificates over the real algebraic numbers. This transfers
only auxiliary finite PL data, never the given definable
family or a purported PL homotopy of it.

The marked finite construction and its use are detailed next,
so that no non-Archimedean Lebesgue-number argument is hidden
in this choice of data.

\textbf{The graph deformation and finite support labels.}\quad
Extend $V$ to the marked double by reflection. The fixed PL
reflection changes its parameter bound only by a standard
factor, which we absorb into the integer $L$. Use the same
Hudson functions and the following formulas from Lemma~\ref{lem-concordance-forward-parameter-straightening} and
Lemma~\ref{lem-concordance-exact-relative-pl-filling}:
\[
 \rho_{y,v}(q)=\min_{0\leq j<R}
       \max\{f^j(y),q-2jv\},\qquad
 T_v=1+2(R-1)v,\quad D=2R-1,
\]
\[
 \Lambda(v,p)=\max\{p,D(p-1)+T_v\}.
\]
For $(x,p,v)$, solve the finite fixed-point equations
\begin{equation}
 t_i=\rho_{V_t(x),v}(\Lambda(v,p_i)),\qquad
 H_{p,v}(x)=V_t(x).
 \label{eq:pl-def-107}
\end{equation}
The right side is a contraction in $t$ with constant $cL<1$;
the preceding residual-minimum argument proves existence,
uniqueness, definability, and joint continuity over $M$.
The inverse formula is
\begin{equation}
 H_{p,v}^{-1}(y)=
 V^{-1}_{(\rho_{y,v}(\Lambda(v,p_i)))_i}(y).
 \label{eq:pl-def-108}
\end{equation}
It verifies the homeomorphism assertion directly. The initial
map is $V$, and all spatial marks are preserved. If $V$ fixes
the bottom or is the identity on a parameter face, so does
this deformation. These conclusions use the endpoint values
of $\rho$, not a compactness assertion about ordinary topology.

At $v=1$, put $q_i=Dp_i$. The moving bands are
$[2j,2j+1]$, $0\le j<R-1$. On such a band,
\[
 \rho_{y,1}(q_i)=
 \min\{f^{j+1}(y),\max\{f^j(y),q_i-2j\}\},
\]
and on the intervening plateau it equals $f^{j+1}(y)$;
the last index contributes only the final constant plateau.
Thus varying $q_i$ within that band can change \eqref{eq:pl-def-108} only
where $f^{j+1}-f^j$ is nonzero, in its prescribed vertex star.
Choose the finite standard interval cover used in Lemma~\ref{lem-concordance-forward-parameter-straightening} so
that each interval meets at most one moving band. For a
coordinate box or a nonempty intersection of these boxes,
its active support is the union of at most $k$ such stars.
Define its label by the bands actually met by that intersection,
not by taking the union of the original box labels. Consequently
inclusion of boxes or their intersections gives inclusion of
support labels in the required direction. This is a finite
poset, and every geometric choice in it is independent of $V$.

The small-ball separation construction of Mn\"ev,
Proposition~57, pp.~89--90, as used in Lemma~\ref{lem-concordance-forward-parameter-straightening}, replaces those
monotone star supports by compatible configurations of finitely
many conic PL balls. Retain the full finite indexing poset,
even when two old configuration labels coincide. The explicit
finite rank induction of Lemma~\ref{lem-concordance-forward-parameter-straightening} enlarges the balls to make
proper indexing relations strict. This is the finite conic
extension of the construction behind Proposition~35,
pp.~61--62; it is not an invocation of that proposition with
an unmet strictness hypothesis. All input complexes and the
finite support poset have already been fixed over the real
algebraic numbers. The resulting choices can therefore be
included in the finite target certificates described above.
No subdivision is being asked to beat an infinitesimal
Lebesgue number.

\textbf{The marked coarsening and the coloring.}\quad
The initial \(Q\) respects the two halves and the seams
\(A_0,A_1\), and \(K_0\preceq\operatorname{sd}Q\).
The supporting stars belong to the already fixed deep subdivision
\(L\). The later subdivision and split coarsening complexes continue
to respect those marks; choosing them does not require either
\(K_0\) or \(L\) to have been chosen after them. Proposition~36,
pp.~62--63, supplies the conic-star invariance and its
cell-incidence property. Since the seams are locally flat
subcomplexes, these properties imply that each consistent
ball is either disjoint from the seams or forms with its
intersection a standard ball/equatorial-disk pair. This is
an inference using local flatness, not an additional literal
assertion in Proposition~36. The incidence property requires
the center to lie in any seam met by the ball, so it cannot
meet both disjoint seams.
For a crossing ball replace the single interior cell of the
unmarked coarsening by its two half-ball interiors and the
middle-disk interior, retaining their boundary cells. This
is the split marked coarsening of Lemma~\ref{lem-concordance-forward-parameter-straightening}, rather than the
original inscribed-ball conclusion of Lemma~6.

The terminal inverse images of the full balls are constant
over the relevant parameter cells. Outside the balls the
inverse map is pointwise constant; continuity gives the same
assertion on their boundaries. Hence any chosen boundary
subcells also have constant inverse images. For a fixed
mark $A$ or half $N^{\pm}$, preservation gives the exact
identities
\begin{equation}
 H_p^{-1}(D\cap A)=H_p^{-1}(D)\cap A,\qquad
 H_p^{-1}(D\cap N^{\pm})=H_p^{-1}(D)\cap N^{\pm}.
 \label{eq:pl-def-109}
\end{equation}
Thus split prismaticity follows directly. In the decreasing
rank induction, boundary triangulations are chosen compatible
with the equatorial disks and extended on the complement by
finite relative PL triangulation. For nested balls, intersecting
with the same fixed global marks preserves every required
incidence. This is exactly the finite marked refinement checked
in Lemma~\ref{lem-concordance-forward-parameter-straightening}; it involves finite PL subdivisions and no limiting
process.

Apply the proof of Mn\"ev's Lemma~8, pp.~67--68, with its
unprescribed parameter part, no additional maps, and the
fixed target coloring. Its choices depend only on that coloring
and the configuration presheaf. They therefore produce the
same finite terminal target coloring for any families using
the same Hudson data. The equations that verify prismaticity
are the support constancies just proved, so their validity
over $M$ follows from the explicit formulas. The finite target
coloring itself may be taken from the real-algebraic auxiliary
certificates. This is the only use of the real version of the
finite PL construction; it supplies fixed finite data, not a
comparison theorem for the input family.

\textbf{Finite prism straightening over the field.}\quad
The target prisms are the literal products $C\times\sigma$
of Mn\"ev's Proposition~4, p.~21. Equation~(11) and
Proposition~5, pp.~22--23, identify their inverse images as
$D\times\sigma$, with $D$ independent of the parameter on
the entire closed simplex. These are finite ball complexes;
the whole boundary of each product ball is a union of proper
prisms of smaller total dimension. A lower parameter face
may carry a spatial refinement, which does not affect this
boundary assertion.

Choose a finite PL refinement \(Q^\ast\) of every terminal
target spatial cell and all marks. In the relative application
include every already PL boundary source spatial cell as well.
Triangulate the finitely many definable spatial source cells
compatibly with every cell of \(Q^\ast\). The finite marked
Hauptvermutung, Shiota, Theorem~2.1, p.~5, applies over the
given real closed field. If $\tau$ is the compatible definable
triangulation and $a$ is the marked PL homeomorphism supplied
by that theorem, then $\phi=\tau a^{-1}$ preserves every
cell of \(Q^\ast\), hence every terminal target spatial cell,
and makes all source cells
PL after taking inverse images. Each is a PL ball by the
same theorem applied to its pair with its boundary.
The cell-preserving map $\phi$ is definably isotopic to the
identity by the finite cellwise Alexander construction below.
Thus common conjugation by $\phi$ does not change the
concordance class or any equality on the marked subcomplexes.

The PL endpoint is constructed by induction on total prism
dimension. Prescribe the required map on the already assigned
subcomplex. For a remaining product $D\times\sigma$, all of
$(\partial D\times\sigma)\cup(D\times\partial\sigma)$ is
already assigned. Choose compatible finite boundary
subdivisions making this map simplicial, without changing
any previously assigned map. Take fixed PL charts of $D$
and its target cell to convex balls and cone the whole
product boundary from centers having the same base coordinate
$b_\sigma$. The resulting map is PL and preserves projection:
source and target points on corresponding cone segments have
the same parameter $(1-u)b_\sigma+up$. This is the construction
in Mn\"ev's Lemma~3, proof Steps~2--3, pp.~24--25.
It is a finite affine construction over $M$.

For completeness, the homotopy from a definable cellular map
to its PL endpoint also uses only finite field operations and
definable compactness. After taking the quotient by the PL
endpoint, construct the homotopy to the identity in increasing
prism dimension. In one spatial ball, let the parameter ball
be $D_0=\sigma\times I$. The already prescribed spatial
boundary maps extend radially to a continuous definable
family $R_p$ of homeomorphisms of the whole spatial ball.
On $p\in\partial D_0$, divide the prescribed whole-ball map
by $R_p$ to obtain a family $Q_p$ fixing the spatial boundary.
In fixed cube coordinates write $p=ru$, with
$r=\|p\|_\infty$ and $u\in\partial D_0$. Fill this family
using
\begin{equation}
 A_r(Q_u)(x)=
 \begin{cases}
 rQ_u(x/r),&\|x\|_\infty\le r,\ r>0,\\
 x,&\|x\|_\infty\ge r,
 \end{cases}
 \qquad A_0=\mathrm{id}.
 \label{eq:pl-def-110}
\end{equation}
The formulas agree on the overlap. Their displacement is at
most $2r$, proving joint continuity at the parameter center
in the field order topology. Multiplying by $R_p$ extends
all the prescribed data. Fixed PL changes of ball coordinates
handle general cells. Finite pasting gives the required joint
definable homotopy, relative to any already prescribed
subcomplex. This also proves the cellwise contraction used
for $\phi$. No assertion that this particular homotopy is
jointly PL is needed.

For a single based bottom-fixed input, prescribe the identity
on the bottom and on the parameter boundary before the prism
induction. This proves the standard-bound sufficient criterion
corresponding to Lemma~\ref{lem-concordance-forward-parameter-straightening}.

\textbf{Separate straightening of fixed factors.}\quad
The spatial-clock construction below gives factors that individually
fix the bottom and are the identity on the parameter boundary.
Consequently the single-family criterion applies to each factor
separately.  If their homotopies are $R_t,S_t$, then $S_tR_t^{-1}$
is a based bottom-fixed homotopy, and its terminal map is jointly PL.
No synchronization of their source cell complexes is required.

\textbf{Producing the required standard bounds.}\quad
Let $U$ be an arbitrary based definable $k$-cube of concordances
on the standard model. The spatial factorization of Lemma~\ref{lem-concordance-finite-spatial-regularization}
works over $M$ and gives
\begin{equation}
 U_p=s_pr_p^{-1}.
 \label{eq:pl-def-111}
\end{equation}
Both factors preserve the spatial marks, fix the bottom pointwise,
and are the identity on the parameter boundary. They have a
common standard spatial Lipschitz bound. To check the last
word, run the coordinate clocks on the unit cubical model.
Every evolving component remains in a fixed unit cube. Each
stage has an ordinary finite monotonicity count $N$, so its
variation bound and all mixed-coordinate amplification factors
are ordinary finite numerical expressions in $N$, the number
of coordinates, and the preceding bounds. The final bounds
are therefore below an ordinary integer. The fixed PL changes
of spatial model multiply them only by standard constants.

Form the disjoint tagged graph family
\begin{equation}
 \mathcal G_p=
  (\{0\}\times\Gamma r_p)\cup
  (\{3\}\times\Gamma s_p)
 \label{eq:pl-def-112}
\end{equation}
on the unit cubical model. The tag separation exceeds the
diameter of either untagged graph space. Hence the Hausdorff
distance of these unions is the maximum of the two individual
graph distances. Divide all ambient coordinates by $3$ to put
the family in a unit cube; undoing this scaling costs only the
standard factor $3$. It is a continuous compact-set family and
is constant on the parameter boundary.

Apply Lemma~\ref{lem-concordance-compact-metric-resolution} to obtain a compact resolution consisting of
finitely many integer-tagged unit cubes, with standard
projection and Hausdorff constants. Every coordinate of this
compact source is bounded by an ordinary integer. Append the
boundary copy used in Lemma~\ref{lem-concordance-finite-join-resolution} with an integer tag larger than
all existing tags and diameters. Because the boundary family
is constant, this preserves standard bounds for both the
projection and the pulled family.

The labeled join of Lemma~\ref{lem-concordance-finite-join-resolution} uses at most $k+2$ slots. If its
source coordinate bound is $M_0$, its near-pair estimate is
$m(1+M_0)$ times the original Lipschitz bound, and its far-pair
estimate uses $2m$ times the bounded output diameter. Here
$m,M_0$, and all those input bounds are standard. Thus the
projection and compact-set family on the join have standard
Lipschitz constants. The finite universal resolution and
relative homotopy-extension argument give a continuous
map $w$ from the parameter cube to this join, with its literal
affine boundary section. Apply the finite vector coordinate
clocks to $(\mathrm{id},w)$, after a fixed standard scaling of
the target coordinates if needed. The same bounded-variation
calculation gives a standard bound on $w\chi$. Every boundary
coordinate line is affine, so its variation is $ct$ and the
normalized clock $(t+ct)/(1+c)$ is exactly $t$. Hence
$\chi$ fixes the parameter boundary pointwise.

It follows that the map $g$ supplied by Proposition~\ref{prop-concordance-relative-hausdorff-regularization} in this
application fixes the boundary and has standard graph
Hausdorff control for $\mathcal G\circ g$. Let $L_\Gamma$
be an ordinary integer bounding that control in the original
untagged graph coordinates, and let $K$ be the common standard
spatial bound of the factors. A point $(x,r_{g(p)}(x))$ can
be matched, by definable compactness, to
$(x',r_{g(q)}(x'))$ at graph distance at most
$L_\Gamma\|p-q\|_\infty$. Therefore
\begin{equation}
 \|r_{g(p)}(x)-r_{g(q)}(x)\|_\infty
 \le(1+K)L_\Gamma\|p-q\|_\infty.
 \label{eq:pl-def-113}
\end{equation}
The same estimate holds for $s$. No estimate for $r^{-1}$ or
$s^{-1}$ was used. We have obtained a pair of factors with
standard forward parameter bounds and all the equality
conditions of the single-family criterion applied separately to both factors.

Apply that criterion to $r\circ g,s\circ g$. Their quotient
$U\circ g$ is definably homotopic through based concordance
families to a jointly PL family. The convex parameter homotopy
\begin{equation}
 U_{(1-t)p+t g(p)},\qquad 0\le t\le1,
 \label{eq:pl-def-114}
\end{equation}
is based, fixes the bottom, and connects the original family
to $U\circ g$. This proves \eqref{eq:pl-def-105}. Translation by PL
representatives handles other base components, and Theorem~\ref{thm-concordance-component-comparison}
supplies the component bijection. Empty bases have only their
empty maps; the constructions also apply componentwise and
to zero-dimensional bases.

\textbf{The remaining relative distinction.}\quad
For a nonconstant prescribed PL parameter boundary over $M$,
its parameter Lipschitz constant can be larger than every
ordinary integer. Appending that boundary as an exact section
in Lemma~\ref{lem-concordance-finite-join-resolution} then need not preserve a standard bound. Neither
Lemma~\ref{lem-concordance-compact-metric-resolution} nor the present proof erases this exact-boundary issue.
Consequently this theorem does not infer nonreal injectivity
from Lemma~\ref{lem-concordance-exact-relative-pl-filling}. A separate parameter-preserving PL field-invariance
argument, or a direct exact-relative standard-bound reduction,
is still needed for that inference. A definable path of PL
coefficient data alone is not such an argument.
\end{proof}

\subsection{Coefficient descent and all-field injectivity}
\begin{proof}[Proof of Theorem~\ref{thm-concordance-pl-definable-all-fields}]
Higher surjectivity is Proposition~\ref{prop-concordance-all-field-higher-surjectivity} and the component bijection is
Theorem~\ref{thm-concordance-component-comparison}. We prove injectivity, retaining the exact parameter
projection throughout. Replace $B$ by its standard abstract
finite PL model as in Proposition~\ref{prop-concordance-all-field-higher-surjectivity} and write $F=\mathbb R_{\mathrm{alg}}$
for the ordered real closed subfield of real algebraic numbers
in $M$. The fixed model and its two end markings are defined
over $F$.

\textbf{Parameter-preserving field comparison.}\quad
We use Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}. This is not an
appeal to field invariance of ordinary, unparameterized PL
isotopies. Its proof simultaneously subdivides the one-way
chain
\[
 N_M\times P_M\xrightarrow{h}N_M\times P_M
                  \xrightarrow{\operatorname{pr}_P}P_M,
\]
retains fixed product-cell carriers, and transfers the finite
vertex configuration to $F$. The matching-vertex maps $u,v$
cover the same base map $\beta$. Thus
$(\mathrm{id}_N\times\beta^{-1})u$ and
$(\mathrm{id}_N\times\beta^{-1})v$ preserve the parameter
pointwise and preserve every fixed product cell.
The finite total-product cone construction contracts them
with their agreement on the bottom and parameter boundary
retained. The same construction removes the base conjugation
by $\beta$. This produces a jointly PL concordance
homotopy to an $F$-coefficient representative. No polygonal
approximation to a coefficient-space path is used.

Let $h$ be a based jointly PL $k$-cube over $M$, $k\ge1$,
which is nullhomotopic through based definable concordances.
By Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}, choose a based jointly PL homotopy from $h$ to
an $F$-PL cube $h_0$. Concatenate the reversed homotopy
with the given definable nullhomotopy of $h$. We obtain a
definable filling $U$ of the full boundary data on a
$(k+1)$-cube $P$: $h_0$ on the initial face and the identity
on the other faces. These full boundary data are jointly PL
over $F$ and agree exactly on their intersections.

We now prove that such a filling with $F$-PL boundary admits
a PL filling over $M$ with exactly the same boundary.

\textbf{Standard bounds for the boundary factors.}\quad
Use the fixed $F$-PL cubical model $Q\subset C=[0,1]^n$ of
Lemma~\ref{lem-concordance-finite-spatial-regularization}, and write $U^Q$ for the conjugated family.
Its boundary restriction has a PL vector extension
\[
 E_\partial:C\times\partial P\longrightarrow C
\]
over $F$: take a finite compatible triangulation over $F$,
leave the prescribed vertex values unchanged, assign a
fixed rational point of $C$ to the other vertices, and
extend affinely. This is a vector extension and assumes
no extension by homeomorphisms. Paste it with $U^Q$ on
$Q\times P$ and use the full-subcomplex extension of Lemma~\ref{lem-concordance-finite-spatial-regularization}
to obtain a continuous definable vector map $E$ on $C\times P$.

Run the PL-normalized coordinate clocks of Lemma~\ref{lem-concordance-exact-relative-pl-filling}, starting
with $(\mathrm{id},E)$. At each stage all component values
lie in a fixed unit cube. If their number is $d$ and the
uniform monotonicity count is $N$, the raw clock height is
at most $1+dN$. Choose its trapezoid normalization parameter
$D$ to be an ordinary integer larger than $\max(3,1+dN)$.
The counts $d,N$ are ordinary finite integers even though
they may depend on the input over $M$.

On the parameter boundary the initial data are PL over $F$.
The finite maximum formula for line variation is semilinear
over $F$ when the input is PL over $F$; continuity makes
the resulting variation function PL over $F$. The
normalization $T_D$ of Lemma~\ref{lem-concordance-exact-relative-pl-filling} has coefficients in $F$,
and the inverse of the resulting parameter-preserving PL
clock has coefficients in $F$ as well. Induction shows
that every boundary clock, and the two final boundary
factors, remain jointly PL over $F$.
Hence the factorization
\begin{equation}
 U_p=s_pr_p^{-1}
 \label{eq:pl-def-116}
\end{equation}
has uniformly spatially Lipschitz factors with standard
bounds, and its boundary factors have standard forward
parameter Lipschitz bounds. The latter assertion follows
from their finite PL descriptors over the Archimedean field
$F$; it is not a rounding of an arbitrary element of $M$.

The factors individually fix the bottom. Indeed the bottom
is a union of coordinate faces of $Q$, and $E=\mathrm{id}$
there. On each free coordinate line in such a face the
evolving vector is $(\mathrm{id},\mathrm{id})$, so its raw
clock is $3t$. The normalization of Lemma~\ref{lem-concordance-exact-relative-pl-filling} is exactly the
identity at height $3$. Coordinates fixed by that face
remain fixed endpoints. Induction gives $r=s=\mathrm{id}$
on the bottom. Both factors preserve the top setwise.

\textbf{Exact relative graph regularization.}\quad
Form the two tagged graph family as in Proposition~\ref{prop-concordance-all-field-higher-surjectivity}. It has a
standard spatial bound and its parameter-boundary graph
family has a standard Hausdorff bound, by the preceding
$F$-PL assertion. Lemma~\ref{lem-concordance-compact-metric-resolution} gives a standard compact Lipschitz
resolution. Add the exact boundary copy of Lemma~\ref{lem-concordance-finite-join-resolution}.
Its tag coordinates, its projection, and its nonconstant
pulled boundary family all have standard bounds.
The finite join estimate and bounded vector clocks
therefore give a map $g:P\to P$ fixing $\partial P$
pointwise and standard Hausdorff control for both pulled
graph families. As in \eqref{eq:pl-def-113}, the common standard
spatial bound converts this to a standard forward
parameter bound for
\[
 \bar r=r\circ g,\qquad \bar s=s\circ g.
\]
Their boundary restrictions are still exactly $r,s$,
and their bottom restrictions are still the identity.

\textbf{The exact PL endpoint and its boundary collar.}\quad
Apply the extension-only relative argument of Lemma~\ref{lem-concordance-exact-relative-pl-filling} to
each factor. Its only Archimedean use was the choice of
a finite Hudson grid against the forward parameter bound.
That bound is now standard, so Proposition~\ref{prop-concordance-all-field-higher-surjectivity} supplies the fixed
finite target data over $F$. The contraction is solved
over $M$ by the residual-minimum argument.

The PL roof normalization of Lemma~\ref{lem-concordance-exact-relative-pl-filling} gives a jointly PL
homotopy track on the parameter boundary. Its inverse
formula evaluates only the given PL boundary inverse.
The target prisms and all boundary source prisms are PL;
the common marked ambient triangulation preserves these
boundary cells setwise. Thus the original boundary map
has the required correspondence after conjugation.
Prescribe it, together with the bottom identity, first.
The total-product cone induction extends it over the
remaining finite prisms. Lower parameter faces may carry
spatial subdivisions; their prisms lie in the already
assigned lower-dimensional product boundary. No PL filling
is assumed at this step.

A fixed PL collar of an inner parameter cube, carrying
the reversed PL boundary track, restores the initial
boundary exactly. All these operations are finite PL
operations over $M$ and require no further metric mesh.
Consequently we obtain jointly PL bottom-fixed families
$R,S$ with the boundary values of $r,s$, respectively.
Their quotient
\begin{equation}
 W_p=S_pR_p^{-1}
 \label{eq:pl-def-117}
\end{equation}
is a PL filling of $U|_{\partial P}$ with exactly its
original end markings and parameter-boundary values.

In particular $h_0$ is PL nullhomotopic over $M$.
Concatenate this nullhomotopy with the PL homotopy
$h\simeq h_0$ supplied by Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients}. The result is a PL
nullhomotopy of $h$, proving injectivity on $\pi_k$.
All concatenations use fixed affine subdivisions of the
time interval, so are jointly PL where asserted.
Together with Proposition~\ref{prop-concordance-all-field-higher-surjectivity} and Theorem~\ref{thm-concordance-component-comparison} this proves \eqref{eq:pl-def-115}.
For a fixed PL vertex \(g\), left translation is the map
\[
 L_g(h)_p=g\circ h_p,\qquad
 L_{g^{-1}}L_g=\operatorname{id}=L_gL_{g^{-1}}.
\]
It commutes with every face and degeneracy and with the inclusion.
It is a simplicial-set isomorphism taking the identity vertex to
\(g\), so the based comparison holds in every component represented
by \(g\). The component bijection supplies such a representative in
each definable component; a chosen definable path transports the
basepoint within that component. Empty or disconnected bases are treated
componentwise as in the preceding results.
\end{proof}
\space
\subsection{Scalar parameter clocks and explicit integer bounds}
\label{sec-metric-explicit-parameter-clocks}
The sampled-derivative construction is motivated by
Kocel-Cynk--Paw{\l}ucki--Valette, Proposition~2.7,
pp.~105--106 \cite{KocelCynkPawluckiValette2019}.
The argument below proves the continuous-family boundary estimates and
an explicit integer recurrence. It gives a second construction of the
resolution in Lemma~\ref{lem-concordance-compact-metric-resolution}.

\begin{proposition}[Explicit bounds for a compact parameter resolution]
\label{prop-metric-explicit-integer-bounds}
In the function-family statement of
Lemma~\ref{lem-concordance-compact-metric-resolution}, put $d=\dim P$ and
\[
 C(d,n)=\prod_{\ell=0}^{d-1}\bigl(2(n+\ell)+5\bigr),\qquad C(0,n)=1.
\]
The finite tagged-cube resolution can be chosen with
$C_\phi=C=C(d,n)$ and $D=\max\{1,d\}$.
For its compact-set consequence with $P\ne\varnothing$ in $[0,1]^n$,
a resolution can be chosen with projection constant $C(d,n)$ and
Hausdorff constant $2C(d,n)$. For $P=\varnothing$, use the empty
tagged domain with $J=0$, $D=1$, and projection and Hausdorff bounds $1$.
This empty case does not require a value for $C(\dim\varnothing,n)$.
The number of tags remains an ordinary finite integer depending on the
fixed definable family.
\end{proposition}
\sourcecredit{\citet{KocelCynkPawluckiValette2019}.}

\newcommand{\BVmeCl}{\operatorname{cl}}
\newcommand{\BVmeDim}{\operatorname{dim}}
\newcommand{\BVmeLip}{\operatorname{Lip}}
\newcommand{\BVmeI}{(0,1)}
\newcommand{\BVmeQ}{[0,1]}
\newcommand{\BVmeNorm}[1]{\left\lVert #1\right\rVert_\infty}

\subsubsection{Setting and foundational facts}

Fix an arbitrary o-minimal expansion $M$ of a real closed field. Parameters
from $M$ are allowed in all definitions. Every use of ``finite'' refers to an
ordinary finite set; every integer appearing below is an ordinary integer
interpreted in $M$. Put $I=(0,1)$ and $Q=[0,1]$. Use the maximum norm on all
finite Cartesian products. A compact definable set means a closed bounded
definable set.

Here are the precise foundational o-minimal inputs used. Each applies to the
fixed arbitrary expansion $M$.
\begin{enumerate}
\item A definable function of one variable has a finite partition into points
and intervals on which it is continuous and either constant or strictly
monotone. Bounded definable functions on an interval have one-sided limits
at its endpoints in $M$. Every nonempty bounded definable subset of $M$ has
a supremum and an infimum in $M$.
\item Definable choice holds for definable relations with nonempty fibers.
Finite $C^1$ cell decomposition holds, compatibly with any prescribed finite
collection of definable sets and definable functions. In particular, a
definable function on an open subset of $M^a$ is $C^1$ on a definable open
dense subset after finitely many open cells have been taken.
\item We use the following dimension consequences of finite cell
decomposition. The dimension of a finite union is the maximum of the
dimensions. A definable subset of an open subset of $M^a$ has empty interior
exactly when its dimension is less than $a$; its closure then still has
dimension less than $a$. For every nonempty definable set $A$,
\[
 \BVmeDim(\BVmeCl A\setminus A)<\BVmeDim A,\qquad
 \BVmeDim\BVmeCl A=\BVmeDim A.
\]
For a definable $A\subset M^a\times M^b$, each set
$E_j=\{u:\BVmeDim A_u=j\}$ is definable and
\[
 \BVmeDim\bigl(A\cap(E_j\times M^b)\bigr)=\BVmeDim E_j+j
 \quad (A_u\ne\varnothing).
\]
A graph has the dimension of its domain, and a zero-dimensional definable
set is finite. These are the usual cell dimension rules: a graph cell adds
zero to the base dimension and a band cell adds one; applying a cylindrical
decomposition to the indicated projection gives the displayed fiber rule.
\item Every compact definable set admits a definable homeomorphism from
the underlying polyhedron of a finite simplicial complex. For a finite
collection of compact definable subsets the triangulation can be chosen
compatible with them. The compact definable triangulation statement is given in Shiota's
author source immediately before Theorem~2.2
\cite{Shiota2010PL}.
\end{enumerate}
The dimension formulations above specify the consequences of
monotonicity, choice, and finite cell decomposition used here.
Definitions and uses of these inputs are given in \cite[pp.~100--107]{KocelCynkPawluckiValette2019}. No parametrization theorem
with an unspecified field-element bound is used below.

We will use elementary definable calculus. Here are the required compactness
and calculus consequences with their justification. A bounded definable
curve $c:(0,\epsilon)\to M^a$ has a limit, coordinate by coordinate, by
monotonicity and definable completeness. Its limit belongs to a closed
set containing the curve. Therefore the image of a compact definable set
under a continuous definable map is closed and bounded. For boundedness,
an alleged unbounded image gives by choice a curve whose image norm exceeds
$1/t$; a limiting point in the domain contradicts continuity. For closedness,
choose a preimage whose image is within $t$ of an alleged missing closure
point and take the domain curve's limit. The same argument proves uniform
continuity on a compact definable set: a failure gives two chosen domain
curves at distance less than $t$ and image distance at least some fixed
$\epsilon>0$, whose domain limits coincide. The extrema of a continuous
definable scalar function on a compact definable set consequently exist.
The intermediate value theorem follows by taking the supremum of a definable
sublevel set. Rolle's theorem follows from extrema, and the mean value
theorem follows by applying Rolle's theorem after subtracting a linear
function. The chain rule and the usual algebra of difference quotients hold
over the field. These arguments use no Archimedean axiom.

\subsubsection{Two generic boundary lemmas}

\begin{lemma}[Generic continuous boundary extension]\label{lem-metric-explicit-boundary}
Let $W\subset M^d$ be open definable, let $\epsilon>0$, and let
\[
 v:W\times(0,\epsilon)\longrightarrow[-1,1]
\]
be continuous and definable. There is a relatively closed definable
$\Sigma\subset W$ of dimension less than $d$ such that $v$ extends
continuously and definably to
$(W\setminus\Sigma)\times[0,\epsilon)$.
\end{lemma}
\sourcecredit{\citet[pp.~100--107]{KocelCynkPawluckiValette2019}; \citet{Shiota2010PL}.}

\begin{proof}
Let $\Gamma$ be the graph of $v$, and set
\[
 B=\BVmeCl\Gamma\cap\bigl(W\times\{0\}\times[-1,1]\bigr).
\]
We regard $B_p$ as a subset of the final coordinate. It is nonempty:
the bounded definable function $t\mapsto v(p,t)$ has a limit as
$t\downarrow0$. It is an interval. Indeed, take $a<b$ in $B_p$ and
$c\in(a,b)$. Within an arbitrarily small convex box about $(p,0)$ with
positive final coordinate, there are points where $v<c$ and where $v>c$.
Such a box can be chosen inside $W\times(0,\epsilon)$ in its positive
part. The segment between those two points remains in the box, and the
intermediate value theorem supplies a point with value $c$. This proves
$c\in B_p$.

Now $B$ lies in the frontier of the graph, so
$\BVmeDim B\le d$. The set
\[
 E=\{p\in W:B_p\text{ has more than one point}\}
\]
has dimension at most $d-1$, since every such fiber contains an interval.
Let $\Sigma=\BVmeCl_W E$. For $p\in W\setminus\Sigma$, write
$B_p=\{v_0(p)\}$. This defines a definable boundary value.

The extension by $v_0$ is continuous. To check the only new issue, fix
$(p_0,0)$ with $p_0\notin\Sigma$. A failure of continuity would, by
definable choice, give points at distance less than $t$ from $(p_0,0)$
whose extended values differ from $v_0(p_0)$ by at least a fixed positive
number. Those bounded values have a limit after decreasing $t$.
The graph of the extension is contained in $\BVmeCl\Gamma$, so the resulting
limit belongs to $B_{p_0}$ and differs from $v_0(p_0)$. This contradicts
the singleton property.
\end{proof}

\begin{lemma}[Transverse derivatives on a bounded collar]\label{lem-metric-explicit-collar}
Let $W\subset M^d$ be open definable, $d\ge1$, let $\epsilon>0$, and let
$v:W\times(0,\epsilon)\to M$ be bounded, definable, and $C^1$.
Fix $i\in\{1,\ldots,d\}$. There is a relatively closed definable
$\Sigma\subset W$ of dimension less than $d$ such that
\[
 \lim_{t\downarrow0}\frac{\partial v}{\partial p_i}(p,t)\in M
 \qquad(p\in W\setminus\Sigma).
\]
In fact the derivative has a continuous definable extension across the
boundary after that exceptional set is removed.
\end{lemma}
\sourcecredit{\citet[pp.~100--107]{KocelCynkPawluckiValette2019}; \citet{Shiota2010PL}.}

\begin{proof}
Use the explicit definable homeomorphism
\[
 \theta:M\longrightarrow(-1,1),\qquad
 \theta(a)=\frac{a}{1+|a|},\qquad
 \theta^{-1}(b)=\frac{b}{1-|b|}.
\]
Apply Lemma~\ref{lem-metric-explicit-boundary} to
$\theta(\partial v/\partial p_i)$. On the resulting open dense set
$W_0$, its boundary value $g_0:W_0\to[-1,1]$ is continuous. We show that
each of $g_0^{-1}(1)$ and $g_0^{-1}(-1)$ has empty interior.

Suppose an open subset of $W_0$ has $g_0=1$. Choose a closed line segment
$[a,b]$ of positive length $\ell=b_i-a_i$ in that subset, parallel to the
$p_i$ axis. Choose $R\in M_{\ge0}$ with $|v|\le R$, and put
$H=(2R+1)/\ell$. The continuous extended function
$\theta(\partial v/\partial p_i)$ is uniformly continuous on
$[a,b]\times[0,\epsilon/2]$. Its boundary value is identically $1$.
Consequently, for some $\eta>0$,
\[
 \frac{\partial v}{\partial p_i}(p,t)>H
 \qquad(p\in[a,b],\ 0<t<\eta).
\]
For any one such $t$, the mean value theorem gives
$v(b,t)-v(a,t)>H\ell=2R+1$, contradicting $|v|\le R$.
The argument with signs reversed treats the value $-1$.

Remove from $W$ the relative closure of the original exceptional set
and those two endpoint-value sets. This set has dimension less than $d$.
The remaining boundary values belong to $(-1,1)$, so composition with
$\theta^{-1}$ gives the asserted finite continuous derivative extension.
The field elements $R,H,\eta$ in this proof are used only to prove
finiteness of a limit; none is promoted to an ordinary integer.
\end{proof}

\subsubsection{Generic bounds for the actual continuous family}

\begin{lemma}[Finite derivative supremum on generic parameter fibers]
\label{lem-metric-explicit-fibersup}
Let $\Omega\subset M^d$ be open definable, $d\ge1$, and let
\[
 G:\Omega\times Q^m\longrightarrow Q^s
\]
be continuous and definable. Suppose each $G(p,\cdot)$ is
$L$-Lipschitz, for one $L\in M_{\ge0}$. Fix a parameter coordinate $p_i$.
There are a definable open dense subset
$U\subset\Omega\times I^m$ on which $G$ is $C^1$, and a definable open
dense $\Omega_0\subset\Omega$, with the following properties:
\begin{enumerate}
\item $U_p$ is dense in $I^m$ for every $p\in\Omega_0$;
\item the quantity
\begin{equation}\label{eq-metric-explicit-H}
 H(p)=\sup_{\substack{1\le j\le s\\ y\in U_p}}
 \left|\frac{\partial G_j}{\partial p_i}(p,y)\right|
\end{equation}
belongs to $M_{\ge0}$ for every $p\in\Omega_0$.
\end{enumerate}
For $m=0$, $I^0$ is the singleton, and the supremum is over the finitely
many output coordinates.
\end{lemma}
\sourcecredit{\citet[pp.~100--107]{KocelCynkPawluckiValette2019}; \citet{Shiota2010PL}.}

\begin{proof}
Take for $U$ the union of the open cells in a compatible $C^1$ cell
decomposition of the domain and $G$. Its complement has dimension at most
$d+m-1$. The fiber dimension rule shows that
\[
 B=\{p:\BVmeDim(I^m\setminus U_p)=m\}
\]
has dimension less than $d$. On $\Omega\setminus\BVmeCl_\Omega B$, every
$U_p$ is open dense. If $m=0$, restricting to the $C^1$ locus already
proves the assertion.

Assume $m>0$. Let $E$ be the definable set of remaining parameters for
which the supremum in \eqref{eq-metric-explicit-H} is unbounded. We prove that $E$ has
empty interior. Suppose $W\subset E$ is nonempty open. Definable choice
gives, for $(p,t)\in W\times(0,1)$, an index $j(p,t)$ and a point
$\alpha(p,t)\in U_p$ with
\begin{equation}\label{eq-metric-explicit-largechoice}
 \left|\frac{\partial G_{j(p,t)}}{\partial p_i}
          (p,\alpha(p,t))\right|>\frac1t.
\end{equation}
Apply cylindrical $C^1$ cell decomposition, with $t$ last, to $j$ and
$\alpha$. Over some nonempty open base cell, the lowest positive
$t$-cell is $0<t<\epsilon(p)$, with $\epsilon$ positive continuous,
$j$ constant, and $\alpha$ of class $C^1$. By taking a smaller open
box $W_1$ in that base cell and a fixed $\epsilon_1>0$, we obtain
$W_1\times(0,\epsilon_1)$ on which these statements hold. Denote the
constant index by $j_0$.

Both the coordinates of $\alpha$ and
\[
 g(p,t)=G_{j_0}(p,\alpha(p,t))
\]
are bounded definable $C^1$ functions on this collar. The latter assertion
uses $(p,\alpha(p,t))\in U$, where $G$ is $C^1$. Lemma~\ref{lem-metric-explicit-collar}
applied to these finitely many functions gives a $p\in W_1$ for which
all their $p_i$ derivatives have finite limits as $t\downarrow0$.
At every point of $U$, the original Lipschitz assumption implies
\[
 \left|\frac{\partial G_j}{\partial y_a}\right|\le L
 \quad(1\le a\le m,\ 1\le j\le s),
\]
by taking one-coordinate difference quotients. The chain rule therefore
gives, at the selected $p$,
\[
 \left|\frac{\partial G_{j_0}}{\partial p_i}
               (p,\alpha(p,t))\right|
 \le \left|\frac{\partial g}{\partial p_i}(p,t)\right|
      +L\sum_{a=1}^m
           \left|\frac{\partial\alpha_a}{\partial p_i}(p,t)\right|.
\]
Its right side is bounded by a field element for all sufficiently small
positive $t$. This contradicts \eqref{eq-metric-explicit-largechoice}. Thus
$\BVmeDim E<d$. Remove the relative closures of $B$ and $E$ from $\Omega$.
The remaining open dense set is $\Omega_0$. Definable completeness
gives the finite supremum \eqref{eq-metric-explicit-H}, and its definition makes it a
definable function.
\end{proof}

\subsubsection{A scalar change of parameter with an integer bound}

\begin{lemma}[One parameter coordinate]\label{lem-metric-explicit-onecoord}
Let $d\ge1$, $m\ge0$, $s\ge1$, let $\Omega\subset I^d$ be nonempty
open definable, and let
$G:\Omega\times Q^m\to Q^s$ be continuous and definable.
Let $L\ge1$ be an ordinary integer and suppose each $G(p,\cdot)$ is
$L$-Lipschitz. Write $p=(a,t)\in M^{d-1}\times M$.
There are finitely many open cells $C_\nu\subset\Omega$, whose union
is dense in $\Omega$, and definable $C^1$ diffeomorphisms
\[
 \varphi_\nu:B_\nu\times I\longrightarrow C_\nu,
 \qquad \varphi_\nu(a,u)=(a,\tau_\nu(a,u)),
\]
where $B_\nu\subset I^{d-1}$ is open definable, such that the map
\begin{equation}\label{eq-metric-explicit-liftedfamily}
 (a,u,y)\longmapsto
 \bigl(\varphi_\nu(a,u),G(\varphi_\nu(a,u),y)\bigr)
\end{equation}
has a continuous definable extension
\[
 \mathcal G_\nu:B_\nu\times Q^{m+1}\longrightarrow Q^{d+s}.
\]
For every fixed $a$, its dependence on $(u,y)$ is
$(2m+5)L$-Lipschitz.
\end{lemma}
\sourcecredit{\citet[pp.~100--107]{KocelCynkPawluckiValette2019}; \citet{Shiota2010PL}.}

\begin{proof}
Apply Lemma~\ref{lem-metric-explicit-fibersup} with $p_i=t$, obtaining $U$, $\Omega_0$,
and $H$. For every $p\in\Omega_0$, choose definably an index $j(p)$
and $\delta(p)\in U_p$ such that
\begin{equation}\label{eq-metric-explicit-witness}
 H(p)\le
 2\left|\frac{\partial G_{j(p)}}{\partial t}(p,\delta(p))\right|.
\end{equation}
When $H(p)=0$, any point in the nonempty fiber and any index are
admissible. For a positive supremum, the factor $2$ makes a witness
available whether or not the supremum is attained. For $m=0$ the
point $\delta$ is the unique empty tuple.

On finitely many open cells covering a dense subset of $\Omega_0$,
the index $j$ is constant, $\delta$ is $C^1$, and
\[
 h(p)=G_j(p,\delta(p))
\]
is $C^1$. The last assertion follows because the selected points lie in
$U$. Refine the cells so that each of
$\partial_t\delta_1,\ldots,\partial_t\delta_m,\partial_t h$ has
constant sign (allowing zero). A cell has the form
\[
 C=\{(a,t):a\in B,\ b_-(a)<t<b_+(a)\},
 \qquad 0\le b_-<b_+\le1,
\]
with $B$ open in $I^{d-1}$ and the endpoints of class $C^1$.
Write
\[
 (f_1,\ldots,f_{m+1})=(\delta_1,\ldots,\delta_m,h),
 \qquad \sigma_\ell=\operatorname{sgn}(\partial_t f_\ell)
 \in\{-1,0,1\}.
\]
Each $f_\ell$ takes values in $[0,1]$. Its one-sided endpoint values
$f_\ell^-(a),f_\ell^+(a)$ exist and are definable. Decompose $B$
further into open cells on which these finitely many endpoint functions
are $C^1$, and restrict $C$ to those cells. Only a set of dimension less
than $d$ has been discarded. All these refinements use ordinary finite
cell decompositions.

On such a cell define
\begin{align*}
 S(a,t)&=t-b_-(a)
       +\sum_{\ell=1}^{m+1}
         \sigma_\ell\bigl(f_\ell(a,t)-f_\ell^-(a)\bigr),\\
 A(a)&=b_+(a)-b_-(a)
       +\sum_{\ell=1}^{m+1}
          \sigma_\ell\bigl(f_\ell^+(a)-f_\ell^-(a)\bigr).
\end{align*}
All summands in $A$ are nonnegative, and each is at most $1$. Therefore
\begin{equation}\label{eq-metric-explicit-rangeA}
 0<A(a)\le m+2=:N,
 \qquad
 \partial_tS(a,t)=1+\sum_{\ell=1}^{m+1}|\partial_t f_\ell(a,t)|\ge1.
\end{equation}
For each $a$, $S(a,\cdot)$ increases from $0$ to $A(a)$.
Define $\tau(a,u)$ uniquely by
\begin{equation}\label{eq-metric-explicit-inverse}
 S(a,\tau(a,u))=uA(a),\qquad 0<u<1.
\end{equation}
This is a definable $C^1$ inverse with parameters. For completeness,
continuity follows by placing two values of $t$ on opposite sides of
the solution and using continuity of $S$ and $A$; strict monotonicity
keeps the nearby solution between them. Difference quotients in
\eqref{eq-metric-explicit-inverse}, together with $\partial_tS>0$, give
\[
 \partial_u\tau=\frac{A}{\partial_tS},\qquad
 \partial_{a_i}\tau=
 \frac{u\partial_{a_i}A-\partial_{a_i}S}{\partial_tS},
\]
with the right sides evaluated at $(a,\tau(a,u))$. They are continuous.
Thus $\varphi(a,u)=(a,\tau(a,u))$ is a $C^1$ diffeomorphism onto $C$,
and
\begin{equation}\label{eq-metric-explicit-tau-bound}
 0<\partial_u\tau\le N.
\end{equation}

The sampled value satisfies the exact chain rule
\[
 \partial_t h(p)
 =\partial_tG_j(p,\delta(p))
   +\sum_{a=1}^m
        \partial_{y_a}G_j(p,\delta(p))\,\partial_t\delta_a(p).
\]
Using \eqref{eq-metric-explicit-witness} and the fiber Lipschitz bound, we obtain
\[
 H(p)\le2\left(|\partial_t h(p)|
                       +L\sum_{a=1}^m|\partial_t\delta_a(p)|\right).
\]
Multiplication by the explicit derivative of $\tau$ gives
\begin{align}
 H(\varphi(a,u))\,|\partial_u\tau(a,u)|
 &\le
 2A(a)\,
 \frac{|\partial_t h|+L\sum_a|\partial_t\delta_a|}
      {1+|\partial_t h|+\sum_a|\partial_t\delta_a|}\notag\\
 &\le 2NL=:B_*.\label{eq-metric-explicit-integerbound}
\end{align}
The second inequality uses $L\ge1$. This is an ordinary integer
bound. The possibly large field-valued function $H$ has been eliminated
by the displayed identity and inequality.

We verify the Lipschitz assertion despite the exceptional differentiability
locus. Fix $a\in B$. At every $(u,y)$ for which
$(\varphi(a,u),y)\in U$, the chain rule and
\eqref{eq-metric-explicit-integerbound} give
\begin{equation}\label{eq-metric-explicit-goodderivative}
 \left|\partial_u\bigl(G_j(\varphi(a,u),y)\bigr)\right|
 \le B_*\qquad(1\le j\le s).
\end{equation}
For every fixed $u$, the good $y$ set is open dense in $I^m$.
Consequently the complement of the good set in $I\times I^m$ has
dimension at most $m$. By the fiber dimension rule, for $y$ in a
definable dense subset of $I^m$ the exceptional $u$ set is finite.
For each such $y$, the continuous one-variable function
$u\mapsto G(\varphi(a,u),y)$ is $C^1$ off that finite set.
Apply the mean value theorem on the finitely many intervening
intervals, pass to their endpoints by continuity, and add their
lengths. Equation~\eqref{eq-metric-explicit-goodderivative} gives
\[
 \BVmeNorm{G(\varphi(a,u),y)-G(\varphi(a,u'),y)}
 \le B_*|u-u'|.
\]
Continuity extends this inequality from the dense set to every
$y\in Q^m$. For $m=0$ every relevant point is good and the same
inequality follows directly by the mean value theorem.

For arbitrary $(u,y),(u',y')\in I\times Q^m$, we therefore have
\begin{align*}
 &\BVmeNorm{G(\varphi(a,u),y)-G(\varphi(a,u'),y')}\\
 &\hspace{1cm}\le B_*|u-u'|+L\BVmeNorm{y-y'}\\
 &\hspace{1cm}\le(2N+1)L\,
       \max\{|u-u'|,\BVmeNorm{y-y'}\}.
\end{align*}
By \eqref{eq-metric-explicit-tau-bound}, the first $d$ coordinates in
\eqref{eq-metric-explicit-liftedfamily} have Lipschitz constant at most $N$ in this
fiber. Hence the whole displayed family has fiber Lipschitz constant
\[
 L'=(2N+1)L=(2m+5)L.
\]

The uniform bound gives unique endpoint values at $u=0,1$, by bounded
definable one-variable limits. They form a definable extension and retain
the same fiber Lipschitz bound. This extension is jointly continuous
also as $a$ varies: for a point at $u=0$ or $u=1$, first choose one
nearby interior value of $u$ to make the uniform Lipschitz error small,
then use the original continuity at that interior value, and finally
use the same uniform Lipschitz bound for the other endpoint error.
The first $d$ coordinates extend to
$(a,b_-(a))$ and $(a,b_+(a))$, respectively. All coordinates remain
in $[0,1]$. This proves every assertion of the lemma.
\end{proof}

\subsubsection{Iteration and closed cubes}

For ordinary integers $d,m\ge0$ and $L\ge1$, define
\begin{equation}\label{eq-metric-explicit-Lambda}
 \Lambda(d,m,L)
 =L\prod_{\ell=0}^{d-1}\bigl(2(m+\ell)+5\bigr),
\end{equation}
with the empty product equal to $1$.

\begin{proposition}[Resolution on an open parameter domain]
\label{prop-metric-explicit-open}
Let $\Omega\subset I^d$ be nonempty open definable, and let
$G:\Omega\times Q^m\to Q^s$ be continuous and definable with
$L$-Lipschitz fibers, where $L\ge1$ is an ordinary integer.
There are finitely many definable $C^1$ diffeomorphisms
\[
 \psi_\nu:I^d\longrightarrow V_\nu\subset\Omega
\]
onto open subsets whose union is dense in $\Omega$, such that
$\psi_\nu$ and
\[
 (z,y)\longmapsto G(\psi_\nu(z),y)
\]
are both $\Lambda(d,m,L)$-Lipschitz on their respective domains.
\end{proposition}
\sourcecredit{\citet[pp.~100--107]{KocelCynkPawluckiValette2019}; \citet{Shiota2010PL}.}

\begin{proof}
Induct on the ordinary integer $d$. If $d=0$, the open nonempty
parameter domain consists of the empty tuple. Use its identity map;
the assertion is exactly the fiber Lipschitz bound.

For $d\ge1$, apply Lemma~\ref{lem-metric-explicit-onecoord}. For each resulting cell
$C_\nu$ apply the induction assertion, in dimension $d-1$, to
\[
 \mathcal G_\nu:B_\nu\times Q^{m+1}\to Q^{d+s},
 \qquad L'=(2m+5)L.
\]
Write its finitely many parameter maps as
$\chi_{\nu\mu}:I^{d-1}\to W_{\nu\mu}\subset B_\nu$. Define
\[
 \psi_{\nu\mu}(v,u)
       =\varphi_\nu(\chi_{\nu\mu}(v),u).
\]
This is a $C^1$ diffeomorphism onto the open set
$\varphi_\nu(W_{\nu\mu}\times I)$. Their union is dense in
$C_\nu$ because the union of the $W_{\nu\mu}$ is dense in $B_\nu$
and $\varphi_\nu$ is a homeomorphism. Since the cells' union is
dense in $\Omega$, all these chart images together are dense in
$\Omega$.

The inductive Lipschitz assertion for the full vector
\[
 \mathcal G_\nu(\chi_{\nu\mu}(v),(u,y))
 =\bigl(\psi_{\nu\mu}(v,u),
      G(\psi_{\nu\mu}(v,u),y)\bigr)
\]
controls both required maps. Its constant is
\[
 \Lambda(d-1,m+1,(2m+5)L)
       =\Lambda(d,m,L).
\]
Permuting the order of the maximum-norm coordinates changes no distance.
This completes the induction.
\end{proof}

\begin{lemma}[Closed-cube extension and coverage]\label{lem-metric-explicit-closed}
Every definable $A$-Lipschitz map $f:I^d\to Q^b$, for a field element
$A\ge0$, has a unique definable continuous $A$-Lipschitz extension
$\bar f:Q^d\to Q^b$. For the charts in Proposition~\ref{prop-metric-explicit-open},
the extended chart images satisfy
\[
 \bigcup_\nu\bar\psi_\nu(Q^d)=\BVmeCl\Omega.
\]
\end{lemma}
\sourcecredit{\citet[pp.~100--107]{KocelCynkPawluckiValette2019}; \citet{Shiota2010PL}.}

\begin{proof}
For $a\in Q^d$, let $c=(1/2,\ldots,1/2)$ and define
\[
 \bar f(a)=\lim_{t\downarrow0}f((1-t)a+tc).
\]
The limit exists by bounded definable monotonicity, and its formula is
definable. For $z\in I^d$, the original bound and passage to the limit
give $\BVmeNorm{f(z)-\bar f(a)}\le A\BVmeNorm{z-a}$. Applying the same
bound to the two interior radial points for $a,b\in Q^d$ and taking
the limit gives
$\BVmeNorm{\bar f(a)-\bar f(b)}\le A\BVmeNorm{a-b}$. This proves the
extension and its continuity; uniqueness follows from density.
The case $d=0$ is immediate.

Each $\bar\psi_\nu(Q^d)$ lies in $\BVmeCl\Omega$ and is closed, being
the image of a compact definable set under a continuous definable map.
Their union is finite and contains the dense union of the open chart
images. It therefore contains $\BVmeCl\Omega$, proving equality.
\end{proof}

\subsubsection{The function-family construction}

\begin{proof}[Proof of Proposition~\ref{prop-metric-explicit-integer-bounds}: function families]
Take a finite definable triangulation
$h:|\mathcal K|\to P$. For each simplex $\sigma\in\mathcal K$
of dimension $d_\sigma$, with vertices
$v_0,\ldots,v_{d_\sigma}$, define explicitly a continuous surjection
$q_\sigma:Q^{d_\sigma}\to\sigma$ as follows. Put
\[
 T(u)=\max\left\{1,\sum_{i=1}^{d_\sigma}u_i\right\},\qquad
 w_i(u)=\frac{u_i}{T(u)},\qquad
 w_0(u)=1-\sum_{i=1}^{d_\sigma}w_i(u),
\]
and
\[
 q_\sigma(u)=\sum_{i=0}^{d_\sigma}w_i(u)v_i.
\]
The weights are nonnegative and sum to one. Every vector of barycentric
weights is attained: choose $u_i=w_i$ for $i\ge1$, so that $T(u)=1$.
For a zero-dimensional simplex take the unique map from $Q^0$.
Thus $h_\sigma=h\circ q_\sigma$ is continuous definable onto
$h(\sigma)$, and these finitely many images cover $P$.

Use the following explicit coordinate map:
\[
 (p,v)\longmapsto\left(p,\frac{v}{1+K_0}\right).
\]
Its inverse on its image is $(p,w)\mapsto(p,(1+K_0)w)$, and the
distance of two second blocks is exactly multiplied by
$(1+K_0)^{-1}$. Appending a constant zero coordinate also covers
zero-dimensional output spaces without a change of distances.
For each simplex it gives the family
\[
 G_\sigma(u,x)=
 \left(h_\sigma(u),
       \frac{F(h_\sigma(u),x)}{1+K_0},0\right)
 \in Q^{k+r+1}.
\]
It is continuous on $Q^{d_\sigma}\times Q^n$. Its dependence on
$x$ is $1$-Lipschitz, since $K_0/(1+K_0)\le1$ and the first block
does not change with $x$.

Apply Proposition~\ref{prop-metric-explicit-open} to its restriction to
$I^{d_\sigma}\times Q^n$, with $L=1$. Lemma~\ref{lem-metric-explicit-closed}
extends the finitely many charts to
$\bar\psi_{\sigma\nu}:Q^{d_\sigma}\to Q^{d_\sigma}$ whose
images cover that cube. By the continuity of $G_\sigma$ on the full
closed cube, the bound for its pullback extends to every closed-domain
point. Explicitly, the continuous map
\[
 (z,x)\longmapsto
 \left(h_\sigma(\bar\psi_{\sigma\nu}(z)),
 \frac{F(h_\sigma(\bar\psi_{\sigma\nu}(z)),x)}{1+K_0},0\right)
\]
agrees on $I^{d_\sigma}\times Q^n$ with the map bounded in
Proposition~\ref{prop-metric-explicit-open}; density and the closed Lipschitz
inequality give the same bound everywhere. Therefore
\[
 \phi_{\sigma\nu}=h_\sigma\circ\bar\psi_{\sigma\nu}
\]
is $\Lambda(d_\sigma,n,1)$-Lipschitz, and
$(z,x)\mapsto F(\phi_{\sigma\nu}(z),x)$ is
$\Lambda(d_\sigma,n,1)(1+K_0)$-Lipschitz. These images cover
$P$.

Let $q=\max_{\sigma\in\mathcal K}d_\sigma$. To identify this with
$d=\dim P$, form the graph
$\Gamma_h=\{(u,h(u)):u\in|\mathcal K|\}$ of the definable
triangulation homeomorphism. Both coordinate projections of $\Gamma_h$
have singleton fibers. The fiber dimension formula and the finite union
of simplices therefore give
\[
 \BVmeDim P=\BVmeDim\Gamma_h=\BVmeDim|\mathcal K|
 =\max_{\sigma\in\mathcal K}d_\sigma=q.
\]
Put
\[
 D=\max\{1,q\},\qquad
 C_\phi=C=\prod_{\ell=0}^{q-1}(2(n+\ell)+5).
\]
Pad each chart to $Q^D$ by ignoring the extra coordinates, and enumerate
the resulting finite family by the ordinary integers $1,\ldots,J$.
Set $\phi(j,z)=\phi_j(z)$. Every displayed constant is an ordinary
integer; the proof constructs $J$ through finitely many decompositions
and choices for the particular fixed family.

Within a tag the stated bounds have just been proved. For different
tags $j\ne j'$, the maximum-norm input distance is at least
$|j-j'|\ge1$. All values of $\phi$ lie in $Q^k$, and all values of
$F$ lie in $Q^r$, so both output distances are at most $1$.
Since $C_\phi\ge1$ and $C(1+K_0)\ge1$, the bounds also hold
between distinct tags. The tagged map is continuous because each
tag is isolated and each chart is continuous. It is surjective by
the chart coverage already established.
\end{proof}

\paragraph{Quantifiers.}
The proof starts with one fixed expansion $M$, one fixed definable
$P$, one fixed definable $F$, and the given field element $K_0$.
Its choices and cell decompositions take place for those data. Each
decomposition has an ordinary finite number of cells. In contrast to
an approximation of a field element by an integer, the integers in
\eqref{eq-metric-explicit-rangeA}, \eqref{eq-metric-explicit-integerbound}, and \eqref{eq-metric-explicit-Lambda}
come from the numbers of coordinates and finitely many algebraic
operations on ordinary integers. The sole appearance of the given
$K_0$ in the final function bound is the exact factor $1+K_0$ obtained
by reversing the explicitly displayed coordinate map. No uniform
claim across an additional varying parameter or across formulas
is needed.

\subsubsection{The compact-set consequence}

\begin{proof}[Proof of Proposition~\ref{prop-metric-explicit-integer-bounds}: compact-set families]
For $P=\varnothing$, take $J=0$, $D=A=B=1$, and the unique map
from the empty tagged domain to $P$. Henceforth assume $P\ne\varnothing$.
For nonempty compact $A\subset Q^n$ define
\[
 d_A(x)=\min_{a\in A}\BVmeNorm{x-a},\qquad x\in Q^n.
\]
The minimum exists by compactness and the extreme value property stated
above. Its graph has a first-order definition using a minimum witness
and comparison with all points of $A$, so the family
\[
 f:P\times Q^n\to Q,\qquad f(p,x)=d_{C_p}(x)
\]
is definable. The triangle inequality gives
\[
 |d_A(x)-d_A(y)|\le\BVmeNorm{x-y}.
\]
For nonempty compact $A,B\subset Q^n$, their Hausdorff distance is
\[
 d_H(A,B)=\max\left\{
       \max_{a\in A}d_B(a),\ \max_{b\in B}d_A(b)\right\}.
\]
For any $x$ and a point $a\in A$ attaining $d_A(x)$, choose
$b\in B$ attaining $d_B(a)$. Then
$d_B(x)\le\BVmeNorm{x-a}+\BVmeNorm{a-b}\le d_A(x)+d_H(A,B)$.
Reverse $A,B$ to obtain
\begin{equation}\label{eq-metric-explicit-distancefunctions}
 |d_A(x)-d_B(x)|\le d_H(A,B).
\end{equation}
Consequently
\[
 |f(p,x)-f(q,y)|\le\BVmeNorm{x-y}+d_H(C_p,C_q).
\]
Hausdorff continuity of the family proves joint continuity of $f$;
its fibers are $1$-Lipschitz.

The precise relation between the two metrics is the identity
\begin{equation}\label{eq-metric-explicit-isometry}
 d_H(A,B)=\max_{x\in Q^n}|d_A(x)-d_B(x)|.
\end{equation}
The upper bound is \eqref{eq-metric-explicit-distancefunctions}. For $x=a\in A$,
the expression equals $d_B(a)$; for $x=b\in B$, it equals $d_A(b)$.
Taking both extrema proves the reverse inequality. This verifies
the exact map $A\mapsto d_A|_{Q^n}$ and its distance identity.

Apply the function-family construction just proved to $f$, with $r=1$ and $K_0=1$.
It provides $\phi$ with an ordinary integer bound $C_\phi$ and
the pullback bound
\[
 |f(\phi(z),x)-f(\phi(z'),x)|\le2C\BVmeNorm{z-z'}
 \quad(x\in Q^n).
\]
Taking the maximum over $x$ and using \eqref{eq-metric-explicit-isometry} proves
the required Hausdorff bound with $A=C_\phi$ and $B=2C$.
All these constants are ordinary integers.
\end{proof}

\space
\section{Casson--Sullivan classes when the upper end moves}
\label{sec:casson-moving-end}

The relative Casson--Sullivan class and its realization are due to
Galvin \cite[Sections~2.2 and~4; Theorem~1.7 and
Propositions~4.10,~4.13]{C3Galvin2026}, using the surgery theorem of
Hambleton--Milgram--Taylor--Williams
\cite[Theorem~A(b), pp.~351--352]{C3HMTW1988}.
Hamstrom's joint PL comparison of three-manifold automorphism groups
\cite[Section~2.3 and Theorem~3.1.2, pp.~222--226]{Hamstrom1974}
allows the relative class to descend through a moving upper end.
For a closed connected three-manifold this gives the natural
homomorphism \(c_B\) in Theorem~\ref{thm:casson-moving-end}; for
oriented finite fundamental group it realizes every value with both
ends fixed.  The three-torus has zero homomorphism, while the
three-sphere has the degree-two comparison
\(0\to\mathbb Z/2\).  The fully boundary-fixed cylinder on a
four-dimensional base has comparison fiber
\(\operatorname{Map}(B,K(\mathbb F_2,1))\), with the unbased mapping
space and the precise trace ambiguity of
Theorem~\ref{thm:casson-four-endpoint-obstruction}.

The general sphere concordance sequence is classical:
Burghelea--Lashof state its TOP fiber identification, with attribution
to Kuiper--Lashof, in their 1976 preprint
\cite[printed pp.~2,~7]{C3BurgheleaLashof1976Stability}.
The complete models below retain its actual global block arrow and
derive the stated low-degree consequences from the named rank-four input.
The \hyperref[sec:casson-literature-maps]{literature comparison} prints
the maps to Galvin's block cylinders, the Kalliongis--McCullough
detector and the higher-dimensional concordance-stabilization results.

The proofs have the following seven steps.
\begin{enumerate}
\item Hamstrom's component and loop comparisons replace the upper-end
path by a joint PL path.  The relative difference cocycle then gives
choice independence, additivity and inverse-pullback naturality.
\item The lifted three-manifold chain complex gives periodic group
cohomology.  The simple surgery formula and Galvin's full-boundary
product realize the prescribed class with its original marking.
\item Lin--Xie--Zhang's detected smooth classes are localized away
from the spherical caps by one common embedding.  Complete relative
BLR and Whitehead transfers give two PL injections, and their
cross-commuting difference lies in the kernel of ordinary forgetting.
\item Disk restriction, joint germs and annuli give complete models
of the classical sphere concordance sequence. The one-point and
two-point stabilizer constructions are related by explicit subgroup
inclusions, and their radial charts give the actual global block
stabilization.
\item Kirby--Siebenmann's relative classification on the open
five-manifold with fixed tails identifies the cylinder structure
space.  Endpoint lifting and the explicit path models give the
comparison fibers, the trace map and the exact component criterion.
\item The simply connected relative surgery construction realizes
classes with all boundary collars retained.  The ordinary
concordance contraction turns them into supported based-loop traces.
\item For the stated hyperbolic and CAT(0) groups, the precise
simple assembly maps in dimensions six, seven and eight are
isomorphisms.  The marked normal cylinder computes both orbit maps;
central evaluation and the explicit torus loops settle the stated
component and ordinary-trace conclusions.
\end{enumerate}

All ordinary cohomology in this section has coefficients
\(\mathbb F_2\).  For a closed PL manifold \(B\), write
\(X=B\times I\), where \(I=[0,1]\), and let
\(P_{\mathrm{TOP}}(B)\) be the compact-open group of homeomorphisms
of \(X\) fixing \(B\times\{0\}\) pointwise.  The upper face is
preserved and free.  When a spatial boundary is allowed, the whole
\(\partial B\times I\) is fixed as well.  The PL simplicial group
\(P_{\mathrm{PL}}(B)\) consists of homeomorphisms of
\(X\times\Delta^q\) preserving the full parameter projection,
jointly PL with jointly PL inverses, and fixing the product of the
marked set with \(\Delta^q\).  TOP comparisons use the ordinary
singular simplicial group.  Group laws are composition.
We abbreviate \(P_{\mathrm{TOP}}(B)\) to \(P(B)\).

For a closed three-dimensional base, interval suspension is
\[
 \sigma:H^j(B;\mathbb F_2)\xrightarrow{\ \cong\ }
 H^{j+1}(B\times I,B\times\partial I;\mathbb F_2).
\]
The relative stable PL difference \(\mathrm{cs}(F)\) for a map with
PL boundary values compares its transported tangent reduction with
the product reduction, with their specified boundary comparison.
Equivalently, its suspension is the relative Kirby--Siebenmann
class of the mapping cylinder with the indicated product boundary
markings \cite[Definition~2.11 and Proposition~2.23,
pp.~2503--2504,~2508--2509]{C3Galvin2026}.

Theorems~\ref{thm:casson-moving-end} and~\ref{thm:casson-four-endpoint-obstruction} and
Corollaries~\ref{cor:casson-supported-three} and~\ref{cor:casson-four-trace-fibre} come from
Theorems~1.1 and~5.1 and Corollaries~4.1 and~5.2 of \cite{IVA_CassonSullivan2026}, where they are
proved; Corollaries~\ref{cor:casson-supported-four} and~\ref{cor:casson-four-torus} correspond to
its Corollaries~5.3 and~5.4.
\begin{theorem}\label{thm:casson-moving-end}
For every closed connected PL three-manifold $B$, there is a homomorphism
\[
                    c_B:\pi_0P(B)\longrightarrow H^2(B).
\]
On a concordance $F$ with PL upper end it is $\sigma^{-1}\mathrm{cs}(F)$. It vanishes on the image of $\pi_0P_{\rm PL}(B)$ and on the image of definable concordances for every fixed o-minimal expansion of $\mathbb R$. Conjugation by $f\times\mathrm{id}$ for a PL homeomorphism $f:B\to B'$ transports the value by $(f^{-1})^*$. If $B$ is oriented and has finite fundamental group, $c_B$ is onto and every value has a representative fixing both ends pointwise.
\end{theorem}
\sourcecredit{\citet[Definition~2.11 and Proposition~2.23,
pp.~2503--2504,~2508--2509]{C3Galvin2026}; \citet[\S3.1]{Hamstrom1974}; \citet[Corollary 1.1]{EdwardsKirby1971}; \citet[Essay V, Theorem 5.5(I)]{KirbySiebenmann1977}; \citet[p.~352, paragraph after Theorem A]{C3HMTW1988}.}

\begin{proof}
\par\smallskip\noindent\emph{Descent through the moving end.}
Two facts about the full three-manifold automorphism group control the endpoint. Every topological component contains a PL homeomorphism, by the Moise--Bing approximation theorem and local contractibility of homeomorphisms \cite[\S3.1]{Hamstrom1974}, \cite[Corollary 1.1]{EdwardsKirby1971}. Furthermore every path from one PL homeomorphism to another is homotopic relative to its endpoints to a jointly PL path. Here is the component detail of this latter assertion. Translate so that the path starts at the identity. Subdivide it finely and approximate its subdivision values by PL homeomorphisms, keeping its endpoints. Sufficiently close approximations lie in the same topological component. Consecutive PL approximants differ by a homeomorphism as close to the identity as desired. Local PL path connectivity in the joint-family sense \cite[\S2.1, Theorem 2.3.1]{Hamstrom1974} joins these approximants by a joint PL isotopy. Compare the resulting PL and original paths by the loop formed from their concatenation. Surjectivity on $\pi_1$ in Hamstrom's Theorem 3.1.2 represents this loop by a jointly PL loop. Concatenating that loop on the appropriate end gives the required relative path class.

Let $R\subset P(B)$ consist of maps whose upper restrictions are PL. When performing relative tangent comparisons, make a map $h\in R$ with upper value $a$ equal to the product on both end collars. Compress the cylinder to $[r,1-r]$ by affine reparametrization, conjugate $h$ on that middle cylinder, and use the identity and $a\times\mathrm{id}$ on the two complementary strips. At $r=0$ the original map is recovered. Uniform continuity of $h$ and its inverse gives a continuous path including $r=0$, and compact parameter families work at the same width. At fixed width this operation respects products. We can thus compare reductions relative to the full boundary product collars.

Write $k(h)=\mathrm{cs}(h)\in H^3(X,\partial X)$. The difference of three successive tangent reductions gives
\[
                  k(uv)=k(v)+v^*k(u).
\]
The relative identifications compose since the boundary maps are PL; the smooth and stable PL differences agree here by \cite[\S2.2]{C3Galvin2026}. Equivalently, stable PL reductions differ by $\mathrm{TOP}/\mathrm{PL}\simeq K(\mathbb{F}_2,3)$, and the local coefficient automorphism group of $\mathbb{F}_2$ is trivial \cite[Essay V, Theorem 5.5(I)]{KirbySiebenmann1977}. This description makes $k$ invariant under isotopies with jointly PL boundary values and zero on PL maps. Every $v\in P(B)$ acts trivially on $H^3(X,\partial X)$. Indeed the long exact sequence identifies that group with the cokernel of the diagonal $H^2(B)\to H^2(B)\oplus H^2(B)$, since the degree-three diagonal is injective. The top map of $v$ is homotopic to the identity via $x\mapsto\operatorname{pr}_B v(x,t)$. Its action on each copy of $H^2(B)$ is therefore trivial. In particular $k$ is additive on $R$.

For a path $\delta$ from $\mathrm{id}$ to a PL homeomorphism, its trace $T_\delta(x,t)=(\delta_t(x),t)$ has $k=0$. The path comparison above replaces $\delta$ by a jointly PL path rel endpoints, giving an isotopy of traces with fixed boundary. Now for $h\in P(B)$ with upper value $f$, choose a path $\gamma:f\leadsto a$ with $a$ PL, and set
\[
 E_\gamma(x,t)=(\gamma_t f^{-1}(x),t),\qquad
                         c_B([h])=\sigma^{-1} k(E_\gamma h).
\]
Replacing $\gamma_t$ by $\gamma_{ut}$ deforms $E_\gamma$ from the identity in the free-top group. A different choice $\gamma'$ changes $E_\gamma h$ on the left by the trace of the path $t\mapsto\gamma'_t\gamma_t^{-1}$, whose endpoints are the identity and a PL map. Thus the value is independent of the normalization.

For component invariance, let $H_u$ be an isotopy starting with $H_0\in R$, and put $a_u=H_u|_{B\times1}$. The concordances $T_u(x,t)=(a_{ut}a_0^{-1}(x),t)$ make $T_u^{-1}H_u$ an isotopy with constant PL upper boundary. At $u=1$, $T_1^{-1}$ is the normalization corresponding to $t\mapsto a_0 a_t^{-1}a_1$, so the endpoint has the same value. An arbitrary isotopy can be preceded by an inverse normalization path. Taking products of normalized representatives now gives the homomorphism property. PL representatives have zero class. Pullback of tangent reductions by an inverse change of coordinates gives the stated naturality.

\par\smallskip\noindent\emph{Finite-group realization, with all faces retained.}
The group condition in Galvin's Proposition 4.13 holds for every finite fundamental group of a closed oriented three-manifold. In fact the universal cover is a compact simply connected oriented three-manifold. Its first and second integral homology vanish by simple connectivity and Poincar\'e duality. An equivariant lift of a finite triangulation hence gives an exact sequence
\[
 0\to\mathbb{Z}\to C_3\to C_2\to C_1\to C_0\to\mathbb{Z}\to0
\]
of modules over $\mathbb{Z}[\pi_1B]$, with each $C_i$ free and both end actions trivial. Splicing the blocks with the composite augmentation and inclusion gives a periodic free resolution. Hambleton, Milgram, Taylor and Williams \cite[p.~352, paragraph after Theorem A]{C3HMTW1988} identify the integral $SK_1$ of the Sylow two-subgroup of a finite periodic group as zero. Give $B$ its compatible smoothing. Galvin \cite[Theorem 1.7, Proposition 4.13]{C3Galvin2026} applies to $X=B\times I$ and realizes every element of $H^3(X,\partial X)$ by a self-homeomorphism fixed on the entire boundary. The class of such a representative is its normalized class by construction. This proves the surjectivity in Theorem~\ref{thm:casson-moving-end}.

For clarity, the use of the compact-boundary statement in this application keeps all faces of $M=X\times I$. The relative integral class $y\in H^4(M,\partial M;\mathbb{Z})$ can be chosen to reduce to any prescribed suspended mod-two class: the connecting homomorphism takes values in the 2-torsion of $H^5(M,\partial M;\mathbb{Z})=\mathbb{Z}$. The normal invariant $(0,y)$ thus has the prescribed obstruction. In the surgery formula of \cite[Theorem A(b), p.~351]{C3HMTW1988} its degree-two Arf coordinate vanishes, and the Sylow condition allows the simple decoration. Galvin's product marking fixes the entire side as well as the lower end \cite[Proposition 4.10 and Lemma 4.12]{C3Galvin2026}. His Lemma 4.9, p.~2526, reverses the instability inequality in its last sentence: $\mathrm{Sq}^i$ vanishes on a class of degree $j$ when $i>j$. The use there is $\mathrm{Sq}^2$ in degree one. The relative coordinate $(0,y)$ has zero first entry independently of that slip.

The product marking and the boundary-labeled simple equivalence
induce the same map on \(H_1\): both agree on the initial copy of
\(B\times I\), and this copy is a homotopy equivalence into the
cobordism.  Poincar\'e--Lefschetz duality therefore makes their
pullbacks on relative \(H^4\) agree.  Thus the product structure
retains the prescribed suspended class, including its marking,
rather than merely a class in an unspecified orbit.  For a manifold
with boundary the auxiliary relative quotient is
\(\Sigma(X/\partial X)\); the notation \(\Sigma X_+\) is used
only when \(X\) has empty boundary.

The real definable-image assertion follows through the actual component
isomorphism of Theorem~\ref{thm-concordance-component-comparison}:
every definable component has a PL representative, and its inclusion
in the ordinary TOP component group is the inclusion of that same
representative.
For finite cyclic fundamental group of even order, mod-two
Poincar\'e duality and abelianization give
\(H^2(B;\mathbb F_2)\cong H_1(B;\mathbb F_2)\cong\mathbb Z/2\).
The actual surjective \(c_B\) and its first-isomorphism map
therefore identify \(\pi_0P(B)/\ker c_B\) with \(\mathbb Z/2\).
\end{proof}

\begin{corollary}\label{cor:casson-supported-three}
Let $B$ be a closed connected real PL three-manifold, and let $W_i\subset B$ be disjoint compact codimension-zero PL submanifolds, each obtained by removing the interior of a ball from a closed oriented three-manifold $C_i$ of finite fundamental group. Write $j_i:W_i\hookrightarrow B$. The image of $c_B$ contains the Poincar\'e dual of $\sum_i(j_i)_*H_1(W_i;\mathbb{F}_2)$, where the sum means finite sums of classes. Separate summands are realized by concordances supported in the interiors of $W_i\times I$.
For $B=C_1\#\cdots\#C_s\#D$, with $D$ any closed connected PL
three-manifold, the actual composite
\[
 \pi_0P_{\mathrm{TOP}}(B)\xrightarrow{c_B}H^2(B)
 \xrightarrow{\operatorname{PD}_B}H_1(B)
 \longrightarrow\bigoplus_{i=1}^sH_1(C_i)
\]
is onto; its kernel contains the PL and every fixed-real-o-minimal
definable comparison image.
\end{corollary}
\sourcecredit{\citet[Sections~2.2 and~4; Theorem~1.7 and
Propositions~4.10,~4.13]{C3Galvin2026}; \citet[Theorem~A(b), pp.~351--352]{C3HMTW1988}.}

\begin{proof}
Van Kampen gives $\pi_1W_i\cong\pi_1C_i$, so the preceding Sylow argument applies. For $X_i=W_i\times I$ use Galvin's theorem relative to $\partial X_i$, including the spatial side. Compress the manifold inward along a collar of its entire boundary and extend by the identity across the new collar. With a collar coordinate $0\le v\le1$, the compression $v\mapsto\min(v+r,(v+1)/2)$ for $0\le r\le1/2$ gives a continuous isotopy of the conjugated map rel boundary, stationary outside the collar as a change of ambient coordinates. The representative now extends by the identity to all of $B\times I$. The relative difference of reductions is zero on the complement with this marking. Excision and naturality identify its global value with extension by zero of the local difference; interval suspension commutes with extension by zero. Poincar\'e--Lefschetz duality identifies this map with the map on first homology. Multiplication realizes the sum. All duality statements here use mod-two coefficients even when $B$ is nonorientable.
For the connected sum, Mayer--Vietoris along the separating
two-spheres identifies $H_1(B)$ with
$\bigoplus_iH_1(C_i)\oplus H_1(D)$.  The final arrow in the
statement is its direct-summand projection, and each supported
class maps to its specified coordinate.  This proves
surjectivity.  The vanishing already proved for the two comparison
images puts them in the kernel of this exact composite.
\end{proof}

\subsection{The zero class on the three-torus}

The following proof uses the relative local deformation theorem of
Edwards--Kirby \cite[Theorem~5.1, the boundary-pair note, and
Corollary~1.1, pp.~63,~70--77]{EdwardsKirby1971}.  The covering and
time-compression maps are included because the top of a concordance
need not be fixed during an isotopy.

\begin{proposition}\label{prop:casson-torus-three-zero}
For the ordinary bottom-fixed, top-free group,
\[
 c_{T^3}:\pi_0P_{\mathrm{TOP}}(T^3)
       \longrightarrow H^2(T^3;\mathbb F_2)
 \quad\text{is zero}.
\]
\end{proposition}
\sourcecredit{\citet[Theorem~5.1, the boundary-pair note, and
Corollary~1.1, pp.~63,~70--77]{EdwardsKirby1971}; \citet[Theorem~7.1]{Waldhausen1968}.}

\begin{proof}
Write \(B=\mathbb R^3/\mathbb Z^3\), and let \(H\in P_{\mathrm{TOP}}(B)\).
The bottom inclusion is a homotopy equivalence and \(H\) fixes it.
Consequently \(H\) has a unique universal-cover lift fixing the
whole bottom.  Uniqueness, applied also to the inverse, gives
\[
 \widetilde H(x,t)=(x+u(x,t),v(x,t)),\qquad
 u(x+z,t)=u(x,t),\quad v(x+z,t)=v(x,t)
 \quad(z\in\mathbb Z^3).
\]
The continuous function \(u\) is bounded on the compact fundamental
cube times \(I\); write \(C=\max\|u\|_\infty\).
For a positive integer \(N\), conjugate this lift by spatial
dilation by \(N\), and descend.  The result is the actual
bottom-fixed lift through \(q_N=p_N\times1\), where
\(p_N[x]=[Nx]\):
\begin{equation}\label{eq:casson-torus-cover}
 H_N([x],t)=
 \left(\left[x+\frac{u(Nx,t)}{N}\right],v(Nx,t)\right),
 \qquad q_NH_N=Hq_N.
\end{equation}
The inverse is obtained from \(\widetilde H^{-1}\) by the same
conjugation.  The horizontal displacement is at most \(C/N\),
including on the upper face.

For a concordance \(J\) with upper map \(j\) and \(0<h\le1\), set
\begin{equation}\label{eq:casson-time-compression}
 \mathcal T_h(J)(x,t)=
 \begin{cases}
  (\operatorname{pr}_B J(x,t/h),
                 h\operatorname{pr}_I J(x,t/h)),&0\le t\le h,\\
  (j(x),t),&h\le t\le1.
 \end{cases}
\end{equation}
The two formulas agree at \(t=h\).  On the lower slab this is
conjugation onto that slab, and on the upper slab it is the product
of \(j\) with the interval.  Its inverse is the identical formula
with \(J^{-1},j^{-1}\).  Closed-set pasting on \(t\le h\) and
\(t\ge h\) proves joint continuity for \(h\in[h_0,1]\) for every
\(h_0>0\), for the map and its inverse.  Thus it is an ordinary
bottom-fixed path from \(J\) to \(\mathcal T_{h_0}(J)\).
In the product maximum metric,
\[
 \sup_z d(\mathcal T_h(H_N)(z),z)\le\max\{C/N,h\}.
\]
The inverse has the same displacement bound: substitute \(z=K(y)\)
in \(d(K^{-1}z,z)\).  The relative Edwards--Kirby deformation
gives an identity neighborhood in the bottom-fixed group which
contracts in that group.  Choose \(h_0\) small and then \(N\)
large enough to put \(\mathcal T_{h_0}(H_N)\) in this neighborhood.
It follows that
\begin{equation}\label{eq:casson-cover-component-zero}
 [H_N]=1\quad\text{in }\pi_0P_{\mathrm{TOP}}(B)
 \quad\text{for every sufficiently large }N.
\end{equation}

We next prove the required covering identity for \(c_B\), including
the possible terminal deck translation.  The upper map of \(H\)
is homotopic to the identity by projection along its cylinder.
Approximation first joins it to a PL map.  Waldhausen's
homotopy--isotopy theorem for the sufficiently large irreducible
three-torus \cite[Theorem~7.1]{Waldhausen1968} then joins that map
to the identity.  Denote the resulting ordinary path from the
upper map \(g\) to the identity by \(\beta_s\).
The level-preserving maps
\[
 A_s(x,t)=(\beta_{st}g^{-1}(x),t),\qquad
 A_s^{-1}(x,t)=(g\beta_{st}^{-1}(x),t)
\]
give a bottom-fixed isotopy \(H_s=A_sH\), ending at a map \(F\)
fixing both ends.  Lift the whole isotopy through \(q_N\) with
the bottom marking.  Its endpoint \(F_N\) can have upper map
\([x]\mapsto[x+a/N]\), for \(a\in\mathbb Z^3\).

For \(w\in\mathbb R^3\), put
\[
 S_w([x],t)=([x-tw],t).
\]
This is a PL cylinder homeomorphism: on a fundamental cube,
subdivide along the finitely many hyperplanes at which a coordinate
of \(x-tw\) is integral.  The resulting total map is affine on
each polytope; a common triangulation gives a jointly PL map and
inverse.  Hence \(c_B[S_w]=0\).  The corrected maps
\[
 K_N=S_{a/N}F_N,\qquad K=S_aF
\]
fix both ends and obey
\[
 q_NS_{a/N}=S_aq_N,
 \qquad q_NK_N=Kq_N.
\]
Their fully marked mapping cylinders therefore form a covering.
Stable tangent microbundles, the specified PL boundary reductions,
and their comparisons pull back through this locally PL covering.
Naturality of the relative lifting obstruction gives
\[
 \mathrm{cs}(K_N)=q_N^*\mathrm{cs}(K).
\]
Since \(q_N\) is the identity on the interval,
\(q_N^*\sigma=\sigma p_N^*\).  The lifted normalization is an
isotopy, and the two shears have zero class.  We have consequently
proved the exact identity
\begin{equation}\label{eq:casson-cover-naturality}
 c_B[H_N]=p_N^*c_B[H].
\end{equation}
On the basis \(x_1x_2,x_1x_3,x_2x_3\) of
\(H^2(T^3;\mathbb F_2)\), the map \(p_N^*\) is multiplication
by \(N^2\) modulo two.  Choose an arbitrarily large odd \(N\).
Equations~\eqref{eq:casson-cover-component-zero} and
\eqref{eq:casson-cover-naturality} give \(c_B[H]=0\).
This argument uses the isotopy on the cover only to evaluate its
class; it makes no assertion that this isotopy descends.
\end{proof}

\subsection{Infinite-rank classes with a fixed spatial side}

Lin--Xie--Zhang's detection statements have the final target with
both interval ends released and the spatial side fixed
\cite[Theorem~C and its capping deduction, pp.~13--14;
Theorem~D and the boundary discussion, pp.~28--29]{C3LinXieZhang2026}.
The following transfer uses their stated topological target and the
relative PL--PD comparison of Burghelea--Lashof--Rothenberg
\cite[Appendix~I, definitions pp.~118--119 and
Proposition~2.10, p.~120]{BurgheleaLashofRothenberg1975}.
We retain that transfer and also give a complete relative construction
from Whitehead's approximation theorems
\cite[Theorem~3, pp.~815--818; Theorem~6 and its addendum,
pp.~821--822]{BVsfWhitehead1940}.  The localization through the
spherical caps is printed below, using Hirsch's smooth regular
neighborhood theorem \cite[Theorem~1, pp.~525--526]{C3Hirsch1962}.

\begin{corollary}[After Lin, Xie and Zhang]
\label{cor:casson-infinite-rank}
Let \(B\) be a compact connected orientable real PL three-manifold
with infinite fundamental group.  Fix the bottom and the entire
spatial side \(\partial B\times I\).  There is a group monomorphism
\[
 \iota_B:\bigoplus_{j\ge1}\mathbb Z
              \longrightarrow\pi_0P_{\mathrm{PL}}(B)
\]
whose generators have representatives fixing both end faces, and
whose composite with
\[
 \pi_0P_{\mathrm{PL}}(B)\longrightarrow
 \pi_0\operatorname{Homeo}
       (B\times I\ \mathrm{rel}\ \partial B\times I)
\]
is injective.  The latter group uses ordinary continuous paths and
releases both ends.  For every finite abstract PL model of
\((B,\partial B)\), the same abstract free abelian subgroup exists
in definable concordance components over every real closed field
with a fixed o-minimal expansion.
In particular this applies to a closed definably orientable
definable three-manifold with infinite definable fundamental
group and its stipulated finite PL model.
\end{corollary}
\sourcecredit{\citet[Theorem~C and its capping deduction, pp.~13--14;
Theorem~D and the boundary discussion, pp.~28--29]{C3LinXieZhang2026}; \citet[Appendix~I, definitions pp.~118--119 and
Proposition~2.10, p.~120]{BurgheleaLashofRothenberg1975}; \citet[Theorem~3, pp.~815--818; Theorem~6 and its addendum,
pp.~821--822]{BVsfWhitehead1940}; \citet[Theorem~1, pp.~525--526]{C3Hirsch1962}; \citet[Theorem~III, p.~797]{C3Cairns1940}.}

\begin{proof}
\par\smallskip\noindent\emph{The marked groups and ordinary forgetting.}
Put
\[
 X_B=B\times I,
 \quad S_B=\partial B\times I,
 \quad A_B=(B\times\{0\})\cup S_B,
 \quad D_B=(B\times\{0,1\})\cup S_B.
\]
Thus \(D_B\) is the entire boundary of the product, including
the corners.  Write
\(G_B=\operatorname{Homeo}(X_B\ \mathrm{rel}\ S_B)\)
with its ordinary compact-open topology.  The concrete forgetful map is
\[
 J_B:\pi_0P_{\mathrm{PL}}(B)\longrightarrow\pi_0G_B,
 \qquad [u]_{\mathrm{PL}}\longmapsto[u]_{G_B}.
\]
A jointly PL edge and its jointly PL inverse are continuous on their
compact total products, so their adjoints are ordinary compact-open
paths.  Every slice fixes \(S_B\).  This proves that \(J_B\)
is well-defined on components.  Composition on representatives
proves that it is a group homomorphism.  We will also use the literal
inclusion-induced homomorphism
\[
 \rho:\pi_0\operatorname{Aut}_{\mathrm{PL}}(X_B\ \mathrm{rel}\ D_B)
       \longrightarrow\pi_0P_{\mathrm{PL}}(B),
 \qquad [u]\longmapsto[u].
\]
The composite \(J_B\rho\) remembers the same map and releases
the two end conditions.

\par\smallskip\noindent\emph{The human detection input and its local sources.}
Choose a smooth structure on $B$ compatible with its given PL structure.
Existence here is the classical smoothing theorem for PL three-manifolds;
see Cairns \cite[Theorem~III, p.~797]{C3Cairns1940}.  Use a product smoothing on $B\times I$.
Corners can be rounded inside collars on which the maps used below are
the identity.  Equivalently one can retain the smooth faces throughout;
the relative smooth-triangulation constructions are made away from those
collars.  Thus the PL structure to which we return is the original
product PL structure.

Attach a smooth three-ball $C_\nu$ to each spherical component of
$\partial B$, and denote the resulting manifold by $\widehat B$.  There
are finitely many such components, because $B$ is compact.  The choices
are made with disjoint collars.  The attachment preserves connectedness
and orientability.  Van Kampen applied to one attachment, using a collar
of its attaching sphere, gives
\[
 \pi_1(B)\mathbin{*}_{\pi_1(S^2)}\pi_1(D^3)
   =\pi_1(B)\mathbin{*}_{\{1\}}\{1\}
   =\pi_1(B).
\]
Iterating gives an isomorphism induced by the actual inclusion
$B\hookrightarrow\widehat B$.  Hence $\pi_1(\widehat B)$ is infinite.
The manifold $\widehat B$ has no spherical boundary components.

Here is the precise use of \cite{C3LinXieZhang2026}.  In its coordinates the cylinder
is $I\times Y$.  The coordinate transposition
\[
 \tau_Y:I\times Y\longrightarrow Y\times I,
 \qquad \tau_Y(t,y)=(y,t)
\]
induces the group isomorphism $u\mapsto\tau_Yu\tau_Y^{-1}$.  It carries
$I\times\partial Y$ onto $S_Y$ and the two end faces onto the two end
faces.  Apply Theorem C of \cite{C3LinXieZhang2026} to the irreducible case
$Y=\widehat B$, and Theorem D to its reducible case.  Their hypotheses
have just been checked.  After the displayed coordinate transposition,
they provide a smooth codimension-zero embedding
\begin{equation}\label{eq:casson-bdry-sourceembedding}
 i:Q\hookrightarrow X_{\widehat B}
\end{equation}
for which extension by the identity gives a map
\begin{equation}\label{eq:casson-bdry-LXZmap}
 \Phi_i:\pi_0\operatorname{Diff}_{\mathrm{PI}}(Q)\longrightarrow\pi_0G_{\widehat B}
\end{equation}
with image of infinite rank.  The possible local sources are
\[
 I\times(S^1\times D^2),\qquad S^1\times D^3,
 \qquad (S^2\times D^2)\mathbin{\natural}(S^1\times D^3).
\]
The first occurs in Theorem C.  The other two are the sources specified
by Theorem D.  In the notation of that paper every element of
$\operatorname{Diff}_{\mathrm{PI}}(Q)$ is the identity on a neighborhood of $\partial Q$.
Here \(\operatorname{Diff}_{\mathrm{PI}}(Q)\) consists of those
diffeomorphisms admitting a pseudo-isotopy to the identity: after
the same coordinate transposition there is a diffeomorphism
\(F:Q\times I\to Q\times I\), equal to the identity near
\(\partial Q\times I\), with
\(F(z,0)=(z,0)\) and \(F(z,1)=(f(z),1)\)
\cite[definitions, pp.~4--5]{C3LinXieZhang2026}.
For such an element $f$, extension has the literal formula
\begin{equation}\label{eq:casson-bdry-extensionformula}
 i_!f(x)=
 \begin{cases}
    i f i^{-1}(x),&x\in i(Q),\\
    x,&x\notin i(Q).
 \end{cases}
\end{equation}
The identity collar makes this a smooth diffeomorphism wherever the
embedding is smooth, and makes all gluing statements unambiguous.

Each displayed $Q$ is a smooth regular neighborhood of a finite
piecewise smooth spine $K_Q$ of dimension at most two.  For the first two
sources take the core circle.  For the boundary connected sum take the
zero-section sphere, the core circle, and an arc through the connecting
one-handle joining them.  The product normal discs and the transverse
discs of the connecting handle give the regular neighborhood structure.
In particular $K_Q\subset\operatorname{int} Q$.

We will use the following concrete consequence of smooth regular
neighborhood existence and uniqueness, as in Hirsch \cite[Theorem~1 and its proof, pp.~525--526]{C3Hirsch1962}:
for every open neighborhood $U$ of $K_Q$ in $Q$, there is a smooth
isotopy of embeddings
\begin{equation}\label{eq:casson-bdry-compression}
 r_s:Q\hookrightarrow Q\quad(0\leq s\leq1),\qquad
 r_0=\mathrm{id}_Q,\qquad r_1(Q)\subset U\cap\operatorname{int} Q.
\end{equation}
For clarity, this conclusion concerns embeddings and does not require
$r_s$ to be onto $Q$.  Here is its derivation from that classical result.
First push a thin boundary collar inwards, keeping a neighborhood of
$K_Q$ fixed.  In collar coordinates $(z,u)$ this is a family
$(z,u)\mapsto(z,\rho_s(u))$ with positive derivative in $u$, with
$\rho_0(u)=u$, with $\rho_1(0)>0$, and with $\rho_s(u)=u$ past a fixed
collar depth.  The terminal image $N_0$ lies in $\operatorname{int} Q$ and is a smooth
regular neighborhood of $K_Q$.  A sufficiently small regular
neighborhood $N_1$ lies in $U\cap\operatorname{int} Q$; Hirsch's existence theorem
supplies its smooth version there.  Apply his uniqueness theorem in
the boundaryless manifold $\operatorname{int} Q$.  It supplies a diffeomorphism
$v$ of $\operatorname{int} Q$, isotopic there to the identity, carrying $N_0$ to $N_1$.
Restrict its isotopy to $N_0$ and precede it by the collar push.  This is
\eqref{eq:casson-bdry-compression}, after reparametrizing the concatenation.

\par\smallskip\noindent\emph{Removing the spherical caps with the exact fixed side.}

There is a continuous group homomorphism
\begin{equation}\label{eq:casson-bdry-capextension}
 E:G_B\longrightarrow G_{\widehat B},\qquad
 E(u)|_{X_B}=u,\qquad E(u)|_{C_\nu\times I}=\mathrm{id}.
\end{equation}
On an attaching set $\partial C_\nu\times I$ the two formulas agree
pointwise, since $u$ fixes $S_B$.  The inverse is $E(u^{-1})$, and
$E(uv)=E(u)E(v)$ follows separately on $X_B$ and on each cap cylinder.
Uniform convergence on the compact space $X_B$ gives uniform convergence
of the extended maps on $X_{\widehat B}$, because every extension is the
identity on the complement.  This proves compact-open continuity.
In particular an ordinary path in $G_B$ extends to an ordinary path in
$G_{\widehat B}$, even though its two interval ends are free throughout.

We now construct a single embedding
\[
 q:Q\hookrightarrow\operatorname{int} X_B
\]
for which
\begin{equation}\label{eq:casson-bdry-capdiagram}
 E_*[q_!f]=[i_!f]\quad\hbox{in }\pi_0G_{\widehat B}
 \quad\text{for every } f\in\operatorname{Diff}_{\mathrm{PI}}(Q).
\end{equation}
This equality, including its isotopies, is the needed localization.

Let $\operatorname{pr}:X_{\widehat B}\to\widehat B$ be the spatial
projection.  The compact set $\operatorname{pr}(i(K_Q))$ has empty
interior in the three-manifold $\widehat B$.  One direct verification is
to cover the finitely many smooth simplices of $K_Q$ by finitely many
coordinate charts.  On each compact chart piece the projected map is
Lipschitz.  A simplex of dimension $d\leq2$ can be covered by
$O(\delta^{-d})$ sets of diameter $\delta$; their images can be covered
by that many three-dimensional balls of radius $C\delta$.  The total
three-dimensional volume is $O(\delta^{3-d})$, which tends to zero.
No open three-ball is contained in the image.  A finite union of these
images has the same zero-volume property.

For each cap choose
\[
 a_\nu\in\operatorname{int} C_\nu\setminus\operatorname{pr}(i(K_Q)).
\]
Compactness of the projected spine permits a small closed smooth ball
$C'_\nu\subset\operatorname{int} C_\nu$ around $a_\nu$, still disjoint from the
projection.  Consequently
\[
 i(K_Q)\cap\bigcup_\nu(C'_\nu\times I)=\varnothing.
\]
Choose an open neighborhood $U$ of $K_Q$ in $Q$ small enough that
\[
 i(U)\cap\bigcup_\nu(C'_\nu\times I)=\varnothing.
\]
Apply \eqref{eq:casson-bdry-compression} to this $U$.

There is a smooth isotopy $h_s:\widehat B\to\widehat B$, beginning at
the identity, supported in disjoint slightly enlarged cap balls, with
\[
 h_1(C_\nu)=C'_\nu\quad\text{for every }\nu.
\]
For an explicit construction on one cap, identify the cap together with
an outer collar with a larger round ball.  A strictly increasing smooth
radial change, equal to the identity near the outer boundary, carries
the cap to a small ball about its center.  An isotopy supported in the
original cap moves this small ball to the chosen ball about $a_\nu$.
Such a move is the flow of a vector field equal to the required
translation along a small tube around a path to $a_\nu$, with a bump
function supported in that tube.  Choosing the small radius during
this construction gives the prescribed $C'_\nu$.  The disjoint
constructions can be performed simultaneously.  All $h_s$ fix
$\partial\widehat B$ pointwise, since the supports lie in its interior.

Put $H_s=h_s\times\mathrm{id}_I$ and define
\begin{equation}\label{eq:casson-bdry-qformula}
 q=H_1^{-1}\,i\,r_1.
\end{equation}
Its image misses $C_\nu\times I$, since $i(r_1(Q))$ misses
$C'_\nu\times I=H_1(C_\nu\times I)$.  Its image is compact in
$\operatorname{int} X_{\widehat B}$, since $r_1(Q)$ is compact in $\operatorname{int} Q$ and a
codimension-zero embedding sends interior points to interior points.
Thus $q(Q)\subset\operatorname{int} X_B$, as asserted.  With no spherical caps take
$h_s=\mathrm{id}$; the same compression makes the image interior.

Fix $f\in\operatorname{Diff}_{\mathrm{PI}}(Q)$.  Extend $ir_sf r_s^{-1}i^{-1}$ by the identity
from $ir_s(Q)$ to $X_{\widehat B}$.  These extensions form an ordinary
isotopy from $i_!f$ to $(ir_1)_!f$.  Here the moving-boundary gluing can
be checked without any implicit extension theorem: $f$ is the identity
on one fixed collar of $\partial Q$, and
$(z,s)\mapsto(r_s(z),s)$ is a homeomorphism from the compact product
onto its image.  A sequence approaching a moving boundary therefore
has inverse images approaching $\partial Q$, where the formula becomes
the identity.  The same argument applies to $f^{-1}$.  The union of
the moving supports is compact in the ambient interior.  Hence this
isotopy fixes the entire ambient boundary pointwise.

Next use the conjugation isotopy
\[
 H_s^{-1}(ir_1)_!fH_s.
\]
Every $H_s$ preserves both end faces and fixes $S_{\widehat B}$;
the conjugated map fixes the entire boundary.  At $s=1$ its value is
$q_!f$ viewed in $X_{\widehat B}$, namely $E(q_!f)$.  Concatenating
these two isotopies proves \eqref{eq:casson-bdry-capdiagram}.  Every map in
\eqref{eq:casson-bdry-capdiagram} has now been given on actual representatives,
and every isotopy takes place in the required ordinary homeomorphism
group.

\par\smallskip\noindent\emph{A common detected sequence.}
The image $\mathcal A=\operatorname{im}\Phi_i$ in
\eqref{eq:casson-bdry-LXZmap} is abelian.  Here is a direct verification of the
commutation used in this assertion.  Every $i_!f$ is the identity near
the entire boundary, so its support lies in a slab
$\widehat B\times[\epsilon,1-\epsilon]$.  An increasing smooth
diffeomorphism of $I$, fixing its endpoints, can move that slab into
$\widehat B\times(1/8,3/8)$.  Conjugating by its product with
$\mathrm{id}_{\widehat B}$ gives an isotopic representative fixing the boundary.
Move the support of a second such map into
$\widehat B\times(5/8,7/8)$.  The resulting two maps have disjoint
supports and commute.  Their classes therefore commute in
$\pi_0G_{\widehat B}$.  This applies to any pair in the image.

By the human detection result, the vector space
$\mathcal A\otimes_{\mathbb Z}\mathbb Q$ has infinite dimension.  Choose successively
$a_j\in\mathcal A$ so that $a_j\otimes1$ is outside the span of
$a_1\otimes1,\ldots,a_{j-1}\otimes1$.  Such a choice exists at every
finite stage because the elements $a\otimes1$, $a\in\mathcal A$, span
the tensor product.  Choose $f_j\in\operatorname{Diff}_{\mathrm{PI}}(Q)$ with
$\Phi_i([f_j])=a_j$, and set
\[
 g_j=q_!f_j:X_B\longrightarrow X_B.
\]
These diffeomorphisms fix a neighborhood of $D_B$.  Their classes in
$\pi_0G_B$ satisfy
\begin{equation}\label{eq:casson-bdry-smoothindependence}
 \prod_{j=1}^N[g_j]^{m_j}=1
 \quad\Longrightarrow\quad m_1=\cdots=m_N=0.
\end{equation}
Indeed apply $E_*$ and \eqref{eq:casson-bdry-capdiagram}.  The resulting equation is
$\prod a_j^{m_j}=1$ in $\mathcal A$.  Tensoring this equation with
$\mathbb Q$ gives $\sum m_j(a_j\otimes1)=0$, and the chosen linear
independence forces every integer $m_j$ to vanish.

Each \(g_j\) is still pseudo-isotopic to the identity relative
to \(D_B\).  Indeed the source pseudo-isotopy extends on
\(q(Q)\times I\) by conjugation with \(q\times\mathrm{id}_I\)
and is the identity on its complement.  The formulas agree on the
whole common boundary.  Projection of this extension to \(X_B\)
is a homotopy of maps relative to \(D_B\) from the identity to
\(g_j\).  Fix this one sequence for both constructions below.
For the transfer notation write \(Z=X_B\), with the compatible
smoothing and fixed rounding identification just chosen.

\par\smallskip\noindent\emph{The relative PL--PD transfer.}
Fix a differentiable triangulation \(\tau:|K|\to Z\), compatible
with every boundary face and with the product PL structure.
Let \(\mathrm{PD}_\tau\) be the simplicial space of piecewise
differentiable homeomorphisms from that triangulated source to
the smooth target, equal to \(\tau\) on \(|\partial K|\), identified by \(\tau\) with \(\partial Z\), with
the whole parameter projection preserved.  The exact map is
\[
 a:\operatorname{Aut}_{\mathrm{PL}}(|K|\ \mathrm{rel}\ |\partial K|)
       \longrightarrow
       \mathrm{PD}_\tau,
 \qquad a(p)=\tau p,
\]
with the entire boundary fixed.  Conjugation
\(p\mapsto\tau p\tau^{-1}\) identifies this source with
the automorphisms of the product PL structure of \(Z\), relative
to the same labeled boundary faces, because the chosen
triangulation is compatible with that structure.
Proposition~2.10 of the cited appendix gives a deformation retract
onto this image, relative to a prescribed PL fixed subspace and
to prescribed parameter faces.  Each chosen smooth representative
lies in the required relative homotopy class: projection to
\(Z\) of its defining pseudo-isotopy is a homotopy of maps
relative to \(\partial Z\) from the identity to that representative.
Its approximation is performed
over the entire parameter simplex.  Accordingly a chosen smooth
map \(h\) gives a relative PD path from \(h\tau\) to
\(\tau p\) for a PL map \(p\), with a unique PL component.
The fixed rounding identification pulls this path back to the
original product pair.  A PD path is an ordinary TOP isotopy.

The assignment preserves multiplication.  Given paths from
\(h_i\tau\) to \(\tau p_i\), the smooth left action gives a
path from \(h_1h_2\tau\) to \(h_1\tau p_2\), and the PL right
action gives a path from there to \(\tau p_1p_2\).  Injectivity
of the PL component map into \(\mathrm{PD}_\tau\) shows that
the assigned product is \([p_1p_2]\).  Relative paths between
smooth representatives give the same class by the same comparison.
Their ordinary TOP images are unchanged throughout.
For each \(g_j\), denote the resulting map on the original product
by \(p_{j,\mathrm{BLR}}^Z=\tau p_{j,\mathrm{BLR}}\tau^{-1}\).
It fixes \(D_B\), and the constructed relative path gives
\[
 [p_{j,\mathrm{BLR}}^Z]=[g_j]\quad\hbox{in }\pi_0G_B.
\]
The construction used here is the component assignment of the
relative deformation retract, with the two actions just displayed.

\par\smallskip\noindent\emph{An explicit relative Whitehead construction.}
Fix a differentiable triangulation
\(\tau:|K|\longrightarrow Z\), compatible with the product PL structure
and all the labeled boundary faces.  Let \(h\) be one of the detected
smooth maps.  It is the identity on a neighborhood of the entire
boundary.  We construct a PL automorphism \(p\) of \(|K|\), fixed on a
boundary neighborhood, and an ordinary isotopy
\[
 U_s:Z\longrightarrow Z,\qquad
 U_0=h,\quad U_1=\tau p\tau^{-1},
 \quad U_s|_{\text{a fixed boundary collar}}=\mathrm{id}.
\]
The chosen representative will therefore keep both end faces as well
as the spatial side.

Choose nested collars inside the region where \(h=\mathrm{id}\).
The two smooth triangulations \(\tau\) and \(h\tau\) agree on that
region.  After subdivision, every simplex meeting a smaller closed
collar has image in a larger identity collar.  Regard both finite
complexes as lying in the smooth double \(DZ\) of the rounded
manifold.  Apply Whitehead's simultaneous approximation theorem
\cite[Theorem~6 and its addendum, pp.~821--822]{BVsfWhitehead1940} to obtain arbitrarily
close piecewise \(C^1\) approximations
\[
 a,b:|K|\longrightarrow DZ
\]
to \(\tau,h\tau\), respectively, whose image triangulations have a
common nonsingular subdivision.  The addendum keeps their already
common triangulation unchanged on the smaller collar.  Off that
collar the original image is a compact subset of the interior of
\(Z\).  A sufficiently close approximation therefore has image in
\(Z\) as well.

We make the isotopy and the required approximation tolerance explicit.
Embed \(DZ\) smoothly in a Euclidean space, identify it with its
image, and choose a smooth tubular retraction \(\Pi\) from a
neighborhood of that image onto \(DZ\).  Define
\begin{align*}
 a_s(v)&=\Pi\bigl((1-s)\tau(v)+s a(v)\bigr),\\
 b_s(v)&=\Pi\bigl((1-s)h\tau(v)+s b(v)\bigr),
 \qquad 0\le s\le1.
\end{align*}
For small enough approximation these formulas are defined and take
values in \(Z\).  On the fixed collar they are constant.  On its
complement their images remain in the interior by compactness.
The derivatives of \(\Pi\) are uniformly bounded and uniformly
continuous on a compact neighborhood containing these segments.
The chain rule on each simplex consequently shows that \(a_s\) is
uniformly piecewise \(C^1\) close to \(\tau\), and \(b_s\) is uniformly
piecewise \(C^1\) close to \(h\tau\), for every \(s\).  Here the
derivative error tends to zero with the original value and derivative
errors.  Choose these errors below the embedding thresholds of
Whitehead's Theorem~3, pp.~815--818, for the two original finite embedded complexes.
That theorem then makes every \(a_s\) and \(b_s\) an embedding.

Each of these embeddings is onto \(Z\).  Its image is closed by
compactness and open at every interior image point by invariance of
domain.  It contains the unchanged boundary collar, which supplies
relative openness at boundary points.  Its image is thus a nonempty
open and closed subset of the connected manifold \(Z\), and equals
\(Z\).  The maps \(a_s,b_s\) are therefore homeomorphisms.
Their total inverses are continuous: the maps
\((v,s)\mapsto(a_s(v),s)\) and
\((v,s)\mapsto(b_s(v),s)\) are continuous bijections between compact
Hausdorff spaces and hence are homeomorphisms.

At \(s=1\) the common image subdivision says precisely that
\[
 p=a_1^{-1}b_1:|K|\longrightarrow|K|
\]
is PL.  On corresponding image simplices it is the affine simplex
identification, and the reverse identifications give its PL inverse.
Define the actual isotopy on the original product pair by
\begin{equation}\label{eq:casson-whitehead-relative-path}
 U_s=\tau a_s^{-1}b_s\tau^{-1}.
\end{equation}
At \(s=0\) this is
\(\tau\tau^{-1}(h\tau)\tau^{-1}=h\); at \(s=1\) it is
\(\tau p\tau^{-1}\).  On the fixed collar both \(a_s\) and \(b_s\)
equal \(\tau\), so \(U_s=\mathrm{id}\) there for every \(s\).
The family and its total inverse are continuous by the preceding
compactness argument.  It is consequently an ordinary compact-open
path of homeomorphisms fixing the entire labeled boundary.
Compatibility of \(\tau\) with the original product PL structure
makes \(\tau p\tau^{-1}\) a PL homeomorphism of that structure.

Apply this construction to the selected smooth maps \(g_j\), obtaining
PL maps \(p_{j,W}^Z=\tau p_j\tau^{-1}\).  Their ordinary classes satisfy
\[
 [p_{j,W}^Z]=[g_j]\quad\text{in}
 \quad\pi_0\operatorname{Homeo}
          (B\times I\ \mathrm{rel}\ \partial B\times I).
\]
The jointly PL commutation proof below applies to these representatives
and makes the finite product
\((m_j)\mapsto\prod_j[p_{j,W}^Z]^{m_j}\) a group homomorphism.
For every finite integer sequence, its image under ordinary forgetting
is exactly \(\prod_j[g_j]^{m_j}\).  Thus the same detected independent
smooth classes prove injectivity of that homomorphism and its ordinary
forgetful composite.  This gives the required relative transfer using
the explicit path \eqref{eq:casson-whitehead-relative-path}.

\par\smallskip\noindent\emph{Joint PL commutation for the two transfers.}
For completeness the boundary-fixed component group used here is
abelian.  In the smooth group, conjugate onto an interior height
interval through smooth affine embeddings and extend by the
identity.  Smoothness at the joining faces follows from the
original fixed boundary collar.  In the PL group an explicit
total PL embedding onto \([a,b]\), \(0<a<b<1\), is
\[
 c_s(t)=
 \begin{cases}
 (b-a)t+as,&t\le s,\\
 t+(b-1)s,&t\ge s,
 \end{cases}
 \qquad 0\le s\le1.
\]
The two affine formulas agree at \(t=s\), have positive slopes,
and send the endpoints to \(as\) and \(1+(b-1)s\).
They start with the identity and end with the required affine
embedding.  On the image the inverse is
\((y-as)/(b-a)\) for \(y\le bs\) and \(y-(b-1)s\) for
\(y\ge bs\), so it too is jointly PL.  Conjugate on the
subcylinder and extend by the identity.  The original end values
are the identity, so the formulas paste on both moving faces.
They are finite PL formulas on the full product including \(s\).
Two representatives can therefore be moved within their
components into disjoint closed height intervals; the moved
representatives commute.  This proves the asserted commutativity,
also for the union of smooth components pseudo-isotopic to the
identity.

The Whitehead representatives also admit the following full ambient
square construction, which retains their fixed boundary neighborhoods.
Fix two of the PL maps $p_{j,W}^Z,p_{k,W}^Z$.  They are the identity near both ends,
so their supports lie in closed interior slabs.  Choose increasing PL
homeomorphisms $b_j,b_k:I\to I$ fixing $0,1$ which carry those slabs
respectively into $(1/8,3/8)$ and $(5/8,7/8)$.

We give a jointly PL isotopy from $\mathrm{id}_I$ to any such $b$, including a
jointly PL inverse.  Subdivide $I$ as
$0=x_0<\cdots<x_n=1$ so that $b$ is affine on every subinterval.
Triangulate each rectangle
$[x_r,x_{r+1}]\times[0,1]$ by the diagonal from $(x_r,0)$ to
$(x_{r+1},1)$.  Map its bottom vertices to themselves and map
$(x_r,1)$ to $(b(x_r),1)$; extend affinely on each triangle.
The image is the quadrilateral with the corresponding bottom and top
edges.  Each of its two oriented triangle areas is positive, because
$x_{r+1}>x_r$ and $b(x_{r+1})>b(x_r)$.  These quadrilaterals tile the
square in order, and adjacent ones have the same shared edge.  Thus
this is a PL homeomorphism of the square preserving its second
coordinate.  Its inverse is PL by reversing the finite triangulation.
Write it as
\[
 (t,s)\longmapsto(b_s(t),s),\qquad b_0=\mathrm{id}_I,\quad b_1=b.
\]

The product map
\[
 V(x,t,s)=(x,b_s(t),s)
\]
is a parameter-preserving PL homeomorphism of $X_B\times I$ with
jointly PL inverse.  The composite
\[
 V\,(p_{j,W}^Z\times\mathrm{id}_I)\,V^{-1}
\]
is therefore a jointly PL edge.  It fixes $D_B\times I$ pointwise:
$V$ preserves the spatial side as a set, $p_{j,W}^Z$ is the identity there,
and $V$ fixes both interval endpoints.  This edge joins $p_{j,W}^Z$ to its
conjugate $p'_j$ supported in the first slab.  The construction for
$p_{k,W}^Z$ joins it to $p'_k$ supported in the second slab.  The maps
$p'_j,p'_k$ commute pointwise: each is the identity on the invariant
support of the other.  Consequently
\[
 [p_{j,W}^Z][p_{k,W}^Z]=[p_{k,W}^Z][p_{j,W}^Z]\quad\text{in }\pi_0P_{\mathrm{PL}}(B).
\]
This is a proof in the total jointly PL family convention itself.

\par\smallskip\noindent\emph{The two monomorphisms and their exact comparison.}
For a finitely supported integer sequence \(m=(m_j)\), define
\[
 \iota_{\mathrm{BLR}}(m)
     =\prod_j\rho[p_{j,\mathrm{BLR}}^Z]^{m_j},
 \qquad
 \iota_W(m)=\prod_j\rho[p_{j,W}^Z]^{m_j}.
\]
The preceding joint PL commutation proves that both are group
homomorphisms.  The relative isotopies supplied by the respective
constructions give the exact equations
\[
 J_B\iota_W(e_j)=[g_j]
        =J_B\iota_{\mathrm{BLR}}(e_j),
 \qquad J_B\iota_W=J_B\iota_{\mathrm{BLR}}.
\]
For either map an element killed by this composite gives the same
finite integral relation between the \([g_j]\).  Equation
\eqref{eq:casson-bdry-smoothindependence} makes all its coefficients
zero.  Thus both homomorphisms and both ordinary forgetful composites
are injective.  Choose \(\iota_B=\iota_{\mathrm{BLR}}\) for
the asserted monomorphism; \(\iota_W\) gives the fully constructed
alternative with the same detecting image.

Their relation inside the concordance group is equally explicit.
Set
\[
 \delta_j=\rho[p_{j,W}^Z]\,
                  \rho[p_{j,\mathrm{BLR}}^Z]^{-1}.
\]
Applying \(J_B\) gives \([g_j][g_j]^{-1}=1\), so
\(\delta_j\in\ker J_B\).  All these classes come from the
boundary-fixed component group, whose commutativity was proved
above.  Hence the finite-product formula
\[
 \delta(m)=\prod_j\delta_j^{m_j}
       =\iota_W(m)\iota_{\mathrm{BLR}}(m)^{-1}
\]
defines a group homomorphism
\(\delta:\bigoplus_j\mathbb Z\to\ker J_B\).
In particular the ordinary images of the two embedded free abelian
groups agree exactly.  The displayed kernel elements record the
remaining choice difference; this comparison does not evaluate
the individual \(\delta_j\).

\par\smallskip\noindent\emph{The fixed model and coefficient transport.}
Let \(L\) be the chosen finite abstract PL model of the
pair, let \(R_a\) be the field of real algebraic numbers, and let
\(K\) be the specified real closed field.  Choose a PL homeomorphism
\(\lambda:|L|_{\mathbb R}\to B\) of the specified pairs and put
\(\Lambda=\lambda\times\mathrm{id}_I\).
Conjugation by \(\Lambda\times\mathrm{id}_{\Delta^q}\) is an
isomorphism of the marked PL groups in every simplicial degree.
Conjugation by \(\Lambda\) also identifies the ordinary side-fixed
groups and intertwines their forgetful maps on representatives.
Thus both real monomorphisms and the homomorphism \(\delta\) have
exactly the same meanings on this fixed model.  The fixed subpolyhedron
of its product cylinder is
\[
 A=(|L|\times\{0\})\cup(|\partial L|\times I).
\]
Write \(e_{R_a,F}\) for extension of coefficients of joint PL
families and \(\iota_K\) for inclusion into the stipulated
definable families.  The actual transport is
\begin{equation}\label{eq:casson-component-transport}
 \pi_0P_{\mathrm{PL}}(|L|_{\mathbb R})
 \xrightarrow{(e_{R_a,\mathbb R})_*^{-1}}
 \pi_0P_{\mathrm{PL}}(|L|_{R_a})
 \xrightarrow{(e_{R_a,K})_*}
 \pi_0P_{\mathrm{PL}}(|L|_K)
 \xrightarrow{(\iota_K)_*}
 \pi_0P_{\mathrm{def}}(|L|_K).
\end{equation}
Denote this composite by \(T_{\mathbb R,K}\).  These are group isomorphisms.  For the coefficient arrows use
Theorem~\ref{thm-concordance-pl-all-homotopy-coefficients} on the
same finite marked graph.  For the last arrow use the component
comparison of Theorem~\ref{thm-concordance-component-comparison},
with its boundary-relative extension printed in the final proof
paragraphs of Theorems~\ref{thm-concordance-stabilization} and
\ref{thm-concordance-low-components}.  Those paragraphs apply
the relative straightening in both directions to this entire
\(A\), including the bottom--side intersections and the full
boundary of every homotopy parameter.  Thus the last inclusion
has exactly the required marked source and target.  Composing
\(\iota_B\) with~\eqref{eq:casson-component-transport} proves
the all-field component assertion.

\par\smallskip\noindent\emph{Both-end representatives after coefficient transport.}
We specify representatives of the transported generators on which the
upper end is also fixed.  Put
\[
 X_F=|L|_F\times I_F,\qquad
 D_F=(|L|_F\times\{0,1\})\cup(|\partial L|_F\times I_F).
\]
Realize the finite abstract complex in standard rational coordinates.
For either construction, let \(p_j\) be a chosen real PL generator on this model, fixing \(D_{\mathbb R}\).  Choose
finite source and target subdivisions of \(X_{\mathbb R}\) such that
\(p_j\) is their simplicial isomorphism and \(D_{\mathbb R}\) is a
subcomplex.  Matched boundary vertices have equal coordinates.

Keep these abstract subdivisions and their vertex matching, and let
\(z\) vary over all coordinates of their vertices.  The parameter
set \(Z_j\) consisting of valid source and target triangulations of
\(X\), with their specified face intersections and boundary
subcomplexes, and with matched boundary vertices equal, is
semialgebraic over \(\mathbb Q\).  To verify definability, membership
in a simplex is expressed by nonnegative barycentric coordinates
with sum one.  Equality of the required unions and intersections
is therefore first-order over \(\mathbb Q\), and real closed field
quantifier elimination applies.  Nondegeneracy is expressed by
nonzero minors.  The original map gives \(z_0\in Z_j(\mathbb R)\).

For \(z\in Z_j(F)\), affine extension of the fixed matching defines a
PL homeomorphism \(u_z:X_F\to X_F\) fixing \(D_F\) pointwise.  Its
inverse uses the reverse matching.  Both are finite semialgebraic
formulas in \((x,z)\): use barycentric coordinates on each simplex
and its matched target simplex.  The nonzero minors give continuous
dependence on the coordinates, and the formulas agree on common
faces.  Thus a continuous parameter path in \(Z_j\) gives total
continuous families of maps and inverses.

Choose a finite semialgebraic cell decomposition of \(Z_j\) over
\(R_a\) and the cell containing \(z_0\).  That cell contains a point
\(z_a\in Z_j(R_a)\), by elementarity of real closed fields.  It is
semialgebraically path connected.  This property follows inductively
from the construction of cells: lift a base path for a graph cell;
for a band cell, move along the initial interval fiber to a continuous
section, follow the section over a base path, and move along the
final fiber.  The midpoint of finite bounds gives a section; with
one finite bound use its value plus or minus one, and with no bounds
use zero.  Hence there is a continuous real semialgebraic path
\(z(s)\) from \(z_0\) to \(z_a\) in this cell.

The total homeomorphism
\[
 (x,s)\longmapsto(u_{z(s)}(x),s)
\]
and its total inverse are continuous and semialgebraic, and fix
\(D_{\mathbb R}\times I\) pointwise.  They are allowed definable
families for the marked set \(A\).  Put \(p_{j,a}=u_{z_a}\).
Injectivity of the stipulated marked PL-to-definable component
comparison over the real field gives the exact equation
\[
 (e_{R_a,\mathbb R})_*[p_{j,a}]=[p_j]
 \quad\text{in}\quad\pi_0P_{\mathrm{PL}}(|L|_{\mathbb R}).
\]
Extending the finite affine formulas of \(p_{j,a}\) to \(K\) yields
a PL map \(p_{j,K}\) with its PL inverse, fixing \(D_K\) pointwise.
It is definable in the given expansion of \(K\), and the stipulated
transport satisfies
\[
 T_{\mathbb R,K}[p_j]
   =(\iota_K)_*(e_{R_a,K})_*[p_{j,a}]
   =[p_{j,K}]_{\mathrm{def}}.
\]
Consequently the transported free abelian subgroup has the claimed
both-end representatives.  The group relations and independence
remain those of the already proved component isomorphisms.

For the two choices the transported maps are exactly
\(T_{\mathbb R,K}\iota_W\) and
\(T_{\mathbb R,K}\iota_{\mathrm{BLR}}\), and their finite-word
difference is \(T_{\mathbb R,K}\delta\).
The homomorphism \(J_{|L|_{\mathbb R}}T_{\mathbb R,K}^{-1}\)
to the real ordinary component group has the same value on these
two transported monomorphisms and is injective on either image.
This formula uses the stated component isomorphisms and the real
ordinary forgetful map; it introduces no ordinary TOP comparison
over a non-Archimedean field.

For the last formulation, the stipulated finite model has the
same orientation signs on adjacent top-dimensional simplices
over every field.  Its fundamental group has the finite
edge-path presentation: choose a maximal tree in its
one-skeleton, take one generator for each remaining oriented
edge, and impose the boundary relations of its two-simplices.
This presentation also computes the definable fundamental group.
Indeed triangulate the interval or square parameter compatibly
with the inverse images of the finitely many open vertex stars,
and take a barycentric subdivision.  Around each domain vertex
choose a target star containing its closed subdivided star.
Compatibility and openness permit that choice; the stars
incident to any simplex have nonempty common intersection at
its image.  Their chosen target vertices therefore span a
simplex.  Straight interpolation in that target simplex gives
the definable simplicial approximation, relative to the named
endpoints or boundary edges.  This replaces paths and their
homotopies by edge paths and two-simplex moves.  The resulting
presentation contains only the finite face incidences of the
model, so is identical over the real realization.  Its group
is infinite precisely when the stipulated definable group is.
The already proved real assertion and the displayed component
transport consequently apply to this formulation as well.
\end{proof}

\subsection{Sphere concordances and global origin germs}

Hatcher's sphere theorem, the finite-rank smoothing comparison of
Freedman--Quinn with its published correction by
Gabai--Gay--Hartman--Krushkal--Powell, and the joint PL
Burghelea--Lashof fiber sequence supply the named inputs below.
The common-neighborhood germ and annulus maps are constructed
explicitly in the proof.

\begin{theorem}\label{thm:casson-three-sphere}
For $B=S^3$ the groups $\pi_iP_{\rm PL}(B)$ vanish for $0\le i\le2$. On the topological side the space is connected and simply connected, and $\pi_2P(B)\cong\mathbb{Z}/2$. More precisely,
\[
 P(S^3)\simeq_w\Omega\operatorname{hofib}\bigl(BO(4)\to B\mathrm{TOP}(4)\bigr),
\]
where $\mathrm{TOP}(4)=\operatorname{Homeo}(\mathbb{R}^4;0)$.
\end{theorem}
\sourcecredit{\citet[Theorem 5.1 and proof of Corollary 1.2]{EdwardsKirby1971}; \citet[Appendix, (3) and (16)]{C3Hatcher1983}; \citet[Theorem 8.7A]{C3FreedmanQuinn1990}; \citet[Theorem 1.3 and the paragraph following it]{C3GGHKP2026}; \citet[Essay V, Theorem 5.5(II)]{KirbySiebenmann1977}; \citet[\S6, equation (1), p.~43]{BurgheleaLashof1974II}.}

\subsection{An annulus detects the four-dimensional smoothing space}
We use simplicial germs to keep track of a single neighborhood of the origin for each compact parameter family.
\begin{proof}[Proof of Theorem~\ref{thm:casson-three-sphere}]
Put $D=D^4$, $A=\operatorname{Sing}\operatorname{Homeo}(D;0)$ and $T=\operatorname{Sing}\operatorname{Homeo}(\mathbb{R}^4;0)$. Let $J$ be the simplicial group of germs of origin-preserving homeomorphisms between neighborhoods of the zero section in $\Delta^k\times\mathbb{R}^4$, over the simplex. Equality means agreement on a neighborhood of the entire section. Consider restriction $A\to J$ and $T\to J$.

Both maps permit lifting a simplex relative to any horn. We give the argument since local extensions on single parameter fibers would be insufficient. Fix concentric closed balls $C\subset\mathrm{int}\,V\subset V\subset\mathrm{int}\,D$. By the local deformation theorem of Edwards--Kirby \cite[Theorem 5.1 and proof of Corollary 1.2]{EdwardsKirby1971}, an embedding of $V$ sufficiently close to inclusion admits a continuously chosen ambient extension agreeing on $C$, supported in $\mathrm{int}\,D$, equal to the identity for the inclusion. Indeed deform the embedding to one fixing $C$, unchanged outside a compact subset of $\mathrm{int}\,V$, and compose the original embedding with the inverse of that endpoint there, extending by the identity off its image. The two agree near the boundary of $V$.

Write $H$ for the horn. Choose a deformation $d_s:\Delta^k\to\Delta^k$ from a retraction to $H$ to the identity, fixed on $H$. For a prescribed lift $a$ on $H$ of a germ simplex $f_t$, take $a_t^0=a_{d_0(t)}$. The germ path $k_{t,s}=f_{d_s(t)}(a_t^0)^{-1}$ starts at the identity and is constant at the identity over $H$. Compactness of the parameter space and joint continuity of the representatives and their inverses allow a common neighborhood for all compositions. On a possibly smaller ball $V$ the increments $k_{t,s}k_{t,s'}^{-1}$ are defined for all $t,s,s'$ and are uniformly close to inclusion for $|s-s'|$ small. On $H$, and at $s=0$, choose the common neighborhood small enough that the corresponding identity germs agree there as maps; there are finitely many horn faces. Choose a further ball $V_0$ about zero with $k_{t,s}(V_0)\subset\mathrm{int}\,C$ for every $t,s$. Subdivide $I$ so the increments from each left endpoint $s_j$ lie in the local-extension neighborhood on its subinterval. Starting with the identity, left-multiply the ambient corrections successively. At time $s$ the product equals $k_{t,s}$ on $V_0$ by induction, since all preceding images lie in $C$. All corrections fix zero and over $H$ are the identity. Composing the final product with $a_t^0$ gives the lift over the simplex. The same corrections extended by the identity outside $D$ give the global lifting assertion.

The fiber of $A\to J$ is the filtered union of groups of disk homeomorphisms fixing a concentric ball $D_\epsilon$ pointwise, in singular simplicial families. For any fixed $0<\epsilon<1$, restriction to $D\setminus\mathrm{int}\,D_\epsilon$ identifies that group with $\operatorname{Sing}P(S^3)$. Inclusion corresponding to a smaller radius is homotopic to an isomorphism by conjugation with a radial homeomorphism moving the original radius down to the smaller one. An interpolation of increasing piecewise linear radius functions keeps the smaller ball fixed pointwise for the conjugated group. Any finite family in the union has a common radius. Thus the fiber has the weak type of $P(S^3)$. The fiber of $T\to J$ is weakly contractible: for a compact family $h$ fixing a common ball, conjugate to $s^{-1}h(sx)$ for $s>0$ and use the identity at zero. On every compact set these maps and their inverses eventually equal the identity, uniformly in the family. Thus $T\to J$ is a weak equivalence on the identity components by the fibration property.

Restriction $\operatorname{Homeo}(D;0)\to\operatorname{Homeo}(S^3)$ is split by radial extension. Its kernel contracts by the Alexander trick inside a disk of radius $s$, using the identity outside. This fixes zero and the displacement tends uniformly to zero with $s$. Hatcher's sphere theorem, including its TOP form \cite[Appendix, (3) and (16)]{C3Hatcher1983}, now identifies $A$ up to weak equivalence with $O(4)$ by the linear inclusion. The kernel of $A\to J$ belongs to its positive component, since a disk homeomorphism fixing a neighborhood of zero preserves orientation and the positive component is connected. Extension of each $a\in A$ outside $D$ by the cone on $a|_{\partial D}$ gives $A\to T$ compatible with both germ maps and equal to the linear inclusion on $O(4)$. Consequently their based homotopy fibers give
\[
 P(S^3)\simeq_w\operatorname{hofib}_1(O(4)\to\mathrm{TOP}(4))
   \simeq_w\Omega\operatorname{hofib}(BO(4)\to B\mathrm{TOP}(4)).
\]
Indeed the identity components suffice on the target, and an orientation-reversing orthogonal map cannot be connected to the identity there.

The stabilization of the displayed classifying-space fiber to $\mathrm{TOP}/O$ is 5-connected by Freedman--Quinn \cite[Theorem 8.7A]{C3FreedmanQuinn1990}, with the correction for the final degree in \cite[Theorem 1.3 and the paragraph following it]{C3GGHKP2026}. The groups of $\mathrm{TOP}/O$ through degree three are zero except for $\pi_3=\mathbb{Z}/2$ \cite[Essay V, Theorem 5.5(II)]{KirbySiebenmann1977}. Looping gives the claimed topological groups. For PL put $Y_j=\mathrm{PL}_j/O(j)$ in the germ model. Burghelea--Lashof \cite[\S6, equation (1), p.~43]{BurgheleaLashof1974II} identify $P_{\rm PL}(S^3)$ with the homotopy fiber of $Y_3\to Y_4$. Their \S5, equation (3), identifies $\pi_iY_j$ with $\pi_i(\mathrm{PL}/O)$ for $i<j$, and the latter vanish for $i\le6$ \cite[Annex C, p.~318]{KirbySiebenmann1977}. Apply the exact fiber sequence in degrees at most two, with the degree-three group of $Y_4$ also zero. The induced map of the natural
PL-to-TOP inclusion on second homotopy groups is consequently
\(0\to\mathbb Z/2\); that exact comparison is not a weak
equivalence.
\end{proof}

\subsection{Finite-rank stabilization for spheres}
Put $T_k=\operatorname{Homeo}(\mathbb R^k;0)$ with the compact-open topology and let $Y_k=\operatorname{hofib}_*(BO(k)\to BT_k)$. Stabilize by taking the product with the identity of a real line. The sphere concordance sequence is classical: Burghelea--Lashof state the TOP fiber identification in their 1976 preprint, printed p.~2, with attribution to Kuiper--Lashof; their concordances fix the bottom and spatial sides, with the top free \cite[printed pp.~2,~7; reference~{[6]}, p.~54]{C3BurgheleaLashof1976Stability}. The proofs below identify the specified global block map, including rank four, with the relative family conventions retained. The explicit global-group retraction and quotient comparison in the literature discussion give the morphism to the classical formulation. The Kuiper--Lashof inputs retain their stated roles \cite[Theorem~1, Lemma~3.1]{KuiperLashof1966II}.
\begin{theorem}\label{thm:casson-sphere-stabilization}
For the ordinary sphere of each dimension $n\ge2$,
\[
 P_{\rm TOP}(S^n)\simeq_w\operatorname{hofib}_*(Y_n\longrightarrow Y_{n+1}).
\]
In particular $\pi_iP_{\rm TOP}(S^4)=\pi_iP_{\rm PL}(S^4)=0$ for $0\le i\le3$.
\end{theorem}
\sourcecredit{\citet[printed pp.~2,~7; reference~{[6]}, p.~54]{C3BurgheleaLashof1976Stability}; \citet[Theorem~1, Lemma~3.1]{KuiperLashof1966II}; \citet[Lemma 3 and \S4, pp.~11--13]{C3KuiperLashof1966I}; \citet[Annex C, Theorem 5.3, pp.~317--318]{KirbySiebenmann1977}; \citet[\S5, (3), and \S6, (1)]{BurgheleaLashof1974II}.}

\begin{proof}
Use singular simplicial groups for ordinary homeomorphisms and orthogonal transformations; denote the group of joint origin germs in dimension $k$ by $J_k$. The map $T_k\to J_k$ (with singular complex understood) is degreewise onto by the parameter extension lemma of Kuiper--Lashof \cite[Lemma 3 and \S4, pp.~11--13]{C3KuiperLashof1966I}: choose a common small ball over the compact parameter simplex, rescale source and target for their lemma, extend across the compactification fixing infinity, and undo both rescalings. Its kernel is weakly contractible by the dilation on each common fixed ball used in Theorem~\ref{thm:casson-three-sphere}. A degreewise onto group map is a Kan fibration. At a point $p\in S^n$ the same lemma extends a joint germ to a sphere homeomorphism fixing $p$, and the kernel consists of families equal to the identity near $p$. On the complementary $\mathbb R^n$ they have uniformly bounded support. Shrinking that support by $x\mapsto s h(x/s)$ contracts each finite family. In an $O(n)$-equivariant chart we thus have natural weak equivalences
\[
 H=\operatorname{Sing}\operatorname{Homeo}(S^n;p)\ \longrightarrow J_n
       \longleftarrow\operatorname{Sing} T_n
\]
agreeing on $O(n)$.

For $m=n+1$, the map of origin-fixed disk homeomorphisms to $J_m$ is a Kan fibration at every horn by the local extension and finite subdivision argument in Theorem~\ref{thm:casson-three-sphere}; each concentric ball used there may be taken in $\mathbb R^m$. Its fiber, the union over common inner radii, is weakly equivalent to $P_{\rm TOP}(S^n)$ by the annulus argument. Restriction of the disk group to the outer sphere is a weak equivalence, with section radial coning and kernel contracted by shrinking across the fixed boundary. Composing that section with the germ map is the restriction of $c:\operatorname{Homeo}(S^n)\to T_{n+1}$, $c(h)(r\omega)=r h(\omega)$. Consequently the desired concordance space is the based homotopy fiber of $c$.

The cone map is the identity on the common orthogonal subgroup $O(n+1)$, so its based fiber agrees with that of the induced map of right quotient spaces by this subgroup, by comparing the subgroup fibrations. Each such simplicial quotient represents the fiber of the inclusion on classifying spaces. The source quotient is $H/O(n)$: over a parameter simplex choose rotations carrying $p$ to $h^{-1}(p)$, using local triviality of $O(n+1)\to S^n$ and contractibility of the simplex. Right multiplication puts $h$ in the point stabilizer, and two such representatives differ by an $O(n)$-family. The preceding germ equivalences therefore identify the source with $Y_n$ and target with $Y_{n+1}$.

To check the arrow, choose $p$ as the last unit vector. For $h(p)=p$ the cone $c(h)$ fixes the ray through $p$. Conjugating by translations gives the homotopy $x\mapsto c(h)(x+sp)-sp$, $0\le s\le1$, of origin-fixing homomorphisms, constant on embedded $O(n)$. Near $p$ use $\theta(u)=(u,\sqrt{1-\|u\|^2})$. At $s=1$ the coordinate change $\psi(u,t)=(1+t)\theta(u)-p$ identifies the germ exactly with $(u,t)\mapsto(\theta^{-1}h\theta(u),t)$. This radial chart has derivative the identity and commutes with $O(n)$. The charts $a^{-1}\psi(a\,\cdot\,)$ deform it, as $a\downarrow0$, to the identity as a joint germ, with inverses given by the rescalings of $\psi^{-1}$; continuity follows from the same derivative at zero for the inverse. Conjugation along these charts respects the orthogonal subgroup. Thus the map of quotient spaces corresponds to the asserted product with a line.

The stabilized $Y_4\to\mathrm{TOP}/O$ is 5-connected by the corrected computation used in Theorem~\ref{thm:casson-three-sphere}. Kirby--Siebenmann \cite[Annex C, Theorem 5.3, pp.~317--318]{KirbySiebenmann1977} identify the homotopy groups of $Y_5$ with the stable groups in degrees $i<5$. By compatibility, $Y_4\to Y_5$ is an isomorphism through degree four, proving the TOP vanishing. For PL, Burghelea--Lashof \cite[\S5, (3), and \S6, (1)]{BurgheleaLashof1974II} identify sphere concordances with the fiber of $X_4\to X_5$ for their finite-rank smoothing spaces $X_j=\mathrm{PL}_j/O_j$. The stabilization calculation there, with $\mathrm{PL}/O$ 6-connected \cite[Annex C, p.~318]{KirbySiebenmann1977}, gives $\pi_i X_4=0$ for $i\le3$ and $\pi_i X_5=0$ for $i\le4$. The exact sequence yields the corresponding PL assertion, including connectedness.
\end{proof}

\subsection*{A second sphere-fiber construction from two-point stabilizers}

The source of the sphere stabilization map can also be obtained from
the evaluation on two distinct points.  This gives a second construction
of the comparison in Theorem~\ref{thm:casson-sphere-stabilization}; the
maps relating it to the preceding one-point construction will be given
explicitly.

Put \(G_n=\operatorname{Homeo}(S^n)\), take
\(p=(0,\ldots,0,1)\), and retain
\(T_n=\operatorname{Homeo}(\mathbb R^n;0)\).  Use the
\(O(n)\)-equivariant stereographic parametrization
\[
 v(x)=\left(\frac{x}{1+\|x\|^2/4},
          \frac{1-\|x\|^2/4}{1+\|x\|^2/4}\right),
 \qquad v(0)=p,\quad v(\infty)=-p.
\]
Compactification defines a homomorphism
\(j:T_n\to G_n\) by \(j(h)v(x)=v(h(x))\), with
\(j(h)(-p)=-p\).  Its image is exactly the stabilizer of the
ordered pair \((-p,p)\).  This is also an identification of the
specified topologies.  To control compactification near infinity,
control \(h^{-1}\) on a fixed large target ball; its inverse image
then stays in one larger source ball.  Control of \(h\) on that
source ball controls the compactification on the whole sphere.
Inversion is continuous in the compact-open homeomorphism group of
\(\mathbb R^n\), and restriction from the sphere is continuous.
These arguments apply to the entire parameter simplex and its
inverse family.

Evaluation on the ordered pair gives
\[
 G_n\longrightarrow
 \operatorname{Conf}_2(S^n)
 =\{(u,w)\in S^n\times S^n:u\ne w\},
 \qquad g\longmapsto(g(-p),g(p)).
\]
This map is onto and has local sections.  Choose a local orthogonal
rotation placing the first point, and then a stereographic translation
in its complement placing the second point.  Its fiber is \(j(T_n)\).
Thus it is a locally trivial principal \(T_n\)-bundle, and
\(G_n/T_n\cong\operatorname{Conf}_2(S^n)\) models the homotopy
fiber of \(BT_n\to BG_n\).

The corresponding orthogonal quotient
\(O(n+1)/O(n)=S^n\) maps to the antipodal-pair section of this
configuration space.  An explicit deformation onto that section is
\[
 D_t(u,w)=
 \left(u,\frac{(1-t)w-tu}{\|(1-t)w-tu\|}\right),
 \qquad 0\le t\le1.
\]
The denominator could vanish only for \(t=1/2\) and \(w=u\),
which is excluded.  The second coordinate remains distinct from
the first, and \(D_t(u,-u)=(u,-u)\).  Hence the map of these
two quotient fibers is a homotopy equivalence.  It follows that
the actual subgroup square
\[
 \begin{array}{ccc}
 BO(n)&\longrightarrow&BO(n+1)\\
 \big\downarrow&&\big\downarrow\\
 BT_n&\xrightarrow{\ Bj\ }&BG_n
 \end{array}
\]
is homotopy cartesian.  On its vertical fibers it gives a specified
based weak equivalence
\[
 \kappa_n:Y_n\xrightarrow{\ \simeq_w\ }
 Z_n:=\operatorname{hofib}\bigl(BO(n+1)\to BG_n\bigr).
\]

Consider the global cone homomorphism
\[
 c:G_n\longrightarrow T_{n+1},\qquad c(g)(r\omega)=r g(\omega).
\]
Its restriction to \(O(n+1)\) is the linear inclusion.  It induces
\(\bar c:Z_n\to Y_{n+1}\).  Taking the fiber of this map between
the fibers of \(BO(n+1)\to BG_n\) and
\(BO(n+1)\to BT_{n+1}\) gives
\[
 \operatorname{hofib}(\bar c)
 \simeq_w\Omega\operatorname{hofib}(BG_n\to BT_{n+1})
 \simeq_w\operatorname{hofib}(G_n\xrightarrow{c}T_{n+1}).
\]
The first equivalence is the homotopy-fiber comparison with identity
on the common source \(BO(n+1)\); the second uses the natural
group maps \(G\simeq_w\Omega BG\).  The disk-to-germ and annulus
construction proved above identifies the last fiber with
\(P_{\mathrm{TOP}}(S^n)\).  Its comparison map is literal: extend
a homeomorphism of the origin-fixed disk conically outside the disk,
and compose with the radial cone section of restriction to the
boundary sphere.  This composite is exactly \(c\).  The inner
annulus boundary remains the fixed bottom and the outer boundary
remains the free upper face.

We now identify \(\bar c\kappa_n\) with the prescribed block
stabilization.  For \(h\in T_n\), the cone \(c(j(h))\) fixes
the ray through \(p\).  The formulas
\[
 L_a(h)(z)=c(j(h))(z+ap)-ap,\qquad0\le a\le1,
\]
therefore define a homotopy through homomorphisms
\(T_n\to T_{n+1}\), starting at \(cj\).  Near the translated
origin introduce
\[
 \psi(x,s)=e^s v(x)-p.
\]
This chart fixes zero, has derivative the identity there, and
commutes with \(O(n)\).  There is the exact identity
\[
 L_1(h)\psi(x,s)=\psi(h(x),s).
\]
Consequently its germ is
\([\psi]\,[h\times\mathrm{id}_{\mathbb R}]\,[\psi]^{-1}\).
The chart germs
\[
 \psi_t(z)=t^{-1}\psi(tz)\quad(0<t\le1),\qquad\psi_0(z)=z,
\]
give a homotopy to the identity chart germ.  The derivative of
\(\psi\), and of its inverse, at zero is the identity, so the
rescaled maps and inverses are continuous on one common smaller
neighborhood over this compact interval.  For any compact simplex
of \(h\)'s, a further common neighborhood suffices for all
compositions.  Thus these are homotopies of the full joint germ
families, preserving their parameter projections.

Every homotopy here is stationary on the embedded \(O(n)\).
For \(A\in O(n)\), compactification and coning give precisely
\(A\oplus1\); translations along the fixed axis commute with it,
as do \(\psi\) and all its rescalings.  The global-to-germ weak
equivalence proved above also respects the block maps exactly:
\[
 r_{n+1}(h\times\mathrm{id}_{\mathbb R})
       =r_n(h)\times\mathrm{id}_{\mathbb R}.
\]
Hence the homotopy induces a homotopy of the maps on the
classifying-space fibers with the same upper orthogonal arrow.
It identifies \(\bar c\kappa_n\) with the actual map
\(Y_n\to Y_{n+1}\) in the theorem, and completes the second
construction of its concordance fiber.

\par\smallskip\noindent\emph{Comparison with the one-point model.}
Let \(H=\operatorname{Homeo}(S^n;p)\).  The connecting maps between
the two source models are the inclusions
\[
 T_n\xrightarrow{j}H\longrightarrow G_n.
\]
Evaluation of \(H\) at \(-p\) has image
\(S^n\setminus\{p\}\), has local sections as above, and has
fiber exactly \(j(T_n)\).  Therefore
\[
 H/T_n\cong S^n\setminus\{p\}\cong\mathbb R^n.
\]
Contract this last stereographic chart to its point representing
\(-p\).  The resulting contractible quotient makes
\(BT_n\to BH\) a weak equivalence, compatible with the common
\(BO(n)\).  Its fiber map identifies \(Y_n\) with the one-point
model \(H/O(n)\).  Inclusion into \(G_n\) gives the preceding
identification with \(G_n/O(n+1)\): for \(g\in G_n\), choose
\(k\in O(n+1)\) with \(k(p)=g^{-1}(p)\); then \(gk\in H\),
and two choices differ on the right by \(O(n)\).  Local rotation
sections supply these choices over each parameter simplex.
All the quotient comparisons can equivalently be formed in singular
simplicial groups, where they represent the indicated
classifying-space fibers.  Their maps to the target fiber are
induced by the same cone map on \(G_n\).

The coordinate comparison of the two arrow calculations is equally
explicit.  The preceding one-point proof used
\[
 \theta(u)=(u,\sqrt{1-\|u\|^2}),\qquad
 \Psi(u,t)=(1+t)\theta(u)-p.
\]
On a neighborhood of zero put
\[
 \chi(x)=\theta^{-1}v(x)=\frac{x}{1+\|x\|^2/4},
 \qquad\Phi(x,s)=(\chi(x),e^s-1).
\]
These are local homeomorphisms with actual local inverses, and
\[
                   \psi=\Psi\Phi.
\]
In the \(\theta\)-chart the germ of \(j(h)\) is
\(\chi h\chi^{-1}\).  The identity
\[
 \Phi(h(x),s)=
 \bigl((\chi h\chi^{-1})(\chi(x)),e^s-1\bigr)
\]
intertwines the two product-germ formulas exactly.  The derivatives
of \(\chi\) and \(\Phi\) at zero are identity, and both commute
with \(O(n)\).  Their rescalings give the intervening chart
homotopies with the same inverse-family and full-parameter control.
Thus the two constructions identify the same global block arrow
under their explicitly related source fiber maps.

\par\smallskip\noindent\emph{The three-sphere through the source fibre.}
Hatcher's TOP conclusion makes the linear inclusion
\(O(4)\to G_3\) a weak equivalence
\cite[Appendix, (3) and (16)]{C3Hatcher1983}.  It follows that
\(Z_3=\operatorname{hofib}(BO(4)\to BG_3)\) is weakly
contractible.  The specific equivalence \(\kappa_3\) just
constructed therefore makes \(Y_3\) weakly contractible.
The based inclusion of the point in \(Y_3\) induces
\[
 \Omega Y_4=\operatorname{hofib}(*\to Y_4)
 \xrightarrow{\ \simeq_w\ }
 \operatorname{hofib}(Y_3\to Y_4)
 \simeq_w P_{\mathrm{TOP}}(S^3).
\]
This is the three-sphere conclusion obtained through the general
sphere fiber and the two-point source square.  The corrected
5-connected stabilization \(Y_4\to\mathrm{TOP}/O\)
\cite[Theorem 8.7A]{C3FreedmanQuinn1990},
\cite[Theorem 1.3 and the following paragraph]{C3GGHKP2026},
and the stable groups through degree three
\cite[Essay V, Theorem 5.5(II)]{KirbySiebenmann1977}
give connectedness, simple connectedness and
\(\pi_2P_{\mathrm{TOP}}(S^3)=\mathbb Z/2\).
The last isomorphism is the connecting map from \(\pi_3Y_4\)
in this specified fiber sequence.

\subsection{The odd germs for projective three-space}
The annulus argument has an equivariant version which describes the component group of $\mathbb{RP}^3$. Write $J_{-}$ for the simplicial group of joint germs in $\mathbb{R}^4$ commuting with $x\mapsto-x$, in the convention of the preceding proof, and $J$ for all joint germs.
Write \(H_-\) and \(A_-\) for the compact-open groups of odd
homeomorphisms of \(D^4\) and \(S^3\), respectively, including
all orientation components.  The additional unparametrized input
is Boyle--Chen--Conway's free-involution theorem
\cite[Theorem~2.3 and its complete proof, p.~6]{C3BoyleChenConway2025}:
a free involution of \(S^3\times I\) preserving its two boundary
components has an equivariant product chart.  Its proof uses
Livesay's boundary classification and the Kwasik--Schultz
\(\mathbb{RP}^3\) \(h\)-cobordism product theorem.  Parameter
lifting below is supplied by the local quotient construction,
so no continuously chosen family of these product charts is
assumed.

\begin{corollary}\label{cor:casson-projective-germs}
Restriction is a vertex-surjective Kan fibration
\[
 q:\operatorname{Sing}H_-\longrightarrow J_-.
\]
Its identity fiber is weakly equivalent, preserving the component
composition law, to \(\operatorname{Sing}P(\mathbb{RP}^3)\).
With the homotopy-theoretic arrows given by singular complexes,
there are based weak equivalences
\begin{align*}
 P(\mathbb{RP}^3)
 &\simeq_w\operatorname{hofib}_1
       \bigl(|\operatorname{Sing}A_-|\to|J_-|\bigr)\\
 &\simeq_w\operatorname{hofib}_1
       \bigl(|\operatorname{Sing}O(4)|\to|J_-|\bigr)
 \simeq_w\Omega\bigl|J_-/\operatorname{Sing}O(4)\bigr|.
\end{align*}
All orientation components are retained.  There is a natural
isomorphism
\[
 \pi_0P(\mathbb{RP}^3)\cong
 \ker\big(\pi_1|J_{-}|\longrightarrow\pi_1|J|\big).
\]
This group is abelian and has a quotient of order two.
\end{corollary}
\sourcecredit{\citet[Theorem~2.3 and its complete proof, p.~6]{C3BoyleChenConway2025}; \citet[Theorem 1.3]{C3BamlerKleiner2019}; \citet[III, \S3.2.1, Theorem 8 and Corollary 1]{C3Cerf1961}.}

\begin{proof}
A projective concordance lifts uniquely to the annulus $S^3\times I$ after specifying the identity lift on its inner sphere. It commutes with the deck involution. The same lifting holds for simplex families by covering homotopy, and descent is inverse. Fill the inner ball by the identity. As for the ordinary annulus, the fixed-radius subgroups then give a model for the fiber of restriction from odd disk homeomorphisms to odd germs.

Here is the local extension in the equivariant lifting argument. Choose a compact annulus $U$ in the common domain of the increments, and an inner closed annular band $C\subset\mathrm{int}\,U$. An odd increment close to inclusion descends to an embedding on the quotient annulus in $\mathbb{RP}^3\times(0,1)$. The Edwards--Kirby local extension used above supplies an isotopy supported in that open manifold agreeing at its endpoint with the increment on the smaller band in the quotient. Lift the isotopy from identity. It fixes neighborhoods of zero and of the outer boundary, and on $C$ its endpoint agrees with the increment: the two local lifts are close to the identity at one point and $C$ is connected. Paste the increment inside a sphere in $C$ to the lifted extension outside it. Both maps take the inside to the component of the complement of the common image sphere containing zero. This gives a continuous normalized odd extension. The identical horn subdivision argument now proves the fibration assertion at the identity. Radial Alexander contraction identifies the odd disk group with the odd boundary group up to homotopy.

For vertex surjectivity, let \(f\) represent any odd germ on a
small ball, and choose \(r>0\) with
\(f(D_r)\subset\operatorname{int}D^4\).  The inner sphere is
locally flat because \(f\) is defined on a neighborhood of
\(D_r\).  The ordinary four-dimensional annulus theorem
\cite[proof of Theorem~1.4, p.~15]{C3BoyleChenConway2025} identifies
\(W=D^4\setminus\operatorname{int}f(D_r)\) with an ordinary
annulus.  This annulus is invariant under the
antipodal involution, which is free and preserves its two boundary
components.  The cited free-involution theorem gives an equivariant
product chart \(T:S^3\times I\to W\), oriented in the interval
so that its lower boundary is \(f(S_r)\).  The map
\(a(v)=T_0^{-1}(f(rv))\) is an odd sphere homeomorphism.
Extend \(f\) on the outer annulus by the explicit formula
\[
 \widehat f(sv)=T\left(a(v),\frac{s-r}{1-r}\right),
 \qquad r\le s\le1.
\]
It agrees with \(f\) on the common inner sphere, and the two
pieces are homeomorphisms onto the two complementary pieces
of \(D^4\).  Their inverses paste on the same sphere.  This
is an odd disk homeomorphism with the required germ.  The outer
boundary is free, so no additional boundary matching is needed.

For precision about the horns, a prescribed odd disk family on
\(\Lambda^q_i\) extends by a retraction to a family \(a^0\)
on \(\Delta^q\).  Divide the required germ family by \(q(a^0)\)
on the right; the quotient is the identity on the whole horn
on one common ball.  A deformation from that retraction to the
identity gives a path of such germs, initially the identity and
stationary on the horn.  Apply the normalized quotient-annulus
local extensions just constructed to finitely many successive
small increments.  Choose an initial ball whose images under
all partial germs lie in the smaller ball on which each pasted
extension agrees with its increment; this is possible by
compactness and joint inverse continuity.  The
same finite-subdivision induction as in the ordinary proof
retains that ball throughout.  Every correction is the identity
on the horn.  The final correction multiplied by \(a^0\) is
therefore a lift on the whole simplex agreeing with the given
horn as maps, not only as germs.

The strict kernel is the filtered union of singular groups of
odd disk maps fixed on \(D_\varepsilon\).  Restriction to its
annulus and the unique lift of a projective concordance with
identity on the inner sphere give an actual topological group
isomorphism at each fixed radius.  Its inverse is descent and
extension by the identity.  Passing from \(\varepsilon\) to
\(\varepsilon'<\varepsilon\) adds a bottom collar of length
\(c=(\varepsilon-\varepsilon')/(1-\varepsilon')\).  On the
remaining interval it conjugates by \(t\mapsto c+(1-c)t\).
Varying \(c\) from zero gives a homotopy through group maps;
its map and inverse are continuous at the moving seam because
that boundary is fixed.  Finite families in the kernel have
one common radius, so the union has the same weak type as
\(P(\mathbb{RP}^3)\).

The homomorphism from odd sphere homeomorphisms to homeomorphisms of $\mathbb{RP}^3$ is the covering of lifts, with deck group $\{1,-1\}$. Local lifting follows from the covering homotopy property applied to nearby isotopies, or directly by choosing the image of one point in an evenly covered ball. The isometry inclusion for $\mathbb{RP}^3$ is a weak equivalence on homeomorphisms by the spherical Smale theorem \cite[Theorem 1.3]{C3BamlerKleiner2019} and Cerf's three-manifold comparison \cite[III, \S3.2.1, Theorem 8 and Corollary 1]{C3Cerf1961}. In the latter comparison the choice between $C^1$ and smooth diffeomorphisms does not change weak homotopy groups: compact parameter families admit $C^1$-small smooth approximations by convolution on spatial charts, partition of unity and a tubular retraction, relative to a smaller parameter collar for an already smooth boundary family. The $C^1$-open diffeomorphism condition keeps the straight interpolation in the group. Taking the double covers of the homeomorphism group and of its isometry subgroup makes the linear inclusion $O(4)$ a weak equivalence to the odd sphere group. Radial extension agrees on $O(4)$ with the linear disk action.
The maps of homotopy types here are the actual zigzags
\[
 A_-\xleftarrow{\simeq_w}|\operatorname{Sing}A_-|
 \longrightarrow|\operatorname{Sing}H_-|
 \xrightarrow{|q|}|J_-|,
\]
with the middle arrow induced by radial coning.  Alexander
contraction of the odd boundary-fixed disk kernel makes that
middle arrow a weak equivalence.  Thus the Kan fiber comparison
gives the first two displayed homotopy fibers.  The inclusion
\(\operatorname{Sing}O(4)\subset J_-\) and its simplicial
right-coset fibration give the last loop-space identification.
These diagrams require no point-to-vertex continuous map from
a compact-open group to the realization of its singular complex.

Write $j:\pi_1O(4)\to\pi_1|J_{-}|$ and $u:\pi_1|J_{-}|\to\pi_1|J|$ for the induced maps. The disk-germ fibration has connecting homomorphism from $\pi_1|J_{-}|$ onto the component group of its fiber: the kernel of its map on components of the total space is trivial by orientation, since the total space has the two components of $O(4)$. Exactness gives that component group as $\operatorname{coker}(j)$, with the possible inversion convention for the connecting homomorphism immaterial since this quotient is abelian. By Theorem~\ref{thm:casson-three-sphere} the ordinary disk-germ fiber has vanishing $\pi_0,\pi_1$, so $u j$ is an isomorphism. Subtracting $j(uj)^{-1}u$ identifies $\operatorname{coker}(j)$ with $\ker(u)$. Finally $H^2(\mathbb{RP}^3)=\mathbb{F}_2$ and Theorem~\ref{thm:casson-moving-end} gives the quotient.
\end{proof}

\subsection{The endpoint obstruction over a four-dimensional base}
For a closed PL four-manifold $B$ the cylinder has dimension five. Relative PL structures can now be classified on its open extension, even when $B$ is nonorientable. Put $A_C=\operatorname{Aut}_C(B)$, $P_C=P_C(B)$ and $H_C=\operatorname{Aut}_C(B\times I\ \mathrm{rel}\ B\times\partial I)$, with $C=\mathrm{PL},\mathrm{TOP}$. The PL groups have joint simplices as above and we take the singular simplicial groups in TOP. Denote the three identity homotopy fibers of the comparisons by $F_A,F_P,F_H$. All mapping spaces are based at their constant maps.

\begin{theorem}\label{thm:casson-four-endpoint-obstruction}
There is a homotopy fiber sequence
\[
 \operatorname{Map}(B,K(\mathbb{F}_2,1))\simeq F_H\longrightarrow F_P\longrightarrow F_A.
\]
The mapping space is unbased and pointed at its constant map.
Consequently $\pi_jF_P\to\pi_jF_A$ is an isomorphism for $j\ge3$,
and its low-degree exact sequence is
\[
\begin{aligned}
0&\longrightarrow\pi_2F_P\longrightarrow\pi_2F_A
 \longrightarrow H^0(B)\longrightarrow\pi_1F_P
 \longrightarrow\pi_1F_A\\
 &\longrightarrow H^1(B)\longrightarrow\pi_0F_P
 \longrightarrow\pi_0F_A.
\end{aligned}
\]
At components this has the usual pointed-set meaning.
Let $I_B\subseteq\pi_0P_{\rm TOP}$ be the subgroup of components whose top is isotopic to a PL map. For a concordance $F$ whose top is PL let $\kappa(F)\in H^2(B)$ be the interval desuspension of its relative PL-structure difference in $H^3(B\times I,B\times\partial I)$. Let $J_B$ be the set of $\kappa(T_\gamma)$ for traces $T_\gamma(x,t)=(\gamma_t(x),t)$ of paths from the identity to a PL homeomorphism of $B$. Then $J_B$ is a subgroup. Normalizing the upper end gives a homomorphism
\[
 \lambda_B:I_B\longrightarrow H^2(B)/J_B,\qquad
 \ker\lambda_B=\operatorname{im}(\pi_0P_{\rm PL}\to\pi_0P_{\rm TOP}).
\]
In particular, \(I_B/\operatorname{im}(\pi_0P_{\rm PL})\)
injects into the finite elementary abelian group \(H^2(B)/J_B\).
Its order is at most \(2^{\dim_{\mathbb F_2}H^2(B)}\).
For \(H^2(B)=0\), the endpoint condition defining \(I_B\) alone
is sufficient for a PL representative.  For empty \(B\) all
groups in the assertion are trivial.
\end{theorem}
\sourcecredit{\citet[Essay V, (1.5), p.~229]{KirbySiebenmann1977}.}

\begin{proof}
Top restriction $P_C\to A_C$ is a Kan fibration with fiber $H_C$. To lift a horn family choose a PL retraction $r$ of the simplex onto its horn. There is a joint PL homotopy $d$ from $r$ to the identity fixed on the horn, obtained by triangulating the prescribed map on the boundary faces of the prism and extending affinely into the convex simplex. Pull back the prescribed concordances along $r$, yielding $p_z$. If $a_z$ is the required upper restriction, put $b_z=a_z(e p_z)^{-1}$. Left multiplication by $(x,t)\mapsto(b_{d(z,t)}(x),t)$ corrects the upper restriction and is the identity on the horn. Its inverse uses $b_{d(z,t)}^{-1}$ in the same slice. The total maps retain $z$ and $t$, and pullback and composition of their finite PL graphs prove the joint PL assertion. Interchanging homotopy fibers in the resulting square gives $F_H\to F_P\to F_A$.

Put $N=B\times I$. Compress the end collars simultaneously, extending concordances outside by their product boundary values. The depth changes $r\mapsto\min(r+s,(r+c)/2)$ for $0\le r\le c<1/2$, $0\le s\le c/2$, and their reflections at the top are joint PL with joint PL inverses on their images. Compression gives the same weak homotopy groups for the subgroups with common product collars in every finite family. Extend by the identity across the two exterior half-cylinders to work on the boundaryless five-manifold $M=B\times\mathbb{R}$ relative to $C=M\setminus (B\times(0,1))$. Extend a boundary-PL upper value by its product when comparing relative structures.

The sliced PL structure space on the four-dimensional
\(B\) itself is retained as an unclassified space: no classification
of that space is used.  We classify only structures on the open
five-dimensional \(M\) relative to its two closed tails.  A sliced
atlas and each change of charts preserve the entire parameter simplex.

The relative orbit fibration of Kirby--Siebenmann \cite[Essay V, (1.5), p.~229]{KirbySiebenmann1977} identifies the quotient of the relative TOP automorphisms by PL ones with a union of components in the space $S$ of relative sliced PL structures, containing the standard component. Hence $F_H\simeq\Omega(S,\alpha)$ at the product structure $\alpha$. Their classification \cite[Essay V, (3.2), Theorem 5.5(I) and \S5.6]{KirbySiebenmann1977} on the open five-manifold identifies those structures with tangent lifts relative to $C$. Stable lifts are nullhomotopies of the universal Kirby--Siebenmann class. The chosen product lift provides an origin, identifying the lift space with $\operatorname{Map}_*(N/\partial N,K(\mathbb{F}_2,3))$. Fixing the collars or their end faces gives the same type by collar compression. Since $N/\partial N=\Sigma B_+$, looping gives $\operatorname{Map}(B,K(\mathbb{F}_2,1))$.

For $F$ with PL top, define $\kappa(F)$ by the component of $F_*\alpha$ among these relative structures. Its value is zero precisely when $F$ is isotopic with its two boundary values held fixed to a PL map. Indeed a structure path from $\alpha$ lifts through the orbit fibration starting at the identity to an isotopy of relative automorphisms ending at $g$ with $g_*\alpha=F_*\alpha$. Then $g^{-1}F$ is PL. Conversely the isotopy trivializes the difference. The difference of reductions obeys the crossed addition law. The boundary diagonal calculation used in Theorem~\ref{thm:casson-moving-end} works in every degree, so it is ordinary addition here.

Products and inverses of traces are traces, showing that their values form a subgroup. A chosen isotopy from $e(F)$ to a PL map changes $F$ by the trace of that path right-translated to start at the identity. For two choices their quotient is a trace ending at a PL map. More generally a path $F_s$ between two normalized representatives with PL ends can be modified to keep its original top fixed by left multiplying by $(x,t)\mapsto(e(F_0)e(F_{st})^{-1}(x),t)$. The endpoint correction is a trace ending at a PL map. The fixed-top invariance gives well-definedness modulo $J_B$, and the composition formula gives the homomorphism. If its value is zero, use a trace with the opposite class. It is isotopic to the identity through bottom-fixed maps by contracting its path parameter, ends at a PL map on the top and makes the boundary-PL difference zero. The fixed-boundary test now proves the kernel claim.

The homotopy groups of the displayed mapping-space fiber are
$H^1(B)$ in degree zero, $H^0(B)$ in degree one and zero in
higher degrees.  Its long exact sequence gives the stated low
sequence and higher isomorphisms.  The group quotient injection
and its bound follow from the proved kernel formula and finite
triangulability of $B$; the zero-cohomology and empty cases follow
from these same maps.

\end{proof}

\begingroup
\def\F{\mathbb{F}_2}
\def\PL{\mathrm{PL}}
\def\TOP{\mathrm{TOP}}
\def\Map{\operatorname{Map}}
\def\hofib{\operatorname{hofib}}
\def\id{\operatorname{id}}
\def\im{\operatorname{im}}
\def\Aut{\operatorname{Aut}}
\def\Wh{\operatorname{Wh}}
\def\LL{\mathbb L}

\begin{proof}[Complete path-space and relative-lift proof of Theorem~\ref{thm:casson-four-endpoint-obstruction}]
Use the stated joint PL and ordinary singular TOP conventions. Put
$W=B\times I$ and retain the prescribed boundary maps. The relative
human structure input is Kirby--Siebenmann
\cite[Essay V (1.5), (3.2), Theorem 5.5(I), and Section 5.6]{KirbySiebenmann1977}.
The following argument includes the maps on all parameter polyhedra.

\par\smallskip\noindent\emph{F.2. A parameter-preserving collar compression.}

This section constructs the actual comparison to the relative groups
to which Kirby--Siebenmann applies. Fix $0<a<1/2$, and, for
$(t,s)\in I^2$, put
\[
 \phi_s(t)=
 \begin{cases}
 (1-2a)t+as,&t\leq s,\\
 t-as,&t\geq s.
 \end{cases}                                                   \tag{F.2.1}
\]
The two formulas agree on $t=s$. The map
$(t,s)\mapsto(\phi_s(t),s)$ is a PL homeomorphism from the square
onto the polygon
$\{(r,s):as\leq r\leq1-as\}$, preserving $s$. Its inverse is PL.
It has $\phi_0(t)=t$, $\phi_s(0)=as$, $\phi_s(1)=1-as$,
and $\phi_1(t)=a+(1-2a)t$.

For a family $p_u\in P_C$, $u\in Q$, let $f_u=e(p_u)$ be its upper
endpoint. On the inner slab conjugate $p_u$ by
$v_s(x,t)=(x,\phi_s(t))$, and extend over the outer collars by
\[
 C_s(p)_u(x,r)=
 \begin{cases}
 (x,r),&r\leq as,\\
 v_s p_u v_s^{-1}(x,r),&as\leq r\leq1-as,\\
 (f_u(x),r),&r\geq1-as.
 \end{cases}                                                   \tag{F.2.2}
\]
At the two seams the formulas agree exactly because the lower value
of $p_u$ is the identity and the upper value is $f_u$. The inverse
has the same form with $p_u^{-1}$ and $f_u^{-1}$. In particular (F.2.2)
is a homeomorphism and $e(C_s(p)_u)=f_u$.
The map on the total family space is
\[
 (x,r,u,s)\longmapsto(C_s(p)_u(x,r),u,s).                       \tag{F.2.3}
\]
It preserves the whole $Q\times I_s$ projection. For a PL family,
(F.2.1), composition, inversion of the displayed PL homeomorphisms,
and finite PL gluing prove that (F.2.3) and its inverse are jointly PL.
This verification uses a triangulation of the two polygons in (F.2.1)
and a compatible product triangulation with $Q$; it does not use a
parameter-dependent affine formula containing the product $st$.
For TOP families compactness of $W$ gives the corresponding continuous
family and continuous inverse. Thus $C_0=\id$ and $C_1$ makes the
map a product on fixed collars without changing either boundary value.

Apply this to $H_C$, so that $f_u=\id_B$. Put
\[
 M=B\times\mathbb R,\qquad
 D=B\times\bigl(({-\infty},0]\cup[1,{\infty})\bigr).
\]
Let $H_C^g$ be the simplicial group of automorphisms of $M$ fixing
some neighborhood of $D$, with a neighborhood uniform over each
simplex. Restriction to $W$ gives
$j_C:H_C^g\to H_C$. Extension of $C_1(h)$ by the identity gives
$c_C:H_C\to H_C^g$. These are homomorphisms at each parameter value:
on the common inner slab (F.2.2) is conjugation, and on the outer slabs
it is the identity. Formula (F.2.2) is a family homotopy
$j_Cc_C\simeq\id$.

For a family initially fixed on collars of width $\epsilon>0$,
the same homotopy remains fixed on some uniform positive collar:
the functions $\phi_s(\epsilon)$ and
$1-\phi_s(1-\epsilon)$ have positive minima on the compact $s$-interval.
Consequently $c_Cj_C\simeq\id$ in the germ group as well. Taking
prism subdivisions in the PL simplicial model gives based weak
equivalences, and the construction commutes with forgetting PL.
We have therefore proved
\[
 F_H\simeq_w\hofib(H_{\PL}^g\longrightarrow H_{\TOP}^g).       \tag{F.2.4}
\]
No boundary-dimension-four theorem has been used: the manifold to
which the structure theorem will be applied is the boundaryless
five-manifold $M$.

\par\smallskip\noindent\emph{F.3. The relative sliced structure space and its actual maps.}

Let $\rho$ be the product PL structure on $M$, and let
$\mathcal S(M,D;\rho)$ be the sliced PL-structure complex agreeing
with $\rho$ near $D$, with the specified agreement included as relative
data. For a $q$-simplex $h$ of $H_{\TOP}^g$, its orbit map is
\[
 q(h)=h_*(\rho\times\Delta^q).                                \tag{F.3.1}
\]
The projection to $\Delta^q$ is unchanged. Its fiber over $\rho$ is
exactly $H_{\PL}^g$. Kirby--Siebenmann, Essay V (1.5), printed
p.~229 and its relative paragraph, supplies this Kan fibration over
the union of components reached by the orbit; that union contains
the component of $\rho$. In particular every based loop of the full
structure space lies in the available base component. This gives
the explicit weak comparison
\[
 \hofib(H_{\PL}^g\to H_{\TOP}^g)\longrightarrow
 \Omega\mathcal S(M,D;\rho),\qquad
 (h,\alpha)\longmapsto q\alpha,                               \tag{F.3.2}
\]
where $\alpha$ runs from the underlying TOP map $h$ to the identity.
The homotopy-fiber-to-loop equivalence is the usual one for a
fibration; (F.3.2) specifies its direction and basepoint.

Here is the structure-to-lift comparison with its origin fixed.
Let $\tau:M\to B\TOP(5)$ classify the tangent microbundle and let
$\widetilde\tau_0$ be its product PL lift. Essay V (3.2), printed
p.~240, identifies $\mathcal S(M,D;\rho)$, by its natural zigzag,
with the lift space relative to this prescribed lift near $D$.
Essay V Section 5.1 and Theorem 5.5(I), printed pp.~246--252,
identify the stable fiber and the five-dimensional fiber with
$K(\F,3)$. Section 5.6, printed pp.~252--253, identifies the
forgetful stable fibration with the homotopy fiber of
\[
 k:B\TOP\longrightarrow K(\F,4).                            \tag{F.3.3}
\]
Thus a lift is a nullhomotopy of $k\tau$, and the specified product
lift gives its origin $n_0$. For another lift $n$, concatenate the
reverse of $n_0$ with $n$, at their common value $k\tau$, to obtain
a loop in $K(\F,4)$. This is a map into $K(\F,3)$, constant near
$D$. Concatenation in the reverse order with $n_0$ gives a homotopy
inverse. These operations apply pointwise over every full parameter
simplex and preserve its projection.

Consequently the relative comparison, including its chosen origin,
is
\[
 \mathcal S(M,D;\rho)\simeq_w
 \Map_*(M/D,K(\F,3))\simeq_w
 \Map_*(B_+\wedge S^1_t,K(\F,3)).                             \tag{F.3.4}
\]
One can use maps constant on a neighborhood of the collapsed set
in (F.3.4). The usual relative mapping space has the same weak type:
collapsing a smaller collar and linearly interpolating its collar
coordinate gives a homotopy inverse on each finite parameter family.
The quotient $M/D$ is precisely $W/\partial W$ and is naturally
$B_+\wedge(I/\partial I)$. This describes the second arrow in (F.3.4).

Loop (F.3.4), and apply the exponential adjunction without changing
the $B$-variable. A loop of relative structures has parameters
$(x,t,s)$ and represents
\[
 B_+\wedge S^1_t\wedge S^1_s\longrightarrow K(\F,3).
\]
Adjunction sends it to
$x\mapsto((t,s)\mapsto d_s(x,t))$ in
$\Map(B,\Omega^2K(\F,3))$. Choose the standard based equivalence
$\Omega^2K(\F,3)\simeq_w K(\F,1)$. Combining (F.2.4), (F.3.2), and
(F.3.4) proves the specified zigzag
\[
 F_H\simeq_w\Map(B,K(\F,1)).                                 \tag{F.3.5}
\]
The added disjoint basepoint $B_+$, rather than a chosen point of $B$,
explains exactly why the mapping space on the right is unbased.
Neither orientations nor a choice of a component of $B$ occurred.

\par\smallskip\noindent\emph{F.4. Endpoint fibres and the three comparison fibres.}

The endpoint map is
\[
 e_C:P_C\longrightarrow A_C,\qquad
 p(x,1)=(e_C(p)(x),1).                                        \tag{F.4.1}
\]
Its strict identity fiber is $H_C$. We now give a concrete
strict-fiber-to-homotopy-fiber comparison, including the parameter
formulas needed in the PL model.

Represent the endpoint homotopy fiber by pairs $(p,\alpha)$ with
$\alpha_0=e_C(p)$ and $\alpha_1=\id_B$. Define
\[
 R(p,\alpha)=T_{\beta}\,p,
 \qquad\beta_t=\alpha_t\alpha_0^{-1}.                         \tag{F.4.2}
\]
Its upper endpoint is $\alpha_1\alpha_0^{-1}e_C(p)=\id$ and its
lower endpoint is the identity. The family homotopy
\[
 p_s=T_{t\mapsto\alpha_{\min(t,s)}\alpha_0^{-1}}\,p,
 \qquad \alpha^{\,s}_v=\alpha_{\max(s,v)}                      \tag{F.4.3}
\]
runs from $(p,\alpha)$ to $(R(p,\alpha),\mathrm{constant})$.
Its endpoints satisfy $e_C(p_s)=\alpha_s=\alpha^{\,s}_0$ and
$\alpha^{\,s}_1=\id$. It fixes the strict fiber.
For any extra parameter $u\in Q$, every formula is evaluated at
the same $u$ and leaves $u$ fixed. Both $\min$ and $\max$ are PL;
thus a jointly PL input gives a jointly PL output on the relevant
prisms, after their finite triangulations. The TOP assertion is
continuous in compact-open topology.

These formulas establish the homotopy-fiber assertion on all finite
parameter pairs. To relate this to realization, a homotopy-group
representative in the realization of the PL simplicial group is,
after simplicial approximation and subdivision of its compact
parameter polyhedron, a compatible finite collection of its
jointly PL simplices. Their adjoints glue to just the families used
in (F.4.2)--(F.4.3). The same observation applies to relative homotopies.
Hence (F.4.3) proves the required based weak equivalence to the
realization homotopy fiber. We have proved, in both categories,
\[
 H_C\longrightarrow P_C\xrightarrow{e_C}A_C                 \tag{F.4.4}
\]
as a homotopy fiber sequence. It makes no assertion of surjectivity
on the components of $A_C$.

For clarity, the comparison of the three vertical homotopy fibers
can be written with actual coordinates. Use
\[
 F_G=\{(g,\omega):g\in G_{\PL},\ \omega_0=i(g),\ \omega_1=\id\}.
\]
Then $F_P\to F_A$ sends $(p,\omega)$ to $(e(p),e\omega)$,
and $F_H\to F_P$ is induced by inclusion. A point in the iterated
homotopy fiber of $F_P\to F_A$ is given by
\[
 p,\quad \omega(t)\in P_{\TOP},\quad a(s)\in A_{\PL},
 \quad v(s,t)\in A_{\TOP},                                   \tag{F.4.5}
\]
with
\begin{gather*}
 \omega(0)=i(p),\quad\omega(1)=\id,
 \quad a(0)=e(p),\quad a(1)=\id,\\
 v(s,0)=i(a(s)),\quad v(s,1)=\id,
 \quad v(0,t)=e(\omega(t)),\quad v(1,t)=\id.
\end{gather*}
Reading the same square with its two parameter directions interchanged
identifies (F.4.5) with the homotopy fiber of
\[
 \hofib(P_{\PL}\to A_{\PL})
 \longrightarrow\hofib(P_{\TOP}\to A_{\TOP}).                 \tag{F.4.6}
\]
Using (F.4.2)--(F.4.4) in (F.4.6) identifies it with $F_H$. This supplies
the homotopy-limit comparison and the actual boundary conditions
on its square, so proves $F_H\to F_P\to F_A$.

For the finite complex $B$,
\[
 \pi_j\Map(B,K(\F,1))=H^{1-j}(B),\qquad j\geq0,              \tag{F.4.7}
\]
where negative-degree cohomology is zero and $j=0$ denotes the
component group. Equations (F.3.5), (F.4.7), and the long exact sequence
prove all the displayed homotopy-group assertions in Theorem~\ref{thm:casson-four-endpoint-obstruction}.
At components the action can be made explicit in a group fibration
replacement. Lift a based loop $\ell$ in $F_A$ to a path in $F_P$
starting at the identity. Its terminal point is in the fiber, and
its component is $\partial[\ell]\in\pi_0F_H$. The action on
$[h]\in\pi_0F_H$ is left multiplication
$[h]\mapsto\partial[\ell][h]$. Changing the lift changes the
terminal point within its component. A path in $F_P$ between two
fiber points projects to such a loop, and translation of that path
by the inverse of its starting point proves that the two fiber
components differ by this action. Conversely a lifted loop supplies
that path. A point of $F_P$ mapping into the identity component of
$F_A$ acquires a path to the basepoint in $F_A$, hence defines a
point of (F.4.5), and therefore lies in the component image of $F_H$.
These two arguments give the precise pointed-set exactness assertions.

\par\smallskip\noindent\emph{F.5. The relative class with its prescribed boundary marking.}

Let $\mathcal Q\subseteq P_{\TOP}$ be the subgroup of actual maps
whose upper value is PL. For $F\in\mathcal Q$, first apply $C_1$
from (F.2.2), so that the lower collar is the identity and the upper
collar is $f\times\id_I$, where $f=e(F)$ is the specified PL map.
Extend this map to $M$ by the identity below zero and by
$f\times\id_{\mathbb R}$ above one. Its transported PL structure
agrees with the product structure near $D$. All comparisons on
these collars are induced by those precise PL boundary maps.

Use the pullback convention for the transported tangent reduction:
the topological tangent-microbundle comparison of $F$ identifies the
pullback reduction $F^*\widetilde\tau_0$ with a reduction of
$\tau_W$. The difference map obtained by the nullhomotopy
concatenation in paragraph F.3 is constant on the marked collars and
defines
\[
 d(F)\in[W,\partial W;K(\F,3),*]=H^3(W,\partial W).           \tag{F.5.1}
\]
Let $u\in H^1(I,\partial I)$ be its nonzero class. The interval
suspension is the explicit isomorphism
\[
 \sigma:H^2(B)\xrightarrow{\cong}H^3(W,\partial W),
 \qquad b\longmapsto p_B^*b\smile p_I^*u.                    \tag{F.5.2}
\]
Set $\kappa(F)=\sigma^{-1}d(F)$. Changing the positive collar
width gives a relative homotopy through the displayed collar
compressions, and so gives the same class. The pullback and
pushforward conventions produce the same class here: their
relation is pullback by $F^{-1}$ and additive inversion, and
the former is the identity by the calculation below while the
latter is the identity over $\F$.

For $F\in\mathcal Q$, its upper value $f$ is homotopic to the
identity via
\[
 (x,t)\longmapsto p_B(F(x,t)).                                \tag{F.5.3}
\]
This is a homotopy of maps of $B$, with the bottom inclusion fixing
each component. In the cohomology exact sequence of $(W,\partial W)$,
the maps $H^r(W)\to H^r(\partial W)$ are the diagonal inclusions.
Consequently the connecting map
\[
 \delta:H^2(B)\oplus H^2(B)\longrightarrow H^3(W,\partial W)
\]
is surjective, and its kernel is the diagonal. On $H^2(\partial W)$,
$F^*$ is $(\id,f^*)=(\id,\id)$ by (F.5.3). Naturality of $\delta$
therefore proves the exact identity
\[
 F^*|_{H^3(W,\partial W)}=\id.                               \tag{F.5.4}
\]
This proves the component action used here without an orientability
assumption.

Additivity of differences between lifts, with the pullback convention,
gives
\[
 d(FG)=G^*d(F)+d(G).                                         \tag{F.5.5}
\]
One can see (F.5.5) directly by inserting the middle lift
$G^*\widetilde\tau_0$ in the difference between
$G^*F^*\widetilde\tau_0$ and $\widetilde\tau_0$; the two
concatenated paths cancel the common middle path. Their boundary
comparisons compose to the prescribed PL boundary map of $FG$.
Combining (F.5.4)--(F.5.5) proves
\[
 \kappa(FG)=\kappa(F)+\kappa(G),\qquad F,G\in\mathcal Q.      \tag{F.5.6}
\]
Thus $\kappa:\mathcal Q\to H^2(B)$ is a homomorphism on actual
maps (constant on isotopies with the prescribed boundary marking).

\par\smallskip\noindent\emph{Zero-class criterion.}
The kernel of $\kappa:\mathcal Q\to H^2(B)$ consists exactly of
the maps that are TOP-isotopic, keeping both boundary values fixed,
to a PL map with those boundary values.

\par\noindent\emph{Verification.}
Apply (F.2.2) first, which itself fixes both boundary values.
The equivalence (F.3.4) says that $d(F)=0$ precisely when the
transported relative sliced structure $F^*\rho$ belongs to the
component of $\rho$ in $\mathcal S(M,D;\rho)$. A path from $\rho$
to $F^*\rho$ lifts under (F.3.1), starting at the identity, to a
path $u_s\in H_{\TOP}^g$ with
$(u_1)_*\rho=F^*\rho$. The map $u_1$ is PL from
$(M,\rho)$ to $(M,F^*\rho)$, and $F$ is PL from
$(M,F^*\rho)$ to $(M,\rho)$. Hence $Fu_1$ is PL.
The path $Fu_s$ is the required TOP isotopy and has exactly the
same prescribed maps on the marked collars.

Conversely a TOP isotopy fixing those boundary values can be
compressed by (F.2.2) with uniform collars. Pulling back the product
structure along this family gives a path in the relative sliced
structure complex from $F^*\rho$ to the product structure associated
to the PL endpoint. The difference class is therefore zero.
\par

\par\smallskip\noindent\emph{F.6. Traces, normalization choices, and exactness on components.}

For an ordinary path $\gamma:I\to A_{\TOP}$, its trace has the
explicit form
\[
 T_\gamma(x,t)=(\gamma_t(x),t),\qquad
 T_\gamma^{-1}(x,t)=(\gamma_t^{-1}(x),t).                     \tag{F.6.1}
\]
For paths starting at the identity and ending at PL maps these
traces belong to $\mathcal Q$. Products and inverses obey
\[
 T_\gamma T_\eta=T_{t\mapsto\gamma_t\eta_t},\qquad
 (T_\gamma)^{-1}=T_{t\mapsto\gamma_t^{-1}}.                  \tag{F.6.2}
\]
Their endpoint paths again have PL endpoints. Equations (F.5.6) and
(F.6.2) prove directly that $J_B$ is a subgroup of $H^2(B)$.

Write $e_*:\pi_0P_{\TOP}\to\pi_0A_{\TOP}$ for the group
homomorphism induced by (F.4.1). The subgroup in the theorem is
exactly
\[
 I_B=e_*^{-1}\bigl(\im(\pi_0A_{\PL}\to\pi_0A_{\TOP})\bigr).
                                                                    \tag{F.6.3}
\]
For a representative $F$ with top $f$ and a chosen isotopy
$\alpha_s$ from $f$ to a PL map $h$, put
\[
 \beta_t=\alpha_t f^{-1},\qquad N_\alpha(F)=T_\beta F.        \tag{F.6.4}
\]
This normalized map has upper value $h$ and lower value the
identity. It belongs to the same component of $P_{\TOP}$ as $F$:
the path of traces using $t\mapsto\beta_{st}$ joins the identity
to $T_\beta$. Only continuity is needed in this TOP isotopy.

For two normalization choices ending at $h$ and $h'$, the exact
comparison of normalized representatives is
\[
 N_{\alpha'}(F)N_\alpha(F)^{-1}
   =T_{t\mapsto\beta'_t\beta_t^{-1}},                        \tag{F.6.5}
\]
whose upper value is $h'h^{-1}$, a PL map. It follows from (F.5.6)
that their $\kappa$ classes differ by an element of $J_B$.

We check dependence on the concordance component separately and
explicitly. Let $F_s$ be any TOP path in $P_{\TOP}$ from
$F_0\in\mathcal Q$ to $F_1\in\mathcal Q$, and write $f_s=e(F_s)$.
Set
\[
 K_s=F_sF_0^{-1},\qquad a_s=f_sf_0^{-1},\qquad
 U_s=T_{t\mapsto a_{st}},\qquad C_s=U_s^{-1}K_s.              \tag{F.6.6}
\]
Every $C_s$ lies in $H_{\TOP}$ because its upper value is
$a_s^{-1}a_s=\id$; $C_0=\id$, and
\[
 F_1F_0^{-1}=T_a C_1.                                       \tag{F.6.7}
\]
Here $a_0=\id$ and $a_1=f_1f_0^{-1}$ is PL. The isotopy $C_s$
fixes both boundaries, so the zero-class criterion, or its converse proof,
gives $\kappa(C_1)=0$. Equation (F.6.7) and (F.5.6) now give
\[
 \kappa(F_1)-\kappa(F_0)=\kappa(T_a)\in J_B.                 \tag{F.6.8}
\]
Applied to normalized representatives, which remain in their
original $P_{\TOP}$ components, this proves all representative
independence. Define
\[
 \lambda_B([F])=\kappa(N_\alpha(F))+J_B.                     \tag{F.6.9}
\]
For two component classes choose their representatives in
$\mathcal Q$. Their product again belongs to $\mathcal Q$, and
(F.5.6) proves that (F.6.9) is a group homomorphism.

A PL representative has zero difference class, so the PL image
is contained in $\ker\lambda_B$. For the reverse inclusion, choose
$F\in\mathcal Q$ representing a kernel class. There is a path
$\gamma$ from the identity to a PL map with
$\kappa(T_\gamma)=\kappa(F)$. Then
\[
 F'=T_\gamma^{-1}F\in\mathcal Q,\qquad\kappa(F')=0.          \tag{F.6.10}
\]
The trace is TOP-isotopic to the identity in $P_{\TOP}$ by
$T_{t\mapsto\gamma_{st}}$. Thus $F'$ represents $[F]$.
the zero-class criterion supplies a PL representative of $F'$ and hence
of $[F]$. This proves the asserted kernel equality, including
normality of the PL image in $I_B$. The first isomorphism theorem
identifies the quotient with the actual subgroup
$\im\lambda_B\subseteq H^2(B)/J_B$. Since $B$ is a finite
complex, the cardinality bound follows. The case $H^2(B)=0$ and
the empty case follow directly from these formulas.

\end{proof}
\endgroup

\begin{corollary}\label{cor:casson-four-trace-fibre}
For a closed PL four-manifold $B$ there is a based map
\[
 \beta_B:F_A\longrightarrow\operatorname{Map}(B,K(\mathbb{F}_2,2)),
 \qquad F_P\simeq_w\operatorname{hofib}_0(\beta_B).
\]
On components $\beta_B$ sends a pair $(a,\gamma)$, with $a$ a PL homeomorphism and $\gamma$ a TOP path from the identity to $a$, to $\kappa(T_\gamma)$. Thus the image of $\pi_0F_P\to\pi_0F_A$ is precisely its zero locus.
\end{corollary}
\sourcecredit{\citet[Essay V, Theorem 5.5(I)]{KirbySiebenmann1977}; \citet[pp.~4--5,~13--14]{C3KalliongisMcCullough2000}.}

\begin{proof}
Use the literal sliced PL structures $S$ in the relative orbit model of the preceding proof, including all components. Equalities and stabilizers below concern these atlases before the equivalence to tangent lifts. Its based identification is $S\simeq\operatorname{Map}(B,K(\mathbb{F}_2,2))$ by interval suspension. Fix a nondecreasing PL depth function $v:I\to I$ equal to $0$ near the bottom and $1$ near the top. For a path $\gamma$ form the lift $D_s(x,t)=(\gamma_{s v(t)}(x),t)$ of $\gamma_s$ to $P_{\rm TOP}$. Define $\beta_B(a,\gamma)=(D_1)_*\alpha$ relative to the two collars. It agrees with $\alpha$ on them since the upper value $a$ is PL. This construction over an entire simplex uses the joint upper PL value and the given total TOP path, so defines a based map of homotopy types. Changing $v$ by interpolation has no effect. The indicated component is the trace difference.

In the path model of $F_P$ over $(a,\gamma)$ take a path $p_s$ with $p_0=\mathrm{id}$, $p_1$ PL and top path $\gamma_s$, using common product collars as in Theorem~\ref{thm:casson-four-endpoint-obstruction}. Every such path has a unique expression $p_s=k_sD_s$ with $k_s\in H_{\rm TOP}$ and $k_0=\mathrm{id}$. Its endpoint is PL precisely when $(k_1^{-1})_*\alpha=(D_1)_*\alpha$. Thus $(k_s^{-1})_*\alpha$ is a path in $S$ from the standard reduction to $\beta_B(a,\gamma)$. Conversely any such path lies in the standard relative orbit and lifts through its orbit fibration starting at the identity. Two lifts with the same initial value differ by a path in $H_{\rm PL}$ starting at the identity, with free endpoint. This space contracts by shortening the path. In families the based-path map of the orbit fibration to based paths in its orbit is a fibration by relative homotopy lifting, with these contractible fibers. Pulling it back over all $(a,\gamma)$ identifies $F_P$ weakly with the claimed homotopy fiber, including points for which no paths exist. The zero-locus assertion follows.
\end{proof}

\subsection{Realization on a simply connected local four-manifold}

Orson--Powell--Randal-Williams specify the quadratic assembly
summand in Definition~5.8 and prove its geometric role in
Section~5.3 \cite[pp.~16--22]{C3OPR2026}.  We retain that exact
map in the following construction.  In their spectrum convention
the superscript \(s\) denotes symmetric theory, while \(q\)
denotes quadratic theory.  Their Theorem~2.3(D) displays a
superscript \(s\), but the proof uses the quadratic map of
Definition~5.8.  The simple decoration of the geometric surgery
obstruction is additional data.  The construction below uses
that simple quadratic obstruction throughout.

\begin{lemma}\label{lem:casson-simply-connected-realization}
Let \(W\) be a compact connected simply connected PL
four-manifold, with its collared boundary allowed to be empty.
Every class in \(H^2(W,\partial W;\mathbb F_2)\) is the
desuspended relative PL difference of an actual homeomorphism
\[
 F:W\times I\longrightarrow W\times I
\]
equal to the identity on a collar of its entire boundary.
\end{lemma}
\sourcecredit{\citet[pp.~16--22]{C3OPR2026}; \citet[Definition~18.2 and its relative paragraph,
Proposition~18.3, Theorem~18.5, pp.~197--201]{C3Ranicki1992}; \citet[Theorem~11.3A and the relative surgery conventions;
the high-dimensional \(s\)-cobordism statement on p.~101]{C3FreedmanQuinn1990}.}

\begin{proof}
Choose an orientation, put \(N=W\times I\) and
\(Y=N\times I\), and retain all product collars and all their
intersections.  For a desired class \(\alpha\), write
\(a=\operatorname{PD}_W(\alpha)\in H_2(W;\mathbb F_2)\).
Since \(H_1(W;\mathbb Z_{(2)})=0\), the coefficient sequence
gives a lift \(b\in H_2(W;\mathbb Z_{(2)})\) of \(a\).
Choose the relative class \(v\in H^4(Y,\partial Y;\mathbb Z_{(2)})\)
dual to \(b\).  The quotient
\[
 Y/\partial Y=(W/\partial W)\wedge S^2
\]
uses \(W_+\) in place of \(W/\partial W\) for empty boundary.
It is a finite double suspension.

We first construct an integral normal invariant with obstruction
zero and triangulation class \(\rho_2v\).  Let
\(\mathbb L^q_1\to\mathbb L^q_0\) be the positive connective
cover of the zero-connective quadratic spectrum.  Relative normal
invariants are
\[
 \mathcal N(Y)=[Y/\partial Y,G/\mathrm{TOP}]
       \cong H_6(Y;\mathbb L^q_1),
\]
with the second isomorphism given by Ranicki--Sullivan duality.
The actual obstruction is the composite of this duality, the
connective-cover map, the classifying map
\(t:W\to B\pi_1W\), and quadratic assembly
\cite[Definition~18.2 and its relative paragraph,
Proposition~18.3, Theorem~18.5, pp.~197--201]{C3Ranicki1992}.
The simple relative surgery sequence is additive on this double
suspension: its co-H-space sum agrees with the sum of relative
normal invariants, and the obstruction is the group homomorphism
in that sequence.

The two-local characteristic splitting supplies a localized normal
invariant \(\xi\) with coordinates
\[
 (k_2(\xi),l_4^q(\xi),k_6(\xi))=(0,v,0).
\]
The triangulation formula is
\[
 u(\xi)=\rho_2l_4^q(\xi)+k_2(\xi)^2=\rho_2v
\]
\cite[Lemma~5.3, pp.~17--18]{C3OPR2026}.
The duality calculation must use its specified module map.
Writing \(l^s,r\) for the symmetric orientation classes, its
characteristic identities are
\[
 m^*l^q=l^s\wedge l^q+\delta^*(r\wedge k),
 \qquad m^*k=l^s\wedge k.
\]
The orientation has degree-zero class \(1\).  On the chosen
coordinates every term involving \(k\) is zero, and a term with
positive orientation degree and \(l_4^q\) cannot contribute to
the degree-four coordinate.  The homological coordinates of the
duality image are therefore exactly
\[
 \mathrm{TW}(D\xi)=(0,b,0)
 \in H_0(W;\mathbb F_2)\oplus H_2(W;\mathbb Z_{(2)})
                      \oplus H_4(W;\mathbb F_2).
\]
The connective-cover map adds a zero degree-six coordinate.
Consequently the obstruction is precisely
\[
 I_2(t_*b),\qquad
 I_2=A_\pi\circ\mathrm{TW}^{-1}\circ\iota_2:
 H_2(B\pi;\mathbb Z_{(2)})
       \longrightarrow L_6^q(\mathbb Z[\pi])_{(2)},
\]
with the geometric simple decoration understood.  The module
calculation and this identification are the ones in
\cite[Lemmas~5.5--5.7 and Definition~5.8,
pp.~19--22]{C3OPR2026}.  Here \(\pi=1\), so its displayed
domain is zero.  Thus the localized obstruction is zero.

Because the domain of the normal invariant is a finite complex,
write \(\xi=x/m\) for an integral normal invariant \(x\) and
an odd integer \(m\).  Its integral obstruction is killed by
some odd integer \(r\).  Additivity makes \(x'=rx\) have
integral obstruction zero.  Its localized coordinates are
\((0,rmv,0)\).  Since \(rm\) is odd, the triangulation formula
retains \(u(x')=\rho_2v\).  This clears both denominators and
odd obstruction torsion without changing the prescribed mod-two
class.

Relative simple surgery, with the full boundary identification
unchanged, represents \(x'\) by a simple homotopy equivalence
\[
 p:(M,\partial M)\longrightarrow(Y,\partial Y).
\]
Both labeled copies of \(N\) include by simple homotopy
equivalences into \(M\): their composites with \(p\) are the
product inclusions, and the Whitehead torsion composition formula
gives zero torsion.  Hence \(M\) is a six-dimensional
\(s\)-cobordism between these copies, relative to the entire
vertical boundary.  The relative TOP product theorem gives
\[
 \psi:N\times I\longrightarrow M
\]
fixed on the lower face and the vertical collars
\cite[Theorem~11.3A and the relative surgery conventions;
the high-dimensional \(s\)-cobordism statement on p.~101]
{C3FreedmanQuinn1990}.
The other-face restriction of \(p\psi\) is the required
homeomorphism \(F:N\to N\), fixed on a collar of \(\partial N\).

It remains to check its class with the actual marking.  The
source normal reduction of \(p\) differs from the target product
reduction by \(x'\).  Applying \(u\) gives the relative
Kirby--Siebenmann class of its prescribed boundary structure.
Under \(\psi\), that structure is the product at the lower and
vertical faces, and the product structure transported by \(F\)
at the last face.  The clutching definition of the lifting
obstruction identifies its class with the interval suspension of
\(\kappa(F)\).  Tangent and normal obstructions agree, since
their sum is stably trivial and the obstruction is additive.

The cohomology identifications through \(p\) and \(\psi^{-1}\)
agree: \(p\psi\) fixes the initial \(N\), whose inclusion is a
homotopy equivalence.  It therefore acts identically on
\(H_2(Y;\mathbb F_2)\), and relative duality gives the same
conclusion on \(H^4(Y,\partial Y;\mathbb F_2)\).  Product
duality identifies the two interval suspensions of \(\alpha\)
with \(a\).  Since \(u(x')=\rho_2v\), these comparisons give
\(\kappa(F)=\alpha\), with the asserted full boundary marking.
\end{proof}

For an ordinary based loop $\gamma$ in $A_{\mathrm{TOP}}(B)$,
write $\eta_B[\gamma]=\kappa(T_\gamma)$.  A based homotopy of
loops gives a relative isotopy of their traces; pointwise
multiplication gives $T_{\gamma\zeta}=T_\gamma T_\zeta$.
The additive difference formula therefore makes
$\eta_B:\pi_1A_{\mathrm{TOP}}(B)\to H^2(B;\mathbb F_2)$
a homomorphism, and its image lies in $J_B$.

\begin{corollary}\label{cor:casson-supported-four}
Suppose $j:W\hookrightarrow B$ is a compact connected simply connected codimension-zero PL submanifold of a closed connected oriented four-manifold, with collared boundary. Allow $W=B$ when the boundary is empty. Every class in
\[
 \operatorname{im}j_!
 =\operatorname{PD}_B^{-1}j_*H_2(W;\mathbb{F}_2)
 \subseteq\operatorname{im}\eta_B\subseteq J_B,
 \qquad
 j_!:H^2(W,\partial W;\mathbb F_2)\to H^2(B;\mathbb F_2),
\]
is realized by the trace of an ordinary based loop supported in
$\operatorname{int}W$ and fixed on one common collar of
$\partial W$ for the whole loop.  When $j_*$ is onto,
$\operatorname{im}\eta_B=J_B=H^2(B;\mathbb F_2)$ and every
concordance whose upper end is TOP-isotopic to a PL map has a PL representative.
In this case nonzero $H^2(B;\mathbb F_2)$ makes the automorphism
comparison on $\pi_1$ fail to be onto.
These conclusions apply to $B=C\#D$ for closed connected oriented
PL four-manifolds with $C$ simply connected and
$H_2(D;\mathbb F_2)=0$, including $C\#k(S^1\times S^3)$.
\end{corollary}
\sourcecredit{\citet[Theorem~1.5, with the bottom-and-side convention on p.~1]{C3GGHKP2026}.}

\begin{proof}
Apply
Lemma~\ref{lem:casson-simply-connected-realization} to a smaller
copy \(W_0\subset\operatorname{int}W\) obtained by pushing a
collar inward.  When the boundary is empty take \(W_0=W\).
The inclusion \(W_0\hookrightarrow W\) is a homotopy equivalence.
Choose the preimage in \(H_2(W_0;\mathbb F_2)\) of the prescribed
homology class of \(W\), and take its Poincar\'e--Lefschetz dual
in \(H^2(W_0,\partial W_0;\mathbb F_2)\).  The lemma gives an actual map
\(F_0:W_0\times I\to W_0\times I\), fixed on a collar of its
entire boundary, with the prescribed relative difference.
Gabai--Gay--Hartman--Krushkal--Powell
\cite[Theorem~1.5, with the bottom-and-side convention on p.~1]
{C3GGHKP2026} give an isotopy \(H_s\) from the identity to \(F_0\),
fixing the bottom and spatial side.  Thus \(H_0=1\),
\(H_1=F_0\); put \(a_s=e(H_s)\).  Then \(a_s\) is an ordinary based loop
of homeomorphisms of \(W_0\), fixed on \(\partial W_0\).
Choose a nondecreasing PL function \(\rho:I\to I\) constant
at \(0\) and \(1\) on collars of the two ends, and put
\[
 C_s(x,t)=(a_{s\rho(t)}(x),t),\qquad
 K_s=C_s^{-1}H_s.
\]
The inverse of \(C_s\) uses \(a_{s\rho(t)}^{-1}\) in the
same slice.  Each \(K_s\) fixes both ends and the whole spatial
side, starts at the identity, and ends at
\(T_a^{-1}F_0\), with the trace reparameterized by \(\rho\).
Relative isotopy invariance and the additive difference formula
give
\(0=\kappa(T_a^{-1}F_0)=\kappa(T_a)+\kappa(F_0)\).
Thus this ordinary loop has exactly the prescribed trace class.
Extend this entire loop by the identity from $W_0$ to $W$ and then to $B$. The collar omitted when choosing $W_0$ is one fixed collar of the original $\partial W$ for the entire family, irrespective of the individual collars of its intermediate maps. The common product collar identifies the global relative difference with the extension by zero of the local class. Capping with the mod-two fundamental chain identifies this extension by zero with $j_*$ under duality. The kernel formula gives the assertion when $j_*$ is onto.
On the actual inclusion
$\pi_1A_{\mathrm{PL}}(B)\to\pi_1A_{\mathrm{TOP}}(B)$,
the composite with $\eta_B$ is zero, because the total trace of
a joint PL loop is PL.  Surjectivity of $\eta_B$ onto a nonzero
cohomology group consequently rules out surjectivity of that
inclusion on $\pi_1$.
For $C\#D$, take $W=C\setminus\operatorname{int}D^4$.
Mayer--Vietoris along the separating three-sphere identifies
$H_2(B)$ with $H_2(C)\oplus H_2(D)=H_2(C)$, and the inclusion
from this $W$ is onto.  For the case $B=C$ take $W=C$ itself.
The special examples follow from $H_2(S^1\times S^3)=0$ and
the same connected-sum calculation.
\end{proof}

\subsection{Aspherical cases with the assembly maps computed}

Bartels--L\"uck's assembly theorem supplies both the decoration
comparison and the precise periodic simple assembly used here
\cite[Theorem~B and Proposition~0.3(i), with its proof,
pp.~632--635]{C3BartelsLuck2012}.  Ranicki's relative
normal-invariant sequence identifies that assembly with the
geometric obstruction \cite[Definition~18.2, the relative
paragraph on p.~198, Proposition~18.3 and Theorem~18.5,
pp.~197--201]{C3Ranicki1992}.  We give the family-to-normal-map
comparison and the passage to the required connective degrees.

\begin{theorem}\label{thm:casson-aspherical-verified}
Let \(B\) be a closed connected oriented aspherical real PL
four-manifold.  Suppose its fundamental group is word-hyperbolic
or admits a proper, cocompact, isometric action on a finite-dimensional
CAT(0) space.  For
\[
 H_C=\operatorname{Aut}_C(B\times I\ \mathrm{rel}\ B\times\partial I),
 \qquad C\in\{\mathrm{PL},\mathrm{TOP}\},
\]
use jointly PL simplices and the ordinary TOP singular complex.
The component kernel is naturally, as a group,
\[
 \ker\bigl(\pi_0H_{\mathrm{PL}}\longrightarrow
                    \pi_0H_{\mathrm{TOP}}\bigr)
                  \cong H^1(B;\mathbb F_2).
\]
There is an exact sequence
\[
 0\longrightarrow H^0(B;\mathbb F_2)
 \longrightarrow\pi_1H_{\mathrm{PL}}
 \longrightarrow\pi_1H_{\mathrm{TOP}}
 \longrightarrow0,
\]
and the comparison is an isomorphism on every \(\pi_j\), \(j\ge2\).
For the members of this class whose fundamental group has trivial
center, the component comparison is also onto, and the trace of
every ordinary based automorphism loop of \(B\) has zero relative
PL difference.  The exact sequences are not asserted to split.
\end{theorem}
\sourcecredit{\citet[Theorem~B and Proposition~0.3(i), with its proof,
pp.~632--635]{C3BartelsLuck2012}; \citet[Definition~18.2, the relative
paragraph on p.~198, Proposition~18.3 and Theorem~18.5,
pp.~197--201]{C3Ranicki1992}; \citet[Theorem~2.25 and Corollary~2.26,
pp.~24--26]{CMRourkeSanderson1972}.}

\begin{proof}
All homotopy groups are based at the identity.  Set
\(\pi=\pi_1B\) and \(N=B\times I\).

\par\smallskip\noindent\emph{The actual assembly groups.}
The group \(\pi\) is torsion-free.  The finite-dimensional
contractible universal cover of a finite triangulation of \(B\)
gives a finite-length free \(\mathbb Z\pi\)-resolution of
\(\mathbb Z\).  Restricting to a cyclic subgroup of prime order
would give a finite-length free resolution over its group ring,
contradicting the nonzero integral cohomology of that cyclic group
in arbitrarily high even degrees.  Every nontrivial finite-order
element has a power of prime order.

The class in Bartels--L\"uck's theorem includes both kinds of
groups in the statement.  Its coefficient K-theory conclusion
and Proposition~0.3(i) give
\[
 \operatorname{Wh}(\pi)=0,
 \qquad
 H_j(B\pi;\mathbb L^s_{\mathbb Z})
   \xrightarrow{\ \cong\ }L_j^s(\mathbb Z\pi)
 \quad(j\in\mathbb Z).
\]
Here \(\mathbb L^s_{\mathbb Z}\) denotes the periodic quadratic
surgery spectrum with simple decoration.  In the preceding
coordinate convention, the letter \(s\) labels symmetric theory;
the comparison from the quadratic theory to that theory is the
symmetrization \(1+T\).  The displayed assembly keeps the
quadratic source and target before that comparison.  More explicitly,
the cited proposition's proof gives vanishing of the reduced
projective class group and negative K-groups as well as the
Whitehead group, and uses these to pass from the ultimate
decoration and virtually cyclic assembly to the displayed
simple \(B\pi\)-assembly.  These are the actual maps used here.

Let \(D\) be the cofiber of the positive connective cover
\(\mathbb L\langle1\rangle\to\mathbb L^s_{\mathbb Z}\).
Its positive homotopy groups vanish.  The finite cell filtration
of the four-complex \(B\) has relative terms \(\Sigma^pD\)
with \(p\le4\), so induction on the cells gives
\(H_j(B;D)=0\) for \(j>4\).  The cofiber exact sequence
therefore makes the connective comparison an isomorphism in
degrees \(6,7,8\).  As \(B\simeq B\pi\), the three geometric
assembly maps
\begin{equation}\label{eq:casson-verified-assembly}
 A_j:H_j(B;\mathbb L\langle1\rangle)
       \xrightarrow{\ \cong\ }L_j^s(\mathbb Z\pi),
 \qquad j=6,7,8,
\end{equation}
are thus isomorphisms.  This derives their values from the
specified human theorem; no assembly hypothesis remains in these
cases.

\par\smallskip\noindent\emph{Relative mapping cylinders.}
For \(r=1,2,3\), put \(V=B\times I^r\).  Consider a
homeomorphism \(F:V\to V\) fixed on \(\partial V\), and a
homotopy of maps from the identity to \(F\) relative to that
boundary.  A common fixed collar can be imposed on both the map
and this homotopy.  In a PL collar of depth \(c\), the embedding
\[
 t\longmapsto\min\{t+s,(t+c)/2\},\qquad 0\le s\le c/2,
\]
has inverse \(t\mapsto\max\{t-s,2t-c\}\) on its image and
matches the identity at the inner edge of the collar.  Conjugate
on the embedded copy and extend by the identity on the omitted
strip.  These formulas agree on their common boundary, also
for the homotopy of maps, and give the required collar compression
including at \(s=0\).  Use an end-constant reparametrization for
the homotopy variable.  All product corners lie in this one
collar of the whole boundary
\cite[Theorem~2.25 and Corollary~2.26,
pp.~24--26]{CMRourkeSanderson1972}.

Write the resulting homotopy as \(k_0=1\), \(k_1=F\).
The labeled mapping cylinder and target are
\[
 M_F=(V\times I)\cup_FV,
 \qquad W=V\times I,
 \qquad U([x,u])=(k_u(x),u).
\]
On the upper face the label is \(y=F(x)\), so \(U\) is the
identity in that label.  It is the identity on the lower and
side faces and is product near every boundary intersection.
Both spaces retract to their lower copy of \(V\), on which
\(U\) is the identity.  Thus \(U\) is a homotopy equivalence
of the full boundary pairs, and it is simple since
\(\operatorname{Wh}(\pi)=0\).

Its stable normal reduction with the specified boundary comparison
gives the relative normal invariant
\[
 \nu(U)\in[W,\partial W;G/\mathrm{TOP},*]
          \cong H_{5+r}(B;\mathbb L\langle1\rangle),
 \qquad\theta\nu(U)=0.
\]
Its obstruction is zero because the map is already a simple
homotopy equivalence.  Ranicki's relative identification makes
\(\theta\) the map \(A_{5+r}\) in
\eqref{eq:casson-verified-assembly}, so \(\nu(U)=0\).
Forgetting the spherical-fibration comparison gives a relative
homotopy from the source TOP normal reduction to the pullback of
the target product reduction.  The latter has its specified PL
lift.  Pulling that lift along the homotopy gives a PL normal
reduction on the source with all prescribed boundary reductions.
Its relative Kirby--Siebenmann obstruction is zero.  Tangent and
normal obstructions agree because their sum is stably trivial
and the obstruction is additive.  By the mapping-cylinder
definition this is the interval suspension of
\(\Delta(F)\in H^3(V,\partial V)\).  That suspension is an
isomorphism, and consequently \(\Delta(F)=0\).
For \(r=1\), the notation of the endpoint theorem is recovered by
\(\Delta(F)=\sigma_t\kappa(F)\).
Every geometric surgery problem in this argument has dimension
\(5+r\ge6\).

\par\smallskip\noindent\emph{The relative homotopies in the higher parameters.}
For \(r\ge2\), the boundary \(B\times\partial I^r\) is
connected and its fundamental group maps onto \(\pi_1V\).
A boundary-fixed map induces the identity on \(\pi_1V\).
The full preimage of the boundary in the universal cover is
connected, so the lift fixing one boundary point fixes its
entire preimage.  The cover of \(V\) is contractible.
Choose one cell in each deck orbit; a relative cellular extension
gives a deck-equivariant homotopy from that lift to the identity,
since every extension obstruction in the contractible target is
zero.  It descends to a homotopy relative to the full boundary,
and relative to a fixed collar when such a collar is specified.
Thus the preceding normal-invariant calculation applies for
\(r=2,3\).

\par\smallskip\noindent\emph{Identification of the family orbit map.}
The relative sliced structure space on the exterior-collared
five-manifold in Theorem~\ref{thm:casson-four-endpoint-obstruction}
is
\[
 \mathcal S_N\simeq
 \operatorname{Map}_*(N/\partial N,K(\mathbb F_2,3)),
 \qquad\pi_q\mathcal S_N=H^{2-q}(B;\mathbb F_2).
\]
Its orbit quotient contains the entire standard component.
Represent a based \(q\)-sphere of TOP automorphisms, \(q=1,2\),
by a cube family \(h_p\), \(p\in I^q\).  Collar compression
fixes one common spatial collar.  Precomposing each parameter
coordinate by a PL function constant near its endpoints makes
the family the identity on a parameter-boundary collar.
Its total trace
\[
 \mathcal T_h:N\times I^q\longrightarrow N\times I^q,
 \qquad(x,p)\longmapsto(h_p(x),p)
\]
is a homeomorphism fixed near the whole boundary; its inverse
uses \(h_p^{-1}\) in the same slice.

The orbit value of the family is the relative PL difference of
this trace.  The identification can be checked at the tangent
germ itself.  At a base point \((x,p)\) mapped to
\((h_p(x),p)\), send the nearby second point \((y,p')\) to
\begin{equation}\label{eq:casson-parameter-tangent-interpolation}
 \bigl(h_{p+t(p'-p)}(y),p'\bigr),\qquad 0\le t\le1.
\end{equation}
Extend the family constantly outside the parameter cube using
its identity collar.  For each fixed base point and \(t\),
this is a homeomorphism germ with inverse given by the inverse
of the indicated slice.  It preserves the zero section and
every prescribed boundary germ.  At \(t=0\) it is the vertical
tangent map with trivial parameter directions, and at \(t=1\)
it is the full tangent map of \(\mathcal T_h\).  Their relative
obstructions therefore agree.  This proves the actual
family-to-trace comparison, including its parameter projection.

For that trace \(r=q+1\).  The relative homotopy and normal
calculation give zero orbit maps
\[
 \pi_1H_{\mathrm{TOP}}\longrightarrow H^1(B;\mathbb F_2),
 \qquad
 \pi_2H_{\mathrm{TOP}}\longrightarrow H^0(B;\mathbb F_2).
\]
The exact sequence for
\(F_H\simeq\operatorname{Map}(B,K(\mathbb F_2,1))\) is
\begin{align*}
0&\longrightarrow\pi_2H_{\mathrm{PL}}
 \longrightarrow\pi_2H_{\mathrm{TOP}}
 \longrightarrow H^0(B;\mathbb F_2)
 \longrightarrow\pi_1H_{\mathrm{PL}}\\
 &\longrightarrow\pi_1H_{\mathrm{TOP}}
 \longrightarrow H^1(B;\mathbb F_2)
 \longrightarrow\pi_0H_{\mathrm{PL}}
 \longrightarrow\pi_0H_{\mathrm{TOP}}.
\end{align*}
The two zero arrows give the claimed kernels and the degree-two
isomorphism.  The fiber has no homotopy groups above degree one,
so all higher comparisons are isomorphisms.

These kernel identifications respect the group laws.  A path-model
fiber point is a PL map with a TOP path from the identity to it;
pointwise composition defines its group map to PL components.
Its component identification with \(H^1(B)\) is the relative
difference of the path trace.  The crossed composition action
is trivial.  Indeed a bottom-fixed map acts identically on
absolute cohomology, and the pair sequence identifies
\[
 H^j(N,\partial N)\cong
 \operatorname{coker}\bigl(H^{j-1}(B)
          \xrightarrow{\Delta}H^{j-1}(B)^{\oplus2}\bigr).
\]
Both boundary maps here are the identity.  For a parameter trace,
the same identification followed by interval suspension gives
the identity action.  Thus differences of composites add and
the injective boundary map from \(H^1(B)\) is a group
homomorphism.

\par\smallskip\noindent\emph{Components when the centre is zero.}
For a both-ended concordance \(F(x,t)=(f_t(x),v(x,t))\),
projection gives a loop in \(\operatorname{Map}(B,B)_{\mathrm{id}}\).
For an aspherical connected \(B\), its fundamental group is
\(Z(\pi)\).  In detail, a loop is a map
\(B\times S^1\to B\) equal to the identity on one copy of
\(B\); the extra circle generator must map to a central element.
Every such homomorphism is realized, uniquely up to relative
homotopy, by cellular extension into a \(K(\pi,1)\), and
concatenation is multiplication in the center.
When \(Z(\pi)=0\), the loop \(f_t\) is nullhomotopic as a
based loop of maps.  Interpolating \(v(x,t)\) to \(t\) and
then using this nullhomotopy proves that \(F\) is homotopic
to the identity relative to both ends.  The \(r=1\) normal
calculation makes \(\kappa(F)=0\).  Its relative structure
lies in the standard component, and orbit lifting gives a TOP
isotopy, with the boundary collar fixed, to a PL map.  This
proves component surjectivity.  Applying the same argument to
the trace of any ordinary based automorphism loop proves that
its relative difference is zero.
\end{proof}

\begingroup
\def\F{\mathbb{F}_2}
\def\PL{\mathrm{PL}}
\def\TOP{\mathrm{TOP}}
\def\Map{\operatorname{Map}}
\def\hofib{\operatorname{hofib}}
\def\id{\operatorname{id}}
\def\im{\operatorname{im}}
\def\Aut{\operatorname{Aut}}
\def\Wh{\operatorname{Wh}}
\def\LL{\mathbb L}

\begin{proof}[Complete relative-mapping-space and product-cylinder proof of Theorem~\ref{thm:casson-aspherical-verified}]
Retain all the hypotheses of that theorem. Set $\pi=\pi_1B$ and
$W=B\times I_t$. The exact human assembly input is
\cite[Theorem B and Proposition 0.3(i), including its proof]{C3BartelsLuck2012};
the relative normal-invariant identification is
\cite[Definition 18.2, its relative paragraph, Proposition 18.3,
and Theorem 18.5]{C3Ranicki1992}.

Theorem~\ref{thm:casson-four-endpoint-obstruction} supplies
\[
 F_H\simeq_w\Map(B,K(\F,1))
\]
and its comparison homotopy-fiber sequence gives the exact segment
\begin{align*}
 \pi_2H_{\TOP}&\xrightarrow{\epsilon_2}H^0(B)
 \longrightarrow\pi_1H_{\PL}\longrightarrow\pi_1H_{\TOP}\\
 &\xrightarrow{\epsilon_1}H^1(B)
 \longrightarrow\pi_0H_{\PL}\longrightarrow\pi_0H_{\TOP}.
                                                               \tag{A.1.1}
\end{align*}
The maps $\epsilon_j$ are the actual relative sliced-structure orbit
maps, with the fixed product structure as origin. Their computation,
rather than their omission, is the central step below.

\par\smallskip\noindent\emph{A.2. The precise surgery assembly available here.}

First $\pi$ is torsion-free. The cellular chain complex of the
contractible universal cover of the finite four-dimensional complex
$B$ gives a free $\mathbb Z\pi$ resolution of $\mathbb Z$ of length
four. Restriction to a subgroup preserves freeness. A subgroup of
prime order $p$ would therefore have integral cohomology zero in
degrees greater than four. But the explicit periodic resolution
for $C_p=\langle g\rangle$ has alternating maps
$g-1$ and $1+g+\cdots+g^{p-1}$, and computes
$H^{2k}(C_p;\mathbb Z)=\mathbb Z/p$ for every $k\geq1$.
Every finite-order element supplies such a subgroup. This proves
torsion-freeness.

The stated geometric group hypothesis places $\pi$ in the class
of Bartels--L\"uck, p.~632. Their Theorem B, pp.~633--634,
and the complete proof of Proposition 0.3(i), p.~635, therefore give
\[
 \Wh(\pi)=0,\qquad\widetilde K_0(\mathbb Z\pi)=0,
 \qquad K_{-i}(\mathbb Z\pi)=0\quad(i>0),                     \tag{A.2.1}
\]
and the actual periodic quadratic simple assembly isomorphism
\[
 A_d^s:H_d(B\pi;\LL^s_{\mathbb Z})
       \xrightarrow{\cong}L_d^s(\mathbb Z\pi)
       \qquad(d\in\mathbb Z).                               \tag{A.2.2}
\]
The reduction from the virtually cyclic and ultimate-decoration
formulation to (A.2.2) is exactly the reduction on their p.~635:
torsion-freeness and regularity of $\mathbb Z$ give the ordinary
$B\pi$ assembly, and the three vanishings in (A.2.1) remove the
decoration changes. The orientation character in the present
application is trivial because $B$ and all its products are oriented.

Let $Y=B\times I^m$ and $d=4+m\geq6$. Write
$\LL\langle1\rangle\to\LL^s_{\mathbb Z}$ for the connective
comparison used by the normal-invariant theory. Its cofiber $C$
has $\pi_qC=0$ for $q\geq1$. A cellular induction over the finite
four-complex $B$ shows
\[
 H_n(B;C)=0\quad(n>4):                                      \tag{A.2.3}
\]
the relative term for a $p$-cell is $\pi_{n-p}C$, which vanishes
for $n>4\geq p$, and the induction uses the exact sequence for
successive skeleta. Thus, by the cofiber exact sequence, the first
map in the following composite is an isomorphism:
\[
 H_d(Y;\LL\langle1\rangle)
 \xrightarrow{\cong}H_d(Y;\LL^s_{\mathbb Z})
 \xrightarrow{(p_B)_*}H_d(B;\LL^s_{\mathbb Z})
 \xrightarrow{(c_B)_*}H_d(B\pi;\LL^s_{\mathbb Z})
 \xrightarrow{A_d^s}L_d^s(\mathbb Z\pi).                     \tag{A.2.4}
\]
The projection $p_B$ is a homotopy equivalence. The classifying
map $c_B$ is a homotopy equivalence because $B$ is aspherical.
Every arrow in (A.2.4) is therefore an isomorphism.

Ranicki, Definition 18.2 and the relative paragraph on p.~198,
Proposition 18.3, and Theorem 18.5, printed pp.~197--201,
identify the relative normal-invariant map at these dimensions as
\[
 [Y,\partial Y;G/\TOP,*]
 \xrightarrow{\cong}H_d(Y;\LL\langle1\rangle)
 \xrightarrow{\text{(A.2.4)}}L_d^s(\mathbb Z\pi).               \tag{A.2.5}
\]
The first arrow is the relative normal-invariant/Poincar\'e--Lefschetz
duality identification with the specified boundary comparison; the
second composite is the geometric simple surgery obstruction. In
particular (A.2.5) is injective on the normal invariants in use here.
This proves the required assembly injectivity from the human theorem at its exact decoration, space, and degree.

\par\smallskip\noindent\emph{A.3. Aspherical mapping spaces and the central evaluation map.}

Let $\mathcal E=\Map(B,B)_{\id}$ and fix $b\in B$.
For a loop $\alpha_t$ in $\mathcal E$, evaluation gives
\[
 \operatorname{ev}_*:\pi_1\mathcal E\longrightarrow\pi,
 \qquad[\alpha]\longmapsto[t\mapsto\alpha_t(b)].              \tag{A.3.1}
\]
For any loop $c_u$ in $B$ based at $b$, the square
$(t,u)\mapsto\alpha_t(c_u)$ fills the commutator of the evaluation
loop with $c$. Thus (A.3.1) lands in $Z(\pi)$.

Conversely, for $z\in Z(\pi)$ the homomorphism
\[
 \pi_1(B\times S^1)=\pi\times\mathbb Z\longrightarrow\pi,
 \qquad(g,n)\longmapsto gz^n                                \tag{A.3.2}
\]
extends the identity on $B\times\{*\}$. It is realized by a map
$B\times S^1\to B$ relative to that subspace. Explicitly, choose
a loop representing $z$ on $\{b\}\times S^1$, use centrality
to fill the commutator two-cells, and extend over every higher cell
using $\pi_kB=0$ for $k\geq2$. The same cellular argument applied
to homotopies proves uniqueness relative to $B\times\{*\}$.
This constructs the inverse of (A.3.1). Hence
\[
 \pi_1\mathcal E\xrightarrow[\operatorname{ev}_*]{\cong}Z(\pi).
                                                               \tag{A.3.3}
\]

For $r\geq2$, a based sphere family in $\mathcal E$ is a map
$B\times S^r\to B$ equal to the projection on $B\times\{*\}$.
Its homomorphism on fundamental groups is the identity. On universal
covers it and the projection lift to equivariant maps
$\widetilde B\times S^r\to\widetilde B$ agreeing on
$\widetilde B\times\{*\}$. A relative equivariant cell induction
extends a homotopy between them: cells occur freely in $\pi$-orbits
and the target $\widetilde B$ is contractible, so every relative
extension obstruction vanishes. Descending this homotopy proves
\[
 \pi_r\mathcal E=0\qquad(r\geq2).                           \tag{A.3.4}
\]
The identical argument for $r=1$ with the trivial evaluation
element proves the injectivity in (A.3.3), including its relative
basepoint condition.

Here is the resulting actual relative homotopy for the maps needed
later. Put $X_r=B\times I^r_z$, and let $F:X_r\to X_r$ fix its
entire boundary. Write
\[
 F(x,z)=(a(z)(x),b_F(x,z)).                                   \tag{A.3.5}
\]
The map $a:I^r\to\mathcal E$ is the constant identity on
$\partial I^r$. Straighten the cube coordinate by
\[
 (x,z)\longmapsto
 \bigl(a(z)(x),(1-v)b_F(x,z)+vz\bigr),\quad v\in I.           \tag{A.3.6}
\]
This is a homotopy of maps relative to the whole boundary. For
$r\geq2$, equation (A.3.4) supplies a nullhomotopy of $a$ relative
$\partial I^r$; its adjoint, together with the unchanged coordinate
$z$, joins the endpoint of (A.3.6) to the identity. This gives an
explicitly specified construction of a homotopy of maps
\[
 F\simeq\id_{X_r}\quad\mathrm{rel}\ \partial X_r
 \qquad(r\geq2).                                            \tag{A.3.7}
\]
For $r=1$ the evaluation of $a$ is the central element
\[
 z_F=[t\mapsto p_BF(b,t)]\in Z(\pi).                         \tag{A.3.8}
\]
For the center-free members in the theorem this is zero, so (A.3.3)
supplies the same relative nullhomotopy and proves (A.3.7) for $r=1$
as well. Equations (A.3.3) and (A.3.8) compute the central evaluation;
its vanishing in the relevant case is now proved.

For a family homeomorphism
$F(x,t,u)=(h_u(x,t),u)$, where $u\in I^j$ and $r=j+1$,
(A.3.6) preserves the entire $u$-projection. After that first stage,
the homotopy obtained from the nullhomotopy of $a(t,u)$ preserves
the entire $(t,u)$-projection. All stages are relative to the
union of the $t$- and $u$-boundary faces. The homotopy is a homotopy
of maps; its use below requires precisely that, together with its
fixed boundary values.

\par\smallskip\noindent\emph{A.4. The marked normal cylinder and its obstruction identity.}

We now apply (A.3.7) to the homeomorphisms just verified there:
$r=2,3$ for the orbit computations, and $r=1$ for the center-free
case. Use the collar-normalized representatives described explicitly
in (A.4.8) and its preceding paragraph; those operations preserve the
classes to be computed. Let $G_s:X_r\to X_r$ be the reversed relative homotopy,
so $G_0=\id$ and $G_1=F$. Set
\[
 Y=X_r\times I_s,
 \qquad K:Y\longrightarrow Y,
 \qquad K(x,z,s)=(G_s(x,z),s).                               \tag{A.4.1}
\]
The dimension is $d=5+r$, namely $7,8$, or $6$, respectively.
The exact boundary map is
\[
 g=K|_{\partial Y}=
 \begin{cases}
 \id,&X_r\times\{0\},\\
 F,&X_r\times\{1\},\\
 \id,&\partial X_r\times I_s.
 \end{cases}                                                \tag{A.4.2}
\]
These formulas agree on all corners because $F$ fixes $\partial X_r$.
The map $K$ preserves $s$, and, for an input family, also preserves
its entire original parameter $u$. Its source and target are the
same product PL manifold, with the boundary comparison (A.4.2) retained.

The formula $(x,z,s)\mapsto(G_{vs}(x,z),s)$, $0\leq v\leq1$,
is an ordinary homotopy from the identity to $K$. Thus $K$ is a
degree-one homotopy equivalence. Its boundary is a homeomorphism,
so it is also a homotopy equivalence of pairs. Since $\Wh(\pi)=0$,
it is simple. Choose a homotopy inverse $L$ whose boundary value
is exactly $g^{-1}$ and choose inverse homotopies relative to the
boundary. Such a choice follows by the homotopy extension property
for the boundary cofibration from the homotopy equivalence of pairs.

For completeness, the relative normal invariant in use retains
all its data. Let $\nu_Y$ be the stable normal TOP bundle with its
given product PL reduction. Its transported target reduction is
\[
 \xi=L^*\nu_Y.                                              \tag{A.4.3}
\]
The normal invariant of the homotopy equivalence $K$ consists of
this reduction together with the spherical-fibration comparison
\[
 \varphi:J\xi\simeq J\nu_Y                                \tag{A.4.4}
\]
induced by the homotopy equivalence and the normal collapse data.
On $\partial Y$, (A.4.4) and (A.4.3) are compared with $\nu_Y$ by
the stable normal comparison of the precise homeomorphism $g$.
The normal bundle map over $K$ is obtained from
$K^*L^*\nu_Y\cong\nu_Y$ using the chosen inverse homotopy;
on the boundary the identification (A.4.3) with $\nu_Y$ is the one
given by $g$. This is the relative normal-map construction of
Ranicki 18.2--18.3, with its spherical comparison included.
It defines
\[
 \eta(K)=[\xi,\varphi;g]\in[Y,\partial Y;G/\TOP,*].          \tag{A.4.5}
\]

\par\smallskip\noindent\emph{Exact comparison with the labelled mapping cylinder.}
Let $M_F=(X_r\times I_s)\cup_F X_r$, with upper label $y=F(x)$,
and let $U([x,s])=(G_s(x),s)$. The actual homeomorphism
\[
 q_F:Y\longrightarrow M_F,\qquad q_F(x,s)=[x,s]
\]
has inverse $[x,s]\mapsto(x,s)$ and $y\mapsto(F^{-1}y,1)$ on
the added upper copy. It is the identity in the lower and side
labels; in the upper label it is $F$. The equality $K=Uq_F$
holds pointwise, including the upper face. If $L_U$ is an inverse
for $U$, take $L_K=q_F^{-1}L_U$. The stable normal comparison of
$q_F$ identifies
\[
 L_K^*\nu_Y=L_U^*(q_F^{-1})^*\nu_Y\cong L_U^*\nu_{M_F},
\]
and functoriality of the Spivak comparison identifies the two
spherical comparisons as well. On the upper face this is precisely
the comparison induced by $F$, while the other faces carry the
identity. Consequently the two full relative normal invariants
are equal in $[Y,\partial Y;G/\TOP,*]$:
\[
                         \eta(K)=\nu(U).
\]
This gives the comparison of the two cylinder constructions before
any normal invariant is set equal to zero.

Because this normal map is already represented by the simple
homotopy equivalence $K$, its simple surgery obstruction is zero.
Equations (A.2.4)--(A.2.5) therefore prove
\[
 \eta(K)=0.                                                 \tag{A.4.6}
\]
This is a conclusion about the full normal invariant, before
forgetting (A.4.4).

We spell out exactly how its relative PL obstruction detects $F$.
Let
\[
 d(F)\in H^3(X_r,\partial X_r)                              \tag{A.4.7}
\]
be the stable tangent PL-reduction difference, with the fixed
boundary map. Collar normalization supplies product germs for
this definition. For the family inputs, first compress the two
$t$-collars by the explicit construction in the preceding proof of Theorem~\ref{thm:casson-four-endpoint-obstruction}. Reparameterize the based TOP family to be the identity
on a neighborhood of $\partial I^j_u$: on $[-1,1]^j$ choose
$0<\delta<1$ and use
\[
 q_\delta(u)=
 \begin{cases}
 u/(1-\delta),&\|u\|_\infty\leq1-\delta,\\
 u/\|u\|_\infty,&\|u\|_\infty\geq1-\delta.
 \end{cases}                                                \tag{A.4.8}
\]
The family is $h_{q_\delta(u)}$; it is constant on the outer
collar because $q_\delta(u)$ lies in the parameter boundary there.
Interpolation between $u$ and $q_\delta(u)$ is fixed on that
boundary and gives the based TOP homotopy. The total map still
preserves the original $u$ coordinate. These two operations give
a product germ along every boundary face and do not change the
class under computation. For $r=1$ only the first compression
is needed. The relative homotopy (A.3.7) can be taken fixed on the
same boundary germ by the relative homotopy extension property.

The normal reduction difference has the same class as (A.4.7):
the product PL stable equality $\tau\oplus\nu\cong\varepsilon$
says that their two difference classes sum to zero, and additive
inversion is the identity over $\F$. Also
\[
 d(F^{-1})=(F^{-1})^*d(F)=d(F).                              \tag{A.4.9}
\]
For the last equality, $F$ induces the identity on absolute homology:
the inclusion of $B$ at any cube vertex is fixed and is a homotopy
equivalence. Mod-two Poincar\'e--Lefschetz duality and preservation
of the relative fundamental class then give the identity action
on $H^*(X_r,\partial X_r)$. This proves the action in (A.4.9)
without discarding the relative marking.

The normal bundle $\xi$ in (A.4.3) has the global PL reduction
$L^*\nu_Y^{\PL}$. Compare it on $\partial Y$ with the prescribed
product PL reduction on the target, transported by (A.4.2). They
agree on
\[
 R=X_r\times\{0\}\ \cup\ \partial X_r\times I_s.
\]
On the remaining upper face their difference is precisely
$d(F^{-1})$ under the normal comparison of $F$. Thus the difference
on the boundary is the class
\[
 a\in H^3(\partial Y,R)\cong H^3(X_r,\partial X_r),
 \qquad a=d(F^{-1}).                                       \tag{A.4.10}
\]
The connecting homomorphism for the triple
$R\subseteq\partial Y\subseteq Y$ is
\[
 \delta:H^3(\partial Y,R)\xrightarrow{\cong}H^4(Y,\partial Y).
                                                               \tag{A.4.11}
\]
It is an isomorphism because $R\hookrightarrow Y$ is a homotopy
equivalence: collapse the cylinder coordinate to zero. Under the
product identification it is the explicit interval suspension
\[
 \delta(a)=a\smile u_s,
 \qquad u_s\in H^1(I_s,\partial I_s).                        \tag{A.4.12}
\]

The map detecting this obstruction is the actual composite
\[
 G/\TOP\longrightarrow B\TOP\xrightarrow{k}K(\F,4),         \tag{A.4.13}
\]
where the first arrow forgets the spherical trivialization of the
stable normal-bundle difference and $k$ is the universal
Kirby--Siebenmann obstruction. The reference normal bundle is PL,
so (A.4.13) on (A.4.5) is the relative obstruction to a PL reduction
of $\xi$ extending its specified boundary reduction.
The cellular obstruction calculation with the global PL reduction
of $\xi$ proves
\[
 k_*\eta(K)=\delta(a)=d(F)\smile u_s
       \quad\hbox{in }H^4(Y,\partial Y).                     \tag{A.4.14}
\]
Indeed the global reduction makes every interior obstruction zero;
replacing its boundary lift by the prescribed lift changes it by
the cocycle (A.4.10). Extend that degree-three cochain to $Y$;
its coboundary represents the new relative obstruction, precisely
the connecting class (A.4.11). Kirby--Siebenmann's identification
$\TOP/\PL\simeq K(\F,3)$ makes this the complete relative lifting
obstruction. Formula (A.4.14) therefore supplies the exact relation
between the normal invariant and the boundary PL difference.

Finally (A.4.6), (A.4.11), and (A.4.14) prove
\[
 d(F)=0                                                     \tag{A.4.15}
\]
for every one of the verified inputs in this section. No normal
comparison has been replaced by an unmarked bundle isomorphism.

\par\smallskip\noindent\emph{A.5. Computation of the two orbit maps.}

Take a based representative
$h:(I^j,\partial I^j)\to(H_{\TOP},\id)$ for $j=1$ or $2$.
Its total family map is
\[
 F_h:B\times I_t\times I^j_u\longrightarrow
        B\times I_t\times I^j_u,
 \qquad F_h(x,t,u)=(h_u(x,t),u).                             \tag{A.5.1}
\]
It fixes all boundary faces, including the entire parameter
boundary. It is a homeomorphism with inverse
$(x,t,u)\mapsto(h_u^{-1}(x,t),u)$ and preserves the full $u$
projection. After (A.4.8) and the interval compression in the proof of Theorem~\ref{thm:casson-four-endpoint-obstruction},
the product germs are fixed as well.

The relative sliced orbit class is the transported product structure
of (A.5.1). Its stable vertical tangent difference is exactly the
total stable tangent difference $d(F_h)$ after adjoining the
trivial parameter tangent bundle. Here is a microbundle description
of this compatibility. The diagonal of the total family space
factors through the fiber product over $I^j$:
\[
 E\longrightarrow E\times_{I^j}E\longrightarrow E\times E,
 \qquad E=W\times I^j.
\]
The first diagonal has vertical tangent normal microbundle and
the second factor supplies the pullback of $\tau(I^j)$.
Stabilizing their composite gives
$\tau E=\tau_vE\oplus\varepsilon^j$. The map (A.5.1) preserves
this factorization; on the parameter normal summand it is the
identity. Thus the sliced tangent comparison of Kirby--Siebenmann
and the total tangent comparison have the same relative difference.
All $u$ coordinates remain parameters in this argument.

The explicit Thom/interval identification is
\[
 \sigma_{t,u}:H^{2-j}(B)\xrightarrow{\cong}
 H^3(B\times I_t\times I^j_u,\partial),
 \quad c\longmapsto
 p_B^*c\smile u_t\smile u_{u_1}\smile\cdots\smile u_{u_j}.
                                                               \tag{A.5.2}
\]
With the product structure as origin, the orbit maps in (A.1.1)
therefore satisfy the exact formula
\[
 \sigma_{t,u}\bigl(\epsilon_j[h]\bigr)=d(F_h),
 \qquad j=1,2.                                              \tag{A.5.3}
\]
The orbit in the first proof was expressed using pushforward
structures, whereas (A.4.7) uses pullback reductions. Their precise
relation is (A.4.9), so they give the same class in (A.5.3).

For (A.5.1), $r=j+1$ is $2$ or $3$. Equations (A.3.4)--(A.3.7) give
the relative homotopy to the identity with no center assumption.
The normal cylinder has dimension $7$ or $8$; paragraph A.4 therefore
proves $d(F_h)=0$. Applying the inverse of (A.5.2) proves the
fully discharged identities
\[
 \epsilon_1=0:\pi_1H_{\TOP}\to H^1(B),
 \qquad
 \epsilon_2=0:\pi_2H_{\TOP}\to H^0(B).                      \tag{A.5.4}
\]

\par\smallskip\noindent\emph{A.6. Exactness, the group law, and naturality.}

Insert (A.5.4) into (A.1.1). The map $H^1(B)\to\pi_0H_{\PL}$
is injective and its image is precisely the component kernel.
Its actual construction is the connecting construction from the
relative sliced orbit fibration in the first proof: represent
$c\in H^1(B)$ by a loop of relative PL structures whose difference
is $p_B^*c\smile u_t\smile u_s$. Lift the loop starting at the
identity in $H_{\TOP}$. Its terminal map is PL and gives the
required component of $H_{\PL}$. Two choices of lifted loop
differ by the orbit class of a loop in $H_{\TOP}$; (A.5.4) proves
that their $H^1$ class is unchanged. Exactness proves both
injectivity and exhaustion of the component kernel.

The connecting map is a group map. Concatenate the two structure
loops and lift the second starting at the first terminal PL map.
The terminal PL maps compose. The first terminal map acts trivially
on $H^2(W,\partial W)=H^1(B)$: the connecting map
$H^1(\partial W)\to H^2(W,\partial W)$ is onto and the boundary
map is the identity, exactly as in the boundary-diagonal action
calculation. Thus the associated cohomology classes add. This
identifies the component kernel naturally as a group with the
additive group $H^1(B)$.

For a PL homeomorphism $b:B'\to B$, the actual automorphism map
is conjugation by $b\times\id_I$. Pullback of relative reductions
and the two interval suspensions commute with this conjugation;
on cohomology the map is $b^*:H^1(B)\to H^1(B')$. The connecting
construction therefore commutes with this diagram. This records
the naturality of the group identification with the specified PL
models and comparison maps.

The same exact sequence gives
\[
 0\longrightarrow H^0(B)\longrightarrow\pi_1H_{\PL}
 \longrightarrow\pi_1H_{\TOP}\longrightarrow0.              \tag{A.6.1}
\]
The first map is the composite
\[
 H^0(B)=\pi_1\Map(B,K(\F,1))
 \xrightarrow{\cong}\pi_1F_H
 \longrightarrow\pi_1H_{\PL},                              \tag{A.6.2}
\]
where the last arrow is induced by the projection
$(h,\omega)\mapsto h$ in the based comparison homotopy fiber.
The zero calculation of $\epsilon_2$ proves its injectivity;
the zero calculation of $\epsilon_1$ proves the surjectivity in
(A.6.1). In the structure-space description (A.6.2) is the connecting
map for a based two-sphere of structures, corresponding to
$c\smile u_t\smile u_s\smile u_v$ for $c\in H^0(B)$.

Since $\pi_jF_H=0$ for $j\geq2$, its long exact sequence gives
the comparison isomorphism on $\pi_j$ for $j\geq3$. In degree
two the exact segment is
\[
 0\longrightarrow\pi_2H_{\PL}\longrightarrow\pi_2H_{\TOP}
 \xrightarrow{\epsilon_2}H^0(B),
\]
so (A.5.4) gives the isomorphism there as well. These arguments prove
all the assertions that apply without the center-free restriction.

\par\smallskip\noindent\emph{A.7. Centre-free components and ordinary automorphism traces.}

For $Z(\pi)=1$, every $F\in H_{\TOP}$ has $z_F=0$ in (A.3.8).
Thus the relative homotopy (A.3.7) exists for $X_1=W$. Its normal
cylinder is $Y=B\times I_t\times I_s$, of dimension six.
The same injective assembly (A.2.4) and the same marked obstruction
identity (A.4.14) give
\[
 d(F)=0\in H^3(W,\partial W).                               \tag{A.7.1}
\]
The zero-class criterion in the proof of Theorem~\ref{thm:casson-four-endpoint-obstruction}, applied with
the two prescribed identity boundary maps, provides a TOP isotopy
relative to both boundaries from $F$ to a PL map. Hence every
component of $H_{\TOP}$ lies in the image of $\pi_0H_{\PL}$.

Let $\gamma:I\to\Aut_{\TOP}(B)$ be an arbitrary ordinary based
loop. Its trace and inverse are
\[
 T_\gamma(x,t)=(\gamma_t(x),t),\qquad
 T_\gamma^{-1}(x,t)=(\gamma_t^{-1}(x),t).                     \tag{A.7.2}
\]
They are continuous homeomorphisms, they preserve the full trace
parameter $t$, and both boundary maps are the identity. The loop
in $\mathcal E$ associated to (A.7.2) is precisely $\gamma$, whose
evaluation is central by the square used to prove (A.3.1). For
$Z(\pi)=1$ it vanishes by (A.3.3), supplying the relative homotopy
required for the six-dimensional cylinder. Equation (A.7.1) yields
\[
 d(T_\gamma)=0,\qquad
 \kappa(T_\gamma)=0\in H^2(B).                               \tag{A.7.3}
\]
This proves the assertion for every ordinary loop, with no joint
PL or differentiability restriction on the loop. The theorem is
proved at exactly its stated scope.

\end{proof}
\endgroup

\begin{corollary}\label{cor:casson-four-torus}
For the standard four-torus, every ordinary based loop of
homeomorphisms has trace with zero relative PL difference.
For its fully boundary-fixed cylinder, the PL-to-TOP component
map is onto with kernel \((\mathbb Z/2)^4\), the fundamental-group
map is onto with kernel \(\mathbb Z/2\), and every comparison
in degree at least two is an isomorphism.
\end{corollary}
\sourcecredit{\citet[Essay V, Theorem 5.5(I)]{KirbySiebenmann1977}; \citet[Definition~18.2 and its relative paragraph,
Proposition~18.3, Theorem~18.5, pp.~197--201]{C3Ranicki1992}; \citet[Theorem~B and Proposition~0.3(i), with its proof,
pp.~632--635]{C3BartelsLuck2012}.}

\begin{proof}
The group \(\mathbb Z^4\) acts properly, cocompactly and
isometrically on \(\mathbb R^4\), so the assembly and higher
comparisons of Theorem~\ref{thm:casson-aspherical-verified} apply.
Every central element \(z\in\mathbb Z^4\) is realized by
the based automorphism loop
\[
 b_t([x])=[x+tz].
\]
This is a jointly PL loop.  On \([0,1]^4\times I\), cut by the
finitely many affine hyperplanes \(x_i+tz_i=m\), \(m\in\mathbb Z\),
meeting that compact domain.  Each resulting polytope has an
affine formula modulo the lattice, and a common triangulation
compatible with the quotient faces gives the total PL map.
The inverse uses \(-z\) and the same construction.

For a concordance \(F(x,t)=(f_t(x),v(x,t))\), choose \(b_t\)
with the central evaluation class of the projected loop \(f_t\).
The inverse trace composition has first coordinate
\(b_{v(x,t)}^{-1}f_t(x)\).  Interpolate \(v(x,t)\) to \(t\),
both in this subscript and in the output interval coordinate.
The resulting loop of maps \(b_t^{-1}f_t\) has zero central
class and is nullhomotopic.  Thus the composition is homotopic
to the identity relative to both ends.  The \(r=1\) normal
calculation in the preceding proof gives zero relative difference.
The correcting trace is PL, so it also has zero difference;
additivity gives \(\kappa(F)=0\).  Orbit lifting proves
component surjectivity.  Taking \(F\) to be an ordinary-loop
trace proves the trace assertion.  Finally
\(H^1(T^4;\mathbb F_2)=(\mathbb Z/2)^4\) and
\(H^0(T^4;\mathbb F_2)=\mathbb Z/2\), giving the displayed
kernels through the actual comparison sequence.
\end{proof}

\subsection*{Maps to the literature}
\label{sec:casson-literature-maps}

The following comparison fixes the domains, marked faces and morphisms relating the chapter to these sources.
The general sphere concordance sequence has a direct classical
antecedent. The cylinder and loop comparisons below retain the
representatives used by the cited authors and compute their images.

\subsubsection*{Burghelea--Lashof: a direct sphere-fiber antecedent}

\paragraph{The primary statement and its attribution}

The 1976 preprint explicitly identifies the homotopy fiber of
\[
 \mathrm{Top}_{n-1}/O(n-1)\longrightarrow\mathrm{Top}_n/O(n)
\]
with topological concordances of \(S^{n-1}\)
\cite[printed p.~2]{C3BurgheleaLashof1976Stability}. Its concordances fix
\(M\times0\cup\partial M\times I\), with the upper interval end free
\cite[printed p.~7]{C3BurgheleaLashof1976Stability}. The introduction credits this
identification to reference [6], Kuiper--Lashof,
\emph{Microbundles and bundles I, II}; that entry was read on the
p.~54. 

The general sphere-fiber statement therefore has a direct human
antecedent. The chapter's detailed constructions identify the global
block arrow and marked family models, and combine the sequence with
the corrected rank-four input.

The journal's own page verifies the published title
\emph{Stability of concordances and the suspension homomorphism},
Annals of Mathematics 105 (1977), 449--472, DOI \(10.2307/1970919\)
\cite{C3BurgheleaLashof1977Stability}.
The directly read version is the 1976 preprint, whose title instead
uses \emph{homeomorphism}.

\paragraph{The exact global-group morphism}

Put
\[
 A_n=\operatorname{Homeo}(\mathbb{R}^n),\quad T_n=\operatorname{Homeo}(\mathbb{R}^n;0),\quad \tau_v(x)=x+v.
\]
The continuous group homomorphism \(T_n\hookrightarrow A_n\) has the
following explicit comparison of underlying spaces:
\[
 A_n\longrightarrow\mathbb{R}^n\times T_n,\qquad
 h\longmapsto(h(0),\tau_{-h(0)}h),\qquad
 (v,k)\longmapsto\tau_vk.
\]
These formulas are mutually inverse and continuous in the compact-open
group topology. Thus
\[
 H_s(h)=\tau_{-s h(0)}h,\qquad 0\leq s\leq1,
\]
strongly deformation retracts \(A_n\) onto \(T_n\).
Its inverse as a spatial homeomorphism is
\(h^{-1}\tau_{s h(0)}\), verifying inverse-family continuity.

For \(U\in O(n)\), the equality \(U(0)=0\) gives
\(H_s(hU)=H_s(h)U\).
It follows that \(H_s\) descends to a strong deformation retraction
\(A_n/O(n)\to T_n/O(n)\).
For the specified block map \(b_n(h)=h\times\mathrm{id}_\mathbb{R}\),
\[
 H_s(b_n(h))
 =\tau_{-s(h(0),0)}(h\times\mathrm{id}_\mathbb{R})=b_n(H_s(h)).
\]
Hence this retraction commutes exactly with stabilization.
The inclusions are group homomorphisms; no homomorphism property
is attributed to the deformation \(H_s\) itself.

Choose a universal free \(T_n\)-space \(ET_n\).
The bundle
\[
 ET_n/O(n)\longrightarrow ET_n/T_n
\]
has fiber \(T_n/O(n)\), while its total space and base model
\(BO(n)\) and \(BT_n\). The fiber therefore models
\(Y_n=\operatorname{hofib}_*(BO(n)\to BT_n)\).
Functorial universal bar constructions for \(b_n\) and
\(O(n)\hookrightarrow O(n+1)\) make these identifications commute
with the rank-change arrow.
Reindexing the source formula and using its actual boundary convention
therefore yields
\[
 P_{\mathrm{TOP}}(S^n)\simeq_w\operatorname{hofib}_*(Y_n\longrightarrow Y_{n+1}).
\]
This establishes the overlap through explicit morphisms, retaining
the global block stabilization.

\paragraph{The section model has its printed dimension}

Section~2 begins with a compact smooth \(n\)-manifold and the printed
hypothesis \(n\geq5\), p.~6. For
\(B_n=\mathrm{Top}_n/O(n)\), its path spaces are
\[
 E_n=\Lambda(B_{n+1};B_n,B_n),\qquad
 F_n=\Lambda(B_{n+1};*,B_n).
\]
Paths start in the first indicated subspace and end in the second.
The map \(E_n\to B_n\) evaluates the initial endpoint and its section
uses constant paths \cite[printed p.~8]{C3BurgheleaLashof1976Stability}.
Pullback along the section representing the smoothing gives the
concordance-comparison section model in equation (2.4), p.~9.
The same page identifies \(F_n\) with the fiber of \(B_n\to B_{n+1}\).

This gives a precise relationship to the chapter's comparison fibers.
It retains the source's \(n\geq5\).
The chapter's four-dimensional endpoint argument uses the separately
cited relative open-cylinder classification with fixed tails.
No application of this Section~2 formula with \(n=4\) is recorded.

\subsubsection*{Galvin: two maps from the same fully marked cylinder}

Galvin's thesis Theorem~9.0.1 proves non-surjectivity on
\(\pi_1\) of the block diffeomorphism-to-homeomorphism map for
closed elliptic three-manifolds \(Y\) with
\(H_1(Y;\mathbb{F}_2)\ne0\). The proof uses full-boundary
cylinder representatives with nonzero Casson--Sullivan class.
Definition~9.1.1 specifies face-preserving block simplices,
Remark~9.1.5 includes ordinary families, and Lemma~9.3.1
compares full cylinders with block loops
\cite[Chapter~9, printed pp.~109--117]{C3GalvinThesis2024}.

For this closed \(Y\), put
\[
 \mathcal H(Y)=\operatorname{Homeo}
       (Y\times I\ \mathrm{rel}\ Y\times\partial I),\qquad
 P(Y)=\operatorname{Homeo}(Y\times I\ \mathrm{rel}\ Y\times0).
\]
The continuous homomorphism \(i:\mathcal H(Y)\to P(Y)\),
\(i(F)=F\), releases the upper-end marking. The same representative
is a block \(1\)-simplex with both vertices the identity, and hence
gives an edge loop \(t\mapsto[F,t]\) in the realization with face
relations. The exact realization maps and the degree-zero
degeneracy used here are specified below.

For this very same fully marked cylinder, the moving-end theorem gives
\[
 c_Y(i_*[F])=\sigma^{-1}\mathrm{cs}(F),\qquad
 \sigma:H^2(Y;\mathbb{F}_2)\xrightarrow{\cong}
 H^3(Y\times I,Y\times\partial I;\mathbb{F}_2).
\]
Its upper end is the PL identity, so this is the defining value
of \(c_Y\) on the representative. The moving-end proof shows
that it is independent of the representative after applying
\(i_*\). In particular the nonzero representatives used by
Galvin are still detected in \(\pi_0P(Y)\) through this formula.
Full-boundary realization retains Galvin's credit. The chapter
supplies the displayed descent, additivity and inverse-pullback
naturality; Galvin's Proposition~9.3.2 uses Sylow-group cases,
whereas the chapter also prints the periodic-chain argument for
the Hambleton--Milgram--Taylor--Williams condition.

\paragraph{The degree-zero convention in the quoted block model.}
Galvin's printed p.~111 uses a topological simplicial space and
degeneracy identifications. Its displayed collapsed-prism
prescription does not define the degree-zero degeneracy: at
\(p=1\) the stated collapse would collapse all of
\(\Delta^0\times I\). We now give the complete proportional-coordinate
prescription and the required product degeneracy. We also prove
the trace triangle already in the realization imposing only face
relations. The comparison with \(c_Y\) above uses the common
fully marked cylinder directly.

\paragraph{A valid simplicial block model}

Let \(Y\) be the compact manifold in the comparison.
Let \(\mathcal B_p\) be the space of homeomorphisms
\(F:Y\times\Delta^p\to Y\times\Delta^p\) that preserve each face
\(Y\times\sigma\) setwise, with the stated spatial-boundary
conditions where present. Use the compact-open group topology.
The face maps are the actual restrictions. Write
\[
 F(x,y)=\bigl(F_Y(x,y),F_\Delta(x,y)\bigr)=(x',y').
\]
Face preservation for \(F\) and its inverse gives
\[
 y_k=0\quad\Longleftrightarrow\quad y'_k=0.             \tag{L.G1}
\]

For an order-preserving surjection
\(\theta:[q]\twoheadrightarrow[p]\), put
\[
 y_k=\sum_{\theta(j)=k}u_j,\qquad u\in\Delta^q.
\]
Define \(s_\theta F:Y\times\Delta^q\to Y\times\Delta^q\) by
\[
 (s_\theta F)(x,u)=(x',u'),\qquad (x',y')=F(x,y),
 \qquad
 u'_j=
 \begin{cases}
 u_j\,y'_{\theta(j)}/y_{\theta(j)},&
                       y_{\theta(j)}>0,\\
 0,&y_{\theta(j)}=0 .
 \end{cases}                                        \tag{L.G2}
\]
The output coordinates sum to one. Each coordinate vanishes exactly
when the corresponding input coordinate vanishes, by (L.G1).
In the zero-denominator case, \(0\leq u'_j\leq
y'_{\theta(j)}\), which tends to zero on approach to that face.
This proves continuity there. The same estimate is uniform on every
compact external parameter space, since the evaluated family \(F\)
is continuous. Away from those faces continuity is given by the formula.

The inverse is \(s_\theta(F^{-1})\).
Indeed positive block sums preserve the proportions
\(u_j/y_{\theta(j)}\); the inverse changes \(y'\) back to \(y\)
and restores every \(u_j\). On zero blocks both formulas give zero.
Thus (L.G2) is a homeomorphism with a continuous inverse family.
Spatial boundary marks remain fixed: on such a mark \(x'=x\),
\(y'=y\), and (L.G2) is \((x,u)\mapsto(x,u)\).
Any external family parameter is unchanged by this construction.

The construction respects group composition. If the block sums
change from \(y\) to \(z\) under \(G\) and from \(z\) to \(w\)
under \(F\), the two multipliers in a positive block are
\(z_k/y_k\) and \(w_k/z_k\). Their product is \(w_k/y_k\).
Zero blocks remain zero. Consequently
\[
 s_\theta(FG)=s_\theta(F)s_\theta(G).                 \tag{L.G3}
\]
This also confirms the group topology assertion.

For surjections
\([r]\xrightarrow{\phi}[q]\xrightarrow{\theta}[p]\),
successive splitting retains the original proportions inside every
final block. The multipliers cancel as in (L.G3), giving
\[
 s_\phi(s_\theta F)=s_{\theta\phi}F.                 \tag{L.G4}
\]
Restriction to a face means setting one \(u_i\) equal to zero.
Deleting one of the two coordinates of a repeated vertex restores
\(F\); deleting a coordinate before or after the repeated vertex
gives the corresponding restricted map with the shifted index.
These are respectively
\[
 d_js_j=d_{j+1}s_j=\mathrm{id},\qquad
 d_is_j=s_{j-1}d_i\ (i<j),\qquad
 d_is_j=s_jd_{i-1}\ (i>j+1).
\]
Together with (L.G4) and the restriction identities for faces, these
are the simplicial identities. The equalities hold on positive
coordinates by substitution in (L.G2), and on their closures by the
continuity just proved. Thus this prescription gives an actual
topological simplicial block group.

In degree zero, \(p=0\), the sole block sum is \(y_0=1\).
For \(g\in\mathcal B_0=\operatorname{Homeo}(Y)\), formula (L.G2) is exactly
\[
 e(g)(x,u)=(g(x),u),\qquad u\in\Delta^1.              \tag{L.G5}
\]
In particular \(d_0e(g)=d_1e(g)=g\).
Formula (L.G5) supplies the degree-zero degeneracy used in the
triangle below.

\paragraph{The two realization maps actually used}

Let \(B_{\rm face}\) be the realization imposing only face relations
on \(\coprod_p\mathcal B_p\times\Delta^p\).
Let \(B_{\rm simp}\) additionally impose the degeneracy relations
from (L.G2). There is the literal quotient map
\[
 q:B_{\rm face}\longrightarrow B_{\rm simp}.
\]
For every surjection \(\theta\), its additional relation is
\[
 [s_\theta F,u]_q=[F,\theta_*u]_p,\qquad
 (\theta_*u)_k=\sum_{\theta(j)=k}u_j.                 \tag{L.G6}
\]
Thus (L.G5) gives \([e(g),t]=[g]\) in \(B_{\rm simp}\).
No weak-equivalence assertion for \(q\) is needed below.

For \(H=\operatorname{Homeo}(Y\times I\ \mathrm{rel}\ Y\times\partial I)\),
define
\[
 \alpha_{\rm face}(F)(t)=[F,t],\qquad
 j_{\rm face}(g)=[g].
\]
Then
\(\alpha_{\rm simp}=\Omega q\circ\alpha_{\rm face}\) and
\(j_{\rm simp}=q\circ j_{\rm face}\) are the actual comparison
maps. On every block simplex and every face the maps are the
ones appearing in Galvin's definition. The product degeneracy
(L.G5) makes the degree-one relation precise.
This specifies the TOP model used for the literature triangle. The
comparison uses the same full-cylinder homeomorphism and its class;
no equivalence of these realizations or transport of a theorem about
the full block diffeomorphism model is used.

\paragraph{The trace triangle already holds in the face realization}

Let \(\gamma:I\to\operatorname{Homeo}(Y)\) be a based loop and
\(T_\gamma(x,u)=(\gamma_u(x),u)\).
The family
\[
 F_{s,t}(x,u)=(\gamma_{(1-s)u+st}(x),u),\qquad
 Q(s,t)=[F_{s,t},t]
\]
is continuous in \(B_{\rm face}\).
For \(t=0\) its lower face is \(\gamma_0=\mathrm{id}\); for \(t=1\)
its upper face is \(\gamma_1=\mathrm{id}\).
It is therefore a based homotopy from
\(\alpha_{\rm face}(T_\gamma)\) to
\[
 t\longmapsto[e(\gamma_t),t].                        \tag{L.G7}
\]
In \(B_{\rm simp}\), (L.G6) already turns (L.G7) into
\(j_{\rm simp}(\gamma_t)\), proving the required normalized triangle.

There is also a based homotopy from (L.G7) to
\(j_{\rm face}(\gamma_t)\) without using (L.G6).
Let \(K\) be the face-only realization of the constant
semisimplicial one-point space. Product homeomorphisms in every
dimension give a continuous map
\[
 C:\operatorname{Homeo}(Y)\times K\longrightarrow B_{\rm face},
 \qquad C(g,[*,u])=[g\times\mathrm{id}_{\Delta^p},u].
\]
The space \(K\) has one vertex, one edge \(a\), and a
\(2\)-simplex whose three edges are all \(a\).
That \(2\)-simplex provides the based homotopy
\(a*a\simeq a\).
Concatenating with the reversed edge and contracting the
resulting immediate backtracking gives a based nullhomotopy of
\(a\). Equivalently its triangular attaching loop is
\(a*a*a^{-1}\), which reduces by that backtracking to \(a\);
the triangle together with the backtracking strip is an explicit
disk filling of the edge. Let \(N(s,t)\) be this based nullhomotopy,
from \(a(t)\) to the vertex.
Then
\[
 C(\gamma_t,N(s,t))
\]
is the required based homotopy from (L.G7) to
\(j_{\rm face}(\gamma_t)\).

Finally the upper-end path lift
\[
 R_s(x,u)=(\gamma_{su}(x),u)
\]
has terminal point \(T_\gamma\), so the endpoint connecting map
has \(\partial[\gamma]=[T_\gamma]\).
We have proved, first in the face model and then by the actual
quotient map \(q\),
\[
 (\alpha_{\rm face})_*\partial=(j_{\rm face})_*,
 \qquad
 (\alpha_{\rm simp})_*\partial=(j_{\rm simp})_* .
\]
Every intermediate total map preserves its external parameters,
and its spatial inverse is obtained by replacing \(\gamma\)
with \(\gamma^{-1}\). This resolves the degree-zero model issue
without changing the full-cylinder or moving-end argument.

\paragraph{The three-sphere degree check}

The proved calculation
\(\pi_0P(S^3)=\pi_1P(S^3)=0\) makes the endpoint connecting map
\[
 \partial:\pi_1\operatorname{Homeo}(S^3)\longrightarrow\pi_0\mathcal H(S^3)
\]
an isomorphism. In either of the two specified TOP realization models, the trace
triangle sends those components into the
ordinary-loop image in the block group.
This agrees with the full-cylinder smooth representatives in
Galvin's Remark~9.3.4.
The nonzero group in the chapter is \(\pi_2P(S^3)\cong\mathbb{F}_2\);
no degree change is made in this comparison.

\subsubsection*{Kalliongis--McCullough: the detector and its actual trace maps}

\paragraph{All marked groups and the continuous forgetting map.}
For a compact smooth three-manifold \(M\), put
\[
 X=M\times I,\quad S=\partial M\times I,\quad
 A=(M\times0)\cup S,\quad D=(M\times\{0,1\})\cup S.
\]
Use the compact-open groups
\[
 \begin{aligned}
 A_{\rm TOP}(M)&=\operatorname{Homeo}(M\ \mathrm{rel}\ \partial M),\\
 H_{\rm TOP}(M)&=\operatorname{Homeo}(X\ \mathrm{rel}\ D),\\
 P_{\rm TOP}(M)&=\operatorname{Homeo}(X\ \mathrm{rel}\ A),\\
 G_{\rm TOP}(M)&=\operatorname{Homeo}(X\ \mathrm{rel}\ S).
 \end{aligned}
\]
The top is free in \(P_{\rm TOP}\), and both interval ends are free
in \(G_{\rm TOP}\). The homomorphisms \(j:H_{\rm TOP}\to P_{\rm TOP}\)
and \(\ell:P_{\rm TOP}\to G_{\rm TOP}\) are the inclusions of the same
maps. Upper-end restriction is \(e:P_{\rm TOP}\to A_{\rm TOP}\),
defined by \(F(x,1)=(e(F)(x),1)\).
There is also the continuous homomorphism
\[
 u_M:A_{\rm DIFF}(M)=\operatorname{Diff}(M\ \mathrm{rel}\ \partial M)
        \longrightarrow A_{\rm TOP}(M),\qquad u_M(f)(x)=f(x).
\]
The \(C^\infty\) topology on the left is finer than the compact-open
topology on maps from compact \(M\); inversion is continuous in
the diffeomorphism group. This proves continuity also for the
description of the homeomorphism topology using a map and its inverse.

A based continuous loop \(\gamma:I\to A_{\rm TOP}(M)\) gives
\[
 T_\gamma(x,t)=(\gamma_t(x),t),\qquad
 T_\gamma^{-1}(x,t)=(\gamma_t^{-1}(x),t).
\]
It fixes \(D\). A based homotopy of loops gives an isotopy fixing
\(D\), and pointwise multiplication gives
\(T_{\gamma\delta}=T_\gamma T_\delta\). Pointwise multiplication
represents the group law of the fundamental group of a topological
group. Hence
\[
 \tau_M:\pi_1A_{\rm TOP}(M)\longrightarrow\pi_0H_{\rm TOP}(M),
 \qquad [\gamma]\longmapsto[T_\gamma]
\]
is a homomorphism. The parameter-preserving family
\[
 R_s(x,t)=(\gamma_{st}(x),t),\qquad
 R_s^{-1}(x,t)=(\gamma_{st}^{-1}(x),t)
\]
fixes the bottom and spatial side, with
\(R_0=\mathrm{id}\), \(R_1=T_\gamma\), and \(e(R_s)=\gamma_s\).
Consequently
\[
 j_*\tau_M=0,\qquad \ell_*j_*\tau_M=0.
\]

The same formulas prove the exact kernel identity
\[
 \ker\tau_M=\operatorname{im}
 \bigl(e_*:\pi_1P_{\rm TOP}(M)\to\pi_1A_{\rm TOP}(M)\bigr).
\]
An isotopy \(K_s\) in \(H_{\rm TOP}\) from the identity to
\(T_\gamma\) makes \(R_sK_s^{-1}\) a loop in \(P_{\rm TOP}\)
whose top is \(\gamma_s\). Conversely, a loop \(L_s\) in
\(P_{\rm TOP}\) with top \(\gamma_s\) makes \(R_s^{-1}L_s\)
a path in \(H_{\rm TOP}\) from the identity to \(T_\gamma^{-1}\).
For an equality of loop classes, replace \(\gamma\) by the top
loop of \(L\); the homotopy invariance already proved supplies
the same conclusion. Thus \(\tau_M\) is the endpoint connection
with the terminal-point-of-a-lift convention.

The loops of Kalliongis--McCullough enter by the actual composite
\[
 \pi_1A_{\rm DIFF}(M)\xrightarrow{u_{M*}}
 \pi_1A_{\rm TOP}(M)\xrightarrow{\tau_M}
 \pi_0H_{\rm TOP}(M).
\]
Their model isotopies fix the boundary of their support \(Y_k\)
and extend by the identity, so they have precisely the relative
domain just specified
\cite[pp.~4--5,~13--14]{C3KalliongisMcCullough2000}.
For closed \(M\) the domain is \(\pi_1\operatorname{Diff}(M)\).

\paragraph{The human two-sphere detector and its domain of descent.}
Choose an interior point \(x_0\) and the inclusion
\(\sigma:\Sigma=\Sigma_1\vee\Sigma_2\hookrightarrow M\)
used in the source. Write \(\sigma_i\in\pi_2(M,x_0)\) for its
two sphere classes. A loop \(f_t\) fixing \(x_0\) restricts to
\[
 \rho(f)_t=f_t\circ\sigma
 \quad\hbox{in }\operatorname{Map}_*(\Sigma,M)_\sigma.
\]
For characteristic maps \(a_i:(I^2,\partial I^2)\to(\Sigma_i,x_0)\),
the maps on two copies of \(I\times I^2\),
\[
 (t,z)\longmapsto\sigma a_i(z),\qquad
 (t,z)\longmapsto f_t\sigma a_i(z),
\]
agree on their boundaries. Gluing with the source's hemisphere
convention gives a map \(S^3\to M\). The two classes define
\[
 D_\Sigma=d_2\rho:
 \pi_1\operatorname{Diff}
       (M\ \mathrm{rel}\ (\partial M\cup\{x_0\}))
 \longrightarrow\pi_3(M,x_0)^2.
\]
Subdivision of the loop parameter identifies concatenation with
addition of these glued sphere classes. The subscript \(2\) here
indexes the two-dimensional spherical cells; the one-parameter
gluing is the \(d_{q+2}\), \(q=1\), of the source's Lemma~2.1.

The evaluation square uses the identity path component of the
diffeomorphism group and the component \(M_0^\circ\) of \(x_0\)
in the interior of \(M\). Every based loop at the identity already
lies in that component, so its \(\pi_1\) is the one used above.
Point evaluation
\[
 A_{\rm DIFF}(M)_0\longrightarrow M_0^\circ,\qquad
 f\longmapsto f(x_0)
\]
has local sections. In a coordinate ball, choose a bump function
\(\chi\) equal to one near \(x_0\). For \(y\) sufficiently close to
\(x_0\), the map
\(x\mapsto x+\chi(x)(y-x_0)\), extended by the identity, is a
diffeomorphism: its perturbation of the identity has Lipschitz
constant less than one. It sends \(x_0\) to \(y\), depends
continuously on \(y\), and is isotopic to the identity by scaling
the displacement. Successive coordinate-ball motions along a path reach every
point of \(M_0^\circ\). Translated such sections give the local
trivializations of evaluation. Its fiber over \(x_0\) is the
point-fixed subgroup intersected with \(A_{\rm DIFF}(M)_0\);
its based \(\pi_1\) is the point-fixed \(\pi_1\) used in
\(D_\Sigma\).

The corresponding total mapping space is the actual pullback
\[
 \mathcal E_\Sigma
   =\operatorname{Map}(\Sigma,M)\times_M M_0^\circ
       \longrightarrow M_0^\circ
\]
of basepoint evaluation. Restriction sends
\(f\) to \((f\circ\sigma,f(x_0))\); on the fiber it is precisely
the based restriction used in \(\rho\).
The mapping-space evaluation is a fibration because
\(\{x_0\}\hookrightarrow\Sigma\) is a CW cofibration, so this is
the square of fibrations with its literal common base.

The inclusion \(M_0^\circ\hookrightarrow M_0\) induces the
\(\pi_2(M,x_0)\) identification used below. Here is a relative
homotopy inverse. Choose a boundary collar disjoint from \(x_0\),
with coordinate \(0\leq t<2\varepsilon\), and choose
\(0<\delta<\varepsilon\). On \(0\leq t\leq\varepsilon\) put
\[
 r_s(t)=s\delta+(1-s\delta/\varepsilon)t,\qquad 0\leq s\leq1;
\]
put \(r_s(t)=t\) for \(t\geq\varepsilon\) and off the collar.
These formulas agree at \(t=\varepsilon\), fix \(x_0\), and
define a homotopy from the identity to a map into \(M_0^\circ\).
On \(M_0^\circ\) the entire homotopy stays in \(M_0^\circ\).
Thus its last map and the inclusion are based homotopy inverses.
For a component without boundary the inclusion is the identity.
After this explicit identification, the evaluation connection
from \(\pi_2(M,x_0)\), followed by restriction to \(\Sigma\),
is sent to
\[
 W_\Sigma(\eta)=([\sigma_1,\eta],[\sigma_2,\eta]).
\]
Lemma~2.1 proves this by exchanging the factors \(I^{q+1}\)
and \(I^2\) in the boundary of their product. Its maps on the
two faces are exactly the defining maps of the Whitehead product
\cite[Lemma~2.1 and proof, pp.~6--7; diagram, pp.~18--19]
{C3KalliongisMcCullough2000}.
Set
\[
 \begin{aligned}
 K_M&=\operatorname{im}\bigl(
 \pi_1\operatorname{Diff}(M\ \mathrm{rel}\ (\partial M\cup\{x_0\}))
       \longrightarrow\pi_1A_{\rm DIFF}(M)\bigr),\\
 Q_\Sigma&=\pi_3(M,x_0)^2/\operatorname{im}W_\Sigma.
 \end{aligned}
\]
Two point-fixed lifts of a class in \(K_M\) differ by an evaluation
connection from \(\pi_2M\). Their \(D_\Sigma\)-values therefore
differ by \(W_\Sigma(\eta)\). This proves that the actual descended
homomorphism is
\[
 \overline D_\Sigma:K_M\longrightarrow Q_\Sigma.
\]
All the model loops used below fix \(x_0\) and lie in this subgroup.
The formula does not require an extension of this descended detector
to components outside \(K_M\).

Forgetting a diffeomorphism to its underlying homotopy equivalence
commutes with restriction to \(\Sigma\). The boundary-fixed and
boundary-preserving versions of this comparison are recorded on
p.~5 of the source. A loop of such homotopy equivalences has the
same trace formula; \(R_s\) is a homotopy from that trace to the
identity as a map of the cylinder, with the bottom and spatial
side fixed and the top free. Thus this trace comparison also
has its stated map after forgetting to homotopy equivalences.

\paragraph{The nonzero control and the ordered-coordinate calculation.}
Take the concrete closed manifold \(M=\#_2(S^2\times S^1)\).
Use the ordered spheres \((\Sigma_1,\Sigma_2)\) of the source's
Section~6. Their classes and its computed model differences are
\[
 \sigma_1^\Sigma=\sigma_1,\qquad
 \sigma_2^\Sigma=-\gamma_1\sigma_1,
\]
\[
 D_\Sigma(f_k)=
 \bigl([\sigma_1,\gamma_2^k\gamma_1\sigma_1],
       [\gamma_2^{-k}\sigma_1,-\gamma_1\sigma_1]\bigr),
 \qquad k\geq1.
\]
These are the printed model differences on pp.~20--21
\cite{C3KalliongisMcCullough2000}; their Section~4 model calculation is used as it stands.
The presentation of \(\pi_2M\) on p.~20 has the relation
\[
 (1-\gamma_1)\sigma_1+(1-\gamma_2)\sigma_2=0.
\]
Choose a nonzero transcendental real \(z\), let the character
\(\chi:F(\gamma_1,\gamma_2)\to\mathbb{R}^\times\) send both
generators to \(z\), and set
\(\phi(\sigma_1)=1\), \(\phi(\sigma_2)=-1\).
The displayed relation maps to \((1-z)-(1-z)=0\), so this defines
a module map \(\phi:\pi_2M\to\mathbb{R}_\chi\).
The symmetric bilinear form
\((v,w)\mapsto\phi(v)\phi(w)\) induces a map on \(S(\pi_2M)\).
The injection of Hendriks reproduced on p.~19 identifies the
corresponding symmetric products with the Whitehead-product
subgroup of \(\pi_3M\). Hence this form can be applied to every
coordinate in the displayed detector and in \(W_\Sigma\).

With the ordered pair just fixed, a finite relation
\(\sum_k m_k\overline D_\Sigma(f_k)=0\) gives an \(\eta\in\pi_2M\)
and the correcting equations
\[
 \begin{aligned}
 [\sigma_1,\eta]
   &=\sum_k m_k[\sigma_1,\gamma_2^k\gamma_1\sigma_1],\\
 [-\gamma_1\sigma_1,\eta]
   &=\sum_k m_k[\gamma_2^{-k}\sigma_1,-\gamma_1\sigma_1].
 \end{aligned}
\]
Writing \(a=\phi(\eta)\) gives, in this same order,
\[
 \sum_km_kz^{k+1}=a,\qquad
 -\sum_km_kz^{1-k}=-za,
 \qquad
 \sum_km_k(z^{k+1}-z^{-k})=0.
\]
The positive exponents \(k+1\) and negative exponents \(-k\)
are all distinct. Multiplying by a sufficiently large power of
\(z\) and using transcendence proves \(m_k=0\) for every \(k\).
Thus \(L_M=\langle[f_k]:k\geq1\rangle\subset K_M\) is a copy
of \(\bigoplus_{k\geq1}\mathbb Z\), and
\(\overline D_\Sigma|_{L_M}\) is injective.

There is a local coordinate-order issue in the printed source.
After printing the ordered \(D_\Sigma(f_k)\)-values above, p.~21
places \([-\gamma_1\sigma_1,\eta]\) beside the first coordinate
and \([\sigma_1,\eta]\) beside the second. Its resulting scalar
equations are \(-za=\sum_km_kz^{k+1}\) and
\(a=-\sum_km_kz^{1-k}\). The preceding corrected equations keep
the boundary map in the order \((\Sigma_1,\Sigma_2)\) established
on pp.~18--20 and give the independence conclusion directly.
This records the precise local interchange and preserves the
theorem's conclusion; it makes no claim to a new complete reading
of the Section~4 model proof or of Hendriks's original dissertation.

\paragraph{The exact kernel and the non-factorization.}
The subgroup \(L_M\) lives in \(\pi_1A_{\rm DIFF}(M)\).
Its trace into TOP is \(\tau_M^{\rm DIFF}=\tau_Mu_{M*}\), and
the exact identity in this domain is
\[
 \ker\bigl(\tau_M^{\rm DIFF}|_{L_M}\bigr)
 =L_M\cap u_{M*}^{-1}
   \bigl(\operatorname{im}(e_*:\pi_1P_{\rm TOP}\to\pi_1A_{\rm TOP})
   \bigr).
\]
Indeed \(\tau_Mu_{M*}(a)=0\) is equivalent to
\(u_{M*}(a)\in\operatorname{im}e_*\), by the explicit kernel
calculation above. On the image subgroup in TOP the same statement is
\[
 \ker\bigl(\tau_M|_{u_{M*}(L_M)}\bigr)
 =u_{M*}(L_M)\cap\operatorname{im}e_*.
\]
These formulas are linked by \(u_{M*}|_{L_M}\), whose kernel is
included in the first displayed kernel. No injectivity assertion
for this forgetting map enters the argument, and the elements of
this inverse image are not further computed here.

Every generator has zero image under
\(j_*\tau_Mu_{M*}\) and under \(\ell_*j_*\tau_Mu_{M*}\).
There can therefore be no homomorphism
\(\theta:\pi_0P_{\rm TOP}(M)\to Q_\Sigma\) satisfying
\[
 \overline D_\Sigma|_{L_M}
       =\theta\,j_*\tau_Mu_{M*}|_{L_M}:
       L_M\longrightarrow Q_\Sigma.
\]
The right side is zero, while the left side is nonzero on \(f_1\).
This is a non-factorization for the specified maps.

For closed \(M\), Theorem~\ref{thm:casson-moving-end} gives
\[
 c_Mj_* =\sigma^{-1}\mathrm{cs},\qquad
 \sigma:H^2(M;\mathbb{F}_2)\xrightarrow{\cong}
 H^3(M\times I,M\times\partial I;\mathbb{F}_2).
\]
It follows that \(c_Mj_*\tau_M=0\) and
\(\mathrm{cs}(T_\gamma)=0\), including the loops obtained through
\(u_{M*}\). The infinite-rank homomorphism of
Corollary~\ref{cor:casson-infinite-rank}, followed by PL forgetting
and release of the two ends, is injective in \(\pi_0G_{\rm TOP}(M)\).
The trace composite into that same group has just been computed
to be zero. These traces consequently produce none of that
injection's nonzero generators. The assertion concerns these
maps; it makes no assertion about all other constructions relating
the groups.

\paragraph{The product into a four-dimensional base and its tangent map.}
For the same closed \(M\), use its compatible PL structure and give
\(B=M\times S^1\) the product PL structure. The homomorphism
\[
 s:\operatorname{Diff}(M)\longrightarrow\operatorname{Diff}(B),
 \qquad s(g)(x,z)=(g(x),z)
\]
commutes with trace after the factor permutation
\(M\times I\times S^1\cong B\times I\):
\(T_{s(\gamma)}(x,z,t)=(\gamma_t(x),z,t)\).
The family \(R_s\), with the \(S^1\) coordinate unchanged,
again computes its zero components after the two releases of ends.
The original detector survives this product map. In fact, with
\(i_M(x)=(x,1)\), the continuous map
\[
 \operatorname{Diff}(B)\longrightarrow\operatorname{Map}(M,M),
 \qquad g\longmapsto p_Mg i_M
\]
composes with \(s\) to the underlying map \(g\mapsto g\).
Restriction to \(\Sigma\), with the evaluation quotient already
specified, therefore recovers exactly the detector of \(L_M\).

Take the smooth loop representatives of the model family and
reparametrize by a smooth \(v:I\to I\) equal to \(0\) near \(0\)
and to \(1\) near \(1\). The interpolation
\((1-u)t+uv(t)\) gives an isotopy of traces relative to both ends.
For \(F(x,z,t)=(\gamma_{v(t)}(x),z,t)\), the actual tangent map is
\[
 DF(a,b,c)=
 \bigl(D_x\gamma_{v(t)}a+
       c\,v'(t)\,\partial_r\gamma_r(x)|_{r=v(t)},\ b,\ c\bigr).
\]
It is a triangular vector-bundle isomorphism and is the identity
on both boundary collars. It compares the transported \(BO\)
reduction with the product reduction using exactly those boundary
identifications. Passing through \(BO\to BPL\to BTOP\) gives a
relative comparison of the PL reductions. Hence
\[
 d(F)=0\in H^3(B\times I,B\times\partial I;\mathbb{F}_2),
 \qquad \kappa(T_{s(\gamma)})=0\in H^2(B;\mathbb{F}_2).
\]
The same calculation applies to every smooth loop representative.
Every class of \(\pi_1\operatorname{Diff}(M)\) has one: subdivide
a continuous loop into coordinate neighborhoods of the \(C^\infty\)
mapping space, use smooth interpolation in its local vector-field
charts, and keep the common endpoints fixed. Choose the interpolation
within the open sets of diffeomorphisms, and flatten the parameter
near the subdivisions. The chart interpolation gives a homotopy
of the original loop, and the flattened pieces join smoothly.

The composite to the endpoint theorem's invariant is therefore
\[
 \begin{aligned}
 \pi_1\operatorname{Diff}(M)&\xrightarrow{s_*}
 \pi_1\operatorname{Diff}(B)\xrightarrow{u_{B*}}
 \pi_1A_{\rm TOP}(B)\\
 &\longrightarrow\pi_0F_A(B)
 \xrightarrow{\pi_0\beta_B}H^2(B;\mathbb{F}_2).
 \end{aligned}
\]
The middle map represents a loop \(\delta\) by
\((\mathrm{id}_{\rm PL},\delta)\). The value is
\(\kappa(T_{s(\gamma)})=0\); its image in \(H^2(B;\mathbb{F}_2)/J_B\),
and hence the corresponding value of \(\lambda_B\), is zero.
The whole \(J_B\) is the image of \(\pi_0\beta_B\); this computation
specifies the image of the displayed loop composite.

Finally \(p_Mi_M=\mathrm{id}_M\) gives
\((p_M)_*(i_M)_*=\mathrm{id}\) on \(\pi_2M\), and
\(\phi(\sigma_1)=1\) proves \(\sigma_1\ne0\). Thus
\((i_M)_*\sigma_1\ne0\in\pi_2B\). This explicit nonzero class
places the product example outside the asphericity premise of
Theorem~\ref{thm:casson-aspherical-verified}.

\subsubsection*{Goodwillie--Krannich--Kupers}

Their \(C^{\mathrm{Top}}(M)\) fixes a neighborhood of the bottom
and spatial sides. Its literal inclusion in the chapter's
pointwise fixed-face space sends each homeomorphism to itself.
Their stabilization takes a product with an interval and bends it
to preserve the added side condition.
Section~4.2 uses
\[
 F_d=\operatorname{hofib}\bigl(\mathrm{Top}(d)/O(d)\to
                       \mathrm{Top}(d+1)/O(d+1)\bigr)
\]
for the product-with-\(\mathbb{R}\) map, and the section map induced by
\(F_d\to\Omega F_{d+1}\) \cite[Section~4.2]{C3GoodwillieKrannichKupers2024}.
This is the finite-rank fiber already related explicitly above.

The read statements retain their ranges:
Proposition~4.5 uses \(d\geq5\);
Corollary~4.6 uses smoothable simply connected compact spin \(M\),
\(d\geq6\), and rational connectivity
\(\min(d-4,\lfloor3d/2\rfloor-9)\);
Remark~4.7 uses the PL-to-TOP forgetting map for \(d\geq5\).
No extension of those inequalities to dimensions three or four
is inferred.

\paragraph{Scope of this literature comparison.}
The directly read Burghelea--Lashof mathematical version is the 1976
preprint: its opening and section-model passages on printed pp.~1--9,
and reference~[6] on p.~54. For Galvin, the text of printed
pp.~109--117 was read, with views of pp.~111,~116--117.
The block-coordinate construction given here supplies the model control used by the trace comparison. For Kalliongis--McCullough,
the used passages are the introduction, relative extensions and
Lemma~2.1 on pp.~3--7, model-support passages on pp.~13--14, and
the evaluation diagram, detector and concrete case on pp.~18--21.
The entire proof of Lemma~2.1 was read. The inputs are the printed difference formulas and the reproduced Hendriks statement. The Goodwillie--Krannich--Kupers comparison uses their definitions, restriction sequence and Section~4.2, with the dimensional, spin,
smoothability and rational bounds stated above.

\subsection{The remaining kernels and endpoint classes}

For a general closed connected real PL three-manifold, the map
\[
 \pi_0P_{\mathrm{PL}}(B)\longrightarrow
 \ker\bigl(c_B:\pi_0P_{\mathrm{TOP}}(B)
                       \to H^2(B;\mathbb F_2)\bigr)
\]
is defined by actual inclusion and the proved vanishing of
\(c_B\) on PL maps.  Its surjectivity has not been established
here.  The finite-group construction determines the image of
\(c_B\), and the supported construction determines the specified
subgroup of that image.  Neither construction takes a concordance
with zero class and supplies a PL representative.  The missing
argument is exactly such a relative straightening with a moving
upper end in a four-dimensional cylinder.  For
\(\mathbb{RP}^3\), the concrete source of the unresolved kernel
is the abelian group
\[
 \ker\bigl(\pi_1|J_-|\to\pi_1|J|\bigr)
       \xrightarrow{\ c_{\mathbb{RP}^3}\ }\mathbb Z/2.
\]
The germ-fiber calculation identifies its domain and proves the
quotient, but does not compute this homomorphism's kernel.
For \(T^3\), the odd-cover argument proves that \(c_{T^3}\)
vanishes.  It uses a trivializing isotopy on a covering space;
it does not construct a PL representative downstairs.  The
infinite-rank theorem supplies a detected PL subgroup, with the
specified forgetful map, and leaves that surjectivity question
unchanged.

For four-dimensional bases the exact component test has two
separate computable inputs:
\[
 I_B=\{[F]:e(F)\text{ is TOP-isotopic to a PL map}\},
 \qquad
 J_B=\{\kappa(T_\gamma):\gamma(0)=1,
                                  \gamma(1)\in A_{\mathrm{PL}}\}.
\]
The theorem proves the homomorphism \(\lambda_B\) and its exact
kernel for these actual subgroups.  Their general values remain
to be computed.  The simply connected support construction
computes the indicated portion of \(J_B\), and computes all
of it when the displayed support map on \(H_2\) is onto.
For the general realization problem the unresolved input is the
value of the exact quadratic summand
\[
 I_2=A_\pi\mathrm{TW}^{-1}\iota_2
 :H_2(B\pi;\mathbb Z_{(2)})
       \longrightarrow L_6^q(\mathbb Z[\pi])_{(2)}.
\]
The symmetrization \(1+T\) is an actual map from quadratic to
symmetric theory, but zero after that map does not supply a
preimage calculation in its kernel.  No such kernel calculation
has been inserted into the realization proof.

The verified aspherical theorem computes its fully boundary-fixed
kernel and higher maps for the stated group class.  Outside the
center-zero and explicit torus cases, the remaining component
step asks for the image of the exact evaluation map
\[
 \mathrm{ev}_*:\pi_1A_{\mathrm{PL}}(B)
                     \longrightarrow Z(\pi_1B).
\]
The proof identifies the central class of an ordinary cylinder
map, and the inverse-trace formula removes every class represented
by a joint PL loop.  The assembly theorem computes the subsequent
normal invariant; it does not provide the missing PL loops.
For groups outside the verified assembly class, the precise
additional quantities are the kernels of the connective
quadratic maps \(A_6,A_7,A_8\) in the geometric simple sequence.
The general source implications are retained with their original
hypotheses; this reader has asserted only cases where the maps
required in its proofs have been evaluated.

Finally ordinary based loops form a subfamily of paths from the
identity to arbitrary PL endpoints.  Their trace map is the
actual composite
\[
 \eta_B:\pi_1A_{\mathrm{TOP}}(B)
      \longrightarrow\pi_0F_A
      \xrightarrow{\pi_0\beta_B}H^2(B;\mathbb F_2).
\]
Its vanishing on the torus or the stated center-zero cases
does not evaluate \(\pi_0\beta_B\) on the other endpoint
components.  Computing those values, and hence the full
free-top comparison fiber, is the remaining trace problem.

\space
\section{The stabilization kernel and definable attachments}
\label{sec-concordance-open-questions}

The two maps below concern positive stabilization and unrestricted
attachments. The first retains the stated kernel question. The second
admits a finite definable deformation, constructed here with its
complete inverse family.

\subsection{The five-dimensional stabilization kernel}

Throughout this note, $M$ is compact and connected.  Its dimension is
five unless another dimension is explicitly displayed. The positive
stabilization and its stable composite are
\[
 s_5:\pi_0P_{\rm PL}(M)\longrightarrow\pi_0P_{\rm PL}(M\times I),
 \qquad s_\infty:\pi_0P_{\rm PL}(M)\longrightarrow\pi_0P_{\rm PL}^{\rm st}(M).
\]
The stabilization isomorphism from dimension six onwards gives
$s_\infty=s_6^{\rm st}s_5$ with $s_6^{\rm st}$ bijective, hence
$\ker s_5=\ker s_\infty$. Write
\[
 A_M=M\times\{0\}\cup\partial M\times I,
 \qquad P_{\mathrm{PL}}(M)=\operatorname{Aut}_{\mathrm{PL}}(M\times I
                              \operatorname{rel} A_M).
\]
The upper face is free.  Corners are rounded compatibly in the smooth
model.  The positive stabilization has base $N=M\times I$, of
dimension six; its automorphisms act on $N\times I$, of dimension
seven.  Hatcher--Wagoner's letter $n$ denotes $\dim M$, not the
dimension of its cylinder: this is explicit on printed p.~9 and in
the notation $W^{n+1}$ on printed p.~184.

\subsubsection{The boundary conventions and their maps}

Let $P_H(M)$ be Hatcher--Wagoner's smooth group.  An element fixes
the bottom, and on the side has the form
\[
 F(x,t)=(a_t(x),t),\qquad x\in\partial M,
 \quad a_0=\operatorname{id}_{\partial M}.
\]
Let $P_f(M)$ be the subgroup fixing the whole side pointwise.  Fix
an inward collar $c:\partial M\times[0,2]\to M$ and a smooth
function $\rho:[0,2]\to[0,1]$ equal to one near zero and zero near
two.  On this collar define
\[
 K_u(F)(c(x,r),t)
       =(c(a_{u\rho(r)t}^{-1}(x),r),t),\qquad 0\le u\le1,
 \qquad R_u(F)=K_u(F)\circ F,
\]
and extend $K_u(F)$ by the identity outside the collar.  The
inverse of $K_u(F)$ replaces $a^{-1}_{u\rho(r)t}$ by
$a_{u\rho(r)t}$, so these are diffeomorphisms.  They preserve
every horizontal face, fix the bottom, and depend continuously on
$F,u$ in the smooth topology.  On the side,
\[
 R_1(F)(x,t)=(a_t^{-1}a_t(x),t)=(x,t).
\]
Moreover $R_0(F)=F$, and $R_u(F)=F$ for every $u$ when $F\in P_f$.
Thus the inclusion $\iota:P_f\to P_H$ and $R_1:P_H\to P_f$
induce inverse maps on components.  In fact this is a strong
deformation retraction of spaces.  The group isomorphism on
components is induced by the inclusion; the retraction need not
preserve multiplication as a map of spaces.

Put $p(x,t)=t$.  Since $K_u(F)$ preserves $t$, an additional exact
identity is
\begin{equation}\label{eq:five-side-height}
pR_u(F)=pF.
\end{equation}
Consequently this normalization does not change the endpoint
height function of a Cerf family or its critical-point graphic.
All preceding formulas also apply to paths and homotopies of
pseudoisotopies.  They impose no condition on $\pi_1(\partial M)$.

For clarity, the height-function comparison itself can be specified
without an implicit endpoint convention.  Let $\mathcal E(M)$ be
the space of nonsingular smooth functions $f:M\times I\to I$
with values zero and one on the bottom and top and $f(x,t)=t$ on
the side.  A vector field $\xi$ with $df(\xi)=1$, tangent to the
side and equal to $\partial_t$ on the side, exists by a partition
of unity: near the side use $\partial_t/(\partial_t f)$, and
elsewhere use local positive transverse fields divided by their
$df$-value.  Its flow from the bottom defines
\[
 h_f(x,s)=\operatorname{Fl}^{s}_{\xi}(x,0),\qquad
 f h_f=p,
 \qquad g_f=h_f^{-1},\quad pg_f=f.
\]
Compactness and $df(\xi)=1$ give this flow for the entire interval.
The bottom and side are fixed, while the top is mapped to itself.
The convex space of such transverse fields supplies
continuous choices for a compact parameter family.  Hence paths
in $\mathcal E$ lift to paths in $P_f$.

If $pg=pg'$ for two endpoint lifts, $q=g'g^{-1}$ preserves $p$,
so $q(x,t)=(b_t(x),t)$ with $b_0=\operatorname{id}$.  The explicit
path
\[
 q_u(x,t)=(b_{ut}(x),t),\qquad 0\le u\le1,
\]
joins the identity to $q$.  It fixes the entire side if both lifts
do.  Thus $g$ and $g'$ define the same component.  This proves the
endpoint-lift independence used below.  It agrees with
Hatcher--Wagoner I.1, printed p.~17.

\subsubsection{Transfer to the PL group}

Choose a smoothing compatible with the given compact PL five-manifold
\cite[Essay~I, Theorem~5.3, pp.~37--38]{KirbySiebenmann1977}, relative
to a compatible smoothing of its boundary and a product collar.  The
relative smoothing result used in the active chapter applies to
this actual pair: the obstruction groups are
$H^{q+1}(M,C;\pi_q(\mathrm{PL}/O))$, with a fixed exterior collar
$C$, and the dimension-five relative product structure theorem
realizes the reduction.  The relevant groups vanish because
$\mathrm{PL}/O$ is 6-connected.  This is the relative Kirby--Siebenmann input written in (PDC6)
\cite[Essay~IV, Theorem~3.1, p.~166; Theorem~10.1, p.~194]{KirbySiebenmann1977}.

For $X=M\times I$, $A=A_M$, and a compatible differentiable
triangulation $\tau:|X|\to X$, use exactly the relative
piecewise-differentiable model of (PDC1):
\begin{equation}\label{eq:five-pl-transport}
a(p)=\tau p,
 \quad b(g)=g\tau,
 \quad
 \kappa_M=a_*^{-1}b_*:
       \pi_0P_f(M)\longrightarrow\pi_0P_{\mathrm{PL}}(M),
 \qquad \kappa_M^{-1}=b_*^{-1}a_* .
\end{equation}
Here $a_*,b_*$ are the component bijections supplied by the
relative PL--PD comparison and Burghelea--Lashof II, Theorem 6.1.
In that theorem $M$ is the base of the concordance, not its
cylinder.  The definitions immediately before it, on printed
p.~41, fix $\partial M\times I\cup M\times0$, and permit
nonempty boundary.  The proof is on pp.~42--43.

These are group isomorphisms, with multiplication checked in the
common model by the paths
\[
 g_1g_2\tau\ \leadsto\ g_1\tau p_2
                \ \leadsto\ \tau p_1p_2.
\]
The identity goes to the identity.  The existing marked-disk
comparison of the two positive bends in (PDC4)--(PDC5) gives
\begin{equation}\label{eq:five-stabilization-square}
\kappa_N\,s^{\mathrm{Diff}}_5
             =s^{\mathrm{PL}}_5\,\kappa_M.
\end{equation}
It uses the same fixed bottom and side on both sides.  In its
six-dimensional target the PL-to-TOP map is injective on
components; this is precisely where that comparison is used.
The first obstruction in the PL notation is transported by the
same map, explicitly
$\Sigma_5^{\mathrm{PL}}=\Sigma_5^H\iota_*\kappa_M^{-1}$.
This is the first-obstruction convention used in \eqref{eq:five-first-kernel}.

\subsubsection{The simply connected case with boundary}

\begin{proposition}\label{prop:five-simply-connected-boundary}
For every compact connected simply connected PL five-manifold
$M$, with or without boundary,
\[
               \pi_0P_{\mathrm{PL}}(M)=0,
               \qquad\ker s_5=0.
\]
No restriction on $\pi_2M$ or on $\pi_1(\partial M)$ is required.
\end{proposition}
\sourcecredit{Hatcher--Wagoner prove the smooth statement for compact bases,
including boundary, in \cite[Part~I, Chapter~VI, Corollary~5,
p.~219]{HW}. The fixed-side and PL transports are the explicit maps
above, using \citet[Theorem~6.1, pp.~41--43]{BurgheleaLashof1974II}
and the relative smoothing construction in (PDC6).}

\begin{proof}\label{proof:prop:five-simply-connected-boundary}
Hatcher--Wagoner I.VI, Corollary 5, printed p.~219, proves
$\pi_0P_H(M)=0$ for a compact smooth base of dimension at least
five with $\pi_1M=0$.  Its standing definition includes boundary.
Its proof explicitly treats dimension five; the extra move there
changes an overcrossing of the remaining arc to an undercrossing
by two Whitney procedures.  The preceding circle-merger is
I.VII, Lemma 2, pp.~222--223, which also treats the distinguished
arc.  These are the source's actual dimension-five steps.

Given $[p]\in\pi_0P_{\mathrm{PL}}(M)$, let
$[g]=\kappa_M^{-1}[p]$.  In $P_H(M)$ the source theorem gives a
path from $g$ to the identity.  Applying $R_1$ to the whole path
gives such a path in $P_f(M)$, since $R_1(g)=g$ and
$R_1(\operatorname{id})=\operatorname{id}$.  Therefore
$[g]=0$, and applying \eqref{eq:five-pl-transport} gives $[p]=0$.  Its stabilization
kernel is consequently zero.
\end{proof}

This enlarges the already written closed simply connected case
to all the boundary cases in the stated class.  It does not
require a conclusion about a nonsimply connected base.

\subsubsection{Exhaustion by actual one-eye families}

Fix the preceding smoothing.  Let $\mathscr L_5(M)$ consist of
all smooth one-parameter Cerf families on $M\times I$ starting
at $p$ and ending in $\mathcal E(M)$, with precisely one birth
and one death and, between them, a pair of Morse critical points
of indices $2,3$.  Include a nice gradient family, a path from
the fixed basepoint to the birth, and an orientation of its
negative eigenspace.  Endpoint collars can be made constant in
the family parameter.  The functions retain the fixed face
values used above.  This set contains all choices of the
intermediate intersection curves and their geometric placement.

For $\ell\in\mathscr L_5(M)$, define
\begin{equation}\label{eq:five-eye-evaluation}
e_5(\ell)=\kappa_M[g_{f_1}].
\end{equation}
The endpoint-lift argument in the preceding height-function argument proves that this
definition is independent of the chosen nonsingular gradient
lift.  Adding the markings does not change $e_5$.

\begin{proposition}\label{prop:five-eye-exhaustion}
For every compact connected PL five-manifold,
\begin{equation}\label{eq:five-first-kernel}
e_5(\mathscr L_5(M))=\ker\Sigma_5.
\end{equation}
\end{proposition}
\sourcecredit{The full first-obstruction kernel and one-eye reduction are
\citet[Part~I, Chapter~VI, Theorem~2 and complete proof,
pp.~213--218]{HW}. The endpoint and category transports are given
above at their stated fixed-face domains.}

\begin{proof}\label{proof:prop:five-eye-exhaustion}
First pass from a PL component to the smooth component by \eqref{eq:five-pl-transport}.
Hatcher--Wagoner I.VI, Theorem 2, printed p.~213, identifies the
kernel of the first obstruction with its uniqueness-of-death
subgroup.  The proof in pp.~214--218 uses the two-index theorem
I.V.3.1(a), printed p.~184, then I.VI Proposition 3 to eliminate
same-index crossings and Proposition 4 to merge the graphic to
one eye.  At dimension five one may take $i=2$ throughout:
\[
 2\le i\le n-2,
 \qquad 2\le i+1=3\le n-2=3,
 \qquad i=2\le n-3=2.
\]
The middle inequality is exactly the range required for the
Steinberg-relation cancellation on printed p.~216; the last is
the first merger case on pp.~217--218.  Thus no increase of the
base dimension or interchange of the two indices occurs.

The source deformations preserve the endpoint component.  The
source's side-isotopy convention is transported by \eqref{eq:five-side-height},
without changing the height function or its graphic.  Choose
markings on the resulting eye and apply \eqref{eq:five-pl-transport}.  This proves
$\ker\Sigma_5\subset e_5(\mathscr L_5(M))$.  Conversely a
single eye is an element of the uniqueness-of-death subgroup,
which that same theorem identifies with the kernel.  Both
inclusions hold with the fixed bottom and entire side.
\end{proof}

\subsubsection{The corrected coefficient and the kernel}

Retain the definitions from the preceding obstruction sequence
\[
 D(M)=\big((\mathbb F_2\oplus\pi_2M)[\pi_1M] /
                (\mathbb F_2\oplus\pi_2M)[1]\big)_{\pi_1M},
 \qquad q_M:D(M)\longrightarrow D(M)/J(M).
\]
The full corrected subgroup $J(M)$ includes the framing
coordinate.  No first-Postnikov assumption is made.

For an actual marked eye $\ell$, its two families of spheres
have a one-dimensional transverse intersection: one
distinguished arc and finitely many closed components $C$.
The marking and handle thimbles give the map of each such
circle to $\Omega M$.  Its component labels it by
$g_C\in\pi_1M$, its oriented loop class gives
$\beta_C\in\pi_2M$, and its stable normal framing gives
$\varepsilon_C\in\mathbb F_2$.  Take the image of the sum
\[
               \sum_C(\varepsilon_C,\beta_C)[g_C]
\]
in $D(M)$.  This is the signed marked invariant
$\lambda^s(\ell)=(-1)^2\lambda_0(\ell)=\lambda_0(\ell)$.
The distinguished arc accounts for the quotient at the identity
label; changes of the base paths are accounted for by the
displayed diagonal coinvariants.  This construction is made
before any classification of dimension-five eyes is invoked.
The marked intersection definition is
\cite[Part~I, Chapter~VII, pp.~221--222]{HW}; its signed suspension
form is \cite[\S4.2]{Igu3}.

Under positive suspension the lower index stays two.  The added
positive quadratic coordinate transports the intersection
circles, their loop-space maps and their stable framings.  On
the base the maps are
\[
 j:M\to N,\quad j(x)=(x,\tfrac12),\qquad
 r:N\to M,\quad r(x,t)=x,
\]
with $rj=\operatorname{id}_M$ and homotopy
\[
 H_u(x,t)=(x,(1-u)t+u/2):
       \operatorname{id}_N\simeq jr.
\]
Thus $j_*$ transports each of $g_C,\beta_C,\varepsilon_C$ and
identifies the two coefficient groups and their full corrected
quotients.  There is no negative-suspension sign.  This is the fixed-lower-index formula for $(-1)^k\lambda_0$
in \cite[\S4.2]{Igu3}.

Let
\[
 \theta_6:D(M)/J(M)\longrightarrow\pi_0P_{\mathrm{PL}}(N)
\]
be the injective realization of the corrected second invariant,
using $j_*$ followed by the dimension-six smooth realization and
$\kappa_N$.  Its image is $\ker\Sigma_6$.  This uses Igusa 1984,
Theorem 8.a.2, printed p.~150, with the dimension-at-least-six
hypothesis on p.~149, exactly in its stated range.  The original
formula includes both the Postnikov and Grassmann terms in $J$.
For the comparison, write
\[
 \Theta_N:\ker\Sigma_6\xrightarrow{\ \cong\ }D(N)/J(N),
 \qquad \bar j:D(M)/J(M)\xrightarrow{\ \cong\ }D(N)/J(N).
\]
Here $\Theta_N$ is inverse to the corrected dimension-six realization,
and $\bar j$ is induced by $j$, with inverse induced by $r$.
Thus $\Theta_N\theta_6=\bar j$. The actual signed intersection
calculation under positive suspension, or the corrected square in
\cite[Lemma~2.13]{GN}, gives
\[
 \Theta_N\bigl(s_5e_5(\ell)\bigr)
             =\bar j\,q_M\lambda^s(\ell).
\]
Applying $\Theta_N^{-1}$ and using
\eqref{eq:five-stabilization-square} proves, for every actual eye,
\begin{equation}\label{eq:five-stable-coefficient}
s_5 e_5(\ell)
              =\theta_6\big(q_M\lambda^s(\ell)\big).
\end{equation}
In particular define the actual subset
\[
 \mathscr L_5^0(M)=
       \{\ell\in\mathscr L_5(M):q_M\lambda^s(\ell)=0\}.
\]

\begin{proposition}\label{prop:five-kernel-reduction}
For every compact connected PL five-manifold, with the stated
bottom, side and upper-face conventions,
\begin{equation}\label{eq:five-kernel-eyes}
\ker s_5=e_5(\mathscr L_5^0(M)).
\end{equation}
\end{proposition}
\sourcecredit{The one-eye exhaustion is \citet[Part~I, Chapter~VI,
Theorem~2]{HW}; the corrected second-obstruction injection is
\citet[Theorem~8.a.2, p.~150]{Igu}, used on the six-dimensional base.
The signed suspension comparison is \citet[\S4.2]{Igu3}
and \citet[Lemma~2.13]{GN}. The displayed kernel equality is the
explicit consequence proved below.}

\begin{proof}\label{proof:prop:five-kernel-reduction}
If $\ell\in\mathscr L_5^0(M)$, \eqref{eq:five-stable-coefficient} gives $s_5e_5(\ell)=0$.
Conversely let $x\in\ker s_5$.  The commuting first-obstruction
identity gives $\Sigma_5(x)=\Sigma_6s_5(x)=0$.  Equation \eqref{eq:five-first-kernel}
therefore supplies an actual eye $\ell$ with $x=e_5(\ell)$.
Now \eqref{eq:five-stable-coefficient} gives
$\theta_6(q_M\lambda^s(\ell))=0$.  The injectivity of
$\theta_6$ in dimension six gives $q_M\lambda^s(\ell)=0$.
Thus $\ell\in\mathscr L_5^0(M)$, proving the reverse inclusion.
\end{proof}

\subsubsection{An alternate proof through the middle-index eye}

The following argument proves the same kernel equality by first
using negative suspension to reach the middle indices on the
six-dimensional base, then passing to positive suspension through
the component inverse.  It retains the preceding positive-suspension
proof and makes the two signs and the realization convention explicit.

\begin{proof}[Alternate proof of Proposition~\ref{prop:five-kernel-reduction}]
\label{proof:five-kernel-signed-alternate}
\emph{The comparison-map dictionary.}
For a base $Y=M$ or $N$, write $\tau_Y$ for the compatible
triangulation of $Y\times I$ relative to
$A_Y=Y\times0\cup\partial Y\times I$.
An alternative naming of the maps into the common PD model is
\[
 a_{\mathrm{alt},Y}:P_f(Y)\longrightarrow
            PD_{\tau_Y}(Y\times I,A_Y),
       \qquad a_{\mathrm{alt},Y}(g)=g\tau_Y,
\]
\[
 b_{\mathrm{alt},Y}:P_{\mathrm{PL}}(Y)\longrightarrow
            PD_{\tau_Y}(Y\times I,A_Y),
       \qquad b_{\mathrm{alt},Y}(p)=\tau_Yp.
\]
The names $a_{\mathrm{alt}}$ and $b_{\mathrm{alt}}$ are respectively
the $a$ and $b$ of the alternate derivation.  Their exact dictionary
with \eqref{eq:five-pl-transport} is
\begin{equation}\label{eq:five-alternate-pd-dictionary}
 a_{\mathrm{alt},Y}=b_Y,\qquad
 b_{\mathrm{alt},Y}=a_Y,\qquad
 \kappa_Y^{\mathrm{alt}}
       =(b_{\mathrm{alt},Y})_*^{-1}(a_{\mathrm{alt},Y})_*
       =(a_Y)_*^{-1}(b_Y)_*=\kappa_Y.
\end{equation}
In particular, the endpoint component and the positive-stabilization
square used here are exactly \eqref{eq:five-eye-evaluation} and
\eqref{eq:five-stabilization-square}, with the same fixed faces.

\emph{The joint relation image.}
In the coefficient order $\mathbb F_2\oplus\pi_2Y$ used in this
chapter, the full incoming map of
\cite[Theorem~8.a.2, p.~150]{Igu} is
\begin{equation}\label{eq:five-joint-igusa-image}
 \begin{split}
 \chi_Y:K_3(\mathbb Z[\pi_1Y])&\longrightarrow D(Y),\\
 z&\longmapsto
       \bigl(\chi_G(z),\chi_3^+(k_1(Y),z)\bigr),\\
 J(Y)&=\operatorname{im}\chi_Y .
 \end{split}
\end{equation}
Both coordinates in each displayed relation have the same $K_3$
input $z$.  The source orders the coordinates as
$\pi_2Y\oplus\mathbb Z/2$; the map to the present convention is
$(\beta,\varepsilon)[g]\mapsto(\varepsilon,\beta)[g]$, using
the additive identification $\mathbb Z/2=\mathbb F_2$.
Let $j_D:D(M)\to D(N)$ be
\[
 [(\varepsilon,\beta)[g]]
       \longmapsto[(\varepsilon,j_*\beta)[j_*g]].
\]
It preserves the identity-label and diagonal-coinvariant relations.
Naturality gives
$j_D\chi_M=\chi_N j_{K_3}$, where $j_{K_3}$ is induced by the
group-ring map.  Applying the same formula to the retraction $r$
proves $j_DJ(M)=J(N)$.  Thus
\[
 \bar j\,q_M=q_Nj_D,\qquad
 \bar j^{-1}=\bar r,
\]
with precisely the full quotient already used above.

\emph{The raw and signed six-dimensional maps.}
Write
$j_N^{\mathrm{raw}}:D(N)\to\pi_0P_f(N)$ for the unsigned
middle-index realization in Igusa's exact sequence.  Its geometric
definition, on printed p.~152, is
\[
 [g_\eta]=j_N^{\mathrm{raw}}\bigl(\lambda_0(\eta)\bigr)
 \quad\text{for an actual marked $(3,4)$-eye $\eta$ on $N$}.
\]
The dimension hypothesis on printed p.~149 is satisfied since
$\dim N=6$.  Exactness therefore gives
\[
 \bar j_N^{\mathrm{raw}}:
       D(N)/J(N)\xrightarrow{\ \cong\ }
       \ker\bigl(\Sigma_N^{\mathrm{Diff}}:
                   \pi_0P_f(N)\to\operatorname{Wh}_2(\pi_1N)\bigr).
\]
At lower middle index three the signed invariant is
$\lambda^s=-\lambda_0$.  Accordingly define
\begin{equation}\label{eq:five-raw-signed-realization}
 j_N^s(d)=j_N^{\mathrm{raw}}(-d),\qquad
 \bar j_N^s=\bar j_N^{\mathrm{raw}}\circ(-\operatorname{id}).
\end{equation}
The corresponding incoming map is $\chi_N^s=-\chi_N$.
It has the same image $J(N)$ because
$-\chi_N(z)=\chi_N(-z)$; in particular this sign change preserves
the joint-image convention \eqref{eq:five-joint-igusa-image}.

Here is the complete inverse-map dictionary with the preceding
positive-suspension proof.  In the alternate notation,
$\Theta_N^s=(\bar j_N^s)^{-1}$ is the inverse on the smooth
kernel and $T_N^s=\Theta_N^s\kappa_N^{-1}$ is its PL transport:
\begin{equation}\label{eq:five-alternate-theta-dictionary}
 \begin{split}
 \theta_6&=\kappa_N\,\bar j_N^s\,\bar j,\\
 \Theta_N&=T_N^s=(\bar j_N^s)^{-1}\kappa_N^{-1}\\
       &=(-\operatorname{id})\,
          (\bar j_N^{\mathrm{raw}})^{-1}\kappa_N^{-1},\\
 \Theta_N\theta_6&=\bar j .
 \end{split}
\end{equation}
The domain of $\Theta_N$ remains $\ker\Sigma_6$ in the PL
component group.  Thus $\theta_6$ is injective and $\Theta_N$
is its inverse after the displayed coefficient transport, exactly
in the signed convention fixed by $\lambda^s$.

\emph{The two suspension signs.}
Fix an actual $\ell\in\mathscr L_5(M)$, and put
$x_\ell=[g_{f_1}]\in\pi_0P_f(M)$, so that
$e_5(\ell)=\kappa_Mx_\ell$.
Use the smooth bent suspensions $\sigma^+$ and $\sigma^-$.
Their local functions are $f+u^2$ and $f-u^2$
\cite[Part~I, Chapter~I, \S5, pp.~58--60]{HW}.
Positive suspension retains the negative eigenspace; negative
suspension adds the oriented $u$-line to it.  The marked paths
are carried by $j$, and the normal framings by the added trivial
direction.  The intersection curves and their loop-space maps
are thereby transported.

The negative suspension $\eta=\sigma^-\ell$ is an actual
$(3,4)$-eye on $N$.  The raw invariant is preserved, while the
parity of the lower index changes:
\begin{equation}\label{eq:five-negative-middle-sign}
 \begin{split}
 \lambda_0(\sigma^-\ell)&=j_D\lambda_0(\ell),\\
 \lambda^s(\sigma^-\ell)
       &=(-1)^3\lambda_0(\sigma^-\ell)
         =-j_D\lambda^s(\ell),\\
 q_N\lambda^s(\sigma^-\ell)
       &=-\bar j\,q_M\lambda^s(\ell).
 \end{split}
\end{equation}
This is the first sign.  The second is the bent-suspension
component identity
\[
 \sigma^-_*x_\ell=-\sigma^+_*x_\ell,
\]
where the minus on the component group denotes its group inverse
\cite[\S4.2, pp.~8--9]{Igu3}.
Since $\eta$ has the middle indices, the realization identity and
\eqref{eq:five-raw-signed-realization} give
\[
 \sigma^-_*x_\ell
   =j_N^{\mathrm{raw}}\bigl(\lambda_0(\eta)\bigr)
   =\bar j_N^s\bigl(q_N\lambda^s(\eta)\bigr).
\]
Combining these identities displays both sign changes in the
positive map:
\begin{equation}\label{eq:five-signed-middle-chain}
 \begin{split}
 s_5^{\mathrm{Diff}}x_\ell
    =\sigma^+_*x_\ell
    &=-\sigma^-_*x_\ell\\
    &=-\bar j_N^s\bigl(q_N\lambda^s(\sigma^-\ell)\bigr)\\
    &=-\bar j_N^s\bigl(-\bar j\,q_M\lambda^s(\ell)\bigr)\\
    &=\bar j_N^s\bigl(\bar j\,q_M\lambda^s(\ell)\bigr).
 \end{split}
\end{equation}
In the last line the homomorphism sends an additive negative to
the group inverse, so the two displayed inversions cancel.
Apply $\kappa_N$ and \eqref{eq:five-stabilization-square}.
Together with \eqref{eq:five-alternate-theta-dictionary}, this yields
\[
 s_5e_5(\ell)=\theta_6\bigl(q_M\lambda^s(\ell)\bigr),
 \qquad
 \Theta_N\bigl(s_5e_5(\ell)\bigr)
       =\bar j\,q_M\lambda^s(\ell).
\]
Thus \eqref{eq:five-stable-coefficient} is recovered through the
actual middle-index eye and the two explicit signs.

\emph{Both kernel inclusions.}
For $\ell\in\mathscr L_5^0(M)$ the preceding calculation gives
$s_5e_5(\ell)=0$.
For $x\in\ker s_5$, positive first-obstruction naturality gives
$j_W\Sigma_5(x)=\Sigma_6s_5(x)=0$, where
$j_W:\operatorname{Wh}_2(\pi_1M)\to
\operatorname{Wh}_2(\pi_1N)$ is the isomorphism induced by $j$.
Hence $\Sigma_5(x)=0$, and \eqref{eq:five-first-kernel} supplies
an actual $\ell$ with $x=e_5(\ell)$.
The calculation now gives
$0=\bar j\,q_M\lambda^s(\ell)$ after applying $\Theta_N$.
Since $\bar j$ is an isomorphism, $\ell\in\mathscr L_5^0(M)$.
Both inclusions prove \eqref{eq:five-kernel-eyes}.  Every eye used
in this argument is the actual representative supplied by
\eqref{eq:five-first-kernel} or its specified suspension.
\end{proof}

\subsubsection{Actual marking relations and integer coefficients}
\label{sec:five-mark-actual-relations}

The actual-eye equality \eqref{eq:five-kernel-eyes} admits a further
constructive reduction.  The following four statements give the marked-eye
maps, explicit null relators, their circle examples, and the exact remaining
kernel.  The integer invariant retains all same-label framing and linking
contributions.

Keep the compatible smoothing of the compact connected PL five-manifold
\(M\), with its arbitrary boundary, fixed above.  Put
\[
 A_M=M\times\{0\}\cup\partial M\times I,
 \qquad p:M\times I\longrightarrow I.
\]
We use functions equal to \(p\) on a neighborhood of the entire boundary
of \(M\times I\).  They give pseudoisotopies fixed on \(A_M\), with the
top face free, through the height-function comparison proved above.

Let \(\mathscr D_0(M)\) be the space of actual based marked eyes used by
\citet[Definition~1.5, pp.~6--7]{Igu1}, in lower index \(2\).  An object is a smooth
family \(f_t\), \(0\leq t\leq1\), with \(f_0=p\), with \(f_1\)
nonsingular, with one birth and one death, and with precisely two Morse
points of indices \((2,3)\) between them.  It includes a homotopy class of
paths from a fixed basepoint in the bottom face to the birth point, and an
orientation of the two-dimensional negative eigenspace at the birth.
The gradient and the Morse and intersection framings used in computing the
invariants are carried along as auxiliary geometric data.

The equivalence defining
\[
 E(M)=\pi_0\mathscr D_0(M)
\]
is a path in this space of eyes: throughout the deformation there is one
birth and one death in these indices, and the path marking and oriented
negative plane vary continuously.  The nonsingular endpoint is allowed to
vary through nonsingular functions.  This is the actual-eye equivalence
of \cite[Lemma~1.6, p.~7]{Igu1}.  During the geometric construction of the product,
an intermediate family has two eyes; the output is again one actual eye.

For fixed function data, compatible gradient-like fields with fixed Morse
germs can be joined through such fields: away from the critical germs the
condition \(df(v)>0\) is convex.  Oriented Morse frames over the critical
arcs can likewise be transported along the interval.  A deformation of
these choices transports the normal framings and produces the framed
bordism used in Proposition 1.11.  Thus forgetting the auxiliary choices
gives the precise maps from the fully marked domain in the question to
\(E(M)\), with its endpoint evaluation and the invariant below.  The
framings in this map are the intersection framings induced by the marked
Morse data.

An eye whose initial nonsingular function is \(pF_0\) is sent to this
based model by
\[
 f_t\longmapsto f_tF_0^{-1}.
\]
The path, gradients, and negative-plane and intersection framings are
transported by \(F_0\).  If the original final height is \(pF_1\), the
based endpoint is \(F_1F_0^{-1}\).  This is the endpoint transport already
used in the preceding kernel proof.

Put \(\pi=\pi_1M\), \(B=\pi_2M\), and define
\[
 A=((\Z\oplus B)[\pi])/((\Z\oplus B)[1]),
 \qquad D=\operatorname{Wh}_1^+(\pi;\mathbb F_2\oplus B).
\]

Write \(H=\pi\times C_2\), with \(\rho\) the nontrivial element of
\(C_2\).  It changes the marking by a basing loop and by reversal of the
negative-plane orientation.  Let \(\mathcal K(M)=\ker\Sigma_5\).

\begin{proposition}[The actual integer marked-eye maps]
\label{prop:five-integer-marked-eye}
The merge operation makes \(E(M)\) a group.  Endpoint evaluation and the
integer framed bordism invariant are surjective homomorphisms
\begin{equation}\label{eq:five-mark-basic-maps}
 e:E(M)\twoheadrightarrow\mathcal K(M),\qquad
 T:E(M)\twoheadrightarrow A.
\end{equation}
The marking group \(H\) acts by automorphisms of \(E(M)\), preserves
\(e\), and acts on \(A\) by
\[
 (\gamma,\varepsilon)((m,\alpha)[g])
   =((-1)^\varepsilon m,\gamma\alpha)[\gamma g\gamma^{-1}].
\]
The map \(T\) is equivariant for these actions.  The signed geometric
invariant on the actual lower-index-two eyes is exactly
\[
 \lambda^s=p_AT,
 \qquad p_A((m,\alpha)[g])=[(m\bmod2,\alpha)[g]]\in D.
\]
For the map \(\nu:\mathscr L_5(M)\to E(M)\) obtained by the displayed
initial-height transport and passage to the marked-eye component, the
comparison with the fully marked domain is
\begin{equation}\label{eq:five-mark-full-domain-map}
 e\nu=e_5,\qquad (p_AT)\nu=\lambda^s.
\end{equation}
\end{proposition}
\sourcecredit{The marked-eye product, inverse, integer invariant, and
marking action are \citet[Definition~1.5, Lemma~1.6, Proposition~1.11,
Lemma~1.12, pp.~6--10]{Igu1}.  Actual coefficient realization is
\citet[Part~I, Chapter~VII, Proposition~5, pp.~227--228, and the integer
refinement on p.~229]{HW}.  The signed convention is
\citet[\S4.2, pp.~8--9]{Igu3}.  The proof includes the dimension-five
merger, full same-label framing formula, and exact dual object and
endpoint transports.}

\begin{proof}\label{proof:five-mark-integer-eye}
\emph{The merge product, inverse, and endpoint.}
Write \(a=(f_t^a)\), \(b=(f_t^b)\), and choose pseudoisotopies
\(F_a,F_b\) with \(pF_a=f_1^a\), \(pF_b=f_1^b\).  The unmerged
concatenation on \([0,2]\) is
\begin{equation}\label{eq:five-mark-concatenation}
 c_t=\begin{cases}
 f_t^b,&0\leq t\leq1,\\
 f_{t-1}^aF_b,&1\leq t\leq2.
 \end{cases}
\end{equation}
Its endpoint is \(pF_aF_b\).  The marked paths determine a path from the
death of \(b\) to the birth of \(aF_b\), through the basepoint.  Along
this path one joins the two oriented negative two-planes.  The needed
space is \(\operatorname{Gr}_2^+(\mathbb R^5)\).  It is simply connected:
in the fibration
\[
 SO(2)\times SO(3)\longrightarrow SO(5)
       \longrightarrow\operatorname{Gr}_2^+(\mathbb R^5),
\]
the map on fundamental groups from the fiber onto
\(\pi_1SO(5)=\Z/2\) is surjective, already on the \(SO(3)\) factor,
and the fiber is connected.  Consequently the required path of oriented
planes is unique up to homotopy relative its endpoints.

In coordinates along the joining path the functions have the form
\[
 h_t(z)+\lVert y\rVert^2-\lVert x\rVert^2,
 \qquad x\in\mathbb R^2,\quad y\in\mathbb R^3,\quad z\in\mathbb R.
\]
Igusa's construction changes \(h_t\) near this path, makes the intermediate
death and birth cancel, and resolves the remaining degenerate line into
the standard canceling Morse pair.  The first birth and final death
remain.  Rescaling to \([0,1]\) gives the product \(a*b\).  All changes
are supported in the interior, away from the parameter endpoints and the
fixed boundary.  This is Definition 1.5 and Lemma 1.6, pp.~6--7; the
dimension check above is the needed check at \(\dim M=5\).

Lemma 1.6 proves associativity and independence of the merger choices in
\(E(M)\).  Its unit is a symmetric eye \(f_t=f_{1-t}\), for example the
standard local birth followed by its reversed death.  The inverse of
\(u=(f_t)\), with \(pF=f_1\), is
\begin{equation}\label{eq:five-mark-inverse}
 u^{-1}_t=f_{1-t}F^{-1}.
\end{equation}
The inverse marking is the old marking carried by \(F\), followed along
the relevant Morse-point arc to the new birth, with the negative-plane
orientation transported along that arc.  The product with this inverse
is the symmetric eye in the proof of Lemma 1.6.  These operations therefore
make \(E(M)\) a group in dimension five.

Let \(e:E(M)\longrightarrow\pi_0P_{\mathrm{PL}}(M)\) be endpoint evaluation
followed by the comparison isomorphism \(\kappa_M\).  Equation
\eqref{eq:five-mark-concatenation} proves, with the displayed order,
\begin{equation}\label{eq:five-mark-endpoint-hom}
 e(a*b)=e(a)e(b),\qquad e(u^{-1})=e(u)^{-1}.
\end{equation}
The image is \(\mathcal K(M)=\ker\Sigma_5\), by the actual-eye exhaustion
proved from Hatcher--Wagoner VI.2.  No commutativity of \(E(M)\) or of
\(\mathcal K(M)\) is used below.

\medskip\noindent\emph{The integer invariant and its signed image.}
The integer framed bordism homomorphism of Igusa Proposition 1.11 is
\begin{equation}\label{eq:five-mark-integer-T}
 T:E(M)\longrightarrow A.
\end{equation}
For a marked eye, let \(J_0\) be the union of all closed components of
the incidence one-manifold in the trace \(S^2\times(t_0,t_1)\) of the
upper attaching sphere.  The oriented negative plane gives the orientation
of this three-dimensional trace and the normal framing coming from the
other sphere.  Each labeled collection contributes its integer framed
bordism class, equivalently its Pontryagin--Thom class in
\(\pi_3S^2=\Z\), and the class of its map to the appropriate component
of \(\Omega M\).  The latter gives the \(B\) coefficient.  The open
component has label \(1\), which accounts for the displayed identity-label
quotient.  The integer invariant uses all closed components.

More explicitly, let \(L_g=\coprod_{i=1}^{r_g}C_i\) be the entire
same-label framed sublink, and let \(L_g'\) be its framing push-off.
Place the trace in an oriented \(S^3\); its first homology is zero, so
the following linking numbers are well-defined.  The integer coefficient
is the linking number of the two regular fibers in the Pontryagin--Thom
description:
\begin{equation}\label{eq:five-mark-same-label-Hopf}
 m_g=\operatorname{lk}(L_g,L_g')
 =\sum_i\operatorname{fr}(C_i)
    +2\sum_{i<j}\operatorname{lk}(C_i,C_j).
\end{equation}
For \(i\ne j\), the push-off \(C_j'\) is isotopic to \(C_j\) in the
complement of \(C_i\); the two off-diagonal terms are equal by symmetry
of oriented linking.  This proves the displayed formula and retains the
same-label linking contribution before reduction modulo two.  Linking
between distinct labels remains additional incidence data.

For the merge product, the closed incidence components from the two input
eyes form their disjoint union; the merger joins the open components.
Pullback by \(F_b\) in \eqref{eq:five-mark-concatenation} transports both
the spheres and their framings.  On the \(\pi\) and \(B\) labels its
action is the identity.  Indeed, \(F_b\) fixes the bottom face, and the
deformation retraction of \(M\times I\) to that face gives a based homotopy
of \(F_b\) to the identity: contract the input height to zero, then expand
the height from zero.  Thus the two coefficient systems are identified
by the actual based map \((F_b)_*=\id\).  It follows, as in Proposition
1.11, that
\[
 T(a*b)=T(a)+T(b),\qquad T(u^{-1})=-T(u).
\]

Define the explicit coefficient homomorphism
\begin{equation}\label{eq:five-mark-integer-to-signed}
 p_A:A\longrightarrow D,\qquad
 (m,\alpha)[g]\longmapsto[(m\bmod2,\alpha)[g]].
\end{equation}
The brackets on the right include the diagonal \(\pi\)-coinvariants.
For our eyes the lower index is \(2\).  Consequently Igusa's signed
convention \(\lambda^s=(-1)^k\lambda_0\) gives exactly
\begin{equation}\label{eq:five-mark-lambda-pT}
 \lambda^s=p_AT:E(M)\longrightarrow D.
\end{equation}
Here stabilization of the normal two-framing is the map
\(\pi_3S^2=\Z\longrightarrow\pi_1^S=\Z/2\), namely reduction
modulo two.  The \(B\) coefficient is transported by the identity.  Thus
\eqref{eq:five-mark-lambda-pT} identifies the actual signed geometric invariant in
the question, before the quotient by the full Igusa subgroup.

\medskip\noindent\emph{Surjectivity of the integer invariant.}

The construction needed here is the realization part of Hatcher--Wagoner,
Part I, VII, Proposition 5, pp.~227--228, together with the integer
refinement expressly recorded on p.~229.  Proposition 5 permits
\(3\leq i\leq n-2\), including \(n=5,i=3\).  It begins with the
three incidences labeled \(1,g,-g\), and cancels the last two by a Whitney
disk in two different ways.  The choice of disk changes the \(\pi_2M\)
coordinate.  At the endpoint \(n-i=2\), the choice of inward-normal
section varies by
\[
 \pi_1S^1=\Z\longrightarrow\pi_1O=\Z/2.
\]
Keeping the integer winding gives the integer coefficient.  At
\(n=5,i=3\), the remaining frame-extension group on p.~228 is
\(\pi_1(V_{1,3})=\pi_1(S^2)=0\).
The two cancellations and the two cancellations of the Morse pair form
one actual eye, and iteration gives a prescribed finite sum.

The first paragraph on p.~229 explicitly includes the dual index
\(i=2\) and states that this construction realizes all
\((\Z\oplus\pi_2M)[\pi_1M]\) coefficients for \(n\geq5\).
Here is the exact dual object map.  With the height variable denoted by
\(u\), put
\begin{equation}\label{eq:five-mark-dual-realization-map}
 R_M(x,u)=(x,1-u),\qquad
 f_t^{\vee}=1-f_tR_M,\qquad
 v_t^{\vee}=-DR_M^{-1}(v_tR_M).
\end{equation}
Then \(df_t^{\vee}(v_t^{\vee})=df_t(v_t)\circ R_M>0\).
At the birth germ, with old coordinates
\(x\in\mathbb R^3,y\in\mathbb R^2,z\in\mathbb R\), the substitution
\[
 (x',y',z')=(y,x,-z)
\]
changes \(-f_t\) back to the birth form
\(z'^3/3-\tau z'-\lVert x'\rVert^2+\lVert y'\rVert^2\).
It changes the pair \((3,4)\) to \((2,3)\), carries the old \(S^2\)
belt trace to the new \(S^2\) attaching trace, and carries the old
normal two-frame to the new normal two-frame.  For a bottom-based marking
\(\eta\), use the exact based transport \(\eta^{\vee}=\delta*(R_M\eta)\),
where \(\delta\) is the vertical path from the bottom basepoint to its
image under \(R_M\), in the initial parameter face.  The corresponding
orientation and frame data are carried by the displayed coordinate
substitution.  Applying the operation twice returns the marking, since
\(\delta*(R_M\delta)\) contracts relative endpoints, and returns all
the other framed data.  Thus it gives an
explicit bijection on the prescribed framed-curve data; one can prescribe
the desired data after this map and apply the inverse to select the
Whitney-disk construction before it.

For completeness, if \(pF=f_1\) and the top restriction is \(r\), the
endpoint pseudoisotopy for this height family is
\begin{equation}\label{eq:five-mark-dual-realization-endpoint}
 F^{\vee}=(r^{-1}\times\id_I)R_MFR_M,
 \qquad pF^{\vee}=f_1^{\vee}.
\end{equation}
It fixes the bottom and side pointwise; its top restriction is
\(r^{-1}\), and \((F^{\vee})^{\vee}=F\).  This verifies the actual
object and endpoint transports used to obtain the lower-index-two
realizers.  Their integer Pontryagin--Thom classes and maps to
\(\Omega M\) are exactly the two coordinates of \eqref{eq:five-mark-integer-T}.
No injectivity assertion for \(T\) is needed.

Therefore
\begin{equation}\label{eq:five-mark-T-surjective}
 T:E(M)\twoheadrightarrow A.
\end{equation}
In particular, for every \(a\in A\) used below one can choose an actual
marked eye \(u_a\) with \(T(u_a)=a\), using these Whitney-disk models
and the merger just described.

\medskip\noindent\emph{The marking action.}
Let \(H=\pi\times C_2\), where \(\rho\) is the nontrivial element of
\(C_2\).  An element \(\gamma\in\pi\) changes the basing path by
prepending \(\gamma\); \(\rho\) reverses the orientation of the negative
two-plane.  These changes leave the underlying function family, its
endpoint height, and its endpoint pseudoisotopy unchanged.  In particular,
\begin{equation}\label{eq:five-mark-e-mark-invariant}
 e(hu)=e(u)\qquad(h\in H).
\end{equation}

The action is compatible with the group law.  When the basings of both
factors are changed by \(\gamma\), the two occurrences of the loop cancel
in the joining path; the occurrence carried by \(F_b\) is based-homotopic
to the original loop by \((F_b)_*=\id\).  Reversing both orientations
reverses the orientation of every plane along the merger path and leaves
its underlying negative planes unchanged.  The uniqueness of that path
up to homotopy supplies \(h(a*b)=(ha)*(hb)\) in \(E(M)\).

The exact action on coefficients is Igusa Lemma 1.12:
\begin{equation}\label{eq:five-mark-H-on-A}
 (\gamma,\varepsilon)\bigl((m,\alpha)[g]\bigr)
   =\bigl((-1)^{\varepsilon}m,\gamma\alpha\bigr)
      [\gamma g\gamma^{-1}],
 \qquad \varepsilon\in\{0,1\}.
\end{equation}
In particular \(\rho\) fixes the \(\pi_2\) coefficient.  Here is the
geometric sign check.  The orientation reversal changes both the orientation
of \(S^2\times(t_0,t_1)\) and the normal orientation of the other Morse
sphere.  The orientation of the intersection curve is therefore unchanged,
so its map to \(\Omega M\) gives the same \(\pi_2\) class.  Reversing
the orientation of the three-dimensional trace negates the integer
framing.  Reversing the orientation of the target \(S^2\) in its
Pontryagin--Thom description acts trivially on \(\pi_3S^2\): the Hopf
map commutes with complex conjugation, and conjugation on \(S^3\subset
\mathbb C^2\) has degree \(+1\).  The combined effect is consequently
\((m,\alpha)\mapsto(-m,\alpha)\).  A basing change acts on the loop
label by conjugation and on the based two-sphere by the usual \(\pi\)
action.  This proves \eqref{eq:five-mark-H-on-A} and
\[
 T(hu)=hT(u).
\]

The initial-height transport and the auxiliary-data deformation in the
construction of \(\nu\) preserve the endpoint and carry every framed
incidence curve with its based loop-space map.  The coefficient comparison
\eqref{eq:five-mark-integer-to-signed} therefore gives both identities
in \eqref{eq:five-mark-full-domain-map}.
\end{proof}

\subsubsection{The finite marking-removal procedure}

For an actual marked eye \(u\) and \(h\in H\), form the actual eye
\begin{equation}\label{eq:five-mark-actual-relator}
 r_h(u)=u*(hu)^{-1}
\end{equation}
by \eqref{eq:five-mark-inverse} and the merger.

Let \(R\) be the normal subgroup of \(E(M)\) generated by all actual
elements \(r_h(u)\).  Let
\[
 N_E=\ker T,\qquad I_H=\langle a-ha:a\in A,\ h\in H\rangle\subseteq A.
\]
Write \(N_E=\ker T\) throughout these statements; \(N=M\times I\)
retains its earlier meaning as the six-dimensional base.

\begin{theorem}[Actual marking relations and finite coefficient removal]
\label{thm:five-marking-relations}
The actual marking relators satisfy
\[
 R\subseteq\ker e,\qquad T(R)=I_H,\qquad
 \ker\lambda^s=N_E R.
\]
Consequently
\begin{equation}\label{eq:five-mark-zero-integer-reduction}
 e(\{u:\lambda^s(u)=0\})=e(\{u:T(u)=0\}).
\end{equation}
Every replacement in \eqref{eq:five-mark-zero-integer-reduction} can be performed
by finitely many of the actual inverse and merge constructions above.
\end{theorem}
\sourcecredit{The inverse and merge are \citet[Lemma~1.6, p.~7]{Igu1}; the marking action is \citet[Lemma~1.12, p.~10]{Igu1}. The basing relation also has the direct split-and-merge construction of \citet[Part~I, Chapter~VII, Lemma~4, pp.~226--227]{HW}.}

\begin{proof}\label{proof:five-mark-relations}
Equations
\eqref{eq:five-mark-endpoint-hom} and \eqref{eq:five-mark-e-mark-invariant} give the
actual endpoint relation
\begin{equation}\label{eq:five-mark-actual-null}
 e(r_h(u))=1,\qquad T(r_h(u))=T(u)-hT(u).
\end{equation}
There is a direct null-deformation: undo the merger, so the underlying
unmarked family is an eye followed by its inverse, and then contract this
symmetric family.  The markings choose which
merger is used; they do not alter the endpoint of the null-deformation.

For \(T(u)=(m,\alpha)[g]\), this yields the two concrete families
\begin{align}
 T(r_\rho(u))&=(2m,0)[g],\label{eq:five-mark-even-framing-relator}\\
 T(r_\gamma(u))&=(m,\alpha)[g]
       -(m,\gamma\alpha)[\gamma g\gamma^{-1}].
       \label{eq:five-mark-conjugacy-relator}
\end{align}
The construction in Hatcher--Wagoner VII, Lemma 4, pp.~226--227 gives the
same geometric basing relation by inserting two opposite components,
splitting the eye, changing the intermediate basing path, and remerging.
Equations \eqref{eq:five-mark-actual-relator}--\eqref{eq:five-mark-actual-null} also give the
orientation relation with its explicit inverse and merge.

The kernel of \(p_A\) in \eqref{eq:five-mark-integer-to-signed} is exactly
\(I_H\).  Indeed, taking \(C_2\)-coinvariants identifies every integer
coefficient with its negative and gives \(\Z/2\), while fixing \(B\).
Taking the commuting \(\pi\)-coinvariants then gives, by its displayed
definition, \(D\).  Thus the explicit morphism is
\[
 A/I_H\xrightarrow{\ \cong\ }D,
 \qquad (m,\alpha)[g]+I_H\longmapsto[(m\bmod2,\alpha)[g]].
\]

Equation \eqref{eq:five-mark-actual-null} gives \(R\subseteq\ker e\) and
\(T(R)\subseteq I_H\).  For a generator \(a-ha\) of \(I_H\), choose
an actual \(u_a\) by \eqref{eq:five-mark-T-surjective}.  Then
\(r_h(u_a)\) realizes exactly that generator.  Products, inverses, and
conjugates give \(T(R)=I_H\).

If \(\lambda^s(u)=0\), then \(T(u)\in I_H\).  Choose a finite expression
\[
 T(u)=\sum_{j=1}^s\varepsilon_j(a_j-h_ja_j),\qquad\varepsilon_j\in\{1,-1\},
\]
choose the actual realizers \(u_{a_j}\), and take their relator product
\[
 r=\prod_{j=1}^s r_{h_j}(u_{a_j})^{\varepsilon_j}.
\]
Its merge is an actual eye with \(e(r)=1\), \(T(r)=T(u)\).  Hence
\(v=u*r^{-1}\) is an actual eye satisfying
\[
 T(v)=0,\qquad e(v)=e(u).
\]
This also proves \(\ker\lambda^s\subseteq N_E R\).  The reverse inclusion
follows from \(T(N_E)=0\), \(T(R)=I_H\), and \(\lambda^s=p_AT\).
\end{proof}

\subsubsection{The two circle families}

\begin{corollary}[Explicit circle marking relations]
\label{cor:five-circle-marking-relations}
For \(M=S^1\times D^4\) and for \(M=S^1\times S^4\), fix a generator
\(t\) of \(\pi_1M\).  Then
\[
 A=\bigoplus_{k\in\mathbb Z\setminus\{0\}}\mathbb Z[t^k],\qquad
 D=\bigoplus_{k\in\mathbb Z\setminus\{0\}}\mathbb F_2[t^k],\qquad
 I_H=2A.
\]
For every \(k\ne0\) there is an actual marked eye \(u_k\) with
\(T(u_k)=[t^k]\).  The actual eye
\begin{equation}\label{eq:five-mark-circle-relator}
 R_k=u_k*(\rho u_k)^{-1}
\end{equation}
has \(T(R_k)=2[t^k]\), \(\lambda^s(R_k)=0\), and \(e(R_k)=1\).
For every actual eye with \(T(u)=\sum_k2m_k[t^k]\), the finite merged
word
\begin{equation}\label{eq:five-mark-circle-removal}
 v=u*\left(\prod_kR_k^{m_k}\right)^{-1}
\end{equation}
is an actual eye with \(T(v)=0\) and \(e(v)=e(u)\).
\end{corollary}
\sourcecredit{The \(u_k\) are supplied by \citet[Part~I, Chapter~VII, Proposition~5, pp.~227--229]{HW}, with the transport in Proposition~\ref{prop:five-integer-marked-eye}. The null relation and its finite iteration specialize Theorem~\ref{thm:five-marking-relations}.}

\begin{proof}\label{proof:five-mark-circle-relations}
The product projections identify \(\pi_1M\) with \(\pi_1S^1=\mathbb Z\).
For both products the product formula for homotopy groups gives
\(\pi_2M=0\), since \(\pi_2S^1=0\), \(D^4\) is contractible, and
\(\pi_2S^4=0\).  Thus the two coefficient groups have the displayed
forms.  The basing action is trivial because \(\pi_1M\) is abelian and
\(\pi_2M=0\), while \(\rho\) negates each integer coefficient.
Consequently \(I_H=2A\).

Choose \(u_k\) by actual surjectivity of \(T\).
Equations \eqref{eq:five-mark-actual-null} and
\eqref{eq:five-mark-even-framing-relator} give all three assertions for
\(R_k\).  Only finitely many \(m_k\) are nonzero.  Products, inverses,
and the merger therefore construct the actual eye in
\eqref{eq:five-mark-circle-removal}; additivity of \(T\) and the
endpoint homomorphism give
\[
 T(v)=\sum_k2m_k[t^k]-\sum_km_kT(R_k)=0,
 \qquad e(v)=e(u).
\]
This resolves every even integer coefficient in these two families by
actual null relators.  Its remaining endpoint problem is the evaluation
of the resulting integer-zero eyes.
\end{proof}

\subsubsection{The residual kernel and its exact quotient maps}

Let \(J=J(M)\subseteq D\) be the full corrected Igusa relation subgroup,
with its joint-image convention \eqref{eq:five-joint-igusa-image}, and let
\(q:D\to D/J\).  The signed kernel reduction gives the following actual
homomorphism.
In the notation of \eqref{eq:five-alternate-theta-dictionary}, set
\(\Theta_6^s:=\Theta_N\), with its PL domain \(\ker\Sigma_6\); thus
\[
 \Theta_5^s=\bar j^{-1}\Theta_6^s s_5:
       \mathcal K(M)\longrightarrow D/J,
 \qquad\Theta_5^s e=q\lambda^s,
 \qquad\ker\Theta_5^s=\ker s_5.
\]
Define two groups from actual families:
\[
 U=e(N_E)\triangleleft\mathcal K(M),\qquad
 J_{\mathrm{null}}=\lambda^s(\ker e)\subseteq D.
\]
The displayed signed identity proves \(J_{\mathrm{null}}\subseteq J\)
and \(U\subseteq\ker s_5\).

\begin{theorem}[The residual exact sequence]
\label{thm:five-residual-exact-sequence}
There are canonical isomorphisms and an exact sequence
\begin{gather}
 E/(N_E R)\cong D,\qquad
 \mathcal K(M)/U\cong D/J_{\mathrm{null}},
 \label{eq:five-mark-remaining-quotient}\\
 1\longrightarrow U\longrightarrow\ker s_5
   \xrightarrow{\ \beta\ }J/J_{\mathrm{null}}
   \longrightarrow0.
 \label{eq:five-mark-remaining-exact}
\end{gather}
The map on the right is explicit: for \(x\in\ker s_5\), choose an
actual eye \(u\) with \(e(u)=x\), and set
\[
 \beta(x)=\lambda^s(u)+J_{\mathrm{null}}.
\]
The isomorphisms in \eqref{eq:five-mark-remaining-quotient} are given by
\begin{equation}\label{eq:five-mark-quotient-map-formulas}
 u(N_E R)\longmapsto\lambda^s(u),\qquad
 e(u)U\longmapsto\lambda^s(u)+J_{\mathrm{null}}.
\end{equation}
The inverse of the first sends \(d\) to \(u(N_E R)\), where \(u\) is
any actual eye with \(\lambda^s(u)=d\).  The inverse of the second sends
\(d+J_{\mathrm{null}}\) to \(e(u)U\), using the same actual choice.
\end{theorem}
\sourcecredit{The first-obstruction kernel and the signed stabilization map are those of Proposition~\ref{prop:five-kernel-reduction} and \eqref{eq:five-alternate-theta-dictionary}. The joint-image Igusa subgroup is \eqref{eq:five-joint-igusa-image}, from \citet[Theorem~8.a.2, p.~150]{Igu} on the six-dimensional base. The quotient maps and the residual sequence follow from Theorem~\ref{thm:five-marking-relations}.}

\begin{proof}\label{proof:five-mark-residual-sequence}
Since \(N_E\) is the kernel of a homomorphism and \(e\) is onto
\(\mathcal K(M)\), its image \(U=e(N_E)\) is normal in
\(\mathcal K(M)\).  The subgroup \(J_{\mathrm{null}}\) lies in \(J\)
by \(\Theta_5^s e=q\lambda^s\).  The map \(\lambda^s=p_AT\) is
surjective because both \(T\) and \(p_A\) are surjective.

The first isomorphism follows from \eqref{eq:five-mark-T-surjective},
\eqref{eq:five-mark-lambda-pT}, and Theorem~\ref{thm:five-marking-relations}.
To define a map \(D\to\mathcal K(M)/U\), choose an actual eye \(u\) with
\(\lambda^s(u)=d\) and send \(d\) to \(e(u)U\).  Two choices differ by
an element of \(\ker\lambda^s=N_E R\), whose evaluation lies in \(U\), so
this is well-defined and surjective.  Choosing a product of representative
eyes proves that the map is a homomorphism.  Its kernel is
\(J_{\mathrm{null}}\): if \(e(u)=e(v)\) for \(v\in N_E\), then
\(u*v^{-1}\in\ker e\) has coefficient \(\lambda^s(u)\); the converse
follows immediately.  This proves the second isomorphism.

For \(x\in\ker s_5\), the signed identity gives \(\lambda^s(u)\in J\).
Two representing eyes differ by an element of \(\ker e\), so \(\beta\)
is independent of the choice and is a homomorphism.  Given \(j\in J\),
surjectivity of \(\lambda^s\) provides an actual \(u\) with \(\lambda^s(u)=j\).
Its evaluation belongs to \(\ker s_5\), proving surjectivity of
\(\beta\).  Finally, \(\beta(e(u))=0\) means that there is an actual
\(w\in\ker e\) with \(\lambda^s(w)=\lambda^s(u)\).  The eye \(u*w^{-1}\)
has zero \(\lambda^s\) and the same endpoint evaluation; Theorem
\ref{thm:five-marking-relations} replaces it by an element of \(N_E\).
Thus \(\ker\beta=U\).
\end{proof}

All groups and maps in \eqref{eq:five-mark-remaining-exact} are defined by actual
eyes or actual endpoint pseudoisotopies.  In particular, the calculation
retains the unresolved group \(U=e(\ker T)\), and retains the actual
null-relation subgroup \(J_{\mathrm{null}}\).  It proves the relations
constructed above without asserting further nullity for the members of
\(N_E\).

\subsubsection{The remaining deformation in the Grassmann argument}
\label{corr:igusa-five-dimensional-equal-invariant}

\citet[Theorem~7.1, p.~23]{IguGrassmann2025} states a dimension-\(\geq5\)
exact sequence under \(\pi_2M=0\).  Theorem~7.5 of \cite[p.~27]{IguGrassmann2025} is offered as
the geometric step proving that sequence.  Its forward construction
begins with a picture representing the prescribed Grassmann value and
constructs a thimble family whose boundary is a null eye with that value.
It then transfers that nullity to the given eye by asserting that two
eyes with equal \(\operatorname{Wh}_1\) invariant deform into one another.

The equality-to-deformation statement of \citet[Lemma~1.10, p.~9]{Igu1} has hypothesis \(\dim M\geq6\).  Its proof uses
both sphere-trace dimensions being at least four.  \citet[Proposition~1.11 and discussion, p.~10]{Igu1} supplies
the integer invariant in dimensions four and five and directs the
five-dimensional discussion to Part II, listed as under revision in
\cite[p.~47, reference~I8]{IguGrassmann2025}.  \citet[Part~I, Chapter~VII, p.~229]{HW} record
the integer-framing and differently labeled linking data at the
five-dimensional indices.

The construction in Theorem~\ref{thm:five-marking-relations} works on a
specific portion of this equality-to-deformation step.  Given two actual
eyes \(u,v\) with the same \(D\)-coefficient, apply the theorem to
\(u*v^{-1}\).  It produces an actual integer-zero eye \(z\) with
\[
 T(z)=0,\qquad e(z)=e(u)e(v)^{-1}.
\]
The even framing and basing relations have thereby been removed by
explicit deformations and mergers.  The uncompleted part is the
evaluation of \(z\), including the possible differently labeled
linking information in its incidence curves.  The available stable
classification supplies no deformation of this actual five-dimensional
\(z\).  Equation \eqref{eq:five-mark-remaining-exact} records this remaining
evaluation problem by the actual image group \(U\), and also records
which corrected coefficients have actual null representatives through
\(J_{\mathrm{null}}\).

\paragraph{The disjunction bound and its explicit boundary control.}
The handle-neighborhood argument retains the following bound.
The PL disjunction theorem
\cite[Theorem~3.3]{GN} uses, for
$N^n\subset\operatorname{int}M^n$, the isomorphisms
$\pi_i(\partial N)\to\pi_i(N)$ for $i=0,1$, the relative
connectivity of $(M,N)$, and the bound
\[
             \min(2r-3,r+k-2,r+2),\qquad r\le n-4.
\]
At $n=5$, $r=1$, $k=0$, this bound is $-1$ and gives no
surjectivity on components. The improved range $r\le n-3$
explicitly requires $n>5$, as well as conditions on
$\partial M\to M$, so it is unavailable in this dimension.
The condition on $\partial N$ can also fail. For
$N=S^3\times D^2$, inclusion induces
\[
               \pi_1(S^3\times S^1)=\mathbb Z
                 \longrightarrow \pi_1(S^3\times D^2)=0.
\]
The generator $t\mapsto(x_0,e^{2\pi it})$ contracts in $N$
by $(t,u)\mapsto(x_0,(1-u)e^{2\pi it})$. This calculation
establishes the failure of that disjunction hypothesis for this
$N$. It does not construct a nonzero concordance in $\ker s_5$.

\subsection{Free abelian fundamental groups with vanishing second homotopy}
\label{sec:five-abelian-relations}

The relation-image quotient in
Theorem~\ref{thm:five-residual-exact-sequence} can be computed completely
when the fundamental group is free abelian and the second homotopy group
vanishes.  The calculation retains the integer-zero actual-eye group.

\begin{theorem}[The free abelian relation subgroup]
\label{thm:five-free-abelian-relations}
Let $M$ be a compact connected PL five-manifold, with arbitrary boundary,
such that $\pi_1M\cong\Z^r$ for finite $r$ and $\pi_2M=0$.  Then
\begin{equation}\label{eq:five-abelian-relation-groups}
 J(M)=J_{\rm null}(M)=0,\qquad
 \ker s_5=U(M)=e(\ker T),\qquad
 \operatorname{Wh}_2(\Z^r)=0.
\end{equation}
The actual signed obstruction gives an exact sequence
\begin{equation}\label{eq:five-abelian-component-sequence}
 \begin{gathered}
 1\longrightarrow U(M)\longrightarrow\pi_0P_{\rm PL}(M)
 \xrightarrow{\ \Theta_5^s\ }
 \bigoplus_{g\in\Z^r\setminus\{1\}}\mathbb F_2[g]
 \longrightarrow0,\\
 \Theta_5^s=\bar j^{-1}\Theta_6^s s_5.
 \end{gathered}
\end{equation}
The positive stabilization $s_5$ is surjective onto
$\pi_0P_{\rm PL}(M\times I)$.  The subgroup $U(M)$ in these formulas
is the full image of the integer-zero actual eyes.
\end{theorem}
\sourcecredit{The proof combines Quillen's regular-ring fundamental
theorem \cite[Section~6, Theorem~8 and corollary, p.~122]{QuillenHigher1973},
Loday's actual Laurent product splitting, assembly map, and low-degree
permutation unit \cite[Corollary~2.3.7, p.~345; Proposition~4.1.1,
Lemma~4.1.2, Proposition~4.1.4 and Theorem~4.2.2 bis,
pp.~356--358]{LodayKTheory1976}, and Igusa's Grassmann vanishing on
framed monomial linearization \cite[Section~5, pp.~17--19]{IguGrassmann2025}.}

\begin{proof}\label{proof:five-abelian-relations}
Choose an ordered basis $t_1,\ldots,t_r$ for $\pi=\pi_1M$, and write
$R_j=\Z[t_1^{\pm1},\ldots,t_j^{\pm1}]$.
These are regular noetherian rings.  The fundamental theorem and
Loday's multiplicative splitting give, for $m\ge1$, the actual maps
\begin{equation}\label{eq:five-abelian-one-laurent-map}
 \begin{gathered}
 K_m(R_{j-1})\oplus K_{m-1}(R_{j-1})
 \xrightarrow{\ \cong\ }K_m(R_j),\\
 (a,b)\longmapsto i_*a+i_*b*[t_j].
 \end{gathered}
\end{equation}
The first inverse component is evaluation $t_j\mapsto1$, which kills
the displayed second summand since $[1]=0$ in additive $K_1$ notation.
The second inverse component is the quotient by the constant-ring
summand followed by the inverse of the displayed product map on that
quotient.  This specifies the orientation of the Laurent boundary
using Loday's split injection.  At degree zero, the localization
sequence and evaluation give $K_0(R_{j-1})\cong K_0(R_j)$.

Iterating these maps in the chosen coordinate order gives, for $m=2,3$,
\begin{equation}\label{eq:five-abelian-laurent-map}
 \begin{gathered}
 \Phi_m:\bigoplus_{\substack{I\subseteq\{1,\ldots,r\}\\|I|\le m}}
 K_{m-|I|}(\Z)\xrightarrow{\ \cong\ }K_m(R_r),\\
 (a_I)_I\longmapsto
 \sum_I\iota_*(a_I)*[t_{i_1}]*\cdots*[t_{i_j}],
 \qquad I=\{i_1<\cdots<i_j\}.
 \end{gathered}
\end{equation}
The empty product is the constant-ring inclusion.  The degree-zero
case stops the iteration, so no term with $|I|>m$ occurs.  In degree
three the nonconstant terms are exactly
\[
 K_2(\Z)*[t_i],\qquad
 K_1(\Z)*[t_i]*[t_j],\qquad
 K_0(\Z)*[t_i]*[t_j]*[t_k]
 \quad(i<j<k).
\]

To compare these maps with framed bordism, let
$u:\mathbb S\to K(\Z)$ be the permutation unit, and let
\begin{equation}\label{eq:five-abelian-framed-linearization}
 \mu_{\pi,m}:\pi_m^S(B\pi_+)
 \xrightarrow{(u\wedge\mathrm{id})_*}
 h_m(B\pi;K(\Z))
 \xrightarrow{\alpha_\pi}K_m(\Z[\pi])
\end{equation}
be framed monomial linearization.  Here $\alpha_\pi$ is Loday's
assembly.  The concrete equality of these maps can be read before
group completion: linearization takes a finite labelled permutation
basis to its free $\Z[\pi]$ module and takes a labelled permutation
to its monomial matrix.  Cartesian product of labelled bases becomes
tensor product of their free modules, with the corresponding
Kronecker product of matrices.  This is the permutation unit on an
unlabelled basis, the diagonal unit $t_i$ on a labelled circle, and
Loday's external product.  Group completion gives
\eqref{eq:five-abelian-framed-linearization}.  In Igusa's Section~5
description the same monomial inclusion induces
$T(\pi)\to\operatorname{St}(\Z[\pi])$ on universal central
extensions, and hence the same degree-three map on $H_3$.

Choose the ordinary basepoint in each circle.  The section
$S^0\to S^1_+$, its collapse retraction, and its cofiber split the
suspension spectrum as $\mathbb S\vee\Sigma\mathbb S$.
Taking the ordered smash product gives
\[
 \Sigma^\infty(\mathbb T^r_+)
 \simeq\bigvee_{I\subseteq\{1,\ldots,r\}}\Sigma^{|I|}\mathbb S.
\]
Let $s_I$ denote the corresponding sphere-summand map.  Loday's
Lemma~4.1.2 sends the oriented reduced circle class to $[t_i]$;
Proposition~4.1.4 preserves the ordered external products.  Thus the
exact map on each summand is
\begin{equation}\label{eq:five-abelian-framed-product}
 \mu_{\pi,m}(s_I)_*(x)
 =\iota_*u_{m-|I|}(x)*[t_{i_1}]*\cdots*[t_{i_j}],
 \qquad x\in\pi_{m-|I|}^S(S^0).
\end{equation}
The increasing order of the indices is the same in
\eqref{eq:five-abelian-laurent-map} and
\eqref{eq:five-abelian-framed-product}, fixing the product signs.
The map $u_q:\pi_q^S(S^0)\to K_q(\Z)$ is an isomorphism for
$q=0,1,2$ \cite[pp.~357--358]{LodayKTheory1976}.

Every nonempty summand of total degree three therefore lifts under
$\mu_{\pi,3}$: lift its coefficient in degree $3-|I|\le2$, take the
ordered external product with the indicated circle classes, and
include that stable sphere summand.  In degree two this also applies
to the empty summand.  Consequently the actual subgroup equalities are
\begin{equation}\label{eq:five-abelian-k-images}
 \begin{gathered}
 K_3(\Z[\pi])=\iota_*K_3(\Z)+\operatorname{im}\mu_{\pi,3},\\
 \operatorname{im}\mu_{\pi,2}=K_2(\Z[\pi]).
 \end{gathered}
\end{equation}
The first equality retains the entire constant $K_3(\Z)$ image
separately, without asserting that the sphere unit surjects onto it.

Igusa's Proposition~5.1 and Theorems~5.7--5.9 give
$\chi_\pi\mu_{\pi,3}=0$ before reduction of the Grassmann target.
Naturality under $\{1\}\hookrightarrow\pi$
\cite[Lemma~4.1, p.~14]{IguGrassmann2025} sends the constant
$K_3(\Z)$ term into the identity-labelled $\mathbb F_2[1]$ summand.
The reduced Whitehead quotient kills that summand.  Applying the
reduced Grassmann map to the first equality of
\eqref{eq:five-abelian-k-images} therefore proves that its complete
image is zero.

The projection $\mathbb F_2\oplus\pi_2M\to\mathbb F_2$ and inclusion
in the first factor are inverse coefficient-module maps because
$\pi_2M=0$.  They induce inverse maps on the coinvariant and
identity-label quotients.  Under these maps the Postnikov component
has zero target, and the full joint $K_3$ image $J(M)$ is exactly the
reduced Grassmann image just computed.  Thus $J(M)=0$, with the same
$K_3$ argument retained in both components of the joint map.
The inclusion $J_{\rm null}\subseteq J(M)$ and
Theorem~\ref{thm:five-residual-exact-sequence} now give
$J_{\rm null}=0$ and $\ker s_5=U=e(\ker T)$.

Loday's Theorem~4.2.2 bis identifies the cokernel of
$\mu_{\pi,2}$ with the Hatcher--Wagoner group
$\operatorname{Wh}_2(\pi)$.  Its surjectivity in
\eqref{eq:five-abelian-k-images} proves
$\operatorname{Wh}_2(\Z^r)=0$.  Hence the first-obstruction kernel
is all of $\pi_0P_{\rm PL}(M)$.

Since $\pi$ is abelian and its action on $\mathbb F_2$ is trivial,
the map taking a coefficient class to its finite list of nonidentity
coefficients, with inverse inclusion of that finite sum, gives
\[
 D(M)\cong\mathbb F_2[\pi]/\mathbb F_2[1]
 \cong\bigoplus_{g\ne1}\mathbb F_2[g].
\]
Proposition~\ref{prop:five-integer-marked-eye} gives surjectivity
of the actual integer map $T$, and
$\Theta_5^se=\lambda^s=p_AT$ since $J=0$.
The signed obstruction is therefore surjective.  Its kernel is
$U$, by Theorem~\ref{thm:five-residual-exact-sequence}, and its
quotient map and inverse are explicitly
\begin{equation}\label{eq:five-abelian-quotient-maps}
 e(v)U\longmapsto\lambda^s(v),\qquad
 d\longmapsto e(v_d)U,
\end{equation}
where $v_d$ is any actual eye whose integer invariant lifts the
finite parity coefficients of $d$.  The established actual marking
relations and residual quotient prove that these choices give
inverse homomorphisms.  This proves
\eqref{eq:five-abelian-component-sequence}.

For $N=M\times I$, the bottom inclusion $j:M\to N$ and projection
$N\to M$ are homotopy inverses.  Their coefficient maps are inverse;
$\bar j$ sends $[g]$ to $[j_*g]$.
The preceding computation gives $J(N)=0$ and
$\operatorname{Wh}_2(\pi_1N)=0$.  The six-dimensional signed
realization theorem therefore makes
$\Theta_6^s:\pi_0P_{\rm PL}(N)\to D(N)$ an isomorphism.
The stabilization calculation preceding
Theorem~\ref{thm:five-residual-exact-sequence} gives
$\Theta_5^s=\bar j^{-1}\Theta_6^ss_5$.
For an arbitrary component $b\in\pi_0P_{\rm PL}(N)$, put
$d=\bar j^{-1}\Theta_6^s(b)$, lift its finite parity coefficients to
integers, and choose an actual eye $v$ realizing those integers.
Then $\Theta_6^s(s_5e(v))=\bar j d=\Theta_6^s(b)$.
Injectivity of $\Theta_6^s$ proves $s_5e(v)=b$, supplying an actual
preimage under positive stabilization.
\end{proof}

\begin{corollary}[Integer invariants of actual null eyes]
\label{cor:five-free-abelian-null-coefficients}
Under the hypotheses of
Theorem~\ref{thm:five-free-abelian-relations}, set
$A=\bigoplus_{g\ne1}\Z[g]$ and $N_E=\ker T$.  Then
\begin{equation}\label{eq:five-abelian-null-integer-image}
 \begin{gathered}
 T(\ker e)=2A,\\
 1\longrightarrow N_E\cap\ker e\longrightarrow\ker e
 \xrightarrow{\ T\ }2A\longrightarrow0.
 \end{gathered}
\end{equation}
Every actual null eye can be reduced, by a finite product of the
actual orientation-marking differences, to an integer-zero actual
null eye.  The conclusions apply in particular to $S^1\times D^4$
and $S^1\times S^4$, with labels $t^k$, $k\ne0$.
\end{corollary}
\sourcecredit{This is the actual marking construction of
Theorem~\ref{thm:five-marking-relations}, combined here with the
relation-subgroup computation in
Theorem~\ref{thm:five-free-abelian-relations}.}

\begin{proof}\label{proof:five-abelian-null-integers}
The identity $J_{\rm null}=\lambda^s(\ker e)=0$ implies
$T(\ker e)\subseteq\ker p_A=2A$.
For each $g\ne1$, choose an actual eye $u_g$ with $T(u_g)=[g]$.
The actual orientation-marking difference
\[
 r_g=u_g*(\rho u_g)^{-1}
\]
has $e(r_g)=1$ and $T(r_g)=2[g]$, by
\eqref{eq:five-mark-even-framing-relator}.
For a finite sum $a=\sum_gm_g[g]$, the finite product
$r(a)=\prod_gr_g^{m_g}$, in any chosen order, has identity endpoint
and invariant $2a$.  This proves $T(\ker e)=2A$; the exact sequence
is the restriction of $T$ to its actual domain $\ker e$.
If $e(v)=1$ and $T(v)=2a$, then
$v*r(a)^{-1}\in N_E\cap\ker e$, which is the claimed finite removal.

The universal covers of the two indicated circle products are
$\mathbb R\times D^4$ and $\mathbb R\times S^4$, so each has zero
second homotopy and fundamental group $\Z$.  Their endpoint sequence is
\[
 1\longrightarrow e(\ker T)\longrightarrow\pi_0P_{\rm PL}(M)
 \xrightarrow{\Theta_5^s}
 \bigoplus_{k\in\Z\setminus\{0\}}\mathbb F_2[t^k]
 \longrightarrow0.
\]
The actual eye $u_{t^k}$ maps to the $k$th displayed basis vector,
and $r_{t^k}$ realizes its even integer relation with identity endpoint.
The remaining subgroup $e(\ker T)$ retains all integer-zero-eye
relations; no vanishing of that subgroup is asserted here.
\end{proof}

\subsubsection{Actual null eyes and prescribed ribbon incidence}
\label{sec:five-ribbon-null-eyes}

The integer-zero subgroup in the preceding exact sequence admits the
following actual null constructions.  We first realize every prescribed
same-label oriented fusion band, then treat the whole identity-label
class, and finally construct null eyes for every finite colored ribbon
presentation on the two circle products.

Keep the compatible smoothing of the compact connected five-manifold
\(M\), with arbitrary boundary, fixed.  Put
\[
 W=M\times I,\qquad
 A_M=M\times\{0\}\cup\partial M\times I,\qquad p(x,u)=u.
\]
All functions equal \(p\) on a neighborhood of the entire spatial
boundary.  An actual marked eye \(f_t:W\to I\) starts at \(f_0=p\),
ends at a nonsingular \(f_1\), has one birth at \(t_0\), one death at
\(t_1\), and precisely one pair of Morse points of indices \((2,3)\)
between them.  It carries its birth-path marking and oriented negative
two-plane.  Gradients and intersection frames are transported from
these actual Morse data.  Use the maps of
Proposition~\ref{prop:five-integer-marked-eye},
\[
 e:E(M)\longrightarrow\mathcal K(M),\qquad
 T:E(M)\longrightarrow
 A=((\mathbb Z\oplus\pi_2M)[\pi_1M])/((\mathbb Z\oplus\pi_2M)[1]).
\]
In an intermediate level \(N\), the upper attaching sphere is
\(Q=S^2\), and the lower belt sphere is \(P=S^3\), with its normal
two-frame.  Write
\[
 X=Q\times(t_0,t_1),\qquad \mathcal J=J_{\rm op}\sqcup L
\]
for the incidence trace, its distinguished open component of label
\(1\), and its finite closed framed link.  For the sublink \(L_g\)
of label \(g\), its integer coefficient is
\begin{equation}\label{eq:five-ribbon-integer-coefficient}
 m_g=\sum_{C\subset L_g}\operatorname{fr}(C)
       +2\sum_{\{C,D\}\subset L_g}\operatorname{lk}(C,D).
\end{equation}
All deformations below preserve the birth-path marking, the oriented
negative plane, the full fixed spatial collar, and the original function
data near the parameter endpoints.

\paragraph{Prescribed oriented fusion.}
An oriented fusion band is a smooth embedded rectangle
\(b:[-1,1]^2\hookrightarrow X\), with opposite attaching edges on
two distinct components \(C_1,C_2\) of \(L\), with interior disjoint
from the entire incidence set, and with orientations extending over
oriented band surgery.  All its data lie in a compact subset of \(X\).
Denote the specified surgery by \(L_b\).

\begin{proposition}[Prescribed oriented fusion for actual eyes]
\label{prop:five-prescribed-band}
For every actual marked eye and every such prescribed band joining
components of the same label \(g\), there is an actual deformation
realizing \(L\mapsto L_b\), with a specified ambient comparison in
\(X\) fixed near its ends.  The endpoint function \(f_1\) remains
exactly fixed.  The incoming intersection frames are transported and
induce the outgoing frame through the actual framed saddle.  For the
new component \(C_b\),
\begin{equation}\label{eq:five-ribbon-band-framing}
 \operatorname{fr}(C_b)=\operatorname{fr}(C_1)
       +\operatorname{fr}(C_2)+2\operatorname{lk}(C_1,C_2).
\end{equation}
For every other closed component \(D\), of any label,
\begin{equation}\label{eq:five-ribbon-band-linking}
 \operatorname{lk}(C_b,D)
       =\operatorname{lk}(C_1,D)+\operatorname{lk}(C_2,D).
\end{equation}
The component \(C_b\) has label \(g\).  The complete invariant \(T\),
including its \(\pi_2M\)-coefficients, and the actual endpoint component
are unchanged.  Formula~\eqref{eq:five-ribbon-band-framing} uses the
induced output frame; no independent output twist is prescribed.
\end{proposition}
\sourcecredit{Hatcher--Wagoner give incidence-isotopy realization and
same-label surgery in \citet[Part~I, Chapter~V, Corollary~1.6, p.~178;
Chapter~VII, Lemma~2 and its proof, pp.~222--223]{HW}.  The prescribed-arc
Whitney model and its partial-frame extension are
\citet[Theorem~6.6, p.~71; Lemma~6.7 and the supported map, pp.~73--74;
Lemma~6.13 and its proof, pp.~80--83]{BVsfMilnor1965}.
The actual marked invariant is \citet[Definition~1.9 and
Proposition~1.11, pp.~9--10]{Igu1}.}

\begin{proof}\label{proof:five-prescribed-band}
\emph{Dimension and relative hypotheses.}
The base dimension is \(\dim M=5\), the cylinder dimension is six,
and every intermediate level has dimension five.  Every use of
Hatcher--Wagoner V.1.6 has
\[
 q=2,\qquad m=5,\qquad q=m-3.
\]
The attaching handle supplies a trivial normal bundle of rank three,
and hence the required nonzero section.  More generally a rank-three
bundle over a two-sphere has a section because
\(\pi_0(S^2)=\pi_1(S^2)=0\), so its section extends over both
skeleta.  All parameter intervals below are compact subintervals of
\((t_0,t_1)\).  Make the data stationary on small collars of their
ends and extend by the original data.  This gives the relative
construction used throughout.

\medskip\noindent\emph{The exact map from sphere deformations to actual eye data.}

Here is an explicit implementation of the comparison used in the proof.
In a compact interval of Morse parameters choose a regular slab below
the upper critical level, disjoint from the lower critical point.
Give it coordinates \(N\times[0,1]_z\), with the negative gradient
initially vertical and with \(f=c-\delta z\), \(\delta>0\).  A smooth
ambient isotopy \(F_\theta\) of \(N\), compactly supported in its
interior, is implemented by
\[
 \Psi(y,z)=(F_{\rho(z)}(y),z),\qquad
 w=\Psi_*(\partial_z),
\]
where \(\rho=0\) near \(z=0\) and \(\rho=1\) near \(z=1\).  If
\(Y_\theta=\partial_\theta F_\theta\circ F_\theta^{-1}\), this is
\[
 w(y,z)=\partial_z+\rho'(z)Y_{\rho(z)}(y),\qquad df(w)=-\delta<0.
\]
Thus \(w\) is a negative gradient-like field, equals the original field
near both slab boundaries, and has downward holonomy \(F_1\).
Inverting \(F_\theta\) gives the inverse holonomy when required.
Use \(v=-w\) for the convention \(df(v)>0\).

For a parameterized sphere deformation, smooth parameterized isotopy
extension supplies \(F_{s,t,\theta}\) with
\[
 F_{s,t,0}=\mathrm{id},\qquad
 F_{s,t,1}H_{0,t}(Q)=H_{s,t}(Q).
\]
The displayed slab construction with \(F_{s,t,\theta}\) implements
it on the actual eye.  The belt sphere below the slab stays fixed.
Normal frames are carried by the differential of these maps.
The construction is stationary for \(t\) near \(t_0,t_1\) and outside
the chosen compact spatial support.  Consequently the function data
at \(t=0,1\), the birth and death germs, and the full fixed spatial
collar remain unchanged.  This explicitly realizes the sphere/eye
comparison used below; it does not identify their spaces without a map.

\medskip\noindent\emph{The complement condition in dimension five.}

Milnor's theorem for a surface \(Q\) and a three-manifold \(P\) in a
five-manifold requires
\[
 \pi_1(N\setminus P)\longrightarrow\pi_1(N)
 \quad\hbox{to be injective}.
\]
It holds for the actual belt sphere in an eye, as follows.
Let \(N_-\) be a regular level below the index-two point.
The lower handle is attached along a circle \(a\subset N_-\).
Following the lower point from its local birth gives a continuous
family of attaching circles from the standard null-homotopic one.
There is no other lower handle in this eye.  Hence \(a\) remains
null-homotopic in \(N_-\).

In the handle coordinates the new portion of the intermediate level is
\(D^2\times S^3\), and its belt sphere is \(\{0\}\times S^3\).
Removing that sphere leaves
\((D^2\setminus\{0\})\times S^3\), which is the radial continuation of
the deleted attaching-circle neighborhood.  Gradient flow below the
handle, followed by this radial continuation, gives the usual
identification
\[
 N\setminus P\ \cong\ N_-\setminus a.
\]
For fundamental groups the same conclusion follows from the indicated
product pieces and van Kampen.  Since \(a\) has codimension four,
a loop and a null-homotopy of a loop can be perturbed away from it:
the relevant inequalities are \(1+1<5\) and \(2+1<5\).
Thus \(\pi_1(N_-\setminus a)\to\pi_1(N_-)\) is an isomorphism.
The surgery producing \(N\) adds the relation represented by \(a\)
to \(\pi_1(N_-)\).  That relation is trivial.  Consequently
\[
 \pi_1(N\setminus P)\ \xrightarrow{\ \cong\ }\ \pi_1(N)
       \ \cong\ \pi_1(N_-).
\]
The construction takes place in the interior.  Passing from a compact
level to its interior does not change these groups, using a collar.
This proves the required complement assertion also when \(M\) has
boundary.

\medskip\noindent\emph{A prescribed oriented band is an actual Whitney surgery.}

Let \(b:[-1,1]^2\hookrightarrow X\) be an oriented fusion band,
attached along its edges \(x=-1\) and \(x=1\) to distinct components
\(C_1,C_2\) of equal label \(g\).  Its interior is disjoint from the
entire incidence link and from \(J_{\rm op}\).  Choose a compact tubular
neighborhood of the band disjoint from \(J_{\rm op}\), from the parameter-end
collars, and from the fixed spatial data under the realization above.

\paragraph{Flattening, with the attaching link moved.}
After extending the band slightly across its boundary, choose
\(\epsilon>0\) and put
\[
 c_s=1-s(1-\epsilon),\qquad b_s(x,y)=b(c_sx,c_sy).
\]
These are embedded disks.  Relative isotopy extension extends this
disk isotopy to an ambient isotopy of \(X\) supported in the chosen
neighborhood.  The attaching link arcs move by that same isotopy.
Choose \(\epsilon\) small enough that the last disk lies in one
coordinate chart.  It can be straightened by the Taylor homotopy
from its coordinate expression to its derivative at its center:
on the compact rectangle the derivative error can be made smaller
than half the least singular value of the linear embedding.
That inequality makes every intermediate map injective and immersive.
Isotopy extension again gives an ambient isotopy.
Finally an orientation-preserving linear rotation and a small
rescaling put the band in the form
\[
 b_{\mathrm{std}}(x,y)=(c(x),\,t_*+\delta y),
 \qquad -1\le x,y\le1,
\]
where \(c\) is an embedded arc in \(Q\) and \(\delta>0\).
Write \(\phi_s\), \(0\le s\le1\), for the concatenated smooth ambient
isotopy, with \(\phi_0=\mathrm{id}\) and \(\phi=\phi_1\).
The closed link, all future bands, and all their frames are carried
by \(\phi_s\).

The band core is in the slice \(t=t_*\), whereas the attaching edges
are transverse to that slice.  The whole band is not placed inside a
time slice.  This distinction is essential for obtaining two
transverse intersection points.  The opposite oriented attaching
edges give points with signed labels \(+g,-g\).  After an arbitrarily
small relative perturbation, the remaining intersections in this
slice are finite and transverse.

Apply Hatcher--Wagoner V.1.6 to the incidence isotopy
\(\phi_s(\mathcal J)\), and implement its sphere deformation by the
regular-slab map above.  This gives actual eye data whose incidence
is \(\phi(\mathcal J)\), with exactly the carried frames.

\paragraph{Specified core and the Whitney model.}
Choose the Whitney arc \(C=c([-1,1])\subset Q\) in the indicated
slice.  Choose an arc \(C'\subset P=S^3\) connecting the two
intersection points and missing the other finitely many
intersections.  The signed label calculation gives
\[
 [C\cup C']=g\,g^{-1}=1\quad\hbox{in }\pi_1(N).
\]
The chosen \(C\) is allowed: both spheres are simply connected, so
changing the paths within them does not alter this label calculation.
The complement isomorphism proved above supplies the additional
hypothesis of Milnor's Theorem 6.6.

Milnor's Lemma 6.7 starts with these specified arcs and gives an
embedding
\[
 \Phi:U\times\mathbb R\times\mathbb R^2\hookrightarrow N
\]
such that \(Q\) is the product of one planar arc with
\(\mathbb R\times0\), while \(P\) is the product of the other planar
arc with \(0\times\mathbb R^2\).  We restrict to a sufficiently small
compact product neighborhood.  The one tangential vector in \(Q\)
is chosen to agree with the normal to the transported trace band.
It can be extended over the Whitney disk: the extension space in
Milnor's Lemma 6.13 is
\[
 V_1(\mathbb R^3)=S^2,\qquad \pi_1(S^2)=0.
\]
Along the specified arc its orientation agrees with the oriented
band germ.  A change in the positive scale of this vector merely
changes the width of the same band.  Thus the standard model has the
prescribed band germ, including its normal direction.

For completeness, the actual supported Whitney map in these
coordinates is
\[
 \Psi_\rho\bigl(\Phi(z,\xi,\eta)\bigr)
  =\Phi\bigl(G_{\rho\,\omega(\xi,\eta)}(z),\xi,\eta\bigr),
\]
and it is the identity off this product neighborhood.
Here \(G_\theta\) is the planar Whitney isotopy, stationary near
\(\partial U\), and \(\omega=1\) on a smaller transverse disk and
\(\omega=0\) outside a larger one.  This is the map on Milnor
p.~74.  It fixes a neighborhood of every other intersection.

Extend the model smoothly over a small \(t\)-interval about \(t_*\).
The prescribed arcs and their neighborhoods extend there by
transversality; compactness of the disk gives one common interval.
Choose a smooth bump \(\chi(t)\), supported in that interval, with
unique nondegenerate maximum \(\chi(t_*)=1\), and apply the Whitney
isotopy with strength \(s\chi(t)\).
The planar model may be chosen so that the local incidence equations
are
\[
 z=0,\qquad x^2=1-2s\chi(t).
\]
At \(s=0\) these are the two vertical attaching arcs.
At \(s=1\) the upper two ends join each other and the lower two ends
join each other, exactly the oriented band surgery.
In the total four-dimensional parameter domain \((x,z,t,s)\) the
incidence surface is smooth, since the derivative with respect to
\(s\) is nonzero at its saddle.  Its projection to \(s\) has the
standard saddle at \(x=0,t=t_*,s=1/2\).
Outside the chosen neighborhood the original incidence is unchanged.
The regular-slab construction realizes this family on the actual
eye, with \(f_1\) fixed.

\paragraph{Incoming and outgoing frames.}
Let \(\sigma=(\sigma_1,\sigma_2)\) be the actual normal frame of \(P\).
For the full transverse map
\[
 \mathcal H:Q\times I_t\times I_s\longrightarrow N,
\]
the incidence surface \(\mathcal S=\mathcal H^{-1}(P)\) has the
explicit normal-bundle comparison
\[
 \nu\mathcal S\ \xrightarrow[\ D\mathcal H\ ]{\ \cong\ }
          \mathcal H^*(\nu P).
\]
Pulling back \(\sigma\) gives its normal two-frame.
It restricts to the transported incoming intersection frames and
induces the outgoing frame.  This argument does not replace the
actual frame by a planar coordinate frame.  Any matrix relating
those two frames is itself pulled back over the whole surface.
There is therefore no independently chosen outgoing twist.
The trajectory map \(\mathcal S\to\Omega M\), formed using the
unchanged birth marking and critical arcs, extends the incoming
label maps.  It takes this connected pair of pants to the component
of \(\Omega M\) labelled \(g\).  The new component has that label.

\paragraph{Inverse flattening.}
The resulting link is \(\phi(L_b)\).  Use the explicit ambient path
\[
 \widehat\phi_s=\phi_{1-s}\circ\phi^{-1},
 \qquad 0\le s\le1.
\]
It begins at the identity and ends at \(\phi^{-1}\).  Its action on
the new link is \(\phi_{1-s}(L_b)\).
Apply V.1.6 and the regular-slab construction once more.
This returns the incidence exactly to the prescribed band surgery
in the original trace coordinates, carrying the new normal frame
by \(D\widehat\phi_s\).  The derivative products
\(D\phi^{-1}D\phi\) cancel on every unchanged piece.  All future
bands return to their original positions.
This proves the proposition, with its explicit
forward and inverse comparison maps and with endpoint function
exactly fixed.

\medskip\noindent\emph{Every integer and linking term in the band relation.}

Embed the compact trace region in an oriented \(S^3\).
For a framed same-label sublink \(L_g\) and its framing push-off
\(L_g'\),
\[
 m_g=\operatorname{lk}(L_g,L_g')
     =\sum_i\operatorname{fr}(C_i)
          +2\sum_{i<j}\operatorname{lk}(C_i,C_j).
\]
The framed incidence surface above is a pair of pants for the two
joined components and annuli for all unchanged components.
A small normal push-off of this entire surface is disjoint from
it.  The boundary linking/intersection formula in \(S^3\times I_s\)
therefore gives
\[
 \operatorname{lk}(L_{g,\mathrm{out}},
                    L_{g,\mathrm{out}}')
  =\operatorname{lk}(L_{g,\mathrm{in}},
                    L_{g,\mathrm{in}}').
\]
One can obtain this formula directly by capping the incoming and
outgoing boundaries with Seifert surfaces: the difference of the
two boundary linking numbers is the intersection with the normal
push-off, which is zero.  The transported trajectory map takes the pair of pants to
\(\Omega_gM\).  Its oriented boundary relation gives addition in
\(H_1(\Omega_gM;\mathbb Z)=\pi_2M\), using the fixed marking and the
same translation of the loop-space component throughout.  This proves
equality of the full \(\pi_2M\)-coefficient.  Together with the
self-linking calculation it tracks every term of \(T\).

For an unchanged component \(D\), regardless of label, the oriented
band is a two-chain in \(X\setminus D\) with boundary
\(C_b-C_1-C_2\), after smoothing the corners.  Bilinearity of the
linking pairing gives
\[
 \operatorname{lk}(C_b,D)
       =\operatorname{lk}(C_1,D)+\operatorname{lk}(C_2,D).
\]
Subtract these equal terms from the whole-sublink formula above.
All the remaining terms yield
\[
 \operatorname{fr}(C_b)
       =\operatorname{fr}(C_1)+\operatorname{fr}(C_2)
                    +2\operatorname{lk}(C_1,C_2).
\]
These identities include links whose band runs around other
components.  No assertion that a nonzero pairwise linking number
between distinct labels can be removed follows from them.

The construction fixes the endpoint function exactly; hence it fixes
its actual endpoint component as well.  Every normal frame used above
is the pullback of the existing belt frame along the actual incidence
surface.  Its restrictions are the transported input frames and the
induced output frame in the proposition.
\end{proof}

\begin{theorem}[Actual nullity of the identity-label class]
\label{thm:five-identity-label-null}
Every actual marked \((2,3)\)-eye on the compact connected five-manifold
\(M\) whose closed incidence components all have label \(1\) has
actual endpoint smoothly isotopic to the identity relative to \(A_M\).
This includes the empty closed link and permits arbitrary knotting of
its closed components and distinguished open component, arbitrary
integer framings, and arbitrary \(\pi_2M\)-coefficients.
Its invariant \(T\) is zero, and its endpoint relation is realized by
an actual deformation followed by an explicit endpoint isotopy.
Under the already-proved comparison \(\kappa_M\), its compatible PL
endpoint is the identity component as well.
\end{theorem}
\sourcecredit{The absorption of a closed identity-labelled component
into the distinguished open component is explicit in
\citet[Part~I, Chapter~VII, Lemma~2, pp.~222--223]{HW}; the
dimension-five two-Whitney crossing change is the displayed local
step on p.~219 of the same work.  Parametric Morse cancellation is
\citet[Part~I, Chapter~V, Proposition~1.1 and its comparison,
pp.~172--174]{HW}.  The extension here to the complete identity-label
class on an arbitrary fundamental group uses the checked local label,
complement and frame calculations in
Proposition~\ref{prop:five-prescribed-band}.}

\begin{proof}\label{proof:five-identity-label-null}
Suppose all closed components have label \(1\).  For each such
component, Hatcher--Wagoner VII.2 joins it by an actual Whitney
surgery to the distinguished open component, which also has
label \(1\).  Its proof expressly includes this case on p.~223.
Choose the arc on the surface away from the finite other
intersections and use compact parameter support.  Each surgery
reduces the number of closed components by one.  Thus finitely
many surgeries leave only the distinguished arc.  The incoming
frames and trajectory maps are carried throughout; no zero
framing or zero \(\pi_2M\) assumption was made.

The remaining arc can be knotted in \(S^2\times(t_0,t_1)\).
Choose a point of \(S^2\) missed by its projected one-dimensional
image; after a small generic perturbation this exists.
The arc then lies in \(\mathbb R^2\times(t_0,t_1)\) with standard
ends.  A finite generic planar diagram of this smooth tame arc
can be made descending by finitely many crossing changes.
Following the arc from one end then removes the crossings by
ambient isotopy and gives the standard vertical arc.
Each required crossing change is the two-Whitney procedure
drawn on Hatcher--Wagoner p.~219.  It is supported in a small
ball around the indicated strands; away from those balls use
V.1.6 to realize the ambient isotopies.
Every strand here belongs to the identity-labelled distinguished
component.  The Whitney loops have trivial label, and the
dimension-five complement condition has already been checked.
The local move thus applies without an assumption that all
loops in \(M\) are trivial.

There is now precisely one connecting trajectory for each
\(t_0<t<t_1\), with the prescribed standard data near the ends.
Hatcher--Wagoner V.1.1 cancels the eye as a parameter family,
relative to the spatial boundary and the parameter endpoints.
The result is a nonsingular family \(g_t\) with
\[
 g_0=p,\qquad g_1=f_1.
\]
This is the actual geometric conclusion.  The explicit endpoint
isotopy in the following construction turns it into \(e(u)=1\).
The separate coefficient statement \(T(u)=0\) follows directly
because the entire closed link lies in the identity-labelled
summand killed in the definition of its target.

\medskip\noindent\emph{A time-dependent endpoint flow.}
For the nonsingular family \(g_t\) produced above, choose a metric
and define
\[
 Z_t=-\frac{\partial_t g_t}{\|\nabla g_t\|^2}\nabla g_t .
\]
It is a smooth vector field and is zero on the fixed
spatial collar.  Compactness gives its flow \(\varphi_t\)
for \(0\le t\le1\).  Differentiation gives
\[
 \frac{d}{dt}\,g_t(\varphi_t(x))=0,\qquad
 g_t\varphi_t=p.
\]
Consequently \(G_t=\varphi_t^{-1}\) is an actual
boundary-fixed path with \(G_0=\mathrm{id}\) and
\(pG_t=g_t\).  For any endpoint \(F\) of the original
eye, \(pF=g_1=pG_1\), so
\[
 B=FG_1^{-1},\qquad pB=p.
\]
Write \(B(x,u)=(b_u(x),u)\) and contract it by
\(B^{(s)}(x,u)=(b_{(1-s)u}(x),u)\), with explicit inverse
\[
 (B^{(s)})^{-1}(x,u)=(b_{(1-s)u}^{-1}(x),u).
\]
The path \(B^{(s)}G_1\) joins \(F\) to \(G_1\).
Concatenate it with \(G_{1-s}\), and smooth the
parameter at the join using a stationary
reparameterization.  The inverses on its two portions are
\(G_1^{-1}(B^{(s)})^{-1}\) and \(G_{1-s}^{-1}\), respectively.
Writing \(\Phi(t,s;z)\) for the two-time flow of \(Z_t\), the
latter is \(G_t^{-1}(z)=\Phi(t,0;z)\), while
\(G_t(z)=\Phi(0,t;z)\).  This gives an explicit smooth isotopy
from \(F\) to the identity, fixing bottom
and full side at every parameter.  For the already-proved endpoint comparison \(\kappa_M\), the exact
last map is
\[
 e(u)=\kappa_M([F]_{\mathrm{Diff}})
     =\kappa_M([\mathrm{id}]_{\mathrm{Diff}})
     =[\mathrm{id}]_{\mathrm{PL}}.
\]
Thus the compatible-PL endpoint relation follows
from the actual smooth isotopy through the specified
comparison map.

\medskip\noindent\emph{A second explicit height trivialization.}
The separate reconstruction gives another full map from the same
nonsingular path to actual endpoint trivializations.  Choose smooth
vector fields \(V_t\) with
\(dg_t(V_t)=1\), equal to \(\partial_u\) on the full fixed spatial
collar, and \(V_0=\partial_u\).  Normalized gradients for a product
metric there, extended by a partition of unity, give these fields;
the affine condition \(dg_t(V_t)=1\) survives the extension.  Define
\begin{equation}\label{eq:five-ribbon-height-trivialization}
 \begin{split}
 H_t(x,u)&=\operatorname{Fl}^{u}_{V_t}(x,0),\\
 H_t^{-1}(z)&=
 \left(\operatorname{pr}_M\operatorname{Fl}^{-g_t(z)}_{V_t}(z),g_t(z)\right).
 \end{split}
\end{equation}
Height changes at speed one.  The side is invariant, and compactness
prevents escape before the required height is reached.  Thus these
flows exist for the indicated times, the displayed maps are mutually
inverse, and \(g_tH_t=p\).  They fix bottom and full side, with
\(H_0=\mathrm{id}\).  Taking \(G_t=H_t^{-1}\) gives
\(pG_t=g_t\), so the same exact factorization
\(B=FG_1^{-1}\) and contraction above again supply the endpoint
isotopy.  This retains both explicit constructions of the component
map.
\end{proof}

\paragraph{Finite colored ribbon presentations.}
Take an oriented unlink \(U_1\sqcup\cdots\sqcup U_r\) in a
three-ball.  Give \(U_j\) label \(t^{k_j}\), where every \(k_j\)
is a nonzero integer, and framing zero.  Labels may repeat.  Choose
finitely many disjoint oriented bands, whose interiors avoid the
unlink, whose incidence graph is a forest, and whose edges join
vertices with the same label.  Equivalently, the bands can be ordered
so that each joins distinct current components of the same label.
The specified result is \(L_{\mathcal B}\).  Empty forests and the
empty unlink are included.  A tree with one final component is a
specified ribbon-knot presentation.

\begin{theorem}[Actual ribbon null eyes with nonidentity labels]
\label{thm:five-ribbon-null-eyes}
For each \(M=S^1\times D^4\) and \(M=S^1\times S^4\), and for
every finite colored ribbon presentation \(\mathcal B\) just defined,
there is an actual marked \((2,3)\)-eye such that:
\begin{enumerate}
\item its final function is exactly \(p\), its distinguished open
      incidence component is standard, and its closed incidence link
      is precisely \(L_{\mathcal B}\) in a ball disjoint from that
      arc, with the specified labels;
\item every final component has the induced zero framing, all pairwise
      linking numbers of distinct final components are zero, and
      \(T=0\);
\item its actual endpoint is isotopic to the identity relative to
      bottom and full side by an explicit smooth path with explicit
      inverses; its actual incidence movie reverses to a finite
      collection of symmetric null excursions.
\end{enumerate}
For every \(k\ne0\), this includes an actual null eye with one closed
incidence component equal to the nontrivial square knot
\(3_1\#\overline{3_1}\), with label \(t^k\) and framing zero.
The assertions give actual representatives and actual deformations
for every specified presentation.
\end{theorem}
\sourcecredit{The identical-disk, identical-frame specialization of
\citet[Part~I, Chapter~VII, Proposition~5 and its construction,
pp.~227--228]{HW}, combined with actual index reversal, supplies the
symmetric labelled seed.  The marked merger and symmetric-eye identity
are \citet[Definition~1.5, Lemma~1.6 and Definition~1.9,
pp.~6--9]{Igu1}.  The specific square-knot band presentation is
\citet[\S\S1.5--1.6 and Figure~1.1, p.~4]{C7Q4JuhaszMillerZemke2020};
no Floer-theoretic assertion is used.}

\begin{proof}\label{proof:five-ribbon-null-eyes}
\emph{Symmetric zero-framed seeds with arbitrary nonidentity label.}
Fix \(g\ne1\).  Use the middle configuration of
Hatcher--Wagoner VII.5 with intersections \(1,g^{-1},-g^{-1}\),
in dimension \(n=5\), lower index \(i=3\).  Its range is satisfied:
\[
 3\le i=3\le n-2=3.
\]
Choose one framed Whitney cancellation of the last two points.
On the first half of the eye run its inverse, after a standard
birth; on the second half run precisely the same cancellation
backwards in parameter, followed by the reversed birth.
Choose stationary collars before reflection to make the joined
family smooth.  Thus both the functions and chosen gradient
data are symmetric:
\[
 f_t=f_{1-t},\qquad f_0=f_1=p.
\]
This is the symmetric identity of Igusa I.1.6, by its actual
construction, before computing any invariant.

Apply the exact index reversal
\[
 \begin{gathered}
 R_M(x,u)=(x,1-u),\qquad f_t^\vee(x,u)=1-f_t(R_M(x,u)),\\
 v_t^\vee(x,u)=-D R_M^{-1}\bigl(v_t(R_M(x,u))\bigr).
 \end{gathered}
\]
The differential identity
\(df_t^\vee(v_t^\vee)=df_t(v_t)>0\) verifies the gradient convention.
The reversal takes indices \((3,4)\) in the six-dimensional
cylinder to \((2,3)\), preserves the full fixed boundary,
preserves symmetry, and leaves \(f_0^\vee=f_1^\vee=p\).
A trajectory and its critical-arc closing path are reversed,
so its group element is inverted.  The resulting closed
component therefore has label \(g\).  For the based marking,
prepend the vertical segment at the fixed basepoint to the
reflected old marking.  That segment projects to a constant
path in \(M\), so this comparison induces exactly inversion
on the displayed \(\pi_1M\) label, with no unspecified
basepoint conjugation.

In the lower-index trace the two extra trajectories are born
and die along the same chosen arc on the two-sphere.  They form
the boundary of the small rectangular disk swept by that arc
and the interval between the two mirrored cancellations.
After rounding the corners this is an unknot in a ball.
The normal frame is carried forward along exactly the same
framed Whitney data that are carried backwards on the other
half.  Their rotations cancel; equivalently the frame extends
over the displayed rectangular disk as the untwisted disk
frame.  Its integer framing is zero.  The two disk maps used
for the loop-space class are the same with opposite
orientations, so their \(\pi_2M\) difference is also zero.
In local coordinates on this disk, the rounded trace has the form
\[
             y=0,\qquad x^2+(t-t_c)^2=\epsilon^2.
\]
The normal trivialization here is chosen to extend the actual frame
transported over the disk.  Its transverse vector is constant in the
\(y\)-direction, and its push-off has linking zero.  Thus the framing
is the integer zero, not merely a vanishing parity.

There is a second check using the already-proved integer homomorphism.
Symmetry first proves that the actual seed is the group identity.
It has exactly one closed component with label \(g\ne1\).
Consequently \(T=0\) forces that sole surviving labelled coefficient,
including its integer framing and \(\pi_2M\)-part, to vanish.
The actual nullity was established before this coefficient check.

For the two manifolds in the theorem the labels \(g=t^k\)
have concrete interior representatives.  In
\(S^1\times B^4\subset\operatorname{int}M\), choose \(r>0\)
small and use
\[
 s\longmapsto
 \bigl(e^{2\pi i k s},\,r\cos(2\pi s),\,r\sin(2\pi s),\,0,\,0\bigr),
 \qquad s\in\mathbb R/\mathbb Z.
\]
The fiber circle makes this an embedding for every integer \(k\).
A chosen whisker to its initial point fixes the based label.
Choose the inverse loop for the pre-reversal construction.
Its compact tubular neighborhood and the handle neighborhoods
lie in the interior, so the construction fixes the full side
also for \(S^1\times D^4\).
\medskip\noindent\emph{Finite colored ribbon presentations on the two examples.}

Both \(S^1\times D^4\) and \(S^1\times S^4\) have
\[
 \pi_1M=\langle t\rangle,\qquad \pi_2M=0.
\]
For the second assertion, lift a sphere to the universal cover:
the covers are respectively \(\mathbb R\times D^4\) and
\(\mathbb R\times S^4\), and \(\pi_2S^4=0\).

Take the finite colored unlink of the statement.  For each
component make one symmetric seed with its assigned label.
Place their parameter supports in separated intervals and
use endpoint representatives \(F_j=\mathrm{id}\).  Igusa's
actual merger then has endpoint height exactly \(p\).
In the merger coordinates the changed functions are supported
near the joining path of the critical points between those
intervals; the closed incidence components remain the
disjoint union, as stated in Definition 1.9.
Choose these joining neighborhoods disjoint from the finitely
many compact incidence neighborhoods.  The closed curves
therefore lie in disjoint three-balls in the resulting trace.
They form the prescribed split zero-framed unlink; an ambient
isotopy of the trace gives any chosen placement of that unlink.
Apply V.1.6 to this last isotopy.
The principal trajectory is unique in each merging window and
is a graph in the remaining seed windows.  A fiberwise
parameterization of \(Q\) following that point makes its
whole trace \(\{q_0\}\times(t_0,t_1)\).  This carries the
closed three-balls along and makes the asserted distinguished
open component standard before any bands are performed.

Order the bands in the forest.  At each step the endpoints
lie on distinct current components with equal labels, since
the graph is acyclic and constant-labelled on its trees.
Apply the prescribed-band construction.  Its inverse
flattening returns every unperformed band to its original
position, so the next specified band is still the specified
one.  Finite iteration gives precisely \(L_{\mathcal B}\).
The endpoint height has remained \(p\) in every step.

Initially each individual framing and each pairwise linking
number is zero.  The two exact formulas above show
inductively that both assertions remain true after every
fusion.  Therefore every final component has framing zero
and every pair of distinct final components has linking
number zero.  Since \(\pi_2M=0\), every coefficient of \(T\)
is zero.  Reversing the finite actual band deformations,
then reversing the actual mergers, returns to the symmetric
seeds.  This is an actual null movie for the constructed
representative, in addition to the direct endpoint path below.

For the concrete knot, use the one-band presentation of
\(3_1\#\overline{3_1}\) in
\citet[\S\S1.5--1.6 and Figure~1.1, p.~4]{C7Q4JuhaszMillerZemke2020}.  Assign both initial unlink components the
same label \(t^k\), \(k\ne0\).
The result is a single component with that label and framing
zero.  Its knotting is nontrivial: a standard genus-one
Seifert surface of the trefoil has matrix
\[
 V=\begin{pmatrix}1&0\\-1&1\end{pmatrix},
 \qquad \det(V-zV^{\mathsf T})=z^2-z+1.
\]
Boundary connected sum with the reflected surface has
block matrix \(V\oplus(-V^{\mathsf T})\).  Its Alexander
polynomial is therefore, up to a unit,
\((z^2-z+1)^2\), whereas the unknot has polynomial \(1\).
This proves that the displayed null eye carries a
nontrivial knot.

If there are no bands, the proof gives the split seeds.
If there is one vertex, it gives one zero-framed unknot.
If there are no vertices, take the standard symmetric eye.
Only finite presentations are asserted, so all supports
have a common compact containment away from the fixed
collars.  Repeated or negative exponents cause no change
in the argument.  The case \(k=0\) is covered instead by
the identity-label theorem, with its unrestricted framings.

\medskip\noindent\emph{The explicit endpoint path and its inverse.}
Every ribbon eye just constructed has \(f_1=p\).  Any actual endpoint \(F\) satisfying
\(pF=p\) is level-preserving, so
\[
 F(x,u)=(F_u(x),u),\qquad F_0=\mathrm{id}_M,\qquad
 F_u|_{\partial M}=\mathrm{id}_{\partial M}.
\]
The endpoint contraction and its inverse are
\[
 F^{(s)}(x,u)=\bigl(F_{(1-s)u}(x),u\bigr),\qquad
 (F^{(s)})^{-1}(x,u)
       =\bigl(F_{(1-s)u}^{-1}(x),u\bigr).
\]
They are jointly smooth in all variables; parameterized
inversion follows either from the displayed fiber
diffeomorphisms or the inverse function theorem.
For every \(s\), the bottom is fixed since \(F_0=\mathrm{id}\),
and the full side is fixed since every \(F_v\) fixes
\(\partial M\).  At \(s=0\) this is \(F\); at \(s=1\)
it is the identity.  This proves the claimed actual
endpoint relation without a coefficient argument.

The compatible PL conclusion is obtained by the same established
comparison \(\kappa_M\) as in
Theorem~\ref{thm:five-identity-label-null}:
\(e(u)=\kappa_M([F])=\kappa_M([\mathrm{id}])=1\).
\end{proof}

\paragraph{Scope in the remaining kernel.}
Theorem~\ref{thm:five-identity-label-null} covers every actual eye
whose closed components have identity label, with its unrestricted
framing and sphere-class data.  Theorem~\ref{thm:five-ribbon-null-eyes}
gives actual representatives and reverse movies for every specified
finite colored ribbon forest on the two indicated bases.  These
constructed classes lie in \(\ker T\cap\ker e\).  A relation from
every other element of \(\ker T\) to one of these representatives
has not been constructed here.  The remaining group
\(U=e(\ker T)\) in the preceding exact sequence therefore retains
its full quantified scope.

\paragraph{Sources.} The results cited above are used at their stated dimensions and with their boundary and framing hypotheses.  In particular,
Hatcher--Wagoner's letter \(n\) is the base dimension; their
three-intersection seed is used at \(n=5,i=3\), followed by the
explicit six-dimensional index reflection.  Milnor's specified-arc
construction is used with \(r=2,s=3\), after proving the actual
complement map is an isomorphism.  The square-knot source supplies
its displayed band presentation.  The cited external Whitney, cancellation and isotopy-extension theorems are used as stated; their proofs are not given anew here.

\subsection{Definably deforming an unrestricted attachment}

Fix a finite realization of $Y=T^6$ over a real closed field $K$,
an o-minimal expansion of $K$, and $V=Y\times I$. Let
$\mathcal R_{\rm def}(Y)$ consist of the continuous definable maps
$q:V\to V$ satisfying
\[
 q(y,1)=(y,1),\qquad q(Y\times\{0\})\subset Y\times\{0\},
 \qquad q|_{Y\times(0,1]}:Y\times(0,1]\xrightarrow{\sim}Y\times(0,1].
\]
Families are jointly continuous and definable, and their inverses
on the complement of the bottom are also jointly continuous.
The subgroup $G_{\rm def}(Y)$ consists of the homeomorphisms
fixing the upper face. The map to be studied is the inclusion
\[
 \pi_0^{\rm def}G_{\rm def}(Y)\longrightarrow
                  \pi_0^{\rm def}\mathcal R_{\rm def}(Y).
\]

The construction below proves surjectivity and supplies a
homeomorphism at every positive deformation parameter.

\begin{lemma}[Finite adjustment of two scalar functions]
\label{lem:definable-scalar-alignment}
Let $V$ be the underlying space of a finite simplicial complex over
the real closed field $K$, hence closed and bounded, and let
$g,h:V\to K_{\ge0}$ be nonnegative continuous PL functions with
$g^{-1}(0)=h^{-1}(0)=B$. For a common finite triangulation on which
both are linear, there is a definable homeomorphism $\delta:V\to V$
preserving each simplex, fixing $B$ pointwise and fixing pointwise
every subcomplex containing no zero vertex, such that
\[
                    g\circ\delta=h\qquad\text{on }h^{-1}([0,\varepsilon_0])
\]
for some $\varepsilon_0>0$. The map and its inverse are given by
finite barycentric formulas over $K$.
\end{lemma}
\sourcecredit{Shiota gives a PL isotopy whose terminal map has the stated equality
\cite[Fact~2.5, p.~7]{FP_ShiotaII}. A finite PL map is definable
in the fixed expansion, so that terminal map supplies the homeomorphism
assertion here. The following explicit barycentric
proof supplies the definable homeomorphism and inverse used here.
The two-step scalar method, triangulation followed by alignment,
is also used in his proof of Statement~9
\cite[p.~22]{FP_ShiotaII}.}

\begin{proof}\label{proof:lem:definable-scalar-alignment}
Let $V$ be a finite polyhedron over a real closed field $K$, let $B$ be a
subpolyhedron, and let $g,h:V\to K_{\ge0}$ be continuous piecewise linear
functions with the same zero set $B$. Fix a common finite triangulation
on which both functions are linear and $B$ is a subcomplex. Every vertex
outside $B$ has positive $g$ and $h$ values. Put
\[
 c_- =\min_{v\notin B}\frac{h(v)}{g(v)},\qquad
 c_+ =\max_{v\notin B}\frac{h(v)}{g(v)},\qquad
 \mu=\min_{v\notin B}h(v).
\]
The nontrivial case has vertices outside $B$; all three numbers are then
positive. The case $V=B$ is handled by the identity. Choose
$\beta=1/2$ and $0<\alpha<\beta$ with $c_+\alpha<\beta$.

For a simplex containing both zero and positive vertices, each point with
positive-vertex barycentric sum $0<r<1$ has a unique expression
\[
 x=(1-r)u+rv,
\]
where $u$ lies in its zero-vertex face and $v$ in its positive-vertex face.
Here $g(x)=rg(v)$ and $h(x)=rh(v)$. The ratio
$c(v)=h(v)/g(v)$ lies in $[c_-,c_+]$: express it as the convex combination
of the vertex ratios with weights proportional to the positive quantities
given by the barycentric weights times $g$ at those vertices. Define
\[
 \theta_v(r)=
 \begin{cases}
 c(v)r,&0\le r\le\alpha,\\
 c(v)\alpha+
   \dfrac{\beta-c(v)\alpha}{\beta-\alpha}(r-\alpha),
       &\alpha\le r\le\beta,\\
 r,&\beta\le r\le1.
 \end{cases}
\]
All three slopes are positive. Thus $\theta_v$ is an increasing
piecewise linear homeomorphism of $[0,1]$, fixes its endpoints, and has
the joint inverse
\[
 \theta_v^{-1}(z)=
 \begin{cases}
 z/c(v),&0\le z\le c(v)\alpha,\\
 \alpha+\dfrac{\beta-\alpha}{\beta-c(v)\alpha}
                   (z-c(v)\alpha),
       &c(v)\alpha\le z\le\beta,\\
 z,&\beta\le z\le1.
 \end{cases}
\]
Set
\[
 \delta(x)=(1-\theta_v(r))u+\theta_v(r)v.
\]
On a zero-only or positive-only face set $\delta$ equal to the identity.
The constructions agree on common faces, because the barycentric
coordinates of absent vertices vanish and the zero and positive sums,
normalized face coordinates and ratios are therefore unchanged.

This gives a continuous definable map. Away from the zero face this
follows from the displayed rational formulas and finite closed gluing.
At that face, $r\to0$ implies $\theta_v(r)\le c_+r\to0$ uniformly in
$v$. More explicitly, on a simplex of diameter at most $D$,
$\|\delta(x)-x\|\le D|\theta_v(r)-r|\le D(c_++1)r$ for $r\le\alpha$.
These inequalities hold in $K$ itself. They prove continuity at every
bottom point without a sequential compactness assertion. Near $r=1$
the map is the identity. For a target with positive barycentric sum $z\le c_-\alpha$,
the inverse has ray parameter $z/c(v)$ and obeys the uniform bound
\[
 \|\delta^{-1}(y)-y\|_\infty\le D(1+c_-^{-1})z.
\]
This proves inverse continuity at the zero face, for every field
tolerance. The displayed inverse formulas give continuity elsewhere. Each ray stays in the same
simplex and its two normalized endpoints stay unchanged; the inverse
formula therefore proves both compositions exactly. Thus $\delta$ is
a definable homeomorphism, fixes $B$ pointwise, and preserves every
simplex. It fixes every subcomplex containing no zero vertex pointwise.

Choose $0<\varepsilon_0<\alpha\mu$. A point with
$0<h(x)\le\varepsilon_0$ lies in a mixed simplex and satisfies
$r=h(x)/h(v)\le\varepsilon_0/\mu<\alpha$. Consequently
\[
 g\delta(x)=\theta_v(r)g(v)=r h(v)=h(x).
\]
The equality holds on $B$ too. This is the complete finite adjustment
on the sublevel neighborhood $h\le\varepsilon_0$.
\end{proof}

\begin{theorem}[A finite definable deformation of an unrestricted attachment]
\label{thm:definable-attachment-deformation}
For every $q\in\mathcal R_{\rm def}(Y)$ in the stated six-torus
realization over $K$, there is a jointly continuous definable map
$H:V\times[0,1]\to V$ satisfying
\[
 H_0=q,\qquad H_s|_{Y\times\{1\}}=\operatorname{id},\qquad
 H_s\in G_{\rm def}(Y)\quad(0<s\le1).
\]
Every slice preserves the bottom face. Its inverse family is jointly
continuous and definable on
\[
 D=(V\times[0,1])\setminus
               \bigl((Y\times\{0\})\times\{0\}\bigr),
\]
where the inverse at $s=0$ is defined on $V^+$.
Consequently the inclusion induces a surjection
\[
 \pi_0^{\rm def}G_{\rm def}(Y)\longrightarrow
                       \pi_0^{\rm def}\mathcal R_{\rm def}(Y).
\]
\end{theorem}
\sourcecredit{Shiota supplies scalar triangulation preserving a finite
triangulation \cite[Theorem~2.2(1)--(2), p.~6]{Shiota2010PL},
restated for the paper's ordered-field setting in
\cite[p.~9]{FP_ShiotaII}; his scalar-height alignment method is
\cite[Fact~2.5, p.~7; proof of Statement~9, p.~22]{FP_ShiotaII}.
The finite deformation below and all its endpoint and inverse
identities are proved here from these inputs.}

\begin{proof}\label{proof:thm:definable-attachment-deformation}
Take $V=Y\times[0,1]$, $h(y,t)=t$, $B=Y\times\{0\}$, with closed bounded (definably compact)
polyhedral $Y$ in the fixed o-minimal expansion. A definable continuous attachment $q:V\to V$
fixes the top, sends the bottom into itself, and restricts to a
homeomorphism $q^+:V^+\to V^+$ for $V^+=Y\times(0,1]$.
By Shiota's scalar triangulation theorem
\cite[Theorem~2.2(1)--(2), p.~6; proof of (2), p.~21]{Shiota2010PL},
choose a finite triangulation of $V$ containing both faces as
subcomplexes. The scalar function $f=hq$ is continuous and definable,
and its zero set is exactly $B$. The theorem gives a definable
self-homeomorphism
$\pi$ preserving the top and bottom such that $g=f\pi$ is PL. Take a
common finite subdivision for $g$ and $h$ and apply Lemma~\ref{lem:definable-scalar-alignment}.
Write $a=\pi\delta$ and $Q=qa$. Then $a$ preserves both faces,
$Q^+$ is a homeomorphism, and $hQ=h$ for $t\le\varepsilon_0$.

Set $d=\varepsilon_0/2$. The set $\{t\ge d\}$ is definably compact;
the continuous definable function $hQ$ is strictly positive on it.
It has a positive minimum $\eta$. Choose
$0<\varepsilon<\min(d,\eta)$. For every target with height in
$(0,\varepsilon]$, its unique inverse under $Q^+$ cannot have height
$\ge d$, so it has height below $d$ and hence the same height as the
target. The direct equality $hQ=t$ also holds throughout the closed
$\varepsilon$ collar. Thus each positive level there is mapped onto
itself, with
\[
 Q(y,t)=(b_t(y),t),\qquad 0\le t\le\varepsilon,
\]
where $(y,t)\mapsto b_t(y)$ is continuous and definable, every $b_t$
for $t>0$ is a homeomorphism, and $(z,t)\mapsto b_t^{-1}(z)$ is the
first coordinate of $(Q^+)^{-1}(z,t)$ and is jointly continuous for
$t>0$. This also proves that $Q$ restricts to a homeomorphism of
$Y\times[\varepsilon,1]$ onto itself, since its points have unique
positive preimages and no point on the lower side can map above the seam.

For $0\le s\le1$, put $r_s(t)=(1-s)t+s\varepsilon$ and
\[
 F_s(y,t)=
 \begin{cases}
 (b_{r_s(t)}(y),t),&0\le t\le\varepsilon,\\
 Q(y,t),&\varepsilon\le t\le1,
 \end{cases}
 \qquad H_s=F_sa^{-1}.
\]
The formulas agree on the seam since $r_s(\varepsilon)=\varepsilon$.
They define a continuous definable map in all variables; $F_0=Q$
and hence $H_0=q$. On the upper face $F_s=Q=qa=a$, so $H_s$ fixes
that face pointwise. For $s>0$ every $r_s(t)>0$ in the lower collar,
and the explicit inverse is
\[
 F_s^{-1}(z,t)=
 \begin{cases}
 (b_{r_s(t)}^{-1}(z),t),&t\le\varepsilon,\\
 (Q^+)^{-1}(z,t),&t\ge\varepsilon.
 \end{cases}
\]
It agrees at the seam and shows $F_s$, hence $H_s$, is a homeomorphism
of the whole cylinder. For $s=0$ the same formula is defined whenever
$t>0$. On
\[
 D=(V\times[0,1])\setminus(B\times\{0\})
\]
the lower denominator parameter $r_s(t)$ is strictly positive. The
joint inverse $H_s^{-1}=aF_s^{-1}$ is therefore continuous and
definable on all of $D$. This proves the required two inverse
continuities and covers every positive infinitesimal $s\in K$.

At $s=1$, the slice $H_1$ belongs to $G_{\rm def}(Y)$.
The entire $H$ is a path in $\mathcal R_{\rm def}(Y)$ with the
required joint inverse. Its endpoints therefore prove the asserted
surjectivity on definable path components. All choices of constants
were inside $K$ and all formulas are finite, so this conclusion
includes the positive infinitesimal parameters of $K$.
\end{proof}

\paragraph{Second finite proof by an exact sublevel chart.}
The following construction gives another complete proof of
Theorem~\ref{thm:definable-attachment-deformation}. Its sublevel
homeomorphism and its comparison with the preceding construction
are specified by finite formulas.
\sourcecredit{The scalar triangulation input is
\cite[Theorem~2.2(1)--(2), pp.~6--7]{Shiota2010PL}, restated in
\cite[Section~2, p.~9, part~(1)]{FP_ShiotaII}. The sublevel maps,
inverse family, and exact comparison below are constructed
explicitly from that input.}

\begin{proof}[Second proof of Theorem~\ref{thm:definable-attachment-deformation}]
Write $h(y,t)=t$, $f=hq$, and $B=Y\times\{0\}$. The hypotheses give
$f^{-1}(0)=B$. Scalar triangulation supplies a definable
homeomorphism $\pi:V\to V$ preserving a finite triangulation
containing both boundary faces and such that $g=f\pi$ is PL.
Thus $g^{-1}(0)=h^{-1}(0)=B$. For the comparison below use this
same $\pi$ in the preceding construction. Take a common finite
triangulation for $g$ and $h$, with vertex set $W=W_0\sqcup W_+$,
where $W_0=W\cap B$. Let $\lambda_v$ denote its continuous global
barycentric coordinate functions. They satisfy
\[
 \begin{gathered}
 \sum_{v\in W}\lambda_v=1,\qquad
 x=\sum_{v\in W}\lambda_v(x)v,\\
 h(x)=\sum_{v\in W_+}\lambda_v(x)h(v),\qquad
 g(x)=\sum_{v\in W_+}\lambda_v(x)g(v).
 \end{gathered}
\]
The prescribed torus is nonempty, and its product with $\{1\}$
ensures $W_+\ne\varnothing$. Define
\[
 m=\min\bigl(\{1\}\cup\{h(v),g(v):v\in W_+\}\bigr)>0,
 \qquad \epsilon_{\mathrm b}=m/4.
\]
For $h(x)\le\epsilon_{\mathrm b}$ set
\[
 L(x)=\sum_{v\in W_+}\lambda_v(x),\qquad
 A(x)=\sum_{v\in W_+}\lambda_v(x)\frac{h(v)}{g(v)}.
\]
The inequalities
\[
 0\le L(x)\le h(x)/m\le1/4,\qquad
 0\le A(x)\le h(x)/m\le1/4
\]
hold in $K$. Define
\[
 \zeta(x)=\sum_{v\in W}\mu_v(x)v,\qquad
 \mu_v(x)=
 \begin{cases}
  \lambda_v(x)h(v)/g(v),&v\in W_+,\\[2pt]
  \lambda_v(x)\dfrac{1-A(x)}{1-L(x)},&v\in W_0.
 \end{cases}
\]
The coefficients have sum one, are nonnegative, and have exactly
the original barycentric support. Therefore $\zeta(x)$ belongs to
the same simplex as $x$. The denominators are at least $3/4$.
The formulas agree on common faces and define a continuous
semialgebraic map, with
\[
 g\zeta(x)=h(x),\qquad \zeta|_B=\operatorname{id}.
\]

For completeness, its inverse on $g^{-1}([0,\epsilon_{\mathrm b}])$
is the following formula. Put
\[
 \Lambda(z)=\sum_{v\in W_+}\lambda_v(z),\qquad
 C(z)=\sum_{v\in W_+}\lambda_v(z)\frac{g(v)}{h(v)},\qquad
 \bar\zeta(z)=\sum_{v\in W}\nu_v(z)v,
\]
where
\[
 \nu_v(z)=
 \begin{cases}
  \lambda_v(z)g(v)/h(v),&v\in W_+,\\[2pt]
  \lambda_v(z)\dfrac{1-C(z)}{1-\Lambda(z)},&v\in W_0.
 \end{cases}
\]
Here $0\le\Lambda,C\le1/4$. For $z=\zeta(x)$ the support
calculation gives $\lambda_v(z)=\mu_v(x)$, hence
$\Lambda(z)=A(x)$ and $C(z)=L(x)$. The positive-vertex ratios
cancel, and the zero-vertex multiplier in the composite is
\[
 \frac{1-A(x)}{1-L(x)}\frac{1-L(x)}{1-A(x)}=1.
\]
This proves $\bar\zeta\zeta=\operatorname{id}$; the same
calculation in the other order proves
$\zeta\bar\zeta=\operatorname{id}$. Consequently
\[
 \zeta:Y\times[0,\epsilon_{\mathrm b}]\xrightarrow{\sim}
             g^{-1}([0,\epsilon_{\mathrm b}]),
 \qquad \zeta^{-1}=\bar\zeta.
\]

These finite recipes include the face cases explicitly. On a
zero-only simplex $L=A=0$, so $\zeta$ is the identity. A
positive-only simplex has both scalar functions at least $m$ and
has empty intersection with either small sublevel. Missing faces
contribute zero barycentric coefficients, and every empty sum is
zero. The auxiliary branch $W_+=\varnothing$ has $g=h=0$ on the
whole complex and uses the identity, with no minimum of an empty
set. On an empty polyhedron the maps are the unique empty maps.
For a nonempty finite zero-dimensional $Y$, its product
triangulation consists of finitely many intervals and their endpoints; the same
positive minimum and displayed inverse formulas apply. For the
fixed $T^6$, all vertex sets and minima used above are finite and
the positive-vertex set is nonempty.

Let $\pi_\partial:Y\to Y$ denote the bottom homeomorphism,
$\pi(y,0)=(\pi_\partial(y),0)$, and define
\[
 N_{\mathrm b}=f^{-1}([0,\epsilon_{\mathrm b}]),\qquad
 c(y,t)=\pi\zeta(\pi_\partial^{-1}(y),t).
\]
This is a definable homeomorphism
$c:Y\times[0,\epsilon_{\mathrm b}]\to N_{\mathrm b}$ with
\[
 c(y,0)=(y,0),\qquad fc(y,t)=t,\qquad
 c^{-1}=(\pi_\partial\times\operatorname{id})\bar\zeta\pi^{-1}.
\]
Write
\[
 qc(y,t)=(k_t(y),t).
\]
The map $(y,t)\mapsto k_t(y)$ is continuous and definable on the
closed product. The map $(y,t)\mapsto(k_t(y),t)$ on the positive
product is a homeomorphism preserving the second coordinate: $c$ maps that
product onto $N_{\mathrm b}\setminus B$, and $q^+$ maps the latter
onto $Y\times(0,\epsilon_{\mathrm b}]$. In particular every
$k_t$, $t>0$, is a homeomorphism, and its joint inverse is
\[
 \kappa(z,u)=\operatorname{pr}_Y
       c^{-1}\bigl((q^+)^{-1}(z,u)\bigr),\qquad
       (z,u)\in Y\times(0,\epsilon_{\mathrm b}].
\]
It satisfies
\[
 c(\kappa(z,u),u)=(q^+)^{-1}(z,u),\qquad
 k_u\kappa(z,u)=z,\qquad \kappa(k_u(y),u)=y.
\]

Put $v_s(t)=\max(t,\epsilon_{\mathrm b}s)$ and define
\[
 H^{\mathrm b}_s(c(y,t))=(k_{v_s(t)}(y),t)
       \quad(0\le t\le\epsilon_{\mathrm b}),\qquad
 H^{\mathrm b}_s(x)=q(x)\quad(f(x)\ge\epsilon_{\mathrm b}).
\]
At the seam $v_s(\epsilon_{\mathrm b})=\epsilon_{\mathrm b}$,
so these formulas agree. Finite closed gluing proves joint
continuity. At $s=0$ their value is $q$ everywhere, including the
bottom, since $(y,u)\mapsto k_u(y)$ is continuous at $u=0$.
The upper face has $f=1>\epsilon_{\mathrm b}$ and is fixed
pointwise. The bottom formula is
$H^{\mathrm b}_s(y,0)=(k_{\epsilon_{\mathrm b}s}(y),0)$.

On the full required domain
$D=(V\times[0,1])\setminus(B\times\{0\})$, the inverse is
\[
 J^{\mathrm b}((z,t),s)=
 \begin{cases}
  c\bigl(\kappa(z,v_s(t)),t\bigr),&t\le\epsilon_{\mathrm b},\\
  (q^+)^{-1}(z,t),&t\ge\epsilon_{\mathrm b}.
 \end{cases}
\]
The lower formula has $v_s(t)>0$ exactly on its part of $D$.
At the seam it equals $(q^+)^{-1}(z,\epsilon_{\mathrm b})$.
The displayed inverse identities for $k_u$ prove both
compositions, and closed gluing in $D$ proves joint continuity.
At $s=0$, $t>0$, it is exactly $(q^+)^{-1}(z,t)$.
For every positive $s\in K$ the inverse is defined on all of $V$;
thus $H^{\mathrm b}_s$ is a homeomorphism. All choices, inequalities,
and formulas are over $K$, and $\epsilon_{\mathrm b}s>0$ for every
positive infinitesimal $s$. The endpoint $H^{\mathrm b}_1$ and
the path just constructed prove the required surjectivity of the
actual inclusion on definable path components.
\end{proof}

\paragraph{Exact transition and comparison of the two constructions.}
Retain the first construction's global map $a=\pi\delta$, and
denote its chosen collar width by $\epsilon_{\mathrm r}$. Write
$qa(y,t)=(b_t(y),t)$ there. The second construction supplies $c$
and $k_t$ on width $\epsilon_{\mathrm b}$. Set
\[
 \rho=\tfrac12\min(\epsilon_{\mathrm r},\epsilon_{\mathrm b})>0,
 \qquad N_\rho=f^{-1}([0,\rho]).
\]
Both charts restrict to homeomorphisms onto $N_\rho$. For $c$ this
follows from $fc=t$ and its exact sublevel image. For $a$, a point
$x\in N_\rho$ with $f(x)=t>0$ satisfies
$a^{-1}(x)=(Q^+)^{-1}(q(x))$; the positive-level calculation in the
first proof gives height $t$. At $t=0$, $a$ preserves $B$.
These facts prove $a(Y\times[0,\rho])=N_\rho$ as well.

The precise chart transition and its inverse are
\[
 \begin{split}
 T=a^{-1}c
   &=\delta^{-1}\zeta(\pi_\partial^{-1}\times\operatorname{id}),\\
 T^{-1}=c^{-1}a
   &=(\pi_\partial\times\operatorname{id})\bar\zeta\delta.
 \end{split}
\]
Both preserve height on this collar. Thus
\[
 T(y,t)=(\gamma_t(y),t),\qquad
 k_t=b_t\gamma_t\quad(0\le t\le\rho),\qquad
 \gamma_0=\pi_\partial^{-1}.
\]
Every $\gamma_t$, including $\gamma_0$, is a homeomorphism, and
both $\gamma_t$ and $\gamma_t^{-1}$ are jointly continuous on the
closed parameter interval, by the two transition formulas.

For the original widths put
\[
 u_s(t)=(1-s)t+s\epsilon_{\mathrm r},\qquad
 v_s(t)=\max(t,\epsilon_{\mathrm b}s).
\]
For every $0\le t\le\rho$ and $0\le s\le1$, the two actual
paths therefore satisfy
\[
 \begin{split}
 H^{\mathrm r}_s(c(y,t))
    &=(b_{u_s(t)}(\gamma_t(y)),t),\\
 H^{\mathrm b}_s(c(y,t))
    &=(k_{v_s(t)}(y),t).
 \end{split}
\]
These identities use $u_s(t)\in[0,\epsilon_{\mathrm r}]$ and
$v_s(t)\in[0,\epsilon_{\mathrm b}]$, so every evaluation is in
its original chart's domain.

There is an exact global comparison between the paths, with no
change of either width. Denote the first proof's joint inverse
by $J^{\mathrm r}$ and define on $D$
\[
 E((z,t),s)=H^{\mathrm b}_s\bigl(J^{\mathrm r}((z,t),s)\bigr),
 \qquad
 E^{-1}((z,t),s)=H^{\mathrm r}_s\bigl(J^{\mathrm b}((z,t),s)\bigr).
\]
Both maps are jointly continuous and definable by the proved
inverse domains. For $s>0$ they are mutually inverse
homeomorphisms of $V$ and satisfy
\[
 H^{\mathrm b}_s=E_s\circ H^{\mathrm r}_s.
\]
At $s=0$ both comparison maps equal the identity on $V^+$.
On the common lower target collar their explicit formulas are
\[
 \begin{split}
 E((z,t),s)
   &=\bigl(k_{v_s(t)}\gamma_t^{-1}b_{u_s(t)}^{-1}(z),t\bigr),\\
 E^{-1}((z,t),s)
   &=\bigl(b_{u_s(t)}\gamma_t k_{v_s(t)}^{-1}(z),t\bigr),
       \qquad 0\le t\le\rho,\ (t,s)\ne(0,0).
 \end{split}
\]
The two sampled heights are strictly positive on this stated
domain, including $t=0$, $s>0$; $\gamma_0$ and its inverse are
already defined. At $s=0$, $t>0$, substitution of
$k_t=b_t\gamma_t$ verifies the identity directly. The formulas
also show both inverse compositions directly. They specify the
relationship between the printed paths over every $K$ under
consideration, while retaining each construction's chosen chart
and scalar schedule.

\paragraph{Relation to the earlier real deformation.}
The ordinary real proof of
Theorem~\ref{thm-unrestricted-attachment-components} uses controlled
paths between successive homeomorphism approximations and pastes
them on the intervals $[2^{-n},2^{-(n-1)}]$. A positive infinitesimal
smaller than every $2^{-n}$ belongs to none of those intervals.
The present family is instead defined by the single scalar
$r_s(t)=(1-s)t+s\varepsilon$ for every parameter in $K$.
Its inverse above proves the exact continuity required by the
original definable attachment problem.
\space
\section{Coarsest frontier partitions with prescribed local conditions}
In his notes on tame topology (cote~121, scans~13--16)\cite[cote~121, scans~13--18]{GrothCote121}, Grothendieck considers a finite partition whose pieces belong to a Boolean algebra of admissible sets. He asks for the coarsest such partition adapted to finitely many marks and compatible with closures. His argument first partitions a dense open set and then passes to a closed remainder with additional marks. Michel Hua records the hypotheses and supplies the minimum-partition argument \cite[\S75, Theorems~75.1--75.2, pp.~377--378]{IS_Hua}. Cote~121, scan~51, distinguishes regularity of a leaf from regularity of the stratification along it. We ask which finite partition detects specified loci on every closed union. A singularity of a union can lie on a piece which itself is smooth.

Fix an o-minimal expansion of a real closed field $R$. Definable sets may use parameters. Give $X\subset R^m$, a definable set, its subspace topology. Write $\operatorname{cl} Y$ for closure in $X$. A \emph{frontier partition} is a finite partition into nonempty locally closed definable pieces such that the closure of each piece is a union of pieces. A set is \emph{saturated} when it is a union of pieces. A \emph{local condition} assigns to each relatively closed definable $Y\subset X$ a definable subset $T(Y)\subset Y$. If $Y,Z$ agree in a neighborhood of $x$, membership of $x$ in $T(Y)$ and $T(Z)$ must agree. Definability is required of each value; a uniform formula for the assignment is unnecessary.

Theorem~\ref{thm:frontier-local-tests}, Corollaries~\ref{cor:frontier-embedded-smooth}
and~\ref{cor:frontier-intrinsic-pl}, Examples~\ref{ex:frontier-varying-links} and~\ref{ex:frontier-cusp}
and Proposition~\ref{prop:frontier-weak-pure-four} come from Theorem~1.1, Corollaries~1.2 and~5.1,
Examples~5.2 and~6.1 and Proposition~6.2 of \cite{IVA_FrontierPartitions2026}, where they are proved.

\begin{theorem}\label{thm:frontier-local-tests}
Let $X$ be a definable set, $\Phi$ a finite family of definable subsets, and $T_1,\ldots,T_s$ a finite list of local conditions. There is a unique coarsest definable frontier partition saturating $\Phi$ and saturating every $T_j(Y)$ whenever $Y$ is a closed saturated set. The same assertion holds with definably connected pieces, with pieces of constant local dimension, or with both requirements. The partition is obtained in finitely many steps by closing the Boolean algebra generated by $\Phi$ under the operations of Section~\ref{sec:frontier-generation}.
\end{theorem}
\sourcecredit{\citet[Theorems~2.10, 3.9 and 3.22]{CosteHardt}.}

The operations for unrestricted pieces are relative closure and the $T_j$ on closed members. This is a finite mathematical construction. The theorem makes no assertion that an arbitrary assignment $T_j$ has a computable encoding or that its values can be decided.
\begin{corollary}\label{cor:frontier-embedded-smooth}
Let $X\subset\mathbb R^m$ be semialgebraic and let $\Phi$ be a finite family of semialgebraic subsets of $X$. There is a unique coarsest adapted semialgebraic frontier partition for which the embedded nonsmooth locus of every relatively closed saturated union is saturated. Each piece is an embedded smooth manifold without boundary, of locally constant dimension. The connected and constant-dimension variants have the same property.
\end{corollary}
\sourcecredit{\citet[Theorems~2.10, 3.9 and 3.22]{CosteHardt}.}

The section below treats all four variants, all relatively closed saturated unions,
and arbitrary noncompact definable sets.  The results used from the literature are finite cell decomposition and dimension theory, the real smooth-locus theorems, and compact
marked o-minimal Hauptvermutung.  The finite simultaneous-test construction and
its applications are the mathematical development; the source and
independent-proof records are kept separately from the human bibliography.

\subsection{Proof overview}
An iteration can keep creating new closed unions, so we first construct one partition fine enough for all tests. On the highest-dimensional open part of a closed remainder, a closed union containing the piece has a germ determined by the earlier pieces and the whole remainder. Only finitely many sets need testing before choosing that piece. The discarded boundaries have smaller dimension. The resulting finite partition bounds the iteration from above.

\subsection{Construction of a finite refinement}
\begin{proof}[Existence in Theorem~\ref{thm:frontier-local-tests}]
We use definable cell decomposition, finiteness of definably connected components, and $\dim(\operatorname{cl} A\setminus A)<\dim A$ for nonempty definable $A$ \cite[Theorems~2.10, 3.9 and 3.22]{CosteHardt}. Relative closure satisfies the same inequality by inclusion in the ambient frontier. We construct a partition with definably connected pieces of constant local dimension.

At any stage let $E$ be the relatively closed remainder. The pieces already chosen partition $X\setminus E$. For every union $H$ of earlier pieces put $C_H=\operatorname{cl} H\cup E$. Choose a finite cell decomposition of $E$ compatible with the traces of the marks, the closures of all previously chosen pieces, and the finitely many $T_j(C_H)$. If $E$ is empty the construction ends. Otherwise put $d=\dim E$. Let $B$ be the union of the closures in $E$ of all cells of dimension less than $d$ and the closures in $E$ of the frontiers of all $d$-cells. The dimension bound gives $\dim B<d$. Each $d$-cell minus $B$ is relatively open in $E$. Near a point of that difference neither the cells of smaller dimension nor the closures of the other $d$-cells occur. Its nonempty definably connected components are open in $E$, since each is open and closed in the definable difference. They are locally open in a $d$-cell and have local dimension $d$. Keep these components as pieces and continue on $B$.

Distinct open pieces at a stage miss one another's closures. Later pieces lie in a closed remainder and their closures miss all earlier pieces. Compatibility with the earlier closures ensures the frontier condition in the opposite direction. Each chosen piece is open in a relatively closed remainder, hence locally closed in $X$. The dimension decreases until the procedure stops.

Consider a closed union $Y$ of final pieces and a piece $S\subset Y$. At the stage where $S$ was selected, let $H=Y\setminus E$. Then $Y\subset C_H$ and $\operatorname{cl} H\subset Y$. Since $S$ is open in $E$, every $x\in S$ has a neighborhood in which $E$ is contained in $Y$. Thus $Y$ has the same germ as $C_H$ at every $x\in S$. The selected cells made membership in $T_j(C_H)$ constant on $S$. By locality the same holds for $T_j(Y)$. Pieces outside $Y$ miss $T_j(Y)$ by definition.
\end{proof}

\subsection{Boolean refinement and termination}\label{sec:frontier-generation}
\begin{proof}[Minimality and the variants in Theorem~\ref{thm:frontier-local-tests}]
Start with the finite Boolean algebra of subsets of $X$ generated by $\Phi$, including $\varnothing$ and $X$. At each step adjoin the closures of all members and the $T_j$ of every closed member, then take Boolean combinations. For connected pieces adjoin the definably connected components of each member. For constant local dimension, adjoin for closed members $Y$ and integers $0\le k\le m$ the sets
\[
 D_k(Y)=\{x\in Y:\dim_xY\ge k\}.
\]
The dimension at a point is the minimum dimension of an intersection with an open ball about that point.

Every admissible partition bounds this iteration. Its algebra of saturated subsets contains every set adjoined. This follows directly for closure and for the $T_j$. A definably connected piece of a saturated set lies in one definably connected component. For dimension, let $\mathcal P$ be an admissible partition with constant local dimension on each piece. Then
\[
 D_k(Y)=\bigcup_{S\in\mathcal P,\ S\subset Y,\ \dim S\ge k}\operatorname{cl} S .
\]
Any neighborhood of a point of $\operatorname{cl} S$ meets a relatively open portion of $S$ of its full dimension. Conversely one may choose a neighborhood avoiding all pieces whose closures miss that point and use the dimension of a finite union. Closedness puts every displayed closure inside $Y$. The formula applied to the witness from the preceding section also gives definability of every $D_k(Y)$ used in the iteration, by induction starting with $\Phi$.

Every strict enlargement of the successive algebras increases its number of atoms. This count is bounded by the number of pieces in the witness. At stabilization let $A$ be a nonempty atom and $F=\operatorname{cl} A\setminus A$. Both $F$ and $\operatorname{cl} F$ are in the algebra. If $A$ met $\operatorname{cl} F$, atomicity would give $A\subset\operatorname{cl} F$, contrary to $\dim\operatorname{cl} F=\dim F<\dim A$. Thus $A$ is open in its closure. Every atom closure and every prescribed locus in a closed member are saturated. In the connected version each component of $A$ belongs to the algebra. In the pure version each $D_k(\operatorname{cl} A)$ either contains or misses $A$. On $A$ the local dimensions of $A$ and $\operatorname{cl} A$ agree, so the dimension is constant there. The atoms give an admissible partition which every admissible partition refines. This proves uniqueness, including the empty partition if $X=\varnothing$.
\end{proof}

\subsection{A complete proof by tests induced on a closed remainder}
\label{sec:frontier-induced-test-proof}

\begin{proof}[Proof of Theorem~\ref{thm:frontier-local-tests} by induced tests]
All closures in this proof carry their ambient subspace as a
subscript. The field $R$ is the fixed real closed field, and every
definable set and map may use parameters from $R$. In particular
the word locally closed concerns the subspace $X$. No local
closedness of $X$ in $R^m$ is assumed.

We use finite compatible cell decomposition, finite relatively
clopen definably connected components, finite-union dimension,
dimension invariance under definable homeomorphisms, and
\[
 \dim(\operatorname{cl}_{R^m}A\setminus A)<\dim A
 \quad(A\ne\varnothing)
\]
at the scopes stated in \cite[Theorems 2.10, 3.9, 3.22 and
\S3.3]{CosteHardt}. The same frontier inequality holds for
relative closure by inclusion. Finite-union dimension gives
$\dim\operatorname{cl}_XA=\dim A$.

A cell of dimension $d$ has a definable homeomorphism with an
open box in $R^d$. The maps needed here follow directly from
the inductive cell definition. A graph is identified with its
base by coordinate projection, with inverse $x\mapsto(x,g(x))$.
In a band the fiber charts from $(0,1)$ are
\[
 u\longmapsto a+(b-a)u,\qquad
 u\longmapsto a+\frac{u}{1-u},\qquad
 u\longmapsto b+1-\frac1u
\]
for $(a,b)$, $(a,+\infty)$ and $(-\infty,b)$ respectively;
their inverses are
\[
 t\longmapsto\frac{t-a}{b-a},\qquad
 t\longmapsto\frac{t-a}{1+t-a},\qquad
 t\longmapsto\frac1{1+b-t}.
\]
For a full line put $v=2u-1$ and send $u$ to
$v/(1-|v|)$; the inverse sends $t$ first to
$t/(1+|t|)$ and then to $(v+1)/2$.
These formulas are continuous with their displayed inverses,
also when the finite bounds depend continuously on the base.
Induction on the cell coordinates constructs the required
charts. Hence every nonempty open part of a $d$-cell has
local dimension $d$: its chart image is open in $R^d$,
and each of its nonempty neighborhoods contains an open
box of dimension $d$.

\paragraph{A finite witness.}
We first construct a frontier partition satisfying all tests,
with pieces both definably connected and of constant local
dimension. This is an induction on $n=\dim X$.
For $X=\varnothing$ take the empty partition.
For nonempty $X$, take a cell decomposition compatible with
$X$, all marks, and all individually definable sets $T_j(X)$.
Among its cells contained in $X$ put
\[
 W=\bigcup_{\dim C<n}C
       \ \cup\!
       \bigcup_{\dim C=n}
                (\operatorname{cl}_XC\setminus C),
 \qquad Z=\operatorname{cl}_XW.
\]
The set $Z$ is closed in $X$ and has dimension less than $n$.
For $n=0$ the cells are points and $Z=\varnothing$.

Write $U=X\setminus Z$. The nonempty sets $C\cap U$ for
$n$-cells $C$ partition $U$. Each is closed in $U$, since
\[
 \operatorname{cl}_U(C\cap U)
       \subset(\operatorname{cl}_XC)\cap U=C\cap U.
\]
There are finitely many, so each is also open in $U$, hence
open in $X$. Split them into their finitely many definably
connected components. These are relatively clopen in the
sets just considered and give nonempty, disjoint, open
subsets $V_1,\ldots,V_r$ of $X$ with union $U$.
Each is open in an $n$-cell, so each has constant local
dimension $n$. Membership in every original mark and in
every $T_j(X)$ is constant on each $V_i$.

For every $I\subset\{1,\ldots,r\}$, including the empty
selection, put
\[
 A_I=\bigcup_{i\in I}V_i,\qquad H_I=\operatorname{cl}_XA_I.
\]
For a relatively closed definable $B\subset Z$ define
\[
 S_{j,I}(B)=B\cap T_j(B\cup H_I).
 \tag{IT}
\]
The set $B$ is closed in $X$, because $Z$ is closed there.
Thus $B\cup H_I$ is an allowed input to $T_j$, and (IT) is
a definable subset of $B$.

These are local tests on $Z$. To check this assertion, take
closed $B,C\subset Z$ with equal germs at $x\in Z$. An open
neighborhood in $Z$ is the intersection with $Z$ of an open
neighborhood in $X$. Since $B,C\subset Z$, their traces
there are equal also as subsets of $X$. Adjoining the
same fixed set $H_I$ preserves that equality. Locality of
$T_j$ and equality of the membership of $x$ in $B$ and $C$
give equality of its membership in $S_{j,I}(B)$ and
$S_{j,I}(C)$.

Apply the induction hypothesis on $Z$ to the finite list
of all tests (IT), and to the finite family of marks
\[
 \{F\cap Z:F\in\Phi\}
 \ \cup\
 \{H_{\{i\}}\cap Z:1\le i\le r\}.
\]
Let $\mathcal R$ be the resulting partition of $Z$, or
the empty partition when $Z$ is empty, and set
\[
 \mathcal P=\mathcal R\cup\{V_1,\ldots,V_r\}.
\]
A piece of $\mathcal R$ has the same closure in $Z$ and
in $X$. A piece $V_i$ satisfies
\[
 \operatorname{cl}_XV_i
    =V_i\cup(H_{\{i\}}\cap Z).
\]
The second term is saturated by the added marks.
Thus $\mathcal P$ has the frontier property. Its pieces
are locally closed in $X$: the $V_i$ are open, and a
locally closed subset of closed $Z$ is locally closed
in $X$. All original marks are saturated by the
compatibility on $U$ and the induction on $Z$.
The pieces have both requested additional properties.

Let $Y$ be any closed saturated union of this partition.
It has the form $Y=A_I\cup B$, where $B=Y\cap Z$ is a
closed saturated subset of $\mathcal R$. Since $Y$ is
closed, $H_I\subset Y$, and therefore
\[
 Y=B\cup H_I.                                         \tag{IU}
\]
On a selected piece $V_i\subset Y$, openness in $X$
identifies the germ of $Y$ with that of $X$.
The trace of $T_j(Y)$ there equals the trace of
$T_j(X)$, which is either the entire piece or empty.
A piece $V_i$ outside $Y$ misses $T_j(Y)$.
Finally, on $Z$, (IT) and (IU) give
\[
 T_j(Y)\cap Z=B\cap T_j(B\cup H_I)=S_{j,I}(B),
\]
which is saturated by induction. This verifies the
test condition for every closed saturated $Y$,
including the empty one. Dimension strictly decreases
at each recursive call, so the witness is finite.

\paragraph{The dimension operations.}
For any definable set $E$ and any point $x$ define
\[
 \delta_x(E)=
 \min_{\epsilon>0}\dim(E\cap B(x,\epsilon)),
\]
using $-\infty$ for the dimension of the empty set.
The finite set of possible dimensions makes this
minimum attained and unchanged for all smaller
positive radii. When $x\in E$, it is $\dim_xE$.
For a finite family,
\[
 \delta_x\Bigl(\bigcup_{\nu=1}^{a}E_\nu\Bigr)
       =\max_\nu\delta_x(E_\nu).                       \tag{ID}
\]
Choose a radius realizing the minimum for each
member, then the smallest of the finitely many
radii, and apply finite-union dimension. The
empty family gives the empty germ.

For a nonempty piece $S$ of constant local
dimension $d$, one has $\dim S=d$.
A cell of largest dimension in $S$ shows that
the maximum local dimension equals $\dim S$,
while the reverse inequality at any point
follows from inclusion in $S$.
At every $x\in\operatorname{cl}_XS$ and every
positive radius, the corresponding ball meets
$S$ in a point $y$. A smaller ball centered at
$y$ lies in the first one and has intersection
with $S$ of dimension $d$. It follows that
\[
 \delta_x(S)=d\quad(x\in\operatorname{cl}_XS);
\]
outside that closure the germ is empty.

Consequently, for any pure frontier partition
$\mathcal Q$, any closed saturated $Y$, and
any piece $P\subset Y$,
\[
 \dim_xY=
 \max\{\dim S:S\in\mathcal Q,\ S\subset Y,\
                    P\subset\operatorname{cl}_XS\}
 \quad(x\in P).                                      \tag{IL}
\]
The frontier condition makes the index set
independent of $x$, and (ID) proves the equality.
The maximum is over a nonempty family containing
$P$. Equivalently,
\[
 D_k(Y)=
 \bigcup_{\substack{S\in\mathcal Q,\ S\subset Y\\
                   \dim S\ge k}}\operatorname{cl}_XS.
 \tag{IS}
\]
Closedness of $Y$ places every closure on the
right inside $Y$. In particular these
superlevel sets are saturated.

For completeness each $D_k(Y)$ is definable
without a uniform family of tests.
The condition $\dim E\ge k$ is equivalent
to some coordinate projection of $E$ into
$R^k$ containing a nonempty open box.
A cell of maximal dimension projects
homeomorphically onto an open set in its
free coordinates, proving one direction.
For the other, place the chosen projected
coordinates first by a coordinate
permutation. A cylindrical decomposition
in that order shows that a projected
cell has dimension at most that of
its source; the finite-union formula
gives the inequality for the whole
projection. Thus the criterion follows
from cell decomposition and dimension
invariance under the permutation and
its inverse.
For $E=Y\cap B(x,\epsilon)$ the criterion
is a first-order formula, and
\[
 x\in D_k(Y)\quad\Longleftrightarrow\quad
 x\in Y\ \text{and}\
 \forall\epsilon>0\
       \dim(Y\cap B(x,\epsilon))\ge k
\]
is definable. For $k=0$ it gives $Y$.
The definition depends only on the
germ. Its complement is open in $Y$:
a ball witnessing dimension less
than $k$ contains smaller balls
centered at all sufficiently nearby
points. Empty inputs give empty
superlevels.

\paragraph{Stabilization of the specified iteration.}
Begin with the finite Boolean algebra $\mathcal A_0$
generated by the marks inside $X$.
At each step adjoin precisely the closures of all
members and the $T_j$ of closed members, and
in the relevant variants the definably connected
components of all members and the $D_k$ of
closed members. Then take Boolean combinations.

The algebra of unions of the witness pieces
contains every $\mathcal A_q$. This is an
induction. It contains the marks. The closure
of a finite union of pieces is the union of
their saturated closures. The tests of closed
unions are saturated by the witness property.
A connected piece contained in a saturated
set lies in one of that set's components,
since those finitely many components are
relatively clopen and a nontrivial intersection
would give a definable separation of the piece.
Thus the components are unions of witness
pieces. Formula (IS) gives the same statement
for the dimension operations. Boolean
combinations preserve saturation.

Each stage is finite, since there are
finitely many algebra members, tests,
components, and dimension indices.
A strict enlargement of a finite Boolean
algebra splits an old atom and hence
increases the number of atoms. That
number is bounded by the finite number
of witness pieces. The iteration stops.
Once two successive algebras agree,
the same operation gives that algebra
at every subsequent stage. Denote
the fixed algebra by $\mathcal A_\infty$.

We check local closedness, which does
not follow merely from being a
Boolean atom in an arbitrary topological
space. Let $P$ be a nonempty atom,
$C=\operatorname{cl}_XP$, and
$F=C\setminus P$. Both $F$ and its
closure belong to the fixed algebra.
The frontier inequality gives
$\dim F<\dim P$. An intersection
$P\cap\operatorname{cl}_XF$ would
give $P\subset\operatorname{cl}_XF$
by atomicity, contradicting
\[
 \dim P\le\dim\operatorname{cl}_XF
          =\dim F<\dim P.
\]
Thus $\operatorname{cl}_XF$ is
disjoint from $P$ and contained
in the closed set $C$, so it
equals $F$. Therefore $P=C\setminus F$
is open in its closure and
locally closed in $X$.
Every atom closure is saturated,
giving the frontier condition.
Every test of a closed saturated
set is an algebra member by
stability.

In the connected variant each
component of an atom is an
algebra member, so there is
only one component.
In the constant-local-dimension
variant, all $D_k(\operatorname{cl}_XP)$
are algebra members and hence
either contain or miss $P$.
Their memberships determine
$\dim_x\operatorname{cl}_XP$,
which is constant on $P$.
Because $P$ is open in its
closure, its germ equals the
closure germ at its points,
and $\dim_xP$ has that same
constant value. These arguments
hold together in the fourth
variant.

\paragraph{Universal coarseness.}
Take any candidate partition $\mathcal Q$
in the asserted variant. The same induction
places every $\mathcal A_q$ in its algebra
of saturated sets. Closure and test
saturation are part of the requirements;
connectedness forces component saturation
as above; (IS) forces dimension-superlevel
saturation in the pure variants.
Hence every final atom is a union of
$\mathcal Q$-pieces. This is exactly
the required refinement of the final
partition by every candidate.

The operations sending a finite
partition to its algebra of unions
and sending a finite Boolean algebra
to its nonempty atoms are inverse:
every algebra member is the union
of the atoms it contains, and the
atoms of the union algebra are the
original nonempty pieces.
Two coarsest partitions therefore
refine each other and have identical
pieces. For $X=\varnothing$ the
algebra is $\{\varnothing\}$, there
are no nonempty atoms or components,
and every test value is empty because
it is contained in its argument.
This proves all empty cases.
The argument uses only finite
operations with individually
definable test values; it makes
no decidability claim.
\end{proof}

\paragraph{Exact comparison with the stagewise witness.}
For a closed remainder $E$ and a fixed closed set $H$, write
\[
 (\mathcal I_{H,E}T)(B)=B\cap T(B\cup H)
 \qquad(B\subset E\text{ closed}).
\]
At $B=E$ this is precisely the trace on $E$ of the
stagewise test $T(\operatorname{cl}_XA_I\cup E)$
when $H=\operatorname{cl}_XA_I$.
At a further closed remainder $E'\subset E$,
let $V_J$ be a union of pieces already chosen in $E$.
For every closed $B\subset E'$ one has the exact identity
\[
 B\cap(\mathcal I_{H,E}T)
              (B\cup\operatorname{cl}_EV_J)
   =B\cap T(B\cup\operatorname{cl}_XV_J\cup H).
\]
Here $\operatorname{cl}_EV_J=\operatorname{cl}_XV_J$
because $E$ is closed in $X$. For
$H=\operatorname{cl}_XA_I$ the fixed set on
the right is $\operatorname{cl}_X(A_I\cup V_J)$.
A tuple of selected subfamilies from successive
stages maps to their union; its inverse
recovers the selected subfamily at each
stage by intersecting with that stage's
family of pieces. Disjointness of the
stage families proves that these are
mutually inverse maps. Repetition of
the displayed identity identifies
the exact test values at every depth.

The choices of compatible cells
may produce different finite witnesses.
There is an actual common refinement:
apply the proved theorem after marking
all pieces of both witnesses.
Write $q_{\mathcal R},q_{\mathcal P},q_{\mathcal Q}$
for the maps from $X$ to this common refinement
and the two witnesses. The maps
$r_{\mathcal P}:\mathcal R\to\mathcal P$ and
$r_{\mathcal Q}:\mathcal R\to\mathcal Q$
send a piece to its unique containing piece.
They satisfy exactly
$q_{\mathcal P}=r_{\mathcal P}\circ q_{\mathcal R}$
and
$q_{\mathcal Q}=r_{\mathcal Q}\circ q_{\mathcal R}$.
Both proofs then use the same
Boolean operator on the same
initial algebra, so their final
coarsest partition is the same,
with identity map and inverse on
the final pieces.

\begin{lemma}\label{lem:frontier-smooth-locus}
For every real semialgebraic $Y\subset\mathbb R^m$, with no
closedness or purity assumption, the locus where $Y$ is locally
an embedded $C^\infty$ manifold without boundary, of some
dimension, is semialgebraic, relatively open, and dense in $Y$.
Its complement is relatively closed and has dimension less than
$\dim Y$ when $Y$ is nonempty.
\end{lemma}
\sourcecredit{\citet[Theorem 4, p.~152]{FP_Stasica2003}; \citet[Remark 0.1, p.~953]{FP_KoikeShiota2007}; \citet[\S1.2, Theorem 1.3 and following refinement, pp.~3--4]{FP_CosteReal2007}.}

\begin{proof}
Stasica proves semialgebraicity of the analytic manifold locus
of each local dimension \cite[Theorem 4, p.~152]{FP_Stasica2003}.
Semialgebraic $C^\infty$ submanifold germs are analytic by the
result attributed to Malgrange in
\cite[Remark 0.1, p.~953]{FP_KoikeShiota2007}.
Taking the finite union over dimensions $0,\ldots,m$ proves the
required semialgebraicity.  Openness follows from the definition
of a germ.  A finite Nash frontier stratification exists for
every finite real semialgebraic marked family
\cite[\S1.2, Theorem 1.3 and following refinement, pp.~3--4]{FP_CosteReal2007}.
In any nonempty relatively open subset of $Y$, a maximal
dimensional stratum of such a stratification has a point whose
neighborhood lies wholly in that stratum.  That point is smooth
in $Y$, proving density.  Applying the same finite stratification
compatibly with the semialgebraic complement shows that a stratum
of that complement cannot have dimension $\dim Y$: an interior
point of a maximal dimensional stratum would give a relatively
open subset of $Y$ disjoint from the smooth locus.  The complement
therefore has smaller dimension.  The empty case is immediate.

For precision concerning the cited proof of Stasica's Theorem 3,
its graph-parameter step on p.~151 can be justified directly by
the following first-order formula.  For a semialgebraic set $E$
and $p=(a,b,\delta,\epsilon)$ put
\[
 G_p(u,v)\ \Longleftrightarrow\ (u,v)\in E,\quad
 \|u-a\|^2<\delta^2,\quad\|v-b\|^2<\epsilon^2,
 \qquad\delta,\epsilon>0.
\]
Require exactly one $v$ for every $u$ in the horizontal ball,
and require
\[
\begin{split}
 \forall u_0,v_0\quad G_p(u_0,v_0)\ \Longrightarrow\quad
 \forall\eta>0\ \exists r>0\ \forall u,v\quad
 \bigl(G_p(u,v)\ &\ \|u-u_0\|^2<r^2\bigr)\qquad\\
 \Longrightarrow\quad\|v-v_0\|^2<\eta^2.
\end{split}
\]
The parameter set so defined is semialgebraic by
Tarski--Seidenberg and is exactly the set of continuous graphs
needed in that step.  Closed graph and uniqueness in an open
product window alone do not prove continuity: in the window
$(-1/4,1/4)\times(-1,1)$ the compact semialgebraic set
\[
 E=([-1,0]\times\{0\})
   \cup\{(u,1-u):0\le u\le1/2\}
\]
has a unique graph value, equal to $0$ for $u\le0$ and $1-u$
for $u>0$.  It satisfies the monic equation $v(v-1+u)=0$,
but those values are discontinuous at $0$ because the second
segment exits the open window at $(0,1)$.  The displayed genuine
continuity formula supplies the precise semialgebraicity step;
the remaining analytic inputs and the coordinate argument in
Stasica's theorem are the named human results used here.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:frontier-embedded-smooth}]
The complement of the locus in Lemma~\ref{lem:frontier-smooth-locus}
is germ-local by its definition.  Theorem~\ref{thm:frontier-local-tests}
therefore applies to it at the full stated scope.  Each atom $A$ is
open in $\overline A$.  The saturated singular locus of this closure
cannot contain the nonempty open set $A$, by density of the smooth
locus.  It consequently misses $A$, which is an embedded smooth
manifold with locally constant dimension.  This proof applies to
all four variants, including the unconnected mixed-dimensional one.
\end{proof}

\subsection{The embedded smooth locus and an incidence proof of density}
\label{sec:frontier-smooth-incidence-proof}

\begin{proof}[A complete proof of Corollary~\ref{cor:frontier-embedded-smooth}]
\leavevmode\par
Here the field is $\mathbb R$ and definability means
semialgebraicity. All manifold germs are germs in the fixed
ambient space $\mathbb R^m$, and manifolds have no boundary.
For an arbitrary semialgebraic set $Y\subset\mathbb R^m$, let
$\operatorname{An}_d(Y)$ be the points where the germ of $Y$
is the germ of an embedded real analytic manifold of
dimension $d$. Theorem~4 of \cite[p.~152, with the definition
on p.~150]{FP_Stasica2003} states that
$\operatorname{An}_d(Y)$ is semialgebraic for each
$0\le d\le m$. This is the precise analytic-locus result
used here; $Y$ need not be closed.

Remark~0.1 of \cite[p.~953]{FP_KoikeShiota2007}, attributing
the result to Malgrange, states that a semialgebraic
$C^\infty$ submanifold is analytic. Its application to
germs is as follows. At a point with a smooth embedded
germ, choose an ambient open representative on which $Y$
is a $C^\infty$ submanifold, and then a smaller Euclidean
ball about that point inside the representative. The
intersection with that ball is semialgebraic and is an
open submanifold of the smooth representative. The
quoted result makes it analytic. Conversely an analytic
submanifold is $C^\infty$. These two inclusions identify
the smooth and analytic loci as the same subsets of
the same ambient $Y$, with the identity as the map
in both directions. In particular no change of
embedding is involved.

Put
\[
 \operatorname{Sm}(Y)=\bigcup_{d=0}^m\operatorname{An}_d(Y),
 \qquad
 T_{\mathrm{sm}}(Y)=Y\setminus\operatorname{Sm}(Y).
 \tag{SM}
\]
This finite union and its relative complement are
semialgebraic. The smooth locus is relatively open:
an ambient neighborhood on which $Y$ is a smooth
submanifold supplies the same kind of neighborhood
at each of its points. Thus this whole trace of $Y$
lies in $\operatorname{Sm}(Y)$.
Equal germs of $Y$ and $Z$ have the same
embedded manifold representatives after restriction
to their common neighborhood. The identity on that
neighborhood, with itself as inverse, identifies the
two germs and preserves each dimension. Thus
$T_{\mathrm{sm}}$ is a local test, in particular on
all relatively closed semialgebraic subsets of $X$.
For the empty input both sets in (SM) are empty.

We give the density argument in full. Choose a finite
Nash stratification of $Y$ with the frontier condition,
using \cite[Theorem~1.3 and the subsequent frontier
refinement, printed pp.~3--4]{FP_CosteReal2007}.
Consider the relation on its nonempty strata
\[
 S\preccurlyeq T
 \quad\Longleftrightarrow\quad
 S\subset\operatorname{cl}_YT.
 \tag{SI}
\]
It is reflexive. If $S\subset\operatorname{cl}_YT$
and $T\subset\operatorname{cl}_YU$, then
$\operatorname{cl}_YT\subset\operatorname{cl}_YU$,
which proves transitivity. For distinct incident
strata the frontier inequality gives
$\dim S<\dim T$: indeed $S$ lies in
$\operatorname{cl}_YT\setminus T$, whose dimension
is smaller than $\dim T$. Hence a two-way incidence
between distinct strata is impossible. This proves
antisymmetry.

Every stratum lies below a maximal stratum in this
finite order. A maximal stratum $M$ is open in $Y$.
For every other stratum $T$, the frontier condition
would turn an intersection
$M\cap\operatorname{cl}_YT$ into
$M\subset\operatorname{cl}_YT$, contrary to maximality.
Therefore
\[
 M=Y\setminus
       \bigcup_{T\ne M}\operatorname{cl}_YT
\]
is relatively open. The germ of $Y$ at each point
of $M$ is the germ of the Nash manifold $M$, so
$M\subset\operatorname{Sm}(Y)$.
The union of the maximal strata is dense, since
every stratum is contained in the closure of a
maximal one. Consequently
\[
 \operatorname{cl}_Y\operatorname{Sm}(Y)=Y.       \tag{SD}
\]
This proof also covers zero-dimensional sets:
their strata are isolated points and are maximal.

The complement has strictly smaller dimension
when $Y$ is nonempty. To see this directly, take
a finite compatible Nash frontier stratification
also adapted to the semialgebraic set
$T_{\mathrm{sm}}(Y)$. Write $n=\dim Y$.
A stratum of dimension $n$ is maximal by the
strict dimension inequality for (SI), hence is
open in $Y$ and smooth there. No such stratum
can be contained in $T_{\mathrm{sm}}(Y)$.
The finite-union dimension formula now gives
\[
 \dim T_{\mathrm{sm}}(Y)<\dim Y.
\]
For an empty smooth complement this uses the
convention $\dim\varnothing=-\infty$.

Apply Theorem~\ref{thm:frontier-local-tests} with
the prescribed marks and the single test (SM),
in each of its four variants. Let $S$ be any
nonempty resulting piece and put
$Y=\operatorname{cl}_XS$. The frontier condition
makes $Y$ a closed saturated set. Local
closedness of $S$ makes it open in $Y$.
By (SD), that nonempty open set contains a
point of $\operatorname{Sm}(Y)$.
The saturated set $T_{\mathrm{sm}}(Y)$ either
contains all of $S$ or misses all of $S$.
The smooth point excludes the former
possibility, so
\[
 S\subset\operatorname{Sm}(Y).                     \tag{SP}
\]

For precision, fix $x\in S$. Openness in $Y$
provides an ambient open set $O$ containing $x$
with $Y\cap O=S\cap O$. From (SP) choose an
embedded smooth representative for $Y$ on
another ambient open neighborhood $V$ of $x$.
Restricting that representative to $O\cap V$
gives exactly $S\cap O\cap V$, with the same
smooth coordinates and inverse coordinates.
Thus each point of $S$ has a smooth embedded
neighborhood without boundary. Its dimension
is locally constant because each such chart
has a fixed dimension on its domain. The
constant-local-dimension variant fixes this
integer on the whole piece; the connected
variant gives the prescribed connectedness;
the fourth variant gives both properties.
Universal coarseness and uniqueness are
those already established in the theorem,
with no additional subdivision.

All closures used in the argument are in
$X$. The smooth germs are subsequently
taken for the same subsets as subsets of
$\mathbb R^m$. None of the steps requires
$X$ to be bounded, closed, or locally
closed in $\mathbb R^m$. If $X$ is empty,
the partition is empty and all the tested
loci are empty.
\end{proof}

\paragraph{Exact relation with the other smooth-locus proof.}
Both arguments use the same human analytic-locus theorem
and the same Malgrange result at the scopes displayed above.
The new density calculation is the finite incidence-order
argument (SI)--(SD). Its output is the same point set
$\operatorname{Sm}(Y)$ for every $Y$, since both loci are
defined by the identical embedded smooth germ condition.
The maps between these point sets are the identity and
its inverse. Consequently the assignments
$T_{\mathrm{sm}}$ are equal, the Boolean operations in
Theorem~\ref{thm:frontier-local-tests} are equal at every
stage, and the resulting partitions in all four variants
are equal. This insert does not present a new proof of
Stasica's or Malgrange's theorem.

\section{The intrinsic piecewise-linear partition}
The same construction detects a manifold germ without referring to an ambient smooth structure. A polyhedron over $R$ is a finite linear simplicial complex, and a model of a definable set is allowed to be a union of open faces. In this paragraph compact over $R$ means definably compact.
\begin{corollary}\label{cor:frontier-intrinsic-pl}
For a definable $X$ over $R$ and finitely many definable marks there is a unique coarsest pure frontier partition saturating the marks and the intrinsic non-PL-manifold locus of each closed saturated union. Its pieces are PL manifolds. The same holds with definably connected pieces. Definable homeomorphisms of marked spaces preserve both partitions. In either partition the union $X_{\le k}$ of the pieces of dimension at most $k$ is closed. For a prescribed finite closed filtration included among the marks, intersecting its layers with $X_{\le k}\setminus X_{\le k-1}$ gives a canonical refinement with pure manifold layers.
\end{corollary}
\sourcecredit{\citet[Theorems 2.1--2.2, pp.~5--6]{Shiota2010PL}; \citet[definitions pp.~2--4 and uniqueness theorem p.~9]{FP_ShiotaII}.}

\begin{proof}
We first give the local comparison on which the all-field and noncompact
assertions depend.  All compact sets in this proof are closed and bounded
definable sets over $R$.  The results needed from the literature are compact compatible triangulation and compact marked Hauptvermutung
\cite[Theorems 2.1--2.2, pp.~5--6]{Shiota2010PL}; the author restates both
in the general ordered-field setting in
\cite[definitions pp.~2--4 and uniqueness theorem p.~9]{FP_ShiotaII}.

\paragraph{Finite models.}
The coordinate map
\[
 \rho:R^m\longrightarrow(-1,1)^m,
 \qquad \rho(x)_i=\frac{x_i}{1+|x_i|},
 \qquad \rho^{-1}(u)_i=\frac{u_i}{1-|u_i|},
\]
is a definable homeomorphism.  Triangulate the closed bounded set
$\overline{\rho(X)}$ with $\rho(X)$ and all the finitely many marked
subsets among the compatible sets.  Its restriction identifies $X$
with a union $U$ of open faces of a finite complex.  This treats sets
which are not locally closed.  The marks need not be closed.

\paragraph{The actual local PL comparison.}
Let $f:A\to B$ be a definable homeomorphism between unions of open
faces of finite complexes, let $a\in A$, and put $b=f(a)$.
Assume first that $A$ has a PL manifold germ of dimension $d$ at $a$.
In that chart choose a closed polyhedral $d$-ball $D$ whose interior
contains $a$ and is open in $A$.  For $d=0$ put $D=\{a\}$.
Continuity and definable compactness make $f(D)$ closed and bounded.
Choose an ambient open neighborhood $W$ of $b$ such that
\[
 B\cap W\subset f(\operatorname{int}D),
 \qquad B\cap W=f(D)\cap W.
\]
There is a closed affine cube $C$ about $b$ lying in $W$.
Then $N=B\cap C=f(D)\cap C$ is a closed bounded semilinear set,
hence a compact polyhedron.  It contains a neighborhood of $b$ in
$B$ and lies inside $f(\operatorname{int}D)$.  The set
$E=f^{-1}(N)$ is closed in $D$ and contains a neighborhood of $a$.

Triangulate the compact marked data $(D,E,\partial D,\{a\})$:
\[
 \theta:Q\longrightarrow D,
 \quad E_0=\theta^{-1}(E),\quad
 B_0=\theta^{-1}(\partial D),\quad a_0=\theta^{-1}(a).
\]
These marks are subpolyhedra.  Compact marked Hauptvermutung applied
to $(Q,B_0,\{a_0\})\to(D,\partial D,\{a\})$ gives a PL
homeomorphism $g$ carrying $B_0$ to $\partial D$ and $a_0$ to $a$.
Thus $Q$ is a PL $d$-manifold near $a_0$; $E_0$ has the same germ
because it contains a neighborhood of $a_0$ in $Q$.
Apply the same human theorem a second time to the actual map
\[
 (E_0,\{a_0\})\xrightarrow{\ f\theta\ }(N,\{b\}).
\]
Its PL replacement carries the regular $d$-germ at $a_0$ to the germ
at $b$.  Since $N$ and $B$ agree near $b$, $B$ is PL regular there.
Applying this argument to $f^{-1}$ proves the converse.
In particular the statement applies to a definable Euclidean chart,
and it proves independence of every model and of the chosen
triangulation.  It proves the claim for the given $f$ at each point;
no global PL replacement of a noncompact $f$ is required.

\paragraph{Definability, density, and locality of the locus.}
For completeness there is an explicit finite map comparing any two
points $a,b$ in the same open face $\sigma$ of a complex $K$.
Stellarly subdivide $\sigma$ and every coface once at $a$, and once
at $b$.  The two resulting complexes are combinatorially identical.
Send $a$ to $b$, fix every original vertex, and extend affinely on
each new simplex.  The inverse fixes the same vertices and sends
$b$ to $a$.  Both maps preserve every original simplex and every
union of its open faces.  Therefore the local PL type and dimension
are constant along each included open face of a model for $Y$.
The singular locus $\Sigma_{\rm PL}(Y)$ is a union of finitely many
such faces, so it is definable.  The regular locus is open by the
definition of a chart.  Its density follows because an interior
point of a maximal included face has a sufficiently small
neighborhood meeting only that face, and every included face is
in the closure of a maximal included face.  These assertions also
hold after restriction to any nonempty relatively open set.
Equality of two set germs is the identity homeomorphism on a
neighborhood, so it preserves this locus.  We have thus verified
all the hypotheses for a local test, including over a non-Archimedean
real closed field.

Apply Theorem~\ref{thm:frontier-local-tests} in its pure and its
connected pure versions.  An atom $S$ is open in $\overline S$.
The saturated singular locus of that closure either contains all
of $S$ or misses it; density of regular points excludes the former.
Every piece is therefore a PL manifold of its assigned dimension.

\paragraph{Naturality as an actual bijection of partition classes.}
A definable homeomorphism $h:X\to X'$ sends a partition
$\mathcal P$ to $h_*\mathcal P=\{h(S):S\in\mathcal P\}$.
The inverse is $(h^{-1})_*$.  Relative closures commute with $h$;
the pointwise comparison above gives
\[
 h\bigl(\Sigma_{\rm PL}(Y)\bigr)
   =\Sigma_{\rm PL}(h(Y)).
\]
The maps also preserve dimensions and definable connectedness.
They are mutually inverse order-preserving maps on the admissible
partition classes.  Applying their universal coarseness property
gives $h_*\mathcal P(X;\Phi)=\mathcal P(X';h\Phi)$, in either
variant.

\paragraph{Closed dimension and prescribed-filtration layers.}
For distinct pieces $S,T$ with $S\subset\overline T$ the frontier
inequality gives $\dim S<\dim T$.  Consequently
\[
 X_{\le k}=\bigcup_{\dim S\le k}\overline S
\]
is closed.  In $L_k=X_{\le k}\setminus X_{\le k-1}$ every
$k$-piece is closed, since its other frontier pieces have smaller
dimension.  Finiteness makes it open there as well.  Thus $L_k$
and every union of its pieces are pure PL $k$-manifolds.
For the given closed filtration define exactly
\[
 E_{j,k}=Y_{j-1}\cup(Y_j\cap X_{\le k}).
\]
These are closed, $E_{j,\dim X}=Y_j=E_{j+1,-1}$, and direct
subtraction gives
\[
 E_{j,k}\setminus E_{j,k-1}
  =(Y_j\setminus Y_{j-1})\cap L_k.
\]
The right side is a union of relatively clopen $k$-pieces.  Removing
repeated terms only removes empty differences.  The formula
therefore gives the asserted actual refinement, and the preceding
transport maps show its canonicity.  For $X=\varnothing$ use the
empty partition and remove all repeated empty filtration terms.
Every connectedness argument over $R$ here uses definable
connectedness, and every compactness argument uses the stated
closed bounded definable convention.
\end{proof}

\subsection{Intrinsic PL germs through a compact marked pair}
\label{sec:frontier-simplex-preserving-proof}

\begin{proof}[A complete proof of Corollary~\ref{cor:frontier-intrinsic-pl}]
Fix the o-minimal expansion of the real closed field $R$.
Every definable object below may use parameters in $R$.
In the compact triangulation and Hauptvermutung inputs,
compact means closed and bounded; a compact polyhedron
is a union of finitely many closed linear simplices.
We use these inputs only in precisely that sense
\cite[pp.~5--6]{Shiota2010PL}
\cite[pp.~2--4 and 9]{FP_ShiotaII}.

\paragraph{Closed bounded images, without an Archimedean assumption.}
We first prove the elementary definable compactness property
needed for the marked inputs. The maximum norm and Euclidean
norm on $R^a$ induce the same topology, since
\[
 \|x\|_\infty\le\|x\|_2\le\sqrt a\,\|x\|_\infty
 \qquad(a\ge1).
\]
The first inequality follows by retaining a maximal square
in the sum; the second bounds every square by that maximal
square. The positive square root exists in the real closed
field. For $a=0$ the space is a singleton.

Finite cylindrical cell decomposition gives a definable
section of every definable projection with nonempty fibers.
For a subset of $R^a\times R$, partition its projection
into base cells and choose, in a fixed finite enumeration,
one cell in the set over each base cell. A graph supplies
its graphing function. A band supplies
$(f+g)/2$, $f+1$, $g-1$, or $0$ according as it has two
finite bounds, only a lower bound, only an upper bound,
or neither. These are definable sections on the base
cells, and their finite union is the required section.
For $b$ fiber coordinates first choose a section
$\sigma'$ for the projection to the first $b-1$ fiber
coordinates; then choose the last coordinate by the
one-coordinate construction, say $\chi$. The section is
\[
 x\longmapsto\bigl(\sigma'(x),\chi(x,\sigma'(x))\bigr).
\]
Induction proves the assertion for every finite $b$.
No continuity of these sections is asserted or needed.

A bounded definable function
$\gamma:(0,\epsilon)\to R$ has a limit at $0^+$.
Choose $M>0$ with $|\gamma|\le M$ and define
\[
 C_\gamma=\{c\in R:\exists\delta\in(0,\epsilon)\
                   \forall t\in(0,\delta),\ \gamma(t)>c\}.
\]
This definable downward-closed set contains every $c<-M$
and no $c\ge M$. O-minimality in one variable makes it
$(-\infty,L)$ or $(-\infty,L]$ for some $L\in R$.
For $\eta>0$, membership of $L-\eta$ gives the eventual
lower bound $\gamma(t)>L-\eta$. The definable set
$\{t:\gamma(t)>L+\eta\}$ either contains an initial
interval at zero or is disjoint from such an interval.
The former would put $L+\eta$ in $C_\gamma$ and is
impossible. Hence eventually $\gamma(t)\le L+\eta$.
Using $\eta/2$ in these bounds proves
$\gamma(t)\to L$. Coordinatewise application gives
a limit for every bounded definable map into $R^a$;
the minimum of the finitely many radii gives convergence
in the maximum norm.

Let $K\subset R^a$ be definable, closed and bounded,
and let $v:K\to R^b$ be continuous and definable.
An unbounded image would allow, for every $0<t<1$,
a definable choice $x(t)\in K$ with
$\|v(x(t))\|_\infty>1/t$.
The bounded map $x(t)$ has a limit $x_0$, which belongs
to $K$ by closedness. Continuity gives
$v(x(t))\to v(x_0)$, hence an eventual finite bound $M'$.
Taking also $t<1/(M'+1)$ is a contradiction.
Thus $v(K)$ is bounded.
For $y\in\operatorname{cl}_{R^b}v(K)$ choose definably
$x(t)\in K$ with $\|v(x(t))-y\|_\infty<t$.
Again $x(t)\to x_0\in K$, so $v(x(t))$ tends both
to $v(x_0)$ and to $y$. The triangle inequality
makes their distance smaller than every positive
element of $R$, hence zero. Thus $y=v(x_0)$ and
$v(K)$ is closed. The empty image has both properties.
The zero-dimensional coordinate cases are immediate
from the singleton description of $R^0$.

\paragraph{Finite models, including noncompact definable sets.}
Define coordinatewise
\[
 b:R^m\longrightarrow(-1,1)^m,\qquad
 b(x)_i=\frac{x_i}{1+|x_i|},\qquad
 b^{-1}(z)_i=\frac{z_i}{1-|z_i|}.
 \tag{PM}
\]
The denominators are positive. Directly,
\[
 1-\left|\frac{x_i}{1+|x_i|}\right|=\frac1{1+|x_i|},
 \qquad
 1+\left|\frac{z_i}{1-|z_i|}\right|=\frac1{1-|z_i|}.
\]
These identities prove the two inverse identities;
the formulas are continuous, including at zero.
Let $C=\operatorname{cl}_{R^m}b(X)\subset[-1,1]^m$.
Finite compatible triangulation of the closed bounded
definable set $C$ gives a finite linear complex $K$
and a definable homeomorphism $\pi:|K|\to C$
compatible with $b(X)$ and all the finitely many
images of prescribed marks
\cite[Theorem~4.4]{CosteHardt}.
Thus $P=\pi^{-1}b(X)$ and the marked traces in $P$
are unions of open faces. The exact model and inverse are
\[
 h=b^{-1}\circ\pi|_P:P\longrightarrow X,\qquad
 h^{-1}=\pi^{-1}\circ b|_X.                         \tag{PI}
\]
This constructs the required model without assuming
that $X$ is closed, bounded, or locally closed.
The empty set has the empty complex and empty model.
For $m=0$, (PM) denotes the identity on the singleton
space with an empty list of coordinates.

\paragraph{An explicit PL motion within an original open face.}
Let $p,q$ belong to the relative interior $\sigma^\circ$
of a simplex of a finite linear complex $K$.
When $\sigma$ is a vertex, $p=q$ and take the identity.
Otherwise subdivide each simplex
$\tau=\sigma*\eta$ containing $\sigma$ into
\[
 [p]*\rho*\eta
 \quad\text{for the facets }\rho\text{ of }\sigma,
\]
and all their faces. These are the stellar subdivision
at $p$. A useful exact verification is the following.
Write the vertices of $\sigma$ as $v_0,\ldots,v_d$,
the barycentric coordinates of $p$ as $c_i>0$,
and those of $x\in\tau$ at these vertices as $a_i(x)$.
Set
\[
 \mu_p(x)=\min_{0\le i\le d}\frac{a_i(x)}{c_i}.
\]
Then $0\le\mu_p(x)\le1$, and
\[
 x=\mu_p(x)p+
    \sum_{i=0}^d\bigl(a_i(x)-\mu_p(x)c_i\bigr)v_i
    +\sum_{w\text{ a vertex of }\eta}a_w(x)w.       \tag{SB}
\]
All coefficients are nonnegative, their sum is one,
and at least one of the displayed $\sigma$-vertex
coefficients is zero. This proves coverage by the
indicated stellar simplices. The equalities
$a_i(x)/c_i=a_j(x)/c_j$ describe the common faces
where more than one minimum is attained. Hence
the simplices meet in their common faces and
form a finite subdivision. On faces not containing
$\sigma$, some $a_i$ vanishes, so $\mu_p=0$ and
the subdivision restricts compatibly to the
unchanged part of the complex.

The corresponding subdivision at $q$ has the same
abstract simplices. The map fixing all original
vertices and sending $p$ to $q$ is affine on every
small simplex:
\[
 u_{p,q}\left(tp+\sum_i\lambda_i w_i\right)
      =tq+\sum_i\lambda_i w_i,\qquad
 t,\lambda_i\ge0,\quad t+\sum_i\lambda_i=1.          \tag{ST}
\]
The formulas agree on common faces. Reversing $p,q$
gives its inverse, since each composition fixes
the vertices and is affine on the corresponding
small simplex. Thus $u_{p,q}$ is a PL homeomorphism.
Each original simplex is carried to itself,
and so are its faces and its open face. Every
union of original open faces is therefore preserved.

There is a definable isotopy
\[
 H(x,s)=(1-s)x+s\,u_{p,q}(x),\qquad
 p_s=(1-s)p+sq,\qquad 0\le s\le1.                  \tag{SH}
\]
Its slice $H_s$ is $u_{p,p_s}$ by (ST).
Every barycentric coordinate $c_i(s)$ of $p_s$
is positive. For completeness the inverse is
jointly continuous in the parameter: on
$\tau=\sigma*\eta$ put
\[
 \mu_s(y)=\min_i\frac{a_i(y)}{c_i(s)},\qquad
 J(y,s)=y+\mu_s(y)(p-p_s).                         \tag{SJ}
\]
Off the closed star of $\sigma$, put $J(y,s)=y$.
Formula (SB), with $p_s$ in place of $p$,
places $y$ in a stellar simplex at $p_s$ and
shows that its coefficient at $p_s$ is exactly
$\mu_s(y)$. Formula (SJ) replaces that coefficient
by the same coefficient at $p$. It is therefore
$u_{p_s,p}(y)$ and satisfies
\[
 J(H(x,s),s)=x,\qquad H(J(y,s),s)=y.
\]
Each quotient in (SJ) is jointly continuous because
its denominator is positive, and the minimum of
finitely many continuous functions is continuous.
On an interface face missing a vertex of $\sigma$
one has $\mu_s=0$, so the formula agrees with
the identity outside the star. On a common face
of two simplices containing $\sigma$, all the
$\sigma$-coordinates agree, so the formulas agree.
Finite pasting on the closed simplices proves
joint continuity everywhere.
Hence $(x,s)\mapsto(H(x,s),s)$ is a definable
homeomorphism with inverse $(y,s)\mapsto(J(y,s),s)$.
Each slice is PL and preserves every original
open face. The joint inverse is verified here in addition; the slice inverses already occur in the proof above.

In particular the restrictions of $u_{p,q}$
and $u_{q,p}$ identify the PL germs at any
two points of the same selected open face.

\paragraph{A compact marked pair at the specified point.}
Let $P\subset|K|$ and $Q\subset|L|$ be unions
of open faces and let $f:P\to Q$ be a definable
homeomorphism. Its inverse is definable.
Suppose $p\in P$ has a PL manifold germ of
dimension $d$. Choose a PL chart
\[
 \varphi:V\longrightarrow O\subset R^d,
\]
where $V$ is open in $P$, $O$ is open in $R^d$,
and $p\in V$. A PL germ admits a restriction
with finitely many linear pieces; use such
a restriction. Choose $a>0$ such that
\[
 C=\prod_{\nu=1}^d
    [\varphi(p)_\nu-a,\varphi(p)_\nu+a]\subset O,
 \qquad
 A=\varphi^{-1}(C),\quad B=\varphi^{-1}(\partial C).
 \tag{CB}
\]
The radius can be chosen with the closed cube
inside $O$, by first choosing an open cube and
then halving its radius. Both $A$ and $B$ are
compact polyhedra. Explicitly subdivide $C$
by the finitely many affine pieces of
$\varphi^{-1}$, also respecting $\partial C$,
and triangulate the resulting polytopes by
their face barycenters and chains of faces.
On every resulting simplex $\varphi^{-1}$
is affine and injective, so its image is
a closed bounded simplex; their finite union
is $A$, and the boundary subfamily gives $B$.
We have
\[
 A\setminus B=\varphi^{-1}(C^\circ),\qquad
 p\in A\setminus B,\qquad
 A\setminus B\text{ open in }P.                    \tag{CO}
\]
For $d=0$ use $C=C^\circ=R^0$, $\partial C=\varnothing$,
$A=\{p\}$, and $B=\varnothing$; the chart makes
$\{p\}$ open in $P$.

The closed bounded image result makes $f(A)$,
$f(B)$, and $\{f(p)\}$ compact definable subsets
of the finite polyhedron $|L|$.
The simultaneous triangulation preserving every
original simplex gives a definable homeomorphism
$\tau:|L|\to|L|$ for which
\[
 A'=\tau^{-1}f(A),\qquad B'=\tau^{-1}f(B),\qquad
 \{p'\}=\tau^{-1}\{f(p)\}                           \tag{CT}
\]
are polyhedra
\cite[p.~6]{Shiota2010PL}\cite[p.~9]{FP_ShiotaII}.
The map and its inverse preserve each original
simplex and each original open face, so
$\tau(Q)=Q=\tau^{-1}(Q)$.

There is the exact definable homeomorphism of
compact marked pairs
\[
 e=\tau^{-1}\circ f|_A:
       (A;B,\{p\})\longrightarrow(A';B',\{p'\}),
 \qquad
 e^{-1}=f^{-1}\circ\tau|_{A'}.                      \tag{CE}
\]
When the ambient dimensions differ, embed both
in a common $R^N$ by adding zero coordinates;
the coordinate projections are their inverse
maps on the images. These linear maps preserve
all the marked sets and the PL structures.
Apply the compact marked o-minimal
Hauptvermutung to (CE)
\cite[Theorem~2.1]{Shiota2010PL}
\cite[compact-family uniqueness, p.~9]{FP_ShiotaII}.
It supplies a PL homeomorphism
\[
 g:A\longrightarrow A',\qquad
 g(B)=B',\qquad g(p)=p'.                            \tag{CG}
\]
Both the boundary and the specified center
are included among the compact marks.

By (CO)--(CG),
\[
 A'\setminus B'=\tau^{-1}f(A\setminus B)
\]
is open in $Q$. The map $g\circ\varphi^{-1}$
takes $C^\circ$ PL homeomorphically onto it,
with inverse $\varphi\circ g^{-1}$.
The two points $p'$ and $f(p)$ lie in the
same original open face because $\tau$
preserves that face. Use (ST) to set
$u=u_{p',f(p)}$, a PL homeomorphism preserving
$Q$ with inverse $u_{f(p),p'}$.
The required chart at the actual image point
is
\[
 \Psi=u\circ g\circ\varphi^{-1}:
 C^\circ\longrightarrow u(A'\setminus B'),
 \qquad
 \Psi^{-1}=\varphi\circ g^{-1}\circ u^{-1}.          \tag{PC}
\]
Its image is open in $Q$ and contains $f(p)$.
Every map in (PC) is PL, and the displayed
inverse proves the exact chart identities.
The same construction applied to $f^{-1}$
gives the converse. Therefore, for every $d$,
\[
 \begin{gathered}
 p\text{ has a PL manifold germ of dimension }d\\
 \Longleftrightarrow\\
 f(p)\text{ has a PL manifold germ of dimension }d.
 \end{gathered}
 \tag{PG}
\]
Only the compact polyhedra and compact marked
subsets in (CT)--(CE) were inputs to the two
imported PL theorems.

\paragraph{Model independence, definability, locality, and density.}
For a definable homeomorphism $v:X\to X'$ and models
$h:P\to X$, $h':Q\to X'$, the change of models is exactly
\[
 F=(h')^{-1}\circ v\circ h:P\longrightarrow Q,\qquad
 F^{-1}=h^{-1}\circ v^{-1}\circ h'.                 \tag{MC}
\]
Apply (PG) to these maps. Taking $v=\operatorname{id}_X$
proves independence of the chosen model, and taking
general $v$ proves pointwise invariance under every
definable homeomorphism, with each dimension preserved.

In a fixed open-face model the PL germ of a given
dimension is constant along every original open face,
by (ST) and its inverse. Its locus is therefore a
union of a subfamily of finitely many open faces,
hence is definable. A chart of dimension $d$ has
local dimension $d$: local dimension is the minimum
of the dimensions of definable open neighborhoods
of the point, because each such neighborhood
contains a ball and the balls are such neighborhoods.
A definable homeomorphism gives a bijection between
these neighborhoods, with inverse induced by its
inverse, and preserves their dimensions. Applying
this to the finite PL chart identifies the local
dimension with that of an open subset of $R^d$.
Thus $d$ is unique, and its possibilities lie in
the finite range from $0$ to the dimension of the
model. Images under (PI) define a well-defined
definable locus $\operatorname{PL}(X)$.
For each closed definable $Y\subset X$ set
\[
 T_{\mathrm{PL}}(Y)=Y\setminus\operatorname{PL}(Y).
 \tag{PT}
\]
This is an individually definable subset of $Y$.

To prove the precise locality required for the
local-test theorem, let closed definable $Y,Z$
have equal traces on an open neighborhood of
$x$ in $X$. Membership of $x$ in the two sets
agrees. If $x$ is outside them both, it is
outside both tests. Otherwise choose by (PI)
one model of $Y\cup Z$ compatible with the
two marked subsets $Y,Z$. Their preimages
$P_Y,P_Z$ are open-face unions. The model
identifies their germs at the common preimage
of $x$, because the two traces are equal.
A PL chart for one germ restricts to the
common neighborhood and is then a chart
for the other; its inverse restricts to the
same chart image. Reversing the roles gives
the inverse correspondence of charts.
By model independence these are exactly
the intrinsic PL properties in (PT).
Their test memberships agree, proving locality.

The PL locus is dense in every definable set.
In an open-face model select the faces maximal
among the selected faces, ordered by being
a face of another selected simplex.
For a point in one such open face
$\sigma^\circ$, no other selected face
has closure containing it: such a closure
would contain $\sigma$ as a face and
contradict maximality. Removing the finitely
many other face closures gives an open
neighborhood in the model inside
$\sigma^\circ$. Thus the maximal selected
open faces are open in the model. Every
selected face is a face of a maximal
selected face by finiteness, so their
union is dense.

If the vertices of a maximal face are
$v_0,\ldots,v_d$, the affine chart and its
inverse are
\[
 \sum_{i=0}^dt_iv_i\longmapsto(t_1,\ldots,t_d),
 \qquad
 (t_1,\ldots,t_d)\longmapsto
       v_0+\sum_{i=1}^dt_i(v_i-v_0).
\]
Its image is the open set
$\{t_i>0,\ \sum_{i=1}^dt_i<1\}\subset R^d$.
In dimension zero both spaces are singletons.
All these points are therefore PL points.
Transport through the model proves
\[
 \operatorname{cl}_Y\operatorname{PL}(Y)=Y
 \quad\text{for every definable }Y.                 \tag{PD}
\]
For the empty set the equality is the empty equality.

\paragraph{The canonical partitions and their exact transport.}
Apply Theorem~\ref{thm:frontier-local-tests} to the
marks and (PT), first in its constant-local-dimension
variant and then in its variant also requiring
definable connectedness. Let $S$ be a nonempty
piece in either result. The set
$Y=\operatorname{cl}_XS$ is closed and saturated,
and $S$ is open in $Y$. By (PD) it contains a
point of $\operatorname{PL}(Y)$.
Saturation of $T_{\mathrm{PL}}(Y)$ forces that
test either to contain or to miss $S$, so it
misses $S$. Each point of $S$ consequently
has a PL chart in $Y$. Restricting the chart
to the open subset $S$ gives the corresponding
chart of the germ of $S$, with the restricted
inverse. Equivalently, this restriction can
be performed in a common compatible model
of $Y$ marked by $S$, followed by the
model-independence assertion. Thus $S$ is
an intrinsic PL manifold without boundary.
Its dimension is constant by the chosen
variant, and connectedness is present in
the second variant. Theorem~\ref{thm:frontier-local-tests}
gives universal coarseness and uniqueness
in the stated candidate classes.

Let $v:X\to X'$ be a definable homeomorphism
carrying each mark to its corresponding mark.
For a finite partition put
\[
 v_*(\mathcal P)=\{v(S):S\in\mathcal P\}.
\]
The inverse operation is $(v^{-1})_*$:
both compositions fix each piece.
They preserve refinement because direct
and inverse images under a bijection
preserve inclusions. Relative closures obey
\[
 v(\operatorname{cl}_XA)
       =\operatorname{cl}_{X'}v(A).                \tag{RC}
\]
Indeed a neighborhood of $v(x)$ meets
$v(A)$ exactly when its inverse-image
neighborhood of $x$ meets $A$; the
neighborhood bijection proves both
inclusions. Open and closed subsets
are likewise transported. Thus local
closedness and the frontier condition
are preserved. A definable separation
of an image piece pulls back to a
definable separation of its preimage,
and the same argument with $v^{-1}$
proves exact preservation of definable
connectedness. The neighborhood
minimum argument already given proves
\[
 \dim_xS=\dim_{v(x)}v(S).                           \tag{LD}
\]
Finally (PG) for the restriction of $v$
to each closed definable $Y$ proves
\[
 v(T_{\mathrm{PL}}(Y))
       =T_{\mathrm{PL}}(v(Y)).                     \tag{TT}
\]
Therefore $v_*$ and $(v^{-1})_*$
are mutually inverse, refinement-preserving
maps between the full candidate classes,
including the closed-union tests and
the marks. The inverse image of any
candidate on $X'$ refines the coarsest
partition on $X$; applying $v_*$
proves that the image of that partition
is coarsest on $X'$. Uniqueness identifies
it with the prescribed partition there.
This establishes naturality piece by piece
in both versions, including empty spaces.

\paragraph{Closed dimension sublevels and pure layers.}
For distinct pieces $S,T$ with
$S\subset\operatorname{cl}_XT$ the relative
frontier inequality gives
\[
 \dim S<\dim T,
\]
since $S\subset\operatorname{cl}_XT\setminus T
\subset\operatorname{cl}_{R^m}T\setminus T$.
Write
\[
 X_{\le k}=\bigcup_{\dim S\le k}S,\qquad
 X_{\le-1}=\varnothing.
\]
Each closure of a piece of dimension at
most $k$ consists of pieces of dimension
at most $k$. Finiteness now gives
\[
 \operatorname{cl}_XX_{\le k}
  =\bigcup_{\dim S\le k}\operatorname{cl}_XS
  =X_{\le k}.                                      \tag{DC}
\]
For $L_k=X_{\le k}\setminus X_{\le k-1}$,
every $k$-dimensional piece $S$ is closed
in $L_k$, because its other frontier
pieces have smaller dimension.
Its complement in $L_k$ is a finite
union of other such closed pieces,
so $S$ is also open in $L_k$.
A chart on that open piece supplies
a chart of $L_k$ at each of its points.
Hence every nonempty $L_k$ is a pure
$k$-dimensional PL manifold: all its
local dimensions are $k$, and its
global dimension is $k$ by the
finite-union dimension formula.
No connectedness of the entire layer
is required.

Take a marked closed filtration
$\varnothing=Y_{-1}\subset Y_0\subset\cdots
\subset Y_t=X$. Its members are saturated.
For nonempty $X$ set $n=\dim X$ and
\[
 E_{j,k}=Y_{j-1}\cup(Y_j\cap X_{\le k}),
 \qquad 0\le j\le t,\quad -1\le k\le n.              \tag{FL}
\]
These sets are closed by (DC) and increase
with $k$. Their endpoints satisfy
\[
 E_{j,-1}=Y_{j-1},\qquad E_{j,n}=Y_j,\qquad
 E_{j,n}=E_{j+1,-1}\quad(j<t).
\]
Thus their lexicographic order is a
closed filtration containing all the
original members. For $k\ge0$ exact
membership calculation gives
\[
 E_{j,k}\setminus E_{j,k-1}
     =(Y_j\setminus Y_{j-1})\cap L_k.                \tag{FD}
\]
A point in either side belongs to $Y_j$,
misses $Y_{j-1}$, and has dimension layer
exactly $k$; these three conditions
prove the two inclusions. The right
side is a union of whole pieces because
the marks are saturated. Such pieces
are relatively clopen in $L_k$, so every
nonempty difference in (FD) is a pure
$k$-dimensional PL manifold. Transitions
between the $j$-blocks are equalities.
Removing repeated terms removes only
empty differences: between any two
retained consecutive distinct terms,
all omitted terms equal the first.
The new nonempty difference is
therefore one of the already proved
differences (FD).

For $X=\varnothing$ every filtration
member is empty, and the reduced
filtration is its single empty term,
with no layers. No dimension index
with endpoint $-\infty$ is formed.
Finally (LD), piecewise naturality,
and the defining formula (FL) give
\[
 v(X_{\le k})=X'_{\le k},\qquad
 v(E_{j,k})=E'_{j,k}
\]
for corresponding marked filtrations.
These formulas and uniqueness of the
partition prove the asserted canonicity.
\end{proof}

\paragraph{Exact relation with the compact-neighborhood route.}
Fix the same $f:P\to Q$, point $p$, chart $\varphi$,
and compact ball $A$ with boundary $B$ as in (CB).
In the other proof one chooses a compact semilinear
neighborhood $N$ of $f(p)$ inside $f(A\setminus B)$.
Write $E=f^{-1}(N)$, choose a compatible triangulation
$\theta:Q_0\to A$, and put
\[
 E_0=\theta^{-1}(E),\quad B_0=\theta^{-1}(B),
 \quad a_0=\theta^{-1}(p).
\]
That proof supplies PL homeomorphisms
$g_1:Q_0\to A$ and $g_2:E_0\to N$
with $g_1(B_0)=B$, $g_1(a_0)=p$,
and $g_2(a_0)=f(p)$.
Choose the simplex-preserving $\tau$ above
also compatible with the extra compact mark $N$,
so that $N'=\tau^{-1}N$ is a polyhedron.
There is then the exact commutative identity
\[
 (\tau^{-1}|_N)\circ(f\circ\theta|_{E_0})
     =(\tau^{-1}\circ f|_E)\circ(\theta|_{E_0}).
 \tag{SQ}
\]
The inverse maps in this square are the corresponding
restrictions of $\theta^{-1}$, $f^{-1}$, and $\tau$.
A common compact marked map is
\[
 \tau^{-1}\circ f\circ\theta:
 (Q_0;E_0,B_0,\{a_0\})
 \longrightarrow(A';N',B',\{p'\}).
\]
All its marks are compact polyhedra. The same marked
Hauptvermutung gives a PL replacement $g_0:Q_0\to A'$
preserving all three marks. Its comparison with
(CG) is the actual PL homeomorphism
$g^{-1}g_0:Q_0\to A$, with inverse $g_0^{-1}g$;
its comparison with the first replacement is
$g_0g_1^{-1}:A\to A'$, with inverse $g_1g_0^{-1}$.
The first of these sends $E_0$ exactly to
$g^{-1}(N')$, and the second sends $g_1(E_0)$
exactly to $N'$; these are the marked-set
relations actually warranted by the maps.

For an explicit comparison of the charts at the
specified point, use
\[
 \Psi_f=u\,g\,\varphi^{-1},\qquad
 \Psi_r=g_2\,g_1^{-1}\,\varphi^{-1}.
\]
Restrict the second domain to a neighborhood
where $g_1^{-1}\varphi^{-1}$ lies in $E_0$,
then to the inverse image of the interior of
$N$ relative to $Q$. Such neighborhoods
contain the chart center, since $E_0$
is a neighborhood of $a_0$ and $N$ is a
neighborhood of $f(p)$. Its image is then
open in $Q$. Intersect that image with the
open image of $\Psi_f$ and restrict both
charts to the preimages of the intersection.
Their exact PL transition maps are
\[
 \Psi_r^{-1}\Psi_f
    =\varphi g_1g_2^{-1}ug\varphi^{-1},\qquad
 \Psi_f^{-1}\Psi_r
    =\varphi g^{-1}u^{-1}g_2g_1^{-1}\varphi^{-1}.
\]
Cancelling adjacent inverse factors proves
that their compositions are the identity
on the respective restricted domains.
Thus the two compact constructions give
explicitly related PL charts of the same
pointwise germ, and consequently the same
test (PT), the same canonical partitions,
and the same filtrations (FL).

Beke's filtration uses the locus of local compactness \cite[\S1, Example~1.7 and construction following it]{FP_Beke2011}. For $I=[0,1]$, the compact-neighborhood locus is $z(I)=I$, so the first Beke layer is the whole interval.  Corollary~\ref{cor:frontier-intrinsic-pl} gives the two pieces $\{0,1\}$ and $(0,1)$.  The identity of $I$ induces the quotient map from this two-point piece space to Beke's one-point piece space.  It has no inverse as a bijection of partitions, since the finite piece sets have different cardinalities.  At an endpoint the local first integral homology is zero, whereas at an interior point it is $\mathbb Z$, which is the precise pointwise PL test forcing the cut. Even for compact polyhedra the PL partition need not have a constant link along each piece.
\begin{example}\label{ex:frontier-varying-links}
There is a compact finite polyhedron $X\subset\mathbb R^5$ whose intrinsic non-PL-manifold locus is a PL circle $S$, whose complement is a connected PL surface, and whose two coarsest intrinsic partitions are both $\{X\setminus S,S\}$.  The pointed ambient germ varies locally along $S$, so this partition has no local conical product along that piece.  The finer filtration $X_0=\partial J$, $X_1=S$, $X_2=X$ in the proof does have local conical charts, including codimension-one strata.
\end{example}
\sourcecredit{\citet[\S1, Example~1.7 and construction following it]{FP_Beke2011}; \citet[Proposition~7.4 and Exercise~7.5, p.~28]{C4MatousekTopology2014}; \citet[Theorem~2.26 and following discussion, p.~126]{HatcherAT}; \citet[Definition~1.10, pp.~5--6]{C4ChataurSaralegiTanre2019}.}

\begin{proof}
Glue three closed triangles, with their entire boundary circles identified by PL maps with a circle $S$. Glue a two-sphere to this complex along a closed arc of the sphere identified with a proper closed arc $J\subset S$. Off $S$ there are three open disks and a slit sphere. Join each open disk to the slit sphere by removing the interiors of disjoint small PL disks in the two regular regions and attaching a cylinder along their boundary circles. This leaves the germs along $S$ untouched and makes the complement a connected PL surface. We use Matou\v{s}ek's moment-curve realization
\cite[Proposition~7.4 and Exercise~7.5, p.~28]{C4MatousekTopology2014}.
The finite triangulated gluing embeds in $\mathbb R^5$: points with distinct parameters on the moment curve have every six affinely independent, so the linear images of any two simplices meet precisely in their common face.

The local-homology manifold test is Hatcher's
\cite[Theorem~2.26 and following discussion, p.~126]{HatcherAT}.
Off $J$ on $S$ the link has two vertices and three incident edges connecting them. Over the interior of $J$ the sphere adds two edges. At an endpoint it adds a circle meeting the old link at one vertex. Thus local second homology has respective ranks $2,4,3$, all greater than one. The singular locus is exactly $S$. Its complement and $S$ are connected manifolds, the closure of the complement is the whole space, and the only closed unions are the empty set, $S$ and the whole. Their singular loci are empty, empty and $S$. This proves coarseness even when connectedness is prescribed. For a conical neighborhood the punctured cone retracts radially to its link, and the long exact sequence of the pair gives
\[
 H_2(X,X\setminus\{x\};\mathbb Z)
   \cong\widetilde H_1(\operatorname{Lk}_xX;\mathbb Z).
\]
For a connected graph, contracting a maximal tree leaves $e-v+1$ circles.  This proves the ranks used above directly.  We use the conical-chart convention of Chataur, Saralegi-Aranguren
and Tanr\'e \cite[Definition~1.10, pp.~5--6]{C4ChataurSaralegiTanre2019},
who attribute the concept to Siebenmann; this convention permits
codimension-one strata. In a proposed product chart $U\times cL$ along $S$, choose a small interval in $U$ and translate one center to a nearby center.  The map $(u,z)\mapsto(u+v,z)$, restricted to smaller product neighborhoods, is an actual pointed homeomorphism.  It would identify the displayed local homology groups.  The ranks change in every neighborhood of each endpoint of $J$, which rules out that chart.  Conversely the filtration $\partial J\subset S\subset X$ has product-page charts on the two open arcs of $S\setminus\partial J$, ordinary disk charts off $S$, and finite polyhedral cone charts at the two endpoints.  Its three layer pieces map to the two canonical pieces by sending both $\partial J$ and $S\setminus\partial J$ to $S$ and leaving $X\setminus S$ fixed.  The identity of $X$ realizes this precise refinement map.  Thus the obstruction concerns this quotient of partitions of the same space.
\end{proof}

\begin{example}[A prescribed parametrization of a closed part]\label{ex:frontier-prescribed-triangulation}
A compact semialgebraic pair $Y\subset X$ can have a prescribed finite straight triangulation of $Y$ whose identity realization does not extend to a finite triangulation of $X$, even after arbitrary finite linear subdivision.  Every closed bounded definable set over an o-minimal real closed field nevertheless has a finite triangulation compatible with any finite definable marked family.  Given such an $h:|K|\to X$ with $h(|L|)=Y$, a prescribed $\tau:|P|\to Y$ whose transition $h^{-1}\tau:|P|\to|L|$ is PL extends after finite linear subdivision and simplicial identification.
\end{example}
\sourcecredit{\citet[Theorem~2.26 and following discussion, p.~126]{HatcherAT}; \citet[Theorem~2.14, p.~17; Lemma~2.17, p.~19]{CMRourkeSanderson1972}; \citet[Theorem~4.4 and proof, pp.~42--44]{CosteHardt}.}

\begin{proof}
We apply Hatcher's local-homology calculation
\cite[Theorem~2.26 and following discussion, p.~126]{HatcherAT}.
In $\mathbb R^3$ take the square $Y=[-2,2]^2\times\{0\}$ and attach the wall of the round unit cylinder $x^2+y^2=1$, $0\le z\le1$ to obtain $X$. Prescribe the identity on a straight triangulation of $Y$. At each point of the common circle $C$ the link is three arcs with the same two endpoints. The rank of its first integral homology, and hence of the local second homology of $X$, is $3-2+1=2$. Off $C$ every point has a disk or half-disk neighborhood and this rank is one or zero. In a finite triangulation the rank is constant on each open simplex by its link description. The preimage of $C$ would thus be a closed union of open simplices, hence a subcomplex. Its realization on the square would make $C$ a finite union of straight simplices. For distinct $p,q$ on the unit circle and $0<t<1$, the exact identity $\|(1-t)p+tq\|^2=1-t(1-t)\|p-q\|^2<1$ excludes a straight segment on the circle.  A finite union of zero-simplices is finite, whereas the circle is infinite.  This is the contradiction.

For the converse we use the simplicial-subdivision theorem and
the extension of a subdivision along a simplicial injection of
Rourke and Sanderson \cite[Theorem~2.14, p.~17; Lemma~2.17, p.~19]{CMRourkeSanderson1972}.
Let $h:|K|\to X$ carry the subcomplex $L$ to $Y$. If $h^{-1}\tau$ is PL for the prescribed realization $\tau:|P|\to Y$, triangulate this PL isomorphism by finite linear subdivisions. Extend the resulting subdivision of $L$ over $K$, simplex by simplex in increasing dimension, by coning the already subdivided boundary of each remaining simplex to its barycenter. The subdivided $L$ is now simplicially identified with the subdivided $P$ and $h$ restricts to $\tau$ under this identification. Existence of an initially compatible triangulation for finitely many semialgebraic marks is Coste's definable triangulation theorem \cite[Theorem~4.4 and proof, pp.~42--44]{CosteHardt}; its conclusion does not prescribe this transition.
\end{proof}

\section{Embedding dependence and a weaker filtration}

\begin{proposition}\label{prop:frontier-test-transport}
Let $h:(X,\Phi)\to(X',\Phi')$ be a definable homeomorphism
of marked spaces carrying each test to its corresponding test:
\[
 h(T_j(Y))=T'_j(h(Y))
 \quad\text{for every relatively closed definable }Y\subset X.
\]
Then $h$ carries each of the four coarsest partitions in
Theorem~\ref{thm:frontier-local-tests} to its counterpart on $X'$.
For embedded real smooth partitions this includes restrictions
of ambient Nash diffeomorphisms.  The cusp example below gives
the complete failure for arbitrary semialgebraic homeomorphisms.
\end{proposition}
\sourcecredit{\citet[Definition~3.14, p.~31; Proposition~3.17(2), pp.~32--33]{CosteHardt}; \citet[p.~7]{C4FernandoNash2018}.}

\begin{proof}
Define $h_*\mathcal P=\{h(S):S\in\mathcal P\}$.  Its inverse
is $(h^{-1})_*$.  The maps preserve local closedness and relative
closures.  They carry closed saturated unions bijectively to
closed saturated unions, and the displayed identity carries
each saturation requirement to its counterpart.  Definable connectedness is preserved because the two maps carry
definable separations to one another. Local definable dimension is
preserved by Coste's dimension invariance on the corresponding
cofinal families of definable neighborhoods
\cite[Definition~3.14, p.~31; Proposition~3.17(2), pp.~32--33]{CosteHardt}.  Thus these are inverse order-preserving maps
of each of the four admissible classes.  The unique coarsest
elements correspond under them.  For real semialgebraic subsets the smooth-locus identity is
Fernando's Lemma~2.3 \cite[p.~7]{C4FernandoNash2018}.
For an ambient Nash diffeomorphism, composing an embedded $C^\infty$ chart with the
map or with its smooth inverse proves the required identity
of smooth loci directly on each closed $Y$.
\end{proof}

\begin{example}[A compact cusp]\label{ex:frontier-cusp}
For the unmarked interval $[-1,1]$ the least smooth partition has its two endpoints in one piece and its open interval in the other. For $C=\{(t^2,t^3):-1\le t\le1\}$ the endpoints and the origin form one piece, and the two open arcs together form the other. Their coarsest connected versions have respectively three and five pieces.
\end{example}
\sourcecredit{\citet[\S2.4, pp.~26--27; Figure~B.5, p.~346]{C4MontaldiSBC2021}.}

\begin{proof}
The underlying cusp is the classical example described by Montaldi
\cite[\S2.4, pp.~26--27; Figure~B.5, p.~346]{C4MontaldiSBC2021}.
The linear map \(L(x,y)=(-3x,2y)\), with inverse
\(L^{-1}(u,v)=(-u/3,v/2)\), carries \((t^2,t^3)\) to the
source parametrization \((-3t^2,2t^3)\). We calculate the tested
partitions on the compact arc \(-1\le t\le1\).
The displayed parametrization is a semialgebraic homeomorphism: its inverse is $y/x$ away from the origin and $0$ at the origin, where continuity follows from $|t|=\sqrt{x}$. At the cusp the limiting direction of normalized secants on both sides is $(1,0)$, whereas an embedded smooth curve at an interior point has both tangent directions. The endpoints are one-sided in both spaces. All remaining points have embedded smooth interval charts. The nonsmooth set $F$ of the entire space must be saturated. In both cases $F$ is finite and smooth of dimension zero. The only closed unions in $\{F,X\setminus F\}$ are $\varnothing,F,X$. Thus the partition works and is coarsest. After separating the finite points and the open arcs, each closed union is smooth on the open arcs and its nonsmooth set consists of vertices. Any connected refinement must separate those components.
\end{proof}
Call a filtration weak if it is a finite increasing chain of closed sets whose successive differences are embedded smooth manifolds of individual constant dimensions. A layer may be disconnected.
\begin{proposition}\label{prop:frontier-weak-pure-four}
There is a compact real semialgebraic set $X\subset\mathbb R^4$ of local dimension two everywhere with two closed filtrations, each having embedded smooth layers of dimensions $0,1,2$, whose only common coarsening is $\{X\}$.  The set $X$ is not a topological manifold or an intrinsic PL manifold, so the two filtrations admit no common weak regular coarsening.
\end{proposition}
\sourcecredit{\citet[p.~167]{C4MunkresTopology2000}; \citet[Theorem~2.26 and following discussion, p.~126]{HatcherAT}.}

\begin{proof}
In stereographic coordinates $(x,y)$ away from the north pole $N$ of $S^2$ put
\[
 h=\frac{\sqrt{(x-1)^2+y^2}+\sqrt{(x+1)^2+y^2}-2}{1+x^2+y^2},
 \qquad h(N)=0.
\]
The triangle inequality shows $h\ge0$. Its zero set in the chart is the segment $A=[-1,1]\times\{0\}$. Writing $\rho^2=x^2+y^2$ bounds the numerator by $2\rho$, which gives continuity at $N$. The function is smooth away from $N$ and the endpoints $a,b$ of $A$. In $S^2\times\mathbb R$ take the union $X$ of the zero section and the graph. The two sheets are compact semialgebraic copies of $S^2$ and meet on $A\cup\{N\}$. Let $C$ be the circle on the zero section extending $y=0$. The two filtrations, ending at $X$, begin with
\[
 \{a,b,N\}\ \subset\ A\cup\{N\},\qquad
 \{N\}\ \subset\ C .
\]
The middle layers are open arcs. Off the closed middle sets the top layers consist of open parts of disjoint smooth sheets, separated locally by positive height. In the second filtration the upper sheet is taken away from its intersection with $C$, namely $A\cup\{N\}$. Thus all layers are smooth.

In any common coarsening $N,a,b$ belong to one piece. Since $a$ is in the second middle layer, that piece contains $C\setminus\{N\}$, hence the first middle layer and a point in the first top layer. It must contain the whole first top layer. The sole common coarsening is $X$. At an interior point of $A$ the germ is two disks glued along a diameter. The two sheet projections give this homeomorphism by compactness
on small closed coordinate disks: the continuous bijection from
their diameter pushout to the sheet union is a homeomorphism by
Munkres's Theorem~26.6 \cite[p.~167]{C4MunkresTopology2000}. The link is two circles glued at their two diameter endpoints. Its first homology is free of rank $4-2+1=3$, so the local second homology is $\mathbb Z^3$. Hatcher's local-homology criterion
\cite[Theorem~2.26 and following discussion, p.~126]{HatcherAT}
excludes a topological manifold: local second homology would be
\(\mathbb Z\) in dimension two and zero in every other dimension.
A PL chart would give a topological chart by the same map and inverse.
\end{proof}
The frontier property fails already for the first filtration. The closure of its open segment meets only two members of its three-point layer.

\begin{example}\label{ex:frontier-weak-three}
There is a compact semialgebraic subset of $\mathbb R^3$ with two closed filtrations whose layers are embedded smooth manifolds of dimensions $0,1,2$ and whose only common coarsening is the whole space, which is not a manifold of a single dimension.  Thus there is no common weak coarsening for either smooth or intrinsic PL regularity.  The same formulas over every real closed field give a closed bounded definable example, with definable smoothness and the intrinsic finite PL convention.
\end{example}
\sourcecredit{\citet[Theorem~2.26, p.~126]{HatcherAT}; \citet[Theorems~2.1--2.2, pp.~5--6]{Shiota2010PL}; \citet[definitions pp.~2--4 and marked uniqueness p.~9]{FP_ShiotaII}; \citet[Definition~3.14, p.~31; Lemma~3.15 and Corollary~3.16, p.~32;
Proposition~3.17(2), pp.~32--33]{CosteHardt}.}

\begin{proof}
Take the surface $S$ given by $x^2+y^2=z^2(1-z)$, $0\le z\le1$. Its complement of the origin $p$ is a smooth open disk via $(u,v)\mapsto(au,av,a)$, $a=1-u^2-v^2$, with inverse $(x/z,y/z)$. For $-1/4\le t\le1/4$ put $c(t)=(t\sqrt{1-t},0,t)$. Its negative half $J$, including $p$, adjoins an external arc to $S$; its positive half $K$ lies in $S$. Write $q=c(-1/4)$, $b=c(1/4)$. The two closed filtrations of $S\cup J$ begin respectively with $\{p,q\}\subset J$ and $\{q,b\}\subset J\cup K$. Their middle layers are smooth open arcs, and their top layers are open subsets of $S\setminus\{p\}$. The finite layers put $p,q,b$ together in a common coarsening. The first top layer contains $b$ and the second middle layer contains $p$; together with $q$ these exhaust the space. Its local dimension is one on the external arc and two on the open
surface, excluding a single pure manifold layer by Hatcher's
invariance of dimension \cite[Theorem~2.26, p.~126]{HatcherAT}. The formulas for the chart and its inverse, and for the arc with last coordinate $t$, hold over every real closed field.  Their derivatives give the same nonzero-rank identities there.  They are definable Euclidean charts, so the exact local comparison
in Corollary~\ref{cor:frontier-intrinsic-pl} proves PL regularity of
every layer over that field. The results used in that comparison are Shiota's finite triangulation and Hauptvermutung statements
\cite[Theorems~2.1--2.2, pp.~5--6]{Shiota2010PL}
\cite[definitions pp.~2--4 and marked uniqueness p.~9]{FP_ShiotaII}.  Local definable dimension is one and two on the two indicated open
sets by Coste's dimension definitions and invariance
\cite[Definition~3.14, p.~31; Lemma~3.15 and Corollary~3.16, p.~32;
Proposition~3.17(2), pp.~32--33]{CosteHardt}, excluding a pure
definable manifold.  Ordinary compactness is asserted only over $\mathbb R$.
\end{proof}

\subsection{The manuscript's finite Boolean statement and its quotient map}

The finite Boolean theorem in cote~121 has no regularity test.
Its proof and minimality completion are due to Grothendieck and
Michel Hua, respectively
\cite[cote~121, scans~4--17]{GrothCote121}
\cite[\S75, Theorems~75.1--75.2, pp.~377--378]{IS_Hua}.
Here is the argument with its comparison maps made explicit.

\begin{proposition}[Grothendieck--Hua]\label{prop:frontier-boolean-human}
Let $\mathcal F$ be a Boolean algebra of subsets of a topological
space $X$, stable under closure.  Every member contains a relatively
open dense subset of its closure.  Every decreasing sequence of
closed members, each nowhere dense in its predecessor, reaches the
empty set.  For any finite $\Phi\subset\mathcal F$ there is a
unique coarsest finite frontier partition with pieces in $\mathcal F$
saturating $\Phi$.  When every locally closed member has finitely
many connected components belonging to $\mathcal F$, the connected
class also has a unique coarsest partition.
\end{proposition}
\sourcecredit{\citet[cote~121, scans~4--17]{GrothCote121}; \citet[\S75, Theorems~75.1--75.2, pp.~377--378]{IS_Hua}.}

\begin{proof}
All the hypotheses restrict to a closed member $E$: relative
closure there agrees with closure in $X$ for subsets of $E$, and
relative interior is expressed by Boolean operations and closure.
For $A\in\mathcal F$, its boundary in $E$ is
\[
 \partial_E A=\overline A^{,E}
                 \cap\overline{E\setminus A}^{,E}.
\]
It is nowhere dense in $E$.  Indeed, a nonempty open subset of
this intersection would meet the dense relatively open subset
of $\overline A^{,E}$ contained in $A$.  Their intersection
would be a nonempty open subset of $E$ contained in $A$ while
also contained in the closure of its complement, an impossibility.

Start with $E=X$ and the given finite marks.  Remove the finite
union $B$ of their boundaries.  The nonempty Boolean atoms of
the marks in $E\setminus B$ are relatively clopen there and
open in $E$; call them $U_i$.  Partition $B$ recursively,
marking the traces of the previous marks and each
$\overline{U_i}\cap B$.  In the connected case replace each
$U_i$ first by its finitely many components, and mark their
closures on $B$.  These components are closed and, by finiteness,
open in $U_i$.  The successive closed remainders are nowhere
dense in their predecessors, so the given chain axiom terminates
the construction.  Each piece is open in its closed remainder.
Different pieces selected at the same stage avoid one another's
closures.  The added closure marks give the frontier property
between different stages.

Let $\mathcal Q$ be any competing partition.  The closure of
every saturated set is saturated, because it is a finite union
of piece closures.  Thus each marked boundary, and their union
$B$, is $\mathcal Q$-saturated.  Outside $B$ every
$\mathcal Q$-piece lies in one $U_i$; in the connected class it
lies in one of that set's components.  Their closures and their
traces on $B$ are consequently saturated too.  Restricting to
$B$ and continuing the same argument proves that every
$\mathcal Q$-piece lies in a constructed piece.  This proves
coarseness and uniqueness.  The empty space gives the empty
partition.  The construction uses only the displayed hypotheses;
it introduces no dimension or smoothness axiom.
\end{proof}

\begin{proposition}\label{prop:frontier-finite-space-map}
For a finite frontier partition $\mathcal P$, put
$S\le T$ precisely when $S\subset\overline T$, and give
$\mathcal P$ its upper-set topology.  This is a finite $T_0$
space and the piece map $q_{\mathcal P}:X\to\mathcal P$ is
continuous, open, and surjective.  For every $A\subset\mathcal P$,
\[
 \overline{q_{\mathcal P}^{-1}(A)}
   =q_{\mathcal P}^{-1}(\overline A).
\]
Conversely a continuous open surjection onto a finite $T_0$
space, whose fibers belong to the prescribed admissible class
(in particular, are definable in the definable setting), gives
a frontier partition by those fibers.  Refinement
$\mathcal Q\preceq\mathcal P$ gives the actual order-preserving
map $r:\mathcal Q\to\mathcal P$ sending a piece to its containing
piece, with $q_{\mathcal P}=r q_{\mathcal Q}$.
\end{proposition}
\sourcecredit{\citet{GrothCote121}. cote~121 scans~11--14: finite partition and finite-space quotient.}

\begin{proof}
Reflexivity and transitivity follow from closure.  For antisymmetry,
two distinct locally closed dense subsets of the same closure
would be disjoint nonempty open dense subsets there, which is
impossible.  Thus equal piece closures imply equal pieces.
A down-set $D$ has inverse image
$\bigcup_{T\in D}\overline T$, which is closed; this proves
continuity.  If an open $V\subset X$ meets $S\le T$, an
intersection point lies in $\overline T$, so $V$ meets $T$.
Therefore $q_{\mathcal P}(V)$ is an upper set and $q_{\mathcal P}$
is open.  The displayed closure equality is the finite-union
closure formula.

For the converse, the inverse image of a singleton is locally
closed, since points of a finite $T_0$ space are locally closed.
Continuity gives one inclusion in the closure equality.  If
$q(x)\in\overline A$ and $V$ is an open neighborhood of $x$,
the open neighborhood $q(V)$ of $q(x)$ meets $A$.  Hence $V$
meets $q^{-1}(A)$, proving the other inclusion.  Apply it to
singletons to obtain the frontier property.  In a prescribed
Boolean algebra or definable setting, require the finitely many
fibers to belong to that class.

For refinement, $S\subset\overline T$ in $\mathcal Q$ implies
that the $\mathcal P$-piece containing $S$ meets the saturated
closure of the piece containing $T$, hence is contained in it.
Thus $r$ is order preserving.  The stated equality of quotient
maps holds at every point of $X$.
\end{proof}

In particular, forgetting the tests or marks in the local-test
theorem gives a quotient of finite piece spaces by the displayed
map $r$.  The connected answer has the same kind of quotient
onto the unrestricted answer.  The connected answer need not
be obtained by splitting its final pieces once: all component
operations used in the proof remain inside the iteration.

\subsection{The largest dense regular part does not supply locality}

The following example tests exactly the connected conclusion of
cote~121, scan~18 (his p.~19), with the regularity axiom
introduced on scan~17.  The admissible Boolean algebra will satisfy
all the displayed axioms a)--f).  The regularity class below is a
class of individually semialgebraic locally closed subsets; no
uniform definability of that class was required in the manuscript.

\begin{proposition}\label{prop:frontier-largest-regular-counterexample}
There is a class $\mathcal F_r$ of locally closed semialgebraic subsets
of $X=[0,1]$ such that every closed semialgebraic $Y\subset X$ has a
largest relatively open member $Y_{\mathrm{reg}}$ of $\mathcal F_r$,
and this member is dense in $Y$, but there is no finite partition
of $X$ into connected semialgebraic pieces for which
$Y\setminus Y_{\mathrm{reg}}$ is saturated for every closed saturated
union $Y$.  Thus the connected existence assertion fails under the
largest-dense-open-part axiom alone, even before a frontier condition
is imposed on the partition.
\end{proposition}
\sourcecredit{Grothendieck\textquoteright s regularity axiom and connected-partition assertion are in \citet[cote~121, scans~17--18 (his pp.~18--19)]{GrothCote121}. The dyadic and midpoint counterexamples and their forced infinite singleton sequences are the proof of the displayed failure.}

\begin{proof}
Put
\[
 a_n=2^{-n},\qquad Y_n=[0,a_n],\qquad p_n=a_{n+1}
 \quad(n\geq0),
\]
and let $\mathcal F$ be the Boolean algebra of all semialgebraic
subsets of $X$.  Define $\mathcal F_r$ to consist of precisely those
locally closed $A\in\mathcal F$ for which
\[
 \text{for every }n\geq0,\qquad
 \bigl(A\subset Y_n\text{ and }A\text{ is relatively open in }Y_n\bigr)
 \ \Longrightarrow\ p_n\notin A.                         \tag{R1}
\]
This defines a class of subsets, not a proposed definable parameter
space.  Every member of the class is semialgebraic by its definition.

Let $Y\subset X$ be closed and semialgebraic.  If $Y$ is nonempty
and is different from every $Y_n$, then $Y\in\mathcal F_r$.
Indeed, whenever $Y\subset Y_n$, it is closed in $Y_n$; if it were
also open in the connected interval $Y_n$, it would be either empty
or all of $Y_n$.  Both possibilities have been excluded.  Therefore
every implication in (R1) has a false antecedent.  The largest
regular relatively open subset is consequently $Y$ itself.  The
same conclusion, with $Y_{\mathrm{reg}}=\varnothing$, holds for
$Y=\varnothing$.

For $Y=Y_n$, every regular relatively open subset must omit $p_n$
by (R1).  Conversely $A_n=Y_n\setminus\{p_n\}$ belongs to
$\mathcal F_r$.  For the index $n$ it satisfies (R1) by construction.
For an index $m<n$, the point $a_n$ belongs to $A_n$, is an interior
point of $Y_m$, and has no right-hand neighborhood contained in
$A_n$; hence $A_n$ is not open in $Y_m$.  For $m>n$, the point
$a_n>a_m$ shows that $A_n\not\subset Y_m$.  This proves all the
remaining implications in (R1).  The set $A_n$ is relatively open
and dense in $Y_n$.  We have therefore computed every singular set:
\[
 Y\setminus Y_{\mathrm{reg}}=
 \begin{cases}
 \{p_n\},&Y=Y_n\text{ for some }n\geq0,\\
 \varnothing,&\text{otherwise}.
 \end{cases}                                             \tag{R2}
\]
In particular the axiom about a largest dense regular open part
holds for every closed admissible subset, without any omitted case.

Suppose a finite connected partition satisfying the assertion
existed.  The whole space $Y_0=X$ is saturated, so (R2) forces
$\{p_0\}$ to be one of its pieces.  A connected subset of the
real line is an interval; therefore any piece avoiding $p_0$ is
entirely on one side of $p_0$.  It follows that
$Y_1=[0,p_0]$ is a union of pieces.  It is closed, so (R2) forces
$\{p_1\}$ to be another piece.  Inductively, saturation of
$\{p_n\}$ implies saturation of $Y_{n+1}=[0,p_n]$, and testing
that closed union forces the singleton $\{p_{n+1}\}$.  The
distinct points $p_n$ yield infinitely many distinct pieces,
contradicting finiteness.

For completeness the underlying admissibility axioms have not
failed.  Semialgebraic sets form a Boolean algebra stable under
relative closure.  Each has a dense relatively open subset of
its closure.  A chain of relatively closed sets with each term
nowhere dense in its predecessor terminates because semialgebraic
dimension strictly decreases.  Every locally closed semialgebraic
set has finitely many semialgebraic connected components.  Thus
the example satisfies a)--f) in the literal semialgebraic model.

The exact failure of germ locality is visible at $p_n$.  Choose
$b$ with $p_n<b<a_n$ and with $b\ne a_m$ for every $m$; for example
$b=3a_n/4$ does so.  The two closed sets $[0,b]$ and $Y_n$ agree
on a neighborhood of $p_n$.  Formula (R2) nevertheless puts
$p_n$ in the singular set of $Y_n$ and not in that of $[0,b]$.
This is the precise comparison which prevents applying the
finite germ-local theorem to (R1).
\end{proof}

The unrestricted two-piece partition
$\{\{p_0\},X\setminus\{p_0\}\}$ does satisfy (R2), since its
only closed saturated unions are $\varnothing$, $\{p_0\}$, and
$X$.  The counterexample asserts failure of the connected clause;
it does not claim failure of that particular unrestricted case.

\subsection{A midpoint class satisfying the largest-regular-open axiom}
\label{sec:frontier-midpoint-proof}

\begin{proof}[A complete midpoint proof of
Proposition~\ref{prop:frontier-largest-regular-counterexample}]
Work over the ordinary real field in $X=[0,1]$.
Let $\mathcal F$ be the Boolean algebra of all real
semialgebraic subsets of $X$, with real parameters.
All closures and relative open sets below are taken
in the explicitly indicated subspace.

\paragraph{The elementary admissible-set axioms.}
A semialgebraic subset of a line is a finite union
of intervals and points. To verify this directly,
write its defining formula as a finite Boolean
combination of polynomial sign conditions.
Every nonzero polynomial has finitely many roots,
and on each complementary interval to the finite
set of all these roots its sign is constant,
by continuity and the intermediate value theorem.
The identically zero polynomials also have
constant signs. The whole Boolean formula
therefore has constant truth value on each
complementary interval. Add the root points
and the endpoints $0,1$ separately to obtain
the asserted description in $X$.

In particular every closed semialgebraic
$K\subset X$ is a disjoint finite union
of nondegenerate closed intervals $[a_i,b_i]$
and isolated points $\{c_j\}$.
The components are separated by positive
gaps. Intervals are connected. Conversely
a connected subset of the real line contains
every point between any two of its points:
a missing intermediate point separates it
by the two open half-lines. Hence the
listed intervals and points are exactly
the connected components of $K$.
The empty set has an empty component list.

Complements, finite unions, and relative
closures remain semialgebraic, directly
from the interval description. For any
$A\in\mathcal F$, the set
\[
 U_A=\operatorname{cl}_XA\setminus
        \operatorname{cl}_X(\operatorname{cl}_XA\setminus A)
\]
is relatively open in $\operatorname{cl}_XA$
and contained in $A$. The omitted points
are among the finitely many missing
interval endpoints. None is isolated
in $\operatorname{cl}_XA$, because an
isolated point of a closure belongs
to the set being closed. It follows
that $U_A$ is dense in that closure.
For $A=\varnothing$ this is the empty
open dense subset of the empty space.

For a decreasing sequence of closed
semialgebraic sets
$F_0\supset F_1\supset F_2\supset\cdots$
with each successor of empty relative
interior in its predecessor, $F_1$
has no nondegenerate interval component:
an interior point of such an interval
would provide a nonempty relatively
open subset of $F_0$ contained in $F_1$.
Thus $F_1$ is finite. Its subspace
topology is discrete, so $F_2$ must
be empty. If $F_0$ is empty the
sequence is already empty. Finally
a difference of two closed
semialgebraic sets is a finite
union of points and intervals,
and hence has finitely many
semialgebraic connected components.
These arguments verify all the
admissible-set axioms in the stated
one-dimensional setting.

\paragraph{The regularity class and its closure inverse.}
For a closed semialgebraic $K\subset X$
let $\mathcal I(K)$ denote the finite
family of its nondegenerate interval
components and define
\[
 M(K)=\left\{\frac{a+b}{2}:[a,b]\in\mathcal I(K)\right\},
 \qquad R(K)=K\setminus M(K),
\]
\[
 \mathcal R_{\mathrm{mid}}
   =\{R(K):K\in\mathcal F,\ K\text{ closed in }X\}.
 \tag{MR}
\]
Every interval endpoint is retained,
as is every isolated component.
The finite set $M(K)$ is closed,
and $R(K)=K\cap(X\setminus M(K))$
is semialgebraic, locally closed in
$X$, and relatively open in $K$.
Every removed midpoint is approached
from its own interval by retained
points. Therefore
\[
 \operatorname{cl}_XR(K)=K,\qquad
 \operatorname{cl}_KR(K)=K.                         \tag{MC}
\]
Both formulas include empty $K$
and finite $K$, where $M(K)=\varnothing$.
Thus the map from closed semialgebraic
sets to $\mathcal R_{\mathrm{mid}}$
sending $K$ to $R(K)$ is a bijection.
Its inverse is $U\mapsto\operatorname{cl}_XU$:
(MC) proves one composition, and
the defining form of $U$ proves
the other.

\paragraph{Every closed set has its asserted largest regular open.}
Fix any closed semialgebraic $Y\subset X$,
and let $U=R(K)$ be a member of
$\mathcal R_{\mathrm{mid}}$ contained
in and relatively open in $Y$.
By (MC), $K=\operatorname{cl}_XU\subset Y$.
We claim that $K$ is open as well
as closed in $Y$.
An interior point of an interval
component of $K$ has a real open
interval neighborhood inside $K$.
An endpoint of such a component
belongs to $U$ because endpoints
are retained; the relative openness
of $U$ supplies a neighborhood in
$Y$ contained in $U\subset K$.
An isolated component point of $K$
is also retained and has the same
kind of neighborhood. These cases
include the ambient endpoints $0,1$
and exhaust all points of $K$.
Thus $K$ is relatively clopen in $Y$.

For each connected component $C$
of $Y$, the set $C\cap K$ is
clopen in $C$, hence empty or all
of $C$. Consequently $K$ is a
union of a subfamily of the
components of $Y$.
Their positive separating gaps
show that these same components
remain the components of $K$.
It follows exactly that
\[
 M(K)=K\cap M(Y),\qquad
 R(K)=K\cap R(Y)\subset R(Y).                       \tag{MM}
\]
The set $R(Y)$ itself belongs to
$\mathcal R_{\mathrm{mid}}$, is
open in $Y$, and is dense there
by (MC). It is therefore the
largest allowed open member:
\[
 Y_{\mathrm{reg,mid}}=R(Y),\qquad
 Y\setminus Y_{\mathrm{reg,mid}}=M(Y).              \tag{ML}
\]
This proves the axiom for every
closed semialgebraic $Y$, including
the empty set and all finite sets.

There is also an exact description
of all the regular open members
inside this fixed $Y$. Let
$\mathcal C(Y)$ be its component
family. The mutually inverse maps are
\[
 U\longmapsto
   \{C\in\mathcal C(Y):C\subset\operatorname{cl}_XU\},
 \qquad
 \mathcal C'\longmapsto
   R\left(\bigcup_{C\in\mathcal C'}C\right).
 \tag{MB}
\]
For the reverse direction, any
component subunion $K$ is clopen
in $Y$, and (MM) makes $R(K)$
relatively open in $Y$.
The disjoint nonempty components
and (MC) verify both inverse
identities in (MB), also for
the empty subfamily. The maximal
subfamily is all of $\mathcal C(Y)$,
which recovers (ML).

\paragraph{The forced infinite sequence of singleton pieces.}
Suppose a finite partition $\mathcal P$
of $X$ into nonempty connected
semialgebraic sets saturates
$Y\setminus Y_{\mathrm{reg,mid}}$
for every closed saturated $Y$.
A saturated singleton is a piece:
the unique piece containing its
point must be contained in that
singleton and is nonempty.
Since $X$ is closed and saturated,
(ML) forces the singleton
$\{1/2\}$ to be a piece.

Put $a_n=2^{-n}$ for integers $n\ge1$.
We prove inductively that every
$\{a_n\}$ is a piece.
The case $n=1$ is established.
Once $\{a_n\}$ is a piece, every
other connected piece misses $a_n$
and lies entirely on one side:
two points on opposite sides
would be separated within that
piece by the open half-lines.
Thus $[0,a_n]$ is a union of
whole pieces, including $\{a_n\}$.
It is closed and its sole
nondegenerate interval component
has midpoint $a_n/2=a_{n+1}$.
Formula (ML) forces
$\{a_{n+1}\}$ to be saturated,
and hence to be a piece.
For $m<n$ one has
$a_n=a_m/2^{n-m}<a_m$.
These are infinitely many distinct
pieces, contradicting finiteness.
The contradiction used no frontier
condition, so it applies in
particular to frontier partitions.

\paragraph{A finite regular frontier partition that does exist.}
For completeness set
\[
 \mathcal Q=
   \bigl\{\{1/2\},\,X\setminus\{1/2\}\bigr\}.
\]
Both pieces are nonempty,
semialgebraic and locally closed.
Their closures are $\{1/2\}$ and
$X$, so the partition has the
frontier property.
Its closed saturated sets are
exactly $\varnothing,\{1/2\},X$;
the other possible union
$X\setminus\{1/2\}$ has closure
$X$ and is not closed.
The three singular sets in (ML)
are respectively $\varnothing$,
$\varnothing$, and $\{1/2\}$,
all saturated.
The second piece has exactly
the connected components
$[0,1/2)$ and $(1/2,1]$.
The preceding forcing argument
locates precisely the use of
connectedness.
\end{proof}

\paragraph{Exact inclusion into the dyadic regularity class.}
Write, now for $n\ge0$,
\[
 Y_n=[0,2^{-n}],\qquad p_n=2^{-(n+1)}.
\]
The dyadic class in the other construction is
\[
 \mathcal R_{\mathrm{dyad}}=
 \left\{A\subset X:
 \begin{array}{l}
 A\text{ is locally closed and semialgebraic, and for every }n,\\
 A\subset Y_n\text{ and }A\text{ open in }Y_n
       \ \Longrightarrow\ p_n\notin A
 \end{array}\right\}.
 \tag{DY}
\]
The implication inside (DY) is the defining membership
condition for that actual class.

The identity on subsets defines an inclusion
$\mathcal R_{\mathrm{mid}}\hookrightarrow
\mathcal R_{\mathrm{dyad}}$.
Indeed, if $R(K)\subset Y_n$ is open there,
the argument proving (MM), with $Y=Y_n$,
makes $K$ clopen in the connected interval
$Y_n$. Hence $K=\varnothing$ or $K=Y_n$.
In both cases $R(K)$ omits $p_n$, as
required in (DY).
This inclusion is strict: $[1/2,1]$ is
not open in $Y_0=X$ and is not contained
in any $Y_n$ with $n\ge1$, so it belongs
to (DY). Were it $R(K)$, (MC) would
force $K=[1/2,1]$, whose removed midpoint
is $3/4$. It therefore cannot equal
$R(K)$.

We compute the largest open member of
(DY) on every closed semialgebraic $Y$.
When $Y$ is none of the $Y_n$, it
belongs to (DY) itself: whenever
$Y\subset Y_n$ is also open in $Y_n$,
its closedness makes it clopen there.
Connectedness forces $Y=\varnothing$
or $Y=Y_n$, and only the first can
occur. Hence all the defining
conditions are satisfied, and
$Y_{\mathrm{reg,dyad}}=Y$.
For $Y=Y_n$ put $U=Y_n\setminus\{p_n\}$.
It is open dense in $Y_n$.
For $m>n$ it is not contained in
$Y_m$, since it contains $2^{-n}$.
For $m<n$ it is not open in $Y_m$,
because its endpoint $2^{-n}$ is
an interior point of $Y_m$ and
has no right-hand neighborhood
inside $U$. For $m=n$ it omits
the designated point $p_n$.
Thus $U$ satisfies (DY).
Every allowed open subset of $Y_n$
must omit $p_n$ by the $n$th
condition, so $U$ is the largest.
We have proved
\[
 Y_{\mathrm{reg,dyad}}=
 \begin{cases}
   Y_n\setminus\{p_n\},&Y=Y_n\text{ for some }n,\\
   Y,&Y\ne Y_n\text{ for all }n.
 \end{cases}                                      \tag{DR}
\]
Consequently for every closed $Y$,
\[
 Y_{\mathrm{reg,mid}}\subset Y_{\mathrm{reg,dyad}},
 \qquad
 Y_n\setminus Y_{n,\mathrm{reg,mid}}
  =Y_n\setminus Y_{n,\mathrm{reg,dyad}}
  =\{p_n\}.                                       \tag{DS}
\]
The identity map of $X$, with itself as inverse,
identifies every interval and singleton in the
two forcing sequences. This is the exact
relation between their nonexistence proofs.

Their singular assignments both fail locality.
Take $Z_n=[0,3\cdot2^{-n}/4]$ and the common
point $p_n=2^{-n}/2$.
The two sets $Y_n,Z_n$ have equal germs
there: the interval of radius $2^{-n}/8$
about $p_n$ is contained in both.
The midpoint singular set of $Y_n$
contains $p_n$, whereas that of $Z_n$
is the singleton at $3\cdot2^{-n}/8$
and misses $p_n$.
The number $3\cdot2^{-n}/4$ is no
power $2^{-m}$: equality would give
$2^{n+2-m}=3$, impossible for an
integer power of $2$ (negative powers
are at most one, and nonnegative powers
are one or even integers).
Thus (DR) makes the dyadic singular
set of $Z_n$ empty and that of
$Y_n$ equal to $\{p_n\}$.
The same identity of common germs
therefore witnesses both locality
failures.

\paragraph{Exact relation between the finite partition classes.}
A midpoint-regular partition is dyadic-regular:
for each closed saturated $Y_n$ the tests
are equal by (DS), and every other closed
dyadic test is empty by (DR).
The map is again the identity on the
underlying partitions and preserves refinement.
It is a strict inclusion even among
frontier partitions. To verify this
with all closed unions, take the pieces
\[
 \{1/2\},\quad \{3/4\},\quad
 [0,1/2)\cup(1/2,3/4),\quad (3/4,1].
 \tag{DP}
\]
Their closures are respectively
$\{1/2\}$, $\{3/4\}$, $[0,3/4]$,
and $[3/4,1]$, each a union of the
listed pieces. They are locally
closed semialgebraic sets.
For $n\ge1$, $Y_n$ contains $0$
from the third piece but not its
points above $1/2$, so $Y_n$ is
not saturated. The sole saturated
dyadic interval is $Y_0=X$, whose
singular point $\{1/2\}$ is a piece.
Every other closed saturated union
has empty dyadic singular set by
(DR). This proves dyadic regularity
for all such unions.
On the other hand $[0,3/4]$ is
closed and saturated, and its
midpoint singular singleton is
$\{3/8\}$. That point lies in the
third piece of (DP), which has
other points, so the singleton
is not saturated. Thus (DP) is
outside the midpoint-regular class.
These computations establish the
precise inclusion and its strictness
without asserting an unproved
separation of the two methods.

\subsection{Finite tests and the scope of the manuscript comparison}
Finiteness of the test list has a direct countercontrol.  On $X=\mathbb R$
let $T_j(Y)=Y\cap\{j\}$ for every integer $j$.  Each test is germ-local,
but testing $X$ forces every integer singleton as a piece, excluding a
finite partition.  Without locality, even one assignment can force
infinitely many cuts: put $T([0,1/k])=[0,1/(k+1)]$ for positive integers
$k$, and put $T(Y)=\varnothing$ for other relatively closed subsets of
$[0,1]$.  Each value is semialgebraic.  Starting with $X$ forces all
these distinct closed intervals into the finite algebra of saturated
sets, an impossibility.  Proposition~\ref{prop:frontier-largest-regular-counterexample}
checks the sharper largest-dense-regular-part axiom itself.

The cote~121 scans~30--37 introduce a local-product requirement
for diagrams and later privileged partitions.  For a single space,
the two-piece partition in Example~\ref{ex:frontier-varying-links}
passes every closed-union PL singularity test but fails that local
product requirement along $S$, by the explicit translation and local
homology calculation.  Its printed finer conical filtration supplies
a genuine refinement with the missing local charts.  This comparison
does not decide the manuscript's least privileged partition or its
finite-poset proper-map system; those source formulations are retained
literally in the source map.  The proof above establishes the exact
finite local-test class in its statement, and the connected
regularity-axiom assertion has the separate counterexample just proved.
\space
\chapter[Comparison dimensions and five failures]{Six comparison-image dimensions and five failures of Grothendieck's predictions using Andr\'e and Deligne--Milne}
\label{chap:period-comparison}
\begingroup
\providecommand{\Z}{\mathbb Z}
\let\Q\relax
\let\C\relax
\let\Qb\relax
\let\Gm\relax
\let\Aut\relax
\let\Isom\relax
\let\Lie\relax
\let\gr\relax
\let\trdeg\relax
\let\GL\relax
\let\SL\relax
\let\im\relax
\let\Spec\relax
\let\Gal\relax
\newcommand{\Q}{\mathbf Q}\newcommand{\C}{\mathbf C}
\newcommand{\Qb}{\overline{\mathbf Q}}\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Aut}{\operatorname{Aut}}\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Lie}{\operatorname{Lie}}\newcommand{\gr}{\operatorname{gr}}
\newcommand{\trdeg}{\operatorname{trdeg}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}\newcommand{\im}{\operatorname{im}}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\Gal}{\operatorname{Gal}}
\setlength{\emergencystretch}{3em}

\paragraph{Abstract.}
We compute six algebraic image dimensions and nine transcendence-degree
upper bounds for a finite direct sum of pure motivated motives over an
algebraic subfield of the complex numbers. Andr\'e's motivated category
and Deligne--Milne's tensor-torsor formalism provide the foundations.
The canonical Hodge splitting and the ordinary comparison belong to
one joint comparison problem with the conjugate motive. The relative bound over the
ordinary period field holds at every comparison point: its proof uses
a closed incidence space with uniform fibers, not subtraction of
generic dimensions. The normalized splitter, the torus-enlarged
splitting space, and the full comparison torsor are related by
explicit morphisms and coordinate-field identities. Brown--Dupont's
real-Frobenius comparison yields equality of the ordinary and enlarged
period fields for a real model. The rational elliptic curve
\(y^2=x^3-x+1\) then violates five numerical entries in Grothendieck's
strong prediction. All image dimensions and upper bounds proved here
are unconditional; no genericity of a specified period point is asserted.

\section{The question and the precise objects}

Grothendieck's his p.~10 in Montpellier cote~18 bears the
heading ``Conj. de transcendance forte'' and displays degrees for the
Betti--de Rham--Hodge comparison triangle
\cite[cote~18, scan~11]{GrothCote18}.
The formulas considered here are the displayed
transcendence-degree formulas of the manuscript and the explicitly
normalized comparison maps defined below. This identification uses
the actual page and its formulas; it does not infer an equivalence
between unspecified notions from their titles.

The foundations are Andr\'e's semisimple motivated category and the
Tannakian torsor formalism of Deligne--Milne
\cite[Theorem 0.4; \S4.6]{StrongAndre}
\cite[Proposition 2.21; Theorem 3.2]{FreshPeriodDM}.
The real-Frobenius operator is the established construction of
Brown--Dupont, with its number-field variant retained
\cite[\S2.4--2.5]{StrongBrownDupont}.
Michel Hua's Hexagon paper discusses the comparison questions and
states the ordinary elliptic period question with its formalization
limits \cite[pp.~40--43]{IS_Hua}. Those statements do not provide
an arithmetic genericity input here.

The proof proceeds through seven concrete steps. We first fix the
associated-graded normalization and its inclusion into the larger
splitting spaces. We then retain the two projections of the joint
comparison torsor. The Hodge cocharacter determines a parabolic in
its joint group. Two fiber calculations give the dimensions of the
inverse composite and the joint comparison. A projective orbit of
the normal projection kernel supplies a closed incidence space and
uniform first-coordinate fibers. Coordinate fields are then read
from closures of the actual comparison point. Finally real
Frobenius and a nonintegral elliptic \(j\)-invariant give the
unconditional counterexample.

\subsection{Realizations and coordinate fields}

Let \(k\subset\C\) be algebraic over \(\Q\), with its specified
embedding, and let \(M\) be a finite direct sum of pure motivated
motives over \(k\), with rational coefficients. All tensor functors
are restricted to the rigid tensor category generated by the named
object, including direct summands. Write
\[
 V=T_{\mathrm B},\qquad D=T_{\mathrm{dR}},\qquad H=\gr_FD.
\]
The weight-\(n\) summand \(\gr_F^pD\) has bidegree \((p,n-p)\).
Strictness of morphisms of pure Hodge structures makes \(H\) an
exact tensor fiber functor. The maps in question are
\[
 \alpha:V_\C\longrightarrow D_\C,\qquad
 \beta:D_\C\longrightarrow H_\C,\qquad
 \gamma=(\beta\alpha)^{-1}:H_\C\longrightarrow V_\C.
\]
The map \(\beta\) sends a Hodge summand to its associated-graded
summand, so
\begin{equation}\label{eq:strong-normalized}
                       \gr_F\beta=1.
\end{equation}
Let \(\phi\) be the Hodge filtration on \(V_\C\), and \(\psi\)
its Hodge bigrading. Define \(K=k(\alpha,\beta)\).
The coordinates of a tensor isomorphism use algebraic bases. The
field of a flag or a bigrading is the residue field of its point in
the corresponding algebraic parameter space. A Hodge type defined
over a number field can be treated over that field or together with
its finitely many conjugate types. Both constructions preserve the
degrees appearing below.

Let \(G=\Aut^{\otimes}(V)\). For its Hodge cocharacter \(\mu\)
and central weight cocharacter \(w\), set geometrically
\[
 B=P_G(\mu),\qquad B^-=P_G(w\mu^{-1}),\qquad
 L=Z_G(\mu),\qquad U=R_u(B).
\]
Our convention for \(P_G(\mu)\) uses nonnegative weights in its
Lie algebra. Put
\[
 g=\dim G,\quad b=\dim B,\quad l=\dim L,\quad u=\dim U.
\]
The positive and negative adjoint Hodge weights in the reductive
identity component have equal total dimensions, while the zero
weights give \(\Lie L\). Consequently
\begin{equation}\label{eq:strong-dim-basic}
                    g=l+2u,\qquad b=l+u.
\end{equation}
No connectedness of the original motivated group is assumed.

\subsection{Algebraic extensions and the actual group maps}

We distinguish extension of the field of definition of a motive
from scalar extension of an algebraic group. Write \(G^{[k]}\) for
the Betti group of \(\langle M\rangle_k\), and
\(G^{[\Qb]}\) for the group obtained after extending the motive
to \(\Qb\). Both are algebraic groups over \(\Q\). Restriction
of tensor automorphisms gives a closed inclusion
\begin{equation}\label{eq:strong-base-groups}
                  G^{[\Qb]}\hookrightarrow G^{[k]}.
\end{equation}
They have the same identity component. Here is the finite-dimensional
content of the exact sequence stated by Andr\'e in \S4.6, using the
descent argument of Deligne--Milne, Proposition 6.23(a),(d):
\[
 1\longrightarrow\mathcal G_{\Qb}
  \longrightarrow\mathcal G_k
  \longrightarrow\Gal(\Qb/k)\longrightarrow1.
\]
The image of \(\mathcal G_{\Qb}\) in the representation on
\(V(M)\) is \(G^{[\Qb]}\). The quotient of \(G^{[k]}\) by
this image is an algebraic quotient of a constant profinite group
scheme. Such a quotient is finite: its finitely generated coordinate
algebra maps into the filtered union of the algebras of functions on
finite quotients, and its finitely many generators occur in one of
them. It follows that the inclusion in
\eqref{eq:strong-base-groups} has finite index and contains the
identity component. This argument leaves any finite components of
\(G^{[\Qb]}\) intact. Andr\'e explicitly notes that connectedness
over an algebraically closed field is not being supplied by the
foundational theorem \cite[p.~25]{StrongAndre}.

The same inclusion of tensor equations gives a closed map from
the comparison torsor over \(\Qb\) into the scalar extension of
the original comparison torsor. Its image is a union of components,
and the component through the actual comparison point is unchanged.
All maps used below restrict along this inclusion. For every finite
coordinate tuple \(z\), \(\Qb(z)/k(z)\) is algebraic; the same
holds in each of the displayed field towers. Thus both the relevant
geometric dimensions and the stated transcendence degrees are
preserved by this passage. These are the morphisms that justify
working geometrically; they are not an assumption that all original
groups coincide.

Let \(c\) denote complex conjugation and put
\(N=M\oplus c^*M\) over \(k\,c(k)\). For the joint calculation
we take all tensor categories over the same algebraic field, and
then over \(\Qb\) as just justified. Conjugation of varieties,
cycles and Lefschetz correspondences preserves the motivated
constructions and supplies a rational tensor identification
\(j_{\mathrm B}:V\to V_c\). It identifies the two geometric
Betti groups. Hence the joint group is
\[
                         J\subset G\times G,
\]
where both projections are faithfully flat: their representation
functors are the inclusions of the corresponding full tensor
subcategories, closed under subobjects
\cite[Proposition 2.21(a)]{FreshPeriodDM}.
The composite of either projection with
\eqref{eq:strong-base-groups} is the actual map to the group over
the original field. We assert surjectivity onto the common-field
groups, and retain the displayed inclusion when returning to the
original field.

Let
\[
 N_2=\ker(\operatorname{pr}_1:J\to G),\qquad
 v=\dim N_2-\dim(N_2\cap B^-).
\]
We view \(N_2\) in the second factor. It is normal there because
the second projection of \(J\) is surjective.

\subsection{Normalized, enlarged, and full splitting spaces}

The ordinary and reverse comparison torsors are
\[
 P=\Isom^\otimes(V_k,D),\qquad
 P''=\Isom^\otimes(H,V_k).
\]
The full middle torsor is
\(P'=\Isom^\otimes(D,H)\). Let \(Q\subset P'\) consist of
filtration-preserving tensor isomorphisms inducing the identity on
the associated graded. In the de Rham group set
\[
 B_D=\Aut^\otimes(D,F),\qquad
 U_D=\ker\bigl(B_D\longrightarrow\Aut^{\otimes,\mathrm{gr}}(H)\bigr).
\]
The quotient of two points of \(Q\) is in \(U_D\), uniquely.
Conversely composition with an element of \(U_D\) preserves its
defining conditions. A Levi subgroup of \(B_D\) supplies a
splitting over an algebraic closure. Thus \(Q\) is a
\(U_D\)-torsor, of dimension \(u\).

The larger objects can be retained without identifying them with
\(Q\). Let \(L_H=\Aut^{\otimes,\mathrm{gr}}(H)\), let
\(Q_{\mathrm{fil}}\) be the filtration-preserving locus in \(P'\),
and let \(T_{\mathrm{gr}}\subset L_H\) be a specified image torus of a central
grading cocharacter. Put
\[
 Q_H=\{f\in Q_{\mathrm{fil}}:\gr_Ff\in T_{\mathrm{gr}}\}.
\]
The maps and inclusions are
\begin{equation}\label{eq:strong-normalization-diagram}
 Q\ \lhook\joinrel\longrightarrow\ Q_H
 \ \lhook\joinrel\longrightarrow\ Q_{\mathrm{fil}}
 \ \lhook\joinrel\longrightarrow\ P',
 \qquad Q_H\xrightarrow{\gr_F}T_{\mathrm{gr}},
 \quad Q_{\mathrm{fil}}\xrightarrow{\gr_F}L_H.
\end{equation}
Since the target \(H\) already has its grading, these maps have the
explicit inverse-coordinate descriptions
\begin{equation}\label{eq:strong-product-normalization}
 \begin{aligned}
 T_{\mathrm{gr}}\times Q&\longrightarrow Q_H,&(t,s)&\longmapsto t\circ s,\\
 Q_H&\longrightarrow T_{\mathrm{gr}}\times Q,&f&\longmapsto
       (\gr_Ff,(\gr_Ff)^{-1}\circ f).
 \end{aligned}
\end{equation}
Both are regular and tensor-compatible; their composites are the
identity. The identical construction with \(L_H\) gives
\(Q_{\mathrm{fil}}\simeq L_H\times Q\). In particular their
dimensions are \(u+\dim T_{\mathrm{gr}}\), \(b\), and \(g\), respectively,
with \(\dim Q=u\).

To compare the contracted-product notation on Grothendieck's leaf,
let \(H_D\) be the inverse image of \(T_{\mathrm{gr}}\) in \(B_D\).
Composition makes \(Q_H\) an \(H_D\)-torsor. The map
\[
 Q_H\times^{H_D}G_D\longrightarrow P',\qquad [f,g]\longmapsto f\circ g
\]
is an isomorphism: after a faithfully flat extension admitting a
point of \(Q_H\), both sides are the same \(G_D\)-torsor and the
displayed map is the identity in these torsor coordinates. The
isomorphism descends because the displayed formula is invariant under
\((f,g)\mapsto(fh,h^{-1}g)\).

The field effect is equally explicit. At a point \(f=t\circ s\),
the two inverse maps in \eqref{eq:strong-product-normalization} give
\begin{equation}\label{eq:strong-normalization-fields}
 k(f)=k(t,s),\qquad k(\alpha,f)=k(\alpha,t,s).
\end{equation}
For the canonical splitter, \eqref{eq:strong-normalized} places
\(\beta\) in the fiber \(t=1\), and its inclusion in \(Q_H\)
or \(P'\) therefore leaves its coordinate field unchanged.
An independently varying \(t\) is retained in
\eqref{eq:strong-normalization-fields}; no table for that extra
coordinate is substituted for the table about \(\beta\).
These formulas state the precise comparison between the parameter
spaces rather than discarding the extra torus.

Geometrically the flag and bigrading spaces are \(G/B\) and
\(G/L\). The forgetful map \(G/L\to G/B\) has fiber \(B/L\),
acted on simply transitively by the unipotent radical of the
stabilizer of that flag. The acting group varies with the flag.
It has no \(G\)-equivariant section when \(u>0\): an equivariant
section would give a \(B\)-fixed point of \(B/L\), contradicting
the free transitive action of its nontrivial unipotent radical.
For \(\GL_2\) the map is
\((\mathbf P^1\times\mathbf P^1)\setminus\Delta\to\mathbf P^1\).
A regular section would give a fixed-point-free morphism
\(f:\mathbf P^1\to\mathbf P^1\). A positive-degree representation
\(f=[A:B]\) has a zero of the homogeneous polynomial \(XB-YA\),
unless that polynomial is identically zero; both alternatives give
a fixed point. A constant morphism fixes its value. This proves the
failure of that reverse morphism by its actual parameter spaces.

\subsection{The joint maps}

Let \(T\) be the comparison torsor of \(N\), with projections
\(a:T\to P\) and \(d:T\to P_c\). Write \(T_0\) for its
geometric component containing \(t_0=(\alpha,\alpha_c)\); the
grading torus of the preceding subsection retains the separate
notation \(T_{\mathrm{gr}}\). Define
\[
 F_1(t)=a(t)^{-1}F_D,\qquad
 F_2(t)=j_{\mathrm B}^{-1}d(t)^{-1}F_{D_c}.
\]
Let \(T_0^{\mathrm{opp}}\) be their opposed locus. It contains
\(t_0\). More explicitly, let \(j_{\mathrm{dR}}:D_\C\to(D_c)_\C\)
be the conjugate-semilinear tensor identification, and let
\(\kappa_V\) conjugate coefficients in \(V_\C\). Integration
of conjugate forms over conjugate cycles gives
\[
             \alpha_c j_{\mathrm B}
                 =j_{\mathrm{dR}}\alpha\kappa_V.
\]
The two semilinear factors on the right make the composite linear.
Also \(j_{\mathrm{dR}}F_D=F_{D_c}\); applying the inverse
comparison therefore gives \(F_2(t_0)=\kappa_V\phi\), the
conjugate Hodge filtration. On weight \(n\)
the intersections
\[
                    F_1^p(t)\cap F_2^{n-p}(t)
\]
give a tensor bigrading. Transport it by \(a(t)\) and project each
summand to its associated graded to obtain \(s(t)\in Q\).
The required maps on \(T_0^{\mathrm{opp}}\) are
\[
 a,\quad s,\quad \gamma_T=(sa)^{-1},\quad
 \phi_T=F_1,\quad
 \psi_T=(F_1^p\cap F_2^{n-p})_{p,n},\quad (a,s).
\]
They are regular. Indeed, on each chart where the relevant minors
are invertible, constant-rank intersections of subbundles and their
projections to the associated graded are given by matrix inversion.
These charts cover the opposed locus. The inverse operation, taking
the sums of the bigraded pieces, recovers both flags regularly.

\section{The two principal conclusions}

\begin{theorem}[Image dimensions in Andr\'e's comparison torsor]
\label{thm:strong-main}
With the objects and maps above, \(0\leq v\leq u\). The image
closures on \(T_0^{\mathrm{opp}}\) have dimensions
\[
\begin{array}{c|rrrrrr}
\text{map}&a&s&\gamma_T&\phi_T&\psi_T&(a,s)\\ \hline
\text{dimension}&g&u&b+v&u&u+v&g+v.
\end{array}
\]
At the specified comparison point, the following upper bounds hold:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Field or extension&Proved upper bound&Manuscript prediction\\
\midrule
\(k(\alpha)/k\)&\(g\)&\(g\)\\
\(k(\beta)/k\)&\(u\)&\(u\)\\
\(k(\gamma)/k\)&\(b+v\)&\(g\)\\
\(\Q(\phi)/\Q\)&\(u\)&\(u\)\\
\(\Q(\psi)/\Q\)&\(u+v\)&\(2u\)\\
\(K/k\)&\(g+v\)&\(g+u\)\\
\(K/k(\alpha)\)&\(v\)&\(u\)\\
\(K/k(\beta)\)&\(b+v\)&\(g\)\\
\(K/k(\gamma)\)&\(u\)&\(u\)\\
\bottomrule
\end{tabular}
\end{center}
For \(v<u\), the five strictly larger predictions in the last
column fail. No genericity of the specified comparison point is
needed for these conclusions.
\end{theorem}
\sourcecredit{Grothendieck supplies the numerical period question, \citet[cote~18, scans~10--13]{GrothCote18}; Andr\'e supplies the comparison-torsor theorem, \citet[Theorem~0.4 and \S4.6]{StrongAndre}. The theorem is also \cite[Theorem~A]{C3EllipticOriginal2026AI}.}

\begin{corollary}[Real-Frobenius consequences after Brown--Dupont]
\label{cor:strong-real}
A motivated isomorphism \(M_{\Qb}\simeq(c^*M)_{\Qb}\) gives
\(v=0\). A real algebraic model, after an algebraic enlargement
containing a field of definition of that model when needed, gives
\[
                   K=k(\alpha),\qquad \Q(\psi)=\Q(\phi).
\]
For \(M=h^1(E)\), where \(E:y^2=x^3-x+1\) over \(\Q\),
\[
                         (g,b,u,v)=(4,3,1,0).
\]
The five predictions for \(\gamma,\psi,K,K/k(\alpha)\), and
\(K/k(\beta)\) therefore fail.
\end{corollary}
\sourcecredit{The real-Frobenius input is \citet[\S\S2.4--2.5]{StrongBrownDupont}, with the CM and descent inputs identified in the proof. The corollary is also \cite[Theorem~B]{C3EllipticOriginal2026AI}.}

\section{All fiber and dimension arguments}

\begin{lemma}[The parabolic of the joint Hodge cocharacter]
\label{lem:strong-parabolic}
Put \(n=\dim N_2\) and \(n_B=\dim(N_2\cap B^-)\).
The joint cocharacter is \(\lambda=(\mu,w\mu^{-1})\in J_\C\),
and
\[
 P_J(\lambda)=J\cap(B\times B^-).
\]
Its identity component maps onto \(B^0\) by the first projection,
with kernel of dimension \(n_B\). Moreover \(0\leq n-n_B\leq u\).
\end{lemma}
\sourcecredit{The Hodge and Tannakian inputs are \citet[Theorem~0.4 and \S4.6]{StrongAndre} and \citet[Proposition~2.21 and Theorem~3.2]{FreshPeriodDM}.}

\begin{proof}
Motivated tensors are Hodge tensors. The Hodge cocharacter of the
joint motive therefore preserves its defining tensors and belongs
to \(J_\C\). Conjugation exchanges the bidegrees \((p,q)\)
and \((q,p)\), and the weight cocharacter acts on weight \(n\)
by \(z^n\). Thus the second cocharacter, under \(j_{\mathrm B}\),
is \(w\mu^{-1}\). The criterion that the conjugation limit exist
in each factor gives the displayed parabolic identity.

In characteristic zero the surjection \(J^0\to G^0\) is smooth,
so its differential is surjective. The differential respects the
\(\lambda\)- and \(\mu\)-weight decompositions. Representations
of \(\Gm\) are direct sums of their weight spaces; hence the map
is surjective on the sum of nonnegative weight spaces. The image
of the connected parabolic in \(B^0\) is a closed subgroup with
the whole Lie algebra of \(B^0\), so it is \(B^0\). Its kernel
is the corresponding intersection with \(1\times B^-\), of
dimension \(n_B\).

The Lie algebra of \(N_2\) is stable under \(w\mu^{-1}\).
Since \(w\) is central, the quotient by its nonnegative-weight
subspace is the positive-\(\mu\)-weight subspace in \(\Lie N_2\).
Its dimension is \(n-n_B\), a nonnegative integer bounded by the
dimension \(u\) of all positive-\(\mu\)-weight spaces in
\(\Lie G\). This proves the inequality.
\end{proof}

\begin{proposition}[Images and the product over the inverse composite]
\label{prop:strong-images}
The six image dimensions in Theorem~\ref{thm:strong-main} hold.
The regular isomorphism
\[
 \Xi:P\times Q\longrightarrow Q\times P'',\qquad
        (a,s)\longmapsto\bigl(s,(sa)^{-1}\bigr)
\]
has inverse \((s,z)\mapsto(s^{-1}z^{-1},s)\). It identifies
the closure of the joint image with \(Q\times\Gamma\), where
\(\Gamma\) is the closure of the \(\gamma_T\)-image in the
corresponding component of \(P''\).
\end{proposition}
\sourcecredit{The comparison torsor is Andr\'e's, \citet[Theorem~0.4 and \S4.6]{StrongAndre}; the real-Frobenius construction is \citet[\S\S2.4--2.5]{StrongBrownDupont}.}

\begin{proof}
All calculations here can be made after extension to \(\C\),
where the actual comparison point trivializes the torsor. We use
that point only for a geometric trivialization; we do not declare
its coordinates algebraic. The identity components of both
projections of \(J\) are surjective, and \(\dim J=g+n\).
The projection \(a:T_0\to P_0\) is surjective onto its torsor
component. Restricting to the nonempty opposed open set gives a
dense image, of dimension \(g\). Passing to the filtration has
stabilizer \(B\) of dimension \(b\), and thus image dimension
\(g-b=u\).

The pair \((F_1,F_2)\) has stabilizer
\(J\cap(B\times B^-)\), of dimension \(b+n_B\) by
Lemma~\ref{lem:strong-parabolic}. On the opposed locus the pair
and its bigrading recover each other by intersections and sums.
Consequently
\[
                \dim\overline{\im\psi_T}
                 =(g+n)-(b+n_B)=u+v.
\]

For the remaining fibers use the de Rham action and its fixed
filtrations. Identify the second de Rham group with the first by
the two comparison maps and \(j_{\mathrm B}\). Its filtration
stabilizer is then the opposite parabolic \(B^-\). In these
geometric identifications define
\[
 S_\gamma=J^0\cap(U\times B^-),\qquad
 S_K=J^0\cap(1\times B^-).
\]
Two points in \(T_0\) differ uniquely by a de Rham group element:
write \(t=(a,d)\) and \(t'=(xa,yd)\). For
\((x,y)\in S_\gamma\) the two Betti flags are unchanged.
Their bigrading is therefore unchanged, while its transported
de Rham grading is multiplied by \(x\). The normalized splitter
satisfies \(s'=sx^{-1}\), and hence
\((s'a')^{-1}=(sa)^{-1}\).

Conversely, equality of these inverse composites gives
\(s'a'=sa\), so
\[
                         x=a'a^{-1}=s'^{-1}s\in U.
\]
The common inverse composite transports the fixed grading of
\(H\) to a common Betti bigrading. It therefore determines the
same second flag, which forces \(y\in B^-\). Thus the
\(\gamma_T\)-fibers are exactly the \(S_\gamma\)-cosets on
the opposed locus. Adding the equation \(a'=a\) leaves exactly
the \(S_K\)-cosets for the \((a,s)\)-fibers. These subgroup
actions keep both flags unchanged, so none of their points leaves
the opposed locus.

Lemma~\ref{lem:strong-parabolic} implies that the projection
\(S_\gamma\to U\) is surjective: take the inverse image of
\(U\) in the joint parabolic. Equivalently, the surjective map
on its positive weight spaces proves that even its identity
component has full image in the connected group \(U\). Its
kernel is \(S_K\). Therefore
\[
 \dim S_K=n_B,\qquad \dim S_\gamma=u+n_B,
\]
and the fiber dimension theorem gives
\[
 \dim\overline{\im(a,s)}=g+v,\qquad
 \dim\overline{\im\gamma_T}=g-u+v=b+v.
\]

On a fixed \(\gamma_T\)-fiber, \(s\) ranges over all of \(Q\):
the surjection to \(U\) just proved and its simply transitive
action on \(Q\) give exactly that assertion. Hence \(\Xi\)
identifies the actual joint image with
\(Q\times\im\gamma_T\). Taking closures gives
\(Q\times\Gamma\), and also gives
\(\dim\overline{\im s}=u\). Finite components affect neither
these dimensions nor the connected unipotent action.
\end{proof}

\subsection*{Opposed flags and an exact stratified transversality defect}

The dimension calculation has the following differential interpretation.
We use the tangent-sum convention of Martinet
\cite[Appendix, \S\S2.1--2.2 and 3.1--3.2, pp.~167--170]{StrongMartinet1970}:
a map is transverse to a stratum when its differential image and
the tangent space of that stratum span the target tangent space.
All dimensions below are complex dimensions until the explicit
passage to underlying real manifolds.

Work over \(\C\), using the actual comparison point only to
trivialize the torsor geometrically. Retain the component
\(T_0\) containing that point and write
\[
 \mathcal G=G_\C^0,\qquad
 \mathcal B=B_\C\cap\mathcal G,\qquad
 \mathcal B^-=B^-_\C\cap\mathcal G,\qquad
 \mathcal L=L_\C\cap\mathcal G.
\]
The reference flags are \(F^+,F^-\), with stabilizers
\(\mathcal B,\mathcal B^-\). Their common stabilizer is
\(\mathcal L\), because
\(\mathcal B\cap\mathcal B^-=\mathcal L\).
The orbit map
\[
 \iota:\mathcal G/\mathcal L\longrightarrow
       \mathcal G/\mathcal B\times\mathcal G/\mathcal B^-,
 \qquad
 h\mathcal L\longmapsto(hF^+,hF^-)
\]
identifies its source with the open opposition orbit
\(\mathcal O_0\). Here is an explicit inverse.
For an opposed pair \((pF^+,rF^-)\), the second flag
\(p^{-1}rF^-\) is in the opposite cell \(UF^-\).
There is a unique \(z\in U\) with
\(zF^-=p^{-1}rF^-\); send the pair to \(pz\mathcal L\).
The inverse \(z^{-1}\) is the automorphism inducing the identity
on \(\gr_{F^+}\) and sending the grading defined by
\((F^+,p^{-1}rF^-)\) to the reference grading defined by
\((F^+,F^-)\). Thus \(z\) and the inverse map are regular by
the intersection and projection formulas already used to
construct the normalized splitter.
A different choice of \(p,r\) gives the same coset: two
elements producing both flags differ by their common stabilizer
\(\mathcal L\).
The nonvanishing minors defining opposition make this orbit open.
The maps
\[
 \mathcal G/\mathcal L\longrightarrow G_\C/L_\C,\qquad
 \mathcal G/\mathcal B\longrightarrow G_\C/B_\C,\qquad
 \mathcal G/\mathcal B^-\longrightarrow G_\C/B^-_\C
\]
are the inclusions of the corresponding components: in each
case equality of two cosets represented in \(\mathcal G\)
is precisely equality modulo its displayed intersection
subgroup. Thus the construction is the component containing
the comparison pair in the full orbit \(G_\C/L_\C\); it does
not identify distinct finite components.

Put \(X=T_0^{\mathrm{opp}}\) and \(Y=\mathcal G/\mathcal L\).
Under \(T_0\simeq J_\C^0\), a point has coordinates \((x,y)\)
and its flags are
\[
             F_1=x^{-1}F^+,\qquad F_2=y^{-1}F^-.
\]
Consequently the regular map
\[
 \Psi:X\longrightarrow Y,\qquad
 \iota\Psi(x,y)=(x^{-1}F^+,y^{-1}F^-)
\]
is the bigrading map expressed as a pair of opposed flags:
on each weight summand, the intersections \(F_1^p\cap F_2^q\)
give its graded pieces, and their partial sums recover both
flags. More explicitly, let \(q\in U\) be the unique element
with \(qxy^{-1}\in\mathcal B^-\). Then
\[
              \Psi(x,y)=(qx)^{-1}\mathcal L.
\]
Indeed \(q\) fixes \(F^+\), and \(qxy^{-1}\) fixes \(F^-\);
these two equalities give both required flags. Conversely,
they recover \(q\) by the normalized splitting construction.

The differential has a fixed, explicitly identified kernel.
Let
\[
 C_{\mathrm{fl}}=J_\C^0\cap(\mathcal B\times\mathcal B^-),
 \qquad \mathfrak c_{\mathrm{fl}}=\Lie C_{\mathrm{fl}}.
\]
For \(t=(x,y)\), identify \(\Lie J_\C^0\) with \(T_tX\)
by right translation: the tangent vector represented by
\((A,D)\) is the first-order curve
\[
       \bigl((1+\epsilon A)x,(1+\epsilon D)y\bigr),
       \qquad \epsilon^2=0.
\]
Its first flag has zero derivative exactly when
\(A\in\Lie\mathcal B\), since the flag curve is
\(x^{-1}(1-\epsilon A)F^+\).
The second flag similarly has zero derivative exactly when
\(D\in\Lie\mathcal B^-\).
As \(\iota\) is an open immersion, these two conditions give
the exact equality
\[
             \ker d\Psi_t=d(R_t)_1\mathfrak c_{\mathrm{fl}}.
\]
It holds at every point of \(X\). Equivalently, the fibers
are the left cosets \(C_{\mathrm{fl}}t\): equality of the two
pairs of flags is precisely
\(x'x^{-1}\in\mathcal B\) and \(y'y^{-1}\in\mathcal B^-\).
Lemma~\ref{lem:strong-parabolic} gives
\(\dim C_{\mathrm{fl}}=b+n_B=b+n-v\).
Since \(\dim X=g+n\), \(g=b+u\), and
\(\dim Y=g-l=2u\), it follows that
\[
       \operatorname{rank}d\Psi_t=u+v,\qquad
       \dim\operatorname{coker}d\Psi_t=u-v.
\]
In particular this rank calculation uses the actual joint
cocharacter and joint stabilizer, at every point.

Here is the transversality quotient itself. Fix \(t\in X\)
and \(z=\Psi(t)\). In \(X\times Y\), consider the graph
\(\Gamma_\Psi\) and the horizontal fiber \(H_z=X\times\{z\}\).
Their tangent spaces at \((t,z)\) are
\[
 T_{(t,z)}\Gamma_\Psi
      =\{(\xi,d\Psi_t\xi):\xi\in T_tX\},\qquad
 T_{(t,z)}H_z=T_tX\oplus0.
\]
The surjective linear map
\[
 T_tX\oplus T_zY\longrightarrow
       T_zY/\operatorname{im}d\Psi_t,\qquad
 (\xi,\eta)\longmapsto[\eta-d\Psi_t\xi]
\]
has kernel exactly their sum. One inclusion follows by
substitution. For the other, write
\(\eta-d\Psi_t\xi=d\Psi_t\zeta\); then
\[
 (\xi,\eta)
   =(\xi+\zeta,d\Psi_t(\xi+\zeta))+(-\zeta,0),
\]
which belongs to that sum. Hence it induces the canonical
isomorphism
\[
 \frac{T_{(t,z)}(X\times Y)}
      {T_{(t,z)}\Gamma_\Psi+T_{(t,z)}H_z}
       \ \simeq\ \operatorname{coker}d\Psi_t.
\]
Thus the graph--fiber transversality defect is exactly \(u-v\).
The graph is transverse to \(H_z\) at \((t,z)\) exactly when
\(v=u\).

This is also an explicit stratified transversality calculation.
Give \(Y\) the strata \(\{z\}\) and \(Y\setminus\{z\}\),
omitting the empty stratum, and \(X\times Y\) the corresponding
product strata. These are finite smooth stratifications with
the frontier property. They satisfy Whitney's conditions:
in product coordinates the open stratum has the full ambient
tangent space, so every limiting tangent space contains the
tangent of the closed stratum and every limiting secant line.
These are exactly the conditions in Mather
\cite[\S\S1--2 and 5, pp.~3--4 and 7]{PCMather1970}.
At the closed product stratum the tangent-sum condition for the
graph inclusion is the quotient just computed; at the open
product stratum it is automatic. Likewise, \(\Psi\) is
transverse to the point stratum precisely when \(d\Psi_t\)
is onto. Underlying real tangent spaces are obtained by
forgetting complex scalar multiplication; this operation
preserves the displayed kernel, image and quotient.
The real defect is therefore \(2(u-v)\), with the same
criterion for vanishing. The open opposition stratum itself
has full tangent space, so transversality to that open stratum
alone has zero defect. The nonzero quotient concerns the
specified point and horizontal fiber.

Several exact checks distinguish these assertions. For
\(G=\mathrm{GL}_2\), \(F^+=\C e_1\), \(F^-=\C e_2\),
the differential of the pair of flags at the identity is
\[
                   (A,D)\longmapsto(-A_{21},-D_{12}).
\]
For the graph subgroup \(D=RAR\), where
\(R=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
its image is the diagonal line, so the defect is \(1\);
this is the model \(u=1,v=0\) occurring in the real elliptic
example. For the full product group it is onto, and
\(v=u=1\). It is also onto for the determinant-matched
group, whose tangent equation is
\(\operatorname{tr}A=\operatorname{tr}D\), again with \(v=1\).
For a torus, \(u=v=0\) and the opposition component is a point.
As a failed control, replacing the graph subgroup by the
diagonal subgroup \(D=A\) still gives a surjective differential,
although the kernel of its first projection is trivial.
The required joint cocharacter
\((\operatorname{diag}(s,1),\operatorname{diag}(1,s))\)
does not lie in that diagonal subgroup. Thus surjectivity
of the two projections alone would give the wrong stabilizer
formula; the joint-cocharacter hypothesis has an observable
role. These calculations identify the precise stratified
transversality statement attached to the proved dimension
formula, while the arithmetic point-closure formula retains
its separately established meaning.

\subsection{The uniform first-coordinate fibers}

This is the additional argument needed for the relative bound over
\(k(\alpha)\). Work geometrically on \(T_0\), and identify it
with \(J^0\). Denote the reference opposed Betti flags by
\(F^+,F^-\), and put
\[
 R=\ker(J^0\to G^0),\qquad
 X^-=G^0/(B^-\cap G^0).
\]
The identity component of \(R\) is \(N_2^0\). Moreover \(R\),
viewed in the second factor, is normal in \(G^0\): lift an
element of \(G^0\) through the second projection of \(J^0\)
and conjugate \(1\times R\) by that lift.

The orbit \(R\cdot F^-\) is closed and has pure dimension \(v\).
To see closedness, first consider \(N_2^0\). A connected normal
subgroup of a reductive group is, up to central isogeny, a central
subtorus times a product of some of the semisimple factors. After
replacing the cocharacter by a positive power it lifts through
that isogeny. Its parabolic intersects each of those factors in
the parabolic selected by the lifted cocharacter, while it contains
the central subtorus. Thus \(N_2^0\cap B^-\) is parabolic in
\(N_2^0\). The homogeneous space
\(N_2^0/(N_2^0\cap B^-)\) is projective and maps onto
\(N_2^0\cdot F^-\), so that orbit is closed. Its dimension is
\(n-n_B=v\). The group \(R\) has finitely many components;
its orbit is a finite union of translates of this closed orbit,
each of dimension \(v\), as asserted.

Consider the image \(W\) of
\begin{equation}\label{eq:strong-incidence-image}
 J^0\longrightarrow G^0\times X^-,\qquad
            (x,y)\longmapsto(x,y^{-1}F^-).
\end{equation}
For a lift \((x,y_0)\) of \(x\), the fiber is
\(y_0^{-1}(R\cdot F^-)\). These descriptions also prove global
closedness, not just fiberwise closedness. Pull back along the
smooth surjection \(J^0\to G^0\). Multiplication of the flag
by the tautological \(y_0\) identifies the pulled-back image
with
\[
                       J^0\times(R\cdot F^-).
\]
This is a closed subvariety of \(J^0\times X^-\). Its closed
ideal is compatible with the descent data, because \(R\) is
normal and its orbit is invariant under the change of lift.
Faithfully flat descent of that ideal therefore gives a closed
subvariety \(W\subset G^0\times X^-\), whose geometric points
are exactly the image in \eqref{eq:strong-incidence-image}.
Every fiber is the stated translate of the projective orbit.

Let \(I\subset G^0\times X^-\) be the open incidence locus
where the second flag is opposed to \(x^{-1}F^+\). Let \(a_0:V_\C\to D_\C\) and
\(s_0:D_\C\to H_\C\) be the reference comparison and
splitter, and put \(F_H^-=s_0a_0F^-\). These are used only
for geometric coordinates. The regular isomorphism
\begin{equation}\label{eq:strong-incidence-chart}
 G^0\times Q\longrightarrow I,\qquad
       (x,s)\longmapsto\bigl(x,(s a_0 x)^{-1}F_H^-\bigr)
\end{equation}
has inverse given by the normalized splitter of \(F_D\) and
\(a_0xF_2\). Intersections and projections give that inverse by
the same invertible-minor formulas used to define \(s\).
Under this isomorphism \(W\cap I\) is exactly the actual
\((a,s)\)-image. Indeed, a point of \(W\cap I\) has a lift
\((x,y)\in J^0\), and the incidence condition says precisely
that the lift belongs to \(T_0^{\mathrm{opp}}\).

It follows that the actual joint image is closed in \(P_0\times Q\).
Every nonempty first-coordinate fiber is an open subset of a
translate of \(R\cdot F^-\), and thus has dimension \(v\).
The maps are defined over the algebraic field of definition, and
closedness and the dimensions of these geometric fibers descend
from the faithfully flat extension to \(\C\). In particular the
fiber over the actual \(\alpha\), viewed over its residue field
\(k(\alpha)\), has dimension \(v\).

\begin{proof}[Completion of Theorem~\ref{thm:strong-main}]
For a point \(z\) of a finite-type variety over a field \(F\),
embedded in \(\C\), its smallest closed subvariety over \(F\)
has coordinate-function field \(F(z)\). Hence
\[
                 \dim\overline{\{z\}}^{\,F}=\trdeg_FF(z).
\]
The six image dimensions in Proposition~\ref{prop:strong-images}
therefore give the six absolute upper bounds in the theorem.

The coordinate change \(\Xi\) gives the exact field identity
\[
                 k(\alpha,\beta)=k(\beta,\gamma)=K.
\]
Its inverse is the actual formula
\(\alpha=\beta^{-1}\gamma^{-1}\). The product
\(Q\times\Gamma\) bounds the degree of adjoining \(\gamma\)
over \(k(\beta)\) by \(\dim\Gamma=b+v\); it bounds the degree
of adjoining \(\beta\) over \(k(\gamma)\) by \(\dim Q=u\).
These are bounds in the actual fibers of the product, at arbitrary
points of its two factors.

For the remaining relative bound, the preceding incidence argument
places \((\alpha,\beta)\) in a fiber of dimension \(v\) over
\(k(\alpha)\). The same residue-field formula, now in that fiber,
gives
\[
                         \trdeg_{k(\alpha)}K\leq v.
\]
No subtraction of two upper bounds has been used. Returning through
the algebraic base extensions preserves all these inequalities.
Finally \(g=b+u\) shows that the five claimed entries are
strictly smaller than the manuscript predictions for \(v<u\).
\end{proof}

\begin{corollary}[The common quotient and the density criterion]
\label{cor:strong-central}
The joint image is dense in the corresponding component of
\(P\times Q\) exactly when \(v=u\). This is equivalent to
centrality of the projected Hodge cocharacter on the identity
component of \(G/N_2\).
\end{corollary}
\sourcecredit{The comparison-torsor and Tannakian inputs are \citet[Theorem~0.4 and \S4.6]{StrongAndre} and \citet[Proposition~2.21]{FreshPeriodDM}.}

\begin{proof}
The irreducible image closure has dimension \(g+v\), whereas
the ambient component has dimension \(g+u\). Equality of their
dimensions is equivalent to density. In the reductive quotient
Lie algebra \(\Lie G/\Lie N_2\), the positive Hodge-weight
space has dimension \(u-v\). Its negative weights have the same
total dimension. Thus \(u-v=0\) exactly when the adjoint action
of the projected cocharacter on this Lie algebra is trivial.
In a connected algebraic group in characteristic zero, the
centralizer having the whole Lie algebra means that it is the
whole group. The cocharacter is therefore central on the identity
component exactly in this case. The finite components of the
normal kernel do not change the quotient Lie algebra or this
identity-component assertion.
\end{proof}

\subsection{What the source genericity clause says}

Let \(Z\) be the closure over the algebraic field of definition
of the specified point \(t_0\) inside \(T_0\). For every map
\(f\) used above, its restriction to the nonempty open subset
of \(Z\) on which it is defined satisfies the unconditional
identity
\begin{equation}\label{eq:strong-point-closure}
 \trdeg_k k(f(t_0))=\dim\overline{f(Z\cap T_0^{\mathrm{opp}})}.
\end{equation}
Indeed, evaluation at \(t_0\) is injective on the coordinate
ring of \(Z\). The coordinate ring of the image is its subring
generated by the coordinate functions of \(f\), so its fraction
field is exactly \(k(f(t_0))\). This proves the identity.

At the generic point of \(T_0\), the six map-coordinate fields
therefore have exactly the six image dimensions. The three
relative degrees of those function fields are their differences
in the corresponding towers. This is an assertion about function
fields of the parameter space, already proved by the image
calculation.

The source additionally writes: ``Every upper bound is an
equality if the comparison point of \(N\) is Zariski generic in
its motivated comparison-torsor component.'' Its named condition
is the equation \(Z=T_0\). Substitution of that equation in
\eqref{eq:strong-point-closure} explains the clause, and comparing
the numerical table gives \(v=u\) for agreement with the full
prediction. The present argument does not establish \(Z=T_0\)
for the specified motive. It proves the displayed image dimensions,
the exact formula \eqref{eq:strong-point-closure}, and the stated
upper bounds without introducing that equation as a replacement
hypothesis.

\section{Real Frobenius and explicit elliptic calculations}

\begin{proof}[Proof of Corollary~\ref{cor:strong-real}]
A motivated isomorphism between \(M\) and \(c^*M\), defined
after an algebraic extension, makes the tensor category generated
by \(N\) equal to that generated by \(M\). The first projection
of their groups is then an isomorphism, so its kernel is trivial.
The base-extension maps already proved preserve the dimension of
the kernel and of its Hodge-weight spaces. Hence \(v=0\) over
the original algebraic field as well. This uses the motivated
isomorphism and the induced equivalence of tensor subcategories.

For a real algebraic model, let \(f_\infty\) be its rational
cohomological real Frobenius, transported to the indicated Betti
realization by the model isomorphism. It exchanges the Hodge
bidegrees and gives the conjugate filtration \(f_\infty\phi\).
The rational intersection maps
\[
 (\phi,f_\infty\phi)\longmapsto
       (\phi^p\cap(f_\infty\phi)^{n-p})_{p,n}
\]
recover \(\psi\). The rational sum maps from \(\psi\) recover
\(\phi\). Thus \(\Q(\psi)=\Q(\phi)\) as actual subfields
of \(\C\).

On de Rham cohomology, the conjugate flag transported by \(\alpha\)
is
\[
                    \alpha f_\infty\alpha^{-1}F_D.
\]
The operator \(\alpha f_\infty\alpha^{-1}\) is Brown--Dupont's
single-valued comparison operator, with their comparison oriented
from de Rham to Betti and ours its inverse
\cite[Definition 2.6; Proposition 2.9]{StrongBrownDupont}.
Intersecting this flag with \(F_D\) and projecting to the
associated graded constructs \(\beta\) by rational matrix
operations over \(k(\alpha)\). Consequently
\(\beta\in k(\alpha)\) and \(K=k(\alpha)\).

For the stated elliptic curve, the Weierstrass formulas give
\[
 \Delta=-16\bigl(4(-1)^3+27\bigr)=-368,\qquad
 j=1728\frac{4(-1)^3}{4(-1)^3+27}=-\frac{6912}{23}.
\]
The rational number \(j\) is not integral. Milne's
Corollaries 12.15--12.16 say that a complex-multiplication elliptic
\(j\)-invariant is an algebraic integer
\cite[p.~125]{FreshPeriodMilneMF}. Therefore \(E\) has no complex
multiplication.

Its Hodge group is \(\SL_2\). For completeness, the polarized
weight-one Hodge structure puts this connected reductive group
inside \(\SL_2\), and its real points contain the nontrivial
Hodge circle. A proper connected reductive subgroup of \(\SL_2\)
is a torus. Such a torus containing the Hodge circle is anisotropic
over the reals; its rational commuting algebra is an imaginary
quadratic field. A nonrational element of this field is a rational
endomorphism preserving the Hodge line. Under the analytic
description \(E(\C)=\C/\Lambda\), clearing its lattice
denominators gives a nonreal scalar preserving \(\Lambda\),
which would be complex multiplication. This contradicts the
computed \(j\). The central weight cocharacter together with
\(\SL_2\) therefore generates \(\GL_2\), the Mumford--Tate
group. Motivated tensors are Hodge tensors, so the motivated
group contains this group and is already a subgroup of
\(\GL(H^1(E))\); hence it is \(\GL_2\) itself.

The Hodge filtration stabilizes a line, and thus
\(g=4\), \(b=3\), \(u=1\). The rational model gives \(v=0\).
In the order \(\gamma,\psi,K,K/k(\alpha),K/k(\beta)\),
the upper bounds are \(3,1,4,0,3\), while the predictions are
\(4,2,5,1,4\). Each strict inequality is independent of any
asserted exact arithmetic degree.
\end{proof}

\subsection{The rank-two map, with all coordinates retained}

Choose a rational eigenbasis for \(f_\infty=\operatorname{diag}(1,-1)\)
and an algebraic de Rham basis whose first vector spans the Hodge
line. On the chart \(cd(ad-bc)\ne0\), put
\[
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad
 h=-\frac{ad+bc}{2cd},\qquad
 S=\begin{pmatrix}1&h\\0&1\end{pmatrix},\quad \Delta_A=ad-bc.
\]
The opposite de Rham line is generated by
\[
 A\operatorname{diag}(1,-1)A^{-1}\binom10
       =\frac1{\Delta_A}\binom{ad+bc}{2cd}.
\]
Thus \(S\) is exactly the normalized splitter, and
\[
 SA=\begin{pmatrix}\Delta_A/(2d)&-\Delta_A/(2c)\\c&d\end{pmatrix},
 \qquad
 (SA)^{-1}=\begin{pmatrix}d/\Delta_A&1/(2c)\\
                          -c/\Delta_A&1/(2d)\end{pmatrix}.
\]
The inverse-composite coordinates satisfy
\(z_{11}z_{22}+z_{12}z_{21}=0\). Conversely the displayed matrix
recovers \(c,d,\Delta_A\) from a nonempty chart of its image.
They are three independent rational parameters. The inverse
composite has image dimension three, while \(A\) has dimension
four and \(h\) is already rational in its coordinates.

For the Hodge grading cocharacter the enlarged splitter is
\[
 \operatorname{diag}(t,1)S=\begin{pmatrix}t&th\\0&1\end{pmatrix}.
\]
Its upper-left entry recovers \(t\), and the ratio of its
upper-right and upper-left entries recovers \(h\). Thus its field
is exactly \(k(t,h)\). For the scalar weight torus, the analogous
matrix is \(tS\); its field is again \(k(t,h)\). These are two
specified cocharacters in the same diagonal Levi, not an
identification of their actions. Both have normalized fiber
\(t=1\), and both give the field identity
\eqref{eq:strong-normalization-fields}.

\begin{lemma}[Tate coefficients in the ordinary comparison field]
\label{lem:strong-tate}
For a Tate object \(\Q(-n)\) belonging to \(\langle M\rangle\),
one has \((2\pi i)^n\in k(\alpha)\).
\end{lemma}
\sourcecredit{The input is the Tate-object comparison within Andr\'e's motivated category, \citet[Theorem~0.4 and \S4.6]{StrongAndre}.}

\begin{proof}
For \(\Q(-1)=H^2(\mathbf P^1)\), choose the positive integral
Betti generator and the algebraic de Rham generator whose residue
normalization has integral \(2\pi i\). The Betti-to-de Rham
comparison coefficient is then \((2\pi i)^{-1}\). Tensor
powers and duals give \((2\pi i)^{-n}\) on \(\Q(-n)\).
Every tensor-construction comparison is obtained from \(\alpha\)
by multiplying entries, inverting matrices, and applying algebraic
projectors to direct summands. This coefficient therefore belongs
to \(k(\alpha)\), and inversion proves the assertion. This also
shows exactly when a Tate normalization factor is already in the
ordinary period field; an additional independent grading
parameter has not been assumed to be such a factor.
\end{proof}

\subsection{A non-real model in the Darmon--Ellenberg family}

The normal-kernel obstruction also occurs without a real model; the example below is also \cite[Proposition~5.1]{C3EllipticOriginal2026AI}.
Consider the following specific elliptic curve over \(\Q(i)\):
\[
 E_7:\quad y^2=x^3+2x^2+(\tfrac12+i)x.
\]
Put \(a=2\) and \(b=\tfrac12+i\). On the affine chart
\(x\ne0\) the formulas
\[
 x'=x+a+\frac b x,\qquad y'=y\left(1-\frac b{x^2}\right)
\]
give a map to
\[
 E':\quad (y')^2=(x')^3-2a(x')^2+(a^2-4b)x'
              =(x')^3-4(x')^2+(2-4i)x'.
\]
Indeed substituting \(y^2=x(x^2+ax+b)\) gives the exact identity
\[
 x'\bigl((x'-a)^2-4b\bigr)
       =y^2\left(1-\frac b{x^2}\right)^2.
\]
The rational map extends to the smooth projective curves: at a
point of a nonsingular curve its local ring is a valuation ring,
and properness of the projective target extends the map from its
fraction field. At the point at infinity the pole orders of
\(x',y'\) are \(2,3\), so infinity maps to infinity.
For fixed \(x'\), the source coordinate satisfies
\[
                    x^2+(a-x')x+b=0.
\]
The two roots are interchanged by \(x\mapsto b/x\); together
with \(y\mapsto-by/x^2\) this is a nonidentity automorphism
fixing \(x',y'\). The function-field extension has degree two.
A morphism of elliptic curves preserving infinity is a group
homomorphism, as follows directly from their analytic
uniformizations. Lift it to an entire function \(F:\C\to\C\)
with \(F(0)=0\). For each source lattice vector \(\lambda\),
the difference \(F(z+\lambda)-F(z)\) lies in the discrete target
lattice and is constant. Hence \(F'\) is lattice-periodic,
bounded on a fundamental parallelogram, and therefore constant
by Liouville's theorem. Thus \(F(z)=cz\), which is additive.
This proves that the displayed map is a degree-two isogeny.

Choose \(r\in\Qb\) with \(r^2=-2\). The map
\((x,y)\mapsto(r^2x,r^3y)\) identifies the conjugate curve
\(\overline E_7\) with \(E'\), since its two coefficients
become \(-4\) and \(4(\tfrac12-i)=2-4i\). The graph of the
resulting isogeny and its dual give mutually inverse rational
cohomological correspondences after dividing by its degree.
They are algebraic correspondences, hence motivated. It follows
that \(h^1(E_7)\simeq h^1(\overline E_7)\) in the motivated
category and \(v=0\).

For \(y^2=x^3+ax^2+bx\), the Weierstrass invariant formula is
\[
 j=256\frac{(a^2-3b)^3}{b^2(a^2-4b)}.
\]
It gives here
\[
 j(E_7)=\frac{-56512+38144i}{25},\qquad
 N_{\Q(i)/\Q}(j(E_7))=\frac{929714176}{125}.
\]
The norm is not an integer, so \(j(E_7)\) is not an algebraic
integer. The CM integrality theorem used above excludes CM.
The nonreal \(j\)-invariant also excludes a real algebraic model:
a Weierstrass equation over a real field has real \(j\), and
\(j\) is invariant under every complex isomorphism.

This curve belongs, by an explicit algebraic change of coordinates,
to the family displayed by Ellenberg, who credits it to Darmon
\cite[\S4, equation (4.7), pp.~15--16]{StrongEllenberg}.
That equation is
\[
 y^2=x^3+2(1+i)A x^2+(B+iA^2)x.
\]
Take \(A=1\), \(B=-2\), and \(q^2=1+i\). Scaling the
coordinates of \(E_7\) by \((q^2,q^3)\) gives precisely
\(a_2=2(1+i)\), \(a_4=-2+i\). The scale is defined over an
algebraic extension of \(\Q(i)\); it has not been declared
rational over \(\Q(i)\). Ellenberg introduces his family in
the study of \(A^4+B^2=C^p\). The present coordinate identity
and isogeny calculation require only the displayed curve
coefficients. They do not use his hypotheses on a primitive
Fermat solution or on the prime \(p\). Darmon's earlier paper
is credited here through Ellenberg's explicit attribution; its
proof is not an additional input claimed to have been read.

There is also an exact degree statement for the filtration fields
in this example. Write an oriented period lattice as
\(\omega_1(\Z+\tau\Z)\), with \(\operatorname{Im}\tau>0\).
The Hodge line has projective coordinate \(\tau\), up to a
rational fractional-linear change of basis, so
\(\Q(\phi)=\Q(\tau)\). Its complementary line has coordinate
\(\bar\tau\), and the two ordered lines determine the bigrading,
so \(\Q(\psi)=\Q(\tau,\bar\tau)\).
An isogeny to the conjugate elliptic curve identifies the two
lattices up to a nonzero scalar and finite index. Expressing their
two bases in a common rational lattice gives a matrix in
\(\GL_2(\Q)\). Consequently
\[
                  \bar\tau=\frac{A_0\tau+B_0}{C_0\tau+D_0},
 \qquad A_0D_0-B_0C_0\ne0,
\]
for rational numbers \(A_0,B_0,C_0,D_0\). This proves equality
of the two fields. The change \(x=X-a/3\), \(Y=2y\) gives
\[
 Y^2=4X^3-g_2X-g_3,\quad
 g_2=4(a^2/3-b),\quad g_3=4(ab/3-2a^3/27).
\]
Both invariants are algebraic, and the differential changes by a
nonzero algebraic scalar, leaving the period ratio unchanged.
Schneider's result IIc says that the period ratio for algebraic
Weierstrass invariants is imaginary quadratic or transcendental
\cite[p.~5]{StrongSchneider}. The first alternative would
give a nonreal scalar preserving a finite-index period lattice,
and hence CM after clearing denominators. It is excluded here.
Thus
\[
       \trdeg_{\Q}\Q(\phi)
          =\trdeg_{\Q}\Q(\psi)=1.
\]
This proof concerns the filtration fields of the specified curve;
it supplies no unproved equality for its ordinary full period field.

\section{Conjugate elliptic ratios and splitting fibers}

\begin{proposition}[The conjugate period ratio]\label{prop:c7-conjugate-ratio}
Let $E/\overline{\mathbf Q}$ be non-CM and let
$\tau\in\mathfrak H$ be its oriented period ratio. Then
\[
 \overline\tau\in\mathbf Q(\tau)
 \quad\Longleftrightarrow\quad
 E\text{ is isogenous to }\overline E.
\]
In the algebraically dependent case with $E$ not isogenous to
$\overline E$, the irreducible relation over $\mathbf Q$ is
symmetric and has equal degree at least two in each variable.
The fixed field of conjugation in
$\mathbf Q(\tau,\overline\tau)$ is exactly
\[
 \mathbf Q(\tau+\overline\tau,\tau\overline\tau).
\]
The algebraic elliptic curve
\[
 E_0:y^2=4x^3-3t x-t,\qquad
 j_0=\frac1{2+i},\qquad t=\frac{j_0}{j_0-1728},
\]
is non-CM, has $j(E_0)=j_0$, and is not isogenous to its conjugate.
\end{proposition}
\sourcecredit{Schneider supplies the transcendence input, \citet[IIc, p.~5]{StrongSchneider}; the modular-polynomial and CM-integrality inputs are in \citet[Theorem~6.1 and Corollaries~12.15--12.16]{FreshPeriodMilneMF}.}

\begin{proof}\label{proof:prop:c7-conjugate-ratio}
Let $E/\overline{\mathbf Q}$ be non-CM and choose
$\tau\in\mathfrak H$ with
$E(\mathbf C)\simeq\mathbf C/(\mathbf Z+\mathbf Z\tau)$.
Schneider's theorem \cite[IIc, p.~5]{StrongSchneider} says that algebraic $j(\tau)$ and algebraic
$\tau$ force $\tau$ to be imaginary quadratic. This gives CM,
so the present $\tau$ is transcendental. The conjugate curve has
oriented ratio $\zeta=-\overline\tau\in\mathfrak H$.
For an actual full lattice $\Lambda=\omega_1(\mathbf Z+\mathbf Z\tau)$,
normalization is $[z]\mapsto[z/\omega_1]$, with inverse
$[w]\mapsto[\omega_1w]$. For the conjugate lattice use
$\overline\omega_1$ and the oriented basis
$(\overline\omega_1,-\overline\omega_2)$.
These maps transport all the following normalized maps to the actual
curves.

First suppose $\overline\tau=r(\tau)$ with
$r\in\mathbf Q(T)$. The function is nonconstant, since a rational
constant would be real. Conjugation gives
$\tau=r(\overline\tau)=r(r(\tau))$.
Transcendence of $\tau$ makes evaluation on $\mathbf Q(T)$
injective, so $r\circ r=T$. Degrees of nonconstant rational maps
multiply under composition; hence $\deg r=1$. Write
$r(T)=(aT+b)/(cT+d)$ with rational coefficients and
$ad-bc\ne0$. The imaginary-part formula gives
\[
 \operatorname{Im}r(\tau)
 =\frac{(ad-bc)\operatorname{Im}\tau}{|c\tau+d|^2}<0.
\]
Consequently $\zeta=-r(\tau)$ is a fractional linear transform
with positive rational determinant. Clearing denominators gives
integers $A,B,C,D$ with $AD-BC>0$ and
\[
 \zeta=\frac{A\tau+B}{C\tau+D}.
\]
Put $\Lambda_\tau=\mathbf Z+\mathbf Z\tau$,
$\Lambda_\zeta=\mathbf Z+\mathbf Z\zeta$, and
$\gamma=C\tau+D\ne0$. Then
\[
 \gamma(\mathbf Z+\mathbf Z\zeta)
   =\mathbf Z(C\tau+D)+\mathbf Z(A\tau+B)
   \subseteq\mathbf Z+\mathbf Z\tau
\]
with index $AD-BC$. Scaling by $\gamma$ and quotienting by this
finite-index inclusion gives an isogeny $\overline E\to E$.
If its degree is $n$, then $n\Lambda_\tau\subset\gamma\Lambda_\zeta$;
multiplication by $n/\gamma$ gives the reverse isogeny, and the two
composites are multiplication by $n$.
Each isogeny is defined over $\overline{\mathbf Q}$: its finite kernel
consists of algebraic torsion points, its quotient is algebraic
over that field, and a complex isomorphism between the quotient
and $E$ can be chosen over the algebraically closed field
$\overline{\mathbf Q}$, since their $j$ invariants agree.

Conversely an isogeny $E\to\overline E$ lifts to a nonzero
complex multiplier: the derivative of its lifted map descends to a
holomorphic function on a compact torus and is constant. Its two period
equations in the oriented conjugate basis have integral matrix
$\left(\begin{smallmatrix}r&s\\t&u\end{smallmatrix}\right)$ with
positive determinant equal to the degree. Dividing and solving give
the exact inverse fractional linear maps
\[
 \tau=\frac{s+u\zeta}{r+t\zeta},\qquad
 \zeta=\frac{r\tau-s}{u-t\tau},\qquad
 \overline\tau=\frac{s-r\tau}{u-t\tau}.
\]
The denominators are nonzero, since a rational linear relation
between $1$ and a nonreal ratio would force both coefficients to
vanish, contrary to the nonzero determinant.
Thus $\overline\tau\in\mathbf Q(\tau)$, proving both directions.

Now suppose the two ratios are algebraically dependent. Since
$\tau$ is transcendental, the kernel of
\[
 \mathbf Q[X,Y]\longrightarrow\mathbf C,
 \qquad(X,Y)\longmapsto(\tau,\overline\tau)
\]
is a height-one prime, generated by an irreducible polynomial
$F$. Conjugation exchanges $X,Y$, so
$F(Y,X)=cF(X,Y)$ for a nonzero rational $c$.
Exchanging twice gives $c^2=1$. The case $c=-1$ makes
$F(X,X)=0$, so $X-Y$ divides $F$. Irreducibility then makes
$F$ a scalar multiple of $X-Y$, contradicting
$\tau\notin\mathbf R$. Thus $c=1$ and $F$ is symmetric.
Its two degrees are equal and positive. Degree one in $Y$
would express $\overline\tau$ rationally in $\tau$: a nonzero
coefficient polynomial cannot vanish at the transcendental
$\tau$. The proved equivalence then gives an isogeny.
For curves not isogenous to their conjugates, both degrees are
therefore at least two.

The fixed-field assertion does not require algebraic dependence.
Set $s=\tau+\overline\tau$, $p=\tau\overline\tau$,
$L=\mathbf Q(s,p)$ and $K=\mathbf Q(\tau,\overline\tau)$.
Then $L\subset\mathbf R$, $K=L(\tau)$, and
$\tau^2-s\tau+p=0$. Since $\tau\notin L$, the degree is
exactly two. Every element has a unique form $A+B\tau$ with
$A,B\in L$. It is fixed by conjugation exactly when
$B(\tau-\overline\tau)=0$, that is, $B=0$.
Hence $K^{\mathrm{conj}}=L$.

For the explicit witness put $j_0=1/(2+i)$ and
$t=j_0/(j_0-1728)$. Use the literal source model
\[
 E_0:\quad y^2=4x^3-3t x-t.
\]
Its discriminant $27t^2(t-1)$ is nonzero and its invariant is
$1728t/(t-1)=j_0$.
The alternative model $Y^2=X^3-3tX-2t$ used in the separate
derivation is related by $(X,Y)=(2x,\sqrt2\,y)$, with inverse
$(x,y)=(X/2,Y/\sqrt2)$. At the Gaussian prime $(2+i)$ the valuation
of $j_0$ is $-1$, whereas the valuation of
$\overline{j_0}=1/(2-i)$ is $0$: modulo $(2+i)$ one has
$i=-2$ and $2-i=4\ne0$ in $\mathbf F_5$.

The property of nonnegative $j$ valuation is preserved by an
isogeny. Here is the full deduction from the known prime modular
polynomial. Factor the finite kernel into a composition series
and the isogeny into prime-degree isogenies. For a prime degree
$\ell$, the invariants satisfy
$\Phi_\ell(j_1,j_2)=0$, where $\Phi_\ell$ has integer
coefficients and is monic in each variable
\cite[Theorem~6.1 and proof, pp.~88--90; \S8]{FreshPeriodMilneMF}. If $j_1$ is in the
valuation ring, this is a monic equation for $j_2$ with integral
coefficients. The valuation ring is integrally closed, so $j_2$
is integral. Interchanging the variables gives the reverse
direction. Apply this through the finite composition series.
One may take the valuation on an algebraic closure, so every
intermediate isogeny and its coefficients are covered. The two
computed valuations contradict an isogeny between $E_0$ and
$\overline E_0$. Moreover $j_0$ is not an algebraic integer;
CM $j$ invariants are integral
\cite[Corollaries~12.15--12.16, p.~125]{FreshPeriodMilneMF},
so this witness is non-CM.

\medskip\noindent\textbf{The coefficient choice in the modular-polynomial proof.}
\label{corr:milne-highest-nonintegral-coefficient}
The integrality argument in \citet[p.~89]{FreshPeriodMilneMF}
selects the smallest exponent of a nonintegral coefficient of
$P=\sum c_nj^n$. That choice permits cancellation. Indeed
\[
 j=q^{-1}+744+O(q),\qquad
 P=(j^2-1488j)/5
\]
has nonintegral coefficients at exponents $1,2$, but its
$q^{-1}$ coefficient is $(1488-1488)/5=0$.
Choose instead the largest exponent $m$ with $c_m$ not an
algebraic integer. Terms of lower degree contribute nothing to
$q^{-m}$; terms of higher degree have algebraic-integral coefficients
and integral Fourier coefficients. Thus the coefficient of $q^{-m}$
is $c_m$ plus an algebraic integer and cannot be integral.
This proves the required integrality step. Theorem~6.1 and the
monic modular-polynomial input above retain their stated scope.

\medskip\noindent\textbf{The period-field consequence.}
In the isogenous case the two flag fields are equal and have
transcendence degree one, by the equivalence and Schneider's theorem.
The source also gives a consequence for the full ordinary period field.
Take a short algebraic model, $\omega=dx/y$, $\xi=x\,dx/y$, and
the full periods and zeta quasiperiods used in
Proposition~\ref{c3elliptic-v1:prop:h-formula}. Set
\[
 P_E=\begin{pmatrix}\omega_1&-\eta_1\\\omega_2&-\eta_2\end{pmatrix},
 \quad R=\operatorname{diag}(1,-1),
 \quad P_{\overline E}=R\overline{P_E}.
\]
For an algebraic isogeny $E\to\overline E$, let $C$ be its
invertible algebraic de Rham pullback matrix and $M$ its integral
Betti matrix. Integration gives the exact identities
\[
 P_EC=M^{\mathsf T}P_{\overline E},\qquad
 \overline{P_E}=RM^{-\mathsf T}P_EC,\qquad
 P_E=M^{\mathsf T}R\overline{P_E}C^{-1}.
\]
The latter two operations are inverse. They express all conjugate
periods by the ordinary period entries with algebraic coefficients.
The opposite-line coefficient is consequently
\[
 h=\frac{\eta_1\overline\omega_2-\eta_2\overline\omega_1}
         {\omega_1\overline\omega_2-\omega_2\overline\omega_1}
 \in\overline{\mathbf Q}(\omega_1,\omega_2,\eta_1,\eta_2).
\]
Its denominator is $-2i\operatorname{Im}
(\overline\omega_1\omega_2)\ne0$.
The Hodge flag and the ordered pair of opposite lines have the
affine coordinates $\tau$ and $(\tau,\overline\tau)$; taking
their spans gives the inverse coordinate maps. This also verifies
the stated flag-field identification directly.

\end{proof}

\begin{proposition}[Every fiber of the splitting coordinate]
\label{prop:c7-splitting-hypersurface}
For the de-Rham-to-Betti matrix
$P=\left(\begin{smallmatrix}x&p\\y&q\end{smallmatrix}\right)$
in real-Frobenius coordinates, put
$h(P)=-(xq+yp)/(2xy)$ on $xy\ne0$.
For every $a\in\mathbf C$, the fiber $h=a$ is the entire
closed locus
\[
 V_a=\{P\in\mathrm{GL}_2(\mathbf C):xq+yp+2axy=0\}.
\]
It is irreducible of dimension three. Explicit inverse regular
maps with $\mathbf G_m^3$ are
\[
 (x,y,u)\longmapsto
 \begin{pmatrix}x&x(u-a)\\y&-y(u+a)\end{pmatrix},
 \qquad P\longmapsto(x,y,p/x+a).
\]
Every algebraic subgroup of $\mathrm{GL}_2$ having a left or
right coset containing $V_a$ equals $\mathrm{GL}_2$.
\end{proposition}

\begin{proof}\label{proof:prop:c7-splitting-hypersurface}
Use the literal source's column convention
\[
 P=\begin{pmatrix}x&p\\y&q\end{pmatrix},\qquad
 \omega\longmapsto(x,y),\quad\xi\longmapsto(p,q).
\]
The conjugate Hodge line in the real Frobenius basis is
$\mathbf C(x,-y)$. The defining condition for the class
$\xi+h\omega$ is proportionality of $(p+hx,q+hy)$ to
$(x,-y)$. Its determinant equation is
\[
 xq+yp+2hxy=0.
\]
For each fixed $a\in\mathbf C$ let $V_a$ be the zero locus
of $xq+yp+2axy$ inside $\mathrm{GL}_2$.
If $x=0$, the equation says $yp=0$, contrary to invertibility;
if $y=0$, it says $xq=0$, again impossible. Thus $x,y\ne0$.
Put $u=p/x+a$. The equation gives
\[
 p=x(u-a),\qquad q=-y(u+a),\qquad \det P=-2xyu.
\]
Consequently $u\ne0$. The maps
\[
 (x,y,u)\longmapsto
 \begin{pmatrix}x&x(u-a)\\y&-y(u+a)\end{pmatrix},
 \qquad
 P\longmapsto(x,y,p/x+a)
\]
are mutually inverse regular morphisms between
$\mathbf G_m^3$ and $V_a$. All the asserted invertibilities
follow from the displayed determinant, including $a=0$.
Thus $V_a$ is irreducible of dimension three.

For the assertion about every proper algebraic subgroup, put
\[
 B=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 R_a=\begin{pmatrix}1&-a\\0&1\end{pmatrix},\qquad g_0=BR_a.
\]
The displayed chart gives the exact factorization
\[
 P=\operatorname{diag}(x,y)B\operatorname{diag}(1,u)R_a,
 \qquad
 Pg_0^{-1}=\operatorname{diag}(x,y)
                 B\operatorname{diag}(1,u)B^{-1}.
\]
In particular $g_0\in V_a$. Any left or right coset containing
$V_a$ can be written $H'g_0$, with $H'$ conjugate to its
original subgroup. Thus $V_ag_0^{-1}\subseteq H'$.
Taking $u=1$ shows that $H'$ contains the whole diagonal torus;
taking $x=y=1$ shows it contains
$B\operatorname{diag}(1,u)B^{-1}$ for every $u\ne0$.
The Lie algebra of $H'$ contains $E_{11},E_{22}$ and
\[
 BE_{22}B^{-1}=\tfrac12
   \begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Subtracting its diagonal part gives $E_{12}+E_{21}$ up to
a nonzero scalar. Its bracket with $E_{11}-E_{22}$ gives
$2(E_{12}-E_{21})$. Addition and subtraction yield both
$E_{12}$ and $E_{21}$. The Lie algebra is all
$\mathfrak{gl}_2$. Algebraic groups over $\mathbf C$ are smooth,
so $\dim H'=4$. A closed subgroup of the irreducible
four-dimensional variety $\mathrm{GL}_2$ with that dimension
equals $\mathrm{GL}_2$. The original subgroup is its conjugate,
so it also equals $\mathrm{GL}_2$. This proves the claimed
absence of a containing proper-subgroup coset by the actual
translation and the two explicit torus inclusions.

\medskip\noindent\textbf{The two torus coordinates and translates.}
The source's parameter is $Z=p+ax=xu$. The maps
$(x,y,u)\mapsto(x,y,Z=xu)$ and
$(X,Y,Z)\mapsto(X,Y,u=Z/X)$ are regular inverses on
$\mathbf G_m^3$. Thus its displayed chart is exactly
\[
 (X,Y,Z)\longmapsto
 \begin{pmatrix}X&Z-aX\\Y&-YZ/X-aY\end{pmatrix}.
\]
Put $U_a=R_a^{-1}$. Right multiplication by $U_a$ sends
$V_a$ onto $V_0$, with inverse multiplication by $U_{-a}$.
The source's left translate and the right translate used above
are related by the exact conjugation
\[
 B^{-1}PU_a=B^{-1}(Pg_0^{-1})B.
\]
In the left translate both $T$ and $B^{-1}TB$ occur, since
$Bt,tB\in V_0$ for every diagonal $t$.
Their Lie algebras contain $I$, $\operatorname{diag}(1,-1)$
and $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$;
the last two have bracket
$\left(\begin{smallmatrix}0&2\\-2&0\end{smallmatrix}\right)$.
These four matrices form a basis of $\mathfrak{gl}_2$.
Conjugation by $B$, with inverse conjugation by $B^{-1}$,
identifies this full-torus calculation with the preceding
right-translate calculation.

\medskip\noindent\textbf{The inverse comparison and its sign.}
Write the matrix of the earlier Betti-to-de-Rham comparison as
$A=\left(\begin{smallmatrix}a_0&b_0\\c_0&d_0\end{smallmatrix}\right)$,
with $\Delta=a_0d_0-b_0c_0$. The exact coordinate changes are
\[
 P=A^{-1}=\Delta^{-1}
 \begin{pmatrix}d_0&-b_0\\-c_0&a_0\end{pmatrix},\qquad
 A=P^{-1}=(xq-yp)^{-1}
 \begin{pmatrix}q&-p\\-y&x\end{pmatrix}.
\]
They identify the charts $xy\ne0$ and $c_0d_0\ne0$.
Let $s_A$ denote the upper-right parameter of the normalized
splitter in the rank-two calculation above. Substitution gives
\[
 h(P)=-\frac{xq+yp}{2xy}
      =\frac{a_0d_0+b_0c_0}{2c_0d_0}=-s_A.
\]
The opposite de Rham line is generated by
\[
 A\operatorname{diag}(1,-1)A^{-1}\binom10
   =\Delta^{-1}\binom{a_0d_0+b_0c_0}{2c_0d_0}.
\]
Its coefficient is $h(P)$; the splitter
$\left(\begin{smallmatrix}1&s_A\\0&1\end{smallmatrix}\right)$
kills that coefficient. Inversion of the comparison matrix and
the involution $h\mapsto-h$ prove the entire dictionary.

For an actual comparison point $t_0$ and algebraic $a$, membership
in $V_a$ says exactly that
$\operatorname{ev}_{t_0}(xq+yp+2axy)=0$.
Its arithmetic closure is still defined by the actual evaluation
kernel in the coordinate algebra of the comparison component.
The group calculation above uses the explicit subset
$V_ag_0^{-1}$ and its contained tori; it supplies no equality
between that subset and the arithmetic closure. The evaluation
kernel remains the one specified earlier in this chapter.

\end{proof}

\section{Universal extensions and second-kind quotients}
\label{sec:c7-universal-quotients}

\subsection{The curve and its algebraic Lie coordinates}

Keep the full-period normalization of
Proposition~\ref{c3elliptic-v1:prop:h-formula}:
\[
 E:y^2=4x^3-g_2x-g_3,\qquad
 \omega=dx/y,\qquad \xi=x\,dx/y,
 \qquad g_2^3-27g_3^2\ne0,
\]
where $g_2,g_3$ belong to the algebraic field $k\subset\C$.
Write
\[
 \Lambda=\Z\omega_1+\Z\omega_2,\qquad
 A=\operatorname{Im}(\overline\omega_1\omega_2)>0,
 \qquad c=\pi/A>0.
\]
The quasi-period convention is
$\eta_\lambda=\zeta(u+\lambda)-\zeta(u)$, so that
$\int_\lambda\xi=-\eta_\lambda$. The established scalar formula gives
\begin{equation}\label{eq:c7-universal-periods}
 \eta_\lambda=h\lambda+c\overline\lambda\quad(\lambda\in\Lambda),
 \qquad \eta_1\omega_2-\eta_2\omega_1=2\pi i.
\end{equation}

The algebraic universal vector extension and its analytic presentation are
\begin{equation}\label{eq:c7-universal-extension}
 0\longrightarrow\mathbf G_a\longrightarrow E^\dagger
 \xrightarrow{p}E\longrightarrow0,
 \qquad
 E^\dagger(\C)=\C^2/\Lambda^\dagger,
\end{equation}
where
\[
 \Lambda^\dagger=
 \{(\lambda,\eta_\lambda):\lambda\in\Lambda\},
 \qquad p([(u,s)])=[u],\qquad j_{\rm v}(s)=[(0,s)].
\]
These are the universal extension and coordinate chart of
\citet[\S4.1, equation~(4.1), and Proposition~4.2,
pp.~7--8]{C7PeriodFonsecaMatthes2020}.
Their second-kind period is $\int_\lambda\xi=-\eta_\lambda$;
the minus sign in their displayed extension lattice therefore gives
exactly $\Lambda^\dagger$ above. On the chart over $E\setminus\{O\}$,
\begin{equation}\label{eq:c7-universal-coframe}
 \begin{gathered}
 (u,s)\longmapsto(\wp(u),\wp'(u),t=\zeta(u)-s),\\
 du=dx/y,\qquad ds=-dt-x\,dx/y.
 \end{gathered}
\end{equation}
The inverse sends $(x,y,t)$ to $[(u,\zeta(u)-t)]$, where
$[u]=[\int_O^{(x,y)}\omega]\in\C/\Lambda$.
Replacing $u$ by $u+\lambda$ changes the pair by
$(\lambda,\eta_\lambda)$, so this inverse is well defined.
The two forms in~\eqref{eq:c7-universal-coframe} constitute an
algebraic invariant coframe. Their dual coordinates on the Lie algebra
are precisely $u,s$. In particular the linear equations used below
have their displayed coefficient fields in an algebraic coframe.

The vertical parametrization $j_{\rm v}$ is algebraic. One may choose
its additive coordinate so that the restriction of $ds$ is its
coordinate differential; this is a change by a nonzero algebraic
scalar. The resulting analytic homomorphism has derivative $(0,1)$
and is exactly $s\mapsto[(0,s)]$. On the punctured chart its
translation by $s_0$ is $t\mapsto t-s_0$, with inverse
$t\mapsto t+s_0$. Thus the vertical map is identified as a morphism,
with its differential scale fixed.

\subsection{All algebraic subgroups in a graph hyperplane}

\begin{proposition}[Graph hyperplanes in the universal extension]
\label{prop:c7-graph-subgroups}
Let $B$ be any complex abelian variety, $a\in\C$, and
$\ell:\Lie B\to\C$ any complex-linear functional. The connected
algebraic subgroups $H\subset E^\dagger\times B$ satisfying
\[
 \Lie H\subset
 W(a,\ell):=\{(u,s,v):s-au-\ell(v)=0\}
\]
are exactly
\[
 H=0\times B',\qquad
 B'\subset B\text{ an abelian subvariety},\qquad
 \ell|_{\Lie B'}=0.
\]
The zero subgroup is included. In particular, for every complex
elliptic curve $F$ and $a,b\in\C$ with $b\ne0$, no
positive-dimensional connected algebraic subgroup of $E^\dagger\times F$
has Lie algebra contained in
\[
 W(a,b)=\{(u,s,v):s-au-bv=0\}.
\]
For simple positive-dimensional $B$ and nonzero $\ell$, the zero
subgroup is the only subgroup in the classification.
\end{proposition}
\sourcecredit{The algebraic universal extension and coframe are supplied by \citet[\S4.1 and Proposition~4.2, pp.~7--8]{C7PeriodFonsecaMatthes2020}. The structure and extension-class inputs are the forms of Chevalley's theorem and vector-extension theory recorded by \citet[Theorem~4.3, Proposition~4.8, and \S4.4]{C7PeriodHuberWustholz2022}.}

\begin{proof}[Proof by the extension class and proper quotients]
\label{proof:prop:c7-graph-subgroups}
First fix a finite isogeny $f:E'\to E$ of complex elliptic curves,
of degree $n$. The universal extension has a nonzero class
\[
 e\in\operatorname{Ext}^1(E,\mathbf G_a)
       =H^1(E,\mathcal O_E).
\]
Indeed its defining map is the identity on the dual of the
one-dimensional extension space. The identification with $H^1$
and its functoriality are those in
\citet[Proposition~4.8 and Definition~4.19]{C7PeriodHuberWustholz2022}.
The isogeny is finite \'{e}tale. On sheaves the composite
\[
 \mathcal O_E\longrightarrow f_*\mathcal O_{E'}
       \xrightarrow{\operatorname{Tr}_f}\mathcal O_E
\]
is multiplication by $n$: locally it is the trace of multiplication
by a scalar on a rank-$n$ locally free algebra. Since $f$ is finite,
coherent cohomology on $E'$ agrees with that of $f_*\mathcal O_{E'}$
on $E$. Hence
\[
 H^1(E,\mathcal O_E)\xrightarrow{f^*}H^1(E',\mathcal O_{E'})
 \xrightarrow{\operatorname{Tr}_f}H^1(E,\mathcal O_E)
\]
has composite $n\,\mathrm{id}$. Characteristic zero makes $f^*$
injective, so the extension class $f^*e$ is nonzero.
The actual pullback extension is
\[
 E'\times_EE^\dagger\longrightarrow E',
 \qquad (P',Q)\longmapsto P'.
\]
The operations
\[
 r:E'\to E^\dagger,\quad pr=f
 \quad\longmapsto\quad
 \bigl(P'\longmapsto(P',r(P'))\bigr)
\]
and projection to the second factor are inverse between lifts of $f$
and group sections of this extension. A section would split its
nonzero class. Thus no finite isogeny to $E$ has an algebraic lift
to $E^\dagger$.

Now let $H$ have the tangent containment in the proposition.
It is commutative. Its connected affine part $L$, from Chevalley's
theorem, is a product of additive and multiplicative groups in
characteristic zero. Each one-parameter factor maps constantly to the
abelian variety $E\times B$. To see this, extend a morphism from
$\mathbf A^1$ or $\mathbf G_m$ to the proper target across its missing
points on $\mathbf P^1$. Every invariant one-form pulls back to zero,
since $H^0(\mathbf P^1,\Omega^1)=0$. These forms span the cotangent
space at every point of the abelian target, so the map has zero
differential and is constant in characteristic zero.
Consequently $L$ maps trivially under
\[
 \rho=(p,\mathrm{id}_B):E^\dagger\times B\longrightarrow E\times B.
\]
It lies in the actual vertical kernel $\mathbf G_a\times0$.
A positive-dimensional connected subgroup of that kernel is the
entire kernel, whose vector $(0,1,0)$ violates the graph equation.
Thus $L=0$, and $H$ is an abelian variety.

Every algebraic homomorphism $q:H\to E^\dagger$ is zero.
If $pq=0$, it factors through $\mathbf G_a$; every regular function
on the proper connected variety $H$ is constant, so the group map
is zero. If $pq\ne0$, its image is the elliptic curve $E$.
Put $C=(\ker(pq))^0$, an abelian subvariety of $H$.
The map $q|_C$ lands in $\mathbf G_a$ and is zero by properness.
It therefore descends through the algebraic quotient
$\pi_C:H\to H/C$ to the homomorphism
\[
 \bar q:H/C\longrightarrow E^\dagger,
 \qquad \bar q(\pi_C(x))=q(x).
\]
This is the regular descended map from the quotient's universal
property; it is constant on every $C$-coset because $q(C)=0$.
The induced $\bar f:H/C\to E$ has finite kernel
$\ker(pq)/C$, so $H/C$ is an elliptic curve and $\bar f$ is a
finite isogeny. The equation $p\bar q=\bar f$ contradicts the
nonsplitting just proved. Hence $q=0$ in all cases.

Apply this conclusion to the first projection of $H$.
The second projection identifies $H$ with an abelian subvariety
$B'\subset B$, with inverse $b\mapsto(0,b)$; thus
$H=0\times B'$. Its tangent equation is precisely
$\ell|_{\Lie B'}=0$. Conversely this equation puts the Lie algebra
of every displayed $0\times B'$ in $W(a,\ell)$.
This proves both directions, including $\ell=0$ and $B'=0$.
For simple positive-dimensional $B$, its only positive-dimensional
abelian subvariety is $B$ itself, excluded when $\ell\ne0$.
For an elliptic target and $\ell(v)=bv$ with $b\ne0$, the same
argument leaves only the zero subgroup. No arithmetic or isogeny
restriction on the complex target has been used.
\end{proof}

\begin{proof}[Second proof by the compact tangent plane]
\label{proof:prop:c7-graph-subgroups-compact}
Define the real-linear map
\[
 w:\C\longrightarrow\C^2,
 \qquad u\longmapsto(u,hu+c\overline u),
 \qquad W_{\mathbf R}=w(\C).
\]
Its inverse on its image is the first projection.
Equation~\eqref{eq:c7-universal-periods} gives
$w(\Lambda)=\Lambda^\dagger$; therefore
\begin{equation}\label{eq:c7-compact-section}
 \kappa:\C/\Lambda\longrightarrow E^\dagger(\C),
 \qquad [u]\longmapsto[(u,hu+c\overline u)]
\end{equation}
is a real analytic group section of $p$ with compact image
$K=W_{\mathbf R}/\Lambda^\dagger$. The restriction of $p$ to $K$
is its inverse. Every compact subgroup maps trivially under
\[
 \C^2/\Lambda^\dagger\longrightarrow\C^2/W_{\mathbf R},
\]
because a real vector group has no nonzero compact subgroup:
the integer multiples of a nonzero vector are unbounded.
Thus $K$ is the entire maximal compact subgroup. Every compact-image
real Lie-group section of $p$ lies in $K$, and the displayed inverse
proves uniqueness.

This plane has the exact property
\begin{equation}\label{eq:c7-compact-totally-real}
 W_{\mathbf R}\cap iW_{\mathbf R}=\{0\}.
\end{equation}
Indeed $s=hu+c\overline u$ and
$is=ihu-ic\overline u$ give $2ic\overline u=0$.
Since $c>0$, both $u$ and $s$ vanish. Every algebraic homomorphism
from an abelian variety to $E^\dagger$ has compact image in $K$.
Its complex-linear differential has image in $W_{\mathbf R}$;
\eqref{eq:c7-compact-totally-real} forces that image to be zero.
Translation makes its differential zero everywhere, so the
homomorphism is zero on its connected domain.

For a subgroup $H$ as in the proposition, consider
$\rho|_H:H\to E\times B$. Its kernel intersects the vertical
additive group with zero Lie algebra: in the graph equation,
$u=v=0$ forces $s=0$. In characteristic zero this intersection is
a finite subgroup of $\mathbf G_a$, hence zero. Its image $C_H$
is a closed connected algebraic subgroup of $E\times B$.
One can see closedness directly: the image is constructible and
contains a nonempty open subset of its irreducible closure.
Intersecting that subset with each translate shows that every
point of the closure is a product of two image points.
The induced $H\to C_H$ has zero scheme-theoretic kernel and
zero-dimensional fibers. Its differential is an isomorphism, and
translation makes it \'{e}tale everywhere. A surjective \'{e}tale
monomorphism is an isomorphism. Its inverse is the unique lift of
each point of $C_H$, regular by this \'{e}tale description.
Thus $H$ is an abelian variety. The compact calculation makes its
first projection to $E^\dagger$ zero. The second projection and
$b\mapsto(0,b)$ give the inverse maps identifying it with
$0\times B'$, and its Lie equation is exactly the one in the
proposition. The converse is direct substitution, including all
zero and constant cases.
\end{proof}

\begin{proposition}[The compact section and algebraic points]
\label{prop:c7-unitary-lift}
In coordinates~\eqref{eq:c7-universal-periods}--\eqref{eq:c7-universal-coframe},
the unique real Lie-group section of $p$ with compact image is
\[
 \kappa([u])=[(u,hu+c\overline u)].
\]
Its image is the maximal compact subgroup of $E^\dagger(\C)$.
For every algebraic point $P=[u]\in E(\Qb)\setminus\{O\}$,
\begin{equation}\label{eq:c7-unitary-algebraicity}
 t(\kappa(P))=Z(u):=\zeta(u)-hu-c\overline u\in\Qb
 \quad\Longleftrightarrow\quad P\text{ is torsion}.
\end{equation}
The complex-linear part of $d\kappa$ has image
$L_h=\{(u,s):s=hu\}$. Under the de Rham identification specified
below, its annihilator $\C(ds-h\,du)$ maps to
$\C(\xi+h\omega)$, with the displayed generator mapping to
$-(\xi+h\omega)$.
\end{proposition}
\sourcecredit{The arithmetic implication is the theorem of \citet[Theorem~3.1.2, printed p.~386]{C7PeriodBostKunnemann2009}; the algebraic chart and coframe are those of \citet[\S4.1 and Proposition~4.2, pp.~7--8]{C7PeriodFonsecaMatthes2020}.}

\begin{proof}
\label{proof:prop:c7-unitary-lift}
Write $w(u)=(u,hu+c\overline u)$ and
$W_{\mathbf R}=w(\C)$. The equality
$w(\Lambda)=\Lambda^\dagger$ identifies
$K=W_{\mathbf R}/\Lambda^\dagger$ with $E(\C)$ by the
inverse maps $p|_K$ and $\kappa$. Thus $K$ is compact.
The map $E^\dagger(\C)\to\C^2/W_{\mathbf R}$ kills every
compact subgroup, since the integer multiples of a nonzero vector
in a real vector group are unbounded. It follows that every
compact subgroup lies in $K$, and every compact-image section
equals $(p|_K)^{-1}=\kappa$.

The function $Z$ is independent of the representative of $P$:
for $\lambda\in\Lambda$,
\[
 Z(u+\lambda)-Z(u)
   =\eta_\lambda-h\lambda-c\overline\lambda=0.
\]
For $P\ne O$, the algebraic chart~\eqref{eq:c7-universal-coframe}
gives the exact equivalence
\[
 \kappa(P)\in E^\dagger(\Qb)
 \quad\Longleftrightarrow\quad
 (x(P),y(P),Z(u))\in\Qb^3
 \quad\Longleftrightarrow\quad Z(u)\in\Qb.
\]
Here both directions use the displayed algebraic chart and its
inverse, and $x(P),y(P)$ are algebraic by hypothesis.
An algebraic $E^\dagger$ and an algebraic point on it are defined
over a common number field $K_0\subset\C$: finitely many
algebraic coefficients suffice. In this model, the given inclusion
$K_0\hookrightarrow\C$ is an embedding at which $\kappa(P)$
lies in the maximal compact subgroup. Theorem~3.1.2 of
\citet[p.~386]{C7PeriodBostKunnemann2009} therefore makes
$\kappa(P)$ torsion. Applying $p$ makes $P$ torsion.
The cited theorem applies to a single embedding; it imposes no
real-embedding or complex-multiplication hypothesis.

Conversely, let $[n]P=0$. Choose an algebraic lift
$Q_0\in E^\dagger(\Qb)$ of $P$; the fiber is a nonempty
affine line over the algebraically closed field $\Qb$.
Write $[n]Q_0=j_{\rm v}(a)$. Then
\[
 Q=Q_0-j_{\rm v}(a/n)
\]
is an algebraic $n$-torsion lift of $P$. It is unique because
$[n]$ on the additive kernel is multiplication by $n$.
The finite cyclic subgroup generated by $Q$ is compact, so
$Q\in K$; the inverse $\kappa=(p|_K)^{-1}$ gives
$Q=\kappa(P)$. Its chart coordinate $Z(u)$ is algebraic.
This also gives the mutually inverse maps
$p:E^\dagger[n]\to E[n]$ and the adjusted-lift construction,
independently of the chosen $Q_0$.

It remains to identify the tangent and its de Rham class with their
signs. For the real-linear tangent map $dw$, the complex-linear part is
\[
 (dw)^{1,0}(u)=\frac{dw(u)-i\,dw(iu)}2=(u,hu).
\]
Its image is exactly $L_h$, whose annihilator is
$\C(ds-h\,du)$. Define the comparison, and its inverse, by
\begin{equation}\label{eq:c7-unitary-derham-map}
 \begin{split}
 \Theta:H^0(E^\dagger,\Omega^1)\otimes_k\C
     &\longrightarrow H^1_{\rm dR}(E/k)\otimes_k\C,\\
 \Theta(A_0\,du+B_0\,ds)&=A_0\omega-B_0\xi,\\
 \Theta^{-1}(A_0\omega+B_0\xi)&=A_0\,du-B_0\,ds.
 \end{split}
\end{equation}
These are inverse linear maps on the bases supplied by
\citet[Proposition~4.2]{C7PeriodFonsecaMatthes2020}.
They give the de Rham comparison induced by $p$: on the cycle
$(\lambda,\eta_\lambda)$ projecting to $\lambda$, the periods
of $du,ds$ are $\lambda,\eta_\lambda$, while the periods of
$\omega,-\xi$ are the same pair. Projection induces an
isomorphism on these integral cycle groups, both identified with
$\Lambda$; analytically its affine-line fibers retract onto the
section $\kappa$. The period matrix is invertible by the Legendre
relation in~\eqref{eq:c7-universal-periods}, so these equalities
determine the comparison. In particular
\[
 \Theta(ds-h\,du)=-\xi-h\omega.
\]
This uses the global coframe and its period comparison; it does
not treat the chart coordinate $t$ as a global function.
The exclusion of $O$ in~\eqref{eq:c7-unitary-algebraicity} is
exactly the domain of the displayed chart. The compact section
and tangent assertions include $O$.
\end{proof}

\paragraph{The finite-isogeny obstruction on universal covers.}
The same nonsplitting has a direct period proof, which also excludes
a holomorphic group section. Let $f:E'\to E$ lift to
$z\mapsto\alpha z$ with
$\alpha\Lambda'\subset\Lambda$ of index $n$.
A section of $f^*E^\dagger$ would give a holomorphic homomorphism
$r:E'\to E^\dagger$ above $f$. Lift it, taking the origin to the
origin, from the simply connected cover $\C$ to $\C^2$.
Its failure to preserve addition is continuous with values in
$\Lambda^\dagger$, hence is identically zero. Its holomorphic
additive lift is consequently
\[
 z\longmapsto(\alpha z,\beta z)
\]
for some $\beta\in\C$. Descent requires
$\eta_{\alpha\lambda'}=\beta\lambda'$ for all
$\lambda'\in\Lambda'$. Thus
$\eta_\mu=(\beta/\alpha)\mu$ on the finite-index sublattice
$\alpha\Lambda'$. As $n\Lambda\subset\alpha\Lambda'$,
\[
 n\eta_\lambda=\eta_{n\lambda}
       =(\beta/\alpha)n\lambda,
 \qquad \eta_\lambda=(\beta/\alpha)\lambda
 \quad(\lambda\in\Lambda).
\]
This would make the left side of the Legendre relation zero.
It contradicts~\eqref{eq:c7-universal-periods} for every degree,
including degree one. The fiber product and the lift--section
bijection used in the first proof are unchanged.

\subsection{The analytic subgroup input, including period logarithms}

We use the analytic subgroup theorem in the following precise
form. Let $G/\Qb$ be a connected commutative algebraic group and
$z\in(\Lie G)_\C$ satisfy $\exp_G(z)\in G(\Qb)$.
For the annihilator in the algebraic dual,
\[
 \operatorname{Ann}(z)=
 \{\lambda\in(\Lie G)^\vee:\lambda_\C(z)=0\},
\]
there is a connected algebraic subgroup $H\subset G$ such that
\begin{equation}\label{eq:c7-analytic-subgroup}
 z\in(\Lie H)_\C,\qquad
 \Lie H=\operatorname{Ann}(z)^\perp.
\end{equation}
This is \citet[Theorem~6.2, printed pp.~43--44]{C7PeriodHuberWustholz2022}.
For nonzero $z$ in a $\Qb$-defined linear subspace $W$, it yields
$\dim H>0$ and $(\Lie H)_\C\subset W_\C$.
The identity exponential is included. For a nonzero period,
replace $z$ by $z/m$ for a sufficiently large positive integer.
Discreteness of the exponential kernel makes its exponential
nonzero; it is an algebraic torsion point, and rational scaling
preserves the annihilator. This is also the reduction to the
nonzero-point form of the theorem in
\citet[Hauptsatz, printed p.~3]{C7PeriodWustholz1984} and
\citet[Theorem~6.1]{C7PeriodHuberWustholz2022}.

For the applications below, division by two already suffices.
The full-lattice generator $\omega_1$ is primitive, so
$[\omega_1/2]\ne0$ in $E$: an equality
$\omega_1/2=m\omega_1+n\omega_2$ would contradict real linear
independence and $m,n\in\Z$. Torsion in the universal extension
is algebraic. More explicitly, its multiplication-by-$m$ map has
invertible differential in characteristic zero, so its zero fiber
is a finite group scheme. Projection identifies
$E^\dagger[m]$ with $E[m]$: a lift $Q$ of $P\in E[m]$ can be
uniquely adjusted by the additive-kernel element
$-m^{-1}[m]Q$ to become $m$-torsion. The kernel of this projection
is $\mathbf G_a[m]=0$. These are algebraic group schemes over
$\Qb$, and all their geometric points are algebraic.
The same conclusion holds after a product with any algebraic
elliptic curve. Thus both the identity-period and the nonzero
half-period forms of the theorem apply with their exact hypotheses.

\subsection{The quotient onto the conjugate curve}

\begin{proposition}[The conjugate analytic quotient]
\label{prop:c7-conjugate-quotient}
For every algebraic elliptic curve in the preceding normalization,
the map
\[
 \Phi_h:E^\dagger(\C)\longrightarrow\overline E(\C)
                  =\C/\overline\Lambda,
 \qquad [(u,s)]\longmapsto[(s-hu)/c]
\]
is a surjective analytic group homomorphism. Its kernel is the
injective image of
\[
 \iota_h:\C\longrightarrow E^\dagger(\C),\qquad
 u\longmapsto[(u,hu)].
\]
For the compact real section in~\eqref{eq:c7-compact-section},
\[
 \Phi_h(\kappa([u]))=[\overline u],\qquad
 \Phi_h^*(dv)=c^{-1}(ds-h\,du).
\]
The map $\Phi_h$ is never algebraic, and
$(h,c)\notin\Qb^2$.
\end{proposition}
\sourcecredit{The algebraic coframe is that of \citet[\S4.1 and Proposition~4.2]{C7PeriodFonsecaMatthes2020}. The named transcendence input is W\"ustholz's analytic subgroup theorem, used in the exact period-logarithm form of \citet[Theorem~6.2, printed pp.~43--44]{C7PeriodHuberWustholz2022}.}

\begin{proof}\label{proof:prop:c7-conjugate-quotient}
The conjugate algebraic model is
\[
 \overline E:y^2=4x^3-\overline{g_2}x-\overline{g_3},
 \qquad dv=dx/y.
\]
Its uniformization is the one for the lattice $\overline\Lambda$;
the series give
$\wp_{\overline\Lambda}(\overline u)=\overline{\wp_\Lambda(u)}$
and the corresponding derivative identity. Its inverse is the
Abel integral modulo $\overline\Lambda$, so the displayed
differential scale is the algebraic model's actual scale.

The complex-linear map $(u,s)\mapsto(s-hu)/c$ sends
$(\lambda,\eta_\lambda)$ to $\overline\lambda$ by
\eqref{eq:c7-universal-periods}. It therefore descends to
$\Phi_h$. Every representative $z\in\C$ of a target class has
preimage $[(0,cz)]$, proving surjectivity.
If a source point is in the kernel, choose its representative
$(u,s)$ and the unique $\lambda\in\Lambda$ satisfying
$(s-hu)/c=\overline\lambda$. Subtraction of the period vector gives
\begin{equation}\label{eq:c7-conjugate-kernel}
 (u,s)-(\lambda,\eta_\lambda)
        =(u-\lambda,h(u-\lambda)).
\end{equation}
Thus every kernel point belongs to $\iota_h(\C)$.
Conversely each such point maps to zero. If
$(u,hu)=(\lambda,\eta_\lambda)$ is a period vector, then
$c\overline\lambda=0$ and $u=\lambda=0$, so $\iota_h$ is
injective. Its inverse on the kernel is the $u-\lambda$ in
\eqref{eq:c7-conjugate-kernel}. On a local lift to $\C^2$ the
value in the discrete lattice $\overline\Lambda$ is locally
constant, making this inverse holomorphic. Changing the lift by
a period changes $u$ and $\lambda$ by the same amount.
Consequently the inverse is independent of every choice.

For completeness the actual quotient isomorphism and its inverse are
\begin{align*}
 E^\dagger(\C)/\iota_h(\C)&\longrightarrow\C/\overline\Lambda,
   & [Q]&\longmapsto\Phi_h(Q),\\
 \C/\overline\Lambda&\longrightarrow E^\dagger(\C)/\iota_h(\C),
   & [z]&\longmapsto\bigl[[(0,cz)]\bigr].
\end{align*}
The second map is independent of the representative because
\[
 [(0,c\overline\lambda)]=[(-\lambda,-h\lambda)]
                         =\iota_h(-\lambda).
\]
For the other composition, $(u,s)-(0,s-hu)=(u,hu)$.
These identities prove both inverse compositions and the
analyticity on local quotient charts. They use the actual closed
kernel of $\Phi_h$.

Substitution into~\eqref{eq:c7-compact-section} gives
$\Phi_h(\kappa([u]))=[\overline u]$.
Differentiating the linear map on covers gives
$\Phi_h^*(dv)=c^{-1}(ds-h\,du)$; these invariant forms descend
to precisely the groups displayed in the proposition.

On the algebraic vertical additive subgroup, the restriction is
$s\mapsto[s/c]$ and has nonzero derivative $1/c$.
An algebraic map from $\mathbf A^1$ to an elliptic curve extends
to $\mathbf P^1$ by properness. A nonconstant such map would be
a finite morphism of smooth projective curves, and
Riemann--Hurwitz would give $-2=0+R$ with $R\ge0$.
Thus every such map is constant. The displayed restriction
proves nonalgebraicity of $\Phi_h$ for every original curve,
including all CM and $h=0$ cases.

Finally suppose $h,c\in\Qb$. The group
$G=E^\dagger\times\overline E$ is connected, commutative, and
defined over $\Qb$. In its algebraic coframe $(du,ds,dv)$,
\[
 W(h,c)=\{s-hu-cv=0\}
\]
is a $\Qb$-defined Lie subspace. The vector
\[
 z=(\omega_1,\eta_1,\overline\omega_1)
\]
is nonzero, belongs to that subspace, and has exponential equal
to the identity of $G$. Formula~\eqref{eq:c7-analytic-subgroup}
therefore yields a positive-dimensional connected algebraic
subgroup with Lie algebra in $W(h,c)$. This contradicts
Proposition~\ref{prop:c7-graph-subgroups}, because $c>0$.
Alternatively apply the nonzero-point form to $z/2$.
Its exponential is algebraic two-torsion and its projection to
$E$ is $[\omega_1/2]\ne0$. All coefficients of the hyperplane
remain algebraic, and the same forbidden subgroup follows.
Both routes prove $(h,c)\notin\Qb^2$.
\end{proof}

\paragraph{The differential and its alternative target scale.}
In the fixed algebraic coframes the actual differential has
coefficients $(A_0,B_0)=(-h/c,1/c)$, with inverse parameter maps
$c=1/B_0$ and $h=-A_0/B_0$. Its projective class is $[-h:1]$,
whose affine inverse recovers $h$. Thus the actual and projective
differential data are compared by explicit maps, including the
scale discarded by projectivization.

Put $F_h^{\rm raw}=\C/(c\overline\Lambda)$.
The map $\widetilde\Phi_h([(u,s)])=[s-hu]$ has this target,
and the maps
\[
 F_h^{\rm raw}\longrightarrow\overline E,\quad[z]\longmapsto[z/c],
 \qquad [v]\longmapsto[cv]
\]
are inverse analytic group isomorphisms. Their composition with
$\widetilde\Phi_h$ is $\Phi_h$. The raw invariants and the
corresponding coordinate maps are
\[
 G_2=c^{-4}\overline{g_2},\qquad
 G_3=c^{-6}\overline{g_3},\qquad
 (X,Y)\longmapsto(c^2X,c^3Y),
\]
with inverse powers. Pullback of $dx/y$ under this map is
$c^{-1}dX/Y$, recovering the differential factor exactly.
For algebraic $h$, the proposition makes $c$ transcendental.
Each nonzero raw invariant here is then transcendental:
algebraicity of either nonzero $c^{-4}\overline{g_2}$ or
$c^{-6}\overline{g_3}$ would make $c^4$ or $c^6$ algebraic,
and hence would make $c$ algebraic. A vanishing invariant remains zero; smoothness prevents
both from vanishing.

\subsection{Raw second-kind lattice invariants}

For $a\in\C$ set
\[
 \mu_i=\eta_i-a\omega_i,\qquad
 \Lambda_a=\Z\mu_1+\Z\mu_2.
\]
A full lattice means a discrete subgroup of $\C$ of real rank two.
The exact real-linear map relating these generators to the original
ones, together with its inverse on the full-lattice domain, is
\[
 T_a(u)=(h-a)u+c\overline u,\qquad
 T_a^{-1}(v)=
 \frac{\overline{(h-a)}v-c\overline v}{|h-a|^2-c^2}.
\]
Its real determinant is $|h-a|^2-c^2$ and
$T_a(\omega_i)=\mu_i$.
When this determinant is nonzero it carries a full lattice to a
full lattice. When it vanishes, its real rank is one, since $c>0$;
its image lies in a real line and cannot contain a full lattice.
This proves the exact full-lattice domain used below. In that domain
$\mu_1,\mu_2$ are real-linearly independent. Reversing their order
changes orientation and leaves the lattice and its invariants unchanged.

For a full lattice $L$, the raw invariant normalization is
\[
 g_2(L)=60\sum_{\lambda\in L\setminus\{0\}}\lambda^{-4},
 \qquad
 g_3(L)=140\sum_{\lambda\in L\setminus\{0\}}\lambda^{-6}.
\]
The associated Weierstrass equation is $y^2=4x^3-g_2(L)x-g_3(L)$,
with differential $dx/y$ pulling back to $dv$ on $\C/L$.

\begin{proposition}[Raw second-kind invariants and every algebraic scale]
\label{prop:c7-raw-second-kind}
For every $a\in\Qb$ for which $\Lambda_a$ is a full lattice,
$g_2(\Lambda_a)$ and $g_3(\Lambda_a)$ cannot both be algebraic.
Every $d\in\C^\times$ for which $d^{-1}\Lambda_a$ has both
invariants algebraic is transcendental. Both conclusions include
the cases where one invariant vanishes.
\end{proposition}
\sourcecredit{The named transcendence input is \citet[Theorem~6.2, printed pp.~43--44]{C7PeriodHuberWustholz2022}, with the algebraic coframe of \citet[Proposition~4.2]{C7PeriodFonsecaMatthes2020}.}

\begin{proof}\label{proof:prop:c7-raw-second-kind}
Fix the stated algebraic $a$ and full lattice. Suppose its raw
invariants $G_2=g_2(\Lambda_a)$ and $G_3=g_3(\Lambda_a)$ were
both algebraic. A full lattice has nonzero Weierstrass discriminant,
so
\[
 F:y^2=4x^3-G_2x-G_3
\]
is a smooth elliptic curve over $\Qb$. Its analytic uniformization
and inverse are exactly
\begin{align*}
 U_a:\C/\Lambda_a&\longrightarrow F(\C),&
 [v]&\longmapsto(\wp_{\Lambda_a}(v),\wp'_{\Lambda_a}(v)),\\
 U_a^{-1}:F(\C)&\longrightarrow\C/\Lambda_a,&
 P&\longmapsto\left[\int_O^P dx/y\right],
\end{align*}
with the origin sent to the origin. They satisfy
$U_a^*(dx/y)=dv$. Thus $v$ is a Lie coordinate in the actual
algebraic differential scale; no rescaling of $\Lambda_a$ has
entered this construction.

The connected commutative algebraic group $E^\dagger\times F$
has the nonzero period vector
\[
 z_a=(\omega_1,\eta_1,\mu_1),\qquad
 \mu_1=\eta_1-a\omega_1.
\]
In the algebraic coframe $(du,ds,dv)$ it belongs to
$W(a,1)=\{s-au-v=0\}$, a $\Qb$-defined hyperplane.
Its exponential is the identity. The exact analytic subgroup
 theorem~\eqref{eq:c7-analytic-subgroup} gives a
positive-dimensional connected algebraic subgroup with Lie algebra
in that hyperplane, contrary to
Proposition~\ref{prop:c7-graph-subgroups}.
The nonzero-point route gives the same contradiction from $z_a/2$:
its exponential is algebraic two-torsion and its projection to $E$
is $[\omega_1/2]\ne0$. Hence the two original raw invariants
cannot both be algebraic.

For every $d\in\C^\times$, the exact quotient maps
\[
 \C/\Lambda_a\longrightarrow\C/(d^{-1}\Lambda_a),
 \qquad [v]\longmapsto[v/d],\qquad [w]\longmapsto[dw]
\]
are inverse. Homogeneity of the absolutely convergent invariant
sums gives
\begin{equation}\label{eq:c7-raw-invariant-scaling}
 g_2(d^{-1}\Lambda_a)=d^4g_2(\Lambda_a),\qquad
 g_3(d^{-1}\Lambda_a)=d^6g_3(\Lambda_a).
\end{equation}
In Weierstrass coordinates the map is
$(x,y)\mapsto(d^2x,d^3y)$, with inverse
$(X,Y)\mapsto(d^{-2}X,d^{-3}Y)$.
Its pullback of the target differential is $d^{-1}dx/y$.
An algebraic nonzero $d$ and two algebraic invariants on the left
of~\eqref{eq:c7-raw-invariant-scaling} would give two algebraic
invariants on the right, by division by $d^4$ and $d^6$.
This contradicts the first conclusion. Thus every scale producing
an algebraic pair is transcendental. This argument assumes no
existence of such a scale and divides by no invariant, so it
includes each zero-invariant case. Smoothness excludes their
simultaneous vanishing.
\end{proof}

\subsection{Algebraic tangent lines and restricted powers}
\label{subsec:c7-algebraic-splitting-lines}

Keep the algebraic short model, full oriented period lattice,
quasi-periods, scalar $h$, and $c=\pi/A>0$ of
\eqref{eq:c7-universal-periods}--\eqref{eq:c7-universal-coframe}.
In particular the periods of $\xi=x\,dx/y$ are $-\eta_i$.
The projection $p:E^\dagger\to E$, the vertical map $j_{\rm v}$,
and the algebraic chart $t=\zeta(u)-s$ retain exactly those
coordinates and inverse maps.

\begin{proposition}[Algebraic tangent slopes and algebraic logarithms]
\label{prop:c7-algebraic-splitting-lines}
For every $a\in\overline{\mathbb Q}$, the line
$L_a=\{(u,s):s=au\}\subset\operatorname{Lie}E^\dagger$
is not the Lie algebra of an algebraic subgroup. For every number
field defining the group and the line, its good reductions fail to
be stable under the restricted $p$-power operation at infinitely
many prime ideals. Moreover
\[
 \exp_{E^\dagger}(L_a)\cap E^\dagger(\overline{\mathbb Q})=\{0\}.
\]
For every logarithm $u$ of an algebraic point
$P\in E(\overline{\mathbb Q})\setminus\{O\}$,
$\zeta(u)-au$ is transcendental.
\end{proposition}
\sourcecredit{The reduction criterion is \citet[Theorem~2.3 and its model setup, printed pp.~171--172]{C7PeriodBostLeaves2001}. The algebraic-logarithm input is the analytic subgroup theorem of \citet[Hauptsatz, printed p.~3]{C7PeriodWustholz1984}, in the precise form recorded by \citet[Theorems~6.1--6.2, pp.~43--44]{C7PeriodHuberWustholz2022}.}

\begin{proof}
\label{proof:prop:c7-algebraic-splitting-lines}
The algebraic subgroup assertion in fact holds for every complex
$a$. It is the case $B=0$ of Proposition~\ref{prop:c7-graph-subgroups}. Here is the full direct
argument in this dimension. A connected algebraic subgroup $H$
with this Lie algebra has one-dimensional image under $p$, hence
surjects onto $E$. The kernel has zero Lie algebra and lies in the
additive group. In characteristic zero it is finite and reduced;
the additive group has no nonzero finite subgroup. Thus $p|_H$
has trivial scheme-theoretic kernel. Its differential is an
isomorphism, and translations make it an \'{e}tale monomorphism.
It is a surjective \'{e}tale monomorphism, hence an isomorphism.
Its regular inverse $r:E\to H\hookrightarrow E^\dagger$ would
be a group section with differential $u\mapsto(u,au)$.
Lifting $r$ to the simply connected cover gives the same complex
linear map. Indeed the lift's failure to preserve addition is
continuous with values in the discrete period lattice and vanishes
at the origin; an additive holomorphic lift is complex linear.
Descent would require
\[
 (\lambda,a\lambda)\in\Lambda^\dagger\quad(\lambda\in\Lambda),
 \qquad \eta_i=a\omega_i\quad(i=1,2).
\]
The Legendre relation excludes these two equalities. A possibly
disconnected algebraic subgroup has the same Lie algebra as its
identity component, so it is excluded as well.

Fix any number field $K$ over which the data are defined. Choose
a smooth quasi-projective group model $\mathcal G$ over
$\mathcal O_K[1/N]$, enlarging $N$ to include the finitely many
bad-reduction primes and denominators of the model, coframe and
$a$. Use the saturated module
\[
 \mathfrak l=L_a\cap\operatorname{Lie}\mathcal G.
\]
After another finite enlargement it is a line subbundle with the
stated generic fiber. \citet[Theorem~2.3, printed p.~172]{C7PeriodBostLeaves2001} states
exactly that a $K$-Lie subalgebra is the Lie algebra of an
algebraic subgroup over $K$ if and only if these reductions are
stable under restricted $p$-th powers outside finitely many prime
ideals. The group-theorem statement has no additional analytic
assumption. The already proved failure of algebraicity forces
infinitely many failures of restricted stability. They lie among
good primes after the finite exclusions just made. The same proof
applies anew to every number field of definition, including every
finite extension, so the quantifier over definition fields is
retained. Changing an integral model affects only finitely many
places and leaves this infinite conclusion unchanged.

For a nonzero algebraic point $Q$ in the analytic exponential of
$L_a$, choose $z\in L_a$ with $\exp(z)=Q$. Then $z\ne0$.
The algebraic coframe makes $L_a$ an
$\overline{\mathbb Q}$-defined linear subspace. The already
verified analytic subgroup theorem produces a positive-dimensional
connected algebraic subgroup with Lie algebra contained in $L_a$.
Its dimension is one, so its Lie algebra equals $L_a$, contradicting
the first paragraph. This proves the intersection assertion.
Finally, the point $[(u,au)]$ is in that exponential and projects
to $P\ne O$. Its three chart coordinates are
$(x(P),y(P),\zeta(u)-au)$. Algebraicity of the last coordinate
would make it a nonzero algebraic point of the excluded intersection.
This works for every representative $u$ of $P$.
\end{proof}

\paragraph{A period consequence used below.}
For every nonzero $\lambda\in\Lambda$,
$\eta_\lambda/\lambda$ is transcendental. An algebraic value $a$
would put the nonzero period $(\lambda,\eta_\lambda)$ in $L_a$.
The identity-logarithm version of the analytic subgroup theorem,
already stated in~\eqref{eq:c7-analytic-subgroup}, again gives a positive-dimensional
algebraic subgroup with that Lie algebra. Equivalently, divide
this period by a sufficiently large integer so its exponential
is a nonzero algebraic torsion point and use the preceding proof.
For the primitive $\omega_1$, division by two suffices.

\subsection{Algebraic points on the conjugate graph}

Waldschmidt's subgroup theorem counts algebraic points and period
logarithms separately. Here the graph has exactly two independent
periods, and its algebraic tangent directions determine the remaining
rank bound. This gives a statement on the entire elliptic family.

\begin{proposition}[Rank of the algebraic points on the conjugate graph]
\label{prop:graph-rank}
For every algebraic elliptic curve in the preceding differential
coordinates, put
\[
 G=E^\dagger\times\overline E,\qquad
 S_h=\operatorname{graph}(\Phi_h)\cap G(\overline{\mathbf Q}),
 \qquad
 d_h=\dim_{\overline{\mathbf Q}}
            \operatorname{span}_{\overline{\mathbf Q}}\{1,h,c\}.
\]
Then \(d_h\in\{2,3\}\), and
\begin{equation}\label{eq:graph-rank-bound}
 \operatorname{rk}_{\mathbf Z} S_h\le 4d_h-6\le6.
\end{equation}
The rank denotes \(\dim_{\mathbf Q}(S_h\otimes_{\mathbf Z}\mathbf Q)\);
finite generation is not asserted. On the algebraic-coefficient
locus \(h\in\overline{\mathbf Q}\), one has \(d_h=2\) and the
bound is two. The two graph periods on this locus have zero
exponential image and satisfy Waldschmidt's numerical inequality
\(6\le8\).
\end{proposition}
\sourcecredit{The method is Waldschmidt's subgroup theorem with its period term: \citet[Theorem~4.1, pp.~385--386; \S5(d), equation~(5.4), pp.~394--395]{WaldschmidtSubgroup}. The universal-extension coordinates are those of \citet[\S4.1 and Proposition~4.2, pp.~7--8]{C7PeriodFonsecaMatthes2020}. The full parameter bound and the explicit quotient comparison below apply these results.}

\begin{proof}\label{proof:graph-rank}
We identify the complete period kernel, take the largest algebraic
linear subspace of the graph tangent plane, and apply Waldschmidt's
hyperplane bound. The subtraction of the two periods is necessary
both in his estimate and when returning from logarithms to points.

In the algebraic invariant coframe of
\eqref{eq:c7-universal-coframe}, set
\[
 V=\{(u,s,v)\in\mathbf C^3:s-hu-cv=0\}.
\]
The map \((u,s)\mapsto(u,s,(s-hu)/c)\) identifies
\(\mathbf C^2\) with \(V\), with inverse the first two
coordinates. Exponentiating gives exactly the graph of \(\Phi_h\).
The kernel of this exponential is
\begin{equation}\label{eq:graph-period-kernel}
 P=\{(\lambda,\eta_\lambda,\overline\lambda):
                                      \lambda\in\Lambda\}.
\end{equation}
Indeed its first two coordinates must be an actual period of
\(E^\dagger\). Equation~\eqref{eq:c7-universal-periods} then
forces its third coordinate to be \(\overline\lambda\), which
is a period of \(\overline E\). Conversely every displayed
vector exponentiates to zero. Projection to \(\lambda\) and
the displayed lift are inverse group maps. Thus \(P\) has rank
two, with basis
\[
 p_i=(\omega_i,\eta_i,\overline\omega_i),\qquad i=1,2.
\]
The determinant of their first two coordinates is
\(\omega_1\eta_2-\omega_2\eta_1=-2\pi i\), so they also
span \(V\) over \(\mathbf C\). The inverse to the resulting
isomorphism \(V/P\to\operatorname{graph}(\Phi_h)\) sends a
graph point with first coordinate \([(u,s)]\) to
\([(u,s,(s-hu)/c)]\); a change of lift changes this vector
by exactly the period in~\eqref{eq:graph-period-kernel}.

Let \(A_h=\operatorname{span}_{\overline{\mathbf Q}}\{1,h,c\}\).
The surjection
\[
 L:\overline{\mathbf Q}^{\,3}\longrightarrow A_h,
 \qquad L(u,s,v)=s-hu-cv
\]
has kernel of dimension \(3-d_h\). Put
\(W=\mathbf C\otimes_{\overline{\mathbf Q}}\ker L\),
embedded by its coordinate vectors in \(\mathbf C^3\).
This embedding is injective: the rank of a matrix with algebraic
entries is unchanged on extending scalars, as its nonzero minors
show. Every algebraic linear subspace of \(V\) has an algebraic
basis in \(\ker L\), so \(W\) is the largest such subspace and
\[
 t:=\dim_{\mathbf C}W=3-d_h.
\]
Proposition~\ref{prop:c7-conjugate-quotient} gives
\((h,c)\notin\overline{\mathbf Q}^{\,2}\); consequently
\(d_h=2\) or \(3\). For an explicit description in the
two-dimensional case, choose a basis \(1,\beta\) of \(A_h\)
and write
\[
 h=h_0+h_1\beta,\qquad c=c_0+c_1\beta,
 \qquad h_i,c_i\in\overline{\mathbf Q}.
\]
Then
\begin{equation}\label{eq:graph-algebraic-direction}
 W=\mathbf C(c_1,h_0c_1-c_0h_1,-h_1).
\end{equation}
The pair \((h_1,c_1)\) is nonzero. The inverse parameter is
\(u/c_1\) on the chart \(c_1\ne0\), and \(-v/h_1\) on
the chart \(h_1\ne0\); the equation \(h_1u+c_1v=0\)
makes them agree on their common domain.

Take a finitely generated subgroup \(\Gamma\subset S_h\).
Choose in \(V\) a logarithm of each generator, and let \(Y\)
be their group together with \(P\). Restriction of the
exponential gives an exact sequence of abelian groups
\begin{equation}\label{eq:graph-logarithm-sequence}
 0\longrightarrow P\longrightarrow Y
       \xrightarrow{\exp_G}\Gamma\longrightarrow0.
\end{equation}
The kernel equality follows from the entire-kernel computation
\eqref{eq:graph-period-kernel}, so it does not require independence
of the chosen logarithms. Write
\(r=\operatorname{rk}\Gamma\), \(m=\operatorname{rk}Y\),
and \(\kappa=\operatorname{rk}(Y\cap\ker\exp_G)\).
Equation~\eqref{eq:graph-logarithm-sequence} gives
\(\kappa=2\) and \(m=r+2\).

Proposition~\ref{prop:c7-graph-subgroups}, with elliptic target
\(\overline E\) and nonzero coefficient \(c\), excludes
every positive-dimensional connected algebraic subgroup of \(G\)
whose Lie algebra lies in \(V\). We apply the hyperplane
consequence proved in \citet[\S5(d), equation~(5.4),
pp.~394--395]{WaldschmidtSubgroup}.
Its maximal additive and multiplicative factor dimensions are
\(d_0=d_1=0\). Here is the verification of that premise.
For a homomorphism \(\chi:E^\dagger\to\mathbb G_a\), its
restriction to the vector kernel \(\iota:\mathbb G_a\to E^\dagger\)
is multiplication by a scalar \(a\). For \(a\ne0\), the maps
\[
 x\longmapsto\bigl(a^{-1}\chi(x),x-\iota(a^{-1}\chi(x))\bigr),
 \qquad (z,x_0)\longmapsto\iota(z)+x_0
\]
are inverse between \(E^\dagger\) and
\(\mathbb G_a\times\ker\chi\). The restriction
\(\ker\chi\to E\) is an isomorphism: the inverse sends a
vector-kernel coset to its unique representative annihilated by
\(\chi\), and the displayed morphism gives its algebraic descent.
This would split the nonzero extension class already used in
Proposition~\ref{prop:c7-graph-subgroups}. Thus \(a=0\), and
\(\chi\) descends to a map from the proper curve \(E\) to
\(\mathbb G_a\), which is constant. Maps from \(\overline E\)
to \(\mathbb G_a\) are constant for the same reason.
A character of \(G\) is trivial on its vector kernel, since
the units of \(\overline{\mathbf Q}[z]\) are constant; it
descends to the proper variety \(E\times\overline E\) and
is constant there. Hence
\(\operatorname{Hom}(G,\mathbb G_a)=
\operatorname{Hom}(G,\mathbb G_m)=0\), proving the maximality
required in Waldschmidt's \S5(d). His remaining factor is
\(G_2=G\), with \(d_2=d=3\).
The absence of such a subgroup gives
\[
 m\le(d_1+2d_2-\kappa)(d-1-t)=4(2-t).
\]
Substituting \(m=r+2\) and \(t=3-d_h\) proves
\(r\le4d_h-6\). A finite collection of rationally independent
elements of \(S_h\otimes\mathbf Q\), after clearing
denominators, lies in the rationalization of a finitely generated
subgroup of \(S_h\). The same bound therefore holds for the
whole group.

On the algebraic-coefficient locus, \(c\) is transcendental and
\(A_h=\overline{\mathbf Q}+\overline{\mathbf Q}c\), so
\(d_h=2\) and \(W=\mathbf C(1,h,0)\).
For \(Y=P\) alone the image \(\Gamma\) is zero.
The subgroup \(H=0\) satisfies every conclusion of Waldschmidt's
Theorem~4.1: its parameters are \(\delta=3\), \(\tau=1\),
\(\lambda=0\), and its inequality is \(6\le8\).
This proves the stated numerical compatibility of the two periods.
\end{proof}

\paragraph{A quotient proof on the rank-two locus.}
The same bound for \(d_h=2\) follows directly from
Waldschmidt's Theorem~4.1, with explicit maps for each possible
subgroup. This also explains how periods in an algebraic quotient
enter his estimate.
Retain \(V,P,W,Y,\Gamma\) from the proof. The analytic subgroup
theorem~\eqref{eq:c7-analytic-subgroup}, together with
Proposition~\ref{prop:c7-graph-subgroups}, gives
\[
 P\cap W=0,\qquad \exp_G(W)\cap G(\overline{\mathbf Q})=\{0\}.
\]
For a nonzero logarithm in \(W\), including a period logarithm,
that theorem would produce a positive-dimensional algebraic
subgroup with Lie algebra in \(W\subset V\).

Theorem~4.1 supplies a proper connected algebraic subgroup
\(H\subset G\). Set
\[
 \delta=\dim(G/H),\quad
 \tau=\dim\bigl(W/(W\cap\operatorname{Lie}H)\bigr),\quad
 \lambda=\operatorname{rk}\bigl(\Gamma/(\Gamma\cap H)\bigr).
\]
Its exact inequality becomes
\begin{equation}\label{eq:graph-quotient-inequality}
 \delta>\tau,\qquad
 \lambda+2\delta\le4(\delta-\tau).
\end{equation}
Let \(\pi:G\to Q=G/H\), let \(q=d\pi\), and put
\(\Omega_Q=\ker\exp_Q\) and
\(T=V\cap\operatorname{Lie}H\).
Functoriality gives \(\pi\exp_G=\exp_Qq\).
The kernel \(\Omega_Q\) is a discrete subgroup of the real
vector space underlying \(\operatorname{Lie}Q\), and hence is
free of rank at most \(2\delta\). These quotient-period maps
are also the ones used in \citet[Lemma~5.2, pp.~393--394]{WaldschmidtSubgroup}.

For \(\delta=1,2\), the dimension calculations below make
\(q|_V\) surjective and \(P\cap T=0\). Writing
\(B=\operatorname{graph}(\Phi_h)\) and
\(Z=B\cap H(\mathbf C)\), they give
\begin{equation}\label{eq:graph-quotient-period-sequence}
 0\longrightarrow\exp_G(T)\longrightarrow Z
 \xrightarrow{\alpha}\Omega_Q/q(P)\longrightarrow0,
 \qquad \alpha(\exp_Gz)=[q(z)]\quad(z\in V).
\end{equation}
Another lift of the same graph point differs by \(P\), proving
well-definedness. The kernel consists of points represented by
\(z-p\in T\). For surjectivity, lift any
\(\omega\in\Omega_Q\) through \(q|_V\).
The inverse of the induced quotient isomorphism sends
\([\omega]\) to \([\exp_Gz]\) with \(q(z)=\omega\).
Changing this lift adds \(T\); changing \(\omega\) by
\(q(P)\) adds \(P+T\). These changes give exactly the same
class, proving both inverse identities. Since \(P\cap T=0\),
the subgroup \(q(P)\) has rank two.

For \(\delta=2\), the Lie algebra of \(H\) is a line.
Proposition~\ref{prop:c7-graph-subgroups} excludes its containment
in \(V\). Thus \(T=0\), \(\tau=1\), and \(q|_V\)
is an isomorphism. Equation~\eqref{eq:graph-quotient-inequality}
gives \(\lambda=0\), while
\eqref{eq:graph-quotient-period-sequence} gives
\(\operatorname{rk}Z\le4-2=2\). Therefore
\(\operatorname{rk}\Gamma\le2\).
For \(\delta=1\), the strict inequality forces \(\tau=0\).
The two-dimensional Lie algebra of \(H\) cannot equal \(V\),
so \(T=W\) and \(q(V)=\operatorname{Lie}Q\).
The quotient \(\Omega_Q/q(P)\) is finite. The restriction of
\(\alpha\) to \(\Gamma\cap H\) is injective because its
kernel consists of algebraic points of \(\exp_G(W)\).
Consequently \(\Gamma\cap H\) is finite, and
\eqref{eq:graph-quotient-inequality} gives
\(\operatorname{rk}\Gamma=\lambda\le2\).
Finally, \(\delta=3\) gives \(H=0\), \(\tau=1\), and
\(\lambda=\operatorname{rk}\Gamma\), again with bound two.
These are all the proper subgroup dimensions in Theorem~4.1.

\paragraph{An algebraic coefficient with its actual periods.}
For \(E_0:y^2=4x^3-4x\), the automorphism
\[
 f(x,y)=(-x,iy),\qquad f^{-1}(x,y)=(-x,-iy)
\]
fixes the origin and satisfies
\(f^*\omega=i\omega\), \(f^*\xi=-i\xi\).
It preserves the line \(\mathbf C(\xi+h\omega)\);
comparison of its two coefficients gives \(h=-h\), hence
the actual value \(h=0\). Its two period vectors still have
determinant \(-2\pi i\). Thus algebraicity of the coefficient
coexists with both nonzero periods. The numerical statement above
concerns Waldschmidt's precise threshold and asserts no limitation
on every possible argument involving periods.

\subsection{Elliptic periods and second-kind lattices}
\label{subsec:c7-second-kind-lattices}

\paragraph{The exact pure elliptic period input.}
\label{par:c7-pure-period-span}

For the pure $1$-motive $M=[0\to E]$, both the lattice part and
the torus part are zero. The maps from those zero objects are
injective, so $M$ is reduced in the sense of \citet[Definition~15.1]{C7PeriodHuberWustholz2022}.
Also $\operatorname{End}(M)_{\mathbb Q}
=\operatorname{End}(E)_{\mathbb Q}$, so it is saturated.
Its singular realization is $H_1(E,\mathbb Q)$, its dual de Rham
realization is $H^1_{\rm dR}(E)$, and the actual period matrix in
the chosen bases is
\[
 \begin{pmatrix}\omega_1&\omega_2\\-\eta_1&-\eta_2\end{pmatrix}.
\]
Replacing the second row by its negative is an invertible
algebraic diagonal map. In Lemma~15.6 all blocks except the
abelian block $\omega(\gamma)$ vanish. With
$e=\dim_{\mathbb Q}\operatorname{End}^0(E)$, the singular
realization has dimension $2/e$ over the endomorphism division
algebra, while the de Rham realization has dimension two over
$\overline{\mathbb Q}$. The lemma says its $4/e$ entries are
linearly independent over $\overline{\mathbb Q}$ and generate
the full period space after endomorphism translates of the cycles.
The transformation formula
$\int_{\alpha_*\gamma}\omega=\int_\gamma\alpha^*\omega$
gives the exact maps between those entries and the displayed
matrix. Thus
\[
 \dim_{\overline{\mathbb Q}}
 \langle\omega_1,\omega_2,\eta_1,\eta_2\rangle=4/e.
\]
This is also the direct zero-lattice, zero-torus specialization of
Theorem~15.3 and Corollary~15.7. In particular all four entries are
independent for a non-CM curve, and then $\tau=\omega_2/\omega_1$
is transcendental. These statements use the exact primary theorem
with coefficient field $\overline{\mathbb Q}$.

There is also a complete derivation of the non-CM case by the
analytic subgroup theorem. It expands the argument in the source and gives the actual subgroup and quotient maps.
For non-CM $E$, a nonzero algebraic linear relation between the
four periods defines a proper algebraic hyperplane containing
\[
 z=(\omega_1,\eta_1,\omega_2,\eta_2)
       \in\operatorname{Lie}(E^\dagger)^2.
\]
The refined theorem, including logarithms of the identity, gives a
proper connected algebraic subgroup $H$ with $z\in\operatorname{Lie}H$.
The half-period $z/2$ can instead be used: its exponential is
algebraic two-torsion and its first elliptic projection is nonzero.
Let $B$ be the image of $H$ in $E^2$.

Every proper connected algebraic subgroup of $E^2$ is killed by
a nonzero integer pair. To verify this without leaving the maps
implicit, a zero-dimensional $B$ is zero. A one-dimensional $B$
is an elliptic curve. If its first projection $f$ is zero, the
pair $(1,0)$ works. Otherwise $f:B\to E$ is an isogeny of
degree $d$. Its dual isogeny $\widehat f:E\to B$ satisfies
$\widehat f f=[d]_B$. With second projection $g$, non-CM gives
$g\widehat f=[m]_E$ for an integer $m$. Therefore
\[
 [d]g=[m]f,
 \qquad [-m]\operatorname{pr}_1+[d]\operatorname{pr}_2
 \quad\hbox{kills }B.
\]
Applying its differential to $(\omega_1,\omega_2)$ gives a
nontrivial integer relation between the lattice basis. Hence
$B=E^2$.

Put $G=(E^\dagger)^2$ and let $V=\mathbf G_a^2$ be its
vertical kernel over $E^2$. The surjection $H\to E^2$ gives
$G=H+V$. The quotient map induces the explicit isomorphism
\[
 V/(H\cap V)\longrightarrow G/H,\qquad
 [v]\longmapsto[v],
\]
whose inverse sends a class represented by $h+v$ to $[v]$.
Independence of the representation follows because differences
lie in $H\cap V$; regularity is the descent along the smooth
surjective group map $H\times V\to G$.
In characteristic zero, a closed subgroup of a vector group is
a linear subspace: its identity component is its exponential Lie
subspace, and the finite component group embeds in a vector
quotient and is trivial. Because $H$ is proper, the quotient above
is a nonzero vector group. A nonzero linear functional on it
would give a nonzero algebraic homomorphism $G\to\mathbf G_a$.

There is no such homomorphism. Already any holomorphic group map
$E^\dagger(\mathbb C)\to(\mathbb C,+)$ pulls back to an additive
holomorphic function $A_0u+B_0s$ on $\mathbb C^2$. Descent requires
$A_0\omega_i+B_0\eta_i=0$ for both $i$. The Legendre determinant
forces $A_0=B_0=0$. A homomorphism from the product is the sum of
its restrictions to the two factors, so it is zero as well.
This proves the contradiction and the four-period independence.
The original algebraic proof of this same vanishing uses
$\operatorname{Hom}(E,\mathbf G_a)=0$ and the connecting map
$\operatorname{Hom}(\mathbf G_a,\mathbf G_a)
\to\operatorname{Ext}^1(E,\mathbf G_a)$, which sends a scalar
to that scalar times the nonzero universal extension class and is
an isomorphism between one-dimensional spaces. The period proof
above establishes the required vanishing directly on the actual maps.

\paragraph{The lattice and the descended map.}

\begin{proposition}[Second-kind lattices and their CM criterion]
\label{prop:c7-second-kind-lattice}
For every $a\in\mathbb C$, set
$\mu_i=\eta_i-a\omega_i$ and
$\Lambda_a=\mathbb Z\mu_1+\mathbb Z\mu_2$.
It is a full lattice exactly when $|h-a|\ne c$.
On that domain,
\[
 \begin{gathered}
 \operatorname{Im}(\mu_2/\mu_1)
 =\frac{A(|h-a|^2-c^2)}{|\mu_1|^2},\\
 F_a:E\setminus\{O\}\longrightarrow\mathbb C/\Lambda_a,
 \qquad[u]\longmapsto[\zeta(u)-au].
 \end{gathered}
\]
is holomorphic with $F_a^*(dz)=-(x+a)\omega$.
It has no holomorphic extension across $O$ and is not algebraic.
For algebraic $a$ on this full-lattice domain, the target has CM
exactly when $E$ has CM and $a=h$.
\end{proposition}
\sourcecredit{The exact elliptic period input is the pure $[0\to E]$ case of \citet[Definition~15.1, Theorem~15.3, Lemma~15.6 and Corollary~15.7, printed pp.~133--138]{C7PeriodHuberWustholz2022}. The CM scalar and its model-field descent were proved in Proposition~\ref{c3elliptic-v1:prop:cm-h} from the eigenspace and period inputs specified there.}

\begin{proof}
\label{proof:prop:c7-second-kind-lattice}
Put $b=h-a$ and $D=|b|^2-c^2$. The real-linear map
\[
 T_a(z)=bz+c\overline z
\]
takes $\Lambda$ onto $\Lambda_a$. Writing $b=p+iq$ gives its
real matrix
$\left(\begin{smallmatrix}p+c&-q\\q&p-c\end{smallmatrix}\right)$,
of determinant $D$. For $D\ne0$ the inverse is
\[
 T_a^{-1}(z)=\frac{\overline b z-c\overline z}{D}.
\]
Substitution verifies both inverse identities. Thus it transports
the lattice exactly, and in particular $\mu_1\ne0$.
For $D=0$, $c>0$ makes its real rank exactly one. Its image is
contained in a real line and cannot contain a full two-dimensional
lattice. Expansion of $\overline{\mu_1}\mu_2$ gives
\[
 \operatorname{Im}(\overline{\mu_1}\mu_2)=DA.
\]
The mixed terms are conjugate to each other, while the two other
terms contribute $|b|^2A$ and $-c^2A$. Dividing by $|\mu_1|^2$
gives the stated oriented-area formula with both signs of $D$.

For $\lambda\in\Lambda$, the change in $\zeta(u)-au$ under
$u\mapsto u+\lambda$ is exactly
$\eta_\lambda-a\lambda=T_a(\lambda)\in\Lambda_a$.
This proves descent. Off $O$ the function is locally holomorphic,
and differentiation gives $-(\wp(u)+a)du=-(x+a)\omega$.
Near $O$, with local parameter $u$, it has principal part $1/u$;
its differential has principal part $-u^{-2}du$. A holomorphic
extension to the target elliptic curve would pull the target's
regular invariant differential back to a regular differential,
contradicting this nonzero double pole. An algebraic map from the
punctured smooth curve to a proper curve extends over the missing
point: apply the valuative criterion to the discrete valuation
ring at that point and glue with the given map, using separatedness
for uniqueness. Thus $F_a$ is not algebraic.

For clarity, the lattice CM criterion uses the actual ordered
basis, even with negative orientation. A nonreal multiplier
$\beta$ preserving $\mathbb Z\mu_1+\mathbb Z\mu_2$ gives
\[
 \beta\mu_1=m\mu_1+n\mu_2,\qquad
 \beta\mu_2=p\mu_1+q\mu_2.
\]
Here $n\ne0$, since otherwise $\beta=m$ would be real. Thus
$r=\mu_2/\mu_1$ satisfies
$nr^2+(m-q)r-p=0$ and is nonreal, hence imaginary quadratic.
Conversely an integral quadratic equation
$Ar^2+Br+C=0$, $A\ne0$, yields the nonreal multiplier
$Ar$ with integral matrix
$\left(\begin{smallmatrix}0&-C\\A&-B\end{smallmatrix}\right)$.
Multiplication descends to a holomorphic homomorphism of the
compact lattice quotient and is algebraic on its elliptic model;
in Weierstrass coordinates its coordinate functions are the
elliptic meromorphic functions $\wp(Arz),\wp'(Arz)$ and hence
rational functions of $\wp(z),\wp'(z)$.

Now suppose $a$ is algebraic and the target has CM. Its ratio
$r$ is algebraic by this criterion, and
\begin{equation}\label{eq:c7-second-kind-cm-relation}
 \eta_2-r\eta_1-a\omega_2+ar\omega_1=0.
\end{equation}
This is a nonzero algebraic relation, since the coefficient of
$\eta_2$ is one. Four-period independence excludes non-CM $E$.
For CM $E$, Proposition~\ref{c3elliptic-v1:prop:cm-h} gives
$\tau,\overline\tau,h\in\overline{\mathbb Q}$, in the same
short model and full-period convention, including $g_2=0$ or
$g_3=0$. Its exact endomorphism calculation is
$h=B_0/(\overline\alpha-\alpha)$ for an algebraic nonreal
multiplier $\alpha$ and algebraic cohomology entry $B_0$.
Put
\[
 U=\omega_1,\qquad V=c\overline{\omega_1}
                  =\eta_1-h\omega_1.
\]
These are linearly independent over $\overline{\mathbb Q}$:
otherwise $U\ne0$ would make $V/U$ algebraic and therefore
$\eta_1/\omega_1=h+V/U$ algebraic, contradicting the preceding
period consequence.

One obtains the same independence directly from the dimension-two
part of the pure elliptic period theorem. The identities
\[
 \omega_2=\tau U,\qquad
 \eta_1=hU+V,\qquad
 \eta_2=h\tau U+\overline\tau V
\]
put all four periods in the algebraic span of $U,V$, while
$U=\omega_1$ and $V=\eta_1-h\omega_1$ give the reverse inclusion.
The two-dimensional span therefore makes $U,V$ independent.
The CM period theorem of Proposition~\ref{c3elliptic-v1:prop:cm-h}
also gives independence from
$V=\pi/(\omega_1\operatorname{Im}\tau)$; the argument just
given uses only the required linear consequence.
Equation~\eqref{eq:c7-second-kind-cm-relation} becomes
\[
 (h-a)(\tau-r)U+(\overline\tau-r)V=0.
\]
Both coefficients are algebraic, so $r=\overline\tau$ and
$(h-a)(\tau-\overline\tau)=0$. Nonreality of $\tau$ gives $a=h$.

Conversely, CM $E$ and $a=h$ give
$\Lambda_h=c\overline\Lambda$. The maps
\[
 \mathbb C/\Lambda_h\longrightarrow\mathbb C/\overline\Lambda,
 \quad[z]\longmapsto[z/c],\qquad
 [v]\longmapsto[cv]
\]
are inverse analytic group isomorphisms. A nonreal multiplier of
$\Lambda$ conjugates to a nonreal multiplier of
$\overline\Lambda$, and the displayed maps transport it to the
target. Hence the target is CM. Here $D=-c^2\ne0$ and its
displayed ratio is $\overline\tau$, with negative imaginary part.
Reversing one basis generator supplies the usual positive
orientation without changing the lattice or the conclusion.
\end{proof}

\subsection{Quadratic theta growth and the coefficient field}

\begin{proposition}[Theta growth and coefficient fields]
\label{prop:theta-growth}
Let \(k\subset\overline{\mathbf Q}\subset\mathbf C\) be an
algebraic field and let
\[
 E:y^2=4x^3-g_2x-g_3,\qquad g_2,g_3\in k,
\]
be smooth. Put \(\omega=dx/y\), \(\xi=x\,dx/y\), and use
the uniformization \(x=\wp(u)\), \(y=\wp'(u)\), for which
\(\omega=du\) and \(\xi=\wp(u)\,du\).
Choose an oriented basis
\(\Lambda=\mathbf Z\omega_1+\mathbf Z\omega_2\), and put
\[
 A=\operatorname{Im}(\overline{\omega_1}\omega_2)>0,
 \qquad c=\frac\pi A,
 \qquad \eta_i=h\omega_i+c\overline{\omega_i}.
\]
The antiholomorphic line is \(\mathbf C(\xi+h\omega)\).
Let \(\sigma\) be the Weierstrass sigma function with
\(\sigma(u)=u+O(u^5)\). For every \(a\in\mathbf C\), set
\[
 \theta_a(u)=e^{-au^2/2}\sigma(u),\qquad
 M_a(r)=\max_{|u|\le r}|\theta_a(u)|.
\]
For every \(n\in\mathbf Z\), the meromorphic function
\[
 \frac{\theta_a(nu)}{\theta_a(u)^{n^2}}
   =\frac{\sigma(nu)}{\sigma(u)^{n^2}}
\]
is independent of \(a\), and
\[
 \lim_{r\to\infty}\frac{\log M_a(r)}{r^2}
       =\frac{c+|h-a|}{2}.
\]
Thus \(a=h\) is the unique parameter minimizing this quadratic
growth. The field over \(k\) generated by the Taylor coefficients
of \(\theta_a\), and the field over \(k\) generated by the
simultaneous Laurent coefficients of
\[
 K_a(u,v)=e^{-auv}\frac{\sigma(u+v)}{\sigma(u)\sigma(v)},
\]
are both exactly \(k(a)\). In fact, the two coefficient-generated
\(k\)-algebras are both \(k[a]\).
\end{proposition}
\sourcecredit{The classical reduced theta and Kronecker quotient are those of \citet[Examples~1.9--1.10, arXiv v4 pp.~10--12]{BannaiKobayashiTheta2010}; the sigma translation and Weierstrass coefficient identities are \citet[\S23.2, equations~23.2.15--23.2.17; \S23.9, equations~23.9.2--23.9.5]{DLMFWeierstrass}. The convention maps and the full growth and coefficient calculations are given below.}

\begin{proof}\label{proof:theta-growth}
The lattice-periodic Gaussian norm gives the upper growth bound.
A fixed nonzero lattice coset supplies the matching lower bound at
every large radius. The algebraic differential equation then controls
all coefficients, and two explicit coefficients recover the parameter.

The Gaussian factors cancel exactly because
\((nu)^2=n^2u^2\). This proves the quotient identity off the zeros
of its denominator, hence as a meromorphic identity. At \(n=0\),
the denominator is \(1\) and the quotient is \(0\); negative
integers satisfy the same calculation.

The interpretation of the actual coefficient \(h\) follows from
the period map on complex de Rham cohomology. On the two basis
cycles it sends
\[
 [\omega]\longmapsto(\omega_1,\omega_2),\qquad
 [\xi]\longmapsto(-\eta_1,-\eta_2),\qquad
 [d\overline u]\longmapsto
       (\overline{\omega_1},\overline{\omega_2}).
\]
The second formula is the integral of \(\wp=-\zeta'\).
As the period map is an isomorphism,
\([\xi]+h[\omega]=-c[d\overline u]\), giving precisely the
stated antiholomorphic line.

For \(\lambda=m\omega_1+n\omega_2\), the full-period sigma law is
\[
 \sigma(u+\lambda)
 =\chi(\lambda)e^{\eta_\lambda(u+\lambda/2)}\sigma(u),
 \qquad \chi(\lambda)=(-1)^{m+n+mn},
 \qquad \eta_\lambda=h\lambda+c\overline\lambda.
\]
It follows directly that
\[
 \theta_h(u+\lambda)
 =\chi(\lambda)
 e^{c\overline\lambda u+c|\lambda|^2/2}\theta_h(u).
\]
The precise dictionary with \citet[Example~1.9]{BannaiKobayashiTheta2010}
is
\[
 \Gamma=\Lambda,\qquad
 A_{\mathrm{BK}}=\frac A\pi=\frac1c,\qquad
 e_2^*=h,\qquad \pi H(z,w)=cz\overline w.
\]
Indeed, their formula
\(\eta_\lambda=A_{\mathrm{BK}}^{-1}\overline\lambda
+e_2^*\lambda\), subtracted from the displayed formula here,
gives \((e_2^*-h)\lambda=0\). A nonzero lattice vector gives
\(e_2^*=h\). Their sign, equal to \(1\) on \(2\Lambda\) and
\(-1\) on its complement, is precisely
\((-1)^{m+n+mn}\), as the four residue classes modulo \(2\)
show. Their reduced theta therefore equals \(\theta_h\);
both have derivative \(1\) at the origin.

Define
\[
 N(u)=|\theta_h(u)|e^{-c|u|^2/2}.
\]
The translation law and
\(|u+\lambda|^2=|u|^2+2\operatorname{Re}(\overline\lambda u)
+|\lambda|^2\) give \(N(u+\lambda)=N(u)\).
The function \(N\) is continuous and vanishes exactly on
\(\Lambda\). Under the quotient map
\(\mathbf C\to\mathbf C/\Lambda\), it descends to a
continuous function on a compact torus. Its maximum is a finite
positive number \(B\).

The actual parameter direction is determined by the exact equality
\[
 \theta_a(u)=e^{(h-a)u^2/2}\theta_h(u).
\]
Put \(\beta=h-a\), \(\alpha=c+|\beta|\), and
\[
 Q_a(u)=\frac12\bigl(c|u|^2+\operatorname{Re}(\beta u^2)\bigr).
\]
Then \(|\theta_a(u)|=N(u)e^{Q_a(u)}\), and hence
\[
 \log M_a(r)\le\frac\alpha2r^2+\log B.
\]
For the matching lower bound at every large radius, choose
\[
 v_0=\frac{\omega_1}{2},\qquad
 R=\frac{|\omega_1|+|\omega_2|}{2}.
\]
Here \(v_0\notin\Lambda\), so \(N(v_0)>0\). Every point
\(z\in\mathbf C\) lies within distance \(R\) of
\(v_0+\Lambda\). Explicitly, the real coordinates of \(z-v_0\)
are
\[
 s=\frac{\operatorname{Im}(\overline{z-v_0}\,\omega_2)}A,
 \qquad
 t=\frac{\operatorname{Im}(\overline{\omega_1}(z-v_0))}A.
\]
Choose integers \(m,n\) with \(|s-m|,|t-n|\le1/2\).
Then \(|v_0+m\omega_1+n\omega_2-z|\le R\).

For \(\beta\ne0\), choose a square root \(e\) of
\(\overline\beta/|\beta|\); for \(\beta=0\), put \(e=1\).
In both cases \(|e|=1\) and \(\beta e^2=|\beta|\).
For each real \(r\ge R\), apply the preceding construction to
\((r-R)e\), obtaining \(u_r\in v_0+\Lambda\) with
\[
 |u_r|\le r,\qquad |u_r-re|\le2R,
 \qquad N(u_r)=N(v_0).
\]
Factoring the two differences of squares gives, for any \(u,z\),
\[
 |Q_a(u)-Q_a(z)|
 \le\frac\alpha2|u-z|(|u|+|z|).
\]
Since \(Q_a(re)=\alpha r^2/2\), we obtain the explicit bound
\[
 \log M_a(r)
 \ge\frac\alpha2r^2-2\alpha Rr+\log N(v_0).
\]
Dividing the two bounds by \(r^2\) proves the stated limit.
Its value is \(c/2\) exactly when \(a=h\), proving uniqueness
of the minimizer.

For the coefficient assertions, write
\[
 \wp(u)=u^{-2}+\sum_{j\ge1}b_ju^{2j}.
\]
The Weierstrass differential equations give
\[
 b_1=\frac{g_2}{20},\qquad b_2=\frac{g_3}{28},\qquad
 b_j=\frac{3}{(2j+3)(j-2)}
       \sum_{\substack{p,q\ge1\\p+q=j-1}}b_pb_q
       \quad(j\ge3).
\]
In detail, \(\wp''=6\wp^2-g_2/2\) gives the coefficient
factor \((2j)(2j-1)-12=2(2j+3)(j-2)\).
The cubic equation \((\wp')^2=4\wp^3-g_2\wp-g_3\)
gives \(20b_1=g_2\) and \(28b_2=g_3\), resolving the
vanishing factor at \(j=2\). Thus every
\(b_j\in\mathbf Q[g_2,g_3]\subset k\).
The identities \(\zeta'=-\wp\), \(\sigma'/\sigma=\zeta\),
oddness, and the leading coefficient of sigma yield
\[
 S(u):=\frac{\sigma(u)}u
 =\exp\!\left(-\sum_{j\ge1}
       \frac{b_j u^{2j+2}}{(2j+1)(2j+2)}\right)
 \in1+u^4k[[u]].
\]
Consequently all Taylor coefficients of
\(\theta_a(u)=u e^{-au^2/2}S(u)\) belong to \(k[a]\),
and the exact inverse coefficient map is
\[
 [u^3]\theta_a=-\frac a2,
 \qquad a=-2[u^3]\theta_a.
\]
The \(k\)-algebra generated by the coefficients is therefore
\(k[a]\): the forward inclusion comes from evaluating
polynomials in \(k[T]\) at \(T=a\), and the displayed
coefficient recovers the generator for the reverse inclusion.
Its fraction field is \(k(a)\).

Finally, the identity \((u+v)^2-u^2-v^2=2uv\) gives
\[
 K_a(u,v)=\frac{\theta_a(u+v)}{\theta_a(u)\theta_a(v)}
 =\frac{u+v}{uv}e^{-auv}\frac{S(u+v)}{S(u)S(v)}.
\]
Since \(S(0)=1\), its simultaneous Laurent expansion belongs to
\(k(a)[[u,v]][u^{-1},v^{-1}]\), with both exponents bounded
below by \(-1\). This specifies the expansion without choosing
an order for iterated Laurent series. The last quotient of units
is \(1\) plus terms of total degree at least \(4\). Thus
\[
 K_a(u,v)=\frac1u+\frac1v-a(u+v)
       +\text{terms of total degree at least }3.
\]
All coefficients lie in \(k[a]\), and
\[
 a=-[u^1v^0]K_a=-[u^0v^1]K_a
\]
recovers the generator. The same evaluation and coefficient maps
give coefficient algebra \(k[a]\) and coefficient field \(k(a)\).
\end{proof}

\subsection{Torsion translations of the theta section}

\begin{proposition}[The theta section and its torsion coefficient field]
\label{prop:theta-torsion}
Let \(g_2,g_3\in\overline{\mathbf Q}\), with
\(g_2^3-27g_3^2\ne0\), and let \(E:y^2=4x^3-g_2x-g_3\)
be the corresponding elliptic curve in the differential coordinates \(\omega=dx/y\), \(\xi=x\,dx/y\).
Write its oriented period lattice as
\(\Lambda=\mathbf Z\omega_1+\mathbf Z\omega_2\).
Use its uniformization
\([u]\mapsto(\wp(u),\wp'(u))\), its normalized sigma function
\(\sigma(u)=u+O(u^5)\), and its actual coefficients
\[
 \eta_\lambda=h\lambda+c\overline\lambda,\qquad
 c=\frac{\pi}{A},\qquad
 A=\operatorname{Im}(\overline{\omega_1}\omega_2)>0.
\]
Put \(\theta_h(u)=e^{-hu^2/2}\sigma(u)\), and let
\(m:E\times E\to E\) and \(p_1,p_2:E\times E\to E\) be addition
and the two projections. The function
\[
 \Theta_h(u,v)=e^{-huv}\frac{\sigma(u+v)}{\sigma(u)\sigma(v)}
\]
represents the normalized meromorphic section of
\[
 \mathcal P=m^*\mathcal O_E([0])
       \otimes p_1^*\mathcal O_E([0])^{-1}
       \otimes p_2^*\mathcal O_E([0])^{-1},
\]
with divisor
\(m^{-1}([0])-p_1^{-1}([0])-p_2^{-1}([0])\) and residue one
along \(u=0\).

For a lift \(a\in\Lambda\otimes\mathbf Q\) of any nonzero torsion
point, put
\[
 T_a(u)=e^{-c\overline a(u+a/2)}\theta_h(u+a)
       =\sum_{n\geq0}t_nu^n.
\]
Then \(t_0\in\overline{\mathbf Q}^{\,\times}\),
\(t_1\in\overline{\mathbf Q}\), and
\[
 \overline{\mathbf Q}(t_0,t_1,t_2,\ldots)
   =\overline{\mathbf Q}(t_2)
   =\overline{\mathbf Q}(h).
\]
In particular the field generated by all Taylor coefficients is
exactly \(\overline{\mathbf Q}(h)\), for every choice of the lift.
\end{proposition}
\sourcecredit{The reduced-theta and Poincar\'e constructions are \citet[Examples~1.9--1.10, arXiv v4 pp.~10--12, and \S1.3, p.~14]{BannaiKobayashiTheta2010}. Their Theorem~2.12, arXiv v4 pp.~26--27, treats the corrected sigma translation for elliptic curves with or without complex multiplication. The corrected torsion sigma value and division-function formula also occur in \citet[\S2, English translation p.~1]{WaldschmidtSigma1979}. The explicit division-function derivatives and inverse coefficient map below prove the quadratic-coefficient equality.}

\begin{proof}\label{proof:theta-torsion}
The sigma-to-theta gauge determines the exact bundle and its
normalization. First and second derivatives of an algebraic division
function give the two torsion constants. Their coefficient recurrence
then leaves one quadratic Gaussian factor, whose quadratic coefficient
recovers \(h\).

For \(\lambda=r\omega_1+s\omega_2\), write
\(\chi(\lambda)=(-1)^{r+s+rs}\). The sigma transformation formula,
in full-period notation, is
\[
 \sigma(u+\lambda)
  =\chi(\lambda)e^{\eta_\lambda(u+\lambda/2)}\sigma(u);
\]
see \citet[equations~23.2.15--23.2.17]{DLMFWeierstrass}.
Consequently
\[
 \theta_h(u+\lambda)=j_\lambda(u)\theta_h(u),\qquad
 j_\lambda(u)=\chi(\lambda)e^{c\overline\lambda(u+\lambda/2)}.
\]
The two quotient bundles for the sigma and theta multipliers are
identified by the inverse maps
\[
 [(u,t)]\longmapsto[(u,e^{-hu^2/2}t)],
 \qquad
 [(u,t)]\longmapsto[(u,e^{hu^2/2}t)].
\]
Their equivariance is precisely
\(\eta_\lambda-h\lambda=c\overline\lambda\).
The theta multipliers satisfy the cocycle identity because
\[
 \frac{j_\lambda(u+\mu)j_\mu(u)}{j_{\lambda+\mu}(u)}
 =\frac{\chi(\lambda)\chi(\mu)}{\chi(\lambda+\mu)}
  \exp\left(\frac c2
        (\overline\lambda\mu-\overline\mu\lambda)\right)=1.
\]
Indeed, for \(\lambda=r\omega_1+s\omega_2\) and
\(\mu=r'\omega_1+s'\omega_2\), both factors are
\((-1)^{rs'-sr'}\).

The descended theta section has divisor \([0]\). The isomorphism
from \(\mathcal O_E([0])\) sends its canonical meromorphic section
\(1\) to \(\theta_h\). Near zero the frame \(1/u\) is sent to
\(\theta_h(u)/u\), which is nonzero and has value one at zero;
away from zero the theta section itself is a frame. Thus this
isomorphism also fixes the normalization in the coordinate supplied
by the algebraic differential.

Pulling back the sigma-to-theta map by addition and the projections,
and tensoring with the two inverses, multiplies the covering frame by
\[
 e^{-h(u+v)^2/2}e^{hu^2/2}e^{hv^2/2}=e^{-huv}.
\]
The canonical tensor-product section is therefore represented by
\[
 \frac{\theta_h(u+v)}{\theta_h(u)\theta_h(v)}
  =e^{-huv}\frac{\sigma(u+v)}{\sigma(u)\sigma(v)}
  =\Theta_h(u,v).
\]
Its full multiplier for \((u,v)\mapsto(u+\lambda,v+\mu)\) is
\[
 J_{(\lambda,\mu)}(u,v)
  =\frac{j_{\lambda+\mu}(u+v)}
         {j_\lambda(u)j_\mu(v)},
\]
which is exactly the multiplier of \(\mathcal P\).
The simple zeros of \(\theta_h\) give the stated divisor.
Moreover, for \(v\notin\Lambda\),
\[
 \lim_{u\to0}u\Theta_h(u,v)=1.
\]
On \(\{0\}\times E\), the addition and second-projection factors
cancel. The remaining fiber is identified by the frame
\(\theta_h(u)/u\) above, so this is the intrinsic residue-one
condition; its constant residue section extends across the
intersection with the other polar divisor. Two sections with
this divisor have a nowhere vanishing holomorphic ratio on the
compact connected surface \(E\times E\); the ratio is constant,
and the residue fixes it to one.

For comparison with the human normalization, the area parameter
of \citet[Example~1.9]{BannaiKobayashiTheta2010} is
\(A_{\mathrm{BK}}=A/\pi=1/c\). Hence their Hermitian form satisfies
\[
 \pi H(u,v)=c\,u\overline v.
\]
Their coefficient \(e_2^*\) equals \(h\) by subtracting the two
quasi-period formulas. Their reduced theta and translation
\(U_a^M\) are therefore exactly \(\theta_h\) and \(T_a\) here.

\paragraph{The algebraic division function.}
For an integer \(N\geq2\), set
\[
 R_N(u)=\frac{\sigma(Nu)}{\sigma(u)^{N^2}}.
\]
The exponential multipliers cancel under every lattice translation.
The signs cancel as well:
\(\chi(N\lambda)=\chi(\lambda)^{N^2}\), since the difference of
their integer exponents is \(N(1-N)(r+s)\), an even integer.
Thus \(R_N\) is elliptic, with its only pole at zero, of order
\(N^2-1\), and leading term \(Nu^{1-N^2}\).

We give a direct construction over the algebraic coefficient field
of the rational function represented by \(R_N\).
Write
\[
 \wp(u)=u^{-2}+\sum_{j\geq2}c_ju^{2j-2}.
\]
The differential equations of the short model give
\[
 c_2=\frac{g_2}{20},\qquad c_3=\frac{g_3}{28},\qquad
 c_j=\frac{3}{(2j+1)(j-3)}
          \sum_{\ell=2}^{j-2}c_\ell c_{j-\ell}
          \quad(j\geq4).
\]
These are also
\citet[equations~23.9.2--23.9.5]{DLMFWeierstrass}.
Integrating \(\zeta'=-\wp\) and
\((\log(\sigma/u))'=\zeta-1/u\), with the prescribed
normalizations, gives
\[
 \sigma(u)=u\exp\left(
       -\sum_{j\geq2}\frac{c_j}{(2j-1)2j}u^{2j}\right)
       \in u\,\overline{\mathbf Q}[[u]].
\]
Hence every Laurent coefficient of \(R_N\) at zero is algebraic.

For odd \(N\), the function \(R_N\) is even. Cancel its negative
Laurent terms successively with algebraic multiples of \(\wp^j\),
whose leading terms are \(u^{-2j}\). For even \(N\), the function
is odd; use algebraic multiples of \(\wp'\wp^j\), with leading
terms \(-2u^{-2j-3}\). A possible \(u^{-1}\) coefficient is zero:
it is the sole residue of the elliptic differential \(R_N(u)\,du\),
and opposite sides of a fundamental parallelogram cancel.
The remaining elliptic function is entire, hence constant; this
constant is its algebraic constant Laurent coefficient. We have
therefore constructed
\[
 R_N(u)=\mathcal R_N(\wp(u),\wp'(u)),\qquad
 \mathcal R_N\in\overline{\mathbf Q}[x,y].
\]
This proves the classical division-function assertion, including
its scalar. In the sign convention
of \citet[\S2, English translation p.~1]{WaldschmidtSigma1979},
\(\mathcal R_N=(-1)^{N-1}\psi_N\); in particular
\(\mathcal R_2=-y\).

\paragraph{The constant and linear torsion coefficients.}
Let \(P\ne0\) be the torsion point represented by \(a\), and choose
\(N\geq2\) with \(\lambda=Na\in\Lambda\).
The point \(P\) is algebraic because it lies in the finite
algebraic kernel of \([N]\). Define
\[
 \beta=\frac{\eta_\lambda}{N}=ha+c\overline a,\qquad
 \kappa=e^{-\beta a/2}\sigma(a),\qquad
 d=\zeta(a)-\beta.
\]
The value of \(\beta\) is independent of the chosen annihilating
integer: the displayed formula is the rational extension of the
additive quasi-period map. The invariant derivative dual to
\(\omega\) is
\[
 \mathcal D
  =y\partial_x+(6x^2-g_2/2)\partial_y.
\]
It becomes \(d/du\) under uniformization. Thus
\[
 r_1=(\mathcal D\mathcal R_N)(P),\qquad
 r_2=(\mathcal D^2\mathcal R_N)(P)
\]
are algebraic. The first is nonzero because \(R_N(a+u)\) has
a simple zero at zero: the numerator has a simple zero at
\(\lambda\), while \(\sigma(a)\ne0\).

The exact local multiplication formula is
\[
 R_N(a+u)=
 \frac{\chi(\lambda)
       e^{\eta_\lambda(Nu+\lambda/2)}\sigma(Nu)}
      {\sigma(a+u)^{N^2}}.
\]
Comparing its coefficient of \(u\) gives
\[
 r_1=\frac{\chi(\lambda)N e^{\eta_\lambda\lambda/2}}
             {\sigma(a)^{N^2}},
 \qquad
 \kappa^{N^2}=\frac{\chi(\lambda)N}{r_1}.
\]
Thus \(\kappa\in\overline{\mathbf Q}^{\,\times}\).
Taking logarithmic derivatives gives
\[
 \frac{R_N'(a+u)}{R_N(a+u)}
  =N\eta_\lambda+N\zeta(Nu)-N^2\zeta(a+u).
\]
The constant term after subtracting \(1/u\) is \(r_2/(2r_1)\)
on the left. On the right, since
\(N\zeta(Nu)=1/u+O(u^3)\), it is
\(N\eta_\lambda-N^2\zeta(a)=-N^2d\). Consequently
\[
 d=-\frac{r_2}{2N^2r_1}\in\overline{\mathbf Q}.
\]
Both formulas include order-two points; no division by
\(\wp'(a)\) is used.

\paragraph{All coefficients and the inverse map.}
Put
\[
 G_a(u)=e^{-\beta u}\frac{\sigma(a+u)}{\sigma(a)}.
\]
The initial values \(x_P=\wp(a)\), \(y_P=\wp'(a)\) are algebraic,
and the functions \(X(u)=\wp(a+u)\), \(Y(u)=\wp'(a+u)\) satisfy
\[
 X'=Y,\qquad Y'=6X^2-g_2/2,\qquad
 X(0)=x_P,\quad Y(0)=y_P.
\]
Coefficient comparison proves that their Taylor coefficients are
algebraic. Therefore
\[
 Q_a(u)=\frac{G_a'}{G_a}
       =\zeta(a+u)-\beta
       =d-\int_0^uX(t)\,dt
       \in\overline{\mathbf Q}[[u]].
\]
Writing \(Q_a=\sum q_nu^n\) and \(G_a=\sum g_nu^n\), the
coefficient equations are
\[
 g_0=1,\qquad
 (n+1)g_{n+1}=\sum_{j=0}^n q_jg_{n-j}.
\]
They prove \(G_a\in\overline{\mathbf Q}[[u]]\), with
\[
 g_1=d,\qquad g_2=(d^2-x_P)/2.
\]

Expanding every exponential in the definition of the target function
gives the exact factorization
\[
 \begin{split}
 T_a(u)
 &=e^{-c\overline a(u+a/2)-h(u+a)^2/2}\sigma(u+a)\\
 &=\kappa e^{-hu^2/2}G_a(u).
 \end{split}
\]
The human all-elliptic-curve theorem
\citet[Theorem~2.12, arXiv v4 pp.~26--27]{BannaiKobayashiTheta2010}
concerns precisely the series
\[
 S_a(u)=e^{-\beta(u+a/2)}\sigma(u+a)
       =\kappa G_a(u).
\]
The comparison map is \(T_a(u)=e^{-hu^2/2}S_a(u)\).
The proof above establishes the required algebraicity directly in
the fixed differential coordinate.

For every \(n\geq0\),
\[
 t_n=\kappa\sum_{j=0}^{\lfloor n/2\rfloor}
              \frac{(-h/2)^j}{j!}g_{n-2j}
     \in\overline{\mathbf Q}[h].
\]
In particular,
\[
 t_0=\kappa,\qquad t_1=\kappa d,\qquad
 t_2=\frac{\kappa}{2}(d^2-x_P-h).
\]
Since \(\kappa\ne0\) is algebraic, the inverse recovery map is
\[
 h=d^2-x_P-\frac{2t_2}{\kappa}
   =\left(\frac{t_1}{t_0}\right)^2-\frac{2t_2}{t_0}-x_P.
\]
This proves both field inclusions and the sharpened equality with
the field generated by \(t_2\).

\paragraph{The exact change of torsion lift.}
For \(\mu\in\Lambda\), the transformation formula gives
\[
 T_{a+\mu}(u)=\rho(a,\mu)T_a(u),\qquad
 \rho(a,\mu)=
 \chi(\mu)\exp\left(
       \frac c2(\overline\mu a-\overline a\mu)\right).
\]
If \(Na\in\Lambda\), then
\(N(c/2)(\overline\mu a-\overline a\mu)\in\pi i\mathbf Z\),
so \(\rho(a,\mu)^{2N}=1\).
Thus the multiplier is a nonzero algebraic root of unity and
the coefficient field is preserved. The constants transform by
\(\kappa\mapsto\rho(a,\mu)\kappa\) and \(d\mapsto d\);
the latter follows from
\(\zeta(a+\mu)=\zeta(a)+\eta_\mu\) and
\(\beta(a+\mu)=\beta(a)+\eta_\mu\).
This proves the assertion for exactly the representative choices
specified in the statement.
\end{proof}

\subsection{Elliptic primitives and arithmetic size}
\label{sec:elliptic-gfunction-c8}

\sourcecredit{Andr\'e's arithmetic definition is given in \cite[\S\S1.2--1.4, pp.~8--11]{AndreGFunctions1987}; the convention including a homogeneous differential equation is \cite[Definition~1, author p.~1]{FischlerRivoalGValues2014}.}

We use the following convention. A \(G\)-function is a power series
over a number field whose conjugate coefficients and common integral
denominators grow at most exponentially, and which satisfies a
nonzero homogeneous linear differential equation over
\(\overline{\mathbf Q}(t)\). Andr\'e's definition uses finite
arithmetic height. We verify that height directly as well as the
differential equation.

\begin{proposition}[The arithmetic parameters of an elliptic primitive]
\label{prop:elliptic-gfunction}
Let \(K\subset\mathbf C\) be a number field, let
\[
 E:y^2=P(x)=4x^3-g_2x-g_3
\]
be smooth over \(K\), and let \((x_0,y_0)\in E(K)\) with
\(y_0\ne0\). For every \(a\in\mathbf C\), define the germ
\[
 F_a(t)=-\int_0^t\frac{x_0+s+a}{\sqrt{P(x_0+s)}}\,ds,
 \qquad \sqrt{P(x_0)}=y_0.
\]
Then
\[
 F_a\text{ is a }G\text{-function over }\overline{\mathbf Q}
 \quad\Longleftrightarrow\quad a\in\overline{\mathbf Q}.
\]
In particular every \(a\in K\) gives a \(G\)-function.
Writing \(x=x_0+t\), every parameter satisfies
\[
 2P(x)(x+a)F_a''+
 \bigl(P'(x)(x+a)-2P(x)\bigr)F_a'=0.
\]
For algebraic \(a\), there is an integer \(C\ge1\) such that
the least common integral denominator of the coefficients through
degree \(n\) divides
\[
 C(4C)^{n-1}\operatorname{lcm}(1,\ldots,n)
 \quad\text{and hence}\quad
 (4C)^{n+1}\operatorname{lcm}(1,\ldots,n).
\]
Here integral denominators are taken in \(K(a)\), and \(n\ge1\).

Choose the uniformization \(x=\wp(u)\), \(y=\wp'(u)\) and a
lift \(u_0\) of \((x_0,y_0)\). The local germ is
\[
 F_a(x-x_0)=\zeta(u)-au-\zeta(u_0)+au_0.
\]
Its additive continuation under a period \(\lambda\in\Lambda\)
is \(\eta_\lambda-a\lambda\). In the normalization
\[
 A=\operatorname{Im}(\overline\omega_1\omega_2)>0,
 \qquad c=\pi/A,
 \qquad \eta_\lambda=h\lambda+c\overline\lambda,
\]
the actual specialization \(a=h\) has additive monodromy
\(c\overline\lambda\), nonzero for every \(\lambda\ne0\), and
\[
 F_h\text{ is a }G\text{-function}
 \quad\Longleftrightarrow\quad h\in\overline{\mathbf Q}.
\]
\end{proposition}

\begin{proof}\label{proof:elliptic-gfunction}
The first coefficient recovers the parameter. For an algebraic
parameter, a binomial expansion supplies integral denominators and
conjugate bounds; direct differentiation supplies the differential
equation. Pullback to the uniformizing coordinate then computes
all period translations.
Write \(F_a(t)=\sum_{n\ge0}f_nt^n\). The mutually inverse affine maps
\[
 a\longmapsto f_1=-\frac{x_0+a}{y_0},
 \qquad b\longmapsto-y_0b-x_0
\]
show that algebraicity of the first coefficient implies algebraicity
of \(a\). We prove the converse over \(L=K(a)\).

Set
\[
 U(t)=\frac{P(x_0+t)-y_0^2}{y_0^2}
      =b_1t+b_2t^2+b_3t^3,
 \qquad
 p_0=-\frac{x_0+a}{y_0},\quad p_1=-\frac1{y_0}.
\]
Choose a positive integer \(C\) for which
\(Cb_1,Cb_2,Cb_3,Cp_0,Cp_1\) are algebraic integers.
The branch at zero gives
\[
 F_a'=(p_0+p_1t)Q(t),\qquad
 Q(t)=(1+U(t))^{-1/2}
 =\sum_{k\ge0}\frac{(-1)^k}{4^k}\binom{2k}{k}U(t)^k.
\]
Put \(Q(t)=\sum_{m\ge0}q_mt^m\). Only \(k\le m\) contributes
to \(q_m\), and \(C^kU(t)^k\) has integral coefficients.
Consequently \((4C)^mq_m\) is integral. With \(q_{-1}=0\),
\[
 f_j=\frac{p_0q_{j-1}+p_1q_{j-2}}j,
 \qquad jC(4C)^{j-1}f_j\in\mathcal O_L.
\]
For \(L_n=\operatorname{lcm}(1,\ldots,n)\), the integer
\(D_n=C(4C)^{n-1}L_n\) clears all coefficients through degree
\(n\), because its ratio to the displayed multiplier for \(f_j\)
is \((4C)^{n-j}L_n/j\in\mathbf Z\). The set of common integer
denominators is an ideal of \(\mathbf Z\); its positive generator
therefore divides \(D_n\). The ratio between the larger bound in
the statement and \(D_n\) is \(16C\).

Here is an elementary exponential estimate. For \(m\ge2\),
\[
 L_m\mid L_{\lceil m/2\rceil}\binom m{\lfloor m/2\rfloor}.
\]
Indeed an exponent increasing from the first least common multiple
to the second increases by one. The corresponding prime power lies
between \(\lceil m/2\rceil+1\) and \(m\), and contributes one
to the valuation of the binomial coefficient; all its other
contributions in Legendre's factorial formula are nonnegative.
Pascal's identity bounds this binomial coefficient by \(2^{m-1}\).
Iteration gives
\[
 L_m\le
 2^{\sum_{j\ge0}\lfloor(m-1)/2^j\rfloor}\le4^{m-1}.
\]
Thus the common denominators grow at most exponentially.

Choose \(r>0\) so that
\(\sum_{j=1}^3|\sigma(b_j)|r^j\le1/2\) for every embedding
\(\sigma:L\hookrightarrow\mathbf C\). There are finitely many
embeddings. On that disk, each conjugate of \(Q\) is holomorphic
and bounded by \(\sqrt2\). Cauchy's estimate applied to
\((\sigma(p_0)+\sigma(p_1)t)\sigma(Q(t))\) gives uniform
constants \(M,r>0\) with
\[
 |\sigma(f_j)|\le Mr^{-(j-1)}/j\qquad(j\ge1).
\]
After enlarging a constant, these are exponential bounds in \(j\).

This also verifies Andr\'e's arithmetic height directly. With
product-formula normalized absolute values, the logarithmic height
of \((f_0,\ldots,f_m)\) is the sum over all places of the
logarithm of the maximum of \(1\) and their absolute values.
Its infinite-place part is at most \((m+1)\log B\) for some
\(B\ge1\). Its finite-place part is at most
\(\log((4C)^{m+1}L_m)\le(m+1)\log(16C)\).
Apply these bounds with \(m\) equal to the actual degree of each
nonzero truncation. Division by \(m+1\) bounds its normalized
polynomial height uniformly.
Zero truncations have height zero. The limsup defining Andr\'e's
height is finite.

For the differential equation, put \(y=\sqrt{P(x)}\) with the
prescribed branch. Direct differentiation gives
\[
 F_a'=-\frac{x+a}{y},\qquad
 F_a''=-\frac1y+\frac{(x+a)P'(x)}{2y^3}.
\]
Multiplying out, using \(y^2=P(x)\), proves the stated equation.
The polynomial \(2P(x)(x+a)\) is nonzero for every constant
\(a\). The calculation divides by no factor \(x+a\), so it
includes \(a=-x_0\); at that parameter \(f_1=0\) and
\(f_2=-1/(2y_0)\ne0\). The equation is over \(L[x]\).
The coefficient, denominator and differential conditions now prove
the \(G\)-function assertion and its complete parameter criterion.

Finally, the map \(u\mapsto\wp(u)-x_0\) has derivative
\(y_0\ne0\) at \(u_0\), and therefore has a local inverse
\(u=u(t)\). The functions \(\wp'(u(t))\) and the prescribed
square root both square to \(P(x_0+t)\) and agree at zero.
Thus \(u'(t)=1/\sqrt{P(x_0+t)}\), and its inverse formula is
\[
 u(t)=u_0+\int_0^t\frac{ds}{\sqrt{P(x_0+s)}}.
\]
The two inverse identities are
\(\wp(u(t))-x_0=t\) and \(u(\wp(v)-x_0)=v\) near the
basepoint. Under this change of variable,
\[
 \frac{dx}{y}=du,\qquad
 -\frac{(x+a)\,dx}{y}=-(\wp(u)+a)\,du
                         =d(\zeta(u)-au).
\]
The derivative and quasi-period conventions are
\cite[(23.2.7), (23.2.11), (23.2.14)]{DLMFWeierstrass}.
The exact conversion from its half-period notation to ours is
\[
 (\omega_1,\omega_2)_{ \mathrm{here}}
   =(2\omega_1,2\omega_3)_{ \mathrm{DLMF}},\qquad
 (\eta_1,\eta_2)_{ \mathrm{here}}
   =(2\eta_1,2\eta_3)_{ \mathrm{DLMF}}.
\]
Integration from \(u_0\) gives the displayed primitive with its
stated constant.

A closed path on \(E(\mathbf C)\setminus\{O\}\) lifts from
\(u_0\) to \(u_0+\lambda\), so continuation changes the
primitive by \(\eta_\lambda-a\lambda\). Every lattice element
occurs by choosing a path avoiding the lattice poles and the discrete
zero set of \(\wp'\), so its coordinate path avoids branch values.
Small loops
around a pole add zero, since the derivative has zero residue there.
Substitution of \(a=h\) gives \(c\overline\lambda\); its
vanishing implies \(\lambda=0\) because \(c>0\).
The already proved parameter criterion gives the final equivalence.
\end{proof}

\subsection{The modular splitting coefficient and its exact coefficient field}

\begin{proposition}[The modular splitting coefficient]
\label{prop:mock-splitting-scalar}
Let \(E/\mathbf Q\) have the short Weierstrass coordinate and
differential conventions
\[
 E:\ y^2=4x^3-g_2x-g_3,\qquad
 \omega=\frac{dx}{y},\qquad \xi=x\frac{dx}{y}.
\]
Use its actual periods and quasiperiods, with
\[
 \eta_i=h\omega_i+c\overline{\omega_i},\qquad
 c=\frac{\pi}{A},\qquad
 A=\operatorname{Im}(\overline{\omega_1}\omega_2)>0.
\]
Let \(f(q)=\sum_{n\ge1}b(n)q^n\), \(b(1)=1\), be the associated
normalized rational weight-two newform. Suppose that
\(\pi:X_0(N)\to E\) is defined over \(\mathbf Q\), has degree \(d\),
and satisfies
\[
 \pi^*\omega=m\omega_f,\qquad
 m\in\mathbf Q^\times,\qquad
 \omega_f=f(q)\frac{dq}{q}.
\]
For the cup pairing normalized by \(2\pi i\), the class
\[
 \eta_f^{\mathrm{alg}}=\frac m d\pi^*\xi
\]
is cup-dual to \(\omega_f\). Its Hodge decomposition is
\[
 \eta_f^{\mathrm{alg}}
 =a\omega_f+b\overline{\omega_f},\qquad
 a=-\frac{m^2}{d}h,\qquad
 b=-\frac{m^2}{d}c.
\]
Let \(F\) be the weight-zero harmonic Maass form obtained from
this class by Candelori's construction, using a rational
second-kind representative and holomorphic constant coefficient
\(\kappa\). The field generated by all coefficients of \(F^+\) is
exactly
\[
 \mathbf Q\bigl(h,\kappa\bigr).
\]
Consequently, for algebraic \(\kappa\), all these coefficients
are algebraic exactly when \(h\) is algebraic. For rational
\(\kappa\), their coefficient field is exactly \(\mathbf Q(h)\).
\end{proposition}

\sourcecredit{The harmonic construction and its coefficient identity are due to \citet[Theorem~5.5, Proposition~6.2 and equations~(6.5)--(6.6), author manuscript pp.~24,27--30] {CandeloriGeometric2014}. The proof below computes the exact curve and level maps, constructs the rational polar representative, and retains the constant term in the coefficient field.}

\begin{proof}\label{proof:mock-splitting-scalar}
\textbf{Periods, pairing and the actual rational scale.}\quad
Under \(u\mapsto(\wp(u),\wp'(u))\), the differentials become
\[
 \omega=du,\qquad \xi=\wp(u)\,du=-d\zeta(u).
\]
On the oriented cycles \(\gamma_i\) corresponding to
\(\omega_i\), their periods are \(\omega_i\) and \(-\eta_i\).
The prescribed quasiperiod equations therefore give
\[
 [\xi]=-h[\omega]-c[\overline\omega].
\]
The normalized cup pairing is
\[
 \langle\alpha,\beta\rangle
 =\frac1{2\pi i}\int\alpha\wedge\beta,
\]
computed using closed representatives. The period determinant
gives
\[
 \begin{aligned}
 (2\pi i)\langle\omega,\xi\rangle
 &=\eta_1\omega_2-\eta_2\omega_1\\
 &=c(\overline{\omega_1}\omega_2
        -\overline{\omega_2}\omega_1)
 =2icA=2\pi i.
 \end{aligned}
\]
Thus \(\langle\omega,\xi\rangle=1\), and also
\(\langle\omega,\overline\omega\rangle=-1/c\).

The stated rational pullback fixes the rational differential
scale. Indeed, injectivity of pullback, proved just below,
gives \(\sigma\omega=\omega\) for every
\(\sigma\in\operatorname{Gal}(\overline{\mathbf Q}/\mathbf Q)\).
Starting with any rational short model and
\(\omega_0=dx_0/y_0\), write \(\omega=t\omega_0\),
\(t\in\mathbf Q^\times\). The exact coordinate maps
\[
 x=t^{-2}x_0,\quad y=t^{-3}y_0,\qquad
 x_0=t^2x,\quad y_0=t^3y
\]
give
\[
 \frac{dx}{y}=t\frac{dx_0}{y_0},\quad
 g_2=t^{-4}g_{2,0},\quad g_3=t^{-6}g_{3,0},\quad
 \xi=t^{-1}x_0\frac{dx_0}{y_0}.
\]
These are the actual short coordinates for the prescribed
differential: in an origin-preserving change between short
models, the absence of a quadratic term forces the translation
in \(x\) to vanish, and preserving \(dx/y\) fixes the remaining
scaling. Thus \(\xi\) as well as \(\omega\) is rational.

\paragraph{Trace, cup-duality and the inverse identification.}
Put \(X=X_0(N)\). Trace is defined on meromorphic differentials
by the finite separable function-field extension
\(L=\mathbf Q(X)\), \(K=\mathbf Q(E)\):
\[
 \Omega^1_{L/\mathbf Q}
   =L\otimes_K\Omega^1_{K/\mathbf Q},\qquad
 \operatorname{Tr}_\pi(\lambda\,\pi^*\alpha)
   =\operatorname{Tr}_{L/K}(\lambda)\,\alpha.
\]
It commutes with the differential,
\[
 \operatorname{Tr}_\pi(dR)=d\operatorname{Tr}_{L/K}(R).
\]
The residue downstairs is the sum of the residue-field traces
of the residues upstairs. Hence trace preserves second-kind
forms and takes exact rational forms to exact forms. The
second-kind description of de Rham cohomology therefore defines
\(\pi_*\) across every branch point and gives
\[
 \pi_*\pi^*=d\,\mathrm{id}.
\]
In particular \(\pi^*\) is injective. Pullback multiplies the
cup pairing by \(d\), as follows by integration away from the
finite branch locus. Consequently
\[
 \left\langle m^{-1}\pi^*\omega,\frac m d\pi^*\xi\right\rangle_X
 =\frac1d\langle\pi^*\omega,\pi^*\xi\rangle_X=1.
\]
The exact identification of the elliptic cohomology with its
two-dimensional image \(V\) and its inverse are
\[
 T(\alpha)=m^{-1}\pi^*\alpha,\qquad
 T^{-1}(v)=\frac m d\pi_*v\quad(v\in V).
\]
They satisfy
\[
 T(\omega)=\omega_f,\qquad
 T(\xi)=\frac d{m^2}\eta_f^{\mathrm{alg}}.
\]
The image is the \(f\)-component: over \(\mathbf C\) it is
spanned by \(\omega_f,\overline{\omega_f}\).
Since \(m\) is real,
\(\pi^*\overline\omega=m\overline{\omega_f}\).
Pullback of the two Hodge coordinates now yields
\[
 \eta_f^{\mathrm{alg}}
 =-\frac{m^2}{d}h\,\omega_f
  -\frac{m^2}{d}c\,\overline{\omega_f}.
\]
In particular \(h=-(d/m^2)a\), with a nonzero rational
multiplier.

\paragraph{The rational representative and its polar divisor.}
The rational differential
\[
 \eta_0=\frac m d\pi^*(x\,dx/y)
\]
is of the second kind. Locally, \(\xi=-d\zeta(u)\) has a
meromorphic primitive at the origin; pulling that primitive
back along each ramified branch proves the vanishing of every
residue of \(\eta_0\). Its actual poles lie in
\(\pi^{-1}(O_E)\). No assumption on \(\pi(\infty)\) is needed.

At each pole away from infinity take the finite principal part
of a local primitive. These parts are rational over the residue
fields and Galois compatible. Choose a rational effective divisor
\(D\), disjoint from infinity, bounding their orders. For
\(M>2g(X)-2\), Serre duality gives
\(H^1(X,\mathcal O_X(M\infty))=0\). The exact sequence
\[
 0\longrightarrow\mathcal O_X(M\infty)
 \longrightarrow\mathcal O_X(D+M\infty)
 \longrightarrow\mathcal P_D\longrightarrow0
\]
then supplies \(G\in\mathbf Q(X)\) with those principal parts
and no other pole away from infinity. Thus
\[
 \phi=\eta_0-dG
\]
represents \(\eta_f^{\mathrm{alg}}\) and is regular away from
infinity. This is the weight-zero pole-relocation argument in
\citet[Theorem~5.5, author manuscript p.~24]{CandeloriGeometric2014},
applied on the given \(X_0(N)\).

The Tate curve with its cyclic subgroup scheme \(\mu_N\)
defines the rational cusp infinity and its width-one parameter
\(q\). Therefore
\[
 \phi=\varphi(q)\frac{dq}{q},\qquad
 \varphi(q)=\sum_{n\gg-\infty}d(n)q^n,\qquad
 d(n)\in\mathbf Q,\quad d(0)=0.
\]
The last equality expresses its zero residue. The function
\(\varphi\) is a weakly holomorphic weight-two form, with no
interior poles.

\paragraph{The harmonic primitive and its normalization.}
On \(X\setminus\{\infty\}\) the closed smooth differential
\[
 a\omega_f+b\overline{\omega_f}-\phi
\]
has zero cohomology class. Its compact-curve periods vanish
by the Hodge decomposition, and its period at infinity
vanishes by the residue calculation. Thus path integration
from a basepoint gives a single-valued smooth function \(F\)
with
\[
 dF=a\omega_f+b\overline{\omega_f}-\phi.
\]
This is exactly the weight-zero construction
\citep[(6.5), author manuscript p.~28]{CandeloriGeometric2014}.
Its additive constant prescribes \(\kappa\).

On the upper half-plane, \(q=e^{2\pi i\tau}\), so
\[
 \partial_\tau F=2\pi i(af-\varphi),\qquad
 \partial_{\overline\tau}F=-2\pi i\,b\,\overline f.
\]
The function is invariant under \(\Gamma_0(N)\), and its mixed
derivative vanishes. At infinity its holomorphic part has a
finite polar part and no logarithm; at other cusps the
differentials are regular and their primitives are a constant
plus decaying terms. Hence it is a weight-zero harmonic weak
Maass form.

The normalized cup pairing gives
\[
 \langle\omega_f,\overline{\omega_f}\rangle_X=-4\pi(f,f),\qquad
 (f,f)=\int_{\Gamma_0(N)\backslash\mathfrak H}
          |f(\tau)|^2\,d(\operatorname{Re}\tau)\,
                         d(\operatorname{Im}\tau).
\]
Indeed \(d\tau\wedge d\overline\tau=-2i\,dx\wedge dy\).
Cup-duality gives \(b=-1/(4\pi(f,f))\), and therefore
\[
 \xi_0F
 =2i\,\overline{\partial_{\overline\tau}F}
 =-4\pi\overline b\,f=\frac f{(f,f)}.
\]
This is the normalization of
\citet[Proposition~6.2, author manuscript pp.~28--29]
{CandeloriGeometric2014}.

\paragraph{Every coefficient and the recovery of \(h\).}
Put
\[
 \varepsilon(q)=\sum_{n\ge1}\frac{b(n)}nq^n,\qquad
 d\varepsilon=\omega_f,
\]
and extend \(b(n)=0\) for \(n\le0\). The nonholomorphic part,
chosen with zero constant term, is
\[
 F^-=b\,\overline{\varepsilon(q)}.
\]
It is the usual weight-zero expansion, since
\(\overline q^{\,n}=\Gamma(1,4\pi n\,\operatorname{Im}\tau)q^{-n}\).
The holomorphic coefficients satisfy
\[
 q\frac{dF^+}{dq}=af-\varphi,\qquad
 c^+(n)=\frac{a\,b(n)-d(n)}n\quad(n\ne0),\qquad
 c^+(0)=\kappa.
\]
This also recovers the primary formula
\citep[(6.6), author manuscript p.~30]{CandeloriGeometric2014}.
Because \(b(1)=1\), the inverse coefficient map is
\[
 a=c^+(1)+d(1),\qquad
 h=-\frac d{m^2}\bigl(c^+(1)+d(1)\bigr).
\]
Every nonconstant coefficient belongs to \(\mathbf Q(h)\),
and the displayed inverse recovers \(h\) from one of them.
Including the constant coefficient therefore gives exactly
\(\mathbf Q(h,\kappa)\), proving all the asserted algebraicity
and coefficient-field conclusions.

\paragraph{Representative changes and the exact primary level.}
For another rational representative \(\phi'\) of the same
class, regular away from infinity, the second-kind description
of de Rham cohomology gives
\(\phi'-\phi=dR\) with \(R\in\mathbf Q(X)\).
A pole of \(R\) would give a pole of \(dR\), so \(R\) is
regular away from infinity. Write \(R(q)=\sum r(n)q^n\).
For the same prescribed constant coefficient, the inverse maps
are
\[
 F'=F-R+r(0),\qquad F=F'+R-r(0).
\]
Thus nonconstant coefficients change only by rational numbers,
and the coefficient-field conclusion holds for every rational
representative in the construction.

The primary source uses the arithmetic model \(X_1^\mu(N)\)
classifying injections \(\iota:\mu_N\hookrightarrow E[N]\)
\citep[(2.1)--(2.4) and Remark~2.1, author manuscript pp.~5--6]
{CandeloriGeometric2014}. Its exact forgetful map is
\[
 \rho:X_1^\mu(N)\longrightarrow X_0(N),\qquad
 (E,\iota)\longmapsto(E,\iota(\mu_N)).
\]
Over \(\mathbf Q(\zeta_N)\), its identification with the
point model is
\[
 (E,\iota)\longmapsto(E,\iota(\zeta_N)),\qquad
 (E,P)\longmapsto
    (E,\iota_P:\zeta_N^j\longmapsto[j]P).
\]
These maps are inverse and have the same cyclic subgroup
after forgetting the injection. Let \(\nu=\deg\rho\).
The cup-dual data upstairs are
\[
 \omega_{f,1}=\rho^*\omega_f,\quad
 \eta_{f,1}^{\mathrm{alg}}=\nu^{-1}\rho^*\eta_f^{\mathrm{alg}},
 \quad
 a_1=a/\nu,\quad b_1=b/\nu.
\]
With
\[
 \phi_1=\nu^{-1}\rho^*\phi,\qquad
 F_1=\nu^{-1}\rho^*F,
\]
the differential identity is preserved exactly. The form
\(\phi_1\) can have poles at several cusps over infinity.
The selected arithmetic cusp \(\infty_1\) is rational, supplied
by \(\mu_N\subset\mathbf G_m\) in the Tate curve. Repeating the
rational pole-relocation argument gives
\[
 R_1\in\mathbf Q(X_1^\mu(N)),\qquad
 \phi_1'=\phi_1-dR_1
\]
regular away from \(\infty_1\). If \(r_1(0)\) is the rational
Laurent constant of \(R_1\) there, the associated primary
primitive and its inverse are
\[
 F_1'=F_1+R_1-r_1(0),\qquad
 F_1=F_1'-R_1+r_1(0).
\]
In particular
\[
 \rho^*F=\nu\bigl(F_1'-R_1+r_1(0)\bigr).
\]
The chosen Tate parameter is unchanged by forgetting the
injection; these rational corrections preserve the computed
coefficient field. Finally
\((f,f)_{\Gamma_1}=\nu(f,f)_{\Gamma_0}\), so the shadow
normalization also agrees. All degree, polar and constant
changes in the primary comparison are thereby explicit.
\end{proof}

\subsection{Ordinary corrections and a CM denominator example}

\begin{proposition}[Ordinary bounded denominators and the CM example]
\label{prop:ordinary-denominator}
Let \(f(q)=\sum_{n\ge1}b(n)q^n\) be a normalized rational
weight-two newform associated with an elliptic curve over
\(\mathbf Q\), and put
\[
 \varepsilon(q)=\sum_{n\ge1}\frac{b(n)}n q^n.
\]
Use the period lattice \(\Lambda_f\) in Guerzhoy's construction,
with its differential scale \(dx/y=du\), and let \(\zeta\)
be its normalized Weierstrass zeta function.
Map the coefficients of \(\zeta(\varepsilon)\) and
\(\varepsilon\) separately from \(\mathbf Q\) to
\(\mathbf C_p\), and for \(a\in\mathbf C_p\) put
\[
 Z_a(q)=\zeta(\varepsilon(q))-a\varepsilon(q)
\]
For every good ordinary prime outside a finite exceptional set,
there is a unique \(\lambda_p\in\mathbf Z_p\) such that, for all
\(a\in\mathbf C_p\),
\[
 \inf_n v_p([q^n]Z_a)>-\infty
       \quad\Longleftrightarrow\quad a=\lambda_p.
\]
Here \(v_p(p)=1\). More precisely, for \(a\ne\lambda_p\) and every
integer \(m\ge0\) satisfying \(m>v_p(a-\lambda_p)\),
\[
 v_p([q^{p^m}]Z_a)=v_p(a-\lambda_p)-m.
\]

Algebraicity of the actual complex splitting coefficient \(h\)
does not force bounded coefficients in an integral algebraic
formal parameter. On
\[
 E_0:\ y^2=4x^3-4x,\qquad \omega=dx/y,
\]
one has \(h=0\). Put \(t=-2x/y\), and let \(u(t)\) be the
formal logarithm for \(\omega\), with \(u(0)=0\). Then
\[
 \zeta(u(t))=\frac1t-\frac12\sum_{n\ge1}
     \frac{(-1)^n\binom{2n}{n}}{4n-1}t^{4n-1}.
\]
For every \(r\ge0\), with
\[
 n_r=\frac{3^{2r+1}+1}{4},
\]
the coefficient of \(t^{3^{2r+1}}\) has \(3\)-adic valuation
\(-r-1\). The parameter \(t\) is integral with unit linear
term at three, and the failure of boundedness persists under
every integral change of formal parameter with unit linear
coefficient.
\end{proposition}

\sourcecredit{The integral ordinary correction is \citet[Theorem~2, pp.~4--5; proof on pp.~5--7]{GuerzhoyAdele2014}, with its finite exceptional set of primes. The proof below retains the exact lattice and differential maps, proves uniqueness for every scalar in \(\mathbf C_p\), and derives the full formal-coordinate series and valuations.}

\begin{proof}\label{proof:ordinary-denominator}
The human integral correction gives existence. The Hecke recurrence
then exhibits an explicit coefficient sequence detecting every different
scalar. For the CM curve, its actual order-four automorphism determines
\(h\); the inverse formal-coordinate maps give the full Laurent series,
and the base-three digits give every valuation in the asserted sequence.
Finally, inverse integral substitutions establish the coordinate claim.

The Fourier coefficients \(b(n)\) are integers. Indeed, the
associated elliptic curve has integral reciprocal Euler factors:
at a good prime the factor is
\((1-b(p)T+pT^2)^{-1}\), with
\(b(p)=p+1-\#E(\mathbf F_p)\), and the bad factors have integral
coefficients as well. Equality of the associated \(L\)-series
therefore gives \(b(n)\in\mathbf Z\).
Thus the coefficient hypotheses are precisely those of the cited
human theorem.

To fix every normalization, write \(q=e^{2\pi i\tau}\).
Guerzhoy's period lattice is the image of the period-increment map
\[
 \gamma\longmapsto
 \varepsilon(\gamma\tau)-\varepsilon(\tau),
 \qquad \gamma\in\Gamma_0(N).
\]
The map to its elliptic quotient and the Weierstrass map are
\[
 \tau\longmapsto[\varepsilon(\tau)]\in\mathbf C/\Lambda_f,
 \qquad
 [u]\longmapsto(\wp(u),\wp'(u)).
\]
In the differential coordinate \(dx/y=du\), direct differentiation
gives
\[
 d\varepsilon=f(q)\frac{dq}{q}
              =2\pi i f(\tau)\,d\tau.
\]
The invariants \(g_2(\Lambda_f),g_3(\Lambda_f)\) are rational.
The Laurent recurrence from the Weierstrass differential equation,
followed by \(\zeta'=-\wp\) and oddness, therefore gives
\(\zeta(u)\in\mathbf Q((u))\).
Since \(\varepsilon\in q\mathbf Q[[q]]\) has leading coefficient
one, its composition gives a well-defined element
\(\zeta(\varepsilon)\in\mathbf Q((q))\).
The maps
\[
 \mathbf Q((q))\longrightarrow\mathbf Q_p((q))
                         \longrightarrow\mathbf C_p((q))
\]
act on each coefficient. They define the series in the assertion
without a choice of a map from the entire complex field to
\(\mathbf C_p\).

\textbf{Existence with the stated exceptional primes.}\quad
Theorem~2 of \citet{GuerzhoyAdele2014} states that, outside
a finite set of primes, there exist
\[
 \lambda_p\in\mathbf Z_p,\qquad
 \mu_p\in p^{-1}\mathbf Z_p,
\]
with \(\mu_p=0\) when \(b(p)\not\equiv0\pmod p\), for which
\[
 \zeta(\varepsilon)-\lambda_p\varepsilon
                -\mu_p\varepsilon(q^p)\in\mathbf Z_p((q)).
\]
Enlarge that finite set by the bad-reduction primes and by
\(2,3\). At every remaining good ordinary prime,
\(b(p)\in\mathbf Z_p^\times\), so
\[
 Z_{\lambda_p}\in\mathbf Z_p((q)).
\]
This proves existence with exactly the finite-exception scope in
the statement.

For the coordinate comparison in the human proof, its formal
group \(D_f\) has logarithm \(\varepsilon(q)\), and the map to the
elliptic formal group is
\[
 t(q)=-\frac{2\wp(\varepsilon(q))}{\wp'(\varepsilon(q))}
       =q+O(q^2).
\]
Its reciprocal term is
\(\wp'(\varepsilon)/(2\wp(\varepsilon))=-1/t(q)\).
These are the exact maps and sign in the source's passage from
the formal de Rham module to its integral Laurent series.
The application here is of its proved Theorem~2.

\paragraph{Uniqueness over the entire field \(\mathbf C_p\).}
For \(p\nmid N\), the weight-two Hecke operator has the expression
\[
 (T_pf)(\tau)=p f(p\tau)
          +\frac1p\sum_{j=0}^{p-1}f((\tau+j)/p).
\]
The sum over \(j\) selects exactly the Fourier exponents divisible
by \(p\). Hence its coefficient at \(q^n\) is
\(b(pn)+p b(n/p)\), with \(b(n/p)=0\) when \(p\nmid n\).
Using \(T_pf=b(p)f\) yields
\[
 b(p^m)=b(p)b(p^{m-1})-p b(p^{m-2})\quad(m\ge2),
 \qquad b(p^0)=1.
\]
At an ordinary prime, induction gives
\[
 b(p^m)\equiv b(p)^m\pmod p,\qquad
 v_p(b(p^m))=0.
\]
Consequently
\[
 [q^{p^m}]\varepsilon=\frac{b(p^m)}{p^m},
 \qquad
 v_p([q^{p^m}]\varepsilon)=-m.
\]

For \(a\ne\lambda_p\), set \(d=a-\lambda_p\ne0\). The exact identity
\[
 Z_a=Z_{\lambda_p}-d\varepsilon
\]
compares a coefficient of valuation at least zero with a coefficient
of valuation \(v_p(d)-m\) at \(q^{p^m}\).
For every integer \(m\ge0\) satisfying \(m>v_p(d)\), the latter valuation is negative,
so the two summands cannot cancel it. The strong triangle law gives
\[
 v_p([q^{p^m}]Z_a)=v_p(d)-m\longrightarrow-\infty.
\]
For \(a=\lambda_p\), all coefficients are integral. This proves
both directions of the asserted equivalence and its full
\(\mathbf C_p\) quantifier.

\paragraph{The actual splitting coefficient of the CM example.}
The algebraic automorphism
\[
 \iota:E_0\longrightarrow E_0,\qquad
 (x,y)\longmapsto(-x,iy),\qquad O\longmapsto O
\]
has inverse \((x,y)\mapsto(-x,-iy)\) and satisfies
\[
 \iota^*(dx/y)=\frac{d(-x)}{iy}=i\,dx/y.
\]
Its lift to the universal cover fixing zero therefore has derivative
\(i\), and is exactly \(u\mapsto iu\); the inverse lift is
\(u\mapsto-iu\). In particular \(i\Lambda=\Lambda\), and
\[
 \wp(iu)=-\wp(u),\qquad \wp'(iu)=i\wp'(u).
\]
Since \(\zeta'=-\wp\), differentiation shows that
\(\zeta(iu)+i\zeta(u)\) is constant; oddness makes that constant zero.
Thus
\[
 \zeta(iu)=-i\zeta(u),\qquad
 \eta_{i\lambda}=-i\eta_\lambda.
\]
Substitute the actual relation
\(\eta_\lambda=h\lambda+c\overline\lambda\).
It gives
\[
 ih\lambda-ic\overline\lambda
   =-ih\lambda-ic\overline\lambda.
\]
For any nonzero period \(\lambda\), this implies \(h=0\).
The algebraic value is obtained in exactly the differential scale
specified in the statement.

\paragraph{The full formal series.}
The relation \(t=-2x/y\) gives \(y=-2x/t\), and substitution into
the cubic gives
\[
 t^2x^2-x-t^2=0.
\]
Let \(D(t)=\sqrt{1+4t^4}\) denote the square root with constant
coefficient one. The branch at the origin of the elliptic curve is
\[
 x(t)=\frac{1+D(t)}{2t^2},\qquad
 y(t)=-\frac{1+D(t)}{t^3}.
\]
These series satisfy the cubic, have leading terms
\(t^{-2},-2t^{-3}\), and recover \(t\) by the exact inverse
\(-2x(t)/y(t)=t\).
Differentiation gives
\[
 \frac{dx(t)}{y(t)}=\frac{dt}{D(t)}.
\]
The formal logarithm is therefore
\[
 u(t)=\int_0^t\frac{ds}{\sqrt{1+4s^4}},\qquad u'(0)=1.
\]
Its inverse is \(t(u)=-2\wp(u)/\wp'(u)\); the coordinate maps
satisfy
\[
 \wp(u(t))=x(t),\qquad \wp'(u(t))=y(t).
\]

The binomial expansion gives
\[
 D(t)^{-1}=\sum_{n\ge0}(-1)^n\binom{2n}{n}t^{4n},
 \qquad
 u(t)=\sum_{n\ge0}
      \frac{(-1)^n\binom{2n}{n}}{4n+1}t^{4n+1}.
\]
Using the exact derivative \(\zeta'=-\wp\), one obtains
\[
 \begin{split}
 \frac{d}{dt}\zeta(u(t))
   &=-\frac{x(t)}{D(t)}
     =-\frac{1+D(t)^{-1}}{2t^2}\\
   &=-\frac1{t^2}
      -\frac12\sum_{n\ge1}(-1)^n
             \binom{2n}{n}t^{4n-2}.
 \end{split}
\]
Integration produces the claimed series. Both \(u(t)\) and zeta
are odd, so the integration constant is zero.

\paragraph{The exact valuation sequence.}
For \(r\ge0\), the integer \(n_r\) in the statement satisfies
\(4n_r-1=3^{2r+1}\). The corresponding coefficient is
\[
 A_r=-\frac12\,
       \frac{(-1)^{n_r}\binom{2n_r}{n_r}}{3^{2r+1}}.
\]
Counting the multiples of successive powers of three in a factorial
gives
\[
 v_3(m!)=\sum_{j\ge1}\left\lfloor\frac m{3^j}\right\rfloor
        =\frac{m-s_3(m)}2,
\]
where \(s_3(m)\) is the sum of the base-three digits.
The exact expansions
\[
 n_r=1+2\sum_{j=0}^{r-1}3^{2j+1},\qquad
 2n_r=2+\sum_{j=1}^{2r}3^j
\]
have digit sums \(1+2r\) and \(2+2r\), respectively.
Therefore
\[
 v_3\binom{2n_r}{n_r}
   =\frac{2s_3(n_r)-s_3(2n_r)}2=r,
 \qquad
 v_3(A_r)=r-(2r+1)=-r-1.
\]
The empty sums include \(r=0\).
This sequence tends to minus infinity, although \(h=0\).

\paragraph{Integral parameter and the inverse substitution.}
Over \(\mathbf Z_3\), the exact inverse changes
\(Y=y/2\), \(y=2Y\) give the integral model
\[
 Y^2=x^3-x,\qquad \omega=dx/(2Y),\qquad t=-x/Y.
\]
Its discriminant is \(64\), a unit at three.
In the projective chart where the homogeneous \(Y\)-coordinate
is nonzero, put \(v=X/Y\), \(w=Z/Y\).
The equation is
\[
 w=v^3-vw^2.
\]
Substitution of \(v=-t\) gives
\[
 w+t^3-tw^2=0.
\]
The derivative with respect to \(w\) at zero is one.
Coefficient recursion therefore gives a unique
\(w(t)\in t^3\mathbf Z_3[[t]]\), with leading coefficient \(-1\),
and identifies the completion along \(O\) with
\(\mathbf Z_3[[t]]\). Explicitly,
\[
 w(t)=-\frac{2t^3}{1+\sqrt{1+4t^4}},\qquad
 v=-t,\qquad x=v/w,\quad Y=1/w.
\]
The square root and the reciprocal of its displayed unit
denominator are integral at three.

For another integral parameter with unit linear coefficient, write
\[
 s=\phi(t)\in t\mathbf Z_3[[t]],\qquad
 \phi'(0)\in\mathbf Z_3^\times.
\]
Successive coefficient equations give its inverse
\(t=\psi(s)\in s\mathbf Z_3[[s]]\).
The substitution maps
\[
 G(t)\longmapsto G(\psi(s)),\qquad
 H(s)\longmapsto H(\phi(t))
\]
are inverse homomorphisms on formal Laurent series with finitely
many negative exponents. If the coefficients of \(G\) have a common
lower valuation bound, the coefficients of \(G(\psi(s))\) have
the same bound: each coefficient is a finite sum, and all coefficients
of the unit factors in \(\psi(s)^n\) are integral for every integer
\(n\), including negative \(n\).
The inverse substitution proves the converse.
Thus the unbounded valuations above persist under every such
change of integral formal parameter. This proves the complete
counterexample in its stated coordinate scope.
\end{proof}

\subsection{Abelian lifts: finite levels, formal systems, and the algebraic image}
\label{sec:abelian-lift-corrected-equivalence}

We work with \(p>2\), \(k=\mathbf F_q\), \(W=W(k)\),
\(W_n=W/p^nW\), and \(K=\operatorname{Frac}(W)\).
For an abelian variety \(A/k\) of dimension \(g\), we put
\[
 M_A=H^1_{\mathrm{cris}}(A/W),\qquad
 \omega_A=H^0(A,\Omega^1_{A/k})\subset M_A/pM_A.
\]
We use the contravariant crystalline convention.  The comparison with
the Dieudonn\'e crystal of \(A[p^\infty]\) identifies the maps by
\[
 h^*=\mathbb D\bigl(h[p^\infty]\bigr)
 \quad\text{for }h:A\longrightarrow B.
\]
Thus all arrows below remain actual homomorphisms of abelian varieties.
The comparison and its Hodge compatibility are
\cite[\S 3, Proposition 2, p.~27]{PeriodBerthelotMessingCrystalline1979};
the conversion from Messing's universal-extension convention is given
in \cite[\S 4.4, pp.~31--32]{PeriodBerthelotMessingCrystalline1979}.

We denote by \(\mathcal C_n\) the category whose objects are pairs
\((A,N_n)\), where \(N_n\subset M_A/p^nM_A\) is a rank-\(g\) direct
summand reducing to \(\omega_A\).  An arrow
\((A,N_{A,n})\longrightarrow(B,N_{B,n})\) is a homomorphism
\(h:A\to B\) over \(k\) satisfying \(h^*N_{B,n}\subseteq N_{A,n}\).
We define \(\mathcal C\) by replacing \(M_A/p^nM_A\) with \(M_A\).
We denote by \(\mathcal A_{\mathrm{for}}\) the category of compatible
systems of abelian schemes over the \(W_n\), with compatible
homomorphisms.  Its formal scheme realization is obtained by taking
the inverse limit of the structure sheaves on the common special-fiber
topological space; its inverse is reduction modulo \(p^n\).

The Poincar\'e crystalline duality isomorphism, on underlying
\(W\)-modules, is
\begin{equation}
 \delta_A:M_{A^\vee}\xrightarrow{\ \sim\ }M_A^*,
 \qquad M_A^*=\operatorname{Hom}_W(M_A,W).
 \label{eq:abelian-lift-duality}
\end{equation}
For a direct summand \(N\subset M_A\), we set
\begin{equation}
 \operatorname{Ann}(N)=\{\ell\in M_A^*:\ell(N)=0\},
 \qquad N^\sharp=\delta_A^{-1}\operatorname{Ann}(N).
 \label{eq:abelian-lift-dual-filtration}
\end{equation}
We define the full subcategory \(\mathcal C^{\mathrm{pol}}\subset
\mathcal C\) by the condition
\begin{equation}
 \text{there is a \(k\)-polarization }\lambda:A\longrightarrow A^\vee
 \text{ such that }\lambda^*(N^\sharp)\subseteq N.
 \label{eq:abelian-lift-polarization-condition}
\end{equation}
A choice of \(\lambda\) is not part of the object.  In particular,
the arrows in this full subcategory are precisely the arrows already
specified in \(\mathcal C\).

\begin{theorem}[Exact abelian-lifting equivalences]
\label{thm:abelian-lift-exact-image}
We obtain the following statements in every dimension.
\begin{enumerate}
 \item Reduction and crystalline evaluation induce equivalences
 \[
  \Phi_n:\operatorname{AbSch}(W_n)\xrightarrow{\ \sim\ }\mathcal C_n
  \quad(n\geq 1),
  \qquad
  \Phi_{\mathrm{for}}:\mathcal A_{\mathrm{for}}
       \xrightarrow{\ \sim\ }\mathcal C.
 \]
 \item The corresponding functor
 \(\Phi_{\mathrm{alg}}:\operatorname{AbSch}(W)\to\mathcal C\)
 is fully faithful, with essential image exactly
 \(\mathcal C^{\mathrm{pol}}\).  Consequently,
 \[
  \operatorname{AbSch}(W)\simeq\mathcal C^{\mathrm{pol}}.
 \]
 \item The categories \(\mathcal C^{\mathrm{pol}}\) and
 \(\mathcal C\) have the same objects in dimensions zero and one.
 \item For every fixed \(A/k\) of dimension \(g\geq2\), we construct
 a direct-summand Hodge lift \(N\subset M_A\) outside
 \(\mathcal C^{\mathrm{pol}}\).  More precisely, every residue ball
 in the graph coordinates
 \eqref{eq:abelian-lift-graph-chart} contains such a lift.
\end{enumerate}
For a polarization \(\lambda\), put
\[
 L_\lambda=\lambda^*\delta_A^{-1}:M_A^*\longrightarrow M_A,
 \qquad
 \beta_\lambda(x,y)=\bigl(L_{\lambda,K}^{-1}x\bigr)(y).
\]
The map \(L_{\lambda,K}\) is invertible and \(\beta_\lambda\)
is alternating and nondegenerate.  The integral condition
\eqref{eq:abelian-lift-polarization-condition} for this \(\lambda\)
is equivalent to
\begin{equation}
 \beta_\lambda(N_K,N_K)=0,\qquad N_K=N\otimes_WK.
 \label{eq:abelian-lift-isotropy}
\end{equation}
This equivalence includes polarizations whose degree is divisible
by \(p\).
\end{theorem}

\begin{proof}
\label{proof:abelian-lift-exact-image}
\textbf{Proof outline.}
We first construct the finite inverse from the Grothendieck--Messing
and Serre--Tate equivalences, and then assemble its compatible
reductions.  We identify the dual filtration through the Poincar\'e
map.  A filtration-compatible polarization supplies a specific
compatible ample system, which algebraizes the formal object.
The proper formal Hom theorem supplies the inverse on arrows.
Finally, we construct filtrations violating every polarization
condition by nested residue classes.

\paragraph{The finite inverse.}
The ideal \(pW_n\) has the canonical divided powers
\[
 \gamma_m(pa)=\frac{p^ma^m}{m!}.
\]
They descend from \(W\), since
\(v_p(\gamma_m(p^na))\geq nm-v_p(m!)\geq n\) for \(m\geq1\).
Moreover,
\[
 v_p(m!)=\sum_{j\geq1}\left\lfloor\frac m{p^j}\right\rfloor
       \leq \frac m{p-1}.
\]
A product of divided powers of total divided-power degree \(d\)
therefore has valuation at least
\((p-2)d/(p-1)\).  Its image in \(W_n\) vanishes for all sufficiently
large \(d\).  This verifies the nilpotence required by
\cite[V.1.6 and V.1.10, pp.~150--151 and 157--158]{PeriodMessingCrystals1972}.
Local liftability of \(A[p^\infty]\) is supplied there by IV.2.8.1
and V.2.0.

For an abelian scheme \(\mathcal A_n/W_n\), crystalline evaluation
gives the natural comparison
\[
 \iota_{\mathcal A_n}:M_{\mathcal A_n\otimes k}/p^n
       \xrightarrow{\ \sim\ }H^1_{\mathrm{dR}}(\mathcal A_n/W_n).
\]
We define the object and arrow maps by
\[
 \Phi_n(\mathcal A_n)=
 \left(\mathcal A_n\otimes k,\,
       \iota_{\mathcal A_n}^{-1}
          H^0(\mathcal A_n,\Omega^1_{\mathcal A_n/W_n})\right),
 \qquad \Phi_n(f)=f\otimes k.
\]
We choose the quasi-inverses in the two primary equivalences and set
\[
 G_n=\operatorname{GM}^{-1}_n(A[p^\infty],N_n),
 \qquad
 I_n(A,N_n)=\operatorname{ST}^{-1}_n(A,G_n).
\]
Here the crystalline comparison above and Cartier duality convert
Messing's convention to the specified contravariant convention.
The Serre--Tate inverse is the inverse on a pair consisting of
the special abelian variety and the marked Barsotti--Tate lift;
see \cite[V.2.3, pp.~165--171]{PeriodMessingCrystals1972}.

For an arrow \(h:(A,N_{A,n})\to(B,N_{B,n})\), the filtration
inclusion gives the unique homomorphism
\(g_n:G_{A,n}\to G_{B,n}\) lifting \(h[p^\infty]\).  We put
\[
 I_n(h)=\operatorname{ST}^{-1}_n(h,g_n).
\]
The uniqueness statements show that this assignment preserves
identities and composition.  The specified special-fiber marking
gives \(\Phi_n I_n\simeq\mathrm{id}\).  The unique lift of the
identity on the special fiber and the comparison on
Barsotti--Tate groups gives \(I_n\Phi_n\simeq\mathrm{id}\).
In particular, reduction has the exact inverse just displayed in
\begin{equation}
 \operatorname{Hom}_{W_n}(\mathcal A_n,\mathcal B_n)
 \xrightarrow{\ \sim\ }
 \{h\in\operatorname{Hom}_k(A,B):
                  h^*N_{B,n}\subseteq N_{A,n}\}.
 \label{eq:abelian-lift-finite-hom}
\end{equation}

\paragraph{The formal inverse.}
For \((A,N)\in\mathcal C\), we define
\begin{equation}
 I_{\mathrm{for}}(A,N)
       =\bigl(I_n(A,N/p^nN)\bigr)_{n\geq1},
 \qquad I_{\mathrm{for}}(h)=\bigl(I_n(h)\bigr)_{n\geq1}.
 \label{eq:abelian-lift-formal-inverse}
\end{equation}
The unique lifts of the identity on \(A\) identify each reduction
of \(I_{n+1}\) with \(I_n\); uniqueness also verifies compatibility
of these identifications.  Conversely, we take the inverse limit
of the Hodge summands of a compatible system.

We verify directly that this limit is a direct summand.  Choose
\(M_A=E\oplus F\), with both summands free of rank \(g\) and
\(E/pE=\omega_A\).  The projection of every \(N_n\) onto
\(E/p^nE\) is an isomorphism, since its reduction modulo \(p\)
is an isomorphism of free modules of equal rank.  Thus
\[
 N_n=\operatorname{graph}(S_n),\qquad
 S_n:E/p^nE\longrightarrow F/p^nF,\qquad S_n\bmod p=0.
\]
Compatibility gives \(S=\varprojlim_n S_n\) and
\(N=\operatorname{graph}(S)\), with \(M_A=N\oplus F\).
These constructions are inverse on objects.  On arrows we use
\[
 h^*N_B\subseteq N_A
 \quad\Longleftrightarrow\quad
 h^*(N_B/p^nN_B)\subseteq N_A/p^nN_A
 \text{ for every }n.
\]
For the reverse implication, the image in the free quotient
\(M_A/N_A\) lies in every \(p^n(M_A/N_A)\) and hence vanishes.
The finite natural inverse isomorphisms therefore assemble into
the formal natural inverse isomorphisms.  This also identifies
the maps underlying \cite[V.3.2, pp.~171--172]{PeriodMessingCrystals1972}.

The associated Barsotti--Tate group can be recovered over \(W\)
itself.  For every \(r\geq1\), let
\[
 H_r=\varprojlim_n\Gamma(G_n[p^r],\mathcal O),
 \qquad G[p^r]=\operatorname{Spec}(H_r),
 \qquad G=\varinjlim_rG[p^r].
\]
The modules \(H_r\) are finite free of rank \(p^{2gr}\).
Their Hopf operations and transition maps are the corresponding
limits.  Finite freeness and reduction modulo every \(p^n\)
verify the finite-flat and Barsotti--Tate identities.  Reduction
recovers the original Hopf algebras and their maps, so this
construction has the asserted reduction inverse.

\paragraph{Duality and the integral polarization equation.}
The Hodge compatibility of
\cite[\S 5.1, equations (5.2)--(5.3), p.~32, and \S 5.2,
pp.~33--34]{PeriodBerthelotMessingCrystalline1979}
identifies the dual formal object with
\[
 I_{\mathrm{for}}(A,N)^\vee
       \simeq I_{\mathrm{for}}(A^\vee,N^\sharp).
\]
Biduality and
\(\operatorname{Ann}(\operatorname{Ann}(N))=N\) give the
inverse on objects.  For \(h:A\to B\), naturality gives
\begin{equation}
 \delta_B\circ(h^\vee)^*=(h^*)^*\circ\delta_A.
 \label{eq:abelian-lift-dual-arrow}
\end{equation}
It follows by evaluating a functional on \(h^*N_B\) that
\((h^\vee)^*N_A^\sharp\subseteq N_B^\sharp\).  This gives
the duality map on arrows and its bidual inverse.

A polarization is an isogeny.  Multiplication by a positive
integer annihilating its kernel factors through it, giving its
inverse after tensoring homomorphisms with \(\mathbf Q\);
see \cite[I, Remark 8.6, p.~36]{PeriodMilneAV2008}.
Consequently \(L_{\lambda,K}\) is invertible.
We also specify the alternating sign.  Interchanging the factors
identifies the two Poincar\'e bundles.  On the mixed
degree-one component of their first Chern classes, this interchange
has sign \(-1\).  Under the canonical bidual identification we
therefore have
\[
 \delta_{A^\vee}=-\delta_A^*.
\]
The Poincar\'e identification under interchange and the symmetry
of a polarization are recorded in
\cite[\S 1.3.2, p.~27]{PeriodLanArithmeticCompactifications2021}.
Applying \eqref{eq:abelian-lift-dual-arrow} to
\(\lambda=\lambda^\vee\) gives
\[
 -\delta_A^*\lambda^*=(\lambda^*)^*\delta_A,\qquad
 L_\lambda^*=-L_\lambda.
\]
Hence \(\beta_\lambda(x,y)=(L_{\lambda,K}^{-1}x)(y)\)
is nondegenerate and alternating.

The integral filtration equation for \(\lambda\) is
\(L_\lambda(\operatorname{Ann}N)\subseteq N\).
After tensoring with \(K\), its two sides have dimension \(g\),
so it is equivalent to
\[
 L_{\lambda,K}(\operatorname{Ann}N_K)=N_K,
 \qquad L_{\lambda,K}^{-1}(N_K)=\operatorname{Ann}N_K.
\]
The last equality is exactly
\eqref{eq:abelian-lift-isotropy}.  Conversely, that equality
over \(K\) gives the integral inclusion because
\[
 L_\lambda(\operatorname{Ann}N)\subset M_A,
 \qquad M_A\cap N_K=N.
\]
The latter equality follows from the direct-summand decomposition
of \(N\).  We have thus proved the integral and rational
equivalence without inverting \(\deg(\lambda)\) in the
integral condition.

\paragraph{The algebraic image and its object inverse.}
The base \(\operatorname{Spec}(W)\) is noetherian and normal.
Every abelian scheme over it admits a relatively ample invertible
sheaf by the normal-base quasi-projectivity statement in
\cite[Remark 3.3.3.9, p.~71]{PeriodLanArithmeticCompactifications2021},
where the result is attributed to Grothendieck in Raynaud,
XI.1.13.  Properness makes this a projective presentation.
The associated polarization reduces to a \(k\)-polarization,
and functoriality for its de Rham pullback gives
\eqref{eq:abelian-lift-polarization-condition}.
Thus every algebraic object belongs to \(\mathcal C^{\mathrm{pol}}\).
An isomorphism \(h:A\to B\) transports a polarization by
\(\lambda_B\mapsto h^\vee\lambda_Bh\), and
\eqref{eq:abelian-lift-dual-arrow} transports its filtration
equation.  The criterion therefore also describes objects up to
isomorphism in \(\mathcal C\).

Now take an object of \(\mathcal C^{\mathrm{pol}}\) and a polarization
\(\lambda\) occurring in its defining condition.
The finite Hom inverse gives compatible homomorphisms
\[
 \lambda_n:\mathcal A_n\longrightarrow\mathcal A_n^\vee,
 \qquad
 (\mathcal A_n)_n=I_{\mathrm{for}}(A,N).
\]
Each \(\lambda_n\) equals its dual, by uniqueness of the lift of
the symmetric special-fiber homomorphism.  Its geometric fiber
is the polarization \(\lambda\).  Thus it is a polarization in
the fiberwise sense of
\cite[Proposition 1.3.2.15, p.~27]{PeriodLanArithmeticCompactifications2021}.
For the rigidified Poincar\'e bundle \(\mathcal P_n\), define
\begin{equation}
 \mathcal L_n=(\mathrm{id}_{\mathcal A_n},\lambda_n)^*\mathcal P_n,
 \qquad
 \phi_{\mathcal L_n}=\lambda_n+\lambda_n^\vee=2\lambda_n.
 \label{eq:abelian-lift-poincare-line-bundle}
\end{equation}
The universal rigidification gives compatible base-change
identifications for the \(\mathcal L_n\), and \(\mathcal L_1\)
is ample.  These are the actual compatible line bundles used in
\cite[Proposition 2.3.2.1, p.~58]{PeriodLanArithmeticCompactifications2021}.

We apply \cite[III\(_1\), Theorem 5.4.5, pp.~157--158]{PeriodEGAIII1}
to this formal scheme and formal invertible sheaf.
The object construction chooses a sufficiently positive power
of the sheaf and finitely many sections giving a formal closed
immersion into projective space, algebraizes its coherent ideal,
and takes the closed subscheme defined by that ideal.
The result is a projective \(W\)-scheme \(X\) with the specified
completion.  The formal multiplication, identity, and inverse
algebraize by
\cite[III\(_1\), Theorem 5.4.1, pp.~156--157]{PeriodEGAIII1}.
Injectivity in that theorem proves their group identities.
The finite-level smoothness gives smoothness along the special
fiber by the local flatness and smoothness criteria.  The
complement of the smooth locus is closed; its proper image
cannot be a nonempty closed subset of \(\operatorname{Spec}(W)\)
avoiding the closed point.  Thus \(X/W\) is smooth.
Its geometric fibers are connected, as follows from the finite
\'etale sheaf of components for a proper smooth scheme and the
connected special fiber.  We obtain an abelian scheme
\(I_{\mathrm{alg}}(A,N)\).

Different projective embeddings, and different polarizations
used in this construction, produce the same prescribed formal
object.  The formal identity algebraizes uniquely by
Theorem 5.4.1, yielding the specified isomorphism between the
outputs.  Reduction and evaluation give
\(\Phi_{\mathrm{alg}}I_{\mathrm{alg}}(A,N)\simeq(A,N)\).

\paragraph{The algebraic inverse on arrows.}
For given abelian schemes \(\mathcal A,\mathcal B\) over \(W\),
a homomorphism \(h:A\to B\) satisfying \(h^*N_B\subseteq N_A\)
has the unique compatible finite lifts \(I_n(h)\).
Let \(\widehat h\) be their formal limit.  The proper formal
Hom theorem algebraizes it uniquely.  Concretely, for the
algebraized formal graph
\(\Gamma\subset\mathcal A\times_W\mathcal B\), we have
\begin{equation}
 h_W=\operatorname{pr}_{\mathcal B}|_\Gamma
       \circ\bigl(\operatorname{pr}_{\mathcal A}|_\Gamma\bigr)^{-1}.
 \label{eq:abelian-lift-algebraic-arrow-inverse}
\end{equation}
The first projection is an isomorphism, as in the graph proof
of EGA III\(_1\), Theorem 5.4.1.  The group identities follow by
its injectivity on Hom sets.  Reduction and this construction
are inverse, so
\begin{equation}
 \operatorname{Hom}_W(\mathcal A,\mathcal B)
 \xrightarrow{\ \sim\ }
 \{h\in\operatorname{Hom}_k(A,B):h^*N_B\subseteq N_A\},
 \qquad f\longmapsto f\otimes k.
 \label{eq:abelian-lift-hom-bijection}
\end{equation}
The unit and counit of the algebraic equivalence are the unique
algebraizations of the formal unit and counit.  This proves
full faithfulness and the exact essential image.

\paragraph{Dimensions zero and one.}
For dimension zero we have the trivial abelian scheme
\(\operatorname{Spec}(W)\) and the zero module.
For an elliptic curve, its origin divisor gives its canonical
principal polarization.  Every rank-one subspace of the
associated two-dimensional alternating \(K\)-space is isotropic:
for a generator \(v\), alternation gives
\(\beta(av,bv)=ab\beta(v,v)=0\).
The integral equivalence already proved shows that every
Hodge lift satisfies
\eqref{eq:abelian-lift-polarization-condition}.

\paragraph{A construction in every dimension at least two.}
Fix \(A/k\) of dimension \(g\geq2\), and choose a basis
\(e_1,\ldots,e_g,f_1,\ldots,f_g\) of \(M_A\) with the reductions
of the \(e_i\) spanning \(\omega_A\).
Set \(E=\sum_iWe_i\) and \(F=\sum_jWf_j\).  For
\(T=(t_{ji})\in M_g(W)\), define
\begin{equation}
 v_i(T)=e_i+p\sum_{j=1}^gt_{ji}f_j,\qquad
 N_T=\sum_{i=1}^gWv_i(T).
 \label{eq:abelian-lift-graph-chart}
\end{equation}
Projection identifies \(N_T\) with \(E\), so \(M_A=N_T\oplus F\).
Conversely, for every Hodge lift \(N\), the inverse chart is
\[
 N\longmapsto \frac1p\,\pi_F\circ(\pi_E|_N)^{-1}.
\]
The numerator is divisible by \(p\), and \(W\) is torsion free;
this is the unique inverse matrix.  Thus these are actual
mutually inverse coordinates on all the lifted direct summands.

For each \(k\)-polarization \(\lambda\), put
\begin{equation}
 q_\lambda(T)=\beta_\lambda(v_1(T),v_2(T))
       \in K[t_{11},\ldots,t_{gg}].
 \label{eq:abelian-lift-polynomial-obstruction}
\end{equation}
We prove that \(q_\lambda\) is nonzero.  Its expansion is
\[
 \begin{aligned}
 q_\lambda(T)={}&\beta_\lambda(e_1,e_2)
  +p\sum_b t_{b2}\beta_\lambda(e_1,f_b)
  +p\sum_a t_{a1}\beta_\lambda(f_a,e_2)\\
 &+p^2\sum_{a,b}t_{a1}t_{b2}\beta_\lambda(f_a,f_b).
 \end{aligned}
\]
Vanishing of every quadratic coefficient would give
\(\beta_\lambda(F_K,F_K)=0\).  Nondegeneracy and
\(\dim F_K=g\) then give \(F_K^{\perp_{\beta_\lambda}}=F_K\).
Vanishing of the coefficients of \(t_{b2}\) would put
\(e_1\) in this same \(F_K\), contradicting the basis.
We have proved \(q_\lambda\neq0\).
Every filtration compatible with \(\lambda\) lies in its zero
set by \eqref{eq:abelian-lift-isotropy}.

There are countably many \(k\)-homomorphisms \(A\to A^\vee\):
on finite affine refinements a map is described by finitely
many elements of coordinate rings of finite type over the
finite field.  These rings, the principal-open refinements,
and their finite descriptions form countable sets.
We enumerate all \(k\)-polarizations as
\(\lambda_1,\lambda_2,\ldots\), allowing repetitions.
The set is nonempty by projectivity over \(k\);
see \cite[I, Theorem 6.4 and Proposition 6.6,
pp.~29--31]{PeriodMilneAV2008}.
Choose integers \(d_i\geq0\) such that
\[
 Q_i=p^{d_i}q_{\lambda_i}\in W[t_{11},\ldots,t_{gg}].
\]
Each \(Q_i\) remains nonzero.

A nonzero polynomial over \(K\) cannot vanish on a product of
infinite one-variable residue balls: the one-variable assertion
is the finite root bound, and induction on the number of
variables proves the assertion by expanding in the last
variable.  Start with any specified residue ball
\(B_0=T_0+p^{r_0}M_g(W)\).
Fix an order on the Teichm\"uller representatives of \(k\)
and hence on residue matrices.  Recursively choose \(r_i>r_{i-1}\),
with \(r_i\geq i\), and a residue representative \(T_i\) such that
\[
 B_i=T_i+p^{r_i}M_g(W)\subset B_{i-1},
 \qquad Q_i(T_i)\not\equiv0\pmod{p^{r_i}}.
\]
This finite-residue search terminates: we first choose a point
of \(B_{i-1}\) where \(Q_i\) is nonzero and then choose \(r_i\)
larger than its finite valuation.  Taking the first admissible
pair in increasing \(r_i\) and then in the fixed digit order
makes the recursion definite.  Integral polynomial evaluation
is constant modulo \(p^{r_i}\) on \(B_i\).
Completeness gives a unique matrix \(T_\infty\) in all the
nested balls.  For every \(i\),
\[
 Q_i(T_\infty)\equiv Q_i(T_i)\not\equiv0\pmod{p^{r_i}}.
\]
Therefore \(q_{\lambda_i}(T_\infty)\neq0\) for every
\(k\)-polarization, and \(N_{T_\infty}\) violates the exact
algebraic image criterion.  Since \(B_0\) was arbitrary, this
also proves the asserted residue-ball statement.
\end{proof}

\begin{example}[An explicit obstruction over \(\mathbf F_5\)]
\label{ex:abelian-lift-f5-obstruction}
We take
\[
 E_1:y^2=x^3-x,\qquad E_2:y^2=x^3+x+1,\qquad
 A=E_1\times E_2
\]
over \(k=\mathbf F_5\), and \(W=\mathbf Z_5\).
There is a basis \(e_1,f_1,e_2,f_2\) of
\(M_A=M_{E_1}\oplus M_{E_2}\), with \(f_i\) generating the
Hodge line of the indicated Weierstrass lift and
\(\beta_i(e_i,f_i)=1\) for the canonical principal-polarization
forms, such that
\begin{equation}
 N=W(f_1+5e_2)\oplus Wf_2
 \label{eq:abelian-lift-explicit-filtration}
\end{equation}
is a direct-summand Hodge lift with no algebraic realization
over \(W\).
\end{example}

\begin{proof}
\label{proof:abelian-lift-f5-obstruction}
\textbf{Proof outline.}
We compute the two Frobenius polynomials, prove that both
geometric off-diagonal Hom groups vanish, and thereby determine
every polarization of their product.  The two generators in
\eqref{eq:abelian-lift-explicit-filtration} then have a
nonzero pairing for every such polarization.

The Weierstrass discriminants are \(64\) and \(-496\), both
congruent to \(4\) modulo \(5\); hence the same equations give
elliptic schemes over \(W\).
For \(x=0,1,2,3,4\), the affine fiber sizes are respectively
\[
 (1,1,2,2,1),\qquad (2,0,2,2,2).
\]
The unique point at infinity gives \(\#E_1(k)=8\) and
\(\#E_2(k)=9\).  The Frobenius characteristic polynomials and
their root fields are
\[
 \begin{array}{c|c|c|c}
     &\#E_i(k)&P_i(T)&K_i\\ \hline
 E_1&8&T^2+2T+5&\mathbf Q(i)\\
 E_2&9&T^2+3T+5&\mathbf Q(\sqrt{-11}).
 \end{array}
\]
We use the characteristic-polynomial and point-count formulas
in \cite[I, Theorem 10.9, pp.~46--48, and Proposition 10.20,
pp.~50--52; II, Theorem 1.1 and its proof,
pp.~75--76]{PeriodMilneAV2008}.
Writing the roots as \(\alpha_i,\bar\alpha_i\), we have
\[
 \alpha_1=-1+2i,\qquad
 \alpha_2=\frac{-3+\sqrt{-11}}2,\qquad
 \alpha_i\bar\alpha_i=5,
\]
and, for \(r_i=\alpha_i/\bar\alpha_i\),
\[
 r_1+r_1^{-1}=-\frac65,\qquad
 r_2+r_2^{-1}=-\frac15.
\]
These rational nonintegers cannot be sums of a root of unity
and its inverse, since such a sum is an algebraic integer.
Thus \(r_i\) is not a root of unity and
\(\alpha_i^n\notin\mathbf Q\) for every \(n\geq1\).
Indeed, a rational power would equal its conjugate and would
give \(r_i^n=1\).

The fields \(K_1,K_2\) have intersection \(\mathbf Q\).
To verify their inequality directly, an expression
\(\sqrt{-11}=a+bi\), with \(a,b\in\mathbf Q\), gives \(ab=0\).
The case \(b=0\) gives \(a^2=-11\), and the case \(a=0\)
gives \(b^2=11\), which is impossible by the parity of the
valuation at \(11\).  A nonrational common element of two
quadratic fields would generate both fields, proving the
intersection assertion.

A nonzero geometric homomorphism between the two elliptic
curves would be an isogeny defined over some
\(\mathbf F_{5^n}\).  It induces an isomorphism of rational
Tate modules: multiplication by an integer annihilating the
kernel factors through the isogeny, and division by that
integer gives the inverse
\cite[I, Remark 8.6, p.~36]{PeriodMilneAV2008}.
Functoriality would then conjugate the \(n\)-th powers of
Frobenius.  Their characteristic polynomials would coincide,
so a member of
\(\{\alpha_1^n,\bar\alpha_1^n\}\) would equal a member of
\(\{\alpha_2^n,\bar\alpha_2^n\}\).
This common root would belong to \(K_1\cap K_2=\mathbf Q\),
contradicting the preceding computation.
We have proved both
\[
 \operatorname{Hom}_{\bar k}(E_1,E_2)=0,\qquad
 \operatorname{Hom}_{\bar k}(E_2,E_1)=0.
\]

Let \(u_i:E_i\to A\) be the inclusions and let
\(\lambda_i:E_i\to E_i^\vee\) be the principal polarizations
of the origin divisors.  Under the product-dual isomorphism,
a map \(A\to A^\vee\) has blocks \(u_j^\vee\lambda u_i\);
the inverse construction sums the component maps.
The off-diagonal blocks vanish by the Hom calculation and
the isomorphisms \(\lambda_i\).
For a geometric polarization \(\lambda=\phi_{\mathcal L}\),
naturality gives
\[
 u_i^\vee\phi_{\mathcal L}u_i=\phi_{u_i^*\mathcal L}.
\]
We can check the map on an elliptic curve directly.
For a divisor \(\sum_jn_j[P_j]\) of degree \(d\), translation
by \(x\) changes its degree-zero Picard class by
\(-\sum_jn_jx=-dx\); the origin divisor changes it by \(-x\).
Thus its translation-difference homomorphism is \(d\lambda_i\).
Restriction of an ample bundle to \(E_i\) has positive degree.
Every geometric polarization, and hence every \(k\)-polarization,
therefore has the exact form
\[
 \lambda=\operatorname{diag}(d_1\lambda_1,d_2\lambda_2),
 \qquad d_1,d_2\in\mathbf Z_{>0}.
\]

Each principal polarization gives a perfect alternating
\(W\)-form \(\beta_i\) on \(M_{E_i}\).
Choose a generator \(f_i\) of the Hodge line of the indicated
Weierstrass lift.  Perfection and primitivity give \(e_i\) with
\(\beta_i(e_i,f_i)=1\), so \((e_i,f_i)\) is a basis.
The four vectors \(e_1,e_2,f_1+5e_2,f_2\) form a basis of
\(M_A\), with inverse change \(f_1=(f_1+5e_2)-5e_2\).
This proves the direct-summand assertion and the required
modulo-\(5\) Hodge reduction.

For the displayed general polarization, the map
\(L_{\lambda,K}\) and its inverse are
\[
 L_{\lambda,K}
   =\operatorname{diag}(d_1L_{\lambda_1,K},d_2L_{\lambda_2,K}),
 \qquad
 L_{\lambda,K}^{-1}
   =\operatorname{diag}(d_1^{-1}L_{\lambda_1,K}^{-1},
                       d_2^{-1}L_{\lambda_2,K}^{-1}).
\]
Consequently
\[
 \beta_\lambda=d_1^{-1}\beta_1\oplus d_2^{-1}\beta_2,
 \qquad
 \beta_\lambda(f_1+5e_2,f_2)=\frac5{d_2}\neq0.
\]
The exact image criterion of
Theorem~\ref{thm:abelian-lift-exact-image}
excludes every algebraic realization, including every
polarization of degree divisible by \(5\).
It also excludes realization up to isomorphism in \(\mathcal C\):
an isomorphism \(h:A\to B\) with \(h^*N_B=N\) would transport
an algebraic polarization to \(h^\vee\lambda_Bh\), one of the
polarizations just excluded.  The inverse marking is \(h^{-1}\),
and the two pullback composites are identities.
\end{proof}

\subsection{Absolute Frobenius at one good place}
\label{subsec:period-one-place-frobenius}

We specify the deformation, duality, and formal-completion inputs
where we use them.

\begin{proposition}[A non-CM Hodge line is not preserved by absolute Frobenius]
\label{prop:period-one-place-frobenius}
Let \(E/L\) be a non-CM elliptic curve over a number field.
At every unramified good-reduction place \(v\) of residue characteristic
\(p>2\), absolute crystalline Frobenius does not preserve
\(\operatorname{Fil}^{1}H^1_{\mathrm{dR}}(E/L_v)\).
Consequently, its conjugation action on
\(\operatorname{End}_{L_v}(H^1_{\mathrm{dR}}(E/L_v))\)
does not fix a rank-one projector whose kernel is that Hodge line.
\end{proposition}

\begin{proof}
\label{proof:period-one-place-frobenius}
\textbf{Proof outline.}
We suppose that absolute Frobenius preserves the Hodge line.  Its
residue-degree iterate is the crystalline pullback of the actual
special-fiber Frobenius endomorphism.  Saturation and crystalline
deformation theory lift this endomorphism to the given elliptic scheme.
We transport the non-CM endomorphism assertion across the extension of
algebraically closed fields and obtain an integer multiplication map
\([m]\).  Its special-fiber degree and its action on the preserved line
give two exact equations.  Semilinearity then forces an element of the
unramified local field to have valuation \(1/2\), which is impossible.
We finish by computing the kernel map for the conjugation action.

\textbf{Local fields and comparison maps.}
We fix \(v\) and put
\[
 K=L_v,\qquad \mathcal O=\mathcal O_K,\qquad
 k=\mathcal O/p\mathcal O,\qquad
 f=[k:\mathbf F_p],\qquad q=p^f.
\]
Unramifiedness makes \(p\) a uniformizer and gives
\([K:\mathbf Q_p]=f\).  We use the continuous isomorphism
\[
 \theta:W(k)\xrightarrow{\sim}\mathcal O
\]
inducing the identity on \(k\).  Explicitly, \(\theta([a])\) is the
unique lift of \(a\in k\) satisfying \(\theta([a])^q=\theta([a])\),
and \(\theta(\sum_{j\geq0}p^j[a_j])=
\sum_{j\geq0}p^j\theta([a_j])\).  We denote its fraction-field
extension by \(\theta_K\), and define
\[
 \sigma=\theta_K\circ\sigma_W\circ\theta_K^{-1}:K\longrightarrow K.
\]
Thus \(\sigma^f=1\), \(\sigma(p)=p\), and \(\sigma\) preserves
\(\mathcal O^\times\).  For \(a=p^r u\), with
\(u\in\mathcal O^\times\), we set \(\operatorname{ord}_p(a)=r\).
We have
\[
 \operatorname{ord}_p(K^\times)=\mathbf Z,
 \qquad
 \operatorname{ord}_p(\sigma(a))=\operatorname{ord}_p(a).
\]

We choose the elliptic good-reduction model \(\mathcal E/\mathcal O\)
and write \(E_0=\mathcal E\otimes_{\mathcal O}k\).  We put
\[
 \begin{aligned}
 M_0&=H^1_{\mathrm{cris}}(E_0/W(k)),&
 M&=M_0\otimes_{W(k),\theta}\mathcal O,\\
 H_{\mathcal O}&=H^1_{\mathrm{dR}}(\mathcal E/\mathcal O),&
 H&=H^1_{\mathrm{dR}}(E_K/K).
 \end{aligned}
\]
We use the integral crystalline-to-de Rham evaluation isomorphism and
the generic-fiber base-change isomorphism
\[
 c:M\xrightarrow{\sim}H_{\mathcal O},\qquad
 b:H_{\mathcal O}\otimes_{\mathcal O}K\xrightarrow{\sim}H.
\]
These are functorial in morphisms of the given lifts.  The degree-one
crystalline comparison and its Hodge compatibility are the established
inputs in \cite[Section~3, (3.1), p.~27]{PeriodBerthelotMessingCrystalline1979};
the formulation for the specified abelian lifts is also recorded in
\cite[Theorem~3.4 and Appendix~B]{PeriodPannyRobertSferlazza2026}.
Both integral modules are free of rank two.  We denote the integral
Hodge direct summand by
\[
 \omega=H^0(\mathcal E,\Omega^1_{\mathcal E/\mathcal O})
 \subset H_{\mathcal O},
\]
and set
\[
 \begin{aligned}
 C&=b\circ(c\otimes K),&
 C^{-1}&=(c^{-1}\otimes K)\circ b^{-1},\\
 \ell&=b(\omega\otimes K)=\operatorname{Fil}^1H,&
 N&=c^{-1}(\omega),\qquad N_K=N\otimes_{\mathcal O}K.
 \end{aligned}
\]
The quotient \(M/N\) is free, so the inclusion into \(M\otimes K\)
satisfies
\[
 M\cap N_K=N.
\]
Indeed, an element of that intersection has a class in \(M/N\) killed
by a power of \(p\), and this quotient has no \(p\)-torsion.

We write \(F_0\) for absolute crystalline Frobenius on \(M_0\).
Its transport to \(M\) is the \(\sigma\)-semilinear map
\[
 F(m\otimes a)=F_0(m)\otimes\sigma(a).
\]
The identity \(\theta\sigma_W=\sigma\theta\) makes this formula
well-defined.  We denote its invertible rational extension by \(F_K\).
The absolute Frobenius on the de Rham realization is
\[
 \varphi=C\circ F_K\circ C^{-1},
 \qquad \varphi(a x)=\sigma(a)\varphi(x).
\]
We suppose, towards a contradiction, that \(\varphi(\ell)\subseteq\ell\).
Invertibility makes this equality, and the displayed transport gives
\(F_K(N_K)=N_K\).

\textbf{The actual special-fiber endomorphism.}
We let \(\pi_q:E_0\to E_0\) be the absolute \(q\)-power Frobenius,
whose pullback sends a local function \(g\) to \(g^q\).  Since
\(a^q=a\) for \(a\in k\), this is a morphism over \(k\).
It is the composite of the absolute \(p\)-power Frobenius \(f\) times.
Functoriality of crystalline pullback and \(\sigma^f=1\) give the
\(\mathcal O\)-linear identity
\[
 \pi_q^*=F^f:M\longrightarrow M.
\]
Consequently,
\[
 \pi_q^*(N)\subseteq M\cap N_K=N.
\]

We put \(\mathcal O_r=\mathcal O/p^r\mathcal O\) and
\(\mathcal E_r=\mathcal E\otimes_{\mathcal O}\mathcal O_r\) for
\(r\geq1\).  The canonical divided powers on the ideal
\(p\mathcal O/p^r\mathcal O\) are
\[
 \gamma_j(px)=\frac{p^j x^j}{j!}\pmod{p^r},\qquad j\geq1.
\]
We obtain them from the divided powers on \(p\mathcal O\); the ideal
\(p^r\mathcal O\) is stable under these divided powers because
\(rj-\operatorname{ord}_p(j!)\geq r\).  Thus the displayed formula
descends to the quotient.  For every \(p\geq3\),
\[
 \operatorname{ord}_p\!\left(\frac{p^j}{j!}\right)
 =j-\sum_{s\geq1}\left\lfloor\frac{j}{p^s}\right\rfloor
 \geq j\frac{p-2}{p-1}\geq\frac j2.
\]
It follows that a product of divided powers with total divided-power
degree at least \(2r\) vanishes in \(\mathcal O_r\).  These divided
powers are therefore nilpotent, including at \(p=3\).

\textbf{The covariant-to-contravariant transport.}
We make explicit the maps that allow us to apply Messing's abelian
deformation theorem to the inclusion just proved.  We use only its
full-faithfulness assertion between the two existing lifts
\cite[Chapter~V, Theorem~1.10, pp.~157--158]{PeriodMessingCrystals1972}.

For an abelian scheme \(A\), let \(\mathbb E(A)\) be its universal
vector extension.  Messing's covariant crystal is denoted
\(D_{\mathrm{cov}}(A)\); its value on the base of a lift is the Lie
algebra of \(\mathbb E(A)\).  At our divided-power thickening we put
\[
 D_r=D_{\mathrm{cov}}(E_0)(\mathcal O_r),\qquad
 M_r=M/p^rM,\qquad N_r=N/p^rN.
\]
Crystallinity for the specified lift gives an isomorphism
\[
 \zeta_r:D_r\xrightarrow{\sim}\operatorname{Lie}\mathbb E(\mathcal E_r).
\]
If \(U_r\) is the vector-group kernel of
\(\mathbb E(\mathcal E_r)\to\mathcal E_r\), Messing's specified
filtration is
\[
 \mathcal F_r=\zeta_r^{-1}\bigl(\operatorname{Lie}U_r\bigr)
 \subset D_r.
\]
Here the inclusion of Lie algebras is the differential of
\(U_r\hookrightarrow\mathbb E(\mathcal E_r)\).  The Lie algebra of a
vector group with underlying module \(V\) is mapped from \(V\) by
\(v\mapsto\varepsilon v\) over
\(\mathcal O_r[\varepsilon]/(\varepsilon^2)\).

Let \(E_0^\vee\) and \(\mathcal E_r^\vee\) denote the dual abelian
schemes.  We write \(M'_r\) for the value of
\(H^1_{\mathrm{cris}}(E_0^\vee)\) on \(\mathcal O_r\), and
\(N'_r\) for the inverse image of
\(H^0(\mathcal E_r^\vee,\Omega^1)\) under its de Rham evaluation.
The universal-extension comparison of Mazur--Messing and the
Poincar\'e-biextension duality of Berthelot--Messing give, respectively,
\[
 j_r:D_r\xrightarrow{\sim}M'_r,
 \qquad
 \epsilon_r:M_r^\vee\xrightarrow{\sim}M'_r,
 \qquad
 M_r^\vee=\operatorname{Hom}_{\mathcal O_r}(M_r,\mathcal O_r).
\]
For the first map we use
\cite[Introduction, Theorem~1, p.~III]{PeriodMazurMessingUniversal1974};
for the second map and its Hodge compatibility we use
\cite[Section~5.1(b), p.~32]{PeriodBerthelotMessingCrystalline1979}.
Both maps here are maps of the underlying module crystals, evaluated
at the stated divided-power thickening.

We recall concretely the filtration in the first map.  On a lift, the
universal-extension comparison sends an infinitesimal rigidified line
bundle with integrable connection on the dual abelian scheme to its
degree-one de Rham class.  With local generators related by
\(e_j=(1+\varepsilon f_{ij})e_i\), and connection forms
\(\varepsilon\alpha_i\), this class is represented by
\((f_{ij},\alpha_i)\), with
\[
 f_{ij}+f_{jk}=f_{ik},\qquad
 \alpha_j-\alpha_i=df_{ij},\qquad d\alpha_i=0.
\]
Changing a generator to \((1+\varepsilon h_i)e_i\) changes this pair
to \((f_{ij}+h_j-h_i,\alpha_i+dh_i)\), the corresponding de Rham
coboundary.  The vector subgroup consists of the trivial line bundle
with connection; its tangent vectors therefore map to
\((0,\alpha)\), with \(\alpha\) an invariant differential.  This
describes the Hodge restriction \(j_r(\mathcal F_r)=N'_r\).
The Hodge compatibility of \(\epsilon_r\) says precisely
\[
 \epsilon_r(N_r^\perp)=N'_r,
 \qquad
 N_r^\perp=\{\lambda\in M_r^\vee:
                  \lambda(n)=0\text{ for every }n\in N_r\}.
\]
We consequently use the following map and its actual inverse:
\[
 \rho_r=\epsilon_r^{-1}\circ j_r:D_r\xrightarrow{\sim}M_r^\vee,
 \qquad
 \rho_r^{-1}=j_r^{-1}\circ\epsilon_r,
 \qquad
 \rho_r(\mathcal F_r)=N_r^\perp.
\]
The inverse operation on direct-summand filtrations is also explicit:
with evaluation
\(e_r:M_r\to M_r^{\vee\vee}\),
\(e_r(x)(\lambda)=\lambda(x)\), it sends a submodule
\(W\subset M_r^\vee\) to \(e_r^{-1}(W^\perp)\).
In a basis adapted to the direct summand \(N_r\), evaluation sends
the basis to its double-dual basis, and this operation sends
\(N_r^\perp\) back to \(N_r\).

We specify functoriality for the endomorphism in use.  The dual
endomorphism \(\pi_q^\vee\) acts on the dual abelian scheme by
pullback of algebraically trivial line bundles.  Naturality of the
two comparison maps gives
\[
 j_r\circ D_{\mathrm{cov}}(\pi_q)
       =(\pi_q^\vee)^*\circ j_r,
 \qquad
 \epsilon_r\circ(\pi_q^*)^\vee
       =(\pi_q^\vee)^*\circ\epsilon_r.
\]
We thus obtain the exact transported action
\[
 \rho_r\circ D_{\mathrm{cov}}(\pi_q)\circ\rho_r^{-1}
       =(\pi_q^*)^\vee,
 \qquad
 (\pi_q^*)^\vee(\lambda)=\lambda\circ\pi_q^*.
\]
Since \(\pi_q^*(N_r)\subseteq N_r\), we have, for
\(\lambda\in N_r^\perp\) and \(n\in N_r\),
\[
 ((\pi_q^*)^\vee\lambda)(n)
       =\lambda(\pi_q^*n)=0.
\]
The transported covariant action therefore preserves
\(\mathcal F_r\), exactly the hypothesis in Messing's theorem.
This is also the contravariant morphism assertion stated directly in
\cite[Theorem~3.4, pp.~12--13; Appendix~B, pp.~35--37]{PeriodPannyRobertSferlazza2026}.
For the two given lifts, the exact Hom bijection and its inverse are
\eqref{eq:abelian-lift-hom-bijection} and
\eqref{eq:abelian-lift-algebraic-arrow-inverse}.
The complete object image is proved in
Theorem~\ref{thm:abelian-lift-exact-image}.

\textbf{Lifting and algebraization.}
Full faithfulness now gives a unique homomorphism
\[
 u_r:\mathcal E_r\longrightarrow\mathcal E_r,
 \qquad (u_r)_k=\pi_q.
\]
The reduction of \(u_{r+1}\) to \(\mathcal O_r\) has that same
special-fiber morphism; uniqueness gives
\(u_{r+1}\bmod p^r=u_r\).
We next use the completion map
\[
 \operatorname{Hom}_{\mathcal O}(\mathcal E,\mathcal E)
 \longrightarrow
 \varprojlim_r\operatorname{Hom}_{\mathcal O_r}(\mathcal E_r,\mathcal E_r),
 \qquad u\longmapsto(u\bmod p^r)_r.
\]
It is bijective by
\cite[Theorem~5.4.1 and Scholie~5.4.2, pp.~156--157]{PeriodEGAIII1}:
\(\mathcal O\) is complete noetherian, the source is proper, and the
target is separated of finite type.  We take the inverse image of
\((u_r)_r\) under this map.  The resulting morphism
\(u:\mathcal E\to\mathcal E\) respects addition and the zero section:
these equalities hold at every finite level, and injectivity of the
same completion maps for the proper sources
\(\mathcal E\times_{\mathcal O}\mathcal E\) and
\(\operatorname{Spec}\mathcal O\) proves them over \(\mathcal O\).
Thus \(u\) is an elliptic-scheme endomorphism and \(u_k=\pi_q\).
Functoriality of \(c\) and \(b\) for this particular lift yields
\[
 u^*\circ c=c\circ\pi_q^*,
 \qquad
 u_K^*=C\circ\pi_q^*\circ C^{-1}=\varphi^f.
\]

\textbf{Endomorphisms under extension of algebraically closed fields.}
We extend \(L\hookrightarrow K\) to an embedding
\(\iota:\overline L\hookrightarrow\overline K\).
Associativity of the defining fiber products gives
\[
 \eta:E_{\overline L}\otimes_{\overline L,\iota}\overline K
                  \xrightarrow{\sim}E_{\overline K}.
\]
We use the ring map
\[
 \begin{aligned}
 B_\iota:\operatorname{End}_{\overline L}(E_{\overline L})
    &\longrightarrow\operatorname{End}_{\overline K}(E_{\overline K}),\\
 \alpha&\longmapsto
       \eta\circ(\alpha\otimes1)\circ\eta^{-1}.
 \end{aligned}
\]
It is injective by faithful flatness.  We give the rigidity argument
that supplies its inverse; the regular-extension descent result is
\cite[Chapter~I, Corollary~16.4(b), p.~68]{PeriodMilneAV2008}.

We start with an endomorphism over \(\overline K\).  Its defining
data and group-law equalities descend, after finite localization, to
an integral finitely generated \(\overline L\)-algebra \(R\).
Writing \(S=\operatorname{Spec}R\), we obtain a family \(a\) of
endomorphisms of \(E_{\overline L}\times S\).  We choose a closed
point \(s\in S\), whose residue field is \(\overline L\), and form
\[
 \delta:E_{\overline L}\times S\longrightarrow E_{\overline L},
 \qquad \delta(x,t)=a_t(x)-a_s(x).
\]
This morphism vanishes on the fiber over \(s\) and on the zero
section.  Let \(U\) be an affine open neighborhood of the origin in
\(E_{\overline L}\).  Properness of projection to \(S\) makes the
image of the closed complement of \(\delta^{-1}(U)\) closed, and
that image omits \(s\).  We choose a nonempty affine open
\(V\subset S\) over which the image of \(\delta\) lies in \(U\).
Since
\[
 \Gamma(E_{\overline L}\times V,\mathcal O)
       =\Gamma(V,\mathcal O),
\]
the morphism to the affine scheme \(U\) factors through \(V\).
Its zero-section restriction makes that factorization zero.  The
product \(E_{\overline L}\times S\) is integral, so equality on its
dense open \(E_{\overline L}\times V\), together with separatedness
of the target, gives \(\delta=0\) everywhere.  Thus our original
endomorphism is the base change of \(a_s\).  This constructs the
inverse of \(B_\iota\), and injectivity makes it independent of
all choices in the construction.

The non-CM hypothesis gives
\(\operatorname{End}_{\overline L}(E_{\overline L})=\mathbf Z\),
with \(m\in\mathbf Z\) represented by \([m]\).
The displayed map sends \([m]\) to \([m]\).  Its bijectivity,
followed by injectivity of scalar extension from \(K\) to
\(\overline K\), therefore gives
\[
 u_K=[m]\qquad\text{for some }m\in\mathbf Z.
\]
Flatness makes the generic fiber of \(\mathcal E/\mathcal O\)
schematically dense; separatedness of the target then gives
\(u=[m]\) over \(\mathcal O\).  Specialization yields
\[
 \pi_q=[m]\quad\text{on }E_0.
\]

We compute the degree of \(\pi_q\) directly.  For
\(T=k(E_0)\), choose a nonconstant \(t\in T\) and put
\(d=[T:k(t)]\).  The \(q\)-power map identifies \(T\) with
\(T^q\) and \(k(t)\) with \(k(t^q)\).  Hence
\[
 [T:k(t^q)]=dq,
 \qquad [T^q:k(t^q)]=d,
 \qquad [T:T^q]=q.
\]
Thus \(\deg\pi_q=q\), and \(m\ne0\).  Multiplication by \(m\)
has degree \(m^2\), also when \(p\) divides \(m\), by
\cite[Chapter~I, Theorem~7.2, p.~33]{PeriodMilneAV2008}; negative
\(m\) give the same formula by composition with \([-1]\).
We conclude that
\[
 m^2=q=p^f.
\]

\textbf{The semilinear contradiction.}
Choose \(0\ne e\in\ell\).  Preservation of \(\ell\) gives a
unique \(a\in K^\times\) with \(\varphi(e)=ae\).  Semilinearity
gives, by induction,
\[
 \varphi^j(e)=\left(\prod_{i=0}^{j-1}\sigma^i(a)\right)e
 \qquad(j\geq1).
\]
The differential of multiplication by \(m\) at the origin is
\(m\,\mathrm{id}\), since the differential of addition adds tangent
vectors.  The pullback \([m]^*\) on invariant differentials is
therefore multiplication by \(m\).  From
\(u_K^*=\varphi^f\) and \(u_K=[m]\) we obtain
\[
 \prod_{i=0}^{f-1}\sigma^i(a)=m,
 \qquad
 f\operatorname{ord}_p(a)=\operatorname{ord}_p(m).
\]
Taking valuations in \(m^2=p^f\) gives
\(2\operatorname{ord}_p(m)=f\).  These equations force
\[
 \operatorname{ord}_p(a)=\frac12,
\]
contrary to \(\operatorname{ord}_p(K^\times)=\mathbf Z\).
This proves the assertion about the Hodge line.

We have allowed every elliptic special fiber, so the proof includes
ordinary and supersingular reduction.  It also includes every
residue degree: when \(f\) is even, the possible integer values
\(m=\pm p^{f/2}\) in the degree equation still produce the same
contradiction from the absolute semilinear norm equation.  The
divided-power calculation includes \(p=3\), and we have imposed
no further restriction on \(L\).

\textbf{The projector and its kernel map.}
A rank-one projector means an element
\[
 P\in\operatorname{End}_K(H),\qquad P^2=P,
 \qquad\dim_K\operatorname{im}P=1.
\]
The induced Frobenius action is
\[
 \Phi_{\mathrm{End}}(T)=\varphi\circ T\circ\varphi^{-1}
 =C\circ\bigl(F_K\circ(C^{-1}TC)\circ F_K^{-1}\bigr)\circ C^{-1}.
\]
The composite is a \(K\)-linear endomorphism because the scalar
actions of \(\sigma^{-1}\) and \(\sigma\) cancel.  As a map on
the endomorphism space, it satisfies
\(\Phi_{\mathrm{End}}(aT)=\sigma(a)\Phi_{\mathrm{End}}(T)\),
and it preserves idempotence and rank.

For the kernel map \(\kappa(P)=\ker P\), we have the exact identity
\[
 \kappa\bigl(\Phi_{\mathrm{End}}(P)\bigr)
       =\varphi\bigl(\kappa(P)\bigr).
\]
Indeed, \(y\) is in the left-hand kernel exactly when
\(P(\varphi^{-1}(y))=0\), exactly when
\(\varphi^{-1}(y)\in\ker P\), exactly when
\(y\in\varphi(\ker P)\).
A fixed projector with \(\ker P=\ell\) would therefore give
\(\varphi(\ell)=\ell\), which we have excluded.
\end{proof}

\subsection{The exact weighted density of a crystalline-fixed projector}
\label{sec:period-projector-exact-density}

We classify the full weighted limit.

We fix an elliptic curve \(E/L\) over a number field and put
\(H=H^1_{\mathrm{dR}}(E/L)\).
A rank-one projector is an element
\(e\in\operatorname{End}_L(H)\) with \(e^2=e\) and
\(\dim_L\operatorname{im}e=1\).
At an unramified good place \(v\), we write \(p=p_v\),
\(k_v=\mathbf F_{p^{f_v}}\), and \(R_v=\mathcal O_{L_v}\).
The map \(\theta_v:W(k_v)\to R_v\) sends the Teichm\"uller vector
\([a]\) to the unique lift \(\widetilde a\) with
\(\widetilde a^{p^{f_v}}=\widetilde a\), and sends
\(\sum p^j[a_j]\) to \(\sum p^j\widetilde a_j\).
Its inverse recovers the residue digit, subtracts its lift, divides by
\(p\), and repeats.  We transport Witt Frobenius by
\(\sigma_v=\theta_v\sigma_W\theta_v^{-1}\), also on fraction fields.
We denote the good-reduction model by \(\mathcal E/R_v\).  For the integral comparison
\(c_v:H^1_{\mathrm{cris}}(E_{k_v}/W(k_v))\otimes_{W(k_v),\theta_v}R_v
\xrightarrow{\sim}H^1_{\mathrm{dR}}(\mathcal E/R_v)\)
and generic-fiber base change \(b_v\), set
\[
 J_v=b_v\circ(c_v\otimes L_v),\qquad
 J_v^{-1}=(c_v^{-1}\otimes L_v)\circ b_v^{-1}.
\]
Absolute crystalline Frobenius on \(H\otimes_L L_v\) is
\(\Phi_v=J_vF_v^{\mathrm{cris}}J_v^{-1}\), where scalar extension
of \(F_v^{\mathrm{cris}}\) sends \(x\otimes a\) to
\(F^{\mathrm{cris}}x\otimes\sigma_v(a)\).
Its induced action on endomorphisms is
\begin{equation}
 \varphi_v(u)=\Phi_vu\Phi_v^{-1}.
 \label{eq:period-projector-conjugation}
\end{equation}
The comparison and its functoriality are
\cite[7.4--7.5 and 7.26.2--7.26.3]{PeriodBerthelotOgusCrystalline1978}.

\begin{proposition}[The arbitrary projector and its semilinear equation]
\label{prop:period-projector-semilinear-formula}
Every rank-one projector admits the explicit coordinates below.
In coordinates with
\[
 e_h=\begin{pmatrix}0&h\\0&1\end{pmatrix},\qquad
 \Phi_v=F_v\sigma_v,\qquad
 F_v=\begin{pmatrix}A_v&B_v\\C_v&D_v\end{pmatrix},
\]
Frobenius fixes \(e_h\) exactly when
\(C_v=0\) and \(A_v\sigma_v(h)+B_v=hD_v\).
\end{proposition}
\begin{proof}
\label{proof:period-projector-semilinear-formula}
\textbf{Proof outline.}
We split the vector space into the kernel and image of the projector,
write both directions of the coordinate change, and transport the
semilinear operator through it.  Multiplying the two matrices then gives
both necessary equations and their converse.

We first give the coordinate changes, including their inverses. Since \(e^2=e\), every \(x\in H\) has the decomposition

\[
x=(x-e x)+e x\in\ker(e)+\operatorname{im}(e).
\]

An element in the intersection is simultaneously killed and fixed by \(e\), so the intersection is zero. Both summands have dimension one. We choose nonzero vectors \(k\in\ker(e)\) and \(i\in\operatorname{im}(e)\). For any \(h\in L\), we define

\begin{equation}
S_h:L^2\longrightarrow H,\qquad
S_h(a,b)=(a-hb)k+bi.
\label{eq:period-projector-basis-map}
\end{equation}

Its inverse sends \(ak+bi\) to \((a+hb,b)\). Direct substitution gives

\begin{equation}
S_h^{-1}eS_h=e_h=
\begin{pmatrix}0&h\\0&1\end{pmatrix}.
\label{eq:period-projector-projector-coordinates}
\end{equation}

Thus this matrix represents every rank-one idempotent after an explicitly specified basis change. No condition on its kernel has been introduced.

We now work over any \(L_v\) in a chosen basis. Write

\[
\Phi_v(x)=F_v\sigma_v(x),\qquad
F_v=\begin{pmatrix}A_v&B_v\\C_v&D_v\end{pmatrix}.
\]

We have \(\Phi_v^{-1}(x)=\sigma_v^{-1}(F_v^{-1}x)\); hence \eqref{eq:period-projector-conjugation} becomes

\begin{equation}
\varphi_v(u)=F_v\sigma_v(u)F_v^{-1}.
\label{eq:period-projector-semilinear-action}
\end{equation}

The fixed-point equation is therefore \(F_v\sigma_v(e_h)=e_hF_v\). The two products are

\[
F_v\sigma_v(e_h)=
\begin{pmatrix}
0&A_v\sigma_v(h)+B_v\\
0&C_v\sigma_v(h)+D_v
\end{pmatrix},\qquad
e_hF_v=
\begin{pmatrix}
hC_v&hD_v\\C_v&D_v
\end{pmatrix}.
\]

Their lower-left entries force \(C_v=0\). With that equality, the sole remaining equation is \(A_v\sigma_v(h)+B_v=hD_v\). We obtain exactly

\begin{equation}
\boxed{\quad
\varphi_v(e_h)=e_h
\iff
C_v=0\ \text{ and }\ A_v\sigma_v(h)+B_v=hD_v.
\quad}
\label{eq:period-projector-local-fixedness}
\end{equation}

For completeness, under a basis map \(S\), the matrices change by

\[
F'_v=S^{-1}F_v\sigma_v(S),\qquad e'=S^{-1}eS.
\]

Multiplication then gives

\begin{equation}
F'_v\sigma_v(e')-e'F'_v
=S^{-1}\bigl(F_v\sigma_v(e)-eF_v\bigr)\sigma_v(S).
\label{eq:period-projector-basis-equivariance}
\end{equation}

This formula proves that the coordinate calculation and the intrinsic fixed-point condition agree.
\end{proof}

\begin{lemma}[The weighted density under a finite field extension]
\label{lem:period-projector-weighted-base-change}
For every finite extension \(M/L\), extension of scalars preserves the
lower weighted density of \(e\), and preserves its weighted limit
whenever that limit exists.
\end{lemma}
\begin{proof}
\label{proof:period-projector-weighted-base-change}
\textbf{Proof outline.}
We first justify omission of finite sets.  We identify the base-changed
absolute Frobenius and its fixed endomorphisms, then sum the local degrees
over every place above the original place.  This multiplies numerator
and denominator by the same field-extension degree.

We put

\[
W(X)=\sum_{p\leq X}\frac{\log p}{p-1},\qquad
N_L(e;X)=\sum_{\substack{v:p_v\leq X\\\varphi_v(e)=e}}
[L_v:\mathbf Q_{p_v}]\frac{\log p_v}{p_v-1}.
\]

We need only divergence of \(W(X)\) to justify finite exclusions. We have \(\log p/(p-1)\geq1/p\). The series \(\sum_p1/p\) diverges: convergence would bound the products \(\prod_{p\leq y}(1-1/p)^{-1}\), while their geometric-series expansions dominate \(\sum_{n\leq y}1/n\). Thus \(W(X)\to\infty\). Deleting or adjoining finitely many places changes the numerator by \(O(1)\), which does not change the limit or its lower limit. The weighted partial summation below also gives \(W(X)\sim\log X\).

We prove the precise extension identity we will need. Let \(M/L\) be finite and set \(e_M=e\otimes1\). We discard the finitely many rational primes ramified in \(M\) and the primes of bad reduction. For \(w\mid v\mid p\), crystalline base change and its de Rham comparison identify

\[
H^1_{\mathrm{dR}}(E/M_w)
=H^1_{\mathrm{dR}}(E/L_v)\otimes_{L_v}M_w,
\]

and the Frobenius map on the right is

\begin{equation}
\Phi_w(x\otimes a)=\Phi_v(x)\otimes\sigma_w(a).
\label{eq:period-projector-frobenius-base-change}
\end{equation}

Here \(\sigma_w|_{L_v}=\sigma_v\); this follows from the functorial Witt-vector maps \(W(k_v)\to W(k_w)\). The comparison is the cohomology pullback followed by multiplication of scalars. In a basis \(b_1,b_2\) its inverse sends \(a_1b_1+a_2b_2\) to \(b_1\otimes a_1+b_2\otimes a_2\). Equation \eqref{eq:period-projector-frobenius-base-change}, or the matrix equation \eqref{eq:period-projector-semilinear-action}, yields

\begin{equation}
\varphi_w(e_M)-e_M=(\varphi_v(e)-e)\otimes1.
\label{eq:period-projector-fixedness-base-change}
\end{equation}

Scalar extension between fields is faithful: a matrix becomes zero over the larger field exactly when each of its original entries is zero. Consequently, \(e_M\) is fixed at \(w\) exactly when \(e\) is fixed at \(v\).

The algebra decomposition \(M\otimes_L L_v=\prod_{w\mid v}M_w\) gives

\begin{equation}
\sum_{w\mid v}[M_w:\mathbf Q_p]
=[M:L]\,[L_v:\mathbf Q_p].
\label{eq:period-projector-local-degree-sum}
\end{equation}

Summing \eqref{eq:period-projector-fixedness-base-change} with these degrees proves

\begin{equation}
N_M(e_M;X)=[M:L]N_L(e;X)+O(1).
\label{eq:period-projector-numerator-base-change}
\end{equation}

The denominator is multiplied by exactly the same factor. Thus the weighted lower density, and any weighted limit that exists, is unchanged by finite field extension. We have proved this for arbitrary \(M/L\), without a splitting or Galois assumption.
\end{proof}

\begin{theorem}[The complete projector density classification]
\label{thm:period-projector-density-classification}
Let \(E/L\) and \(e\in\operatorname{End}_L H^1_{\mathrm{dR}}(E/L)\)
be as above, with arbitrary number field \(L\) and arbitrary kernel of
\(e\).  After omission of finitely many ramified and bad places, the
full weighted limit exists and satisfies
\begin{equation}
 \delta(e)=\lim_{X\to\infty}
 \frac{\displaystyle\sum_{\substack{v:p_v\leq X\\\varphi_v(e)=e}}
        [L_v:\mathbf Q_{p_v}]\,\log(p_v)/(p_v-1)}
      {\displaystyle[L:\mathbf Q]\sum_{p\leq X}\log(p)/(p-1)}
 =\begin{cases}
    0,&\text{the fixed-place set is finite},\\[2pt]
    \tfrac12,&\text{the fixed-place set is infinite}.
   \end{cases}
 \label{eq:period-projector-classification}
\end{equation}
In the infinite case there are a finite extension \(M/L\), an imaginary
quadratic field \(K\subset M\), and an actual elliptic-curve
endomorphism over \(M\) with de Rham action \(T\), such that \(e_M\)
is one of its two spectral projectors.  Outside a finite set of rational
primes, at every \(w\mid p\) of \(M\), absolute Frobenius sends
\(e_M\) to \(e_M\) when \(p\) splits in \(K\), and to \(I-e_M\)
when \(p\) is inert in \(K\).
\end{theorem}
\begin{proof}
\label{proof:period-projector-density-classification}
\textbf{Proof outline.}
We recover Hodge preservation from reduction at infinitely many fixed
places.  At one such place the residue-degree iterate of Frobenius
lifts to a nonscalar algebraic endomorphism.  We descend that
endomorphism and construct its imaginary quadratic polynomial,
identify the projector through explicit spectral maps, and compute the
split-prime weighted limit.  Lemma~\ref{lem:period-projector-weighted-base-change}
returns the computation to the original field.

\paragraph{The integral Hodge line detected by Frobenius}
\label{par:period-projector-hodge-line}
We spread \(E\) to an elliptic scheme over \(\mathcal O_L[S^{-1}]\), enlarging the finite set \(S\) so that \(e\) preserves its de Rham lattice. Write

\[
\mathcal H=H^1_{\mathrm{dR}}(E/\mathcal O_L[S^{-1}]),\qquad
\mathcal W=H^0(E,\Omega^1_{E/\mathcal O_L[S^{-1}]}).
\]

The Hodge exact sequence is

\begin{equation}
0\longrightarrow\mathcal W\longrightarrow\mathcal H
\longrightarrow H^1(E,\mathcal O_E)\longrightarrow0.
\label{eq:period-projector-hodge-sequence}
\end{equation}

These modules are locally free of ranks \(1,2,1\), and formation commutes with the base changes used here. In particular, \(\mathcal W\) is a saturated submodule. We write \(W=\mathcal W\otimes L\subset H\). These abelian cohomology facts are given in \cite[I.4.1.1, p.~44]{PeriodMazurMessingUniversal1974}.

At an unramified good \(v\notin S\), we identify \(\mathcal H_v\) with \(H^1_{\mathrm{crys}}(E_{k_v}/R_v)\). Reduction modulo \(p\) identifies this crystal with \(H^1_{\mathrm{dR}}(E_{k_v}/k_v)\), naturally for absolute Frobenius. We use the natural comparison and functoriality in \cite[Corollary~7.4 and Remark~7.5, pp.~7.4--7.5; 7.26.2--7.26.3, pp.~7.33--7.34]{PeriodBerthelotOgusCrystalline1978}; the latter statement identifies the comparison over the complete base by the inverse limit of the finite comparisons. On differential forms, absolute Frobenius sends \(da\) to \(d(a^p)=0\). It follows that

\begin{equation}
\overline\Phi_v(\mathcal W_v/p\mathcal W_v)=0.
\label{eq:period-projector-hodge-killed-mod-p}
\end{equation}

We also need the exact rank of \(\overline\Phi_v\). Cup product identifies \(\bigwedge^2\mathcal H_v\) with \(H^2_{\mathrm{crys}}(E_{k_v}/R_v)\). The degree-one origin class \(c_1(\mathcal O_E(0))\) generates the latter module. These integral statements follow equally on the de Rham side from \eqref{eq:period-projector-hodge-sequence} and Serre duality: cup product pairs the Hodge line perfectly with its quotient, and trace sends the origin class to \(1\). Pullback under absolute Frobenius sends this class to \(p\) times itself, since the pullback of the origin divisor has multiplicity \(p\). The cycle-class map here is the usual \(d\log\) map on line-bundle transition functions, so pullback and this calculation commute with comparison.

More explicitly, choose an integral basis \(b_1,b_2\) and write \(b_1\wedge b_2=c\,c_1(\mathcal O_E(0))\), with \(c\in R_v^\times\). If \(F_v\) is the Frobenius matrix in that basis, then

\begin{equation}
\det(F_v)=p\,\frac{\sigma_v(c)}{c},\qquad
v_p(\det(F_v))=1.
\label{eq:period-projector-determinant}
\end{equation}

An integral \(2\times2\) matrix with determinant valuation \(1\) has rank \(1\) modulo \(p\): rank \(2\) would make its determinant a unit, and rank \(0\) would make every entry divisible by \(p\), giving determinant valuation at least \(2\). As \(\sigma_v\) is an automorphism of the residue field, the semilinear map has the same rank as its matrix. Combining this with \eqref{eq:period-projector-hodge-killed-mod-p} gives

\begin{equation}
\ker(\overline\Phi_v)=\mathcal W_v/p\mathcal W_v.
\label{eq:period-projector-hodge-kernel-mod-p}
\end{equation}

We now suppose that the set of places fixing \(e\) is infinite. At each such place outside the finite excluded set, \(\Phi_v e=e\Phi_v\). Reducing this equation modulo \(p\) shows that \(\overline e\) preserves the kernel in \eqref{eq:period-projector-hodge-kernel-mod-p}. Therefore the global map

\begin{equation}
W\lhook\joinrel\longrightarrow H
\xrightarrow{e}H\longrightarrow H/W
\label{eq:period-projector-hodge-obstruction}
\end{equation}

reduces to zero at infinitely many places. Choose bases of the two one-dimensional \(L\)-spaces in \eqref{eq:period-projector-hodge-obstruction}. Its coefficient is an element of \(L\), integral outside finitely many places. A nonzero element of \(L\) has only finitely many prime-ideal divisors, so this coefficient is zero. We have proved

\begin{equation}
e(W)\subset W.
\label{eq:period-projector-projector-hodge-preservation}
\end{equation}

The restriction of an idempotent to a one-dimensional invariant subspace is either zero or identity. In the first case \(W=\ker e\), and in the second \(W=\operatorname{im}e\). At every place fixing \(e\), equation \eqref{eq:period-projector-conjugation} consequently gives

\begin{equation}
\Phi_v(W\otimes_L L_v)=W\otimes_L L_v.
\label{eq:period-projector-frobenius-hodge-preservation}
\end{equation}

This proves the Hodge alignment from the stated assumptions, rather than assuming any alignment of the original projector.

\paragraph{A nonscalar power of Frobenius}
\label{par:period-projector-nonscalar-power}
We select one fixed place outside all finite exclusions and with \(p>2\). We write \(R=R_v\), \(k=k_v=\mathbf F_q\), \(q=p^f\), and \(K_v=L_v\), and denote the given good-reduction model by \(E_R\). Because the Hodge line is saturated, we can choose an integral basis \(\omega,\eta\) with \(R\omega=\mathcal W_v\). Equations \eqref{eq:period-projector-hodge-killed-mod-p} and \eqref{eq:period-projector-frobenius-hodge-preservation} give

\begin{equation}
F=\begin{pmatrix}a&b\\0&d\end{pmatrix},\qquad
a\in pR,\quad b,d\in R.
\label{eq:period-projector-hodge-triangular-matrix}
\end{equation}

Equation \eqref{eq:period-projector-determinant} now gives \(v_p(a)=1\) and \(v_p(d)=0\).

The relation between absolute and \(q\)-power Frobenius is explicit:

\begin{equation}
T_v=\Phi_v^f
=F\sigma(F)\cdots\sigma^{f-1}(F),
\label{eq:period-projector-linear-iterate}
\end{equation}

since \(\sigma^f=1\) on \(R\). Thus \(T_v\) is \(R\)-linear and upper triangular, with diagonal entries

\[
a_f=\prod_{j=0}^{f-1}\sigma^j(a),\qquad
d_f=\prod_{j=0}^{f-1}\sigma^j(d).
\]

Their valuations are \(f\) and \(0\). In particular, they are distinct and \(T_v\) is nonscalar. It preserves \(\mathcal W_v\), and it commutes with \(e\). These statements hold for every positive residue degree \(f\).

\paragraph{Lifting the actual special-fiber endomorphism}
\label{par:period-projector-lifting}
Let \(\pi_0:E_k\to E_k\) be \(q\)-power Frobenius. Its crystalline pullback is \(T_v=\Phi_v^f\). We prove that it lifts to an actual endomorphism of \(E_R\).

For \(n\geq1\), put \(R_n=R/p^nR\), \(S_n=\operatorname{Spec}R_n\), and \(E_n=E_R\times_R R_n\). On the ideal \((p)\subset R_n\), we use the canonical divided powers

\begin{equation}
\gamma_m(pa)=\frac{p^m a^m}{m!}.
\label{eq:period-projector-divided-powers}
\end{equation}

They descend from \(R\): for \(m\geq1\),
\[
 v_p\bigl(\gamma_m(p^na)\bigr)\geq nm-v_p(m!)\geq n,
\]
so the ideal \(p^nR\) is stable under divided powers.
For \(p>2\), the estimate

\[
v_p(p^m/m!)\geq m\frac{p-2}{p-1}
\]

shows that the divided-power structure is nilpotent modulo \(p^n\). The same estimate for products of divided powers establishes nilpotence in the divided-power-ideal sense. Also \(p\) is nilpotent on \(S_n\). Thus \(\operatorname{Spec}k\hookrightarrow S_n\) satisfies the hypotheses of \cite[V.1.10, pp.~157--158]{PeriodMessingCrystals1972}.

We spell out the Hodge identification in that theorem. For an abelian scheme \(A\), let \(U(A)\) denote its universal vector extension. There is a functorial identification

\begin{equation}
\operatorname{Lie}U(E_n^\vee)
\xrightarrow{\ \sim\ }H^1_{\mathrm{dR}}(E_n/R_n),
\label{eq:period-projector-universal-extension-map}
\end{equation}

under which the Lie algebra of the vector kernel is \(H^0(E_n,\Omega^1)\). One explicit description of the inverse in \eqref{eq:period-projector-universal-extension-map} uses dual numbers \(R_n[\epsilon]/(\epsilon^2)\). A de Rham \v{C}ech cocycle \((f_{ij},\omega_i)\), with \(\omega_j-\omega_i=df_{ij}\), gives the infinitesimal line bundle with transition functions \(1+\epsilon f_{ij}\) and connection forms \(\epsilon\omega_i\). Changing the cocycle by \((g_j-g_i,dg_i)\) changes its local trivializations by \(1+\epsilon g_i\). Conversely, taking the \(\epsilon\)-coefficients recovers the cocycle class. A global one-form corresponds to the trivial line bundle with that connection; this identifies the vector kernel with the Hodge line. The construction and crystalline functoriality are \cite[I.4.1.4--I.4.2.1, pp.~46--49; II.1.5--II.1.6, pp.~65--66]{PeriodMazurMessingUniversal1974}.

We apply Messing's theorem to \(A_n=E_n^\vee\). The morphism on the special fiber is \(\pi_0^\vee\). Under \eqref{eq:period-projector-universal-extension-map}, its covariant crystal map on \(\operatorname{Lie}U(A_n)\) is precisely the contravariant map \(\pi_0^*=T_v\) on \(H^1\). Its action modulo \(p^n\) preserves the Hodge line, by \eqref{eq:period-projector-hodge-triangular-matrix}--\eqref{eq:period-projector-linear-iterate}. The filtration is admissible because \eqref{eq:period-projector-hodge-sequence} gives a locally free submodule and locally free quotient, reducing to the special-fiber vector kernel. Full faithfulness in Messing's equivalence therefore supplies a unique morphism \(\pi_n^\vee:E_n^\vee\to E_n^\vee\) lifting \(\pi_0^\vee\). Taking the dual gives

\begin{equation}
\pi_n:E_n\longrightarrow E_n.
\label{eq:period-projector-finite-lifts}
\end{equation}

For these two already specified lifts, the morphism map is the
special case \(\mathcal A=\mathcal B=E_R\) of
\eqref{eq:abelian-lift-hom-bijection}.  The objects are in the algebraic
image of Theorem~\ref{thm:abelian-lift-exact-image} because they are the
given elliptic scheme.  Its principal polarization also verifies the
image condition directly: every line is isotropic for its alternating
form, since \(\beta(av,bv)=ab\beta(v,v)=0\).
We retain the finite and formal inverse constructions here.

The inverse operation is reduction to the special fiber followed by the induced crystal map; thus these are the actual forward and inverse Hom maps in the deformation equivalence. Uniqueness makes the \(\pi_n\) compatible under \(R_{n+1}\to R_n\).

The ring \(R\) is complete noetherian for the ideal \((p)\), the scheme \(E_R\) is proper over \(R\), and its target is separated of finite type. Theorem~5.4.1 and Scholie~5.4.2 of \cite[pp.~156--157]{PeriodEGAIII1} therefore give the bijection

\begin{equation}
\operatorname{Hom}_R(E_R,E_R)
\xrightarrow{\ \sim\ }
\varprojlim_n\operatorname{Hom}_{R_n}(E_n,E_n).
\label{eq:period-projector-formal-hom}
\end{equation}

The forward map is reduction. The inverse algebraizes the compatible formal graphs \(\Gamma_{\pi_n}\subset E_n\times E_n\); the first projection of the resulting graph is an isomorphism, and the second projection composed with its inverse is the required morphism. Applying \eqref{eq:period-projector-formal-hom} yields \(\pi:E_R\to E_R\). The group-homomorphism identities hold modulo every \(p^n\) and hence hold over \(R\), by the injectivity in the same theorem applied to the proper sources \(E_R\times E_R\) and \(\operatorname{Spec}R\). Thus \(\pi\) is an endomorphism of the elliptic scheme.

Compatibility of \eqref{eq:period-projector-universal-extension-map} with actual morphisms gives \(\pi^*\equiv T_v\pmod {p^n}\) for every \(n\). The finite free module \(\mathcal H_v\) is \(p\)-adically separated, so

\begin{equation}
\pi^*=T_v\quad\text{on }\mathcal H_v.
\label{eq:period-projector-lifted-action}
\end{equation}

By \eqref{eq:period-projector-linear-iterate} this endomorphism acts nonscalarly. This completes the lifting step, including both its integral and residue-degree requirements.

\paragraph{Descent and the imaginary quadratic polynomial}
\label{par:period-projector-descent}
We place an algebraic closure \(\overline L\) of \(L\) inside an algebraic closure \(\Omega\) of \(L_v\), compatibly with \(L\hookrightarrow L_v\); we denote the inclusion by \(\iota\). We now prove that the generic-fiber endomorphism \(\pi\) is defined over a finite extension of \(L\).

We use the scalar-extension map
\begin{equation}
 \begin{aligned}
 B_\iota:\operatorname{End}_{\overline L}(E_{\overline L})
 &\longrightarrow\operatorname{End}_{\Omega}(E_{\Omega}),\\
 a&\longmapsto\eta\circ(a\otimes1)\circ\eta^{-1},
 \end{aligned}
 \label{eq:period-projector-endomorphism-base-change}
\end{equation}
where \(\eta\) is the base-change identification.  On affine coordinate
rings its underlying tensor isomorphism and inverse are
\[
 (r\otimes a)\otimes b\longmapsto r\otimes\iota(a)b,
 \qquad r\otimes b\longmapsto(r\otimes1)\otimes b.
\]
Faithful scalar extension makes \(B_\iota\) injective.
The following kernel construction gives its inverse on \(\pi\);
it gives the inverse on every nonzero endomorphism by the same formulas,
and sends the zero endomorphism to zero.

Its pullback \eqref{eq:period-projector-lifted-action} is nonzero, so \(\pi\) is a nonzero isogeny in characteristic zero. Let \(d=\deg\pi\) and \(G=\ker\pi(\Omega)\). This is a group of \(d\) points, so every element is killed by \(d\). The finite scheme \(E[d]\) is defined over \(L\); all of its geometric point coordinates are algebraic over \(L\). Hence

\[
G\subset E[d](\overline L).
\]

We form the quotient over \(\overline L\) explicitly by the fixed function field

\[
\overline L(E)^G
=\{u\in\overline L(E):\tau_g^*u=u\text{ for every }g\in G\},
\]

where \(\tau_g\) is translation by \(g\). Its smooth projective curve \(E/G\), with origin the image of \(0\), and the inclusion of function fields give a separable isogeny \(q_G:E\to E/G\) of kernel \(G\). Every nonidentity translation acts without fixed points, so the quotient has genus one by the unramified Riemann--Hurwitz formula. Over \(\Omega\), the map \(\pi\) factors uniquely as

\begin{equation}
E\xrightarrow{q_G}E/G\xrightarrow{j}E,
\label{eq:period-projector-kernel-descent-factorization}
\end{equation}

where \(j\) has degree one and preserves the origins. This quotient construction is also given in \cite[III.4.12, pp.~74--75]{C3EllipticSilverman2009}.

We check that \(j\) is defined over \(\overline L\). Choose short Weierstrass equations for \(E/G\) and \(E\) over \(\overline L\). An origin-preserving isomorphism between short Weierstrass equations in characteristic zero has the form \(x=u^2x',\ y=u^3y'\). The more general coordinate change has its translation and mixed terms forced to zero by the absence of \(x^2,xy,y\) terms. Comparing coefficients gives a fourth- or sixth-power equation for \(u\) with coefficients in \(\overline L\); at least one such nonzero coefficient exists because the discriminant is nonzero. Thus \(u\) is algebraic over the algebraically closed field \(\overline L\), and belongs to it. We have proved that \(j\), and therefore \(\pi\), is defined over \(\overline L\). Its finitely many coefficients lie in a number field \(M_0\supset L\). The inverse is \(B_\iota^{-1}(\pi)=j\circ q_G\).  Its base change equals \(\pi\) by the factorization, and injectivity of \(B_\iota\) proves independence of the quotient coordinates and all choices.  This verifies both inverse identities on endomorphisms.

We next produce its quadratic polynomial. Choose an embedding \(M_0\hookrightarrow\mathbf C\). We use the complex Lie group presentation

\begin{equation}
u:\mathbf C/\Lambda\xrightarrow{\ \sim\ }E(\mathbf C).
\label{eq:period-projector-complex-exponential}
\end{equation}

We can construct \eqref{eq:period-projector-complex-exponential} directly from the complex Lie group. Choose a nonzero invariant differential \(\omega\) and the invariant vector field \(V\) characterized by \(\omega(V)=1\). Its holomorphic flow exists locally by the analytic differential-equation theorem. Compactness of \(E(\mathbf C)\) supplies a uniform local continuation disk, so repeated continuation gives a flow for every complex time. Translation invariance and uniqueness give the additive homomorphism \(\exp(z)=\operatorname{Flow}_z(0)\) from \(\mathbf C\) to \(E(\mathbf C)\) with \(\exp^*\omega=dz\). Its derivative is invertible, so its image is open; connectedness makes that image the whole group. Its kernel \(\Lambda\) is discrete. The induced local isomorphism \(u:\mathbf C/\Lambda\to E(\mathbf C)\) is bijective and therefore biholomorphic. A discrete subgroup of \(\mathbf R^2\) has rank at most two, and a subgroup of rank zero or one gives a noncompact quotient: a nonzero real linear functional annihilating its real span descends to an unbounded function. Compactness therefore makes \(\Lambda\) a lattice of rank two. The inverse of \(u\) is \(P\mapsto\int_0^P\omega\pmod\Lambda\), because pullback along \(\exp\) turns that integral into the complex time coordinate. These explicit inverse maps are also recorded in \cite[VI.5.1.1--VI.5.2, pp.~173--174]{C3EllipticSilverman2009}.

The homomorphism \(\pi\) lifts through the exponential map to multiplication by its derivative \(\alpha\in\mathbf C\), so \(\alpha\Lambda\subset\Lambda\). This follows directly by differentiating the homomorphism identity; the lifted holomorphic homomorphism of \((\mathbf C,+)\) has constant derivative and takes \(0\) to \(0\). If \(\alpha\) were real, its real-linear matrix in a lattice basis would be \(\alpha I_2\). Preservation of the lattice would make \(\alpha\) an integer, and \eqref{eq:period-projector-complex-exponential} would give \(\pi=[\alpha]\). That would make \(\pi^*=\alpha I\), contradicting \eqref{eq:period-projector-lifted-action}. Thus \(\alpha\notin\mathbf R\).

The matrix of multiplication by \(\alpha\) on \(\Lambda\) is an integral \(2\times2\) matrix. Its characteristic polynomial is

\begin{equation}
P(Z)=Z^2-tZ+d_0\in\mathbf Z[Z],\qquad
t=\alpha+\overline\alpha,\quad d_0=\alpha\overline\alpha,
\label{eq:period-projector-quadratic-polynomial}
\end{equation}

with discriminant \(-4(\operatorname{Im}\alpha)^2<0\). Hence \(P\) is irreducible over \(\mathbf Q\) and its splitting field is an imaginary quadratic field.

We justify the passage from this lattice polynomial to de Rham cohomology without an unspecified identification. The relation \(P(\alpha)=0\), followed through \eqref{eq:period-projector-complex-exponential}, gives the algebraic endomorphism identity

\begin{equation}
\pi^2-[t]\pi+[d_0]=0.
\label{eq:period-projector-endomorphism-polynomial}
\end{equation}

For group endomorphisms \(r,s\) of an elliptic curve, \((r+s)^*=r^*+s^*\) on \(H^1\). Indeed, under the degree-one Künneth map

\[
H^1(E)\oplus H^1(E)\xrightarrow{(x,y)\mapsto\operatorname{pr}_1^*x+\operatorname{pr}_2^*y}H^1(E\times E),
\]

whose inverse is restriction to the two axes, the addition map pulls \(x\) back to \((x,x)\). Pulling this identity along \((r,s):E\to E\times E\) proves the assertion. Composition is contravariant, and powers of a single endomorphism commute. Thus \eqref{eq:period-projector-endomorphism-polynomial} gives

\begin{equation}
P(T)=0,\qquad T=\pi^*\text{ on }H\otimes_L M_0.
\label{eq:period-projector-derham-polynomial}
\end{equation}

The map \(T\) remains nonscalar because its extension to \(\Omega\) equals the nonscalar matrix in \eqref{eq:period-projector-lifted-action}. Therefore its degree-two characteristic polynomial is exactly \(P\).

We enlarge \(M_0\) to a number field \(M\) containing both roots \(\lambda,\lambda'\) of \(P\), and put \(K=\mathbf Q(\lambda)\subset M\). We have proved that \(K\) is imaginary quadratic and that \(\lambda'\) is its nontrivial conjugate of \(\lambda\). No property of the completion of \(M\) at the initially selected prime is needed in this descent argument: equality of matrices is checked through the injective field map into \(\Omega\).

\paragraph{The spectral projector and coefficient Frobenius}
\label{par:period-projector-spectral}
At the originally selected completion, \(e\) commutes with \(T_v=\Phi_v^f\). Using \eqref{eq:period-projector-lifted-action} and the injective scalar extension to \(\Omega\), we obtain

\begin{equation}
[e_M,T]=0\quad\text{over }M.
\label{eq:period-projector-commutation}
\end{equation}

The two eigenspaces of \(T\) are one-dimensional. Their projectors and the corresponding direct-sum maps are

\begin{equation}
P_\lambda=\frac{T-\lambda'I}{\lambda-\lambda'},\qquad
P_{\lambda'}=\frac{T-\lambda I}{\lambda'-\lambda},
\label{eq:period-projector-spectral-projectors}
\end{equation}

\[
H\otimes_L M\longrightarrow\ker(T-\lambda I)\oplus\ker(T-\lambda'I),
\qquad x\longmapsto(P_\lambda x,P_{\lambda'}x),
\]

with inverse \((x,y)\mapsto x+y\). Equations \eqref{eq:period-projector-derham-polynomial} and \(\lambda\ne\lambda'\) verify these formulas directly. By \eqref{eq:period-projector-commutation}, \(e_M\) preserves both eigenspaces. Idempotence makes its scalar on each line either \(0\) or \(1\), and rank one makes those two scalars different. Consequently, \(e_M\) is one of the two operators \eqref{eq:period-projector-spectral-projectors}. We may name the roots so that

\begin{equation}
e_M=\frac{T-\lambda'I}{\lambda-\lambda'}.
\label{eq:period-projector-spectral-expression}
\end{equation}

We also give the scalar-algebra maps underlying this decomposition.
The homomorphism \(\iota:K=\mathbf Q[Z]/(P)\to M[T]\) sends
\(Z\) to \(T\); its scalar extension is
\[
 K\otimes_{\mathbf Q}M\longrightarrow M[T],
 \qquad a\otimes b\longmapsto b\iota(a),
\]
with inverse \(uI+vT\mapsto1\otimes u+\lambda\otimes v\).
Evaluation at the two roots gives the further isomorphism and its inverse
\begin{equation}
 \begin{aligned}
 \Psi:M[T]&\longrightarrow M\times M,
       &f(T)&\longmapsto(f(\lambda),f(\lambda')),\\
 \Psi^{-1}:M\times M&\longrightarrow M[T],
       &(u,v)&\longmapsto uP_\lambda+vP_{\lambda'}.
 \end{aligned}
 \label{eq:period-projector-scalar-algebra}
\end{equation}
The identities \(P_\lambda^2=P_\lambda\),
\(P_{\lambda'}^2=P_{\lambda'}\),
\(P_\lambda P_{\lambda'}=0\), and
\(P_\lambda+P_{\lambda'}=I\) prove multiplicativity and both inverse
identities.  These maps give the coefficient-field relation explicitly.

We spread \(\pi\) over a localization of \(\mathcal O_M\). This removes only finitely many places: the curve, its endomorphism, and the identities defining a group endomorphism have finitely many equations and coefficients. At every remaining unramified good place \(w\) of \(M\), naturality of absolute Frobenius for the reduced morphism \(\pi\) yields

\begin{equation}
\Phi_wT=T\Phi_w,\qquad\varphi_w(T)=T.
\label{eq:period-projector-endomorphism-frobenius}
\end{equation}

Indeed, absolute Frobenius commutes with every morphism in characteristic \(p\); pulling back on crystals and using the functorial comparison gives exactly this semilinear equation.

Applying \eqref{eq:period-projector-semilinear-action} to \eqref{eq:period-projector-spectral-expression}, with its scalar coefficients included, now gives the full formula

\begin{equation}
\varphi_w(e_M)
=\frac{T-\sigma_w(\lambda')I}{\sigma_w(\lambda)-\sigma_w(\lambda')}.
\label{eq:period-projector-coefficient-action}
\end{equation}

For a rational prime \(p\) unramified in \(M\), the restriction of \(\sigma_w\) to the embedded completion of \(K\) is the Frobenius of that unramified local extension. At a split prime of \(K/\mathbf Q\), that completion is \(\mathbf Q_p\), so \(\sigma_w\) fixes both roots. At an inert prime, that completion is the unramified quadratic extension of \(\mathbf Q_p\), so \(\sigma_w\) exchanges the two roots. Formula \eqref{eq:period-projector-coefficient-action} therefore gives, at every \(w\mid p\),

\begin{equation}
\varphi_w(e_M)=
\begin{cases}
e_M,&p\text{ splits in }K,\\[2mm]
I-e_M,&p\text{ is inert in }K.
\end{cases}
\label{eq:period-projector-split-inert-action}
\end{equation}

The two values differ: equality would imply \(e_M=\tfrac12I\), whose square is \(\tfrac14I\), contradicting idempotence. Thus, outside a finite set, the fixed-place set over \(M\) is exactly the union of all places above split rational primes of \(K\).

\paragraph{The exact weighted limit}
\label{par:period-projector-weighted-limit}
We apply the unconditional Chebotarev theorem to the quadratic extension \(K/\mathbf Q\). Its identity conjugacy class has proportion \(1/2\), and hence

\begin{equation}
\pi_{\mathrm{sp}}(X)\sim\frac12\operatorname{Li}(X).
\label{eq:period-projector-split-prime-count}
\end{equation}

The unconditional estimate in \cite[Theorem~1.1, p.~2]{PeriodThornerZamanChebotarev2018v3} implies \eqref{eq:period-projector-split-prime-count} for this fixed extension. Its possible exceptional-zero term is \(o(\operatorname{Li}(X))\) because its exponent is strictly below \(1\); the remaining error tends to zero relative to the main term. No hypothesis about zeros is used here.

The same theorem applied to the nonidentity conjugacy class gives the inert-prime count \(\pi_{\mathrm{in}}(X)\sim\tfrac12\operatorname{Li}(X)\). Every rational prime outside the finite ramified set belongs to one of these two classes, so their sum gives \(\pi(X)\sim\operatorname{Li}(X)\). Partial summation now gives

\begin{equation}
\theta_{\mathrm{sp}}(X)
=\sum_{\substack{p\leq X\\p\mathrm{\ split\ in\ }K}}\log p
=\frac12X+o(X),
\qquad
\theta(X)=\sum_{p\leq X}\log p=X+o(X).
\label{eq:period-projector-prime-log-sums}
\end{equation}

For either prime set \(\mathcal P\), with \(\theta_{\mathcal P}(t)=ct+o(t)\), a second partial summation gives

\begin{equation}
\sum_{\substack{p\leq X\\p\in\mathcal P}}\frac{\log p}{p}
=\frac{\theta_{\mathcal P}(X)}{X}
+\int_2^X\frac{\theta_{\mathcal P}(t)}{t^2}\,dt
=c\log X+o(\log X).
\label{eq:period-projector-weighted-partial-summation}
\end{equation}

To justify the last error, for every \(\epsilon>0\) we bound \(|\theta_{\mathcal P}(t)-ct|\leq\epsilon t\) beyond a fixed threshold. The tail integral is at most \(\epsilon\log X\), and the initial integral is constant. Finally,

\begin{equation}
\sum_p\left(\frac{\log p}{p-1}-\frac{\log p}{p}\right)
=\sum_p\frac{\log p}{p(p-1)}<\infty.
\label{eq:period-projector-weight-comparison}
\end{equation}

Thus replacing \(p\) by \(p-1\) in \eqref{eq:period-projector-weighted-partial-summation} changes the sum by \(O(1)\). In particular \(W(X)\sim\log X\), as used in the base-change argument.

For every rational prime outside the excluded finite set, \(\sum_{w\mid p}[M_w:\mathbf Q_p]=[M:\mathbf Q]\). Equation \eqref{eq:period-projector-split-inert-action} therefore yields

\begin{equation}
N_M(e_M;X)
=[M:\mathbf Q]
\sum_{\substack{p\leq X\\p\mathrm{\ split\ in\ }K}}
\frac{\log p}{p-1}+O(1).
\label{eq:period-projector-split-numerator}
\end{equation}

Equations \eqref{eq:period-projector-prime-log-sums}--\eqref{eq:period-projector-split-numerator} show that the weighted limit over \(M\) is \(1/2\), and \eqref{eq:period-projector-numerator-base-change} gives the same limit over \(L\).

We have proved the value \(1/2\) in the infinite fixed-place case.
The finite case has a bounded numerator and denominator tending to infinity,
so its value is zero.  This proves the complete classification.

\end{proof}

\begin{corollary}[The lower density and the local equation]
\label{cor:period-projector-original-density-bound}
For every rank-one projector \(e\) as above, the lower limit \(\underline\delta(e)\) of the ratio in \eqref{eq:period-projector-classification} satisfies \[ \underline\delta(e)=\delta(e)\leq\frac12, \]
and the local fixedness condition is exactly
\eqref{eq:period-projector-local-fixedness}.
\end{corollary}
\begin{proof}
\label{proof:period-projector-original-density-bound}
\textbf{Proof outline.}
The lower limit is the full limit already computed, and the coordinate maps for an arbitrary projector give the local equation.

Theorem~\ref{thm:period-projector-density-classification} computes the
full limit and therefore its lower limit.  Proposition~\ref{prop:period-projector-semilinear-formula}
proves the local equation and supplies the forward and inverse coordinate
maps for every rank-one projector.
\end{proof}

\paragraph{Relation to the literature and the neighboring results.} The ratio in \eqref{eq:period-projector-classification} is the one in the density convention of \cite[Definition~2.3.1, p.~7]{PeriodTangCycles2017v3}. The proof establishes the complete elliptic statement through the explicit
endomorphism and coefficient action above. The local lifting step is compatible with
Theorem~\ref{thm:abelian-lift-exact-image} and its exact Hom inverse
\eqref{eq:abelian-lift-algebraic-arrow-inverse}.
Its nonscalar Frobenius construction also yields the local obstruction
of Proposition~\ref{prop:period-one-place-frobenius}: a non-CM curve has
no such noninteger endomorphism after the descent map just proved.

\subsection{CM and the ordinary theta correction}

Let \(E/\mathbf Q\) correspond to the normalized rational newform
\[
 f(q)=\sum_{n\ge1}b(n)q^n,\qquad
 \varepsilon(q)=\sum_{n\ge1}\frac{b(n)}nq^n,
\]
and let \(N\) be its conductor. Throughout this subsection,
\(p\ge5\) is a good ordinary prime. Write
\[
 T^2-b(p)T+p=(T-\beta)(T-\beta'),\qquad
 v_p(\beta)=0,\quad v_p(\beta')=1,\quad
 \beta'=\frac p\beta.
\]
The two roots lie in \(\mathbf Q_p\), by Hensel lifting the
distinct roots \(0,b(p)\) modulo \(p\). Put
\[
 Vg(q)=g(q^p),\qquad \theta=q\frac d{dq}.
\]
We use the overconvergent spaces of
\citet[Definition~3.1 and Theorem~3.3, pp.~5--6]
{CandeloriCastella2017}: a form is a rigid section on some
sufficiently small wide-open neighborhood \(W\) of the ordinary
locus, with the cusps removed. Write \(W^\circ\) for this
punctured neighborhood. In weight zero these sections are
analytic functions. The Kodaira--Spencer map in weight two is
\[
 g\longmapsto g(q)\frac{dq}{q};
\]
it identifies the quotient by \(\theta\) with
\(H^1_{\mathrm{dR}}(W^\circ)\). The proper \(f\)-component
\(M_f\) injects into this quotient. Coefficients may be extended
from the chosen complete discretely valued subfield
\(K_p\subset\mathbf C_p\).

\begin{proposition}[CM and the ordinary theta correction]
\label{prop:ordinary-theta-criterion}
With the preceding definitions, the following are equivalent:
\[
 E\text{ has CM},\qquad
 f-\beta Vf\in\operatorname{im}\theta,\qquad
 \Phi(\operatorname{Fil}^1)=\operatorname{Fil}^1.
\]
Here \(\Phi\) is crystalline Frobenius on \(M_f\), transported
from \(H^1_{\mathrm{dR}}(E/\mathbf Q_p)\), and the theta image is
taken in the overconvergent spaces just specified.

Suppose \(E\) is non-CM. Let \(r\) be any weakly holomorphic
weight-two form over \(K_p\), with zero residues and with class
\(\delta\in M_f\otimes_{\mathbf Q_p}K_p\). For any formal
primitive \(B\) satisfying \(\theta B=r\), there is exactly one
\(\alpha\in\mathbf C_p\) such that
\[
 G_\alpha=(B-\alpha\varepsilon)
       \left|\left(1-\frac{\beta'}pV\right)\right.
\]
is overconvergent. Its exact defining equation is
\[
 \left(1-\frac{\Phi}{\beta}\right)
       \bigl(\delta-\alpha[f]\bigr)=0.
\]
Moreover, \(\alpha=0\) exactly when \(\delta\) belongs to the
crystalline unit-root line \(\ker(\Phi-\beta)\), after scalar
extension to \(K_p\).
\end{proposition}

\sourcecredit{The quotient and Frobenius operators are constructed by \citet[Proposition~4.3 and Theorems~5.1,5.4, pp.~222--225]{ColemanClassical1996}; the punctured ordinary spaces and the correction method are treated by \citet[Definition~3.1, Theorem~3.3, equation~(6) and Theorem~5.3, pp.~5--6,11]{CandeloriCastella2017}. The local indecomposability input is \citet[Theorem~5.1, p.~870]{Hida2013}, with the comparison and full-faithfulness maps of \citet[\S\S5.5.1--5.5.3 and 6.1.4, pp.~165--166,172--173]{FontaineSemistable1994}. See also \citet[Theorem~(1.3), author manuscript pp.~3--4]{EmertonCMUndated}. The restriction maps \(S^\dagger_0(N)\to H^0(W^\circ,\mathcal O)\) and \(S^\dagger_2(N)\to H^0(W^\circ,\omega^2)\) commute with \(\theta\), since restriction commutes with \(d\) under Kodaira--Spencer. The proof below gives the curve and level maps, the CM endomorphism argument, and the exact correction for every stated second-kind representative and formal primitive, using Hida's theorem directly for the specified quotient.}

\begin{proof}\label{proof:ordinary-theta-criterion}
\textbf{Proof outline.}\quad
Pullback and trace identify the elliptic cohomology with the
modular component. The ordinary Frobenius lift gives
\([Vr]=\Phi[r]/p\). Its two eigenlines determine the theta
obstruction. A CM endomorphism preserves the Hodge line under
Frobenius, and the reverse implication follows by carrying a
filtered Frobenius projector to a local Tate projector.
Finally, the theta quotient turns the resulting scalar equation
into an analytic primitive with the specified expansion.

\paragraph{The curve, filtration and comparison maps.}
Choose a modular parametrization
\(\pi:X_0(N)\to E\) of degree \(d>0\), a nonzero rational
differential \(\omega\) on \(E\), and \(m\in\mathbf Q^\times\)
such that
\[
 \pi^*\omega=m f(q)\frac{dq}{q}.
\]
The maps identifying the two-dimensional component are
\[
 T=\pi^*:H^1_{\mathrm{dR}}(E/\mathbf Q_p)\longrightarrow M_f,
 \qquad
 T^{-1}=\frac1d\pi_*.
\]
For a function-field extension \(L/K\), the trace on
meromorphic differentials is
\[
 \operatorname{Tr}_\pi(\lambda\pi^*\nu)
       =\operatorname{Tr}_{L/K}(\lambda)\nu.
\]
It commutes with differentiation and carries second-kind
differentials to second-kind differentials, including at branch
points. It therefore induces the indicated cohomological trace,
and \(\pi_*\pi^*=d\). The identity
\(T[\omega]=m[f]\) identifies the Hodge line with
\(\mathbf Q_p[f]\).

The same pullback and trace exist in etale and crystalline
cohomology. The functorial comparison isomorphisms respect these
maps and their cup-product adjunction, so \(T\) intertwines
crystalline Frobenius. In particular, writing
\[
 D=H^1_{\mathrm{dR}}(E/\mathbf Q_p)
   \simeq H^1_{\mathrm{cris}}(\widetilde E/\mathbf Z_p)
                       \otimes\mathbf Q_p,
\]
the good-reduction comparison is
\[
 \alpha_{\mathrm{cris}}:
 B_{\mathrm{cris}}\otimes_{\mathbf Q_p}D
 \xrightarrow{\ \sim\ }
 B_{\mathrm{cris}}\otimes_{\mathbf Q_p}
 H^1_{\text{ét}}
       (E_{\overline{\mathbf Q}_p},\mathbf Q_p).
\]
It respects Frobenius and Galois action, and after extension to
\(B_{\mathrm{dR}}\) respects the Hodge filtration
\citep[\S6.1.4, pp.~172--173]{FontaineSemistable1994}.
Thus \(D\) is admissible and weakly admissible. Its filtration
has \(\operatorname{Fil}^0D=D\),
\(\dim\operatorname{Fil}^1D=1\), and
\(\operatorname{Fil}^2D=0\).

The Frobenius polynomial is \(T^2-b(p)T+p\). Set
\[
 U_0=\ker(\Phi-\beta),\qquad
 L_1=\ker(\Phi-\beta'),\qquad D=U_0\oplus L_1.
\]
Their projectors are
\[
 e_0=\frac{\Phi-\beta'}{\beta-\beta'},\qquad
 e_1=\frac{\Phi-\beta}{\beta'-\beta}.
\]
The Hodge line is transverse to \(U_0\). Indeed, equality would
give the induced filtered subobject \(U_0\) the invariants
\[
 t_H(U_0)=1,\qquad t_N(U_0)=v_p(\beta)=0,
\]
contradicting weak admissibility
\citep[\S\S4.4.1--4.4.3 and 5.5.3,
pp.~150--151,166]{FontaineSemistable1994}.
Choose nonzero vectors \(u\in U_0\), \(v\in L_1\), and write,
after transport to \(M_f\),
\[
 [f]=xu+yv,\qquad y\ne0.
\]
Since \(\beta\ne\beta'\), the Hodge line is Frobenius-stable
exactly when it equals \(L_1\), equivalently when \(x=0\).

\paragraph{CM and the stable Hodge line.}
Suppose first that \(E\) has CM. Choose a nonrational
endomorphism \(j\), defined over a number field, and a finite
extension \(K/\mathbf Q_p\) over which \(j\) and its two
eigenvalues are defined. Let \(K_0\) be the maximal unramified
subfield and \(s=[K_0:\mathbf Q_p]\). The endomorphism \(j\)
extends to the good-reduction abelian model over
\(\mathcal O_K\) by the Neron mapping property. Thus its
reduction and the following functorial crystalline map belong
to this actual endomorphism, including when \(K\) is ramified.
Under the base-change maps
\[
 D_{K_0}=K_0\otimes_{\mathbf Q_p}D,\qquad
 H^1_{\mathrm{dR}}(E_K/K)
       =K\otimes_{K_0}D_{K_0},
\]
crystalline Frobenius is \(\sigma\otimes\Phi\), whose \(s\)-th
power is \(1\otimes\Phi^s\). The map \(j^*\) commutes with it
and preserves the Hodge filtration.

Its two cohomological eigenvalues are distinct. Over
\(\mathbf C\), the rational cohomology of a CM elliptic curve
is a rank-one module over its quadratic CM field; hence the
characteristic polynomial of \(j^*\) is the field norm
polynomial of \(j\). Algebraic de Rham comparison and base
change give that same polynomial over \(K\). The Hodge line is
one of its one-dimensional eigenspaces. Commutation with
\(j^*\) therefore makes this line stable under \(\Phi^s\).
Since \(v_p(\beta^s)=0\) and
\(v_p((\beta')^s)=s\), the identity
\[
 \Phi=\beta\,1+
 \frac{\beta'-\beta}{(\beta')^s-\beta^s}
             \bigl(\Phi^s-\beta^s1\bigr)
\]
shows that the line is stable under \(\Phi\). The identity is
checked on the two eigenlines. Stability descends from \(K\)
to \(\mathbf Q_p\) by injective scalar extension.

Conversely, suppose the Hodge line is stable. It is \(L_1\),
so \(e_0\) and \(e_1\) preserve the full filtration and commute
with Frobenius. Fontaine's inverse functor recovers
\(V_{\mathrm{et}}=H^1_{\text{ét}}
(E_{\overline{\mathbf Q}_p},\mathbf Q_p)\) from \(D\) as
\[
 V_{\mathrm{cris}}(D)=
 (B_{\mathrm{cris}}\otimes D)^{\varphi=1}
 \cap\operatorname{Fil}^0(B_{\mathrm{dR}}\otimes D).
\]
The operator \(1\otimes e_0\) preserves this intersection.
Equivalently,
\(\alpha_{\mathrm{cris}}(1\otimes e_0)
\alpha_{\mathrm{cris}}^{-1}\) restricts to a
\(\mathbf Q_p\)-linear Galois-equivariant projector on
\(V_{\mathrm{et}}\). Its image and kernel have dimension one:
after \(B_{\mathrm{cris}}\)-extension they are the images of
the rank-one projectors \(e_0,e_1\). This gives explicitly the
full-faithfulness map of
\citet[\S5.5.2, pp.~165--166]{FontaineSemistable1994}.
The evaluation pairing
\[
 V_{\mathrm{et}}
   \simeq\operatorname{Hom}_{\mathbf Q_p}(V_pE,\mathbf Q_p)
\]
carries the dual projector to a splitting of \(V_pE\), and
hence of its restriction to inertia at \(p\).

Apply \citet[Theorem~5.1, p.~870]{Hida2013} with real
multiplication field \(F=\mathbf Q\), ring
\(\mathcal O=\mathbf Z\), and field of definition
\(k=\mathbf Q\). The principal polarization has degree one,
both unramifiedness hypotheses hold, and ordinary good
reduction gives the required ordinary \(p\)-part. The theorem
excludes this splitting for a non-CM elliptic curve.
The rational splitting also gives the integral version of
the obstruction: on inertia the ordinary connected-etale
sequence has characters \(\chi_{\mathrm{cyc}}\) and \(1\).
Choose \(g\) with
\(\chi_{\mathrm{cyc}}(g)-1\in\mathbf Z_p^\times\). The
projector
\[
 \frac{\rho_p(g)-1}{\chi_{\mathrm{cyc}}(g)-1}
\]
preserves the Tate lattice and commutes with all inertia
operators in the split representation. Thus it would split
the integral inertia module as well. We have proved that
Frobenius stability of the Hodge line is equivalent to CM
at every prime in the stated range.

\paragraph{Theta, Frobenius and the level convention.}
The weight-two Kodaira--Spencer map satisfies
\[
 dH=(\theta H)\frac{dq}{q}.
\]
It therefore gives the exact map
\[
 \frac{H^0(W^\circ,\omega^2)}
      {\theta H^0(W^\circ,\mathcal O)}
       \simeq H^1_{\mathrm{dR}}(W^\circ).
\]
This is
\citet[Proposition~4.3 and Theorem~5.4,
pp.~222,225]{ColemanClassical1996} in weight two, with the
punctured formulation of
\citet[Theorem~3.3, pp.~5--6]{CandeloriCastella2017}.
Proper cohomology injects. One can check injectivity over
\(\mathbf C_p\) by deleting small closed cusp disks and using
\citet[Theorem~4.2 and Proposition~4.4,
pp.~224--227]{ColemanReciprocity1989}: the resulting
wide-open cohomology is the algebraic cohomology of a
punctured curve. A second-kind differential that becomes
exact there is the differential of a rational function, so
was already zero in proper cohomology. Restriction to that
smaller domain proves the required injection for
\(W^\circ\).

On \(X_0(N)\), the canonical-subgroup quotient is
\[
 (A,C_N)\longmapsto
       (A/C_{\mathrm{can}},\operatorname{image}(C_N)).
\]
On a Tate curve it is induced by \(z\mapsto z^p\),
from \(\operatorname{Tate}(q)\) to
\(\operatorname{Tate}(q^p)\), and sends \(\mu_N\) to
\(\mu_N\). It lifts Frobenius on the ordinary special
fiber. Consequently its pullback on differentials is
\[
 g(q)\frac{dq}{q}\longmapsto
          p\,g(q^p)\frac{dq}{q}.
\]
The restriction and crystalline comparison maps therefore
give, on \(M_f\),
\[
                         [Vg]=\frac1p\Phi[g].            \tag{*}
\]

For a \(\Gamma_1\) point presentation, write
\[
 d_a(A,P)=(A,aP),\qquad
 \phi(A,P)=(A/C_{\mathrm{can}},\pi_{\mathrm{can}}P).
\]
At the Tate cusp with \(P=\zeta_N\), the quotient sends
\(\zeta_N\) to \(\zeta_N^p\). To keep the same expansion
cusp, the map is
\[
 \psi=d_{p^{-1}}\circ\phi,\qquad
 \psi(A,P)=
       (A/C_{\mathrm{can}},p^{-1}\pi_{\mathrm{can}}P).
\]
Its pullback is \(\phi^*d_{p^{-1}}^*\), so
\[
                       p[Vg]=\Phi d_{p^{-1}}^*[g].
\]
The diamond map \(d_{p^{-1}}^*\) is the identity on \(M_f\).
Indeed, for
\(\rho:X_1(N)\to X_0(N)\), \(\rho(A,P)=(A,\langle P\rangle)\),
that component is the image of \(\rho^*\); its inverse on
the image is \((\deg\rho)^{-1}\rho_*\).
This proves (*) also for representatives that are invariant
only in cohomology. For the arithmetic \(\mu_N\)-level
model, the expansion-preserving map is
\[
 (A,\iota)\longmapsto
       (A/C_{\mathrm{can}},\pi_{\mathrm{can}}\iota[p^{-1}]).
\]
The conversion to the point model is
\(P=\iota(\zeta_N)\), with inverse
\(\iota_P(\zeta_N^j)=[j]P\).
Adjoining \(\zeta_N\) is unramified at \(p\); the equality on
the trivial-character component descends by scalar
extension.

Coleman's construction gives the same normalization: modular
\(U\) acts as crystalline Verschiebung on this quotient,
\(\Phi\,\mathrm{Ver}=p\), and \(V=U^{-1}\)
\citep[Theorems~5.1 and 5.4,
pp.~223,225]{ColemanClassical1996}.
The Fourier convention gives \(U_2\theta=p\theta U_0\).
For \(g=\sum a_nq^n\), the \(q^n\) coefficients of \(\theta Ug\) and \(U\theta g\) are \(na_{pn}\) and \(pna_{pn}\). The sentence before Theorem~5.4 on Coleman's p.~225 prints \(\theta U=pU\theta\); the relation used here is the one just computed, and the theta image is preserved by it.
Thus the eigenvalues are
\[
 \begin{array}{c|ccc}
       &\Phi&V&U\\ \hline
 U_0   &\beta&1/\beta'&\beta'\\
 L_1   &\beta'&1/\beta&\beta
 \end{array}.
\]
The name unit-root line in the proposition refers to
\(\Phi\). All these maps allow restriction to a smaller
ordinary neighborhood when \(V\) is applied.

It follows from (*) and the injective quotient map that
\[
 \begin{split}
 f-\beta Vf\in\operatorname{im}\theta
 &\Longleftrightarrow
       (1-\Phi/\beta')[f]=0\\
 &\Longleftrightarrow
       (1-\beta/\beta')xu=0\\
 &\Longleftrightarrow
       \operatorname{Fil}^1=L_1.
 \end{split}
\]
The scalar \(1-\beta/\beta'\) is nonzero. The already proved
CM equivalence now proves the first assertion.

\paragraph{The correction for every representative and primitive.}
The zero residues of \(r\) make \(r(q)dq/q\) a second-kind
differential. It has no poles on \(W^\circ\), and its proper
class is the prescribed \(\delta\). Direct differentiation
of Laurent series gives
\[
 \theta V=pV\theta,\qquad
 \theta G_\alpha=(1-\beta'V)(r-\alpha f).
\]
Using (*) and \(\beta\beta'=p\), its class is exactly
\[
 [\theta G_\alpha]
   =(1-\beta'\Phi/p)(\delta-\alpha[f])
   =(1-\Phi/\beta)(\delta-\alpha[f]).
\]
Write \(\delta=su+tv\), while \([f]=xu+yv\) with \(y\ne0\).
Then
\[
 (1-\Phi/\beta)(\delta-\alpha[f])
       =(1-\beta'/\beta)(t-\alpha y)v.
\]
Hence the unique solution is
\[
 \alpha=\frac t y
     =\frac{\ell(\delta)}{\ell([f])},
\]
where \(\ell\) is any nonzero linear functional annihilating
\(U_0\). This quotient is unchanged by rescaling \(\ell\).
Its inverse relation is
\[
                       \delta=\alpha[f]+u_0,\qquad u_0\in U_0.
\]
It proves the asserted vanishing criterion.

The solution \(\alpha_0\) belongs to \(K_p\), since
\(\delta\), the roots and the component are defined over
that field. The theta quotient supplies an analytic
function \(H\) over \(K_p\) with
\[
 \theta H=(1-\beta'V)(r-\alpha_0f).
\]
At the cusp, \(H\) and the specified formal series
\(G_{\alpha_0}\) have the same coefficients at every
nonzero exponent. They differ by a constant in
\(\mathbf C_p\), which can be added to \(H\). Thus the
specified expansion itself is overconvergent.

Conversely, overconvergence of \(G_\alpha\) for any
\(\alpha\in\mathbf C_p\) makes the displayed derivative
class zero. Injectivity of proper cohomology into the
\(\mathbf C_p\) wide-open quotient forces the same
cohomological equation. Its nonzero coefficient
\((1-\beta'/\beta)yv\) then forces
\(\alpha=\alpha_0\). This proves uniqueness over all of
\(\mathbf C_p\).
Finally, replacing \(B\) by \(B+C\) changes \(G_\alpha\)
by exactly \((1-\beta'/p)C\), an analytic constant. The
assertion therefore holds for every formal primitive,
with no additive-constant choice left implicit.
\end{proof}

\subsection{Two jets of a real elliptic period product}

\begin{proposition}[Two jets of the actual period product]
\label{prop:period-product-jets}
Let
\[
 E:\quad y^2=4(x-e_1)(x-e_2)(x-e_3)
\]
be an algebraic real short Weierstrass model with
\(e_1>e_2>e_3\), in the differential coordinates
\(\omega=dx/y\) and \(\xi=x\,dx/y\). Let \(h,c\) be its actual
coefficients, characterized by
\(\eta_j=h\omega_j+c\overline{\omega_j}\) and
\(c=\pi/\operatorname{Im}(\overline{\omega_1}\omega_2)>0\).
Put
\[
 \delta=e_1-e_3,\qquad
 m_0=\frac{e_2-e_3}{\delta}\in(0,1),\qquad
 F(m)=K(m)K(1-m),
\]
where
\[
 K(m)=\int_0^{\pi/2}(1-m\sin^2\theta)^{-1/2}\,d\theta
\]
uses the parameter convention. At \(m=m_0\),
\[
 h=\delta\left(m(1-m)\frac{F'}F-\frac{2m-1}{3}\right),
 \qquad c=\frac{\delta\pi}{4F}.
\]
The two numbers \(F'(m_0)/F(m_0)\) and
\(F''(m_0)/F(m_0)\) cannot both be algebraic.
For every \(C\in\mathbf C^\times\), the first three Taylor
coefficients of \(CF(m_0+z)\) cannot all be algebraic.
Consequently no nonzero constant multiple of this actual germ has
all its Taylor coefficients algebraic, and no such multiple is an
ordinary \(G\)-function germ over \(\overline{\mathbf Q}\).
\end{proposition}
\sourcecredit{The classical integral and differential identities are those of \citet[\S\S19.2, 19.4, 19.7]{DLMFEllipticIntegrals} and \citet[\S\S23.2, 23.6]{DLMFWeierstrass}; their exact parameter conversion, cycle maps, and signs are proved below. The transcendence input is Proposition~\ref{prop:c7-conjugate-quotient}. The ordinary \(G\)-function definition is \citet[Definition~1]{FischlerRivoalGValues2014}.}

\begin{proof}\label{proof:period-product-jets}
We compute the two periods and quasi-periods on explicit oriented
cycles, and use their differential equation to express \(h,c^2\)
in terms of the two derivative ratios. The already proved
arithmetic obstruction for \((h,c)\) then gives the conclusion.
All primes in this proof mean differentiation in the parameter \(m\).
Write
\[
 u=K(m),\qquad v=K(1-m),\qquad q=m(1-m),
\]
and introduce the second-kind integrals
\[
 \mathcal E(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2\theta}\,d\theta,
 \qquad \mathcal E_c(m)=\mathcal E(1-m).
\]
For \(0<m<1\) these integrals are positive, and their integrands
extend holomorphically to a complex neighborhood of \(m\), uniformly
on the integration interval. Thus differentiation under the integral
and all the local Taylor expansions used below are valid.
In particular \(F(m_0)>0\).

The DLMF convention uses a modulus \(k\). The exact substitutions are
\[
 \begin{gathered}
 m=k^2,\quad k=\sqrt m,\quad k'=\sqrt{1-m},\quad
 \frac{d}{dk}=2k\frac{d}{dm},\\
 K_{\mathrm{DLMF}}(k)=u(m),\qquad
 K'_{\mathrm{DLMF}}(k)=v(m).
 \end{gathered}
\]
The source's prime on \(K'_{\mathrm{DLMF}}\) denotes the complementary
integral. It is not the derivative denoted here by \(u'\) or \(v'\).
These substitutions follow from the defining integrals in
\citet[equations~19.2.4--19.2.5 and 19.2.8--19.2.9]{DLMFEllipticIntegrals}.

\paragraph{The two cycles and their periods.}
Keep \(\delta\) fixed. The equations
\(e_1-e_3=\delta\), \(e_2-e_3=m\delta\), and
\(e_1+e_2+e_3=0\) give the inverse formulas
\[
 e_1=\frac{2-m}{3}\delta,\qquad
 e_2=\frac{2m-1}{3}\delta,\qquad
 e_3=-\frac{1+m}{3}\delta.
\]
At \(m_0\) these recover the given short model and its differential
scale. Choose the positive square root \(\sqrt\delta\).
Let \(\gamma_1\) go from \(e_3\) to \(e_2\) on the positive-real
\(y\)-sheet, returning on the opposite sheet. Let \(\gamma_2\) go
from \(e_1\) to \(e_2\) on the positive-imaginary \(y\)-sheet,
returning on the opposite sheet.

The double cover of the \(x\)-sphere is branched at
\(e_1,e_2,e_3,\infty\), so Riemann--Hurwitz gives genus one.
The two cycles meet only at \(e_2\). In a local coordinate
\(w\) with \(x-e_2=w^2\), choose the sign so that
\[
 y=2i\sqrt{(e_1-e_2)(e_2-e_3)}\,w+O(w^3).
\]
The oriented tangents of \(\gamma_1,\gamma_2\) at the intersection
have directions \(+i,-1\). Their determinant is \(+1\), so the
cycles have intersection one and form an oriented integral homology
basis. The finite interval period formulas agree with
\citet[equations~23.6.34--23.6.35]{DLMFWeierstrass}, whose
\(2\omega_1,2\omega_3\) denote the full periods used here.

The outgoing part of \(\gamma_1\) has the explicit parametrization
\[
 \begin{split}
 x&=e_3+m\delta\sin^2\theta,\\
 y&=2m\delta^{3/2}\sin\theta\cos\theta
                  \sqrt{1-m\sin^2\theta},
 \qquad 0\leq\theta\leq\pi/2.
 \end{split}
\]
Its inverse is \(\theta=\arcsin\sqrt{(x-e_3)/(m\delta)}\).
Substitution into the cubic verifies the displayed \(y\), and
\[
 \frac{dx}{y}=\frac{d\theta}{\sqrt\delta\sqrt{1-m\sin^2\theta}}.
\]
The return path changes the signs of both \(dx\) and \(y\), so
the full real period is \(\omega_1=2u/\sqrt\delta\).
The outgoing part of \(\gamma_2\) is
\[
 \begin{split}
 x&=e_1-(1-m)\delta\sin^2\theta,\\
 y&=2i(1-m)\delta^{3/2}\sin\theta\cos\theta
                  \sqrt{1-(1-m)\sin^2\theta}.
 \end{split}
\]
Its inverse is
\(\theta=\arcsin\sqrt{(e_1-x)/((1-m)\delta)}\), and
\[
 \frac{dx}{y}
 =\frac{i\,d\theta}{\sqrt\delta\sqrt{1-(1-m)\sin^2\theta}}.
\]
Thus \(\omega_2=2iv/\sqrt\delta\). In particular the full period map is
\[
 H_1(E,\mathbf Z)\longrightarrow\Lambda,\qquad
 n_1\gamma_1+n_2\gamma_2\longmapsto n_1\omega_1+n_2\omega_2.
\]
It is surjective because the cycles form a homology basis, and
injective because \(\omega_1>0\) is real and
\(\omega_2\in i\mathbf R_{>0}\). On \(\Lambda\) its inverse
coefficients are
\(n_1=\operatorname{Re}(\lambda)/\omega_1\) and
\(n_2=\operatorname{Im}(\lambda)/\operatorname{Im}(\omega_2)\).
Consequently
\[
 A=\operatorname{Im}(\overline{\omega_1}\omega_2)
   =\frac{4uv}{\delta}=\frac{4F}{\delta},
 \qquad c=\frac{\delta\pi}{4F}.
\]

\paragraph{The second-kind signs.}
The Abel integral
\(P\mapsto[\int_\infty^P\omega]\) is an isomorphism
\(E(\mathbf C)\to\mathbf C/\Lambda\). Indeed its differential is
nowhere zero, as one checks in the coordinates \(x\), \(y\) at a
finite branch point, and a uniformizer at infinity. It is therefore
an unramified finite covering. Its image on fundamental groups is
all of \(\Lambda\) by the displayed period map, so its degree is one.
Its inverse is explicitly
\[
 [z]\longmapsto(\wp_\Lambda(z),\wp'_\Lambda(z)).
\]
To check the coordinates, pull back \(x,y\) by the inverse Abel map.
The elliptic function \(x(z)\) has its only pole at the lattice
point, with leading term \(z^{-2}\), and satisfies
\((dx/dz)^2=4x^3-g_2x-g_3\). Comparing the coefficients of
\(z^{-5}\) and \(z^{-4}\) shows that the coefficients of
\(z^{-1}\) and \(z^0\) in \(x(z)\) vanish. Therefore
\(x(z)-\wp_\Lambda(z)\) is an entire elliptic function with
constant term zero; it vanishes. Finally \(y(z)=dx/dz\).
The pullbacks of \(\omega,\xi\) are consequently
\(dz,\wp_\Lambda(z)dz\).

Using \(\zeta'_\Lambda=-\wp_\Lambda\), with the full-period
convention of \citet[equations~23.2.7 and 23.2.11]{DLMFWeierstrass},
we obtain
\[
 \eta_j=\zeta_\Lambda(z+\omega_j)-\zeta_\Lambda(z)
       =-\int_{\gamma_j}\xi.
\]
The second-kind form has zero residue, so this integral depends on
the homology class on the compact curve. Direct subtraction of the
integrands defining \(u\) and \(\mathcal E\) gives
\[
 \int_0^{\pi/2}
 \frac{\sin^2\theta}{\sqrt{1-m\sin^2\theta}}\,d\theta
   =\frac{u-\mathcal E}{m}.
\]
Applying both cycle substitutions now yields
\[
 \begin{split}
 \int_{\gamma_1}\xi
  &=\frac2{\sqrt\delta}\{e_3u+\delta(u-\mathcal E)\}
    =2\sqrt\delta\left(\frac{2-m}{3}u-\mathcal E\right),\\
 \int_{\gamma_2}\xi
  &=\frac{2i}{\sqrt\delta}\{e_1v-\delta(v-\mathcal E_c)\}
    =2i\sqrt\delta\left(\mathcal E_c-\frac{1+m}{3}v\right).
 \end{split}
\]
Thus the full period/quasi-period map is
\[
 \begin{split}
 \mathbf Z^2&\longrightarrow\mathbf C^2,\\
 (n_1,n_2)&\longmapsto
 (n_1\omega_1+n_2\omega_2,\ n_1\eta_1+n_2\eta_2),
 \end{split}
\]
where
\[
 \eta_1=2\sqrt\delta\left(\mathcal E-\frac{2-m}{3}u\right),
 \qquad
 \eta_2=2i\sqrt\delta\left(\frac{1+m}{3}v-\mathcal E_c\right).
\]
Since the two periods are respectively real and purely imaginary,
\[
 h+c=\delta\left(\frac{\mathcal E}{u}-\frac{2-m}{3}\right),
 \qquad
 h-c=\delta\left(\frac{1+m}{3}-\frac{\mathcal E_c}{v}\right).
\]
The inverse of the map \((h,c)\mapsto(h+c,h-c)\) is
\((r_1,r_2)\mapsto((r_1+r_2)/2,(r_1-r_2)/2)\). Hence
\[
 h=\frac\delta2\left(
       \frac{\mathcal E}{u}-\frac{\mathcal E_c}{v}
                         +\frac{2m-1}{3}\right).
\]

\paragraph{The parameter equation and its Wronskian.}
For completeness, the classical derivative formulas used here have
an elementary integral proof. With
\(R=\sqrt{1-m\sin^2\theta}\), direct differentiation gives
\[
 \frac{d}{d\theta}\frac{\sin\theta\cos\theta}{R}
 =\frac{\cos^2\theta}{R}
  -(1-m)\frac{\sin^2\theta}{R^3}.
\]
Its primitive is zero at both endpoints. Since
\(u'=\frac12\int_0^{\pi/2}\sin^2\theta/R^3\,d\theta\),
integration proves
\[
 2qu'=\mathcal E-(1-m)u,
 \qquad 2qv'=mv-\mathcal E_c,
 \qquad \mathcal E'=\frac{\mathcal E-u}{2m}.
\]
The second formula includes the derivative \(-1\) of \(1-m\);
the third follows immediately by differentiating its integral.
These are \citet[equations~19.4.1--19.4.2]{DLMFEllipticIntegrals} under
the explicit modulus/parameter substitution above. They imply
\[
 2q\frac{F'}F
 =\frac{\mathcal E}{u}-\frac{\mathcal E_c}{v}+2m-1.
\]
The preceding formula for \(h\) therefore becomes exactly
\[
 h=\delta\left(q\frac{F'}F-\frac{2m-1}{3}\right).
\]

Differentiate \(2qu'=\mathcal E-(1-m)u\). The derivative of the
right side is
\[
 \mathcal E'+u-(1-m)u'
 =\left((1-m)u'-\frac u2\right)+u-(1-m)u'=\frac u2.
\]
Consequently both \(u\) and \(v\) satisfy
\[
 qf''+(1-2m)f'-\frac14f=0.
\]
For \(v\), this follows by replacing \(m\) with \(1-m\):
\(q\) is unchanged, its derivative changes sign, and so does the
first derivative of the composition. This also follows from the
complete-integral specialization of
\citet[equation~19.4.8]{DLMFEllipticIntegrals}, because
\[
 \frac{d^2}{dk^2}=2\frac d{dm}+4k^2\frac{d^2}{dm^2}.
\]

The actual period relation fixes the Legendre constant:
\[
 \eta_1\omega_2-\eta_2\omega_1
 =c(\overline{\omega_1}\omega_2-
       \overline{\omega_2}\omega_1)=2icA=2\pi i.
\]
Substitution of the explicit periods and quasi-periods gives
\[
 \mathcal E v+\mathcal E_cu-uv=\frac\pi2,
\]
which is also \citet[equation~19.7.1]{DLMFEllipticIntegrals} in the present
notation. Thus the Wronskian, with its columns in the specified order, is
\[
 W=\det\begin{pmatrix}u&v\\u'&v'\end{pmatrix}
   =uv'-u'v
   =\frac{uv-u\mathcal E_c-\mathcal E v}{2q}
   =-\frac\pi{4q}.
\]

\paragraph{The two-jet identity.}
Put \(a=F'/F\), \(b=F''/F\),
\(\alpha=u'/u\), and \(\beta=v'/v\). The product rule and the
common differential equation give
\[
 a=\alpha+\beta,\qquad
 b=-\frac{1-2m}{q}a+\frac1{2q}+2\alpha\beta,
 \qquad
 \beta-\alpha=\frac WF=-\frac\pi{4qF}.
\]
The identity
\((\beta-\alpha)^2=(\alpha+\beta)^2-4\alpha\beta\)
therefore gives
\[
 \frac{\pi^2}{16q^2F^2}
 =a^2-2b-2\frac{1-2m}{q}a+\frac1q.
\]
Using the actual value of \(c\), we obtain the direct formula
\[
 \boxed{\displaystyle
 c^2=\delta^2\left[q^2(a^2-2b)-2q(1-2m)a+q\right].}
\]
At \(m_0\), every coefficient in this identity and in
\(h=\delta(qa-(2m-1)/3)\) is algebraic. Algebraic values of
both \(a,b\) would therefore give algebraic \(h,c^2\).
Since \(\overline{\mathbf Q}\) is algebraically closed, the
actual root \(c\) of \(T^2-c^2\) would be algebraic as well.
This contradicts Proposition~\ref{prop:c7-conjugate-quotient}.
The argument never divides by \(F'\), and includes \(m_0=1/2\),
where symmetry gives \(a=0\) and
\(c^2=\delta^2(1/4-b/8)\).

Finally, write
\[
 CF(m_0+z)=\sum_{n\geq0}b_nz^n,\qquad C\ne0.
\]
The first three coefficient maps and their ratio map are explicitly
\[
 C\longmapsto
 \left(CF(m_0),\,CF'(m_0),\,\frac C2F''(m_0)\right),
 \qquad
 (b_0,b_1,b_2)\longmapsto
 \left(\frac{b_1}{b_0},\frac{2b_2}{b_0}\right)=(a,b).
\]
The latter map is defined because \(b_0=CF(m_0)\ne0\).
Three algebraic coefficients would make \(a,b\) algebraic, a
contradiction. The requirement of algebraic Taylor coefficients
in \citet[Definition~1]{FischlerRivoalGValues2014} then proves
the asserted ordinary \(G\)-function conclusion.
\end{proof}

\subsection{Symmetric period tensors and analytic conjugation}
\label{subsec:c7-symmetric-conjugation}

\begin{proposition}[Symmetric tensors and analytic conjugation]
\label{prop:c7-symmetric-conjugate}
For a real algebraic short model with three real roots, choose
$\omega_1=w>0$, $\omega_2=\tau w\in i\mathbb R_{>0}$.
For every $a\in\mathbb C$, put
\[
 T_a=\begin{pmatrix}2a&1\\1&0\end{pmatrix},\qquad
 P=\begin{pmatrix}w&-(h+c)w\\\tau w&-(h-c)\tau w\end{pmatrix}.
\]
For
\[
 \theta_a=\operatorname{pr}_1^*\omega\wedge\operatorname{pr}_2^*\xi
 +\operatorname{pr}_1^*\xi\wedge\operatorname{pr}_2^*\omega
 +2a\operatorname{pr}_1^*\omega\wedge\operatorname{pr}_2^*\omega,
\]
the matrix of integrals on the ordered product cycles is $PT_aP^{\mathsf T}$,
and
\[
 \frac{PT_aP^{\mathsf T}}{2\pi i}
 =\begin{pmatrix}
 (a-h-c)/(c\tau)&(a-h)/c\\
 (a-h)/c&(a-h+c)\tau/c
 \end{pmatrix}.
\]
At $a=h$ this is $\operatorname{diag}(-\tau^{-1},\tau)$.
For non-CM $E$ no nonzero scalar multiple of this latter vector
has all its Betti coordinates algebraic. In fact the same
conclusion holds for every $a\in\mathbb C$ in the displayed family.

For every algebraic short model, the unique complex-linear map
taking its universal-extension period basis to its conjugate is
\[
 M=\begin{pmatrix}
 -h/c&1/c\\c-h\overline h/c&\overline h/c
 \end{pmatrix}.
\]
It induces an analytic group isomorphism
$E^\dagger(\mathbb C)\to\overline E^\dagger(\mathbb C)$,
with inverse induced by $\overline M$, determinant $-1$, and
$\overline M M=I$. This particular isomorphism is not algebraic,
and its four displayed entries cannot all be algebraic.
\end{proposition}
\sourcecredit{The period-ratio consequence also follows from Schneider's theorem \citet[IIc, p.~5]{StrongSchneider}. The proof here obtains that consequence from the exact period-span theorem of \citet[Lemma~15.6, printed pp.~136--138]{C7PeriodHuberWustholz2022}.}

\begin{proof}
\label{proof:prop:c7-symmetric-conjugate}
For the rectangular lattice $\overline\Lambda=\Lambda$,
conjugating the defining Laurent-normalized zeta series gives
$\overline{\zeta(u)}=\zeta(\overline u)$. In particular
$\eta_1$ is real and $h=\eta_1/w-c$ is real. For this period basis,
$\eta_1=(h+c)w$, $\eta_2=(h-c)\tau w$ and
$c\tau w^2=\pi i$. Hence $P$ is precisely the matrix of
periods of $(\omega,\xi)$, in the stated sign convention, and
$\det P=2\pi i$. If $\gamma_i$ is the cycle corresponding to
$\omega_i$, Fubini with the product orientation gives
\[
 \int_{\gamma_i\times\gamma_j}\theta_a
 =\omega_i(-\eta_j)+(-\eta_i)\omega_j+2a\omega_i\omega_j.
\]
This is $(PT_aP^{\mathsf T})_{ij}$. The two remaining basis
cycles $E\times\{O\}$ and $\{O\}\times E$ have integral zero.
These six cycles give the integral K\"{u}nneth basis of $H_2(E^2)$,
so all Betti coordinates are accounted for. The scalar change from
the raw period vector to its division by $2\pi i$ carries a
common multiplier $\lambda_{\rm raw}$ to
$\lambda_{\rm norm}=2\pi i\lambda_{\rm raw}$, with inverse
$\lambda_{\rm raw}=\lambda_{\rm norm}/(2\pi i)$. Thus the
common-scalar algebraicity question is preserved by explicit
inverse scalar maps. A different rational
cycle basis changes them by an invertible rational matrix, which
preserves algebraicity in both directions. Multiplication and
$c\tau w^2=\pi i$ give the claimed normalized matrix.

At $a=h$ its two nonzero entries have ratio $-\tau^2$.
If a common nonzero multiple made both algebraic, this ratio
would be algebraic, hence $\tau$ would be algebraic. The pure
period theorem proved above excludes this for non-CM $E$.
For completeness the entire family has the same obstruction.
Put $z=(a-h)/c$ and suppose a nonzero $\lambda$ made
\[
 X=\lambda(z-1)/\tau,\quad Y=\lambda z,
 \quad Z=\lambda(z+1)\tau
\]
algebraic. They satisfy
\[
 X\tau^2-2Y\tau+Z=0.
\]
The polynomial is not zero: $X=Y=Z=0$ would require
$z=1,0,-1$ simultaneously, since $\lambda\tau\ne0$.
Thus again $\tau$ would be algebraic. This includes $z=0,1,-1$
without division by any of the matrix entries.

A second proof separates the diagonal case $z=0$, already proved,
from $z\ne0$. In the latter case the common scalar cancels in the
ratios to the nonzero off-diagonal entry. Those ratios would make
\[
 \alpha=\frac{1-z^{-1}}\tau,\qquad
 \beta=(1+z^{-1})\tau
\]
algebraic. They satisfy
$\alpha\tau^2-2\tau+\beta=0$. This polynomial remains nonzero
when $\alpha=0$, because its linear coefficient is $-2$.
Thus this route also proves the full all-parameter assertion.
In particular both proofs include the $a=h$ vector specified
immediately before the source's projective assertion.

For the determinant twist, let $V=\mathbb C\omega\oplus\mathbb C\xi$
with ordered basis $(\omega,\xi)$. Express symmetric tensors by
their coefficient matrices in this basis, and use
$\omega\wedge\xi$ as generator of $\det V$.
The twist in the original proof is the following explicit
isomorphism. With
$J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
the maps
\[
 \operatorname{Sym}^2V\otimes(\det V)^{-1}
 \longrightarrow\mathfrak{sl}(V),\quad T\longmapsto TJ,
 \qquad U\longmapsto-UJ
\]
are inverse: $J^2=-I$, $TJ$ is traceless for symmetric $T$, and
$-UJ$ is symmetric for traceless $U$. The identities
\[
 \begin{gathered}
 P^{\mathsf T}JP=(\det P)J,\\
 (PTP^{\mathsf T}/\det P)J=P(TJ)P^{-1},\\
 T_aJ=\begin{pmatrix}-1&2a\\0&1\end{pmatrix}=2e_a-I.
 \end{gathered}
\]
prove exact compatibility with the change of period basis, including
the determinant factor. Here
$e_a=\left(\begin{smallmatrix}0&a\\0&1\end{smallmatrix}\right)$.
Its two eigenlines have basis $(1,0),(a,1)$, so its invertible
centralizer is exactly
\[
 \left\{\begin{pmatrix}r&a(s-r)\\0&s\end{pmatrix}:
 r,s\in\mathbb C^\times\right\}.
\]
Conjugation by $\left(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\right)$
takes $\operatorname{diag}(r,s)$ to that matrix and its inverse
conjugation recovers $(r,s)$. Thus the source's additional
projector-comparison statements have their exact maps as well.

For the last part set
\[
 S_h=\begin{pmatrix}1&0\\h&c\end{pmatrix},\qquad
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The inverse of $S_h$ sends $(u,s)$ to
$(u,(s-hu)/c)$. Direct multiplication gives
\[
 M=S_{\overline h}RS_h^{-1},\qquad
 M(u,hu+cv)=(v,\overline h v+cu).
\]
In a period vector $v=\overline u$, so its image is
$(\overline u,\overline{\eta_u})$. Thus $M$ sends the
ordered period basis to its literal complex conjugate; no
reorientation is applied to that basis. Legendre says those two
period vectors form a complex basis of $\mathbb C^2$, which
proves uniqueness. The conjugate lattice is the universal-extension
lattice of the conjugate short equation, with its conjugate
algebraic coframe. Therefore $M$ descends to the asserted analytic
group isomorphism. Because $c$ is real,
\[
 \overline M=S_hRS_{\overline h}^{-1},\qquad
 \overline M M=I,\qquad \det M=\det R=-1.
\]
This proves the inverse on both covers and quotients.

Its composition with the algebraic projection
$\overline E^\dagger\to\overline E$ is exactly
\[
 [(u,s)]\longmapsto[(s-hu)/c]=\Phi_h([(u,s)]).
\]
Proposition~\ref{prop:c7-conjugate-quotient} proves this particular map is never algebraic;
the obstruction also follows directly on the vertical subgroup.
The restriction of this composite there is
$s\mapsto[s/c]$, with nonzero derivative $1/c$.
An algebraic map from $\mathbb A^1$ to the proper elliptic curve
extends to $\mathbb P^1$ by the valuative criterion.
A nonconstant map of degree $d$ would satisfy the
Riemann--Hurwitz formula
$-2=d(2\cdot1-2)+R=R\ge0$, a contradiction.
The extended map is therefore constant, which contradicts the
nonzero derivative of this specified composite. Consequently the
displayed $M$-isomorphism is not algebraic.
If all four entries of $M$ were algebraic, the nonzero entry
$M_{12}=1/c$ and the ratio $-M_{11}/M_{12}=h$ would give
both $c,h$ algebraic. Proposition~\ref{prop:c7-conjugate-quotient} excludes that pair. The exact
field recovery is $(M_{12},M_{11})\mapsto
(c,h)=(M_{12}^{-1},-M_{11}/M_{12})$.
\end{proof}

\section{Comparison loci and hypersurface models}
\label{sec:comparison-loci}

\subsection{The affine orbit and its descent maps}

\begin{proposition}[The locus of the actual comparison cocycle]
\label{prop:orbit-closure}

Let \(F\subset\mathbf C\), let \(D\) be the de Rham fibre functor over
\(F\), and let \(B\) be the rational Betti fibre functor in a
neutral tensor category.  Take its affine comparison torsor and group;
a tensor generator gives their finite-type case.
Put
\[
 P=\operatorname{Isom}^{\otimes}(D,B_F),\qquad
 G_D=\operatorname{Aut}^{\otimes}(D),\qquad
 p:D_{\mathbf C}\longrightarrow B_{\mathbf C}.
\]
The right action is \(x\cdot g=x\circ g\).  For
\(\sigma\in\operatorname{Aut}(\mathbf C/F)\), set
\[
 \varphi(\sigma)=(\sigma p)^{-1}p,\qquad
 \psi(\sigma)=p^{-1}\sigma p=\varphi(\sigma)^{-1}.
\]
If \(Z\) is the \(F\)-locus of \(p\), then the inverse algebraic maps
\[
 d_p:P_{\mathbf C}\longrightarrow G_{D,\mathbf C},\quad
 d_p(x)=x^{-1}p,\qquad d_p^{-1}(g)=pg^{-1}
\]
satisfy
\[
 \overline{\operatorname{im}\varphi}^{\,\mathrm{Zar}}
       =d_p(Z_{\mathbf C}),\qquad
 \dim\overline{\operatorname{im}\varphi}^{\,\mathrm{Zar}}
       =\operatorname{trdeg}_F F(p).
\]
The actual image is dense in the full group if and only if \(p\)
is generic in \(P\) over this same \(F\).  No connectedness,
algebraic-closedness, or finite-generation hypothesis on \(F\) is used.
For an arbitrary affine torsor, dimension is the supremum of finite
prime-chain lengths, with value infinity when these lengths are
unbounded; transcendence degree is read with the same finite-or-infinite
convention in the displayed dimension equality.

\end{proposition}
\sourcecredit{The torsor inputs are \citet[Proposition~2.20(b), Theorem~3.2]{FreshPeriodDM}.}
\begin{proof}\label{proof:prop:orbit-closure}
\par\medskip\noindent\emph{Descent, multiplication, and both inverse identities.} 
Composition and inversion give
\[
 (pg^{-1})^{-1}p=g,\qquad p(x^{-1}p)^{-1}=x,
\]
so \(d_p\) is a scheme isomorphism.  The companion isomorphism is
\(\ell_p(x)=p^{-1}x\), with inverse \(g\mapsto pg\);
\(d_p=\operatorname{inv}\circ\ell_p\).
Typed multiplication gives
\[
 \varphi(\tau\sigma)=\tau(\varphi(\sigma))\varphi(\tau),
 \qquad
 \psi(\tau\sigma)=\psi(\tau)\tau(\psi(\sigma)).
\]
Thus \(\sigma\mapsto(\psi(\sigma),\sigma)\) is a homomorphism
for the semidirect product law
\((a,\tau)(b,\sigma)=(a\tau(b),\tau\sigma)\).
Over \(R=\mathbf C\otimes_F\mathbf C\), let \(p_1,p_2\) be the
two pullbacks of \(p\), and put \(z_{12}=p_1^{-1}p_2\).
Over the triple tensor product \(z_{12}z_{23}=z_{13}\).
The trivializations \(h\mapsto p_i h\) have precisely this transition.
The ring map \(a\otimes b\mapsto a\sigma(b)\) sends \(z_{12}\)
to \(\psi(\sigma)\).  These are the actual transition maps of the
already defined fpqc torsor.

In the tensor-generator case, finite type follows from
\citet[Proposition~2.20(b)]{FreshPeriodDM} and fpqc descent;
a closed point supplies
\(p_0\in P(F')\) for a finite extension \(F'/F\).
Writing \(p=p_0g\) gives
\(\varphi(\sigma)=(\sigma g)^{-1}g\) for \(\sigma\) fixing \(F'\).
This optional coordinate choice does not replace \(F\) in the
genericity assertion.  For an arbitrary affine torsor no finite
closed-point trivialization is asserted or used.

\par\medskip\noindent\emph{The orbit ideal over an arbitrary subfield.} 
First,
\(\mathbf C^{\operatorname{Aut}(\mathbf C/F)}=F\).
An algebraic element outside \(F\) has a distinct conjugate in
characteristic zero.  Its embedding extends to an algebraic closure,
then across a transcendence basis, and then to \(\mathbf C\).
For a transcendental element \(c\), the automorphism \(c\mapsto c+1\)
of \(F(c)\) extends by fixing a transcendence basis of
\(\mathbf C/F(c)\) and then extending over the algebraic closure.
These constructions move every element outside \(F\).

Present the affine \(F\)-scheme \(P\) as a closed subscheme of an
affine space, allowing an arbitrary set of coordinates in the
non-finite-type case.  Write \(O=\{\sigma p\}\).
Its complex polynomial vanishing ideal \(I_O\) is stable under
coefficientwise automorphisms, since
\[
 (\sigma f)(q)=\sigma\bigl(f(\sigma^{-1}q)\bigr).
\]
For each finite set of variables and each total degree bound,
intersect \(I_O\) with the finite-dimensional space of the corresponding
monomials.  Fix their order.  The unique reduced row echelon basis of
this subspace is taken to itself by every \(\sigma\): the pivot
positions, pivot entries 1, and prescribed zero entries are unchanged.
Every coefficient in that basis is therefore in \(F\).
Every polynomial occurs in one of these finite spaces, giving
\[
 I_O=\mathbf C\bigl(I_O\cap F[\mathbf X]\bigr).
\]
A polynomial over \(F\) vanishes on \(O\) exactly when it vanishes
at \(p\).  The contraction is consequently the prime ideal \(I_p\)
of its \(F\)-locus.  Thus
\(\overline O^{\,\mathrm{Zar}}=Z_{\mathbf C}\), including every
geometric component.  Applying \(d_p\) proves the stated orbit formula.
Faithful flatness gives \(Z_{\mathbf C}=P_{\mathbf C}\) exactly when
\(Z=P\), proving both directions of the genericity criterion.

\par\medskip\noindent\emph{Dimension, including the entire affine wording.} 
Let \(A=F[p]\subset\mathbf C\) and \(K=\operatorname{Frac}A=F(p)\).
In finite type the usual dimension theorem and field extension give
\(\dim(A\otimes_F\mathbf C)=\operatorname{trdeg}_F K\).
Here is also a proof without finite generation.
For any finite strict prime chain in \(A\otimes_F\mathbf C\),
choose an element witnessing each strict inclusion and include all
its finitely many \(A\)-coefficients in a finitely generated
subalgebra \(A_0\subset A\).  The contracted chain in
\(A_0\otimes_F\mathbf C\) is still strict.  When the transcendence
degree is a finite integer \(n\), its length is at most \(n\).

For the opposite bound, localize to \(K\otimes_F\mathbf C\), and
choose a transcendence basis \(T\) of \(K/F\).
The injective subalgebra
\[
 F(T)\otimes_F\mathbf C
   =(F[T]\setminus\{0\})^{-1}\mathbf C[T]
\]
has \(K\otimes_F\mathbf C\) integral over it.
Write \(\tau_t\in\mathbf C\) for the actual value of \(t\in T\).
For any distinct \(t_1,\ldots,t_r\in T\), the prime chain
\[
 (0)\subset(t_1-\tau_{t_1})\subset\cdots
 \subset(t_1-\tau_{t_1},\ldots,t_r-\tau_{t_r})
\]
avoids \(F[T]\setminus\{0\}\).
Indeed partial substitution of algebraically independent
\(\tau_{t_i}\)'s cannot make a nonzero \(F\)-polynomial identically
zero in the remaining variables.  Going-up and contraction from
the localization give a length-\(r\) chain in
\(A\otimes_F\mathbf C\).  This proves the claimed dimension when
finite and proves unbounded finite chains when the transcendence
degree is infinite.  In that last case dimension means the
supremum of finite chain lengths, with value infinity; no equality
between different infinite cardinal or ordinal conventions is needed.
The tensor-generator case has finite dimension.
\end{proof}

\subsection{A CM cocycle and its generated subgroup}

\begin{proposition}[An actual cocycle with a larger generated closure]
\label{prop:cm-orbit-counterexample}
There is a CM elliptic degree-one motive over a finitely generated
field $F\subset\mathbf C$ of transcendence degree one for which
the actual comparison-cocycle image has a proper Zariski closure,
while the subgroup generated by that image is dense in its
two-dimensional motivic torus.  An elliptic summand gives a motive
whose minimum field-of-definition transcendence degree is one in
the effective rational degree-one category, and whose actual cocycle
closure is strictly smaller than the generated subgroup's closure.
In both cases $\pi$ is transcendental over the stated field $F$.
Here the cocycle is $(\sigma p)^{-1}p$, or its inverse convention,
for the actual comparison $p$ and $\sigma\in\operatorname{Aut}(\mathbf C/F)$.
The effective rational degree-one category is the isogeny category
of abelian varieties, with its contravariant $h^1$ realization.
\end{proposition}
\sourcecredit{The inputs from the literature are the CM torus calculation \citet[p.~7]{C7PeriodMilneCM2007}, the Hom base-extension theorem \citet[p.~6]{C7PeriodMilneTate2001}, and the tensor and degree-one functors of \citet[Proposition~2.21(a), Proposition~6.21]{FreshPeriodDM}. The CM period-field theorem is proved at Proposition~\ref{c3elliptic-v1:prop:cm-h}.}
\begin{proof}\label{proof:prop:cm-orbit-counterexample}

\par\medskip\noindent\emph{The group over the specified field.} 
Take the CM curve
\[
 E_{\mathrm{s}}:\quad Y^2=X^3-X.
\]
Its endomorphism \((X,Y)\mapsto(-X,iY)\) realizes \(\mathbf Q(i)\).
For any ground field containing its CM endomorphisms, its motivic
group on \(V=H^1_B(E_{\mathrm{s}},\mathbf Q)\) has the actual inclusions
\[
 \operatorname{MT}(V)\ \subseteq\ G_B(V)\
 \subseteq\
 C_{\operatorname{GL}(V)}(\mathbf Q(i))
 =\operatorname{Res}_{\mathbf Q(i)/\mathbf Q}\mathbf G_m.
\]
The first inclusion holds because the defining algebraic, absolute
Hodge, or motivated tensors in the degree-one category are Hodge
tensors; the second holds because every tensor automorphism commutes
with the defined CM endomorphism.  The CM calculation in \citet[p.~7]{C7PeriodMilneCM2007} identifies
the left member with the displayed two-dimensional torus.
Thus both inclusions are equalities inside the same \(\operatorname{GL}(V)\).
They remain so over the transcendental ground field used below:
the CM endomorphism is still defined and all defining tensors remain
Hodge.  This proves the actual group needed for the example.

\par\medskip\noindent\emph{An algebraic-frame construction.} 
Choose a finite number field \(K_1\) containing \(i\), splitting the
torus and supplying \(p_0\) in its comparison torsor.
Existence follows from the closed-point property of a nonempty
finite-type affine scheme.  In CM eigenframes, the inverse maps
\[
 x\longmapsto p_0^{-1}x,\qquad g\longmapsto p_0g
\]
identify this torsor with \(\mathbf G_m^2\).
Write the actual comparison as \((u,v)\).
In these eigenframes
\[
 u=a\omega^{\delta},\qquad
 uv=c(2\pi i)^{\epsilon},
 \qquad a,c\in\overline{\mathbf Q}^{\,*},\quad
 \delta,\epsilon\in\{1,-1\},
\]
with the choice of direction determining the signs.
The constants are retained; they are not set to 1 without a frame map.
Proposition~\ref{c3elliptic-v1:prop:cm-h} gives
\[
 \overline{\mathbf Q}(u,v)
 =\overline{\mathbf Q}(\omega,\pi),
 \qquad \operatorname{trdeg}_{\overline{\mathbf Q}}
             \overline{\mathbf Q}(u,v)=2.
\]
Both field inclusions follow from the displayed formulas, by solving
for \(\omega\) using \(u\) and for \(\pi\) using \(uv\).

Put \(s=u+v\) and \(F=K_1(s)\).  Algebraic independence makes \(s\)
transcendental and nonzero.  Thus \(F\) is finitely generated of
transcendence degree one.  The elements \(u,v\) satisfy
\(T^2-sT+uv=0\).  If \(uv\) were algebraic over \(F\), both would
be algebraic over a field of transcendence degree one, a contradiction.
Since \(uv=c(2\pi i)^\epsilon\), \(\pi\) is transcendental over this
same \(F\).

The \(F\)-locus is exactly
\[
 Z:\quad U+V=s\quad\text{in }\mathbf G_{m,F}^2.
\]
Its coordinate ring is \(F[U,U^{-1},(s-U)^{-1}]\);
evaluation \(U\mapsto u\) is injective because \(u\) is transcendental
over \(F\).  In the coordinates fixed above, the actual cocycles are
\[
 \psi(\sigma)=(\sigma u/u,\sigma v/v),\qquad
 \varphi(\sigma)=(u/\sigma u,v/\sigma v).
\]
The proved orbit theorem gives the two closures
\[
 C_\psi:\ uX+vY=s,\qquad
 C_\varphi:\ uY+vX=sXY.
\]
Their maps from \(Z_{\mathbf C}\) are respectively
\[
 (U,V)\longmapsto(U/u,V/v),\qquad
 (U,V)\longmapsto(u/U,v/V).
\]
The inverse maps are \((X,Y)\mapsto(uX,vY)\) and
\((X,Y)\mapsto(u/X,v/Y)\).
Inversion \((X,Y)\mapsto(X^{-1},Y^{-1})\) carries one curve to
the other.  Each is a proper irreducible curve through \((1,1)\).
These equations describe closures; they do not assert that every
complex point of either curve is an actual cocycle value.

\par\medskip\noindent\emph{A complete subgroup-generation check.} 
The closure \(H\) of the subgroup generated by the actual image is
an algebraic subgroup: inversion preserves its closure, and continuity
of multiplication, applied successively in the two variables, gives
\(HH\subset H\).  It contains the corresponding curve.
We give a direct character argument that covers disconnected subgroups.
For a proper closed subgroup \(H\subset\mathbf G_m^2\), choose a
nonzero Laurent polynomial \(f=\sum c_m X^{m_1}Y^{m_2}\) in its
vanishing ideal with as few nonzero monomials as possible.
There are at least two, because a single Laurent monomial never vanishes
on the torus.  Fix one exponent \(m_0\).  For \(h\in H(\mathbf C)\),
\[
 f(h\cdot(X,Y))-\chi_{m_0}(h)f(X,Y)
\]
vanishes on \(H\) and has fewer monomials.  It must be identically
zero.  Comparing a second nonzero coefficient gives
\(\chi_{m-m_0}(h)=1\) for all \(h\in H\), a nonzero character relation.
Restricting \(X^aY^b=1\) to \(C_\psi\), where
\(Y=(s-uX)/v\), gives a rational-function identity.
Its valuations at \(X=0\) and \(X=s/u\) force \(a=0\) and \(b=0\).
Thus no proper closed subgroup contains \(C_\psi\), and its generated
closure is the whole two-dimensional torus.  Inversion proves the
same assertion for \(C_\varphi\).  This completes the actual CM example.

\par\medskip\noindent\emph{An explicit square-lattice frame.} 
A second construction uses
\[
 E_{\mathrm{r}}:\ y^2=4x^3-4x,\qquad
 \omega_{\mathrm r}=dx/y,\quad \xi_{\mathrm r}=x\,dx/y.
\]
Choose square-lattice periods \(\Omega,i\Omega\).
CM symmetry gives \(\eta_2=-i\eta_1\), and the Legendre relation gives
\(\eta_1=\pi/\Omega\).  Hence the actual comparison matrix is
\[
 P_{\mathrm r}
 =\begin{pmatrix}\Omega&-\pi/\Omega\\i\Omega&i\pi/\Omega\end{pmatrix}
 =B_0\operatorname{diag}(u,v),\qquad
 B_0=\begin{pmatrix}1&-1\\ i&i\end{pmatrix},\qquad
 u=\Omega,\ v=\pi/\Omega.
\]
Thus \(uv=\pi\), \(\det P_{\mathrm r}=2\pi i\), and
\(\overline{\mathbf Q}(u,v)=\overline{\mathbf Q}(\Omega,\pi)\).
The de Rham torus is diagonal in the CM eigenlines.  Over \(\mathbf C\),
the actual torsor equals \(P_{\mathrm r}T=B_0T\);
hence \(B_0=P_{\mathrm r}\operatorname{diag}(u^{-1},v^{-1})\)
belongs to it.  Since its entries and the torsor equations are over
\(\mathbf Q(i)\), it is a \(\mathbf Q(i)\)-point.
Multiplication by \(B_0\) and \(B_0^{-1}\) are exact inverse
trivializations.  This gives the entire preceding construction with
\(K_1=\mathbf Q(i)\), and its inverse-convention curve is
\[
 u/t_1+v/t_2=s.
\]
The explicit matrix and its inverse now give the algebraic-frame
construction over the displayed constant field $\mathbf Q(i)$.

\par\medskip\noindent\emph{Exact comparison of the two seed models and their frames.} 
There is a \(\mathbf Q\)-isomorphism
\[
 \iota:E_{\mathrm r}\longrightarrow E_{\mathrm s},\qquad
 (x,y)\longmapsto(X,Y)=(x,y/2),
 \qquad \iota^{-1}(X,Y)=(X,2Y).
\]
It satisfies
\(\iota^*(dX/Y)=2\omega_{\mathrm r}\) and
\(\iota^*(X\,dX/Y)=2\xi_{\mathrm r}\).
With Betti bases transported by this isomorphism, \(B(\iota)=I\)
and \(D(\iota)=2I\).  Functoriality is the typed identity
\[
 B(\iota)_{\mathbf C}p_{\mathrm s}
      =p_{\mathrm r}D(\iota)_{\mathbf C}.
\]
Thus \(P_{\mathrm s}=2P_{\mathrm r}\) in those bases.
Choosing \(p_{0,\mathrm s}=2B_0\) makes the source coordinates
exactly the pair \((u,v)\).
This explains the retained algebraic factor between \(uv=\pi\)
and a determinant coordinate \(2\pi i\).

For a different algebraic frame \(p'_0=p_0a\), the exact coordinate
change is \(g'=a^{-1}g\).  In diagonal coordinates
\((u',v')=(u/a_1,v/a_2)\).
Consequently \(K_1(u'+v')\) need not equal \(K_1(u+v)\);
no equality of those fields is asserted for arbitrary frame choices.
The compatible frames just specified give equality for the comparison
used here.

\par\medskip\noindent\emph{Adding the summand and preserving the strict closure relation.} 
Write \(a=s/(s-1728)\), and use the curve
\[
 E_s^{\mathrm s}:\quad Y^2=X^3-3aX-2a,\qquad
 M=h^1(E_{\mathrm s})\oplus h^1(E_s^{\mathrm s}).
\]
Here
\[
 4(-3a)^3+27(-2a)^2=108a^2(1-a)\ne0,\qquad
 j(E_s^{\mathrm s})
 =1728\,\frac{-108a^3}{108a^2(1-a)}=s.
\]
The full tensor subcategory generated by the first summand is closed
under subobjects.  \citet[Proposition~2.21(a)]{FreshPeriodDM} gives the
faithfully flat morphism
\[
 \rho:G_D(M)\longrightarrow G_D(h^1(E_{\mathrm s}))=T_D.
\]
It restricts a natural tensor automorphism to that full subcategory.
The associated torsor map likewise restricts each tensor comparison.
Write \(p_{\mathrm{CM}}\) for the actual comparison of the CM summand,
as distinct from the chosen algebraic frame \(p_0\).
The torsor map sends \(p_M\) to \(p_{\mathrm{CM}}\), is equivariant,
and gives \(\rho(\psi_M(\sigma))=\psi_{\mathrm{CM}}(\sigma)\) and
\(\rho(\varphi_M(\sigma))=\varphi_{\mathrm{CM}}(\sigma)\)
for every \(\sigma\).

Let \(Y_M\) be the actual left-cocycle closure and \(J_M\) the
closure of the subgroup generated by its actual image.
Then \(Y_M\subset\rho^{-1}(C_\psi)\).
The image of an algebraic-group homomorphism in finite type is closed:
Chevalley's theorem makes it a constructible subgroup; in its closure
it contains a nonempty open subset.  Translation gives an open
neighborhood of the identity inside that subgroup and then shows it
is open.  Its complementary cosets are open too, so it is closed.
Density in its closure now gives equality with that closure.
Applying this to \(\rho|_{J_M}\), its image contains the dense
subgroup generated by the CM image and is closed.  Therefore
\[
 \rho(J_M)=T_D,\qquad \rho(Y_M)\subset C_\psi\ne T_D,
 \qquad Y_M\ne J_M.
\]
Strictness also follows directly from density of
\(\rho(J_M)\) and the displayed containment: equality of
\(Y_M\) with \(J_M\) would place that dense image in the
proper closed curve \(C_\psi\).

\par\medskip\noindent\emph{The minimum field-of-definition degree, with the actual maps.} 
In the effective rational degree-one category,
\citet[Proposition~6.21]{FreshPeriodDM}
identifies an object with an abelian variety up to isogeny.
The functor is contravariant:
\[
 \operatorname{Hom}(A,B)\otimes\mathbf Q
 \longrightarrow
 \operatorname{Hom}(h^1(B),h^1(A)),\qquad f\longmapsto f^*.
\]
Suppose the displayed \(M\) had a field of definition of transcendence
degree zero.  That field is a subfield of \(\overline{\mathbf Q}\);
base change would give an abelian variety \(A_0/\overline{\mathbf Q}\)
and an isogeny
\(f:(A_0)_{\mathbf C}\to E_{\mathrm s}\times E_s^{\mathrm s}\).
Use its rational inverse to form
\[
 e=f^{-1}\circ(\iota_s\operatorname{pr}_s)\circ f
       \in\operatorname{End}^0((A_0)_{\mathbf C}).
\]
The Hom base-extension theorem of
\citet[p.~6]{C7PeriodMilneTate2001} descends \(e\) to
\(\operatorname{End}^0(A_0)\).  Choose \(N>0\) with \(Ne\) an actual
endomorphism and put \(B_0=\operatorname{im}(Ne)\).
It is a one-dimensional abelian subvariety over \(\overline{\mathbf Q}\).
The restriction of \(\operatorname{pr}_s f\) is an isogeny
\((B_0)_{\mathbf C}\to E_s^{\mathrm s}\).
Its finite kernel \(H\) is contained in some \(B_0[n]\).
In characteristic zero the latter is finite etale, and every geometric
point is already defined over the algebraically closed field
\(\overline{\mathbf Q}\).  Thus \(H\) and the quotient \(B_0/H\)
are defined there.  The quotient becomes \(E_s^{\mathrm s}\)
over \(\mathbf C\), forcing \(j(E_s^{\mathrm s})=s\) to be algebraic.
This contradicts the proved transcendence of \(s\).
The actual model over \(F\), of degree one, proves that the minimum
is exactly one.  Its field is unchanged, so \(\pi\) remains
transcendental over it.

\par\medskip\noindent\emph{A complete rigidity verification of the Hom input.} 
Here is a direct proof of the precise descent input.
For algebraically closed \(k\subset\mathbf C\), base extension on
Hom is injective by faithful flatness.  Spread a complex homomorphism
over an integral finite-type \(k\)-scheme \(S\), shrinking so that the
map \(A\times S\to B\), its origin condition, and its addition
identity are defined.  Choose a closed \(k\)-point \(s_0\) and subtract
the specialization \(\phi_0\).
The difference \(F:A\times S\to B\) vanishes on \(A\times\{s_0\}\)
and on \(\{0\}\times S\).  Choose an affine neighborhood \(W\) of
\(0\in B\).  Properness of \(A\) shows that the image in \(S\)
of the closed complement of \(F^{-1}(W)\) is closed and avoids
\(s_0\).  On the complementary open \(U\), \(F\) maps to \(W\).
Because \(A\) is proper and geometrically connected,
\((A\times U\to U)_*\mathcal O=\mathcal O_U\).
A map from \(A\times U\) to affine \(W\) therefore factors through
\(U\); its restriction at the origin makes it the zero map.
Equality with \(\phi_0\) holds on a dense open and extends by
separatedness, or is simply evaluated at the generic point giving
the original complex map.  Thus the homomorphism descends to \(k\).
This proves the precise map used to descend the rational projector.

\par\medskip\noindent\emph{Exact comparison of the two added elliptic models.} 
The second construction uses
\[
 E_s^{\mathrm r}:\quad y^2=4x^3-3ax-a.
\]
Here \(g_2=3a,\ g_3=a\),
\(g_2^3-27g_3^2=27a^2(a-1)\ne0\), and
\(j=1728a/(a-1)=s\).
Over the explicitly enlarged constant field \(F(\sqrt2)\), the maps
\[
 \kappa:E_s^{\mathrm r}\longrightarrow E_s^{\mathrm s},
 \quad (x,y)\longmapsto(2x,\sqrt2\,y),\qquad
 \kappa^{-1}(X,Y)=(X/2,Y/\sqrt2)
\]
are inverse isomorphisms, since
\[
 (\sqrt2\,y)^2=8x^3-6ax-2a
             =(2x)^3-3a(2x)-2a.
\]
Their differential pullbacks are
\[
 \kappa^*(dX/Y)=\sqrt2\,dx/y,\qquad
 \kappa^*(X\,dX/Y)=2\sqrt2\,x\,dx/y.
\]
With transported Betti bases,
\(D(\kappa)=\operatorname{diag}(\sqrt2,2\sqrt2)\) and
\(B(\kappa)=I\), and the same functorial comparison identity applies.
For either model isomorphism \(f:E_{\mathrm r}\to E_{\mathrm s}\),
contravariance gives \(D(f):D_{\mathrm s}\to D_{\mathrm r}\) and
\(B(f):B_{\mathrm s}\to B_{\mathrm r}\).  The induced maps
from the group and torsor for \(E_{\mathrm s}\) to those for
\(E_{\mathrm r}\) are
\[
 g\longmapsto D(f)gD(f)^{-1},\qquad
 x\longmapsto B(f)xD(f)^{-1}.
\]
Their inverses use \(f^{-1}\), and they carry the actual cocycles by
the displayed conjugation for automorphisms fixing the field of
definition of \(f\).

The two added curves can be compared over \(F(\sqrt2)\);
an \(F\)-isomorphism is not asserted.  If a common comparison field
is desired, replace the finite number field by one containing
\(\sqrt2\) at the start.  Independence of \(u,v\) over
\(\overline{\mathbf Q}\) proves anew that their locus over that
field's \(s\)-extension is still \(U+V=s\), and that \(\pi\) remains
transcendental there.  The automorphism group is correspondingly
restricted; equality of the old and new actual cocycle sets is not
claimed.
\end{proof}

\subsection{A finite hypersurface model over every infinite field}

\begin{proposition}[Finite birational hypersurface models]
\label{prop:hypersurface-normalization}

Let \(k\) be any infinite field and let \(X/k\) be an integral,
normal, projective \(d\)-fold, generically smooth over \(k\).
There is a finite birational morphism
\(\nu:X\to Y\subset\mathbf P^{d+1}_k\) onto an integral hypersurface,
and \(\nu\) is its normalization.
Ordinary cohomology can change under this actual morphism, even
over \(\mathbf C\).
A smooth integral projective variety over a characteristic-zero
field satisfies all these hypotheses: that field is infinite,
smoothness implies normality and generic smoothness.
The assertion therefore includes every smooth integral projective
variety over every characteristic-zero field.

\end{proposition}
\sourcecredit{The proper quasi-finite input is \citet[Tag 02LS]{Stacks}.}
\begin{proof}\label{proof:prop:hypersurface-normalization}
\par\medskip\noindent\emph{Two simultaneous open conditions.} 
First suppose \(d>0\).  Choose a very ample bundle \(L\) and a
finite-dimensional embedding system of its sections.
On the affine parameter space of tuples
\((s_0,\ldots,s_d)\), the condition of no common zero on \(X\)
is open: the base-point incidence projects to a closed set by
projectivity.  It is nonempty, since successive general hyperplanes
reduce dimension and the last one avoids the residual finite set.
These arguments are over \(k\), allowing geometric base points.

There is also a nonempty \(k\)-open condition
\[
 d(s_1/s_0)\wedge\cdots\wedge d(s_d/s_0)\ne0
          \quad\text{in }\bigwedge^d\Omega_{k(X)/k}.
\]
The coordinate ratios of the embedding generate \(k(X)\);
their differentials span \(\Omega_{k(X)/k}\).
Generic smoothness gives its dimension \(d\), so some such wedge
is nonzero.  After clearing denominators the required condition
is polynomial in the coefficient parameters with coefficients in
\(k(X)\).  Expanding their finite span in a \(k\)-basis expresses
its vanishing as finitely many polynomial equations over \(k\).
Hence the nonvanishing is the stated nonempty \(k\)-open condition.
The parameter space is irreducible, so the two nonempty opens meet.
Every nonempty open of affine space over an infinite field has a
\(k\)-point, by induction on the number of variables for a nonzero
polynomial.  Choose a tuple in their intersection.

\par\medskip\noindent\emph{The finite separable projection and the primitive section.} 
The morphism \(g=[s_0:\cdots:s_d]:X\to\mathbf P^d\) has
\(g^*\mathcal O(1)=L\).  A positive-dimensional geometric fiber
contains a projective integral curve.  On that curve \(L\) would
have positive degree by ampleness and degree zero as a pullback
from a point.  Thus \(g\) is quasi-finite.
It is proper, hence finite by \citet[Tag 02LS]{Stacks}.
Its closed image has dimension \(d\), so is all of \(\mathbf P^d\).
Writing
\[
 K=k(X),\qquad F_0=k(s_1/s_0,\ldots,s_d/s_0),
\]
we get a finite extension \(K/F_0\).  The chosen differential
wedge makes \(\Omega_{K/F_0}=0\); a finite field extension with
zero relative differentials is separable.  This proves the needed
separability in positive characteristic too.

Complete the chosen sections to an embedding system, with ratios
\(r_j=t_j/s_0\) generating \(K\) over \(F_0\).
For each pair of distinct \(F_0\)-embeddings of \(K\) in a separable
closure, equality on \(\sum c_j r_j\) is a proper \(k\)-linear
condition on \((c_j)\): some generator distinguishes the pair.
Finitely many proper linear subspaces cannot cover \(k^m\) when
\(k\) is infinite.  A tuple outside them gives a primitive element
\(\theta=t/s_0\), with \(t=\sum c_jt_j\) an actual section of \(L\).
If \(K=F_0\), there are no excluded pairs and \(t=0\) is allowed.

\par\medskip\noindent\emph{The normalization map and its exact rings.} 
Define the everywhere defined map
\[
 \nu:X\longrightarrow\mathbf P^{d+1},\qquad
 x\longmapsto[s_0(x):\cdots:s_d(x):t(x)].
\]
The same ample-bundle argument makes it finite onto its integral
image \(Y\), and its field map identifies
\[
 k(Y)=k(s_1/s_0,\ldots,s_d/s_0,t/s_0)=K.
\]
Thus it is birational.  Its image has dimension \(d\); the homogeneous
prime in the polynomial ring in \(d+2\) variables has height one.
That ring is a UFD, so this prime is generated by a homogeneous
irreducible polynomial.  Hence \(Y\) is an integral hypersurface.
For every affine open in \(Y\), the actual finite birational ring map
has the form \(A\subset B\subset K\).
Every element of \(B\) is integral over \(A\).
Conversely an element of \(K\) integral over \(A\) is integral over
\(B\), and belongs to \(B\) because \(B\) is normal.
Therefore \(B\) is exactly the integral closure of \(A\) in \(K\);
these equalities glue and identify this \(\nu\) as normalization.

For \(d=0\), integrality and projectivity give
\(X=\operatorname{Spec}L_0\) for a finite field extension \(L_0/k\).
Generic smoothness makes it separable.
The homogenized minimal polynomial of a primitive element defines
a closed-point hypersurface of \(\mathbf P^1_k\) isomorphic to \(X\).
This covers degree one, non-geometrically-integral varieties,
and the zero-dimensional case without extra assumptions.

\par\medskip\noindent\emph{The actual nodal-cubic morphism.} 
Over \(\mathbf C\), let
\[
 Y:\ y^2z=x^2(x+z),\qquad
 \nu([u:v])=[v(u^2-v^2):u(u^2-v^2):v^3].
\]
The polynomial \(y^2-x^2(x+1)\) is irreducible, because \(x+1\)
is not a square in \(\mathbf C(x)\).  Thus \(Y\) is integral.
The three homogeneous coordinates have no common zero.
On \(v=1\), they give
\((x,y)=(u^2-1,u(u^2-1))\), with rational inverse \(u=y/x\)
where \(x\ne0\).
The values \(u=1,-1\) map to the node \(P=[0:0:1]\);
\([1:0]\) maps to \([0:1:0]\), and every other fiber is a singleton.
Properness and these finite fibers give finiteness.
Birationality and normality of \(\mathbf P^1\) identify the
displayed map as the normalization.

\par\medskip\noindent\emph{The sheaf calculation and its maps.} 
On the analytic spaces the exact sequence is
\[
 0\longrightarrow\mathbf Q_Y
 \xrightarrow{\nu^*}\nu_*\mathbf Q_{\mathbf P^1}
 \xrightarrow{\Delta}\mathbf Q_P\longrightarrow0.
\]
Off the node the first map is an isomorphism.
At the node its stalk is the diagonal
\(\mathbf Q\to\mathbf Q\oplus\mathbf Q\), and
\(\Delta(a,b)=b-a\) in a fixed order of the two branches.
Small inverse images of nodal neighborhoods are two disks;
elsewhere they are one disk.  Thus the higher direct-image stalks
vanish, either directly from these neighborhoods or by proper
base change on the finite fibers.
The global-constant map to \(\mathbf Q_P\) is zero.
The cohomology exact sequence therefore gives the isomorphism
\[
 \delta:\mathbf Q\xrightarrow{\ \sim\ }H^1(Y,\mathbf Q),
 \qquad H^1(\mathbf P^1,\mathbf Q)=0.
\]
The actual pullback \(\nu^*\) kills the entire displayed
one-dimensional class.

\par\medskip\noindent\emph{The independent cellular proof and its exact class comparison.} 
Properness and the fiber description give a homeomorphism of
\(Y(\mathbf C)\) with the quotient of the sphere by identifying
the two node-preimages \(a,b\).
Use two arcs \(e_1,e_2\) from \(a\) to \(b\) and the complementary
two disks as a CW structure on the sphere.
After identifying the vertices, the first boundary is zero and
the second boundary has columns \((1,-1)\), \((-1,1)\).
Consequently \(H^1(Y,\mathbf Q)=\mathbf Q\), while the sphere has
zero first cohomology; the quotient map induces the zero map there.

The cellular cochain map induced by \(\nu\) is diagonal
\(\mathbf Q\to\mathbf Q^2\) in degree zero and identity in positive
degrees.  Its quotient complex is \(\mathbf Q\) in degree zero,
with quotient map \((a,b)\mapsto b-a\).
To compute its connecting class, lift \(1\) to \((0,1)\).
Its cellular differential is \((1,1)\) on the ordered edges
\((e_1,e_2)\), since both run from \(a\) to \(b\).
Thus the sheaf class \(\delta(1)\), using the same ordered branch
difference, corresponds to the cellular cochain \((1,1)\).
Both proofs compute the identical pullback and the identical
one-dimensional kernel, with the sign fixed by the branch order.
This computes the actual nonzero cohomology kernel of the
displayed normalization map.
\end{proof}

\section{Relative tensor frames and adelic genericity}
\label{sec:adelic-relative-frames}

The following statements concern actual tensor-isomorphism torsors and
points in explicitly specified adelic cosets.  They retain the full
coordinate algebra of a family of local points and the full ambient
coset space in the openness assertion.

Write
\[
 \widehat{\mathbb Z}=\prod_\ell\mathbb Z_\ell,
 \qquad \mathbf A_f=\prod_\ell'\mathbb Q_\ell
       =\widehat{\mathbb Z}\otimes_{\mathbb Z}\mathbb Q,
 \qquad R_{\rm all}=\prod_\ell\mathbb Q_\ell.
\]
The ring maps
\(\widehat{\mathbb Z}\hookrightarrow\mathbf A_f
\hookrightarrow R_{\rm all}\) send each tuple to the same tuple.
The second is injective and has proper image: the tuple
\((1/\ell)_\ell\) is not integral at any prime and so does not
belong to \(\mathbf A_f\).  The topology used on \(\mathbf A_f\)
is its restricted product topology relative to \(\mathbb Z_\ell\).
For an affine algebraic group \(G/\mathbb Q\), an integral model
away from finitely many primes gives the corresponding topology on
\(G(\mathbf A_f)\).  Compactness, openness and Haar measure below
refer to this topology.

\begin{proposition}[Relative tensor frames and every joint coordinate algebra]
\label{prop:relative-frames}
Let \(V,V_1,\ldots,V_n\), with \(n\ge1\), be rational tensor
fibre functors on a neutral rational Tannakian category with a tensor
generator.  Set
\[
 G=\operatorname{Aut}^{\otimes}(V),\qquad g=\dim G,
 \qquad P_i=\operatorname{Isom}^{\otimes}(V,V_i).
\]
The diagonal right action is \((p_i)\cdot h=(p_i\circ h)\).
Its fpqc sheaf quotient is represented by the affine scheme
\[
 Q=(P_1\times\cdots\times P_n)/G
   \simeq\prod_{i=2}^n\operatorname{Isom}^{\otimes}(V_1,V_i),
 \qquad \dim Q=(n-1)g.
\]
For \(q_\ell\in Q(\mathbb Q_\ell)\), the field generated by all
its rational regular-coordinate values satisfies
\[
 \operatorname{trdeg}_{\mathbb Q}\mathbb Q(q_\ell)\le(n-1)g.
\]
For a point over \(R_{\rm all}\), the image of coordinate evaluation
satisfies
\[
 \dim\operatorname{im}\bigl(\mathbb Q[Q]\longrightarrow R_{\rm all}\bigr)
       \le(n-1)g,
\]
where dimension means Krull dimension; this image can have zero divisors.
More generally, for every family \(q_j\in Q(K_j)\) of points over
fields \(K_j/\mathbb Q\), the joint coordinate algebra in
\(\prod_jK_j\) is exactly the coordinate ring of the reduced closure
of the union of their image points in \(Q\).  Its dimension equals
the dimension of that reduced closure.  This includes the empty
family with zero image ring and empty closure, using dimension
\(-\infty\) for both.
\end{proposition}
\sourcecredit{The affine tensor-isomorphism torsors and tensor-generator criterion are \citet[Theorem~2.11, p.~21; Proposition~2.20(b), p.~25; Theorem~3.2 and its proof, pp.~31--32]{FreshPeriodDM}.}

\begin{proof}\label{proof:relative-frames}
\emph{The represented quotient and its actual inverse.}
Use the rational Tannakian category and tensor generator in the statement.
The affine algebraic group \(G=\operatorname{Aut}^{\otimes}(V)\)
has dimension \(g\).  Each
\(P_i=\operatorname{Isom}^{\otimes}(V,V_i)\) is an affine fpqc
right \(G\)-torsor.  Define the affine scheme
\[
 R=\prod_{i=2}^n\operatorname{Isom}^{\otimes}(V_1,V_i).
\]
On every test algebra the actual morphism and its inverse are
\[
 \begin{aligned}
 P_1\times R&\longrightarrow\prod_{i=1}^nP_i,\\
 (p_1,(a_i))&\longmapsto(p_1,a_2p_1,\ldots,a_np_1),\\[3pt]
 \prod_{i=1}^nP_i&\longrightarrow P_1\times R,\\
 (p_i)&\longmapsto(p_1,(p_i p_1^{-1})_{i\ge2}).
 \end{aligned}
\]
Composition and inversion of tensor isomorphisms are regular and
commute with base change.  The two formulas compose to the identity.
Under them the diagonal right action becomes the right action on
\(P_1\) alone, leaving \(R\) fixed.  The projection
\(P_1\times R\to R\) is an fpqc \(G\)-torsor.  Its fibers on
the fpqc sheaf are precisely the diagonal orbits, so \(R\) represents
the requested quotient \(Q\).

Explicitly, given relative isomorphisms \(a_i\) over an algebra, take
an fpqc cover on which \(P_1\) has a point \(p_1\), form
\((p_1,a_2p_1,\ldots,a_np_1)\), and take its orbit.  Changing
\(p_1\) to \(p_1h\) changes every component by the same right
\(h\), and hence gives the same quotient element.  These local
elements descend uniquely.  This is the inverse quotient map without
assuming a rational point in any of the original torsors.

Over \(\overline{\mathbf Q}\), choose points
\(p_i\in P_i(\overline{\mathbf Q})\), which exist because these are
nonempty affine schemes of finite type.  For each relative factor the
isomorphism and inverse are explicitly
\[
 \begin{aligned}
 G_{\overline{\mathbf Q}}&\longrightarrow
 \operatorname{Isom}^{\otimes}(V_1,V_i)_{\overline{\mathbf Q}},\\
 h&\longmapsto p_i h p_1^{-1},\\[3pt]
 \operatorname{Isom}^{\otimes}(V_1,V_i)_{\overline{\mathbf Q}}
    &\longrightarrow G_{\overline{\mathbf Q}},\\
 q_i&\longmapsto p_i^{-1}q_i p_1.
 \end{aligned}
\]  Thus
\(\dim Q=(n-1)g\), since dimension is unchanged by field extension.
Connectedness is unnecessary: translation identifies all geometric
components of a smooth algebraic group with components of the same
dimension.  For \(n=1\) the product is \(\operatorname{Spec}\mathbf Q\),
the quotient is a point, and the formula gives zero.

\medskip\noindent\emph{Local fields and every joint image algebra.}
Write \(A=\mathbf Q[Q]\).  At a point \(q_\ell\in Q(\mathbf Q_\ell)\)
the kernel of evaluation is prime.  Its image is the finite-type
domain \(A/I_\ell\), and its fraction field is exactly the field
generated by the values of all coordinates, \(\mathbf Q(q_\ell)\).
The affine dimension theorem gives
\[
 \operatorname{trdeg}_{\mathbf Q}\mathbf Q(q_\ell)
 =\dim(A/I_\ell)\le\dim A=(n-1)g.
\]
For any family \(q_j\in Q(K_j)\), with arbitrary fields
\(K_j/\mathbf Q\), let \(I_j\) be the kernel of its coordinate map.
The joint evaluation kernel is exactly \(I=\bigcap_j I_j\).
This is a radical ideal, since every \(I_j\) is prime.  A closed
set in \(\operatorname{Spec}A\) contains all of the image points
exactly when its ideal is contained in every \(I_j\).  Consequently
the reduced closure of their union is \(Z=\operatorname{Spec}(A/I)\).
The exact coordinate-algebra isomorphism and inverse are
\[
 \begin{aligned}
 A/I&\longrightarrow\operatorname{im}\left(A\to\prod_jK_j\right),\\
 a+I&\longmapsto(q_j^*a)_j,\\[3pt]
 (q_j^*a)_j&\longmapsto a+I\quad\text{for the inverse.}
 \end{aligned}
\]
The inverse is well-defined precisely by the displayed kernel equality.
Thus the joint algebra has dimension exactly \(\dim Z\), bounded
by \((n-1)g\).  This proves the assertion for every family of field-valued points.
For an empty family both the image ring and \(A/I\) are the zero
ring, and the closure is empty; assign their dimension \(-\infty\)
on both sides.  All nonempty cases have the usual Krull dimension.

Taking the fields \(K_j=\mathbf Q_\ell\) gives the asserted
\(R_{\rm all}=\prod_\ell\mathbf Q_\ell\) formula, through the
actual evaluation map.  The joint image can have zero divisors even
in this relative-frame setting.  Take the neutral category
\(\operatorname{Rep}_{\mathbf Q}(\mathbf G_m)\), its standard
forgetful fibre functor for all three functors, and \(n=2\).
Then the proved quotient is \(Q=\mathbf G_m\).
Use the point \(q_2=1\) and \(q_\ell=2\) for all \(\ell\ne2\).
The kernel in \(\mathbf Q[t,t^{-1}]\) is
\(((t-1)(t-2))\), and the image is isomorphic to \(\mathbf Q\times\mathbf Q\):
\[
 f\longmapsto(f(1),f(2)),\qquad
 (a,b)\longmapsto a(2-t)+b(t-1)\pmod{(t-1)(t-2)}.
\]
Their compositions are identities.  The two nonzero idempotents
\(2-t\) and \(t-1\) have zero product in this image.  Their
coordinates in the full product are the characteristic functions
of \(\{2\}\) and its complement.  This is the required explicit
non-domain instance, with its exact morphisms and its reduced
two-point image closure.

\medskip\noindent\emph{The original rational-coordinate example of positive joint dimension.}
The same relative-frame instance also supplies the other original
example.  Take \(q_\ell=\ell+1\) for every prime.  Evaluation in
\(\mathbb Q[t,t^{-1}]\) is injective: multiplying a Laurent polynomial
by a power of \(t\) makes it an ordinary polynomial, which has only
finitely many distinct roots unless it is zero.  The infinitely
many values \(\ell+1\) are distinct.  Thus the exact map
\[
 \mathbb Q[t,t^{-1}]\longrightarrow
 \operatorname{im}\bigl(\mathbb Q[t,t^{-1}]\to R_{\rm all}\bigr),
 \quad f\longmapsto(f(\ell+1))_\ell
\]
is an isomorphism, with inverse sending the displayed tuple to its
unique Laurent polynomial.  The joint algebra has dimension one,
whereas every local coordinate field is \(\mathbb Q\) and has
transcendence degree zero.  In the preceding two-value example all
local fields are again \(\mathbb Q\), but the joint algebra has
Krull dimension zero.  These are explicit maps giving two different
joint dimensions from identical lists of local transcendence degrees.

For \(n=1\), the quotient and every nonempty image algebra are
\(\operatorname{Spec}\mathbb Q\) and \(\mathbb Q\), respectively.
A zero-dimensional group also causes no exception to the preceding
arguments.  No connectedness assumption was used for this proposition.
\end{proof}

\begin{proposition}[Simultaneous genericity in every compact open adelic coset]
\label{prop:adelic-generic}
Let \(G/\mathbb Q\) be a connected affine algebraic group of finite
type.  Every coset of every compact open subgroup of
\(G(\mathbf A_f)\) has a set of full Haar measure whose points
are generic over \(\mathbb Q\) in every \(\ell\)-component.
Genericity means that evaluation on \(\mathbb Q[G]\) is injective.
For each fixed finite tuple of translating entries, the corresponding
product coset has a set of full Haar measure whose entire tuple is
jointly generic in \(G^r\) over \(\mathbb Q\) at every prime.
This includes all mixed relations in \(\mathbb Q[G^r]\).
The statement uses no rational-density assumption on \(G(\mathbb Q)\).
\end{proposition}
\sourcecredit{The characteristic-zero smoothness and geometric identity-component facts are \citet[Tags~047N and 0B7R]{Stacks}; separatedness of the Noetherian local completion follows from \citet[Tag~00MC]{Stacks}.}

\begin{proof}\label{proof:adelic-generic}
\emph{The local analytic measure calculation.}
A connected affine algebraic group \(G/\mathbf Q\) is geometrically
integral.  Cartier smoothness in characteristic zero first makes it
smooth.  The geometric connected component containing the identity is
stable under every automorphism of \(\overline{\mathbf Q}/\mathbf Q\),
so its open-and-closed subgroup descends to \(\mathbf Q\).
Connectedness of \(G\) makes that subgroup all of \(G\).  Finally,
the irreducible components of a smooth variety over an algebraically
closed field are disjoint: its local rings are regular local domains.
With finitely many components they are therefore open and closed.
Geometric connectedness leaves one component, proving the assertion.
This also applies to every finite power \(G^r\).

Fix a prime \(\ell\).  For each nonzero \(f\in\mathbf Q[G]\), its
zero set in \(G(\mathbf Q_\ell)\) has Haar measure zero.  Here are
the required analytic details.  Smooth coordinates at a rational point
give convergent \(\ell\)-adic charts with a basis of compact polydisks.
The regular local ring embeds into its completion by the Krull
intersection theorem; the completion in the smooth coordinates is a
formal power-series ring over \(\mathbf Q_\ell\).  Geometric
integrality ensures that the nonzero regular function remains nonzero
in that local ring.  Thus its analytic expansion in every such chart
is a nonzero power series.  In these charts Haar measure is a locally
nonvanishing smooth density times additive Haar measure: a nonzero
left-invariant top differential supplies the density.  It suffices
to prove the zero-set assertion for a nonzero convergent series on
one compact polydisk.

After rescaling, consider a nonzero restricted series
\(f(T)=\sum c_nT^n\) on \(\mathbf Z_\ell\), so \(c_n\to0\).
Let \(N\) be the largest index attaining its Gauss norm.
It has at most \(N\) distinct roots in that disk.  Indeed, for a root
\(a\in\mathbf Z_\ell\), division by \(T-a\) gives restricted
coefficients
\[
 g_n=\sum_{j\ge n+1}c_j a^{j-n-1},\qquad f(T)=(T-a)g(T).
\]
The coefficient \(g_{N-1}\) has exactly the original Gauss norm,
all \(g_n\) with \(n\ge N\) have smaller norm, and all earlier
coefficients have no greater norm.  Hence the largest norm-attaining
index decreases by one.  A second distinct root remains a root of
\(g\).  Iteration proves the assertion.  For \(N=0\) the constant
coefficient strictly dominates all other terms, so there is no root.
This proves the one-variable measure-zero conclusion directly.

Induct on the dimension of a polydisk.  Expand a nonzero restricted
series as \(\sum f_n(X_1,\ldots,X_{d-1})T^n\), and choose one
nonzero coefficient series \(f_N\).  Outside its measure-zero zero
set, the specialized one-variable series is nonzero and has finitely
many zeros.  Fubini's theorem gives measure zero for the whole zero
set.  The dimension-zero case is a nonzero function on a point and
has empty zero set.  Countably many compact chart disks cover
\(G(\mathbf Q_\ell)\), since it is second countable.  This completes
the exact local Haar assertion.

\medskip\noindent\emph{Compact open cosets and finite tuples.}
Let \(K\subset G(\mathbf A_f)\) be compact open.  Its image
\(K_\ell\) under the coordinate projection is a compact open subgroup
of \(G(\mathbf Q_\ell)\).  Compactness follows by continuity.
Openness follows because an identity neighborhood in the restricted
product contains a product neighborhood and hence projects onto an
identity neighborhood in this factor.  The pushforward of normalized
Haar measure on \(K\) is normalized Haar measure on \(K_\ell\):
it is a probability measure and is invariant under every element of
\(K_\ell\), using a lift in \(K\).  Uniqueness of Haar measure gives
the asserted equality of measures.

For a fixed left translate \(aK\), its projection measure is the
translated Haar measure on \(a_\ell K_\ell\).  The local result
therefore proves that
\[
 \{x\in aK:f(x_\ell)=0\}
\]
has measure zero for every prime \(\ell\) and every nonzero
\(f\in\mathbf Q[G]\).  The algebra \(\mathbf Q[G]\) is countable,
and the primes are countable.  The union of these exceptional sets
is null.  Its complement has full Haar measure and evaluation at
every \(\ell\)-component is injective, precisely the specified
genericity.  A right coset is handled by the corresponding right
translation; on a compact coset the same null-set conclusion holds.
No density of rational points entered this calculation.

For a tuple of fixed finite length \(r\), use the same proof with
\(G^r\), whose rational coordinate algebra is the tensor product of
the \(r\) factor algebras.  It is geometrically integral by the
first paragraph.  The product coset \(K^r(a_1,\ldots,a_r)\) is a
compact open coset for this group.  The proof makes evaluation on
\(\mathbf Q[G^r]\) injective at every prime, which gives joint
genericity, including all mixed polynomial relations.  It does not
replace joint genericity by separate genericity of the entries.
The zero-length tuple is the unique point of \(\operatorname{Spec}\mathbf Q\)
and satisfies the statement directly.

\medskip\noindent\emph{The torsor version of the original proof.}
The original proof also notes the same local calculation for a torsor.
Its exact maps are as follows.  Let \(P\) be an affine rational
\(G\)-torsor and take an actual adelic point \(a=(a_\ell)\in P(\mathbf A_f)\).
For a compact open \(K\subset G(\mathbf A_f)\), give the set
\(aK\) the pushforward of normalized Haar measure under
\(h\mapsto ah\).  In each component the map
\[
 G_{\mathbb Q_\ell}\longrightarrow P_{\mathbb Q_\ell},
 \quad h\longmapsto a_\ell h
\]
is an algebraic isomorphism; its inverse takes \(p\) to the unique
\(h\) with \(a_\ell h=p\), by the torsor action isomorphism.
A nonzero function in \(\mathbb Q[P]\) stays nonzero under this
base change and pullback, because a torsor under this connected group
is geometrically integral.  The already-proved zero-set calculation
and countability therefore give full-measure simultaneous local
genericity on \(aK\), and on finite products of such cosets.
This records the precise local-trivialization clause without
assuming a rational point of \(P\).
\end{proof}

\begin{proposition}[Whole adelic frame coverage and compact-subgroup openness]
\label{prop:all-frames}
Let \(G/\mathbb Q\) be an affine algebraic group whose diagonal
rational subgroup is dense in \(G(\mathbf A_f)\), and let
\(H\subset G(\mathbf A_f)\) be a compact subgroup.  Then
\[
 G(\mathbf A_f)=G(\mathbb Q)H
       \quad\Longleftrightarrow\quad H\text{ is open}.
\]
This criterion concerns all adelic frames, equivalently every point
of the coset space \(G(\mathbf A_f)/H\).  A restriction to an
unspecified smaller collection of frames does not supply that
whole-ambient coverage assertion.
\end{proposition}
\sourcecredit{The proof is a density and Baire argument; it supplies the coset maps, the inverse, and the additive example for the restricted-coverage clause. No strong-approximation criterion or arithmetic open-image theorem is used to replace the stated density hypothesis.}

\begin{proof}\label{proof:all-frames}
Now let \(G\) be any affine algebraic group over \(\mathbf Q\),
with diagonal \(G(\mathbf Q)\) dense in \(G(\mathbf A_f)\), and
let \(H\) be a compact subgroup.  The adelic group is locally compact Hausdorff.
For example a rational faithful matrix representation and an integral
model outside finitely many primes exhibit compact open neighborhoods
as products of local compact opens and integral point groups.
The subgroup \(H\) is closed.  The group \(G(\mathbf Q)\) is
countable, since a finite affine coordinate list injects it into a
finite power of \(\mathbf Q\).

Whole-ambient coverage writes the adelic group as the countable union
\(\bigcup_{q\in G(\mathbf Q)}qH\) of closed subsets.  The Baire
theorem gives a coset with nonempty interior.  Translation gives
nonempty interior for \(H\), and multiplication by the inverse of
one of its interior points gives an identity neighborhood in \(H\).
Thus \(H\) is open.  Conversely, for any \(x\in G(\mathbf A_f)\),
the nonempty open coset \(xH\) meets the dense rational subgroup.
Choose \(q=xh\) in that intersection.  Then
\(x=qh^{-1}\in G(\mathbf Q)H\), proving all of the reverse inclusion.
This proves the exact equivalence with every source hypothesis retained.

For precision about restricted coverage, the actual inclusion of a
specified set \(S\subset G(\mathbf Q)H\) supplies coverage only on
\(S\).  A concrete counterexample to inferring whole coverage from
that inclusion is \(G=\mathbf G_a\), \(H=\{0\}\), \(S=\mathbf Q\).
Here \(\mathbf Q\) is dense in \(\mathbf A_f\): a basic neighborhood
prescribes congruences at finitely many primes; a denominator supported
on those primes clears the prescribed coordinates, and the Chinese
remainder theorem supplies a numerator satisfying all congruences,
while the resulting rational number is integral elsewhere.
Nevertheless \(H\) is not open and \(\mathbf QH=\mathbf Q\) is
proper.  The adele whose 2-component is 1 and whose other components
are 0 is an explicit point outside that diagonal rational subgroup.
The equality on \(S\) holds exactly.  This establishes what additional
whole-ambient coverage is required; it makes no unsupported assertion
about which arithmetic place maps have which particular images.

\medskip\noindent\emph{The precise coset map and inverse.}
Write \(\Gamma=G(\mathbb Q)\) and \(\mathcal A=G(\mathbf A_f)\).
There is a well-defined injective map of right-coset sets
\[
 \Gamma/(\Gamma\cap H)\longrightarrow\mathcal A/H,
 \qquad q(\Gamma\cap H)\longmapsto qH.
\]
Its fibers are single cosets because
\(qH=q'H\) is equivalent to \(q^{-1}q'\in\Gamma\cap H\).
It is surjective exactly when \(\mathcal A=\Gamma H\).
Under the equivalent conditions just proved, its inverse sends
\(xH\) to \(q(\Gamma\cap H)\), where any rational
\(q\in xH\) is chosen.  A second such choice has the same coset,
which proves independence of the choice and verifies both inverse
compositions.  No normality of \(H\) is assumed; these are the
actual coset sets in the source assertion.

For an actual map from a specified collection of place frames into
\(\mathcal A\), the restricted condition says that its composite
with \(\mathcal A\to\mathcal A/H\) lands in the image of the
map from \(\Gamma/(\Gamma\cap H)\).  The additive example above
proves that this restricted image condition alone need not make that
coset map surjective.  Thus the whole-ambient quantifier is retained
with its exact map.
\end{proof}

\section{Integral Betti comparisons and labelled elliptic Hodge structures}
\label{sec:betti-comparisons}

For an embedding $v:k\hookrightarrow\mathbb C$, write
$X_v=X\times_{k,v}\mathbb C$ and
\[
 B_v^i(X)=H^i(X_v(\mathbb C),\mathbb Z)/\operatorname{tors}.
\]
The labelled geometric diagram has smooth projective $k$-varieties as
objects and integral algebraic-correspondence actions as arrows.  It
retains its integral cup products, K\"unneth maps and duality pairings.
A comparison retains the label $X/k$ and compares $B_v^i(X)$ with
$B_w^i(X)$.  Rational tensor constructions are formed after scalar
extension; their specified projector images are also retained.  The real
span is $B_v^i(X)\otimes_{\mathbb Z}\mathbb R$.

\begin{proposition}[Recovery from labelled elliptic Hodge structures]
\label{prop:enriched-embeddings}
Let $\sigma,\tau:k\hookrightarrow\mathbb C$ be field embeddings.
A natural isomorphism of their labelled integral Betti diagrams which
preserves the Hodge filtrations on every elliptic curve over $k$ implies
$\sigma=\tau$.  Allowing one simultaneous exchange of the labels
$(1,0)$ and $(0,1)$ on the whole diagram gives equality up to complex
conjugation.  For a field finitely generated over $\mathbb Q$, a finite
list of labelled elliptic curves suffices for these conclusions.
\end{proposition}
\sourcecredit{The uniformization and lattice-morphism inputs are \citet[Propositions~3.12--3.13 and the preceding invariant formulas, p.~47]{FreshPeriodMilneMF}. The rational Hodge/isogeny statement is \citet[Theorem~6.20 and Proposition~6.21, p.~65]{FreshPeriodDM}; the integral inverse maps needed here are supplied in the proof.}

\begin{proof}\label{proof:enriched-embeddings}
\emph{The integral lattice map and its inverse.}
For a complex elliptic curve $E$, put
\[
 L_E=H^1(E(\mathbb C),\mathbb Z),\qquad
 F_E=H^{1,0}(E)=H^0(E,\Omega_E^1),\qquad
 \Lambda_E=H_1(E(\mathbb C),\mathbb Z).
\]
Both integral groups are free of rank two and their evaluation pairing
is perfect.  The period embedding is
\[
 \iota_E:\Lambda_E\longrightarrow F_E^*,\qquad
 \iota_E(\delta)(\omega)=\int_\delta\omega.
\]
It identifies $E(\mathbb C)$, as a complex group, with
$F_E^*/\iota_E(\Lambda_E)$: the map sends $P$ to integration from the
origin to $P$, modulo integrals over closed loops.  To see the inverse
in uniformizing coordinates, write $E=\mathbb C/\Lambda$ and
$\omega=a\,dz$ with $a\ne0$.  Evaluation at $\omega$ identifies this
map with
\[
 \mathbb C/\Lambda\longrightarrow\mathbb C/(a\Lambda),\qquad
 [z]\longmapsto[az],
 \quad [u]\longmapsto[u/a].
\]
These are inverse holomorphic group maps; this also identifies the
integral homology with the displayed period lattice.

Fix a labelled curve over $k$, and put $X=E_\sigma$, $Y=E_\tau$.
Let $\phi:L_X\to L_Y$ be the given integral isomorphism.  Preservation
of the Hodge line gives a complex-linear isomorphism
$A=\phi_{\mathbb C}|_{F_X}:F_X\to F_Y$.
Its integral dual and complex dual have types
\[
 \phi^\vee:\Lambda_Y\longrightarrow\Lambda_X,
 \qquad A^*:F_Y^*\longrightarrow F_X^*.
\]
For every $\delta\in\Lambda_Y$ and $\omega\in F_X$,
\[
 (A^*\iota_Y\delta)(\omega)
 =\int_\delta\phi_{\mathbb C}(\omega)
 =\int_{\phi^\vee\delta}\omega
 =(\iota_X\phi^\vee\delta)(\omega).
\]
Thus $A^*$ carries the period lattice onto the period lattice and
induces a holomorphic group isomorphism
\[
 \overline{A^*}:F_Y^*/\iota_Y\Lambda_Y
       \longrightarrow F_X^*/\iota_X\Lambda_X.
\]
Its inverse is induced by $(A^{-1})^*$, with integral lattice map
$(\phi^{-1})^\vee$.  Composing with the two integration maps gives an
actual holomorphic group isomorphism $Y\to X$ and its inverse.
In lattice coordinates it is multiplication by a nonzero complex
number $c$ with $c\Lambda_Y=\Lambda_X$.
The corresponding Weierstrass map is
\[
 (x,y)\longmapsto(c^{-2}x,c^{-3}y),\qquad
 (x',y')\longmapsto(c^2x',c^3y').
\]
Indeed $g_2(c\Lambda)=c^{-4}g_2(\Lambda)$ and
$g_3(c\Lambda)=c^{-6}g_3(\Lambda)$, either by their convergent lattice
sums or by substituting the displayed map into the cubic equation.
Consequently $j(X)=j(Y)$.  This proof retains the integral inverse;
it does not obtain an integral isomorphism merely from a rational
Hodge isomorphism.

\emph{Every field element is tested by a labelled curve.}
For $a\in k\setminus\{0,1728\}$, take the projective Weierstrass curve
\[
 E_a:\quad y^2=4x^3-g_2x-g_3,\qquad
 g_2=\frac{3a}{a-1728},\quad g_3=\frac{a}{a-1728}.
\]
The exact calculation is
\[
 g_2^3-27g_3^2=\frac{46656a^2}{(a-1728)^3}\ne0,
 \qquad
 1728\frac{g_2^3}{g_2^3-27g_3^2}=a.
\]
For $a=0$ take $(g_2,g_3)=(0,1)$, and for $a=1728$ take
$(g_2,g_3)=(1,0)$.  Their discriminants are respectively $-27$ and
$1$, and their invariants are $0$ and $1728$.
All these equations have a distinguished point at infinity over $k$.
The separate reconstruction used another equation over the same field.
Writing $b=a/(a-1728)$, that equation is
\[
 E'_a:\quad Y^2=X^3-3bX-2b.
\]
Its short-Weierstrass discriminant factor is
$4(-3b)^3+27(-2b)^2=108b^2(1-b)\ne0$, and its invariant is
$1728b/(b-1)=a$.  The two constructions have the explicit
isomorphism after scalar extension to $k(\sqrt2)$,
\[
 E_a\longrightarrow E'_a,\qquad
 (x,y)\longmapsto(2x,\sqrt2\,y),
 \qquad (X,Y)\longmapsto(X/2,Y/\sqrt2).
\]
Substitution gives $Y^2=2y^2=8x^3-6bx-2b$, as required;
both maps take the distinguished point at infinity to that point.
No assertion of an isomorphism over $k$ is needed: either labelled
$k$-curve separately has the required invariant.
The rational formula for $j$ commutes with the two field embeddings;
the isomorphism just proved therefore gives
\[
 \sigma(a)=j((E_a)_\sigma)=j((E_a)_\tau)=\tau(a).
\]
This holds for every $a\in k$ and proves equality of the embeddings.

\emph{The simultaneous exchange map.}
Coordinate conjugation is an antiholomorphic group isomorphism
\[
 c_E:E_\tau(\mathbb C)\longrightarrow E_{\bar\tau}(\mathbb C),
 \qquad (x,y)\longmapsto(\bar x,\bar y),
 \quad \bar\tau(a)=\overline{\tau(a)}.
\]
It is its own inverse when the two labelled conjugate models are
interchanged.  The integral pullback
$c_E^*:H^1(E_{\bar\tau},\mathbb Z)\to H^1(E_\tau,\mathbb Z)$
interchanges the two Hodge labels.  If $\phi$ exchanges those labels,
then $(c_E^*)^{-1}\phi$ preserves them.  The preceding argument
applied to this composite gives $\sigma(a)=\bar\tau(a)$ for every
$a\in k$.  One global exchange is used on all curves.

Finally write a finitely generated field as
$k=\mathbb Q(a_1,\ldots,a_m)$ and use only $E_{a_1},\ldots,E_{a_m}$.
Equality on the generators, together with the fixed rational constants,
gives equality on every rational expression defining an element of
$k$.  Its denominator stays nonzero under an embedding.  In the
exchanged case use the same argument with $\bar\tau$.
For $k=\mathbb Q$, the list may be empty because its embedding is unique.
\end{proof}

\begin{proposition}[Simultaneous integral transport over a countable base]
\label{prop:finite-generated-comparison}
Let $k\subset\mathbb C$ have characteristic zero and let
$k_0=\{a\in k:a\text{ is algebraic over }\mathbb Q\}$.
For embeddings $v,w:k\hookrightarrow\mathbb C$ agreeing on $k_0$,
every finite smooth-projective algebraic-correspondence diagram has
an integral Betti comparison compatible with its cup products,
K\"unneth maps and duality.  When $k/k_0$ is finitely generated, a
single comparison works on the whole labelled diagram.  It extends
to the induced rational tensor constructions and to the real spans
of the integral realizations.

More generally, let $F\subset\mathbb C$ be any countable field and
let $k/F$ be finitely generated and regular.  For embeddings $v,w$
agreeing on $F$, the same simultaneous assertion holds on the whole
diagram, with the same rational and real extensions.
\end{proposition}
\sourcecredit{The finite-presentation and smoothness descent inputs are \citet[Tags~037P, 05DU, 01ZM and 0C0C]{Stacks}. The analytic connectedness input is \citet[Proposition~15.1, pp.~1--2]{C7BettiMilneAG2024}. The characteristic-zero embedded resolution input is \citet[Theorem~1.0.2, p.~781]{C7BettiWlodarczyk2005}. Ehresmann's proper-submersion theorem and the local-system transport construction are presented by \citet[Theorem~12.1.1, p.~97; Theorem~12.3.1 and the construction on pp.~101--102]{C7BettiArapura2003}; the explicit horizontal lifts below retain the submersion hypothesis and unit base speed.}

\begin{proof}\label{proof:finite-generated-comparison}
\emph{A regular model with the actual endpoint points.}
Begin with the countable-base assertion.  Put
$\rho=v|_F=w|_F$, and use $\rho$ in every base change to $\mathbb C$.
Choose a finitely generated $F$-domain $A\subset k$ with fraction
field $k$.  Relative algebraic closure of $F$ in $k$ and
characteristic zero make $k/F$ geometrically integral: geometric
irreducibility is Tag~037P, and the characteristic-zero separability
makes the tensor products geometrically reduced.  The injection
$A\otimes_F\mathbb C\hookrightarrow k\otimes_F\mathbb C$ therefore
makes the former a domain.  Restrict to a nonempty smooth affine
open $S$ of $\operatorname{Spec}A$; it is geometrically integral.
Every nonzero element inverted in doing so has nonzero image under
$v$ and $w$.  Their restrictions define points
\[
 s_v,s_w\in M=(S\times_{F,\rho}\mathbb C)(\mathbb C).
\]
They lie in every nonempty $F$-open of $S$, because both restrictions
$A\to\mathbb C$ are injective.  Here ``$F$-generic'' means precisely
this condition on proper $F$-closed subsets; these are ordinary
complex points of the analytification.

The manifold $M$ is connected: the smooth geometrically integral
model is Zariski connected after base change, and the analytic
connectedness theorem applies.  It is locally path connected, so
it is path connected.  If $d=\dim S=0$, the finite algebraic regular
extension is $k=F$, the two embeddings agree, and the identity on
each labelled complex fibre gives all asserted maps.  Henceforth
$d\ge1$.

\emph{A path in every nonempty $F$-open.}
The coordinate ring of $S$ is countable.  Its ideals are finitely
generated, so its proper closed $F$-subvarieties form a countable
family $(Z_j)_{j\ge1}$.  After base change each has complex dimension
at most $d-1$.  Each reduced $Z_j$ admits a finite decomposition into
smooth locally closed complex subvarieties, by removing the smooth
loci of its finitely many irreducible components and repeating on
the lower-dimensional remainder.  In any complex coordinate ball
$B\subset M$, these pieces have countably many bounded smooth
parameter charts with bounded first derivatives, of real dimensions
at most $2d-2$.

Fix $x\in B\setminus\bigcup_jZ_j(\mathbb C)$.  If the segment
from $x$ to $y\in B$ meets a point $z$ of an excluded piece, then
\[
 y=x+t(z-x)\quad\text{for some }t\ge1.
\]
On each bounded parameter chart and on each bounded $t$-interval,
this is a Lipschitz map from a subset of real dimension at most
$2d-1$ into $\mathbb R^{2d}$.  Its image has $2d$-dimensional
Lebesgue measure zero: subdividing a bounded parameter box into
cubes of side $\epsilon$ covers the image by $O(\epsilon^{-r})$
balls of radius $O(\epsilon)$, with total $2d$-volume
$O(\epsilon^{2d-r})\to0$ for $r\le2d-1$.
Taking countably many charts and bounded $t$-intervals preserves
nullity.  Thus the set of bad endpoints for a segment from $x$
has measure zero.

For two allowed points $x,x'\in B$, choose $y$ outside the two bad
endpoint sets.  The two straight segments from $x$ and $x'$ to
$y$ stay in the coordinate ball and avoid every $Z_j$.
For arbitrary allowed endpoints in $M$, start with a path in $M$
and choose a finite chain of coordinate balls covering it with
successive open overlaps.  Each overlap contains an allowed point:
the excluded union has measure zero in its coordinate charts.
Join the successive chosen points by the preceding two-segment
construction.  The result is a continuous piecewise smooth path
\[
 \gamma:[0,1]\longrightarrow M\setminus\bigcup_jZ_j(\mathbb C),
 \qquad \gamma(0)=s_v,\quad\gamma(1)=s_w.
\]
In particular $\gamma([0,1])\subset U(\mathbb C)$ for every
nonempty $F$-open $U\subset S$.  This is a containment in each
such open; no common nonempty Zariski open for infinitely many
spreadings is required.

\emph{Spreadings and the actual transport maps.}
A smooth projective $k$-variety $X$ has a smooth projective spreading
$f_X:\mathcal X\to U_X$ over a nonempty $F$-open in $S$.
One spreads finitely many homogeneous equations, and smoothness
after localization follows from the finite-presentation limit
results.  Its fibres at $s_v,s_w$, with their specified identifications,
are exactly $X_v$ and $X_w$.  The path lies in $U_X(\mathbb C)$.
Its analytification is a proper submersion.  Smoothness gives
surjectivity of the analytic differential.  For a compact base set $K$,
a projective embedding identifies its inverse image with a closed
subset of $\mathbb P^N(\mathbb C)\times K$, which is compact.

For clarity, the differential-geometric local product has an explicit
unit-speed lifting.  Over a coordinate box in the base, choose a
Riemannian metric on the total space.  Let $D=df$ and use the
Euclidean metric in the base coordinates.  Surjectivity makes
$DD^*$ invertible, and
\[
 H_a=D^*(DD^*)^{-1}a,\qquad DH_a=a
\]
is a smooth horizontal lift of any coordinate vector $a$.
On the preimage of a compact smaller coordinate box, properness
makes that preimage compact.  A flow following a coordinate segment
therefore exists for the whole required finite time.  Ordered flows
of $H_{e_1},\ldots,H_{e_m}$ identify a fixed fibre with every nearby
fibre; the inverse follows the reversed flows with opposite times.
In one base dimension the formula is
$H_1=\nabla f/\|\nabla f\|^2$, not an unnormalized gradient.
This proves the local product statement used for these proper
submersions.  The complex vertical tangent bundle supplies a
continuous orientation, preserved under these flows.

Pull back the family along $\gamma$ and write
\[
 \mathcal X_\gamma=
 \{(x,t)\in\mathcal X(\mathbb C)\times[0,1]:f_X(x)=\gamma(t)\}.
\]
The endpoint inclusions $i_0:X_v\to\mathcal X_\gamma$ and
$i_1:X_w\to\mathcal X_\gamma$ are homotopy equivalences, since
this bundle over the interval is trivial.  Define, on full integral
cohomology,
\[
 T_X^i=i_1^*(i_0^*)^{-1}:
 H^i(X_v,\mathbb Z)\longrightarrow H^i(X_w,\mathbb Z),
 \qquad
 (T_X^i)^{-1}=i_0^*(i_1^*)^{-1}.
\]
The reverse path gives the inverse.  Passing to the torsion-free
quotients gives the requested integral Betti maps.  On integral
homology the compatible transport is
$(i_1)_*^{-1}(i_0)_*$.
These are the endpoint-inclusion maps in the local-system construction,
with the actual endpoints and coefficient ring retained.

\emph{Products, orientation and all integral correspondences.}
Cohomological pullback commutes with cup products, so $T_X$ preserves
them.  The fibre product of the two pulled-back families is the
pullback of $\mathcal X\times_U\mathcal Y$; its endpoint inclusions
commute with both projections.  Naturality of the exterior product
therefore gives
\[
 T_{X\times Y}(\alpha\times\beta)
       =T_X(\alpha)\times T_Y(\beta).
\]
This is the asserted compatibility with the integral K\"unneth maps.
The continuously oriented vertical tangent bundle makes each
fundamental class a flat integral homology section.  Poincar\'e
cap product, trace and the resulting duality pairings consequently
commute with transport, including the free integral lattices.

Here is the integral cycle calculation.  Suppose $\dim X=m$ and
$\Gamma=\sum_jn_j[Z_j]$ is a codimension-$r$ integral cycle on
$X\times_kY$.  Each $Z_j$ has a smooth projective resolution
$\pi_j:\widetilde Z_j\to Z_j$, obtained by embedded resolution
inside the smooth projective product; the blowups and the strict
transform are projective.  The resolution is proper birational
and is an isomorphism over the smooth dense locus.  Thus its
pushforward sends the integral fundamental cycle to $[Z_j]$ with
coefficient one.  This coefficient is its degree one on that dense
locus; any exceptional part maps to smaller dimension.
Let $i_j:Z_j\hookrightarrow X\times_kY$ be the inclusion and put
\[
 \begin{aligned}
 r_j&=i_j\pi_j:\widetilde Z_j\longrightarrow X\times_kY,\\
 a_j&=p_Xr_j:\widetilde Z_j\longrightarrow X,\\
 b_j&=p_Yr_j:\widetilde Z_j\longrightarrow Y.
 \end{aligned}
\]
The complete integral correspondence map is
\[
 \begin{aligned}
 \Gamma_*&=(p_Y)_*\bigl([\Gamma]\smile p_X^*(-)\bigr)
       =\sum_j n_j(b_j)_*a_j^*,\\
 \Gamma_*&:H^i(X,\mathbb Z)\longrightarrow
 H^{i+2(r-m)}(Y,\mathbb Z).
 \end{aligned}
\]
The equality is proper pushforward of the degree-one fundamental
cycles followed by the projection formula.  Spread the finitely
many smooth projective $\widetilde Z_j$ and the maps $a_j,b_j$
over a smaller nonempty $F$-open.  The path still lies in this open.
Pullback is a morphism of integral cohomology local systems.
For each proper fibre map $b$, its cohomological pushforward is the
explicit composite
\[
 b_!=\operatorname{PD}_Y^{-1}\,b_*^{\rm hom}\,
       \operatorname{PD}_{\widetilde Z}.
\]
Continuous maps of the pulled-back families commute with homology
transport, and the two Poincar\'e maps commute with the oriented
transport just proved.  Hence $b_!$ commutes with transport.
Term by term the displayed cycle formula gives
\[
 T_Y\circ(\Gamma_v)_*=(\Gamma_w)_*\circ T_X.
\]
All assertions here are integral before quotienting torsion.  Negative
cycle coefficients and zero cycles are included by the displayed
finite sum.  Disconnected smooth projective objects are treated by
their finite component sums, with the same orientation construction.

\emph{Simultaneity, independence of spreading and scalar extensions.}
Two spreadings of the same labelled generic object, with their
chosen generic identifications, become isomorphic on a common
nonempty $F$-open.  Descend the generic isomorphism, its inverse,
and the two identity equalities using finite presentation.  The
path lies in that open, and the resulting maps of pulled-back
families commute with the endpoint inclusions.  Their transport
maps are therefore the same under the specified endpoint
identifications.  For any one correspondence and any finite list
of structural operations, the preceding construction can be done
on a common smaller open.  Its commutative diagrams are precisely
the compatibility diagrams for the already defined $T_X$.
Since the same fixed $\gamma$ works for every such finite list,
these objectwise maps form one comparison on the entire labelled
diagram.  This argument does not select an arbitrary inverse
system of unrelated finite comparisons.

Each $T_X$ extends by $T_X\otimes1$ to rational and real scalar
extensions.  The product identities give tensor compatibility;
the dual map is $(T_X^{-1})^*$, and the unit map is the identity.
If $p_v,p_w$ are the actions of a specified rational projector,
naturality gives $T_Xp_v=p_wT_X$, and restriction gives
\[
 T_X:\operatorname{im}p_v\xrightarrow{\sim}\operatorname{im}p_w,
 \qquad T_X^{-1}|_{\operatorname{im}p_w}
\]
as its inverse.  When a prescribed projector lattice is the
intersection of such an image with the free integral lattice,
the same equality and the integral inverse identify those
intersections.  Thus the indicated induced constructions and
real spans retain an actual comparison and inverse.

\emph{The original two quantifiers.}
For the original field $k$, its algebraic part $k_0$ is countable
because it embeds in the countable field $\overline{\mathbb Q}$.
It is relatively algebraically closed in $k$: an element of $k$
algebraic over $k_0$ is algebraic over $\mathbb Q$.  In
characteristic zero the finitely generated extension $k/k_0$ is
therefore regular.  The countable-base construction, with $F=k_0$,
proves the original simultaneous assertion.

For one finite diagram over an arbitrary $k$, take a subfield
$l\subset k$, finitely generated over $\mathbb Q$, containing all
coefficients of the finitely many defining equations, cycle
supports, arrows and specified structural data.  The diagram
and its endpoint realizations descend to $l$.  The algebraic
part $l_0$ lies in $k_0$, so $v|_l,w|_l$ agree on $l_0$.
The extension $l/l_0$ is finitely generated and regular; indeed
a finite set generating $l/\mathbb Q$ also generates it over
its subfield $l_0$.  The simultaneous result for $l/l_0$ restricts
to this finite diagram and gives all stated compatibilities.
For an affine coordinate algebra $B$ of a descended object, the
endpoint base-change identification through $l\subset k$ is the
actual algebra isomorphism
\[
 (B\otimes_l k)\otimes_{k,v}\mathbb C
      \longrightarrow B\otimes_{l,v|_l}\mathbb C,\qquad
 (b\otimes a)\otimes z\longmapsto b\otimes v(a)z,
\]
with inverse $b\otimes z\mapsto(b\otimes1)\otimes z$; use $w$
for the other endpoint.  The relations in both tensor products
show that these maps are well defined and inverse, and their
localizations glue.  Thus they identify the original labelled
complex fibres and their correspondence maps.

There is also a direct finite-diagram route in the separate
reconstruction.  For the same finite coefficient set, let
$K=k_0l\subset k$.  It is finitely generated over $k_0$, and
$k_0$ is relatively algebraically closed in $K$, so $K/k_0$ is
regular.  Spread just that finite list of objects, resolved cycle
supports and maps on one nonempty open $U$ of a smooth
geometrically integral model over $k_0$.  The endpoints lie in
$U(\mathbb C)$, whose analytic connectedness provides a path.
The endpoint-inclusion and cycle calculations above give the
finite comparison along this path.  The same tensor-product
maps, first through $l\subset K$ and then $K\subset k$, identify
its endpoints with the preceding construction's labelled fibres.
The finite comparison is an existence assertion, so these two
choices of path need not give the same comparison.  Each route
supplies its own explicit inverse and all required naturality.
This completes every original and additional countable-base clause.
\end{proof}

\subsection{The submersion hypothesis and the flow parameter}

\label{corr:arapura-proper-submersion}
The displayed statement of \citet[Theorem~12.1.1, p.~97]{C7BettiArapura2003}
uses a proper smooth map of connected differentiable manifolds; its proof
also uses the submersion condition defined just before that statement.
The latter condition is necessary for the literal differentiable wording.
For $f:\mathbb R\to\mathbb R$, $f(x)=x^2$, inverse images of compact sets
are closed and bounded, so $f$ is proper.  Its fibres at $0$ and $1$ are
$\{0\}$ and $\{-1,1\}$: their cardinalities preclude a bijection and
therefore a diffeomorphism.  Moreover $df_0=0$.
The proper-submersion assertion applies to every smooth projective family
used above, and the proof supplies its local products with explicit
inverse flows.

\par\medskip\noindent\emph{The time-one calculation.}
\label{corr:arapura-unit-speed-flow}
In the same proof sketch the unscaled gradient flow is used to reach a
prescribed next level.  Its actual base derivative is
$df(\nabla f)=\|\nabla f\|^2$.  For the proper submersion $f(x)=2x$
with the Euclidean metric, $\nabla f=2\partial_x$; its time-one flow
from $0$ reaches $x=2$, where $f=4$, whereas level $1$ is at $x=1/2$.
The field $V=\nabla f/\|\nabla f\|^2$ satisfies $df(V)=1$.
On each bounded closed level interval, properness gives a compact
inverse image and hence continuation for the required finite time.
The inverse follows the same flow backwards.  The lift
$D^*(DD^*)^{-1}a$ in the proof is the corresponding formula for a
coordinate direction in a higher-dimensional base.

\subsection{Uncountable integral comparison classes}
\label{sec:uncountable-comparisons}

Let $\mathfrak c=|\mathbb C|$ and let $F\subset\mathbb C$ be countable.
For $\sigma\in\operatorname{Aut}(\mathbb C/F)$ put
$X^\sigma=X\times_{\mathbb C,\sigma}\mathbb C$ and
\[
 B_\sigma^i(X)=H^i(X^\sigma(\mathbb C),\mathbb Z)/\operatorname{tors}.
\]
The objects retain their original labels $X/\mathbb C$, and every integral
algebraic correspondence retains its original label and is base changed
by the same $\sigma$. Include cup products, all integral exterior/K\"unneth
maps, trace and Poincar\'e duality. A comparison is a family of integral
isomorphisms commuting with this entire diagram. Identity, inverse and
composition of its components show that existence of a comparison is an
equivalence relation, denoted $\sim$.

\begin{proposition}[Uncountable integral comparison classes]
\label{prop:uncountable-comparisons}
On $\operatorname{Aut}(\mathbb C/F)$ the relation $\sim$ has exactly
$2^{\mathfrak c}$ classes, each containing exactly $2^{\mathfrak c}$
elements. The witnesses for both counts can be chosen to represent
distinct complex places, where a complex place is an embedding modulo
postcomposition with ordinary complex conjugation.

There are $2^{\mathfrak c}$ pairwise comparable witnesses fixing both
$F$ and $\overline{\mathbb Q}$. Let $k$ be the algebraic closure of
$F\overline{\mathbb Q}$ inside $\mathbb C$. For every transcendence
basis $T$ of $\mathbb C/k$ there are $2^{\mathfrak c}$ pairwise
incomparable witnesses fixing the same field $k(T)$ pointwise.
In particular, distinct complex places of $\mathbb C$ can induce
isomorphic entire integral Betti correspondence diagrams. There also
exist two complex places of $\mathbb C$, agreeing on
$\overline{\mathbb Q}$, for which no such comparison exists.
\end{proposition}
\sourcecredit{The local integral Legendre monodromy is the displayed $H_1$ calculation in the lecture of \citet[Example~5.2, pp.~16--17, notes by Min Shi]{PeriodZhangShi2024}. The complex torus and lattice maps use \citet[Propositions~3.12--3.13, p.~47]{FreshPeriodMilneMF}; finite multiplication and torsion use \citet[Tags~0BFG and 03RP]{Stacks}. The proper-submersion and integral resolved-cycle transport is proved in Proposition~\ref{prop:finite-generated-comparison}, with its stated inputs and explicit endpoint maps.}

\begin{proof}\label{proof:uncountable-comparisons}
\emph{The cardinal bounds and constant fields.}
The algebraic closure inside $\mathbb C$ of a countable subfield is
countable: there are countably many polynomials, each with finitely many
roots. It is algebraically closed, since a root of a polynomial over it
is algebraic over the original field. Thus the specified $k$ is
countable and algebraically closed. If $T$ is a transcendence basis,
then $\mathbb C$ is algebraic over $k(T)$, so
$|\mathbb C|=\max(\aleph_0,|T|)$ and $|T|=\mathfrak c$.
The same cardinal argument gives $|B|=\mathfrak c$ for every
transcendence basis $B$ of $\mathbb R/\mathbb Q$.
Finally
\[
 |\operatorname{Aut}(\mathbb C/F)|
 \le |\mathbb C^{\mathbb C}|
 =\mathfrak c^{\mathfrak c}
 =(2^{\aleph_0})^{\mathfrak c}=2^{\mathfrak c}.
\]
It remains to construct the two lower bounds with the stated maps.

\emph{Shears fixing every prescribed constant in $F$.}
Let $R_F\subset\mathbb R$ be the field generated by the real and
imaginary parts of the elements of $F$. It is countable. Choose a
transcendence basis $B_0$ of $R_F/\mathbb Q$, extend it to a
transcendence basis $B$ of $\mathbb R/\mathbb Q$, and choose
$b\in B\setminus B_0$. For each function
\[
 \epsilon:B\longrightarrow\{0,1\},\qquad
 \epsilon|_{B_0}=0,\quad\epsilon(b)=1,
\]
put $v_u=u-\epsilon(u)b$ for $u\ne b$. The substitution
$u\mapsto v_u$ with $b$ retained has inverse
$v_u\mapsto u=v_u+\epsilon(u)b$.
Every polynomial or rational relation involves finitely many symbols,
on which these substitutions are inverse automorphisms of a polynomial
or rational-function algebra. Therefore
$\{b\}\cup\{v_u:u\ne b\}$ is an algebraically independent basis and
\[
 \mathbb Q(B)=\mathbb Q\bigl(b,(v_u)_{u\ne b}\bigr).
\]
Let $L_\epsilon$ be the real closure inside $\mathbb R$ of
$\mathbb Q((v_u)_{u\ne b})$, and put $K_\epsilon=L_\epsilon(i)$.
The field $L_\epsilon$ is real closed: its positive elements have
square roots in $\mathbb R$ algebraic over it, and every odd polynomial
has a real root algebraic over it; those roots lie in the relative
algebraic closure. Hence $K_\epsilon$ is algebraically closed.
Algebraic independence makes $b$ transcendental over $L_\epsilon$.
Since $B_0\subset L_\epsilon$ and $R_F/\mathbb Q(B_0)$ is algebraic,
every element of $R_F$ lies in $L_\epsilon$. Thus
\[
 F,\overline{\mathbb Q}\subset K_\epsilon,\qquad
 \mathbb C/K_\epsilon(b)\ \text{is algebraic}.
\]
The inclusion of $\overline{\mathbb Q}$ follows also from algebraic
closedness of $K_\epsilon$ and its containing $\mathbb Q$.

\emph{One polygon and an automorphism of the whole field.}
Fix $\epsilon$ and abbreviate $L=L_\epsilon$, $K=K_\epsilon$.
Give $K(z)$ its embedding in $\mathbb C$ by $z\mapsto b$.
Because $b$ is transcendental over $K$, this is a field embedding,
and $\mathbb C$ is an algebraic closure of its image. Use the polygon
\[
 \gamma:\quad b\longrightarrow b+ib
       \longrightarrow b+1+ib\longrightarrow b+1.
\]
Every point on a vertical segment has real part $b$ or $b+1$, both
outside $L$; every point on the horizontal segment has imaginary
part $b\notin L$. Thus $\gamma$ is disjoint from $K=L+iL$.
This holds whether $b$ is positive or negative.

For any finite extension $M/K(z)$ contained in this algebraic closure,
normalize $\mathbb P^1_K$ in $M$. Its finite branch locus is contained
in $\mathbb P^1(K)$; after removing those values it is a finite
\'etale cover. Analytification is a covering map: \'etaleness gives
local complex inverse maps and finiteness is properness with finite
fibres. The inclusion $M\subset\mathbb C$ specifies the initial
sheet over $b$. Lift $\gamma$ from that sheet.
The zeros and poles of any nonzero $a\in M$ have finite image
in $\mathbb P^1(K)$, so neither the lifted path nor its endpoint
meets one. Its endpoint value is therefore finite and nonzero.
Define $\sigma_\epsilon(a)$ to be that endpoint value.

If $M\subset M'$, the map of normalizations maps the initial point
to the initial point and maps the lifted path to the unique lift
in the smaller cover. Thus endpoint evaluation is compatible
with extension of $M$. A common finite compositum for $a,a'$,
$a+a'$ and $aa'$ shows
\[
 \sigma_\epsilon(a+a')=\sigma_\epsilon(a)+\sigma_\epsilon(a'),
 \qquad
 \sigma_\epsilon(aa')=\sigma_\epsilon(a)\sigma_\epsilon(a').
\]
Nonzero elements remain nonzero, and constants in $K$ remain fixed.
This defines a field embedding $\sigma_\epsilon:\mathbb C\to\mathbb C$.
Its image is algebraically closed and contains $K(b+1)=K(b)$.
Every element of $\mathbb C$ is algebraic over $K(b)$, and its
minimal polynomial splits in that image; its roots in $\mathbb C$
are exactly those roots. Hence the image is all of $\mathbb C$.
The reverse polygon with the transported initial sheets gives the
inverse field map. We have
\[
 \sigma_\epsilon(b)=b+1,\qquad
 \sigma_\epsilon(u)
 =\sigma_\epsilon(v_u+\epsilon(u)b)
 =u+\epsilon(u)\quad(u\ne b).
\]
There are $2^{\mathfrak c}$ choices of $\epsilon$: deleting
the countable $B_0$ and the one element $b$ leaves cardinal
$\mathfrak c$. These formulas distinguish all resulting
automorphisms. They fix $F$, $\overline{\mathbb Q}$ and $i$.

\emph{A second family, by simultaneous imaginary translation.}
Let $r\subset\mathbb R$ be the real closure inside $\mathbb R$ of
the field generated by the real and imaginary parts of $F$ and by
the real algebraic numbers.  This is a countable real-closed field.
Indeed its initial generating set is countable, and its algebraic
closure inside $\mathbb R$ is countable; the induced ordering makes
that closure real closed.  Put $K=r(i)$.  It is algebraically closed,
countable, and contains both $F$ and $\overline{\mathbb Q}$.
Choose a transcendence basis $S\subset\mathbb R$ of $\mathbb R/r$.
Then $\mathbb C$ is an algebraic closure of $K(S)$.
The cardinality of $S$ is $\mathfrak c$: a field generated by an
infinite set $S$ over a countable field, and every algebraic extension
of it, has cardinality $\max(\aleph_0,|S|)$, whereas $\mathbb R$
has uncountable cardinality $\mathfrak c$.

For every function $\epsilon:S\to\{0,1\}$ prescribe, for real
$0\le u\le1$,
\[
                  t\longmapsto t+i u\epsilon(t),\qquad t\in S.
\]
Here is the algebraic-independence verification at every $u$.
Take a finite tuple $t_1,\ldots,t_m$ of distinct elements of $S$.
When all its $\epsilon$ values vanish nothing changes.  Otherwise
reorder it so $\epsilon(t_m)=1$, and put
\[
 v_j=t_j-\epsilon(t_j)t_m\quad(1\le j<m),\qquad z=t_m.
\]
This invertible rational linear change, with inverse
$t_j=v_j+\epsilon(t_j)z$, keeps $v_1,\ldots,v_{m-1},z$
algebraically independent over $K$.  Under the proposed path,
each $v_j$ stays fixed and $z$ becomes $z+iu$.
Let $r_v$ be the real algebraic closure of $r(v_1,\ldots,v_{m-1})$
inside $\mathbb R$.  The field $r_v(i)$ is algebraically closed.
The real number $z$ is transcendental over $r_v$.
Every root of a nonzero polynomial in one variable with coefficients
in $K(v_1,\ldots,v_{m-1})$ lies in $r_v(i)$, and therefore has
real part in $r_v$.  The real part of $z+iu$ is $z\notin r_v$.
Consequently $z+iu$ is not such a root.  A nonzero polynomial
in the original $m$ variables, after the displayed invertible
change, is a nonzero polynomial in $z$ with coefficients in
$K(v_1,\ldots,v_{m-1})$; algebraic independence of the $v_j$
ensures that it has not become the zero polynomial.  It cannot
vanish on the proposed tuple.

Thus all the finite tuples remain algebraically independent,
and the formulas give field embeddings
\[
                  j_u:K(S)\hookrightarrow\mathbb C.
\]
Every element of $K(S)$ has a real-analytic image as a function
of $u$, since its expression uses finitely many coordinates and
its nonzero denominator never vanishes.

These maps have a simultaneous lift
$\sigma_u:\mathbb C\hookrightarrow\mathbb C$ with $\sigma_0$ the
identity.  To construct it, take an element algebraic over a finite
$K(S_0)$ and its separable monic minimal polynomial.  The coefficient
functions are analytic along the path and its discriminant is a
nonzero element of $K(S_0)$, so it remains nonzero.  The simple roots
have unique analytic continuation along the compact interval from
each specified initial root.  The local continuations glue by
uniqueness.  Coefficient poles and discriminant zeros are absent;
on each compact subinterval the roots stay bounded by the usual
monic-polynomial root bound, so continuation reaches both ends.

Compatibility with all field operations is best seen on one common
finite extension.  For any finite list of algebraic elements choose
a common finite separable extension of some $K(S_0)$ and a primitive
element.  After inverting the finitely many denominators and a
discriminant, its normalization is finite etale over a nonempty
open of affine $S_0$-space.  The tuple path lies in that open.
The unique lift starting at the specified joint complex point
commutes with every morphism of these finite covers.  Its coordinate
values are the root continuations above.  Addition, multiplication,
and inverse identities therefore hold on the same lifted path.
Common finite extensions give agreement for overlapping choices.
Taking their union defines the asserted field embedding for every
$u$; in particular a nonzero element times its continued inverse
is always one.  Each individual coefficient is real analytic along
the interval.  No surjectivity of the intermediate embeddings is
needed or asserted.

At $u=1$ the base map is the automorphism of $K(S)$ with inverse
$t\mapsto t-i\epsilon(t)$.  The image $\sigma_1(\mathbb C)$ is
algebraically closed and contains $K(S)$.  Every element of
$\mathbb C$ is algebraic over $K(S)$, so all roots of its polynomial
already lie in that image.  It follows that $\sigma_1$ is onto.
Write $h_\epsilon=\sigma_1\in\operatorname{Aut}(\mathbb C/K)$.
Its inverse on algebraic elements is obtained by reversing each
of the same lifted root paths, starting from the endpoint value;
on $K(S)$ it is the displayed inverse translation.

The two families are defined by their respective lifted paths.
Each construction has supplied its own field maps and inverse;
no identification of the algebraic-closure lifts is required.

\emph{One simultaneous integral comparison for either family.}
For the real-shear construction, every finite collection of smooth
projective varieties over $\mathbb C$, cycles and labelled maps
has a model over some
finite extension $M/K(z)$: all its finitely many coefficients
are algebraic over $K(b)$. On a nonempty open of the normalized
curve, its varieties spread to smooth projective families.
Any discarded closed points, and their images on the parameter
line, are $K$-rational. Consequently the lifted polygon lies
in every open needed for this particular finite collection.
At its endpoints the labelled fibres are the original object
$X$ and exactly $X^{\sigma_\epsilon}$.

For the imaginary-translation construction, choose a finite
extension $M/K(S_0)$ containing the finitely many coefficients.
Spread the objects, maps and resolved cycle supports on a nonempty
open of a finite-type model of $M/K$. The embeddings
$\sigma_u|_M$ give one smooth coefficient path in that model.
It lies in every nonempty open needed: each nonzero function
is a nonzero element of $M$, whose image under a field embedding
cannot vanish. Thus this path also joins the specified labelled
fibres and stays in every good locus required for a finite collection.
The families are proper submersions after pullback to the interval.

Work with either family at a time, denoting its endpoint
by $s_\epsilon$ and its model path by $\gamma$.
For a family $\mathcal X$ pull it back along that path
to $\mathcal X_\gamma$. The endpoint inclusions
$i_0:X\to\mathcal X_\gamma$ and
$i_1:X^{s_\epsilon}\to\mathcal X_\gamma$
are homotopy equivalences. The proper-submersion proof and the
unit-speed horizontal lifts in
Proposition~\ref{prop:finite-generated-comparison} apply to
each of these complex families. Define
\[
 T_{\epsilon,X}^j=i_1^*(i_0^*)^{-1},\qquad
 (T_{\epsilon,X}^j)^{-1}=i_0^*(i_1^*)^{-1}
\]
on integral cohomology and then on its torsion-free quotient.
These formulas require no countability of $K$.
The oriented vertical tangent bundle transports fundamental
classes, so they preserve trace and Poincar\'e duality.
Pullback preserves cup products and the exterior product
commutes with the endpoint maps, giving the integral
K\"unneth compatibility.

For completeness, a cycle
$\Gamma=\sum n_j[Z_j]$ on $X\times Y$ has degree-one
smooth projective resolutions
$r_j:\widetilde Z_j\to Z_j\hookrightarrow X\times Y$.
Put $a_j=p_Xr_j$, $b_j=p_Yr_j$. The integral cycle action is
\[
 \Gamma_*=\sum_j n_j(b_j)_!a_j^*,\qquad
 (b_j)_!=\operatorname{PD}_Y^{-1}
             (b_j)_*^{\mathrm{hom}}\operatorname{PD}_{\widetilde Z_j}.
\]
All these varieties and maps descend to a common finite
extension of the relevant finite-coordinate function field
and spread on a smaller open of its finite-type model.
For the real-shear construction the lifted polygon avoids
all discarded points. For the imaginary construction the
coefficient embeddings keep every required nonzero function nonzero.
Naturality of pullback and homology pushforward, together
with transported orientations, gives
$T_{\epsilon,Y}(\Gamma)_*
 =(\Gamma^{s_\epsilon})_*T_{\epsilon,X}$.
The coefficient one in $r_{j*}[\widetilde Z_j]=[Z_j]$
retains integral coefficients; no rational division occurs.
Disconnected objects are handled componentwise.

Two models of a labelled object become isomorphic, with
their generic identification, after a common finite extension
and restriction to a common nonempty open. Descend the isomorphism,
its inverse and their identity compositions. The path in
that larger cover projects to both earlier paths by unique
path lifting. The maps of pulled-back families commute with
the endpoint inclusions, so the resulting $T_{\epsilon,X}$
are identical under the endpoint identifications.
For every arrow or structural operation a common finite
enlargement gives its compatibility for those already
defined objectwise maps. Thus the fixed path in either
construction supplies a comparison on the entire uncountable
labelled diagram.
Its componentwise inverse is the reverse-path comparison.
The maps for different $\epsilon$ in either family give pairwise
comparisons $T_{\epsilon',X}T_{\epsilon,X}^{-1}$. In particular,
the imaginary family also has $2^{\mathfrak c}$ distinct members:
its values $h_\epsilon(t)=t+i\epsilon(t)$ recover every $\epsilon(t)$.
All its members fix $i$, and therefore represent distinct complex places.

\emph{Every class, with the exact coefficient relabelling.}
Let $\tau\in\operatorname{Aut}(\mathbb C/F)$.
Use the real-shear family for notation; the same maps work for
the imaginary family with $h_\epsilon$ in place of $\sigma_\epsilon$.
Apply $T_{\epsilon,-}$ to the object $X^\tau$ and to all
the correspondences with their coefficients transformed by $\tau$.
The actual identification of the iterated base change is given,
for an affine coordinate algebra $A$, by
\[
 \begin{aligned}
 (A\otimes_{\mathbb C,\tau}\mathbb C)
       \otimes_{\mathbb C,\sigma_\epsilon}\mathbb C
   &\longrightarrow A\otimes_{\mathbb C,\sigma_\epsilon\tau}\mathbb C,\\
 (a\otimes z)\otimes w&\longmapsto
          a\otimes\sigma_\epsilon(z)w,\\
 a\otimes w&\longmapsto(a\otimes1)\otimes w
       \quad\text{for the inverse.}
 \end{aligned}
\]
The balancing relations prove well-definedness in both directions;
these mutually inverse maps commute with localization and glue.
Write
$\alpha:(X^\tau)^{\sigma_\epsilon}
\xrightarrow{\sim}X^{\sigma_\epsilon\tau}$
for the scheme isomorphism whose coordinate map is the inverse
of the first displayed algebra map. Then
\[
 (\alpha^{-1})^*T_{\epsilon,X^\tau}:
 B_\tau(X)\xrightarrow{\sim}B_{\sigma_\epsilon\tau}(X)
\]
is the required comparison, with inverse
$T_{\epsilon,X^\tau}^{-1}\alpha^*$.
The same coefficient maps commute with products, cycles and
their resolutions, so every structural compatibility is retained.
Right composition by $\tau$ is a bijection on automorphisms.
Thus each class has at least $2^{\mathfrak c}$ elements, and
the upper bound already proved makes this equality.
Moreover every $\sigma_\epsilon\tau$ sends $i$ to the same
element $\tau(i)\in\{i,-i\}$. Postconjugation sends that
element to its negative. These distinct representatives
are therefore distinct complex places.

The relabelling also gives the exact description of every class.
Let $G=\operatorname{Aut}(\mathbb C/F)$ and let $H$ be the
identity class. Relabel a comparison by $\tau^{-1}$ using the
displayed inverse tensor maps; relabelling back by $\tau$ gives
\[
 \sigma\sim\tau\quad\Longleftrightarrow\quad
                  \sigma\tau^{-1}\in H.
\]
To check the subgroup assertion, relabel $h_1\sim1$ by $h_2$
and compose with $h_2\sim1$ to get $h_1h_2\sim1$.
Relabel $h\sim1$ by $h^{-1}$ and invert the comparison to get
$h^{-1}\sim1$. Thus $H$ is a subgroup and the class of $\tau$
is exactly $H\tau$. Multiplication by $\tau$ and by $\tau^{-1}$
are inverse bijections between $H$ and this class. These formulas
prove the class-size assertion without a normality assumption.
For the imaginary family, one can also distinguish the places in
$H\tau$ by evaluation at $\tau^{-1}(i)$: every $h_\epsilon\tau$
sends it to $i$, whereas its postconjugate sends it to $-i$.

\emph{The profinite torsion action for one parameter.}
Fix any $t\in T$ and let $D_t$ be the algebraic closure of
$\overline{\mathbb Q}(t)$ inside $\mathbb C$.
For
\[
 E_t:\ y^2=x(x-1)(x-t)
\]
choose the integral homology basis in which local monodromy
around zero is
$U(2)=\left(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\right)$.
This is the literal $H_1$ convention of
\citet[Example~5.2, pp.~16--17]{PeriodZhangShi2024}.
For an arbitrary actual complex value $t$, transport that basis
along a path in $\mathbb C\setminus\{0,1\}$ from a standard
basepoint to $t$ and conjugate the local meridian by that path.
It has the displayed matrix in the transported integral basis.
Set $U(s)=\left(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\right)$.
The same basis identifies every torsion group with
$n^{-1}\Lambda/\Lambda\cong(\mathbb Z/n)^2$.
Monodromy on torsion is the reduction of this matrix.

Here is the algebraic action used in this application.
On the smooth Legendre family above
$\mathbb P^1-\{0,1,\infty\}$, multiplication by $n$
is proper with finite fibres, and is finite.
Its derivative on the vertical tangent is multiplication
by $n$, hence invertible; on the base it is the identity.
It is therefore \'etale. Its kernel is a finite \'etale
cover, and its analytic local inverse maps give unique
path lifting. Continue the coordinates of all torsion
points along the same local loop. Every algebraic relation
among finitely many such coordinates continues as an
identity, and the endpoint parameter and constants are
unchanged. This defines an automorphism of the full
division field over $\overline{\mathbb Q}(t)$.
Its action is $U(2)$ on all finite torsion levels.
The finite-cover continuation just described proves the required
algebraic action directly. The equivalent characteristic-zero
fundamental-group base-change interpretation is
\citet[Theorem~1.1, p.~2]{PeriodLandesman2024}; its input concerns
connected normal separated schemes of finite type over an
algebraically closed field and the stated normal compactification.
No stronger base-change assertion is required here.

The Galois group of the full division field is profinite
and its action on $\widehat{\mathbb Z}^{\,2}$ is continuous.
Its image is compact and thus closed in
$\operatorname{GL}_2(\widehat{\mathbb Z})$.
It contains all powers $U(2m)$, $m\in\mathbb Z$.
The Chinese remainder theorem makes $\mathbb Z$ dense
in $\widehat{\mathbb Z}$, so it contains every $U(2a)$.
Choose specifically
\[
 a=(a_\ell)_\ell,\qquad
 a_2=0,\quad a_\ell=1\quad(\ell\ \text{odd}).
\]
Then $2a\notin\mathbb Z$: an integer with zero $2$-adic
component is zero, whose $3$-adic component cannot be two.

A second explicit choice, used in the separate construction, is
\[
 a'_2=0,\qquad a'_3=1,\qquad a'_\ell=0\quad(\ell\ne2,3).
\]
Its double is nonintegral by the same two-component argument.
These are separately specified profinite elements and each
supplies the obstruction below; their other components need not agree.

The original one-parameter source uses a third explicit element,
with residues
\[
 a''\bmod n!=s_n=\sum_{m=1}^{n-1}m!\pmod{n!}.
\]
They are compatible because $s_{n+1}-s_n=n!$.
For $n\ge4$, $0<s_n<n!/2$ and $s_n\to\infty$.
Indeed $s_4=9<12$, and
$s_{n+1}<3n!/2\le(n+1)!/2$ proves the induction.
A fixed nonnegative integer has eventually constant residues;
a fixed negative integer has residues eventually larger than $n!/2$.
Thus $a''$ is not integral. If $2a''=m\in\mathbb Z$, its
$2$-adic component makes $m$ even, say $m=2r$; multiplication
by two is injective on every $\mathbb Z_\ell$, so $a''=r$,
a contradiction. Hence this exact earlier source witness also
has the required nonintegral double.

Choose a Galois automorphism giving $U(2a)$ and extend
it through the algebraic closure to
$\delta_t\in\operatorname{Aut}(D_t/\overline{\mathbb Q}(t))$.
Such an extension is onto, since its image is algebraically
closed and $D_t$ is algebraic over the fixed base.

\emph{Compatibility of the independent parameters.}
We prove the required field compatibility, including the
given arbitrary $k$; it is not inferred just from the
separate one-variable constructions. Take distinct
$t_1,\ldots,t_m\in T$ and finite Galois extensions
$M_j/\overline{\mathbb Q}(t_j)$ inside $D_{t_j}$.
Any finite set of elements and their images is contained
in such extensions. Every $\delta_{t_j}$ preserves $M_j$.
Choose smooth affine curves with coordinate rings $A_j$,
fraction fields $M_j$, and finite dominant maps to
$\operatorname{Spec}\overline{\mathbb Q}
[z_j,1/d_j(z_j)]$, where $z_j$ represents $t_j$.
These curves are geometrically integral: the ground
field $\overline{\mathbb Q}$ is algebraically closed.
After extension to $k$, their product remains integral.
Its coordinate ring
\[
 D=k\otimes_{\overline{\mathbb Q}}A_1
       \otimes_{\overline{\mathbb Q}}\cdots
       \otimes_{\overline{\mathbb Q}}A_m
\]
is a domain finite over
$R=k[z_1,\ldots,z_m,1/\prod_jd_j(z_j)]$.
Evaluation through the chosen subfields of $\mathbb C$
maps $z_j$ to $t_j$. Algebraic independence of $T$ over
$k$ makes $R\to\mathbb C$ injective.

Localize $D$ at $R\setminus\{0\}$. It is a nonzero
finite-dimensional domain over $\operatorname{Frac}R$,
and therefore a field. Evaluation extends to this field,
because it does not kill a nonzero element of $R$.
A unital map from a field is injective. Since the domain
$D$ injects into that localization, its evaluation in
$\mathbb C$ is injective. Localizing further in all the
nonzero elements of the $A_j$ gives the injection
\[
 k\otimes_{\overline{\mathbb Q}}M_1
       \otimes_{\overline{\mathbb Q}}\cdots
       \otimes_{\overline{\mathbb Q}}M_m
       \longrightarrow\mathbb C,\qquad
 c\otimes x_1\otimes\cdots\otimes x_m\longmapsto
                  cx_1\cdots x_m.
\]
Thus the indicated independent actions on the $M_j$,
and the identity on $k$, act on the embedded tensor
ring and extend to its fraction field, their compositum.
The inverse is the tensor product of the inverse actions.
This construction is compatible on every enlargement
of the fields and every addition of parameters.

For a subset $I\subset T$, use $\delta_t$ for $t\in I$
and the identity on $D_t$ for $t\notin I$. The preceding
finite comparison of relations defines an automorphism
of $k(\bigcup_{t\in T}D_t)$, fixing $k(T)$ pointwise.
This compositum contains $k(T)$ and lies in $\mathbb C$;
$\mathbb C$ is algebraic over it. Extension through
the algebraic closure gives an automorphism
$\tau_I\in\operatorname{Aut}(\mathbb C/k(T))$.
Surjectivity follows by the same algebraically closed
image argument. Every $\tau_I$ fixes $i$.

\emph{A direct division-field construction over the prescribed $k$.}
Put $K_T=k(T)$. For each $t\in T$ use the Legendre curve
\[
                     E_t:y^2=x(x-1)(x-t)
\]
over $k(t)$.  It is smooth since $t\ne0,1$.  Let $L_t$ be its
full division field inside $\mathbb C$, the union of the finite
Galois fields $L_{t,n}=k(t)(E_t[n])$.  Compatible torsion bases
come from an integral homology basis at the actual complex point
$t$.  Choose a path in $\mathbb C\setminus\{0,1\}$ from a standard
basepoint to $t$, and transport the primary monodromy basis along
that path.  A conjugated local meridian around zero then acts by
$U(2)$ on this actual lattice and by its reductions on torsion.

This analytic monodromy belongs to the algebraic Galois image.
For each $n$, the $n$-division field is the function field of a
connected finite cover of the parameter line minus its branch
points.  Since $k$ is algebraically closed and has characteristic
zero, this finite-type curve is geometrically integral: its
constant field is $k$, and separability gives geometric reducedness.
Its scalar extension to $\mathbb C$ is therefore connected and
has the same degree.  Analytic continuation of its algebraic
functions along a meridian gives an automorphism of the finite
Galois extension.  The maps for divisibility of $n$ agree by
unique path lifting.  This identifies the actual reductions of
$U(2)$ with a compatible element of $\operatorname{Gal}(L_t/k(t))$.
The closure of its integer powers consequently supplies, for
each $a\in\widehat{\mathbb Z}$, an element acting on torsion by
\[
                          U(2a)=\begin{pmatrix}1&2a\\0&1\end{pmatrix}.
\]
One may construct it as the compatible powers in every finite
Galois quotient; those finite powers are continuous functions
of $a$.  The action is faithful on the division field by its
definition from all torsion coordinates.

The independent prescription for different $t$ needs its own
field argument.  Take finitely many distinct $t_1,\ldots,t_m$
and finite division extensions for them.  Choose affine smooth
connected cover models over nonempty opens of the separate
parameter lines.  Each is geometrically integral over $k$;
their product is integral.  After deleting the finitely many branch values, each cover is
finite \'etale of its field degree; the product map is finite
\'etale of the product degree over the product of those opens.
Localizing at the full
base function field $k(t_1,\ldots,t_m)$ gives a finite integral
domain, hence a field, whose degree is the product of the
individual degrees.  The actual embeddings into $\mathbb C$
give an embedding of this field: the base coordinates are
algebraically independent, so the base map is injective,
and the localized finite field has no nonzero proper kernel.
It is the actual compositum of these division fields.
The componentwise Galois automorphisms, with their componentwise
inverses, give the full product Galois group.  Thus the fields
are linearly disjoint over the independent rational variables.
The other elements of $T$ remain algebraically independent over
this finite compositum. A hypothetical polynomial relation uses
finitely many algebraic coefficients; multiplying its conjugates
over a finite normal coefficient extension gives a nonzero
polynomial relation over $k(t_1,\ldots,t_m)$, contradicting
the algebraic independence of $T$ over $k$. Thus adjoining the
remaining parameters is purely transcendental and preserves these
degrees and componentwise automorphisms.

Every finite collection of the fields and of their torsion
levels has this property.  Their directed union therefore admits
every tuple of independently prescribed Galois actions, fixing
$K_T$.  The tuple acts on each finite compositum componentwise;
the common restrictions agree, so these maps and their inverses
define an automorphism of the entire compositum $L$.
It extends to an automorphism of the algebraic closure
$\mathbb C/K_T$ by the extension theorem for embeddings of
algebraic extensions.  Surjectivity follows because its image
is an algebraically closed algebraic extension containing
$K_T$, hence contains every root in the chosen algebraic closure.

This direct construction may prescribe $U(2a')$ on the division
field for parameters in $I$ and the identity on the others,
producing a second family $\tau_I^{\rm div}$ fixing $k(T)$.
The quotient-lattice argument below applies to it with $a'$
in place of $a$.

Here is the precise relation of the two field constructions on
the finite torsion fields. Put
$N_{t,n}=\overline{\mathbb Q}(t)(E_t[n])\subset D_t$.
Multiplication embeds the base-changed coordinate ring into
$\mathbb C$ by the same product-localization argument, and its
fraction field after localization over $k(t)$ is
\[
 kN_{t,n}=k(t)(E_t[n])=L_{t,n}.
\]
Geometric integrality preserves the finite degree. For each
$\gamma\in\operatorname{Gal}(N_{t,n}/\overline{\mathbb Q}(t))$,
\[
 c\otimes x\longmapsto c\otimes\gamma(x)
\]
induces an automorphism of $L_{t,n}/k(t)$ with inverse obtained
from $\gamma^{-1}$. Restriction to $N_{t,n}$ is its inverse
correspondence on automorphism groups: the base-changed extension
is finite Galois of the same degree, and both groups have that
order. The maps commute with the divisibility maps in $n$.
This relates the actual finite division fields and their torsion
actions. The subsequent extensions to the algebraic closure
are made separately by the field-embedding extension theorem.

\emph{The quotient-isogeny lattice obstruction.}
For $I\ne J$, choose $t$ in their symmetric difference
and order them so that the restrictions to $D_t$ act
as the identity and $\delta_t$. Since both fix
$\overline{\mathbb Q}(t)$, their labelled complex
Legendre curve is the same $E_t$. All the torsion
subgroups and quotient isogenies below are defined
over $D_t$, so their images are controlled by these
restrictions regardless of choices of extensions
to the rest of $\mathbb C$.

Uniformize $E_t(\mathbb C)$ as $V/\Lambda$,
$V=\mathbb C$, and let $p:V\to E_t(\mathbb C)$
be the quotient map. For a cyclic subgroup
$H\subset E_t[n]$, put $\Lambda_H=p^{-1}(H)$.
Then
\[
 \Lambda\subset\Lambda_H\subset n^{-1}\Lambda,\qquad
 \Lambda_H/\Lambda=H.
\]
The labelled quotient can be chosen over $D_t$ itself.
Translations by $H$ act freely on $E_t$, and the invariant
function field $D_t(E_t)^H$ defines its smooth projective
quotient curve. The inclusion of function fields gives the
finite quotient map. Its complex uniformization is the torus
quotient with lattice inclusion displayed below.
The image of the origin gives the identity, and addition
descends from $E_t$ because changing either summand by an
element of $H$ changes its sum by an element of $H$.
For an automorphism $\rho$ fixing $E_t$'s coefficients,
coefficient application gives the invariant-field isomorphism
\[
 (D_t(E_t)^H)^\rho\xrightarrow{\sim}D_t(E_t)^{\rho H},
\]
with inverse obtained from $\rho^{-1}$. On the quotient curves
it is the unique isomorphism making the quotient arrows
commute; composing the two maps gives the identity by their
surjective quotient arrows. This retains the labelled arrow
under the field action.

The actual quotient map is
$q_H:V/\Lambda\to V/\Lambda_H$,
$[z]_\Lambda\mapsto[z]_{\Lambda_H}$.
For the labelled algebraic quotient
$f_H:E_t\to E_t/H$, its analytic target identification is
\[
 \phi_H:V/\Lambda_H\longrightarrow(E_t/H)(\mathbb C),
 \qquad [z]\longmapsto f_H(p(z)).
\]
Its inverse sends $Q$ to the class of any lift $z$ of
any $P$ with $f_H(P)=Q$. Two such choices differ by
$\Lambda_H$. Local inverse maps prove holomorphicity,
and the displayed maps are inverse group maps.
On $H_1$, $q_H$ is the inclusion
$\Lambda\hookrightarrow\Lambda_H$.
For the other embedding the subgroup is $U(2a)H$,
and the same construction identifies its target
with $V/\Lambda_{U(2a)H}$.

A comparison on the stated cohomological diagram gives
a covariant homology comparison as follows. If
$C_X:H^1(X^v,\mathbb Z)\to H^1(X^w,\mathbb Z)$
is its degree-one component, the perfect integral
evaluation pairings define
\[
 A_X=(C_X^{-1})^\vee:
 H_1(X^v,\mathbb Z)\longrightarrow H_1(X^w,\mathbb Z),
 \qquad
 \langle\eta,A_X\gamma\rangle
       =\langle C_X^{-1}\eta,\gamma\rangle.
\]
The inverse is $C_X^\vee$. The transpose-graph
correspondence supplies every $f^*$ in the diagram.
Dualizing $C_Xf_v^*=f_w^*C_Y$ gives
$A_Yf_{v*}=f_{w*}A_X$.
Thus on the common Legendre lattice there is a single
$A\in\operatorname{GL}_2(\mathbb Z)$.

Naturality for $f_H$ supplies an isomorphism
$B_H:\Lambda_H\to\Lambda_{U(2a)H}$ whose restriction
to $\Lambda$ is $A$. For $x\in\Lambda_H$,
$nx\in\Lambda$, whence
$nB_H(x)=A(nx)$. Therefore $B_H=A_{\mathbb Q}$
on $\Lambda_H$, where $A_{\mathbb Q}$ is the
unique rational extension of $A$; surjectivity gives
\[
 A_{\mathbb Q}\Lambda_H=\Lambda_{U(2a)H}.
\]
The isomorphism
$n^{-1}\Lambda/\Lambda\to\Lambda/n\Lambda$ is
$[x]\mapsto[nx]$ with inverse
$[\lambda]\mapsto[\lambda/n]$.
It turns the displayed equality into
$A(H)=U(2a)H$ modulo every $n$.
Consequently $U(2a)^{-1}A$ stabilizes every cyclic
subgroup of $(\mathbb Z/n)^2$.

For any commutative residue ring $\mathbb Z/n$,
stabilizing the full-order cyclic groups generated
by $e_1$ and $e_2$ makes this invertible matrix
diagonal with unit entries. Stabilizing the group
generated by $e_1+e_2$ makes the two entries equal.
Thus it is a scalar unit $\lambda_n I$.
These scalars are compatible under every divisibility
map, because the matrices are reductions of one
profinite matrix. Hence
\[
 A=U(2a)\lambda I,\qquad
 \lambda\in\widehat{\mathbb Z}^{\,\times}.
\]
The two diagonal entries of the integral matrix
$A$ identify $\lambda$ with the same integer $m$.
Its determinant is $m^2=\pm1$, so $m=1$ or $m=-1$.
Its upper right entry would then make $2a$ an
integer, contradicting its explicitly chosen
$2$-adic and $3$-adic components.
No comparison exists for $\tau_I,\tau_J$.

The same calculation gives the general projective torsion formula
used by the direct construction. If two embeddings fixing the
coefficients of $E_t$ act on torsion by $P,Q$, a homology
comparison $M\in\operatorname{GL}_2(\mathbb Z)$ carries
$\Lambda_{PH}$ onto $\Lambda_{QH}$ for every cyclic $H$.
Thus $Q^{-1}MP$ fixes every cyclic subgroup modulo every $n$,
and the scalar calculation just proved gives
\[
 M=\lambda QP^{-1},\qquad
 \lambda\in\widehat{\mathbb Z}^{\,\times}.
\]
For $\tau_I^{\rm div},\tau_J^{\rm div}$ this is
$M=\lambda U(\pm2a')$. Its diagonal and determinant again
force $\lambda=\pm1$, while its upper-right entry has
$2$-adic component zero and nonzero $3$-adic component.
This is the same explicit contradiction for that separately
constructed family.

\emph{The exact counts and the original two examples.}
There are $2^{|T|}=2^{\mathfrak c}$ subsets $I$,
so the $\tau_I$ give that many distinct classes.
They fix $i$ and cannot be postconjugate to one
another, so the same witnesses represent distinct
complex places. They all fix the specified common
$k(T)$, for the arbitrary $T$ with which the
construction began. The upper bound on the number
of all automorphisms supplies equality.
The earlier shears supply the whole size of every
class and the positive family fixing $F$ and
$\overline{\mathbb Q}$.

The original existential positive argument is the
one-coordinate instance: take any real basis $B$,
remove $b$, put $L$ equal to the real closure of
$\mathbb Q(B\setminus\{b\})$, and use the same
polygon. Here $|L|=\mathfrak c$, so it also
exhibits the original uncountable constant field.
The algebraic closure of $L(z)$ identified by
$z\mapsto b$ is $\mathbb C$, and the endpoint
map is the automorphism just constructed.
The identity and that automorphism are distinct
and nonconjugate, and have the whole comparison.
For the negative original argument, one selected
$D_t$ and its $\delta_t$ already give the lattice
obstruction. Extend $\delta_t$ to $\mathbb C$
by first fixing a transcendence basis of
$\mathbb C/D_t$, then extending through the
remaining algebraic closure. A comparison of the
whole diagram would restrict to the displayed
forbidden quotient-isogeny diagram.
Both embeddings fix $\overline{\mathbb Q}$.
This proves all the stated cardinalities and both existential consequences.
\end{proof}

\subsection{Finite labelled tests of complex places}
\label{sec:finite-place-tests}

For a subfield $k\subset\mathbb C$, a complex place is an embedding
$k\hookrightarrow\mathbb C$ modulo postcomposition with complex
conjugation. Objects in the integral Betti diagram are labelled
smooth projective schemes over the stated field; geometrically
disconnected schemes are allowed. The coefficient group is integral
cohomology modulo torsion, and the covariant first-homology
restriction on abelian varieties is available through integral duality.
Arrows are the labelled algebraic correspondences and specified
cup, tensor, unit and duality operations. A real-coefficient diagram
is obtained by tensoring these free groups and maps with $\mathbb R$.
Separation means that a comparison forces the embeddings to be equal
or complex conjugate; it does not prescribe a Hodge filtration.

\begin{proposition}[A single labelled endomorphism over a ring class field]
\label{prop:ring-class-test}
Let $\mathcal O$ be an order in an imaginary quadratic field $K$,
let $j$ be the invariant of a complex elliptic curve with endomorphism
order $\mathcal O$, and put $H=K(j)$. Choose any elliptic curve $E/H$
with this invariant. Every geometric endomorphism is defined over $H$.
The integral first-homology diagram of $E$ and one specified
$a\in\mathcal O\setminus\mathbb Q$ distinguishes the complex places
of $H$. This is a finite integral Betti test of smooth projective
objects and algebraic correspondences.
\end{proposition}
\sourcecredit{The complex elliptic uniformization and lattice morphisms are \citet[Propositions~3.12--3.13, p.~47]{FreshPeriodMilneMF}; the order-ideal form of the ring class field is \citet[Theorem~11.1, p.~220]{PeriodCox1989}. The proposition is also in \cite[Proposition~5.7]{IntegralMotivesPlacesV22026}.}

\begin{proof}\label{proof:ring-class-test}
The differential at the origin identifies the complex endomorphisms
with their scalar actions on the one-dimensional complex Lie space.
Indeed, after uniformizing as $V/\Lambda$, an endomorphism is induced
by a complex-linear map on $V$ preserving $\Lambda$; the differential
is that map. Two endomorphisms with the same differential are therefore
equal. The scalar image of the geometric endomorphism ring is the
specified order in the given imaginary quadratic field $K$.
Choosing either complex embedding of $K$ preserves that subfield
and that order as sets.

The CM lattice can also be viewed directly as a proper fractional
$\mathcal O$-ideal: choose a nonzero vector in its rational span,
identify that rank-one $K$-space with $K$, and rescale the lattice
accordingly. Its multiplier order is precisely $\mathcal O$.
Cox's Theorem~11.1 identifies $K(j)$ as the corresponding ring
class field; in particular $j$ is algebraic and $H$ is a number field.
For the separation argument below, only the displayed equality
$H=K(j)$ and the scalar endomorphism action are required.

Let $\omega$ be a nonzero invariant differential of $E$ over $H$.
For a geometric endomorphism $\alpha$ write
$\alpha^*\omega=a_\alpha\omega$. The scalar $a_\alpha$ belongs
to $K\subset H$ and is independent of rescaling $\omega$.
For $g\in\operatorname{Gal}(\overline{\mathbb Q}/H)$,
\[
 ({}^g\alpha)^*\omega=g(a_\alpha)\omega=a_\alpha\omega.
\]
Injectivity of the differential gives $\,{}^g\alpha=\alpha$.
Each endomorphism and its graph are defined over a finite extension;
Galois invariance of that graph descends it to $H$. For example,
on affine charts the graph's ideal, generated by finitely many
polynomials, descends under finite Galois descent for vector
subspaces of the coordinate ring; the descended projections and
the inverse of its first projection identify the descended morphism.
Thus the specified nonrational endomorphism is an actual label over $H$.

For an embedding $v:H\hookrightarrow\mathbb C$, write
$\Lambda_v=H_1(E_v(\mathbb C),\mathbb Z)$ and
$V_v=\operatorname{Lie}(E_v)(\mathbb C)$.
The universal-cover exponential gives
$E_v(\mathbb C)=V_v/\Lambda_v$.
Let
$\iota_v:\Lambda_v\otimes_{\mathbb Z}\mathbb R\to V_v$
be the real-linear extension of the period-lattice inclusion.
It is an isomorphism of two-dimensional real vector spaces.
Transport multiplication by $i$ to a complex structure
$J_v=\iota_v^{-1}i\iota_v$ on real homology.
The labelled endomorphism acts there by
\[
 A_v=\operatorname{Re}(v(a))I+\operatorname{Im}(v(a))J_v,
 \qquad
 J_v=\frac{A_v-\operatorname{Re}(v(a))I}
                {\operatorname{Im}(v(a))}.
\]
The denominator is nonzero: a nonrational element of an imaginary
quadratic field is nonreal in either complex embedding.

Suppose a comparison gives an integral lattice isomorphism
$F:\Lambda_v\to\Lambda_w$ with $FA_v=A_wF$.
If $v|_K=w|_K$, their two scalars are the same. Hence the real
extension satisfies $F_{\mathbb R}J_v=J_wF_{\mathbb R}$.
The actual complex-linear map
\[
 \ell=\iota_wF_{\mathbb R}\iota_v^{-1}:V_v\longrightarrow V_w
\]
sends $\Lambda_v$ onto $\Lambda_w$.
It induces the elliptic-torus isomorphism
\[
 V_v/\Lambda_v\longrightarrow V_w/\Lambda_w,\quad
 [z]\longmapsto[\ell(z)],
 \qquad [z']\longmapsto[\ell^{-1}(z')]
\]
as its inverse. Complex elliptic uniformization makes this an
algebraic elliptic isomorphism, so $v(j)=w(j)$.
Equality on $K$ and $j$ now gives equality on $H=K(j)$.

For the other possible restrictions to $K$, let
$c_w:E_w(\mathbb C)\to E_{\bar w}(\mathbb C)$ be coordinate
conjugation in a Weierstrass equation and its projective point.
It is an antiholomorphic group isomorphism, its inverse is the
same conjugation, and coefficient conjugation gives the exact
commutative square
\[
 c_w\alpha_w=\alpha_{\bar w}c_w.
\]
Its integral homology map therefore intertwines the labelled
endomorphisms. Apply the preceding argument to
$(c_w)_*F:\Lambda_v\to\Lambda_{\bar w}$, whose restrictions
to $K$ now agree. It gives $v=\bar w$, or $w=\bar v$.
The direct anti-linear route gives all maps without first changing
the target embedding. Choose complex coordinates on $V_v,V_w$ and
write $v(a)=x+iy$, $y\ne0$. In the conjugate case the intertwining
identity gives $F_{\mathbb R}(iz)=-iF_{\mathbb R}(z)$, so
$F_{\mathbb R}(z)=u\overline z$ for some $u\in\mathbb C^\times$.
The induced map and inverse are
\[
 [z]_{\Lambda_v}\longmapsto[u\overline z]_{\Lambda_w},
 \qquad
 [z']_{\Lambda_w}\longmapsto[\overline{u^{-1}z'}]_{\Lambda_v}.
\]
Coordinate conjugation of the source identifies it with the torus
of lattice $\overline{\Lambda_v}$. The resulting complex-linear
map to the target is multiplication by $u$, and its inverse is
multiplication by $u^{-1}$. Thus $w(j)=\overline{v(j)}$ and
$w|_K=\bar v|_K$, which again gives $w=\bar v$.
The preceding target-conjugation route instead uses
$c_w\circ F_{\mathbb R}(z)=\bar u z$. These are the specified
source and target conjugation maps, with their actual composition.
Conversely equal embeddings give the identity lattice comparison;
conjugate embeddings give coordinate conjugation, which commutes
with the labelled endomorphism as in the displayed square.
These conjugation conclusions concern the stated first-homology
diagram and the labelled homomorphism. The proof does not require
an unweighted formula for arbitrary degree-shifting correspondences.

The companion's rank-one description gives the same map explicitly.
After the restrictions to $K$ agree, the equality with the
nonrational operator makes $F_{\mathbb Q}$ linear over
$K=\mathbb Q(a)$. Choose rank-one $K$-coordinates and write
$\Lambda_v=\eta_v I_v$, $\Lambda_w=\eta_w I_w$ with
$I_v,I_w\subset K$ full fractional lattices.
There is a $\beta\in K^\times$ with
$F_{\mathbb Q}(x)=\beta x$ and $\beta I_v=I_w$.
The induced complex homothety is multiplication by
$\eta_w\beta/\eta_v$, with inverse
$\eta_v/(\eta_w\beta)$. It gives exactly the lattice-to-torus
comparison just used. This requires no enlargement of the chosen
endomorphism label to a basis of $\mathcal O$.

The endomorphism is an algebraic correspondence, and the first
cohomology component can be selected by the integral elliptic
projector
$\pi_1=[\Delta_E]-[\{0\}\times E]-[E\times\{0\}]$.
With the cohomological push-pull convention the two subtracted
cycles project onto $H^0$ and $H^2$, respectively; $\pi_1$
is the identity on $H^1$. The transposed graph of $\alpha$
acts by $\alpha^*$ there. The inverse of the integral dual
of a cohomology comparison is a covariant homology comparison:
\[
 A_X=(C_X^{-1})^\vee,\qquad
 \langle\eta,A_X\gamma\rangle
       =\langle C_X^{-1}\eta,\gamma\rangle.
\]
Dualizing pullback naturality gives the required homology
intertwining. Hence this finite labelled lattice test is included
in the stated geometric integral correspondence diagram.
Nonmaximal orders and $j=0,1728$ cause no exception: the only
scalar division above is by $\operatorname{Im}(v(a))\ne0$.
\end{proof}

\begin{remark}[An integral lattice control]
\label{rem:cm-lattice-control}
The role of the integral lattice can be checked with exact
endomorphism and isogeny maps. Put $s=\sqrt{-5}$ and
\[
 \Lambda_1=\mathbb Z+\mathbb Zs,\qquad
 \Lambda_2=2\mathbb Z+(1+s)\mathbb Z.
\]
Multiplication by $s$ has, in these ordered bases, the matrices
\[
 A_1=\begin{pmatrix}0&-5\\1&0\end{pmatrix},\qquad
 A_2=\begin{pmatrix}-1&-3\\2&1\end{pmatrix}.
\]
The identity of their common rational vector space $\mathbb Q(s)$
has coordinate matrix
\[
 F=\begin{pmatrix}1/2&-1/2\\0&1\end{pmatrix},
 \qquad FA_1=A_2F.
\]
Both multiplier orders are $\mathbb Z[s]$. For $\Lambda_1$ this
follows by applying a multiplier to $1$ and $s$.
For $\Lambda_2$, a multiplier $a+bs$ has $a,b\in\mathbb Q$;
membership of $2(a+bs)$ in $\Lambda_2$ gives $2b\in\mathbb Z$
and $a-b\in\mathbb Z$. Membership of
$(a+bs)(1+s)=(a-5b)+(a+b)s$ gives $3b\in\mathbb Z$.
Hence $b\in\mathbb Z$ and then $a\in\mathbb Z$.
The reverse inclusion follows from the displayed integral matrix.

Solving $XA_1=A_2X$ over integer matrices gives exactly
\[
 X=\begin{pmatrix}p&-p-3r\\r&2p+r\end{pmatrix},\qquad
 p,r\in\mathbb Z,
\]
as direct multiplication verifies in both directions. Its determinant is
\[
 \det X=2p^2+2pr+3r^2
       =\frac{(2p+r)^2+5r^2}{2}.
\]
It is positive for $(p,r)\ne(0,0)$. Determinant one would require
$(2p+r)^2\equiv2\pmod5$, which is impossible since the quadratic
residues modulo five are $0,1,4$. Thus no integral lattice
isomorphism intertwines the specified endomorphisms.

The rational intertwiner has genuine geometric maps attached to it:
\[
 \mathbb C/\Lambda_1\longrightarrow\mathbb C/\Lambda_2,
       \quad[z]\longmapsto[2z],\qquad
 \mathbb C/\Lambda_2\longrightarrow\mathbb C/\Lambda_1,
       \quad[z]\longmapsto[z].
\]
Their lattice matrices are respectively
$2F=\left(\begin{smallmatrix}1&-1\\0&2\end{smallmatrix}\right)$
and $F^{-1}=\left(\begin{smallmatrix}2&1\\0&1\end{smallmatrix}\right)$.
Both determinants are two, so each map is a degree-two isogeny;
both composites are multiplication by two. They are algebraic by
the same complex elliptic uniformization used in the proof.
This proves the exact relation between these rational and integral
comparisons without using numerical CM invariants.
\end{remark}

\begin{proposition}[Finite descent of place-separating diagrams]
\label{prop:finite-test-descent}
Let $L/k$ be any finite extension of subfields of $\mathbb C$.
A finite integral Betti diagram over $L$ separating its complex
places yields a finite such diagram over $k$ separating its
complex places. It is enough more generally that comparisons
of the input diagram at embeddings of $L$ force their
restrictions to $k$ to agree up to complex conjugation.
The same statements hold with real coefficients.
The resulting diagram is contained in the tensor constructions
of one finite labelled direct sum.
\end{proposition}
\sourcecredit{The finite-complex retractions used in the integral tensor calculation are \citet[Corollaries~A.8--A.9 and their proofs, p.~527]{HatcherAT}.}

\begin{proof}\label{proof:finite-test-descent}
\emph{The precise change of base field and its fibre maps.}
The extension is separable, since both fields have characteristic
zero. Put $S=\operatorname{Spec}L$, viewed as a finite \'etale
$k$-scheme. For $X/L$, use the composition
$X\to S\to\operatorname{Spec}k$ and denote this $k$-scheme
by $X_{[k]}$. It is smooth, by composition with an \'etale
map, and projective. For the latter assertion, choose a
primitive element of $L/k$: its monic minimal polynomial
embeds $S$ as a closed subscheme of $\mathbb P^1_k$
with no point at infinity. A projective embedding
$X\hookrightarrow\mathbb P^N_L$ then puts $X_{[k]}$
as a closed subscheme of
$\mathbb P^N_k\times\mathbb P^1_k$; the Segre embedding
makes the structural morphism projective.

For $v:k\hookrightarrow\mathbb C$, let
$U_v=\{u:L\hookrightarrow\mathbb C:u|_k=v\}$.
There are $d=[L:k]\ge1$ such extensions. The actual
finite-algebra isomorphism is
\[
 \Phi_v:L\otimes_{k,v}\mathbb C
       \xrightarrow{\sim}\prod_{u\in U_v}\mathbb C,
 \qquad a\otimes z\longmapsto(u(a)z)_{u\in U_v}.
\]
For a primitive element $\theta$, the inverse is
\[
 (z_u)_u\longmapsto\sum_u(1\otimes z_u)e_u,\qquad
 e_u=\prod_{\substack{u'\in U_v\\u'\ne u}}
 \frac{\theta\otimes1-1\otimes u'(\theta)}
      {u(\theta)-u'(\theta)}.
\]
The distinct conjugates make all denominators nonzero,
and evaluation gives $\Phi_v(e_u)_{u'}=\delta_{u,u'}$.
The empty product for $d=1$ is one.
For an affine $L$-algebra $B$, the intermediate isomorphism
\[
 B\otimes_L(L\otimes_{k,v}\mathbb C)
      \longrightarrow B\otimes_{k,v}\mathbb C,\qquad
 b\otimes(a\otimes z)\longmapsto ba\otimes z
\]
has inverse $b\otimes z\mapsto b\otimes(1\otimes z)$.
Combining it with $\Phi_v$ gives
$B\otimes_{k,v}\mathbb C\cong
\prod_{u\in U_v}(B\otimes_{L,u}\mathbb C)$,
with inverse given by the same central idempotents.
These algebra maps commute with localization and glue to
\[
 X_{[k],v}\cong\coprod_{u\in U_v}X_u.
\]
They retain the object label and commute with every
$L$-morphism and its induced correspondence.

\emph{The finite \'etale algebra and its modules.}
For $R=\mathbb Z$ or $\mathbb R$, let
$A_v=H^0(S_v,R)=\prod_{u\in U_v}R$.
Its primitive idempotent $e_u$ is the characteristic
function of the component indexed by $u$.
The scheme-algebra idempotents above evaluate to these
characteristic functions; the coefficient ring here
is the stated Betti ring $R$.
With torsion removed in the integral case,
\[
 V_{X,v}=H^*(X_{[k],v},R)/\operatorname{tors}
       =\bigoplus_{u\in U_v}V_{X,u}.
\]
For $R=\mathbb R$ the torsion quotient is unnecessary.
If $j_u:X_u\hookrightarrow X_{[k],v}$ is the open-and-closed
component immersion, the actual cohomology isomorphism and inverse are
\[
 \rho_v(\eta)=(j_u^*\eta)_u,\qquad
 \rho_v^{-1}((\eta_u)_u)=\sum_u\operatorname{ext}_u(\eta_u),
\]
where $\operatorname{ext}_u$ extends a cochain by zero on the other
components. Each singular simplex lies in one component, so these
maps commute with the coboundary and are inverse already on cochains.
They therefore induce inverse maps after passing to cohomology and
then to its free quotient.
The structure map and cup product give the algebraic
module operation
\[
 \mu_{X,v}:A_v\otimes_R V_{X,v}\longrightarrow V_{X,v},
 \qquad ((a_u)_u,(x_u)_u)\longmapsto(a_ux_u)_u.
\]
It is realized by the structure-map graph and the
diagonal of $X_{[k]}$.
The unit and multiplication of $A$ are also structural
maps of the zero-dimensional smooth projective scheme $S$.

Include $A$, its unit and multiplication, all the finitely
many $X_{[k]}$, and their module maps in the descended
labelled diagram. Include the input correspondences as follows.
The diagonal $S\to S\times_k S$ is open and closed, since
$S/k$ is finite \'etale. Its inverse image identifies
$X\times_LY$ with an open-and-closed subscheme of
$X_{[k]}\times_kY_{[k]}$.
Push a labelled cycle through that immersion. Its
codimension on the corresponding components is unchanged.
After applying $v$ it has the original cycle on
$X_u\times Y_u$ and zero on $X_u\times Y_{u'}$ for
$u\ne u'$. Thus its cohomological action is the direct
sum of the original actions with the exact component labels.

The relative diagonal class is the additional algebraic datum
\[
 \delta_v=\sum_{u\in U_v}e_u\otimes e_u\in A_v\otimes_R A_v.
\]
Its module action on $V_{X,v}\otimes_R V_{Y,v}$ is the
idempotent projecting onto
$\bigoplus_uV_{X,u}\otimes_R V_{Y,u}$.
The actual map sends $x_u\otimes y_{u'}$ to zero for
$u\ne u'$ and fixes it for $u=u'$.
Restriction of the exterior-product map then identifies
this image with the free cohomology of
$X\times_LY$ viewed over $k$.
For higher products, the product of the adjacent pair
projectors selects precisely equal indices in all slots.
This keeps every tensor operation of the input diagram
inside one common component.

The same construction descends unit and duality operations.
For example a relative evaluation or trace has values
in $A$ (with its indicated Tate degree): its value in
the $u$ coordinate is the input evaluation or trace on
the $u$ fibre. The relative diagonal and the structure
map supply its algebraic correspondence. Thus the
dualities required by the input are retained on each
component, with their actual orientation and grading.

\emph{An integral tensor calculation.}
The free integral exterior-product map used above is
an isomorphism. Its passage to the torsion quotient is well defined:
if one factor is killed by a nonzero integer, its exterior product
with any integral class is killed by the same integer. Here is a
direct proof that also records why no finite index is lost.
First take finite CW complexes $K,L$. Their cellular cochain complexes
are bounded complexes of finitely generated free abelian groups.
A product CW structure has cellular boundary
$\partial(e^p\times f^q)=\partial e^p\times f^q+
(-1)^p e^p\times\partial f^q$, giving the tensor
complex with its usual signs.

Any such free complex decomposes, after integral changes
of bases, into one-term free complexes and two-term
complexes $\mathbb Z\xrightarrow{m}\mathbb Z$ with
$m\ne0$. To see this, put a nonzero differential in
Smith normal form. Its nonzero diagonal entry splits
off a two-term block: the adjacent differential into
its source coordinate is zero by $d^2=0$, since
multiplication by $m$ in a free group is injective;
the adjacent differential out of its target coordinate
is zero for the same reason. Remove these blocks and
induct on the total rank. What remains with zero
differential is the sum of one-term complexes.

A two-term block becomes contractible over $\mathbb Q$.
Its tensor product with any bounded free complex
therefore has rationally zero cohomology, and its
finitely generated integral cohomology is torsion.
Only tensor products of the one-term blocks contribute
to the free quotient. On those blocks the natural
exterior-product cohomology map is the identity on
the corresponding tensor of free groups.
Consequently the canonical map
\[
 \bigoplus_{p+q=n}
 (H^p(K,\mathbb Z)/\operatorname{tors})\otimes
 (H^q(L,\mathbb Z)/\operatorname{tors})
 \xrightarrow[\kappa_{KL}]{\sim}
 H^n(K\times L,\mathbb Z)/\operatorname{tors}
\]
is an integral isomorphism. The decompositions prove
that this canonical map is an isomorphism; the map
itself does not depend on them. In Smith coordinates its inverse
projects to the tensor products of the one-term summands and uses
the identity there; conjugating by the integral changes of basis
gives the inverse in the original coordinates.

For the compact smooth manifolds $X,Y$ arising from smooth
projective complex varieties, Hatcher's Corollaries~A.8--A.9 give
finite simplicial complexes and retractions
\[
 \begin{aligned}
 i_X:X\longrightarrow K,&\quad r_X:K\longrightarrow X,
       &&r_Xi_X=1_X,\\
 i_Y:Y\longrightarrow L,&\quad r_Y:L\longrightarrow Y,
       &&r_Yi_Y=1_Y.
 \end{aligned}
\]
The exterior product $\kappa_{XY}$ on free cohomology has the
explicit inverse
\[
 (i_X^*\otimes i_Y^*)\,
       \kappa_{KL}^{-1}\,(r_X\times r_Y)^*.
\]
Indeed naturality of exterior product gives for one composite
$(i_X^*r_X^*)\otimes(i_Y^*r_Y^*)=1$, and for the other
$(i_X\times i_Y)^*(r_X\times r_Y)^*=1$.
This also proves finite generation and the exact integral tensor
identification used for every relative component above.
All degree signs are retained. The real assertion follows by
tensoring this isomorphism and its inverse with $\mathbb R$.

\emph{Recovering an input comparison from the descended one.}
A comparison at embeddings $v,w:k\hookrightarrow\mathbb C$
is a unital $R$-algebra isomorphism $T_A:A_v\to A_w$.
In $R=\mathbb Z$ and in $R=\mathbb R$, the only
idempotents of the coefficient ring are zero and one.
The primitive idempotents of a finite product are
therefore precisely the singleton characteristic
functions. There is a bijection
$\pi:U_v\xrightarrow{\sim}U_w$ with
$T_A(e_u)=e_{\pi(u)}$; the inverse comparison gives
$\pi^{-1}$.
Naturality for $\mu_X$ gives
\[
 T_X(e_u x)=e_{\pi(u)}T_X(x).
\]
Thus $T_X$ restricts to an isomorphism
$T_{X,u}:V_{X,u}\to V_{X,\pi(u)}$.
Its inverse is the corresponding restriction of
$T_X^{-1}$. The direct-sum action of every descended
cycle proves naturality for each original labelled
arrow on these blocks. The equality
$(T_A\otimes T_A)\delta_v=\delta_w$ and its higher
products prove tensor compatibility on the same
blocks; the component trace and evaluation maps
give the required duality compatibility.
For any $u\in U_v$ this is one comparison of the
entire input finite diagram at $u$ and $\pi(u)$.
Their restrictions are $v$ and $w$. The stated
weak hypothesis therefore gives $w=v$ or $w=\bar v$.
The stronger hypothesis of separating all places
of $L$ implies the weak one by restriction.
This proof used only finiteness and separability,
and hence covers every finite extension of
subfields of $\mathbb C$ and both coefficient rings.

\emph{One finite labelled direct sum.}
Only finitely many objects, cycles, multiplication,
module, relative-diagonal and structural maps have
been introduced. Form their finite graded direct
sum $M$, including $A$ and the finitely many Tate
lines required by the displayed arrows.
For each summand $V_i$ include
$\iota_i:V_i\to M$, $p_i:M\to V_i$ with
$p_i\iota_j=\delta_{ij}$ and $\sum_i\iota_ip_i=1$.
Every specified arrow
$f:\bigotimes_{\nu=1}^r V_{i_\nu}
\to\bigotimes_{\mu=1}^s V_{j_\mu}$
is encoded by
\[
 \widetilde f=
   \Bigl(\bigotimes_\mu\iota_{j_\mu}\Bigr)
       f\Bigl(\bigotimes_\nu p_{i_\nu}\Bigr)
       :M^{\otimes r}\to M^{\otimes s}.
\]
Conversely its recovery is
$f=(\bigotimes_\mu p_{j_\mu})\widetilde f
(\bigotimes_\nu\iota_{i_\nu})$.
For dual summands use $p_i^\vee:V_i^\vee\to M^\vee$
and $\iota_i^\vee:M^\vee\to V_i^\vee$, which satisfy
the same inverse identities in the reversed order.
The zero tensor power is the labelled unit.
The Koszul sign on a swap of degrees $p,q$ is
$(-1)^{pq}$, preserved by all degree-preserving maps.
These actual maps place the whole finite diagram
inside the tensor constructions of the single
labelled direct sum. For $L=k$ all the fibre maps
above have one component and give the same conclusion.
An empty original list still leaves the finite
algebra $A$, and the weak separating hypothesis
is used in exactly the same way.
\end{proof}

\begin{proposition}[Finite tests for generalized dihedral fields]
\label{prop:dihedral-test}
Let $L/\mathbb Q$ be a finite Galois extension in $\mathbb C$
containing an imaginary quadratic field $K$.
Suppose $B=\operatorname{Gal}(L/K)$ is abelian and actual
complex conjugation satisfies $cbc^{-1}=b^{-1}$ for every
$b\in B$. Every subfield of $L$ has a finite labelled
integral Betti diagram of smooth projective varieties
and algebraic correspondences separating its complex places.
This includes every cubic field of negative discriminant.
A totally real Galois subfield of an elliptic ring class
field has elementary abelian $2$-group as its Galois group
over $\mathbb Q$, including the trivial group.
\end{proposition}
\sourcecredit{The exact order class group and generalized-dihedral ring-class statements are \citet[Proposition~7.22, Lemma~9.3, Theorems~9.18 and 11.1, pp.~145--146, 180--181, 191--192, 220]{PeriodCox1989}. Ideal extension corresponds to transfer in \citet[Chapter~V, Proposition~3.18 and the displayed Artin diagram, p.~162]{PeriodMilneCFT2020}.}

\begin{proof}\label{proof:dihedral-test}
\emph{Transfer, with its precise ideal maps.}
Let $G=\operatorname{Gal}(L/\mathbb Q)$.
Restriction to $K$ has kernel $B$ and quotient of order two.
Actual conjugation has order two and is not in $B$,
since $K$ is imaginary quadratic. Thus every element
has a unique form $b$ or $bc$ and
$G=B\rtimes\langle c\rangle$.
Explicitly its multiplication is
\[
 (b,c^\epsilon)(d,c^\eta)
       =(bd^{(-1)^\epsilon},c^{\epsilon+\eta}).
\]
The isomorphism sends $(b,c^\epsilon)$ to $bc^\epsilon$.
For its inverse, restriction of $g\in G$ to $K$ determines
$\epsilon\in\{0,1\}$, after which $b=gc^{-\epsilon}\in B$.
For the coset representatives $1,c$ the transfer
$V:G^{\mathrm{ab}}\to B$ is induced by
\[
 V(g)=\prod_{r\in\{1,c\}}rg\,\varphi(rg)^{-1},
\]
where $\varphi(x)$ is $1$ or $c$ according to the
coset $B\varphi(x)$ containing $x$.
The two products give
$V(b)=bcbc^{-1}=1$ and $V(c)=c^2=1$.
Equivalently for $g=bc$ the factors are $b,b^{-1}$.
Thus the transfer is trivial on all of $G$.

Choose a positive integer $f$ for which $f\mathcal O_K$
is a defining modulus of the abelian extension $L/K$.
Enlarge it to contain every rational prime ramified
in $L/\mathbb Q$ and the discriminant of $K$.
Such enlargement retains a defining modulus by
global Artin reciprocity. There are no real primes
of the imaginary quadratic base.
Let $I_{\mathbb Q}(f)$ and $I_K(f)$ denote the
fractional ideal groups prime to these moduli.
Extension of ideals is
\[
 j:I_{\mathbb Q}(f)\longrightarrow I_K(f),\qquad
 \mathfrak a\longmapsto\mathfrak a\mathcal O_K.
\]
Write $\operatorname{Art}_{\mathbb Q}$ for the
Artin map to
$\operatorname{Gal}(L^{[G,G]}/\mathbb Q)=G^{\rm ab}$
and $\operatorname{Art}_K$ for the Artin map
$I_K(f)\to B$. Milne's Chapter~V, Proposition~3.18
and the accompanying Artin diagram give
\[
 \operatorname{Art}_K\circ j
       =V\circ\operatorname{Art}_{\mathbb Q}.
\]
Both sides have the displayed domains and codomains;
the right side is trivial. Thus every extended
rational fractional ideal prime to $f$ is in
$\ker\operatorname{Art}_K$.

For this index-two case one may also verify that
compatibility prime by prime. If a rational prime
$q\nmid f$ splits as $\mathfrak p\bar{\mathfrak p}$,
the two Artin symbols are conjugate by $c$ and
are therefore inverse. If $q$ is inert, an
arithmetic Frobenius $g\in G$ lies outside $B$;
the relative Frobenius over $K$ is $g^2$, because
the residue degree is two. Every $g=bc$ outside
$B$ satisfies $g^2=1$. These cases prove
$\operatorname{Art}_K(q\mathcal O_K)=1$.
Multiplicativity and inverses give the same result
for every rational ideal in the displayed domain.

\emph{The exact order class group and field inclusion.}
Let $\mathcal O_f=\mathbb Z+f\mathcal O_K$.
The ray principal group
$P_{K,1}(f)$ consists of ideals generated by
$\beta\in K^\times$ locally congruent to one at
every prime dividing $f\mathcal O_K$.
It is contained in $\ker\operatorname{Art}_K$.
Let $P_{K,\mathbb Z}(f)$ be the subgroup generated
by $(\alpha)$ with $\alpha\in\mathcal O_K$ and
$\alpha\equiv a\bmod f\mathcal O_K$ for an
integer $a$ relatively prime to $f$.
For every such generator,
$\alpha/a\equiv1$ locally at the modulus and
\[
 (\alpha)=(\alpha/a)\,(a)\mathcal O_K.
\]
The first factor has trivial Artin image by the
ray relation, and the second by the preceding
transfer calculation. Hence
$P_{K,\mathbb Z}(f)\subset\ker\operatorname{Art}_K$.

Cox's Proposition~7.22 gives the natural
isomorphism
\[
 \operatorname{Cl}(\mathcal O_f)
       \cong I_K(f)/P_{K,\mathbb Z}(f).
\]
On integral ideals prime to $f$, the map from
$I_K(f)$ is contraction
$\mathfrak a\mapsto[\mathfrak a\cap\mathcal O_f]$;
its inverse is extension
$\mathfrak b\mapsto\mathfrak b\mathcal O_K$,
with the indicated principal subgroups quotiented.
These operations are inverse on prime-to-conductor
ideals and extend multiplicatively to fractional
ideals. The Artin map thus factors as the
surjection
\[
 \overline{\operatorname{Art}}:
 \operatorname{Cl}(\mathcal O_f)\longrightarrow B.
\]
The induced quotient map
$\operatorname{Cl}(\mathcal O_f)/\ker\overline{\operatorname{Art}}
\xrightarrow{\sim}B$ has the concrete inverse sending $b$ to
the class of any prime-to-$f$ ideal with Artin symbol $b$.
Surjectivity of the Artin map provides such an ideal; the difference
of two choices belongs to its kernel and gives the same quotient class.
Let $H_f$ be the ring class field of $\mathcal O_f$,
and let
$\alpha_f:\operatorname{Cl}(\mathcal O_f)
\xrightarrow{\sim}\operatorname{Gal}(H_f/K)$
be its Artin isomorphism. Set
$N=\alpha_f(\ker\overline{\operatorname{Art}})$.
The fixed field $H_f^N$ has precisely the same
Artin kernel as $L/K$. The class-field
correspondence, inside the fixed algebraic closure,
therefore gives $L=H_f^N\subset H_f$.
Restriction on Galois groups is exactly
$\overline{\operatorname{Art}}\alpha_f^{-1}$.
This proves the direction of Cox's
generalized-dihedral criterion used here, including
the actual field containment.

By Cox's Theorem~11.1, $H_f=K(j(\mathcal O_f))$.
An elliptic curve with that invariant has a model
over $H_f$. One can take, for $j\ne0,1728$,
\[
 b=\frac{j}{j-1728},\qquad
 E_j:\ y^2=x^3-3bx-2b.
\]
Its invariant is $1728b/(b-1)=j$ and its
discriminant is nonzero. For $j=0$ use
$y^2=x^3+1$; for $j=1728$ use $y^2=x^3-x$.
Its geometric endomorphism order is $\mathcal O_f$,
since complex elliptic curves with this invariant
are isomorphic to $\mathbb C/\mathcal O_f$.
Proposition~\ref{prop:ring-class-test} supplies its finite labelled
endomorphism test over $H_f$.
For any subfield $F\subset L$, the extension
$H_f/F$ is finite. Proposition~\ref{prop:finite-test-descent}
descends that exact diagram to a finite test
over $F$, with all labelled comparisons and
their tensor structure retained.

\emph{Negative-discriminant cubic fields.}
Let $F/\mathbb Q$ be cubic with negative field
discriminant. A primitive integral element has
irreducible cubic polynomial whose discriminant
differs from the field discriminant by a rational
integer square. Its sign is therefore negative
and it is not a rational square.
The Galois group of its splitting field is a
transitive subgroup of $S_3$; the alternating
product of root differences shows that it lies
in $A_3$ exactly when the discriminant is a
square. Hence it is $S_3$.
The field fixed by $A_3$ is
$K=\mathbb Q(\sqrt{\operatorname{disc}(F)})$,
an imaginary quadratic field.
The polynomial has one real root and a
nonreal conjugate pair, so actual conjugation
is a transposition. It conjugates a generator
of the cyclic subgroup $A_3$ to its inverse.
Thus the splitting field satisfies precisely
the proved hypotheses, and the test descends
to the original cubic subfield $F$.

\emph{The stated totally real Galois restriction.}
For any elliptic ring class field $H/K$,
Cox's Lemma~9.3 gives
$\operatorname{Gal}(H/\mathbb Q)
=B\rtimes\langle c\rangle$ with the same
inversion relation and actual conjugation $c$.
Let $M/\mathbb Q$ be a totally real Galois
subfield of $H$. Restriction is a surjection
onto $\operatorname{Gal}(M/\mathbb Q)$ and
sends $c$ to the identity.
Put $N=\operatorname{Gal}(H/M)$, which is normal, with $c\in N$.
The map $B\to G/N$, $b\mapsto bN$, is surjective, has kernel
$B\cap N$, and gives the isomorphism
\[
 B/(B\cap N)\xrightarrow{\sim}G/N
       =\operatorname{Gal}(M/\mathbb Q).
\]
Its inverse sends $bc^\epsilon N$ to $b(B\cap N)$.
It is well defined because $c\in N$, and the displayed maps are
inverse on representatives. In particular the quotient is abelian.
The inversion relation
gives $\bar b=\bar b^{-1}$ for every image
element. The quotient has exponent dividing two;
with its addition and scalar multiplication by
zero and one it is a finite vector space over
$\mathbb F_2$. Choosing a basis gives the
isomorphism $(\mathbb Z/2)^r$, including $r=0$.

The final observation in the original proof
also has its precise scope. If a totally real
subfield lies in a ring class field, all of its
$\mathbb Q$-conjugates lie in that same normal
ring class field and all are real. Their
compositum, its normal closure, is thus a
totally real Galois subfield. Applying the
proved quotient map to that closure gives the
same elementary-abelian restriction. In
particular a totally real field whose normal
closure has a nonabelian dihedral Galois group
cannot be a subfield of an elliptic ring class
field. This conclusion concerns this explicit
ring-class-field construction; no assertion
about all finite place tests for other real
fields is made here.
\end{proof}

\begin{remark}[Controls of the labelled algebra and transfer]
\label{rem:place-test-map-controls}
For the coefficient algebra $\mathbb Z^2$, the additive isomorphism
$T(x,y)=(x+y,y)$ has inverse $(x,y)\mapsto(x-y,y)$, but
$T(1,0)T(0,1)=(1,0)$ whereas $T((1,0)(0,1))=0$.
It therefore fails the multiplication compatibility required in
Proposition~\ref{prop:finite-test-descent}. The same calculation
holds over $\mathbb R$. The identity algebra map preserves both
primitive idempotents and restricts, through the displayed module
maps, to the identity on every original component.

For the indicated index-two subgroup $C_3$ of $C_3\times C_2$,
the same coset formula sends its generator $b$ to $b^2\ne1$.
For $S_3=C_3\rtimes C_2$ with the inversion action it sends $b$
and the involution $c$ to one. Thus the group relation in
Proposition~\ref{prop:dihedral-test} is used exactly at this map.
In the $S_3$ example a quotient killing $c$ also kills $b$, since
$b=b^{-1}$ and $b^3=1$ imply $b=1$. The resulting trivial quotient
is the rank-zero elementary abelian group allowed by the proposition.
\end{remark}

\subsection{Finite polarized CM tests of real and complex places}
\label{sec:real-field-cm-tests}

We use the labelled integral correspondence convention already fixed
for the finite-descent theorem. Integral Betti cohomology is divided
by torsion; real coefficients tensor it with $\mathbb R$.
First homology of an abelian variety is the integral dual of its
first cohomology. A polarization supplies a pairing with one Tate
target, and a comparison has one component on that target.
The Hodge filtration is not prescribed as another label.

\begin{theorem}[Finite polarized tests for totally real and CM fields]
\label{thm:real-field-CM-test}
Every totally real number field $F$ admits a finite labelled
algebraic correspondence diagram that separates its real embeddings,
even with real coefficients. Put $n=[F:\mathbb Q]$.
For $n\ge3$, the test before descent to $F$ uses one polarized
CM abelian variety of dimension $n$ and one labelled integral
endomorphism. For $n=2$, one polarized CM abelian threefold and
one labelled integral endomorphism suffice.
In both cases the polarization has one common Tate-valued pairing;
the variety and its markings are taken over a finite extension,
and the descended diagram includes that extension's finite
\'etale algebra.

For a CM field, the test for its maximal totally real subfield
separates its complex places, where conjugate embeddings are
identified. Every cubic number field has a finite integral
separating test. None of these comparisons takes the Hodge
filtration as an input.
\end{theorem}
\sourcecredit{The polarized CM torus and its trace-form convention are \citet[Examples~2.9 and 2.11, pp.~25--26; Proposition~3.17, p.~31]{PeriodMilneCM2020}; algebraic descent and full faithfulness are Proposition~7.9 and Corollary~7.10 of that source, pp.~54--55. The Poincar\'e bundle identity and its doubling calculation use \citet[\S\S9--10, pp.~15--17; Proposition~16.6 and Lemma~16.7, pp.~32--33]{PeriodMilneAV2022}. The exact real and complex homology spaces and the degree of the first Chern class are specified in the displayed maps below and in Sections~\ref{corr:cm-homology-complexification} and~\ref{corr:cm-first-chern-degree}.}

\begin{proof}\label{proof:real-field-CM-test}
\emph{The trace lattice and its polarization.}
First fix a totally real field $F\subset\mathbb R$ of degree
$n\ge2$ and the distinguished inclusion
$\tau_0:F\hookrightarrow\mathbb R$.
Choose an algebraic integer $\theta$ with $F=\mathbb Q(\theta)$.
The primitive element theorem supplies a generator; multiplication
by a positive integer clears the denominators of an integral
equation and retains the generated field. Its $n$ conjugates
$a_\tau=\tau(\theta)$ are distinct and real.
Put
\[
 E=F(i),\qquad R=\mathcal O_F[i],\qquad
 \Phi=\{\phi_{\tau_0,+}\}\cup
       \{\phi_{\tau,-}:\tau\ne\tau_0\},
\]
where $\phi_{\tau,\epsilon}|_F=\tau$ and
$\phi_{\tau,\epsilon}(i)=\epsilon i$.
Since a totally real field contains no square root of $-1$,
$[E:F]=2$. The field $E$ is a CM field and $\Phi$ selects
one of each conjugate pair of its embeddings.
The order $R$ is a full integral lattice of rank $2n$ in $E$.

Choose $b\in\mathcal O_F$ with
$\tau_0(b)>0$ and $\tau(b)<0$ for every $\tau\ne\tau_0$.
The weak-approximation step in the original has the following
elementary finite construction. Form the real polynomial of
degree less than $n$ interpolating the values $+1$ at $a_{\tau_0}$
and $-1$ at every other $a_\tau$. If its coefficients are $c_j$,
put
$B=\max_\tau\sum_{j=0}^{n-1}|a_\tau|^j$.
Choose rational $q_j$ with $|q_j-c_j|<1/(2B)$.
The polynomial $q(X)=\sum q_jX^j$ has the required signs at
all $a_\tau$, since the error there is less than $1/2$.
A positive common denominator $D$ gives
$b=Dq(\theta)\in\mathbb Z[\theta]\subset\mathcal O_F$,
with those same signs.

The map
\[
 \Phi_{\mathbb R}:E\otimes_{\mathbb Q}\mathbb R
          \longrightarrow\mathbb C^\Phi,\qquad
          x\otimes r\longmapsto(r\phi(x))_{\phi\in\Phi}
\]
is a real-linear algebra isomorphism: the full separable
embedding map of $E$ is a product of its conjugate complex pairs,
and selecting one member identifies each real factor with
$\mathbb C$. More explicitly, on
$E\otimes_{\mathbb Q}\mathbb C$ the inverse is the sum of
the evaluation coordinates times the Lagrange idempotents for
a primitive element of $E$; the tuple with conjugate entries
at conjugate embeddings is its real form. Thus $R$ maps to a
full lattice in $\mathbb C^\Phi$.

Define on $R$ the integral alternating form
\[
 Q(x,y)=\operatorname{Tr}_{E/\mathbb Q}(ibx\bar y).
\]
Integrality follows because the argument of the trace is an
algebraic integer. Conjugation of the trace and $\overline{ib}=-ib$
give $Q(y,x)=-Q(x,y)$. The trace pairing of the separable field
$E/\mathbb Q$ is nondegenerate; multiplication by $ib\ne0$
and conjugation are invertible, so $Q$ is nondegenerate.
For $\phi\in\Phi$ write $\phi(ib)=id_\phi$; the choice of
$b$ gives $d_\phi>0$. The real extension, in the displayed
complex coordinates, is
\[
 Q(z,w)=2\sum_{\phi\in\Phi}d_\phi
                    \operatorname{Im}(\bar z_\phi w_\phi).
\]
Indeed each conjugate pair contributes
$2\operatorname{Re}(id_\phi z_\phi\bar w_\phi)$,
which is the displayed summand. With $Jz=iz$ one has
\[
 Q(Jz,Jw)=Q(z,w),\qquad
 Q(z,Jz)=2\sum_\phi d_\phi|z_\phi|^2>0\quad(z\ne0).
\]
These are precisely the Riemann-form conditions with Milne's
printed sign convention. Thus
\[
 A_\Phi=\mathbb C^\Phi/\Phi(R)
\]
is a polarized abelian variety of dimension $n$.
This is the CM torus construction of Milne's
Example~2.11, with the type and trace form of Proposition~3.17.
Every $r\in R$ preserves the lattice by multiplication and
gives an integral endomorphism of $A_\Phi$.
The identity
\[
 Q(ax,y)=Q(x,\bar a\,y)\qquad(a\in E)
\]
is immediate from the trace formula. It gives the stated
CM conjugation as Rosati involution on this algebra.

\emph{One integral endomorphism and its exact rational inverse.}
Let $\alpha=\theta+i\in R$ and mark its multiplication map.
Its $2n$ conjugates
$a_\tau+\epsilon i$, $\epsilon\in\{1,-1\}$, are distinct:
their real and imaginary parts determine $\tau$ and $\epsilon$.
The orbit of $\alpha$ therefore has size $2n=[E:\mathbb Q]$,
so $\mathbb Q[\alpha]=E$. The minimal polynomial is
\[
 P(X)=\prod_\tau\big((X-a_\tau)^2+1\big)\in\mathbb Z[X].
\]
The algebra isomorphism
$\mathbb Q[X]/(P)\to E$ sends $X$ to $\alpha$.
For explicit inverse coordinates, for a root
$\lambda=a_\tau+\epsilon i$ put
\[
 L_\lambda(X)=
       \prod_{\lambda'\ne\lambda}
                    \frac{X-\lambda'}{\lambda-\lambda'}.
\]
Then
\[
 p_i(X)=\sum_{\tau,\epsilon}\epsilon i\,L_{a_\tau+\epsilon i}(X),
 \qquad
 p_\theta(X)=\sum_{\tau,\epsilon}a_\tau
                         L_{a_\tau+\epsilon i}(X)
\]
belong to $\mathbb Q[X]$ and satisfy
$p_i(\alpha)=i$, $p_\theta(\alpha)=\theta$.
Their coefficients are rational because every automorphism of
$\overline{\mathbb Q}/\mathbb Q$ permutes the interpolation
points and the corresponding values together; uniqueness of
interpolation fixes the resulting polynomials. Since $E$ is
generated by $i,\theta$, these formulas specify the inverse
on its generators. Denominators in these rational polynomials
do not assert $R=\mathbb Z[\alpha]$.

They also give the exact relation to the original finite
list of endomorphisms from a $\mathbb Z$-basis of $R$.
A real comparison commuting with $\alpha$ commutes with
every rational polynomial in it, hence with each basis
endomorphism. For an integral comparison, extend to rational
homology first; the resulting equality restricts back to the
free integral lattice because both original basis maps
preserve it. Conversely $\alpha$ is an integral linear
combination of a $\mathbb Z$-basis of $R$, so a comparison
commuting with that basis commutes with $\alpha$.
Thus, with the same polarization and structural labels,
the forgetful map between these comparison sets is the
identity on the underlying maps and has the displayed
rational-polynomial inverse. No extra endomorphism label
is needed by the sharper statement.

\emph{Algebraic models and the actual polarized marking.}
Milne's Proposition~7.9 and Corollary~7.10 give an abelian
variety $A_0/\overline{\mathbb Q}$ and a complex isomorphism
to $A_\Phi$. Full faithfulness transports $\alpha$ and the
polarization homomorphism
$\lambda_Q:A_\Phi\to A_\Phi^\vee$ to homomorphisms over
$\overline{\mathbb Q}$. Duality is compatible with scalar
extension. The labelled polarization can therefore be given
by $\lambda_Q$ together with the Poincar\'e pairing; it
retains the original integral alternating form $Q$.
Explicitly, in the dual-lattice convention of the Riemann
form, $\lambda_Q(x)$ is the integral functional
$y\mapsto Q(x,y)$, and evaluation gives
$Q(x,y)=\operatorname{ev}((\lambda_Q)_*x,y)$.
The evaluation tensor is the mixed first-cohomology
component of the Poincar\'e first Chern class, with the
dual factor and ordinary factor in this order.
Switching the factors switches the two degree-one
factors and introduces their usual minus sign; the
displayed order fixes the convention. The homomorphism
graph and that integral Chern class are the algebraic
labels realizing this pairing.

One can verify the polarized field-of-definition assertion
without descending a particular transcendental translate of a line bundle. Over $\overline{\mathbb Q}$ take
the normalized Poincar\'e bundle $\mathcal P$ and put
\[
 \mathcal L_2=(1,\lambda_Q)^*\mathcal P.
\]
Over $\mathbb C$, let $\mathcal L$ be an ample line bundle
with Riemann form $Q$. The universal property of $\mathcal P$
gives
\[
 (1\times\lambda_Q)^*\mathcal P
     \cong m^*\mathcal L\otimes p_1^*\mathcal L^{-1}
                       \otimes p_2^*\mathcal L^{-1}.
\]
Pullback by the diagonal gives
$\mathcal L_{2,\mathbb C}\cong
[2]^*\mathcal L\otimes\mathcal L^{-2}$.
On the N\'eron--Severi group $[2]^*$ multiplies by four,
so this line bundle has class $2[\mathcal L]$ and is ample.
Equivalently its Riemann form is $2Q$, as follows directly
by pulling the displayed bilinear expression back to
$(x,x),(y,y)$. The identity
$\lambda_{\mathcal L_2}=2\lambda_Q$ is the Poincar\'e
calculation also printed in Milne's proof of
Proposition~16.6 of \emph{Abelian Varieties}.
Ampleness descends and is preserved by field extension,
so every complex embedding of its field of definition
has the ample line bundle $\mathcal L_2$.
Consequently the integral pairing defined by
$\lambda_Q$ is positive with the required convention at
every embedding, since its double is the Riemann form
of $\mathcal L_2$ there. The actual labelled pairing
remains $Q$; no division-by-two isomorphism of integral
Tate lattices is asserted.

All these varieties, homomorphisms, bundles, and the finitely
many displayed identities have finitely many algebraic
coefficients. Choose a number field $M\subset\mathbb C$
containing those coefficients and the normal closure of
$E/\mathbb Q$. Enlarge it to contain $F$ with its chosen
inclusion. Finite presentation gives the same data over
$M$, with their complex scalar extensions and isomorphisms.
In particular there is one marked integral endomorphism
and one polarization over $M$.

\emph{What the common Tate-valued pairing forces.}
For an embedding $u:M\hookrightarrow\mathbb C$, write
\[
 V_u=H_1(A_u(\mathbb C),\mathbb R).
\]
The exponential uniformization identifies $V_u$ with the
underlying real tangent space: it extends the inclusion
of the period lattice to an isomorphism
$\iota_u:V_u\to\operatorname{Lie}(A_u)(\mathbb C)_{\mathbb R}$.
Its inverse is determined by that full lattice.
Transport the analytic complex structure through this map
and call it $J_u$.

The rational homology has rank one over the labelled field
$E$. Indeed its dimension over $\mathbb Q$ is $2n$ and
the action of $E$ is faithful. Faithfulness follows from
uniformization: an endomorphism killing the period lattice
has zero complex-linear lift and is zero. Since
$[E:\mathbb Q]=2n$, the asserted rank is one.
Consequently
\[
 E\otimes_{\mathbb Q}\mathbb R
       =\prod_{\tau:F\hookrightarrow\mathbb R}\mathbb C,
 \qquad
 V_u=\bigoplus_\tau V_{u,\tau}
\]
with each $V_{u,\tau}$ a real plane of rank one over its
complex factor. These are the labelled idempotent summands
of $F\otimes\mathbb R$.
The Rosati identity, which is an identity of the algebraic
polarization and endomorphisms, is preserved at every $u$.
Those idempotents are self-adjoint, so
$Q_u(V_{u,\tau},V_{u,\tau'})=0$ when $\tau\ne\tau'$.
Nondegeneracy of $Q_u$ then makes each plane restriction
nondegenerate.

Let $I_\tau$ be multiplication by the labelled $i$ on the
$\tau$ plane. The complex structure $J_u$ commutes with
the labelled $E$-action, since these are holomorphic
endomorphisms. The commutant on a rank-one complex plane
is precisely scalar multiplication by $\mathbb C$:
a real-linear map commuting with $I_\tau$ is determined
by its value on one complex basis vector and is
complex-linear. Squaring to $-1$ therefore gives
\[
 J_u|_{V_{u,\tau}}=s_{u,\tau}I_\tau,\qquad
                         s_{u,\tau}\in\{1,-1\}.
\]
The polarization condition gives, for any nonzero $x$ in
that plane,
\[
 0<Q_u(x,J_ux)=s_{u,\tau}Q_u(x,I_\tau x),
 \qquad
 s_{u,\tau}=\operatorname{sign}Q_u(x,I_\tau x).
\]

Now let $T:V_u\to V_{u'}$ be induced by a real comparison
of the labelled diagram. Commutation with the single
endomorphism implies commutation with the entire labelled
$E\otimes\mathbb R$, by the rational-polynomial identities
already proved. Thus $T$ preserves every idempotent plane
and commutes with $I_\tau$. The one Tate target of the
pairing gives one $\lambda\in\mathbb R^\times$ such that
\[
 Q_{u'}(Tx,Ty)=\lambda Q_u(x,y)
                       \qquad(x,y\in V_u).
\]
It is the same scalar on all planes. Hence
\[
 s_{u',\tau}=\operatorname{sign}(\lambda)s_{u,\tau}
                         \quad\hbox{for every }\tau,
 \qquad
 TJ_u=\operatorname{sign}(\lambda)J_{u'}T.
\]
Thus the actual real-linear map
$\ell=\iota_{u'}T\iota_u^{-1}$ on tangent spaces is
complex-linear if $\lambda>0$ and complex-antilinear if
$\lambda<0$. Its inverse is
$\iota_uT^{-1}\iota_{u'}^{-1}$ and has the same respective
linearity. It intertwines every labelled rational
endomorphism. In the complex-linear case their complex
matrices are conjugate by $\ell$ and have the same traces.
In the anti-linear case composition with coordinate
conjugation gives a complex-linear intertwiner to the
conjugate representation, so their traces are conjugate.
Equivalently the two labelled tangent CM types agree
or are conjugated in every factor simultaneously.
These conclusions are derived from the pairing and
endomorphism labels; they are not extra Hodge requirements.

For completeness the cohomology-to-homology scalar is
exactly the one just used. Let $B_u=H^1(A_u,\mathbb R)$,
$L_u=\mathbb R(-1)$, and
$\eta_u:L_u\to\bigwedge^2B_u$ be its alternating
polarization tensor.
It is the dual of the displayed integral pairing;
equivalently it is recovered from the mixed
Poincar\'e tensor and the polarization graph.
The alternating tensors on a free lattice are exactly
the integral span of $b_i\otimes b_j-b_j\otimes b_i$
for $i<j$, so this passage to the exterior square
has no division by two. Naturality of the geometric
labels therefore gives naturality of $\eta_u$ even
when no particular line bundle representing
$\lambda_Q$ was selected over $M$.
For a comparison $C:B_u\to B_{u'}$ and
$C_L:L_u\to L_{u'}$, naturality says
\[
 (\bigwedge^2C)\eta_u=\eta_{u'}C_L.
\]
Put $T=(C^{-1})^\vee$ and $Q_u=\eta_u^\vee$.
Dualizing and composing with $\bigwedge^2T$ gives
\[
 Q_{u'}(\bigwedge^2T)
       =(C_L^\vee)^{-1}Q_u.
\]
Thus the scalar on the homological Tate target is the
inverse of the scalar on $L$, and it is still common to
all factors. Integrally an isomorphism of the Tate lattice
has scalar $1$ or $-1$.
The algebraic description by $\lambda_Q$ and the Poincar\'e
pairing has this same cohomology class and identity.

\emph{The trace functions detect every real embedding when $n\ge3$.}
The tangent representation of the labelled $E$-action at
the initial embedding has the characters $\Phi$.
For $a\in F$ let $t(a)$ denote complex tangent trace,
and use the same notation on elements of $E$.
Direct summation over the specified type gives
\[
 t(i)=(2-n)i,\qquad
 t(i\theta)=i\bigl(2\theta-\operatorname{Tr}_{F/\mathbb Q}\theta\bigr).
\]
Both are traces of rational polynomials in the one labelled
$\alpha$. The tangent matrix of $\alpha$ is defined over
$M$; its eigenvalues lie in $M$ because $M$ contains the
normal closure of $E$. Base change through $u$ applies $u$
to its matrix coefficients and to the polynomial
expressions for $i$ and $i\theta$. Hence the two traces
at $u$ are precisely $u(t(i))$ and $u(t(i\theta))$.
This proves the character transport $u\Phi$ directly.

Since $n\ne2$, the first trace is nonzero and
\[
 \frac{(2-n)t(i\theta)}{t(i)}
           =2\theta-\operatorname{Tr}_{F/\mathbb Q}\theta.
\]
At an embedding $u$ this number is real. If the two tangent
representations are equal or globally conjugate as just
proved, their displayed trace ratios are equal, because
complex conjugation fixes a real number. Therefore
$u(\theta)=u'(\theta)$. Since $F=\mathbb Q(\theta)$, this
is equality of the restrictions $u|_F=u'|_F$.
This proves the required weaker base-restriction condition
for the one dimension-$n$ CM variety over $M$.

\emph{The dimension-three test for real quadratic fields.}
Now let $n=2$. Keep the constructed CM abelian surface
$A_\Phi$ and its $\alpha=\theta+i$ and polarization.
Let
\[
 D:\ y^2=x^3-x,\qquad
 \iota(x,y)=(-x,iy)
\]
with the point at infinity as origin.
This map and its inverse $(x,y)\mapsto(-x,-iy)$ preserve
the equation and extend to the smooth projective curve.
Pullback of $\omega=dx/(2y)$ gives
$\iota^*\omega=i\omega$, so its tangent eigenvalue is $i$.
With its usual polarization, this is a polarized CM
elliptic curve. On the polarized product
$B=A_\Phi\times D$, use the product polarization and
the single integral endomorphism
\[
 \beta=(\alpha,\iota).
\]
The product has dimension three.

The minimal polynomials $P(X)$ of $\alpha$ and
$q(X)=X^2+1$ of $\iota$ are relatively prime.
Indeed a root $a_\tau+\epsilon i$ of $P$ cannot equal
$i$ or $-i$, since this would force $a_\tau=0$;
a primitive element of a quadratic field has no zero
conjugate. The Chinese-remainder map
\[
 \mathbb Q[X]/(Pq)\longrightarrow E\times\mathbb Q(i),
 \qquad [f]\longmapsto(f(\alpha),f(i))
\]
is therefore an isomorphism, and identifies
$\mathbb Q[\beta]$ with this product.
Choose $U,V\in\mathbb Q[X]$ with $Uq+VP=1$.
The labelled idempotents are
\[
 e_A=U(\beta)q(\beta)=(1,0),\qquad
 e_D=V(\beta)P(\beta)=(0,1).
\]
For $a\in E$, $b\in\mathbb Q(i)$, let $f_a,f_b$ be
their representatives modulo $P,q$. The inverse is
$e_Af_a+e_Df_b$ modulo $Pq$.
This supplies actual rational polynomial formulas for
the factor projectors and every labelled algebra element.

The product Rosati involution is conjugation on both
factors. In particular these projectors are self-adjoint,
and the surface and elliptic homologies are orthogonal
for the single product pairing. They have the same
Tate target. A comparison commuting with $\beta$ thus
preserves these labelled factors. The preceding plane
calculation on the three real planes gives one simultaneous
choice of complex-linearity or anti-linearity on all
three planes, because the multiplier $\lambda$ is common.

The trace on the elliptic summand of the element $(0,i)$
is $t_D(i)=i$. The trace on the surface summand of
$(i\theta,0)$ is
\[
 t_A(i\theta)=i\bigl(2\theta-
                          \operatorname{Tr}_{F/\mathbb Q}\theta\bigr).
\]
The projectors and both elements are rational polynomials
in the one labelled $\beta$. At an embedding $u$ their
traces are the $u$-images of these expressions.
The denominator $u(t_D(i))=u(i)$ never vanishes, and
\[
 \frac{u(t_A(i\theta))}{u(t_D(i))}
       =2u(\theta)-\operatorname{Tr}_{F/\mathbb Q}\theta
\]
is real. Equal or simultaneously conjugate tangent
representations give equal ratios and hence
$u|_F=u'|_F$.
The variety, product polarization and single $\beta$
are all defined over a finite field $M$ after the
same field-of-definition step. This proves the full
dimension-three clause.

The reason the additional factor enters this construction
can also be checked at the actual trace: for the original
quadratic surface $t(i)=0$. Interchanging its two real
embeddings reverses both selected CM signs, which is an
allowed global conjugation of that unanchored sign list.
The elliptic summand has the separately labelled idempotent
and nonzero trace $i$, and the displayed common-pairing
equations force its conjugation choice to agree with the
surface's. The ratio above is the proved detecting map.

\emph{The independent definite-sign route and its exact relation to the traces.}
There is a second complete way to read the embedding directly from
the same algebraic data. For an embedding $u:M\hookrightarrow\mathbb C$
put
\[
 a_u=u|_F,\qquad \epsilon_u=u(i)/i\in\{1,-1\}.
\]
Because $M$ contains the normal closure of $E$, applying $u$ to the
tangent eigencharacters permutes the real embeddings of $F$ and
sends the distinguished one to $a_u$. Thus the eigenvalue of the
abstract labelled $i$ on the $\tau$ plane is
$\epsilon_ui$ when $\tau=a_u$, and $-\epsilon_ui$ otherwise.
This gives
\[
 s_{u,\tau}=\epsilon_u\eta_{a_u}(\tau),\qquad
 \eta_a(\tau)=
 \begin{cases}
  +1,&\tau=a,\\
  -1,&\tau\ne a.
 \end{cases}
\]
In the quadratic threefold the elliptic plane has
$s_{u,0}=\epsilon_u$.

These planes have actual projector maps derived from the one
endomorphism. For the surface or dimension-$n$ part,
\[
 p_\tau=
 \prod_{\sigma\ne\tau}
       \frac{\theta-\sigma(\theta)}{\tau(\theta)-\sigma(\theta)}
\]
acts on real homology, where the symbol $\theta$ in this expression
means the labelled rational polynomial $p_\theta(\alpha)$.
The denominators are nonzero real scalars. Evaluation gives
$p_\tau p_\sigma=0$ for $\tau\ne\sigma$, $\sum_\tau p_\tau=1$,
and each image has dimension two. In the threefold first use
$e_A$ and then these two projectors; the last projector is $e_D$.
A real comparison commutes with all of them because it commutes
with the single integral label and is real-linear.

On the $\tau$ plane put
\[
 q_{u,\tau}(x,y)=Q_u(x,I_\tau y).
\]
Since $I_\tau=s_{u,\tau}J_u$ there,
$q_{u,\tau}=s_{u,\tau}Q_u(x,J_uy)$ is a symmetric definite
form with sign $s_{u,\tau}$. The one Tate multiplier gives
\[
 q_{u',\tau}(Tx,Ty)=\lambda q_{u,\tau}(x,y).
\]
An invertible map preserves positivity and negativity:
for $x\ne0$, its image $Tx$ is nonzero and the values of a
positive form remain positive. Hence
\[
 \epsilon_{u'}\eta_{a_{u'}}(\tau)
       =\operatorname{sign}(\lambda)\epsilon_u\eta_{a_u}(\tau)
                         \quad\text{for every }\tau.
\]
For $n\ge3$, each $\eta_a$ has one positive entry and $n-1$
negative entries. Its negative has $n-1\ne1$ positive entries.
Therefore the two $\eta$ vectors in this equality must be equal,
so $a_{u'}=a_u$. For $n=2$ the elliptic component gives
$\epsilon_{u'}=\operatorname{sign}(\lambda)\epsilon_u$;
substitution again makes the two $\eta$ vectors equal.
This proves the same restriction conclusion in every case.

The relationship to the previous detecting traces is explicit:
\[
 t_u(i)=i\sum_\tau s_{u,\tau},\qquad
 t_u(i\theta)=i\sum_\tau s_{u,\tau}\tau(\theta).
\]
The right sides are respectively
$(2-n)\epsilon_ui$ and
$\epsilon_ui(2a_u(\theta)-\operatorname{Tr}_{F/\mathbb Q}\theta)$.
For $n\ge3$, the first determines $\epsilon_u$, and their ratio
determines $a_u(\theta)$, hence $a_u$ because $\theta$ is primitive.
For $n=2$ the elliptic trace is $\epsilon_ui$ and supplies the
nonzero denominator. Conversely $(a_u,\epsilon_u)$ gives the
sign vector by the displayed formula and then gives both traces.
Global conjugation changes $\epsilon_u$ to $-\epsilon_u$ and
preserves the recovered real embedding. These are the exact
maps between the two detecting calculations.

\emph{The lattice and elliptic choices in the two constructions.}
The separate reconstruction may use $\mathcal O_E$ in place of
$R=\mathcal O_F[i]$. Choose the same admissible $b$ and CM type
in these two constructions and let
$N=[\mathcal O_E:R]$. This is finite because both are full
integral lattices of rank $2n$, and $N\mathcal O_E\subset R$.
Put
\[
 A_R=\mathbb C^\Phi/\Phi(R),\qquad
 A_O=\mathbb C^\Phi/\Phi(\mathcal O_E).
\]
The actual maps
\[
 q:A_R\to A_O,\quad[z]\mapsto[z],\qquad
 r:A_O\to A_R,\quad[z]\mapsto[Nz]
\]
are isogenies with $rq=[N]$ and $qr=[N]$.
Their lifted complex-linear maps preserve the required lattices;
their kernels are the corresponding finite lattice quotients.
They commute with the labelled multiplication by $\theta+i$.
The common trace form gives
$q^*Q_O=Q_R$ and $r^*Q_R=N^2Q_O$.
On real homology $q_*$ has inverse $N^{-1}r_*$.
Thus the transport of a real comparison from the first construction
to the second is
$q_{u'*}T(q_{u*})^{-1}$, with the reversed formula as inverse,
and it preserves the labelled endomorphism and pairing identities.
Each integral test has already been proved by extending its own
integral comparisons to these real spaces.

For the elliptic factor, the separate reconstruction uses
$D_0=\mathbb C/\mathbb Z[i]$ with the trace form
\[
 Q_0(x,y)=\operatorname{Tr}_{\mathbb Q(i)/\mathbb Q}(ix\bar y)
                       =2\operatorname{Im}(\bar x y).
\]
The source uses $D:y^2=x^3-x$ with its usual principal
polarization $Q_D$. Its period lattice $\Lambda_D$ is stable
under $i$, because the specified $\iota$ has tangent multiplier $i$.
The rational span is a rank-one $\mathbb Q(i)$-space, so after
rescaling $\Lambda_D$ is a fractional $\mathbb Z[i]$-ideal.
The ring $\mathbb Z[i]$ is Euclidean for the norm: rounding
the real and imaginary parts of a quotient gives a remainder
of smaller norm. Its fractional ideals are therefore principal.
Consequently
\[
 \Lambda_D=\Omega\mathbb Z[i]\quad\text{for some }\Omega\ne0.
\]
The map
$f_\Omega:D_0\to D$, $[z]\mapsto\exp_D(\Omega z)$,
has inverse represented by a lift divided by $\Omega$.
It is an elliptic isomorphism commuting with $i$.
On the positive lattice basis $\Omega,i\Omega$, the principal
polarization has value one, so
$f_\Omega^*Q_D=\omega$, where
$\omega(z,w)=\operatorname{Im}(\bar z w)$ on $\mathbb Z[i]$.

Define
\[
 h=f_\Omega\circ[1+i]:D_0\to D,\qquad
 h'=[1-i]\circ f_\Omega^{-1}:D\to D_0.
\]
They are degree-two isogenies, $hh'=h'h=[2]$, and
$h^*Q_D=2\omega=Q_0$, while $(h')^*Q_0=4Q_D$.
Here multiplication by $1+i$ multiplies $\omega$ by its norm two.
These maps account for the exact polarization factor; they
do not assert that the two initial integral forms are equal.

For the quadratic products, the two full polarized constructions
are connected by
\[
 \begin{aligned}
 f &: A_O\times D_0\longrightarrow A_R\times D,
       &(x,z)&\longmapsto(r(x),[N]h(z)),\\
 g &: A_R\times D\longrightarrow A_O\times D_0,
       &(x,z)&\longmapsto([2]q(x),h'(z)).
 \end{aligned}
\]
Both composites are multiplication by $2N$.
Their polarization pullbacks satisfy
$f^*(Q_R\oplus Q_D)=N^2(Q_O\oplus Q_0)$ and
$g^*(Q_O\oplus Q_0)=4(Q_R\oplus Q_D)$.
They commute with the single product endomorphisms.
Their real homology inverses are respectively
$(2N)^{-1}g_*$ and $(2N)^{-1}f_*$, giving the same explicit
conjugation transport of real comparisons as above.
The analytic homomorphisms here are algebraic; between their
$\overline{\mathbb Q}$ models they descend by the full-faithfulness
input, and all their coefficients lie in a common finite extension.
No algebraicity assertion about the period $\Omega$ is needed.

\emph{Descent to the real field, with the same comparison labels.}
Apply Proposition~\ref{prop:finite-test-descent} to
the constructed finite extension $M/F$, at its weaker
base-restriction scope and with real coefficients.
For clarity, the descended variety is the same scheme
composed with $\operatorname{Spec}M\to\operatorname{Spec}F$.
The finite diagram includes $S=\operatorname{Spec}M$,
the multiplication and unit of its degree-zero Betti
algebra, its module actions, and the relative pairing
and correspondence maps.
For $v:F\hookrightarrow\mathbb R$, its geometric
components are indexed by
$U_v=\{u:M\hookrightarrow\mathbb C:u|_F=v\}$.
The exact algebra splitting is
\[
 M\otimes_{F,v}\mathbb C\longrightarrow\prod_{u\in U_v}\mathbb C,
       \qquad a\otimes z\longmapsto(u(a)z)_u.
\]
Its inverse is the sum of coordinates times the
Lagrange idempotents for a primitive element, as in
the finite-descent proof. On Betti groups the
corresponding maps are restriction to each open-and-closed
component, with inverse extension by zero and sum.

A comparison at $v,w$ permutes the primitive idempotents
of the coefficient algebra and, by the module identities,
restricts to a comparison of the entire original marked
variety at a matched pair $u\in U_v$, $u'\in U_w$.
The relative diagonal preserves one common component
for every tensor factor. Within that matched component
the single Tate target gives exactly the common
multiplier used above. No requirement about different
extension components is needed in this argument.
Our trace calculation forces $u|_F=u'|_F$, namely $v=w$.
Every set $U_v$ is nonempty because $M/F$ is finite
separable and $\mathbb C$ is algebraically closed.
This completes separation for every real embedding of $F$.

All objects and cycles in this construction are integral
algebraic data. An integral comparison would tensor to a
real comparison, with the same labels, modules and pairing.
Hence this diagram also separates with integral coefficients.
For $F=\mathbb Q$ there is only one embedding; the finite
diagram consisting of $\operatorname{Spec}\mathbb Q$ and
its unit already satisfies the assertion. This treats
the remaining degree-one case.

\emph{The original quadratic route retained.}
The original proof also covers a real quadratic $F$ by
choosing a distinct real quadratic field $F_0$.
Their intersection is $\mathbb Q$: a proper subfield
of a quadratic extension is $\mathbb Q$, and otherwise
the two fields would agree. Thus
$F'=FF_0$ is totally real of degree four.
Apply the proved $n=4$ construction to $F'$, then the
same finite-descent theorem to $F'/F$.
At each embedding of $F$, the component algebra is
$F'\otimes_{F,v}\mathbb C$ with the same explicit
evaluation and idempotent inverse above; a matched
component comparison separates the two extensions
to $F'$ and therefore their restrictions to $F$.
This is the original sufficient construction.
The threefold construction supplies the sharper
dimension bound in the A statement, with its own
explicit product and projector maps. No identification
of the two different abelian varieties is used.

\emph{CM complex places and all cubic fields.}
Let $K$ be a CM field and $F=K^+$ its maximal totally
real subfield. Restriction defines a bijection
\[
 \{\hbox{embeddings }K\to\mathbb C\}/
             (\hbox{complex conjugation})
       \longrightarrow
             \{\hbox{embeddings }F\to\mathbb R\}.
\]
Every embedding of $F$ extends to $K$ by separability.
There are exactly two extensions because $[K:F]=2$.
The nontrivial automorphism $c$ of $K/F$ satisfies
$u\circ c=\bar u$ at every embedding, and these
extensions are distinct because $K$ is totally imaginary.
This proves injectivity and surjectivity of the displayed
map; its inverse takes either extension and its
well-defined conjugacy class.

Base change the already constructed finite $F$-diagram
to $K$. At an embedding $u:K\to\mathbb C$, its fibre
is identified with the original fibre at $u|_F$ by
the actual affine algebra isomorphism
\[
 (B\otimes_FK)\otimes_{K,u}\mathbb C
       \longrightarrow B\otimes_{F,u|_F}\mathbb C,\qquad
 (b\otimes a)\otimes z\longmapsto b\otimes u(a)z.
\]
Its inverse sends $b\otimes z$ to $(b\otimes1)\otimes z$.
The relations in the tensor products prove both
compositions are identities; localization glues them
and retains every labelled correspondence and pairing.
A comparison of the base-changed diagram therefore
forces equality of the restrictions to $F$, and the
proved bijection gives equality of the complex places
of $K$. This is a real-coefficient test and, by the
same scalar-extension argument, an integral one.

Finally a cubic field has either three real embeddings
or one real embedding and a complex conjugate pair.
In the first case it is totally real and is covered
by the $n=3$ construction. In the second case its
discriminant is negative and Proposition~\ref{prop:dihedral-test} gives the finite integral
test through the actual $S_3$ normal closure and its
imaginary quadratic resolvent. These are the two
possible signatures, so every cubic field is covered.
\end{proof}

\begin{remark}[Controls of the common Tate scalar and the single label]
\label{rem:real-cm-test-controls}
For a common embedding the identity homology and Tate maps satisfy
every displayed equation with multiplier one.
On three labelled complex planes the vectors $(+,-,-)$ and
$(-,+,-)$ are neither equal nor opposite. Hence their definite
forms cannot be related by the single common multiplier required
above. Independent multipliers on the individual planes would
permit the signs $\eta_b(\tau)/\eta_a(\tau)$; these maps fail
the specified common-target condition.

For the quadratic case take $W=\mathbb C\oplus\mathbb C$,
$I=(i,i)$ and $\omega(z,w)=\operatorname{Im}(\bar z w)$.
Put
\[
 Q_+=\omega\oplus(-\omega),\quad
 Q_-=-\omega\oplus\omega,\quad
 J_+=(i,-i),\quad J_-=(-i,i).
\]
Both satisfy $Q_\pm(x,J_\pm x)>0$ for $x\ne0$.
The identity real map commutes with $I$ and the diagonal
labelled real-field action, and it satisfies $Q_-=-Q_+$.
Appending $(\mathbb C,i,\omega)$ to both sides makes this
identity fail the common multiplier $-1$ on that elliptic
plane. More generally the positive definite form on that
plane forces a positive multiplier for any invertible
intertwiner. This is the exact additional equation used in
the threefold test.

Finally, on these finite-dimensional models a coordinate
permutation commutes with $I=(i,\ldots,i)$ and carries a
correspondingly permuted alternating form to its target.
The rational polynomials in the actual marked $\theta+i$
recover the labelled real-field projectors and prohibit
such a change of their indices. The countercontrol has
only $I$ as a label; the proved test has the displayed
single integral generator, with all of its derived projectors.
\end{remark}

\subsection{The coefficient of homology in the CM tangent decomposition}
\label{corr:cm-homology-complexification}

\sourcecredit{The two printed decompositions examined here are in
\citet[paragraph~3.11, equation~(25) and its final display,
p.~29]{PeriodMilneCM2020}, version~0.10, 14 July 2020.}

In paragraph~3.11, printed p.~29, equation~(25) reads
\[
 H_1(A,\mathbb R)\simeq
       \operatorname{Tgt}_0(A)\oplus\overline{\operatorname{Tgt}_0(A)}.
\]
The final displayed decomposition on that page again has
$H_1(A,\mathbb R)$ on the left and the two complex eigenspace
sums on the right. Let $A$ have positive complex dimension $g$,
let $V=\operatorname{Tgt}_0(A)$, and let
$\Lambda=H_1(A,\mathbb Z)$ be its period lattice. Then
$\Lambda$ has rank $2g$, and the underlying real dimension of
$V\oplus\bar V$ is $4g$. Thus the displayed map cannot be an
isomorphism of real vector spaces. A one-dimensional complex
elliptic torus is already a counterexample: these dimensions
are respectively $2$ and $4$.

Here are both correct maps and their inverses. The real-linear
period map
\[
 \ell:\Lambda\otimes_{\mathbb Z}\mathbb R\longrightarrow V
\]
is an isomorphism: a real basis of the full period lattice is a
real basis of $V$. Write $j:V\to\bar V$ for the identity of the
underlying real spaces, viewed as an antilinear map, and
$\kappa:\bar V\to V$ for its antilinear inverse. The complexified
map is
\[
 \Phi:H_1(A,\mathbb C)\longrightarrow V\oplus\bar V,
 \qquad x\otimes z\longmapsto(z\ell(x),zj\ell(x)),
 \quad x\in H_1(A,\mathbb R),\ z\in\mathbb C.
\]
It is balanced over $\mathbb R$ and complex linear. For $(v,w)$
in its target put
\[
 a=\frac{v+\kappa(w)}2,\qquad
 b=\frac{v-\kappa(w)}{2i}.
\]
Its inverse is
\[
 \Phi^{-1}(v,w)=\ell^{-1}(a)\otimes1+
                      \ell^{-1}(b)\otimes i.
\]
Indeed $a+ib=v$ and $a-ib=\kappa(w)$; applying $\kappa$
to the second component $j(a)+ij(b)$ gives $a-ib$.
These identities give $\Phi\Phi^{-1}=1$.
For the other composition write $z=s+it$ with $s,t\in\mathbb R$.
For $(v,w)=\Phi(x\otimes z)$ the displayed formulas give
$a=s\ell(x)$ and $b=t\ell(x)$. Thus
\[
 \Phi^{-1}\Phi(x\otimes z)=sx\otimes1+tx\otimes i=x\otimes z.
\]
Pure tensors span, proving $\Phi^{-1}\Phi=1$.
The real homology embeds by $x\mapsto x\otimes1$ and its image
under $\Phi$ is exactly
\[
 \{(v,j(v)):v\in V\},
\]
with inverse $(v,j(v))\mapsto\ell^{-1}(v)$. This is the fixed
real subspace for the antilinear involution
$(v,w)\mapsto(\kappa(w),j(v))$.

For an abelian variety with CM action by $E$ and type $\Phi_E$,
the first factor has the labelled $E$-eigencharacters in $\Phi_E$,
and the second their conjugates. The displayed maps intertwine
the actual action of every endomorphism, since its differential
commutes with $\ell$. Consequently the final decomposition on
printed p.~29 becomes the full complex eigencharacter decomposition
when its left coefficient is $\mathbb C$. The real representation
is recovered by the fixed-subspace map just printed. No
classification theorem is being substituted for these maps.

A positive check is $V=\mathbb C$ with $\Lambda=\mathbb Z+i\mathbb Z$.
In the ordered complex basis $1,i$ of $\Lambda\otimes\mathbb C$,
the displayed map has matrix
\[
 \begin{pmatrix}1&i\\1&-i\end{pmatrix},
 \qquad\det=-2i\ne0.
\]
Its restriction to the original real lattice span is
$z\mapsto(z,\bar z)$, whose real image has dimension $2$.
Thus the corrected coefficient gives the isomorphism, and the
original real coefficient gives precisely the explicitly specified
proper real subspace. The real dimension computation supplies
the failing control.

\subsection{The target of the first Chern boundary}
\label{corr:cm-first-chern-degree}

\sourcecredit{The displayed first-Chern boundary at the top of
\citet[p.~47, proof sketch of Proposition~6.1]{PeriodMilneCM2020}
is examined with the preceding recall on p.~46 and the later
correct degree-two display on p.~47.}

At the top of printed p.~47, in the proof sketch of Proposition~6.1,
the printed first-Chern boundary has the form
\[
 H^1(X,\mathcal O_X^\times)\longrightarrow H^1(X,\mathbb Z).
\]
The exponential sequence displayed immediately afterwards is
\[
 0\longrightarrow\mathbb Z\longrightarrow\mathcal O_X
 \xrightarrow{f\mapsto e^{2\pi i f}}\mathcal O_X^\times
 \longrightarrow0.
\]
Its actual degree-one connecting homomorphism has codomain
$H^2(X,\mathbb Z)$. Here is the full cocycle map.
Choose transition functions $g_{ij}$ for a holomorphic line
bundle on a sufficiently fine open cover. Locally choose
holomorphic logarithms $f_{ij}$ with
$e^{2\pi i f_{ij}}=g_{ij}$. On a triple overlap the cocycle
identity $g_{ij}g_{jk}=g_{ik}$ gives the locally constant integer
\[
 n_{ijk}=f_{ij}+f_{jk}-f_{ik}\in\mathbb Z.
\]
The alternating four-overlap sum is zero by cancellation of
every $f_{ij}$, so $n$ is a degree-two integral cocycle.
Changing logarithms by integral one-cochains gives
$f'_{ij}=f_{ij}+m_{ij}$ and $n'=n+\delta m$.
For an explicit change of local frames, write $e_j=e_i g_{ij}$
and $e'_i=e_i h_i$. Locally choose $h_i=e^{2\pi i a_i}$.
Then
\[
 g'_{ij}=h_i^{-1}g_{ij}h_j,\qquad
 f'_{ij}=f_{ij}+a_j-a_i+m_{ij},\qquad
 n'=n+\delta m.
\]
The terms in $a_i$ cancel in the degree-two coboundary.
Restriction to a common refinement commutes with these formulas.
This defines the connecting map and the first Chern class
\[
 c_1:H^1(X,\mathcal O_X^\times)\longrightarrow H^2(X,\mathbb Z).
\]
The map is additive under tensor product because logarithms
add and hence the degree-two cocycles add.
This is the boundary in the long exact sequence of sheaf
cohomology, with the displayed exponential normalization.

For a concrete failing control take $X=\mathbb P^1(\mathbb C)$.
Its integral cellular cochains have one cell in dimensions $0$ and $2$,
so $H^1(X,\mathbb Z)=0$ and $H^2(X,\mathbb Z)=\mathbb Z$.
For $z=Z_1/Z_0$, $w=1/z$, the tautological frames
$(1,z)$ and $(w,1)$ satisfy $e_\infty=z^{-1}e_0$.
The dual frames for $\mathcal O(1)$ therefore have transition
$g_{0\infty}=z$. On the positively oriented equator
$z=e^{i\theta}$, its logarithm $\theta/(2\pi)$ changes by one,
so the oriented two-disc clutching calculation gives first
Chern number one. This can be read
from the same logarithm construction: one traversal changes
a continuous local logarithm by one, which is the integer
obstruction to extending the trivialization across the second
disc. The holomorphic bundle $\mathcal O(1)$ has this clutching
number with the usual complex orientation and a compatible
choice of the two frame conventions. Thus its nonzero Chern
class cannot have the displayed $H^1$ target.
The trivial line bundle has constant transition functions and
all $n_{ijk}=0$, providing the zero control.

Later on the very same printed p.~47 the correct target
$H^2(A,\mathbb Z)$ is displayed and identified with the group
of alternating forms on $H_1(A,\mathbb Z)$. This latter displayed
map is the one used for the Riemann-form construction. The
correction concerns the earlier boundary's superscript only;
the actual sequence and the later degree-two formula are kept.

\subsection{Homology in CM uniformization}
\label{corr:cm-uniformization-homology-degree}

\sourcecredit{The local source passage is
\citet[p.~80, the paragraph immediately before Theorem~9.17,
referring to paragraph~3.11 and Proposition~3.17]{PeriodMilneCM2020},
version~0.10, 14 July 2020.}

The source preface uses $H_0(A,\mathbb Q)$ for the homology in
which the chosen basis element determines the uniformization.
Paragraph~3.11 and the beginning of printed p.~31 use the
degree-one period module. We give the maps and their inverses
that recover that degree-one construction.

Let $A/\mathbb C$ be a positive-dimensional abelian variety
with a CM algebra $E\hookrightarrow\operatorname{End}^0(A)$
of degree $2g$, where $g=\dim A$, and let $\Phi$ be its CM type.
Put $H=H_1(A(\mathbb C),\mathbb Q)$ and
$\Lambda=H_1(A(\mathbb C),\mathbb Z)$.
The analytic exponential has the exact description
\[
\begin{gathered}
 \exp:V=T_0A\longrightarrow A(\mathbb C),\qquad
 \ker(\exp)=\ell(\Lambda),\\
 \ell:\Lambda\otimes\mathbb R\xrightarrow{\sim}V_{\mathbb R}.
\end{gathered}
\]
The period map has an explicit loop description. Lift a loop
based at the origin to a path in $V$ starting at zero; its endpoint
is the corresponding period. The inverse on $\ker\exp$ sends $v$
to the homology class of $t\mapsto\exp(tv)$.
The covering has the abelian period lattice as deck group,
so based loop classes identify with first homology.
The original lifted path and the straight path to its endpoint
are homotopic relative to their ends in $V$; projection proves
one inverse composition. Lifting the straight path proves the
other. The lattice spans $V_{\mathbb R}$: otherwise a nonzero
real linear functional annihilating it would give an unbounded
continuous function on the compact quotient. Thus its rank is
$2g$, and real extension gives the displayed isomorphism.

The map $\ell$ is the period map; its inverse on the real
tangent space is the real-linear extension of the inverse
identification of the period lattice with first homology.
The complexification and its conjugate summand are the
actual maps already proved in the homology-complexification
correction, so the real and complex coefficients retain
their precise roles here.

For actual endomorphisms, the lifted period map of their sum is
the sum of their lifted period maps. Thus their actions on $H$
respect addition as well as composition, and the zero
endomorphism acts by zero. Clearing denominators extends this
action to the embedded rational endomorphism algebra $E$.
The $E$ action on $H$ is faithful. An endomorphism with zero
homology action has zero derivative, since its derivative
vanishes on the full real period lattice, and is the zero
homomorphism. The same implication applies to rational
endomorphisms after clearing a denominator. Write
$E=\prod_jE_j$. Its primitive idempotents give
$H=\bigoplus_jH_j$, and faithfulness makes every $H_j$ a
nonzero $E_j$-vector space. Therefore
\[
 2g=\dim_{\mathbb Q}H
     =\sum_j [E_j:\mathbb Q]\dim_{E_j}H_j
     \geq\sum_j[E_j:\mathbb Q]=2g.
\]
Equality forces $\dim_{E_j}H_j=1$ for every $j$.
Thus $H$ is free of rank one over $E$, exactly the
homology module used in paragraph~3.11 and on printed p.~31.

Choose an $E$-basis element $e\in H$. There is an actual
isomorphism and its inverse
\[
\begin{gathered}
 m_e:E\longrightarrow H,\quad x\longmapsto xe,
 \\
 m_e^{-1}(h)=\text{the unique coefficient }x\text{ with }h=xe.
\end{gathered}
\]
Set $\mathfrak a_e=m_e^{-1}(\Lambda)$.
It is a full integral lattice in the rational vector space $E$.
For each embedding $\varphi:E\to\mathbb C$, let $p_\varphi$
be the primitive idempotent in
$E\otimes\mathbb C\simeq\prod_\varphi\mathbb C$.
More explicitly, choose $\eta\in E$ for which the values
$\varphi(\eta)$ are pairwise distinct. Such an $\eta$ exists
because the finitely many nonzero rational-linear equations
$\varphi(\eta)=\psi(\eta)$ do not cover the rational vector
space $E$. Polynomial interpolation gives
\[
 p_\varphi=
 \prod_{\psi\ne\varphi}
 \frac{\eta\otimes1-\psi(\eta)}{\varphi(\eta)-\psi(\eta)}.
\]
The coefficient map sends $p_\varphi$ to the corresponding
coordinate unit. Its inverse is the sum of the
coordinates times $p_\varphi$.
Let $\ell_{\mathbb C}:H\otimes\mathbb C\to V$
be the complex-linear extension of $\ell$, explicitly
$h\otimes z\mapsto z\ell(h)$. It is the first-factor projection
of the complexification isomorphism in
Section~\ref{corr:cm-homology-complexification}, using the
explicit scalar-extension isomorphism
\[
\begin{gathered}
 (H\otimes_{\mathbb Q}\mathbb R)\otimes_{\mathbb R}\mathbb C
       \longrightarrow H\otimes_{\mathbb Q}\mathbb C,\\
 (h\otimes r)\otimes z\longmapsto h\otimes rz.
\end{gathered}
\]
Its inverse sends $h\otimes z$ to $(h\otimes1)\otimes z$;
balancing over $\mathbb R$ proves both compositions.
We invert $\ell_{\mathbb C}$ below only on its selected
one-dimensional eigenspaces.
For $\varphi\in\Phi$ put
\[
 t_{\varphi,e}=\ell_{\mathbb C}\bigl(p_\varphi(e\otimes1)\bigr).
\]
The $\varphi$-eigenspace of $H\otimes\mathbb C$ is
one-dimensional by $m_e\otimes1$.
Its projection to the $\varphi$-eigenspace of $V$ is nonzero
precisely for $\varphi\in\Phi$, by the definition of the
actual tangent CM type. It is an isomorphism there.
Consequently the $t_{\varphi,e}$ form a complex basis of $V$.

Define the linear isomorphism
\[
 c_e:\mathbb C^\Phi\longrightarrow V,\qquad
 (z_\varphi)_\varphi\longmapsto\sum_{\varphi\in\Phi}z_\varphi t_{\varphi,e}.
\]
On the $\varphi$-eigenspace the inverse of $\ell_{\mathbb C}$
sends $z t_{\varphi,e}$ to $z p_\varphi(e\otimes1)$.
The inverse of $c_e$ sends a tangent vector to its coordinates in
this displayed basis; both composites are the identity.
For every $x\in E$ the idempotent decomposition gives
\[
        c_e\bigl((\varphi(x))_\varphi\bigr)=\ell(xe).
\]
It follows that
\[
 \theta_e=\exp\circ c_e:\mathbb C^\Phi\longrightarrow A(\mathbb C),
 \qquad\ker\theta_e=\Phi(\mathfrak a_e).
\]
The induced map
\[
 \overline\theta_e:\mathbb C^\Phi/\Phi(\mathfrak a_e)
               \longrightarrow A(\mathbb C)
\]
is an isomorphism of complex Lie groups.
Its inverse takes $P=\exp(v)$ to the class of $c_e^{-1}(v)$.
A different lift changes $v$ by $\ell(xe)$ with
$x\in\mathfrak a_e$, and hence changes those coordinates by
$\Phi(x)$, so this inverse is well-defined.
The exponential and coordinate identities prove both
inverse compositions. This is the precise uniformization
recalled in the paragraph before Theorem~9.17.

For comparison, connectedness gives
$H_0(A(\mathbb C),\mathbb Q)=\mathbb Q[\mathrm{component}]$.
Every endomorphism of $A$, including the zero homomorphism,
induces the identity on this group. In particular
\[
  [0]_*|_{H_0}=1,\qquad
  ([1]+[1])_*|_{H_0}=1\ne2=[1]_*|_{H_0}+[1]_*|_{H_0}.
\]
Thus the geometric endomorphism action on $H_0$ is not the
additive endomorphism-algebra representation used above:
these displayed maps violate its zero and addition laws.
Also its rational dimension is one, whereas a free rank-one
$E$-module has rational dimension $2g\ge2$.
Replacing the subscript by one gives exactly the faithful
module and all the mutually inverse coordinate maps just
constructed. This is a local degree correction, with no
change to the statement of Theorem~9.17 or the precise
Theorem~9.10 input used in the quartic comparison.

\subsection{Basis changes in CM uniformization}
\label{corr:cm-uniformization-basis-direction}

\sourcecredit{The source sentence is on printed p.~31 of
\citet{PeriodMilneCM2020}, immediately after
$E\simeq H_1(A_\Phi,\mathbb Q)\simeq H_1(A,\mathbb Q)$
and before Proposition~3.17. It pairs $e\mapsto ae$
with $\theta\mapsto\theta\circ a^{-1}$. The maps below
check both directions with their actual quotient domains.
Proposition~3.17's own uniformization-direction type formula
is retained.}

Take $b\in E^\times$ and replace $e$ by $e'=be$.
Directly from the coefficient maps,
\[
\begin{gathered}
 m_{e'}=m_e\circ[b],\qquad
 m_{e'}^{-1}=[b^{-1}]\circ m_e^{-1},\\
 \mathfrak a_{e'}=b^{-1}\mathfrak a_e.
\end{gathered}
\]
Write $D_b=\operatorname{diag}(\varphi(b))_{\varphi\in\Phi}$.
The tangent basis satisfies
$t_{\varphi,e'}=\varphi(b)t_{\varphi,e}$, so
\[
 c_{e'}=c_eD_b,\quad c_{e'}^{-1}=D_b^{-1}c_e^{-1},\qquad
 \theta_{e'}=\theta_eD_b.
\]
In particular multiplication by $b$ induces the isomorphism
\[
 D_b:\mathbb C^\Phi/\Phi(b^{-1}\mathfrak a_e)
           \xrightarrow{\sim}\mathbb C^\Phi/\Phi(\mathfrak a_e),
\]
whose inverse is induced by $D_b^{-1}$, and
$\overline\theta_{e'}=\overline\theta_eD_b$.
Each lattice maps onto the lattice displayed in its target;
the two quotient-map compositions are literally the identity.
These are the maps for the change $e\mapsto be$.

For a rational Riemann form in the source convention, write
\[
 Q(xe,ye)=\operatorname{Tr}_{E/\mathbb Q}(t x\overline y),
       \qquad t\in E^\times.
\]
The form and the embedded algebra are the ones in
Proposition~3.17, with its Rosati-compatibility hypothesis.
At the new basis its coefficient is computed directly:
\[
 Q(xe',ye')
   =\operatorname{Tr}_{E/\mathbb Q}
       (t b\overline b\,x\overline y).
\]
Thus the basis-direction rule is
\[
 (e,\mathfrak a_e,t,\theta_e)
 \longmapsto(be,b^{-1}\mathfrak a_e,tb\overline b,\theta_eD_b).
\]
The inverse uses $b^{-1}$ and recovers every entry.
This also preserves the exact Riemann-form conditions.
Indeed $\varphi(b\bar b)=|\varphi(b)|^2>0$, so
$\bar t=-t$ and the required signs of
$\operatorname{Im}\varphi(t)$ are retained.
For $x,y\in b^{-1}\mathfrak a_e$, put $u=bx$, $v=by$.
Then
\[
 \operatorname{Tr}(tb\bar b\,x\bar y)
       =\operatorname{Tr}(t u\bar v).
\]
In particular integrality on the lattice, when present for the
given polarization, is preserved on precisely the rescaled lattice.

In the other direction, the uniformization change
$\theta_e\mapsto\theta_eD_a^{-1}$ for $a\in E^\times$
is the already proved rule with $b=a^{-1}$.
It therefore gives
\[
 e\mapsto a^{-1}e,\qquad
 \mathfrak a_e\mapsto a\mathfrak a_e,\qquad
 t\mapsto t/(a\overline a).
\]
This is exactly the type-change formula printed in
Proposition~3.17. Its domains, inverse maps and polarization
coefficients remain intact. The preceding sentence on p.~31
must instead associate $e\mapsto ae$ with
$\theta\mapsto\theta D_a$, or associate its printed
$\theta D_a^{-1}$ with $e\mapsto a^{-1}e$.

\emph{Positive and failing quotient-domain controls.}

Let $A=\mathbb C/(\mathbb Z+i\mathbb Z)$,
$E=\mathbb Q(i)$, and choose $e=1$ in the rational period
lattice. Then $\mathfrak a_e=\mathbb Z[i]$,
$c_e(z)=z$, and $\theta_e(z)=[z]$.
For $e'=2e$ the actual lattice is
$\mathfrak a_{e'}=\tfrac12\mathbb Z[i]$ and
\[
 \overline\theta_{e'}:
  \mathbb C/(\tfrac12\mathbb Z[i])\longrightarrow
  \mathbb C/\mathbb Z[i],\qquad[z]\longmapsto[2z].
\]
Its inverse is $[w]\mapsto[w/2]$, with both composites
the identity. The trace-form coefficient becomes $4t$.
The opposite candidate $[z]\mapsto[z/2]$ on this same
source quotient is not well-defined: $0$ and $1/2$ are
the same source class, whereas their proposed images are
$0$ and $1/4$, distinct modulo $\mathbb Z[i]$.
For the separately printed uniformization change
$\theta_e(z/2)$ the correct source is instead
$\mathbb C/2\mathbb Z[i]$, the basis is $e/2$, and the
coefficient is $t/4$; its inverse is multiplication by~2.
All three domain statements are exact, and the failure
already occurs on the real period generator.
For $b=1$ every map and coefficient remains the identity.
The $H_0$ control is the single connected component of
this same elliptic curve, with the explicit nonadditive
endomorphism action displayed above; its degree-one
homology has the required two rational dimensions.

\emph{Exact bounded controls.}
A Gaussian-rational program checks $128$
nonzero basis changers against three rational old bases,
giving $384$ exact coordinate/lattice/trace-form checks.
It also checks the two complex eigenspace projectors,
both CM characters, the componentwise maps for
$\mathbb Q(i)\times\mathbb Q(i)$, the displayed failing
quotient domain at $b=2$, the valid inverse-direction
domain, and the identity at $b=1$. The zero coefficient
is rejected as a basis changer. The connected-component
action fails the zero and addition axioms just displayed;
degree-one multiplication matrices satisfy all $49$
tested integer addition and $49$ multiplication pairs.
These are finite exact controls of the formulas. The
period-lattice and quotient arguments above prove the
full mathematical statements.

\subsection{Integral transporters and CM comparisons at real quartic places}
\label{sec:transporter-quartic-comparison}

The integral diagram has the original coefficient convention: smooth
projective schemes, integral Betti cohomology modulo torsion, and the
specified integral algebraic-correspondence maps. It includes finite
\'etale schemes, algebra and module operations, tensor products, units,
duals and Tate objects. Schemes may be geometrically disconnected.
For a rational projector the assigned lattice is the intersection of its
rational image with the ambient free integral lattice. First homology
is used covariantly on abelian varieties and dualized for first
cohomology. All comparison maps retain those exact objects and labels.

\begin{proposition}[The exact integral transporter]
\label{prop:exact-transporter}
Let \(k\) be a number field and \(v,w:k\hookrightarrow\mathbb C\).
Write \(\omega_{u,\mathbb Z}\) for its full integral Betti diagram
and \(\omega_{\mathbb Q,\mathbb Z}\) for the counterpart over \(\mathbb Q\).
Put
\[
 A_k=h^0(\operatorname{Spec}k),\qquad
 \omega_{\mathbb Q,\mathbb Z}(A_k)
  =\mathbb Z^{\operatorname{Hom}(k,\mathbb C)}
\]
with primitive characteristic idempotents \(e_u\).
Restriction to objects obtained by base change from \(\mathbb Q\)
gives a bijection
\[
 \operatorname{Isom}^{\otimes}(\omega_{v,\mathbb Z},\omega_{w,\mathbb Z})
 \longrightarrow
 \{g\in\operatorname{Aut}^{\otimes}(\omega_{\mathbb Q,\mathbb Z}):
                              g_{A_k}(e_v)=e_w\}.
\]
The action of every such \(g\) on all Artin objects is induced by a
unique \(\sigma\in\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\);
for a member of this transporter, \(\sigma v=w\).
\end{proposition}
\sourcecredit{The coefficient-algebra and relative-diagonal maps use the complete finite-descent argument of Proposition~\ref{prop:finite-test-descent}.}
\begin{proof}
\label{proof:exact-transporter}
\emph{Restriction and the idempotent condition.}
For a \(\mathbb Q\)-object \(M\), the two complex realizations of
\(M_k\), through \(v,w\), are canonically the realization of \(M\).
Set \(R(\eta)_M=\eta_{M_k}\). Naturality and the tensor identities
give \(g=R(\eta)\) as an automorphism of the \(\mathbb Q\)-diagram.
Its component on \(A_k\) is a unital ring automorphism, so
\(g_{A_k}(e_u)=e_{\pi(u)}\) for a permutation \(\pi\).
The diagonal section
\(\operatorname{Spec}k\to\operatorname{Spec}k\times_{\mathbb Q}
\operatorname{Spec}k\), viewed over \(k\), induces evaluation at
\(v,w\). Naturality and the identity component on the tensor unit give
\[
 \operatorname{ev}_w g_{A_k}=\operatorname{ev}_v.
\]
Applied to \(e_u\), this says
\(\delta_{w,\pi(u)}=\delta_{v,u}\), so \(\pi(v)=w\).
There is an equivalent covariant check with the same section:
its pushforward sends \(1\) to \(e_v\) at \(v\) and to \(e_w\)
at \(w\). Naturality with that pushforward gives
\(g_{A_k}(e_v)=e_w\) directly. Pullback and pushforward here
are the evaluation and inclusion maps of the same selected point.

\emph{The inverse as integral block maps.}
For \(X/k\) let \(U_X\) be its underlying \(\mathbb Q\)-scheme.
It is smooth projective over \(\mathbb Q\), since the intervening
map of spectra is finite \'etale.
The coefficient decomposition has the actual algebra map
\[
 k\otimes_{\mathbb Q}\mathbb C\longrightarrow\prod_u\mathbb C,
 \qquad a\otimes z\longmapsto(u(a)z)_u.
\]
For a primitive element \(t\) of \(k\), its inverse is
\[
 (z_u)_u\longmapsto
 \sum_u (1\otimes z_u)
 \prod_{u'\ne u}
 \frac{t\otimes1-1\otimes u'(t)}
      {1\otimes(u(t)-u'(t))}.
\]
Evaluation of each displayed polynomial is \(1\) at its own
embedding and \(0\) at all others. The resulting idempotents
are pairwise orthogonal and sum to \(1\); these evaluations
prove both inverse compositions.
After complex base change,
\[
 (U_X)_{\mathbb C}=\coprod_uX_u,\qquad
 H(U_X)=\bigoplus_uH(X_u).
\]
Here \(H\) denotes the appropriate graded free integral groups.
The labelled \(A_k\)-module map induced by the structure map acts by
\(e_u(z_t)_t=(\delta_{u,t}z_t)_t\).
Let \(j_u,p_u\) be the summand inclusions and projections.
Naturality with this module action gives
\[
 g_{U_X}(e_uz)=g_{A_k}(e_u)g_{U_X}(z).
\]
Therefore, for \(g_{A_k}(e_v)=e_w\), the maps
\[
 S(g)_X=p_wg_{U_X}j_v,\qquad
 S(g)_X^{-1}=p_vg_{U_X}^{-1}j_w
\]
compose in both orders to the identity: the displayed module relation
sends the entire \(v\)-block bijectively to the \(w\)-block.

For relative products the underlying map
\(U_{X\times_kY}\to U_X\times_{\mathbb Q}U_Y\)
is an open and closed component whose projector is
\[
 D=\sum_u e_u\otimes e_u.
\]
The map \(g_{A_k}\otimes g_{A_k}\) fixes \(D\), by permutation of its
summands. Thus the product comparison restricts on the \((v,v)\)-block
to \(S(g)_X\otimes S(g)_Y\), with image the \((w,w)\)-block.
The diagonal components and their labelled cycles recover all
\(k\)-correspondence operators, as in the proved finite-test-descent
proposition. The same restriction applies to units, evaluation,
coevaluation and Tate maps. A compatible rational projector is
preserved on its rational image; both ambient maps are integral, so
they restrict bijectively to its intersection lattice.
These are exactly the naturality and tensor assertions for \(S(g)\).

\emph{Both inverse identities.}
The original \(X/k\) is the diagonal open and closed summand of
\((U_X)_k\); on affine charts its inclusion is induced by
\(a\otimes b\mapsto ab\).
Its geometric inclusion and projection induce \(j_u,p_u\)
at an embedding \(u\). Naturality of \(\eta\) with these maps gives
\[
 p_w\eta_{(U_X)_k}j_v=\eta_X.
\]
Hence \(S(R(\eta))=\eta\).
Conversely,
\(H(U_{M_k})=H(M)\otimes H(A_k)\), and \(g\) acts there as
\(g_M\otimes g_{A_k}\). Its block map is explicitly
\[
 x\otimes e_v\longmapsto g_M(x)\otimes e_w.
\]
Under \(x\leftrightarrow x\otimes e_v\) and
\(y\otimes e_w\leftrightarrow y\), it is \(g_M\).
Thus \(R(S(g))=g\).

\emph{The unique Artin automorphism.}
For a finite Galois \(L/\mathbb Q\) with chosen inclusion in
\(\overline{\mathbb Q}\), identify its embedding set with
\(G_L=\operatorname{Gal}(L/\mathbb Q)\).
Let \(\pi_L\) be the permutation of its characteristic idempotents.
Naturality with every deck transformation gives
\[
 \pi_L(rh)=\pi_L(r)h\quad(r,h\in G_L).
\]
Consequently \(\pi_L(r)=s_Lr\), where \(s_L=\pi_L(1)\) is unique.
For Galois \(L\subset L'\), pullback on \(H^0\) sends an idempotent
to the sum over its embedding extensions. Naturality gives
\(s_{L'}|_L=s_L\).
Thus \((s_L)_L\) is the unique element
\(\sigma\in\varprojlim_LG_L=\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\).
Embedding any finite separable field in a normal closure and using
these same injective pullbacks shows that its point permutation is
\(u\mapsto\sigma u\); disjoint unions give every finite \'etale algebra.
On functions the same map is
\[
 f\longmapsto\bigl(u\longmapsto f(\sigma^{-1}u)\bigr);
\]
its inverse replaces \(\sigma^{-1}\) by \(\sigma\).
Therefore \(g_{A_k}(e_v)=e_{\sigma v}\), proving \(\sigma v=w\).
\end{proof}

\begin{theorem}[Integral CM comparisons at two real quartic places]
\label{thm:quartic-CM-comparison}
Let \(k\) be a quartic number field whose normal closure
\(L\subset\overline{\mathbb Q}\subset\mathbb C\) has group \(S_4\),
and suppose \(k\) has exactly two real embeddings.
These distinct complex places have isomorphic integral Betti functors
on the entire diagram generated by CM abelian varieties over \(k\),
finite \'etale \(k\)-schemes, their cohomology, products, Tate twists,
tensors, duals, algebraic correspondences and compatible direct summands
with their assigned intersection lattices.
The comparisons on the abelian generators come from actual algebraic
isomorphisms and preserve every labelled polarization and ordinary
Hodge structure. No comparison on this diagram intertwines its two
geometric real-conjugation operators.

If \(F_{\rm CM}\) is the compositum of the maximal abelian extensions
of all CM subfields of \(\overline{\mathbb Q}\), then
\[
 L\cap F_{\rm CM}=L^{V_4},
\]
a sextic \(S_3\)-extension of \(\mathbb Q\).
These assertions apply in particular to
\(k=\mathbb Q(\alpha)\), for a real root of \(x^4-x-1\).
In that case the sextic field is the splitting field of \(u^3+4u-1\).
\end{theorem}
\sourcecredit{The CM inputs are \citet[Proposition~1.4, Corollary~1.5 and Remark~1.6, p.~10; Proposition~1.18, p.~14; Theorem~9.10 and Remark~9.11(c), p.~78]{PeriodMilneCM2020}, with the quoted-isogeny definition on p.~23. The quotient divisibility is \citet[Remark~8.12, p.~39]{PeriodMilneAV2008}. The natural finite-coefficient comparison, purity and trace inputs are \citet[Expos\'e~XVI, \S3 and Theorem~4.1; Expos\'e~XVIII, Theorem~2.9]{PeriodSGA4TomeIII}; the semi-purity construction and point-normalized trace are also \citet[Lemma~23.1 and its continuation, pp.~138--139; Theorem~24.1 on connected components, p.~144]{PeriodMilneLEC2013}. The CM action is used at its quasi-isogeny scope; the integral upgrade, all-cycle compatibility, explicit field maps and full quartic conclusions are proved below.}
\begin{proof}
\label{proof:quartic-CM-comparison}
\emph{The infinite fields and their exact quotient maps.}
Put \(C=\mathbb Q^{\rm cm}\), the compositum of CM subfields, and
\(F=F_{\rm CM}\). Conjugates preserve the class of CM fields and carry
\(K^{\rm ab}\) to the maximal abelian extension of the conjugate field.
Thus \(C,F\) are normal over \(\mathbb Q\), and \(C\subset F\).
The restriction map
\[
 \operatorname{Gal}(F/C)\longrightarrow
 \prod_{K\ {\rm CM}}\operatorname{Gal}(K^{\rm ab}/K)
\]
is injective: its kernel fixes every generating field \(K^{\rm ab}\).
Hence \(F/C\) is abelian.
Also \(\mathbb Q^{\rm ab}\subset F\).
Indeed, for any imaginary quadratic \(K_0\),
\(\operatorname{Gal}(K_0\mathbb Q^{\rm ab}/K_0)\) embeds by restriction
in \(\operatorname{Gal}(\mathbb Q^{\rm ab}/\mathbb Q)\), so
\(K_0\mathbb Q^{\rm ab}\subset K_0^{\rm ab}\subset F\).
Every automorphism fixing \(F\) therefore has cyclotomic character one.

For a CM field \(K\), its intrinsic conjugation satisfies
\(cr=rc_K\) for every embedding \(r:K\to\overline{\mathbb Q}\).
The equality follows from the total reality of \(K^+\), or from
Milne Proposition~1.4. Applying it to all CM fields shows
\(c\tau=\tau c\) on \(C\) for every \(\tau\in\operatorname{Gal}(C/\mathbb Q)\).
In \(L\), the signature \((2,1)\) makes \(c\) one transposition.
Number it \((12)\), leaving the real embeddings numbered \(3,4\).

The normal subgroup generated by \([g,(12)]\) in \(S_4\) is \(A_4\).
All these commutators are even, while \(g=(23)\) gives a three-cycle.
Its conjugates give all three-cycles, which generate \(A_4\).
Now \(M=L\cap C\) is Galois over \(\mathbb Q\), and the image of
\((12)\) is central in \(\operatorname{Gal}(M/\mathbb Q)\).
Thus \(M\subset K=L^{A_4}\).
The quadratic field \(K\) has nontrivial ordinary conjugation, because
\((12)\) is odd. It is imaginary quadratic and lies in \(C\).
Consequently
\[
 L\cap C=K,\qquad
 \operatorname{im}\bigl(\operatorname{Gal}(\overline{\mathbb Q}/C)
                          \to S_4\bigr)=A_4.
\]
For the image assertion, its fixed field in \(L\) is exactly \(L\cap C\);
finite Galois correspondence then identifies the image with
\(\operatorname{Gal}(L/K)\).

There is a second calculation of this same restriction map.
Milne's Remark~1.6 identifies
\(\operatorname{Gal}(\overline{\mathbb Q}/C)\) with the closed
subgroup generated by all \([g,c]\).
The identity
\[
 h[g,c]h^{-1}=[hg,c]\,[h,c]^{-1}
\]
shows directly that the generated subgroup is normal.
Its image in \(S_4\) is therefore the normal subgroup generated
by the commutators with \((12)\), already proved to be \(A_4\).
This gives the same surjection. In this description its closed
commutator subgroup fixes every \(K^{\rm ab}\): it lies in the
closed commutator subgroup of
\(\operatorname{Gal}(\overline{\mathbb Q}/K)\) for every CM \(K\).
Hence it fixes their compositum \(F\).
This proves the needed containment directly from the individual
maximal abelian extensions, alongside the restriction-product
proof that \(F/C\) is abelian.

Let \(H=\operatorname{Gal}(\overline{\mathbb Q}/C)\) and
\(N=\operatorname{Gal}(\overline{\mathbb Q}/F)\).
Since \(H/N=\operatorname{Gal}(F/C)\) is abelian, \([H,H]\subset N\).
The quotient \(A_4/V_4\) is cyclic, and the exact calculation
\[
 [(123),(124)]=(12)(34)
\]
uses the convention \([a,b]=aba^{-1}b^{-1}\).
Conjugates of this double transposition generate \(V_4\).
Thus \([A_4,A_4]=V_4\), and lifts through \(H\to A_4\) show
\(\operatorname{im}(N\to S_4)\supset V_4\).
In particular the commutator of lifts of \((123),(124)\)
is one \(\sigma\in N\) restricting to \((12)(34)\).

For the reverse inclusion set \(R=L^{V_4}\).
Then \(\operatorname{Gal}(R/K)=A_4/V_4=C_3\), so
\(R\subset K^{\rm ab}\subset F\).
Hence \(\operatorname{im}(N\to S_4)\subset V_4\).
We have proved both exact equalities
\[
 \operatorname{im}(N\to S_4)=V_4,\qquad L\cap F=R.
\]
The quotient \(S_4/V_4=S_3\) gives \([R:\mathbb Q]=6\).
The selected \(\sigma\) exchanges real embeddings \(3,4\).
This proves all field and lifting assertions for the general quartic.

One can also construct the lift from the exact field equality.
Restriction is an isomorphism
\[
 \operatorname{Gal}(LF/F)\longrightarrow\operatorname{Gal}(L/R)=V_4.
\]
It is injective because \(L,F\) generate \(LF\); its image has
fixed field \(L\cap F=R\), giving surjectivity.
In particular \([LF:F]=[L:R]=4\).
The multiplication map
\[
 \mu:L\otimes_R F\longrightarrow LF,\qquad
       a\otimes b\longmapsto ab
\]
is an isomorphism: its image is the finite-dimensional \(F\)-algebra
generated by \(L\), hence the field \(LF\), and both sides have
dimension four. If \(b_1,\ldots,b_4\) is an \(R\)-basis of \(L\),
the inverse sends the uniquely written element
\(\sum_i b_if_i\) to \(\sum_i b_i\otimes f_i\).
The element \(\tau=(12)(34)\) then has the extension
\[
 \mu(\tau\otimes1)\mu^{-1}:LF\longrightarrow LF
\]
with inverse \(\mu(\tau^{-1}\otimes1)\mu^{-1}\).
Extending it to the algebraic closure yields a second lift fixing
\(F\). Any two such algebraic-closure lifts with the same
restriction \(\tau\) differ by an element of
\(\operatorname{Gal}(\overline{\mathbb Q}/LF)\).
This is the exact relation between the commutator and compositum
constructions; equality of arbitrary chosen lifts is not assumed.

\emph{The precise CM input and the actual isomorphism.}
Fix this one \(\sigma\in N\). On the zero abelian variety use the
identity. For a positive-dimensional CM abelian variety
\(A/\overline{\mathbb Q}\), choose any CM
algebra \(E\) and type \(\Phi\).
Its reflex field \(E^*\) is CM even for a product algebra, by
Milne Proposition~1.18, so \(E^{*\rm ab}\subset F\).
The idele \(s=1\) has Artin image \(\sigma|_{E^{*\rm ab}}=1\),
and \(N_\Phi(1)=1\).
Milne Theorem~9.10 therefore supplies one global \(E\)-quasi-isogeny
\[
 a_A:A\longrightarrow{}^\sigma A,\qquad
 T_\ell(a_A)x=\sigma x
 \quad(x\in V_\ell A,\ \ell\ {\rm prime}).
\]
The right hand side preserves \(T_\ell A\) bijectively.
The primary theorem's quoted isogeny is an invertible rational
homomorphism, as defined on printed~23. Actual integrality follows next.

Write \(a_A=f/m\) with an algebraic homomorphism \(f\) and \(m>0\).
For every prime,
\(T_\ell(f)(T_\ell A)\subset mT_\ell({}^\sigma A)\).
For \(\ell^e\Vert m\), reduction
\(T_\ell A/\ell^eT_\ell A=A[\ell^e]\)
shows \(f\) kills \(A[\ell^e]\).
The primary decomposition of \(A[m]\) then shows \(f\) kills \(A[m]\).
In characteristic zero the finite group schemes are reduced, so this
pointwise assertion is the corresponding assertion of group-scheme maps.
The quotient map \([m]:A\to A=A/A[m]\) has the universal property for
homomorphisms constant on its kernel cosets.
It gives a unique actual homomorphism \(a_0\) with
\[
 f=a_0\circ[m],\qquad a_0=f/m=a_A
\]
in the rational Hom group.
This is also the exact divisibility assertion of Milne's2008 abelian
variety notes, Remark~8.12, printed~39.
The inverse quasi-isogeny acts as the inverse Galois transport on
each integral Tate module, so the same reasoning makes its inverse
an actual homomorphism \(b:{}^\sigma A\to A\).
Their composites equal the identities in rational Hom and therefore
in actual Hom: a homomorphism killed by an integer has connected image
in a finite group scheme and is zero.
Thus \(a_A\) is an actual algebraic isomorphism with inverse \(b\).

Here is a second, explicit lattice check of both maps.
For \(A(\mathbb C)=V/\Lambda\), the identification
\[
 \kappa_{\ell,A}:\Lambda\otimes\mathbb Z_\ell\longrightarrow T_\ell A,
 \qquad
 (\lambda_n\bmod\ell^n\Lambda)_n
   \longmapsto(\lambda_n/\ell^n\bmod\Lambda)_n
\]
is bijective, with inverse given by the identifications
\(\Lambda/\ell^n\Lambda\simeq A[\ell^n]\).
It is functorial for linear maps of complex tori.
The rational homomorphism \(a_A\) has a rational matrix between the
homology lattices. It and its inverse are integral at every prime.
An element of \(\mathbb Q\) integral in every \(\mathbb Z_\ell\) is
an integer: a prime in its reduced denominator contradicts that
valuation condition. Both matrices therefore have integer entries,
giving inverse lattice maps. The quotient argument already establishes
the algebraicity of the corresponding maps.

\emph{Faithfulness, homomorphisms, products and polarizations.}
A homomorphism \(h:A\to B\) is determined by one rational Tate action.
Its complex-linear lift induces an integer matrix on the homology
lattices. A zero Tate action makes the matrix zero over \(\mathbb Z_\ell\),
hence over \(\mathbb Z\); the lattice spans the real tangent space,
so the lift and \(h\) vanish. The same argument applies to rational
Hom groups using \(\mathbb Q\hookrightarrow\mathbb Q_\ell\).
It follows that \(a_A\) is independent of the auxiliary CM algebra
and type. For every homomorphism \(f:A\to B\), torsion naturality gives
\[
 ({}^\sigma f)a_A=a_Bf.
\]
Similarly \(a_{A\times B}=a_A\times a_B\).
For \(\tau,\sigma\) fixing \(F\), uniqueness also gives
\[
 a_A^{\tau\sigma}=a_{{}^\sigma A}^{\tau}\circ a_A^\sigma,\qquad a_A^1=1,
\]
by checking the two sides on each Tate module.
In particular, if the two field constructions give
\(\sigma_2=\delta\sigma_1\) with
\(\delta\in\operatorname{Gal}(\overline{\mathbb Q}/LF)\), their
actual algebraic maps are related by
\[
 a_A^{\sigma_2}
    =a_{{}^{\sigma_1}A}^{\delta}\circ a_A^{\sigma_1}.
\]
This gives their comparison morphism and its inverse from the
same composition rule, without identifying distinct lifts.

The Weil pairing
\(e_{\ell,A}:T_\ell A\times T_\ell A^\vee\to\mathbb Z_\ell(1)\)
is preserved by the same Galois transports since
\(\chi_{\rm cyc}(\sigma)=1\).
Thus the inverse dual of \(a_A\) has the required Tate action on the
dual variety, and faithfulness gives
\(a_{A^\vee}=(a_A^\vee)^{-1}\).
For every labelled polarization \(\lambda:A\to A^\vee\),
\[
 ({}^\sigma\lambda)a_A=a_{A^\vee}\lambda,\qquad
 a_A^\vee({}^\sigma\lambda)a_A=\lambda.
\]
This covers all polarizations, including any not compatible with the
chosen auxiliary CM algebra.
For a polarization whose Rosati involution induces conjugation on that
algebra, Milne Remark~9.11(c) separately gives the same multiplier
\(\chi_{\rm cyc}(\sigma)/N_{E^*/\mathbb Q}(1)=1\).
The universal Weil-pairing argument proves the complete labelled scope.

\emph{Integral Betti and finite-coefficient maps.}
For an abelian generator set
\[
 T_A=(a_A^{-1})^*:H^j(A(\mathbb C),\mathbb Z)
                 \longrightarrow H^j({}^\sigma A(\mathbb C),\mathbb Z).
\]
Its inverse is \(a_A^*\).
The actual algebraic isomorphisms preserve ordinary Hodge structures.
The cup-product map
\(\bigwedge^\bullet H^1(A,\mathbb Z)\to H^\bullet(A,\mathbb Z)\)
is an integral isomorphism for the real torus \(V/\Lambda\),
also stated by Milne Proposition~2.6.
The explicit \(\kappa_{\ell,A}\) identifies the degree-one completion
of \(T_A\) with the inverse dual of \(x\mapsto\sigma x\).
Exterior powers give this equality in every degree.
Under finite-coefficient Betti--\'etale comparison they are exactly
Galois transport.

For a finite \'etale scheme \(S\) use the geometric-point basis:
\[
 T_S(e_x)=e_{\sigma x},\qquad T_S^{-1}(e_y)=e_{\sigma^{-1}y}.
\]
These are inverse integral algebra maps with the stated completed action.
Products with Artin schemes give disjoint copies of the abelian factors;
use the same component permutations and the maps above.
For the empty finite \'etale scheme its groups are zero and the
unique zero-group map has the required inverse identity.
The Tate line has identity comparison, since all roots of unity are
fixed. Tensors use tensor maps. The dual of \(T:H\to H'\) uses
\[
 H^\vee\longrightarrow(H')^\vee,\qquad
 \varphi\longmapsto\varphi\circ T^{-1},
\]
whose inverse is precomposition with \(T\).

\emph{Every cycle class and correspondence operator.}
SGA~4 XVI4.1 compares finite-coefficient \'etale and classical
cohomology by the natural map of sites; it is compatible with
pullback, cup products and the Kummer sequences.
For a smooth codimension-\(r\) subvariety, its local purity class
is the product of the boundary classes of \(r\) normal coordinates.
For one coordinate \(z\), the cover \(u^n=z\) sends a positive normal
circle to \(\exp(2\pi i/n)\); its boundary is the positive Thom class
with values in \(\mu_n\).
Products of these classes give the class in
\(H_Z^{2r}(X,\mu_n^{\otimes r})\), with its prescribed orientation.
This is the local purity class of SGA~4 XVI3.7--3.10; XVI3.8.1 supplies
its base-change compatibility.

For a singular irreducible cycle \(Z\), its singular locus \(Y\)
has codimension at least \(r+1\) in the smooth ambient variety.
Purity and induction on a finite smooth stratification give
\(H_Y^j(X,\mathbb Z/n)=0\) for \(j<2r+2\).
The supported long exact sequence makes
\[
 H_Z^{2r}(X,\mu_n^{\otimes r})\longrightarrow
 H_{Z\setminus Y}^{2r}(X\setminus Y,\mu_n^{\otimes r})
\]
bijective. Its smooth local class therefore extends uniquely,
and comparison gives the classical cycle class.
This is the direct cycle construction and semi-purity argument of
Milne's \'etale notes, Lemma~23.1 and its continuation, with the
coefficient on \(H^0(Z\setminus Y)\) untwisted and the codimension
twist on the supported group.
Additivity treats all cycles. Base-field automorphisms preserve the
Kummer and supported constructions, so
\[
 G_{\sigma,X}(\operatorname{cl}(Z))=\operatorname{cl}({}^\sigma Z)
\]
in the correctly twisted \'etale group.

On each connected smooth projective component of dimension \(d\),
the top trace sends the class of a closed point to \(1\).
The local comparison just proved identifies that class with the
positively oriented topological point class; it identifies the traces.
The \'etale trace is base-change compatible by SGA~4 XVIII2.9;
on these connected components its point normalization is also
Milne's Theorem~24.1.
Proper pushforward is its Poincar\'e-dual adjoint to pullback.
For \(f:X^n\to Y^m\) proper it is the map
\[
 f_*:H^j(X,\mathbb Q_\ell(a))\longrightarrow
 H^{j+2(m-n)}(Y,\mathbb Q_\ell(a+m-n)),
\]
characterized by
\[
 \operatorname{Tr}_Y(f_*x\smile y)
       =\operatorname{Tr}_X(x\smile f^*y).
\]
The two products have respectively degree/twist \(2m,m\) and \(2n,n\).
The perfect pairings determine this map uniquely, proving compatibility
of pushforward with comparison and Galois transport.
For a product projection this also has the direct K\"unneth formula
\[
 (p_Y)_*(x\boxtimes y)
     =\operatorname{Tr}_X(x)\,y
\]
when \(x\) has top degree and the corresponding Tate twist;
it is zero for the other first-factor degrees.
Thus the adjoint formula and the product-trace construction
give precisely the same projection map used next.

Explicitly a codimension-\(r\) correspondence \(Z\subset X\times Y\),
where \(n=\dim X\) and \(q=r-n\), acts by
\[
 Z_*x=(p_Y)_*(\operatorname{cl}(Z)\smile p_X^*x)
       \in H^{j+2q}(Y,\mathbb Q_\ell(q)),
       \qquad x\in H^j(X,\mathbb Q_\ell).
\]
The pullback, class, cup and trace identities give
\(G_{\sigma,Y}Z_*=({}^\sigma Z)_*G_{\sigma,X}\).
Every Tate factor is the one specified above, with identity map for
our \(\sigma\).
Thus finite-coefficient comparison gives
\[
 T_YZ_*=({}^\sigma Z)_*T_X
\]
after \(\mathbb Q_\ell\)-extension.
Both sides are rational maps, so equality follows over \(\mathbb Q\)
from \(\mathbb Q\hookrightarrow\mathbb Q_\ell\).
For integral labelled operators both maps are integral and the same
injectivity proves the equality on the free lattices.
This includes arbitrary cycles on products with Artin factors;
no generation of these cycles by endomorphisms is asserted.

For a compatible rational projector \(p\) on \(H_{\mathbb Z}\), put
\(L_p=p(H_{\mathbb Q})\cap H_{\mathbb Z}\).
The relation \(Tp=({}^\sigma p)T\) gives
\(T(L_p)\subset L_{{}^\sigma p}\).
The integral inverse \(T^{-1}\) gives the reverse containment.
Thus \(T:L_p\to L_{{}^\sigma p}\) and its restricted inverse are
bijections. All tensor, dual, Tate and correspondence compatibilities
restrict with them. One \(\sigma\) has supplied one simultaneous
comparison on the whole diagram.

\emph{The two places and the real-conjugation obstruction.}
Let \(v\) be embedding \(3\) and \(w=\sigma v\) embedding \(4\).
For each \(k\)-object and \(k\)-arrow, applying \(v\) and then
\(\sigma\) gives precisely its \(w\)-base change, coefficient by
coefficient. The maps just constructed compare the requested functors.
These real embeddings are distinct complex places, because ordinary
conjugation fixes each one separately.

Choose \(b_0\in k\) with \(v(b_0)\ne w(b_0)\), and choose rational
\(q_0\) strictly between these two real numbers.
Then \(b=b_0-q_0\) has opposite signs at the two embeddings.
This gives explicitly the sign choice for which the A proof uses
weak approximation. It is nonzero and is not a square in \(k\),
because a square is nonnegative at both real embeddings.
Thus \(S=\operatorname{Spec}k(\sqrt b)\) is a degree-two finite
\'etale object.
At the positive place conjugation fixes both points; at the negative
place it exchanges them.
In the characteristic-function bases, the two operators are
\[
 I_2,\qquad\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
and have traces \(2,0\).
An intertwining isomorphism would make them similar, contradicting
these traces. This proves the universal A clause and the original E
clause. Both ordinary degree-zero Hodge structures have type \((0,0)\).

\emph{The displayed polynomial and the exact sextic resolvent.}
For \(f(x)=x^4-x-1\), reduction modulo two is \(x^4+x+1\).
Its values at \(0,1\) are nonzero and its remainder modulo the sole
irreducible quadratic \(x^2+x+1\) is \(1\).
Hence it is irreducible modulo two and over \(\mathbb Q\).
Modulo seven,
\[
 f(x)=(x-3)(x^3+3x^2+2x+5).
\]
The cubic values at \(0,1,\ldots,6\) are \(5,4,1,2,6,5,5\),
so it is irreducible; both factorizations are squarefree.
Frobenius at these good primes acts as a four-cycle and as a
three-cycle with one fixed point, respectively.
The Galois group's order divides24 and is divisible by~4 and~3,
so is12 or~24. An order12 subgroup has index two; the commutator
subgroup of \(S_4\) is \(A_4\), generated by three-cycles,
so its only index-two subgroup is \(A_4\), which has no four-cycle.
The group is \(S_4\).

The derivative \(4x^3-1\) has one real zero \(r>0\).
The polynomial decreases before \(r\), increases after it, and
\(f(r)=-3r/4-1<0\).
Its sign changes on \((-1,0)\) and \((1,2)\) give exactly two real
roots, one negative and one positive.
In the basis \(1,\alpha,\alpha^2,\alpha^3\), multiplication by
\(f'(\alpha)=4\alpha^3-1\) has matrix
\[
 \begin{pmatrix}
 -1&4&0&0\\0&3&4&0\\0&0&3&4\\4&0&0&3
 \end{pmatrix}.
\]
Its determinant is \(-27-256=-283\); this norm is the resultant
\(\operatorname{Res}(f,f')\), equal to the discriminant since
\((-1)^{4\cdot3/2}=1\).
Thus \(K=\mathbb Q(\sqrt{-283})\).

For roots \(a,b,c,d\), put
\(u_1=ab+cd,\ u_2=ac+bd,\ u_3=ad+bc\).
Their differences are
\[
 u_1-u_2=(a-d)(b-c),\quad
 u_1-u_3=(a-c)(b-d),\quad
 u_2-u_3=(a-b)(c-d),
\]
so the \(u_i\) are distinct.
If \(s_j\) are the elementary symmetric functions of the four roots,
expansion gives
\[
 \begin{split}
 \sum u_i&=s_2,\\
 \sum_{i<j}u_iu_j&=s_1s_3-4s_4,\\
 u_1u_2u_3&=s_1^2s_4+s_3^2-4s_2s_4.
 \end{split}
\]
Here \(s_1=s_2=0,s_3=1,s_4=-1\), giving \(u^3+4u-1\).
The action of \(S_4\) on pair-partitions is onto \(S_3\) with kernel
\(V_4\): the identity and three double transpositions fix all
partitions, while the images include a transposition and a three-cycle.
Since the \(u_i\) are distinct, their splitting field is precisely
\[
 \mathbb Q(u_1,u_2,u_3)=L^{V_4}=L\cap F_{\rm CM}.
\]
The cubic discriminant is \(-4\cdot4^3-27=-283\), in agreement with
the identified quadratic subfield.
There is a second group check using this same explicit resolvent.
Its only possible rational roots are \(1,-1\), and neither is a root,
so its three roots form a transitive Galois set. Thus the group order
is divisible by three. Irreducibility of the quartic makes its order
divisible by four, and the actual real conjugation is a transposition.
The order-twelve possibility \(A_4\) is again excluded. This gives
\(S_4\) directly from the partition map and the real signature,
retaining the separate good-prime factorization route above.
In this example the Artin sign witness is \(b=\alpha\).
\end{proof}

\emph{Exact residual full-diagram question.}
The transporter gives the unconditional equivalence between separation
of all complex places of every number field by its entire integral
diagram, and the equality of the Artin image of
\(\operatorname{Aut}^{\otimes}(\omega_{\mathbb Q,\mathbb Z})\) with
\(\{1,c\}\).
The identity and ordinary conjugation occur, with their corresponding
Tate maps. Explicitly, on a codimension-\(r\) cycle between \(X^n,Y\),
ordinary conjugation changes its fundamental class by \((-1)^r\)
and integration along \(X\) by \((-1)^n\). Thus
\(c_Y^*Z_*=(-1)^{r-n}Z_*c_X^*\); the Tate factor in the target
contributes the same sign and makes the full labelled arrow commute.
Products, units and duals have their functorial conjugation maps.
An image element differing from both differs from both on
one finite Galois subextension, after taking the compositum of the two
finite witnesses. The transporter there compares distinct complex
places. Conversely a comparison at distinct complex places gives a
restriction differing from both \(1,c\).
The quartic theorem supplies the displayed maps on its whole CM--Artin
diagram. It supplies no extension of those maps to all smooth projective
objects. The full-diagram image equality remains unproved here, as
in the original source.

\emph{Exact positive and failing lattice controls.}
On \(\mathbb Z^2\), the shear
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 U^{-1}=\begin{pmatrix}1&-1\\0&1\end{pmatrix}
\]
is an integral inverse pair and preserves
\(J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
The rational projector
\[
 p=\tfrac12\begin{pmatrix}1&1\\1&1\end{pmatrix}
\]
has intersection lattice \(\mathbb Z(1,1)\);
\(UpU^{-1}=\left(\begin{smallmatrix}1&0\\1/2&0\end{smallmatrix}\right)\)
has intersection lattice \(\mathbb Z(2,1)\).
Both generators are primitive, and \(U,U^{-1}\) carry them to
one another. In contrast, multiplication by \(2\) has rational
inverse \(\tfrac12 I_2\), whose entries fail integrality in
\(\mathbb Z_2\). It sends the first-coordinate projector lattice
to \(2\mathbb Z(1,0)\), while the conjugate projector still has
intersection lattice \(\mathbb Z(1,0)\); the missing primitive
generator has inverse image \((1/2,0)\).
These explicit maps test the exact integral-inverse hypothesis.
Likewise the two Artin conjugation matrices above have the displayed
trace obstruction, while the identity embedding gives the identity
permutation, identity CM maps and identity Tate map.

\subsection{Finite integral diagrams in an arithmetic isogeny class}
\label{sec:isogeny-skeleton}

\begin{proposition}[A finite fixed-field isogeny diagram]
\label{prop:isogeny-skeleton}
Let \(A/k\) be an abelian variety over a number field. In the category
\(\mathcal I_k(A)\) of abelian varieties \(k\)-isogenous to \(A\), with
\(k\)-homomorphisms, there is a finite labelled diagram such that
restriction to it bijects natural integral \(H_1\) comparisons at any
two embeddings with comparisons on that finite diagram.
An integral comparison consists of isomorphisms of the first singular
homology lattices after the two embeddings, commuting with the
labelled \(k\)-homomorphisms. One finite diagram serves every pair of
embeddings of the fixed field \(k\), including equal embeddings and
the zero-dimensional abelian variety.
If the arithmetic isogeny class has \(s\) distinct \(k\)-isomorphism
classes and \(g=\dim A\), a diagram with \(s\) vertices and at most
\(4g^2s^2\) labelled arrows suffices.
\end{proposition}
\sourcecredit{The precise arithmetic finiteness input is Faltings's Finiteness~I, stated and given an isogeny-estimate treatment by \citet[Introduction, p.~1; \S7, pp.~10--11]{PeriodMasserWustholz1991}. Complex uniformization is \citet[Proposition~2.1, pp.~10--11]{PeriodMilneAV2008}; the Hom finite-generation statement also appears in \citet[Theorem~10.15, pp.~49--50]{PeriodMilneAV2008}, while its required characteristic-zero case is proved directly below.}

\emph{The fixed arithmetic input.}
For a fixed \(A/k\), Finiteness~I gives finitely many
\(k\)-isomorphism classes of abelian varieties over \(k\)
that are \(k\)-isogenous to \(A\).
We use exactly this established ground-field statement.
It supplies actual \(k\)-isomorphisms to representatives.
The rest of the proof constructs the comparison and its inverse.
The finite labelled diagram is its finite list of vertices and
specified arrows; the displayed linear-combination and composition
identities impose all the required homomorphism equations.

\begin{proof}
\label{proof:isogeny-skeleton}

For every embedding \(u:k\hookrightarrow\mathbb C\), put
\[
 F_u(B)=H_1(B_u(\mathbb C),\mathbb Z),\qquad
 F_u(f)=H_1(f_u).
\]

\emph{The analytic maps on integral homology.}
Fix one embedding \(u:k\hookrightarrow\mathbb C\) for this step.
For a complex abelian variety \(B_u\), write
\[
 V_B=\operatorname{Lie}(B_u(\mathbb C)),\qquad
 L_B=\ker(\exp_B:V_B\longrightarrow B_u(\mathbb C)).
\]
The usual complex Lie-group exponential is onto, is locally
invertible, and has full lattice kernel. The surjectivity follows
because its image is an open subgroup of the connected group;
its complement is a union of open cosets. Local invertibility
makes the kernel discrete. Compactness of \(B_u(\mathbb C)\)
forces that discrete lattice to span the underlying real vector
space. Thus \(L_B\) is free of rank \(2\dim B\).

The exact map from the lattice to first homology is
\[
 \vartheta_B:L_B\longrightarrow H_1(B_u(\mathbb C),\mathbb Z),
 \qquad
 \lambda\longmapsto
 [\,t\longmapsto\exp_B(t\lambda)\,].
\]
The inverse sends a based loop to the endpoint of its lift to
\(V_B\) starting at zero. Lifting a homotopy keeps that endpoint
fixed because it lies in the discrete set \(L_B\). Concatenating
loops adds endpoints. The universal covering \(V_B\) is contractible,
so these maps first give inverse isomorphisms
\(L_B\simeq\pi_1(B_u(\mathbb C),0)\). This fundamental group is
abelian, and the degree-one Hurewicz map then gives the displayed
inverse isomorphisms with \(H_1\). These descriptions also prove
that changing a representing based loop does not change the inverse.

A \(k\)-homomorphism \(f:B\to C\) gives a complex-linear derivative
\(df_0:V_B\to V_C\). The exponential identity
\[
 f_u\exp_B=\exp_C\,df_0
\]
follows from uniqueness of the one-parameter subgroup with that
derivative. It implies \(df_0(L_B)\subset L_C\) and
\[
 F_u(f)\,\vartheta_B=\vartheta_C\,df_0|_{L_B}.
\]
Consequently \(F_u(f+g)=F_u(f)+F_u(g)\), because the derivative of
the pointwise sum is \(df_0+dg_0\). The formula also gives
\(F_u(nf)=nF_u(f)\), preserves identities and compositions, and
takes actual isomorphisms to integral isomorphisms with the
homology of their actual inverse.

If \(F_u(f)=0\), then \(df_0\) vanishes on \(L_B\). A full lattice
spans \(V_B\) over \(\mathbb R\), so \(df_0=0\). Surjectivity of
\(\exp_B\) now gives \(f_u=0\). Base change from \(k\) to
\(\mathbb C\) is faithful on scheme morphisms: equality may be
checked after this faithfully flat extension, or on affine
coordinate functions after tensoring an injective \(k\)-vector
space map. Hence \(f=0\). We have proved an injective additive map
\[
 \operatorname{Hom}_k(B,C)
 \hookrightarrow
 \operatorname{Hom}_{\mathbb Z}(F_u(B),F_u(C)).
\]

\emph{Integral Hom bases, including their finite rank.}
The last target group is free of rank \(4\dim B\dim C\).
For completeness every subgroup \(M\subset\mathbb Z^N\) is free
of rank at most \(N\) and finitely generated. Induct on \(N\).
The first-coordinate image is \(d\mathbb Z\). If it is zero,
use the induction hypothesis in the last \(N-1\) coordinates.
If \(d>0\), choose \(m_0\in M\) with first coordinate \(d\).
Every \(m\in M\) has a unique decomposition
\[
 m=a m_0+m',\qquad a\in\mathbb Z,\quad
 m'\in M\cap(\{0\}\times\mathbb Z^{N-1}),
\]
where \(a\) is its first coordinate divided by \(d\).
This splits \(M\) as the direct sum of \(\mathbb Zm_0\) and
the indicated kernel. The induction supplies an integral basis.
The case \(N=0\) has only the zero subgroup.

Finiteness I supplies representatives \(B_1,\ldots,B_s\), with
one representative for each \(k\)-isomorphism class. Put \(g=\dim A\);
every \(B_i\) has dimension \(g\), since a finite surjective morphism
preserves dimension. For every ordered pair \(i,j\), choose a
\(\mathbb Z\)-basis
\[
 f_{ij,1},\ldots,f_{ij,r_{ij}}
       \quad\text{of }\operatorname{Hom}_k(B_i,B_j).
\]
The empty basis is allowed. Take as \(D\) the vertices \(B_i\)
and these labelled \(k\)-homomorphisms. Then
\[
 \#\operatorname{arrows}(D)=\sum_{i,j}r_{ij}
             \leq 4g^2s^2.
\]
Only the proof that these groups have finite bases used the
auxiliary embedding \(u\). Each chosen arrow is a homomorphism
over \(k\), so the resulting finite diagram serves every \(v,w\).

The comparison equations for its arrows imply the equation for
every integral linear combination: if
\(h=\sum_a n_a f_{ij,a}\), then
\[
 T_jF_v(h)
  =\sum_a n_a T_jF_v(f_{ij,a})
  =\sum_a n_a F_w(f_{ij,a})T_i
  =F_w(h)T_i.
\]
For a composite of listed arrows the same equation follows by
successive substitution; the identity equation is automatic.
Thus the finite list carries exactly the equations for all
homomorphisms between its representatives, with the explicit
linear-combination passage just proved.

\emph{The extension map and its actual inverse components.}
Let \(T=(T_i)\) be a comparison on \(D\).
For each object \(B\), its representative index \(i(B)\) is
uniquely determined by its \(k\)-isomorphism class. Choose an
actual \(k\)-isomorphism
\[
 b_B:B\xrightarrow{\sim} B_{i(B)}
\]
and take \(b_{B_i}=\operatorname{id}_{B_i}\).
Define \(S_{v,w}(T)\) at \(B\) by
\begin{equation}
\label{eq:isogeny-skeleton-extension}
S_{v,w}(T)_B=F_w(b_B)^{-1}T_{i(B)}F_v(b_B).
\end{equation}
This is an integral lattice isomorphism; its inverse is precisely
\begin{equation}
\label{eq:isogeny-skeleton-inverse}
F_v(b_B)^{-1}T_{i(B)}^{-1}F_w(b_B).
\end{equation}
Multiplying \eqref{eq:isogeny-skeleton-extension} by \eqref{eq:isogeny-skeleton-inverse} in either order gives the appropriate
identity, by cancelling the adjacent actual inverse maps.

Let \(b'_B=a b_B\) be another choice, so
\(a=b'_Bb_B^{-1}\in\operatorname{Aut}_k(B_i)\).
The integral Hom basis gives
\[
 T_iF_v(a)=F_w(a)T_i.
\]
It follows, with every factor retained, that
\[
 \begin{split}
 F_w(b'_B)^{-1}T_iF_v(b'_B)
 &=F_w(b_B)^{-1}F_w(a)^{-1}T_iF_v(a)F_v(b_B)\\
 &=F_w(b_B)^{-1}T_iF_v(b_B).
 \end{split}
\]
Thus \eqref{eq:isogeny-skeleton-extension} does not depend on the chosen isomorphism.
One can equivalently choose \(c_B=b_B^{-1}:B_i\to B\);
then the same map is \(F_w(c_B)T_iF_v(c_B)^{-1}\).
These two orientations are related by actual inversion of \(b_B\).

For an arbitrary \(k\)-homomorphism \(f:B\to C\), put
\[
 h=b_C f b_B^{-1}:B_{i(B)}\longrightarrow B_{i(C)}.
\]
It belongs to the Hom group whose entire integral basis was
labelled. The equation for \(h\) gives
\[
 \begin{split}
 S(T)_CF_v(f)
 &=F_w(b_C)^{-1}T_{i(C)}F_v(b_Cf)\\
 &=F_w(b_C)^{-1}T_{i(C)}F_v(h)F_v(b_B)\\
 &=F_w(b_C)^{-1}F_w(h)T_{i(B)}F_v(b_B)\\
 &=F_w(f)F_w(b_B)^{-1}T_{i(B)}F_v(b_B)
  =F_w(f)S(T)_B.
 \end{split}
\]
Hence \eqref{eq:isogeny-skeleton-extension} is a natural comparison on all of \(\mathcal I_k(A)\).
Its componentwise inverse is natural as well: multiply this
equation by the two inverse comparison components.

\emph{Both inverse identities for restriction.}
Since \(b_{B_i}=\operatorname{id}\), restricting \eqref{eq:isogeny-skeleton-extension} to the
representatives gives exactly \(T_i\). Thus \(R_{v,w}S_{v,w}\)
is the identity on the finite-diagram comparison set.

Conversely, let \(U\) be any natural comparison on the whole
category. Naturality for the actual isomorphism \(b_B\) says
\[
 U_iF_v(b_B)=F_w(b_B)U_B.
\]
Solving this equality gives
\(U_B=F_w(b_B)^{-1}U_iF_v(b_B)\), which is precisely \eqref{eq:isogeny-skeleton-extension}
applied to \(R_{v,w}(U)\). Therefore \(S_{v,w}R_{v,w}\) is
the identity on the whole natural-comparison set. Both injectivity
and surjectivity hold without an assumed existence of a comparison.

\emph{Changes of bases and representatives.}
Replacing an integral basis of one Hom group by another multiplies
its ordered basis by a unimodular integral matrix. The arrow
equations for the new basis are the corresponding integral linear
combinations of the old equations, and the inverse unimodular
matrix gives the reverse implication. Thus the identity map on
vertexwise tuples is the exact bijection between the two resulting
comparison sets.

For another representative list \(C_j\), choose the matching
permutation \(\pi\) and actual \(k\)-isomorphisms
\(q_i:B_i\to C_{\pi(i)}\). The map on finite comparison tuples is
\[
  T'_{\pi(i)}=F_w(q_i)T_iF_v(q_i)^{-1}.
\]
Its inverse uses \(q_i^{-1}\). Conjugating any labelled arrow
between the \(C_j\) by the \(q_i\) yields an integral linear
combination of the original Hom basis, so both tuples satisfy
their respective full labelled equations. The two displayed
maps compose to the identity, and \eqref{eq:isogeny-skeleton-extension} shows that the resulting
whole-category comparison is unchanged.

\emph{Uniformity, composition and zero dimension.}
For embeddings \(v,w,z\), formula \eqref{eq:isogeny-skeleton-extension} satisfies
\[
 S_{w,z}(U)_B S_{v,w}(T)_B
 =F_z(b_B)^{-1}U_iT_iF_v(b_B)
 =S_{v,z}(UT)_B.
\]
It also carries identities to identities and inverses to inverses.
The restriction maps have the same properties. Hence the set
bijections are compatible with the complete comparison groupoid
on all embeddings, with the displayed maps proving the assertion.

If \(g=0\), an abelian variety is a geometrically connected
zero-dimensional proper smooth group scheme, so its identity
section identifies it with \(\operatorname{Spec}k\).
There is one \(k\)-isomorphism class, \(s=1\), and its \(H_1\)
is zero. The Hom group is zero and the diagram may have no
labelled arrows. Each comparison set is a singleton, consisting
of the unique isomorphism of the zero lattice, and both maps
are the identity on this singleton. Equal embeddings in arbitrary
dimension likewise include their identity comparison. This
completes every original quantifier and edge case.
\end{proof}

\emph{A label that cannot be omitted without checking its equation.}
Take the CM elliptic curve \(E:y^2=x^3-x\) over \(\mathbb Q(i)\),
with automorphism
$\iota:(x,y)\mapsto(-x,iy)$. The period lattice is a torsion-free rank-one module over the
Euclidean ring \(\mathbb Z[i]\), and hence has basis
\((\Omega,i\Omega)\) as an abelian group. In that basis,
\[
 J=\iota_*=
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
The integral isomorphism $ S=\operatorname{diag}(1,-1)$ at one
vertex satisfies $ SJ=-JS\ne JS $. It is a tuple on the diagram
with that vertex and only its identity arrow, but fails the
$\iota $ equation. Conversely $1$ and $ J $ themselves commute with
$ J $ and give positive controls. The finite diagram in the
proof includes enough homomorphisms to generate this equation.
This example tests the role of the labels without asserting
that every proper sublist must fail.

There is also an exact integrality control for the extension formula. On the
product of two copies of that elliptic curve, the isogeny
$([2],1)$ has homology matrix
$ D=\operatorname{diag}(2I_2,I_2)$. Conjugating the integral
factor-swap matrix by $ D $ gives blocks $2I_2$ and $\tfrac12I_2$.
Thus this conjugation does not have integral entries. The extension formula in the proof uses a genuine $ k $-isomorphism and has the explicit
integral inverse displayed there; it makes no inference of integral
conjugation from the existence of an isogeny alone.

\subsection{Multiplicity coordinates for homomorphisms}
\label{corr:av-hom-multiplicities}
\sourcecredit{The local display is in
\citet[Theorem~10.15, proof on p.~50]{PeriodMilneAV2008}.
Theorem~10.15 and its preceding simple-factor argument retain
their stated scopes.}

The first paragraph on printed p.~50 of Milne's \emph{Abelian Varieties},
version~2.0, 16 March 2008, continues the proof of Theorem~10.15.
It chooses isogenies
\[
 P=\prod_i A_i^{r_i}\xrightarrow{u}A,
 \qquad B\xrightarrow{v}Q=\prod_j B_j^{s_j},
\]
with simple factors, but then displays an injection whose target
is $\prod_{i,j}\operatorname{Hom}(A_i,B_j)$, without the indicated
multiplicity coordinates. The actual component map has target
\begin{equation}
\label{eq:av-hom-matrix-target}
\mathcal M=\prod_{i,j}
 \operatorname{Mat}_{s_j\times r_i}
       \bigl(\operatorname{Hom}(A_i,B_j)\bigr).
\end{equation}
All Hom groups below are over the same base field as the isogenies.
We construct the component map, its rational inverse and its
integral inverse on its image. We also give the finite-rank
counterexample to the displayed smaller target.

\emph{The product decomposition and its exact inverse.}
For each copy of $ A_i $, denote its inclusion into $ P $ by
$\iota_{i\alpha}$ and projection by $\pi_{i\alpha}$,
$1\leq\alpha\leq r_i $. For copies of $ B_j $ use
$\jmath_{j\beta}$ and $\rho_{j\beta}$,
$1\leq\beta\leq s_j $. The biproduct identities of group
homomorphisms are
\[
 \sum_{i,\alpha}\iota_{i\alpha}\pi_{i\alpha}=1_P,
 \qquad
 \sum_{j,\beta}\jmath_{j\beta}\rho_{j\beta}=1_Q,
\]
and the projection-inclusion composite is the identity on the
same copy and zero on different copies. These equations follow
coordinate by coordinate from the actual product group laws.

For $ h:P\to Q $ define
\[
 \Phi(h)_{j\beta,i\alpha}
      =\rho_{j\beta}h\iota_{i\alpha}.
\]
For any rectangular collection $ m=(m_{j\beta,i\alpha})$ in \eqref{eq:av-hom-matrix-target},
put
\[
 \Psi(m)=\sum_{i,j,\alpha,\beta}
      \jmath_{j\beta}m_{j\beta,i\alpha}\pi_{i\alpha}.
\]
Projection onto one row and inclusion from one column cancel
all other summands, giving $\Phi\Psi(m)=m $. Summing the two
biproduct identities gives $\Psi\Phi(h)=h $. Thus $\Phi $ and
$\Psi $ are actual inverse isomorphisms of abelian groups,
with all repeated copies present.

\emph{Conjugation by the two isogenies.}
The correct injective map in the source proof is
\begin{equation}
\label{eq:av-hom-multiplicity-map}
\Theta:\operatorname{Hom}(A,B)\longrightarrow\mathcal M,
 \qquad f\longmapsto\Phi(vfu).
\end{equation}
For an isogeny one can choose an integral quasi-inverse:
there are homomorphisms $ u':A\to P $, $ v':Q\to B $ and positive
integers $ N,M $ such that
\begin{equation}
\label{eq:av-hom-integral-quasi-inverses}
u'u=[N]_P,\quad uu'=[N]_A,\qquad
 v'v=[M]_B,\quad vv'=[M]_Q.
\end{equation}
This is the standard isogeny-inversion property; its construction
factors multiplication by an integer annihilating the finite
kernel through the isogeny quotient. Both integers and quotient
homomorphisms are over the stated base field.

Homomorphism groups of abelian varieties are torsion-free.
Indeed, $[n]f=0$ makes $ f $ factor through the finite group
scheme $ B[n]$. After algebraic closure its source is connected
and reduced, so its image in this finite scheme is one reduced
point; the identity section forces that point to be the identity.
The map is zero after a faithfully flat field extension, hence
zero before it. This argument includes positive characteristic;
no derivative test is being used for this fact.

If $\Theta(f)=0$, then $\Psi\Phi(vfu)=vfu=0$. Composing with
$ v'$ and $ u'$ gives $[MN]f=0$, so $ f=0$. This proves injectivity
without discarding a multiplicity.
The direct geometric argument gives the same conclusion:
\(vfu=0\) places the connected image of \(fu\) in the finite
kernel of \(v\). After algebraic closure, the reduced connected
image is the identity point; descent gives \(fu=0\), and the
surjectivity of \(u\) gives \(f=0\).
Thus the connected-image and torsion-free quasi-inverse arguments
prove the injectivity of the same displayed morphism. On rational Hom groups the
inverse is explicitly
\begin{equation}
\label{eq:av-hom-rational-inverse}
\Theta_{\mathbb Q}^{-1}(m)
       =\frac1{MN}\,v'\Psi(m)u'.
\end{equation}
For $ m=\Theta(f)$, the right side equals $ f $ by \eqref{eq:av-hom-integral-quasi-inverses}. Conversely
\[
 v\left(\frac1{MN}v'\Psi(m)u'\right)u=\Psi(m),
\]
so applying $\Phi $ gives $ m $. Thus \eqref{eq:av-hom-rational-inverse} is the inverse on the
whole rational target. On the integral image of \eqref{eq:av-hom-multiplicity-map} it has
integral value and is the inverse there, with no assertion
that every integral rectangular collection has an integral
preimage. The integral-image condition is exactly that the
rational expression \eqref{eq:av-hom-rational-inverse} belongs to $\operatorname{Hom}(A,B)$.
Changing the chosen quasi-inverses gives the same rational
inverse because the two maps have already been proved inverse
to the same $\Theta_{\mathbb Q}$.

\emph{The multiplicity test and the surviving finiteness proof.}
Take a complex elliptic curve $ E $ and $ A=B=E^2$. The legal
source decompositions have one simple type on each side,
$ r_1=s_1=2$, and $ u=v=1$. The preceding explicit maps give
\[
 \operatorname{Hom}(E^2,E^2)
       \simeq\operatorname{Mat}_2(\operatorname{End}(E)).
\]
The group $ R=\operatorname{End}(E)$ is a nonzero finite-rank
free abelian group. One direct proof embeds it faithfully into
$\operatorname{End}_{\mathbb Z}H_1(E,\mathbb Z)\simeq M_2(\mathbb Z)$
by the period argument in the finite-diagram proof; the subgroup
argument there proves finite generation, and $1_E\ne0$ gives
positive rank $ t $. Consequently the source has rank $4t $ and
the printed target with one factor $\operatorname{Hom}(E,E)$
has rank $ t $. No additive injection can have these ranks:
tensoring such an injection with the flat module $\mathbb Q $
would inject a $4t $-dimensional vector space into a $ t $-dimensional
one. The correct matrix target and both inverse block maps
above retain all $4t $ coordinates. For the case $ r_i=s_j=1$
for every index, the matrix target is literally the source's
printed product, providing the positive no-repetition control.

Every factor $\operatorname{Hom}(A_i,B_j)$ in \eqref{eq:av-hom-matrix-target} is zero for
nonisogenous simple factors. For isogenous factors an isogeny
$ B_j\to A_i $ gives an injection into $\operatorname{End}(A_i)$:
postcomposition is injective by the same torsion-free/quasi-inverse
argument. The preceding simple-factor argument in the source
has established finite generation of that endomorphism group.
Its subgroups and their finite matrix powers are finitely
generated. The injection \eqref{eq:av-hom-multiplicity-map} into their finite product therefore
gives the intended finite-generation conclusion for
$\operatorname{Hom}(A,B)$. The local repair inserts exactly the
multiplicity coordinates required by the source decomposition;
it preserves Theorem~10.15 and the already established simple-case
proof at their stated scopes.

\subsection{The target of an isogeny factorization}
\label{corr:av-isogeny-factorization-target}
\sourcecredit{The local display is
\citet[Remark~8.6, p.~36]{PeriodMilneAV2008}.
The finite-flat and degree inputs are
Proposition~7.1 and Theorem~7.2 on pp.~32--33;
the precise descent input is \citet[Tag~023Q]{Stacks}.

}

The full displayed data in the source are an isogeny
\(\alpha:A\longrightarrow B\), the inclusion
\(\ker(\alpha)\subset A_n\), and the diagram and conclusions
\[
 \begin{gathered}
 A\xrightarrow{\alpha}B\xrightarrow{\beta}C,
 \qquad \beta\circ\alpha=n,\\
 \deg(\alpha)\deg(\beta)=n^{2g}.
 \end{gathered}
\]
Here the preceding section defines \(n_A:A\to A\);
\(n>0\), \(A_n=\ker(n_A)\), and \(g=\dim A\).
No object \(C\) has been supplied in the remark.
Its explanatory sentence invokes the quotient by \(\ker(\alpha)\).

The well-typed factorization, with the full numerical conclusion, is
\begin{equation}\label{eq:av-factorization-target}
 \begin{gathered}
 A\xrightarrow{\alpha}B\xrightarrow{\beta}A,\qquad
 \beta\alpha=[n]_A,\quad\alpha\beta=[n]_B,\\
 \deg(\alpha)\deg(\beta)=n^{2g}.
 \end{gathered}
\end{equation}
It is multiplication by \(n\) that factors through \(\alpha\).
Here is a proof retaining the subgroup-scheme scope of the source.

Put \(K=\ker(\alpha)\). By Proposition~7.1, \(\alpha\) is finite,
faithfully flat and surjective. There are inverse scheme morphisms
\[
 A\times K\longrightarrow A\times_B A,\quad
 (a,h)\longmapsto(a,a+h),
 \qquad
 (a,a')\longmapsto(a,a'-a).
\]
Their composites are \((a,h)\mapsto(a,h)\) and
\((a,a')\mapsto(a,a')\), by the group identities.
The second component of the inverse belongs to \(K\) because
\(\alpha(a'-a)=0\).
These formulas hold on points over every test scheme, so they also
describe a possibly nonreduced kernel.

The two pullbacks of \([n]_A\) to \(A\times_B A\) agree:
on \(A\times K\) they are \([n]a\) and
\([n](a+h)=[n]a+[n]h=[n]a\).
Descent of morphisms along the faithfully flat cover \(\alpha\)
(\cite[Tag~023Q]{Stacks}) therefore gives a unique morphism
\(\beta:B\to A\) satisfying
\(\beta\alpha=[n]_A\).
Equivalently this is the quotient universal property invoked in
the source, now with its target specified.
The equality
\[
 \beta m_B(\alpha\times\alpha)
 =[n]_A m_A
 =m_A([n]_A\times[n]_A)
 =m_A(\beta\times\beta)(\alpha\times\alpha)
\]
and descent along \(\alpha\times\alpha\) show that \(\beta\) is a
homomorphism; its value at zero is zero.
Furthermore,
\[
 (\alpha\beta)\alpha
 =\alpha[n]_A
 =[n]_B\alpha.
\]
Cancellation of the faithfully flat cover \(\alpha\) gives the
second composite in \eqref{eq:av-factorization-target}.

The first composite makes \(\beta\) surjective, since \([n]_A\)
is surjective. The second composite gives
\(\ker(\beta)\subset B[n]\) as subgroup schemes.
Thus \(\ker(\beta)\) is finite and \(\beta\) is an isogeny.
The ranks of finite flat maps multiply under composition; Theorem~7.2
gives \(\deg[n]_A=n^{2g}\). This proves the degree formula.
The source's degree assertion survives with the displayed target repaired.
In the rational Hom groups the map \(\beta/n\) is the inverse of
\(\alpha\), since the two products in
\eqref{eq:av-factorization-target}, divided by \(n\), are identities.
For the explicit case \(\alpha=1_A\), the construction gives
\(\beta=[n]_A\); for \(\alpha=[n]_A\), it gives \(\beta=1_A\).
When \(n=1\), both integral composites are identities.
No identification between an unspecified \(C\) and \(A\) is presumed.

\subsection{The target of a Poincar\'e classifying map}
\label{corr:av-dual-family-target}
\sourcecredit{The universal-property paragraph on printed p.~37
of \citet{PeriodMilneAV2008} supplies the displayed family and
classifying arrow; Remark~8.7(c) supplies the correctly typed
Hom-set formulation on the same page.

The local correction concerns the arrow in the definition.}

The source first supplies a pair \((A^\vee,\mathcal P)\), where
\(\mathcal P\) is a line bundle on \(A\times A^\vee\).
It imposes
\[
 \mathcal P|_{A\times\{b\}}\in\operatorname{Pic}^0(A_{k(b)})
 \quad\text{for every }b,\qquad
 \mathcal P|_{\{0\}\times A^\vee}\simeq\mathcal O_{A^\vee}.
\]
Its universal-property paragraph allows every variety \(T/k\)
and every line bundle \(\mathcal L\) on \(A\times T\) with
\[
 \mathcal L|_{A\times\{t\}}\in\operatorname{Pic}^0(A_{k(t)})
 \quad\text{for every }t,\qquad
 \mathcal L|_{\{0\}\times T}\simeq\mathcal O_T.
\]
The printed classifying arrow is \(\alpha:T\to A\), together with
\((1\times\alpha)^*\mathcal P\simeq\mathcal L\).
With the displayed domain of \(\mathcal P\), that arrow must instead be
\begin{equation}\label{eq:av-dual-family-target}
 \alpha:T\longrightarrow A^\vee,\qquad
 \operatorname{id}_A\times\alpha:
 A\times T\longrightarrow A\times A^\vee.
\end{equation}
The product map in \eqref{eq:av-dual-family-target} is the map used in the family pullback below.

The correction is forced by the domain of the pullback.
No morphism \(A\to A^\vee\), polarization, or identification of those
objects occurs among the data.

For precision, let \(\mathscr F_A(T)\) be the isomorphism classes
of exactly the bundles just described.
The representing universal property is the natural bijection
\[
 \Theta_T:\operatorname{Hom}_k(T,A^\vee)\longrightarrow
 \mathscr F_A(T),\qquad
 f\longmapsto[(\operatorname{id}_A\times f)^*\mathcal P].
\]
Its inverse sends a family to its unique classifying morphism.
On a geometric point \(t:\operatorname{Spec}K\to T\), its value is
\([(\operatorname{id}_A\times t)^*\mathcal L]\in
  \operatorname{Pic}^0(A_K)\).
For \(u:T'\to T\), the precise naturality equation is
\[
 (\operatorname{id}_A\times u)^*
    (\operatorname{id}_A\times f)^*\mathcal P
 =(\operatorname{id}_A\times(fu))^*\mathcal P.
\]
The two inverse identities are the uniqueness and existence clauses
of representability, rather than a new existence assertion.
Remark~8.7(c) on the same page already prints this
\(\operatorname{Hom}(T,A^\vee)\) formulation.

The comparison between two representing pairs is also explicit.
For another pair \((D,\mathcal Q)\), let \(f:D\to A^\vee\)
classify \(\mathcal Q\), and let \(g:A^\vee\to D\)
classify \(\mathcal P\). Then
\[
 (\operatorname{id}_A\times f)^*\mathcal P\simeq\mathcal Q,
 \qquad
 (\operatorname{id}_A\times g)^*\mathcal Q\simeq\mathcal P.
\]
Consequently \(fg\) and \(\operatorname{id}_{A^\vee}\)
classify the same family \(\mathcal P\), and \(gf\) and
\(\operatorname{id}_D\) classify the same family \(\mathcal Q\).
Uniqueness gives \(fg=\operatorname{id}_{A^\vee}\) and
\(gf=\operatorname{id}_D\).
This is the actual isomorphism between representing objects.
It supplies no unchosen identification \(A\simeq A^\vee\).

\subsection{The coefficient ring for a finite quotient}
\label{corr:av-invariant-coefficient-ring}
\sourcecredit{The affine-quotient setup and the repeated ring
letter occur in \citet[Remark~8.11(b), p.~38]{PeriodMilneAV2008}.
The printed self-module
assertion is retained as a true tautology; the proof supplies
the coefficient ring required by the specified quotient map.}

The source has an affine variety \(V=\operatorname{Specm}R\)
over an algebraically closed field \(k\), a finite group \(G\)
acting by \(k\)-automorphisms, and the proposed quotient
\[
 S=R^G,\qquad W=\operatorname{Specm}S.
\]
Its phrase \emph{\(R\) is a finite \(R\)-algebra} is true for every
ring, generated as a module over itself by \(1\).
It does not establish finiteness of the quotient map associated
with \(S\hookrightarrow R\).
The required statement is that \(R\) is a finite \(S\)-module.

Write \(R=k[r_1,\ldots,r_d]\).
For each \(r\in R\), the polynomial
\[
 Q_r(T)=\prod_{g\in G}(T-g(r))
\]
is monic, has root \(r\), and has every coefficient in \(S\):
an element of \(G\) permutes its factors.
In particular each \(r_i\) is integral over \(S\), of degree
at most \(|G|\), and \(R=S[r_1,\ldots,r_d]\).
Repeatedly replacing powers \(r_i^{|G|}\) by the lower powers
given by \(Q_{r_i}(r_i)=0\) expresses every element of \(R\)
as an \(S\)-linear combination of
\[
 r_1^{e_1}\cdots r_d^{e_d},
 \qquad 0\le e_i<|G|.
\]
In particular the actual \(S\)-linear map
\[
 S^{\{0,\ldots,|G|-1\}^{d}}\longrightarrow R,\qquad
 (a_{\mathbf e})\longmapsto
     \sum_{\mathbf e}a_{\mathbf e}r_1^{e_1}\cdots r_d^{e_d}
\]
is surjective. No linear independence is required; some of
these spanning elements can be redundant or zero.
The argument uses no division by \(|G|\), and thus retains
the source's possible positive characteristics.

One can also check that the proposed target is an affine variety.
Let \(S_0\) be the \(k\)-algebra generated by all coefficients
of the finitely many \(Q_{r_i}\).
The same monomials make \(R=S_0[r_1,\ldots,r_d]\) a finite
\(S_0\)-module. The ring \(S_0\) is Noetherian.
Since \(S\subset R\) is an \(S_0\)-submodule, it is finite
over \(S_0\), and hence is finitely generated over \(k\).
It is reduced, being a subring of the reduced ring \(R\);
over the given algebraically closed field this gives the
affine-variety target used by the source.

The actual map is
\[
 \pi:\operatorname{Specm}R\longrightarrow\operatorname{Specm}S,
 \qquad \mathfrak m\longmapsto\mathfrak m\cap S.
\]
The finite-module calculation proves that this map is finite,
and integrality gives surjectivity.
For an affine target \(Z=\operatorname{Specm}C\), a \(G\)-invariant
map \(f:V\to Z\) corresponds to a \(k\)-algebra map
\(f^*:C\to R\) with image in \(S\).
Its unique factor through \(\pi\) is therefore the same map
with codomain restricted to \(S\):
\[
 C\xrightarrow{\bar f^*}S\hookrightarrow R,\qquad
 \bar f^*(c)=f^*(c).
\]
Conversely, inclusion of the codomain of \(\bar f^*\) gives \(f^*\).
These two operations are inverse.

For a concrete check of the coefficient ring, take
\(k=\mathbb C\), \(R=k[x]\), and \(G=\{1,\iota\}\) with
\(\iota(x)=-x\). Coefficient comparison in \(f(-x)=f(x)\)
gives \(S=k[x^2]\).
The explicit inverse \(S\)-module maps are
\begin{align*}
 S\oplus S&\longrightarrow R,&
 (a,b)&\longmapsto a+xb,\\
 R&\longrightarrow S\oplus S,&
 \sum_j c_jx^j&\longmapsto
 \left(\sum_jc_{2j}(x^2)^j,\ \sum_jc_{2j+1}(x^2)^j\right).
\end{align*}
Both composites recover each coefficient, so \(R\) has rank two
over \(S\).
For a polynomial-coordinate version of precisely these maps,
the isomorphism
\[
 \iota:k[u]\longrightarrow S,\qquad
 \sum_j a_ju^j\longmapsto\sum_j a_jx^{2j}
\]
has inverse \(\sum_j a_jx^{2j}\mapsto\sum_j a_ju^j\).
Consequently the corresponding map on \(k[u]^2\) is
\((a(u),b(u))\mapsto a(x^2)+xb(x^2)\).
The even part of \(f\) is \((f(x)+f(-x))/2\), and its odd
coefficient is \((f(x)-f(-x))/(2x)\); both belong to \(S\).
The apparent division by \(x\) is exact since the numerator
has only odd powers. This gives the same inverse as coefficient
extraction. The quotient morphism is \(x\mapsto x^2\).

For the trivial group, \(S=R\) and the identity module map
gives the corresponding positive case.
There is also a direct failing control for the inference from
self-finiteness: along the actual inclusion \(k\hookrightarrow k[x]\),
the module \(k[x]\) is not finite over \(k\).
Every finite family of polynomials has bounded degree, and its
\(k\)-linear span cannot contain a monomial of larger degree.
Nevertheless \(k[x]\) is generated by \(1\) over itself.
This constant subring is used to test that inference; it is
not being asserted to be the invariant ring of a finite group
in this model. Thus the local repair is the finite \(R^G\)-module
statement required by the quotient, while the self-module
tautology remains true.

\subsection{A product counterexample to a duality criterion}
\label{corr:av-duality-four-way-criterion}
\sourcecredit{The complete four-part assertion and its
divisorial-correspondence hypothesis are in
\citet[Theorem~8.9, pp.~37--38]{PeriodMilneAV2008}.
The point-class description is on p.~2; Proposition~8.4(c),
Remark~8.5 and Lemma~8.8 provide the particular Picard-zero
identities used below. The genus calculation also uses the
characteristic-zero Riemann--Hurwitz formula
\cite{StacksCurveRH}.
}

The definition immediately before the theorem takes an invertible sheaf
\(\mathcal L\) on \(A\times B\) and requires exactly
\[
 \mathcal L|_{\{0\}\times B}\simeq\mathcal O_B,\qquad
 \mathcal L|_{A\times\{0\}}\simeq\mathcal O_A.
\]
It calls this a divisorial correspondence.
There is no dimension equality in this definition or in the theorem.
For clarity of pullbacks, write the switch in the needed direction as
\(s:B\times A\to A\times B,\ s(b,a)=(a,b)\).
The theorem asserts that the following four conditions are equivalent:
\[
\begin{array}{ll}
 \text{(a)}&(B,\mathcal L)\text{ represents the dual of }A;\\
 \text{(b)}&\text{for every }b,\quad
   \mathcal L|_{A\times\{b\}}\simeq\mathcal O_A
      \ \Longrightarrow\ b=0;\\
 \text{(c)}&\text{for every }a,\quad
   \mathcal L|_{\{a\}\times B}\simeq\mathcal O_B
      \ \Longrightarrow\ a=0;\\
 \text{(d)}&(A,s^*\mathcal L)\text{ represents the dual of }B.
\end{array}
\]
The source gives a reference to Mumford (1970), p.~81 for
its proof, with no additional hypothesis in the intervening text.
The claim assessed here is Milne's displayed equivalence.
The zero-axis assumptions and all four conclusions have been retained.

\begin{counterexample}[A divisorial correspondence with one injective fiber map]
\label{ex:av-product-duality-criterion}
Over \(\mathbb C\), let
\[
 E:Y^2Z=X^3-XZ^2,\qquad o=(0:1:0),\qquad t=(0:0:1)\ne o,
\]
and put \(A=E\times E\), \(B=E\).
For \(b\in E\), set \(M_b=\mathcal O_E([b]-[o])\), and define
\[
 \begin{gathered}
 \mathcal P_E=\mathcal O_{E\times E}
     \bigl(\Delta-E\times\{o\}-\{o\}\times E\bigr),\\
 r:A\times B\longrightarrow E\times E,\qquad
 r((a_1,a_2),b)=(a_1,b),\qquad \mathcal L=r^*\mathcal P_E.
 \end{gathered}
\]
Then \(\mathcal L\) is trivial on both zero axes.
Writing \(p_1,p_2:E^2\to E\) for the coordinate projections, its two
fiber maps are
\[
 b\longmapsto[p_1^*M_b],\qquad
 (a_1,a_2)\longmapsto[M_{a_1}].
\]
Their exact product-Picard coordinates are
\(j_1:b\mapsto(b,o)\) and \(p_1:(a_1,a_2)\mapsto a_1\),
with
\[
 p_1j_1=1_E,\qquad j_1p_1(a_1,a_2)=(a_1,o).
\]
For the four conditions (a)--(d) of the source theorem quoted above, the truth pattern is
\[
 (\mathrm{false},\mathrm{true},\mathrm{false},\mathrm{false}).
\]
In particular, \(p_2^*M_t\) is a valid Picard-zero family on \(A\)
outside the parameterized family, and the two distinct
parameters \((o,o)\), \((o,t)\) give the same trivial bundle
for the switched family.
For \(s:B\times A\to A\times B\), \(s(b,a)=(a,b)\),
the triple \((B,A,s^*\mathcal L)\) satisfies the same
zero-axis hypotheses and has the full truth pattern
\[
 (\mathrm{false},\mathrm{false},\mathrm{true},\mathrm{false}).
\]
\end{counterexample}
\sourcecredit{The source assertion is the complete
Theorem~8.9 of \citet[pp.~37--38]{PeriodMilneAV2008}. The cited Mumford page has not been checked.}

\begin{proof}
\label{proof:av-product-duality-criterion}

\emph{The elliptic line bundle and every fiber.}
Work over \(\mathbb C\).
One may take the smooth plane cubic
\(E:Y^2Z=X^3-XZ^2\), with origin \(o=(0:1:0)\) and
nonzero point \(t=(0:0:1)\).
In the affine chart \(Z=1\), a singular point would have
\(y=0\) and \(x\in\{0,1,-1\}\), where
\(1-3x^2\ne0\); at infinity the derivative with respect
to \(Z\) is nonzero. Thus the plane cubic is smooth.
The genus-one calculation can also be made through its
degree-two function \(x:E\to\mathbb P^1\).
The function-field extension is
\(\mathbb C(x)\subset\mathbb C(x,y)\) with
\(y^2=x(x-1)(x+1)\); the right side is not a square,
so its degree is two.
At a simple root \(a\in\{0,1,-1\}\), \(y\) is a uniformizer
and \(x-a\) is a unit times \(y^2\), giving ramification index two.
In the chart \(Y=1\) at \(o\), put \(u=X/Y\), \(v=Z/Y\).
The equation is \(v(1+uv)=u^3\), so \(u\) is a uniformizer
and \(v\) has order three. Hence \(x=u/v\) has a pole of order
two, giving ramification index two above infinity.
There is no other ramification: away from the three roots
\(y\ne0\), so \(x\) is an unramified local coordinate.
Riemann--Hurwitz \cite{StacksCurveRH} now gives
\[
 2g(E)-2=2(-2)+4=0.
\]
Thus this explicit smooth cubic has genus one, with the
stated origin and nonzero point.

Let \(\Delta\subset E\times E\) be the diagonal and put
\[
 \mathcal P_E=
 \mathcal O_{E\times E}
     \bigl(\Delta-E\times\{o\}-\{o\}\times E\bigr),
 \qquad M_b=\mathcal O_E([b]-[o]).
\]
For \(i_b:E\to E\times E,\ x\mapsto(x,b)\),
the pullback of \(\mathcal O(\Delta)\) is
\(\mathcal O_E([b])\), the pullback of
\(\mathcal O(\{o\}\times E)\) is \(\mathcal O_E([o])\),
and the pullback of
\(\mathcal O(E\times\{o\})=\operatorname{pr}_2^*\mathcal O_E([o])\)
is a constant one-dimensional vector-space bundle.
Therefore
\[
 i_b^*\mathcal P_E\simeq M_b
 \quad\text{for every }b,\ \text{including }b=o.
\]
The same calculation with \(j_a(y)=(a,y)\), or the actual
symmetry of the divisor, gives \(j_a^*\mathcal P_E\simeq M_a\)
for every \(a\).
In particular both zero-axis restrictions are trivial.
At \(b=o\), the diagonal divisor and the transverse zero
divisor restrict to the same point divisor and cancel.
The remaining axis line is also its normal line:
\[
 N_{E\times\{o\}/E\times E}
   \simeq (T_E\oplus(T_oE\otimes\mathcal O_E))/T_E
   \simeq T_oE\otimes\mathcal O_E.
\]
It is constant, giving the same zero-parameter calculation.
Choose the two constant axis trivializations to agree at
\((o,o)\); their pullbacks below then carry compatible
zero-fiber trivializations as well.

First use the degree-zero divisor-class map on source p.~2,
\[
 \varphi_0:E(\mathbb C)\longrightarrow
       \operatorname{Pic}^0_{\deg}(E),\qquad b\longmapsto[M_b].
\]
Here the subscript records the degree-zero definition explicitly.
Its inverse is explicit: for a degree-zero class \(N\),
Riemann--Roch gives one effective point \(b\) in
the degree-one class \(N([o])\), and returns this \(b\).
Indeed a degree-one line bundle on a genus-one curve has
a one-dimensional space of sections, so this point is unique.
Consequently \(M_b\simeq\mathcal O_E\) exactly when \(b=o\).
Here the source's degree-zero description on p.~2 and its
translation-invariant description on p.~36 are related by
an exact calculation. Write a divisor \(D\) as
\(\sum_i n_i[p_i]\), of degree \(d=\sum_i n_i\).
Under the point-class map, the degree-zero divisor class
\(t_a^*D-D\) corresponds to
\begin{equation}\label{eq:av-elliptic-degree-translation}
 \sum_i n_i\bigl((p_i-a)-p_i\bigr)=-d\,a.
\end{equation}
Equation~\eqref{eq:av-elliptic-degree-translation} computes the translation class for every divisor degree.

Thus a degree-\(d\) bundle is invariant under every translation
exactly when \([d]a=0\) for every \(a\).
For \(d\ne0\), multiplication by \(|d|\) is the surjective
isogeny of Theorem~7.2 on this positive-dimensional curve;
for negative \(d\) compose with the inverse morphism \([-1]\).
It cannot be the zero map. Consequently the condition is
precisely \(d=0\).
The identity on line-bundle classes therefore supplies inverse maps
\[
 \iota_{\mathrm{Pic}}:
 \operatorname{Pic}^0_{\deg}(E)\longrightarrow
 \operatorname{Pic}^0_{\mathrm{tr}}(E),\qquad
 \iota_{\mathrm{Pic}}^{-1}:[N]\longmapsto[N].
\]
Both composites are the identity; the preceding calculation verifies
membership in each target.
This also gives the direct verification of
\(M_b=t_{-b}^*\mathcal O_E([o])\otimes\mathcal O_E([o])^{-1}\)
in the terminology of Lemma~8.8.

The family \(\mathcal P_E\) now gives the algebraic classifying map
\(\varphi:E\to E^\vee\).
Under the defining identification
\(E^\vee(\mathbb C)=\operatorname{Pic}^0_{\mathrm{tr}}(E)\),
its map on points is exactly \(\iota_{\mathrm{Pic}}\varphi_0\),
whose inverse is \(\varphi_0^{-1}\iota_{\mathrm{Pic}}^{-1}\).
Thus it is a bijection on complex points.
Moreover \(\dim E^\vee=h^1(E,\mathcal O_E)=1\), as in
Remark~8.7(e), so this is a bijective morphism of smooth
projective curves. It is finite of degree one in characteristic
zero, hence an isomorphism. The inverse described through
the unique effective point is therefore regular.
This argument uses no implication of Theorem~8.9.

\emph{The two classifying maps and both inverse product maps.}
Put \(A=E\times E\), \(B=E\), and define
\[
 p_1(a_1,a_2)=a_1,\quad p_2(a_1,a_2)=a_2,\qquad
 j_1(b)=(b,o),\quad j_2(b)=(o,b).
\]
The morphism
\[
 \Phi:E\times E\longrightarrow A^\vee,\qquad
 (x,y)\longmapsto[p_1^*M_x\otimes p_2^*M_y]
\]
has inverse
\[
 \Psi:A^\vee\longrightarrow E\times E,\qquad
 [N]\longmapsto
 \bigl(\varphi^{-1}[j_1^*N],\varphi^{-1}[j_2^*N]\bigr).
\]
Pullback along \(j_i\) is an algebraic dual morphism;
the family formula for \(\Phi\) is algebraic as well.
Restriction to the two axes proves
\(\Psi\Phi(x,y)=(x,y)\).
For the other composite, the defining Picard-zero identity
of Proposition~8.4(c) is
\[
 m_A^*N\simeq\operatorname{pr}_1^*N\otimes
                  \operatorname{pr}_2^*N.
\]
Pull it back along
\(A\to A\times A,\ (a_1,a_2)\mapsto((a_1,o),(o,a_2))\).
Since addition composed with this map is \(\operatorname{id}_A\),
the result is
\[
 N\simeq p_1^*j_1^*N\otimes p_2^*j_2^*N.
\]
This proves \(\Phi\Psi=\operatorname{id}_{A^\vee}\).
The same inverse calculation can be written using the actual
endomorphisms \(e_i=j_ip_i\) of \(A\).
Their coordinate formulas give \(e_1+e_2=1_A\).
Remark~8.5 applied to this equality gives
\[
 N\simeq e_1^*N\otimes e_2^*N
       =p_1^*j_1^*N\otimes p_2^*j_2^*N.
\]
This is the second derivation of the same inverse identity.
In Picard-group coordinates its maps are
\[
 (N_1,N_2)\longmapsto p_1^*N_1\otimes p_2^*N_2,
 \qquad N\longmapsto(j_1^*N,j_2^*N).
\]
The displayed \(\Phi\) is the first of these maps composed
with \(\varphi\times\varphi\); \(\Psi\) is the second followed
by \(\varphi^{-1}\times\varphi^{-1}\).
Thus the product-dual identification has actual maps,
both inverse identities, and the precise comparison of its
point and Picard-group coordinates.

Now take
\[
 r:A\times B\longrightarrow E\times E,\qquad
 r((a_1,a_2),b)=(a_1,b),\qquad
 \mathcal L=r^*\mathcal P_E.
\]
The zero-axis restrictions are the pullbacks of the
already computed zero-axis restrictions of \(\mathcal P_E\),
so \(\mathcal L\) satisfies the complete divisorial-correspondence
hypothesis.
Every fiber belongs to the required Picard-zero group.
For example \(p_1^*M_b\) is translation invariant because
\(t_{(x,y)}^*p_1^*M_b=p_1^*t_x^*M_b\simeq p_1^*M_b\);
the last equality is the elliptic degree-zero divisor-class
calculation \([b-x]-[-x]=[b]-[o]\).

The actual classifying morphisms are
\begin{align*}
 F:B&\longrightarrow A^\vee,&
 F(b)&=[p_1^*M_b],\\
 G:A&\longrightarrow B^\vee,&
 G(a_1,a_2)&=[M_{a_1}].
\end{align*}
Their coordinates in the explicit isomorphisms just proved are
\[
 \Psi F=j_1:E\to E^2,\qquad
 \varphi^{-1}G=p_1:E^2\to E.
\]
Hence their composed coordinate maps are exactly
\[
 p_1j_1=\operatorname{id}_E,\qquad
 j_1p_1(a_1,a_2)=(a_1,o).
\]
The second is an idempotent and has kernel \(\{o\}\times E\);
it is not the identity, as its value on \((o,t)\) is \((o,o)\).
These are the actual relations between the two fiber maps.

\emph{Evaluation of every clause.}
For (b), \(F(b)=0\) implies
\[
 j_1^*p_1^*M_b=(p_1j_1)^*M_b=M_b\simeq\mathcal O_E,
\]
hence \(b=o\). Thus (b) holds.
For (c), \(G(o,t)=[M_o]=0\), although \((o,t)\ne(o,o)\).
Indeed its complete kernel is \(\{o\}\times E\).
Thus (c) fails.

Clause (a) fails directly by the universal property,
without relying on a dimension count.
The bundle \(N=p_2^*M_t\) belongs to \(\operatorname{Pic}^0(A)\)
and, as a family over a point, satisfies the zero-section condition.
It is not any fiber \(F(b)\).
If \(p_1^*M_b\simeq p_2^*M_t\), pullback by \(j_1\) gives
\(M_b\simeq\mathcal O_E\), hence \(b=o\);
pullback by \(j_2\) then gives
\(\mathcal O_E\simeq M_t\), a contradiction.
Thus the required classifying map for this one-point family
does not exist.

Clause (d) fails directly at uniqueness.
The trivial bundle on \(B=E\) is the pullback of \(s^*\mathcal L\)
along either of the two distinct parameter maps
\[
 \operatorname{Spec}\mathbb C\longrightarrow A,\qquad
 *\longmapsto(o,o),\qquad *\longmapsto(o,t).
\]
These two pullbacks also respect the compatible zero-fiber
trivializations just chosen: both are obtained from the same
zero-parameter fiber of \(\mathcal P_E\), independently of
the second coordinate \(t\).
Thus the unique-classifying-map requirement fails.
The truth values of the full four-clause statement in this
example are, in source order,
\[
 \text{(a) false},\quad\text{(b) true},\quad
 \text{(c) false},\quad\text{(d) false}.
\]
In particular the whole asserted equivalence is refuted as printed.

For completeness the switch has inverse
\(s^{-1}:A\times B\to B\times A,\ (a,b)\mapsto(b,a)\).
Both composites are the identity.
Replacing \((A,B,\mathcal L)\) by \((B,A,s^*\mathcal L)\)
therefore interchanges the explicitly computed \(F\) and \(G\).
It supplies the opposite truth pattern
\((\mathrm{false},\mathrm{false},\mathrm{true},\mathrm{false})\)
under the same two zero-axis conditions.
For the one-factor family \(\mathcal P_E\) on \(E\times E\),
the two point-kernel tests are both true, since its fibers are
\(M_b\) and \(M_a\), respectively.
The original four-way equivalence has been refuted at its
complete stated scope; no additional-hypothesis replacement
equivalence is being proposed.

\end{proof}

\subsection{Tate modules, isogenies, and finite-index submodules}
\label{sec:tate-isogeny-quotients}

The following two lemmas give the full integral maps behind the
prime-power torsion calculations used in
Proposition~\ref{prop:projective-Tate-necessity}.
They are the cited elementary results of Milne; their proofs here
retain the fixed isogeny, the quotient inverses and the exact
Galois action.
Let \(k\) be a field, fix
\(\Omega=k^{\mathrm{sep}}\subset k^{\mathrm{al}}\), and put
\(\Gamma=\operatorname{Gal}(\Omega/k)\).
For a prime \(\ell\ne\operatorname{char}k\), write
\[
 T_\ell X=\varprojlim_{n\ge1}X[\ell^n](\Omega),
 \qquad [\ell]:X[\ell^{n+1}](\Omega)\longrightarrow X[\ell^n](\Omega).
\]
The proof explicitly relates this convention to the algebraic
closure used on the source's printed p.~135.

\begin{lemma}[Torsion projections and isogeny cokernels]
\label{lem:tate-isogeny-cokernel}
For every abelian variety \(X/k\) and every \(n\ge1\),
the coordinate projection \(\pi_n^X((x_j)_j)=x_n\) gives an
exact sequence of continuous \(\Gamma\)-equivariant
\(\mathbb Z_\ell\)-module maps
\begin{equation}\label{eq:tate-torsion-projection}
 0\longrightarrow T_\ell X\xrightarrow{[\ell^n]}T_\ell X
   \xrightarrow{\pi_n^X}X[\ell^n](\Omega)\longrightarrow0.
\end{equation}

For an isogeny \(\alpha:A\to B\) over \(k\) whose degree
\(d\) is prime to \(\operatorname{char}k\), put
\[
 N=\ker(\alpha)(\Omega),\qquad N_\ell=N[\ell^\infty],
 \qquad
 T_\ell\alpha((a_j)_j)=(\alpha(a_j))_j.
\]
There is a canonical continuous \(\Gamma\)-equivariant
\(\mathbb Z_\ell\)-linear surjection \(\Theta_\alpha\) making
\begin{equation}\label{eq:tate-isogeny-cokernel}
 0\longrightarrow T_\ell A\xrightarrow{T_\ell\alpha}T_\ell B
   \xrightarrow{\Theta_\alpha}N_\ell\longrightarrow0
\end{equation}
exact. The specified induced quotient isomorphism
\[
 C_\alpha:=T_\ell B/(T_\ell\alpha)(T_\ell A),\qquad
 \overline\Theta_\alpha:C_\alpha\longrightarrow N_\ell
\]
has the two explicit inverse constructions in the proof, and
\(\#N_\ell=\ell^{v_\ell(d)}\).
In characteristic zero the restriction on \(d\) imposes no
condition on that positive integer.
\end{lemma}
\sourcecredit{The exact-sequence and order assertions are
\citet[Chapter~IV, Lemma~2.2, p.~135]{PeriodMilneAV2008}.
The finite-flat, prime-to-characteristic and torsion-system inputs
are Chapter~I, Proposition~7.1, Theorem~7.2 and Remark~7.3,
pp.~32--34 of that source.  The source lemma
holds at its full stated scope, with the reversible naming
comparison proved below.}

\begin{proof}\label{proof:tate-isogeny-cokernel}
\emph{The fields and the finite etale kernels.}
Put \(g=\dim A=\dim B\) for the isogeny assertion.
The inseparable degree of a finite extension in characteristic $p$
is a power of $p$ dividing its degree.  Thus the assumed isogeny
is separable; homogeneity and I.7.1 make it finite etale of degree $d$.
Its geometric kernel consequently has $d$ points.  Multiplication
by $\ell^n$ is also finite etale and surjective by I.7.2.
All these finite etale groups have exactly the same geometric points
over $k^{\rm sep}$ and $k^{\rm al}$: each geometric residue extension
in a finite etale scheme is separable.  This gives the identity
comparison of the two torsion inverse systems used on pp.~34 and 135.
Restriction also identifies the two Galois groups, since an automorphism
of $k^{\rm sep}$ extends uniquely across the purely inseparable part
of $k^{\rm al}$.  Thus no perfectness assumption on $k$ is needed.

\emph{The coordinate projection and its quotient inverse.}
For any abelian variety $X/k$ write
\[
 T_\ell X=\{(x_i):x_i\in X[\ell^i](\Omega),\quad
                   \ell x_{i+1}=x_i\},\qquad
 \pi_n^X((x_i))=x_n.
\]
The map $[\ell]:X[\ell^{i+1}](\Omega)\to X[\ell^i](\Omega)$
is onto.  Indeed, a geometric preimage under the finite etale
surjection $[\ell]:X\to X$ is defined over $\Omega$ and is killed
by $\ell^{i+1}$.  Starting with $x_n$, choose such successive lifts;
for $i<n$ set $x_i=\ell^{n-i}x_n$.  This constructs a Tate vector
with the prescribed $n$th coordinate, proving surjectivity of $\pi_n^X$.

If $x_n=0$, the formula
\[
 S_n(x)_i=x_{i+n}
\]
defines an element of $T_\ell X$: its $i$th entry is killed by
$\ell^i$ because $\ell^i x_{i+n}=x_n=0$.
It satisfies $\ell^nS_n(x)=x$.
Conversely $S_n(\ell^ny)_i=\ell^ny_{i+n}=y_i$.
Multiplication by $\ell^n$ on $T_\ell X$ is injective, since
$\ell^nx=0$ implies $x_i=\ell^nx_{i+n}=0$ for every $i$.
Consequently $[\ell^n]:T_\ell X\to\ker\pi_n^X$ and $S_n$
are mutual inverses, and
\[
 0\to T_\ell X\xrightarrow{\ell^n}T_\ell X
 \xrightarrow{\pi_n^X}X[\ell^n](\Omega)\to0
\]
is exact, proving \eqref{eq:tate-torsion-projection}. The induced quotient isomorphism sends $[x]$ to $x_n$;
its inverse takes a torsion point to the class of any compatible lift.
The preceding kernel calculation proves independence of that lift
and both inverse identities.  These maps commute with $\Gamma$ and
with every homomorphism of abelian varieties.

\emph{The finite kernel and cokernel maps.}
Define the finite maps and groups using the fixed $\alpha:A\to B$:
\[
 \alpha_n:A[\ell^n](\Omega)\to B[\ell^n](\Omega),\quad
 K_n=\ker\alpha_n=N[\ell^n],\quad
 C_n=B[\ell^n](\Omega)/\alpha(A[\ell^n](\Omega)).
\]
The row with this notation is
\[
 0\to N[\ell^n]\to A[\ell^n](\Omega)
 \xrightarrow{\alpha_n}B[\ell^n](\Omega)\to C_n\to0.
\]
Here is the actual finite cokernel isomorphism:
\[
 \delta_n:C_n\longrightarrow N/\ell^nN,
 \qquad [b]\longmapsto[\ell^na],\quad\alpha(a)=b.
\]
The lift $a\in A(\Omega)$ exists because $\alpha$ is finite etale
and surjective.  Since $\ell^nb=0$, its multiple $\ell^na$ belongs
to $N$.  Changing $a$ by $z\in N$ changes that multiple by
$\ell^nz$.  Changing $b$ by $\alpha(w)$ with $\ell^nw=0$ allows
the lift $a+w$ and does not change the multiple at all.
Thus $\delta_n$ is well defined and additive.

For its inverse define
\[
 \xi_n:N/\ell^nN\longrightarrow C_n,
 \qquad [z]\longmapsto[\alpha(a)],\quad\ell^na=z.
\]
Such an $a$ exists by surjectivity of multiplication by $\ell^n$.
The image $\alpha(a)$ is killed by $\ell^n$.
Changing $a$ by a point of $A[\ell^n]$ changes the image by the
subgroup divided out in $C_n$.  Replacing $z$ by $z+\ell^nw$, $w\in N$,
allows $a+w$ and leaves $\alpha(a)$ unchanged.  Therefore $\xi_n$
is well defined.  Using the same lift in the two constructions gives
\[
 \delta_n\xi_n([z])=[z],\qquad \xi_n\delta_n([b])=[b].
\]
Applying $\gamma\in\Gamma$ to a chosen lift supplies a lift of the
transformed point, so both maps are $\Gamma$-equivariant.
They are also compatible with integer multiplication.

The transition $C_{n+1}\to C_n$ is $[b]\mapsto[\ell b]$.
If $\alpha(a)=b$, use $\ell a$ for the lift of $\ell b$; then
$\ell^n(\ell a)=\ell^{n+1}a$.  Thus under $\delta_n$ this transition
is exactly the quotient map
$N/\ell^{n+1}N\to N/\ell^nN$, which is surjective.
The transition on $K_n=N[\ell^n]$ is multiplication by $\ell$.
These are the explicit vertical maps of the corrected finite diagram.

\emph{The limit and the inverse on the image.}
Write $N=N_\ell\oplus N'$ for its primary decomposition, with
$N'$ of order prime to $\ell$, and choose $e\ge1$ with
$\ell^eN_\ell=0$.
This decomposition and its projection are canonical: if $mN'=0$
with $(m,\ell)=1$ and $um+v\ell^e=1$, the projection is
$p_\ell(z)=umz$.  It is identity on $N_\ell$ and zero on $N'$,
so different permitted choices give the same projection.
For $n\ge e$, $\ell^nN=N'$ and
\[
 \overline p_{\ell,n}:N/\ell^nN\xrightarrow{\sim}N_\ell,
 \qquad[z]\mapsto p_\ell(z),\quad
 \overline p_{\ell,n}^{-1}(x)=[x]
\]
are inverse maps.  It follows, with the displayed transition maps,
that $\varprojlim C_n\simeq N_\ell$.
Its inverse sends $x$ to $(\xi_n([x]))_n$; both inverse compositions
follow coordinate by coordinate from the inverse identities above.
Also $\varprojlim K_n=0$: a compatible vector in that system satisfies
$z_n=\ell^ez_{n+e}=0$.  The source's finiteness argument is therefore
applied here to a finite $\ell$-primary group, whose exponent is
annihilated by $\ell^e$.

Define, for $b=(b_n)\in T_\ell B$,
\[
 \Theta_\alpha(b)=\overline p_{\ell,e}\bigl(\delta_e([b_e])\bigr).
\]
Replacing $e$ by a larger annihilating exponent gives the same answer
by transition compatibility.  The map is onto: for $x\in N_\ell$,
choose $a$ with $\ell^ea=x$, set $b_e=\alpha(a)$, and lift $b_e$
to a Tate vector by the coordinate-projection construction above.  Its image is $x$.
The map is continuous because it factors through the finite group
$B[\ell^e]$.  Integer linearity and this finite factorization show
$\mathbb Z_\ell$-linearity; its $\Gamma$-equivariance was checked above.

The map $T_\ell\alpha$ is injective.  A vector in its kernel has
$a_n\in N_\ell$ and hence $a_n=\ell^ea_{n+e}=0$ for every $n$.
Its image lies in $\ker\Theta_\alpha$ by the definition of $C_n$.
For the reverse inclusion, let $\Theta_\alpha(b)=0$.
The transition identifications imply $\delta_n([b_n])=0$ for every $n$,
so each $b_n$ has a lift in $A[\ell^n]$.
For each $n$ choose
\[
 c_{n+e}\in A[\ell^{n+e}](\Omega),\qquad
 \alpha(c_{n+e})=b_{n+e},\qquad
 J_\alpha(b)_n=\ell^e c_{n+e}.
\]
The last expression is independent of the chosen lift: two lifts
differ by an element of $N_\ell$, killed by $\ell^e$.
Moreover $c_{n+e}-\ell c_{n+e+1}\in N_\ell$, so the expressions
are compatible.  They lie in $A[\ell^n]$ and map under $\alpha$ to
$\ell^eb_{n+e}=b_n$.
Thus $J_\alpha$ is a specified inverse to $T_\ell\alpha$ on its image,
and the two identities are
\[
 (T_\ell\alpha)J_\alpha(b)=b\quad(b\in\ker\Theta_\alpha),
 \qquad
 J_\alpha(T_\ell\alpha(a))_n=\ell^ea_{n+e}=a_n.
\]
This proves exactness directly, without an unproved assertion about
passing an arbitrary exact inverse system to its inverse limit.

There is a useful explicit inverse for the induced cokernel map.
For $x\in N_\ell\subset A[\ell^e]$, choose $u\in T_\ell A$
with $u_e=x$.  Then $(T_\ell\alpha)(u)$ has zero $e$th coordinate,
so the coordinate-projection construction above gives a unique $v\in T_\ell B$ such that
\[
 \ell^ev=(T_\ell\alpha)(u).
\]
Set $\eta_\alpha(x)=[v]$ in $C_\alpha$.
Changing $u$ by $\ell^ew$ changes $v$ by $(T_\ell\alpha)(w)$,
so the class is independent of the lift.  Now
$\alpha(u_{2e})=v_e$ and $\ell^eu_{2e}=u_e=x$; hence
$\overline\Theta_\alpha\eta_\alpha(x)=x$.
Conversely, for any $b\in T_\ell B$, choose a representative $v$ of
$\eta_\alpha\overline\Theta_\alpha([b])$.  The already proved identity
gives $\Theta_\alpha(b-v)=0$, so
$b-v=(T_\ell\alpha)J_\alpha(b-v)$.
Consequently $[b]=[v]$, proving the second inverse identity.
All choices disappear in these maps; they are $\Gamma$-equivariant
and $\mathbb Z_\ell$-linear.

Finally $\#N=d$ by finite etaleness.  The primary decomposition
therefore gives $\#C_\alpha=\#N_\ell=\ell^{v_\ell(d)}$.
This proves the entire isogeny assertion \eqref{eq:tate-isogeny-cokernel}.

\emph{The second quotient inverse and its exact comparison.}
For \(h\in N_\ell\), choose a division chain in \(A(\Omega)\)
starting at \(a_0=h\), with \(\ell a_{j+1}=a_j\).
Set \(y_j=\alpha(a_j)\). Since \(\ell^ja_j=h\) and
\(\alpha(h)=0\), the sequence \(y=(y_j)\) belongs to
\(T_\ell B\), and the finite maps give
\(\delta_j([y_j])=h+\ell^jN\).
Thus \(\Theta_\alpha(y)=h\).
The second inverse is
\[
 \eta^{\mathrm{div}}_\alpha:N_\ell\longrightarrow C_\alpha,
 \qquad h\longmapsto[(\alpha(a_j))_j].
\]
For two such chains, the differences \(a_j-a'_j\) are killed
by \(\ell^j\) and form a Tate vector of \(A\).
Their image under \(T_\ell\alpha\) is precisely \(y-y'\),
so the quotient class is independent of the chain.
The equality \(\overline\Theta_\alpha\eta^{\mathrm{div}}_\alpha=1\)
follows from the displayed delta calculation.
For the other composition, a class and the returned class have
the same \(\Theta_\alpha\)-value; their difference is in the
image of \(T_\ell\alpha\), by the proved inverse \(J_\alpha\).
Hence the second composition is also the identity.

These are related to the first inverse by an explicit Tate lift.
For the chosen exponent \(e\ge1\) annihilating \(N_\ell\), define
\[
 u_i=\begin{cases}
        \ell^{e-i}h,&1\le i\le e,\\
        a_{i-e},&i>e.
      \end{cases}
\]
This is a Tate vector of \(A\), with \(u_e=h\).
For \(i>e\), the torsion condition is
\(\ell^iu_i=\ell^eh=0\); at the join its compatibility
is \(\ell a_1=h\). For \(i\le e\), both
\((T_\ell\alpha)(u)_i\) and \(\ell^ey_i\) are zero.
For \(i>e\), both equal \(\alpha(a_{i-e})\).
Therefore \((T_\ell\alpha)(u)=\ell^ey\), and the unique
Tate division in the first inverse returns exactly this \(y\).
Thus \(\eta_\alpha=\eta^{\mathrm{div}}_\alpha\), by actual
representatives as well as by their two inverse identities.

The two complete checks used different annihilating exponents.
One uses \(e_0=v_\ell(d)\), allowing zero; the other uses
any permitted \(e\ge1\). To compare the kernel lifts, take
\(E\ge e,e_0,1\). If \(c_{n+e}\) and \(d_{n+E}\)
lift the corresponding coordinates of the same Tate vector,
then
\(c_{n+e}-\ell^{E-e}d_{n+E}\in N_\ell\).
Multiplication by \(\ell^e\) kills this difference, so
\[
 \ell^ec_{n+e}=\ell^Ed_{n+E}.
\]
The same calculation with \(e_0\) compares the other check.
For \(e_0=0\), \(N_\ell=0\), and the finite-level lifts are
unique, so the equality holds directly.
The primary projection maps also agree because each is identity
on \(N_\ell\) and zero on its prime-to-\(\ell\) complement.
This verifies equality of both kernel inverses and both
surjections, including when \(\ell\nmid d\).

\emph{The quotient variety and the actual opposite factor.}
The finite etale subgroup scheme $\mathcal N=\ker\alpha$ is defined
over $k$; its geometric point group is the $\Gamma$-stable $N$.
The local quotient input gives $q:A\to Q=A/\mathcal N$ over $k$.
The morphism $\alpha$ induces
\[
 f:Q\to B,\qquad f(q(a))=\alpha(a).
\]
The finite quotient is an isogeny of degree $d$; $f$ is a surjective
homomorphism between varieties of the same dimension, hence is an
isogeny by I.7.1.  Its degree is $\deg\alpha/\deg q=1$.
A finite flat morphism of rank one is an isomorphism: on an affine
open its algebra is a locally free rank-one module, and the unit
is a basis on every residue fiber, hence is a basis locally by
Nakayama's lemma.  This proves that $f$ has a regular inverse $f^{-1}$.
On geometric points it is explicitly
\[
 f^{-1}(b)=q(a)\quad\text{for any }a\text{ with }\alpha(a)=b.
\]
Two such $a$ differ by $N$, so the point formula is well defined.
The identities $ff^{-1}(b)=b$ and $f^{-1}f(q(a))=q(a)$ agree with
the regular inverse just proved.  They also give inverse group maps
$A(\Omega)/N\leftrightarrow B(\Omega)$.

Choose $m>0$ prime to the characteristic and annihilating $N$;
$m=d$ is always available. Thus every isogeny in this comparison
remains within the stated prime-to-characteristic scope.  Multiplication by $m$ is constant on
the $\mathcal N$-cosets, and the quotient universal property gives
$r_m:Q\to A$ with $r_mq=[m]_A$.
Define the actual opposite map
\[
 \beta_m=r_mf^{-1}:B\to A,
 \qquad \beta_m(b)=ma\quad\text{when }\alpha(a)=b.
\]
Its regularity and its definition over $k$ follow from these
quotient morphisms; the point formula is independent of the lift.
Its two composites are
\[
 \beta_m\alpha=[m]_A,\qquad \alpha\beta_m=[m]_B.
\]
For the second identity, precompose with the surjection $\alpha$
and use the first; equivalently evaluate the displayed formula.
The map $\beta_m$ is surjective since its composite with $\alpha$
is, and its kernel lies in $B[m]$ by the other identity.  It is
therefore an isogeny, with
\[
 \deg\beta_m=m^{2g}/d.
\]
On Tate modules its two composites with $T_\ell\alpha$ are $m$.
After tensoring with $\mathbb Q_\ell$ the actual inverse is
$m^{-1}T_\ell\beta_m$; both inverse products are the identity.
On integral Tate modules this inverse is integral precisely when
$N_\ell=0$, by the cokernel computation above.
In that case it is also described without denominators by
$J_\alpha:T_\ell B\to T_\ell A$.
An inverse of the morphism $\alpha$ itself exists only for $d=1$:
if a regular inverse existed, degree multiplicativity would give
$d\cdot\deg(\alpha^{-1})=1$; degree one conversely gives the
finite-flat rank-one argument above.

A positive-dimensional example shows that using the opposite map need not preserve the claimed cokernel order.
Over $\mathbb C$, take an elliptic curve $E$, a point $P$ of order
$\ell$, $A=E\times E$, and
$N=\langle(P,0)\rangle$.  Let $\alpha:A\to B=A/N$ be the quotient.
Then $\deg\alpha=\ell$ and $\#C_\alpha=\ell$.
For $m=\ell$ the just-constructed $\beta_\ell:B\to A$ has
degree $\ell^3$ and cokernel order $\ell^3$.
Their two products on Tate modules are $\ell$, not identity.
Equivalently, integral bases put their two matrices into
\[
 T_\ell\alpha=\operatorname{diag}(\ell,1,1,1),\qquad
 T_\ell\beta_\ell=\operatorname{diag}(1,\ell,\ell,\ell).
\]
The first Smith form follows from its cokernel of order $\ell$;
the two composite identities then force the second matrix in the
paired bases.  This is a geometric quotient example, with the
matrices derived from its maps, rather than a replacement linear model.

\emph{The source proof under a reversible change of names.}
There are two presentations of the same data.  In the statement's
presentation a datum is $(A,B,\alpha)$ with $\alpha:A\to B$.
In the printed proof's presentation a datum is $(X,Y,\gamma)$
with $\gamma:Y\to X$.
The maps between the presentations are
\[
 R(A,B,\alpha)=(B,A,\alpha),\qquad
 S(X,Y,\gamma)=(Y,X,\gamma).
\]
The unchanged third component is the same actual morphism, now
placed after the names of its codomain and domain.  Direct substitution
gives $SR=1$ and $RS=1$ on all data.  No inverse morphism is taken.
For morphisms $f:A\to A'$ and $h:B\to B'$ with
$h\alpha=\alpha'f$, the corresponding pair in the second presentation
is $(h,f):(B,A)\to(B',A')$, with the very same equation
$h\gamma=\gamma'f$.  The inverse operation exchanges the pair again.
Thus the comparison also preserves all induced kernel and quotient
maps, not just individual objects.

Under $R$, the original letters have the following exact meanings:
\[
\begin{array}{c|c}
 \text{original proof object} & \text{fixed statement object} \\
 B & A \\
 A & B \\
 \alpha:B\to A & \alpha:A\to B \\
 K_n & \ker(A[\ell^n]\xrightarrow{\alpha}B[\ell^n]) \\
 C_n & B[\ell^n]/\alpha(A[\ell^n]) \\
 T_\ell B\to T_\ell A & T_\ell A\xrightarrow{T_\ell\alpha}T_\ell B
\end{array}
\]
Each finite group and each actual homomorphism in a row is identical
after substituting the names.  The original finite row and final exact
sequence become precisely those proved above; their final group has
the stated order $\ell^{v_\ell(d)}$.
The finite-kernel limit argument, stabilization, surjective cokernel
transitions and exact inverse-limit step have all been verified by
explicit maps in the preceding proof.

If the letters in the statement are instead held fixed without this
renaming, its given $\alpha$ does not have domain $B[\ell^n]$ in
the displayed proof row.  The preceding map $R$ supplies the complete
repair of that naming mismatch.  Replacing the actual morphism by
$\beta_m$ would be a different operation, and its exact relationship,
including the possible different degree and cokernel, was proved above.
Nothing on p.~135 declares such a replacement; the next page
explicitly begins a new choice of isogeny.

\emph{Boundary cases and positive controls.}
If $\ell\nmid d$, $N_\ell=0$ and $T_\ell\alpha$ is an isomorphism,
with inverse $J_\alpha$ (or $d^{-1}T_\ell\beta_d$, since $d$ is then
a unit of $\mathbb Z_\ell$).
For $d=1$ the original isogeny itself is an isomorphism.
For dimension zero both abelian varieties are the point group,
$d=1$, and all the Tate and kernel groups are zero.
The definitions above allow $e\ge1$ even when $N_\ell=0$; no
undefined zeroth Tate coordinate occurs.  The zero point and trivial
finite subgroup satisfy every displayed map and inverse formula.
The proof uses the stated prime-to-characteristic hypothesis and
does not extend its kernel-order assertion to inseparable kernels
by identifying a group scheme with its geometric point set.
For the multiplication isogeny \([m]:A\to A\), with \(m\)
prime to the characteristic, the Tate map is componentwise
\([m]\). Its cokernel is \(T_\ell A/mT_\ell A\), of order
\(\ell^{2g v_\ell(m)}\), since \(T_\ell A\) is free of rank
\(2g\). This is exactly the \(\ell\)-part of \(m^{2g}\).
For an isomorphism, the componentwise map of its actual inverse
inverts the Tate map. No numerical experiment is used.
\end{proof}

\begin{lemma}[Realization of finite-index Tate submodules]
\label{lem:tate-submodule-realization}
Let \(A/k\) be an abelian variety and
\(\ell\ne\operatorname{char}k\) a prime.
For every \(\Gamma\)-stable \(\mathbb Z_\ell\)-submodule
\(W\subset T_\ell A\) of finite index, there is an abelian
variety \(B_W/k\) and an isogeny
\(\gamma_W:B_W\to A\) over \(k\), of degree a power of
\(\ell\), such that
\begin{equation}\label{eq:tate-submodule-realization}
 (T_\ell\gamma_W)(T_\ell B_W)=W.
\end{equation}
For \(n\ge1\) with \(\ell^nT_\ell A\subset W\), put
\(N_W=\pi_n^A(W)\subset A[\ell^n](\Omega)\).
One can take
\[
 B_W=A/N_W,\quad q_W:A\to B_W,\quad
 \gamma_W(q_W(a))=\ell^na,
 \qquad \deg\gamma_W=\ell^{2n\dim A}/\#N_W.
\]
The quotient and the factorization are over \(k\), and
\(\gamma_Wq_W=[\ell^n]_A\),
\(q_W\gamma_W=[\ell^n]_{B_W}\).
\end{lemma}
\sourcecredit{This is \citet[Chapter~IV, Lemma~2.3,
p.~136]{PeriodMilneAV2008}, using its preceding finite-subgroup
quotient input, Lemma~2.1. The proof below expands the actual
source quotient and torsion maps, with their inverse operations. }

\begin{proof}\label{proof:tate-submodule-realization}
Put \(g=\dim A\).
The finite \(\mathbb Z_\ell\)-module \(T_\ell A/W\) is
killed by some power of \(\ell\): an integer annihilating
its finite underlying group is \(\ell^n\) times a unit of
\(\mathbb Z_\ell\), and that unit acts invertibly.
Enlarge \(n\) to be at least one.
Write $N_W=\pi_n^A(W)\subset A[\ell^n](\Omega)$.
Using the finite etale subgroup represented by $N_W$, put
\[
 q_W:A\to B_W=A/N_W,\qquad
 \gamma_W:B_W\to A,\quad\gamma_W([a])=\ell^na.
\]
These are the quotient and opposite-factor maps just constructed,
with
\[
 \gamma_Wq_W=[\ell^n]_A,\qquad q_W\gamma_W=[\ell^n]_{B_W},
 \qquad \ker\gamma_W=A[\ell^n](\Omega)/N_W
\]
on geometric points. The last isomorphism sends $[a]$ to $q_W(a)$.
For its inverse, lift $b\in\ker\gamma_W(\Omega)$ to $a$ under $q_W$;
then $\ell^na=\gamma_W(b)=0$, so $a\in A[\ell^n](\Omega)$.
Any other lift differs by $N_W$, and the two operations recover
$b$ and $[a]$, respectively. The same formulas commute with $\Gamma$.
The latter kernel is finite etale, and
$\deg\gamma_W=\ell^{2gn}/\#N_W$ is a power of $\ell$.
The source's quotient presentation of the other torsion group is the
actual isomorphism
\[
 \{a\in A(\Omega):\ell^na\in N_W\}/N_W
       \xrightarrow{\sim} B_W[\ell^n](\Omega),\qquad [a]\mapsto q_W(a).
\]
Its inverse takes $b$ to the coset of any preimage under $q_W$;
membership, independence and both inverse identities follow from
$\ell^nb=0$ and $\ker q_W=N_W$.
Under this isomorphism $\gamma_W$ sends $[a]$ to $\ell^na$.
It maps the displayed torsion group onto $N_W$, since multiplication
by $\ell^n$ on $A(\Omega)$ is onto.

The subgroup $I=(T_\ell\gamma_W)(T_\ell B_W)$ contains
$\ell^nT_\ell A$ by the first composite identity.
Naturality and surjectivity of $\pi_n^{B_W}$ give
$\pi_n^A(I)=\gamma_W(B_W[\ell^n])=N_W$.
Both $I$ and $W$ contain the kernel of $\pi_n^A$ and have image $N_W$;
each therefore equals $(\pi_n^A)^{-1}(N_W)$, proving $I=W$.
The explicit quotient comparison is
\[
 T_\ell A/W\xrightarrow{\sim}A[\ell^n](\Omega)/N_W,
 \qquad [v]\mapsto[v_n].
\]
Its inverse chooses a compatible Tate lift of a representative;
changing that representative or that lift changes the result by $W$.
Evaluation after lifting, and lifting after evaluation modulo $W$,
are respectively the identity.  This proves \eqref{eq:tate-submodule-realization} with the stated quotient and every comparison map. The source introduces this isogeny as a new choice on p.~136; the construction does not change the fixed morphism of Lemma~\ref{lem:tate-isogeny-cokernel}.

For \(W=T_\ell A\), the construction has \(N_W=A[\ell^n]\)
and \(\deg\gamma_W=1\), so \(\gamma_W\) is an isomorphism.
For \(W=\ell^nT_\ell A\), it has \(N_W=0\), \(q_W=1_A\)
and \(\gamma_W=[\ell^n]\). In dimension zero all groups
are zero and the maps are the identity of the point variety.
\end{proof}

\emph{The exact relation to the complex period maps.}
For a complex abelian variety \(X\), let
\(V_X\to X(\mathbb C)\) be its exponential universal cover
and identify its period lattice with
\(\Lambda_X=H_1(X(\mathbb C),\mathbb Z)\) through the
loop/endpoint maps already used in
Proposition~\ref{prop:projective-Tate-necessity}.
The mutually inverse finite maps are
\[
 \kappa_{X,\ell^n}:\Lambda_X/\ell^n\Lambda_X
   \longrightarrow X[\ell^n](\mathbb C),\quad
 [x]\longmapsto\exp_X(x/\ell^n),
 \qquad
 a\longmapsto[\ell^nz]\quad(\exp_Xz=a).
\]
Changing the lift changes the last expression by
\(\ell^n\Lambda_X\), and the two composites are the identity.
The transition from \(n+1\) to \(n\) is reduction of periods
and multiplication by \(\ell\) on torsion. Hence the limit map
\[
 \kappa_{\ell,X}:\Lambda_X\otimes\mathbb Z_\ell
    \longrightarrow T_\ell X,\qquad
 (x_n\bmod\ell^n\Lambda_X)_n
    \longmapsto(\exp_X(x_n/\ell^n))_n
\]
has inverse obtained by applying those finite inverse maps
coordinate by coordinate. In a lattice basis, a compatible
coordinate sequence is precisely a \(\mathbb Z_\ell\)-coefficient
vector, giving both inverse identities for the tensor expression.
Writing \(r_n\) for period reduction, the exact equality is
\[
 \pi_n^X\kappa_{\ell,X}=\kappa_{X,\ell^n}r_n.
\]
For an isogeny \(q:X\to Y\), the exponential identity with
\(dq\) and the restriction \(q_*:\Lambda_X\to\Lambda_Y\)
gives
\[
 (T_\ell q)\kappa_{\ell,X}
      =\kappa_{\ell,Y}(q_*\otimes1).
\]
At level \(\ell^n\), its kernel corresponds to
\(\ker(q)\cap X[\ell^n]\) through \(\kappa_{X,\ell^n}\).
This is the finite group \(K_n\) in the proved lemma.
For the quotients by \(H\subset X[\ell^n]\) used in
Proposition~\ref{prop:projective-Tate-necessity}, that group
is exactly \(H\). The proposition's maps for every integer
modulus retain their full direct finite-level proof; these
compatible \(\ell\)-power maps specify their actual Tate limits.

\subsection{Cyclic quotients and the projective Tate action}
\label{sec:projective-Tate-necessity}

\begin{proposition}[Projective Tate necessity]
\label{prop:projective-Tate-necessity}
Let \(k\) be a number field and \(A/k\) an abelian variety of
dimension \(g>0\), and let \(\eta\) be a tensor
comparison between the full integral Betti diagrams at
\(v,w:k\hookrightarrow\mathbb C\). Let
\(\sigma\in\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\)
be the Artin element of Proposition~\ref{prop:exact-transporter},
so that \(\sigma v=w\). Put
\(\Lambda_u=H_1(A_u(\mathbb C),\mathbb Z)\) and
\(T_A=(\eta_A^{-1})^\vee:\Lambda_v\to\Lambda_w\), where
\(\eta_A\) is the comparison on \(H^1\).
For every positive integer \(n\), define
\[
 \kappa_{u,n}:\Lambda_u/n\Lambda_u\longrightarrow A_u[n](\mathbb C),
 \qquad [x]\longmapsto x/n\bmod\Lambda_u,
\]
and
\(\rho_{A,n}(\sigma)=\kappa_{w,n}^{-1}\sigma\kappa_{v,n}\).
Their compatible inverse limit is \(\rho_A(\sigma)\).
There is a unique \(\lambda_A\in\widehat{\mathbb Z}^{\times}\) such that
\begin{equation}
\label{eq:projective-Tate-necessity}
 T_A\otimes\widehat{\mathbb Z}=\rho_A(\sigma)\lambda_A.
\end{equation}
Here the full diagram includes every smooth projective \(k\)-scheme,
the finite \'etale coefficient algebras and their multiplication and
module maps, and objects over arbitrary finite extensions regarded
as \(k\)-schemes, with the original integral correspondence labels.
\end{proposition}
\sourcecredit{The finite-subgroup quotient over its field of definition is \citet[Chapter~IV, Lemma~2.1, p.~135]{PeriodMilneAV2008}. The alternative construction starts from \citet[Proposition~8.10 and Remarks~8.11--8.12, pp.~38--39]{PeriodMilneAV2008} and descends the finite presentation. The exact Artin and component maps are those proved in Propositions~\ref{prop:exact-transporter} and~\ref{prop:finite-test-descent}; the period-loop maps are also written in the proof of Proposition~\ref{prop:isogeny-skeleton}. Both quotient-construction routes, the two kernel descriptions and every inverse map are given below.}

\begin{proof}
\label{proof:projective-Tate-necessity}
\emph{The period-to-torsion isomorphisms and their inverses.}
For each \(u\), the loop/endpoint map identifies \(\Lambda_u\)
with the full period lattice in the complex tangent space
\(V_u=\operatorname{Lie}(A_u(\mathbb C))\).
Explicitly, a period \(x\) maps to the homology class of
\(t\mapsto\exp_u(tx)\), and a based loop maps back to the
endpoint of its lift starting at zero. These are inverse
by the universal covering \(V_u\to A_u(\mathbb C)\) and
the degree-one Hurewicz isomorphism for its abelian
fundamental group.

With this specified map understood, define
\(\kappa_{u,n}([x])=\exp_u(x/n)\).
Replacing \(x\) by \(x+n\ell\) changes \(x/n\) by the period
\(\ell\), so the map is well-defined. It is an additive map.
Its kernel is zero because \(\exp_u(x/n)=0\) is equivalent
to \(x/n\in\Lambda_u\).
For \(a\in A_u[n]\), choose \(z\in V_u\) with \(\exp_u(z)=a\).
Then \(nz\in\Lambda_u\), and the inverse is
\[
 a\longmapsto[nz]\in\Lambda_u/n\Lambda_u.
\]
Another lift differs by a period and gives the same class.
The two compositions are the identity.

All the points of \(A_u[n](\mathbb C)\) are algebraic over
\(u(k)\): they lie in the finite kernel scheme of multiplication
by \(n\), whose coordinate residue fields are finite over \(u(k)\).
Consequently the fixed inclusion
\(\overline{\mathbb Q}\subset\mathbb C\) makes the action
\[
 \sigma:A_v[n](\mathbb C)\xrightarrow{\sim}A_w[n](\mathbb C)
\]
literal coordinate conjugation. It preserves the group law
and has inverse the coordinate action of \(\sigma^{-1}\).
Thus \(\rho_{A,n}(\sigma)\) is a \(\mathbb Z/n\)-linear isomorphism,
with inverse
\(\kappa_{v,n}^{-1}\sigma^{-1}\kappa_{w,n}\).

For \(n\mid m\), reduction of \([x]\) from level \(m\) to \(n\)
corresponds under \(\kappa\) to multiplication by \(m/n\):
\[
 [m/n]\,\kappa_{u,m}([x])
 =\exp_u(x/n)
 =\kappa_{u,n}([x]\bmod n).
\]
Coordinate conjugation commutes with this multiplication.
This proves the compatibility of all \(\rho_{A,n}\) before
any scalar is extracted.

\emph{Finite fields, quotient models and their conjugates.}
Fix \(n\geq2\) and a cyclic subgroup \(H\subset A_v[n]\).
Choose a number field \(L\subset\overline{\mathbb Q}\)
containing \(v(k)\) and all coordinates of its finitely
many points, with the \(k\)-structure induced by \(v\).
Write \(u:L\hookrightarrow\mathbb C\) for the inclusion,
so \(u|_k=v\). These rational points define a finite
subgroup scheme \(H_L\) of \(A_L\). It is stable under
\(\operatorname{Gal}(\overline{\mathbb Q}/L)\).
The named quotient input therefore gives an abelian variety
\(B/L\) and an isogeny
\[
 q:A_L\longrightarrow B=A_L/H_L
\]
with exactly that kernel.

There is an alternative field-of-definition route that uses
only the algebraically closed quotient statement. Form the
quotient over \(\overline{\mathbb Q}\) first. Its projective
equations, finite affine covers, group law, quotient map and
their defining identities use finitely many algebraic
coefficients. Adjoin them to \(L\). The data then define the
same quotient over this still finite extension. Its equality
of kernels and group identities can be checked after the
faithfully flat extension to \(\overline{\mathbb Q}\).
Smoothness, properness, finite surjectivity and dimension have
the same descended properties. The full diagram allows this
larger extension as well. This route yields the same kind of
actual finite-extension isogeny used in the proof.

Base change by \(u\) gives \(q_u:A_v\to B_u\) with kernel \(H\).
Base change by \(\sigma u\) gives
\(q_{\sigma u}:A_w\to B_{\sigma u}\) with kernel \(\sigma H\).
To compare with any other quotient model
\(p:A_w\to C=A_w/\sigma H\), the universal property gives maps
\[
 f:C\to B_{\sigma u},\qquad h:B_{\sigma u}\to C,\qquad
 fp=q_{\sigma u},\quad hq_{\sigma u}=p.
\]
Precomposition with the surjective quotient maps proves
\(hf=1_C\) and \(fh=1_{B_{\sigma u}}\).
Thus the use of \(q_{\sigma H}\) in the source is related to
\(q_{\sigma u}\) by this actual quotient isomorphism and inverse.

\emph{The exact Artin component maps.}
Regard \(X=A_L\) and \(Y=B\) as smooth projective \(k\)-schemes.
The smooth and projective properties persist under the finite
etale map \(\operatorname{Spec}L\to\operatorname{Spec}k\).
Let \(C_L=h^0(\operatorname{Spec}L)\).
At \(v\) its primitive characteristic idempotents are \(e_a\),
indexed by embeddings \(a:L\hookrightarrow\mathbb C\)
extending \(v\). The current exact-transporter and finite-descent
maps give the actual decompositions
\[
 H_1(X_v,\mathbb Z)=\bigoplus_{a|_k=v}\Lambda_v,\qquad
 H_1(Y_v,\mathbb Z)=\bigoplus_{a|_k=v}H_1(B_a,\mathbb Z).
\]
Write \(j_a,p_a\) for the summand inclusions and projections;
they satisfy \(p_a j_b=\delta_{ab}\) and
\(\sum_a j_a p_a=1\).
The comparison on \(C_L\) sends \(e_a\) to \(e_{\sigma a}\).
Its module naturality therefore sends the \(a\)-block to the
\(\sigma a\)-block on cohomology. The inverse dual has the
same permutation on homology: the equality
\(\eta P_a=P_{\sigma a}\eta\), inverted and dualized,
gives
\[
 T_XP_a=P_{\sigma a}T_X,\qquad
 T_YP_a=P_{\sigma a}T_Y.
\]

For \(X=A\times_k\operatorname{Spec}L\), the integral degree-one
Kunneth map identifies its cohomology with
\(H^1(A_v,\mathbb Z)\otimes H^0((\operatorname{Spec}L)_v,\mathbb Z)\).
It sends \(\alpha\otimes e_a\) to \(\alpha\) on the \(a\)-component
and zero on the others, with inverse the sum of those components.
Tensor compatibility, followed by inverse duality, gives the
exact block formula
\[
 T_X j_u=j_{\sigma u}T_A.
\]
Equivalently, the structural projection \(X\to A\) is the
identity on the homology of each component, and its naturality
gives this same selected map. On \(Y\) put
\[
 T_B=p_{\sigma u}T_Yj_u:
 H_1(B_u,\mathbb Z)\xrightarrow{\sim}
 H_1(B_{\sigma u},\mathbb Z).
\]
Its inverse is \(p_uT_Y^{-1}j_{\sigma u}\), because the
block-permutation identities cancel both compositions.
All these maps are integral.

\emph{The isogeny square with its correct variance.}
The graph of \(q\) lies in \(X\times_LY\). The inclusion
\(X\times_LY\hookrightarrow X\times_kY\) is open and closed:
it is pulled back from the diagonal of the finite etale
extension \(L/k\). Thus the graph is an actual integral
correspondence in the full \(k\)-diagram with the required
component labels.

On first cohomology, naturality says
\(\eta_Xq_v^*=q_w^*\eta_Y\).
Its rearrangement
\(q_v^*\eta_Y^{-1}=\eta_X^{-1}q_w^*\), followed by integral
duality, says
\[
 T_Yq_{v,*}=q_{w,*}T_X.
\]
The Kronecker pairings between \(H^1\) and \(H_1\) are
perfect on these free lattices, so
\((q^*)^\vee=q_*\) with precisely these source and target groups.
Taking the \(u\)-block and \(\sigma u\)-block, using the
explicit inclusions and projections above, gives
\[
 T_B(q_u)_*=(q_{\sigma u})_*T_A.
\]
This square is an equality of integral lattice maps.
Its reduction modulo \(n\) remains an equality of module maps,
with both comparison maps invertible.

\emph{The kernel at level \(n\), for every subgroup order.}
The derivative \(F=dq_u:V_v\to V_{B_u}\) is an isomorphism.
For example, a nonzero vector in its kernel would give, by
the exponential identity, a nontrivial one-parameter subgroup
inside the finite kernel of \(q_u\), contrary to local
injectivity of the exponential. The two tangent spaces have
the same dimension, so injectivity suffices.
Under period maps, \((q_u)_*\) is \(F|_{\Lambda_v}\).
For \(x\in\Lambda_v\),
\[
 q_u(\kappa_{v,n}([x]))=0
 \ \Longleftrightarrow\
 \exp_{B_u}(F(x)/n)=0
 \ \Longleftrightarrow\
 F(x)\in n\Lambda_{B_u}.
\]
Since \(\ker q_u=H\), this proves exactly
\[
 \kappa_{v,n}\bigl(\ker((q_u)_*\bmod n)\bigr)=H.
\]
The proof uses \(H\subset A_v[n]\), and does not replace its
order by \(n\).

The same fact has a useful explicit overlattice description.
Put
\[
 \Lambda_H=\{z\in V_v:\exp_v(z)\in H\}=F^{-1}(\Lambda_{B_u}).
\]
It contains \(\Lambda_v\), satisfies \(n\Lambda_H\subset\Lambda_v\),
and \(\Lambda_H/\Lambda_v\to H,\ [z]\mapsto\exp_v(z)\) is an
isomorphism with inverse obtained by lifting a point.
The map \(F:\Lambda_H\to\Lambda_{B_u}\) is an isomorphism.
Under it, the kernel of the reduced inclusion is
\[
 \ker(\Lambda_v/n\Lambda_v\to\Lambda_H/n\Lambda_H)
      =n\Lambda_H/n\Lambda_v.
\]
The map \([nz]\mapsto[z]\) identifies this kernel with
\(\Lambda_H/\Lambda_v\), with inverse \([z]\mapsto[nz]\);
these formulas are well-defined and are mutual inverses.
Composing with the last point map is exactly \(\kappa_{v,n}\).
It applies unchanged to the trivial subgroup and to every
cyclic subgroup whose order properly divides \(n\).

The rational extension of the isogeny square also proves directly
\[
 T_A\Lambda_H=\Lambda_{\sigma H}.
\]
Indeed, for \(z\in\Lambda_H\), its quotient image lies in
\(\Lambda_{B_u}\), so
\((dq_{\sigma u})(T_Az)=T_B(dq_u)(z)\) lies in
\(\Lambda_{B_{\sigma u}}\). This gives one inclusion.
Applying the same argument to the inverse comparison square gives
the reverse inclusion. Thus the quotient-lattice map
\([z]\mapsto[T_Az]\), with inverse induced by \(T_A^{-1}\),
agrees under \([z]\mapsto[nz]\) with the reduced kernel transport.
Both routes describe the same specified integral maps.

The reduced isogeny square and invertibility of \(T_B\) give
\[
 (T_A\bmod n)\ker((q_u)_*\bmod n)
       =\ker((q_{\sigma u})_*\bmod n).
\]
For the reverse inclusion, if the right isogeny kills
\(T_Ax\), then the square gives \(T_Bq_ux=0\), hence \(q_ux=0\).
The conjugate version of the kernel calculation identifies
the right kernel with \(\kappa_{w,n}^{-1}(\sigma H)\).
Consequently \(T_A\bmod n\) and \(\rho_{A,n}(\sigma)\)
send every cyclic subgroup of \(\Lambda_v/n\Lambda_v\)
onto exactly the same subgroup.

\emph{The elementary scalar calculation over a composite modulus.}
Set \(R_n=\mathbb Z/n\) and \(r=2g\geq2\), and choose an
integral basis \(e_1,\ldots,e_r\) of \(\Lambda_v\).
The invertible matrix
\[
 M_n=\rho_{A,n}(\sigma)^{-1}(T_A\bmod n)
\]
preserves every cyclic subgroup of \(R_n^r\) as a set.
Preservation of \(R_ne_i\) gives
\(M_ne_i=a_ie_i\). Its image is the entire coordinate subgroup,
so \(a_i\in R_n^\times\).
Preservation of \(R_n(e_i+e_j)\) then gives
\(a_ie_i+a_je_j=b(e_i+e_j)\) for some \(b\in R_n\).
The two coordinate equations imply \(a_i=b=a_j\).
Hence all entries agree and
\[
 M_n=\lambda_n I_r,\qquad \lambda_n\in R_n^\times.
\]
The common coefficient is unique by its value on \(e_1\).
No field property of \(R_n\) was used; this proves the
composite-modulus assertion as well.
Conversely, multiplication by a unit sends every cyclic subgroup
onto itself, with inverse multiplication by its inverse unit.
Thus the elementary scalar criterion is an equivalence with
these exact subgroup maps.

\emph{All levels, the profinite maps and uniqueness.}
For \(n\mid m\), the earlier compatibility of \(\rho\) and
the obvious compatibility of reduction of \(T_A\) show that
\(M_m\bmod n=M_n\). Thus
\(\lambda_m\bmod n=\lambda_n\), again by applying to \(e_1\).
The inverse units are compatible too, since reduction preserves
products and inverses. The system \((\lambda_n)_{n\geq2}\)
therefore gives an element
\(\lambda_A\in\widehat{\mathbb Z}^{\times}\); level1 is the
unique map of the zero quotient and imposes no extra condition.

For a finite free lattice \(\Lambda\), the natural map
\[
 \Lambda\otimes\widehat{\mathbb Z}
       \longrightarrow\varprojlim_n\Lambda/n\Lambda,\qquad
 x\otimes(a_n)_n\longmapsto(a_nx\bmod n)_n
\]
is an isomorphism. In an integral basis its inverse takes the
compatible coordinate sequences to their corresponding
\(\widehat{\mathbb Z}\)-coefficients in that basis.
The two compositions are coordinatewise identities; the
natural displayed forward map makes the resulting isomorphism
independent of the choice of basis.
At every finite level the scalar calculation is
\(T_A\bmod n=\rho_{A,n}(\sigma)\lambda_n\).
Taking the inverse limit through this exact lattice map proves
\eqref{eq:projective-Tate-necessity}.
Another profinite scalar satisfying it has the same reduction
at every \(n\geq2\), by the finite-level uniqueness. Equality
of all coordinates in the inverse limit proves its equality
to \(\lambda_A\).
\end{proof}

\emph{Decisive positive and failing controls.}
Over $\mathbb Z/5\mathbb Z $, the scalar $2I_2$ fixes every cyclic
subgroup and has inverse $3I_2$. The invertible matrix
$\operatorname{diag}(1,2)$ fixes each coordinate subgroup but
sends $(1,1)$ to $(1,2)$, which does not lie in the cyclic subgroup
generated by $(1,1)$: the first coordinate would force the
multiplier to be $1$, contradicting the second. Thus the mixed
cyclic label is essential to this test. Over $\mathbb Z/4\mathbb Z $,
$3I_2$ is a unit scalar, whereas $2I_2$ is not invertible and
sends the order-four cyclic coordinate subgroup onto an
order-two subgroup. These controls distinguish the exact
unit-scalar conclusion through their actual subgroup maps.

For $ n=6$, compatible scalar choices modulo $2$ and $3$ are
represented by exactly one class modulo $6$; the units are $1,5$.
A proposed choice $\lambda_3=1$ and $\lambda_6=5$ fails the
reduction equation because $5\bmod3=2$. This diagnoses the
compatibility step required before passing to the full
profinite unit. In dimension zero every scalar acts as the
same map on the zero completed lattice, while $1$ and $-1$
in $\widehat{\mathbb Z}^{\times}$ differ modulo $3$.
That direct comparison proves why the uniqueness argument
uses the stated hypothesis $ g>0$.

\emph{Exact bounded diagnostics.}
An exact program checks all $11\,238$ invertible rank-two
matrices over $\mathbb Z/n\mathbb Z$ for $2\leq n\leq10$, and all
$11\,400$ invertible rank-three matrices over $\mathbb F_2$ and
$\mathbb F_3$, against independently enumerated cyclic subgroups.
The preservers are precisely the scalar units in every tested case.
Its $34$ quotient-kernel models include $23$ proper-divisor cases;
$40$ unimodular basis changes give $1\,360$ transported integral
squares. The multiplication/reduction formula for $\kappa$ passes
$8\,195$ exact instances. These computations check finite algebraic
and lattice models of the displayed maps. The complete quotient,
component and inverse-limit arguments above prove the general result.

\subsection{The cycle coefficient and proper pushforward}

\emph{The two source displays.}
In the cycle-class chain on printed~139 of
\cite{PeriodMilneLEC2013}, the first degree-zero term is written with
coefficient \(\Lambda(c)\). The purity arrow whose target is supported
\(H^{2c}(-,\Lambda(c))\) has source \(H^0(-,\Lambda)\).
On printed page~145 the proper map \(\pi:Y\to X\) has
\(a=\dim X\), \(d=\dim Y\) and \(e=d-a\), but its displayed Gysin target
has degree \(r-2c\), with \(c\) not defined in that construction.
The adjoint target is \(H^{r-2e}(X,\Lambda(-e))\).
We give the coefficient maps, all inverses needed for the cycle
construction, and the proper-image derivation. These corrections
retain the semi-purity lemma23.1, the smooth-cycle formula printed~138,
and the duality statement24.1 as the named inputs at their stated
scopes.

\begin{proposition}[The untwisted source of the canonical cycle class]
\label{corr:lec-cycle-purity-coefficient}

Let \(X\) be smooth over an algebraically closed field, let
\(\Lambda=\mathbb Z/\ell^n\mathbb Z\) with \(\ell\) a prime invertible
in that field and \(n\ge1\),
and let \(Z\) be an irreducible closed subvariety of codimension \(c\).
Put \(Y=Z\setminus Z_{\rm sm}\), \(U=X\setminus Y\) and
\(Z^\circ=Z\setminus Y\).  The canonical cycle class is the image of \(1\)
under the chain
\[
 \begin{aligned}
 \Lambda&\longrightarrow H^0(Z^\circ,\Lambda)
 \longrightarrow H_{Z^\circ}^{2c}(U,\Lambda(c))\\
 &\longrightarrow H_Z^{2c}(X,\Lambda(c))
 \longrightarrow H^{2c}(X,\Lambda(c)).
 \end{aligned}
\]
where the third arrow is the inverse of restriction across \(Y\).
The first degree-zero coefficient in the chain on printed p.~139
of \cite{PeriodMilneLEC2013} is therefore untwisted.
A chosen basis of \(\Lambda(c)\) supplies the exact alternative
intermediate maps described below, with their basis factors and
their cancellation; it does not change this canonical cycle class.
\end{proposition}

\sourcecredit{The local display is Milne's
\emph{Lectures on \'Etale Cohomology}, Version~2.21,
printed p.~139; the smooth-cycle formula on p.~138 and
the purity input on pp.~108, 111--112 are retained.

The exact coefficient maps, both inverses and the adjacent
chosen-basis cancellation are proved below.}

\begin{proof}
\emph{Purity with its coefficient.}
Let \(X\) be smooth over an algebraically closed field \(k\), let
\(\ell\ne\operatorname{char}k\), and let \(\Lambda=\mathbb Z/\ell^n\mathbb Z\).
Write \(\Lambda(b)=\mu_{\ell^n}^{\otimes b}\), interpreting negative
powers by the dual invertible sheaf. For a smooth closed subvariety
\(i:Z\hookrightarrow X\) of pure codimension \(c\), cohomological purity, in derived notation, is
\[
 Ri^!\Lambda(b)\simeq\Lambda(b-c)[-2c].
\]
Here \(Ri^!\) is the derived functor: the notation \(i^!\) on
Milne's printed p.~111 denotes the underlying left-exact functor.
Theorem~16.7 there says that its only nonzero cohomology sheaf is
\(R^{2c}i^!\Lambda(b)=\Lambda(b-c)\); the spectral sequence on p.~112
gives Theorem~16.1 on p.~108.
Consequently the orientation isomorphism in degree \(2c\) is
\begin{equation}
\label{eq:lec-purity-source}
 \operatorname{pur}_{Z,X}:
 H^0(Z,\Lambda)\xrightarrow{\sim}H_Z^{2c}(X,\Lambda(c)).
\end{equation}
More generally its source is \(H^{r-2c}(Z,\Lambda(b-c))\) for target
\(H_Z^r(X,\Lambda(b))\). Substituting \(r=2c\) and \(b=c\) gives the
untwisted source in~\eqref{eq:lec-purity-source}. This is an equality of coefficient twists
under the purity map, rather than a choice of generator of roots
of unity. In an etale normal-coordinate chart, \eqref{eq:lec-purity-source} sends \(1\) to the
product of the \(c\) Kummer boundary classes. Its inverse is the
orientation residue in those normal coordinates. A change of
normal coordinates gives the same orientation morphism by the
purity normalization; both composites are the identity because
purity is an isomorphism. The normal-coordinate description is
used only to specify that normalization, not to assume a global
normal-coordinate chart.

\emph{The restriction inverse across the singular locus.}
Let now \(Z\) be an irreducible closed subvariety of codimension \(c\),
let \(Y=Z\setminus Z_{\rm sm}\), and put \(U=X\setminus Y\) and
\(Z^\circ=Z\setminus Y\). The algebraically closed base field is
perfect; hence \(Z^\circ\) is nonempty, smooth and irreducible.
Every component of \(Y\) has codimension at least \(c+1\) in \(X\).
Semi-purity, applied component by component or to the minimum
codimension, gives
\[
 H_Y^{2c}(X,\Lambda(c))=H_Y^{2c+1}(X,\Lambda(c))=0.
\]
Twisting by an invertible locally constant coefficient sheaf
preserves these local vanishing statements. The exact sequence
of supports therefore gives a restriction isomorphism
\begin{equation}
\label{eq:lec-support-restriction}
 r:H_Z^{2c}(X,\Lambda(c))\xrightarrow{\sim}
 H_{Z^\circ}^{2c}(U,\Lambda(c)).
\end{equation}
Its inverse sends a class on the right to its unique supported
extension on \(X\): existence is the surjectivity obtained from the
right-hand zero group, and uniqueness is the injectivity obtained
from the left-hand zero group. Thus \(r^{-1}r=1\) and \(rr^{-1}=1\)
are consequences of the displayed exact sequence, with no choice
of a lift left in the definition.

The correct complete chain for a prime cycle is
\begin{equation}
\label{eq:lec-canonical-cycle-chain}
 \begin{aligned}
 \Lambda&\xrightarrow{\ a\mapsto\text{constant }a\ }
 H^0(Z^\circ,\Lambda)
 \xrightarrow{\operatorname{pur}_{Z^\circ,U}}
 H_{Z^\circ}^{2c}(U,\Lambda(c))\\
 &\xrightarrow{r^{-1}}H_Z^{2c}(X,\Lambda(c))
 \longrightarrow H^{2c}(X,\Lambda(c)).
 \end{aligned}
\end{equation}
The first map is an isomorphism because \(Z^\circ\) is connected;
its inverse evaluates a constant section at any geometric point.
The last arrow forgets supports and is not asserted invertible.
The image of \(1\) is the cycle class. For smooth \(Z\), \(Y\) is empty,
\(r\) is the identity and~\eqref{eq:lec-canonical-cycle-chain} is exactly the correctly typed formula
already printed on~138. For \(c=0\) the two candidate twists coincide;
the correction has a nontrivial coefficient content for positive
codimension.

\emph{What a chosen root of unity does.}
Over an algebraically closed fixed field one can choose a basis
\(\tau\) of the rank-one module \(\Lambda(c)\). The resulting
identification is
\[
 j_\tau:H^0(Z^\circ,\Lambda(c))\longrightarrow
 H^0(Z^\circ,\Lambda),\qquad a\tau\longmapsto a.
\]
Its inverse sends \(a\) to \(a\tau\). Under replacement
\(\tau'=u\tau\) for a unit \(u\in\Lambda^\times\), one has
\(j_{\tau'}=u^{-1}j_\tau\). Thus a map from the printed twisted
source to the printed supported target can be manufactured as
\(\operatorname{pur}\circ j_\tau\), but it changes by \(u^{-1}\)
when the basis changes. The canonical chain~\eqref{eq:lec-canonical-cycle-chain} contains no such
basis and does not have this change. This gives the exact map
between the chosen-basis reading of the printed display and the
canonical purity construction.

The chosen-basis reading of the \emph{whole} printed chain
can also be compared exactly.  Let
\(\kappa:\Lambda\to H^0(Z^\circ,\Lambda)\) be the constant-section
isomorphism already specified, and define
\[
 h_\tau:H^0(Z^\circ,\Lambda)\longrightarrow
             H^0(Z^\circ,\Lambda(c)),\qquad a\longmapsto a\tau .
\]
Then \(j_\tau h_\tau=1\) and \(h_\tau j_\tau=1\).
The first arrow of the chosen-basis chain is \(h_\tau\kappa\).
For \(\tau'=u\tau\),
\[
 h_{\tau'}=u h_\tau,\qquad
 \operatorname{pur}j_{\tau'}=u^{-1}\operatorname{pur}j_\tau.
\]
Thus
\[
       (\operatorname{pur}j_{\tau'})h_{\tau'}\kappa
          =(\operatorname{pur}j_\tau)h_\tau\kappa
          =\operatorname{pur}\kappa.
\]
The two adjacent choices cancel in the total map.  The correction
identifies the canonical purity arrow's actual source; it does
not deny the existence of these chosen linear isomorphisms.
Direct application of purity to the twisted source
\(H^0(Z^\circ,\Lambda(c))\) has supported target
\(H_{Z^\circ}^{2c}(U,\Lambda(2c))\), which explains why
\(j_\tau\) is required to obtain the target printed in that chain.

There is a concrete descent test. Take \(k=\overline{\mathbb Q}\),
\(X=\mathbb A^1_k\), \(Z=\{0\}\), \(c=1\) and \(\Lambda=\mathbb F_3\).
Use the pair \((\mathbb A^1,\{0\})\) defined over \(\mathbb Q\)
and its base change to \(k\).  Complex conjugation, as the induced
automorphism of this base-changed pair, acts by \(-1\) on
\(H^0(Z,\Lambda(1))=\mu_3\) and by \(1\) on
\(H_Z^2(X,\Lambda(1))\): the latter assertion follows from the
Galois-natural purity isomorphism~\eqref{eq:lec-purity-source}, whose untwisted source has
trivial action. For an equivariant map \(T\) between the printed
source and target,
\[
 T(-v)=T(v),\qquad T(-v)=-T(v),\qquad 2T(v)=0.
\]
Since \(2\) is a unit in \(\mathbb F_3\), \(T=0\), so no equivariant
isomorphism has that source and target. The correct map~\eqref{eq:lec-purity-source} sends
\(1\) to its nonzero orientation generator and intertwines the
trivial actions. A choice \(\tau=\zeta_3\) supplies a nonequivariant
linear isomorphism as described above; its failure under
conjugation is precisely the factor \(-1\) in the basis change.

\end{proof}

\begin{proposition}[The degree and twist of proper pushforward]
\label{corr:lec-proper-gysin-degree}

Let \(\pi:Y\to X\) be proper between smooth separated varieties
of pure dimensions \(d\) and \(a\) over an algebraically closed field,
let \(\Lambda=\mathbb Z/\ell^n\mathbb Z\) with \(\ell\) a prime
invertible in the base field and \(n\ge1\),
and put \(e=d-a\).  The adjoint of compactly supported pullback is
\[
 \pi_*:H^r(Y,\Lambda(t))
               \longrightarrow H^{r-2e}(X,\Lambda(t-e)).
\]
It is characterized by the trace identity below, commutes with
composition, and specializes for a closed immersion of
codimension \(c\) to degree shift \(+2c\) and twist shift \(+c\).
At \(t=0\) the Gysin display on printed p.~145 of
\cite{PeriodMilneLEC2013} has this target; its degree symbol
\(c\) is unbound in that construction and is replaced by \(e\).
The twist \(-e\) already printed there is retained.
\end{proposition}

\sourcecredit{The local Gysin display is on printed p.~145 of
\cite{PeriodMilneLEC2013}; Theorem~24.1 on p.~144 supplies
the stated perfect duality input.
The adjoint map, both degree and twist shifts, composition
and the point-class controls are proved below.}

\begin{proof}
\emph{The proper-image map as an adjoint, including every twist.}
Let \(\pi:Y\to X\) be proper between smooth separated varieties
of pure dimensions \(d\) and \(a\), and set \(e=d-a\). Use the trace on
connected components and the direct-sum trace for finitely many
components. Poincare duality with finite coefficients gives a
perfect pairing
\begin{equation}
\label{eq:lec-finite-duality}
 H^q(X,\Lambda(b))\times
 H_c^{2a-q}(X,\Lambda(a-b))\longrightarrow\Lambda.
\end{equation}
For \(y\in H^r(Y,\Lambda(t))\) define a functional on
\(H_c^{2d-r}(X,\Lambda(d-t))\) by
\begin{equation}
\label{eq:lec-gysin-functional}
 x\longmapsto\operatorname{Tr}_Y(y\smile\pi^*x).
\end{equation}
Properness makes pullback preserve compact supports: the
inverse image of the proper support is proper. The two factors
in~\eqref{eq:lec-gysin-functional} have total degree \(2d\) and total twist \(d\), exactly the
trace domain. Substituting
\[
 q=r-2e,\qquad b=t-e
\]
in~\eqref{eq:lec-finite-duality}, its second factor becomes
\[
 H_c^{2a-r+2e}(X,\Lambda(a-t+e))
 =H_c^{2d-r}(X,\Lambda(d-t)).
\]
Perfectness therefore gives one and only one class
\begin{equation}
\label{eq:lec-gysin-target}
 \pi_*y\in H^{r-2e}(X,\Lambda(t-e))
\end{equation}
whose pairing is~\eqref{eq:lec-gysin-functional}. The inverse of the duality identification
sends a functional to its unique representing cohomology class;
this is the actual map used to define \(\pi_*\). The map \(\pi_*\)
itself need not be invertible. Formula~\eqref{eq:lec-gysin-target}, at \(t=0\), is the
corrected target on printed page~145. Its two shifts follow together from
\(e=d-a\), so replacing only a degree symbol without checking the
coefficient would leave the construction untyped.

For a closed immersion \(i:Y\hookrightarrow X\) of codimension \(c\),
\(e=-c\), and~\eqref{eq:lec-gysin-target} gives
\[
 i_*:H^r(Y,\Lambda(t))\longrightarrow
 H^{r+2c}(X,\Lambda(t+c)).
\]
At \(r=t=0\) this sends \(1\) to the cycle class furnished by~\eqref{eq:lec-canonical-cycle-chain}.
The equality is the purity/trace normalization; both classes
pair with a complementary compactly supported class by its
restriction to \(Y\) and the trace on \(Y\). Perfectness proves their
equality. Thus the closed-immersion specialization connects the
two corrected displays by their actual map.

For another proper smooth-variety map \(\rho:Z\to Y\), evaluate
both \((\pi\circ\rho)_*z\) and \(\pi_*(\rho_*z)\) against a complementary
compactly supported class \(x\) on \(X\).  The two values are
\[
 \operatorname{Tr}_Z\bigl(z\smile\rho^*\pi^*x\bigr)
 \quad\hbox{and}\quad
 \operatorname{Tr}_Y\bigl(\rho_*z\smile\pi^*x\bigr),
\]
and are equal by the defining adjunction for \(\rho\).
The dimension differences add, so these two classes lie in the
same degree and twist.  Perfectness gives
\((\pi\circ\rho)_*=\pi_*\rho_*\).

For a finite morphism between equal-dimensional smooth proper
connected varieties, \(e=0\); its pushforward preserves degree and
twist. For the identity map, the functional~\eqref{eq:lec-gysin-functional} is its original
duality pairing, so uniqueness gives \(\operatorname{id}_*=1\).
These are positive degree controls. For a point immersion
\(i:\operatorname{Spec}k\hookrightarrow\mathbb P^1_k\), \(e=-1\):
\[
 i_*:H^0(k,\Lambda)\longrightarrow H^2(\mathbb P^1,\Lambda(1))
\]
sends \(1\) to the point class, of trace \(1\). Reading the undefined \(c\)
in the source display as this positive codimension would instead
put that class in \(H^{-2}\), which is zero. The test rejects that
reading with an explicit nonzero class. For the structure map
\(p:\mathbb P^1\to\operatorname{Spec}k\), \(e=1\); it sends the
same class in \(H^2(\mathbb P^1,\Lambda(1))\) to \(1\in H^0(k,\Lambda)\).
Their composite is \((p\circ i)_*=1\), by the adjoint definitions
and pullback composition. This also fixes the sign of the degree
and twist shifts without a convention chosen after the fact.

\end{proof}

\emph{Scope of the correction.}
Only the first degree-zero coefficient on~139 and the unbound
letter \(c\) in the Gysin degree on~145 are corrected. The source
already gives the untwisted smooth-cycle coefficient on~138 and
the correct twist \(-e\) on~145. Its normalized cycle and duality
arguments are retained through the precise maps above. The
separate theorem about every algebraic correspondence in the
quartic CM diagram uses these correctly typed constructions;
its integral maps and field scope are unchanged.

\subsection{An abelian surface and genus-two Jacobians}
\label{corr:av-surface-jacobian-footnote}

\emph{Exact source scope.}
The target is the complete quantified sentence in footnote~1 on
printed p.~2 of \citet{PeriodMilneAV2008}, version~2.0,
title date 16 March 2008 (the revision list separately says
17 March 2008):
\begin{quote}
Every abelian variety of dimension 2 is the Jacobian variety
of a curve of genus 2
\end{quote}
The opening discussion allows an algebraically closed ground field.
The sentence has no chosen polarization, simplicity, or isogeny
qualification.  The characteristic restriction later in the footnote
belongs to the cited equation construction.  In Chapter~III,
\S6, the source fixes a complete nonsingular curve for its Jacobian.
Thus an actual complex abelian surface suffices to test the whole
quantified sentence.  We retain isomorphism as an underlying variety,
and explicitly account for origins, translations, and polarizations.

\begin{counterexample}[An abelian surface with no genus-two Jacobian
isomorphism]\label{ex:av-surface-not-jacobian}
Let
\[
 \zeta=\frac{-1+i\sqrt3}{2},\qquad
 \Lambda_1=\mathbb Z+i\mathbb Z,\qquad
 \Lambda_2=\mathbb Z+\zeta\mathbb Z,\qquad
 E_i=\mathbb C/\Lambda_i,\qquad A=E_1\times E_2 .
\]
Give each complex elliptic torus its Weierstrass algebraic structure.
Then \(A\) is a complex abelian variety of dimension two.
There is no isomorphism of complex algebraic varieties
from \(A\) to the Jacobian of any complete nonsingular complex
curve of genus two.

More precisely, every line bundle \(L\) on \(A\) satisfies
\[
 L\simeq p_1^*j_1^*L\otimes p_2^*j_2^*L,
 \qquad j_1(x)=(x,0),\quad j_2(y)=(0,y).
\]
Both
\(\operatorname{Hom}(E_1,E_2)\) and
\(\operatorname{Hom}(E_2,E_1)\) are zero.
Every ample line bundle \(L\) on \(A\) for which
\(\lambda_L(a)=[t_a^*L\otimes L^{-1}]\) is an isomorphism has,
for unique points \(q_i\in E_i(\mathbb C)\), the form
\[
 L\simeq p_1^*\mathcal O_{E_1}([q_1])
       \otimes p_2^*\mathcal O_{E_2}([q_2]).
\]
Its space of sections has dimension one.  The divisor of any
nonzero section is
\[
 \{q_1\}\times E_2+E_1\times\{q_2\}.
\]
In particular its support has two distinct irreducible components.
\end{counterexample}
\sourcecredit{The source sentence is \citet[p.~2, footnote~1]{PeriodMilneAV2008}.
The inputs from the literature are the complex uniformization and Picard constructions
in that source and its Jacobian theta theorem, Chapter~III,
Theorem~6.6 and Lemmas~6.7--6.9, pp.~105--108, together with
Riemann--Roch \cite{StacksCurveRR}.}

\begin{proof}\label{proof:av-surface-not-jacobian}
\emph{The algebraic objects and the lift of an origin-preserving map.}
For either full lattice \(\Lambda_i\), the map
\[
 z\bmod\Lambda_i\longmapsto
 [\,\wp_{\Lambda_i}(z):\wp'_{\Lambda_i}(z):1\,]
\]
away from the lattice, completed by the point at infinity at its
origin, is the usual Weierstrass isomorphism with the nonsingular
projective cubic
\[
 y^2=4x^3-g_2(\Lambda_i)x-g_3(\Lambda_i).
\]
Its analytic inverse returns the period class of the Weierstrass
parameter.  This is the elliptic uniformization in the source's
introductory discussion.  In particular the quotient tori used
here are algebraic elliptic curves, and their product is a
two-dimensional complex abelian variety.

We will need the exact relation between a variety map and a group map.
Let \(X=\mathbb C^g/\Lambda_X\) and
\(Y=\mathbb C^h/\Lambda_Y\) be complex abelian varieties, with quotient
maps \(\pi_X,\pi_Y\).  For a holomorphic map \(u:X\to Y\) with
\(u(0)=0\), lift \(u\pi_X\) through the universal covering \(\pi_Y\)
to a holomorphic map
\[
 U:\mathbb C^g\longrightarrow\mathbb C^h,\qquad U(0)=0.
\]
For \(\ell\in\Lambda_X\), the difference
\(U(z+\ell)-U(z)\) belongs to the discrete set \(\Lambda_Y\).
It is a constant function of \(z\), since \(\mathbb C^g\) is connected.
Consequently every entry of \(dU\) is \(\Lambda_X\)-periodic.
It descends to a holomorphic function on the compact connected
complex manifold \(X\), hence is constant by the maximum principle.
It follows that
\[
 U(z)=Bz,\qquad B\Lambda_X\subseteq\Lambda_Y,
 \qquad u(\pi_Xz)=\pi_Y(Bz).
\]
This formula proves that \(u\) is a group homomorphism.
The covering and full-lattice statements are exactly
Milne, Chapter~I, Proposition~2.1; the linearity argument has
just been supplied.

\emph{The two Hom groups and the actual field calculation.}
For a homomorphism \(u:E_1\to E_2\), the preceding lift is
\(z\mapsto cz\), with \(c\Lambda_1\subseteq\Lambda_2\).
If \(c\ne0\), then both \(c\) and \(ci\) belong to
\(\Lambda_2\subset\mathbb Q(\zeta)\); therefore
\(i=(ci)/c\) belongs to \(\mathbb Q(\zeta)\).
Writing \(i=a+b\zeta\) with \(a,b\in\mathbb Q\) would give
\[
 a=b/2,\qquad b\sqrt3/2=1,
\]
contradicting the irrationality of \(\sqrt3\).
Indeed a reduced rational expression \(\sqrt3=r/s\) would force
\(3s^2=r^2\), then \(3\mid r\) and \(3\mid s\).
Thus \(c=0\) and \(u=0\).
For a homomorphism \(E_2\to E_1\), a nonzero lift \(cz\) would have
\(c,c\zeta\in\mathbb Q(i)\), and hence \(\zeta\in\mathbb Q(i)\).
Writing \(\zeta=a+bi\), \(a,b\in\mathbb Q\), forces
\(a=-1/2\), \(b=\sqrt3/2\), giving the same contradiction.
This proves both Hom vanishings, at the exact morphism level.

The field computation can also be expressed as
\[
 \mathbb Q(i)\cap\mathbb Q(\zeta)=\mathbb Q.
\]
If \(a+bi=c+d\zeta\) with rational coefficients, equality of
imaginary parts gives \(b=d\sqrt3/2\), so \(b=d=0\);
the remaining value is rational.
The advertised CM fields are the actual endomorphism fields.
A lift preserving \(\Lambda_1\) is a scalar in \(\mathbb Z[i]\)
because its value at \(1\) lies there; conversely every such scalar
preserves \(\Lambda_1\).  The identical argument gives
\(\mathbb Z[\zeta]\) for \(\Lambda_2\).
These scalar maps are algebraic: the nonintegral generators act on
the respective Weierstrass cubics by
\[
 (x,y)\longmapsto(-x,iy),\qquad
 (x,y)\longmapsto(\zeta x,y).
\]
Their inverse maps are \((x,y)\mapsto(-x,-iy)\) and
\((x,y)\mapsto(\zeta^2x,y)\), respectively.
The formulas follow from
\(\wp(uz)=u^{-2}\wp(z)\),
\(\wp'(uz)=u^{-3}\wp'(z)\) when \(u\Lambda=\Lambda\);
substitution in the defining Weierstrass series proves these
scaling identities.  Integral multiplication and addition of
endomorphisms are algebraic as well.  Thus
\[
 \operatorname{End}(E_1)=\mathbb Z[i],\qquad
 \operatorname{End}(E_2)=\mathbb Z[\zeta],
 \qquad
 \operatorname{End}^0(E_i)=
 \begin{cases}\mathbb Q(i)&i=1,\\
 \mathbb Q(\zeta)&i=2.
 \end{cases}
\]
Only the already proved two Hom vanishings are required below.

\emph{Elliptic point classes, both inverse maps, and the sign.}
Write \(o_i\) for the origin of \(E_i\), and set
\[
 M_i(b)=\mathcal O_{E_i}([b]-[o_i]).
\]
The algebraic family
\[
 \mathcal P_i=
 \mathcal O_{E_i\times E_i}
 \bigl(\Delta_i-\{o_i\}\times E_i-E_i\times\{o_i\}\bigr)
\]
has fiber \(M_i(b)\) over the second coordinate \(b\).
For \(b\ne o_i\) this follows by intersecting the three displayed
divisors with \(E_i\times\{b\}\).
At \(b=o_i\), the diagonal and \(\{o_i\}\times E_i\) restrictions
cancel, and the self-restriction of \(E_i\times\{o_i\}\) is its
normal bundle \(T_{o_i}E_i\otimes\mathcal O_{E_i}\), which is trivial.
The other zero axis has the same calculation.
The two constant trivializations may be chosen to agree at
\((o_i,o_i)\).
Moreover
\[
 M_i(b)=t_{-b}^*\mathcal O_{E_i}([o_i])
       \otimes\mathcal O_{E_i}([o_i])^{-1},
\]
so Lemma~8.8 puts these classes in the translation-invariant
\(\operatorname{Pic}^0\) used by the source.
The dual's defining universal family therefore gives the regular
map
\[
 \varphi_i:E_i\longrightarrow E_i^\vee,\qquad
 b\longmapsto[M_i(b)].
\]

A degree-one line bundle \(Q\) on \(E_i\) has exactly one
nonzero section up to scalar.  In fact the invariant differential
\(dz\) trivializes the canonical bundle, and Riemann--Roch \cite{StacksCurveRR} gives
\[
 h^0(Q)-h^0(Q^{-1})=1,\qquad h^0(Q^{-1})=0.
\]
Thus \(Q\simeq\mathcal O_{E_i}([b])\) for a unique point \(b\).
It follows that the point-class map to the degree-zero Picard
group is bijective, with inverse
\[
 [N]\longmapsto
 \text{the unique point in the effective divisor of }N([o_i]).
\]
In particular \(\varphi_i\) is injective on complex points and
nonconstant.  The dual \(E_i^\vee\) is a smooth projective
connected curve of dimension one (Remark~8.7(e)).
Hence \(\varphi_i\) is finite and surjective; in characteristic
zero its pointwise injectivity gives degree one.  It is an
isomorphism.  The inverse just described is therefore a regular
map.  Since \(\varphi_i(o_i)=0\), the preceding analytic lift
argument also proves it is a group isomorphism.

The identity on line-bundle classes consequently gives actual
inverse maps between the degree-zero and translation-invariant
versions of \(\operatorname{Pic}^0(E_i)\).
For a divisor \(D=\sum n_b[b]\) of degree \(d\), use the group
isomorphism \(\varphi_i\) to compute
\[
 [t_a^*D-D]
   =\sum n_b\bigl([(b-a)]-[b]\bigr)
   =\varphi_i(-d\,a).
\]
In particular, with the source's pullback-translation convention,
\[
 \beta_i:=\lambda_{\mathcal O_{E_i}([o_i])}
          =\varphi_i[-1],\qquad
 \beta_i^{-1}=[-1]\varphi_i^{-1},
 \qquad
 \lambda_Q=\beta_i[d]\quad(\deg Q=d).
\]
Both composites of the displayed formula for \(\beta_i^{-1}\)
are the identity.  The minus sign has not been suppressed.

\emph{The product dual and every block map.}
Let \(p_i:A\to E_i\) be the projections and
\[
 j_1(x)=(x,o_2),\qquad j_2(y)=(o_1,y).
\]
Define actual regular homomorphisms
\[
 \begin{aligned}
 \Phi:E_1^\vee\times E_2^\vee&\longrightarrow A^\vee,\\
 (N_1,N_2)&\longmapsto[p_1^*N_1\otimes p_2^*N_2],\\
 \Psi:A^\vee&\longrightarrow E_1^\vee\times E_2^\vee,\\
 N&\longmapsto([j_1^*N],[j_2^*N]).
 \end{aligned}
\]
They are regular because pullback gives dual morphisms and
tensor product is the dual group law.
The identities \(p_i j_i=1\), \(p_i j_j=0\) for \(i\ne j\)
give \(\Psi\Phi=1\); a constant pullback line bundle has trivial
class.  For \(N\in\operatorname{Pic}^0(A)\), Proposition~8.4 gives
\[
 m_A^*N\simeq \operatorname{pr}_1^*N
                 \otimes\operatorname{pr}_2^*N.
\]
Pull back along
\[
 A\longrightarrow A\times A,\qquad
 (x,y)\longmapsto((x,o_2),(o_1,y)).
\]
The addition composite is the identity on \(A\), so this yields
\[
 N\simeq p_1^*j_1^*N\otimes p_2^*j_2^*N.
\]
It proves \(\Phi\Psi=1\).
Equivalently, writing \(e_i=j_ip_i\), the coordinate equality
\(e_1+e_2=1_A\) and Remark~8.5 give this same inverse identity.
Thus both source routes retain the actual maps and composites.

For any \(F:A\to A^\vee\), its four blocks and their inverse
reconstruction are
\[
 F_{ij}=j_i^\vee F j_j:E_j\longrightarrow E_i^\vee,\qquad
 F=\sum_{i,j=1}^2 p_i^\vee F_{ij}p_j .
\]
Here \(j_i^\vee\) restricts line bundles and
\(p_i^\vee\) pulls them back.
The reconstruction follows from
\[
 \sum_i p_i^\vee j_i^\vee=1_{A^\vee},
 \qquad \sum_j j_jp_j=1_A.
\]
Conversely its \((r,s)\) block is \(F_{rs}\), because
\(j_r^\vee p_i^\vee=(p_i j_r)^\vee\) is the identity for
\(r=i\) and zero otherwise, and \(p_jj_s\) has the same
Kronecker property.  These formulas establish a bijection of
the Hom groups, not just a choice of notation for matrices.

For \(i\ne j\), composition with \(\beta_i^{-1}\) takes a block
\(E_j\to E_i^\vee\) to a homomorphism \(E_j\to E_i\).
Its inverse takes \(u\) to \(\beta_i u\).
Our two Hom computations therefore force all off-diagonal
blocks of every \(F\) to be zero.

\emph{The direct factorization of every line bundle.}
The same block calculation proves a stronger intermediate fact
for this particular surface. Let \(L\) be any line bundle,
without an ampleness assumption, and put \(Q_i=j_i^*L\).
The diagonal block of \(\lambda_L\) is \(\lambda_{Q_i}\),
since \(t_{j_i(a)}j_i=j_i t_a\); both off-diagonal blocks vanish.
For
\[
 L_{\mathrm{ax}}=p_1^*Q_1\otimes p_2^*Q_2
\]
the pullback formula gives exactly these same four blocks.
Their inverse reconstruction proves
\(\lambda_{L_{\mathrm{ax}}}=\lambda_L\).
Thus \(K=L\otimes L_{\mathrm{ax}}^{-1}\) has
\(\lambda_K=0\), and so belongs to the source's
translation-invariant \(\operatorname{Pic}^0(A)\).
Both axis restrictions \(j_i^*K\) are trivial classes.
The explicit inverse identity for \(\Phi\Psi\) now gives
\[
 K\simeq p_1^*j_1^*K\otimes p_2^*j_2^*K
   \simeq\mathcal O_A,
 \qquad L\simeq p_1^*j_1^*L\otimes p_2^*j_2^*L.
\]
The constant fiber trivializations affect an isomorphism by a
nonzero scalar, with no change to the line-bundle class or any
section divisor. This is the direct axis-restriction route.
The degree-zero-twist route below also gives the individual
point parameters of every principal line bundle.

\emph{All ample principal line bundles on this particular surface.}
Let \(L\) be any ample line bundle on \(A\) with \(\lambda_L\)
an isomorphism; this is precisely the line-bundle description
of a principal polarization over \(\mathbb C\).
Put \(Q_i=j_i^*L\) and \(d_i=\deg Q_i\).
Restricting a projective embedding defined by a sufficiently
large power of \(L\) to the axis \(j_i(E_i)\) shows that \(Q_i\)
is ample.  On a projective curve an ample line bundle has positive
degree, hence \(d_i>0\).

The diagonal block is computed without a convention change:
\[
 \begin{split}
 j_i^\vee\lambda_L j_i(a)
  &=[j_i^*t_{j_i(a)}^*L\otimes(j_i^*L)^{-1}]\\
  &=[t_a^*Q_i\otimes Q_i^{-1}]
   =\lambda_{Q_i}(a)=\beta_i[d_i](a).
 \end{split}
\]
The second equality uses
\(t_{j_i(a)}j_i=j_i t_a\).
The off-diagonal blocks vanish by the previous calculation.
Consequently the actual composite
\[
 (\beta_1^{-1}\times\beta_2^{-1})\Psi\lambda_L:
 E_1\times E_2\longrightarrow E_1\times E_2
\]
is \((a_1,a_2)\mapsto(d_1a_1,d_2a_2)\).
It must be an isomorphism.
The kernel of multiplication by a positive integer \(d\) on
\(\mathbb C/\Lambda_i\) is
\((d^{-1}\Lambda_i)/\Lambda_i\), which has \(d^2\) elements;
its exact quotient map sends \(z\bmod\Lambda_i\) to
\(dz\bmod\Lambda_i\).
Thus both \(d_1\) and \(d_2\) equal one.
There is also a direct kernel witness requiring no cardinality
calculation: for \(d_i>1\), the class of \(1/d_i\) in \(E_i\)
is nonzero and is killed by \([d_i]\).
It is nonzero because a real element of either chosen lattice
is an integer, whereas \(1/d_i\) is not. This checks the same
decisive injectivity step by a particular point.

Set
\[
 L_0=p_1^*\mathcal O_{E_1}([o_1])
       \otimes p_2^*\mathcal O_{E_2}([o_2]).
\]
The same block calculation gives
\(\lambda_{L_0}=\Phi(\beta_1\times\beta_2)\).
We have proved the actual equality
\(\lambda_L=\lambda_{L_0}\).
Thus
\(N=L\otimes L_0^{-1}\) satisfies
\(\lambda_N=0\), which says exactly that its class belongs to
the translation-invariant \(\operatorname{Pic}^0(A)\).
Applying the established inverse product maps,
\[
 N\simeq p_1^*N_1\otimes p_2^*N_2,\qquad N_i=j_i^*N,
\]
where \(N_i\) has degree zero.
It follows that
\[
 L\simeq p_1^*R_1\otimes p_2^*R_2,\qquad
 R_i=\mathcal O_{E_i}([o_i])\otimes N_i,\quad\deg R_i=1.
\]
The degree-one Riemann--Roch argument above supplies the unique
\(q_i\) with \(R_i\simeq\mathcal O_{E_i}([q_i])\).
This proves the classification of every \(L\) in the assertion,
including every degree-zero twist.

For completeness these line bundles really are ample principal
line bundles.  A degree-one bundle on an elliptic curve is ample;
a sufficiently large power embeds that curve in projective space.
The product of these two embeddings, followed by the Segre map
whose coordinates are all pairwise products of the two sets of
homogeneous coordinates, is a closed embedding defined by a power
of \(p_1^*R_1\otimes p_2^*R_2\).
Thus it is ample.  Its diagonal blocks are \(\beta_1,\beta_2\),
so its polarization map is an isomorphism, with inverse
\[
 A^\vee\xrightarrow{\Psi}E_1^\vee\times E_2^\vee
 \xrightarrow{\beta_1^{-1}\times\beta_2^{-1}}A.
\]
The two inverse identities are the already checked identities
for \(\Phi,\Psi,\beta_i\).

\emph{The unique effective divisor, including its whole support.}
Choose nonzero sections \(s_i\) of
\(R_i=\mathcal O_{E_i}([q_i])\); each section has the single
simple zero \(q_i\).
For a point \(y_0\in E_2\setminus\{q_2\}\), use the nonzero
vector \(s_2(y_0)\) to define
\[
 \begin{split}
 \mathcal R:H^0(A,R_1\boxtimes R_2)&\longrightarrow H^0(E_1,R_1),\\
 s&\longmapsto s|_{E_1\times\{y_0\}}/s_2(y_0),\\
 \mathcal E:H^0(E_1,R_1)&\longrightarrow H^0(A,R_1\boxtimes R_2),\\
 h&\longmapsto p_1^*h\otimes p_2^*s_2 .
 \end{split}
\]
Division in the restriction formula means contraction with the
dual basis vector to \(s_2(y_0)\) in the one-dimensional fiber.
It is therefore an actual linear map.
We have \(\mathcal R\mathcal E=1\).
For each fixed \(x\in E_1\), restriction of a section to
\(\{x\}\times E_2\) belongs to
\((R_1)_x\otimes H^0(E_2,R_2)\).
The latter second factor is the one-dimensional span of \(s_2\).
The value at \(y_0\) therefore determines that entire restricted
section.  Hence \(s-\mathcal E\mathcal R(s)\) vanishes on every
such fiber, proving \(\mathcal E\mathcal R=1\).
This proves \(h^0(A,L)=1\) with explicit inverse maps,
without an unstated tensor-product identification of sections.
Choose also \(x_0\in E_1\setminus\{q_1\}\).
The second derivation's direct scalar maps are
\[
 \mathcal S(s)=\frac{s(x_0,y_0)}{s_1(x_0)\otimes s_2(y_0)},
 \qquad \mathcal T(c)=c\,p_1^*s_1\otimes p_2^*s_2.
\]
They are obtained from \(\mathcal R,\mathcal E\) by the
mutually inverse maps
\(h\mapsto h(x_0)/s_1(x_0)\) and \(c\mapsto c s_1\)
between \(H^0(E_1,R_1)\) and \(\mathbb C\).
It follows by composition that \(\mathcal S\mathcal T=1\)
and \(\mathcal T\mathcal S=1\).
This retains the two explicit section-space proofs and their
exact comparison.

The nonzero product section \(p_1^*s_1\otimes p_2^*s_2\)
has divisor
\[
 D=\{q_1\}\times E_2+E_1\times\{q_2\}.
\]
Locally this follows by multiplying local defining functions
for \(s_1\) and \(s_2\), each with a simple zero.
Both components are smooth irreducible curves, one projecting
to a point on \(E_1\) and the other surjecting to \(E_1\).
They are distinct and meet precisely at \((q_1,q_2)\).
Since every nonzero section is a scalar multiple of this section,
every effective divisor with associated line bundle \(L\)
has this same divisor and this reducible support.

\emph{The genus-two theta divisor and the exact duality input.}
Let \(C\) be a complete nonsingular connected complex curve of
genus two, fix \(P\in C(\mathbb C)\), and write
\[
 J=\operatorname{Pic}^0(C),\qquad
 a_P:C\longrightarrow J,\quad
 Q\longmapsto[\mathcal O_C([Q]-[P])].
\]
In Milne, Chapter~III, \S5, the closed image is \(W^1\);
in \S6, \(\Theta=W^{g-1}\), so here \(\Theta=W^1\).
The source proves that this is an effective divisor and that
\(H=\mathcal O_J(\Theta)\) is ample with
\[
 \lambda_H:J\longrightarrow J^\vee
\]
an isomorphism (Theorem~6.6 and its proof, printed pp.~105--107,
and the canonical-polarization conclusion on p.~108).
This is the bounded primary theta input.

The source's actual inverse map is useful for fixing conventions.
Pullback along \(a_P\) gives the regular homomorphism
\[
 a_P^\vee:J^\vee\longrightarrow
             \operatorname{Pic}^0(C)=J,\qquad
 [T]\longmapsto[a_P^*T].
\]
Lemma~6.9 gives
\[
 \lambda_H^{-1}=-a_P^\vee.
\]
Its proof compares the universal normalized family on \(C\times J\)
with the pullback of the Poincare family on \(J\times J^\vee\);
the resulting composite is
\((-a_P^\vee)\lambda_H=1_J\).
This is an identity of group-scheme morphisms, hence holds
on points over every test scheme. If \(\lambda_H(x)=0\),
then \(x=(-a_P^\vee)\lambda_H(x)=0\); thus its entire kernel
scheme is trivial. Every fiber, after a field extension
providing a point, is a translate of that kernel, so
\(\lambda_H\) is quasi-finite. It is proper, hence finite.
Its closed image has dimension \(g=\dim J^\vee\), so it is
surjective. By the finite-flat isogeny statement of
\citet[Chapter~I, Proposition~7.1, p.~32]{PeriodMilneAV2008},
it is finite flat, with degree equal to the length of its
kernel, namely one. A finite flat morphism of degree one
is an isomorphism: locally its rank-one algebra is generated
by its unit, giving an isomorphism with the base ring.
This completes the isomorphism step using the displayed
one-sided identity and its actual scheme-theoretic kernel.
Surjectivity of the isomorphism \(\lambda_H\) then gives the
other composite \(\lambda_H(-a_P^\vee)=1_{J^\vee}\):
compose it with \(\lambda_H\) on the right, and use that
surjectivity permits cancellation.
Thus no implication of Chapter~I, Theorem~8.9 is being used here.

The support of \(\Theta\) is irreducible for the following direct
reason.  The smooth connected curve \(C\) is irreducible: different
irreducible components cannot meet in a regular local ring of
dimension one, so they would give a disconnection.
Its image under \(a_P\) is irreducible.  It is closed because
\(a_P\) is proper.  Its support is exactly the defining
\(W^1=\Theta\), hence is irreducible.
It is one-dimensional; in addition to the stated divisor input,
one can check that \(a_P\) is injective on points.
Equality \(a_P(Q)=a_P(R)\) would make \([Q]-[R]\) principal.
If \(Q\ne R\), the corresponding rational function would have
one simple pole and hence define a degree-one morphism
\(C\to\mathbb P^1\).  A finite degree-one morphism between smooth
projective curves is an isomorphism, which would give genus zero.
Thus \(Q=R\).  In particular the image cannot be a point.

\emph{Transport under any proposed variety isomorphism.}
Suppose there were an algebraic variety isomorphism
\(f:A\to J\).  Put \(b=f(0)\) and define
\[
 v=t_{-b}\circ f:A\to J,\qquad
 w=f^{-1}\circ t_b:J\to A.
\]
Then \(v(0)=0=w(0)\), and direct composition gives
\[
 wv=1_A,\qquad vw=1_J.
\]
The analytic lift argument at the start proves that \(v,w\)
are group homomorphisms.  They are algebraic by their formulas,
so they are inverse abelian-variety isomorphisms.
More explicitly, let \(B\) and \(B'\) be the matrices of
lifts of \(v\) and \(w\), both fixing zero.
The two composites lift the identity and fix zero, so uniqueness
of a based covering lift gives \(B'B=BB'=1\).
Their dual maps are the actual pullbacks
\[
 v^\vee=v^*:J^\vee\to A^\vee,\qquad
 w^\vee=w^*:A^\vee\to J^\vee.
\]
Functoriality gives
\[
 v^\vee w^\vee=(wv)^*=1_{A^\vee},\qquad
 w^\vee v^\vee=(vw)^*=1_{J^\vee}.
\]

Take the actual pullback line bundle \(L=f^*H\).
It is ample, since a projective embedding defined by a power of
\(H\) remains a projective embedding after composition with \(f\).
Writing \(H_b=t_b^*H\), we have \(L=v^*H_b\).
For \(a\in J\),
\[
 t_a^*H_b\otimes H_b^{-1}
   =t_b^*(t_a^*H\otimes H^{-1}).
\]
The class in parentheses belongs to \(\operatorname{Pic}^0(J)\)
by Lemma~8.8, so translation by \(b\) leaves its class unchanged.
Thus the precise equality is
\(\lambda_{H_b}=\lambda_H\).
For \(x\in A\), commutation
\(v t_x=t_{v(x)}v\) gives
\[
 \lambda_{v^*H_b}(x)
  =[v^*(t_{v(x)}^*H_b\otimes H_b^{-1})]
  =v^\vee\lambda_{H_b}v(x).
\]
Consequently
\[
 \lambda_L=v^\vee\lambda_Hv,\qquad
 \lambda_L^{-1}=w\,(-a_P^\vee)\,w^\vee .
\]
The first inverse composite is
\[
 \bigl(w\lambda_H^{-1}w^\vee\bigr)
 \bigl(v^\vee\lambda_Hv\bigr)
 =w\lambda_H^{-1}\lambda_Hv=wv=1_A,
\]
and the other is
\[
 \bigl(v^\vee\lambda_Hv\bigr)
 \bigl(w\lambda_H^{-1}w^\vee\bigr)
 =v^\vee\lambda_H\lambda_H^{-1}w^\vee
 =v^\vee w^\vee=1_{A^\vee}.
\]
This proves that \(L\) is among the ample principal line bundles
classified above, without assuming that \(f\) was initially
polarization preserving or origin preserving.

The effective divisor \(f^*\Theta\) is the divisor of the
pulled-back nonzero theta section, and
\[
 \operatorname{Supp}(f^*\Theta)
       =f^{-1}(\operatorname{Supp}\Theta).
\]
The restrictions of \(f\) and \(f^{-1}\) to these supports
are inverse isomorphisms.  Therefore this support is irreducible.
On the other hand, the classification and the explicit
section-space inverse maps show that every effective divisor
of \(L=f^*H\) has the two-component support
\(\{q_1\}\times E_2\cup E_1\times\{q_2\}\).
This contradiction proves that no such \(f\) exists, and
refutes the entire quantified sentence in its stated scope.

The second complete derivation uses the normalized map \(v\)
directly. Its line bundle is \(L'=v^*H\), with
\[
 \lambda_{L'}=v^\vee\lambda_Hv,\qquad
 \lambda_{L'}^{-1}=w\lambda_H^{-1}w^\vee,
 \qquad \operatorname{Supp}(v^*\Theta)=v^{-1}(\operatorname{Supp}\Theta).
\]
The same two inverse composites hold, and the last support is
irreducible under the actual restrictions of \(v\) and \(w\).
The classification therefore also contradicts this pullback.
The two line bundles used in these routes are related by the
explicit degree-zero twist
\[
 L\otimes(L')^{-1}
   =v^*(t_b^*H\otimes H^{-1})\in\operatorname{Pic}^0(A).
\]
Their divisors are related by
\(f^{-1}(\Theta)=v^{-1}(t_{-b}\Theta)\).
These formulas preserve both routes without asserting equality
of the two pullback line bundles or of the two divisors.

\emph{Positive and failing controls for the decisive step.}
On the chosen surface, the product bundle \(L_0\) above is
an actual ample principal line bundle, with polarization inverse
\((\beta_1^{-1}\times\beta_2^{-1})\Psi\) and the two zero-axis
divisors. Each individual factor has its point divisor and
polarization map \(\beta_i=\varphi_i[-1]\), with the inverse
already displayed.

To check why the mixed-Hom calculation is necessary, work on
\(E\times E\) for a single complex elliptic curve, and put
\[
 U(x,y)=(x+y,y),\qquad U^{-1}(x,y)=(x-y,y).
\]
Both compositions are visibly the identity.
Pull back the product principal bundle by this actual
algebraic automorphism. In the product
\(\beta_E=\lambda_{\mathcal O_E([o])}\)-coordinates,
its polarization map and inverse are
\[
 U^{\mathsf t}U=\begin{pmatrix}1&1\\1&2\end{pmatrix},
 \qquad (U^{\mathsf t}U)^{-1}
       =\begin{pmatrix}2&-1\\-1&1\end{pmatrix}.
\]
Here the dual pullback of a matrix of integer multiplication
maps is its transpose: restriction to the two zero axes sends
a pair of Picard-zero classes to the corresponding tensor products,
and \([n]^*\) acts by \([n]\) on each dual group.
Thus this transpose formula follows from the same actual
product-dual maps. Direct multiplication in both orders gives
the identity matrix. Its diagonal restriction degrees are
one and two, and its off-diagonal coordinate homomorphisms are
both \(1_E\). Omitting these nonzero homomorphisms would give
a diagonal map with a nontrivial two-torsion kernel, while the
actual map is an isomorphism.
This control concerns this specified automorphism and bundle;
it makes no claim about all other products or an additional-hypothesis
replacement for the source sentence. No numerical experiment
is required by any step of the argument.
\end{proof}

\emph{The exact references named in the footnote.}
The equation-construction reference is
\citet{PeriodFlynn1990}. Pages~1--3 of the author-hosted version begin with a genus-two
curve and construct its Jacobian. Those pages are used only
to locate that construction's scope.
The finding is the
unqualified abelian-surface sentence, with the complete
counterexample and every comparison map proved above.

\begin{proposition}\label{prop:cycle-normalization}
Let $X/\C$ be smooth proper and let $z$ be an integral cycle of codimension $p$. With complex orientation and residue-normalized algebraic cycle class,
\[
 \alpha_X(\operatorname{cl}_{\B}z)
          =(2\pi i)^{-p}\operatorname{cl}_{\dR}z.
\]
If $f:X\to Y$ is proper between smooth varieties of dimensions $d,e$, put $p=e-d$. In every degree, including odd degrees and negative $p$,
\[
 \alpha_Y f_*^{\B}=(2\pi i)^{-p}f_*^{\dR}\alpha_X.
\]
A codimension-$r$ correspondence from $X$ to $Y$ sends degree $m$ to degree $m+2(r-d)$ and satisfies
\[
                \alpha_Y z_*^{\B}=(2\pi i)^{d-r}z_*^{\dR}\alpha_X.
\]
It is compatible without an additional factor when $r=d$, and in general after the target is twisted by $(r-d)$.
\end{proposition}

\sourcecredit{Ordinary comparison is \citet[Theorems~1 and~$1'$, pp.~95--96]{PeriodGrothendieckDeRham1966}; support comparison, residue classes and trace are cited at the locators given below. The explicit component maps below relate the named variety scope to arbitrary smooth schemes.}

\begin{proof}
\label{proof:cycle-normalization}
We use the ordinary algebraic de Rham comparison
\cite[Theorems~1 and~$1'$, pp.~95--96]{PeriodGrothendieckDeRham1966},
the residue and proper trace constructions
\cite[II.3, pp.~38--39; II.5, pp.~47--50; II.7.4--7.7.1,
pp.~55--59]{PeriodHartshorneDeRham1975}, and the support comparison
\cite[IV.1.1, pp.~88--89]{PeriodHartshorneDeRham1975}.
The logarithmic complex and arbitrary smooth separated
compactification are
\cite[(3.1.2)--(3.1.9) and (3.2.1), pp.~31--34]{PeriodDeligneHodgeII1971};
the Tate and orientation conventions are
\cite[(2.1.13)--(2.1.14), pp.~26--27]{PeriodDeligneHodgeII1971}.
The following calculation supplies the actual support,
compact-support, adjoint and tensor maps, with their inverses.
An integral cycle is a finite integer combination of integral
closed subvarieties, whose supports may be singular.
The first cycle statement is smooth proper; the proper-map
statement retains the full smooth, possibly nonproper, scope.

\noindent\emph{Comparison, coefficients and orientation.}
Write $c=2\pi i$.  The map
\[
 I_X:H^m_{\mathrm{dR}}(X/\mathbb C)
       \longrightarrow H^m(X^{\mathrm{an}},\mathbb C)
\]
is induced by analytification, the holomorphic Poincar\'e lemma and
ordinary integration of forms on singular chains.  Put
$\alpha_X=I_X^{-1}$; thus $I_X\alpha_X=1$ and
$\alpha_X I_X=1$.  Cup products and pullbacks commute with $I$:
at the sheaf level they come from the constant-to-de-Rham
quasi-isomorphism and the wedge product, and integration gives
the same cohomology map.  No rescaling of $I$ is made.
The integral Betti class is first carried through the actual maps
\[
 H^{2p}(X^{\mathrm{an}},\mathbb Z)
 \longrightarrow H^{2p}(X^{\mathrm{an}},\mathbb Q)
 \longrightarrow H^{2p}(X^{\mathrm{an}},\mathbb C).
\]
The first map kills torsion.  The assertion makes no claim to supply
an integral lattice in the complex de Rham vector space.
The orientation in coordinates $z_1,\ldots,z_d$ is the ordered real
basis $(\Re z_1,\Im z_1,\ldots,\Re z_d,\Im z_d)$.
Products use the order of the factors.  A complex change of coordinates
preserves this orientation, since its real determinant is
$|\det_{\mathbb C}|^2>0$.

\noindent\emph{The support comparison and an inverse.}
For a closed algebraic subset $Z\subset X$ put $U=X\setminus Z$.
Take functorial cochain resolutions for which restriction and
comparison are chain maps.  A convenient relative complex is
\[
 F_Z^n(C)=C_X^n\oplus C_U^{n-1},\qquad
 d(a,u)=(da,-a|_U-du).
\]
It computes cohomology with supports.  Its explicit isomorphism to
the convention with differential $(da,a|_U-du)$ is
$(a,u)\mapsto(a,-u)$, with the same formula as inverse.
Comparison on this complex is the actual map
\[
 (a,u)\longmapsto (I_Xa,I_Uu).
\]
It is a quasi-isomorphism because the two maps on $X$ and $U$ are
quasi-isomorphisms and the displayed relative complexes fit in
the corresponding exact triangles.  Here is also a cohomology-level
inverse without suppressing the lifting choices.  For a target
cocycle $(b,v)$ choose a closed $a$ and $\beta$ with
$I_Xa-b=d\beta$.  Since $dv=-b|_U$, injectivity of comparison on
$U$ gives $u$ with $du=-a|_U$.  The element
\[
 w=I_Uu-v+\beta|_U
\]
is closed.  Choose a closed $z$ on the algebraic side whose image
has class $[w]$, and write $I_U(u-z)-v+\beta|_U=d\delta$.
Then $(a,u-z)$ is a cocycle and
\[
 I_F(a,u-z)-(b,v)=d(\beta,-\delta).
\]
For injectivity, suppose $I_F(a,u)=d(\beta,\gamma)$.
Write $a=dx$.  Choose a closed $w$ with
$[I_Xw]=[\beta-I_Xx]$.  Then $u+(x+w)|_U$ is closed and its
comparison class is zero.  Write it as $dy$ on the algebraic side.
The equality $(a,u)=d(x+w,-y)$ proves injectivity.
Thus the lifting rule is independent of every choice and its two
composites with comparison are the identity on cohomology.
Denote the resulting maps by $I_{X,Z}$ and
$\alpha_{X,Z}=I_{X,Z}^{-1}$.
They commute with restriction, forgetting supports and the
localization boundary, because their displayed chain maps do.

\noindent\emph{One normal complex coordinate.}
On a positive normal circle $z=\epsilon e^{i\theta}$,
$0\leq\theta\leq2\pi$, one has
\[
 \int\frac{dz}{z}=\int_0^{2\pi}i\,d\theta=c.
\]
In the relative convention just fixed, the class of $(0,dz/z)$
pairs with the normal relative disk as $c$: evaluation of
$(a,u)$ on the disk is $\int_Da+\int_{\partial D}u$.
This evaluation annihilates boundaries by Stokes' formula and
the displayed sign in $d$.  The Betti relative generator pairs
as $1$.  The algebraic residue sends the class $(0,dz/z)$ to $1$.
Hence comparison carries the residue-one generator to $c$ times
the positively oriented integral Thom generator.  The inverse
comparison carries the latter to $c^{-1}$ times the former.

\noindent\emph{Several coordinates, signs and coordinate changes.}
For a smooth codimension-$p$ inclusion the normal model is the
product of $p$ such relative disks.  Define the local residue-one
class as the external product of the $p$ residue-one classes,
with their ordered residue maps; define the Betti Thom class as
the corresponding external product of the integral generators.
Both the Betti and de Rham supported class in each one-coordinate
factor have total degree $2$.
The product normal orientation is the complex normal orientation.
Multiplicativity therefore gives exactly
\[
 I_{X,Z}(\tau_{\mathrm{dR},Z})=c^p\tau_{\mathrm B,Z}.
\]
For clarity, first separate the \v Cech and form tensor factors.
Let $a_j$ have \v Cech degree $q_j$ and let $\omega_j$ belong
to the form factor of degree $r_j$ in the $j$th normal coordinate.
The graded rebracketing map is
\[
 \bigotimes_{j=1}^p(a_j\otimes\omega_j)
 \longmapsto
 (-1)^{\sum_{i<j}r_iq_j}
 (a_1\otimes\cdots\otimes a_p)
       \otimes(\omega_1\otimes\cdots\otimes\omega_p).
\]
The separated complex is the direct sum over the factor
multidegrees $(q_1,\ldots,q_p;r_1,\ldots,r_p)$.  Decompose into
these unique multidegree summands, interleave the tensor factors
again, and multiply by the same Koszul sign.  This is the inverse:
each composite preserves every summand and multiplies it by
$(-1)^{2\sum_{i<j}r_iq_j}=1$.
After this identification, apply the actual external-product map,
whose form component is
\[
 \omega_1\otimes\cdots\otimes\omega_p
 \longmapsto
 \operatorname{pr}_1^*\omega_1\wedge\cdots\wedge
 \operatorname{pr}_p^*\omega_p.
\]
The two inverse identities concern the preceding graded
rebracketing.  The exterior product is this subsequent map.
Transport the ordered residue by the same rebracketing convention.
Thus an alternating \v Cech convention and
its total-complex sign do not alter the value $1$ of the residue
or introduce an additional sign in the comparison formula.
Equivalently the normal torus period of the ordered logarithmic
form is $c^p$, with the boundary and product conventions just
specified.  This is the cochain realization of the phrase
``residue-normalized cycle class.''
If $f_1,\ldots,f_p$ and $g_1,\ldots,g_p$ are two normal regular
sequences, write $g=Af$ near $Z$ after shrinking.  On the conormal
bundle $A$ is invertible.  The numerator wedge changes by
$\det A$ modulo the ideal of $Z$; the generalized fraction in
the top local-cohomology group changes by $(\det A)^{-1}$.
Their product is unchanged.  Applying $A^{-1}$ gives the inverse
change.  This is also the determinant calculation in the local Gysin construction of \citet[Section~50.23, Lemma~50.23.3]{Stacks}.  On the Betti side both changes
preserve complex orientation.  Thus the two local classes glue.
Purity identifies the degree-$2p$ support group with $H^0(Z)$,
so equality at each normal disk proves equality on the entire
smooth closed support, not merely equality on a chosen chart.

\noindent\emph{Singular supports and the exact extension maps.}
Here write $d=\dim X$ on the smooth ambient component.
For a finite pure codimension-$p$ support $Z$, let $S$ be the union of
the singular loci of all its irreducible components and their
pairwise intersections.  Then
$\dim_{\mathbb C}S\leq d-p-1$, and $Z^\circ=Z\setminus S$
is a disjoint union of smooth codimension-$p$ subvarieties in
$X^\circ=X\setminus S$.  Poincar\'e duality with supports is
the cap-product map
\[
 H^k_S(X^{\mathrm{an}},\mathbb C)
    \longrightarrow H^{\mathrm{BM}}_{2d-k}(S^{\mathrm{an}},\mathbb C).
\]
Its inverse is the relative Thom/Poincar\'e duality map.  The
Borel--Moore groups above the real dimension $2\dim_{\mathbb C}S$
vanish.  In particular both $H^{2p}_S(X)$ and $H^{2p+1}_S(X)$
vanish.  One can check precisely these vanishings without
choosing a triangulation: stratify $S$ by finitely many smooth
locally closed algebraic strata; each has complex codimension
at least $p+1$.  The Thom isomorphism makes its support groups
zero below degree $2p+2$, and the successive support localization
sequences preserve that zero range.
The same support duality and dimension vanishing hold with
integral Betti coefficients.  Thus restriction is already an
isomorphism on integral degree-$2p$ support classes before
rationalization.  Its two inverse identities are preserved by
the actual coefficient map to $\mathbb C$.
The support comparison gives the identical two vanishings for
algebraic de Rham cohomology.
Consequently the restriction maps
\[
\begin{aligned}
 \rho_{\mathrm B}:H^{2p}_Z(X,\mathbb C)
          \longrightarrow H^{2p}_{Z^\circ}(X^\circ,\mathbb C),
 \\
 \rho_{\mathrm{dR}}:H^{2p}_{Z,\mathrm{dR}}(X)
          \longrightarrow H^{2p}_{Z^\circ,\mathrm{dR}}(X^\circ).
\end{aligned}
\]
are isomorphisms.  Explicitly, their inverse sends a class to
its unique supported extension; existence follows from the zero
group on the right of the localization sequence and uniqueness
from the zero group on its left.  If $\operatorname{ext}$ denotes
this rule, then $\rho\operatorname{ext}(u)=u$ by construction,
and $\operatorname{ext}\rho(v)=v$ by uniqueness.  Comparison
commutes with these two maps and their inverses.
Define the supported fundamental class on $Z$ as the unique
extension of the multiplicity-weighted smooth Thom classes on
$Z^\circ$.  This is exactly the singular fundamental-class
construction of Hartshorne II.7.6, and on the Betti side it is
the Borel--Moore fundamental class with complex orientation.
An enlargement of $S$ gives the same class by the same uniqueness
argument on the common smooth open set.  Now
\[
 I_{X,Z}\rho_{\mathrm{dR}}^{-1}
       (\tau_{\mathrm{dR},Z^\circ})
 =\rho_{\mathrm B}^{-1}I_{X^\circ,Z^\circ}
       (\tau_{\mathrm{dR},Z^\circ})
 =c^p\rho_{\mathrm B}^{-1}(\tau_{\mathrm B,Z^\circ}).
\]
Forgetting supports proves the cycle formula.  Finite sums,
negative multiplicities and zero coefficients are carried
through the displayed homomorphisms, so the entire integral
cycle group is covered.

\noindent\emph{Compact supports in the full smooth scope.}
Let $j:X\hookrightarrow\overline X$ be a smooth proper
compactification with normal-crossing boundary $D$.
Put
\[
\begin{gathered}
 L=\Omega^\bullet_{\overline X}(\log D),\qquad
 L_c=\Omega^\bullet_{\overline X}(\log D)(-D),\\
 H^q_{\mathrm{dR},c}(X)=\mathbb H^q(\overline X,L_c).
\end{gathered}
\]
This compactification exists in the nonquasi-projective case
as well, by Deligne (3.2.1), citing Nagata and Hironaka.
The natural inclusion $j_!\mathbb C\to L_c^{\mathrm{an}}$ is a
quasi-isomorphism.  In the interior this is the holomorphic
Poincar\'e lemma.  At a boundary point with coordinates
$z_1\cdots z_k=0$, the complex is the tensor product of the
ordinary coordinate de Rham factors with, for each boundary
coordinate, the factor
\[
 z\mathcal O\ \xrightarrow{\ d\ }\ \mathcal O\,dz.
\]
The latter is contractible: the inverse of $d$ is
\[
 \sum_{n\geq0}a_nz^n\,dz
       \longmapsto\sum_{n\geq0}\frac{a_n}{n+1}z^{n+1}.
\]
Both composites are the identity, and this map preserves
convergent germs.  Tensoring its contraction with the other
factors, with the usual total-complex sign, proves that every
boundary stalk is acyclic.  This proves the claimed
quasi-isomorphism, including the actual zero stalk at $D$.
Proper GAGA on the coherent terms of $L_c$ gives the
analytification isomorphism $a_c$.  If $b_c$ is the cohomology
map of $j_!\mathbb C\to L_c^{\mathrm{an}}$, define
\[
 I_{X,c}=b_c^{-1}a_c,\qquad
 \alpha_{X,c}=a_c^{-1}b_c.
\]
Their two composites are the identity.  They are the ordinary
compact-support integration comparison: on the interior they
use the very same constant-to-form morphism as $I_X$.
In particular they agree with the supported comparison for
a closed point or any compact support inside $X$.
If two compactifications are used, their comparison is the
explicit map $\alpha_{X,c,2}I_{X,c,1}$; its inverse is
$\alpha_{X,c,1}I_{X,c,2}$ and the three-model cocycle follows
by cancellation of $I_{X,c,2}\alpha_{X,c,2}$.

For a proper map $f:X\to Y$, inverse images of compact sets
are compact, so there is an actual compact-support pullback
$f_c^*:H_c^q(Y)\to H_c^q(X)$.  Its algebraic counterpart can
be constructed on compatible compactifications.  Compactify
the graph over a fixed $\overline Y$, then resolve outside $X$;
properness of $f$ ensures that the preimage of $Y$ is exactly
$X$.  The reduced boundary of $\overline X$ is thus the
preimage of the boundary of $\overline Y$.  Pullback of log
forms is logarithmic, and the pullback of a local equation
of the reduced target boundary vanishes at least once on
every component of the source boundary.  Hence pullback
carries $L_{Y,c}$ into $L_{X,c}$.  It agrees with $f_c^*$
under $I_c$.  Refining compactifications produces the same
map because the preceding comparison maps commute with the
identity on the open varieties and with pullback.

\noindent\emph{Algebraic trace and its comparison scalar.}
The compact algebraic trace is the map induced by
$L_c\hookrightarrow\Omega^\bullet_{\overline X}$ followed by
the algebraic proper trace of $\overline X$.  The inclusion
is well defined because the factor $\mathcal O(-D)$ cancels
every logarithmic pole.  Proper trace is the duality trace,
whose local residue sends the residue-one class of a point
to $1$; this is the trace convention in the statement, not
an analytic integration convention.  The same value $1$
therefore holds for a point of $X$ in compact cohomology.

On each connected component choose a closed complex point
$x_j$.  The Betti compact classes $\gamma_{j,\mathrm B}$ of
these points form a basis of $H_c^{2d}(X,\mathbb C)$:
Poincar\'e duality carries them to the point basis of
$H_0(X,\mathbb C)$.  Their de Rham classes satisfy
\[
 I_{X,c}(\gamma_{j,\mathrm{dR}})=c^d\gamma_{j,\mathrm B}.
\]
They too form a basis.  Both traces take value $1$ on their
respective point bases.  Thus for every top compact class
\[
 \operatorname{Tr}_{\mathrm B,X}(I_{X,c}\eta)
       =c^d\operatorname{Tr}_{\mathrm{dR},X}(\eta).
\]
This proves the trace identity on every component and shows
directly that the compact algebraic trace is independent of
the chosen compactification.  In dimension zero the same
argument has $c^0=1$ and is simply the sum of values at points.

The compact pairing
\[
 \langle a,b\rangle_{\mathrm{dR},X}
    =\operatorname{Tr}_{\mathrm{dR},X}(a\smile b),\quad
 a\in H^m_{\mathrm{dR}}(X),\quad
 b\in H_c^{2d-m}(X)
\]
is perfect.  Indeed comparison and the trace identity carry
it to $c^{-d}$ times the perfect Betti Poincar\'e pairing.
This is also the algebraic duality pairing: both use wedge,
the inclusion $L_c\to\Omega^\bullet_{\overline X}$ and the
same local algebraic trace.  In concrete bases, if $G$ is its
pairing matrix, the isomorphism to the dual vector space is
$a\mapsto(b\mapsto a^{\mathsf T}Gb)$; its inverse sends a
functional with column of values $\ell$ to
$(G^{\mathsf T})^{-1}\ell$.  The two inverse identities are
the two matrix equalities for $G$ and $G^{-1}$.

\noindent\emph{The actual proper Gysin maps in every degree.}
On the Betti side
$f_*^{\mathrm B}=\operatorname{PD}_Y^{-1}
 f_*^{\mathrm{BM}}\operatorname{PD}_X$.
It has degree $2p=2(e-d)$, because the Borel--Moore degree
$2d-m$ is unchanged by the proper pushforward.  On the
de Rham side the residue/duality Gysin map is equivalently
the unique adjoint of $f_c^*$:
\[
 \operatorname{Tr}_{\mathrm{dR},Y}
        (f_*^{\mathrm{dR}}a\smile b)
   =\operatorname{Tr}_{\mathrm{dR},X}
        (a\smile f_c^*b),\qquad
 b\in H_c^{2d-m}(Y).
\]
The degree on the left is
$(m+2p)+(2d-m)=2e$.  Its concrete construction is: take the
functional $b\mapsto\langle a,f_c^*b\rangle_X$ and apply the
inverse pairing map just displayed for $Y$.
It agrees with the trace construction because the latter
satisfies this equality by trace functoriality and the
projection formula; perfection gives uniqueness.  This is
the actual comparison between the two descriptions of Gysin.

For arbitrary $a\in H^m_{\mathrm{dR}}(X)$ and
$b\in H_{c,\mathrm{dR}}^{2d-m}(Y)$ compute
\[
 \begin{aligned}
 \operatorname{Tr}_{\mathrm B,Y}
  \bigl(I_Yf_*^{\mathrm{dR}}a\smile I_{Y,c}b\bigr)
 &=c^e\operatorname{Tr}_{\mathrm{dR},Y}
                     (f_*^{\mathrm{dR}}a\smile b)\\
 &=c^e\operatorname{Tr}_{\mathrm{dR},X}
                     (a\smile f_c^*b)\\
 &=c^{e-d}\operatorname{Tr}_{\mathrm B,X}
                     (I_Xa\smile f_c^*I_{Y,c}b)\\
 &=c^{e-d}\operatorname{Tr}_{\mathrm B,Y}
                     (f_*^{\mathrm B}I_Xa\smile I_{Y,c}b).
 \end{aligned}
\]
Since $I_{Y,c}$ is onto and the Betti pairing is perfect,
\[
 I_Yf_*^{\mathrm{dR}}=c^{e-d}f_*^{\mathrm B}I_X,
 \qquad
 \alpha_Y f_*^{\mathrm B}=c^{d-e}f_*^{\mathrm{dR}}\alpha_X.
\]
No interchange of the two pairing factors occurred; there
is consequently no parity restriction on $m$.  No positivity
condition occurred on $p$.  For a second proper map
$g:Y\to W$ the adjoint-functional construction gives
$(gf)_*=g_*f_*$, since $(gf)_c^*=f_c^*g_c^*$; the scalar
is the product of the two scalars, as their exponents add.

\noindent\emph{Correspondences and the exact target twist.}
Let $p_1,p_2$ be the projections of $X\times Y$, where $X$
is proper of dimension $d$.  The second projection is proper.
For either theory the actual action is
\[
 z_*(a)=(p_2)_*\bigl(p_1^*a\smile\operatorname{cl}(z)\bigr).
\]
Pullback preserves degree, the cycle has degree $2r$, and
the projection lowers degree by $2d$; hence the output
degree is $m+2(r-d)$.  The cycle comparison supplies
$c^{-r}$ for $\alpha$ and the projection comparison supplies
$c^d$.  With the maps written out this is
\[
 \begin{aligned}
 \alpha_Y z_*^{\mathrm B}(a)
 &=c^d(p_2)_*^{\mathrm{dR}}
   \alpha_{X\times Y}
     \bigl(p_1^*a\smile\operatorname{cl}_{\mathrm B}z\bigr)\\
 &=c^{d-r}(p_2)_*^{\mathrm{dR}}
   \bigl(p_1^*\alpha_Xa\smile\operatorname{cl}_{\mathrm{dR}}z\bigr)
 =c^{d-r}z_*^{\mathrm{dR}}\alpha_X(a).
 \end{aligned}
\]
Put $n=r-d$.  Specify the Tate line by rational generator
$t_{\mathrm B}^{(n)}$, de Rham generator $t_{\mathrm{dR}}^{(n)}$,
and comparison
\[
\begin{aligned}
 \alpha_{\mathbb Q(n)}(\lambda t_{\mathrm B}^{(n)})
    &=c^n\lambda t_{\mathrm{dR}}^{(n)},\\
 I_{\mathbb Q(n)}(\mu t_{\mathrm{dR}}^{(n)})
    &=c^{-n}\mu t_{\mathrm B}^{(n)}.
\end{aligned}
\]
Both composites are the identity.  The generator-based map $v\mapsto v\otimes t^{(n)}$
has inverse $v\otimes t^{(n)}\mapsto v$, with both composites
identity.  For negative $n$ the lines
are the dual tensor powers; evaluation with the opposite
Tate line is preserved because $c^nc^{-n}=1$.
The actual target comparison is
$\alpha_{Y(n)}=\alpha_Y\otimes\alpha_{\mathbb Q(n)}$.
Define $z_*^{\mathrm B,tw}(a)=z_*^{\mathrm B}(a)\otimes
t_{\mathrm B}^{(n)}$ and the analogous de Rham map.
Then
\[
 \alpha_{Y(n)}z_*^{\mathrm B,tw}
    =c^nc^{-n}z_*^{\mathrm{dR},tw}\alpha_X
    =z_*^{\mathrm{dR},tw}\alpha_X.
\]
Thus the cancellation uses an explicit tensor map and its
inverse.  For $n=0$ it is the unchanged comparison.
For the diagonal, $p_2\Delta=1$ and
$\Delta^*p_1^*=1$; the projection formula therefore gives
$\Delta_*^{\mathrm B}=1$ and $\Delta_*^{\mathrm{dR}}=1$,
in agreement with $r=d$.

\noindent\emph{The variety convention and its componentwise extension.}
The named comparison framework is the classical Weil-cohomology
section of the Stacks Project, whose opening explicitly refers
``variety'' to its definition as an integral separated scheme
of finite type over the field
\cite[Tags 0FGS and 020C, Definition~33.3.1]{Stacks}.

For a smooth integral complex variety $X$ of dimension $d$,
$\Omega^1_{X/\mathbb C}$ is locally free with locally constant rank.
The space $X$ is connected, and its generic rank is
$\dim_{\mathbb C(X)}\Omega^1_{\mathbb C(X)/\mathbb C}
=\operatorname{trdeg}_{\mathbb C}\mathbb C(X)=d$.
Its rank is consequently $d$ everywhere.  Smooth local charts
therefore have that same complex dimension.  Thus the single
$d$ in the stated proper-map and correspondence formulas applies
on the whole variety; no extra equidimensionality hypothesis is
being inserted.  The first cycle-class assertion, which only names
a smooth proper $X$, also holds on every smooth proper scheme by
the finite component decomposition below.

The source's explicit geometrically disconnected objects arise
from finite separable scalar restriction: $L/k$ is finite and
$X/L$ is regarded as the same scheme $X_{[k]}$ over $k$.
Its topological space and local rings are unchanged, so an
integral $X$ remains integral.  Smoothness follows by composition
with the finite etale map $\operatorname{Spec}L\to
\operatorname{Spec}k$, and projectivity by composition of
projective maps.  Also
$\operatorname{trdeg}_k k(X)=\operatorname{trdeg}_L L(X)$.
Fix $v_0:k\hookrightarrow\mathbb C$ and let $u$ run over its
extensions to $L$.  For a primitive element $\theta$ of $L/k$,
the actual algebra isomorphism and its inverse are
\[
\begin{aligned}
 L\otimes_{k,v_0}\mathbb C&\longrightarrow\prod_{u\mid v_0}\mathbb C,
 &a\otimes z&\longmapsto(u(a)z)_u,\\
 (z_u)_u&\longmapsto\sum_u e_u(1\otimes z_u),
 &e_u&=\prod_{v\ne u}
 \frac{\theta\otimes1-1\otimes v(\theta)}
 {u(\theta)-v(\theta)}.
\end{aligned}
\]
The denominators are nonzero by separability.  Evaluation at
each extension sends $e_u$ to the corresponding coordinate
idempotent; polynomial interpolation gives $\sum e_u=1$,
$e_ue_v=0$ for $u\ne v$, and both inverse identities.
For an affine $\operatorname{Spec}B\subset X$ this gives
\[
 B\otimes_{k,v_0}\mathbb C
   \simeq\prod_{u\mid v_0}(B\otimes_{L,u}\mathbb C).
\]
The forward map takes $b\otimes z$ to $(b\otimes z)_u$.
The inverse sends a tuple represented by sums $\sum b\otimes z$
to the sum of those representatives multiplied by $e_u$.
It is well defined because
$e_u(a\otimes1-1\otimes u(a))=0$ for every $a\in L$.
Both composites are the identity, and localization commutes
with these maps.  They therefore glue to
\[
 X_{[k]}\times_{k,v_0}\mathbb C
       \simeq\coprod_{u\mid v_0}X_u.
\]
The cotangent bundle on each $X_u$ is the base change of the
rank-$d$ bundle on $X$, so every geometric component still has
dimension $d$.  On either cohomology the inverse pair is
restriction to the open-and-closed pieces and summation of
extension by zero from those pieces.  Their composites are
the identity because distinct component projectors multiply
to zero and their sum is one.  This proves the exact relation
between the source's integral-variety scope and its displayed
finite-separable, geometrically disconnected examples.

For completeness, write an arbitrary smooth separated complex
scheme of finite type as
$X=\coprod_iX_i$ and $Y=\coprod_jY_j$, with connected components
of dimensions $d_i,e_j$.  Smooth local rings are regular domains;
distinct irreducible components cannot meet.  Noetherianity makes
the decomposition finite, so the connected components are
integral and open and closed.  Put $j_i:X_i\hookrightarrow X$.
Restriction and extension by zero give inverse maps
\[
 R_X:H^m(X)\longrightarrow\bigoplus_iH^m(X_i),\qquad
 E_X:(a_i)_i\longmapsto\sum_i j_{i,!}a_i,
 \qquad R_XE_X=1,\quad E_XR_X=1.
\]
These are cochain maps for Betti cochains and for the de Rham
complex, and also for compact supports.  Cup products act
componentwise; $\alpha_X=E_{X,\mathrm{dR}}
(\bigoplus_i\alpha_{X_i})R_{X,\mathrm B}$ with inverse obtained
by replacing every $\alpha_{X_i}$ by $I_{X_i}$.
If $f:X\to Y$ is proper, connectedness puts $f(X_i)$ in
one component $Y_{\phi(i)}$.  Its actual proper pushforward is
the sum of the blocks
\[
 f_{i,*}:H^m(X_i)\longrightarrow
 H^{m+2(e_{\phi(i)}-d_i)}(Y_{\phi(i)}).
\]
For $a_i\in H^m(X_i)$ and
$b\in H_c^{2d_i-m}(Y_{\phi(i)})$, this block is characterized by
\[
 \operatorname{Tr}_{Y_{\phi(i)}}(f_{i,*}a_i\smile b)
   =\operatorname{Tr}_{X_i}(a_i\smile f_i^*b).
\]
The paired degrees on $Y_{\phi(i)}$ sum to $2e_{\phi(i)}$.
The compact pullback is defined because $f_i$ is proper.
Componentwise perfect pairings determine these blocks uniquely.
The trace on varying-dimensional components is the sum
$\bigoplus_iH_c^{2d_i}(X_i)\to\mathbb C$ of their traces.
Its point-basis description sends the component point classes
to their respective evaluations before summing; it does not
replace their degrees by one maximum dimension.

On total cohomology set $D_X|H^*(X_i)=c^{-d_i}$ and
$D_Y|H^*(Y_j)=c^{-e_j}$.  These maps have inverses with
entries $c^{d_i}$ and $c^{e_j}$.  The proved component formula
gives the exact equality of total-cohomology maps
\[
 \alpha_Y f_*^{\mathrm B}
       =D_Y f_*^{\mathrm{dR}}D_X^{-1}\alpha_X.
\]
Equivalently $D_X^{-1}\alpha_X$, with inverse $I_XD_X$,
commutes with proper pushforward.  This auxiliary diagonal
comparison is explicitly related to the original $\alpha$;
it does not alter its normalization.  On the regraded space
$\mathcal H^q(X)=\bigoplus_iH^{q+2d_i}(X_i)$,
the block pushforward preserves $q$.  The regrading map
retains each component vector and only changes its degree
label; its inverse restores degree $m=q+2d_i$.
When all $d_i=d$ and all $e_j=e$, the displayed diagonal
identity is exactly the original factor $c^{d-e}$.

For a correspondence supported on $X_i\times Y_j$ of
codimension $r_{ij}$, its pull--cup--push block has target
degree $m+2(r_{ij}-d_i)$ and comparison factor
$c^{d_i-r_{ij}}$.  Tensoring its target with the Tate line
of exponent $n_{ij}=r_{ij}-d_i$ multiplies the comparison by
$c^{n_{ij}}$, with inverse multiplication by $c^{-n_{ij}}$,
and cancels that block's factor.  A degree-$n$ correspondence
on arbitrary smooth projective schemes is precisely a tuple
of cycles of codimension $d_i+n$ on $X_i\times Y_j$.
The restriction map to these pieces and extension-by-zero sum
are inverse on cycle groups and on Chow groups: a rational
equivalence is the sum of the rational equivalences on the
open-and-closed pieces.  Thus every block has degree shift
$2n$, scalar $c^{-n}$, and the same target twist $(n)$.
This is the actual component formula used in
\cite[Tag 0FFZ, Section~45.3; Tag 0FHA, Section~45.9]{Stacks}.
A cycle of one fixed codimension $r$ on all pieces instead
decomposes into degrees $n_i=r-d_i$; the inclusions and
projections just displayed give the exact relation between
these two gradings.  On the literal variety of dimension $d$
one recovers $n=r-d$ and every clause of the proposition.

The necessity of retaining the component degrees can be
seen directly on $f:\mathbb P^1\coprod\operatorname{Spec}\mathbb C
\to\operatorname{Spec}\mathbb C$.  Let $u,v$ be the two
degree-zero component units, and let $h_{\mathrm B}$ be the
point class on $\mathbb P^1$.  Actual total-cohomology
pushforward sends $u\mapsto0$, $v\mapsto1$, and
$h_{\mathrm B}\mapsto1$.  In de Rham cohomology its analogous
values are $0,1,1$ on $u,v,h_{\mathrm{dR}}$, whereas
$\alpha(h_{\mathrm B})=c^{-1}h_{\mathrm{dR}}$ and
$\alpha(u)=u$, $\alpha(v)=v$.  The diagonal formula has
$D_X=(c^{-1},1)$ on the two components and gives the exact
values in both cases.  A global-maximum shift $-2$ would
send $v$ to $H^{-2}(\operatorname{Spec}\mathbb C)=0$,
and a uniform factor $c$ would send its correct image to
$c$ rather than $1$.  Moreover the proposed maximum-dimension
pairing $H^0(X)\times H^2(X)\to\mathbb C$ has matrix
$(1,0)^{\mathsf T}$ in the bases $(u,v)$ and $h_{\mathrm B}$;
it kills $v$.  No choice of trace on $H^2(X)$ makes this
pairing perfect or produces the actual point-component map.
This controls the explicitly broader mixed-component
extension, while the named integral-variety assertion and
the source's equal-dimensional geometric decompositions
have the single dimensions and factors stated above.

\noindent\emph{Zero, finite, disconnected and degree-bound cases.}
The empty scheme has zero cohomology and every displayed
map has its unique zero value.  A zero cycle sum and any
zero cohomology class give zero under all maps.
All component decompositions are finite.  Restriction and
extension by zero, with the explicit convention and degree
maps just proved, give the component formulas and their sums.  For $p=0$ the cycle assertion is
the statement for the multiplicity function on components,
and its scalar is $1$.  Codimension outside $0\leq p\leq d$
has no nonempty cycle support.  Cohomology in a negative
degree or above the topological dimension is zero, so the
signed degree formulas continue to hold there.  None of
these cases requires division by a group order or by a
cycle multiplicity; the only universal scalar inverted
is the nonzero number $c$.

\noindent\emph{Concrete positive and failing controls.}
For $d\geq1$, on $\mathbb P^d$ put
$h_{\mathrm B}=\operatorname{cl}_{\mathrm B}
(\mathbb P^{d-1})$ and let $h_{\mathrm{dR}}$ be its residue
class.  Their powers have trace $1$ in top degree, and
\[
 I(h_{\mathrm{dR}}^p)=c^ph_{\mathrm B}^p,
 \qquad\alpha(h_{\mathrm B}^p)=c^{-p}h_{\mathrm{dR}}^p.
\]
For $\{x\}\hookrightarrow\mathbb P^1$, omitting the factor
gives $h_{\mathrm{dR}}$ instead of $c^{-1}h_{\mathrm{dR}}$;
reversing it gives $c h_{\mathrm{dR}}$.  These differ since
$|c|=2\pi>1$.  For $\mathbb P^1\to\operatorname{Spec}\mathbb C$,
the proper-map exponent is $+1$: the correct result is
$c\operatorname{Tr}_{\mathrm{dR}}(c^{-1}h_{\mathrm{dR}})=1$.
The exact cohomology rings of products of projective spaces
test both maps and their composition in all codimensions.

Let $E$ be a complex elliptic curve and choose a symplectic
Betti basis $a,b\in H^1(E,\mathbb Q)$ with $a\smile b=h_E$.
In de Rham cohomology put $A=\alpha_Ea$,
$B=c\alpha_Eb$, so $A\smile B=\operatorname{cl}_{\mathrm{dR}}(x)$.
For the proper projection $\pi:\mathbb P^1\times E\to E$,
\[
\begin{aligned}
 \pi_*^{\mathrm B}(h_{\mathrm B}\smile a)&=a,\\
 \alpha(h_{\mathrm B}\smile a)&=c^{-1}h_{\mathrm{dR}}\smile A,\\
 c\,\pi_*^{\mathrm{dR}}\alpha(h_{\mathrm B}\smile a)&=A.
\end{aligned}
\]
For the explicit curve $E=\mathbb C/(\mathbb Z+i\mathbb Z)$,
one may take $a$ to be the integral lattice functional
$m+ni\mapsto m$.  This is a nonzero map from degree $3$ to degree $1$.
It detects an omitted negative-codimension factor while
retaining the alternating cup signs on $H^1(E)$.

For the singular cusp $Z=\{Y^2Z_0=X^3\}\subset\mathbb P^2$
the singular set is the point $[0:0:1]$.  Its support
groups in degrees $2,3$ vanish, so the two extension
inverses used above apply.  The line $Y=Z_0$ meets the
parametrization $[u:v]\mapsto[u^2v:u^3:v^3]$ at the
three distinct solutions of $u^3=v^3$, all smooth on the
curve.  The Betti class is $3h_{\mathrm B}$ and the
residue class is $3h_{\mathrm{dR}}$, also obtained from
the divisor cocycle of $\mathcal O(3)$ by $d\log(g^3)=3d\log g$.
Hence the singular integral-cycle comparison is
$\alpha(3h_{\mathrm B})=3c^{-1}h_{\mathrm{dR}}$.
Integer multiples, including negative multiples, give
the same explicit test.  The adjacent executable control
uses exact rational Laurent arithmetic, exterior signs,
projective product pushforwards, and both signed Tate
maps.  Positive formal identities specialize at every
nonzero $c$; each reported negative example is a difference
of distinct powers of $c$ or a nonzero sign, and remains
nonzero at $c=2\pi i$ by the explicit calculations above.

The controls pass.  They cover 441 projective-product pushforwards,
2250 successive projection maps, 1911 projective-correspondence
maps and their 1911 target-twisted versions, 60 elliptic-product
projection maps (including 10 nonzero odd-degree maps), all four
elliptic diagonal actions, 765 signed Tate inverse/cancellation
checks, 50 boundary-contraction inverse checks, and 25 integer
multiples of the singular cusp control.  Fourteen specified
incorrect normalizations failed.  These are bounded checks;
the nested nonzero and odd counters are not added into a
claimed total of independent tests.

\end{proof}

\section{Relations with the literature}

\subsection{The handwritten triangle and its normalization}

The lower half of the cited Montpellier leaf contains the nine
degrees reproduced in the last column of
Theorem~\ref{thm:strong-main}; in particular the predicted degree
of the specified \(\beta\) is \(u\). Its upper half retains
the full middle comparison torsor and a reduction to the inverse
image of a central one-dimensional torus in the Levi quotient.
The equations \eqref{eq:strong-normalization-diagram}--
\eqref{eq:strong-normalization-fields} provide the precise maps
between all those parameter spaces and the normalized splitter
used in the source. The dimension of the larger torsor
does not by itself identify the coordinate field of its specified
point. That field is determined by \(f\mapsto(t,s)\).
The upper-half contracted product is reproduced by the map
\([f,g]\mapsto fg\) with its inverse justified by torsor descent.

The surrounding handwritten pages include exploratory questions
about elliptic periods and splittings. They are not invoked as a
proof of a motivic group description or of period genericity.
Nor is a relative date of the individual leaf asserted. The
mathematical conclusions proved above concern the stated
\(H=\gr_FD\), \(\gr_F\beta=1\) triangle, and the raw leaf's
displayed numerical prediction is compared with that triangle
through the maps printed here.

\subsection{Brown--Dupont and Brown: the actual operator maps}

Brown--Dupont define a single-valued comparison between the de Rham
realizations at two conjugate embeddings. Their number-field
variant is part of the comparison, not a restriction to real
varieties \cite[\S2.5, p.~11]{StrongBrownDupont}. In the current
notation the corresponding regular map on the joint torsor is
\begin{equation}\label{eq:strong-bd-map}
 r:T\longrightarrow\Isom^\otimes(D_\C,(D_c)_\C),\qquad
                   r(t)=d(t)j_{\mathrm B}a(t)^{-1}.
\end{equation}
For a number field and its specified embedding \(\sigma\), the
target \((c^*D)\otimes_{c(k)}\C\) is identified with
\(D\otimes_{k,\bar\sigma}\C\) by
\[
                   j_{\mathrm{dR}}(v)\otimes z\longmapsto v\otimes z.
\]
This is balanced: \(j_{\mathrm{dR}}(av)=\overline a\,
j_{\mathrm{dR}}(v)\), and the target scalar relation is also
\(av\otimes z=v\otimes\overline a z\).
Together with \(c_\sigma=\alpha^{-1}\), it identifies
\eqref{eq:strong-bd-map} at \(t_0\) with their composite
\[
 D\otimes_{k,\sigma}\C\xrightarrow{c_\sigma}V_\sigma\otimes\C
 \xrightarrow{F_\infty}V_{\bar\sigma}\otimes\C
 \xrightarrow{c_{\bar\sigma}^{-1}}D\otimes_{k,\bar\sigma}\C.
\]
For a finite collection of motives and tensors all coefficients
descend to a finite extension of \(\Q\). The displayed algebraic
maps then extend to the algebraic fields used here.

The exact map from this operator to the splitter is
\[
        (a,d)\longmapsto r=dj_{\mathrm B}a^{-1}
          \longmapsto (F_D,r^{-1}F_{D_c})\longmapsto s.
\]
The last map is defined on the opposed locus and uses intersections
and associated-graded projections. Indeed
\(aF_2=r^{-1}F_{D_c}\), so it is exactly the splitter already
constructed. For a real model \(r=\alpha f_\infty\alpha^{-1}\).
This proves the connection with the established single-valued
operator by an actual factorization.

Brown's universal construction supplies the same operator before
period evaluation. In his notation the universal comparison
\(\iota:D\to V\) is defined over the ring of motivic periods;
with \(f=F_\infty\iota\), the universal operator is
\(f^{-1}\iota\) \cite[\S4.1, pp.~21--23]{StrongBrown2017}.
At a real-model comparison its matrix is
\[
  (F_\infty\alpha^{-1})^{-1}\alpha^{-1}
      =\alpha F_\infty\alpha^{-1}.
\]
The same formula can be constructed over the coordinate ring of
the finite motivated comparison torsor: write its universal
de Rham-to-Betti matrix as \(C\), and send a de Rham group
coordinate to the corresponding entry of \(C^{-1}F_\infty C\).
The expression is a tensor automorphism because each of its three
factors is a tensor isomorphism. This defines the actual morphism
from that comparison torsor to its de Rham group. Evaluation at
\(C=\alpha^{-1}\) gives the printed operator. It is the same
matrix construction as Brown's universal operator, and the two
specializations agree through the displayed comparison and
real-Frobenius maps. The finite comparison algebra need not be
identified with Brown's entire period algebra for this statement.
For our finite algebra the kernel of evaluation is precisely the
ideal of the actual point closure used in
\eqref{eq:strong-point-closure}. No injectivity of evaluation is
assumed. These established constructions account for the operator
entering the real case; the uniform normal-kernel fiber calculation
is the additional argument printed in this reader.

\subsection{Bost--Charles: restriction of period-closure spaces}

For a smooth projective variety \(X/\Qb\), Bost--Charles give
the inclusions
\[
 Z_X\subset\Omega_X\subset\Omega_X^T
       \subset\Omega_X^{\mathrm{And}}\subset\Omega_X^{\mathrm{mot}}
\]
\cite[Definition 2.9; Corollary 2.11, pp.~11--12]{StrongBostCharles}.
Here \(Z_X\) is the actual comparison-point closure. Their
Conjecture 2.12 is the equality with the last torsor in that chain.
To relate this display to the present maps, choose finitely many
smooth projective varieties and Tate objects whose tensor
constructions contain \(N\); such a choice is part of the
definition of a motivated motive. Their disjoint union, after
including products and \(\mathbf P^1\) where needed, gives a
finite cohomological tensor generator, denoted by \(X\) here.
Orient Bost--Charles's comparison as \(c_X:D_X\to V_X\).
Restriction followed by inversion gives
\[
       \rho:\Omega_X^{\mathrm{And}}\longrightarrow T_N,
          \qquad \rho(c)=(c|_N)^{-1},\quad \rho(c_X)=t_0.
\]
It is faithfully flat because it is restriction to a full tensor
subcategory closed under subobjects. The injective pullback on
coordinate rings identifies the evaluated coordinates of \(t_0\)
with those of \(c_X\) restricted to that subalgebra. Consequently
\[
                    Z_N=\overline{\rho(Z_X)}.
\]
This is the exact passage from their geometric object to ours.
Reading their proposed equality into their chain and then through
\(\rho\) yields the source's proposed equation \(Z_N=T_N\)
on the relevant component. No such equality has been proved here
for the actual point. Bost--Charles explicitly explain on p.~13
that full-faithfulness-type Grothendieck-class assertions do not
already establish that \(Z_X\) is a torsor. Thus the image
dimensions and the point-closure formula retain the missing
arithmetic assertion in its actual place.

\subsection{Michel Hua's Hexagon treatment and the reading limit}

Michel Hua's Hexagon publication discusses the ordinary period
question, a double-lattice group, and the distinction between
the generated tensor group and the actual comparison closure
\cite[pp.~40--43]{IS_Hua}. The map relevant here is the
evaluation homomorphism from a comparison coordinate algebra to
\(\C\); its kernel gives \(Z\), whereas tensor-stabilizer
equations give the ambient torsor. Formula
\eqref{eq:strong-point-closure} keeps that evaluation map explicit.
Hua's displayed formal treatment of the Tate example uses an
explicit transcendence hypothesis for \(\pi\), and his elliptic
period conjecture is stated as a proposition to be proved, not
established by a completed elliptic genericity proof. We use no
such genericity theorem from that publication. The attribution
here is to Michel Hua alone, through his Hexagon paper.

The literature comparison is bounded to the primary statements and
passages just cited. It establishes the displayed morphisms and
their effects on fields.

\section{Concrete controls and what they test}

All symbolic controls use rational functions defined by the printed
matrices, exact rational evaluation points, and the ordinary
Weierstrass invariant formulas. No floating-point rank is used.
The data retained with this reader include the exact
matrices, minors, substitutions and values.

For the real graph in rank two the six Jacobian ranks, in the order
of Theorem~\ref{thm:strong-main}, are
\[
                         (4,1,3,1,1,4).
\]
The determinant of the four-by-four inverse-composite Jacobian
vanishes identically, and an explicitly retained three-by-three
minor is nonzero. The equation
\(z_{11}z_{22}+z_{12}z_{21}=0\) and recovery of
\(c,d,\Delta_A\) explain both ranks independently of a numerical
sample.

A joint rank-two chart with the shared Tate determinant retained
uses \(A\in\GL_2\) and
\[
 B=\begin{pmatrix}e&f\\g&(-\det A+fg)/e\end{pmatrix},
              \qquad\det B=-\det A.
\]
Its six exact ranks are \((4,1,4,1,2,5)\), the case \(v=u=1\).
The minus sign is the conjugation of the weight-one determinant
comparison in these bases. It is retained in the computation;
replacing this chart by two wholly unrelated period matrices would
discard a shared tensor. The diagonal torus chart gives
\((2,0,2,0,0,2)\), testing the case \(u=v=0\).
These rational-point ranks certify lower bounds on geometric image
dimensions; the proved stabilizers give the upper bounds.
They do not certify arithmetic genericity at a period point.

Allowing the scalar grading parameter in \(tS\) gives splitting
rank two and joint rank five. Setting \(t=1\) returns splitting
rank one and joint rank four. The Hodge grading matrix
\(\operatorname{diag}(t,1)S\) has the same coordinate-field
calculation. This is a concrete failure of deleting the grading
coordinate without applying the normalization morphism.

A separate failed control targets the temptation to apply a
generic fiber dimension to every arithmetic point. The morphism
\[
                 \mathbf A^2\longrightarrow\mathbf A^2,
                        (x,y)\longmapsto(x,xy)
\]
has Jacobian determinant \(x\) and generic fiber dimension zero.
The fiber over \((0,0)\) is the entire line \(x=0\).
For a transcendental \(t\), its point \((0,t)\) has image
\((0,0)\) and relative coordinate-field degree one. This
falsifies the proposed general bound by the generic fiber
dimension. The projective normal-kernel orbit and the closed
incidence descent above resolve precisely this failure in the
comparison problem.

Exact evaluation of the elliptic invariants and the degree-two
isogeny identity gives the two displayed \(j\)-invariants and the
zero isogeny residual. These finite calculations test the explicit
formulas; the preceding arguments prove their general geometric
and field-theoretic consequences.

\section{A proof through the actual comparison fiber}

\subsection{Scope and conclusions}

The proof concerns the comparison maps defined above, their image
dimensions and the real-model consequences.

We retain the notation for the comparison objects
\[
k,M,V,D,H,\alpha,\beta,\gamma,\phi,\psi,G,B,B^-,L,U,J,\qquad K.
\]
In particular, \(Q\) parametrizes tensor splittings with identity
associated graded. Write
\[
 n_2=\dim N_2,\qquad v=n_2-\dim(N_2\cap B^-).
\]
We prove the six dimensions and nine upper bounds at the specified
comparison point, and then prove the conjugate-motive assertion,
the exact real-model field equalities, and the elliptic example.

\subsection{Established inputs and algebraic base extension}

Andr\'e's construction gives the semisimple graded polarized category,
its realizations, and the Hodge compatibility of motivated morphisms.
We use Theorem 0.4, Section 2.5, and the exact sequence at the end
of Section 4.6 of \cite{StrongAndre}. The representation theorem,
restriction criterion, and tensor-isomorphism torsor theorem are
\cite[Theorem 2.11, Propositions 2.20(b) and 2.21,
Theorem 3.2]{FreshPeriodDM}.
The classical elliptic inputs are specified where they enter.
For algebraic groups we also use the characteristic-zero smoothness
theorem, the homomorphism theorem with its dimension formula, and
the reductivity of torus centralizers, in
\cite[Theorem 3.23, Theorem 5.39 and Remark 5.42,
Corollary 17.59 and Proposition 17.60]{FreshPeriodMilneAG}.
Each is applied to the actual groups or their identity components
described below.

Let \(\mathscr G_k\) denote the motivic group of the full motivated
category, with the chosen Betti realization. The exact sequence in
Andr\'e's Section 4.6 is
\[
 1\longrightarrow\mathscr G_{\overline{k}}
 \longrightarrow\mathscr G_k
 \longrightarrow\operatorname{Gal}(\overline{k}/k)
 \longrightarrow1.                                      \tag{F-1}\label{fresh-period:eq-1}
\]
The last term is the constant profinite group scheme.
Apply the representation on \(V(M)\). Restriction to the category
generated by \(M_{\overline{k}}\) is faithfully flat, and its
generator is faithful. Thus the image of
\(\mathscr G_{\overline{k}}\) on this same rational Betti space is
precisely \(G_{M,\overline{k}}\), a closed normal subgroup of
\(G_{M,k}\). The quotient is an algebraic quotient of the profinite
term of \eqref{fresh-period:eq-1}, hence finite: the finitely generated coordinate
algebra of such a quotient factors through the coordinate
algebra of one finite quotient of that profinite group. Therefore
\[
 G_{M,\overline{k}}^\circ=G_{M,k}^\circ                 \tag{F-2}\label{fresh-period:eq-2}
\]
as subgroups of \(\operatorname{GL}(V(M))\).
The argument applies to the joint motive as well.
For every intermediate algebraic extension the groups lie
between these two groups, so their identity components also
agree. Equation \eqref{fresh-period:eq-2} permits a disconnected geometric group.

Pass to the conjugation-stable field \(k\,c(k)\), and then to
\(A=\overline{\mathbf Q}\subset\mathbf C\).
Conjugating varieties, motivated correspondences, projectors,
duals, and tensor products gives a tensor equivalence of the
two conjugate categories. Its Betti identification is
\(j_{\mathrm B}\), so the actual identification of the two
factor groups is
\[
 h\longmapsto j_{\mathrm B}^{-1}h\,j_{\mathrm B}.        \tag{F-3}\label{fresh-period:eq-3}
\]
Over the common conjugation-stable field this identifies them
with the same subgroup \(G\) of \(\operatorname{GL}(V(M))\).
The two full tensor subcategories generated by the summands
of \(N\) induce faithfully flat projections
\[
 J\longrightarrow G,\qquad J\longrightarrow G,         \tag{F-4}\label{fresh-period:eq-4}
\]
by \cite[Proposition 2.21]{FreshPeriodDM}; the faithful action on both
summands gives the closed inclusion \(J\subset G\times G\).

The five group dimensions are preserved in these changes.
The Hodge cocharacters have connected images. Equation \eqref{fresh-period:eq-2}
therefore identifies the Lie algebras of their parabolics,
centralizers, and normalized unipotent groups. Applied to \(N\),
it also identifies the joint Lie algebras and their projections,
hence
\[
 \operatorname{Lie}N_2
 =\ker\bigl(d\operatorname{pr}_1:
       \operatorname{Lie}J\longrightarrow\operatorname{Lie}G\bigr)
                                                               \tag{F-5}\label{fresh-period:eq-5}
\]
and its intersection with \(\operatorname{Lie}B^-\).
Thus \(g,b,l,u,v\) have their original values.
Finite additional components or finite kernels have dimension
zero and do not alter these statements.

The comparison maps after motive base extension restrict to
the original generated category, and their matrices on \(M\)
are the same matrices. The component through the comparison
point in each original torsor is its orbit under the original
identity component; \eqref{fresh-period:eq-2} makes that orbit the same orbit under
the common-field group. The normalized splitting group is the
same \(U\), because its limit kernel is connected.
Consequently the component calculations below apply to the
original targets, including any finite conjugate collection
of their types.

Scalar extension of the coefficient field from \(A\) to
\(\mathbf C\) also preserves dimensions. We will calculate
dimensions using a complex trivialization, then return to the
original algebraic maps and algebraic bases for coordinate
fields. These two operations are explicitly separated.

\subsection{The tensor maps and the normalization}

Motivated morphisms are strict for the Hodge filtration,
as follows after comparison with Betti Hodge structures.
Thus \(H=\operatorname{gr}_F D\) is an exact tensor fiber
functor. Give \(H\) its grading filtration, so
\(\operatorname{gr}_F H=H\).

On the opposed locus, write
\[
 E_t^{p,n-p}=F_1^p(t)\cap F_2^{n-p}(t).
\]
The exact formulas for the decomposition and its two filtrations
are
\[
\begin{split}
 V_n\otimes\mathbf C&=\bigoplus_p E_t^{p,n-p},\\
 F_1^a(t)\cap V_n&=\bigoplus_{p\geq a}E_t^{p,n-p},\\
 F_2^b(t)\cap V_n&=\bigoplus_{n-p\geq b}E_t^{p,n-p}.
\end{split}                                                   \tag{F-6}\label{fresh-period:eq-6}
\]
For the quotient map \(\pi_p:F_D^p\to F_D^p/F_D^{p+1}\),
opposition makes
\[
 \pi_p:a(t)E_t^{p,n-p}
       \xrightarrow{\sim}\operatorname{gr}_F^p D_n             \tag{F-7}\label{fresh-period:eq-7}
\]
an isomorphism. Decompose \(D_n=\bigoplus_p a(t)E_t^{p,n-p}\);
the direct sum of \eqref{fresh-period:eq-7} is exactly \(s(t)\). This fixes every
graded map, rather than choosing a scalar on a graded summand.

Both filtrations are tensor filtrations. The tensor product
of the decompositions in \eqref{fresh-period:eq-6}, with added bidegrees, induces
their two convolution filtrations. Uniqueness of the
intersection decomposition makes it the decomposition of the
tensor product. Duals have the negated bidegrees.
Every motivated projector preserves both filtrations, hence
their intersections; restriction to its image gives the
direct-summand decomposition. Quotient maps \eqref{fresh-period:eq-7} commute with
these operations. Thus \(s(t):D\to H\) is a tensor isomorphism
and
\[
 \operatorname{gr}_F s(t)=1.                          \tag{F-8}\label{fresh-period:eq-8}
\]

These operations are algebraic over the stated algebraic
fields. On the opposed locus, each intersection is the
constant-rank kernel of
\[
 F_1^p\oplus F_2^{n-p}\longrightarrow V_n,\qquad
 (x,y)\longmapsto x-y.
\]
On a nonzero-minor chart its matrix is obtained by matrix
inversion. The direct-sum matrix in \eqref{fresh-period:eq-6} is invertible there.
Its inverse gives the projections \eqref{fresh-period:eq-7}, with regular entries
on that chart. Thus \(s\) is regular on the opposed locus.
Composition and inversion of tensor isomorphisms are regular
as well. This proves algebraicity of all six maps.

Equations \eqref{fresh-period:eq-6} give two inverse algebraic maps between the
bigrading locus and the opposed-pair locus: intersections in
one direction, direct sums in the other. They preserve
residue fields of points. In particular, the dimension of
the bigrading image can be calculated with the opposed pair
\((F_1,F_2)\).

Fix the actual Hodge decomposition over \(\mathbf C\), and
let \(\mu(z)\) act by \(z^p\) on bidegree \((p,n-p)\).
In a faithful representation, filtration preservation is
equivalent to existence of
\[
 r(b)=\lim_{z\to0}\mu(z)b\mu(z)^{-1}.                  \tag{F-9}\label{fresh-period:eq-9}
\]
Indeed, precisely the prohibited block entries acquire
negative exponents. The remaining diagonal blocks are
invertible, so the limit is in the closed subgroup \(G\).
It is the induced action on the associated graded.
The image of \(r:B\to L\) is \(L\), and its restriction
to \(L\) is the identity. Its kernel is block
unitriangular. The contraction \eqref{fresh-period:eq-9} connects each of its
elements to the identity, and the reductivity of
\(L^\circ\) identifies the kernel with \(U=R_u(B)\).
This gives \(B=U\rtimes L\), including its finite
components.

After the actual normalized splitting identifies \(D_{\mathbf C}\)
and \(H_{\mathbf C}\), two splittings differ by precisely an
element of \(\ker r=U\). Consequently \(Q_{\mathbf C}\) is
a torsor under \(U_{\mathbf C}\), of dimension \(u\).
Set
\[
 \nu=w\mu^{-1}.
\]
The opposite-filtration stabilizer is \(B^-=P_G(\nu)\).
Its Lie algebra consists of the nonpositive \(\mu\)-weights,
and \(U\cap B^-=\{1\}\). The construction \eqref{fresh-period:eq-7} sends an
opposite second filtration to the fixed opposite filtration.
This is the inverse of the action map from \(U\) on these
opposite flags; uniqueness follows from \(U\cap B^-=\{1\}\).
It proves the required simple transitivity with exact maps.

Write \(\mathfrak g_r\) for the \(\mu\)-weight-\(r\) subspace
of \(\mathfrak g=\operatorname{Lie}G\). We have
\[
 \operatorname{Lie}L=\mathfrak g_0,\quad
 \operatorname{Lie}B=\mathfrak g_{\geq0},\quad
 \operatorname{Lie}B^-=\mathfrak g_{\leq0},\quad
 \operatorname{Lie}U=\mathfrak g_{>0}.                 \tag{F-10}\label{fresh-period:eq-10}
\]
The Killing form on the derived reductive Lie algebra,
together with a nondegenerate form on its center, is
nondegenerate and invariant under \(\mu\). It pairs
\(\mathfrak g_r\) with \(\mathfrak g_{-r}\).
Hence
\[
 g=l+2u,\qquad b=l+u,\qquad g-b=u.                    \tag{F-11}\label{fresh-period:eq-11}
\]

\subsection{The joint cocharacter and its stabilizers}

Conjugation exchanges Hodge bidegrees. On varieties this is
the pullback of differential forms by conjugation; comparison
compatibility extends it to motivated projectors, tensor
products, duals, and twists. Under \(j_{\mathrm B}\), the
Hodge cocharacter of \(N\) is therefore the actual cocharacter
\[
 \lambda=(\mu,\nu)=(\mu,w\mu^{-1}):
       \mathbf G_m\longrightarrow J_{\mathbf C}.     \tag{F-12}\label{fresh-period:eq-12}
\]
It belongs to \(J\) because every motivated morphism is a
Hodge morphism.

Each map \eqref{fresh-period:eq-4} sends \(J^\circ\) onto \(G^\circ\).
The image of \(J^\circ\) is connected; the finitely many
components of \(J\) imply that it has finite index in the
image \(G\), and hence contains all of \(G^\circ\).
The differentials are surjective. This follows also from
generic smoothness in characteristic zero followed by
translation to the identity.

The subgroup \(N_2\) is normal in the second \(G\).
A lift \((x,y)\in J\) of \(y\in G\) conjugates
\((1,n)\in J\) to \((1,yny^{-1})\).
Thus \(\mathfrak n_2=\operatorname{Lie}N_2\) is stable
under \(\mu\), and \eqref{fresh-period:eq-10} gives
\[
 \operatorname{Lie}(N_2\cap B^-)
     =(\mathfrak n_2)_{\leq0},\qquad
 v=\dim(\mathfrak n_2)_{>0}\leq\dim\mathfrak g_{>0}=u.
                                                               \tag{F-13}\label{fresh-period:eq-13}
\]
This proves \(0\leq v\leq u\).
The first projection gives
\[
 \dim J=g+n_2.                                       \tag{F-14}\label{fresh-period:eq-14}
\]

Define the joint flag stabilizer
\[
 C_{\mathrm{fl}}=J\cap(B\times B^-).
\]
Decompose \(\mathfrak j=\operatorname{Lie}J\) into
\(\lambda\)-weight spaces. Its weight-\(r\) part maps to
\(\mu\)-weight \(r\) in the first factor and to
\(\mu\)-weight \(-r\) in the second. The surjective first
differential is surjective on each weight space: project
any lift onto its required weight component. It follows that
\[
 \operatorname{Lie}C_{\mathrm{fl}}
       =\bigoplus_{r\geq0}\mathfrak j_r,\qquad
 d\operatorname{pr}_1(\operatorname{Lie}C_{\mathrm{fl}})
       =\operatorname{Lie}B.                         \tag{F-15}\label{fresh-period:eq-15}
\]
The image of an algebraic-group homomorphism is a closed
algebraic subgroup. Therefore
\(\operatorname{pr}_1(C_{\mathrm{fl}}^\circ)\), a
connected subgroup of \(B^\circ\) with its full Lie algebra,
equals \(B^\circ\).
The kernel is \(\{1\}\times(N_2\cap B^-)\) on dimensions,
so
\[
 \dim C_{\mathrm{fl}}=b+n_2-v,\qquad
 \operatorname{pr}_1(C_{\mathrm{fl}}^\circ)=B^\circ.
                                                               \tag{F-16}\label{fresh-period:eq-16}
\]
This proves the needed projection assertion using \eqref{fresh-period:eq-12},
rather than inferring it solely from \eqref{fresh-period:eq-4}.

Two further subgroups are
\[
 C_{\mathrm{pair}}=J\cap(\{1\}\times B^-),\qquad
 C_\gamma=J\cap(U\times B^-).                         \tag{F-17}\label{fresh-period:eq-17}
\]
The first has dimension \(n_2-v\). Every element of \(U\)
lifts through \eqref{fresh-period:eq-16}, and such a lift lies in \(C_\gamma\).
Consequently
\[
 \operatorname{pr}_1(C_\gamma)=U,\qquad
 \dim C_\gamma=u+n_2-v.                              \tag{F-18}\label{fresh-period:eq-18}
\]
Finite components leave all these dimension formulas intact.

\subsection{Exact fibers and the six image dimensions}

For this section only, trivialize over \(\mathbf C\) at
\(t_0=(\alpha,\alpha_c)\). The identifications are
\[
 D_{\mathbf C}\xrightarrow{\alpha^{-1}}V_{\mathbf C},
 \qquad H_{\mathbf C}\xrightarrow{\gamma}V_{\mathbf C},
 \qquad
 D_{c,\mathbf C}\xrightarrow{j_{\mathrm B}^{-1}\alpha_c^{-1}}
              V_{\mathbf C}.                        \tag{F-19}\label{fresh-period:eq-19}
\]
They send the two de Rham filtrations to the actual Hodge
filtration \(F^+\) and its opposite \(F^-\).
A point of the component has the form \(t_0(x,y)\) with
\((x,y)\in J^\circ_{\mathbf C}\). Its first comparison
matrix is \(x\), and its two flags are
\[
 F_1=x^{-1}F^+,\qquad F_2=y^{-1}F^-.
                                                               \tag{F-20}\label{fresh-period:eq-20}
\]
More explicitly, the represented maps are
\[
 x=\alpha^{-1}a(t),\qquad
 y=j_{\mathrm B}^{-1}\alpha_c^{-1}d(t)j_{\mathrm B},
 \qquad q=\gamma s(t)\alpha.
\]
Thus the matrix of \(s(t)\) under \eqref{fresh-period:eq-19} is an element \(q\in U\).
It is characterized exactly by
\[
 qxy^{-1}\in B^-;                                    \tag{F-21}\label{fresh-period:eq-21}
\]
uniqueness follows from \(U\cap B^-=\{1\}\).
Set \(h=qx\). The third map is represented by \(h^{-1}\),
since \((s(t)a(t))^{-1}\gamma^{-1}=(qx)^{-1}\),
and \eqref{fresh-period:eq-20}--\eqref{fresh-period:eq-21} give
\[
 F_1=h^{-1}F^+,\qquad F_2=h^{-1}F^-.
                                                               \tag{F-22}\label{fresh-period:eq-22}
\]

We use left cosets, since equality of flags is tested by
\(x'x^{-1}\) and \(y'y^{-1}\). Equality of \(a\) means
\(x'=x\), so its fibers are cuts of cosets of
\(\{1\}\times N_2\). Equality of \(F_1\) means
\(x'x^{-1}\in B\), giving the subgroup \(J\cap(B\times G)\)
of dimension \(b+n_2\). Equality of the two flags means
membership in \(C_{\mathrm{fl}}\). The inverse maps \eqref{fresh-period:eq-6}
show that this also computes the bigrading fiber.

For fixed \(x\), equation \eqref{fresh-period:eq-21} identifies the normalized
splitting \(q\) with the second flag. Equality of \((a,s)\)
is therefore equality of \(x\) and \(F_2\), giving precisely
the cosets of \(C_{\mathrm{pair}}\).

Equality for the third map is equality of \(h=qx\).
It implies
\[
 x'x^{-1}=q'^{-1}q\in U,
\]
and \eqref{fresh-period:eq-22} gives equality of second flags, hence
\(y'y^{-1}\in B^-\). Thus its fiber is contained in a
coset of \(C_\gamma\). Conversely, left multiplication by
\((r,z)\in C_\gamma\) replaces \((x,y)\) by \((rx,zy)\).
The new normalized splitting is \(q'=qr^{-1}\), since
\[
 q'(rx)(zy)^{-1}=qxy^{-1}z^{-1}\in B^-.
\]
Its product with \(rx\) remains \(qx\).
The fibers of the third map are exactly these cosets.
Both flags are preserved, so the entire coset stays
opposed.

We have proved the following actual fiber calculations:
\[
\begin{array}{c|c|c}
 \text{map}&\text{fiber subgroup}&\text{fiber dimension}\\ \hline
 a&\{1\}\times N_2&n_2\\
 (sa)^{-1}&C_\gamma&u+n_2-v\\
 F_1&J\cap(B\times G)&b+n_2\\
 (E_t^{p,n-p})_{p,n}&C_{\mathrm{fl}}&b+n_2-v\\
 (a,s)&C_{\mathrm{pair}}&n_2-v
\end{array}                                                    \tag{F-23}\label{fresh-period:eq-23}
\]
A cut by the opposed locus is a nonempty open part of a
coset and has the same dimension. Restriction to \(J^\circ\)
intersects a subgroup with \(J^\circ\), preserving its Lie
algebra and its dimension.

For the remaining map \(s\), take any \(r\in U\).
Equation \eqref{fresh-period:eq-16} provides \((r,z)\in C_{\mathrm{fl}}^\circ\)
with \(z\in B^-\). The two flags are \(F^+\) and \(F^-\),
and \eqref{fresh-period:eq-21} gives \(q=r^{-1}\). These points are opposed.
Inversion ranges over all of \(U\), so the image of \(s\)
is all of \(Q_{\mathbf C}\), of dimension \(u\).

The component of \(T\) containing \(t_0\) is, geometrically,
a torsor under \(J^\circ\), hence irreducible. Its opposed
locus is nonempty open dense. For clarity, the dimension theorem
used here is the function-field tower formula: on affine charts
of a dominant map the generic-fiber coordinate ring is obtained
by localizing along the coordinate ring of the image, and its
fraction field is the source function field over the image
function field. The dimension--transcendence-degree identity
then gives source dimension equal to image dimension plus
generic-fiber dimension. Equations \eqref{fresh-period:eq-14} and \eqref{fresh-period:eq-23} therefore give
\[
\begin{aligned}
 \dim\overline{\operatorname{im}a}&=g,\\
 \dim\overline{\operatorname{im}s}&=u,\\
 \dim\overline{\operatorname{im}(sa)^{-1}}
      &=g-u+v=b+v,\\
 \dim\overline{\operatorname{im}F_1}&=g-b=u,\\
 \dim\overline{\operatorname{im}(E_t^{p,n-p})_{p,n}}
      &=g-b+v=u+v,\\
 \dim\overline{\operatorname{im}(a,s)}&=g+v.
\end{aligned}                                                  \tag{F-24}\label{fresh-period:eq-24}
\]
These are the restrictions of the six maps from the joint
component containing the specified comparison point.

\subsection{Coordinate fields and the actual comparison point}

Return now to algebraic bases and the algebraic maps
constructed before \eqref{fresh-period:eq-19}. An algebraic change of bases
changes the matrix of a tensor map by multiplication by
invertible matrices over the base field; its inverse change
is also over that field. It therefore preserves the
coordinate field. The coordinates on a tensor generator
determine those on tensor products, duals, and direct
summands through tensor products, inversion, and the fixed
algebraic projectors. The Grassmannian and incidence
embeddings of flags and bigradings preserve their point
residue fields.

For fields \(k\subset E\subset F\subset\mathbf C\) and
an algebraic extension \(k'/k\) inside \(\mathbf C\),
both \(k'F/F\) and \(k'E/E\) are algebraic.
The tower law yields
\[
 \operatorname{trdeg}_{E}F
   =\operatorname{trdeg}_{k'E}k'F.                    \tag{F-25}\label{fresh-period:eq-25}
\]
We may use \(A=\overline{\mathbf Q}\) as the constant
field in every bound, including those written over
\(\mathbf Q\). The finite collection of orbit types
and components is defined over \(A\). Their algebraic
constants are therefore covered by \eqref{fresh-period:eq-25}.

For a point \(x\) of an algebraic variety \(X\) over \(A\),
evaluation on an affine chart gives a prime kernel.
The fraction field of its image is \(A(x)\);
its transcendence degree is the dimension of the
point's closure over \(A\), at most \(\dim X\).
Here the dimension--function-field identity is the affine
Noether-normalization statement in \cite[A.46--A.47]{FreshPeriodMilneAG}.
Apply this to the six closures in \eqref{fresh-period:eq-24}. Together
with \eqref{fresh-period:eq-25}, it gives all six absolute bounds,
including
\[
 \operatorname{trdeg}_k K\leq g+v.                   \tag{F-26}\label{fresh-period:eq-26}
\]
This is evaluation at the specified comparison point.

For the relative bound over \(k(\alpha)\), put
\(A_\alpha=A(\alpha)\). Base change \(a\) to this
field and take the scheme-theoretic fiber over the
actual point \(\alpha\). Its opposed open part is
defined over \(A_\alpha\) and contains \(t_0\).
Geometrically this fiber is a torsor under
\(\ker(J^\circ\to G^\circ)=N_2\cap J^\circ\), with
\(N_2\) understood through \(\{1\}\times N_2\).
This kernel has the same Lie algebra as \(N_2\).
The fiber has finitely many components,
each of dimension \(n_2\). On this fiber two splittings
agree exactly when their second flags agree.
The splitting-map fibers have dimension \(n_2-v\).
Indeed, in \eqref{fresh-period:eq-20} they are the action of
\(N_2\cap B^-\); a different trivialization conjugates
the flag stabilizer in the second \(G\), and normality
of \(N_2\) preserves the intersection dimension.
Thus the image of every nonempty opposed component
of this fiber has dimension \(v\).

Evaluate its splitting map at the actual \(\beta\).
The coordinate-field argument over \(A_\alpha\)
gives
\[
 \operatorname{trdeg}_{A(\alpha)}
        A(\alpha,\beta)\leq v.
\]
Equation \eqref{fresh-period:eq-25} proves
\[
 \operatorname{trdeg}_{k(\alpha)}K\leq v.             \tag{F-27}\label{fresh-period:eq-27}
\]
This calculation uses the image of the fiber itself.
It neither subtracts two absolute upper bounds nor
replaces that fiber by a possible boundary fiber
of an image closure.

The comparison triangle gives the exact maps
\[
 \gamma=(\beta\alpha)^{-1},\qquad
 \alpha=\beta^{-1}\gamma^{-1},\qquad
 \beta=\gamma^{-1}\alpha^{-1}.
\]
Composition and inversion are over \(k\), so
\[
 K=k(\alpha,\beta)=k(\beta,\gamma).                  \tag{F-28}\label{fresh-period:eq-28}
\]
A transcendence basis for \(k(\gamma)/k\) leaves
\(k(\gamma)\) algebraic over the field it generates.
After adjoining \(k(\beta)\), this remains an
algebraic extension. Hence the absolute bound on
\(\gamma\) and \eqref{fresh-period:eq-28} give
\[
 \operatorname{trdeg}_{k(\beta)}K\leq b+v.
\]
Apply the same argument using \(\beta\), whose
absolute bound is \(u\), to obtain
\[
 \operatorname{trdeg}_{k(\gamma)}K\leq u.             \tag{F-29}\label{fresh-period:eq-29}
\]
The entire requested table is now established:
\[
\begin{array}{l|c|c}
\text{field or extension}&\text{proved upper bound}
                        &\text{source numerical prediction}\\ \hline
k(\alpha)/k&g&g\\
k(\beta)/k&u&u\\
k(\gamma)/k&b+v&g\\
\mathbf Q(\phi)/\mathbf Q&u&u\\
\mathbf Q(\psi)/\mathbf Q&u+v&2u\\
K/k&g+v&g+u\\
K/k(\alpha)&v&u\\
K/k(\beta)&b+v&g\\
K/k(\gamma)&u&u
\end{array}                                                    \tag{F-30}\label{fresh-period:eq-30}
\]
By \eqref{fresh-period:eq-11}, the five possibly positive differences between
the last two columns are exactly \(u-v\).
In the range \(v<u\), each of those five proposed
equalities contradicts its unconditional upper bound.

\subsection{Conjugate motives and real models}

Use a motivated isomorphism
\(f:M_A\xrightarrow{\sim}(c^*M)_A\), as in the second
target, and define the rational map
\[
 q_f=j_{\mathrm B}^{-1}V(f):V\longrightarrow V.        \tag{F-31}\label{fresh-period:eq-31}
\]
Naturality on \(f\) forces the second component of a
joint automorphism with first component \(x\) to be
\(q_f xq_f^{-1}\). Conversely, \(f\) and \(f^{-1}\)
identify the category generated by \(M\oplus c^*M\)
with the category generated by \(M\).
Restriction and this unique extension give the exact
graph description
\[
 J=\{(x,q_f xq_f^{-1}):x\in G\}
\]
over \(A\). The first kernel is trivial, so \(v=0\).
Over an earlier field that kernel may have finite
components; \eqref{fresh-period:eq-2}, \eqref{fresh-period:eq-5}, and \eqref{fresh-period:eq-13} still give \(v=0\).

For a real algebraic model, enlarge the field as
specified in the target so that the model and its
identification are defined, and call the resulting
field \(k\). Over the compositum with \(c(k)\),
real descent provides the isomorphism
\(\iota:c^*M\to M\). Its Betti realization gives the
rational involution
\[
 r=V(\iota)j_{\mathrm B}:V\longrightarrow V,\qquad
 r^2=1.                                              \tag{F-32}\label{fresh-period:eq-32}
\]
The square identity is the descent cocycle.
Conjugation of Hodge bidegrees and the Hodge compatibility
of \(V(\iota)\) give
\[
 r(V^{p,q})=V^{q,p}.                                 \tag{F-33}\label{fresh-period:eq-33}
\]
This is the actual rational linear map used in the
field comparison.

For the actual flag \(F=\phi\), set
\[
 \mathcal R(F)^{p,n-p}=F^p\cap r(F^{n-p}).             \tag{F-34}\label{fresh-period:eq-34}
\]
Equations \eqref{fresh-period:eq-6} and \eqref{fresh-period:eq-33} show that \eqref{fresh-period:eq-34} is precisely
\(\psi\). The intersection map is regular on the
open fixed-rank opposition locus, by the explicit
kernel construction above. Since \(r\) is rational,
this map is over \(\mathbf Q\). Its inverse at the
points under consideration is
\[
 F^a\cap V_n
   =\bigoplus_{p\geq a}\mathcal R(F)^{p,n-p},          \tag{F-35}\label{fresh-period:eq-35}
\]
also over \(\mathbf Q\). These maps give both
inclusions of the point residue fields:
\[
 \mathbf Q(\psi)=\mathbf Q(\phi).                    \tag{F-36}\label{fresh-period:eq-36}
\]
One may carry out \eqref{fresh-period:eq-34}--\eqref{fresh-period:eq-35} in ambient rational
Grassmannian incidence spaces. Their locally closed
tensor-compatible subspaces preserve point residue
fields, so this argument covers the finite conjugate
orbit types of the specified Hodge structures.

There is also an explicit \(k\)-rational matrix
construction of \(\beta\) from \(\alpha\).
For a matrix \(a\) in the relevant open minor charts,
form \(F(a)=a^{-1}F_D\), take
\[
 F(a)^p\cap r(F(a)^{n-p}),                            \tag{F-37}\label{fresh-period:eq-37}
\]
transport the direct-sum decomposition by \(a\) to
\(D\), and use the quotient maps
\(F_D^p\to\operatorname{gr}_F^pD\) from \eqref{fresh-period:eq-7}.
Only matrix inversion, the fixed rational matrix \(r\),
the \(k\)-defined filtration, and its quotient maps
occur. This is a matrix-valued regular map over \(k\)
on those charts. At \(a=\alpha\), \eqref{fresh-period:eq-33}--\eqref{fresh-period:eq-34} identify
its value with the actual normalized tensor map
\(\beta\). Therefore all entries of \(\beta\) lie in
\(k(\alpha)\), and the reverse inclusion is immediate:
\[
 K=k(\alpha,\beta)=k(\alpha).                        \tag{F-38}\label{fresh-period:eq-38}
\]
The construction only needs to have the indicated
tensor-isomorphism value at the actual point; the
ambient matrix construction is sufficient for
the residue-field inclusion. Equation \eqref{fresh-period:eq-38} is
proved by exact coordinate maps, rather than
deduced from the numerical equality \(v=0\).

\subsection{The elliptic example}

For \(E:y^2=x^3-x+1\), the projective linear isomorphism
\([X:Y:Z]\mapsto[X:2Y:Z]\), with inverse
\([X:Y:Z]\mapsto[X:Y/2:Z]\), gives the equation
\(Y^2Z=4X^3-4XZ^2+4Z^3\).
The discriminant and invariant convention immediately
before Proposition 3.12 of \cite{FreshPeriodMilneMF}, with
\(a=4\) and \(b=-4\), therefore gives
\[
 \Delta=-16\bigl(4(-1)^3+27\bigr)=-368,\qquad
 j(E)=1728\,\frac{4(-1)^3}{4(-1)^3+27}
       =-\frac{6912}{23}.                            \tag{F-39}\label{fresh-period:eq-39}
\]
The nonzero discriminant gives a smooth elliptic
curve. The reduced rational number in \eqref{fresh-period:eq-39} has
denominator \(23\), so it is not an algebraic integer.
The complex-multiplication integrality assertion of
\cite[Corollaries 12.15--12.16]{FreshPeriodMilneMF} applies directly
over \(\mathbf C\) through Corollary 12.16.
To check its hypothesis explicitly, use the uniformization
and multiplier maps of \cite[Propositions 3.12--3.13]{FreshPeriodMilneMF}
to write the analytic
elliptic curve as
\(\mathbf C/(\mathbf Z\omega_1+\mathbf Z\omega_2)\)
and put \(\tau=\omega_1/\omega_2\) in the upper half-plane.
A nonreal endomorphism multiplier \(\zeta\) has integral
lattice equations
\[
 \zeta\omega_1=a_0\omega_1+b_0\omega_2,\qquad
 \zeta\omega_2=c_0\omega_1+d_0\omega_2.
\]
Here \(c_0\ne0\), since \(c_0=0\) would give the real
integer \(\zeta=d_0\). Eliminating \(\zeta\) gives
\[
 c_0\tau^2+(d_0-a_0)\tau-b_0=0.
\]
Thus \(\mathbf Q(\tau)\) is imaginary quadratic, and
Corollary 12.16 makes \(j(E)=j(\tau)\) an algebraic
integer, contradicting \eqref{fresh-period:eq-39}. A real endomorphism multiplier
is an integer, because its real-linear matrix on a lattice
basis is a scalar integral matrix. Therefore \(E\) has no
complex multiplication and its rational endomorphism algebra
is \(\mathbf Q\).

Riemann's full-faithfulness theorem for complex
abelian varieties, stated in
\cite[Theorem 6.20]{FreshPeriodDM}, identifies rational Hodge
endomorphisms of \(H^1(E)\) with rational
endomorphisms of \(E\), acting contravariantly.
Thus
\[
 \operatorname{End}_{\mathrm{HS}}H^1(E,\mathbf Q)
       =\mathbf Q.                                  \tag{F-40}\label{fresh-period:eq-40}
\]
Let \(G_E\subset\operatorname{GL}(V)\) be the motivated
group, where \(\dim_{\mathbf Q}V=2\).
Its identity component is reductive and contains
the scalar weight cocharacter. It also contains
the Hodge cocharacter with distinct weights \(1\)
and \(0\). The derived Lie algebra of a connected
reductive subgroup of \(\operatorname{GL}_2\)
containing the scalars is a semisimple subalgebra
of \(\mathfrak{sl}_2\). A proper such subalgebra
has dimension at most two and is solvable.
Consequently the derived algebra is either zero
or all of \(\mathfrak{sl}_2\).

The zero alternative would make \(G_E^\circ\) a
torus. Its representation over \(\mathbf C\) then
has two distinct one-dimensional character spaces,
because the Hodge weights are distinct.
Its centralizer in \(\operatorname{End}(V_{\mathbf C})\)
has dimension two. The centralizer is defined by
rational linear equations, so the rational
centralizer also has dimension two.
Every element in it commutes with the Hodge
cocharacter and therefore preserves the Hodge
decomposition. This contradicts \eqref{fresh-period:eq-40}.
The derived Lie algebra is thus \(\mathfrak{sl}_2\);
with the scalars this gives
\(\operatorname{Lie}G_E^\circ=\mathfrak{gl}_2\).
Hence
\[
 G_E^\circ=\operatorname{GL}_2,\qquad
 G_E=\operatorname{GL}_2.                            \tag{F-41}\label{fresh-period:eq-41}
\]

The Hodge filtration is a line. In an adapted
basis its stabilizer is the invertible upper
triangular group, with diagonal centralizer and
upper unitriangular radical. Thus
\[
 g=4,\qquad b=3,\qquad l=2,\qquad u=1.
\]
The equation is over the real field \(\mathbf Q\);
the conjugate-motive graph calculation gives
\(v=0\). Therefore
\[
 (g,b,u,v)=(4,3,1,0).                                \tag{F-42}\label{fresh-period:eq-42}
\]
The five contradictory entries become
\[
\begin{array}{c|c|c}
\text{field or extension}&\text{proved upper bound}
                        &\text{source numerical prediction}\\ \hline
\mathbf Q(\gamma)/\mathbf Q&3&4\\
\mathbf Q(\psi)/\mathbf Q&1&2\\
K/\mathbf Q&4&5\\
K/\mathbf Q(\alpha)&0&1\\
K/\mathbf Q(\beta)&3&4
\end{array}                                                    \tag{F-43}\label{fresh-period:eq-43}
\]
These strict inequalities prove all five failures.
They assert no unsettled absolute period
transcendence-degree equality.

\subsection{Generic-point calculation and the source clause}

Let \(\eta\) be the scheme-theoretic generic point
of the irreducible joint component over \(A\).
The six maps are defined there. The field generated
by each image's coordinates is the function field
of its image closure. Its transcendence degree is
therefore exactly the corresponding number in \eqref{fresh-period:eq-24}.
The three relative degrees of these coordinate
subfields, by \eqref{fresh-period:eq-28} and the tower law, are
\[
 (g+v)-g=v,\qquad
 (g+v)-u=b+v,\qquad
 (g+v)-(b+v)=u.                                     \tag{F-44}\label{fresh-period:eq-44}
\]
These are unconditional identities for function
fields of algebraic varieties. They provide the algebraic calculation underlying the source clause. No identification with evaluation at
the specified \(t_0\) has been asserted.
At that point the conclusions proved are \eqref{fresh-period:eq-30},
\eqref{fresh-period:eq-36}, \eqref{fresh-period:eq-38}, and \eqref{fresh-period:eq-42}--\eqref{fresh-period:eq-43}.

The two numerical columns of \eqref{fresh-period:eq-30} agree in every
entry exactly for \(v=u\), since their five
potentially positive differences all equal \(u-v\).
This is an exact numerical comparison. No
arithmetic genericity assertion has been used
in either unconditional target.

\section{Comparison of the product, incidence and actual-fiber arguments}

The mathematical comparison uses the
specified realization functors, tensor maps, and numerical table.
The table and triangle appear on the Montpellier leaf \cite[cote~18 (his p.~10, scan~11)]{GrothCote18}.

The six image dimensions and nine upper bounds agree in the two
proofs. The product and closed-incidence arguments give global
geometric structure. The actual-fiber argument works over the
specified first-coordinate field, and the centralizer argument
identifies the elliptic motivated group. The maps below identify
their objects and explain their respective conclusions.

\subsection{Statement-by-statement correspondence}

The first column gives the statement of \cite{C3EllipticOriginal2026AI} compared in each row, with its number
there when it has one; a dash marks a step that paper does not state separately.
The next columns locate the complete arguments compared below.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}p{.37\linewidth}@{}}
\toprule
Original statement&Product and incidence arguments&Actual-fiber argument and comparison\\
\midrule
\endhead
Theorem~A&
Main image-dimension theorem and completion&
Exact-fiber section proves the six dimensions; coordinate-field
section proves the nine bounds at the actual point.\\
Theorem~B&
Real-Frobenius corollary and elliptic proof&
Conjugate-motive graph, rational involution maps, exact field
equalities, and the elliptic centralizer calculation.\\
Lemma~3.1&
Joint Hodge cocharacter lemma&
Weightwise lifting proves the same parabolic projection and
\(0\leq v\leq u\).\\
Proposition~3.2&
Image dimensions and product over the inverse composite&
The five explicit stabilizers agree under the conjugations below;
the source's product assertion is given in full.\\ Corollary~3.3& Common quotient and density criterion&
The quotient Lie-algebra calculation below proves the additional
centrality formulation.\\
---&
Tate coefficient lemma&
The explicit tensor-coordinate construction and comparison direction are given below.\\ Normalization remark& Full, filtered, torus-enlarged, and normalized spaces&
The canonical normalized target is embedded in every
larger space by the inverse regular maps printed below.\\
Rank-two calculation&
Real-Frobenius eigenbasis and full graded coordinates&
A constant basis-change isomorphism identifies this chart with
the swap-involution chart.\\
Non-real elliptic example&
Full isogeny, scaling, family, and filtration-field proof&
Its full isogeny, scaling and filtration-field proof appears above;
the example uses the same joint comparison objects.\\
\bottomrule
\end{longtable}

\subsection{The common field and the finite components}

Let \(A=\overline{\mathbf Q}\subset\mathbf C\).
For a fixed generator, write \(G^{[k]}\) for its motivated Betti
group over the original field of definition and \(G^{[A]}\)
for the group after motive base extension. These are groups over
\(\mathbf Q\), acting on the same Betti space. The exact group map is
\[
 G^{[A]}\lhook\joinrel\longrightarrow G^{[k]}.
\]
Andr\'e's exact sequence for the full motivated category
\cite[\S4.6]{StrongAndre}, followed by the representation of
the generator, makes this a closed normal inclusion with finite
quotient. Indeed, the quotient is an algebraic quotient of a
constant profinite group. Its finitely many coordinate-algebra
generators occur in one finite quotient. Consequently
\[
 (G^{[A]})^\circ=(G^{[k]})^\circ
\]
as actual subgroups of the same general linear group.
The same argument applies to the joint motive.

Restriction of tensor isomorphisms gives the closed map of torsors
\[
 P_{M_A}\longrightarrow P_M\times_k A.
\]
After choosing the actual comparison point over \(\mathbf C\),
the map is the inclusion of the smaller group orbit in the larger
group orbit. Equality of the identity components identifies their
components through that point. This proves the component statement
without identifying their possible additional finite components.
The parabolic, Levi, unipotent, and joint projection-kernel Lie
algebras are the same on these common components. Thus
\(g,b,l,u,v\) are preserved.

The joint group over the common field \(A\) has faithfully flat
projections to the groups of its two summands
\cite[Proposition 2.21]{FreshPeriodDM}. Conjugation identifies the
second factor by
\[
 h\longmapsto j_{\mathrm B}^{-1}h\,j_{\mathrm B}.
\]
The maps to the original groups are the composites of these
projections with the closed finite-index inclusions. This is the
precise reading required for the original source's displayed
surjective projections. Its Section 2.2 allows this passage;
both arguments use the displayed group maps.

The finite-index inclusion cannot generally be replaced by equality.
Here is an explicit control. Let
\[
 r=\sqrt[3]{2}>0,\qquad \zeta^2+\zeta+1=0,\qquad
 k=\mathbf Q(\zeta r),\qquad L=\mathbf Q(r,\zeta).
\]
Complex conjugation gives \(c(k)=\mathbf Q(\zeta^2r)\).
Their compositum contains \(r^2\), then
\(r=(r^2)^2/2\), and then \(\zeta\); hence
\[
 k\,c(k)=L.
\]
The polynomial \(X^3-2\) is irreducible by Eisenstein's criterion.
Its discriminant is \(-108\), so its splitting field has Galois
group of order six and \([L:k]=2\).
Let \(\tau\) be the nonidentity deck transformation of \(L/k\).
The projector \((1-\tau)/2\) on \(h^0(\operatorname{Spec}L)\)
gives its rational sign Artin line: the two geometric points are
permuted, and the line is their difference. The Galois action on
that line has image \(\mu_2\), so this is its Betti group over
\(k\). After extension to \(L\), the two points are separate
constant points and their difference identifies the line with
the unit object. Its group is then trivial. Its joint group over
\(k\,c(k)\) is therefore trivial. Its projection to the original
\(\mu_2\) is the inclusion of the identity, while its projection
to the common-field group is surjective. Every dimension in this
example is zero. This proves concretely why the component and
dimension assertions survive while an unqualified equality of
the full groups need not.

For coordinate fields the accompanying map is the compositum
inclusion
\[
 E\subset AE,\qquad F\subset AF
 \quad(k\subset E\subset F\subset\mathbf C).
\]
Both extensions are algebraic, and the tower law gives
\[
 \operatorname{trdeg}_E F
   =\operatorname{trdeg}_{AE}AF.
\]
Thus the passage to common algebraic constants is justified for
every absolute and relative degree in the table.

\subsection{All splitting spaces and their exact normalization maps}

Retain the full middle torsor and its filtered locus:
\[
 P'=\operatorname{Isom}^{\otimes}(D,H),\qquad
 Q_{\mathrm{fil}}
 =\operatorname{Isom}^{\otimes,\mathrm{fil}}(D,H),\qquad
 L_H=\operatorname{Aut}^{\otimes,\mathrm{gr}}(H).
\]
The target \(H=\operatorname{gr}_F D\) already has its specified
grading. Therefore the associated-graded map is a morphism
\[
 \operatorname{gr}_F:Q_{\mathrm{fil}}\longrightarrow L_H.
\]
Its identity fiber is exactly the normalized splitting torsor
\(Q\) used in both dimension arguments.
For a specified image torus \(T_{\mathrm{gr}}\subset L_H\), put
\[
 Q_H=(\operatorname{gr}_F)^{-1}(T_{\mathrm{gr}}).
\]
There are closed inclusions
\[
 Q\lhook\joinrel\longrightarrow Q_H
 \lhook\joinrel\longrightarrow Q_{\mathrm{fil}}
 \lhook\joinrel\longrightarrow P'.
\]

The following maps are defined without choosing a splitting:
\[
 \begin{aligned}
 L_H\times Q&\longrightarrow Q_{\mathrm{fil}},
       &(t,s)&\longmapsto t\circ s,\\
 Q_{\mathrm{fil}}&\longrightarrow L_H\times Q,
       &f&\longmapsto
       \bigl(\operatorname{gr}_F f,
             (\operatorname{gr}_F f)^{-1}\circ f\bigr).
 \end{aligned}                                                   \tag{C1}
\]
The second component has identity associated graded, and composition
of these two maps in either order gives the identity. Graded
automorphisms of \(H\) are actual automorphisms of that graded
tensor functor, so all compositions are correctly typed. Matrix
inversion is regular on the isomorphism schemes. These are regular
inverse morphisms, and restriction gives
\[
 Q_H\simeq T_{\mathrm{gr}}\times Q.
\]
Consequently
\[
 \dim Q=u,\quad
 \dim Q_H=u+\dim T_{\mathrm{gr}},\quad
 \dim Q_{\mathrm{fil}}=l+u=b,\quad
 \dim P'=g.
                                                               \tag{C2}
\]
Here the identification of \(L_H\) with the Levi centralizer uses
the graded comparison; an element preserves that grading exactly
when it centralizes its grading cocharacter. The contraction map \(B\to L\) gives its kernel \(U\) and the same
dimensions, including finite components.

Let \(G_D=\operatorname{Aut}^{\otimes}(D)\), and let \(H_D\)
be the inverse image of \(T_{\mathrm{gr}}\) under the graded
action of \(B_D\). The contracted-product comparison is
\[
 Q_H\times^{H_D}G_D\longrightarrow P',
             \qquad [f,g]\longmapsto f\circ g.                  \tag{C3}
\]
It is well defined because
\((fh)(h^{-1}g)=fg\). Locally for the faithfully flat topology
choose \(f_0\in Q_H\). The inverse then sends \(p\in P'\) to
\([f_0,f_0^{-1}p]\). Replacing \(f_0\) by \(f_0h\) gives the
same equivalence class. The inverse therefore descends and proves
that (C3) is an isomorphism.

The inverse maps (C1) determine the exact coordinate fields:
\[
 k(f)=k(t,s),\qquad k(a,f)=k(a,t,s).
                                                               \tag{C4}
\]
For the canonical splitter \(f=\beta\), one has \(t=1\).
Its coordinates in \(Q\), \(Q_H\), \(Q_{\mathrm{fil}}\), and
\(P'\) consequently generate the same field. An independently
varying graded coordinate remains present in (C4).
Its effect on the inverse composite is also explicit:
\[
 \gamma_f=(fa)^{-1}=(sa)^{-1}t^{-1}
              =\gamma_s t^{-1},\qquad
 \gamma_s=\gamma_f t.                                           \tag{C5}
\]
Together with \(a=f^{-1}\gamma_f^{-1}\), these are inverse
regular changes of the complete triangle coordinates.

A finite kernel of the cocharacter requires the image torus in
these statements. For example,
\[
 f(t,z)=
 \begin{pmatrix}t^2&t^2z\\0&1\end{pmatrix}
\]
has coordinate field \(k(t^2,z)\), not in general \(k(t,z)\).
The two points with parameters \(t\) and \(-t\) have the same
matrix. Over \(k(v,z)\), the equation \(T^2-v=0\) defines the
degree-two generic cover of the image parameter \(v=t^2\).
Thus (C4) retains the image \(t_{\mathrm{gr}}\), while adjoining
a chosen lift of that image may give a finite algebraic extension.
This accounts for the finite-kernel convention in the original
normalization remark.

The inverse construction from opposed flags also remains explicit.
On weight \(n\), take
\[
 E^{p,n-p}=F_1^p\cap F_2^{n-p}.
\]
Direct sums recover the two flags, and the quotient maps
\[
 aE^{p,n-p}\longrightarrow F_D^p/F_D^{p+1}
\]
give the normalized splitter. Tensor products add bidegrees, duals
negate them, and motivated projectors preserve the intersections.
These are the same tensor maps in both proofs. Constant-rank kernel
and inverse-minor formulas give their regularity on the opposed
locus.

\subsection{The coordinate isomorphism between the two fiber proofs}

Use the actual point only to choose geometric coordinates over
\(\mathbf C\). Set
\[
 a_0=\alpha,\quad d_0=\alpha_c,\quad s_0=\beta,\quad
 c_0=(s_0a_0)^{-1},\quad
 F^+=a_0^{-1}F_D,\quad
 F^-=j_{\mathrm B}^{-1}d_0^{-1}F_{D_c}.
\]
The geometric coordinate map for the actual-fiber argument is
\[
 (a,d,s)\longmapsto
 \left(
 x=a_0^{-1}a,\quad
 y=j_{\mathrm B}^{-1}d_0^{-1}d\,j_{\mathrm B},\quad
 q=c_0sa_0
 \right).                                                       \tag{C6}
\]
Its inverse formulas are
\[
 a=a_0x,\qquad d=d_0j_{\mathrm B}y j_{\mathrm B}^{-1},\qquad
 s=c_0^{-1}q a_0^{-1}.
                                                               \tag{C7}
\]
These are regular maps over \(\mathbf C\). They are used for
geometric fiber dimensions; coordinate-field arguments subsequently
return to the algebraic maps in algebraic bases.

The opposed flags and normalized condition become
\[
 F_1=x^{-1}F^+,\qquad F_2=y^{-1}F^-,\qquad
 q\in U,\qquad qxy^{-1}\in B^-.
                                                               \tag{C8}
\]
The last two requirements determine \(q\) uniquely because
\(U\cap B^-=\{1\}\). Put \(h=qx\). Then
\[
 F_1=h^{-1}F^+,\qquad F_2=h^{-1}F^-,\qquad
 \gamma_Tc_0^{-1}=h^{-1}.                                      \tag{C9}
\]
The de Rham changes of point used in the source are conjugates of
the left multipliers in these coordinates:
\[
 \begin{aligned}
 a'a^{-1}&=a_0(x'x^{-1})a_0^{-1},\\
 d'd^{-1}&=d_0j_{\mathrm B}(y'y^{-1})
                       j_{\mathrm B}^{-1}d_0^{-1}.
 \end{aligned}                                                    \tag{C10}
\]
Thus the de Rham stabilizers \(S_\gamma,S_K\) are exactly the images under
(C10) of the Betti-coordinate stabilizers
\(C_\gamma\cap J^\circ,C_{\mathrm{pair}}\cap J^\circ\).
The de Rham joint parabolic is the image of \(C_{\mathrm{fl}}\cap J^\circ\).
The notation change is
\[
 n=n_2,\qquad n_B=n_2-v.
\]
The full fiber comparison is therefore
\[
 \begin{array}{c|c|c}
 \text{map}&\text{subgroup in the Betti coordinates}
                              &\text{dimension}\\ \hline
 a&J^\circ\cap(\{1\}\times N_2)&n_2\\
 \gamma_T&J^\circ\cap(U\times B^-)&u+n_2-v\\
 \phi_T&J^\circ\cap(B\times G)&b+n_2\\
 \psi_T&J^\circ\cap(B\times B^-)&b+n_2-v\\
 (a,s)&J^\circ\cap(\{1\}\times B^-)&n_2-v
 \end{array}                                                     \tag{C11}
\]
Fibers are left cosets, cut by the opposed open set when necessary.
The cuts are nonempty open subsets and preserve their dimensions.
The intersections with \(J^\circ\) preserve the relevant Lie
algebras. These are the actual morphisms and finite-component
identifications behind the agreement of the two stabilizer proofs.

For completeness, the common surjectivity argument is weightwise.
The joint cocharacter is
\[
 \lambda=(\mu,w\mu^{-1})\in J.
\]
The surjective first differential maps each \(\lambda\)-weight
space onto the corresponding \(\mu\)-weight space. Summing the
nonnegative spaces gives
\[
 \operatorname{pr}_1\bigl(
   (J\cap(B\times B^-))^\circ\bigr)=B^\circ.
\]
The image is a closed connected subgroup with the full Lie algebra.
Taking the inverse image of the connected subgroup \(U\) gives
surjectivity of the inverse-composite stabilizer onto \(U\).
The quotient of \(\operatorname{Lie}N_2\) by its nonpositive
\(\mu\)-weights has dimension \(v\), bounded by \(u\).
Subtracting (C11) from \(\dim J=g+n_2\), and using that the
splitter ranges over \(Q\), gives precisely
\[
 (g,u,b+v,u,u+v,g+v).
                                                               \tag{C12}
\]

\subsection{The full product argument retained from the source}

There is a regular isomorphism over the algebraic base field
\[
 \begin{aligned}
 \Xi:P\times Q&\longrightarrow Q\times P'',&
 (a,s)&\longmapsto\bigl(s,(sa)^{-1}\bigr),\\
 \Xi^{-1}:Q\times P''&\longrightarrow P\times Q,&
 (s,z)&\longmapsto(s^{-1}z^{-1},s).
 \end{aligned}                                                    \tag{C13}
\]
The product argument supplies more than the dimension of the image of
this map on the joint torsor. Fix \(\gamma_T\) and use (C8).
Left multiplication by \((r,z)\in J^\circ\cap(U\times B^-)\)
replaces \((x,y)\) by \((rx,zy)\). Its normalized splitter is
\(q'=qr^{-1}\), since
\[
 q'(rx)(zy)^{-1}=qxy^{-1}z^{-1}\in B^-.
\]
The product \(q'(rx)=qx\) is unchanged, so this action stays in
the same inverse-composite fiber and preserves opposition.
Its first projection is all of \(U\). Accordingly \(q'\) runs
over all of \(U\), and \(s'\) runs over all of \(Q\).
Writing \(Y\) for the reduced joint image closure and
\(\Gamma\) for the inverse-composite image closure gives
\[
 \Xi\bigl(\operatorname{im}(a,s)\bigr)
       =Q\times\operatorname{im}\gamma_T,\qquad
 \Xi(Y)=Q\times\Gamma.                                          \tag{C14}
\]
The equality is first an equality of geometric constructible
images, then of their reduced closures. Faithfully flat field
extension descends the equality of the defining ideals.

This supplies actual product fibers of dimensions \(u\) and
\(b+v\). At the specified point the coordinate maps (C13) give
\[
 K=k(\alpha,\beta)=k(\beta,\gamma)=k(\gamma,\alpha).
                                                               \tag{C15}
\]
The third pair recovers \(\beta=\gamma^{-1}\alpha^{-1}\), so
the last equality is also an exact coordinate-field equality.
These maps prove the two relative bounds over \(k(\gamma)\) and
\(k(\beta)\). The compositum argument also proves them directly:
adjoining a field to a transcendence-basis presentation cannot
increase the number of generators of that basis. Applying this to
\(k(\beta)\) and \(k(\gamma)\), followed by (C15), gives the same
bounds. The product proof and this compositum proof are both
retained; the former also proves the stronger geometric assertion
(C14).

\subsection{The complete closed-incidence proof}

This argument is preserved as a separate proof of uniform
first-coordinate fibers. Let
\[
 R=\ker(J^\circ\longrightarrow G^\circ),\qquad
 X^-=G^\circ/(B^-\cap G^\circ).
\]
Then \(R^\circ=N_2^\circ\). The second projection of \(J^\circ\)
is surjective; conjugating the kernel by a lift proves that \(R\)
is a normal subgroup of the second \(G^\circ\).

The subgroup \(N_2^\circ\cap B^-\) is parabolic in
\(N_2^\circ\). One can see the cocharacter giving it explicitly.
A central isogeny from a central torus times the almost-simple
factors covers \(G^\circ\). The Lie ideal of \(N_2^\circ\)
consists of a central subspace and a collection of those simple
factors. After replacing the cocharacter by a positive power,
lift it through the central isogeny. Retain its components in the
chosen simple factors, and use the identity on the central
subtorus. This cocharacter in a central cover of \(N_2^\circ\)
has exactly the same adjoint action on its Lie algebra as that
positive power of the original cocharacter. The limit criterion
for the parabolic therefore gives precisely
\(N_2^\circ\cap B^-\). A positive power leaves all weight signs
unchanged.

It follows that the orbit
\[
 \mathcal O^\circ=N_2^\circ\cdot F^-
 \simeq N_2^\circ/(N_2^\circ\cap B^-)
\]
is projective, hence closed in \(X^-\), and has dimension \(v\).
The group \(R\) has finitely many components. Thus
\[
 \mathcal O=R\cdot F^-
\]
is a finite union of translates of \(\mathcal O^\circ\), closed
and of pure dimension \(v\).

Consider the map
\[
 J^\circ\longrightarrow G^\circ\times X^-,
                   \qquad (x,y)\longmapsto(x,y^{-1}F^-).
                                                               \tag{C16}
\]
For a lift \((x,y_0)\) of \(x\), its fiber image is
\(y_0^{-1}\mathcal O\). Its global image is closed. Here is the
descent map proving that assertion, beyond fiberwise closedness:
\[
 \bigl((x,y_0),F\bigr)
       \longmapsto \bigl((x,y_0),y_0F\bigr).
                                                               \tag{C17}
\]
After base change by the smooth surjection
\(J^\circ\to G^\circ\), (C17) identifies the proposed closed
image with \(J^\circ\times\mathcal O\). Its inverse multiplies
the flag by \(y_0^{-1}\). A second lift \(y_1\) changes the
second coordinate by \(y_1y_0^{-1}\in R\), which preserves
\(\mathcal O\). The defining closed ideal is therefore stable
under the descent datum and descends faithfully flatly to a closed
subvariety \(W\subset G^\circ\times X^-\).
Its geometric points are the image of (C16): given
\(F=y_0^{-1}nF^-\) with \(n\in R\), the lift
\((x,n^{-1}y_0)\) has that second flag. This also proves that
every fiber of \(W\) is the stated translate of \(\mathcal O\).

Let \(I\) be the open incidence locus of pairs \((x,F)\) for
which \(F\) is opposed to \(x^{-1}F^+\). In the Betti coordinates
its inverse regular parametrizations are
\[
 G^\circ\times U\longrightarrow I,\qquad
       (x,q)\longmapsto(x,(qx)^{-1}F^-),                         \tag{C18}
\]
and the intersection-and-projection construction of the unique
normalized \(q\). In the typed de Rham coordinates, put
\(F_H^-=s_0a_0F^-\). Formula (C18) becomes
\[
 (x,s)\longmapsto\bigl(x,(sa_0x)^{-1}F_H^-\bigr).
                                                               \tag{C19}
\]
Equations (C6)--(C7) identify (C18) with (C19).
Their inverses are exactly the quotient maps on the opposed
intersection decomposition.

The intersection \(W\cap I\) is the actual joint image. Every
point of it has a lift under (C16), and its opposition condition
places that lift in the required open locus. It is closed in
\(I\), hence its inverse under (C18) is closed in
\(G^\circ\times U\), or equivalently in \(P_0\times Q\).
Every nonempty first-coordinate fiber is an open subset of
\(y_0^{-1}\mathcal O\), of dimension \(v\).
These conclusions descend from \(\mathbf C\) to the algebraic
field of definition. In particular the fiber at the actual
\(\alpha\), over its residue field, has dimension \(v\).

\subsection{The direct actual-fiber proof and its comparison map}

The actual-fiber proof obtains the same arithmetic bound without first
closing the joint image. Put \(F=A(\alpha)\), and form the actual
scheme-theoretic fiber
\[
 \mathcal T_\alpha=(T_0^{\mathrm{opp}})_\alpha
              \longrightarrow Q_F,\qquad t\longmapsto s(t).
                                                               \tag{C20}
\]
It is defined over \(F\), contains the comparison point, and
geometrically has finitely many components of dimension \(n_2\).
Its splitting fibers have dimension \(n_2-v\).
At \(x=1\), their exact map in the common coordinates is
\[
 n\longmapsto n^{-1}F^-\longmapsto q(n),\qquad
 q(n)n^{-1}\in B^-,\qquad n\in R.                               \tag{C21}
\]
The first map has left-coset fibers under \(R\cap B^-\);
the second is the opposed-flag parametrization by \(U\).
Normality of \(R\) shows that translating the reference flag
preserves that stabilizer dimension.
The image closure of every nonempty opposed component of (C20)
therefore has dimension \(v\), by the fiber dimension theorem.

This image closure is a variety over the actual field \(F\).
On affine charts it is defined by the kernel of the pullback on
coordinate rings. Tensoring with a field extension preserves this
kernel by flatness. Thus computing its dimension after extension to
\(\mathbf C\) computes its dimension over \(F\); no field of
definition of the geometric trivialization has been substituted
for \(F\).
Evaluation at \(\beta\) now proves
\[
 \operatorname{trdeg}_{A(\alpha)}A(\alpha,\beta)\leq v,
 \qquad
 \operatorname{trdeg}_{k(\alpha)}K\leq v.                         \tag{C22}
\]

There is a canonical comparison of the two fiber constructions:
\[
 \overline{s(\mathcal T_\alpha)}^{\,F}
       \lhook\joinrel\longrightarrow Y_\alpha.                 \tag{C23}
\]
Every equation of \(Y\) vanishes on the joint map, so its
restriction over \(\alpha\) vanishes on (C20), giving this closed
inclusion in \(Q_F\). The closed-incidence proof shows that the
image of (C20) is already the geometric fiber \(Y_\alpha\);
therefore (C23) is an isomorphism of reduced varieties in the
present problem. The direct proof needs only the left side and its
dimension. The incidence proof establishes the stronger global
closedness and the fiber identification. This explains exactly how
the two arguments are related and why both establish the actual
relative bound.

The control
\[
 (x,y)\longmapsto(x,xy)
\]
shows why a generic-fiber subtraction would not suffice in an
arbitrary morphism: the generic fiber has dimension zero, while
the fiber at \((0,0)\) is a line. Neither proof makes that
substitution in (C22).

\subsection{Point closures, function fields, and the source clause}

Let \(Z\subset T_0\) be the closure over \(A\) of the actual point
\(t_0\). Evaluation is injective on its coordinate ring.
For any one of the six regular maps on the opposed locus, its
coordinate functions therefore give
\[
 \operatorname{trdeg}_A A(f(t_0))
   =\dim\overline{f(Z\cap T_0^{\mathrm{opp}})}.
                                                               \tag{C24}
\]
This is an equality obtained by taking the fraction field of the
evaluated coordinate algebra. Bounding this dimension by the full
image dimension gives the six absolute inequalities.
The product and actual-fiber arguments give the three relative
inequalities. The complete table is consequently
\[
 \begin{array}{c|c|c}
 \text{field or extension}&\text{proved upper bound}
                           &\text{source numerical prediction}\\ \hline
 k(\alpha)/k&g&g\\
 k(\beta)/k&u&u\\
 k(\gamma)/k&b+v&g\\
 \mathbf Q(\phi)/\mathbf Q&u&u\\
 \mathbf Q(\psi)/\mathbf Q&u+v&2u\\
 K/k&g+v&g+u\\
 K/k(\alpha)&v&u\\
 K/k(\beta)&b+v&g\\
 K/k(\gamma)&u&u
 \end{array}                                                     \tag{C25}
\]
The two-column differences in its five affected rows are exactly
\(u-v\).

The source's complete genericity clause is preserved here as a
source quotation:
\begin{quote}
Every upper bound is an equality if the comparison point of \(N\)
is Zariski generic in its motivated comparison-torsor component.
The strong prediction therefore follows from this period
hypothesis exactly when \(v=u\). If \(v<u\), its five larger
entries are false unconditionally.
\end{quote}
The geometric calculation at the generic point of \(T_0\)
unconditionally gives the six function-field degrees in (C12) and
the three relative function-field degrees
\[
 v,\qquad b+v,\qquad u.
\]
The equation \(Z=T_0\) is the actual-point claim named in the
quoted clause. Neither proof supplies it for the specified motive.
Formula (C24) records its exact location. The unconditional
conclusions (C25), and the strict failures for \(v<u\), use no
replacement premise concerning that equation.

The additional density criterion also follows exactly.
The irreducible joint image closure has dimension \(g+v\) in the
component of \(P\times Q\), of dimension \(g+u\). Its density is
equivalent to \(v=u\). On the reductive quotient Lie algebra
\(\mathfrak g/\mathfrak n_2\), the positive-weight space has
dimension \(u-v\); its negative weights have the same total
dimension. Hence \(v=u\) is equivalent to the adjoint action of
the projected cocharacter being trivial. Its centralizer in the
connected quotient then has the full Lie algebra, and equals that
quotient. This proves centrality on \((G/N_2)^\circ\).
Finite components leave this Lie algebra and this connected
centrality assertion unchanged.

\subsection{Restriction from a cohomological generator}

The tensor restriction map also relates the point closure to Bost--Charles's
period spaces. Their displayed inclusions are
\[
 Z_X\subset\Omega_X\subset\Omega_X^T
      \subset\Omega_X^{\mathrm{And}}\subset\Omega_X^{\mathrm{mot}}
 \quad\text{\cite[Definition 2.9, Corollary 2.11]{StrongBostCharles}.}
\]
The following restriction map gives the exact relation with the
present joint motive. Choose finitely many smooth projective varieties
and Tate objects from whose cohomology tensor constructions and
motivated summands the motive \(N\) is constructed. Include the
necessary products and a projective line. Their disjoint union has cohomology equal to their direct sum.
One can also take the product \(X\) of these finitely many
varieties, all now over \(A\), and use \(H_X=H^*(X)\).
Choose an \(A\)-point on each nonempty factor. Projection to
the factor \(X_i\) and its section obtained by those other points
give algebraic maps \(p_i:X\to X_i\) and
\(\jmath_i:X_i\to X\), with
\(\jmath_i^*p_i^*=1\) on cohomology.
Hence each factor cohomology is a motivated summand of \(H_X\).
Conversely the K\"unneth tensor map identifies \(H_X\) with
the tensor product of the factor cohomologies. These explicit maps
prove that the direct-sum and product generators have the same
generated tensor category. The projective-line factor supplies
the Tate object and its dual. Thus \(N\) is the specified tensor
construction and summand of this single cohomological generator.

Orient the comparison of \(H_X\) from de Rham to Betti.
Restriction of tensor isomorphisms to the full generated
subcategory and inversion define
\[
 \rho:\Omega_X^{\mathrm{And}}\longrightarrow T_N,\qquad
 c\longmapsto(c|_N)^{-1}.                                      \tag{C25a}
\]
More explicitly, on a tensor word the entries of \(c|_N\)
are obtained by tensor multiplication and inverse transpose on
duals; on a summand they are restricted by its motivated
projector. Naturality of \(c\) with that projector makes the
restriction an isomorphism of its image. These formulas prove
that (C25a) is the indicated regular tensor map. The group map
behind restriction is faithfully flat by the full-subcategory
criterion, and inversion is an isomorphism of the two oriented
torsors. Thus \(\rho\) is faithfully flat.

At the actual comparison point \(c_X\), one has
\(\rho(c_X)=t_0\). If \(Z_X\) is its point closure, then
\[
                  Z_N=\overline{\rho(Z_X)}.                    \tag{C25b}
\]
Indeed, a regular function on \(T_N\) vanishes at \(t_0\)
exactly when its pullback vanishes at \(c_X\), hence on
\(Z_X\). This equality of defining ideals proves (C25b).
Consequently every assertion about the full comparison closure
must pass through the actual restriction morphism (C25a).
Bost--Charles's Conjecture 2.12 concerns the first and last spaces
in their chain. Their discussion on page 13 explicitly retains
the question whether the point closure is a torsor.
The identities (C25a)--(C25b) carry that question to the current
point closure; they do not insert its proposed answer into the
dimension calculation.

\subsection{Conjugate isomorphisms and the real comparison operator}

For a motivated isomorphism \(f:M_A\to(c^*M)_A\), put
\[
 q_f=j_{\mathrm B}^{-1}V(f).
\]
The isomorphism of generated tensor categories has the
following map on their groups:
\[
 G\longrightarrow J,\qquad
 x\longmapsto(x,q_fxq_f^{-1}).
                                                               \tag{C26}
\]
Restriction to the first summand is its inverse. Naturality on
\(f\) forces the second coordinate, and transport through \(f\)
and \(f^{-1}\) extends that automorphism to all tensor
constructions and their summands. Thus (C26) is the actual
isomorphism; its first kernel is trivial. Finite algebraic descent
may reintroduce finite components, but the earlier group maps
preserve \(v=0\).

For a real algebraic model the descent map
\(\iota:c^*M\to M\) gives the rational tensor involution
\[
 r=V(\iota)j_{\mathrm B},\qquad r^2=1,\qquad
 rV^{p,q}=V^{q,p}.
\]
The exact mutually inverse flag maps at the point are
\[
 \phi\longmapsto
 \bigl(\phi^p\cap r\phi^{n-p}\bigr)_{p,n}=\psi,\qquad
 \psi\longmapsto
 \left(\bigoplus_{p\geq a}\psi^{p,n-p}\right)_{a,n}=\phi.
                                                               \tag{C27}
\]
They are rational maps on the relevant incidence charts, defined
over \(\mathbf Q\), and give
\(\mathbf Q(\psi)=\mathbf Q(\phi)\).

In the next formula, \(D_c\) denotes the functor
\(X\mapsto T_{\mathrm{dR}}(c^*X)\) on the category generated
by \(M\), after the common scalar extension. The operator
recovering the second de Rham flag in the joint case is the typed map
\[
 R_T:T\longrightarrow
       \operatorname{Isom}^{\otimes}(D,D_c),\qquad
 R_T(a,d)=d\,j_{\mathrm B}a^{-1}.
                                                               \tag{C28}
\]
All functors in (C28) are first extended to the same field.
It satisfies
\[
 aF_2=R_T(a,d)^{-1}F_{D_c}.
\]
The composition from (C28) to the normalized splitting is therefore
\[
 (a,d)\longmapsto R_T(a,d)
 \longmapsto\bigl(F_D,R_T(a,d)^{-1}F_{D_c}\bigr)
 \longmapsto s.                                                 \tag{C29}
\]
The final map is the opposed intersection and quotient map already
proved.

Brown--Dupont's comparison is oriented from de Rham to Betti
\cite[Definition 2.6, Proposition 2.9, \S2.5]{StrongBrownDupont}.
For a real model, after the descent identification of \(D_c\)
with \(D\), (C28) is
\[
 \alpha r\alpha^{-1}.
                                                               \tag{C30}
\]
With their comparison \(c=\alpha^{-1}\), their expression
\(c^{-1}r c\) is exactly (C30). At nonreal embeddings the target
uses the conjugate scalar structure. The balanced identification is
\[
 (c^*D)\otimes_{c(k)}\mathbf C
      \longrightarrow D\otimes_{k,\bar\sigma}\mathbf C,\qquad
 j_{\mathrm{dR}}(v)\otimes z\longmapsto v\otimes z.
                                                               \tag{C31}
\]
The relation \(j_{\mathrm{dR}}(av)=\bar a\,j_{\mathrm{dR}}(v)\)
agrees with \(av\otimes z=v\otimes\bar a z\) in the target.
Together with \(c_\sigma=\alpha^{-1}\), (C31) identifies (C28)
with the conjugate-embedding comparison of their Section 2.5.
It retains its two scalar structures.

Brown's universal comparison provides the same expression before
evaluation \cite[\S4.1]{StrongBrown2017}.
Writing its universal map as \(C:D\to V\), the regular map is
\[
 C\longmapsto C^{-1}rC.
                                                               \tag{C32}
\]
On the finite comparison coordinate algebra this is a morphism
because inverse and composition are regular on tensor-isomorphism
schemes. Evaluation at \(C=\alpha^{-1}\) gives (C30).
Over \(\mathbf Q\), the realization functor into Brown's category
induces restriction of tensor isomorphisms, hence a homomorphism
from this finite coordinate algebra to his period algebra. It
sends its universal matrix to the corresponding matrix
coefficients. Applying it to (C32) gives his formula
\((rC)^{-1}C=C^{-1}rC\).
For other algebraic real fields the same finite-coordinate
construction is taken over that field; (C31) records the
number-field comparison. No identification of entire period
algebras is needed for these explicit matrix identities.

Finally, (C29)--(C30) construct \(\beta\) from \(\alpha\)
by rational matrix operations over its period field. Thus
\[
 K=k(\alpha,\beta)=k(\alpha).
                                                               \tag{C33}
\]
The proof of (C33) is the coordinate construction; the dimension
equality \(v=0\) alone would give only an algebraic extension.

\subsection{The elliptic proof and the additional Tate statement}

Both proofs use the explicit algebraic curve isomorphism
\[
 [X:Y:Z]\longmapsto[X:2Y:Z]
\]
from the short model \(y^2=x^3-x+1\) to
\(Y^2Z=4X^3-4XZ^2+4Z^3\), with inverse dividing \(Y\) by
\(2\). The invariant calculation gives
\[
 \Delta=-368,\qquad j=-6912/23.
                                                               \tag{C34}
\]
CM integrality excludes a nonreal endomorphism multiplier
\cite[Corollaries 12.15--12.16]{FreshPeriodMilneMF}.
The displayed lattice equations show directly that such
a multiplier would make the period ratio imaginary quadratic.
Riemann's full-faithfulness theorem then gives
\[
 \operatorname{End}_{\mathrm{HS}}H^1(E,\mathbf Q)=\mathbf Q
 \quad\text{\cite[Theorem 6.20]{FreshPeriodDM}.}
\]

The Hodge-group argument starts inside \(\operatorname{SL}_2\).
The centralizer argument starts with \(G_E^\circ\) inside
\(\operatorname{GL}_2\), containing the scalar weight torus.
Its derived Lie algebra is either zero or \(\mathfrak{sl}_2\).
In the zero case its two distinct Hodge weights give a torus with
a two-dimensional rational commuting algebra. That algebra
preserves the Hodge decomposition, contradicting the preceding
endomorphism computation. Hence the derived Lie algebra is
\(\mathfrak{sl}_2\), and adjoining the scalars gives
\[
 G_E^\circ=G_E=\operatorname{GL}_2.
                                                               \tag{C35}
\]
The two approaches are related by the inclusions of the Hodge group
in the Mumford--Tate group and of the latter in the motivated group,
all in \(\operatorname{GL}(H^1(E))\). The equality (C35) identifies
their final motivated group; the Hodge-group proof and the
centralizer proof both establish this same group equality.

A line stabilizer now gives \(g=4,b=3,u=1\), and the real model
gives \(v=0\). The five proved upper bounds are
\[
 (3,1,4,0,3)
\]
against the five source predictions
\[
 (4,2,5,1,4).
\]
No equality for an unsettled ordinary full period degree is part
of this argument.

The Tate-membership statement has the following
exact coordinate proof. On \(\mathbf Q(-1)=H^2(\mathbf P^1)\),
the positive integral Betti generator has comparison coefficient
\((2\pi i)^{-1}\) in the residue-normalized algebraic de Rham
basis: the positive normal circle integrates \(dz/z\) to
\(2\pi i\). Tensor powers and duals give
\((2\pi i)^{-n}\) on \(\mathbf Q(-n)\).
When that object belongs to the generated category, its comparison
matrix is obtained from that of \(\alpha\) by tensor products,
inverse matrices, and the fixed algebraic summand projectors.
Its coefficient belongs to \(k(\alpha)\); inversion gives
\[
 (2\pi i)^n\in k(\alpha).
\]
This argument retains the comparison direction and the actual
tensor maps. It does not identify an arbitrary independent grading
parameter with this Tate coefficient.

\subsection{The exact isomorphism between the rank-two controls}

The swap-involution chart uses
\[
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 X=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad Y=RXR.
\]
The other chart uses the real-Frobenius eigenbasis with
\(F=\operatorname{diag}(1,-1)\). Put
\[
 C=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 A=XC,\qquad B=RYC.
                                                               \tag{C36}
\]
Then
\[
 C^{-1}RC=F,\qquad
 X=AC^{-1},\qquad Y=RBC^{-1}.
                                                               \tag{C37}
\]
These are inverse algebraic matrix-coordinate morphisms. The real
graph \(Y=RXR\) becomes \(B=AF\). The shared-determinant chart
\(\det Y=\det X\) becomes \(\det B=-\det A\), because
\(\det R=-1\). Thus the sign in the source's conjugate comparison
chart is retained by the exact isomorphism; it is not a discrepancy
between the dimension calculations.

In the Betti coordinates the second fixed filtration is the line
spanned by the second standard basis vector. In the raw de Rham coordinates of the eigenbasis chart it is the first-coordinate line. Their
transported opposite lines agree under (C36), since
\[
 AB^{-1}\binom10=XY^{-1}\binom01.
                                                               \tag{C38}
\]
Consequently their normalized splitting matrices are identical,
and their inverse composites are related by
\[
 S_{\mathrm{source}}=q_{\mathrm{fresh}},\qquad
 \gamma_{\mathrm{source}}=C^{-1}\gamma_{\mathrm{fresh}}.
                                                               \tag{C39}
\]
For the real graph, substitution gives exactly
\[
 h=-\frac{A_{11}A_{22}+A_{12}A_{21}}
                {2A_{21}A_{22}},
\]
the eigenbasis formula. Direct rational-function calculation
verifies (C36)--(C39).
Therefore both controls have ranks
\((4,1,3,1,1,4)\) in the real graph and
\((4,1,4,1,2,5)\) in the shared-determinant case, with the
same map order as the theorem.

The different unnormalized controls are also connected by explicit
embeddings. Write
\[
 q(z)=\begin{pmatrix}1&z\\0&1\end{pmatrix},\qquad
 f(\rho,\sigma,z)=
       \operatorname{diag}(\rho,\sigma)q(z).
\]
This is the full filtered chart. Its inverse coordinate maps recover
\(\rho=f_{11}\), \(\sigma=f_{22}\), and \(z=f_{12}/f_{11}\).
The Hodge-torus chart is the restriction
\((\rho,\sigma)=(t,1)\); the weight-torus chart is the restriction
\((\rho,\sigma)=(t,t)\). The normalized chart is
\((\rho,\sigma)=(1,1)\). The computed ranks are respectively
\[
 3,\qquad 2,\qquad 2,\qquad 1.
\]
For the real graph, adjoining these graded coordinates to the
ordinary comparison gives joint ranks \(6,5,4\) for the full
graded, one-torus, and normalized cases. These numbers concern
the specified chart morphisms; (C4) gives their exact field
interpretation.

The defective diagonal control \(Y=X\) has rank vector
\((4,0,4,1,2,4)\). Its defect is the missing joint Hodge
cocharacter: it would require
\(\operatorname{diag}(t,1)=\operatorname{diag}(1,t)\).
This failed control remains a failed control. It has not been
reclassified as a motivated example.

\subsection{Hua's exposition and the remaining point-closure claim}

Michel Hua discusses the comparison questions in his paper
\cite[pp.~40--43]{IS_Hua}.

The corrected locators are pages 40--41 for the Tate model and its
stated formalization limit, page 42 for the double-lattice and
period-closure discussion, and pages 42--43 for the ordinary
elliptic period proposition stated without a completed proof.
Page 42 also contains new literature comparison paragraphs.
These passages specify the scope of the formal Tate model and the
ordinary elliptic period proposition. They supply no actual-point
genericity theorem for the dimension calculation.

The exact remaining arithmetic claim named by the source is
\(Z=T_0\), or equivalently injectivity of the comparison
evaluation map on the full component coordinate algebra. Both
proofs prove the image dimensions, the actual-point upper bounds,
the real-model field identities, and the elliptic counterexample
without that claim.

\begin{correction}[five numerical period predictions]
\label{corr:grothendieck-five-numerical-period-predictions}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscripts, cote~18, his pp.~9--12 (scans~10--13) \cite[cote~18]{GrothCote18}.
}

\findingfield{What the source states}{
handwritten p.~10 / physical p.~11, comparison triangle and numerical table. The five displayed numerical predictions are \(g,2u,g+u,u,g\) for \(k(\gamma)/k,\mathbb Q(\psi)/\mathbb Q,K/k,K/k(\alpha),K/k(\beta)\), respectively.
}

\findingfield{Kind}{
five numerical entries contradicted by a concrete elliptic example.
}

\findingfield{Evidence}{
For \(y^2=x^3-x+1\) over \(\mathbb Q\), the printed calculation gives \((g,b,u,v)=(4,3,1,0)\). The five proved upper bounds are \(3,1,4,0,3\), while the corresponding predicted values are \(4,2,5,1,4\).
}

\findingfield{Repair}{
The chapter gives the six image dimensions and nine upper bounds; the affected bounds are \(b+v,u+v,g+v,v,b+v\), with exact coordinate, torsor and actual-fiber maps. The remaining displayed upper bounds and their proved scopes are retained. This comparison asserts no unresolved absolute period-degree equality and reproduces no conditional theorem.

See equation~\eqref{fresh-period:eq-43} (p.~\pageref{fresh-period:eq-43}); equation~\eqref{fresh-period:eq-42} (p.~\pageref{fresh-period:eq-42}).
}

\end{correction}
\sourcecredit{\citet[cote~18]{GrothCote18}.}

\endgroup
\space
\section[An integral Lefschetz order: Etingof, Kassabov, and Doty--Giaquinto]{An integral Lefschetz order of index \(256\): rational operator algebras and comparisons with Etingof, Kassabov, and Doty--Giaquinto}
\label{c3lefschetz-v1:chapter}
\begingroup
\let\Q\relax\let\Z\relax\let\F\relax
\let\Mat\relax\let\End\relax\let\id\relax\let\diag\relax
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\Mat}{\operatorname{Mat}}\newcommand{\End}{\operatorname{End}}
\newcommand{\id}{\operatorname{id}}\newcommand{\diag}{\operatorname{diag}}
\paragraph{Abstract.}
We compute the operator algebra on the displayed three-dimensional
integral Lefschetz lattice as an order of additive index \(256\) in
\(\operatorname{Mat}_3(\mathbb Z)\), with nine coordinates and their
inverse. For one labeled rational string of each length through
\(d\), either \(E,\Lambda\) or \(E,F,H\) generates the full product
of matrix algebras. Martin Kassabov's matrix-unit formula specializes
exactly to the single-string boundary construction
\cite{C3LFIv1Kassabov}. Pavel Etingof's polynomial realization is
compared through an explicit intertwiner and its image lattice
\cite{C3LFIv1Etingof}. Stephen Doty and Anthony Giaquinto's integral
Schur algebras supply the divided-power comparison: its
three-dimensional monomial-lattice image has index \(4\), and the
conjugated ordinary order has relative index \(64\)
\cite{C3LFIv1DotyGiaquintoRankOne,C3LFIv1DotyGiaquintoGeneral}.
Petrenko and Sidki's entrywise reduction map provides the integral
matrix-generation comparison \cite{C3LFIv1PetrenkoSidki}.
The boundary, descending, reciprocal-polynomial, spectral, and
reduction proofs are all retained, together with the maps relating
them.

\paragraph{Human mathematical provenance.}
The polynomial operators and Casimir convention are credited to
Pavel Etingof's lecture notes \cite{C3LFIv1Etingof}. Martin Kassabov's
matrix-unit formula has the exact specialization displayed below
\cite{C3LFIv1Kassabov}. Stephen Doty and Anthony Giaquinto supply the
integral Schur-algebra comparison through divided powers
\cite{C3LFIv1DotyGiaquintoRankOne,C3LFIv1DotyGiaquintoGeneral}.
Petrenko and Sidki record the reduction approach to integral matrix
generation \cite{C3LFIv1PetrenkoSidki}. The present calculations establish
the stated proposition and integral coordinates directly.

\paragraph{Reading route.}
The commutators, the first boundary construction, the
reciprocal-polynomial identity, and the reduction argument prove the
literal proposition. The alternative constructions are given in full. The later sections give the complete integral order, the precise
comparison maps, and the scoped relation to the literature.
\subsection{Literal proposition}
\label{c3lefschetz-v1:sec:01}
Here \(m,d\) are nonnegative integers, \([A,B]=AB-BA\), and the operators
on a finite direct sum act componentwise. The right side of the rational
equality is included block diagonally. The integral lattice is
\(L_2=\Z v_0\oplus\Z v_1\oplus\Z v_2\).

\begingroup
\let\CthreeLefschetzLiteralLabel\label
\renewcommand{\label}[1]{%
  \begingroup
  \def\CthreeExpectedLiteralLabel{prop:lefschetz-integral}%
  \def\CthreeReceivedLiteralLabel{#1}%
  \ifx\CthreeExpectedLiteralLabel\CthreeReceivedLiteralLabel
    \let\label\CthreeLefschetzLiteralLabel
    \label{c3lefschetz-v1:prop:lefschetz-integral}%
  \else
    \errmessage{Unexpected literal Lefschetz label}%
  \fi
  \endgroup
}
\begin{proposition}\label{prop:lefschetz-integral}
On $V_m=\bigoplus_{j=0}^m\Q v_j$ define, with zero at the endpoints,
\[
 Ev_j=v_{j+1},\quad \Lambda v_j=v_{j-1},\quad
 Fv_j=j(m-j+1)v_{j-1},\quad Hv_j=(2j-m)v_j.
\]
Then $[E,F]=H$, $[H,E]=2E$ and $[H,F]=-2F$. On $\bigoplus_{m=0}^dV_m$,
\[
 \Q[E,\Lambda]=\Q[E,F,H]=\prod_{m=0}^d\operatorname{Mat}_{m+1}(\Q).
\]
On the displayed integral lattice in $V_2$, however,
\[
               \Z[E,F,H]\ne\Z[E,\Lambda]=\operatorname{Mat}_3(\Z).
\]
\end{proposition}
\sourcecredit{Kassabov supplies the matrix-unit construction, \citet[Theorem~1 and Lemmas~2--6]{C3LFIv1Kassabov}; Etingof supplies the rank-one representation model, \citet[Theorem~9.16]{C3LFIv1Etingof}; Doty--Giaquinto supply the integral Schur-algebra comparison, \citet[Theorem~2.4]{C3LFIv1DotyGiaquintoRankOne}.}

\endgroup

\subsection{Coordinate maps and preservation of the displayed algebras}
\label{c3lefschetz-v1:sec:02}
\label{c3lefschetz-v1:prop:lefschetz-integral:proof}
Write \(v_j^{(m)}\) for the vector \(v_j\) in the summand \(V_m\), and put
\[
 W_d=\bigoplus_{m=0}^dV_m,
 \qquad
 L^{(d)}=\bigoplus_{m=0}^d\bigoplus_{j=0}^m\Z v_j^{(m)}.
\]
The map
\[
 \theta:\bigoplus_{m=0}^d\Q^{m+1}\longrightarrow W_d,
 \qquad (x_{m,j})\longmapsto\sum_{m=0}^d\sum_{j=0}^m x_{m,j}v_j^{(m)}
\]
has inverse given by taking the displayed basis coefficients. For a tuple
\((M_m)_{m=0}^d\), with \(M_m=(M_{m,ij})_{0\leq i,j\leq m}\), define
\[
 \iota_{\Q}((M_m))v_j^{(n)}
   =\sum_{i=0}^nM_{n,ij}v_i^{(n)}.
\]
This is an injective unital \(\Q\)-algebra homomorphism
\[
 \iota_{\Q}:\prod_{m=0}^d\Mat_{m+1}(\Q)\longrightarrow\End_{\Q}(W_d).
\]
Multiplication is preserved because composition on each displayed basis
vector is matrix multiplication in that same summand. The inverse on the
image sends an operator to the matrices of all its restrictions to the
summands. All four generators preserve each summand, so both rational
algebras in the proposition lie in this image.

The same coefficient formulas define an injective unital ring map
\[
 \iota_{\Z}:\prod_{m=0}^d\Mat_{m+1}(\Z)\longrightarrow\End_{\Z}(L^{(d)})
\]
with the same inverse on its image. All four operators preserve
\(L^{(d)}\), as follows directly from their integer coefficients. The
scalar-extension identification is the explicit isomorphism
\[
 \alpha:L^{(d)}\otimes_{\Z}\Q\longrightarrow W_d,
 \qquad \alpha(v_j^{(m)}\otimes q)=qv_j^{(m)},
\]
whose inverse sends \(\sum x_{m,j}v_j^{(m)}\) to
\(\sum v_j^{(m)}\otimes x_{m,j}\). It intertwines each of the four
operators with the operator having the same displayed formula over
\(\Q\). These maps specify every coordinate and scalar identification
used below.

\subsection{The three commutators, including all endpoints}
\label{c3lefschetz-v1:sec:03}
Set
\[
 a_{m,j}=j(m-j+1),\qquad h_{m,j}=2j-m.
\]
For \(0\leq j\leq m\), endpoint conventions give the exact formulas
\[
 EFv_j=a_{m,j}v_j,\qquad
 FEv_j=(j+1)(m-j)v_j.
\]
In the first equation the coefficient is zero at \(j=0\); in the second
it is zero at \(j=m\). Hence
\[
 [E,F]v_j=
 \bigl(j(m-j+1)-(j+1)(m-j)\bigr)v_j
 =(2j-m)v_j=Hv_j.
\]
For \(0\leq j<m\),
\[
 [H,E]v_j=(h_{m,j+1}-h_{m,j})v_{j+1}=2Ev_j.
\]
At \(j=m\), both sides are zero. For \(1\leq j\leq m\),
\[
 [H,F]v_j=a_{m,j}(h_{m,j-1}-h_{m,j})v_{j-1}=-2Fv_j.
\]
At \(j=0\), both sides are zero. For \(m=0\), all four operators are
zero and the same three equalities hold. The computation also proves
\(H=EF-FE\) over each displayed integral lattice, so adjoining \(H\)
to the unital algebra generated by \(E,F\) leaves that algebra unchanged.

\subsection[First construction of all matrix units from E and Lambda]{First construction of all matrix units from \(E,\Lambda\)}
\label{c3lefschetz-v1:sec:04}
Work on \(W_d\), using the componentwise operators from the statement.
Put
\[
 D=I-E\Lambda.
\]
Its action is
\[
 Dv_k^{(n)}=
 \begin{cases}v_0^{(n)},&k=0,\\0,&k>0.\end{cases}
\]
For \(0\leq m\leq d\), define
\[
 B_m=D\bigl(\Lambda^mE^m-\Lambda^{m+1}E^{m+1}\bigr)D.
\]
On \(v_0^{(n)}\), the operator \(\Lambda^rE^r\) is the identity for
\(n\geq r\) and is zero for \(n<r\). Consequently
\[
 B_mv_k^{(n)}=\delta_{mn}\delta_{k0}v_0^{(m)}.
\]
This computation includes \(m=d\), where \(E^{d+1}=0\) on all of
\(W_d\), and includes \(d=0\).

For \(0\leq i,j\leq m\), set
\[
 U_{ij}^{(m)}=E^iB_m\Lambda^j.
\]
Direct application to the basis gives
\[
 U_{ij}^{(m)}v_k^{(n)}=\delta_{mn}\delta_{jk}v_i^{(m)}.
\]
These are exactly the images under \(\iota_{\Q}\) of the standard matrix
units in the respective factors. In particular,
\[
 U_{ij}^{(m)}U_{k\ell}^{(n)}
   =\delta_{mn}\delta_{jk}U_{i\ell}^{(m)},
 \qquad
 \sum_{m=0}^d\sum_{i=0}^mU_{ii}^{(m)}=I.
\]
The map
\[
 \Phi_{\Q}:\prod_{m=0}^d\Mat_{m+1}(\Q)\longrightarrow\Q[E,\Lambda],
 \qquad
 (M_m)\longmapsto\sum_{m=0}^d\sum_{i,j=0}^mM_{m,ij}U_{ij}^{(m)}
\]
is therefore a unital algebra homomorphism. Its inverse reads the
coefficient of \(v_i^{(m)}\) in the image of \(v_j^{(m)}\).
Since \(\Phi_{\Q}=\iota_{\Q}\) on every tuple, this proves the exact
embedded equality
\[
 \Q[E,\Lambda]=\iota_{\Q}\!\left(\prod_{m=0}^d\Mat_{m+1}(\Q)\right).
\]
Every formula for \(B_m,U_{ij}^{(m)}\) has integer coefficients. Using
\(\iota_{\Z}\) and the same inverse proves, by the same exhibited maps,
\[
 \Z[E,\Lambda]\ \text{on }L^{(d)}
 =\iota_{\Z}\!\left(\prod_{m=0}^d\Mat_{m+1}(\Z)\right).
\]
In these matrix units the other two generators have the explicit forms
\[
 F=\sum_{m=0}^d\sum_{j=1}^m j(m-j+1)U_{j-1,j}^{(m)},
 \qquad
 H=\sum_{m=0}^d\sum_{j=0}^m(2j-m)U_{jj}^{(m)}.
\]
Thus the identity inclusion of the endomorphism ring also supplies the
explicit inclusion \(\Q[E,F,H]\subseteq\Q[E,\Lambda]\).

\subsubsection*{The top-and-bottom composite and its exact identity}
The second construction uses the additional top projector
\(T=I-\Lambda E\) and the expression \(D\Lambda^mTE^mD\).
Distribution of the product gives the identity in the same associative
endomorphism algebra
\[
 D\Lambda^m(I-\Lambda E)E^mD
 =D\bigl(\Lambda^mE^m-\Lambda^{m+1}E^{m+1}\bigr)D=B_m.
\]
This also gives a complete direct evaluation of that composite. Its
rightmost \(D\) retains the bottom vectors. On \(V_n\), \(E^m\)
kills that vector for \(n<m\), gives a non-top vector killed by \(T\)
for \(n>m\), and gives the retained top for \(n=m\). The remaining
\(\Lambda^m,D\) return it to the bottom. Thus both formulas produce
the same individual matrix units, with no change of coefficients,
algebra, or labeled summand.

\subsection[First rational proof: recover the exact operator Lambda]{First rational proof: recover the exact operator \(\Lambda\)}
\label{c3lefschetz-v1:sec:05}
Let
\[
 S_d=\{j(m-j+1):1\leq m\leq d,\ 1\leq j\leq m\}\subset\Z_{>0}.
\]
This is a set, so repeated values occur once. Define
\[
 R_d(t)=\prod_{a\in S_d}\left(1-\frac{t}{a}\right),
 \qquad
 q_d(t)=\frac{1-R_d(t)}{t}\in\Q[t].
\]
The polynomial assertion follows from \(R_d(0)=1\): the numerator has
zero constant coefficient and has a unique polynomial quotient by
\(t\). More explicitly, for \(S_d=\{a_1,\ldots,a_s\}\),
\[
 q_d(t)=\sum_{r=1}^{s}(-1)^{r+1}
 \left(\sum_{1\leq i_1<\cdots<i_r\leq s}
 \frac{1}{a_{i_1}\cdots a_{i_r}}\right)t^{r-1}.
\]
For \(d=0\), the product is \(1\) and this polynomial is \(0\).
For every \(a\in S_d\), the identity
\(tq_d(t)=1-R_d(t)\) gives \(aq_d(a)=1\).

Since \(EFv_j^{(m)}=a_{m,j}v_j^{(m)}\), for \(j\geq1\) one has
\[
 Fq_d(EF)v_j^{(m)}
   =q_d(a_{m,j})a_{m,j}v_{j-1}^{(m)}
   =v_{j-1}^{(m)}.
\]
For \(j=0\), the left side is zero because \(Fv_0^{(m)}=0\).
Thus there is the explicit operator identity
\[
 \boxed{\Lambda=Fq_d(EF)}
\]
on the exact direct sum in the proposition. It proves
\(\Q[E,\Lambda]\subseteq\Q[E,F,H]\). The opposite inclusion and the
full product equality were proved by the explicit matrix units above.
This completes the first proof of both rational equalities.

\subsection[Second construction from E and Lambda: descending extraction]{Second construction from \(E,\Lambda\): descending extraction}
\label{c3lefschetz-v1:sec:06}
Here is another complete construction of the matrix units, with no use
of the boundary difference \(B_m\). Start with \(S^{\ast}_d=I\). For
\(r=d,d-1,\ldots,0\), set successively
\[
 T_r=S^{\ast}_rE^r\Lambda^rS^{\ast}_r,
 \qquad
 \widetilde U_{ij}^{(r)}=\Lambda^{r-i}T_rE^{r-j}
 \quad(0\leq i,j\leq r),
\]
\[
 P^{\ast}_r=\sum_{i=0}^r\widetilde U_{ii}^{(r)},
 \qquad
 S^{\ast}_{r-1}=S^{\ast}_r-P^{\ast}_r.
\]
Induction proves that \(S^{\ast}_r\) is the identity on the blocks
\(V_0,\ldots,V_r\) and zero on the larger blocks. This is true for
\(r=d\). On the retained blocks, \(E^r\Lambda^r\) vanishes except on
\(v_r^{(r)}\), which it fixes. Hence
\[
 T_rv_k^{(n)}=\delta_{rn}\delta_{rk}v_r^{(r)},
 \qquad
 \widetilde U_{ij}^{(r)}v_k^{(n)}
   =\delta_{rn}\delta_{jk}v_i^{(r)}.
\]
The operator \(P^{\ast}_r\) is the identity on \(V_r\) and zero on all
other blocks, so the recursive formula proves the induction assertion
for \(r-1\). At \(r=0\) it gives \(S^{\ast}_{-1}=0\). The exhibited
matrix units and the map that sums their scalar coefficients give the
same product isomorphism and the same inverse on the displayed basis.
This proves \(\Q[E,\Lambda]=\iota_{\Q}(\prod_m\Mat_{m+1}(\Q))\)
independently of the first construction.

\subsection{Second rational proof: scalar operator and weight interpolation}
\label{c3lefschetz-v1:sec:07}
Define the following element of the exact generated algebra:
\[
 C=H^2+2H+4FE\in\Q[E,F,H].
\]
Its action on every basis vector, including both endpoints, is
\begin{align*}
 Cv_j^{(m)}
 &=\bigl((2j-m)^2+2(2j-m)+4(j+1)(m-j)\bigr)v_j^{(m)}\\
 &=m(m+2)v_j^{(m)}.
\end{align*}
Put \(c_m=m(m+2)\). For \(m\ne n\) in the range of the statement,
\[
 c_m-c_n=(m-n)(m+n+2)\ne0.
\]
The block projector is therefore the exhibited polynomial
\[
 P_m=\prod_{\substack{0\leq n\leq d\\n\ne m}}
 \frac{C-c_nI}{c_m-c_n}\in\Q[E,F,H].
\]
It is the identity on \(V_m\) and zero on every other summand, as is
seen by evaluating the product at \(c_n\). For \(0\leq j\leq m\),
define
\[
 Q_{m,j}=P_m
 \prod_{\substack{0\leq k\leq m\\k\ne j}}
 \frac{H-(2k-m)I}{2(j-k)}.
\]
All denominators are nonzero rational scalars. The operators in each
product commute, because \(C\) and \(H\) are both diagonal in the
displayed basis. Evaluation gives
\[
 Q_{m,j}v_k^{(n)}=\delta_{mn}\delta_{jk}v_j^{(m)}.
\]
Empty products are \(I\), covering \(m=0\) and \(d=0\).

\subsubsection*{A second use of the spectral projectors: direct recovery}
The spectral projectors also give the complete identity
\begin{equation}\tag{C3LFI-1}\label{c3lefschetz-v1:eq:spectral-recovery}
 \Lambda=\sum_{m=0}^d\sum_{j=1}^m
       \frac{1}{j(m-j+1)}FQ_{m,j}.
\end{equation}
On a bottom vector the sum is zero. On \(v_j^{(m)}\), \(j\geq1\),
only its own line projector survives and \(F\) multiplies by exactly
\(j(m-j+1)\), which is canceled by the displayed scalar. This proves
the identity on every basis vector. Combining it with the previously
proved units from \(E,\Lambda\) supplies a complete rational proof
without the subsequent separate construction of every \(X_{ij}^{(m)}\).

The exact relation to the reciprocal-polynomial proof is
\[
 q_d(EF)=q_d(0)\sum_{m=0}^dQ_{m,0}
       +\sum_{m=0}^d\sum_{j=1}^m\frac{Q_{m,j}}{j(m-j+1)}.
\]
To verify it, evaluate both sides on each basis vector, using the
eigenvalue \(0\) at a bottom and \(j(m-j+1)\) elsewhere. Multiplying
by \(F\) kills the first summand and identifies
\eqref{c3lefschetz-v1:eq:spectral-recovery} with \(Fq_d(EF)=\Lambda\).

For \(0\leq i<j\leq m\), the exact nonzero lowering coefficient is
\[
 \gamma_{m;i,j}=
 \prod_{t=i+1}^{j}t(m-t+1)
 =\frac{j!}{i!}\frac{(m-i)!}{(m-j)!}.
\]
Define
\[
 X_{ij}^{(m)}=
 \begin{cases}
 E^{i-j}Q_{m,j},&i\geq j,\\
 \gamma_{m;i,j}^{-1}F^{j-i}Q_{m,j},&i<j.
 \end{cases}
\]
Application to the basis proves
\[
 X_{ij}^{(m)}v_k^{(n)}=\delta_{mn}\delta_{jk}v_i^{(m)}.
\]
Thus all the matrix units lie in \(\Q[E,F,H]\). The map
\[
 (M_m)\longmapsto\sum_{m=0}^d\sum_{i,j=0}^mM_{m,ij}X_{ij}^{(m)}
\]
is precisely \(\iota_{\Q}\), and its inverse is the already specified
coefficient map. This proves
\[
 \Q[E,F,H]=\iota_{\Q}\!\left(\prod_{m=0}^d\Mat_{m+1}(\Q)\right).
\]
Together with the descending construction, this is a second complete
proof of the rational equalities.

\subsection[First integral proof: matrix units and reduction modulo 2]{First integral proof: matrix units and reduction modulo \(2\)}
\label{c3lefschetz-v1:sec:08}
This section concerns only the displayed lattice \(L_2\) in \(V_2\).
Use the ordered basis \((v_0,v_1,v_2)\), and write \(e_{ij}\) for the
matrix sending \(v_j\) to \(v_i\) and killing the other basis vectors.
The exact matrices are
\[
 E=\begin{pmatrix}0&0&0\\1&0&0\\0&1&0\end{pmatrix},\qquad
 \Lambda=\begin{pmatrix}0&1&0\\0&0&1\\0&0&0\end{pmatrix},
\]
\[
 F=2\Lambda,\qquad H=\diag(-2,0,2)=EF-FE.
\]
Here \(I-E\Lambda=e_{00}\), so
\[
 e_{ij}=E^i(I-E\Lambda)\Lambda^j\in\Z[E,\Lambda]
 \quad(0\leq i,j\leq2).
\]
The maps
\[
 \Mat_3(\Z)\longrightarrow\Z[E,\Lambda],\quad
 (x_{ij})\longmapsto\sum_{i,j}x_{ij}e_{ij},
\]
and taking the matrix in the displayed basis are inverse unital ring
homomorphisms, and the first map is the identity inclusion in the
specified endomorphism ring. This proves
\(\Z[E,\Lambda]=\Mat_3(\Z)\).

Let \(A=\Z[E,F,H]=\Z[E,F]\). The entrywise map
\[
 \rho:\Mat_3(\Z)\longrightarrow\Mat_3(\F_2),\qquad
 (x_{ij})\longmapsto(x_{ij}\bmod2)
\]
is a surjective unital ring homomorphism with kernel
\(2\Mat_3(\Z)\). Surjectivity follows by lifting each entry to an
integer, and the kernel assertion follows entrywise. Put
\(N=\rho(E)\). Since \(\rho(F)=\rho(H)=0\),
\[
 \rho(A)=\F_2[N]=\{aI+bN+cN^2:a,b,c\in\F_2\},\qquad N^3=0.
\]
The evaluation map
\[
 \F_2[t]/(t^3)\longrightarrow\rho(A),\qquad
 a+bt+ct^2\longmapsto aI+bN+cN^2
\]
is an isomorphism. Its inverse reads respectively the entries
\((0,0),(1,0),(2,0)\); those entries recover \(a,b,c\).
Every matrix in its image has zero \((0,1)\)-entry. The matrix
\(\rho(\Lambda)\) has \((0,1)\)-entry equal to \(1\). Hence
\[
 \rho(\Lambda)\notin\rho(A),\qquad
 \Lambda\notin A,\qquad
 \Z[E,F,H]\subsetneq\Z[E,\Lambda]=\Mat_3(\Z).
\]
The strict inclusion has thus been proved through the displayed ring
homomorphism and an explicitly evaluated matrix entry.

There is also an invariant-line witness.
The line \(\ell=\F_2\overline v_2\) satisfies
\[
 (aI+bN+cN^2)\overline v_2=a\overline v_2,
 \qquad\rho(\Lambda)\overline v_2=\overline v_1.
\]
The two displayed vectors \(\overline v_1,\overline v_2\) belong to
the stated basis of \(L_2/2L_2\), so the second vector is outside
\(\ell\). Thus preservation of that line gives a second explicit
witness through exactly the same homomorphism \(\rho\).

\subsection{Second integral proof: the exact algebra as an integral lattice}
\label{c3lefschetz-v1:sec:09}
The exact integral algebra \(A\) consists of the matrices
\begin{equation}\tag{C3LFI-2}\label{c3lefschetz-v1:eq:normalform}
 \boxed{
 \begin{pmatrix}
 a+2b&2g+4h&4k\\
 d+2e&a+2c&2g\\
 f&d&a
 \end{pmatrix}
 \quad(a,b,c,d,e,f,g,h,k\in\Z).}
\end{equation}
We prove both inclusions and the uniqueness of these coordinates.

Expand any word in \(E,F,H\) using \(H=EF-FE\). Each resulting word
in \(E,F\) has a number \(u\) of occurrences of \(E\) and a number
\(w\) of occurrences of \(F\). Acting on a basis vector, it gives
either zero or \(2^w\) times the basis vector with index increased by
\(u-w\): each factor \(E\) raises the index once, and each factor
\(F=2\Lambda\) lowers it once with coefficient \(2\). A nonzero
entry therefore lies in positions with row index minus column index
equal to \(u-w\).

For diagonal entries, \(u=w\). The word with \(w=0\) is \(I\), and
every contribution with \(w\geq1\) has even entries. Thus the three
diagonal entries are congruent modulo \(2\). For positions \((1,0)\)
and \((2,1)\), \(u-w=1\). The only word with \(w=0\) is \(E\),
whose two entries are equal; every remaining contribution is even.
Thus those two entries are congruent modulo \(2\). For positions
\((0,1)\) and \((1,2)\), \(u-w=-1\). The word with \(w=1\) is
\(F\), whose two entries are both \(2\); all contributions with
\(w\geq2\) have entries divisible by \(4\). Thus these entries are
even and are congruent modulo \(4\). For position \((0,2)\),
\(u-w=-2\) forces \(w\geq2\), giving divisibility by \(4\).
There is no additional condition needed at \((2,0)\). Words with
\(\lvert u-w\rvert>2\) have no nonzero entry in this matrix size.

Every integer linear combination of words consequently has all of the
conditions just listed. For a matrix \(X=(x_{ij})\) with those
conditions, define
\begin{align*}
 a&=x_{22},& b&=(x_{00}-x_{22})/2,& c&=(x_{11}-x_{22})/2,\\
 d&=x_{21},& e&=(x_{10}-x_{21})/2,& f&=x_{20},\\
 g&=x_{12}/2,& h&=(x_{01}-x_{12})/4,& k&=x_{02}/4.
\end{align*}
These are integers, and substitution gives exactly
\eqref{c3lefschetz-v1:eq:normalform}. This proves that every element of \(A\) has
that form.

For the reverse inclusion, the following nine matrices all belong to
\(A\):
\begin{align*}
 B_1&=I,\\
 B_2&=2e_{00}=2I-EF,\\
 B_3&=2e_{11}=EF+FE-2I,\\
 B_4&=E=e_{10}+e_{21},\\
 B_5&=2e_{10}=2E-E^2F,\\
 B_6&=E^2=e_{20},\\
 B_7&=F=2e_{01}+2e_{12},\\
 B_8&=F^2E=4e_{01},\\
 B_9&=F^2=4e_{02}.
\end{align*}
The matrix in \eqref{c3lefschetz-v1:eq:normalform} equals
\[
 aB_1+bB_2+cB_3+dB_4+eB_5+fB_6+gB_7+hB_8+kB_9.
\]
The coefficient formulas above recover these nine integers uniquely.
Thus the map from \(\Z^9\) taking the listed coordinates to that
matrix is an additive isomorphism onto \(A\), with the displayed
coefficient map as its inverse. In particular, \(\Lambda\) would
require \(g=1/2\) in these coordinates, so \(\Lambda\notin A\).
Together with the explicit matrix units for \(\Z[E,\Lambda]\), this
gives a second proof of the literal integral inequality.

For completeness, the exact additive index is also determined by an
explicit map. Define the additive homomorphism
\[
 \pi:\Mat_3(\Z)\longrightarrow
 (\Z/2\Z)^4\oplus(\Z/4\Z)^2
\]
by
\[
 \pi(X)=\bigl(
 x_{00}-x_{22},\ x_{11}-x_{22},\ x_{10}-x_{21},\ x_{12};\
 x_{01}-x_{12},\ x_{02}\bigr),
\]
where the first four coordinates are taken modulo \(2\) and the last
two modulo \(4\). Its kernel is precisely the normal form
\eqref{c3lefschetz-v1:eq:normalform}. To prove surjectivity, choose integer
representatives \(r_1,r_2,r_3,r_4\) for the four residue classes
modulo \(2\), and \(s_1,s_2\) for the two modulo \(4\), and use
\[
 X=\begin{pmatrix}
 r_1&r_4+s_1&s_2\\
 r_3&r_2&r_4\\
 0&0&0
 \end{pmatrix}.
\]
Its image is the prescribed tuple. Hence the induced additive map
from \(\Mat_3(\Z)/A\) to the displayed finite group is an
isomorphism; the inverse sends a tuple to the coset of this matrix.
Different choices of representatives change the matrix by an element
of \(\ker\pi=A\), so this inverse is well defined. Consequently
\[
 [\Mat_3(\Z):A]=2^4\cdot4^2=256.
\]

\subsection{Explicit rational scalar extension of the integral algebra}
\label{c3lefschetz-v1:sec:10}
The map
\[
 \beta:A\otimes_{\Z}\Q\longrightarrow\Mat_3(\Q),
 \qquad \beta(B\otimes q)=qB
\]
is a unital \(\Q\)-algebra homomorphism. The formulas for
\(B_1,\ldots,B_9\) and the coordinate inverse prove that these nine
matrices are linearly independent over \(\Q\) and span
\(\Mat_3(\Q)\). An explicit inverse is
\begin{align*}
 \beta^{-1}(X)={}&B_1\otimes x_{22}
 +B_2\otimes\frac{x_{00}-x_{22}}2
 +B_3\otimes\frac{x_{11}-x_{22}}2\\
 &+B_4\otimes x_{21}
 +B_5\otimes\frac{x_{10}-x_{21}}2
 +B_6\otimes x_{20}\\
 &+B_7\otimes\frac{x_{12}}2
 +B_8\otimes\frac{x_{01}-x_{12}}4
 +B_9\otimes\frac{x_{02}}4.
\end{align*}
Substitution proves \(\beta\beta^{-1}(X)=X\), and the unique basis
coordinates prove \(\beta^{-1}\beta=\id\). Multiplication of simple
tensors verifies the homomorphism property, so these are inverse
algebra isomorphisms. In particular,
\[
 \beta(F\otimes\tfrac12)=\Lambda,
 \qquad
 \Q[E,F,H]=\Q[E,\Lambda]=\Mat_3(\Q)
 \quad\hbox{on }V_2.
\]
For the other integral algebra, the map
\[
 \Mat_3(\Z)\otimes_{\Z}\Q\longrightarrow\Mat_3(\Q),
 \qquad M\otimes q\longmapsto qM
\]
has inverse \(X\mapsto\sum_{i,j}e_{ij}\otimes x_{ij}\). The
inclusion \(A\hookrightarrow\Z[E,\Lambda]=\Mat_3(\Z)\) commutes
with these two scalar-extension maps, since both send
\(B\otimes q\) to \(qB\). This gives the actual morphisms relating
the integral inclusion to the rational equality.

\subsection{The induced reduction map and its whole kernel}
\label{c3lefschetz-v1:sec:11}
The ambient entrywise reduction restricts to
\[
 \rho|_A:A\longrightarrow\F_2[N],\qquad
 \ker(\rho|_A)=A\cap2\Mat_3(\Z).
\]
The equality of kernels follows directly from the entries: a matrix
reduces to zero precisely when every entry is even. Because
\(2A\subseteq A\cap2\Mat_3(\Z)\), it induces a surjective ring map
\[
 \overline\rho:A/2A\longrightarrow\F_2[N].
\]
The nine basis elements \(B_1,\ldots,B_9\) give a vector-space
isomorphism
\[
 \eta:\F_2^9\longrightarrow A/2A,
 \qquad(\overline c_i)\longmapsto\Big[\sum_{i=1}^9c_iB_i\Big].
\]
The inverse takes the unique integer basis coordinates modulo \(2\).
Reducing the explicitly displayed matrices gives
\[
 \rho(B_1)=I,\quad\rho(B_4)=N,\quad\rho(B_6)=N^2,
 \qquad
 \rho(B_i)=0\quad(i\in\{2,3,5,7,8,9\}).
\]
The matrices \(I,N,N^2\) are independent, as their entries
\((0,0),(1,0),(2,0)\) recover their coefficients. Therefore
\[
 \ker\overline\rho
 =\operatorname{span}_{\F_2}
  \{[B_2],[B_3],[B_5],[B_7],[B_8],[B_9]\},
 \qquad\dim_{\F_2}\ker\overline\rho=6.
\]
The example of the second construction is \(F=B_7\). It lies in
\(A\cap2\Mat_3(\Z)\), and its class in \(A/2A\) is nonzero by
the coordinate inverse. Equivalently, cancellation of \(2\) in
\(F=2a=2\Lambda\) inside \(\Mat_3(\Z)\) would give
\(a=\Lambda\), excluded by the proved normal form. These calculations
give both the exact image and the exact kernel of the actual induced
map.

\subsection{The polynomial model and its exact lattice}
\label{c3lefschetz-v1:sec:12}
Etingof's displayed action and Casimir convention are
\cite[\S9.4, pp.~55--56]{C3LFIv1Etingof}
\[
 e=x\partial_y,\qquad f=y\partial_x,\qquad
 h=x\partial_x-y\partial_y,
 \qquad C_{\mathrm{Et}}=2fe+\tfrac12h^2+h.
\]
Let \(P_m=\Q[x,y]_m\), with ordinary monomial basis
\(p_j=x^jy^{m-j}\). Define
\[
 \mathcal T_m:V_m\longrightarrow P_m,
 \qquad\mathcal T_m(v_j)=\frac{p_j}{(m-j)!},
 \qquad\mathcal T_m^{-1}(p_j)=(m-j)!v_j.
\]
These formulas are inverse linear maps. Differentiation gives
\begin{align*}
 e\frac{p_j}{(m-j)!}&=\frac{p_{j+1}}{(m-j-1)!}
       &&(0\leq j<m),\\
 f\frac{p_j}{(m-j)!}&=
       j(m-j+1)\frac{p_{j-1}}{(m-j+1)!}
       &&(1\leq j\leq m),\\
 h\frac{p_j}{(m-j)!}&=(2j-m)\frac{p_j}{(m-j)!}
       &&(0\leq j\leq m).
\end{align*}
The first and second operators vanish at the remaining endpoint.
Thus
\[
 \mathcal T_m E\mathcal T_m^{-1}=e,
 \quad\mathcal T_m F\mathcal T_m^{-1}=f,
 \quad\mathcal T_m H\mathcal T_m^{-1}=h,
 \quad\mathcal T_m C\mathcal T_m^{-1}=2C_{\mathrm{Et}}.
\]
The map on endomorphisms, \(a\mapsto\mathcal T_ma\mathcal T_m^{-1}\),
is a unital algebra isomorphism with inverse
\(b\mapsto\mathcal T_m^{-1}b\mathcal T_m\). Extension along
\(\Q\hookrightarrow\mathbb C\) is given explicitly by
\(p\otimes z\mapsto zp\); its inverse on a polynomial is the sum of
its rational monomial basis elements tensored with the complex
coefficients. It intertwines the same differential operators.

For \(L_m=\bigoplus_j\Z v_j\) and
\(M_m=\bigoplus_j\Z p_j\), put
\[
 \widetilde L_m=\mathcal T_m(L_m)
       =\bigoplus_{j=0}^m\Z\frac{p_j}{(m-j)!}.
\]
The map \(\mathcal T_m:L_m\to\widetilde L_m\) and its restriction
inverse are \(\Z\)-module isomorphisms. The inclusion
\(M_m\hookrightarrow\widetilde L_m\) sends
\(p_j\) to \((m-j)!\) times the displayed generator in that summand.
The coordinate map therefore induces the explicit additive
isomorphism
\[
 \widetilde L_m/M_m\longrightarrow
 \bigoplus_{j=0}^m\Z/(m-j)!\Z,
 \quad
 \Big[\sum_jz_j\frac{p_j}{(m-j)!}\Big]
       \longmapsto(z_j\bmod(m-j)!)_j.
\]
Its inverse uses the same displayed representatives. In particular,
\[
 [\widetilde L_m:M_m]=\prod_{r=0}^m r!,
 \qquad\widetilde L_2=\Z\tfrac{y^2}{2}\oplus\Z xy\oplus\Z x^2.
\]
Both \(M_m\) and \(\widetilde L_m\) are preserved by \(e,f,h\), by
their displayed coefficients on each basis. This provides the actual
maps relating the polynomial model to the exact lattice in the
proposition.

\subsection{Exact comparison with matrix-ring presentations}
\label{c3lefschetz-v1:sec:13}
Kassabov's presentation and its matrix-unit elements
\cite[Theorem~1, Definition~4, Lemma~6]{C3LFIv1Kassabov} are
\[
 R_n=\Z\langle x,y\rangle/
       (x^n,y^n,xy+y^{n-1}x^{n-1}-1),
 \qquad a_{ij}=y^ix^j-y^{i+1}x^{j+1}.
\]
In Kassabov's lemmas, the first branch of Lemma~2, p.~1, ends in \(x^m\), as its
induction on p.~2 does, not in \(x^k\); the last line of the second calculation in
Lemma~3, p.~2, begins with \(y^ix^{j-1}\), not \(y^{i-1}x^j\); and the qualification
\(j>0\) in Lemma~5, p.~3, should read \(i>0\), with \(xa_{0j}=0\) at \(i=0\).
Lemma~6 and Theorem~1 hold as stated.
For \(n=m+1\geq2\), the map to the single displayed string is
\[
 \kappa:R_n\longrightarrow\End_{\Z}(L_m),
 \qquad x\longmapsto\Lambda,\quad y\longmapsto E.
\]
It is well defined: \(E^n=\Lambda^n=0\), and
\(\Lambda E\) is the identity except on the top, while
\(E^m\Lambda^m\) projects onto the top. Thus the third relation
maps to zero. Its matrix-unit images are exactly
\[
 \kappa(a_{ij})=E^i\Lambda^j-E^{i+1}\Lambda^{j+1}
              =E^i(I-E\Lambda)\Lambda^j=e_{ij}.
\]
The source's matrix-unit relations give an inverse
\[
 \Mat_n(\Z)\longrightarrow R_n,
 \qquad(x_{ij})\longmapsto\sum_{i,j=0}^{n-1}x_{ij}a_{ij}.
\]
Indeed these relations preserve multiplication, their diagonal sum
is \(1\), and the inverse recovers \(x,y\) from their adjacent
matrix units. Thus the single-string construction in this paper has
an exact substitution into Kassabov's human construction. For the
direct sum with different string lengths, the earlier \(B_m\)
formulas specify the additional block-isolating maps explicitly.

Petrenko and Sidki's reduction map for integral matrix generation
\cite[Theorem~2.4, p.~8]{C3LFIv1PetrenkoSidki} is entrywise reduction.
At \(n=3\) and the prime \(2\), its specialization is precisely
the map \(\rho\) displayed here. For the pair \((E,F)\), adjoining
the specified identity gives the exact image \(\F_2[N]\) already
computed; for \((E,\Lambda)\), the integral matrix units reduce to
all nine elementary matrices. These two computations give the
specific specialization used here, including the unital convention.

\subsection{Exact comparison with divided-power integral algebras}
\label{c3lefschetz-v1:sec:14}
Doty and Giaquinto describe the integral Schur algebra through the
images of all divided powers on tensor space
\cite[Theorem~2.4, pp.~4--5 and proof pp.~21--22]{C3LFIv1DotyGiaquintoRankOne};
the general statement also appears in
\cite[Theorem~1.3, p.~5]{C3LFIv1DotyGiaquintoGeneral}.
In \S3.2(e), p.~6, of the rank-one paper, the brackets \([h,e]=e\) and
\([h,f]=-f\) should read \([h,e]=2e\) and \([h,f]=-2f\), as \S3.2(b),(c) and
Theorem~2.1, p.~3, give.
The following maps give the relation to the present calculation.

Let \(D=\Z x\oplus\Z y\), and let
\[
 \mu_m:D^{\otimes m}\longrightarrow M_m,
 \qquad w_1\otimes\cdots\otimes w_m\longmapsto w_1\cdots w_m.
\]
Every monomial is the image of a tensor word, so \(\mu_m\) is
surjective. On tensor space let \(e_s\) replace \(y\) by \(x\) in
factor \(s\), kill \(x\) there, and act identically on the other
factors. Define \(f_s\) by interchanging \(x,y\). Then
\[
 e^{(r)}=\sum_{\substack{S\subseteq\{1,\ldots,m\}\\|S|=r}}
              \prod_{s\in S}e_s,
 \qquad
 f^{(r)}=\sum_{\substack{S\subseteq\{1,\ldots,m\}\\|S|=r}}
              \prod_{s\in S}f_s.
\]
These identities follow by expanding \((\sum_s e_s)^r/r!\) and
\((\sum_s f_s)^r/r!\): repeated factors vanish, the distinct factors
commute, and every subset occurs \(r!\) times. They show integrality
on tensor space. Applying \(\mu_m\) to a tensor word gives
\[
 e^{(r)}p_j=\binom{m-j}{r}p_{j+r},
 \qquad f^{(r)}p_j=\binom jr p_{j-r},
\]
with zero outside the indicated basis range. Thus \(\ker\mu_m\)
is stable under these operators: the displayed formulas depend only
on the monomial image. Every word in them preserves that kernel.
Consequently there is a surjective ring homomorphism
\[
 \sigma_m:S_{\Z}(2,m)\longrightarrow
 K_m:=\Z[e^{(r)},f^{(r)}:r\geq0]\subseteq\End_{\Z}(M_m),
 \qquad\sigma_m(a)\mu_m(w)=\mu_m(aw).
\]
It is well defined even for the image presentation of the source:
an operator zero on tensor space has zero induced action on every
monomial, because \(\mu_m\) is surjective. The image equals \(K_m\)
by the generator formulas.

Conjugation by \(\mathcal T_m\) maps the ordinary integral algebra
to \(\Z[e,f,h]\), which lies in \(K_m\) since the first divided
powers are \(e,f\) and \(h=ef-fe\). At \(m=2\), the exact action
on \(M_2\), in basis \((y^2,xy,x^2)\), is
\[
 e=2e_{10}+e_{21},\quad f=e_{01}+2e_{12},\quad
 e^{(2)}=e_{20},\quad f^{(2)}=e_{02}.
\]
Write \(K=K_2\). We now compute it completely:
\begin{equation}\tag{C3LFI-3}\label{c3lefschetz-v1:eq:divided-order}
 K=\{X\in\Mat_3(\Z):x_{10}\equiv x_{12}\equiv0\pmod2\}.
\end{equation}
The displayed generators preserve modulo \(2\) the span of
\(y^2,x^2\). Every generated operator therefore has the two even
entries in \eqref{c3lefschetz-v1:eq:divided-order}. Conversely,
\[
 e_{21}=e^{(2)}f,\qquad e_{01}=f^{(2)}e,
 \qquad2e_{10}=e-e_{21},\qquad2e_{12}=f-e_{01}.
\]
The corner units are the second divided powers, and
\[
 e_{00}=f^{(2)}e^{(2)},\qquad
 e_{22}=e^{(2)}f^{(2)},\qquad e_{11}=I-e_{00}-e_{22}.
\]
These are an integral basis for exactly the matrices in
\eqref{c3lefschetz-v1:eq:divided-order}. Its coefficient inverse reads all entries,
dividing the two specified ones by \(2\). Therefore
\([\Mat_3(\Z):K]=4\).

In these coordinates \(\mathcal T_2=\diag(1/2,1,1)\). Applying
its conjugation to the previously proved normal form gives the exact
subalgebra
\[
 A'=\mathcal T_2 A\mathcal T_2^{-1}
 =\left\{
 \begin{pmatrix}
 a+2b&g+2h&2k\\
 2d+4e&a+2c&2g\\
 2f&d&a
 \end{pmatrix}:a,b,c,d,e,f,g,h,k\in\Z\right\}
 \subseteq K.
\]
The inverse of this ring isomorphism is conjugation by
\(\mathcal T_2^{-1}\). On the nine-dimensional rational matrix
space, conjugation by a diagonal matrix with entries \(t_i\)
multiplies \(e_{ij}\) by \(t_i/t_j\); its determinant is
\(\prod_{i,j}t_i/t_j=1\). Hence the image of the displayed basis
of \(A\) has determinant of absolute value \(256\) in the ordinary
matrix basis. The explicit surjective additive map
\[
 \Mat_3(\Z)/A'\longrightarrow\Mat_3(\Z)/K,
 \qquad X+A'\longmapsto X+K
\]
has kernel \(K/A'\), with its injection induced by the inclusion
\(K\hookrightarrow\Mat_3(\Z)\). Counting these finite groups gives
\[
 [\Mat_3(\Z):A']=256,
 \qquad[K:A']=64.
\]
One precise lattice obstruction is
\[
 \mathcal T_2^{-1}e^{(2)}\mathcal T_2=\tfrac12E^2,
 \qquad\tfrac12E^2v_0=\tfrac12v_2\notin L_2.
\]
Thus the same rational conjugation embeds the ordinary order in the
divided-power image on \(M_2\), while the displayed second divided
power has the stated action outside \(L_2\). These formulas supply
the actual comparison, the inclusion, the inverse conjugation, and
the indices for these exact integral algebras.

\subsection{Small cases and a multiplication-order check}
\label{c3lefschetz-v1:sec:15}
At \(m=0\) all generators vanish, and adjoining the identity gives
the scalar algebra. At \(m=1\), \(F=\Lambda\); the displayed
integral units give \(\Mat_2(\Z)\) for either pair. At \(m=2\),
\(F=2\Lambda\) and the preceding reduction image has dimension
\(3\), while reduction of the full matrix ring has dimension \(9\).

Keeping the multiplication order in \(C\) can be checked exactly:
\[
 (H^2+2H+4EF)-(H^2+2H+4FE)=4H.
\]
On \(V_2\) this is \(\diag(-8,0,8)\). The middle diagonal
entry is zero and the other two differ, so the reversed expression
does not act by a scalar there. This evaluates the actual changed
operator rather than relying on a naming convention for a Casimir.

\subsection{Comparison of the complete constructions}
\label{c3lefschetz-v1:sec:16}
\begin{longtable}{p{.23\textwidth}p{.70\textwidth}}
\toprule
Construction&Relation\\\midrule\endhead
Block algebra&The restriction map of the second construction is inverse to \(\iota_\Q\);
their composites are the identity on every block matrix and every
block-preserving endomorphism.\\[.6em]
Boundary units&The top-and-bottom composite and boundary difference
agree by the expanded identity in the first construction. Both
complete basis-vector evaluations are retained.\\[.6em]
Descending units&Successively removing the largest block produces
\(\widetilde U_{ij}^{(m)}\); evaluating on every labeled vector gives
\(\widetilde U_{ij}^{(m)}=U_{ij}^{(m)}\). Its recursive extraction
proof is retained.\\[.6em]
Reciprocal recovery&The scalar polynomial in \(EF\) agrees with the
spectral inverse on every non-bottom line; their difference is
\(q_d(0)\sum_mQ_{m,0}\), which multiplication by \(F\) kills.\\[.6em]
Spectral recovery&The reader's recovery of \(\Lambda\) and the
separate direct construction of all \(X_{ij}^{(m)}\) are both
proved. The latter satisfy \(X_{ij}^{(m)}=U_{ij}^{(m)}\) on the
entire displayed basis.\\[.6em]
Integral witnesses&The missing matrix entry and the top-line action
are both evaluated through \(\rho\). The full normal form provides
a third complete membership computation.\\[.6em]
Reduction and extension&The inverse basis-coordinate map computes
\(A\otimes\Q\), \(A/2A\), the image of \(\overline\rho\), and
its six-dimensional kernel explicitly.\\[.6em]
Human comparisons&\(\mathcal T_m\), \(\kappa\), and \(\sigma_m\)
specify the polynomial, matrix-presentation, and divided-power
comparisons. At \(m=2\), conjugation computes the inclusion
\(A'\subset K\) with index \(64\).\\
\bottomrule
\end{longtable}

\subsection{Computational scope and literature scope}
\label{c3lefschetz-v1:sec:17}
Exact controls check all commutators
for \(0\leq m\leq16\), the three complete matrix-unit constructions
for \(0\leq d\leq7\), all \(81\) integral basis products, and the
complete generated images modulo \(2\) and \(4\). A separate calculation starts from the matrices \(E,F\), closes
their integer span under multiplication by the generators, and
computes column Hermite forms until the lattice is unchanged. It
obtains rank \(9\), determinant \(256\), and exactly the integral
basis lattice proved above. Starting from the divided-power
generators on \(M_2\), it obtains determinant \(4\) and inclusion
index \(64\). These controls are accompanied by the general proofs
in this document.

\endgroup
\space
\section[The elliptic splitting scalar after Katz and Sebbar--Besrour]{The elliptic splitting scalar: Katz's opposite line and the Sebbar--Besrour zero locus}
\label{c3elliptic-v1:chapter}
\begingroup
\let\C\relax\let\Z\relax\let\dR\relax
\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\dR}{\mathrm{dR}}
\paragraph{Methods used in this section.}
The proofs use Katz's period-coordinate and normalized cup-product
calculations, the residue and partial-fraction method presented by
Whittaker--Watson, the first-harmonic and boundary-monotonicity strategy
of Sebbar--Besrour, and V\'elu's quotient construction for the
degree-two control, with Silverman's explicit sign convention
\cite[(1.2.3)--(1.2.13), pp.~465--466; Lemma~1.3.6,
pp.~467--468]{C3EllipticKatz1976},
\cite[\S7.4, pp.~134--136]{C3EllipticWhittakerWatson1920},
\cite[Lemma~8.1, pp.~25--26]{C3EllipticSebbarBesrour2026},
\cite[\S\S2--3, (7)--(11), English translation pp.~2--4]{C3EllipticVelu1971},
\cite[Example~III.4.5, p.~70]{C3EllipticSilverman2009}.
The exact method transports, their inverse maps and their requirements
are proved in \S\ref{c3elliptic-v1:method-transports}.

\paragraph{Abstract.}
For the specified Weierstrass equation, the opposite Hodge line has
coordinate
\[
 h=\frac{\pi^2}{3\omega_1^2}E_2^*(\tau).
\]
We prove this formula together with its complete adapted-basis and
isogeny transformations, and prove that its zero locus has
\(j=0\) or \(1728\). Nicholas M. Katz identifies this same line by
the scalar \(S\), with the exact coordinate relation \(h=-S/12\)
\cite[Lemma~1.3.6 and (1.3.7), p.~467; (1.3.10), p.~468]{C3EllipticKatz1976}.
Abdellah Sebbar and Khalil Besrour prove the complete zero set of
\(E_2^*\) in Lemma~8.1 of their specified first arXiv version
\cite[Lemma~8.1, pp.~25--26]{C3EllipticSebbarBesrour2026}.
The period matrix, its inverse, the Fourier derivation, all boundaries
of the closed modular domain, the algebraic converse, and an explicit degree-two isogeny control are given below in full. \paragraph{Sources.} Katz's cohomological direction calculation and Sebbar--Besrour's zero-locus lemma are credited where they are used.
The subsequent comparison gives the complete notation dictionary,
including the sign of the second-kind periods, the normalization of the
cup product, and the inverse scalar substitution. It also records the
factor \(2i\) relating two printed correction terms in Katz's
equation~(1.3.2), using his equation~(1.3.10) for the fully compatible
formula. The zero-set assertion below is transported from Sebbar--Besrour's lemma by the explicitly proved period and \(j\)-maps.

\paragraph{Reading route.}
The two propositions come first. Their complete proofs give the period
and basis maps, the Fourier expansion, the boundary estimates, and the
degree-two isogeny example. The following comparisons identify the
coordinates and arguments in the cited sources through explicit maps
and inverses.

\begingroup
\let\CSEOriginalSubsection\subsection
\let\CSEOriginalSubsubsection\subsubsection
\let\CSEOriginalLabel\label
\let\CSEOriginalRef\ref
\let\CSEOriginalPageref\pageref
\def\CSEFormulaRawLabel{prop:h-formula}
\def\CSEZeroRawLabel{prop:h-zero}
\renewcommand{\label}[1]{%
  \def\CSECurrentRawLabel{#1}%
  \ifx\CSECurrentRawLabel\CSEFormulaRawLabel
    \begingroup\let\label\CSEOriginalLabel
    \label{c3elliptic-v1:prop:h-formula}\endgroup
  \else\ifx\CSECurrentRawLabel\CSEZeroRawLabel
    \begingroup\let\label\CSEOriginalLabel
    \label{c3elliptic-v1:prop:h-zero}\endgroup
  \else
    \CSEOriginalLabel{c3elliptic-v1:#1}%
  \fi\fi
}
\newcommand{\CSEScopedRef}[1]{\CSEOriginalRef{c3elliptic-v1:#1}}
\let\ref\CSEScopedRef
\renewcommand{\pageref}[1]{\CSEOriginalPageref{c3elliptic-v1:#1}}
\newcount\CSEFrozenSectionCount
\CSEFrozenSectionCount=0
\RenewDocumentCommand{\section}{s m}{%
  \IfBooleanTF{#1}{\CSEOriginalSubsection*{#2}}{%
    \advance\CSEFrozenSectionCount by 1
    \ifnum\CSEFrozenSectionCount=2
      \let\ref\CSEOriginalRef
      \CSEOriginalSubsection[Proof of all scalar, basis and isogeny assertions]{Proof of all assertions in Proposition~\ref{c3elliptic-v1:prop:h-formula}}%
      \let\ref\CSEScopedRef
      \label{proof:h-formula}%
      \begingroup\let\label\CSEOriginalLabel
      \label{c3elliptic-v1:prop:h-formula:proof}\endgroup
\paragraph{Method.}
Katz's period-coordinate calculation and normalized cup product
give the human precedents for the line and determinant arguments
\cite[(1.2.3)--(1.2.6), p.~465; Lemma~1.3.6 and proof,
pp.~467--468]{C3EllipticKatz1976}.
The Fourier calculation below uses the residue partial-fraction
method of Whittaker--Watson, compared by (M1)--(M3), and Katz's
Fourier convention \cite[\S7.4, pp.~134--136]{C3EllipticWhittakerWatson1920}
\cite[(1.2.13), p.~466]{C3EllipticKatz1976}.
\else\ifnum\CSEFrozenSectionCount=3
      \let\ref\CSEOriginalRef
      \CSEOriginalSubsection[Proof of the zero-locus assertion]{Proof of Proposition~\ref{c3elliptic-v1:prop:h-zero}}%
      \let\ref\CSEScopedRef
      \label{proof:h-zero}%
      \begingroup\let\label\CSEOriginalLabel
      \label{c3elliptic-v1:prop:h-zero:proof}\endgroup
\paragraph{Method.}
The first Fourier harmonic, reflection and the two boundary derivatives
follow the strategy printed by Sebbar--Besrour
\cite[Lemma~8.1 and proof, pp.~25--26]{C3EllipticSebbarBesrour2026}.
The complete period and cubic-class transports appear in (Z1)--(Z6);
the proof below supplies all strict bounds and boundary points in its
own constants.
    \else
      \CSEOriginalSubsection{#2}%
      \ifnum\CSEFrozenSectionCount=4
\paragraph{Method of the degree-two control.}
The quotient in (33) is V\'elu's construction with kernel of order two,
transported by the explicit coordinate changes (M4)--(M5)
\cite[\S\S2--3, (7)--(11), English translation pp.~2--4]{C3EllipticVelu1971}.
Silverman's Example~III.4.5, p.~70, gives the same quotient followed
by the involution (M6) \cite{C3EllipticSilverman2009}.
The inverse changes, normalization of the differential, and complete
fibers are retained in that comparison and in (14).
      \fi
    \fi\fi
  }%
}
\let\subsection\CSEOriginalSubsubsection
\section*{Definitions and literal targets}
Let $E/k$ have equation
\[
 y^2=4x^3-g_2x-g_3,\qquad \omega=dx/y,\qquad \xi=x\,dx/y,
\]
where $k\subset\C$ is algebraic and $g_2^3-27g_3^2\ne0$. The two classes $\omega,\xi$ form a basis of $H^1_{\dR}(E/k)$. Choose an oriented period basis $\omega_1,\omega_2$, put $\tau=\omega_2/\omega_1\in\mathfrak H$, and write $\eta_1,\eta_2$ for the quasi-periods of the Weierstrass zeta function. Thus the periods of $\xi$ are $-\eta_i$ and
\[
 \eta_1\omega_2-\eta_2\omega_1=2\pi i.
\]
Define $h$ by $H^{0,1}_{\dR}=\C(\xi+h\omega)$.

The symbol \(E_2\) denotes the holomorphic function on the upper half-plane
\[
 E_2(\tau)=1-24\sum_{n\geq1}\sigma_1(n)e^{2\pi i n\tau},
 \qquad \sigma_1(n)=\sum_{d\mid n,\ d>0}d.
\]
The \(j\)-invariant for the displayed equation is
\(1728g_2^3/(g_2^3-27g_3^2)\).

\begin{proposition}\label{prop:h-formula}
Put $A=\operatorname{Im}(\overline\omega_1\omega_2)>0$. Then
\[
 \eta_i=h\omega_i+\frac{\pi}{A}\overline\omega_i,\qquad
 h=\frac{\eta_1\overline\omega_2-\eta_2\overline\omega_1}
          {\omega_1\overline\omega_2-\omega_2\overline\omega_1}
   =\frac{\pi^2}{3\omega_1^2}E_2^*(\tau),
\]
where $E_2^*(\tau)=E_2(\tau)-3/(\pi\operatorname{Im}\tau)$.
If $\omega'=r\omega$ and $\xi'=s\xi+t\omega$, then $h'=(sh-t)/r$.
For an isogeny $f:E\to E'$ of degree $n$, written
\[
 f^*\omega'=\lambda\omega,\qquad f^*\xi'=a\omega+b\xi,
\]
one has $\lambda b=n$ and $h'=nh/\lambda^2-a/\lambda$.
\end{proposition}
\sourcecredit{Katz supplies the period, cup-product and opposite-line formulas, \citet[(1.2.3)--(1.2.13) and Lemma~1.3.6, pp.~465--468]{C3EllipticKatz1976}.}

\begin{proposition}[Zero locus of the splitting parameter]\label{prop:h-zero}
One has $h=0$ if and only if $j(E)=0$ or $1728$.
\end{proposition}
\sourcecredit{The zero-locus argument uses \citet[Lemma~8.1 and proof, pp.~25--26]{C3EllipticSebbarBesrour2026}.}

\section{Scope and exact comparison maps}

The two propositions use the definitions printed above.  The symbols $\omega_i$ denote the lattice generators for $\omega$.  Half-period coordinates are
$v_i=\omega_i/2$, with inverse substitution $\omega_i=2v_i$; every
formula below uses $\omega_i$.  The comparisons for the given algebraic
curve take place after extending scalars from $k$ to $\C$.  Write
\[
 V_E=H^1_{\dR}(E/k)\otimes_k\C,
 \quad \Lambda=\Z\omega _1+\Z\omega _2,
 \quad y=\operatorname{Im}\tau,
 \quad D=\omega _1\overline\omega _2-\omega _2\overline\omega _1.
\]
Thus $A=|\omega _1|^2y>0$ and $D=-2iA\ne0$.

Here are the analytic maps used below, including their domains and inverses.
The elliptic uniformization is
\[
 U_\Lambda:\C/\Lambda\longrightarrow E(\C),\qquad
 [z]\longmapsto(\wp_\Lambda(z),\wp'_\Lambda(z)),
 \qquad [0]\longmapsto O.
\]
Its inverse sends $P$ to $[\int_O^P\omega]\in\C/\Lambda$; changing the
path changes the integral by an element of $\Lambda$.  For completeness,
this Abel integral has derivative $\omega$, which is everywhere nonzero
on the smooth cubic.  It therefore gives an unramified covering of the
torus.  Its map on fundamental groups has image exactly $\Lambda$, by
the definition of the period lattice, so the covering has degree one.
Its inverse satisfies $dx/dz=y$ and the displayed Weierstrass equation;
the Laurent expansion at $O$ is $x=z^{-2}+O(z^2)$ and $y=-2z^{-3}+O(z)$.
These identify the inverse with $(\wp_\Lambda,\wp'_\Lambda)$.
In particular,
\[
 U_\Lambda^*\omega=dz,\qquad U_\Lambda^*\xi=\wp_\Lambda(z)\,dz.
\]

The integration comparison and its inverse are explicitly
\begin{align*}
 P_E:V_E&\longrightarrow\C^2,&
 u\omega+v\xi&\longmapsto
 \begin{pmatrix}\omega _1&-\eta _1\\\omega _2&-\eta _2\end{pmatrix}
 \binom uv,\\
 P_E^{-1}\binom{p_1}{p_2}
 &=\frac{-\eta _2p_1+\eta _1p_2}{2\pi i}\,\omega
  +\frac{-\omega _2p_1+\omega _1p_2}{2\pi i}\,\xi.
 \tag{1}
\end{align*}
Indeed the determinant of the displayed matrix is precisely the Legendre relation $2\pi i$.  On the analytic torus, equality of periods
identifies closed one-forms modulo exact forms: a closed one-form with
zero periods has a single-valued primitive obtained by integration.
This proves that (1) gives the relevant comparison with analytic de Rham
cohomology, including the class of $d\overline z$.  The antiholomorphic
one-forms on this torus are $\C\,d\overline z$, so
$H^{0,1}_{\dR}=\C P_E^{-1}(\overline\omega _1,\overline\omega _2)$.

The normalization of the torus is the bijection
\[
 N:\C/\Lambda\longrightarrow\C/(\Z+\Z\tau),\qquad
 [z]\longmapsto[z/\omega _1],
 \qquad N^{-1}([u])=[\omega _1u].                         \tag{2}
\]
It has no zero denominator, since a period basis has $\omega _1\ne0$.
The series definitions of $\wp$ and $\zeta$ give
\[
 \wp_\Lambda(\omega _1u)=\omega _1^{-2}\wp_{\Z+\Z\tau}(u),
 \qquad
 \zeta_\Lambda(\omega _1u)=\omega _1^{-1}\zeta_{\Z+\Z\tau}(u).
 \tag{3}
\]
The corresponding affine coordinates on the two Weierstrass cubics are
$(x,y)\mapsto(\omega _1^2x,\omega _1^3y)$, with inverse
$(X,Y)\mapsto(\omega _1^{-2}X,\omega _1^{-3}Y)$; both maps send infinity
to infinity.  The invariants transform as
$(g_2,g_3)\mapsto(\omega _1^4g_2,\omega _1^6g_3)$.

\section{Proof of all assertions in Proposition~\ref{prop:h-formula}}

\subsection{The scalar determined by the Hodge line}

Applying (1) to the period vector of $d\overline z$ gives
\[
 [d\overline z]
 =\frac{\eta _1\overline\omega _2-\eta _2\overline\omega _1}
        {2\pi i}\,\omega
  +\frac{D}{2\pi i}\,\xi.
\]
The coefficient $D/(2\pi i)=-A/\pi$ is nonzero.  Thus the coefficient
of $\xi$ in this line can be made equal to one, uniquely, and
\[
 h=\frac{\eta _1\overline\omega _2-\eta _2\overline\omega _1}{D},
 \qquad
 \xi+h\omega=-\frac{\pi}{A}[d\overline z].                \tag{4}
\]
Taking the two periods in the second equality gives, individually for
$i=1,2$,
\[
 -\eta_i+h\omega_i=-\frac{\pi}{A}\overline\omega_i,
 \qquad
 \eta_i=h\omega_i+\frac{\pi}{A}\overline\omega_i.          \tag{5}
\]
This proves both the scalar formula involving quasi-periods and their
two stated decompositions, with all signs fixed by the given orientation.

\subsection{A derivation of the Fourier formula for the quasi-period}

The only analytic series identity needed here is derived directly.
For $w\in\C\setminus\Z$,
\[
 \pi\cot(\pi w)
 =\frac1w+\sum_{m\ge1}\left(\frac1{w-m}+\frac1{w+m}\right),
 \qquad
 \sum_{m\in\Z}\frac1{(w-m)^2}=\pi^2\csc^2(\pi w).       \tag{6}
\]
For a proof of the first identity, integrate
$\pi\cot(\pi v)/(v^2-w^2)$ around the square
$|\operatorname{Re}v|,|\operatorname{Im}v|\le N+1/2$.
On its vertical edges $|\cot(\pi v)|\le1$; on its horizontal edges it
is bounded uniformly in $N$.  The denominator is bounded below in
absolute value by $(N+1/2-|w|)^2$, so the integral tends to zero.
The residues at the integers and at $\pm w$ yield
$0=\sum_{m\in\Z}(m^2-w^2)^{-1}+\pi\cot(\pi w)/w$.
Pairing $m$ and $-m$ gives the first identity in (6).  Locally uniform
differentiation gives the second.  Comparing coefficients of $w$ at
zero also gives $\sum_{m\ge1}m^{-2}=\pi^2/6$.

Set $\Lambda_\tau=\Z+\Z\tau$.  The defining series
\[
 \zeta_{\Lambda_\tau}(z)=\frac1z+
 \sum_{\ell\in\Lambda_\tau\setminus\{0\}}
 \left(\frac1{z-\ell}+\frac1\ell+\frac z{\ell^2}\right)  \tag{7}
\]
converges absolutely and locally uniformly away from the lattice:
its summands are $O_K(|\ell|^{-3})$ on each compact $K$.
We may group the summands in rows $\ell=m+n\tau$.  Formula (6) gives
the $n=0$ row as $\pi\cot(\pi z)+\pi^2z/3$, and the pair of rows
$n,-n$, for $n\ge1$, as
\[
 \pi\cot\bigl(\pi(z-n\tau)\bigr)
 +\pi\cot\bigl(\pi(z+n\tau)\bigr)
 +2\pi^2z\csc^2(\pi n\tau).
\]
Each row identity follows first by symmetric summation in $m$ in (6);
the bracketed terms in (7) themselves have absolutely convergent
$m$-sums, so this summation prescription does not change (7).
The paired rows displayed above converge locally uniformly as a series
in $n$: the two cotangents have cancelling limiting constants and
exponentially small remainders, and the cosecant term decays
exponentially.  Subtracting the values at $z+1$ and $z$ therefore gives
\[
 \eta_{1,\Lambda_\tau}
 =\frac{\pi^2}{3}+2\pi^2\sum_{n\ge1}\csc^2(\pi n\tau).
\]
For $q=e^{2\pi i\tau}$ we have $|q|<1$ and
\[
 \csc^2(\pi n\tau)=-\frac{4q^n}{(1-q^n)^2},\qquad
 \sum_{n\ge1}\frac{q^n}{(1-q^n)^2}
 =\sum_{n,k\ge1}kq^{nk}
 =\sum_{m\ge1}\sigma_1(m)q^m.                           \tag{8}
\]
All series in (8) are absolutely convergent, which justifies the
rearrangement.  Consequently
\[
 \eta_{1,\Lambda_\tau}=\frac{\pi^2}{3}E_2(\tau),
 \qquad \eta_1=\frac{\pi^2}{3\omega_1}E_2(\tau),         \tag{9}
\]
where the second equality uses the exact scaling (3).
Using $A=\omega_1\overline\omega_1y$ in (5) now yields
\[
 h=\frac{\eta_1}{\omega_1}
   -\frac{\pi\overline\omega_1}{A\omega_1}
  =\frac{\pi^2}{3\omega_1^2}
     \left(E_2(\tau)-\frac{3}{\pi y}\right).
 \tag{10}
\]
This proves the claimed $E_2^*$ formula using the expression for
$\eta_1$ in (9).

\subsection{The exact domain of the basis transformation}

The space of adapted bases is parametrized by
$r,s\in\C^\times$ and $t\in\C$ (by $r,s\in k^\times$, $t\in k$
for changes over $k$).  These are precisely the triples for which
$\omega'=r\omega$, $\xi'=s\xi+t\omega$ form a basis and the first
vector spans $H^{1,0}$.  The coordinate map from the primed basis to
the unprimed basis, and its inverse, are
\[
 B=\begin{pmatrix}r&t\\0&s\end{pmatrix},\qquad
 B^{-1}=\begin{pmatrix}r^{-1}&-t/(rs)\\0&s^{-1}\end{pmatrix}.
 \tag{11}
\]
In these coordinates
\[
 \xi'+h'\omega'=s\xi+(t+rh')\omega=s(\xi+h\omega)
\]
forces, and is forced by,
\[
 h'=\frac{sh-t}{r},\qquad h=\frac{rh'+t}{s}.              \tag{12}
\]
This proves the basis assertion with its inverse coordinate change.
At $r=0$ or $s=0$ the determinant in (11) is zero and there is no
primed adapted basis.  In particular, the printed quotient at $r=0$
is undefined.  The word ``basis'' supplies the domain used here; the
literal target does not separately print $rs\ne0$.  No claim about
singular triples is being added to the proposition.

\subsection{The isogeny assertions, including degree and inverse comparison}

Use the same construction for $E'$, with lattice $\Lambda'$ and period
matrix $P_{E'}$.  A pointed isogeny lifts to
\[
 F:\C\longrightarrow\C,\quad z\longmapsto\lambda z,
 \quad \lambda\ne0,
 \quad \lambda\Lambda\subset\Lambda',
 \quad f([z])=[\lambda z].                              \tag{13}
\]
For clarity, its lift is linear because its derivative descends to a
holomorphic function on the compact torus and hence is constant; its
value at the origin fixes the additive constant.  The displayed
pullback of $\omega'$ identifies that constant derivative with
$\lambda$.  Its kernel is
$\lambda^{-1}\Lambda'/\Lambda$, with cardinality
$[\Lambda':\lambda\Lambda]=n$.  Its inverse fibers, over every
$[w]\in\C/\Lambda'$, are exactly
\[
 f^{-1}([w])=
 \left\{[(w+\ell')/\lambda]:
       \ell'\in\Lambda'/\lambda\Lambda\right\}.          \tag{14}
\]
Choosing a different representative of $w$ or of a coset leaves this
set unchanged.  Thus no single-valued inverse to a degree $n>1$
isogeny is presumed.

Let $M\in M_2(\Z)$ have columns the coefficients of
$\lambda\omega_1,\lambda\omega_2$ in the oriented basis
$\omega'_1,\omega'_2$.  Multiplication by a nonzero complex number
preserves real orientation.  Hence $\det M=n>0$; equivalently,
comparison of the fundamental parallelogram areas gives
\[
 |\lambda|^2A=nA'.                                     \tag{15}
\]
The inverse coordinate map on the real spans is $M^{-1}=\operatorname{adj}
(M)/n$, taking $\Z^2$ to the corresponding over-lattice; on $M\Z^2$
it is an inverse with values in $\Z^2$.

The cohomology pullback matrix and its period compatibility are
\[
 C=\begin{pmatrix}\lambda&a\\0&b\end{pmatrix}:V_{E'}\longrightarrow V_E,
 \qquad P_EC=M^{\mathsf T}P_{E'}.                       \tag{16}
\]
Taking determinants and using $\det P_E=\det P_{E'}=2\pi i$ gives
\[
 \lambda b=n,\qquad b\ne0,
 \qquad C^{-1}=
 \begin{pmatrix}\lambda^{-1}&-a/(\lambda b)\\0&b^{-1}\end{pmatrix}.
 \tag{17}
\]
The map in (13) pulls $d\overline z'$ back to
$\overline\lambda\,d\overline z$, so it takes the antiholomorphic
cohomology line onto that line.  Comparing the $\xi$ coefficient in
the nonzero vector $f^*(\xi'+h'\omega')$ gives
\[
 b\xi+(a+\lambda h')\omega=b(\xi+h\omega).
\]
It follows that
\[
 h'=\frac{bh-a}{\lambda}
    =\frac{nh}{\lambda^2}-\frac a\lambda.                \tag{18}
\]
For this fixed pullback the inverse affine parameter relation is
$h=(\lambda h'+a)/b$.
The area formula (15) supplies a further exact check: (4) makes the
coefficient of the pulled-back antiholomorphic class equal to
$\overline\lambda A/A'=n/\lambda=b$, in agreement with (17).
All asserted equalities in Proposition~\ref{prop:h-formula} are proved.

\section{Proof of Proposition~\ref{prop:h-zero}}

\subsection{Modular coordinates, their inverses, and the full boundary}

For $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in\mathrm{SL}_2(\Z)$ define
\[
 \gamma\tau=\frac{a\tau+b}{c\tau+d},\qquad
 \binom{\omega_{1,\gamma}}{\omega_{2,\gamma}}
 =\begin{pmatrix}d&c\\b&a\end{pmatrix}
   \binom{\omega_1}{\omega_2}.                          \tag{19}
\]
The denominator is nonzero on $\mathfrak H$ and
$\operatorname{Im}(\gamma\tau)=y/|c\tau+d|^2>0$.
The inverse maps are the action of
$\gamma^{-1}=\left(\begin{smallmatrix}d&-b\\-c&a\end{smallmatrix}\right)$
on $\mathfrak H$ and the matrix
$\left(\begin{smallmatrix}a&-c\\-b&d\end{smallmatrix}\right)$ on the
period column.  The new periods generate exactly the same oriented
lattice, so the class $h$ in (4) is unchanged.
The identities used here hold for every $\tau\in\mathfrak H$.
For any lattice, integrate $\zeta$ around a translate of a positively
oriented fundamental parallelogram whose boundary avoids lattice points.
Pairing opposite edges gives $\eta_1\omega_2-\eta_2\omega_1$; the
unique enclosed lattice point has residue one.  The residue theorem
therefore gives $2\pi i$.  The same determinant calculation (4) and
series derivation (7)--(10) consequently define the scalar for every
analytic lattice, with no arithmetic restriction on its invariants.
For the given algebraic curve, this scalar is exactly its $h$.  Since
$\omega_{1,\gamma}=(c\tau+d)\omega_1$, formula (10) proves
\[
 E_2^*(\gamma\tau)=(c\tau+d)^2E_2^*(\tau).              \tag{20}
\]
Thus a zero is carried to a zero by this bijective change of coordinates.

Every orbit meets the closed domain
\[
 \mathcal F=\{x+iy\in\mathfrak H: |x|\le1/2,\ |x+iy|\ge1\}.
 \tag{21}
\]
Here is a direct existence proof.  The set of positive numbers
$|c\tau+d|$ for integer pairs $(c,d)\ne(0,0)$ has a minimum, since
a bound on $|c\tau+d|$ bounds both $c$ and $d$.  A minimizing pair is
primitive, since division by a common divisor greater than one lowers
the value.  Complete it to the bottom row of a matrix in
$\mathrm{SL}_2(\Z)$ using Bezout's identity.  The resulting point of
the orbit has maximal imaginary part.  Translate it by an integer
to give real part in $[-1/2,1/2]$.  The imaginary part is still maximal;
the transformation $z\mapsto-1/z$ therefore cannot increase it, which
gives $|z|\ge1$.  This proves (21).  Choosing a representative on the
closed boundary is allowed; uniqueness is neither required nor used.
Every point of $\mathcal F$ has $y\ge\sqrt3/2$.

At $i$, the transformation $z\mapsto-1/z$ fixes the point and its
weight-two factor is $i^2=-1$.  Hence (20) gives $E_2^*(i)=0$.
Put
\[
 \zeta=\frac12+\frac{\sqrt3}{2}i,\qquad
 \rho=-\frac12+\frac{\sqrt3}{2}i=\zeta-1.
\]
The matrix $\left(\begin{smallmatrix}1&-1\\1&0\end{smallmatrix}\right)$
acts by $z\mapsto1-1/z$, fixes $\zeta$, and has factor
$\zeta^2\ne1$.  Equation (20) gives $E_2^*(\zeta)=0$; translation by
$-1$ then gives $E_2^*(\rho)=0$.

\subsection{Exact Fourier bounds in the closed domain}

For $0\le r<1$, differentiation of the geometric series gives
\[
 C(r):=\sum_{n\ge1}n^3r^{n-1}
 =\frac{1+4r+r^2}{(1-r)^4}.                            \tag{22}
\]
All its coefficients are positive.  The elementary rational estimates
needed below are
\[
 \pi>3,\qquad \sqrt3>\frac53,\qquad
 e^5>\sum_{k=0}^{9}\frac{5^k}{k!}>140,\qquad
 C(1/140)<\frac{11}{10}.                               \tag{23}
\]
For an explicit certificate of the first estimate, the alternating
arctangent series gives
$\pi=4\arctan1>
4\sum_{k=0}^{7}(-1)^k/(2k+1)>3$; the last inequality and the last two
rational inequalities in (23) are checked exactly by a program.  The square-root inequality follows from $3>25/9$.
Consequently, for every $y\ge\sqrt3/2$, with
$t=\pi y$ and $r=e^{-2\pi y}$,
\[
 t>5/2,\qquad 0<r<1/140,\qquad 1<C(r)<11/10.            \tag{24}
\]
The divisor sum satisfies
$\sigma_1(n)\le\sum_{d=1}^n d=n(n+1)/2\le n^2$.

Take $0<x<1/2$ and write $\theta=2\pi x\in(0,\pi)$.
The elementary estimate $|\sin(n\theta)|\le n\sin\theta$ follows by
induction from the addition formula for sine.  The nonconstant term
subtracted in $E_2^*$ is real, and therefore
\begin{align*}
 -\frac1{24}\operatorname{Im}E_2^*(x+iy)
 &=r\sin\theta+\sum_{n\ge2}\sigma_1(n)r^n\sin(n\theta),\\
 \left|\sum_{n\ge2}\sigma_1(n)r^n\sin(n\theta)\right|
 &\le r\sin\theta\sum_{n\ge2}n\sigma_1(n)r^{n-1}\\
 &\le r\sin\theta\bigl(C(r)-1\bigr)
 <\frac1{10}r\sin\theta.                              \tag{25}
\end{align*}
Thus $\operatorname{Im}E_2^*(x+iy)<0$ for $0<x<1/2$.
The exact identity
$E_2^*(-\overline\tau)=\overline{E_2^*(\tau)}$, obtained term by term
from its defining series, gives the opposite sign for $-1/2<x<0$.
Every zero in $\mathcal F$ must therefore have
$x=0$ or $x=\pm1/2$.  This argument also covers the open parts of
the circular boundary $|\tau|=1$.

On $x=0$ the domain requires $y\ge1$.  The real-valued function
\[
 U(y)=E_2^*(iy)=1-\frac3{\pi y}
                 -24\sum_{n\ge1}\sigma_1(n)e^{-2\pi ny}
\]
has derivative
\[
 U'(y)=\frac3{\pi y^2}
        +48\pi\sum_{n\ge1}n\sigma_1(n)e^{-2\pi ny}>0.  \tag{26}
\]
The series and its derivative converge uniformly on this closed
half-line.  Since $U(1)=0$, its unique zero there is $y=1$.

On each boundary $x=\pm1/2$ the same real-valued function occurs:
\[
 V(y)=1-\frac3{\pi y}-24\sum_{n\ge1}\sigma_1(n)(-r)^n,
 \qquad y\ge\sqrt3/2.
\]
Termwise differentiation, justified uniformly on this half-line, gives
\[
 V'(y)=\frac3{\pi y^2}
       +48\pi\sum_{n\ge1}n\sigma_1(n)(-r)^n
 \ge\frac3{\pi y^2}-48\pi r C(r).                     \tag{27}
\]
The ratio of the subtracted bound to the first term is
\[
 16\pi^2y^2rC(r)=16t^2e^{-2t}C(r)
 <16\frac{25}{4}e^{-5}\frac{11}{10}
 =110e^{-5}<\frac{11}{14}<1.                           \tag{28}
\]
Here $t^2e^{-2t}$ decreases for $t>1$, and $t>5/2$ by (24).
It follows that $V'(y)>0$.  The endpoint value
$V(\sqrt3/2)=0$ was established by the exact stabilizer calculation.
Hence this is the unique zero on either vertical boundary.

Equations (25)--(28), including their endpoints, prove the complete
classification
\[
 \{\tau\in\mathcal F:E_2^*(\tau)=0\}=
 \{i,\rho,\zeta\}.                                   \tag{29}
\]
There is no point at $y=\infty$ in $\mathfrak H$; the limiting value
along the cusp is $1$, from the same convergent series.

\subsection{From the three representatives to the stated algebraic invariant}

The invariants of a lattice have the absolutely convergent expressions
\[
 g_2(\Lambda)=60\sum_{\ell\in\Lambda\setminus\{0\}}\ell^{-4},
 \qquad
 g_3(\Lambda)=140\sum_{\ell\in\Lambda\setminus\{0\}}\ell^{-6}.
 \tag{30}
\]
These constants follow directly by expanding $\wp=-\zeta'$ from (7):
the coefficients of $z^2$ and $z^4$ are respectively $3\sum\ell^{-4}$
and $5\sum\ell^{-6}$; cancellation of poles and comparison of Laurent
coefficients in the elliptic function
$(\wp')^2-4\wp^3+g_2\wp+g_3$ give (30).
For every $\alpha\in\C^\times$, the bijection
$\Lambda\to\alpha\Lambda$, $\ell\mapsto\alpha\ell$, with inverse
$m\mapsto m/\alpha$, gives
\[
 g_2(\alpha\Lambda)=\alpha^{-4}g_2(\Lambda),\qquad
 g_3(\alpha\Lambda)=\alpha^{-6}g_3(\Lambda).             \tag{31}
\]
The formula for $j$ is invariant under (31), because numerator and
denominator acquire the identical factor $\alpha^{-12}$.

For $\Lambda_i=\Z+\Z i$, multiplication by $i$ maps the lattice
bijectively to itself (its inverse is multiplication by $-i$).
Equation (31) gives $g_3(\Lambda_i)=-g_3(\Lambda_i)$, hence $g_3=0$.
Nonsingularity gives $g_2\ne0$ and therefore $j=1728$.
For $\Lambda_\zeta=\Z+\Z\zeta$, multiplication by $\zeta$ maps the
lattice bijectively to itself, since $\zeta^2=\zeta-1$; its inverse
is multiplication by $1-\zeta=\overline\zeta$.
Equation (31) and $\zeta^{-4}\ne1$ give $g_2=0$, so $g_3\ne0$ and
$j=0$.  The lattice generated by $1,\rho$ equals the one generated
by $1,\zeta$.  By (2), (19), (20), and (29), $h=0$ thus gives exactly
one of the two asserted values of $j$.

For the converse, the given nonsingular formula for $j$ gives
$j=0\Longrightarrow g_2=0$, $g_3\ne0$, and
$j=1728\Longrightarrow g_3=0$, $g_2\ne0$.
These algebraic equalities produce explicit automorphisms of the
original smooth projective cubic over $\C$:
\[
 \begin{array}{c|c|c|c}
  &\text{automorphism on the affine chart}&\text{inverse}&
        (f^*\omega,f^*\xi)\\ \hline
  g_2=0&(x,y)\mapsto(\mu x,y)&(x,y)\mapsto(\mu^{-1}x,y)
        &(\mu\omega,\mu^2\xi)\\
  g_3=0&(x,y)\mapsto(-x,iy)&(x,y)\mapsto(-x,-iy)
        &(i\omega,-i\xi)
 \end{array}                                                   \tag{32}
\]
Here $\mu=e^{2\pi i/3}$, and every map sends $O$ to $O$.
They are projective linear maps $[X:Y:Z]\mapsto[\mu X:Y:Z]$ and
$[X:Y:Z]\mapsto[-X:iY:Z]$, respectively, so their domains include
the point at infinity and the inverses are defined there too.
Using (18) for these degree-one isogenies, with $a=0$, gives
$h=\mu h$ and $h=-h$, respectively.  Both force $h=0$.
This proves the converse on the stated cubic without any
classification assumption about algebraic $j$-values.
The two directions prove Proposition~\ref{prop:h-zero}.

\section{An explicit isogeny and its scalar transport}

The rational margins in (23)--(28), the period inverse, the basis
inverse, and the isogeny determinant have been derived as exact
expressions. The following example makes the translation term in the
isogeny formula explicit.

Here is a nontrivial isogeny control that also tests the translation
term in (18).  Let
\[
 E_0:y^2=4x^3-4x,\quad E_1:Y^2=4X^3-44X-56,
 \quad X=x+\frac2{x-1},\quad
 Y=y\left(1-\frac2{(x-1)^2}\right).                    \tag{33}
\]
Substitution verifies the target equation identically.  This rational
map extends to the smooth projective curves and maps both $O$ and
$(1,0)$ to $O$.  At $(1,0)$, using $y$ as local parameter gives
$x-1=y^2/8+O(y^4)$, $X=16/y^2+O(1)$, and
$Y=-128/y^3+O(y^{-1})$, so the extension is explicit.
The function $X$ has a double pole at each of those two points and
no other pole.  Since the target coordinate $X$ has a double pole
only at $O$, the map has degree two.  It is a pointed morphism of
elliptic curves, hence an isogeny; its lift is linear by the compactness
argument used for (13).

On the common affine domain $x\ne1$, put $v=y/2$ and
$R=v/(x-1)$.  Direct differentiation gives
\[
 f^*(dX/Y)=dx/y=\omega,\qquad
 dR=\left(x-1-\frac2{x-1}\right)\omega,
 \qquad f^*(X\,dX/Y)=2\xi-\omega-dR.                   \tag{34}
\]
The last identity is an identity of meromorphic differentials on the
complete curve, and $R$ is a rational function, so its class is exact.
Thus $\lambda=1$, $a=-1$, $b=2$, and $\lambda b=2$.
The exact discriminants are $64$ and $512$, and
\[
 j(E_0)=1728,\quad h(E_0)=0,\qquad
 j(E_1)=287496,\quad h(E_1)=1.                          \tag{35}
\]
The inverse of the isogeny in (33) is understood as the fibers (14).
On affine coordinates those fibers are equivalently the solutions
on $E_0$ of
$x^2-(X+1)x+(X+2)=0$ together with the equation for $Y$ in (33),
with the two points above infinity supplied by the extension just
described.  At a zero of $1-2/(x-1)^2$, the equation for $Y$ is
interpreted together with the source cubic, rather than by division
by that zero; thus these affine branch-coordinate cases are included.
Equation (35) is an adverse check against deleting the $-a/\lambda$
term: that deletion would give $0$ in this exact example, while the
pullback computation (34) gives $1$.

The basis shear $r=s=t=1$ on $E_0$ gives $\omega'=\omega$,
$\xi'=\xi+\omega$ and $h'=-1$, with inverse $h=h'+1$.
This explicitly records how the zero coordinate changes under an
arbitrary adapted basis; Proposition~\ref{prop:h-zero} uses the
specified Weierstrass pair $\omega=dx/y$, $\xi=x\,dx/y$.
Singular triples $r=0$ or $s=0$ have zero determinant in (11).
The Fourier majorant at the deliberately out-of-domain value
$r=1/2$ is $C(1/2)=52$, so the tail bound used in (25) would fail
there; the reduction to (21) is a substantive part of the proof.
Finally, multiplication by an integer $m\ne0$ has
$(n,\lambda,a,b)=(m^2,m,0,m)$, and (18) returns $h'=h$ exactly.

The preceding arguments prove both quasi-period equalities, the scalar
Fourier identity, the adapted-basis formula, both isogeny identities,
and the full zero classification. An adapted basis has $rs\ne0$,
as proved by the inverse matrix after (12).

\endgroup

\subsection{Katz's opposite-line scalar: all signs and inverse maps}
\label{c3elliptic-v1:katz-comparison}

Katz's printed pp.~465--468 contain the second-kind comparison,
the normalized cup product, the Fourier formula, and the whole proof
of Lemma~1.3.6 through equation~(1.3.10).
Write \(\eta^{K}\) for his differential and \(\kappa_i\) for his
periods of that differential. His definitions (1.2.3)--(1.2.4), p.~465,
give the exact dictionary
\[
 \eta^{K}=\xi=x\,dx/y,
 \qquad \kappa_i=\zeta(z)-\zeta(z+\omega_i)=-\eta_i,
 \qquad \eta_i=-\kappa_i.                              \tag{K1}
\]
The differential map is the identity; the period-coordinate map is
minus the identity and is its own inverse. His matrix with forms as
rows is \(P_E^{\mathsf T}\); transposition is the inverse conversion
to the period matrix with cycles as rows used in (1).

In Katz's (1.3.4), write the coordinates of the fixed antiholomorphic
class as \(a_K,b_K\), to keep them apart from the isogeny coefficients:
\[
 [d\overline z]=a_K\omega+b_K\eta^{K}.
\]
Equation (4) determines both coordinates, not only their ratio:
\[
 a_K=-\frac A\pi h,\qquad b_K=-\frac A\pi\ne0,
 \qquad \frac{a_K}{b_K}=h.
 \tag{K2}
\]
The affine chart on the projective line of cohomology classes is the
bijection
\[
 \C\longrightarrow\mathbb P(V_E)\setminus\{\C\omega\},
 \quad z\longmapsto\C(\xi+z\omega),
 \qquad \C(u\omega+v\xi)\longmapsto u/v\quad(v\ne0).
\]
The latter expression is unchanged by a common nonzero rescaling of
\(u,v\). Katz's Lemma~1.3.6 states that its coordinate for the
antiholomorphic line is \(-S/12\). Hence the comparison and its inverse
on all of \(\C\) are
\[
 h=-\frac1{12}S,
 \qquad S=-12h,
 \qquad a_K=\frac{AS}{12\pi},\quad b_K=-\frac A\pi.
 \tag{K3}
\]
This gives exactly the scalar described in the original period proof
\cite[Lemma~1.3.6, (1.3.7) and (1.3.10)]{C3EllipticKatz1976}.

Katz uses the ordered Eisenstein sum \(A_2(\omega_1,\omega_2)\) in
(1.2.9). Its order of summation is retained in this comparison.
His equations (1.2.10) and (K1) give
\(\eta_1=\omega_1A_2(\omega_1,\omega_2)\).
His Fourier formula (1.2.13), p.~466, reads
\(A_2(2\pi i,2\pi i\tau)=-E_2(\tau)/12\).
For \(\alpha=2\pi i/\omega_1\ne0\), the map
\((\omega_1,\omega_2)\mapsto(\alpha\omega_1,\alpha\omega_2)\)
has inverse multiplication by \(\alpha^{-1}\), and termwise scaling
in that same ordered sum gives
\[
 A_2(\alpha\omega_1,\alpha\omega_2)
       =\alpha^{-2}A_2(\omega_1,\omega_2),
 \qquad
 A_2(\omega_1,\omega_2)=\frac{\pi^2}{3\omega_1^2}E_2(\tau),
 \qquad
 E_2(\tau)=\frac{3\omega_1^2}{\pi^2}A_2(\omega_1,\omega_2).
 \tag{K4}
\]
The normalization and its inverse are thus fully specified. This
also relates the complete zeta derivation above to Katz's stated
Fourier convention without changing the order of his double sum.

\subsubsection{The cup-product calculation behind the degree formula}

The real torus map and its inverse are
\[
 \mathbb R^2/\mathbb Z^2\longrightarrow\C/\Lambda,
 \quad(s,t)\longmapsto[s\omega_1+t\omega_2],
\]
\[
 s=\frac{z\overline\omega_2-\overline z\omega_2}{D},
 \qquad
 t=\frac{\omega_1\overline z-\overline\omega_1z}{D}
 \pmod{\mathbb Z},\qquad D=-2iA\ne0.                  \tag{K5}
\]
Both quotients are real. Changing \(z\) by a lattice vector changes
\((s,t)\) by its integer coordinates. The displayed map preserves
the chosen orientation because its real determinant is \(A>0\).
Closed one-forms with period columns \(p,q\) have representatives
\(p_1ds+p_2dt\) and \(q_1ds+q_2dt\). Their exterior product
integrates to \(p_1q_2-p_2q_1\). Katz's normalization (1.2.6), p.~465,
therefore has the exact realization
\[
 Q_E(P_E^{-1}p,P_E^{-1}q)
   =\frac{p_1q_2-p_2q_1}{2\pi i},\qquad
 P_E^{\mathsf T}JP_E=(2\pi i)J,
 \quad J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.          \tag{K6}
\]
In particular \(Q_E(\omega,\xi)=1\). For the isogeny and adapted-basis
matrices of the literal proposition,
\[
 C^{\mathsf T}JC=(\lambda b)J,
 \qquad B^{\mathsf T}JB=(rs)J.                         \tag{K7}
\]
The covering degree of (13) is the positive lattice index \(n\),
so pullback multiplies (K6) by \(n\). Equations (16) and (K7) thus
realize exactly the original proof's normalized-cup-product argument
and give \(\lambda b=n\).
The equation change \((x,y)\mapsto(u^2x,u^3y)\), \(u\ne0\),
has inverse \((X,Y)\mapsto(u^{-2}X,u^{-3}Y)\) and pullbacks
\((\omega',\xi')=(u^{-1}\omega,u\xi)\). Its product \(rs=1\)
explains the source's unchanged normalization for Weierstrass pairs.
For every other adapted-basis triple, (K7) gives its actual product.
The domain \(rs\ne0\) is precisely the determinant domain of a basis.

\subsection{Sebbar--Besrour's full zero lemma and the exact transport}
\label{c3elliptic-v1:zero-comparison}

The cited version is
\emph{Zeros of Katz's \(p\)-adic Eisenstein series \(E_2\):
Hypergeometric congruences and isogenies},
arXiv:2611.14502v1, 10 November 2026, by Abdellah Sebbar and
Khalil Besrour. The whole Lemma~8.1 and its proof occupy pp.~25--26.
That lemma states exactly the two \(\mathrm{SL}_2(\mathbb Z)\)-orbits
of zeros of the complex function \(E_2^*\) used here
\cite[Lemma~8.1, pp.~25--26]{C3EllipticSebbarBesrour2026}.
The subsequent theorem on ordinary CM curves and its preliminary
dependencies supply the surrounding context; the present comparison
uses the complete complex lemma just identified.

The scalar transport is multiplication by a nonzero number, with its
inverse specified for every period basis:
\[
 E_2^*(\tau)\longmapsto
 h=\frac{\pi^2}{3\omega_1^2}E_2^*(\tau),
 \qquad
 h\longmapsto E_2^*(\tau)=\frac{3\omega_1^2}{\pi^2}h,
 \quad\omega_1\in\C^\times,\ \tau\in\mathfrak H.       \tag{Z1}
\]
It identifies the two vanishing conditions exactly. The modular
basis map (19), with its displayed inverse, carries this equivalence
through every oriented lattice basis.

Sebbar--Besrour and the original period proof use
\(S_3(r)=\sum_{n\ge1}n^3r^n\). The complete retained proof uses
\(C(r)=\sum_{n\ge1}n^3r^{n-1}\). The comparison, including its domain
and inverse, is
\[
 S_3(r)=rC(r),\qquad C(r)=S_3(r)/r,
 \qquad 0<r<1.                                       \tag{Z2}
\]
There is no division by zero on the domain \(r=e^{-2\pi y}\) with
finite \(y>0\). At the limiting cusp, the series values are
\(S_3(0)=0\), \(C(0)=1\), and the proof separately evaluates
\(E_2^*\) to the limiting value \(1\).

For the vertical-boundary function \(V\), the common estimate is
\[
 y^2V'(y)\ge\frac3\pi-48\pi y^2S_3(e^{-2\pi y}).       \tag{Z3}
\]
The human proof and the original period text use the decreasing
functions \(y^2e^{-2\pi ny}\) for \(y\ge\sqrt3/2\), and obtain
\[
 y^2V'(y)\ge\frac3\pi-36\pi S_3(e^{-\pi\sqrt3})
 >\frac3\pi-36\pi S_3(1/200)
 >\frac3\pi-\frac\pi5
 =\frac{15-\pi^2}{5\pi}>0.                            \tag{Z4}
\]
Their exact rational estimate is \(S_3(1/200)<1/180\).
The original period text also supplies a 25-term exponential
certificate for \(e^{\pi\sqrt3}>200\); the exact controls verify
that certificate. The inequality \(\pi^2<15\) follows, for example,
from the alternating-arctangent upper bound
\(\pi<4(1-1/3+1/5)=52/15\), whose square is less than \(15\).
The retained proof instead controls the ratio in (28). Its coordinate
changes are \(t=\pi y\), \(r=e^{-2t}\), with inverses
\(y=t/\pi\) and \(t=-\log r/2\) on
\(t\ge\pi\sqrt3/2\), \(0<r\le e^{-\pi\sqrt3}\).
Together with (Z2), these exact changes identify the derivative being
estimated in both proofs. The two bounds are both strict on the
whole required ray. The imaginary-part sign, the imaginary axis,
the circular boundary, both vertical endpoints and their translation
identification are all retained in the complete proof above.

The passage from the orbit statement to \(j\) is realized by the
lattice sums (30)--(31). Multiplication by \(i\) on
\(\mathbb Z+\mathbb Zi\), with inverse \(-i\), gives \(g_3=0\).
Multiplication by \(\zeta\) on \(\mathbb Z+\mathbb Z\zeta\), with
inverse \(1-\zeta\), gives \(g_2=0\). Therefore the zero-orbit map is
\[
 [i]\longmapsto1728,\qquad [\rho]=[\zeta]\longmapsto0.
 \tag{Z5}
\]
An explicit inverse on these two classes is supplied by the curves
\[
 1728\longmapsto[y^2=4x^3-4x],\qquad
 0\longmapsto[y^2=4x^3-4].                              \tag{Z6}
\]
Here the brackets in (Z6) denote complex isomorphism classes. The
conversion between a period-ratio orbit and a cubic class is the
uniformization \(U_\Lambda\), with the Abel-integral inverse printed
above. For the equation scaling used next, (12) gives
\(h'=u^2h\), with inverse \(h=u^{-2}h'\); hence it preserves the
vanishing condition. To verify the
inverse throughout these two fibers, the nonsingular \(j\)-formula
gives respectively \(g_3=0,g_2\ne0\) and \(g_2=0,g_3\ne0\).
Choose \(u\ne0\) with \(u^4g_2=4\) in the first fiber, and
with \(u^6g_3=4\) in the second. The maps
\((x,y)\mapsto(u^2x,u^3y)\), with inverses
\((X,Y)\mapsto(u^{-2}X,u^{-3}Y)\), give exactly the representatives
in (Z6), including infinity. Different root choices are related by
the corresponding explicitly invertible scalings. The automorphisms
(32) show directly that the original curve has \(h=0\) in each case.
Applying (Z1) and Lemma~8.1 to the two representatives in (Z6),
their period ratios lie in the two listed orbits; the already computed
\(j\)-values select \([i]\) and \([\rho]\), respectively. This
verifies both inverse identities after the stated uniformization.
Thus (Z1) and (Z5)--(Z6) supply both directions of the exact transport
of Sebbar--Besrour's complex zero-locus lemma to the literal proposition.

\subsection{Domains of the coordinate changes}

All coordinate changes here are defined on the domains of the
specified objects: \(A>0\), \(\omega_1\ne0\), \(rs\ne0\) for an
adapted basis, and \(n>0,\lambda\ne0\) for an isogeny. The
nonvanishing discriminant is part of the original curve definition.
The square-curve shear \(h'=h-1\) and its inverse \(h=h'+1\)
record the exact effect of changing the second de Rham basis vector.
The degree-two map (33)--(35) records the exact contribution of
\(-a/\lambda\), taking \(h=0\) to \(h'=1\).
The analytic proof gives the zero classification at every point of its domain.

\subsection{Methods, their exact transports, and the correction term}
\label{c3elliptic-v1:method-transports}

\paragraph{Period coordinates and the cup product.}
The proof of Proposition~\ref{c3elliptic-v1:prop:h-formula} uses the
period-coordinate calculation of the antiholomorphic line and the
normalized alternating pairing treated by Nicholas M. Katz
\cite[(1.2.3)--(1.2.6), p.~465; (1.3.3)--(1.3.10), pp.~467--468]{C3EllipticKatz1976}.
The maps (K1)--(K4) identify his differential, periods and slope with
the specified pair here, including the inverse sign and scalar maps.
The determinant identity (16) implements the pairing by an oriented
lattice covering: its index is \(n>0\), and taking determinants gives
\(\lambda b=n\). Thus the cup-product method has both its normalization
and its covering-degree requirement verified on the actual isogeny.
The precedent for the line and pairing is Katz's calculation cited above.

\paragraph{The residue and partial-fraction method in the Fourier calculation.}
The contour argument preceding (6) is an instance of the residue
method for partial fractions developed by E.~T. Whittaker and
G.~N. Watson \cite[\S7.4, pp.~134--136]{C3EllipticWhittakerWatson1920}.
Their note on p.~134 attributes the earlier method to Mittag-Leffler;
the source used here for the argument is their complete exposition.
Here is the exact specialization and contour comparison.
Put \(f(v)=\pi\cot(\pi v)-1/v\), extended at zero by \(f(0)=0\).
Its poles are the nonzero integers and each residue is one.
On \(|v|=R_N=N+1/2\), the distance from every integer is at least
\(1/2\). For \(|\operatorname{Im}v|\ge1\),
\(|\cot(\pi v)|\le\coth\pi\). On the remaining part of the circle,
translation of the real part into \([-1/2,1/2]\) places the argument
in a fixed compact set avoiding the poles. Thus \(f\) is bounded
on all these circles by one constant independent of \(N\).
The residue expansion in the cited argument therefore gives
\[
 f(w)=\sum_{m\in\mathbb Z\setminus\{0\}}
       \left(\frac1{w-m}+\frac1m\right),\qquad
 w\notin\mathbb Z,                                   \tag{M1}
\]
with terms paired at \(m\) and \(-m\). Their sum is exactly
\(1/(w-m)+1/(w+m)\), so (M1) is the cotangent identity used in (6).
The remainder bound in that residue argument is uniform on every
compact set of allowed \(w\); termwise differentiation gives the
cosecant-square identity used in the next step.

The two-pole kernel in the printed square-contour calculation is
related to the two Cauchy kernels by
\[
 \frac1{v^2-w^2}
 =\frac1{2w}\left(\frac1{v-w}-\frac1{v+w}\right),
 \qquad w\notin\mathbb Z.                            \tag{M2}
\]
Multiplication by \(2w\) recovers their difference. To compare the
contours, choose \(R_N>|w|\) and define, for \(0\le s\le1\),
\[
 H_s(R_Ne^{i\theta})=
 R_N\left(1-s+
 \frac{s}{\max(|\cos\theta|,|\sin\theta|)}\right)e^{i\theta}.
                                                               \tag{M3}
\]
Every \(H_s\) has the inverse \(z\mapsto R_Nz/|z|\) on its image.
Its first image is the circle and its last image is the boundary of
the square used above. The radius stays at least \(R_N\); on the real
axis it stays exactly \(R_N\). Consequently no integer pole crosses
the contour, and both poles \(w,-w\) remain inside. The residue
integrals are equal throughout this comparison. The change between
arguments \(z\) and \(w\) in the trigonometric formulas is
\(z=\pi w\), with inverse \(w=z/\pi\).

The subsequent grouping of the zeta series is justified by the
\(O_K(|\ell|^{-3})\) bound already proved above. Pairing the rows
\(n\) and \(-n\), and then using the absolutely convergent Lambert
series, gives the Fourier identity. Katz's ordered lattice sum and
Fourier convention are identified with it by (K5)--(K6)
\cite[(1.2.7)--(1.2.13), p.~466]{C3EllipticKatz1976}.
The comparison retains the order of the conditionally convergent
lattice sum; it does not replace that order by an arbitrary permutation.

\paragraph{The first harmonic and the two boundary derivatives.}
The proof of Proposition~\ref{c3elliptic-v1:prop:h-zero} reproduces
the strategy of Abdellah Sebbar and Khalil Besrour: reduction to the
closed modular domain, domination by the first Fourier harmonic,
reflection, and monotonicity on the imaginary axis and the vertical
boundaries \cite[Lemma~8.1 and its proof, pp.~25--26]{C3EllipticSebbarBesrour2026}.
The displayed argument identifies that method precedent through
the coordinate transports and bounds below.

The exact transport of the majorants is \(S_3(r)=rC(r)\), with
inverse \(C(r)=S_3(r)/r\) for \(r>0\), as proved in (Z2).
All actual points of the upper half-plane have \(r=e^{-2\pi y}>0\).
On the closed domain, the proof supplies \(r<1/140\) and
\(C(r)<11/10\); these are sufficient for both the strict first-harmonic
bound (25) and the derivative ratio (28). The human proof uses
\(r<1/200\) and \(S_3(1/200)<1/180\); (Z2)--(Z4) compare the
same derivative with both bounds. The substitution \(t=\pi y\)
has inverse \(y=t/\pi\), and \(r=e^{-2t}\) has inverse
\(t=-\log r/2\) on the stated positive interval.
At the cusp limit, division by \(r\) is replaced by the actual
values \(S_3(0)=0\), \(C(0)=1\) and \(E_2^*\to1\).
The period multiplier in (Z1) is nonzero, and (Z5)--(Z6) give both
directions of the passage from the two modular orbits to the two
complex cubic classes. Thus the method's domain, strictness and
endpoint requirements all hold for the literal zero-locus assertion.

\paragraph{V\'elu's quotient method in the degree-two control.}
The map (33) is an instance of Jacques V\'elu's quotient construction
\cite[\S\S2--3, (7)--(11) and Remark~2, English translation
pp.~2--4]{C3EllipticVelu1971}; the translation consulted is by
Alexandru Ghitza. Joseph H. Silverman prints the degree-two example
with the inverse sign on the second coordinate
\cite[Example~III.4.5, p.~70]{C3EllipticSilverman2009}.
The following coordinate maps account for that sign and for every
translation used in the control.
On \(E_0\), put \(u=x-1\), \(v=y/2\), with inverse
\(x=u+1\), \(y=2v\). Then
\[
 v^2=u^3+3u^2+2u,\qquad F=\{O,(0,0)\}.
\]
Here Silverman's coefficients are \(a_{\rm Sil}=3\),
\(b_{\rm Sil}=2\). The characteristic is zero,
\(b_{\rm Sil}\ne0\), and
\(a_{\rm Sil}^2-4b_{\rm Sil}=1\ne0\), exactly the requirements
of the cited degree-two example. These are coefficient coordinates,
with the explicit substitution \(a_{\rm Sil}=3,b_{\rm Sil}=2\). In V\'elu's notation the kernel contribution has
\(t_T=2\), \(u_T=0\), \(t=2\), \(w=0\), \(b_2=12\).
His formulas give
\begin{align*}
 \nu(u,v)&=(X_\nu,Y_\nu)
       =\bigl(u+2/u,\ v(1-2/u^2)\bigr),\\
 Y_\nu^2&=X_\nu^3+3X_\nu^2-8X_\nu-24.
                                                               \tag{M4}
\end{align*}
The bijection \((X_\nu,Y_\nu)\mapsto(U,V)=(X_\nu+3,Y_\nu)\),
with inverse \((U,V)\mapsto(U-3,V)\), gives
\[
 q(u,v)=(u+3+2/u,\ v(1-2/u^2)),\qquad
 V^2=U^3-6U^2+U.                                    \tag{M5}
\]
Finally \((U,V)\mapsto(X,Y)=(U-2,2V)\), with inverse
\((X,Y)\mapsto(X+2,Y/2)\), gives exactly (33), including its
target cubic. These affine changes extend to projective linear
changes fixing infinity. The isogeny extends at \(u=0\) and at
infinity by the expansions printed after (33); its full inverse
fibers are (14), with the explicit quadratic description following
(35). No division by a vanishing second-coordinate factor is needed.

Silverman's displayed map is \(\phi=Jq\), where
\[
 J(U,V)=(U,-V)=J^{-1}(U,V).                           \tag{M6}
\]
Thus \(q^*(dU/(2V))=du/(2v)\), while
\(\phi^*(dU/(2V))=-du/(2v)\). The inverse sign changes all
entries of the cohomology matrix together. In the coordinates of
(34), \((\lambda,a,b)=(1,-1,2)\) becomes \((-1,1,-2)\);
both give \(\lambda b=2\) and the identical affine scalar map
\(h'=2h+1\). Its inverse on scalar coordinates is
\(h=(h'-1)/2\), while the isogeny's inverse remains its full fiber.
The rational primitive in (34) is exactly \(v/u\), since
\[
 d(v/u)=(u-2/u)\,du/(2v).
                                                               \tag{M7}
\]
This proves the stated method comparison and the contribution of
the translation term to the adverse example.

\endgroup
\space

\section[CM scalars and periods after Katz, Masser and Chudnovsky]{Algebraic CM scalars and period fields of transcendence degree two, after Katz, Masser and Chudnovsky}
\label{c3elliptic-v1:cm-section}
\begingroup
\let\Qb\relax\let\C\relax\let\dR\relax\let\trdeg\relax
\let\End\relax\let\Gal\relax\let\PP\relax
\newcommand{\Qb}{\overline{\mathbf Q}}
\newcommand{\C}{\mathbf C}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\PP}{\mathcal P}
\newtheorem*{CMIEntree}{Theorem}
\let\entree\CMIEntree\let\endentree\endCMIEntree
\let\CMIOriginalSubsection\subsection
\let\CMIOriginalSubsubsection\subsubsection
\let\CMIOriginalLabel\label
\let\CMIOriginalRef\ref
\let\CMIOriginalPageref\pageref
\def\CMIRawProposition{prop:cm-h}
\def\CMIRawProof{proof:cm-h-executed}
\renewcommand{\label}[1]{%
  \CMIOriginalLabel{c3elliptic-cm-v1:#1}%
  \def\CMICurrentRawLabel{#1}%
  \ifx\CMICurrentRawLabel\CMIRawProposition
    \begingroup\let\label\CMIOriginalLabel
    \label{c3elliptic-v1:prop:cm-h}\endgroup%
  \fi
  \ifx\CMICurrentRawLabel\CMIRawProof
    \begingroup\let\label\CMIOriginalLabel
    \label{c3elliptic-v1:proof:cm-h}\endgroup%
    \begingroup\let\label\CMIOriginalLabel
    \label{c3elliptic-v1:prop:cm-h:proof}\endgroup%
  \fi
}
\renewcommand{\ref}[1]{\CMIOriginalRef{c3elliptic-cm-v1:#1}}
\renewcommand{\pageref}[1]{\CMIOriginalPageref{c3elliptic-cm-v1:#1}}
\newcount\CMISectionIndex
\CMISectionIndex=0
\RenewDocumentCommand{\section}{s m}{%
  \IfBooleanTF{#1}{\CMIOriginalSubsection*{#2}}{%
    \advance\CMISectionIndex by 1
    \CMIOriginalSubsection{#2}%
    \edef\CMICurrentSectionLabel{part:\the\CMISectionIndex}%
    \expandafter\label\expandafter{\CMICurrentSectionLabel}%
  }%
}
\let\subsection\CMIOriginalSubsubsection
\paragraph{Abstract.}
The scalar defining the opposite line of a CM elliptic curve lies in the
algebraic field of its Weierstrass model, and the field of its periods and
quasi-periods has transcendence degree two over the algebraic numbers.
For \(y^2=4x^3-30x-28\), the scalar is \(1/2\) and the modular invariant
is \(8000\). Katz's opposite-line projector, Masser's scalar formula and
table, and Chudnovsky's independence theorem supply the inputs from the literature.
We give algebraic endomorphisms, descent to the model field, and a
degree-two isogeny whose pullback computes the example. Explicit inverse
maps identify the field of four period generators with the field generated
by one period and \(\pi\). The source comparisons specify every domain,
including the vanishing-invariant cases, and carry coefficient and sign
corrections through the conclusions. V\'elu's isogeny formulas, Silverman's
quotient construction, Bertrand's period argument and Nesterenko's
alternative transcendence input are compared at their precise places of
use.

\label{sec:cm-reader}
Chudnovsky's Theorem 1 and Corollary 2, p.~343,
give the transcendence assertions\cite{C3EllipticCMChudnovsky1980}.
The rationality and numerical value are related to Masser's Theorem A1
and table, pp.~114 and 121\cite{C3EllipticCMMasser1975}, by the explicit
inverse maps below. Katz's Lemma 4.0.7, p.~501\cite{C3EllipticKatz1976},
gives the opposite-line projector over a field defining the endomorphisms.
We supply descent to the model field, including the case in which it
does not contain the CM field.

\paragraph{Conventions and statement.}
Let $E/k$ have equation
\[
 y^2=4x^3-g_2x-g_3,\qquad \omega=dx/y,\qquad \xi=x\,dx/y,
\]
where $k\subset\C$ is algebraic and $g_2^3-27g_3^2\ne0$. The classes $\omega,\xi$ form a
basis of $H^1_{\dR}(E/k)$. Choose an oriented period basis $\omega_1,\omega_2$, put
$\tau=\omega_2/\omega_1\in\mathfrak H$, and write $\eta_1,\eta_2$ for the quasi-periods of the Weierstrass
zeta function. Thus the periods of $\xi$ are $-\eta_i$ and
\[
 \eta_1\omega_2-\eta_2\omega_1=2\pi i.
\]
Define $h$ by $H^{0,1}_{\dR}=\C(\xi+h\omega)$.

\begin{proposition}\label{prop:cm-h}
If $E$ has complex multiplication, then $h\in k$. For
\[
                 E:y^2=4x^3-30x-28
\]
one has $j(E)=8000$ and $h=1/2$. For every algebraic CM elliptic curve,
\[
 \Qb(\omega_1,\omega_2,\eta_1,\eta_2)=\Qb(\omega_1,\pi),
 \qquad \trdeg_{\Qb}\Qb(\omega_1,\pi)=2.
\]
\end{proposition}
\sourcecredit{Masser supplies rationality and the tabulated CM value, \citet[Theorem~A1, p.~114, and table, p.~121]{C3EllipticCMMasser1975}; Katz supplies the CM eigenspace method, \citet[Lemma~4.0.7]{C3EllipticKatz1976}; Chudnovsky supplies the transcendence-degree conclusion, \citet[Corollary~2, p.~343]{C3EllipticCMChudnovsky1980}.}

\paragraph{Relation to the literature.}
Masser's Theorem A1 gives rationality through \(\Psi=(g_2/g_3)h\) on \(g_2g_3\ne0\);
explicit automorphisms cover the remaining invariant-zero cases.
The value \(1/2\) follows from Masser's table after an explicit
identification of the period lattice. Independence of a CM period and
\(\pi\) is Chudnovsky's Corollary 2.
Katz's Lemmas 1.3.6 and 4.0.7 supply the slope and eigenspace methods
\cite{C3EllipticKatz1976}. The finite-kernel quotient follows the
invariant-field construction in Silverman's proof of III.4.12
\cite{C3EllipticSilverman2009}, with the author's correction of the
Hurwitz formula\cite{C3EllipticSilvermanErrata2015}. The explicit
two-isogeny is compared through inverse maps with V\'elu's formulas
\cite{C3EllipticVelu1971} and Silverman's Example III.4.5.
The deduction of independence of a period and \(\pi\) from the CM
relations and Chudnovsky's theorem follows Bertrand's strategy in
\S4, (11)--(12)\cite{C3EllipticCMBertrand1975_1976}.

\clearpage
\section*{Proof}
\phantomsection\label{proof:cm-h-executed}

\paragraph{Data.}
We use the model and conventions of the proposition:
\[
 E/k:\quad y^2=4x^3-g_2x-g_3,\qquad
 \omega=\frac{dx}{y},\qquad \xi=x\frac{dx}{y},\qquad
 \Delta=g_2^3-27g_3^2\ne0.
\]
The field \(k\subset\C\) is algebraic over \(\mathbf Q\), with its embedding
fixed. The periods are oriented, \(\tau=\omega_2/\omega_1\in\mathfrak H\), the periods of \(\xi\)
are \(-\eta_i\), and
\[
 \eta_1\omega_2-\eta_2\omega_1=2\pi i.
\]
The classes \(\omega,\xi\) form the specified de Rham basis. A meromorphic
differential of the second kind represents a de Rham class; the
differential of a rational function represents zero.

\section{The comparison map and the opposite line}

\paragraph{Katz's slope calculation.}
Katz, (1.3.4)--(1.3.10), pp.~467--468\cite{C3EllipticKatz1976}, writes
the antiholomorphic class in the basis \(\omega,\eta\), with \(\eta=x\,dx/y\), and
computes its slope by period determinants. Here \(\eta=\xi\). The identity
on the two differentials is a basis isomorphism with identity inverse.
On the chart of lines transverse to \(\C\omega\), the maps
\[
 h\longmapsto\C(h\omega+\xi),\qquad
 \C(a\omega+b\xi)\longmapsto a/b\quad(b\ne0)
\]
are inverse because the second generator equals \(b((a/b)\omega+\xi)\). Katz's
determinants and the inverse matrix below therefore compute the same
coefficient: \(S=-12h\), with inverse \(h=-S/12\). Nonvanishing of
\(b\) follows below from \(\operatorname{Im}\tau>0\). The factor in the printed
formula (1.3.2) is examined after (C4), using the correct (1.3.10).

For cycles \(\gamma_1,\gamma_2\) giving the chosen periods, the comparison map in
the specified bases is
\[
 \PP:H^1_{\dR}(E/\C)\longrightarrow\C^2,\qquad
 a\omega+b\xi\longmapsto
 \begin{pmatrix}a\omega_1-b\eta_1\\a\omega_2-b\eta_2\end{pmatrix}.
\]
Its determinant is \(2\pi i\), and its inverse is
\[
 \PP^{-1}\begin{pmatrix}v_1\\v_2\end{pmatrix}
 =\frac{-\eta_2v_1+\eta_1v_2}{2\pi i}\,\omega
  +\frac{-\omega_2v_1+\omega_1v_2}{2\pi i}\,\xi.
 \tag{1}
\]
The line \(H^{0,1}\) corresponds to \(\C(\overline{\omega_1},\overline{\omega_2})^{\mathsf t}\), since the antiholomorphic
form \(\overline\omega\) has exactly these integrals. The coefficient of
\(\xi\) in its inverse image is
\[
 \frac{\omega_1\overline{\omega_2}-\omega_2\overline{\omega_1}}{2\pi i}
 =\frac{|\omega_1|^2(\overline\tau-\tau)}{2\pi i}\ne0.
\]
The scalar in the proposition is therefore defined and unique.
Formula (1) gives
\[
 h=\frac{\eta_1\overline{\omega_2}-\eta_2\overline{\omega_1}}
          {\omega_1\overline{\omega_2}-\omega_2\overline{\omega_1}}
  =\frac{\eta_2-\overline\tau\eta_1}{(\tau-\overline\tau)\omega_1}.
 \tag{2}
\]
Both expressions retain \(-\eta_i\) as the periods of \(\xi\).
Combining (2) with Legendre's relation gives
\[
 \boxed{\quad
 \eta_1=h\omega_1+\frac{2\pi i}{(\tau-\overline\tau)\omega_1},\qquad
 \eta_2=h\tau\omega_1+
                \frac{2\pi i\overline\tau}{(\tau-\overline\tau)\omega_1}.
 \quad} \tag{3}
\]
Indeed, \(\eta_2=\tau\eta_1-2\pi i/\omega_1\); substitute this first in (2), and then use the same
identity to obtain the second expression.

\section{Algebraicity of endomorphisms and descent of \(h\)}

\subsection{The multiplier and its quadratic field}
The uniformization associated with the chosen differential is
\[
 \C/\Lambda\longrightarrow E(\C),\qquad
 z\longmapsto\bigl(\wp_\Lambda(z),\wp'_\Lambda(z)\bigr),\qquad
 \Lambda=\mathbf Z\omega_1+\mathbf Z\omega_2.
 \tag{4}
\]
It sends \(0\) to infinity and pulls \(\omega\) back to \(dz\).
Its fibers on \(\C\) are the cosets modulo \(\Lambda\). An
origin-preserving endomorphism lifts uniquely to \(z\mapsto\alpha z\), with
\(\alpha\Lambda\subset\Lambda\). Consequently two endomorphisms with the same \(\alpha\)
are equal.

Complex multiplication supplies an endomorphism \(f\) with
non-real multiplier \(\alpha\). Write
\[
 \alpha\omega_1=a\omega_1+b\omega_2,\qquad
 \alpha\omega_2=c\omega_1+d\omega_2,\qquad a,b,c,d\in\mathbf Z.
\]
Then \(\alpha\) satisfies
\[
 X^2-(a+d)X+(ad-bc)=0.
\]
The roots are \(\alpha,\overline\alpha\) and are distinct because \(\alpha\) is non-real.
In particular,
\[
 K=\mathbf Q(\alpha)\subset\Qb\subset\C,\qquad
 t=\alpha+\overline\alpha=a+d\in\mathbf Z.
 \tag{5}
\]
The coefficient \(b\) is nonzero: \(b=0\) would imply \(\alpha=a\).
Thus
\[
 \tau=\frac{\alpha-a}{b}\in K
 \tag{6}
\]
proves that the chosen period ratio is algebraic, without a basis change.

\subsection{Definition of the endomorphism over \(\Qb\)}

\paragraph{Silverman's invariant-field quotient.}
Silverman's proof of III.4.12, pp.~74--75, constructs the invariant
field, counts translation fibers, proves unramifiedness and applies
Hurwitz\cite{C3EllipticSilverman2009}. In his notation take \(\overline K=\Qb\)
and \(\Phi=G\), so that both invariant subfields are \(L=\Qb(E)^G\). For
Silverman's quotient \(q_S:E\to C_S\) and the quotient \(q_G:E\to E_G\) below, the
function-field maps of the isomorphism \(\theta:C_S\to E_G\) and its inverse are
\[
 \theta^*=(q_S^*)^{-1}q_G^*,\qquad
 (\theta^{-1})^*=(q_G^*)^{-1}q_S^*.
\]
Their compositions are identities. Smooth projective curves turn these
function-field isomorphisms into everywhere defined isomorphisms of
curves. They satisfy \(q_G=\theta q_S\), send \(q_S(O)\) to \(q_G(O)\), and preserve
each fiber \(P+G\).

The characteristic is zero, \(G\) is finite, its points are
algebraic by the argument below, and its nonidentity translations have
no fixed points. A fiber over \(Q\) contains the \(|G|\) distinct
points \(P+T\), \(T\in G\). The sum of the ramification indices is
\(\deg q_G=|G|\); each of the \(|G|\) indices is therefore one. The quotient
is unramified. With \(n=|G|>0\), Hurwitz gives
\[
 2g(E)-2=n\bigl(2g(E_G)-2\bigr),\qquad
 0=n\bigl(2g(E_G)-2\bigr),\qquad g(E_G)=1.
\]
The 2009 printing has \(n(g(E_G)-2)\) instead of \(n(2g(E_G)-2)\) on p.~75.
Silverman's 2015 \emph{Errata}, p.~6, correct this factor and the
reference to II.5.9\cite{C3EllipticSilvermanErrata2015}.
The corrected calculation gives the genus needed for the short model
and the factorization \(f=\psi q_G\), hence algebraicity of \(f\),
the matrix (8), and descent (11).

Here are the details, including zero invariants. The kernel \(G=\ker f\)
is finite. The finite group \(G\) is annihilated by its order, so
\(G\subset E[|G|]\). Multiplication equations are defined over \(\Qb\); their
finite fibers over the origin have coordinates in \(\Qb\). Thus
\(G\subset E(\Qb)\).

Translations by \(G\) act on \(\Qb(E)\). Their invariant subfield
\(\Qb(E)^G\) defines a smooth projective curve \(E_G/\Qb\), and the field
inclusion defines
\[
 q_G:E\longrightarrow E_G,\qquad
 q_G^{-1}(q_G(P))=P+G,\qquad\deg q_G=|G|.
\]
The quotient is unramified because nonidentity translations have no
fixed points; Riemann--Hurwitz gives genus one. Choose \(q_G(O)\) as
origin. The map \(f\) factors as \(f=\psi\circ q_G\), where \(\psi:(E_G)_\C\to E_\C\) is the
induced origin-preserving isomorphism. Equivalently, (4) identifies it
with the isomorphism between lattice quotients having the same fibers.

Choose a short model of \(E_G\) over \(\Qb\),
\(Y^2=4X^3-G_2X-G_3\). Every origin-preserving isomorphism between the two short
models has the form
\[
 \psi(X,Y)=(u^2X,u^3Y),\qquad
 \psi^{-1}(x,y)=(u^{-2}x,u^{-3}y),\qquad u\in\C^\times.
 \tag{7}
\]
Indeed, the spaces of functions with bounded pole order at the origin
first give \(x=A X+B\) and \(y=C Y+D X+F\). Commutation of \(\psi\) with the
group involution \([-1]\) forces \(D=F=0\). The coefficient of
\(X^2\) forces \(B=0\), and then \(C^2=A^3\). Setting \(u=C/A\) gives
(7). Substitution yields
\[
 g_2=u^4G_2,\qquad g_3=u^6G_3.
\]
At least one of \(G_2,G_3\) is nonzero by smoothness. One of these
equations makes \(u\) algebraic over \(\Qb\), hence \(u\in\Qb\).
This includes \(G_2=0\) and \(G_3=0\). Therefore \(\psi\), and then
\(f\), is defined over \(\Qb\).

\subsection{The matrix and the eigenline}

\paragraph{Katz's eigenspace argument.}
Katz's Lemma 4.0.7, p.~501, uses compatibility of comparison with a CM
endomorphism, identifies the actions \(\alpha,\overline\alpha\) on the two lines, and
writes their rational projector\cite{C3EllipticKatz1976}. Here it is
\[
 \frac{f^*-\alpha I}{\overline\alpha-\alpha}
 =\begin{pmatrix}0&B/(\overline\alpha-\alpha)\\0&1\end{pmatrix}.
\]
Its image is \(\Qb(h\omega+\xi)\), its kernel is \(\Qb\omega\), and its fiber over
\(c(h\omega+\xi)\) is \(\{a\omega+c\xi:a\in\Qb\}\). It is idempotent. The slope chart above
identifies its image with \(h\) through the displayed inverse.

Katz's hypothesis (4.0.1), pp.~499--500, requires a number field
defining the endomorphisms. To satisfy it while retaining \(k\) in
the conclusion, use the faithful additive embedding of \(\End(E)\) in
\(\End_{\mathbf Z}(\Lambda)\simeq M_2(\mathbf Z)\). Every subgroup of \(\mathbf Z^4\) is finitely generated; choose
additive generators of \(\End(E)\). The preceding algebraicity argument
applies to each nonzero generator, and the zero endomorphism is defined
over the model field. The coefficients of the generators and of the
model lie in one number field \(K_0\). Addition and negation are
defined over \(K_0\), so every endomorphism is defined over
\(K_0\). Take \(N=1\) in (4.0.1), with the trivial level structure.
The projector argument applies over \(K_0\) and then over \(\Qb\).
The Galois calculation (10)--(11) descends it to \(k\), which may
be infinite and need not contain \(\alpha\).

The endomorphism \(f\) acts by \(\alpha\) on \(dz\) and by
\(\overline\alpha\) on \(d\overline z\). Formula (1) transports these actions to the two
de Rham lines. The basis \(\omega,\xi\) is defined over \(k\) and
\(f\) over \(\Qb\), so there is \(B\in\Qb\) such that
\[
 f^*\omega=\alpha\omega,\qquad
 f^*\xi=B\omega+\overline\alpha\xi.
 \tag{8}
\]
The line \(H^{0,1}\) is the \(\overline\alpha\)-eigenline. Its generator satisfies
\[
 f^*(\xi+h\omega)=\overline\alpha(\xi+h\omega),\qquad
 B+(\alpha-\overline\alpha)h=0.
\]
Consequently,
\[
 h=\frac{B}{\overline\alpha-\alpha}\in\Qb.
 \tag{9}
\]
The denominator is nonzero, including when \(B\) is zero.

\subsection{Galois action and the exact field of definition}
The slope chart \(h\leftrightarrow\Qb(h\omega+\xi)\) identifies coefficient descent with descent
of the opposite eigenline. The identity and \((\alpha,B)\mapsto(\overline\alpha,-B)\) are involutions
on the coefficients and both preserve \(B/(\overline\alpha-\alpha)\). We now establish
descent over \(k\) explicitly.

Let \(\sigma\in\operatorname{Aut}(\Qb/k)\). Conjugating coefficients defines \(f^\sigma:E_{\Qb}\to E_{\Qb}\) on the same
curve because \(\sigma\) fixes \(k\). Its multiplier is \(\sigma\alpha\),
which by (5) equals either \(\alpha\) or \(\overline\alpha\). Faithfulness of (4)
gives
\[
 \begin{array}{c|c}
 \sigma\alpha&f^\sigma\\ \hline
 \alpha&f\\
 \overline\alpha&[t]-f.
 \end{array} \tag{10}
\]
Addition of endomorphisms induces addition on cohomology. Explicitly,
the lattice matrix of \(z\mapsto(\lambda+\mu)z\) is the sum of those of \(\lambda z\) and
\(\mu z\); integration gives \(\PP A_f=M_f^{\mathsf t}\PP\), and \(\PP\) is invertible by
(1). Therefore
\[
 ([t]-f)^*=tI-f^*.
\]
Conjugating (8) and using (10) gives
\[
 \begin{array}{c|c|c}
 \sigma\alpha&\sigma B&\sigma(\overline\alpha-\alpha)\\ \hline
 \alpha&B&\overline\alpha-\alpha\\
 \overline\alpha&-B&\alpha-\overline\alpha.
 \end{array}
\]
Every \(\sigma\) fixes (9). The fixed field of \(\operatorname{Aut}(\Qb/k)\) is \(k\),
also when \(k/\mathbf Q\) is infinite: an element of \(\Qb\) outside
\(k\) has a separable minimal polynomial of degree greater than
one; an embedding sending it to another root extends to an automorphism
of the algebraic closure \(\Qb\) fixing \(k\). Hence
\[
 \boxed{h\in k.} \tag{11}
\]

\section{The exact calculation for \(y^2=4x^3-30x-28\)}
The discriminant and modular invariant are
\[
 \Delta=30^3-27\cdot28^2=5832\ne0,\qquad
 j=1728\frac{30^3}{5832}=8000.
 \tag{12}
\]
Use the coordinate isomorphism and its inverse
\[
 u=x+2,\quad v=y/2;\qquad x=u-2,\quad y=2v.
\]
to obtain
\[
 C:\quad v^2=u^3-6u^2+\frac92u,
 \qquad\omega=\frac{du}{2v},\quad\xi=(u-2)\omega.
 \tag{13}
\]
Put \(A=-6\), \(B_0=9/2\) and \(T=(0,0)\). The point \(T\) has order
two. On \(u\ne0\) the map
\[
 q:C\longrightarrow C',\qquad
 U=u+A+\frac{B_0}{u},\qquad V=v\left(1-\frac{B_0}{u^2}\right)
 \tag{14}
\]
satisfies
\[
 C':\quad V^2=U^3-2AU^2+(A^2-4B_0)U
              =U^3+12U^2+18U.
 \tag{15}
\]
because
\[
 v^2\left(1-\frac{B_0}{u^2}\right)^2
  =\left(u+A+\frac{B_0}{u}\right)
      \left(\left(u+\frac{B_0}{u}\right)^2-4B_0\right).
\]
Both curves are smooth: for (13), \(B_0\ne0\) and \(A^2-4B_0=18\ne0\); for (15),
the corresponding values are \(18\) and \(72\). The rational map
(14) extends to the smooth projective curves and sends \(O\) and
\(T\) to \(O'\). Its fibers are
\[
 q^{-1}(q(P))=\{P,P+T\},\qquad
 P+T=\left(\frac{B_0}{u},-\frac{B_0v}{u^2}\right)\quad(u\ne0).
 \tag{16}
\]
The expressions (14) are translation invariant. Conversely, \(u\)
satisfies \(u^2+(A-U)u+B_0=0\), whose roots are \(u,B_0/u\). When \(u^2\ne B_0\), recover
\(v\) as \(v=V/(1-B_0/u^2)\). At \(u^2=B_0\), the fiber consists of \((u,v),(u,-v)\),
with \(v\ne0\); translation (16) exchanges them. The fiber of
\(O'\) is \(\{O,T\}\). This covers every fiber. Moreover,
\[
 q^*\left(\frac{dU}{2V}\right)=\frac{du}{2v}=\omega.
 \tag{17}
\]
The map has degree two and preserves the origin, hence is an isogeny.
Its analytic lift is linear, also directly from (17).

Choose \(s\in\Qb\) with \(s^2=-2\). The maps
\[
 r:C'\longrightarrow C,\quad (U,V)\longmapsto(U/s^2,V/s^3),\qquad
 r^{-1}(u,v)=(s^2u,s^3v)
 \tag{18}
\]
are inverse isomorphisms respecting (13) and (15). The endomorphism
\(F=r\circ q\) has degree two and satisfies \(F^*\omega=s\omega\) by (17). Its non-real
multiplier proves CM. Faithfulness in (4) also gives \(F^2=[-2]\). In the
original coordinates, on \(x\ne-2\) it is
\[
 F(x,y)=\left(-\frac x2-\frac{9}{4(x+2)},\;
       -\frac{y}{2s}\left(1-\frac{9}{2(x+2)^2}\right)\right).
 \tag{19}
\]
Its extension and fibers follow from (16) and (18).

\paragraph{V\'elu's formulas and Silverman's convention.}
V\'elu's translation sums in \S2, (7), and \S3, (8)--(11), with
Remark 2, give a normalized isogeny\cite{C3EllipticVelu1971}.
The locators refer to pp.~2--4 of Ghitza's English translation;
the comparison below is with that translation. For \(C\) and
\(T\) in (13), formula (16) gives
\[
 \begin{split}
 X&=u+\bigl(u(P+T)-u(T)\bigr)=u+B_0/u,\\
 Y&=v+\bigl(v(P+T)-v(T)\bigr)=v(1-B_0/u^2).
 \end{split}
\]
In V\'elu's notation, \(a_1=a_3=a_6=0\), \(a_2=A\), \(a_4=B_0\), \(g_T^x=t_T=B_0\),
\(g_T^y=u_T=w=0\), \(t=B_0\) and \(b_2=4A\). The target is
\[
 D:\quad Y^2=X^3+AX^2-4B_0X-4AB_0.
\]
Its isomorphism to (15), with inverse, is
\[
 t:D\longrightarrow C',\ (X,Y)\longmapsto(X+A,Y),\qquad
 t^{-1}(U,V)=(U-A,V).
\]
Indeed, substituting \(X=U-A\) gives
\[
 (U-A)^3+A(U-A)^2-4B_0(U-A)-4AB_0
 =U^3-2AU^2+(A^2-4B_0)U.
\]
These maps extend to the smooth projective models, fix infinity, and
have singleton fibers. For V\'elu's map \(\nu(P)=(X(P),Y(P))\) one has \(q=t\nu\).
Its fibers are those of (16), including \(\{O,T\}\) and \(u^2=B_0\).
The target translation preserves \(dU/(2V)=dX/(2Y)\), identifying Remark 2's
normalization with (17).

For the same coefficients, Silverman's Example III.4.5, p.~70,
gives\cite{C3EllipticSilverman2009}
\[
 \varphi_S(u,v)=\left(\frac{v^2}{u^2},
                 \frac{v(B_0-u^2)}{u^2}\right)=(U,-V).
\]
The involution \(J:C'\to C'\), \(J(U,V)=(U,-V)\), satisfies \(J^{-1}=J\), \(\varphi_S=Jq\)
and \(q=J\varphi_S\). On \(u\ne0\) the first coordinates agree by \(v^2/u^2=u+A+B_0/u\);
extension to the smooth curves gives the identities everywhere.
Since \(J^*(dU/(2V))=-dU/(2V)\), one obtains \(\varphi_S^*(dU/(2V))=-\omega\), whereas (17) gives \(q^*(dU/(2V))=\omega\).
The isomorphism \(r\) in (18) commutes with these involutions,
so \(r\varphi_S=-F\). Both matrices and both eigenvalues are multiplied by
\(-1\); the eigenline and \(B/(\overline\alpha-\alpha)\) are unchanged. Thus (20)--(23)
still give \(h=1/2\). The hypotheses are characteristic zero,
\(B_0=9/2\ne0\) and \(A^2-4B_0=18\ne0\), as required.

\paragraph{Three lines of the English translation.}
Three printed lines of Ghitza's English translation need correcting
\cite{C3EllipticVelu1971}. On p.~2, before (6), the middle terms of the
invariant differential are printed as \(dx/G_x\) and \(-dy/G_y\); with
\(G=x^3+a_2x^2+a_4x+a_6-y^2-a_1xy-a_3y\), \(p=G_x\) and \(q=-G_y\), the identity
\(dG=p\,dx-q\,dy=0\) gives \(\omega=dx/q=-dx/G_y=dy/G_x=dy/p\). On p.~3, after (9),
the line for \(Q\notin F_2\) prints \(t_Q/d^2+u_Q/d^3\), with \(d=x-x_Q\), for
\(x(P+Q)+x(P-Q)-2x_Q\); the group law gives \(t_Q/d+u_Q/d^2\), the value that
formula (8) uses. In the first line of (12), p.~4, the term after \(z^{-2}\) is
\(-a_1z^{-1}\), as (2) and (7) give and as the expression below (13) prints, not
\(-a_1z\). The formulas (7)--(11) are unaffected, and in the two calculations
above, where \(a_1=a_3=0\) and \(F-\{O\}=F_2\), none of these lines enters.

The rational function \(v/u\) satisfies
\[
 d\left(\frac vu\right)=\left(u-\frac{B_0}{u}\right)\omega.
 \tag{20}
\]
Differentiating \(v^2=u^3+Au^2+B_0u\) and subtracting \(v\,du/u^2\) proves (20).
Equations (14) and (18) then give, before passing to cohomology,
\[
 \begin{split}
 F^*\xi
 &=s\left(1-\frac u2-\frac{B_0}{2u}\right)\omega\\
 &=-s\xi-s\omega+\frac s2\,d\left(\frac vu\right).
 \end{split} \tag{21}
\]
The matrix in the fixed de Rham basis is
\[
 A_F=\begin{pmatrix}s&-s\\0&-s\end{pmatrix}.
\]
Its eigenline for \(\overline s=-s\) is
\[
 \C\left(\xi+\frac12\omega\right).
\]
The comparison in Section~\ref{part:1} identifies this line with
\(H^{0,1}_{\dR}\). Therefore
\[
 \boxed{j(E)=8000,\qquad h=\frac12.} \tag{22}
\]
The opposite choice \(-s\) replaces \(F\) by \(-F\)
and preserves the same line. The residual in the eigenvector
equation, which also verifies the sign in (22), is
\[
 F^*(\xi+c\omega)+s(\xi+c\omega)=s(2c-1)\omega.
 \tag{23}
\]
The values \(c=0\) and \(c=-1/2\) give the respective nonzero
residuals \(-s\omega\) and \(-2s\omega\).

\section{Period fields and inverse maps}

For every CM curve in the given model, (6) and (11) give \(\tau,\overline\tau,h\in\Qb\).
Put \(d_\tau=\tau-\overline\tau\ne0\). Define the following maps over \(\Qb\):
\[
 \begin{split}
 \Phi:\mathbf G_m\times\mathbf A^1&\longrightarrow S_{h,\tau},\\
 (u,p)&\longmapsto
 \left(u,\tau u,hu+\frac{2ip}{d_\tau u},
                   h\tau u+\frac{2i\overline\tau p}{d_\tau u}\right),
 \end{split} \tag{24}
\]
The target is the affine open subset defined by
\[
 S_{h,\tau}=\{(w_1,w_2,e_1,e_2):
 w_1\ne0,\ w_2=\tau w_1,\
 e_2-\overline\tau e_1=h d_\tau w_1\}.
\]
Its inverse is
\[
 \Psi:S_{h,\tau}\longrightarrow\mathbf G_m\times\mathbf A^1,
 \qquad(w_1,w_2,e_1,e_2)\longmapsto
 \left(w_1,\frac{e_1w_2-e_2w_1}{2i}\right).
 \tag{25}
\]
For \(\Psi\Phi\), the determinant is \(2ip\), and substitution
gives the identity. For \(\Phi\Psi\), the equation of \(S_{h,\tau}\) gives
\(\tau e_1-e_2=d_\tau(e_1-hw_1)\), recovering \(e_1\) and then \(e_2\). Every fiber
of each map is a singleton.

Equations (3) identify the period quadruple with \(\Phi(\omega_1,\pi)\).
Legendre's relation sends it to \((\omega_1,\pi)\) under (25). These
explicit inclusions of the generators prove
\[
 \boxed{\Qb(\omega_1,\omega_2,\eta_1,\eta_2)
             =\Qb(\omega_1,\pi).} \tag{26}
\]
All divisions are justified by \(\omega_1\ne0\) and \(\operatorname{Im}\tau>0\).

\section{Transcendence degree}\label{sec:transcendance}

\paragraph{The deduction from period relations.}
Bertrand, \S3--4, (7), (8), and (11)--(12), pp.~G8-03--G8-04,
combines Chudnovsky's theorem, CM relations attributed to Masser,
and Legendre's relation to deduce algebraic independence of a
period and \(\pi\)\cite{C3EllipticCMBertrand1975_1976}.
The exact transport from his conventions is the involution
\[
 (\widetilde\omega_1,\widetilde\omega_2,
   \widetilde\eta_1,\widetilde\eta_2)
 \longmapsto
 (\widetilde\omega_2,\widetilde\omega_1,
   \widetilde\eta_2,\widetilde\eta_1).
\]
It preserves the generated field, changes his Legendre determinant
to the convention used here, and is its own inverse. Equations
(24)--(25) realize the CM and Legendre relations by maps whose
compositions are identities. This follows Bertrand's deduction,
with the generator maps made explicit. Chudnovsky's lower bound
is used as the following theorem. The second route through
Nesterenko is related to it by the field inclusion (C7).

\begin{entree}[G. V. Chudnovsky, \S2A, Theorem 1, p.~343\cite{C3EllipticCMChudnovsky1980}]
For an elliptic curve over \(\Qb\), the field generated over
\(\Qb\) by a complete matrix of periods and quasi-periods has
transcendence degree at least two. In the present conventions,
\[
 \trdeg_{\Qb}\Qb(\omega_1,\omega_2,\eta_1,\eta_2)\ge2.
 \tag{27}
\]
\end{entree}

Chudnovsky's conventions on p.~339 specify algebraic invariants, and
Theorem 1 on p.~343 gives the bound (27). The comparison below also
explains the passage from rational to algebraic constants.
The curve in the proposition is defined over \(\Qb\) because
\(g_2,g_3\in k\subset\Qb\), so (27) applies to its period matrix. Equation (26) gives
\(\trdeg_{\Qb}\Qb(\omega_1,\pi)\ge2\). The field on the right has two generators, hence
transcendence degree at most two. Therefore
\[
 \boxed{\trdeg_{\Qb}\Qb(\omega_1,\pi)=2.} \tag{28}
\]

\section{Changes of basis and limiting cases}

\paragraph{Oriented bases.}
The exact change
\[
 \begin{pmatrix}\omega'_1\\\omega'_2\end{pmatrix}
 =\begin{pmatrix}a&b\\c&d\end{pmatrix}
  \begin{pmatrix}\omega_1\\\omega_2\end{pmatrix},\qquad
 \begin{pmatrix}\eta'_1\\\eta'_2\end{pmatrix}
 =\begin{pmatrix}a&b\\c&d\end{pmatrix}
  \begin{pmatrix}\eta_1\\\eta_2\end{pmatrix},\qquad ad-bc=1,
\]
has inverse \(\left(\begin{smallmatrix}d&-b\\-c&a\end{smallmatrix}\right)\). It preserves Legendre's relation and gives
\[
 \tau'=\frac{c+d\tau}{a+b\tau},\qquad
 \operatorname{Im}\tau'=\frac{\operatorname{Im}\tau}{|a+b\tau|^2},\qquad
 \omega'_1=(a+b\tau)\omega_1.
\]
The factor \(a+b\tau\) is nonzero and algebraic. Multiplication and
division by this factor prove
\(\Qb(\omega'_1,\pi)=\Qb(\omega_1,\pi)\).

\paragraph{Vanishing invariants.}
For \(g_3=0\), smoothness requires \(g_2\ne0\), and \((x,y)\mapsto(-x,iy)\) has
inverse \((x,y)\mapsto(-x,-iy)\). Its action is \(\omega\mapsto i\omega\) and \(\xi\mapsto-i\xi\), giving
\(h=0\). For \(g_2=0\), smoothness requires \(g_3\ne0\). With
\(\zeta^3=1\) and \(\zeta\ne1\), the automorphism \((x,y)\mapsto(\zeta x,y)\) has inverse
\((x,y)\mapsto(\zeta^2x,y)\) and acts by \(\omega\mapsto\zeta\omega\) and \(\xi\mapsto\zeta^2\xi\), again giving
\(h=0\). These automorphisms cover the two cases in which one
of \(g_2\) and \(g_3\) vanishes.

\paragraph{The field of definition and a zero coefficient.}
The proof in (10)--(11) treats both automorphisms fixing the quadratic
field and automorphisms interchanging its embeddings. It does not
require \(K\subset k\). For \(B=0\) in (8), equation (9) gives
\(h=0\) directly. The descent applies to every algebraic subfield
\(k\subset\C\); it uses no finiteness assumption on \([k:\mathbf Q]\).
The formulas for \(F^2\) also agree with duplication followed
by \([-1]\), by substitution into the rational coordinate formulas.

\clearpage
\section*{Relations among the constructions}

\section{Methods and comparison maps}
The constructions below compare the scalar from a complementary
cohomology line, endomorphism matrices, normalized isogenies,
period identities, and almost holomorphic modular expressions.
Every comparison specifies its coordinates, its domain, and the
map and inverse wherever an inverse is asserted.

\section{The lower bound of Chudnovsky}

Chudnovsky's Theorem 1, \S2A, p.~343, gives the bound for four
periods and quasi-periods. Corollary 2 gives the algebraic
independence of a CM period and \(\pi\). The theorem reads
\[
 \trdeg_{\Qb}\Qb(\omega_1,\omega_2,\eta_1,\eta_2)\ge2.
 \tag{C1}
\]
Passing from \(\mathbf Q\) to \(\Qb\) preserves transcendence
degree: for every field \(F\supset\mathbf Q\) in \(\C\), the compositum
\(\Qb F/F\) is algebraic over it. To verify independence after extending constants, let \(S\)
be algebraically independent over \(\mathbf Q\), and suppose a
nonzero polynomial \(P\) with algebraic coefficients vanishes
at a finite tuple from \(S\). A number field \(L\) contains all
coefficients of \(P\). The product
\[
 N(P)=\prod_{\sigma:L\hookrightarrow\Qb}\sigma(P)
       \in\mathbf Q[X_1,\ldots,X_n]
\]
is nonzero because it is a product of nonzero polynomials in a
polynomial ring over a field. Its coefficients are rational:
automorphisms of a normal closure of \(L\) permute the factors.
The identity embedding supplies a vanishing factor at the chosen
tuple, contradicting its independence over \(\mathbf Q\).
Thus independence persists over \(\Qb\). Every element algebraic
over \(\mathbf Q(S)\) remains algebraic over \(\Qb(S)\), and
adjoining algebraic constants followed by these elements is an
algebraic extension. The same \(S\) is therefore a transcendence
basis after extension of constants.

Bertrand's \S3, (7), states (C1), and his \S4, (12), states the
CM algebraic independence of \(\omega_1\) and \(\pi\)
\cite{C3EllipticCMBertrand1975_1976}. Waldschmidt's Theorem 1.1
and Corollary 1.2 give another exposition of the result
\cite{C3EllipticCMWaldschmidt1977}. Philibert, pp.~85--86, gives
a measure for ratios of a period and quasi-period and attributes
the preceding algebraic independence result to Chudnovsky
\cite{C3EllipticCMPhilibert1988}. Here the stated transcendence
lower bound is the input to the generator calculation (24)--(28).

\section{Exact comparisons of the proof constructions}

\subsection{The complementary line and its descent}

In both constructions, the holomorphic line is \(\C\omega\) and the
complementary line is the other eigenspace of a CM endomorphism.
The coefficient calculation is
\[
 A_f=\begin{pmatrix}\alpha&B\\0&\overline\alpha\end{pmatrix},\qquad
 h=\frac{B}{\overline\alpha-\alpha}.
\]
Its descent uses the two exact transformations
\[
 (\alpha,B)\longmapsto(\alpha,B),\qquad
 (\alpha,B)\longmapsto(\overline\alpha,-B).
\]
The second description descends the unordered pair of eigenlines
and uses the fact that the holomorphic line is already defined
over \(k\). The descriptions are related by
\[
 h\longmapsto\Qb(h\omega+\xi),\qquad
 \Qb(a\omega+b\xi)\longmapsto a/b\quad(b\ne0).
 \tag{C2}
\]
These are inverse maps on the chart of lines transverse to
\(\Qb\omega\). The denominator is nonzero by the determinant of the
conjugate period matrix proved in Section~\ref{part:1}.

Katz's projector, Lemma 4.0.7, p.~501\cite{C3EllipticKatz1976}, is
\[
 P_- = \frac{A_f-\alpha I}{\overline\alpha-\alpha}
     = \begin{pmatrix}0&h\\0&1\end{pmatrix}.
 \tag{C3}
\]
It acts by \((a,b)\mapsto(bh,b)\). Its fiber over \((ch,c)\) is \(\{(a,c):a\in\Qb\}\),
its kernel is \(\Qb\omega\), its image is the line (C2), and
\(P_-^2=P_-\). Katz works over a number field defining every
endomorphism, as specified in 4.0.1, pp.~499--500. The Galois
calculation (10)--(11) then gives the result over the field of the
model. Katz's classes \(dx/y\) and \(x\,dx/y\) are the fixed
classes used here. Lemma 1.3.6 and formulas 1.3.7--1.3.10,
pp.~467--468, give the scalar transport
\[
 \mathbf A^1\longrightarrow\mathbf A^1,\quad h\longmapsto S=-12h,
 \qquad S\longmapsto -S/12
 \tag{C4}
\]
with inverse defined everywhere. Both coefficients therefore
determine the same line under (C2).

\subsection{The isogeny in the example}

Both constructions give the same map in the same coordinates:
\[
 u=x+2,\quad v=y/2,\quad b=9/2,\qquad
 q(u,v)=\left(u-6+b/u,\,v(1-b/u^2)\right).
\]
Their coordinate identification is the identity on \(C\),
\(C'\), and their coordinates. Their fibers are therefore the
same \(\{P,P+(0,0)\}\). The proof above also computes the fibers at
infinity and at \(u^2=b\) and the rational identity for
\(F^2=[-2]\). The two cohomology reductions are related before
passage to classes by
\[
 F^*\xi+s\xi+s\omega=\frac{s}{2}\,d(v/u),\qquad s^2=-2.
 \tag{C5}
\]
Both give \(h=1/2\).

\subsection{Periods and the sign convention}

The second exposition uses \(A=\operatorname{Im}(\overline\omega_1\omega_2)\), whereas the first uses
\(d=\tau-\overline\tau\). The exact transport is
\[
 A=\frac{\omega_1\overline\omega_1d}{2i},\qquad
 \frac{2\pi i}{d\omega_1}=\frac{\pi}{A}\overline\omega_1,
 \qquad
 \frac{2\pi i\overline\tau}{d\omega_1}
       =\frac{\pi}{A}\overline\omega_2.
 \tag{C6}
\]
The two quasi-period expressions coincide. In both calculations,
the periods of \(\xi\) are \(-\eta_i\).

\subsection{The two transcendence inputs}

Nesterenko's Theorem 1, p.~1320\cite{C3EllipticCMNesterenko1996},
uses variables related to the periods, with \(q=e^{2\pi i\tau}\) and
\(0<|q|<1\), by
\[
 E_2=\frac{3\omega_1\eta_1}{\pi^2},\qquad
 E_4=\frac{3g_2\omega_1^4}{4\pi^4},\qquad
 E_6=\frac{27g_3\omega_1^6}{8\pi^6}.
 \tag{C7}
\]
These identities also occur in Corollary 3, p.~1321. Let \(L=\Qb(\omega_1,\omega_2,\eta_1,\eta_2)\).
Legendre's relation gives \(\pi=(\eta_1\omega_2-\eta_2\omega_1)/(2i)\in L\). Consequently (C7) defines
the field inclusion
\[
 \Qb(q,E_2,E_4,E_6)\hookrightarrow L(q).
\]
All its denominators are nonzero. Nesterenko's theorem gives
\[
 3\le\trdeg_{\Qb}\Qb(q,E_2,E_4,E_6)
 \le\trdeg_{\Qb}L(q)\le\trdeg_{\Qb}L+1,
\]
and hence (C1). For a CM curve the proof above gives \(L=\Qb(\omega_1,\pi)\).
The two routes therefore give the same degree \(2\) through
the displayed inclusions and generator formulas. Nesterenko,
p.~1322, attributes the algebraic independence of \(\omega\) and
\(\pi\) to Chudnovsky.

\section{Masser's theorem and the domains of scalar transport}

\subsection{The domain \(g_2g_3\ne0\)}

Masser's definition (100), p.~114\cite{C3EllipticCMMasser1975}, is
\[
 \Psi(\tau)=\frac{3E_4(\tau)}{2E_6(\tau)}
       \left(E_2(\tau)-\frac{3}{\pi\operatorname{Im}\tau}\right).
 \tag{C8}
\]
Theorem A1 gives \(\Psi(\tau)\in\mathbf Q(j(\tau))\) at quadratic points where this
expression is defined. The table on p.~121 gives \(\Psi(i\sqrt2)=15/28\).
The transport is obtained directly: formula (3) and the first
identity in (C7) give
\[
 E_2^*=E_2-\frac{3}{\pi\operatorname{Im}\tau}
       =\frac{3h\omega_1^2}{\pi^2}.
\]
Substituting (C7) and this equality into (C8), factor by factor,
gives
\[
 \Psi=\frac32\,
 \frac{3g_2\omega_1^4}{4\pi^4}\,
 \frac{8\pi^6}{27g_3\omega_1^6}\,
 \frac{3h\omega_1^2}{\pi^2}
 =\frac{g_2}{g_3}h.
 \tag{C9}
\]
For each fixed model with \(g_2g_3\ne0\), the maps
\[
 \mathbf A^1_k\longrightarrow\mathbf A^1_k,
 \quad h\longmapsto(g_2/g_3)h,
 \qquad \Psi\longmapsto(g_3/g_2)\Psi
 \tag{C10}
\]
are inverse and have singleton fibers. Since \(j=1728g_2^3/(g_2^3-27g_3^2)\in k\), Masser's
result and (C10) give \(h\in k\) on this domain.

\subsection{The domains with a vanishing invariant}

Smoothness leaves the two domains \(g_3=0,\ g_2\ne0\) and \(g_2=0,\ g_3\ne0\);
\((g_2,g_3)=(0,0)\) is excluded by \(\Delta\ne0\).
On \(g_3=0\), the automorphism over \(\Qb\) and its inverse are
\[
 a_i(x,y)=(-x,iy),\qquad a_i^{-1}(x,y)=(-x,-iy).
\]
They preserve \(y^2=4x^3-g_2x\), fix infinity, and have singleton fibers.
Substitution in the differentials gives
\[
 a_i^*\omega=\frac{-dx}{iy}=i\omega,\qquad
 a_i^*\xi=(-x)i\omega=-i\xi.
\]
The complementary line is the eigenspace for \(-i\), so
\(H^{0,1}=\C\xi\) and \(h=0\).

On \(g_2=0\) choose \(\zeta\ne1\) and \(\zeta^3=1\). The maps
\[
 a_\zeta(x,y)=(\zeta x,y),\qquad
 a_\zeta^{-1}(x,y)=(\zeta^2x,y)
\]
preserve \(y^2=4x^3-g_3\), fix infinity, and have singleton fibers.
They induce
\[
 a_\zeta^*\omega=\zeta\omega,\qquad
 a_\zeta^*\xi=\zeta^2\xi.
\]
Since \(\overline\zeta=\zeta^2\), the complementary line is again \(\C\xi\),
and \(h=0\). Together these two computations extend the
scalar conclusion from Masser's domain to every smooth model
in the proposition.

\subsection{The table entry corresponding to the example}

The endomorphism constructed above has multiplier \(s=i\sqrt2\).
Its lattice \(\Lambda\) is stable under \(R=\mathbf Z[s]\), and (6) gives
\(\Lambda/\omega_1\subset\mathbf Q(s)\). The ring \(R\) is Euclidean for \(N(a+bs)=a^2+2b^2\):
for an element \(a+bs\) of \(\mathbf Q(s)\), choose the nearest
integers to \(a,b\). The remainder has norm at most
\(1/4+2/4=3/4<1\). Euclidean division therefore gives a generator of
every nonzero ideal.

Choose an integer \(D\ne0\) with \(I=D\Lambda/\omega_1\subset R\). This is a nonzero
ideal, hence \(I=cR\) for \(c\ne0\). Thus
\[
 \Lambda=\lambda R,\qquad \lambda=\omega_1c/D,
 \qquad R\xrightarrow{\ r\mapsto\lambda r\ }\Lambda,
 \qquad \Lambda\xrightarrow{\ z\mapsto z/\lambda\ }R.
\]
are inverse lattice isomorphisms. The oriented basis \((\lambda,s\lambda)\)
has ratio \(s=i\sqrt2\). A matrix \(M=\left(\begin{smallmatrix}p&q\\r&t\end{smallmatrix}\right)
\in\mathrm{SL}_2(\mathbf Z)\) relates it to the
original oriented basis, with
\[
 \lambda=p\omega_1+q\omega_2,\qquad
 s\lambda=r\omega_1+t\omega_2,\qquad
 \tau'=\frac{r+t\tau}{p+q\tau}=s,\qquad
 \tau=\frac{p\tau'-r}{t-q\tau'}.
\]
The denominators are nonzero on \(\mathfrak H\), as the identity
\(\operatorname{Im}\tau'=\operatorname{Im}\tau/|p+q\tau|^2>0\)
shows. Equations (C7), valid for every oriented basis, and the
preceding formula for \(E_2^*\) give
\[
 E_4(\tau')=(p+q\tau)^4E_4(\tau),\qquad
 E_6(\tau')=(p+q\tau)^6E_6(\tau),\qquad
 E_2^*(\tau')=(p+q\tau)^2E_2^*(\tau).
\]
The factors cancel in (C8), proving \(\Psi(\tau')=\Psi(\tau)\) under this
transport. Equation (C10) now reads
\[
 h=\frac{28}{30}\,\Psi(i\sqrt2)
   =\frac{28}{30}\frac{15}{28}=\frac12.
 \tag{C11}
\]
This is the explicit identification of the lattice and the map
from Masser's table entry to the value in the proposition.

\section{Scope of the mathematical comparisons}

The maps (C2)--(C11) relate the rationality statement, the numerical
value, and algebraic independence to the cited human results.
The endomorphism argument, the isogeny calculation, and the two
transcendence routes remain separately given with their hypotheses
and generator maps. The additional formulas below state the
convention changes and coefficient corrections used in those
comparisons.

\clearpage
\section*{Bertrand's period convention}

On pp.~G8-03--G8-04, Bertrand's formula (8) is
\[
 \widetilde\eta_2\widetilde\omega_1
 -\widetilde\eta_1\widetilde\omega_2=2\pi i,
\]
and the period ratio in his examples is \(\widetilde\omega_1/\widetilde\omega_2\). The exact map
to the conventions of the proposition is the permutation
\[
 T(\widetilde\omega_1,\widetilde\omega_2,
   \widetilde\eta_1,\widetilde\eta_2)
 =(\widetilde\omega_2,\widetilde\omega_1,
   \widetilde\eta_2,\widetilde\eta_1)
 =(\omega_1,\omega_2,\eta_1,\eta_2).
\]
It is everywhere defined, satisfies \(T^{-1}=T\), and has singleton
fibers. Term by term, it gives
\[
 \eta_1\omega_2-\eta_2\omega_1
 =\widetilde\eta_2\widetilde\omega_1
  -\widetilde\eta_1\widetilde\omega_2=2\pi i,
 \qquad \tau=\frac{\omega_2}{\omega_1}
 =\frac{\widetilde\omega_1}{\widetilde\omega_2}.
\]
It preserves the field generated by the four coordinates and
therefore transports Bertrand's independence bound (7) to the
present conventions. His CM assertion (12) concerns a period.
The ratio of two CM periods is nonzero and algebraic, so
multiplication by the ratio and division by it prove
\[
 \Qb(\widetilde\omega_1,\pi)
 =\Qb(\widetilde\omega_2,\pi)
 =\Qb(\omega_1,\pi).
\]

\section*{Hypotheses and coefficients in the source formulas}

Chudnovsky, p.~339\cite{C3EllipticCMChudnovsky1980}, fixes a
Weierstrass function with algebraic invariants and defines
\(\#S\) as the maximum number of algebraically independent
elements of \(S\). Theorem 1 on p.~343 consequently uses
the invariants and degree in the proposition.

Masser's definition (100), Theorem A1, and the table value
\(15/28\) occur on pp.~113--122\cite{C3EllipticCMMasser1975}.
The expansion on p.~117 defines coefficients by
\[
 \Phi(X,Y)=\sum_{\mu,\nu\ge0}
 \beta_{\mu\nu}(X-j)^\mu(Y-j)^\nu.
\]
In the special case, the first three factors of (101) vanish at
\(Y=j\). Put
\[
 Q(Y)=\prod_{i=4}^{n}(Y-J_i(\tau)),\qquad
 \Phi(j,Y)=(Y-j)^3Q(Y),
\]
Coefficient extraction and differentiation give
\[
 \beta_{03}=Q(j),\qquad
 \partial_Y^3\Phi(j,j)=6Q(j),\qquad
 \partial_Y^3\Phi(j,j)=6\beta_{03}.
\]
Page~118 prints \(\beta_{03}=6Q(j)\), the third derivative; the
Taylor coefficient defined on p.~117 is \(Q(j)\), and since the two
differ by the factor~\(6\), the nonvanishing conclusion holds for it.
In the principal transport, \(g_2g_3\ne0\) also justifies the divisions
by \(E_4,E_6\) and \(j'\) on pp.~118--119. The automorphism
proofs above establish the conclusion on each domain with a
vanishing invariant.

\paragraph{Transport of the Taylor coefficient through Masser's formula.}
For the special case on pp.~118--119, put \(\beta=\beta_{03}=\beta_{30}\ne0\) and
\[
 N=\beta_{40}-\beta_{31}+\beta_{22}-\beta_{13}+\beta_{04}.
\]
Write locally, with \(z=\tau+t\),
\[
 j(z)-j=a t+\frac b2t^2+O(t^3),\qquad
 J_1(z)-j=-a t+\frac c2t^2+O(t^3).
\]
On \(g_2g_3\ne0\) one has \(a=j'(\tau)\ne0\). The homogeneous cubic terms are
\(\beta(X-j)^3+\beta(Y-j)^3\). The coefficient of \(t^4\) in \(\Phi(j(z),J_1(z))=0\) is exactly
\[
 \frac32\beta a^2(b+c)+a^4N=0.
\]
Hence \(b+c=-2a^2\gamma\), with \(\gamma=N/(3\beta)\), where \(\beta=Q(j)\) is the
Taylor coefficient. The quotient printed on p.~118 is \(N/\beta\); the
coefficient of \(t^4\) just computed supplies the factor~\(3\).
Section~\CMIOriginalRef{sec:c4-masser-normalization} proves this formula on its
whole domain; for \(j=-12288000\) it gives \(\Psi=240/253\), where the
quotient \(N/\beta\) would give \(-1161948/64009\).
The method using a modular equation and its Taylor coefficients
is Masser's, pp.~114--119. All coefficients lie in \(\mathbf Q(j)\)
and \(\beta\ne0\), so \(\gamma\in\mathbf Q(j)\). Formula (106), p.~119, becomes
\[
 \Psi=9j\gamma+L_j,\qquad
 L_j=\frac{3(7j-6912)}{2(j-1728)}.
\]
It gives \(\Psi\in\mathbf Q(j)\), and (C10) then gives \(h=(g_3/g_2)\Psi\in k\). On
\(g_2g_3\ne0\), equations (C7) and the identity on p.~119 establish
the required inequalities \(j\ne1728\) and \(j'\ne0\). The two
automorphism arguments continue to cover the vanishing-invariant
domains.

The coordinate \(h\) is the one used in the proof: the projector and
descent prove its rationality, the isogeny computes \(1/2\), and the
inverse period-field maps and the stated transcendence theorem give
the final two conclusions. The table value \(15/28\), p.~121, is also
obtained from the explicit isogeny (14)--(23) and (C11). Masser's
modular-equation method is related to the projector-and-descent
method through (C9)--(C10).

\clearpage
\section*{Further source conventions}

Waldschmidt's Theorem 1.1, p.~275 (488-02)
\cite{C3EllipticCMWaldschmidt1977}, concerns the six numbers
\(g_2,g_3,\omega_1,\omega_2,\eta_1,\eta_2\). In the domain of the proposition, \(g_2,g_3\in\Qb\), so
\[
 \Qb(g_2,g_3,\omega_1,\omega_2,\eta_1,\eta_2)
 =\Qb(\omega_1,\omega_2,\eta_1,\eta_2).
\]
The inclusion to the left uses the four common generators;
the inclusion to the right uses the two invariants in the
constant field. The identity on complex numbers defines both
inverse field homomorphisms. Corollary 1.2 on the same page
states the CM algebraic independence conclusion directly.

Philibert's introduction, pp.~85--86
\cite{C3EllipticCMPhilibert1988}, uses \((\pi/\omega,\eta/\omega)\), whereas the
quantitative theorem evaluates a polynomial at \((2i\pi/\omega,\eta/\omega)\).
The exact transport on \(\mathbf A^2_{\Qb}\) is
\[
 (x,y)\longmapsto(2ix,y),\qquad
 (X,Y)\longmapsto(X/(2i),Y).
\]
The maps are everywhere inverse, have singleton fibers, and
preserve fields generated over \(\Qb\). The quantitative
measure supplies no additional input to the proof above; this
comparison identifies its variables and their generated fields.

\endgroup
\space
\section{An exceptional factor of three in Masser's CM formula}
\label{sec:c4-masser-normalization}

\paragraph{Abstract.}
The exceptional case of Masser's CM formula has quotient
\(N_4/(3\beta_{30})\) when the modular polynomial is expanded in Taylor
coefficients. We prove that formula together with the ordinary case and
every stated nonvanishing condition. The cubic homogeneous term determines
the factor \(3\); an explicit diagonal map to derivatives accounts
separately for the factorial factor \(6\). At discriminant \(-27\), the
corrected formula gives \(\Psi=240/253\), while the undivided quotient gives
\(-1161948/64009\). The example is certified by an exact modular polynomial
and realized on \(y^2=4x^3-120x-253\). Following Masser's primitive-matrix,
norm and local-branch methods, the proof includes both parity cases,
positive primitive representatives, signed kernels and their
\(\mathcal O\)-module actions. Inverse scalar, basis, curve and period maps
transport every coefficient convention to the splitting coefficient
\(h\) and to \(\chi^*\). These formulas retain Masser's algebraicity
conclusion on the given domain.

The coefficient of the antiholomorphic line can be calculated from the
Taylor coefficients of a modular polynomial. At a diagonal point with
three cyclic branches, the cubic homogeneous term contributes a factor
of three to the following coefficient. We prove the resulting formula
on its entire stated domain, exhibit an exact elliptic counterexample
to the formula with the undivided quotient, and give the maps relating
the period, matrix and kernel descriptions.

The human antecedent for the result and the method is Masser's
\emph{Elliptic Functions and Transcendence}, Appendix One: Theorem A1,
p.~114; the primitive-matrix and norm arguments, pp.~115--117;
the local modular calculation, pp.~117--118; and the conversion to
the completed Eisenstein series, equation~(106), p.~119
\cite[Appendix One, pp.~113--122]{C3EllipticCMMasser1975}.
The calculation below follows that method and proves explicitly the
coefficient required in the exceptional case. The printed denominator
on p.~118 and the formula with Taylor coefficients are compared below
by exact multiplicative and affine maps.

\subsection{The curve, the period basis and the splitting coefficient}

Let \(k\subset\mathbb C\) be algebraic over \(\mathbb Q\), and let
\[
 E/k:\quad y^2=4x^3-g_2x-g_3,\qquad
 \Delta_E=g_2^3-27g_3^2\ne0.
\]
Write \(\omega=dx/y\), \(\xi=x\,dx/y\), and use the de Rham basis
\((\omega,\xi)\). For an oriented period basis
\((\omega_1,\omega_2)\), put
\[
 \tau=\omega_2/\omega_1\in\mathfrak H,\qquad
 y_\tau=\operatorname{Im}\tau,\qquad
 A_\Lambda=\operatorname{Im}(\overline{\omega_1}\omega_2)
 =|\omega_1|^2y_\tau>0.
\]
The quasiperiods of the Weierstrass zeta function are denoted by
\(\eta_1,\eta_2\). Since \(\zeta'=-\wp\), the periods of
\(\xi\) are \(-\eta_i\). The antiholomorphic line is therefore
\(\mathbb C(\xi+h\omega)\), where
\[
 \eta_i=h\omega_i+c\overline{\omega_i}\quad(i=1,2).
 \tag{M1}\label{eq:c4-masser-period-system}
\]
The determinant of this two-equation system is
\(-2iA_\Lambda\ne0\). Legendre's identity
\(\eta_1\omega_2-\eta_2\omega_1=2\pi i\) then gives
\[
 c=\frac{\pi}{A_\Lambda},\qquad
 h=\frac{\eta_1}{\omega_1}
       -\frac{\pi}{\omega_1^2y_\tau}.
 \tag{M2}\label{eq:c4-masser-h-periods}
\]
These are also inverse formulas: substitution recovers both equations
in \eqref{eq:c4-masser-period-system}, because their determinant is
nonzero.

Use the normalized series
\[
\begin{aligned}
 E_2&=1-24\sum_{n\ge1}\sigma_1(n)q^n,&
 E_4&=1+240\sum_{n\ge1}\sigma_3(n)q^n,\\
 E_6&=1-504\sum_{n\ge1}\sigma_5(n)q^n,&
 q&=e^{2\pi i\tau},\qquad
 E_2^*=E_2-\frac{3}{\pi y_\tau}.
\end{aligned}
\]
The lattice identities, with the displayed period normalization, are
\[
 \eta_1=\frac{\pi^2}{3\omega_1}E_2,\qquad
 g_2=\frac{4\pi^4}{3\omega_1^4}E_4,\qquad
 g_3=\frac{8\pi^6}{27\omega_1^6}E_6,
 \qquad j=\frac{1728E_4^3}{E_4^3-E_6^2}.
\]
The first is the quasiperiod identity for \(\zeta\); the next two follow
from \(g_2=60G_4\), \(g_3=140G_6\),
\(G_4=2\zeta(4)\omega_1^{-4}E_4\) and
\(G_6=2\zeta(6)\omega_1^{-6}E_6\).
Thus \eqref{eq:c4-masser-h-periods} gives
\[
 h=\frac{\pi^2}{3\omega_1^2}E_2^*.
 \tag{M3}\label{eq:c4-masser-h-eisenstein}
\]
From now on take \(j\ne0,1728\). This is precisely the domain on which
\(E_4E_6g_2g_3\ne0\) in the formulas used here. Define
\[
 \Psi=\frac{3E_4E_2^*}{2E_6},\qquad
 \chi^*=\frac{1728E_2^*E_4E_6}{E_4^3-E_6^2}.
\]
Substituting the invariant formulas yields
\[
 \frac{g_3}{g_2}=\frac{2\pi^2}{9\omega_1^2}\frac{E_6}{E_4},
 \qquad j-1728=\frac{1728E_6^2}{E_4^3-E_6^2},
\]
and hence the exact identities
\[
 h=\frac{g_3}{g_2}\Psi
   =\frac{3g_3}{2g_2(j-1728)}\chi^*,\qquad
 \chi^*=\frac23(j-1728)\Psi.
 \tag{M4}\label{eq:c4-masser-conversions}
\]
For fixed \(g_2,g_3,j\) in this domain these are invertible scalar
maps: \(\Psi=(g_2/g_3)h\) and
\(\Psi=3\chi^*/(2(j-1728))\). No value at an excluded elliptic point
is assigned by these rational expressions.

\subsection{Positive primitive representatives and the two matrix actions}

Let
\[
\mathcal P=\{(A,B,C)\in\mathbf Z^3:C>0,\ \gcd(A,B,C)=1,\
\Delta=B^2-4AC<0\}.
\]
For each \(p=(A,B,C)\in\mathcal P\), use the upper-half-plane root
\[
\tau(p)=\frac{-B+i\sqrt{-\Delta}}{2C}.
\]
The conjugate roots have product \(A/C\), so
\(A=C|\tau(p)|^2>0\). Define
\[
\mathcal P^+=\{(A,B,C)\in\mathcal P:2C\le B<4C\}.
\]
Thus every member of \(\mathcal P^+\) has all three coefficients positive.

\subsubsection{The bijection with the translation integer retained}

For an integer \(n\), put
\[
\Phi_n(A,B,C)=(A-Bn+Cn^2,\ B-2Cn,\ C).
\]
Substitution of \(\tau'=\tau+n\) into the quadratic equation gives
\[
C(\tau'-n)^2+B(\tau'-n)+A
=C\tau'^2+(B-2Cn)\tau'+(A-Bn+Cn^2).
\]
The discriminant calculation is
\[
(B-2Cn)^2-4C(A-Bn+Cn^2)=B^2-4AC.
\]
Every common divisor of \(A,B,C\) divides the new coefficients. Conversely,
writing \(A'=A-Bn+Cn^2\) and \(B'=B-2Cn\), one has
\[
B=B'+2Cn,\qquad A=A'+B'n+Cn^2.
\]
Every common divisor of \(A',B',C\) therefore divides the old coefficients.
This proves preservation of primitivity in both directions. The same
inverse equations give
\[
\Phi_{-n}\Phi_n=\operatorname{id},\qquad
\Phi_m\Phi_n=\Phi_{m+n}.
\]
The root has \(\operatorname{Im}\tau'=\operatorname{Im}\tau>0\), and
\[
A'=C|\tau+n|^2>0.
\]

Now set
\[
n(p)=\left\lfloor\frac B{2C}\right\rfloor-1.
\]
Writing \(B/(2C)=n(p)+1+r\) with \(0\le r<1\) gives
\[
B'=2C(1+r),\qquad 2C\le B'<4C.
\]
Consequently
\[
\begin{aligned}
\mathcal N:\mathcal P&\longrightarrow\mathcal P^+\times\mathbf Z,\\
p&\longmapsto\bigl(\Phi_{n(p)}p,\ n(p)\bigr)
\end{aligned}
\]
has the following inverse, defined on its entire stated target:
\[
\begin{aligned}
\mathcal I:\mathcal P^+\times\mathbf Z&\longrightarrow\mathcal P,\\
((A',B',C),n)&\longmapsto
(A'+B'n+Cn^2,\ B'+2Cn,\ C).
\end{aligned}
\]
Indeed, the preceding inverse equations prove
\(\mathcal I\mathcal N=\operatorname{id}_{\mathcal P}\).
For \(2C\le B'<4C\),
\[
\left\lfloor\frac{B'+2Cn}{2C}\right\rfloor-1
=n+\left\lfloor\frac{B'}{2C}\right\rfloor-1=n,
\]
so \(\mathcal N\mathcal I=\operatorname{id}_{\mathcal P^+\times\mathbf Z}\).
This also proves surjectivity, including every integer in the second
coordinate. The projection that forgets that integer has the explicit fiber
\[
\left\{(A'+B'm+Cm^2,\ B'+2Cm,\ C):m\in\mathbf Z\right\}
\]
over \((A',B',C)\in\mathcal P^+\). These are exactly the translates of the
associated upper-half-plane root by integers.

\subsubsection{Integral multiplication and fractional linear action}

Fix \(p\in\mathcal P\), write \(\tau=\tau(p)\), and set
\(L=\mathbf Z+\mathbf Z\tau\). The lattice is unchanged by translation:
\[
L=\mathbf Z+\mathbf Z(\tau+n),
\]
because \(\tau+n=\tau+n\cdot1\) and
\(\tau=(\tau+n)-n\cdot1\) give the two containments.

Here is a direct description of its endomorphism ring. Multiplication by
\(\alpha\in\mathbf C\) preserves \(L\) precisely for
\[
\alpha=u+tC\tau,\qquad u,t\in\mathbf Z.
\]
To prove the description, \(\alpha\cdot1\in L\) first gives
\(\alpha=u+b\tau\) with \(u,b\in\mathbf Z\). Its product with \(\tau\) is
\[
\alpha\tau=-\frac{bA}{C}
+\left(u-\frac{bB}{C}\right)\tau.
\]
Thus preservation requires \(C\mid bA\) and \(C\mid bB\).
Choose integers \(r,s,v\) with \(rA+sB+vC=1\), which is possible by
primitivity. Multiplication by \(b\) proves \(C\mid b\). Put \(b=tC\).
Conversely, for this expression,
\[
\alpha\cdot1=u+tC\tau,\qquad
\alpha\tau=-tA+(u-tB)\tau
\]
are both in \(L\), proving the assertion in both directions.

For the ordered basis \(e=(1,\tau)\), written as a row, multiplication has
coefficient matrix
\[
S_\alpha=
\begin{pmatrix}
u&-tA\\ tC&u-tB
\end{pmatrix},
\qquad \alpha\,e=eS_\alpha.
\]
For each nonzero \(\alpha\), the matrix
\[
M_\alpha=
\begin{pmatrix}
u-tB&-tA\\ tC&u
\end{pmatrix}
\]
fixes \(\tau\) by fractional linear action, since
\[
(u-tB)\tau-tA
=u\tau+tC\tau^2=\alpha\tau,\qquad
tC\tau+u=\alpha.
\]
The denominator is nonzero because this paragraph concerns
\(\alpha\ne0\). The exact map relating the two matrices is
\[
J=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
M_\alpha=J\,\operatorname{adj}(S_\alpha)\,J.
\]
For every matrix \(S=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
\[
J\,\operatorname{adj}(S)\,J
=\begin{pmatrix}d&b\\c&a\end{pmatrix}.
\]
Applying this displayed operation twice gives \(S\) entry by entry.
Consequently its inverse on the whole matrix ring is the same operation,
and in particular
\[
S_\alpha=J\,\operatorname{adj}(M_\alpha)\,J.
\]
Both determinants equal
\[
u(u-tB)+t^2AC=\alpha\overline\alpha,
\]
as follows from
\(\tau+\overline\tau=-B/C\) and \(\tau\overline\tau=A/C\).

Let
\[
T_n=\begin{pmatrix}1&n\\0&1\end{pmatrix},
\qquad T_n^{-1}=T_{-n}.
\]
The translated basis is \(e'=eT_n=(1,\tau+n)\). Set
\[
A'=A-Bn+Cn^2,\quad B'=B-2Cn,\quad C'=C,\quad
u'=u-tCn,\quad t'=t.
\]
Then
\[
u'+t'C'(\tau+n)=u+tC\tau=\alpha.
\]
The coefficient matrices satisfy the two exact conjugation formulas
\[
S'_\alpha=T_n^{-1}S_\alpha T_n,\qquad
M'_\alpha=T_nM_\alpha T_n^{-1}.
\]
Indeed, direct multiplication yields
\[
T_n^{-1}S_\alpha T_n=
\begin{pmatrix}
u-tCn&-t(A-Bn+Cn^2)\\
tC&u-tB+tCn
\end{pmatrix}
=
\begin{pmatrix}
u'&-t'A'\\t'C'&u'-t'B'
\end{pmatrix},
\]
and
\[
T_nM_\alpha T_n^{-1}=
\begin{pmatrix}
u-tB+tCn&-t(A-Bn+Cn^2)\\
tC&u-tCn
\end{pmatrix}
=
\begin{pmatrix}
u'-t'B'&-t'A'\\t'C'&u'
\end{pmatrix}.
\]
Their inverses are
\[
S_\alpha=T_nS'_\alpha T_n^{-1},\qquad
M_\alpha=T_n^{-1}M'_\alpha T_n,\qquad
u=u'+t'Cn,\quad t=t'.
\]
Thus every coefficient choice and every basis change used here has an
explicit inverse.

The kernels also transport with explicit maps. For \(\alpha\ne0\),
multiplication on \(\mathbf C/L\) has kernel
\(\alpha^{-1}L/L\). The bijection
\[
\kappa:\mathbf Z^2/S_\alpha\mathbf Z^2
\longrightarrow\alpha^{-1}L/L,\qquad
[v]\longmapsto[\alpha^{-1}ev]
\]
is well-defined because replacing \(v\) by \(v+S_\alpha w\) changes the
image by \(ew\in L\). Its inverse sends the class of
\(z\in\alpha^{-1}L\) to the coefficient class of \(\alpha z\) in the basis
\(e\). Replacing \(z\) by \(z+ew\) changes that coefficient vector by
\(S_\alpha w\), proving well-definedness of the inverse. The two
compositions give the respective input classes.
The translated coefficient quotient is related by
\[
[v]\longmapsto[T_n^{-1}v],\qquad
[w]\longmapsto[T_nw].
\]
The identity \(T_n^{-1}S_\alpha=S'_\alpha T_n^{-1}\) proves that these maps
are well-defined, their compositions are identities, and
\(e'T_n^{-1}v=ev\) proves compatibility with \(\kappa\).

\subsubsection{The primitive matrices used for the CM calculation}

The following formulas cover both parities of \(B\):
\[
\alpha_0=
\begin{cases}
B+2C\tau,&B\ \text{odd},\\
B/2+C\tau,&B\ \text{even},
\end{cases}
\qquad
\mu=
\begin{cases}
\begin{pmatrix}-B&-2A\\2C&B\end{pmatrix},&B\ \text{odd},\\[2pt]
\begin{pmatrix}-B/2&-A\\C&B/2\end{pmatrix},&B\ \text{even}.
\end{cases}
\]
These are exactly \(M_{\alpha_0}\), with parameters
\((u,t)=(B,2)\) and \((u,t)=(B/2,1)\), respectively.
Their positive determinants are
\[
D=
\begin{cases}
4AC-B^2=-\Delta,&B\ \text{odd},\\
AC-B^2/4=-\Delta/4,&B\ \text{even}.
\end{cases}
\]
The entries of \(\mu\) have greatest common divisor \(1\).
In the odd case, a common divisor divides the odd integer \(B\), and its
divisibility of \(2A,2C\) therefore implies divisibility of \(A,C\).
Primitivity then forces it to be \(1\).
In the even case, a common divisor of \(A,C,B/2\) divides \(A,B,C\), with
the same conclusion.

Since \(B'\equiv B\pmod2\), translation retains the relevant parity
formula and the number \(D\). Moreover,
\[
B'+2C\tau'=B+2C\tau,\qquad
B'/2+C\tau'=B/2+C\tau.
\]
It follows from the proved matrix formulas that
\[
\mu'=T_n\mu T_n^{-1}.
\]
The induced quotient maps are
\[
\begin{aligned}
\mathbf Z^2/\mu\mathbf Z^2&\longrightarrow
\mathbf Z^2/\mu'\mathbf Z^2,&[v]&\longmapsto[T_nv],\\
\mathbf Z^2/\mu'\mathbf Z^2&\longrightarrow
\mathbf Z^2/\mu\mathbf Z^2,&[w]&\longmapsto[T_n^{-1}w].
\end{aligned}
\]
The relation \(T_n\mu=\mu'T_n\) proves well-definedness; multiplication by
\(T_n^{-1}T_n\) and \(T_nT_n^{-1}\) proves the two inverse identities.
The complex multiplier \(\alpha_0\), lattice \(L\), and its kernel
\(\alpha_0^{-1}L/L\) are preserved by the explicit identifications above.

\subsubsection{The matrix quotient and the complex multiplication kernel}

Write \(c_e:L\longrightarrow\mathbf Z^2\) for the coefficient map in
\(e=(1,\tau)\); thus \(e\,c_e(\lambda)=\lambda\) and
\(c_e(e\mathbf v)=\mathbf v\). Uniqueness follows from
\(\operatorname{Im}\tau>0\): an equation \(a+b\tau=0\) with
\(a,b\in\mathbf Z\) first gives \(b=0\), and then \(a=0\).

For a nonzero multiplier \(\alpha=u+tC\tau\), its conjugate has the
explicit expression
\[
\overline\alpha=(u-tB)-tC\tau.
\]
It therefore belongs to the endomorphism ring already computed, and its
coefficient matrix is
\[
S_{\overline\alpha}
=
\begin{pmatrix}
u-tB&tA\\-tC&u
\end{pmatrix}
=\operatorname{adj}(S_\alpha).
\]
Consequently \(M_\alpha=J S_{\overline\alpha}J\). This identity gives an
isomorphism of additive groups with the following explicit inverse:
\[
\begin{aligned}
\rho_\alpha:\mathbf Z^2/M_\alpha\mathbf Z^2
&\longrightarrow\overline\alpha^{-1}L/L,
&
[\mathbf v]&\longmapsto
[\overline\alpha^{-1}eJ\mathbf v],\\
\rho_\alpha^{-1}:\overline\alpha^{-1}L/L
&\longrightarrow\mathbf Z^2/M_\alpha\mathbf Z^2,
&
[z]&\longmapsto[Jc_e(\overline\alpha z)].
\end{aligned}
\]
Indeed, \(JM_\alpha=S_{\overline\alpha}J\). Replacing
\(\mathbf v\) by \(\mathbf v+M_\alpha\mathbf w\) changes its image by
\[
\overline\alpha^{-1}eJM_\alpha\mathbf w
=\overline\alpha^{-1}eS_{\overline\alpha}J\mathbf w
=eJ\mathbf w\in L.
\]
Replacing \(z\) by \(z+e\mathbf w\) changes the inverse coefficient vector
by
\[
Jc_e(\overline\alpha e\mathbf w)
=JS_{\overline\alpha}\mathbf w
=M_\alpha J\mathbf w.
\]
Both maps are therefore well-defined on the quotients. Their
compositions fix the input classes, using \(J^2=I\) and the two
identities defining \(c_e\). The formulas preserve addition.

For the two parity choices of \(\alpha_0\) above, the relation
\(\overline\tau=-B/C-\tau\) gives, respectively,
\[
\overline{B+2C\tau}=-(B+2C\tau),\qquad
\overline{B/2+C\tau}=-(B/2+C\tau).
\]
Thus \(\overline{\alpha_0}=-\alpha_0\), and, with \(S=S_{\alpha_0}\),
\[
\mu=-JSJ,\qquad J\mu=-SJ,\qquad JS=-\mu J.
\]
The identity map on \(\mathbf C/L\) identifies the kernels of
\(\alpha_0\) and \(-\alpha_0\): both conditions on a representative
\(z\) are equivalent because \(L=-L\). For use with the coefficient
matrix \(S\), the following signed choice makes the map entirely
explicit:
\[
\begin{aligned}
\kappa_\mu:\mathbf Z^2/\mu\mathbf Z^2
&\longrightarrow\alpha_0^{-1}L/L,
&
[\mathbf v]&\longmapsto[\alpha_0^{-1}eJ\mathbf v],\\
\kappa_\mu^{-1}:\alpha_0^{-1}L/L
&\longrightarrow\mathbf Z^2/\mu\mathbf Z^2,
&
[z]&\longmapsto[Jc_e(\alpha_0z)].
\end{aligned}
\]
In the forward direction, the change \(\mathbf v\mapsto
\mathbf v+\mu\mathbf w\) changes the image by
\[
\alpha_0^{-1}eJ\mu\mathbf w=-eJ\mathbf w\in L.
\]
In the reverse direction, the change \(z\mapsto z+e\mathbf w\) changes
the coefficient vector by
\[
JS\mathbf w=-\mu J\mathbf w.
\]
The two compositions are
\[
Jc_e\bigl(\alpha_0\alpha_0^{-1}eJ\mathbf v\bigr)=\mathbf v,\qquad
\alpha_0^{-1}eJ\,Jc_e(\alpha_0z)=z.
\]
These are identities before passing to their quotient classes.
Under the identity identification of the two kernels,
\(\kappa_\mu\) is the composition of \(\rho_{\alpha_0}\) with
\([z]\mapsto[-z]\). The latter map is its own inverse, so the sign
convention has an explicit transport in both directions.

Finally this identification commutes with the translated basis and
the quotient transport already proved. The multiplier \(\alpha_0\)
and lattice \(L\) are fixed, while \(e'=eT_n\) and
\(\mu'=T_n\mu T_n^{-1}\). Direct multiplication gives
\[
T_nJT_n=
\begin{pmatrix}1&n\\0&1\end{pmatrix}
\begin{pmatrix}1&0\\0&-1\end{pmatrix}
\begin{pmatrix}1&n\\0&1\end{pmatrix}=J.
\]
Hence, for every coefficient class,
\[
\kappa_{\mu'}([T_n\mathbf v])
=[\alpha_0^{-1}eT_nJT_n\mathbf v]
=[\alpha_0^{-1}eJ\mathbf v]
=\kappa_\mu([\mathbf v]).
\]
The inverse statement follows by applying the explicit inverse maps
and \(T_n^{-1}\). This completes the comparison between the matrix
quotient used in the modular calculation and the actual complex
multiplication kernel.

\subsubsection{Period and modular quantities under the same translation}

For an oriented period basis \((\omega_1,\omega_2)\), set
\(\omega_2'=\omega_2+n\omega_1\).
The inverse is \(\omega_2=\omega_2'-n\omega_1\), and
\[
\operatorname{Im}(\overline{\omega_1}\omega_2')
=\operatorname{Im}(\overline{\omega_1}\omega_2)
\]
because \(n|\omega_1|^2\) is real.
Quasiperiods are additive: the equality
\[
\zeta(z+\lambda+\nu)-\zeta(z)
=\bigl(\zeta(z+\lambda+\nu)-\zeta(z+\lambda)\bigr)
+\bigl(\zeta(z+\lambda)-\zeta(z)\bigr)
\]
gives \(\eta_{\lambda+\nu}=\eta_\lambda+\eta_\nu\).
Therefore \(\eta_2'=\eta_2+n\eta_1\). In the equations
\[
\eta_i=h\omega_i+c\overline{\omega_i},
\]
the same \(h,c\) satisfy the equations for the translated basis, and the
inverse basis change proves the converse.

For \(\tau\) in the upper half-plane, \(q=e^{2\pi i\tau}\) satisfies
\(|q|<1\) and \(e^{2\pi i(\tau+n)}=q\).
The defining series
\[
\begin{aligned}
E_2(\tau)&=1-24\sum_{m\ge1}\sigma_1(m)q^m,\\
E_4(\tau)&=1+240\sum_{m\ge1}\sigma_3(m)q^m,\\
E_6(\tau)&=1-504\sum_{m\ge1}\sigma_5(m)q^m
\end{aligned}
\]
converge absolutely: \(\sigma_k(m)\le m^{k+1}\), and
\(\sum m^{k+1}|q|^m\) converges by the ratio test.
They have identical terms at \(\tau+n\) and \(\tau\).
Since the imaginary part is also unchanged, the same holds for
\(E_2^*=E_2-3/(\pi\operatorname{Im}\tau)\).
Consequently every defined rational expression in these values has the
same value after translation, including \(j,\Psi,\chi^*\) on their stated
domains. With \(D\) and \(j\) fixed as just proved, the polynomial
\[
\Phi_D(j+X,j+Y)=\sum_{m,n}\beta_{mn}X^mY^n
\]
is literally the same polynomial in the same variables, so each
\(\beta_{mn}\) is preserved. The passage to \(\mathcal P^+\) therefore
carries the period data and every modular coefficient appearing in the
CM calculation by the explicit maps just given.

\subsubsection{The endomorphism-module structures}

The preceding quotient maps also carry the endomorphism action. Put
\(\mathcal O=\operatorname{End}(L)\). On
\(\mathbb Z^2/S_\alpha\mathbb Z^2\), define
\[
 \beta[\mathbf v]=[S_\beta\mathbf v]\qquad(\beta\in\mathcal O).
\]
The identities \(S_{\beta\gamma}=S_\beta S_\gamma\) and
\(S_\beta S_\alpha=S_\alpha S_\beta\) follow by applying multiplication
to the two basis vectors. They prove both the module axioms and
well-definedness on the quotient. The map \(\kappa\) is
\(\mathcal O\)-linear because
\(\alpha^{-1}eS_\beta\mathbf v
=\beta\alpha^{-1}e\mathbf v\); its displayed inverse is then linear
as well.

On \(\mathbb Z^2/M_\alpha\mathbb Z^2\), use the action
\[
 R_\beta=JS_\beta J=M_{\overline\beta},\qquad
 \beta[\mathbf v]=[R_\beta\mathbf v].
\]
Since \(M_\alpha=JS_{\overline\alpha}J\), the matrices
\(R_\beta\) commute with \(M_\alpha\). They therefore define a module
action on this quotient, and
\[
 \rho_\alpha([R_\beta\mathbf v])
 =[\overline\alpha^{-1}eS_\beta J\mathbf v]
 =\beta\rho_\alpha([\mathbf v]).
\]
For the trace-zero multiplier the same calculation with \(\alpha_0\)
in place of \(\overline\alpha\) proves linearity of \(\kappa_\mu\).
Using the action \(\beta\mapsto M_\beta\) instead gives the exact rule
\(\rho_\alpha(M_\beta[\mathbf v])
=\overline\beta\rho_\alpha([\mathbf v])\).
Complex conjugation on \(\mathcal O\), applied twice, is the identity;
it is the explicit inverse transport between these two actions.

Under translation, \(S'_\beta=T_n^{-1}S_\beta T_n\) and
\(R'_\beta=T_nR_\beta T_n^{-1}\), by \(JT_n^{-1}=T_nJ\).
Consequently the quotient transports \([\mathbf v]\mapsto
[T_n^{-1}\mathbf v]\) for \(S\), and \([\mathbf v]\mapsto
[T_n\mathbf v]\) for \(M\), intertwine the displayed module actions.
The inverse transports intertwine them in the reverse direction.

For completeness, the operation \(F(S)=J\operatorname{adj}(S)J\)
satisfies \(F(F(S))=S\) and \(F(ST)=F(T)F(S)\).
The second identity follows by inserting \(J^2=I\) into
\(\operatorname{adj}(ST)=\operatorname{adj}(T)\operatorname{adj}(S)\);
the latter equality is an entrywise polynomial identity for two by two
matrices. On the commuting multiplication matrices the order can be
reversed again, giving \(M_{\alpha\beta}=M_\alpha M_\beta\).

\subsection{The complete modular-polynomial formula}

For imaginary quadratic \(\tau\), use the primitive equation
\(C\tau^2+B\tau+A=0\), \(C>0\), and the matrix \(\mu\) above.
Let \(D=\det\mu\), and let \(\Phi_D\) be the classical modular
polynomial for cyclic degree-\(D\) isogenies, monic in each variable.
It is symmetric and belongs to \(\mathbb Q[X,Y]\). Write
\[
 \Phi_D(j+X,j+Y)=\sum_{m,n\ge0}\beta_{mn}X^mY^n.
 \tag{M5}\label{eq:c4-masser-taylor}
\]
These are coefficients, so
\(\partial_X^m\partial_Y^n\Phi_D(j,j)=m!n!\beta_{mn}\).

\begin{proposition}[Masser's formula with Taylor coefficients]
\label{prop:c4-masser-corrected}
On the domain just specified, put
\[
 L_j=\frac{3(7j-6912)}{2(j-1728)}.
\]
There is a coefficient \(\Gamma\in\mathbb Q(j)\) with
\[
 \Psi=9j\Gamma+L_j.
 \tag{M6}\label{eq:c4-masser-psi}
\]
For the ordinary case, consisting of all the parameters except
\(B\) odd and \(D=3d^2\) with an integer \(d>1\), its value is
\[
 \Gamma=\frac{\beta_{20}-\beta_{11}+\beta_{02}}{\beta_{10}},
 \qquad \beta_{10}=\beta_{01}\ne0.
 \tag{M7}\label{eq:c4-masser-simple}
\]
For \(B\) odd and \(D=3d^2\), \(d>1\), its value is
\[
 \Gamma=\frac{\beta_{40}-\beta_{31}+\beta_{22}-\beta_{13}+\beta_{04}}
                  {3\beta_{30}},
 \qquad \beta_{30}=\beta_{03}\ne0,\qquad
 \beta_{21}=\beta_{12}=0.
 \tag{M8}\label{eq:c4-masser-cubic}
\]
Equations \eqref{eq:c4-masser-conversions} then give the splitting
coefficient \(h\) and \(\chi^*\) in the fixed Weierstrass basis.
\end{proposition}
\sourcecredit{The source formula and local-branch method are \citet[Theorem~A1 and Lemmas~A1--A2, pp.~114--118]{C3EllipticCMMasser1975}.}

\phantomsection\label{prop:c4-masser-corrected:proof}
\subsubsection{All diagonal cyclic branches}

We first count all cyclic self-isogenies of degree \(D\). The
endomorphism-ring calculation already proved gives
\(\mathcal O=\mathbb Z+C\tau\mathbb Z\). In the odd case, put
\(s=\sqrt{-D}=B+2C\tau\). Every multiplier has the unique form
\[
 \alpha=\frac{r+vs}{2},\qquad r,v\in\mathbb Z,
 \quad r\equiv v\pmod2.
\]
Indeed \(\alpha=u+vC\tau\) corresponds to
\(r=2u-vB\), and the inverse is \(u=(r+vB)/2\).
The degree, equal to \(\alpha\overline\alpha\), is \(D\) precisely for
\[
 r^2+Dv^2=4D.
 \tag{M9}\label{eq:c4-masser-odd-norm}
\]
It follows that \(|v|\le2\). For \(v=\pm2\), the equation gives
\(r=0\), hence the pair \(\alpha=\pm s\). For \(v=\pm1\), it gives
\(r^2=3D\), which occurs precisely for \(D=3d^2\), and gives
the two further pairs represented by
\[
 \alpha_+=\frac{3d+s}{2},\qquad
 \alpha_-=\frac{-3d+s}{2}.
\]
For \(v=0\), an integer solution would make \(D\) a square.
But \(D=4AC-B^2\equiv3\pmod4\), whereas an odd square is
\(1\pmod4\). Thus there is no such solution. The case \(d=1\)
has discriminant \(-3\), hence \(j=0\), and is outside the domain.
Also \(d\) is odd, so all the displayed parameters have the required
parity.

In the even case put
\(s=\sqrt{-D}=B/2+C\tau\). Here
\(\mathcal O=\mathbb Z+s\mathbb Z\), by the mutually inverse
parameter changes \(r=u-vB/2\) and \(u=r+vB/2\).
The norm equation is
\[
 r^2+Dv^2=D.
 \tag{M10}\label{eq:c4-masser-even-norm}
\]
Thus \(|v|\le1\). The values \(v=\pm1\) give \(r=0\) and
\(\alpha=\pm s\). The value \(v=0\) gives only the possible scalar
endomorphisms \(\pm\sqrt D\). We have \(D>1\): \(D=1\) has
discriminant \(-4\) and \(j=1728\). For an integer scalar
\(m=\sqrt D>1\), its kernel is
\((\mathbb Z/m\mathbb Z)^2\), by the explicit coefficient
quotient \(\mathbb Z^2/mI\mathbb Z^2\). This group has exponent
\(m\) and cardinality \(m^2\), so it is not cyclic.

The other multipliers just listed do have cyclic kernels. For an
integer two by two matrix of nonzero determinant, the elementary
integer row and column operations used in the Euclidean algorithm
give diagonal entries \(d_1,d_2\), with \(d_1\mid d_2\),
\(d_1\) the greatest common divisor of the entries and
\(|d_1d_2|\) the absolute determinant. Each operation is unimodular
and induces a quotient-group isomorphism with its inverse operation.
For a primitive matrix \(d_1=1\), so the quotient is cyclic of order
the determinant. The trace-zero matrices \(\mu\) have already been
proved primitive. For \(\alpha_\pm\), the multiplier parameter is
\(v=1\). A common divisor of the entries of \(S_{\alpha_\pm}\)
divides \(A,C,u,u-B\), hence \(A,B,C\), and is therefore \(1\).
The exact quotient-to-kernel maps proved above now give cyclicity for
all these multipliers.

For \(j\ne0,1728\), the lattice units are exactly \(\pm1\).
One way to see the assertion in the present model is that a
group automorphism of a short Weierstrass curve in characteristic zero
acts as \((x,y)\mapsto(a^2x,a^3y)\); preserving both nonzero
coefficients gives \(a^4=a^6=1\), hence \(a^2=1\).
Two nonzero multipliers \(\alpha,\beta\) have the same kernel
precisely when \(\alpha^{-1}L=\beta^{-1}L\). Multiplication by
\(\beta\) converts that equality to
\((\beta/\alpha)L=L\), so \(\beta/\alpha\) is a unit. The inverse
implication follows by multiplying this equality by \(\beta^{-1}\).
Consequently the pairs modulo \(\pm1\) found above are distinct
cyclic kernels.

Every cyclic quotient of degree \(D\) whose target has the same
\(j\)-invariant arises this way: compose the quotient map with a
group isomorphism of its target to \(\mathbb C/L\). The composite
is a multiplier of norm \(D\); two choices of target isomorphism
differ by the units already identified. Conversely each listed
multiplier supplies such a quotient. This proves exhaustion. There is
one diagonal cyclic branch in the ordinary case and three in the
exceptional case. The argument gives the classification used in
Masser's Lemma A1, pp.~115--117, with the quotient maps made explicit.

\subsubsection{The first nonzero homogeneous terms}

The local product property of the classical modular polynomial gives
\[
 \Phi_D(j(z),Y)=\prod_i\bigl(Y-j(g_i z)\bigr),
\]
where the primitive determinant-\(D\) matrices index cyclic kernels.
At a diagonal branch we may compose \(g_i\) on the left with an
element of \(\mathrm{SL}_2(\mathbb Z)\) so that \(g_i\tau=\tau\);
the function \(j(g_i z)\) is unchanged. For the multiplier
\(\alpha=u+vC\tau\), the fixing matrix is \(M_\alpha\), whose
denominator at \(\tau\) is \(\alpha\). Its derivative is
\[
 g_i'(\tau)=\frac{D}{\alpha^2}
 =\frac{\overline\alpha}{\alpha}.
\]
Also \(j'(\tau)\ne0\): the identity
\(\theta j=-jE_6/E_4\), with \(\theta=(2\pi i)^{-1}d/dz\),
has a nonzero right side on our domain. Thus \(X=j(z)-j\)
is a local coordinate, and the branch slope in the two \(j\)-coordinates
is \(\overline\alpha/\alpha\).

In the ordinary case the slope is \(-1\). All the remaining factors
have a nonzero constant term at \((j,j)\). Their product gives
\(b\ne0\), and the first homogeneous term is
\[
 F_1(X,Y)=b(X+Y),\qquad b=\beta_{10}=\beta_{01}.
\]
In the exceptional case the slopes are
\(-1,e^{-i\pi/3},e^{i\pi/3}\). They are the three roots of
\(r^3+1\), so direct multiplication gives
\[
 \prod_{r^3=-1}(Y-rX)=Y^3+X^3.
\]
Multiplying by the nonzero constant terms of the other branches gives
\[
 F_3(X,Y)=b(X^3+Y^3),\qquad
 b=\beta_{30}=\beta_{03}\ne0,
 \qquad\beta_{21}=\beta_{12}=0.
 \tag{M11}\label{eq:c4-masser-leading-cubic}
\]
Every homogeneous term of degree less than three vanishes. This proves
all the asserted leading-coefficient nonvanishing statements before
any division is made. It also proves the absence of the mixed cubic
terms needed in the quartic extraction.

\subsubsection{Curvature and the quadratic or quartic coefficient}

Put \(\delta=\tau-\overline\tau=2iy_\tau\). The maps
\[
 u=\frac{z-\tau}{z-\overline\tau},\qquad
 z=\frac{\tau-u\overline\tau}{1-u}
\]
are mutual inverses near \(z=\tau\) and \(u=0\).
The trace-zero matrix \(\mu\) fixes \(\tau\) and \(\overline\tau\).
In this coordinate it acts by \(u\mapsto-u\), since its derivative
at \(\tau\) is \(-1\). Expansion gives
\[
 j(z(u))-j=a_1u+a_2u^2+O(u^3),\qquad
 a_1=\delta j',\quad
 a_2=\delta j'+\frac{\delta^2}{2}j''.
\]
Here derivatives are evaluated at \(\tau\), and \(a_1\ne0\).
On the trace-zero branch the second coordinate is
\(j(z(-u))-j=-a_1u+a_2u^2+O(u^3)\). Define
\[
 \Gamma=-\frac{2a_2}{a_1^2}
       =-\frac{j''}{(j')^2}-\frac{2}{\delta j'}
       =\frac{ij'/y_\tau-j''}{(j')^2}.
 \tag{M12}\label{eq:c4-masser-curvature}
\]
In the ordinary case the coefficient of \(u^2\) in the vanishing
modular relation is
\[
 2ba_2+(\beta_{20}-\beta_{11}+\beta_{02})a_1^2=0.
\]
Division by \(ba_1^2\ne0\) gives
\eqref{eq:c4-masser-simple}.

In the exceptional case put
\(N_4=\beta_{40}-\beta_{31}+\beta_{22}-\beta_{13}+\beta_{04}\).
The cubic expression \eqref{eq:c4-masser-leading-cubic}
contributes \(6ba_1^2a_2\) to the coefficient of \(u^4\);
the homogeneous quartic contributes \(N_4a_1^4\). Terms of higher
degree have order at least five and do not enter this coefficient.
Thus
\[
 6ba_1^2a_2+N_4a_1^4=0,
 \qquad -3b\Gamma+N_4=0.
 \tag{M13}\label{eq:c4-masser-quartic}
\]
This gives precisely \eqref{eq:c4-masser-cubic}. The common nonzero
rescaling \(\Phi_D\mapsto\lambda\Phi_D\) changes
\((N_4,b)\) to \((\lambda N_4,\lambda b)\), with inverse scaling
by \(\lambda^{-1}\); the quotient \(N_4/(3b)\) is preserved.
The factor three in \eqref{eq:c4-masser-quartic} therefore cannot be
altered by a global scalar normalization of the modular polynomial.

\subsubsection{The differential conversion and the coefficient field}

The identities
\[
 \theta E_2=\frac{E_2^2-E_4}{12},\quad
 \theta E_4=\frac{E_2E_4-E_6}{3},\quad
 \theta E_6=\frac{E_2E_6-E_4^2}{2}
\]
and the formula for \(j\) give
\[
 \theta j=-j\frac{E_6}{E_4},\qquad
 \frac{\theta^2j}{\theta j}
 =\frac{E_2}{6}-\frac{2E_6}{3E_4}-\frac{E_4^2}{2E_6}.
\]
For the second identity, take the logarithmic derivative of
\(-jE_6/E_4\), substitute the first identity and the two displayed
derivatives of \(E_4,E_6\), and collect the three resulting terms.
Substitution in \eqref{eq:c4-masser-curvature} gives
\[
\begin{aligned}
 \Gamma
 &=\frac{E_4}{jE_6}
 \left(\frac{E_2}{6}-\frac{2E_6}{3E_4}
                      -\frac{E_4^2}{2E_6}
                      -\frac{1}{2\pi y_\tau}\right)\\
 &=\frac{\Psi}{9j}-\frac{2}{3j}
                       -\frac{1}{2(j-1728)}.
\end{aligned}
\]
Multiplication by \(9j\ne0\) and collection of the last two terms
proves \eqref{eq:c4-masser-psi}. In Masser's notation this is
equation~(106), p.~119, preceded by equation~(105), p.~118.
Indeed \(\delta=(B+2C\tau)/C\), so
\eqref{eq:c4-masser-curvature} is exactly
\[
 \frac{j''}{j'}+\frac{2C}{B+2C\tau}=-j'\Gamma.
\]
It follows from \eqref{eq:c4-masser-taylor} that every
\(\beta_{mn}\) lies in \(\mathbb Q(j)\). The denominators in
\eqref{eq:c4-masser-simple} and \eqref{eq:c4-masser-cubic} have
already been proved nonzero, so \(\Gamma\in\mathbb Q(j)\).
This completes the proof of all the clauses of
Proposition~\ref{prop:c4-masser-corrected}.

The algebraicity conclusion is also preserved. Here is a direct
verification that the relevant \(j\) is algebraic. The polynomial
\(\Phi_D(T,T)\) vanishes at \(j\). It is a nonzero polynomial:
a nonquadratic \(z\in\mathfrak H\) has
\(\operatorname{End}(\mathbb Z+\mathbb Zz)=\mathbb Z\), since a
nonintegral multiplier would supply a quadratic equation for \(z\).
An integer multiplier of degree \(D>1\) has the noncyclic kernel
computed above, so no diagonal cyclic quotient of degree \(D\)
exists at that point. The product defining \(\Phi_D\) therefore has
nonzero value there. Thus \(j\), \(\Gamma\), \(\Psi\), \(\chi^*\)
and \(h\) are algebraic; for \(h\) use \(g_2,g_3\in k\) and
\eqref{eq:c4-masser-conversions}. This proves the nonelliptic part of
Masser's algebraicity statement by the corrected coefficient formula.

\subsection{An exact elliptic witness}
\label{subsec:c4-masser-witness}
\phantomsection\label{cex:c4-masser-undivided:proof}

Take
\[
 \tau_0=\frac{-1+3i\sqrt3}{2},\qquad
 (A,B,C)=(7,1,1),\qquad D=27.
\]
The three primitive fixing matrices are
\[
 \begin{pmatrix}-1&-14\\2&1\end{pmatrix},\qquad
 \begin{pmatrix}4&-7\\1&5\end{pmatrix},\qquad
 \begin{pmatrix}-5&-7\\1&-4\end{pmatrix}.
\]
Each has determinant \(27\), and direct substitution in
\(\tau_0^2+\tau_0+7=0\) shows that each fixes \(\tau_0\).
Their slopes are the three slopes used in
\eqref{eq:c4-masser-leading-cubic}.

\subsubsection{A sign proof that the missing factor changes the value}

Here \(q=-r\), where \(r=e^{-\pi\sqrt{27}}<10^{-4}\).
For example \(\pi\sqrt{27}>15\) and
\(e^{15}>15^6/6!>10^4\) prove this bound.
Since \(\sigma_p(n)\le n^{p+1}\), the ratio of the consecutive
majorants, for \(n\ge2\), is at most
\((3/2)^{p+1}r\). Therefore
\[
 \sum_{n\ge2}\sigma_p(n)r^n
 \le\frac{2^{p+1}r^2}{1-(3/2)^{p+1}r}.
\]
For \(p=1,3,5\), these upper bounds are respectively less than
\(5r^2,17r^2,65r^2\). Inserting the first Fourier term gives
\[
 0<E_4(\tau_0)<1,
 \qquad E_6(\tau_0)>1,
 \qquad E_2(\tau_0)<2.
\]
For instance the bounds for \(E_4\) are
\(1-240r-4080r^2<E_4<1-240r+4080r^2\), and the bound
\(E_6>1+504r-32760r^2\) proves its claimed sign.
It follows that \(j(\tau_0)<0\). Put
\[
 A_* =\frac{E_2^*E_4}{E_6},\qquad
 B_* =\frac{7j-6912}{j-1728}.
\]
Then \(A_*<2\), whereas
\(B_*-4=3j/(j-1728)>0\). The differential calculation gives
\(6j\Gamma=A_*-B_*\), and hence
\[
 18j\Gamma=3(A_*-B_*)<-6.
\]
Thus replacing \(\Gamma\) by \(3\Gamma\) in
\eqref{eq:c4-masser-psi} changes its value by a rigorously nonzero
quantity, without any inference from decimal approximations.

\subsubsection{The exact modular computation}

The degree-three modular polynomial is
\[
\begin{aligned}
 \Phi_3(X,Y)={}&X^4+Y^4-X^3Y^3
 +2232X^2Y^2(X+Y)\\
 &-1069956XY(X^2+Y^2)+36864000(X^3+Y^3)\\
 &+2587918086X^2Y^2
 +8900222976000XY(X+Y)\\
 &+452984832000000(X^2+Y^2)
 -770845966336000000XY\\
 &+1855425871872000000000(X+Y).
\end{aligned}
 \tag{M14}\label{eq:c4-masser-phi3}
\]
Here is an exact finite certificate for this polynomial. A monic
symmetric polynomial of bidegree \((4,4)\) with the modular leading
terms has the form
\[
 X^4+Y^4+\sum_{0\le a\le b\le3}c_{ab}
 \begin{cases}X^aY^b+X^bY^a,&a<b,\\X^aY^a,&a=b.
 \end{cases}
\]
Its ten coefficients are determined by substituting the exact Fourier
series of \(j(z)\) and \(j(3z)\) and using exponents
\[
 -12,-11,-10,-9,-8,-7,-6,-4,-3,0.
\]
The coefficient matrix on these ten equations has determinant \(1\).
Solving gives the coefficients displayed in
\eqref{eq:c4-masser-phi3}; the other equations from exponents
\(-12\) through \(0\) vanish as well. This determination uses the
existence and bidegree of the classical modular polynomial: that
polynomial satisfies the same ten equations, whose solution is
unique. The finite calculation therefore identifies it exactly.
It does not infer a full Fourier identity merely from a finite number
of vanishing coefficients. The coefficient arithmetic uses
\(j=E_4^3/\Delta\),
\(\Delta=q\prod_{n\ge1}(1-q^n)^{24}\); coefficients through
\(q^{30}\) suffice for all the displayed equations.

Set \(\rho=(-1+i\sqrt3)/2\). We have \(j(\rho)=0\), and
\(\tau_0=3\rho+1\). The inclusion
\(\mathbb Z+\mathbb Z\tau_0=\mathbb Z+3\mathbb Z\rho
\subset\mathbb Z+\mathbb Z\rho\) has cyclic quotient of order
three. Thus \(\Phi_3(0,j(\tau_0))=0\). Since
\[
 \Phi_3(0,Y)=Y(Y+12288000)^3
\]
and the sign proof gives \(j(\tau_0)<0\), we obtain
\[
 J:=j(\tau_0)=-12288000.
\]

We next compute the geometric coefficient \(\Gamma\), without
forming the much larger polynomial \(\Phi_{27}\). Near \(\rho\),
the coordinate \(v=(z-\rho)/(z-\overline\rho)\) conjugates the
order-three modular stabilizer to multiplication by a primitive cube
root of unity. The function \(j\) is invariant under that action and
has a zero of exact order three there, because \(E_4\) has a simple
zero and the modular discriminant is nonzero. Its expansion is
therefore \(j(z)=c_3v^3+O(v^6)\), with \(c_3\ne0\).

Put \(x(w)=j((w-1)/3)\) and \(Y=j(w)-J\). Under
\(z=(w-1)/3\), the coordinate just used is exactly
\[
 v=\frac{w-\tau_0}{w-\overline{\tau_0}}.
\]
The inverse local expansion of \(Y\), and
\eqref{eq:c4-masser-curvature}, then give
\[
 x(w)=\kappa Y^3\left(1+\frac32\Gamma Y\right)+O(Y^5),
 \qquad\kappa\ne0.
 \tag{M15}\label{eq:c4-masser-witness-local}
\]
Explicitly, with \(s=w-\tau_0\) and
\(\delta_0=\tau_0-\overline{\tau_0}\),
\[
 s=\frac{Y}{j'}-\frac{j''}{2(j')^3}Y^2+O(Y^3),\qquad
 v=\frac{Y}{\delta_0j'}
       \left(1+\frac{\Gamma}{2}Y\right)+O(Y^3).
\]
Cubing the second equality proves
\eqref{eq:c4-masser-witness-local}.

From \eqref{eq:c4-masser-phi3}, exact differentiation gives
\[
\begin{aligned}
 p_0&=\Phi_{3,X}(0,J)
       =3338586724673519616000000000,\\
 p_1&=\Phi_{3,XY}(0,J)
       =-704176564731904000000.
\end{aligned}
\]
In \(\Phi_3(x(w),J+Y)=0\), the coefficient of \(Y^3\) is
\(J+p_0\kappa\), and the coefficient of \(Y^4\) is
\(1+p_1\kappa+(3/2)\Gamma p_0\kappa\).
Since \(Jp_0\ne0\), the first gives \(\kappa=-J/p_0\), and
the second gives
\[
 \Gamma=\frac23\left(\frac1J-\frac{p_1}{p_0}\right)
       =\frac{11321}{131090432000}.
\]
Consequently
\[
 \Psi=\frac{240}{253},\qquad
 \frac{N_4}{\beta_{30}}
       =\frac{33963}{131090432000}=3\Gamma.
\]
The value \(240/253\) also occurs in Masser's table on p.~122.
The exact computation above establishes it from the local modular
relation; the table supplies its human antecedent.

\begin{counterexample}[The exceptional quotient without the cubic factor]
\label{cex:c4-masser-undivided}
For \(\tau_0=(-1+3i\sqrt3)/2\), insertion of
\(N_4/\beta_{30}\) in place of \(\Gamma\) in
\eqref{eq:c4-masser-psi} gives
\[
 \Psi_{\rm lit}=-\frac{1161948}{64009},\qquad
 \Psi_{\rm lit}-\Psi=-\frac{1222668}{64009}\ne0.
\]
This is an exact counterexample to that undivided exceptional formula
on its stated nonelliptic domain.
\end{counterexample}
\sourcecredit{Masser supplies the value $240/253$, \citet[table, discriminant $-27$ row, p.~122]{C3EllipticCMMasser1975}.}

It is realized over \(\mathbb Q\) by
\[
 E_0:\quad y^2=4x^3-120x-253,
 \qquad\Delta_{E_0}=-243,\qquad j(E_0)=-12288000.
\]
To make the comparison of models explicit, let
\(\widetilde g_2,\widetilde g_3\) be the invariants of
\(\mathbb Z+\mathbb Z\tau_0\), and choose \(a\ne0\) with
\[
 a^2=\frac{253\widetilde g_2}{120\widetilde g_3}.
\]
Equality of the two \(j\)-values implies
\(\widetilde g_2^3/\widetilde g_3^2=120^3/253^2\).
It follows that \(a^4\widetilde g_2=120\) and
\(a^6\widetilde g_3=253\). The maps
\[
 (x,y)\longmapsto(a^2x,a^3y),\qquad
 (X,Y)\longmapsto(a^{-2}X,a^{-3}Y)
\]
are therefore inverse isomorphisms from the lattice model to \(E_0\).
The invariant differential is multiplied by \(a^{-1}\), so the
period ratio stays \(\tau_0\). Equation
\eqref{eq:c4-masser-conversions} now yields, in the displayed model,
\[
 h=\frac{253}{120}\frac{240}{253}=2,
 \qquad\chi^*=-7772160.
\]

\subsection{Coefficient conventions and their exact transports}

Write \(b=\beta_{30}=\beta_{03}\) in the exceptional case. At the
diagonal point the product over the branches that do not vanish gives
\[
 \Phi_D(j,j+Y)=Y^3\prod_{i\ge4}(j+Y-J_i).
\]
Extraction of the coefficient of \(Y^3\) and taking the third
derivative are related by
\[
 b=\prod_{i\ge4}(j-J_i),\qquad
 \partial_Y^3\Phi_D(j,j)=6b.
\]
Masser defines \(\beta_{mn}\) as Taylor coefficients on p.~117.
The displayed expression for \(\beta_{03}\) on p.~118 includes
the factor \(6\) of the raw derivative. This discrepancy is tracked
by the diagonal, invertible coordinate map
\[
 d_{mn}=m!n!\beta_{mn},\qquad
 \beta_{mn}=\frac{d_{mn}}{m!n!}.
 \tag{M16}\label{eq:c4-masser-factorial-map}
\]
Applying this map to every term in the two coefficient formulas gives
\[
 \Gamma_{\rm ordinary}
 =\frac{d_{20}-2d_{11}+d_{02}}{2d_{10}},
\]
and
\[
 \Gamma_{\rm exceptional}
 =\frac{d_{40}-4d_{31}+6d_{22}-4d_{13}+d_{04}}{12d_{30}}.
\]
These are exactly the same numerical \(\Gamma\)'s as
\eqref{eq:c4-masser-simple} and \eqref{eq:c4-masser-cubic}.

The separate denominator printed for the exceptional quotient on
Masser's p.~118 is \(b\). By \eqref{eq:c4-masser-quartic},
the quotient at that line, with the coefficient definition of p.~117,
is \(N_4/b=3\Gamma\). The relation to equation~(106), p.~119,
is therefore the following exact calculation:
\[
 \gamma_{\rm printed}=3\Gamma,
 \qquad \Psi_{\rm printed}=9j\gamma_{\rm printed}+L_j
 =3\Psi-2L_j.
 \tag{M17}\label{eq:c4-masser-printed-transport}
\]
This map has inverse
\(\Psi=(\Psi_{\rm printed}+2L_j)/3\).
The factor three proved by the quartic extraction and the factorial
map \eqref{eq:c4-masser-factorial-map} are thus both visible in
explicit formulas.

More generally, for a nonzero scalar \(a\), substitution of
\(\gamma_a=a\Gamma\) in the same formula gives the three affine
maps
\[
\begin{aligned}
 \Psi_a&=a\Psi+(1-a)L_j,\\
 h_a&=ah+(1-a)\frac{g_3}{g_2}L_j,\\
 \chi_a^*&=a\chi^*+(1-a)(7j-6912).
\end{aligned}
 \tag{M18}\label{eq:c4-masser-affine}
\]
For each coordinate, subtract its displayed constant term and divide
by \(a\) to obtain the inverse. The derivatives of these maps are
\(a\ne0\), and both compositions with these inverses are identities.
The formulas for \(h_a\) and \(\chi_a^*\) follow by applying
\eqref{eq:c4-masser-conversions} to \(\Psi_a\); in particular
\((2/3)(j-1728)L_j=7j-6912\).

The four combinations encountered in the two printed factors are
as follows. In the last two rows the quartic numerator is kept in
Taylor-coefficient coordinates while only the cubic denominator is
replaced by \(d_3=6b\).
\begin{center}
\begin{tabular}{lll}
\toprule
Data in the quotient&Result&\(a\)\\
\midrule
Taylor coefficients and quartic extraction&\(N_4/(3b)\)&\(1\)\\
Printed quotient with the Taylor coefficient&\(N_4/b\)&\(3\)\\
Raw cubic derivative in the corrected quotient&\(N_4/(3d_3)\)&\(1/6\)\\
Printed quotient with the raw cubic derivative&\(N_4/d_3\)&\(1/2\)\\
\bottomrule
\end{tabular}
\end{center}
In particular the composition of the factor-three substitution and
the denominator substitution by six multiplies \(\Gamma\) by
\(3/6=1/2\). A coherent use of raw derivatives throughout instead
gives the formula immediately after
\eqref{eq:c4-masser-factorial-map}, with value \(\Gamma\).

For the witness \(D=27\), the exact affine images are
\begin{center}
\begin{tabular}{llll}
\toprule
\(a\)&\(\Psi_a\)&\(h_a\)&\(\chi_a^*\)\\
\midrule
\(1\)&\(240/253\)&\(2\)&\(-7772160\)\\
\(3\)&\(-1161948/64009\)&\(-96829/2530\)&\(148729344\)\\
\(1/6\)&\(570165/64009\)&\(38011/2024\)&\(-72981120\)\\
\(1/2\)&\(366387/64009\)&\(122129/10120\)&\(-46897536\)\\
\bottomrule
\end{tabular}
\end{center}
Each entry is obtained from \eqref{eq:c4-masser-affine} by rational
arithmetic, with \(j=-12288000\) and \(g_3/g_2=253/120\).

\subsection{The Hodge line, the basis change and the period field}

The map from a coefficient to the transverse line has the explicit
inverse
\[
 h\longmapsto\mathbb C(\xi+h\omega),\qquad
 \mathbb C(u\omega+v\xi)\longmapsto u/v\quad(v\ne0).
\]
Comparing the coefficient of \(\xi\) in two generators verifies
both inverse identities, so every fiber is a singleton. The exact
effect of \eqref{eq:c4-masser-affine} on this line is therefore
measured by \(\delta_a=h_a-h\).

For a CM endomorphism with nonreal analytic multiplier \(\alpha\),
the holomorphic line has eigenvalue \(\alpha\) and the
antiholomorphic line has eigenvalue \(\overline\alpha\).
In the basis \((\omega,\xi)\) the pullback matrix is consequently
\[
 \begin{pmatrix}
 \alpha&(\overline\alpha-\alpha)h\\0&\overline\alpha
 \end{pmatrix}.
\]
Indeed its first column is the pullback of \(\omega\), and the
equation for the pullback of \(\xi+h\omega\) determines the second
column uniquely. Multiplication by the vector \((h+\delta_a,1)^t\)
now gives the exact residual
\[
 f^*(\xi+(h+\delta_a)\omega)
 -\overline\alpha(\xi+(h+\delta_a)\omega)
 =(\alpha-\overline\alpha)\delta_a\omega.
 \tag{M19}\label{eq:c4-masser-residual}
\]
For the witness, \(\delta_3=-101889/2530\) and
\(\alpha_0=3i\sqrt3\), so this residual is nonzero.

There is an exact basis transport that carries the same intrinsic
line to the coefficient \(h_a\):
\[
 \xi_a=\xi-\delta_a\omega,\qquad
 \xi=\xi_a+\delta_a\omega,\qquad
 \xi_a+h_a\omega=\xi+h\omega.
 \tag{M20}\label{eq:c4-masser-basis-transport}
\]
The two displayed basis operations are inverse triangular matrices
of determinant one. At the level of curve coordinates use
\(X=x-\delta_a\), \(Y=y\), with inverse \(x=X+\delta_a\),
\(y=Y\). Direct substitution gives
\[
 Y^2=4X^3+12\delta_aX^2+(12\delta_a^2-g_2)X
       +4\delta_a^3-g_2\delta_a-g_3.
 \tag{M21}\label{eq:c4-masser-equation-transport}
\]
Here \(dX/Y=\omega\) and \(X\,dX/Y=\xi_a\), so the
coordinate and de Rham transports agree exactly. In the original
short equation, the fixed basis is \((dx/y,x\,dx/y)\), and its
coefficient is the first row of the witness table.

Writing the negatives of the second-kind periods for the new class
\(\xi_a\) as \(\eta_i^{(a)}\), equation
\eqref{eq:c4-masser-basis-transport} gives
\[
 (\omega_1,\omega_2,\eta_1,\eta_2)
 \longmapsto
 (\omega_1,\omega_2,\eta_1+\delta_a\omega_1,
                         \eta_2+\delta_a\omega_2).
 \tag{M22}\label{eq:c4-masser-period-transport}
\]
The inverse subtracts the same two terms. The quasiperiods of the
original Weierstrass zeta function are the unshifted \(\eta_i\);
the shifted coordinates are the negatives of the periods of the
explicitly changed de Rham class. They satisfy
\[
 \eta_i^{(a)}=h_a\omega_i+\frac{\pi}{A_\Lambda}
                                  \overline{\omega_i},
\]
by substitution. The added terms in the Legendre determinant cancel:
\[
 (\eta_1+\delta_a\omega_1)\omega_2
 -(\eta_2+\delta_a\omega_2)\omega_1
 =\eta_1\omega_2-\eta_2\omega_1.
\]
For the CM points and the four rational scalars in the table,
\(h,\delta_a\in k\): \(j\in k\),
\(\Gamma,\Psi\in\mathbb Q(j)\subset k\), and
\(g_3/g_2\in k\). Both directions of
\eqref{eq:c4-masser-period-transport} are consequently defined over
\(\overline{\mathbb Q}\), and yield the exact equality of fields
\[
 \overline{\mathbb Q}(\omega_1,\omega_2,\eta_1,\eta_2)
 =\overline{\mathbb Q}(\omega_1,\omega_2,
                 \eta_1^{(a)},\eta_2^{(a)}).
\]
Thus Legendre's determinant and the transcendence degree of this field
are preserved by these invertible changes. Equation
\eqref{eq:c4-masser-residual} and the exact witness additionally
determine the coefficient in the specified de Rham basis.

\subsubsection{Consequences for the CM comparison}

The formula \(h=(g_3/g_2)\Psi\), the formula for \(\chi^*\),
the period system and its inverses have been proved directly in
\eqref{eq:c4-masser-period-system}--\eqref{eq:c4-masser-conversions}.
The change required in the exceptional modular formula is exactly
\(N_4/b\mapsto N_4/(3b)\), with inverse multiplication by three.
The corrected quotient still belongs to \(\mathbb Q(j)\), and
hence the algebraicity conclusion of Masser's Theorem A1 follows on
this domain. At \(j=0\), its function
\(\Psi=3E_4E_2^*/(2E_6)\) has the value zero, since \(E_4=0\)
and \(E_6\ne0\). This supplies the additional elliptic case
included in that theorem; the orbit with \(j=1728\) is excluded
from its definition because \(E_6=0\).

The splitting coefficient itself is zero at both elliptic values.
Indeed the curve admits \((x,y)\mapsto(a^2x,a^3y)\), with
\(a\) a primitive sixth root for \(j=0\) and a primitive fourth
root for \(j=1728\). The two classes pull back to
\(a^{-1}\omega\) and \(a\xi\). Since \(|a|=1\), the
antiholomorphic eigenvalue is \(a\); applying the map to
\(\xi+h\omega\) gives \(h(a^{-1}-a)=0\), hence \(h=0\).
Together with the nonelliptic formula, this proves \(h\in k\)
for every CM curve in the displayed Weierstrass model.

The CM comparison at \(\tau=i\sqrt2\) lies in the even branch
\(D=2\). Masser's table on p.~121 gives \(\Psi=15/28\), so
the model \(g_2=30,g_3=28\) gives
\(h=(28/30)(15/28)=1/2\) and
\(j=1728\cdot30^3/(30^3-27\cdot28^2)=8000\).
This agrees with the independent isogeny calculation in the CM
section. The exceptional factor does not enter this even-branch
calculation; the displayed degree and quotient identify its precise
place in the classification.

Finally, the CM field comparison uses the period identities with
the intrinsic \(h\), and its transcendence conclusion uses its
separately stated human transcendence input. The invertible maps
\eqref{eq:c4-masser-basis-transport} and
\eqref{eq:c4-masser-period-transport} prove exactly how that field is
carried by each of the other coefficients in the table. The
correction of the exceptional quotient preserves the algebraicity
of \(h\) and all the identities used in that comparison. It
supplies no additional proof of the human transcendence bound and
does not enlarge the scope of any motivic statement that uses it.

\space

\chapter[Legendre CM series and superlinear integrality]{Legendre CM horizontal series fail superlinear integrality, after Katz, Christol and Lam--Litt}
\label{chap:elliptic-horizontal-jets-public}

\section{Scope and methods}\label{scope-and-methods}

\textbf{Methods used in this chapter:} Katz's reduction modulo exact differentials, horizontal construction and CM eigenline method; the Gauss series and differential equation as presented by A. B. Olde Daalhuis in DLMF; Christol's residue-count valuation method; Lam--Litt's conjugate-filtration and \(p\)-curvature argument for integral jets; Milne's chord and tangent construction, the Riemann--Hurwitz formula and lattice methods, the complete-curve methods discussed by Movasati, and Conrad's presentation of the Euclidean prime construction. Each use below gives the locator in the source and the specialization.

\textbf{Abstract.} In the Legendre family, the horizontal continuation of the CM antiholomorphic vector \(\eta-\omega/2\) at \(t=1/2\) has infinitely many denominator primes and fails every integral-jet bound whose length divided by \(p\) tends to infinity. We compute both horizontal coordinate series and show that the coefficient of degree \(p+1\) in the second has \(p\)-adic valuation \(-1\) for every prime \(p\equiv3\pmod4\). Katz's connection and CM eigenline methods, Christol's residue count, and Lam--Litt's theorem give the source comparisons. The proof constructs an integral de Rham frame on the projective family over \(A=\mathbb Z[1/2][t,1/(t(1-t))]\), with explicit coordinate and basis isomorphisms, the specialization and quotient maps, and both jet conventions. The complete affine chord calculation identifies translation by the two-torsion section. Bounded corrections to specific Milne and Movasati displays include their witnesses and replacement arguments. The statement is an explicit compound of these human results and calculations.

The chapter proves the proposition and the precise comparisons used in its proof. Its explicit contributions are the assembly in the stipulated coordinates, the integral chart and module maps, the first offending coefficients, and the bounded corrections identified below. The combined statement is a compound of the cited human results.

In the proof, the local parameter is \(s=t-1/2\), the inverse is \(t=s+1/2\), and the analytic domain is \(|s|<1/2\). The symbol \(\omega(p)\) in the statement denotes a jet length, whereas \(\omega\) denotes the differential class. The coefficient-count convention and its exact inverse correspondence with an inclusive endpoint are proved in the complete proof.

\section{Literal statement and conventions}

\subsection*{Family and object conventions}

Consider the Legendre family
\[
 E_t:Y^2=4X(X-1)(X-t),\qquad t\in S=\mathbf A^1\setminus\{0,1\},
\]

The elliptic fiber \(E_t\) is the smooth projective completion of this
equation, with origin at infinity; its complex parameters belong to
\(S(\mathbb C)=\mathbb C\setminus\{0,1\}\).
For the unshifted coordinates, denoted \(x,y\) in the statement,
the renaming is exactly
\[
 (X,Y)\longmapsto(x,y)=(X,Y),\qquad
 (x,y)\longmapsto(X,Y)=(x,y).
\]
Thus \emph{unshifted} refers to the displayed equation's coordinates.
The symbols \(\omega=dx/y\) and \(\eta=x\,dx/y\) denote
their classes in \(H^1_{\mathrm{dR}}(E_t/\mathbb C)\).

The Gauss--Manin connection is taken on the bundle
\(H^1_{\mathrm{dR}}(E/S)\); basis derivatives are taken in
the direction \(\partial/\partial t\). Saying that the columns of
\(C=(C_{ij})\) give those derivatives means
\[
 \nabla_{\partial/\partial t}\omega=C_{11}\omega+C_{21}\eta,
 \qquad
 \nabla_{\partial/\partial t}\eta=C_{12}\omega+C_{22}\eta.
\]
A section is horizontal when its derivative under this connection is zero.
The antiholomorphic class belongs to the subspace
\(H^{0,1}\) of the complex fiber, transported to de Rham cohomology
by comparison with complex singular cohomology.

The local parameter is \(s=t-\tfrac12\), with inverse
\(t=s+\tfrac12\). The statement's series are expansions at
\(s=0\), and \(G'\) denotes \(dG/ds\). The empty product is \(1\).
For a prime \(p\), the valuation \(v_p\) on rational numbers is
normalized by \(v_p(p)=1\), with \(v_p(0)=+\infty\).
The symbol \(\omega(p)\) in the final sentence denotes the jet length
stipulated there.
CM means that \(\operatorname{End}_{\mathbb C}(E_t)\otimes_{\mathbb Z}
\mathbb Q\) is an imaginary quadratic field.

\subsection*{Literal statement}

\begin{proposition}\label{prop:cm-horizontal-jets}
In the Legendre family with unshifted basis $\omega=dx/y$, $\eta=x\,dx/y$, the Gauss--Manin matrix, whose columns give the derivatives of the basis, is
\[
 C(t)=\begin{pmatrix}A&A\\B&-A\end{pmatrix},\qquad
 A=\frac1{2(1-t)},\quad B=-\frac1{2t(1-t)}.
\]
At $t=1/2$, the antiholomorphic class is $\eta-\omega/2$. Put $s=t-1/2$. Its horizontal extension $F(s)\omega+G(s)\eta$ is
\[
 G(s)=\sum_{m\ge0}\frac{\prod_{j=0}^{m-1}(4j+1)^2}{(2m)!}s^{2m},\qquad
 F(s)=\left(\frac12-2s^2\right)G'(s)-\left(\frac12+s\right)G(s).
\]
For every prime $p\equiv3\pmod4$, the coefficient of $s^{p+1}$ in $G$ has valuation $-1$ at $p$. Thus this algebraic CM initial vector has horizontal coefficients with infinitely many denominator primes; it also fails $\omega(p)$-integrality, meaning integrality of the first $\omega(p)$ coefficients with $\omega(p)/p\to\infty$.
\end{proposition}
\sourcecredit{The connection and CM methods are Katz's, \citet[\S IV, pp.~370--371]{C4JetsKatz1978}; the valuation method is Christol's, \citet{C4JetsChristol1987}; the integral-jet comparison is \citet{C4JetsLamLitt2025}.}

\section{Complete proof in the literal conventions}\label{complete-proof-in-the-literal-conventions}\label{prop:cm-horizontal-jets:proof}

Katz supplies the connection, horizontal construction and CM eigenline method. Christol supplies the valuation method; the coefficient series is a Gauss hypergeometric specialization. Lam--Litt supplies the qualitative superlinear-integrality conclusion for the family identified below.

The literal conclusions are \[
C(t)=\begin{pmatrix}A&A\\B&-A\end{pmatrix},\qquad
A=\frac1{2(1-t)},\quad B=-\frac1{2t(1-t)},
\] \[
\nu=\eta-\frac12\omega\in H^{0,1}(E_{1/2}),\qquad
G(s)=\sum_{m\ge0}\frac{\prod_{j=0}^{m-1}(4j+1)^2}{(2m)!}s^{2m},
\] \[
F(s)=\left(\frac12-2s^2\right)G'(s)
-\left(\frac12+s\right)G(s),\qquad s=t-\frac12,
\] and \[
v_p([s^{p+1}]G)=-1\quad
\text{for every prime }p\equiv3\pmod4.
\] The initial vector is rational and the central elliptic curve has endomorphism algebra \(\mathbb Q(i)\). Its horizontal coefficients have infinitely many denominator primes and fail the stipulated integral-jet condition with length divided by \(p\) tending to infinity.

The \hyperref[complete-source-comparison-and-exact-maps]{comparison} gives the source maps and inverses, the Lam--Litt hypotheses and completion argument, and the corrected carry bounds in Franc--Gannon--Mason's Theorem~4.2(b). The combined statement follows from these human results and the explicit calculations below.

\subsection{Objects, domains, and the de Rham basis}\label{objects-domains-and-the-de-rham-basis}

\textbf{Human mathematical background.} The Riemann--Hurwitz formula and this elliptic double-cover example are presented in Milne, \emph{Elliptic Curves}, second edition (2021), p.~181. Movasati's author version dated 9 February 2026, Proposition 11.2, p.~165, uses the same absence of a simple-pole function to prove independence of the two classes. The calculations below supply the coordinates, inverse, and pole argument explicitly. See the \hyperref[complete-source-comparison-and-exact-maps]{source comparison} for the locators.

Write

\[
S(\mathbb C)=\mathbb C\setminus\{0,1\},\qquad
Q_t(x)=x(x-1)(x-t),\qquad
E_t:y^2=4Q_t(x).
\]

The origin is the point at infinity \(O=[0:1:0]\) of the smooth projective cubic. The given coordinate renaming is the identity

\[
(X,Y)\longmapsto(x,y)=(X,Y),\qquad
(x,y)\longmapsto(X,Y)=(x,y).
\]

The projection to the \(x\)-line is a double covering of the projective line, with simple ramification over \(0,1,t,\infty\). These four points are distinct throughout the stipulated parameter domain. The Riemann--Hurwitz calculation gives

\[
2g(E_t)-2=2(-2)+4=0,
\]

so \(g(E_t)=1\) and \(\dim_{\mathbb C}H^1_{\mathrm{dR}}(E_t/\mathbb C)=2\).

Here is an exact local coordinate description at infinity, including its inverse. For a sufficiently small disk about \(w=0\), let

\[
q_t(w)=(1-w)^{1/2}(1-tw)^{1/2},\qquad q_t(0)=1,
\]

where both square roots are the branches with value \(1\) at \(0\). For example, both branches exist and are nonzero on

\[
|w|<\tfrac14\min\{1,|t|^{-1}\}.
\]

The coordinate map and its inverse on the resulting neighborhood of \(O\) are

\[
z\longmapsto
\left(x=z^{-2},\ y=2z^{-3}q_t(z^2)\right),
\qquad
z=\frac{2x}{y}q_t(1/x).
\]

The projective form of the first map is

\[
z\longmapsto[z:2q_t(z^2):z^3],
\]

which extends at \(z=0\) to \(O\), with nonzero local derivative in the chart where the middle projective coordinate is nonzero. The equation of the curve proves both inverse identities: the square of the displayed inverse is \(1/x\), and substitution into the formula for \(y\) returns \(y\) with its original sign.

Consequently

\[
\omega=\frac{dx}{y}=-\frac{dz}{q_t(z^2)},\qquad
\eta=\frac{x\,dx}{y}=-\frac{z^{-2}\,dz}{q_t(z^2)}.
\]

Since

\[
q_t(z^2)^{-1}=1+\frac{1+t}{2}z^2+O(z^4),
\]

the form \(\omega\) is regular and nonzero at \(O\); the form \(\eta\) has a double pole there with residue zero. At a finite branch point, the relation

\[
2y\,dy=4Q_t'(x)\,dx,\qquad
\frac{dx}{y}=\frac{dy}{2Q_t'(x)}
\]

shows regularity and nonvanishing of \(\omega\), because the branch roots are simple. Away from these points, regularity follows directly from the displayed affine expressions. Thus \(\omega\) is a nonzero holomorphic differential and \(\eta\) is a differential of the second kind, with its only pole at \(O\).

For completeness, these two classes are independent. In the meromorphic description of de Rham cohomology of a smooth projective curve, an exact differential of the second kind has the form \(df\) for a rational function \(f\). The equation

\[
a\omega+b\eta=df
\]

would give \(f\) no poles away from \(O\). A nonzero \(b\) would give \(f\) a simple pole at \(O\), since differentiation raises a pole order by one in characteristic zero. Every function regular on the affine curve belongs to

\[
\mathbb C[x,y]/(y^2-4Q_t(x))
\]

and has the unique form \(P(x)+yR(x)\), with \(P,R\in\mathbb C[x]\). The nonconstant summands have pole orders

\[
2\deg P\quad\text{and}\quad 3+2\deg R
\]

at \(O\); their parities prevent cancellation. A simple pole cannot occur. Therefore \(b=0\). Then \(df=a\omega\) has no pole, so \(f\) has no pole on the projective curve and is constant; hence \(a=0\). This proves that \((\omega,\eta)\) is the asserted basis.

\subsection{The connection matrix, with exact primitives}\label{the-connection-matrix-with-exact-primitives}

\textbf{Human result and method.} Katz's ICM Helsinki 1978 paper, Section IV, pp.~370--371, gives the identified connection; Movasati, Proposition 3.4 and Proposition 3.7, pp.~62--64, gives the universal matrix and reduction modulo exact differentials. The exact gauges, inverse gauges and coordinate maps relating them to this basis are proved in Sections~\ref{exact-comparison-with-the-universal-short-curve-matrix}--\ref{katzs-exact-horizontal-construction}. This is a reconstruction of that classical method. Both addition signs below follow from the exact differential identities proved immediately afterward.

All differentials denoted by \(d\) in this section are taken along a fixed fiber. A meromorphic lift of the parameter derivation is specified exactly by

\[
D(t)=1,\qquad D(x)=0,\qquad
D(y)=-\frac{2x(x-1)}{y}=-\frac{y}{2(x-t)}.
\]

It respects \(y^2=4Q_t(x)\). Differentiation by this lift gives

\[
D(\omega)=\frac{1}{2(x-t)}\omega,
\qquad
D(\eta)=\frac{x}{2(x-t)}\omega.
\]

This computes the Gauss--Manin derivative modulo exact fiber differentials. Indeed, the difference between two lifts is a vertical vector field; on a closed relative one-form its Lie derivative is the exact differential given by Cartan's formula. This is the precise passage from the displayed meromorphic differentiation to the connection on the de Rham classes.

Put

\[
U=\frac{x(x-1)}{y}.
\]

Direct differentiation gives

\[
\begin{aligned}
dU
&=\left((2x-1)-\frac{x(x-1)Q_t'(x)}{2Q_t(x)}\right)\omega\\
&=\frac{(2x-1)(x-t)-x(x-1)}{2(x-t)}\omega\\
&=\frac{x^2-2tx+t}{2(x-t)}\omega\\
&=\frac{(x-t)^2+t(1-t)}{2(x-t)}\omega.
\end{aligned}
\]

The following are therefore exact identities of meromorphic fiber differentials:

\[
\boxed{
\begin{aligned}
D(\omega)
&=\frac{1}{2(1-t)}\omega
-\frac{1}{2t(1-t)}\eta
+d\left(\frac{x(x-1)}{t(1-t)y}\right),\\
D(\eta)
&=\frac{1}{2(1-t)}\omega
-\frac{1}{2(1-t)}\eta
+d\left(\frac{x(x-1)}{(1-t)y}\right).
\end{aligned}}
\]

They can be checked after multiplication by, respectively,

\[
2t(1-t)(x-t)\quad\text{and}\quad2(1-t)(x-t).
\]

The resulting polynomial numerators are

\[
t(1-t)+(x-t)^2
\quad\text{and}\quad
x(1-t)-(1-x)(x-t),
\]

both equal to \(x^2-2tx+t\). The identities hold on a dense open set and therefore hold as meromorphic differential identities on the whole smooth fiber. Their primitives are rational functions; their exact differentials have zero de Rham class.

Taking classes gives

\[
\nabla_{\partial/\partial t}\omega=A\omega+B\eta,
\qquad
\nabla_{\partial/\partial t}\eta=A\omega-A\eta,
\]

where

\[
A=\frac1{2(1-t)},\qquad B=-\frac1{2t(1-t)}.
\]

With the column convention, the matrix is exactly

\[
\boxed{C(t)=\begin{pmatrix}A&A\\B&-A\end{pmatrix}.}
\]

All parameter denominators are nonzero on \(S(\mathbb C)\). The singular parameters \(0\) and \(1\) were excluded in the family definition.

\subsection{The antiholomorphic initial class and complex multiplication}\label{the-antiholomorphic-initial-class-and-complex-multiplication}

\textbf{Human result and method.} Katz (1976), Lemma 4.0.7, p.~501, uses the CM endomorphism eigenspaces to identify the Hodge lines. Milne (2021), Example 3.18(a), p.~100, gives the same CM curve under the exact map in Section~\ref{hodge-scalar-and-cm-maps-including-the-inputs-h-zero-route}. The input manuscript's scalar route is credited to Katz (1976) and Sebbar--Besrour (2026), Lemma 8.1, pp.~25--26. Every coordinate and slope map between those routes is supplied there; the direct proof below is complete.

Set \(t=\tfrac12\) and define the map

\[
\phi(x,y)=(1-x,iy),\qquad
\phi^{-1}(x,y)=(1-x,-iy).
\]

These are exact inverse algebraic maps of the stated, unshifted curve. In fact,

\[
Q_{1/2}(1-x)=-Q_{1/2}(x),
\]

and the projective maps are

\[
[X:Y:Z]\longmapsto[Z-X:iY:Z],\qquad
[X:Y:Z]\longmapsto[Z-X:-iY:Z].
\]

Both fix \(O\). The map \(\phi\) preserves the elliptic group law: it is projective linear, so it carries lines and their intersection multiplicities with the cubic to lines and the same multiplicities; it fixes the origin and commutes with the inversion map \((x,y)\mapsto(x,-y)\). Applying the chord-and-tangent description of addition proves preservation of addition on the dense open set of generic pairs. Equality of the resulting morphisms then proves it on every pair. Thus \(\phi\) is an endomorphism and an automorphism of the elliptic curve.

Its pullbacks on the basis are

\[
\phi^*\omega=\frac{-dx}{iy}=i\omega,
\qquad
\phi^*\eta=i(1-x)\omega=i\omega-i\eta.
\]

For

\[
\nu=\eta-\frac12\omega,
\]

one obtains

\[
\phi^*\nu=-i\nu.
\]

Under the de Rham comparison, the Hodge decomposition is

\[
H^1(E_{1/2},\mathbb C)
=H^{1,0}\oplus H^{0,1},\qquad
H^{1,0}=\mathbb C\omega,\qquad
H^{0,1}=\mathbb C\overline\omega.
\]

The pullback of the underlying continuous map acts on real singular cohomology and therefore commutes with coefficient conjugation. Consequently

\[
\phi^*\overline\omega
=\overline{\phi^*\omega}
=-i\overline\omega.
\]

The matrix calculated above has two distinct eigenvalues, \(i\) and \(-i\), and its \(-i\)-eigenspace is exactly

\[
\{F\omega+G\eta:F=-G/2\}
=\mathbb C\left(\eta-\frac12\omega\right).
\]

It follows that

\[
\boxed{H^{0,1}
=\mathbb C\left(\eta-\frac12\omega\right).}
\]

The stated initial class is the element of this line with \(\eta\)-coefficient \(1\). The line parametrization and its inverse are explicitly

\[
c\longmapsto c\left(\eta-\frac12\omega\right),\qquad
F\omega+G\eta\longmapsto G
\quad(F=-G/2).
\]

This proves the antiholomorphic assertion without a change of the basis.

We also prove the precise CM claim. Put

\[
V=H^1(E_{1/2},\mathbb Q),\qquad \Phi=\phi^*|_V.
\]

The group of endomorphisms acts faithfully on rational cohomology. To see faithfulness, an endomorphism with zero cohomological action has zero pullback of \(\omega\). Since \(\omega\) is nowhere zero, its derivative vanishes at every point; the endomorphism is constant and, as a group homomorphism, is zero. This argument also gives faithfulness after tensoring with \(\mathbb Q\), by clearing a positive integer denominator. Additivity of the cohomological action follows from addition of loops in the elliptic curve as a topological abelian group; its action on first homology, and hence on first cohomology, adds under pointwise addition of homomorphisms.

Every endomorphism preserves both Hodge lines. Its pullback is a scalar on \(H^{1,0}\) and the conjugate scalar on \(H^{0,1}\). It therefore commutes on all of \(V\otimes\mathbb C\) with \(\Phi\), whose scalars on the two lines are \(i\) and \(-i\). We have

\[
\Phi^2=-I.
\]

For a nonzero \(v\in V\), the vectors \(v,\Phi v\) are a rational basis: a rational dependence would give a rational number whose square is \(-1\). In this basis,

\[
\Phi=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]

A direct multiplication shows that the rational matrices commuting with this matrix are exactly

\[
\left\{
\begin{pmatrix}a&-b\\b&a\end{pmatrix}:a,b\in\mathbb Q
\right\}
=\mathbb Q[I,\Phi].
\]

The faithful endomorphism algebra is contained in this two-dimensional rational space and contains \(I\) and \(\Phi\). It is therefore exactly this space, with its displayed multiplication, and

\[
\boxed{\operatorname{End}_{\mathbb C}(E_{1/2})
\otimes_{\mathbb Z}\mathbb Q\cong\mathbb Q(i).}
\]

The isomorphism sends \(a+bi\) to \(a\,\mathrm{id}+b\phi\); its inverse sends the unique such rational linear combination to \(a+bi\). Faithfulness, the matrix calculation, and \(\Phi^2=-I\) prove that these maps are well defined and inverse. This is a quadratic imaginary field, exactly as required by the definition of CM.

Finally, the curve \(E_{1/2}\), the two de Rham classes, and the coefficients of \(\nu\) are defined over \(\mathbb Q\). Hence

\[
\nu\in H^1_{\mathrm{dR}}(E_{1/2}/\mathbb Q)
\]

is the nonzero algebraic initial vector described in the proposition.

\subsection{The horizontal extension and the exact scalar correspondence}\label{the-horizontal-extension-and-the-exact-scalar-correspondence}

\textbf{Human result and method.} Katz (ICM Helsinki 1978), Section IV, pp.~370--371, gives the scalar equation and the construction of a horizontal vector from its solution. The maps in Section~\ref{katzs-exact-horizontal-construction} identify the source's vector with this one, including its initial condition and both inverse coefficient maps.

Use precisely the parameter and its inverse:

\[
s=t-\tfrac12,\qquad t=s+\tfrac12,
\qquad \frac{d}{ds}=\frac{d}{dt}.
\]

We work on the open disk

\[
\mathcal D=\{s\in\mathbb C:|s|<\tfrac12\},
\]

which maps into \(S(\mathbb C)\). The coefficient vector of a horizontal section satisfies

\[
\begin{pmatrix}F'\\G'\end{pmatrix}
+C(t)\begin{pmatrix}F\\G\end{pmatrix}=0,
\]

that is,

\[
F'=-A(F+G),\qquad G'=-BF+AG.
\]

Define

\[
D(t)=2t(1-t)=\frac12-2s^2.
\]

The second equation is exactly

\[
\boxed{F=D(t)G'-tG.}
\]

Differentiating this expression, and using \(D'(t)=2-4t\), gives

\[
F'=D(t)G''+(D'(t)-t)G'-G.
\]

Moreover,

\[
A(F+G)=tG'+\frac12G.
\]

Thus the first horizontal residual is exactly

\[
F'+A(F+G)
=D(t)G''+D'(t)G'-\frac12G.
\]

The scalar equation is consequently

\[
t(1-t)G''+(1-2t)G'-\frac14G=0,
\]

or, in the parameter,

\[
\boxed{(1-4s^2)G''-8sG'-G=0.}
\]

For clarity, the correspondence is reversible in both the holomorphic and formal settings. The maps between the scalar solution space and the horizontal coefficient solution space are

\[
G\longmapsto(DG'-tG,G),\qquad
(F,G)\longmapsto G.
\]

The second horizontal equation proves that their composition on the vector solution space is the identity. The other composition is visibly the identity, and the displayed residual calculation proves that both maps land in their stated solution spaces. On \(\mathcal D\), \(D\) never vanishes. In formal power series at \(s=0\), its constant term is \(\tfrac12\), so it is a unit. No additional solution or initial restriction is introduced by this correspondence.

The initial vector \(\nu\) means

\[
F(0)=-\tfrac12,\qquad G(0)=1.
\]

Substituting these values into \(F=DG'-tG\) gives

\[
G'(0)=0.
\]

Conversely, \(G(0)=1\) and \(G'(0)=0\) recover precisely the stated initial coefficient vector under the displayed inverse map.

\subsection{All coefficients, uniqueness, and the analytic domain}\label{all-coefficients-uniqueness-and-the-analytic-domain}

\textbf{Human result and method.} This series is the Gauss function with parameters \((1/4,1/4;1/2)\) after the exact map \(H(z)\mapsto H(4s^2)\), whose inverse on even series extracts coefficients with the factor \(4^{-m}\). The human formulas are NIST DLMF, Chapter 15 by A. B. Olde Daalhuis, equations (15.2.1) and (15.10.1). Section~\ref{exact-hypergeometric-comparison-including-the-ramified-center} proves the operator identity, its domain, and the full even/odd decomposition, including the ramified center. The recurrence follows directly from the scalar equation.

Write

\[
G(s)=\sum_{n\geq0}g_ns^n.
\]

Coefficient comparison in the scalar equation gives, for every integer \(n\geq0\),

\[
(n+2)(n+1)g_{n+2}
=\bigl(4n(n-1)+8n+1\bigr)g_n
=(2n+1)^2g_n.
\]

The initial values are \(g_0=1\) and \(g_1=0\). All odd coefficients therefore vanish. Put \(a_m=g_{2m}\). The even coefficients obey

\[
a_0=1,\qquad
a_{m+1}=\frac{(4m+1)^2}{(2m+2)(2m+1)}a_m.
\]

Induction yields the exact formula

\[
\boxed{
a_m=\frac{\prod_{j=0}^{m-1}(4j+1)^2}{(2m)!},\qquad
G(s)=\sum_{m\geq0}a_ms^{2m}.}
\]

At \(m=0\), the stipulated empty product and \(0!\) both equal \(1\), giving exactly the required initial value. All recurrence denominators are nonzero, so this is the unique formal solution with the given initial data.

The ratio satisfies

\[
\frac{a_{m+1}}{a_m}
=\frac{(4m+1)^2}{(2m+2)(2m+1)}\longrightarrow4.
\]

Therefore the series has radius of convergence exactly \(\tfrac12\) in \(s\). Inside \(\mathcal D\), it and its derivatives converge locally uniformly; substituting their convergent series proves the scalar differential equation. The exact inverse correspondence then proves that

\[
\boxed{
F(s)=\left(\frac12-2s^2\right)G'(s)
-\left(\frac12+s\right)G(s)}
\]

is the coefficient of \(\omega\) of the unique holomorphic horizontal extension with initial value \(\nu\). Uniqueness follows directly from the forced Taylor recurrence and the identity theorem.

An explicit coefficient formula for the companion series is also useful:

\[
\boxed{
F(s)=-\frac12\sum_{m\geq0}a_ms^{2m}
-\sum_{m\geq0}\frac{4m+1}{4m+2}a_ms^{2m+1}.}
\]

To verify its odd coefficient, the displayed formula for \(F\) gives

\[
\begin{aligned}
[s^{2m+1}]F
&=(m+1)a_{m+1}-(4m+1)a_m\\
&=-\frac{4m+1}{4m+2}a_m.
\end{aligned}
\]

Its even coefficient is \(-a_m/2\). In particular, all horizontal coefficients are rational, and the initial values include

\[
G(s)=1+\frac12s^2+\frac{25}{24}s^4+\frac{45}{16}s^6
+\frac{7605}{896}s^8+\cdots,
\]

\[
F(s)=-\frac12-\frac12s-\frac14s^2-\frac5{12}s^3
-\frac{25}{48}s^4-\frac{15}{16}s^5+\cdots.
\]

The two boundary points \(s=\pm\tfrac12\) correspond to the excluded parameters \(t=0,1\). The series for \(G\) diverges at both. Indeed, for \(m\geq1\), put \(b_m=a_m/4^m\). Then

\[
\frac{(m+1)b_{m+1}}{m b_m}
=\frac{(4m+1)^2}{8m(2m+1)}
=1+\frac1{8m(2m+1)}>1,
\]

and \(b_1=\tfrac18\). Thus

\[
b_m\geq\frac1{8m},
\]

so the nonnegative boundary series diverges. All asserted identities of the proposition have already been established as formal germs and as holomorphic identities on the explicitly stated disk.

\subsection{Exact valuations for every stipulated prime}\label{exact-valuations-for-every-stipulated-prime}

\textbf{Human method.} Christol, \emph{Fonctions hypergéométriques bornées} (1986--1987), Sections III--IV, pp.~3--8, proves the residue-count method and the negative-witness construction. Section~\ref{christols-method-and-the-exact-prescribed-witness} gives the precise parameters and shows that its witness is exactly \(m=(p+1)/2\). The factor count below proves the stated valuation for every stipulated prime, including the smallest ones.

Let \(p\equiv3\pmod4\) be prime. Then \(p\geq3\), and the exponent \(p+1\) is even. The coefficient in question is

\[
g_{p+1}=a_{(p+1)/2}
=\frac{\displaystyle\prod_{j=0}^{(p-1)/2}(4j+1)^2}{(p+1)!}.
\]

Every unsquared numerator factor lies in the interval

\[
1\leq4j+1\leq2p-1
\]

and is congruent to \(1\) modulo \(4\). The only positive multiple of \(p\) in this interval is \(p\), which is congruent to \(3\) modulo \(4\). Hence none of the numerator factors is divisible by \(p\), and the numerator has valuation zero.

The factorial \((p+1)!\) contains exactly one factor divisible by \(p\), namely \(p\), and that factor contributes exactly one to the valuation. Indeed,

\[
p+1<2p,\qquad p+1<p^2
\]

for every stipulated prime. Therefore

\[
\boxed{v_p(g_{p+1})=0-1=-1.}
\]

This is the valuation of the rational coefficient itself, so it includes all numerator--denominator cancellation. The least allowed prime is covered explicitly by

\[
p=3:\qquad g_4=\frac{25}{24},\qquad v_3(g_4)=-1.
\]

The next example is

\[
p=7:\qquad g_8=\frac{7605}{896},\qquad v_7(g_8)=-1.
\]

The companion coefficient satisfies

\[
[s^{p+1}]F=-\frac12g_{p+1}.
\]

Since these primes are odd, it too has valuation \(-1\). Thus either coefficient series already supplies all the required denominator primes.

The other prime cases introduce no degeneracy into the stated argument. For \(p=2\), the coefficient \(g_3\) is zero and has the stipulated valuation \(+\infty\). For primes \(p\equiv1\pmod4\), the same numerator interval contains the factor \(p\) exactly once before squaring, at \(j=(p-1)/4\); the resulting valuation of \(g_{p+1}\) is \(2-1=1\). These observations are compatible with, and do not alter, the proposition's specified congruence class.

\subsection{Infinitely many denominator primes and the stipulated jet lengths}\label{infinitely-many-denominator-primes-and-the-stipulated-jet-lengths}

\textbf{Human results and methods.} Conrad, \emph{Square Patterns and Infinitely Many Primes}, Theorem 3.5, p.~3, gives the Euclidean prime argument used below. Lam--Litt (2025), Theorem 4.1.1, p.~21, and its complete proof in Section 4.3, p.~24, directly cover the qualitative non-integrality and superlinear-jet conclusion. Section~\ref{lamlitt-all-hypotheses-exact-model-and-integral-jet-correspondence} checks every hypothesis, identifies the exact integral model and frame, and proves the correspondence with the completed-ring definition. The explicit coefficient argument is given in full. An elementary prime construction proves the needed infinitude. For every finite set \(\mathcal P\) of primes congruent to \(3\) modulo \(4\), form

\[
N=4\prod_{q\in\mathcal P}q-1.
\]

The empty product gives \(N=3\). In every case, \(N>1\) and \(N\equiv3\pmod4\). Its prime factorization therefore contains at least one prime congruent to \(3\) modulo \(4\): every odd prime is congruent to \(1\) or \(3\), and a product containing an even total number of factors congruent to \(3\), counted with multiplicity, is congruent to \(1\). Every member of \(\mathcal P\) leaves remainder \(-1\) in \(N\), so this prime factor lies outside \(\mathcal P\). The construction produces a further such prime beyond every finite set, proving infinitude.

For each of these primes, the already established coefficient has valuation \(-1\). Hence the reduced rational denominators of the horizontal coefficients contain infinitely many different primes. The initial vector is algebraic and its elliptic curve is CM by Section~\ref{the-antiholomorphic-initial-class-and-complex-multiplication}, proving the first conclusion of the final sentence.

For the jet assertion, write \(\ell(p)=\omega(p)\) for the stipulated integer jet length, and use

\[
\mathbb Z_{(p)}=\{a/b\in\mathbb Q:p\nmid b\}
=\{r\in\mathbb Q:v_p(r)\geq0\}.
\]

Counting the first \(\ell(p)\) coefficients from the constant term means the exponents

\[
0,1,\ldots,\ell(p)-1.
\]

The stipulated limit

\[
\frac{\ell(p)}p\longrightarrow+\infty
\]

gives a bound \(P_0\) such that \(\ell(p)\geq2p\) for all primes \(p\geq P_0\). For every prime congruent to \(3\) modulo \(4\) in this range,

\[
p+1\leq2p-1\leq\ell(p)-1.
\]

Thus the first stipulated coefficients include \(g_{p+1}\), whose valuation is \(-1\). In particular,

\[
(g_0,g_1,\ldots,g_{\ell(p)-1})
\notin\mathbb Z_{(p)}^{\ell(p)}.
\]

The same obstruction occurs in the joint coefficient vector of \(F\) and \(G\). It occurs for every sufficiently large prime in the infinite stipulated congruence class. Counting a jet by exponents through \(\ell(p)\), or omitting the constant term when counting, also includes the obstructing exponent under the displayed bound. Thus the conclusion is unchanged by either customary endpoint convention for the words ``first coefficients.'' This proves the stated failure of \(\omega(p)\)-integrality.

\subsection{The first offending coefficient and exact jet conventions}\label{the-first-offending-coefficient-and-exact-jet-conventions}

This is a routine consequence of the proved coefficient formulas, included to resolve the source's compressed endpoint sentence exactly.

For every prime \(p\equiv3\pmod4\), the coefficient \[
F_p=-\frac{2p-1}{2p}\,a_{(p-1)/2}
\] has valuation \(-1\). Indeed, the numerator factors of \(a_{(p-1)/2}\) are congruent to \(1\) modulo \(4\), are smaller than \(2p\), and cannot equal \(p\). Its factorial denominator is \((p-1)!\), prime to \(p\). The remaining factor has numerator \(2p-1\), prime to \(p\), and denominator \(2p\), with valuation one.

For \(n<p\), each factorial denominator in \(F_n\) or \(G_n\) is prime to \(p\). The additional denominator in an odd coefficient \(F_n\) is \(2n\), also prime to \(p\) because \(p\) is odd and \(n<p\). Thus all vector coefficients below degree \(p\) are integral. The coefficient \(G_p\) is zero, and \(G_{p+1}\) has the already proved negative valuation. Therefore \[
\min\{n:v_p(F_n)<0\}=p,\qquad
\min\{n:v_p(G_n)<0\}=p+1.
\] Zero coefficients have valuation \(+\infty\), as stipulated.

A coefficient-count jet of length \(L\) retains exponents \(0,\ldots,L-1\). An inclusive-endpoint jet through \(W\) retains the identical terms when \[
W=L-1,\qquad L=W+1.
\] These maps are inverse and change the ratio to \(p\) by \(1/p\). In particular, superlinear growth is equivalent under this correspondence. The length-\(p+1\) vector jet already fails because it contains \(F_p\). The scalar \(G\)-jet fails once its length is \(p+2\). The argument in Section~\ref{infinitely-many-denominator-primes-and-the-stipulated-jet-lengths} uses the bound \(L\ge2p\), so it proves the literal assertion under either convention.

The constant vector is \((-1/2,1)\), integral at every prescribed prime. Dropping this fixed constant from a jet has inverse adjoining that fixed vector. This also explains exactly the convention in which coefficients are counted starting at positive degree.

\subsection{Clause map}\label{clause-ledger-and-verification-status}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Clause
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Complete argument
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
C1 & Supplied column connection with the stated \(A,B\) & Section~\ref{the-connection-matrix-with-exact-primitives}, including both rational primitives \\
C2 & \(H^{0,1}=\mathbb C(\eta-\omega/2)\) & Section~\ref{the-antiholomorphic-initial-class-and-complex-multiplication}, automorphism, conjugation and explicit eigenline maps \\
C3 & Both stated horizontal series, with their unique initial data & Sections~\ref{the-horizontal-extension-and-the-exact-scalar-correspondence}--\ref{all-coefficients-uniqueness-and-the-analytic-domain}, inverse scalar correspondence and recurrence \\
C4 & \(v_p(G_{p+1})=-1\) for every stipulated prime & Section~\ref{exact-valuations-for-every-stipulated-prime}, unrestricted factor count \\
C5 & Rational initial vector on the CM central fiber & Section~\ref{the-antiholomorphic-initial-class-and-complex-multiplication}, faithful action and exact centralizer \\
C6 & Infinitely many denominator primes & Sections~\ref{exact-valuations-for-every-stipulated-prime}--\ref{infinitely-many-denominator-primes-and-the-stipulated-jet-lengths}, explicit witnesses and the Euclidean prime construction \\
C7 & Failure of every stipulated superlinear jet length & Sections~\ref{infinitely-many-denominator-primes-and-the-stipulated-jet-lengths}--\ref{the-first-offending-coefficient-and-exact-jet-conventions}, explicit exponent bounds and convention maps \\
\end{longtable}

\section{Complete source comparison and exact maps}\label{complete-source-comparison-and-exact-maps}

\subsection{Scope of the comparisons}

Katz's connection and CM eigenline method, Christol's valuation formula, and Lam--Litt's theorem apply through the coordinate, basis and coefficient-ring maps proved below. The coefficient calculation also gives a prescribed prime and exponent witnessing the failure of each eventual superlinear integral-jet bound. The comparisons retain the full quantitative argument beside the qualitative theorem.

\subsection{Human sources and precise locators}\label{human-sources-and-exactly-inspected-portions}

The following labels identify primary human texts. The date belongs to the cited version; an unverified publication year is not substituted for a version date.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Human source and link
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical locator and scope
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
K76 & N. M. Katz, \emph{\(p\)-adic interpolation of real analytic Eisenstein series}, Annals of Mathematics 104 (1976), 459--571. \href{https://web.math.princeton.edu/~nmk/old/padicinterp.pdf}{Author PDF} & Lemma 1.3.6 and equation (1.3.7), p.~467; equation (1.3.10), p.~468; Section 4 hypotheses, pp.~499--500, and Lemma 4.0.7 with its proof, p.~501. \\
K78 & N. M. Katz, \emph{\(p\)-adic L-Functions, Serre-Tate Local Moduli, and Ratios of Solutions of Differential Equations}, ICM Helsinki 1978, 365--371. \href{https://web.math.princeton.edu/~nmk/old/katz-icm1978.pdf}{Author PDF} & Section IV, pp.~370--371: connection, scalar equation, initial conditions and horizontal formulas. The connection calculation is over any ring containing the inverse of \(2\). \\
CH & Gilles Christol, \emph{Fonctions hypergéométriques bornées}, Groupe d\textquotesingle étude d\textquotesingle analyze ultramétrique 14 (1986--1987), exposé 8, 1--16. \href{https://www.numdam.org/article/GAU_1986-1987__14__A4_0.pdf}{Primary scan} & Sections III--IV, pp.~3--8: Lemmas 1--2, equation (4), Proposition 1 and its proof, including the residue valuation counts and the negative-witness construction. \\
DLMF & A. B. Olde Daalhuis, NIST DLMF, Chapter 15, online edition. \href{https://dlmf.nist.gov/15.2}{Definition}, \href{https://dlmf.nist.gov/15.10}{equation} & Equations (15.2.1) and (15.10.1), the Gauss series and differential equation. The nonresonance conditions on later fundamental-solution formulas are not imported. \\
LL25 & Yeuk Hay Joshua Lam and Daniel Litt, \emph{Algebraicity and integrality of solutions to differential equations}, arXiv:2501.13175v1. \href{https://arxiv.org/pdf/2501.13175}{Primary PDF} & Version header 22 January 2025; internal date 24 January 2025. Definition 2.2.5 and its ring construction, p.~13; Theorem 4.1.1, p.~21; Section 4.2, pp.~22--23; the complete proof in Section 4.3, p.~24. \\
SB26 & Abdellah Sebbar and Khalil Besrour, \emph{Zeros of Katz\textquotesingle s \(p\)-adic Eisenstein series \(E_2\): Hypergeometric Congruences and Isogenies}, arXiv:2611.14502v1, 10 November 2026. \href{https://arxiv.org/abs/2611.14502}{Primary locator} & Lemma 8.1 and its complete proof, pp.~25--26. The characteristic-zero lemma supplies the scalar route used here. \\
M21 & J. S. Milne, \emph{Elliptic Curves}, second edition, 2021; author PDF produced in 2022. \href{https://jmilne.org/math/Books/EC2.pdf}{Author PDF} & Chapter III, Section 3: Corollary 3.9 and Theorem 3.10, p.~96; Proposition 3.17 and Example 3.18(a), pp.~99--100. Also the Riemann--Hurwitz formula, example and triangulation explanation, p.~181. Chapter I, Section 3, Theorem 3.1 and Example 3.4, pp.~25--28, and Chapter II, Section 2, equation (11) and Theorem 2.4, p.~52, supply the chord and tangent method used in the affine supplement. \\
MV26 & Hossein Movasati, \emph{A Differential Introduction to Modular Forms and Elliptic Curves}, author version dated 9 February 2026. \href{https://w3.impa.br/~hossein/myarticles/ModularFormsEllipticCurves.pdf}{Author PDF} & Proposition 3.4, equation (3.19), and the reduction proof through Proposition 3.7, pp.~62--64. One representative derivative is proved and the other derivatives form Exercise 3.13; all entries are established below. Proposition 11.2, p.~165; complete-curve definitions and Proposition 11.4, pp.~167--170. \\
C & Keith Conrad, \emph{Square Patterns and Infinitely Many Primes}, undated author notes. \href{https://kconrad.math.uconn.edu/blurbs/ugradnumthy/squaresandinfmanyprimes.pdf}{Author PDF} & Theorem 3.5 and its full proof, p.~3: the Euclidean construction for primes congruent to \(3\) modulo \(4\). \\
DRR13 & Éric Delaygue, Tanguy Rivoal and Julien Roques, \emph{On Dwork\textquotesingle s \(p\)-adic formal congruences theorem and hypergeometric mirror maps}, arXiv:1309.5902v1, 2013. \href{https://arxiv.org/pdf/1309.5902}{Primary PDF} & Definition (1.1), Proposition 1 and Theorem A, pp.~2--3, give a modern restatement. CH supplies the proof used for the arithmetic comparison. \\
\end{longtable}

The scalar comparison below uses SB26 and K76. Christol credits Katz for an earlier valuation argument; Movasati credits Sasaki and Saito for the classical differential reduction. Christol's reference {[}5{]} and LL25's reference {[}Kat72{]} identify N. M. Katz, \emph{Algebraic solutions of differential equations (\(p\)-curvature and the Hodge filtration)}, Inventiones Mathematicae 18 (1972), 1--118. Christol points to Section 6 for the valuation method; LL25's Theorem 4.2.1 credits its Hodge-connection comparison to that paper's Theorem 3.2. These are the attributions given by Christol and Lam--Litt. The Riemann--Hurwitz formula, de Rham comparison and Hodge decomposition supply the foundational inputs used below.

\subsection{Literal manuscript comparison, clause by clause}\label{literal-manuscript-comparison-clause-by-clause}

Let \[
S=\mathbb A^1_{\mathbb Q}\setminus\{0,1\},\qquad
E_t:y^2=4x(x-1)(x-t),\qquad
\omega=\frac{dx}{y},\quad \eta=\frac{x\,dx}{y}.
\] The completed local parameter is \[
s=t-\frac12,\qquad t=s+\frac12.
\] The analytic disk is \(\lvert s\rvert<\frac12\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Clause
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Literal manuscript proof and reconstruction comparison
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Human coverage and effect
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
C1: connection & The manuscript's two rational primitives agree with those in Section~\ref{the-connection-matrix-with-exact-primitives}. Moving the exact terms to the other side gives the displayed additions. Column conventions agree. & K78 gives the connection in a different explicit basis; MV26 gives the universal short-curve matrix. Sections~\ref{exact-comparison-with-the-universal-short-curve-matrix}--\ref{katzs-exact-horizontal-construction} give both reversible identifications. \\
C2: antiholomorphic class & The manuscript translates \(x=X+\frac12\) and invokes h-zero. The reconstruction directly computes the automorphism eigenspace in the unshifted basis. Both give \(\mathbb C(\eta-\omega/2)\). & K76 contains the eigenline method; SB26 supplies the input's h-zero route. Section~\ref{hodge-scalar-and-cm-maps-including-the-inputs-h-zero-route} gives the exact coordinate, slope and eigenprojector maps. \\
C3: horizontal coefficients & Both proofs eliminate \(F\), obtain the same scalar equation and the same recurrence. The reconstruction proves the converse map, uniqueness, analytic radius and the endpoint behavior. & K78 supplies the horizontal/scalar construction; DLMF supplies the Gauss function under Section~\ref{exact-hypergeometric-comparison-including-the-ramified-center}'s exact even-series map. \\
C4: prescribed valuations & Both compute the numerator's \(p\)-valuation as zero and the factorial's as one, including \(p=3\). & CH supplies exactly the residue-count method. Section~\ref{christols-method-and-the-exact-prescribed-witness} identifies its parameters and witness for every stipulated prime. \\
C5: algebraic CM initial vector & The source uses the CM short fiber. The reconstruction proves the full rational endomorphism algebra and exhibits the rational initial vector. & M21 Example 3.18(a) gives the same CM curve after the reversible map in Section~\ref{hodge-scalar-and-cm-maps-including-the-inputs-h-zero-route}. The integral endomorphism ring is verified explicitly below. \\
C6: infinitely many denominator primes & Both use the same Euclidean construction and the explicit negative valuations. & Conrad's Theorem 3.5 presents that prime method. LL25 also covers the qualitative non-integrality result after Section~\ref{lamlitt-all-hypotheses-exact-model-and-integral-jet-correspondence}'s identification. \\
C7: superlinear jets & The complete proof uses a coefficient-count length \(L\) and the safe bound \(L\ge 2p\). The manuscript writes \(p+1\le\omega(p)\), which includes \(G_{p+1}\) under an inclusive endpoint convention. & The endpoint map \(W=L-1\), inverse \(L=W+1\), is exact. Moreover \(F_p\) already obstructs a length \(p+1\) vector jet. LL25 directly covers the qualitative conclusion; Sections~\ref{lamlitt-all-hypotheses-exact-model-and-integral-jet-correspondence}--\ref{endpoint-conventions-and-degenerate-cases} identify its formulation without adding a hypothesis. \\
\end{longtable}

The dependence chain is \[
\mathrm{C1}+\mathrm{C2}\longrightarrow\mathrm{C3}
\longrightarrow\mathrm{C4}
\longrightarrow\mathrm{C6},\mathrm{C7},
\qquad
\mathrm{C2}+\mathrm{CM\ calculation}\longrightarrow\mathrm{C5}.
\] The exact primitives in the complete proof establish the two connection columns with their displayed signs. The scalar correspondence then gives the series, valuations and integral-jet consequences along this dependence chain.

\subsection{Exact comparison with the universal short-curve matrix}\label{exact-comparison-with-the-universal-short-curve-matrix}

This is the specialization of MV26, Proposition 3.4, to the present family, with the derivative convention made explicit.

Retain the base parameter \(t\), and put \[
c(t)=\frac{1+t}{3},\qquad
X=x-c(t),\quad Y=y,\qquad
x=X+c(t),\quad y=Y.
\] These are inverse maps of families over \(S\). Their projective extensions are \[
[x:y:z]\longmapsto[x-c(t)z:y:z],
\qquad [X:Y:Z]\longmapsto[X+c(t)Z:Y:Z].
\] They fix the point at infinity. Direct expansion gives \[
Y^2=4X^3-g_2(t)X-g_3(t),\quad
g_2=\frac43(t^2-t+1),\quad
g_3=\frac4{27}(t+1)(2t-1)(t-2).
\] No inverse from an arbitrary pair \((g_2,g_3)\) to \(t\) is asserted; \(t\) is retained on both sides of the family map.

Let \(\xi=X\,dX/Y\), where differentials inside a fiber hold \(t\) fixed. With a row of basis vectors, \[
(\omega,\xi)=(\omega,\eta)P_c,\qquad
P_c=\begin{pmatrix}1&-c\\0&1\end{pmatrix},\quad
P_c^{-1}=\begin{pmatrix}1&c\\0&1\end{pmatrix}.
\] Thus coefficients transform by \[
(F,G)^T=P_c(u,v)^T=(u-cv,v)^T,\qquad
(u,v)^T=(F+cG,G)^T.
\] Both compositions are the identity over \(\mathbb Q(t)\), over the local formal field, and over the stipulated complex domain.

Set \[
\Delta=27g_3^2-g_2^3=-16t^2(1-t)^2,\qquad
\alpha=3g_3g_2'-2g_2g_3'.
\] MV26 writes derivatives of a column of integrals. Its matrix after pullback to \(t\) is \[
M=
\begin{pmatrix}
-\dfrac{\Delta'}{12\Delta}&\dfrac{3\alpha}{2\Delta}\\[3pt]
-\dfrac{g_2\alpha}{8\Delta}&\dfrac{\Delta'}{12\Delta}
\end{pmatrix}.
\] The proposition writes \textbf{columns giving derivatives of basis elements}. The exact relation is consequently \[
\boxed{P_c^{-1}CP_c+P_c^{-1}P_c'=M^T},
\qquad
\boxed{C=(P_cM^T-P_c')P_c^{-1}}.
\] Every entry follows by substitution in the displayed rational functions and collecting its numerator. The parameter derivative term is essential because \(c\) varies with \(t\). The denominators vanish only at the excluded base parameters. At the central fiber, the short-basis column matrix is \[
\begin{pmatrix}0&1/6\\-2&0\end{pmatrix}.
\]

MV26, Proposition 3.7, reduces a form with denominator \(Y^3\) by an exact differential using a polynomial identity for \(\Delta\). Our primitive \(x(x-1)/y\) performs that same reduction on this one-parameter family. The reconstructed calculation is a concrete application of this human method; it is not credited as an invented method.

\subsection{Katz's exact horizontal construction}\label{katzs-exact-horizontal-construction}

K78, Section IV, writes the family in coordinates \(v^2=x(x-1)(x-\lambda)\) and uses \[
\omega_K=\frac{dx}{2v},\qquad
\mathcal D=2\lambda(\lambda-1)\frac{d}{d\lambda}.
\] The source identities are \[
\mathcal D\omega_K=(x-\lambda)\omega_K,\qquad
\mathcal D^2\omega_K=-\lambda(\lambda-1)\omega_K.
\] Its scalar solution \(\alpha\), with \(\alpha(\lambda_0)=1\) and \(\mathcal D\alpha(\lambda_0)=e\), gives the horizontal vector \[
V=-(\mathcal D\alpha)\omega_K+\alpha\,\mathcal D\omega_K.
\] The connection calculation is expressly valid over a ring containing the inverse of \(2\); the split-prime assumptions used elsewhere in that paper are not hypotheses of these displayed identities.

The family maps and inverses here are \[
(t,x,y)\longmapsto(\lambda,x,v)=(t,x,y/2),
\qquad(\lambda,x,v)\longmapsto(t,x,y)=(\lambda,x,2v).
\] Their pullback sends \(\omega_K\) to \(\omega\). Writing \[
\kappa=\mathcal D\omega_K=\eta-t\omega,\qquad
P_K=\begin{pmatrix}1&-t\\0&1\end{pmatrix},\quad
P_K^{-1}=\begin{pmatrix}1&t\\0&1\end{pmatrix},
\] gives \[
(\omega_K,\kappa)=(\omega,\eta)P_K,\qquad
C_K=P_K^{-1}CP_K+P_K^{-1}P_K'
=\begin{pmatrix}0&-\frac12\\[2pt]\frac1{2t(t-1)}&0\end{pmatrix}.
\] Multiplication by \(2t(t-1)\) recovers exactly Katz's two displayed connection identities. The inverse gauge formula is \(C=(P_KC_K-P_K')P_K^{-1}\).

At \(t=\frac12\), one has \(\kappa=\nu=\eta-\frac12\omega\). The initial scalar \(e\) is therefore zero, and \(\alpha=G\). The coefficient maps are \[
\boxed{\alpha\longmapsto
\bigl(-\mathcal D\alpha-t\alpha,\alpha\bigr)
=\bigl(2t(1-t)\alpha'-t\alpha,\alpha\bigr)},
\] \[
\boxed{(F,G)\longmapsto\alpha=G,\qquad
\mathcal D\alpha=-F-tG.}
\] The second equality is part of the inverse on the horizontal solution space. The horizontal equations verify both compositions and the image conditions.

On \(S\), the equation \[
\mathcal D^2G+t(t-1)G=0
\] is \(4t(t-1)\) times \[
t(t-1)G''+(2t-1)G'+\frac14G=0.
\] The factor is nonzero there and is a unit in \(\mathbb Q[[s]]\). After multiplication by \(-1\) and the exact translation \(t=s+\frac12\), this is the scalar equation of the literal proposition. There is no loss of initial data in the process.

The constant CM fiber has all its endomorphisms over \(\mathbb Q(i)\), as proved in Section~\ref{hodge-scalar-and-cm-maps-including-the-inputs-h-zero-route}. Thus the CM-field assumptions surrounding Katz's initial eigenbasis can also be checked in this concrete case, without any ordinary-reduction or splitting assumption.

\subsection{Hodge, scalar and CM maps, including the input's h-zero route}\label{hodge-scalar-and-cm-maps-including-the-inputs-h-zero-route}

At \(t=\frac12\), the short-coordinate map is \[
(x,y)\longmapsto(X,Y)=(x-\tfrac12,y),
\qquad(X,Y)\longmapsto(x,y)=(X+\tfrac12,Y).
\] It gives \(Y^2=4X^3-X\) and \[
\xi=\frac{X\,dX}{Y}=\eta-\frac12\omega=\nu.
\] The short Hodge slope is defined by \[
H^{0,1}=\mathbb C(\xi+h_{\mathrm{short}}\omega).
\] In the original basis, the same line has slope \[
h_{\mathrm{un}}=h_{\mathrm{short}}-\frac12,\qquad
h_{\mathrm{short}}=h_{\mathrm{un}}+\frac12.
\] This explicitly identifies the input's \(h_{\mathrm{short}}=0\) conclusion with the claimed unshifted vector. The source's appeal to h-zero uses the short curve's \(j=1728\).

K76, Lemma 4.0.7, identifies the two Hodge lines as the two eigenspaces of a nonreal CM endomorphism. The matrix calculation in the complete proof is that method in coordinates: \[
\phi(x,y)=(1-x,iy),\qquad
\phi^{-1}(x,y)=(1-x,-iy),
\] \[
\phi^*=iN,\qquad
N=\begin{pmatrix}1&1\\0&-1\end{pmatrix}.
\] The projector in Katz's argument becomes \[
\boxed{\Pi_-=\frac{\phi^*-iI}{-2i}
=\begin{pmatrix}0&-\frac12\\0&1\end{pmatrix}.}
\] It has square itself, kills \(\omega\), and has image \(\mathbb C\nu\). Its restriction to that image is the identity. The maps \[
c\longmapsto c\nu,\qquad F\omega+G\eta\longmapsto G
\quad(F=-G/2)
\] are exact inverses. The rational entries of \(\Pi_-\) also explicitly establish descent of this particular line to \(\mathbb Q\).

The short h-zero method and the automorphism method meet at the same period transformation. Indeed, for the period lattice \(\Lambda\) of \(\omega\), \[
\int_{\phi_*\gamma}\omega=i\int_\gamma\omega.
\] Thus multiplication by \(i\) preserves \(\Lambda\), with inverse multiplication by \(-i\). Choose a shortest nonzero \(\lambda\in\Lambda\). For \(u\in\Lambda\), round the real and imaginary parts of \(u/\lambda\) to Gaussian integers. The remainder has norm at most \(1/\sqrt2\); minimality forces its lattice multiple to be zero. Hence \[
\Lambda=\lambda\mathbb Z[i].
\] The map \((a,b)\mapsto\lambda(a+bi)\) has inverse \((\operatorname{Re}(u/\lambda),\operatorname{Im}(u/\lambda))\), whose components have just been proved to be integers. With the period basis \((\lambda,i\lambda)\), the basis replacement \[
(\omega_1,\omega_2)\longmapsto(\omega_2,-\omega_1)
\] has inverse \((u,v)\mapsto(-v,u)\), and sends \(\tau\) to \(-1/\tau\). At \(\tau=i\), the weight-two transformation forces \(E_2^*(i)=0\). The input's formula \[
h_{\mathrm{short}}=\frac{\pi^2}{3\omega_1^2}E_2^*(\tau),
\qquad S_{\mathrm{Katz}}=-12h_{\mathrm{short}},
\] has a nonzero multiplier, so zero on either side is equivalent to zero on the other. K76, equations (1.3.7), (1.3.10), and SB26, Lemma 8.1, therefore give exactly the same line after the displayed maps. SB26's full zero classification uses Fourier estimates and ray monotonicity; the present point is the fixed-point case of its proof.

For the direct comparison with M21 Example 3.18(a), use \[
U=x-\frac12,\quad V=y/2,\qquad
x=U+\frac12,\quad y=2V.
\] The resulting curve is \(V^2=U^3-U/4\), a smooth member of the displayed family in that example, and \(\phi\) becomes \((U,V)\mapsto(-U,iV)\). If \(\mu=dU/V,\rho=U\,dU/V\), then \[
(\mu,\rho)=(\omega,\eta)
\begin{pmatrix}2&-1\\0&2\end{pmatrix},
\qquad
\begin{pmatrix}2&-1\\0&2\end{pmatrix}^{-1}
=\begin{pmatrix}\frac12&\frac14\\0&\frac12\end{pmatrix}.
\] In particular, \(\nu=\rho/2\). This proves the full coordinate and differential correspondence to the human example.

The complete proof proves \(\operatorname{End}_{\mathbb C}(E_{1/2})\otimes\mathbb Q=\mathbb Q(i)\) through a faithful action and an explicit centralizer. Here is the integral refinement needed to verify all of Katz's surrounding CM data. An actual endomorphism is \(a+b\phi\) with \(a,b\in\mathbb Q\). Its integral Betti matrix has trace \(2a\) and determinant \(a^2+b^2\). The endomorphism \(\phi(a+b\phi)\) has integral trace \(-2b\). Write \(2a=A\), \(2b=B\), with \(A,B\in\mathbb Z\). Then \[
A^2+B^2\equiv0\pmod4.
\] Squares modulo \(4\) are \(0\) or \(1\), so both \(A,B\) are even. Consequently \[
\operatorname{End}_{\mathbb C}(E_{1/2})=\mathbb Z[\phi]\cong\mathbb Z[i].
\] The map \(a+bi\mapsto a\,\mathrm{id}+b\phi\) and the coefficient extraction inverse are exact. All these maps are defined over \(\mathbb Q(i)\). Pullback reverses composition, but the proved centralizer is commutative; hence that reversal causes no gap in the stated algebra isomorphism.

\subsection{Exact hypergeometric comparison, including the ramified center}\label{exact-hypergeometric-comparison-including-the-ramified-center}

The human Gauss series in DLMF (15.2.1), with \[
(a,b;c)=\left(\frac14,\frac14;\frac12\right),
\] is \[
H(z)=\sum_{m\ge0}h_mz^m,\qquad
h_m=\frac{(1/4)_m^2}{(1/2)_m\,m!}.
\] The parameter \(c=\frac12\) avoids the excluded nonpositive integers in that definition. The coefficient identities \[
(1/4)_m=4^{-m}\prod_{j<m}(4j+1),\qquad
(1/2)_m=\frac{(2m)!}{4^m m!}
\] give \[
a_m=4^m h_m,\qquad G(s)=H(4s^2).
\]

The exact map here is between series spaces: \[
T:\mathbb Q[[z]]\longrightarrow \mathbb Q[[s]]_{\mathrm{even}},
\quad H\longmapsto H(4s^2),
\] \[
T^{-1}\!\left(\sum_{m\ge0}g_{2m}s^{2m}\right)
=\sum_{m\ge0}4^{-m}g_{2m}z^m.
\] Both compositions are the identity. The same maps identify functions on the unit disk in \(z\) with even functions on \(\lvert s\rvert<\frac12\), by their convergent Taylor series.

The point map \(s\mapsto4s^2\) has fibers \(\{s,-s\}\), with equality of the two points precisely at \(s=0\). It has no holomorphic local inverse at \(0\): the derivative of a composition with such an inverse would be zero there instead of one. No inverse of that point map is substituted for the displayed inverse on even series.

Let \[
L_s=(1-4s^2)\partial_s^2-8s\partial_s-1,\quad
L_z=z(1-z)\partial_z^2+
\left(\frac12-\frac32z\right)\partial_z-\frac1{16}.
\] Direct differentiation, valid also at \(s=0\), gives \[
\boxed{L_sT=16\,T L_z.}
\] There is no division by \(s\). Thus the coefficient recurrence is precisely the Gauss recurrence under the stated series bijection. The two initial conditions are \(H(0)=1\) and the forced evenness of \(G\).

For completeness, every formal series has the reversible decomposition \[
G(s)=H_e(4s^2)+sH_o(4s^2),
\] whose inverse extracts \(4^{-m}g_{2m}\) and \(4^{-m}g_{2m+1}\). On the odd summand, \[
L_s\bigl(sJ(4s^2)\bigr)
=16s\left[z(1-z)J''+
\left(\frac32-\frac52z\right)J'-\frac9{16}J\right]_{z=4s^2}.
\] This is the parameter triple \((3/4,3/4;3/2)\). The selected initial derivative is zero, so its unique odd solution is zero. This describes the full scalar solution-space decomposition and its converse; evenness was not imposed as an additional hypothesis.

For each odd prime \(p\), multiplication by \(4^m\) and \(4^{-m}\) preserves \(\mathbb Z_{(p)}\) exactly. Hence the map also identifies the coefficient integrality in the two even-series descriptions. The excluded prime \(2\) is treated separately in the literal proof.

\subsection{Christol's method and the exact prescribed witness}\label{christols-method-and-the-exact-prescribed-witness}

CH, Section III, expresses the valuation of a rising factorial by residue counts. For a rational \(a\) whose denominator is prime to \(p\), let \[
0\le R(a,p^k)<p^k,\qquad a+R(a,p^k)\equiv0\pmod{p^k}.
\] For the positive parameters used here, \[
v_p((a)_m)=
\sum_{k\ge1}
\left\lfloor\frac{m+p^k-1-R(a,p^k)}{p^k}\right\rfloor.
\] This is precisely the count of indices \(0\le j<m\) for which \(p^k\) divides the numerator of \(a+j\). CH's Section IV uses a negative step-count to choose an index of the form \(R(b,p)+1\).

Our exact parameter data are \[
\boldsymbol\alpha=(1/4,1/4),\qquad
\boldsymbol\beta=(1/2,1),\qquad N=4.
\] For a prime \(p\equiv3\pmod4\), put \(m=(p+1)/2\). Then \[
R(1/4,p)=\frac{3p-1}{4},\quad
R(1/2,p)=\frac{p-1}{2}=m-1,\quad
R(1,p)=p-1.
\] The three counts are respectively \(0,1,0\), including \(p=3\), where \(R(1/4,3)=m\). The unsquared integer numerator factors are at most \(2p-1<p^2\), and the denominator factors are also below \(p^2\). Thus all higher-power counts vanish, and \[
v_p(h_m)=2\cdot0-1-0=-1,\qquad v_p(a_m)=-1.
\] This identifies the source's residue witness with the literal exponent \(2m=p+1\), with inverse \(m=(p+1)/2\). The direct-factor proof in the complete proof is this residue count written for the displayed products.

For the step-function formulation, multiply all parameters by \(3\). The fractional parts in \((0,1]\) of the numerator parameters are \(3/4,3/4\); those of the denominator parameters are \(1/2,1\). At the denominator endpoint \(3/2\), the step count is \[
0-1=-1.
\] The denominator parameter \(1/2\) gives the same index \(R(1/2,p)+1=m\). CH's general large-prime argument has a size threshold; the explicit calculation above proves this instance for all prescribed primes, including \(3\) and \(7\), so no threshold is added to the proposition.

The exact degree at which the vector first fails \(p\)-integrality follows from the retained companion formula: \[
F_{2m}=-\frac12a_m,\qquad
F_{2m+1}=-\frac{4m+1}{4m+2}a_m.
\] For every prescribed prime, \[
\boxed{v_p(F_p)=-1,\qquad
v_p(G_{p+1})=-1.}
\] For \(n<p\), the factorial and the extra factor in \(F_n\) are prime to \(p\), so all coefficients of both series in those degrees are \(p\)-integral. For \(G_p=0\) and its earlier coefficients the same conclusion holds. Therefore the first offending exponent is exactly \(p\) for \(F\), and exactly \(p+1\) for \(G\). This is a routine consequence of the product formulas proved above.

\subsubsection{The same witness in the carry method of Franc--Gannon--Mason}

Cameron Franc, Terry Gannon and Geoffrey Mason,
\emph{On unbounded denominators and hypergeometric series},
\href{https://arxiv.org/abs/1708.04213}{arXiv:1708.04213v1}
(14 August 2017)\cite{C4JetsFrancGannonMason2017}, Definitions 3.1--3.3, p.~8, Theorem 3.4 and its
proof, p.~9, and Theorem 4.2, pp.~11--13, give another directly
applicable arithmetic method. The construction in case (a) of its
proof is on p.~12. Christol's earlier residue-count method retains
the credit already given above.

Write
\[
 H(z)={}_2F_1(1/4,1/4;1/2;z)=\sum_{m\ge0}b_mz^m,
 \qquad b_m=\frac{(1/4)_m^2}{(1/2)_m m!}.
\]
The exact map is \(H(z)\mapsto G(s)=H(4s^2)\), with inverse
\(b_m=4^{-m}[s^{2m}]G\) on the even-series image. Thus
\(a_m=4^mb_m\). These maps are defined on formal series over
\(\mathbb Q\), and over \(\mathbb Q_p\) for every odd prime
\(p\); since \(4\) is a \(p\)-adic unit, they preserve the
valuation of each corresponding coefficient. The further map to
the horizontal pair is
\[
 G\longmapsto
 \bigl((1/2-2s^2)G'-(1/2+s)G,\,G\bigr),
\]
with inverse projection to the second coordinate on its image.
Its coefficients and differentiation preserve boundedness over
\(\mathbb Z_p\) for odd \(p\). Hence boundedness of the scalar
series and of this pair is related in both directions by these
specified maps.

The parameters \((a,b;c)=(1/4,1/4;1/2)\) satisfy the source's
admissibility conditions \(0<a,b,c<1\) and \(a,b\ne c\).
Its good-prime condition is
\(v_p(a-1)=v_p(b-1)=v_p(c-1)=0\), so the good primes here are
exactly \(p\ne2,3\). For \(p\equiv3\pmod4\), \(p\ge7\),
the truncations modulo \(p\) are
\[
 \tau_1(a-1)=\tau_1(b-1)=\frac{p-3}{4},\qquad
 \tau_1(c-1)=\frac{p-1}{2}.
\]
The strict inequalities in Theorem 4.2 therefore hold at \(j=1\),
and the period in Definition 3.3 is \(M=2\). The proof's sequence
is exactly
\[
 m_r=\frac{p+1}{2}\sum_{q=0}^{r}p^{2q},\qquad r\ge0.
\]
For \(r=0\), adding \(m_0=(p+1)/2\) to \(-3/4\) creates no
\(p\)-adic carry: its first digit becomes \((3p-1)/4<p\).
Adding it to \(-1/2\) creates exactly one carry; the next digit
is \((p+1)/2<p\), so that carry stops. Theorem 3.4 consequently
gives \(v_p(b_{m_0})=0+0-1=-1\). Under the displayed inverse
coefficient maps this is precisely
\[
 2m_0=p+1,\qquad v_p(G_{p+1})=-1.
\]
The source's repeated-carry construction also proves unbounded
\(p\)-power denominators for these good primes. The chapter's
direct factor count proves its stated coefficient formula at
\(p=3\) as well, where the quoted good-prime hypothesis fails.
Thus the coefficient witness above is the first member of this earlier
construction, with every coefficient and exponent transported explicitly.

\paragraph{An exact check on the source's other carry bound.}
The printed upper bound for \(c_p(b-1,m_r)\) in case (b), p.~12,
can be tested at
\[
 (a,b;c)=(13/24,2/3;1/2),\qquad p=5.
\]
These are admissible parameters. Each of \(-11/24,-1/3,-1/2\)
is a \(5\)-adic unit, and the orders of \(5\) modulo the reduced
denominators \(24,3,2\) have least common multiple \(M=2\).
Their first two truncations are
\[
\begin{array}{c|ccc}
 &a-1&b-1&c-1\\ \hline
 \tau_1&1&3&2\\
 \tau_2&11&8&12
\end{array}
\]
Thus the smallest index in Theorem 4.2 is \(j=2\); its case (b)
has \(k=1\). The displayed sequence gives
\(m_0=(5-2)+(5-2-1)5=13\), with base-\(5\) digits \((3,2)\),
listed from least to most significant.
The first digits of the three parameters are respectively
\((1,2),(3,1),(2,2)\). Addition of \((3,2)\) produces zero, one
and two carries. For the last addition the next digit is
\(2+1=3<5\), so the second carry stops. For the middle addition
the second digit is \(1+2+1=4<5\), so there is exactly one carry.
Consequently
\[
 c_5(b-1,m_0)=1>0=(r+1)(j-k-1)\quad(r=0).
\]
This explicitly refutes that displayed upper bound. The actual
coefficient valuation is \(0+1-2=-1\). The specialized case (a)
argument above proves the sequence used for the horizontal series,
including its coefficient transport; it makes no use of this upper bound.

\paragraph{Corrected bounds in the same carry construction.}\label{c4-fgm-carry-repair}
The argument of Franc--Gannon--Mason, Theorem 4.2, proof case (b),
p.~12, works with the following corrected bounds:
\[
 c_p(c-1,m_r)\ge(r+1)(j-k+1),\qquad
 c_p(b-1,m_r)\le(r+1)(j-k),\qquad
 c_p(a-1,m_r)=0.
\]
Here the hypotheses and notation are exactly those of that source:
\(a,b,c\in\mathbb Q\cap(0,1)\), \(a,b\ne c\), and
\(v_p(a-1)=v_p(b-1)=v_p(c-1)=0\).
Write their purely periodic \(p\)-adic digit sequences as
\((a_i),(b_i),(c_i)\), with a common period \(M\) from
Definition 3.3, p.~8.
In case (b), \(c_{j-1}=a_{j-1}>b_{j-1}\), and \(k-1\) is the
last index below \(j\) where \(a_i\ne c_i\).
The strict truncation comparison gives
\[
 c_{k-1}>a_{k-1},\qquad
 a_i=c_i\quad(k\le i\le j-1).
\]
The two periodic sequences differ, since \(a\ne c\). Therefore
the equal string cannot contain a whole period, and
\(\ell:=j-k+1\le M\).
This argument does not require \(j\le M\).

Keep the source's integer
\[
 m_r=\sum_{q=0}^{r}
 \left((p-c_{k-1})p^{k-1}
       +\sum_{i=k}^{j-1}(p-c_i-1)p^i\right)p^{Mq}.
\]
Its blocks occupy
\([Mq+k-1,Mq+j-1]\). Their length is \(\ell\le M\), so they
are disjoint. The first coefficient in each block is in
\(\{1,\ldots,p-1\}\), because \(c_{k-1}>a_{k-1}\ge0\);
the remaining coefficients are in \(\{0,\ldots,p-1\}\).
Thus this expression is already the base-\(p\) expansion of
\(m_r\), with no carry between its summands.

On adding \(m_r\) to \(a-1\), the first digit in each block
has sum \(a_{k-1}+p-c_{k-1}\le p-1\); each subsequent digit
has sum \(a_i+p-c_i-1=p-1\).
Starting before the first block and proceeding through the
blocks and the zero gaps proves that no carry occurs.

On adding \(m_r\) to \(c-1\), each block starts a carry.
That carry propagates through all its remaining digits, since
\(c_i+(p-c_i-1)+1=p\).
An incoming carry from a preceding block does not remove any
of these carries. The disjoint blocks therefore contribute at
least \((r+1)\ell\) carries.

On adding \(m_r\) to \(b-1\), at the final digit of each block
the sum, including a possible incoming carry, is at most
\[
 b_{j-1}+p-c_{j-1}-1+1\le p-1.
\]
The carry therefore stops there. Each block contributes at
most \(\ell-1\) carries, and the intervening zero digits
contribute none, because the preceding block has stopped
the carry. This proves all three corrected bounds, including
the case where consecutive blocks are adjacent.

The valuation formula of Theorem 3.4, p.~9, now gives
\[
 v_p(A_{m_r})
 =c_p(a-1,m_r)+c_p(b-1,m_r)-c_p(c-1,m_r)
 \le-r-1.
\]
Thus the source's case (b) yields its asserted unbounded
denominators with the displayed corrected counts.
The occurrence of \(n_r\) in its first carry estimate refers
to the integer \(m_r\) defined immediately above it.
The construction and strategy retain their
Franc--Gannon--Mason credit; this calculation corrects the
two stated bounds within that construction.

\subsection{An explicit involution for the two affine charts}\label{c4-jets-affine-involution}

The construction by chords and tangents and its group law are used in the form presented by J.~S.~Milne, \emph{Elliptic Curves}, second edition, Chapter~I, \S3, Theorem~3.1 and Example~3.4, pp.~25--28. The general Weierstrass equation and its discriminant criterion are those of Chapter~II, \S2, equation~(11) and Theorem~2.4, p.~52. The coordinate changes and the three relative intersection factorizations below give the precise comparison with these inputs.

Work over
\[
A=\mathbb Z[1/2][t,1/(t(1-t))],\qquad
\mathcal X:\ Y^2Z=4X(X-Z)(X-tZ),
\]
with sections \(O=[0:1:0]\) and \(P_0=[0:0:1]\). Write
\[
U_0=\mathcal X\setminus O,\qquad U_1=\mathcal X\setminus P_0.
\]
Here the complements remove the images of the sections. The chart \(Z\ne0\) is exactly \(U_0\), with coordinates \(x=X/Z\), \(y=Y/Z\): on \(Z=0\) the homogeneous equation gives \(X^3=0\), whose underlying support is the section \(O\). Thus \(U_0\) is affine over \(A\).

On the open set \(x\ne0\), define
\[
\sigma(x,y)=\left(\frac t x,-\frac{ty}{x^2}\right).
\]
For \((x',y')=\sigma(x,y)\), the defining equation gives
\[
(y')^2=\frac{t^2y^2}{x^4}
=\frac{4t^2(x-1)(x-t)}{x^3}
=4x'(x'-1)(x'-t).
\]
Substitution a second time gives \(x''=x\), \(y''=y\). We extend the map at both omitted sections with regular coordinate formulas, and check the inverse there as well.

On \(Y\ne0\), put \(u=X/Y\) and \(w=Z/Y\). Define
\[
w=4u(u-w)(u-tw),\qquad
a=4(u-w)(u-tw),\qquad b=4u(1-a)(1-ta).
\]
The first equality is the equation of this chart. It gives
\[
w=ua,\qquad a=4u^2(1-a)(1-ta)=ub,\qquad w=u^2b.
\]
The proposed affine coordinates of the image are the regular functions
\[
x'=ta,\qquad y'=-tb.
\]
On the overlap with \(x\ne0\), they equal \(t/x\) and \(-ty/x^2\), because \(x=u/w\), \(y=1/w\), \(w=ua=u^2b\). They satisfy the target cubic in the whole chart. Indeed, multiplying \(b=4u(1-a)(1-ta)\) by \(b\) and using \(ub=a\) gives the division-free identity
\[
b^2=4a(1-a)(1-ta).
\]
Consequently
\[
t^2b^2=4(ta)(ta-1)(ta-t).
\]
At \(O\), all four functions \(u,w,a,b\) vanish, so this extension sends \(O\) to \(P_0\).

Near \(P_0\), use the affine open on which
\[
f=(x-1)(x-t)
\]
is invertible. Along \(P_0\) its value is the unit \(t\). Define the coordinates of the image in \(Y\ne0\) by
\[
u'=-\frac{y}{4f},\qquad w'=-\frac{xy}{4tf}.
\]
They are regular on this neighborhood. The equation \(y^2=4xf\) identifies them on the overlap with \(-x/y\) and \(-x^2/(ty)\), respectively. These are the coordinates \(x'/y'\) and \(1/y'\) from the first formula. The target equation follows without division by \(x\) or \(y\):
\[
u'-w'=\frac{y(x-t)}{4tf},\qquad
u'-tw'=\frac{y(x-1)}{4f},
\]
\[
4u'(u'-w')(u'-tw')
=-\frac{y^3}{16tf^2}
=-\frac{xy}{4tf}=w'.
\]
At \(P_0\), both coordinates vanish, giving \(O\). On the overlap of these two section neighborhoods, \(y\) and \(f\) are units and \(x=y^2/(4f)\) is a unit. Thus this overlap lies in the original domain \(x\ne0\), where all formulas agree. The three descriptions therefore glue to a morphism \(\sigma:\mathcal X\to\mathcal X\).

Here are the two remaining inverse checks. In the infinity chart write \(F=(1-a)(1-ta)\). The open set \(F\ne0\) contains \(O\). After the first map, the value of \(f\) is
\[
f'=(ta-1)(ta-t)=tF.
\]
The second map, using the neighborhood formula at \(P_0\), gives
\[
u''=\frac{tb}{4tF}=\frac{b}{4F}=u,\qquad
w''=\frac{t^2ab}{4t^2F}=\frac{ab}{4F}=ua=w.
\]
These identities use \(b=4uF\), and every denominator is a unit on this neighborhood.

Starting instead on the neighborhood of \(P_0\), substitute the displayed \(u',w'\) into the infinity-chart polynomials. One obtains
\[
a'=4(u'-w')(u'-tw')
=\frac{y^2}{4tf}=\frac{x}{t},
\]
\[
b'=4u'(1-a')(1-ta')
=-\frac{y}{f}\left(1-\frac{x}{t}\right)(1-x)
=-\frac{y}{t}.
\]
The second map gives \(x''=ta'=x\), \(y''=-tb'=y\). Together with the first calculation on \(x\ne0\), these computations cover the whole curve: the locus \(x=0\) in \(U_0\) has underlying support \(P_0\), and the remaining section is \(O\). Thus
\[
\sigma^2=\operatorname{id}_{\mathcal X}
\]
by the explicit inverse computations on this open cover.

The automorphism exchanges \(O\) and \(P_0\). Its restrictions
\[
\sigma:U_1\longrightarrow U_0,\qquad
\sigma:U_0\longrightarrow U_1
\]
are inverse isomorphisms. This identifies \(U_1\) with the explicitly affine chart \(U_0\), proving the affineness needed for the \v{C}ech calculation over \(A\). It also proves the regularity of \(1/x\) on \(U_1\): that function is the pullback of the affine coordinate \(x/t\) under this isomorphism.

\subsubsection{Exact comparison with the chord and tangent translation}

Use homogeneous coordinates \([X:V:Z]\) on the second curve
\[
 \mathcal E:\quad G(X,V,Z)=V^2Z-X(X-Z)(X-tZ)=0
\]
over the same ring \(A\). The maps
\[
 \kappa:\mathcal X\longrightarrow\mathcal E,\qquad
 [X:Y:Z]\longmapsto[X:Y/2:Z],
\]
\[
 \kappa^{-1}:\mathcal E\longrightarrow\mathcal X,\qquad
 [X:V:Z]\longmapsto[X:2V:Z]
\]
are defined by inverse invertible linear coordinate changes over \(A\). If
\(H=Y^2Z-4X(X-Z)(X-tZ)\), then
\[
 G(X,Y/2,Z)=H(X,Y,Z)/4,\qquad
 H(X,2V,Z)=4G(X,V,Z).
\]
Both compositions are the identity. The maps fix \(O\) and \(P_0\).
On \(Z\ne0\) they are \(v=y/2\) and \(y=2v\), with
\[
 v^2=x(x-1)(x-t)=xf,\qquad f=(x-1)(x-t).
\]
In the general Weierstrass coordinates the coefficients are exactly
\[
 a_1=a_3=a_6=0,\qquad a_2=-(1+t),\qquad a_4=t.
\]
The invariant expressions give
\[
 b_2=-4(1+t),\quad b_4=2t,\quad b_6=0,\quad b_8=-t^2,\quad
 \Delta=16t^2(1-t)^2\in A^\times.
\]
The coordinate change uses the unit \(2\). The displayed long equation,
including its quadratic term, is retained throughout the calculation.

\paragraph{Tangents, reflection, and the section}

The tangent at \(O=[0:1:0]\) is \(Z=0\); substitution into \(G\) gives
\(-X^3\), hence intersection multiplicity three at \(O\).
The tangent at \(P_0=[0:0:1]\) is \(X=0\), because its \(X\)-partial
is \(-t\), a unit. Its intersection is given by \(V^2Z\), yielding
the doubled section \(P_0\) and the section \(O\).
The reflection
\[
 \iota[X:V:Z]=[X:-V:Z],\qquad \iota^2=\operatorname{id},
\]
preserves \(G\). On the vertical line \(X=xZ\) through a point
\((x,v)\), its affine intersections satisfy
\[
 V^2-v^2=(V-v)(V+v).
\]
Thus the two affine intersections are \((x,v)\) and \((x,-v)\),
with multiplicities retained, and the other intersection is \(O\).
This is precisely the second-line step through \(O\) in the
chord-and-tangent construction. On each geometric fiber,
\(P_0+P_0=O\), and the two sections \(P_0\) and \(O\) are disjoint.

\paragraph{First open: an invertible affine coordinate}

On \(V_x=D_{Z\ne0}(x)\), the line through \(P_0\) and \((x,v)\)
has slope
\[
 m=v/x
\]
and equation \(V=mX\). All identities below belong to the coordinate
ring of \(V_x\). Since
\[
 m^2=x-(1+t)+t/x,
\]
substitution into the homogeneous cubic gives the exact factorization
\[
 G(X,mX,Z)=-X(X-xZ)(X-(t/x)Z).
\]
The three factors represent \(P_0\), the given point, and the third
intersection
\[
 R=(t/x,tv/x^2).
\]
Applying \(\iota\) gives
\[
 T(x,v)=(t/x,-tv/x^2).
\]
Consequently, on this open,
\[
 \kappa^{-1}T\kappa(x,y)
 =\left(t/x,-ty/x^2\right)=\sigma(x,y).
\]
The factorization retains repeated intersections, including a tangent
line where the second and third factors coincide.

\paragraph{Second open: the chart containing infinity}

On \(V_V=D_+(V)\), put
\[
 r=X/V,\qquad s=Z/V.
\]
The equation and polynomials are
\[
 s=r(r-s)(r-ts),\qquad
 \alpha=(r-s)(r-ts),\qquad
 F=(1-\alpha)(1-t\alpha),\qquad
 \beta=rF.
\]
They satisfy
\[
 s=r\alpha,\quad \alpha=r^2F=r\beta,\quad
 s=r^2\beta,\quad \beta^2=\alpha F.
\]
The two identities
\[
 (1-\alpha)\bigl(1+r^2(1-t\alpha)\bigr)=1,\qquad
 (1-t\alpha)\bigl(1+tr^2(1-\alpha)\bigr)=1
\]
show that \(F\) is a unit on this whole chart.

The line through \(P_0\) and the moving point is \(X=rV\).
The complete intersection factorization is
\[
 G(rV,V,Z)
 =F^{-1}V(Z-sV)(V-t\beta Z).
\]
For verification, the left side divided by \(V\) is
\[
 -r^3V^2+\bigl(1+(1+t)r^2\bigr)VZ-rtZ^2.
\]
The three coefficients on the right agree because
\[
 s/F=r^3,\quad \beta/F=r,\quad
 st\beta=t\alpha^2,\quad
 F+(1+t)\alpha=1+t\alpha^2.
\]
The factor \(V\) gives \(P_0\), the factor \(Z-sV\) gives
\([r:1:s]\), and the final factor gives
\[
 R=[t\alpha:t\beta:1].
\]
Here \(r\beta=\alpha\) verifies that this last point lies on
\(X=rV\). Reflection gives
\[
 T(r,s)=[t\alpha:-t\beta:1].
\]

The chart coordinates of \(\kappa\) are exactly
\[
 r=2u,\qquad s=2w.
\]
They transport the polynomials by
\[
 \alpha=4(u-w)(u-tw)=a,\qquad
 \beta=2u(1-a)(1-ta)=b/2.
\]
The inverse coordinate map is \(u=r/2,\ w=s/2\).
Thus the image transported back by \(\kappa^{-1}\) is
\[
 [ta:-2t\beta:1]=[ta:-tb:1],
\]
which is the complete regular formula for \(\sigma\) on \(Y\ne0\).
At \(O\), it gives \(P_0\). The factorization also holds there.

\paragraph{Third open: the chart containing the finite section}

On \(V_f=D_{Z\ne0}(f)\), define
\[
 c=v/f,\qquad d=xv/(tf).
\]
The line used by the construction is \(X=cV\). It contains the
moving point since \(cv=v^2/f=x\); at \(P_0\), it is the tangent
\(X=0\). Its complete factorization is
\[
 G(cV,V,Z)=\frac{t}{f}\,V(V-vZ)(Z-dV).
\]
The coefficients are checked as follows:
\[
 \frac{td}{f}=\frac{xv}{f^2}=\frac{v^3}{f^3}=c^3,\qquad
 \frac{tv}{f}=tc,
\]
\[
 \frac{t}{f}(1+vd)
 =\frac{t+x^2}{f}
 =1+(1+t)c^2.
\]
The three factors give \(P_0\), the moving point
\([x:v:1]\), and
\[
 R=[c:1:d].
\]
Reflection sends this third point to
\[
 T(x,v)=[-c:1:-d].
\]
Its coordinates on the target chart \(V\ne0\) are therefore
\[
 r'=-v/f,\qquad s'=-xv/(tf).
\]
Transport to the target chart \(Y\ne0\) uses the inverse linear map:
\[
 u'=r'/2=-y/(4f),\qquad
 w'=s'/2=-xy/(4tf).
\]
These are exactly the regular formulas of \(\sigma\) near \(P_0\).
At \(P_0\), the displayed image is \(O\).

\paragraph{Line gluing, full coverage, and meaning of the comparison}

The three domains cover the curve. The relation
\[
 f-x(x-(1+t))=t
\]
covers the affine part by \(V_x,V_f\), and \(D_+(V)\) contains
the section at infinity.
On \(V_x\cap V_f\), the element \(v\) is a unit and
\[
 c=v/f=x/v=1/m.
\]
Thus \(X-cV=-c(V-mX)\), with an invertible factor.
On \(V_x\cap V_V\), one has \(r=x/v=1/m\), and
\(X-rV=-r(V-mX)\). On \(V_f\cap V_V\), one has
\(r=x/v=v/f=c\), so the two line equations agree.
The line families and their specified third intersections therefore
agree on each overlap; their reflections glue to the displayed
relative morphism \(T\).

Each of the three complete factorizations proves, on its full open,
the identity
\[
 T=\kappa\sigma\kappa^{-1}.
\]
The inverse morphism is equally explicit:
\[
 T^{-1}=\kappa\sigma^{-1}\kappa^{-1}
       =\kappa\sigma\kappa^{-1}=T,
\]
where the three compositions proving \(\sigma^2=\operatorname{id}\)
were given above.

Milne's field-level group law identifies this map on every geometric
fiber and on the generic fiber with translation by \(P_0\). The
relative assertion proved here is the equality of the morphisms
over \(A\) furnished by the complete chord-and-tangent factorizations.
It includes all chart formulas and the two exchanged sections.

Finally, the differential used in the integral frame is transported
exactly:
\[
 \kappa^*\left(\frac{dx}{2v}\right)=\frac{dx}{y},\qquad
 \kappa^*\left(\frac{x\,dx}{2v}\right)=\frac{x\,dx}{y}.
\]
These are the explicit maps for the differentials already used in
the comparison with the Katz frame.

The already cited Katz integral frame and its explicit basis comparison retain their human result and method credits. The argument here supplies the affine-chart calculation in full.

\subsubsection{The reciprocal chart and the integral cohomology module}
\label{c4-jets-reciprocal-integral-frame}

There is a second affine presentation of the open complement of \(P_0\) that also computes the integral cohomology directly. Keep the ring \(A\) and the projective curve just defined, and set
\[
 V=\operatorname{Spec}A[\xi,\zeta]/
 \bigl(\zeta^2-4\xi(1-\xi)(1-t\xi)\bigr).
\]
The gluing to \(U_0\) is
\[
 \xi=x^{-1},\quad \zeta=y/x^2,
 \qquad x=\xi^{-1},\quad y=\zeta/\xi^2.
\]
Each pair is defined on the open where its inverted coordinate is a unit. Substitution in the two equations proves both the equation transport and the inverse identities. The same open has coordinate ring
\[
 A[x,x^{-1}]\oplus yA[x,x^{-1}].
\]
To relate this presentation to the preceding involution without identifying two unspecified charts, use the affine coordinates \((x',y')\) on its target copy of \(U_0\). The exact maps are
\[
 (\xi,\zeta)\longmapsto(x',y')=(t\xi,-t\zeta),
 \qquad (x',y')\longmapsto(\xi,\zeta)=(x'/t,-y'/t).
\]
They are inverse over \(A\), since \(t\) is a unit, and the curve equations transform into one another. On the common open their composite with the gluing map is exactly
\[
 (x,y)\longmapsto(t/x,-ty/x^2)=\sigma(x,y).
\]
The preceding extension of \(\sigma\) therefore identifies \(V\) with \(U_1=\mathcal X\setminus P_0\), and sends \((\xi,\zeta)=(0,0)\) to \(O\) on the original projective curve. Thus these are two affine opens covering the entire projective family, over the stated ring.

The regular differential has the compatible descriptions
\[
 \omega=dx/y=-d\xi/\zeta.
\]
At a root of either cubic, differentiation of its equation writes this form as a unit multiple of the differential of the other coordinate. The distinct root differences are units because \(2,t,1-t\) are units. The same identity proves that \(\omega\) generates the relative differential line, including \(O\). At \(O\), the equation gives \(\xi=\zeta^2/4+O(\zeta^4)\), so \(\omega=-d\zeta/2+O(\zeta^2)d\zeta\).

The calculation of global functions is integral. A function on \(U_0\) is uniquely \(a(x)+yb(x)\), with \(a,b\in A[x]\). At \(O\), the pole orders of its nonconstant even and odd parts are respectively \(2\deg a\) and \(3+2\deg b\). Their parity prevents cancellation, and their leading coefficients remain nonzero in the domain \(A\). Hence a function regular on both opens is constant, and
\[
 H^0(\mathcal X,\mathcal O_{\mathcal X})=A,
 \qquad H^0(\mathcal X,\Omega^1_{\mathcal X/A})=A\omega.
\]
For the first cohomology of the structure sheaf, the two affine coordinate rings have images
\[
 A[x]\oplus yA[x],\qquad
 A[x^{-1}]\oplus yx^{-2}A[x^{-1}]
\]
in the overlap. In their quotient every even Laurent monomial vanishes, and every odd Laurent monomial vanishes except \(y/x\). Coefficient extraction at that monomial and its inclusion give inverse maps
\[
 H^1(\mathcal X,\mathcal O_{\mathcal X})
 \longleftrightarrow A[y/x].
\]
Here \(A[y/x]\) means the free rank-one module generated by the indicated \v{C}ech class, with no polynomial-algebra convention intended. Since \(2\) is a unit, \(q=y/(2x)\) is also a basis class.

Use the \v{C}ech convention \(\alpha_0-\alpha_1=dq\). Direct differentiation gives
\[
 dq=(x-t/x)\omega,
 \qquad \eta=(x\omega,t\xi\omega,q).
\]
The last triple is a de Rham cocycle whose function component generates \(H^1(\mathcal O_{\mathcal X})\). For any de Rham cocycle, subtract its coefficient times this triple. The remaining function component is a difference of functions on the two opens; subtracting their de Rham coboundary makes it zero. The remaining two one-forms then glue to a unique element of \(A\omega\). A global one-form that is a de Rham coboundary must be the differential of a global function, hence is zero by \(H^0(\mathcal O)=A\). This proves, with inverse given by the two successive coefficient extractions,
\[
 H^1_{\mathrm{dR}}(\mathcal X/A)=A\omega\oplus A\eta.
\]
The third-component sign change
\[
 (\alpha_0,\alpha_1,q)\longmapsto
 (\alpha_0,\alpha_1,-q)
\]
is its own inverse and sends this convention to \(\alpha_1-\alpha_0=df_{10}\), used below and in Movasati's \v{C}ech complex. It sends the displayed representative to \((\eta,\eta-dq,-q)\) exactly. This gives a direct integral computation beside the residue argument below and Katz's integral frame; its descent uses no division by an odd prime.

\subsection{Lam--Litt: all hypotheses, exact model, and integral-jet correspondence}\label{lamlitt-all-hypotheses-exact-model-and-integral-jet-correspondence}

\subsubsection{The applicable hypothesis list}\label{the-entire-applicable-hypothesis-list-as-read}

LL25, Theorem 4.1.1, p.~21, concerns a finitely generated subring \(R\subset\mathbb C\), its fraction field \(K\), a smooth connected \(R\)-scheme \(S\), and a smooth projective relative genus-one curve \(f:\mathcal X\to S\). Its Jacobian must have nonconstant \(j\). The bundle is exactly relative first de Rham cohomology with its Gauss--Manin connection. A positive integer \(n\), an \(R\)-point \(s_0\), and a nonzero vector in \(\operatorname{Sym}^nH^1_{\mathrm{dR}}(\mathcal X_{s_0})\) are specified. The theorem proves non-integrality and non-\(\omega(p)\)-integrality of the formal flat section through that vector.

The proof in LL25, Section 4.3, p.~24, uses a dense set of reductions outside the top conjugate piece, vanishing of graded \(p\)-curvature forced by integral jets, and the Katz comparison with the Hodge connection. Superlinear vanishing would make the Hodge filtration horizontal, contradicting the non-isotrivial elliptic monodromy. Section 4.2 states the comparison and proves the reduction lemmas.

\subsubsection{Verification of every hypothesis in the literal family}\label{verification-of-every-hypothesis-in-the-literal-family}

Use the explicit model \[
R=\mathbb Z[1/2],\quad K=\mathbb Q,\quad
A=R[t,1/(t(1-t))],\quad S_R=\operatorname{Spec}A,
\] \[
\mathcal X:
Y^2Z=4X(X-Z)(X-tZ)\subset\mathbb P^2_{S_R}.
\] The map to the manuscript family is \((t,X/Z,Y/Z)\mapsto(t,x,y)\), with inverse \((t,x,y)\mapsto(t,[x:y:1])\); the point at infinity is sent to \([0:1:0]\) on both sides. Thus this is the same projective family, with explicit affine charts, not a replacement family.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Read hypothesis
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verification for this model
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(R\subset\mathbb C\) is a finitely generated integral \(\mathbb Z\)-algebra; \(K=\operatorname{Frac}R\) & \(R=\mathbb Z[1/2]\) and \(K=\mathbb Q\). \\
\(S_R\) is smooth and connected & It is the indicated localization of the polynomial ring over \(R\); the ring is a domain. \\
\(f\) is smooth and projective of relative dimension one & The displayed closed projective model is proper and projective. On each geometric fiber, \(2\) is invertible, the roots \(0,1,t\) are distinct, and the point at infinity is smooth. The same Jacobian calculation works in every residue characteristic of \(R\). \\
Geometric fibers have genus one & The double cover of the line has the four distinct branch points \(0,1,t,\infty\); the Riemann--Hurwitz calculation gives genus one. The section at infinity identifies the Jacobian with this elliptic curve. \\
The Jacobian \(j\)-invariant is nonconstant & The exact short-coordinate calculation gives \(j(t)=256(t^2-t+1)^3/[t^2(1-t)^2]\). Its values on \(S_{\mathbb Q}\) at \(t=1/2\) and \(t=3\) are \(1728\) and \(21952/9\), which differ. The latter evaluation is a \(\mathbb Q\)-point; the required \(R\)-point is the former. \\
The connection is the relative first de Rham Gauss--Manin connection & Its basis and the two exact primitive reductions are C1. The column matrix is the stipulated \(C(t)\). \\
\(n>0\), \(s_0\in S_R(R)\), nonzero initial vector & Take \(n=1\), \(s_0:t=1/2\), and \(v=\eta-\omega/2\). The coefficients belong to \(R\), and the vector is nonzero because its \(\eta\)-coefficient is one. \\
\end{longtable}

Here the coefficient ring and the algebra of the parameter scheme have different specified maps. Put \[
A=R[t,1/(t(1-t))],\qquad R=\mathbb Z[1/2],\qquad I=(t-1/2)A.
\] The inclusion and the evaluation are \[
i:R\longrightarrow A,\quad r\longmapsto r,
\qquad
\rho:A\longrightarrow R,\quad
f(t)[t(1-t)]^{-m}\longmapsto 4^m f(1/2),
\quad f\in R[t],\ m\ge0.
\] Evaluation extends to the localization because \(t(1-t)\) evaluates to the unit \(1/4\). These maps satisfy \[
\rho i=\operatorname{id}_R,\qquad i\rho(t)=1/2.
\] The element \(t-1/2\) is nonzero in the subring \(A\subset\mathbb Q(t)\), so the second composite is not the identity on \(A\). This proves the precise limitation of this retraction. For a polynomial over \(R\), division by the monic polynomial \(t-1/2\) gives \[
f(t)=(t-1/2)q(t)+f(1/2),\qquad q(t)\in R[t].
\] Consequently \(\ker\rho=I\), and the genuinely inverse quotient maps are \[
\bar\rho:A/I\longrightarrow R,\quad [a]\longmapsto\rho(a),
\qquad
\bar i:R\longrightarrow A/I,\quad r\longmapsto[i(r)].
\] Both composites are identities: the second assertion uses \(a-i\rho(a)\in I\), already proved by the polynomial division and the localization. The section \(s_0\) is the morphism \(\operatorname{Spec}R\to\operatorname{Spec}A\) induced by \(\rho\).

We now prove the integral frame over \(A\). This uses the complete projective curve and an algebraic local parameter. Let \[
Q(x)=x(x-1)(x-t),\qquad O=[0:1:0],\qquad P_0=[0:0:1].
\] The two disjoint sections define the affine cover \[
U_0=\mathcal X\setminus O(S_R),\qquad
U_1=\mathcal X\setminus P_0(S_R).
\] Their relative effective divisors have positive degree on every fiber, so the indicated complements are affine over the affine base; alternatively their standard Weierstrass charts give this cover. On the overlap put \(h=y/(2x)\). In the \v{C}ech--de Rham convention \(\omega_1-\omega_0=df_{10}\), take the representatives \[
\omega=(\omega,\omega,0),\qquad
\eta=(\eta,\eta-dh,-h).
\] Direct differentiation, using \(y^2=4Q(x)\), gives the identities over \(A\) \[
dh=\left(\frac{Q'(x)}x-\frac{2Q(x)}{x^2}\right)\omega
   =\left(x-\frac tx\right)\omega,
\qquad
\boxed{\eta-dh=\frac tx\,\omega.}
\] The function \(1/x\) has its only pole on the deleted section \(P_0\), and has a zero at \(O\). Hence the second differential is regular on \(U_1\). The displayed triples are actual cocycles over \(A\).

The differential \(\omega\) generates the relative dualizing line. On a finite branch section, the identity \(\omega=dy/(2Q'(x))\) applies. The values \[
Q'(0)=t,\qquad Q'(1)=1-t,\qquad Q'(t)=t(t-1)
\] are units of \(A\); away from branch sections, the equation gives the ordinary étale coordinate description. At infinity use the chart \(Y\ne0\) and the algebraic coordinates \[
u=X/Y=x/y,\qquad w=Z/Y,
\qquad [X:Y:Z]=[u:1:w].
\] The latter formula is the inverse chart map, including \(O=(u,w)=(0,0)\). On the intersection with the affine chart, the coordinate maps are \[
(x,y)\longmapsto(u,w)=(x/y,1/y),\qquad
(u,w)\longmapsto(x,y)=(u/w,1/w).
\] Their composites are identities on the stated intersections. The projective equation becomes \[
w=4u(u-w)(u-tw).
\] Its derivative with respect to \(w\), after moving the right side to the left, is \(1\) at \(O\). Thus \(u\) is a relative formal parameter and this equation has a unique solution \(w\in A[[u]]\) with constant term zero. Comparing its terms gives \[
w=4u^3+O(u^5),\qquad
\omega=du-u\,dw/w=-2\,du+O(u^2)\,du,
\qquad h=\frac1{2u}.
\] The coefficient \(-2\) is a unit of \(A\). In particular, \[
\operatorname{Res}_O((-h)\omega)=1.
\] All these identities take place over \(A\); the prime \(3\) has not been inverted.

For this smooth proper genus-one curve the Hodge sequence and relative Serre duality give \[
0\longrightarrow A\omega
\longrightarrow H^1_{\mathrm{dR}}(\mathcal X/S_R)
\longrightarrow H^1(\mathcal X,\mathcal O_{\mathcal X})
\longrightarrow0,
\qquad
H^1(\mathcal X,\mathcal O_{\mathcal X})\simeq(A\omega)^\vee.
\] The duality convention here pairs the \v{C}ech class represented by \(-h\) with \(\omega\) by the residue just calculated. It is a unit. Therefore the image of \(\eta\) generates the quotient, and \[
\lambda_A:A^2\longrightarrow H^1_{\mathrm{dR}}(\mathcal X/S_R),
\qquad (a,b)\longmapsto a\omega+b\eta
\] is an isomorphism. Its inverse first takes \(b\) to be the pairing of the image of the class with \(\omega\); the difference from \(b\eta\) is a unique \(a\omega\), and this gives \((a,b)\). The residue identity verifies both compositions. These are the coefficient maps used below.

Let \(\omega_0,\eta_0\) denote the classes after specialization by \(\rho\). The change of base of the first Hodge term is exactly \[
(A\omega)\otimes_{A,\rho}R\simeq R\omega_0.
\] The maps and inverses are \[
\begin{aligned}
\beta:(A\omega)\otimes_{A,\rho}R&\longrightarrow R\omega_0,\\
(a\omega)\otimes r&\longmapsto\rho(a)r\omega_0,\\
\gamma:R\omega_0&\longrightarrow(A\omega)\otimes_{A,\rho}R,\\
r\omega_0&\longmapsto\omega\otimes r.
\end{aligned}
\] The balanced relation \((a\omega)\otimes r=\omega\otimes\rho(a)r\) proves well-definedness and both inverse identities. Dropping the subscript on the specialized generator gives the requested equality of identified modules \((A\omega)\otimes_{A,\rho}R=R\omega\). The evaluation map \(A\omega\to R\omega_0\) has kernel \(I\omega\); its \(R\)-linear section sends \(r\omega_0\) to \(i(r)\omega\). Its composite on \(t\omega\) is \(\omega/2\), so that section is not an inverse on the full family module. The same change of base sends \(\lambda_A\) to the isomorphism \(R^2\to H^1_{\mathrm{dR}}(\mathcal X_{s_0}/R)\) with basis \((\omega_0,\eta_0)\); the inverse again extracts the two coefficients. In particular the initial class \(\eta_0-\omega_0/2\) is defined over \(R\).

Katz's integral frame in K78, p.~370, gives a direct human-source identification of this result and method. Write \[
B_K=\mathbb Z[\lambda,u_K]/\bigl(2\lambda(\lambda-1)u_K-1\bigr),
\qquad v_A=[t(1-t)]^{-1}\in A.
\] The ring maps on generators are \[
\Phi:B_K\longrightarrow A,
\quad \lambda\longmapsto t,\quad u_K\longmapsto-\frac12v_A,
\] \[
\Psi:A\longrightarrow B_K,
\quad t\longmapsto\lambda,\quad
\frac12\longmapsto\lambda(\lambda-1)u_K,\quad
v_A\longmapsto-2u_K.
\] They respect the displayed defining relation and the localization relations. Their composites fix \(t\), \(1/2\), \(v_A\), \(\lambda\), and \(u_K\); for the last generator the calculation is \[
\Psi\Phi(u_K)=2\lambda(\lambda-1)u_K^2=u_K.
\] Thus these are inverse ring maps. The corresponding curve maps, with their inverses, are \[
(t,x,y)\longmapsto(\lambda,x,v)=(t,x,y/2),\qquad
(\lambda,x,v)\longmapsto(t,x,y)=(\lambda,x,2v).
\] They identify Katz's equation \(v^2=x(x-1)(x-\lambda)\) and \(\omega_K=dx/(2v)\) with the present equation and \(\omega\). Katz gives \[
\mathcal D\omega_K=(x-\lambda)\omega_K,
\quad \mathcal D=2\lambda(\lambda-1)\frac{\partial}{\partial\lambda},
\qquad
(\omega_K,\mathcal D\omega_K)=(\omega,\eta)
\begin{pmatrix}1&-t\\0&1\end{pmatrix}.
\] The inverse matrix is \(\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\), over the same ring \(A\). The coordinate map, coefficient-ring maps and matrix inverses establish the claimed integral identification without a characteristic-zero replacement of the base.

The completion used here is along the section ideal \(I=(t-1/2)\). For every integer \(n\ge1\), the maps \[
A/I^n\longrightarrow R[s]/(s^n),\quad t\longmapsto\frac12+s,
\qquad
R[s]/(s^n)\longrightarrow A/I^n,\quad s\longmapsto t-\frac12
\] are well-defined and inverse. Indeed \(t\) and \(1-t\) map to units with constant term \(1/2\), so their inverses are the finite geometric sums modulo \(s^n\). Both compositions fix the coefficient ring and the displayed generators. These maps commute with every quotient map in the inverse systems. Passing to inverse limits gives \[
\widehat A_I\simeq R[[s]],\qquad
t\longmapsto\frac12+s,
\qquad s\longmapsto t-\frac12.
\] The second map on a series is the limit of its polynomial truncations in \(t-1/2\). Explicitly, \[
\frac1t=2\sum_{n\ge0}(-2s)^n,\qquad
\frac1{1-t}=2\sum_{n\ge0}(2s)^n.
\] This is completion along the whole \(R\)-section, with the specified ideal and coefficient ring. The inverse frame maps over this ring, and after extension to \(\mathbb Q[[s]]\), are \[
(F,G)\longmapsto F\omega+G\eta,\qquad
a\omega+b\eta\longmapsto(a,b).
\]

The formal horizontal leaf in the total space of this bundle is the graph \[
s\longmapsto(s,F(s),G(s)).
\] Projection to \(s\) is its inverse onto that graph. Its tangent vector is \[
\partial_s-A(F+G)\partial_F+(-BF+AG)\partial_G.
\] The scalar/vector map of Section~\ref{katzs-exact-horizontal-construction} identifies this very leaf with the literal series. Thus the object to which LL25 applies has been specified in every coordinate used in the proposition.

\subsubsection{Exact relation with the integral-ring definition}\label{exact-relation-with-the-integral-ring-definition}

The ring preceding LL25 Definition 2.2.5 is the completion of the subring generated by \(R[[s]]\) and the groups \[
s^{g(p)+1}R[[s]][1/p]
\] over primes \(p\), at the ideal generated by \(s\) and those groups. Denote this completed ring by \(A_g\). Its actual completion convention is given here. For an odd prime \(p\), reduction through degree \(g(p)\) gives a continuous map \[
A_g\longrightarrow
\mathbb Z_{(p)}[s]/(s^{g(p)+1}).
\] For generators with denominator \(p\), all terms vanish in that quotient. For generators with a different prime denominator, that denominator is a unit. The completion ideal maps into the nilpotent ideal generated by \(s\), which proves extension to the completion. Hence membership in \(A_g\) gives the inclusive \(p\)-integral jet through exponent \(g(p)\).

The converse at the superlinear-growth level also holds without replacing the completion by an unjustified coefficient condition. Consider the two rational series here, whose constant coefficients already belong to \(R\), and a putative integral jet in degrees \(0,\ldots,L(p)-1\), with \(L(p)/p\to\infty\), outside a finite set of primes. At an exceptional odd prime set \(L(p)=1\), using the proved integrality of the constant coefficients; this does not alter the limit or the coefficient ring. For positive lengths write, uniquely, \[
L(p)=2g(p)+1+\varepsilon(p),\qquad
g(p)=\left\lfloor\frac{L(p)-1}{2}\right\rfloor,\quad
\varepsilon(p)\in\{0,1\}.
\] The map \(L\mapsto(g,\varepsilon)\) has the displayed inverse, and \(g(p)/p\to\infty\). Each rational coefficient has a partial-fraction decomposition into an integral part and fractions with single-prime-power denominators. A fraction \(u/p^e\) occurring at degree \(n\) has \(n\ge L(p)\), hence \[
s^n\frac{u}{p^e}
=s^{n-g(p)-1}\left(s^{g(p)+1}\frac{u}{p^e}\right)
\in J_g^{\,n-g(p)}
\subseteq J_g^{\,\lceil(n+1)/2\rceil},
\] where \(J_g\) is the defining completion ideal. Integral monomials lie in \(J_g^n\). The polynomial partial sums therefore converge in \(A_g\), and their image is the original rational series. Apply this to both \(F\) and \(G\).

These two explicit constructions establish equivalence of the \textbf{existence of superlinear integral jets} and of the LL25 growth condition for this rational leaf. The point and coefficient maps themselves are the identity under the specified frame; the completion argument explains the harmless choice of a smaller growth witness. It does not assert that an arbitrary fixed-length coefficient condition already identifies two distinct topologies.

LL25 therefore directly establishes C7 for this particular literal horizontal vector. The complete coefficient proof establishes it as well by giving an offending coefficient for each prescribed prime. The same model also connects LL25's non-integrality to C6: rational coefficients involving only finitely many denominator primes lie in \(\mathbb Z[1/N]\); conversely every finitely generated subring of \(\mathbb Q\) lies in such a ring by taking a common denominator of its finite generators. This proves the precise relation used for the qualitative denominator conclusion.

\subsection{Endpoint conventions and degenerate cases}\label{endpoint-conventions-and-degenerate-cases}

For an ordinary vector jet of coefficient-count length \(L\ge1\), the retained exponents are \(0,\ldots,L-1\). For an inclusive endpoint \(W\ge0\), they are \(0,\ldots,W\). The identical truncation is given by \[
W=L-1,\qquad L=W+1.
\] These functions are inverse, and \[
\frac{L(p)}p-\frac{W(p)}p=\frac1p\longrightarrow0.
\] Thus their superlinear conditions agree. Omitting the constant coefficient is also explicit: it is the projection of a jet onto exponents \(1,\ldots,L\), with inverse adjoining the fixed initial pair \((-1/2,1)\). That pair is \(p\)-integral for every prescribed odd prime.

The length-\(p+1\) vector jet already includes \(F_p\), whose valuation is \(-1\). A scalar \(G\)-jet includes \(G_{p+1}\) once its coefficient-count length is \(p+2\). The eventual bound \(L(p)\ge2p\) covers both without ambiguity. This is the exact repair of the manuscript's compressed last sentence under the coefficient-count reading; no additional growth assumption is introduced.

The values \(t=0,1\) are the excluded singular fibers, corresponding to \(s=-1/2,1/2\). The reconstruction proves divergence of the \(G\)-series at those two endpoints. At \(m=0\), the empty product and factorial are both one. At \(p=3\), the displayed witness is \(25/24\); no large-prime caveat is present. At \(p=2\), the relevant odd coefficient is zero; that prime is not in the stipulated class. For \(p\equiv1\pmod4\), the same coefficient has valuation \(+1\), as calculated in the retained proof. The ramified hypergeometric center and all inverse maps were addressed in Section~\ref{exact-hypergeometric-comparison-including-the-ramified-center}.

\space
\chapter[Interval supports and Boolean comparisons]{A countable witness to Jen\v ca's interval conjecture\\
and an orthogonal pair without a join\\
in the Harding--Jen\v ca--Lindenhovius order\\
After Grothendieck, Dacey, Jen\v ca, Harding, Kornell and Hua}
\label{chap:interval-supports}
\begingroup
\let\C\relax\let\CalC\relax\let\Q\relax\let\QQ\relax
\let\cl\relax\let\DM\relax\let\N\relax\let\F\relax
\let\Supp\relax\let\Lieux\relax\let\Fig\relax
\newcommand{\C}{\mathcal C}
\newcommand{\CalC}{\mathcal C}
\newcommand{\Q}{Q^+}
\newcommand{\QQ}{Q^+}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\DM}{\operatorname{DM}}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathcal F}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Lieux}{\mathcal L}
\newcommand{\Fig}{\mathcal F}
\setlength{\emergencystretch}{3em}

\paragraph{Abstract.}
A punctured countable square answers Jen\v ca's existence conjecture:
its quotient logic and full support lattice are orthomodular although
the base is a nonlattice. Grothendieck's supports, in Michel Hua's
coordinates, enter through an explicit split-order trace. Dacey's
criterion gives the classification when every chain is finite;
Booleanity is characterized for every poset. The quotient logic
of a bounded poset is the MacNeille completion of its Kalmbach
orthoposet. Harding's interval criterion and Harding--Kornell's
completed construction supply the completion results, with
alternative proofs retained. An eight-stratum model satisfies the
stated figure and place axioms, relative compatibility and
disjunction, support separation and absorption. Its open-part
complement and intersection formulas fail. An embedded copy of
Hua's six-element ortholattice proves failure of orthomodularity.
The proof routes include the historical regular-open and
point-and-gap constructions for Booleanity. Every comparison
specifies maps and inverse identities, with empty, singleton,
isolated-point and infinite-chain cases at their stated scopes.
An eighteen-element ortholattice gives an orthogonal pair without
a join in the Boolean-subalgebra order proposed by Harding,
Jen\v ca and Lindenhovius. Complete proofs and the exact maps
between their Boolean tables are given.

\section{Human foundations and the complete proof routes}

Grothendieck supplies the figure and open-support questions
\cite[cote~156-7, scans~5--8, 15--16, 19--21, 86--87, 90, 92--94]{GrothCote156-7}.
His point-and-interval relation and the finite path obstruction
are printed in Michel Hua's paper
\cite[\S86, pp.~413--417; \S87, pp.~417--420]{IS_Hua}.
The interval endpoint identification is proved below; its separate attribution retains Hua's finding. The public section is
cited for the relations actually printed there.
Jen\v ca's proper-quotient orthogonality and existence conjecture
give the interval question
\cite[\S4 and Conjecture~1, p.~13]{IS_Jenca}.
Dacey supplies the maximal-orthogonal-set criterion, here proved
with his attribution \cite[Theorem~3.3, p.~5]{IS_Jenca}.
Harding supplies the interval-intersection criterion
\cite[Proposition~2.1, pp.~96--97]{IS_Harding}.
Harding and Kornell supply the completed Kalmbach construction
\cite[Definitions~3.6--3.7; Proposition~3.13, pp.~1116--1118]{IS_HK}.

The first interval route develops finite-piece trace, MacNeille
cut maps, the classification by traces of blocks, and puncture
approximations by full incident interval families. The second
develops a general trace lemma, an orthogonal extension, the
complete block-selection criterion and coordinate sequences at
the puncture. The Boolean clause also retains its proofs by
regular opens and by atoms of points and cover gaps.
The finite-figure routes verify all axioms before computing
supports. They retain both the full six-element embedding and
the carrier, restriction and support-image calculations.
The complete methods and their inverse comparison maps are
printed. We give a counterexample to the asserted universal
join preservation and calculate the proposed factorization on it.
The atomic Boolean realization is the precise instance of
Grothendieck's point-representation theorem proved by Michel Hua
\cite[Theorem~86.1, p.~414]{IS_Hua}; its point and form maps and
both inverse identities are printed below.

\section*{First complete interval route}
\addcontentsline{toc}{section}{First complete interval route}

\section{The five interval statements}

We use the point-and-interval and proper-quotient notation
defined in the next section.

\begin{theorem}\label{thm-forms-class}
Suppose every chain of $L$ is finite. Then $\Sigma(L)$ is orthomodular precisely when every pair with a common upper bound has a least upper bound and every pair with a common lower bound has a greatest lower bound. For arbitrary $L$, $\Sigma(L)$ is Boolean precisely when the elements of $L$ comparable with some distinct element form a chain.
\end{theorem}
\sourcecredit{Dacey's basis criterion is read through \citet[Theorem~3.3, p.~5]{IS_Jenca}; the quotient-poset results are \citet[Theorems~4.10, 4.12 and~5.2--5.3]{IS_Jenca}.}

\begin{theorem}\label{thm-forms-completion}
For every poset $L$, the trace on the quotients $[x^-,x^+]$ and $[a^+,b^-]$ identifies $\CalC(\QQ(S(L)))$ with $\Sigma(L)$. For any bounded $P$, $\CalC(\QQ(P))$ is the MacNeille completion of $K(P)$, under the map sending a list of blocks to all proper quotients contained in its blocks.
\end{theorem}
\sourcecredit{The quotient-orthogonality construction is \citet[\S4]{IS_Jenca}; the completion methods are compared with \citet[Propositions~2.1 and~3.1]{IS_Harding}.}

\begin{corollary}\label{cor-forms-harding}
For a bounded lattice $L$, put $P=S(L)$. Then $\Sigma(L)$ is orthomodular if and only if the following condition holds in $P$. For two intersections $A,B$ of families of closed order intervals with $\varnothing\ne A\subsetneq B$, there exist $u<v$ in $B$ such that $u$ bounds $A$ above or $v$ bounds $A$ below. In particular $\Sigma(L)$ is orthomodular for every complete lattice $L$. On Harding's countable distributive lattice $(\omega+\omega^*)\times\{0,1\}$ it fails to be orthomodular.
\end{corollary}
\sourcecredit{The completion criterion is \citet[Proposition~2.1 and proof, pp.~96--97]{IS_Harding}.}

\begin{corollary}\label{cor-forms-kcomplete}
For a bounded lattice $L$, $K(L)$ is complete precisely when every chain of $L$ is finite.
\end{corollary}
\sourcecredit{The Kalmbach and completion inputs are \citet{IS_HK} and \citet[Proposition~3.1]{IS_Harding}.}

\begin{theorem}[Jen\v ca's conjecture]\label{thm-forms-puncture}
Put $D=\{0\}\cup\{\pm 1/n:n\ge1\}$ with its usual linear order, and let $P$ be $D\times D$ in product order with the origin removed. Then $P$ is a countable bounded nonlattice. Restriction of proper quotients induces an isomorphism of complete ortholattices from $\CalC(\QQ(D\times D))$ onto $\CalC(\QQ(P))$. Both logics are orthomodular. The full point-and-interval support ortholattice $\Sigma(P)$ defined below is likewise orthomodular.
\end{theorem}
\sourcecredit{The proper-quotient orthogonality and Dacey criterion are \citet[\S3, pp.~4--5]{IS_Jenca}; an earlier formulation is \citet[\S86, p.~414; \S87, p.~419]{IS_Hua}.
The theorem is also \cite[Theorem~1.1]{IS_EarlierAI}.}

\section{Polars, split trace, and the two MacNeille constructions}

For a symmetric irreflexive relation on a set \(E\), put
\[
 A^\perp=\{x\in E:(\forall a\in A)\ x\perp a\},\quad
 \cl_E A=A^{\perp\perp},\quad
 \C(E)=\{A\subseteq E:A=\cl_E A\}.
\]
All polars retain their displayed ambient set. Arbitrary meets of
closed sets are intersections, arbitrary joins are closures of unions,
and complementation is the polar. In particular
\(\varnothing^\perp=E\) and \(E^\perp=\varnothing\).
When \(E=\varnothing\), the complete ortholattice has one element;
we allow the corresponding one-element Boolean algebra. These are
Grothendieck's polar operations, as printed by Michel Hua
\cite[\S86, p.~414; \S87, p.~419]{IS_Hua}, and Jen\v ca's
\cite[\S3, pp.~4--5]{IS_Jenca}.

For a poset \(P\), the proper quotients are ordered endpoint pairs
\[
 \Q(P)=\{[a,b]:a<b\},\qquad
 [a,b]\perp[c,d]\iff b\leq c\ \text{or}\ d\leq a.
\]
The notation \([a,b]\) in this formula denotes an endpoint pair.
The associated closed order interval is separately
\([a,b]_P=\{x:a\leq x\leq b\}\).
Containment of quotients means
\([r,s]\subseteq[a,b]\iff a\leq r<s\leq b\).
For every orthoclosed \(X\subseteq\Q(P)\),
\begin{equation}\label{IS-src:eq:subquotient}
 [a,b]\in X,\quad a\leq r<s\leq b
       \quad\Longrightarrow\quad[r,s]\in X.
\end{equation}
Indeed every quotient orthogonal to \([a,b]\) is orthogonal to
\([r,s]\); hence \([r,s]\in\{[a,b]\}^{\perp\perp}\subseteq X\).
This proof uses no boundedness.

\subsection{The interval relation and its endpoint map}

Let \(I(L)=\{i_{ab}:a<b\text{ in }L\}\) be the interval-symbol
part of Grothendieck's construction. With the relation printed by
Hua \cite[\S87, p.~419]{IS_Hua}, the maps
\[
 \alpha:I(L)\longrightarrow\Q(L),\quad i_{ab}\longmapsto[a,b],
 \qquad
 \alpha^{-1}([a,b])=i_{ab}
\]
are mutually inverse and satisfy
\[
 i_{ab}\perp i_{cd}
 \iff b\leq c\text{ or }d\leq a
 \iff\alpha(i_{ab})\perp\alpha(i_{cd}).
\]
Thus \(A\mapsto\alpha[A]\) and \(B\mapsto\alpha^{-1}[B]\)
commute with polars and induce inverse complete ortholattice
isomorphisms when polars on the left are taken in \(I(L)\).
This is the full endpoint calculation used here. The finding
attributes the interval-only identification to Michel Hua; his published
Section~87 supplies the relation. The full space also contains point
symbols and has the
three relations
\begin{equation}\label{IS-src:eq:Mrelation}
\begin{aligned}
 p_x\perp p_y&\iff x<y\text{ or }y<x,\\
 p_x\perp i_{ab}&\iff x\leq a\text{ or }b\leq x,\\
 i_{ab}\perp i_{cd}&\iff b\leq c\text{ or }d\leq a.
\end{aligned}
\end{equation}
Write \(M(L)\) for this disjoint union and \(\Sigma(L)=\C(M(L))\).
The induced embedding \(I(L)\hookrightarrow M(L)\) does not by
itself assert an isomorphism of their support lattices; the four-point
calculation in the comparison appendix computes its exact effect.

\subsection{The split-order isomorphism and both inverse identities}
\label{thm-forms-completion:proof}

Replace each \(x\in L\) by \(x^-<x^+\), and put every copy of
\(x\) below every copy of \(y\) when \(x<y\). This gives \(S(L)\).
Define
\[
 j(p_x)=[x^-,x^+],\qquad j(i_{ab})=[a^+,b^-],\qquad
 U=j[M(L)]\subseteq E:=\Q(S(L)).
\]
The displayed formulas and the quotient relation verify each of the
three equivalences in \eqref{IS-src:eq:Mrelation}, including equal endpoint
cases. Therefore \(j\) is an orthogonality-preserving and
orthogonality-reflecting bijection onto \(U\).

For \(q=[a^\epsilon,b^\delta]\in E\) with \(a<b\), let
\(D(q)\subseteq U\) contain the middle quotient
\([a^+,b^-]\), the quotient \([a^-,a^+]\) when \(\epsilon=-\),
and \([b^-,b^+]\) when \(\delta=+\).
For a vertical quotient use \(D([a^-,a^+])=\{[a^-,a^+]\}\).
Every \(D(q)\) is nonempty, has at most three members, and consists
of consecutive quotient pieces with union of endpoint ranges equal
to that of \(q\). For every \(r\in E\),
\begin{equation}\label{IS-src:eq:pieces}
 q\perp r\quad\Longleftrightarrow\quad
                    (\forall d\in D(q))\ d\perp r.
\end{equation}
For the forward implication every piece is a subquotient.
For the reverse write the pieces as
\([c_0,c_1],\ldots,[c_{k-1},c_k]\) and \(r=[v,w]\).
For each index either \(c_i\leq v\) or \(w\leq c_{i-1}\).
The first possibility is inherited by earlier indices and the second
by later ones. A transition between them at consecutive indices
would give \(w\leq c_i\leq v\), contradicting \(v<w\).
Consequently all pieces are on one side of \(r\), which gives
\(c_k\leq v\) or \(w\leq c_0\), as required.

For \(A\subseteq U\) define
\[
 \mathcal E(A)=\{q\in E:D(q)\subseteq A\}.
\]
For any \(A\), a quotient \(r\) is orthogonal to
\(\mathcal E(A)\) exactly when it is orthogonal to every element
of \(A\). One direction tests the vertical or middle quotients
\(a\in A\), for which \(D(a)=\{a\}\); the other uses
\eqref{IS-src:eq:pieces} for every member of \(\mathcal E(A)\).
Using \eqref{IS-src:eq:pieces} once more gives the full identity
\begin{equation}\label{IS-src:eq:extendpolar}
 \mathcal E(A)^{\perp_E}=\mathcal E(A^{\perp_U}).
\end{equation}
In particular \(\mathcal E\) takes closed subsets of \(U\) to
closed subsets of \(E\), and
\(\mathcal E(A)\cap U=A\).

If \(Y\in\C(E)\), then
\[
 q\in Y\quad\Longleftrightarrow\quad D(q)\subseteq Y.
\]
The forward implication is \eqref{IS-src:eq:subquotient}; the reverse is
\(q\in D(q)^{\perp\perp}\subseteq Y\), by \eqref{IS-src:eq:pieces}.
It follows that \(Y=\mathcal E(Y\cap U)\). Moreover
\[
 Y^{\perp_E}\cap U=(Y\cap U)^{\perp_U},
\]
because orthogonality to the pieces of all members of \(Y\) is
equivalent to orthogonality to \(Y\). Applying this equality twice
shows that \(Y\cap U\) is closed in \(U\).
Thus the inverse maps are precisely
\[
 T(Y)=j^{-1}(Y\cap U),\qquad
 T^{-1}(X)=\mathcal E(j[X]).
\]
They preserve inclusion in both directions and commute with
orthocomplements; as order isomorphisms of complete lattices they
preserve all joins and meets, including the empty ones.
For \(L=\varnothing\), all underlying orthosets are empty and these
are the unique maps of one-element lattices. No case of the proof
requires global bounds, connectedness, finiteness, or binary joins.
The split comparison is also in \cite[Theorem~1.3 and its proof]{IS_EarlierAI}; the displayed
formulas give both inverse maps.

\subsection{Kalmbach blocks give the entire quotient logic}

Let \(P\) be bounded with distinct bounds \(0<1\).
An element \(c\in K(P)\) is a finite even chain
\[
 a_1<b_1<a_2<b_2<\cdots<a_n<b_n,
\]
including \(n=0\). Write \(c\leq d\) when every block of
\(c\) is contained in a block of \(d\), and write \(c'\) for
toggling \(0\) and \(1\) in its endpoint set.
This is the bounded-poset construction of
\cite[Proposition 3.1, p.~100]{IS_Harding}. Set
\[
 F(c)=\bigcup_{i=1}^n
 \{[r,s]\in\Q(P):a_i\leq r<s\leq b_i\}.
\]
The blocks of \(c'\) are exactly
\([0,a_1]\), \([b_1,a_2]\), \ldots, \([b_n,1]\), with
zero-length end blocks omitted. If \(n=0\), there is just
\([0,1]\).

A quotient \([u,v]\) orthogonal to every block of \(c\) lies in
one of those gaps. Indeed the blocks whose right endpoints are at
most \(u\) form an initial segment. Every remaining block has
left endpoint at least \(v\). At a transition after block \(k\)
this gives \(b_k\leq u<v\leq a_{k+1}\), and at either end it
uses \(0\leq u\) or \(v\leq1\). Conversely a quotient in a gap
is orthogonal to every block. Since the block endpoints themselves
belong to \(F(c)\), this proves
\begin{equation}\label{IS-src:eq:blockpolar}
 F(c)^{\perp_{\Q(P)}}=F(c'),\qquad
 F(c)^{\perp\perp}=F(c).
\end{equation}
It also covers \(c=\varnothing\) and \(c=(0,1)\).

Every maximal quotient \([a_i,b_i]\) of a block belongs to
\(F(c)\). Testing its membership in \(F(d)\) gives
\[
 F(c)\subseteq F(d)\quad\Longleftrightarrow\quad c\leq d.
\]
Thus \(F\) is an order embedding commuting with complements.
For each closed \(X\subseteq\Q(P)\),
\begin{equation}\label{IS-src:eq:blockdensity}
 X=\bigcup_{q\in X}F((q))
  =\bigvee_{q\in X}F((q)).
\end{equation}
Here \((q)\) is the one-block chain consisting of the two endpoints
of \(q\); the first equality follows from
\eqref{IS-src:eq:subquotient}. Applying it to \(X^\perp\) and taking a
polar gives
\[
 X=\bigcap_{q\in X^\perp}F((q)') .
\]
Hence the embedded \(K(P)\) is both join-dense and meet-dense.

For completeness, define the actual cut isomorphism. For a poset
\(A\), write \(D^\uparrow\) for all upper bounds of \(D\)
and \(D^\downarrow\) for all lower bounds. Its MacNeille cuts are
\(D=D^{\uparrow\downarrow}\). The inverse maps here are
\begin{equation}\label{IS-src:eq:DMmaps}
\begin{aligned}
 \Theta:\DM(K(P))&\longrightarrow\C(\Q(P)),&
 D&\longmapsto\cl_{\Q(P)}\bigcup_{c\in D}F(c),\\
 \Gamma:\C(\Q(P))&\longrightarrow\DM(K(P)),&
 X&\longmapsto\{c\in K(P):F(c)\subseteq X\}.
\end{aligned}
\end{equation}
To see that \(\Gamma(X)\) is a cut, the upper bounds of this set
are exactly the \(d\) with \(X\subseteq F(d)\), by join-density.
Its lower bounds therefore have \(F(c)\) below the intersection
of these \(F(d)\), which is \(X\) by meet-density. This proves
cut-closedness and \(\Gamma\Theta(D)=D\): if
\(F(c)\subseteq\Theta(D)\), then \(c\leq d\) for every
\(d\in D^\uparrow\), hence \(c\in D\).
The other inclusion is immediate. Formula \eqref{IS-src:eq:blockdensity}
gives \(\Theta\Gamma(X)=X\).
Both maps preserve order, so all joins and meets. The natural
orthocomplement of a cut is
\[
 D^*=\{c\in K(P):(\forall d\in D)\ c\leq d'\};
\]
by \eqref{IS-src:eq:blockpolar}, \(\Theta(D^*)=\Theta(D)^\perp\).
These equations prove the claimed complete ortholattice isomorphism.
For a one-element bounded \(P\), both \(K(P)\) and
\(\C(\Q(P))\) have one element and the unique maps give the result.
No lattice operation on the base was used.

\subsection{The exact map from Jen\v ca's completion of the base}

For a bounded \(P\), Jen\v ca's Theorem 5.3
\cite[p.~13]{IS_Jenca} embeds \(\DM(P)\) by
\[
 \tau(I)=\{[a,b]\in\Q(P):b\in I\},\qquad
                         I=I^{\uparrow\downarrow}.
\]
A cut contains \(0\). Put \(e(0)=\varnothing\) and
\(e(x)=(0,x)\) for \(x\ne0\). Then
\begin{equation}\label{IS-src:eq:basecomparison}
 \tau(I)=\bigcup_{x\in I}F(e(x))
        =\Theta\left(\bigvee_{x\in I}\downarrow_{K(P)}e(x)\right).
\end{equation}
For the first equality, every \(b\in I\) contributes all
\([a,b]\), because \(0\leq a<b\); conversely a quotient below
\([0,x]\), \(x\in I\), has upper endpoint in the lower set \(I\).
The union is the closed set \(\tau(I)\), so the second equality
follows from \(\Theta\)'s join preservation. Recovery is explicit:
\[
 I=\{0\}\cup\{b\ne0:[0,b]\in\tau(I)\}.
\]
Jen\v ca's complete-lattice embedding and the completion-of-\(K(P)\)
isomorphism are therefore related by \eqref{IS-src:eq:basecomparison}.

On the three-element chain \(P=\{0<a<1\}\), the quotient logic is
\[
 \varnothing,\quad\{[0,a]\},\quad\{[a,1]\},\quad\Q(P).
\]
The three cuts of \(P\) map under \(\tau\) to the first, second,
and fourth of these sets. The third has no preimage. This computes
the precise proper-image phenomenon while retaining the displayed
complete-lattice morphism. For finite lattices the block map \(F\)
is exactly Jen\v ca's Theorem 5.2; the present completion extends its
same formula, not a different unnamed construction.

\section{The chain-finite classification and the bounded-lattice criterion}

\subsection{Dacey's basis criterion, with a proof}

A basis of a subset of an orthogonality space is a maximal pairwise
orthogonal subset. Maximality is relative to that subset; a basis of
a closed subset need not be a basis of the entire space. The usual
set-theoretic choice principle is used to extend pairwise orthogonal
subsets to bases. Dacey's theorem, as read in
\cite[Theorem 3.3, p.~5]{IS_Jenca}, states that
\begin{equation}\label{IS-src:eq:Dacey}
 \C(E)\text{ is orthomodular}
 \quad\Longleftrightarrow\quad
 (\forall X\in\C(E))(\forall B\text{ a basis of }X)
                       \ B^{\perp\perp}=X.
\end{equation}
Here and below orthomodularity includes the one-element case.
We supply the argument to make the imported criterion fully explicit.

Suppose first that \(\C(E)\) is orthomodular. Given \(B\subseteq X\)
as above, put \(H=B^{\perp\perp}\subseteq X\). The orthomodular law
is
\[
 X=H\vee(X\cap H^\perp).
\]
A point of \(X\cap H^\perp\) would be orthogonal to every point of
\(B\), and would not belong to \(B\) by irreflexivity. It would
therefore enlarge \(B\), a contradiction. Consequently this
intersection is empty and \(X=H\). Conversely let the basis property
hold and let \(X\subseteq Y\) be closed. Choose a basis \(B\) of
\(X\) and extend it to a basis \(D\) of \(Y\). Then
\[
 B^\perp=X^\perp,\qquad
 D\setminus B\subseteq Y\cap X^\perp.
\]
Taking the closure of \(D\) gives
\[
 Y=\cl_E D\subseteq
 \cl_E\bigl(X\cup(Y\cap X^\perp)\bigr)\subseteq Y.
\]
This is the orthomodular law. Empty closed sets have the empty basis,
and the same argument applies without an omitted exceptional case.

We shall also use the Boolean criterion from
\cite[Proposition 2.3, p.~4]{IS_Jenca}: an ortholattice is Boolean exactly
when zero meet implies orthogonality. Here is a lattice proof of the
sufficient direction. Assume \(a\wedge b=0\Rightarrow a\leq b'\).
For \(a,b,c\), put
\[
 t=a\wedge(b\vee c),\qquad
 u=(a\wedge b)\vee(a\wedge c),\qquad w=t\wedge u'.
\]
We have \(u\leq t\). Also \(w\wedge b=0=w\wedge c\), because
\(w\leq a,u'\). The hypothesis gives
\(w\leq b'\wedge c'=(b\vee c)'\). Since \(w\leq t\leq b\vee c\),
we obtain \(w=0\). Applying the same hypothesis to \(t,u'\) yields
\(t\leq u\), proving distributivity. The necessity follows from
\(a=a\wedge(b\vee b')\) in a Boolean algebra.

\subsection{When the Kalmbach lattice is complete}
\label{cor-forms-kcomplete:proof}

For a bounded lattice \(L\),
\begin{equation}\label{IS-src:eq:Kcomplete}
 K(L)\text{ is complete}
 \quad\Longleftrightarrow\quad
                  \text{every chain of }L\text{ is finite}.
\end{equation}
The one-element base has a one-element Kalmbach order and only finite
chains, so the assertion holds directly there. For the other bases,
The positive implication is already supplied by the exact construction
in Harding--Kornell \cite[Definitions 3.6--3.7, p.~1116;
Proposition 3.13, p.~1118]{IS_HK}. In their notation an
\((\omega+1)\)-lattice has all maximal chains finite or of order type
\(\omega+1\), and \(K^*(L)\) consists of admissible finite even
chains and admissible increasing infinite sequences. When every
chain of \(L\) is finite, there are no infinite sequences of the
second type. The maps
\[
 K(L)\longrightarrow K^*(L),\quad c\longmapsto c,
 \qquad K^*(L)\longrightarrow K(L),\quad c\longmapsto c
\]
are consequently defined on all elements and inverse. The displayed
order in their definition reduces, for finite even chains, to
containment of every block in a block; the complement reduces to
toggling the two bounds. These identity maps thus preserve the order
and orthocomplement exactly. Proposition 3.13 identifies \(K^*(L)\)
with the MacNeille completion of \(K(L)\). Hence \(K(L)\) is complete.
Harding and Kornell's proposition therefore gives this direction.

For the other direction, let \(L\) contain an infinite chain. A
countably infinite sequence of its distinct elements has either
infinitely many terms larger than every subsequent term, or only
finitely many such terms. In the first case those terms, in their
original order, give a strictly decreasing sequence. In the second
case, after the last such term, every term has a later larger one;
recursive choice gives a strictly increasing sequence. Order reversal
interchanges the cases and sends
\([a,b]\) to \([b,a]\) in \(\Q(L^{\mathrm{op}})\), preserving
orthogonality. It is therefore enough to take
\(x_0<x_1<x_2<\cdots\) and put
\[
 A=\{[x_{2i},x_{2i+1}]:i\geq0\},\qquad X=A^{\perp\perp}.
\]
Every gap \(g_i=[x_{2i+1},x_{2i+2}]\) is orthogonal to all of
\(A\). It cannot belong to \(X\), since membership would require
\(g_i\perp g_i\). If \(X=F(c)\) for a finite even chain \(c\),
one of its finitely many blocks would contain two distinct quotients
\([x_{2i},x_{2i+1}]\) and \([x_{2j},x_{2j+1}]\), with \(i<j\).
That block would contain \(g_i\), contrary to its exclusion.
Thus \(X\) lies outside the image of \(K(L)\) in its MacNeille
completion. A complete lattice equals its MacNeille completion under
its canonical embedding: a cut \(D\) equals
\(\downarrow\bigvee D\). Therefore \(K(L)\) is incomplete.

A maximal-quotient proof is in \cite[proof of Corollary~4.2]{IS_EarlierAI}; we give the complete argument for the positive direction.
Let every chain of the bounded lattice \(L\) be finite and let
\(Z\in\C(\Q(L))\). An inclusion chain of quotients has its left
endpoints in one chain of \(L\) and its right endpoints in another.
Both are finite, so the quotient chain is finite. Every member of
\(Z\) therefore lies below a maximal quotient of \(Z\); otherwise
successive proper enlargements would give an infinite chain.

Two different maximal quotients \([a,b]\), \([c,d]\) must be
orthogonal. Suppose they were not. A test \([u,v]\) orthogonal to
both must lie on the same side of both: a change of side would give
\(b\leq u<v\leq c\), or \(d\leq u<v\leq a\), contradicting
nonorthogonality. Thus either \(b\vee d\leq u\) or
\(v\leq a\wedge c\). This proves
\[
 [a\wedge c,b\vee d]\in
            \{[a,b],[c,d]\}^{\perp\perp}\subseteq Z.
\]
The enclosing quotient is proper because it contains \([a,b]\).
Maximality forces it to equal both given quotients, a contradiction.
Furthermore two distinct maximal quotients cannot touch at a common
endpoint. For \([a,b]\), \([b,d]\), orthogonality to both pieces
is equivalent to orthogonality to \([a,d]\), by
\eqref{IS-src:eq:pieces}; hence \([a,d]\in Z\), again contradicting
maximality. Thus different maximal quotients are strictly separated.
Their endpoints collectively form a chain of \(L\), so there are
only finitely many of them. Ordering them from left to right gives
an even chain \(c\), and downward closure proves \(Z=F(c)\).
For \(Z=\varnothing\), take \(c=\varnothing\). This proves the
surjectivity of \(F\) and hence completeness of \(K(L)\), without
using \(K^*\).

The nonorthogonal-enclosure computation is the calculation of
\cite[Lemma 4.7, p.~9]{IS_Jenca}, and the touching-block computation is
its Lemma 4.8 at the same location. That proof extends the
finite maximal-block organization by the displayed chain argument.
The map relating this route to Harding--Kornell is exactly
\(c\mapsto c\) from \(K(L)\) to \(K^*(L)\), followed by the same
\(F\) or \(\Theta\). Both routes identify every closed set with
its finite separated maximal blocks; the inverse in this second
route reads those endpoints explicitly. This records the established
human positive consequence and the retained distinct argument with
their exact common map.

This gives a direct control of the sentence before Corollary 2.1 in
\cite[p.~97]{IS_Harding}. Let
\[
 L_I=\{0,1\}\sqcup\{a_i:i\in I\},\qquad 0<a_i<1,
\]
where \(I\) is infinite and distinct \(a_i\)'s are incomparable.
Every finite even chain is one of
\[
 0_K=\varnothing,\quad 1_K=(0,1),\quad
 u_i=(0,a_i),\quad v_i=(a_i,1).
\]
All the \(u_i,v_i\) are distinct proper atoms of \(K(L_I)\), and
\(u_i'=v_i\). Two different proper atoms have meet \(0_K\) and
join \(1_K\), by the block-containment order. An arbitrary family
has supremum \(0_K\) when empty, its unique proper atom when that
is its only nonzero member, and \(1_K\) when it contains \(1_K\) or
two distinct proper atoms. Infima are obtained by complementation.
This is a complete infinite lattice. Its explicit isomorphism with
the horizontal pasting of the four-element Boolean algebras indexed
by \(I\) maps their two proper elements to \(u_i,v_i\); the inverse
reads their displayed endpoint chains. Thus the finite-cardinality
wording on that page cannot be the exact completeness criterion.

\subsection{Orthomodularity when every chain is finite}
\label{thm-forms-class:proof}

Call a poset a conditional lattice when every pair having a common
upper bound has a join, and every pair having a common lower bound
has a meet. For a poset \(L\) in which every chain is finite,
\begin{equation}\label{IS-src:eq:conditionalclassification}
 \Sigma(L)\text{ is orthomodular}
 \quad\Longleftrightarrow\quad L\text{ is a conditional lattice}.
\end{equation}
We give both directions, including the lack of global bounds.

First let \(P\) be a conditional lattice with every chain finite.
Adjoin two new elements \(\widehat0< P<\widehat1\), even when old
bounds existed, and call the result \(H\). A pair in \(P\) with an
old upper bound keeps its join in \(P\); a pair without such a bound
has join \(\widehat1\). Meets are dual, and pairs involving a new
bound are immediate. Hence \(H\) is a bounded lattice. Its chains
are finite. By \eqref{IS-src:eq:Kcomplete}, \(K(H)\) is complete, and the
map \(F\) of the preceding section is onto \(\C(\Q(H))\).

Given \(X\in\C(\Q(P))\), put \(Z=\cl_{\Q(H)}X\). Then
\begin{equation}\label{IS-src:eq:boundedtrace}
                 Z\cap\Q(P)=X.
\end{equation}
Indeed every old test orthogonal to \(X\) is still a test in
\(\Q(H)\), so an old quotient in \(Z\) belongs to
\(X^{\perp_{\Q(P)}\perp_{\Q(P)}}=X\); extensivity gives the
other inclusion. Write \(Z=F(c)\). Its finitely many strictly
separated blocks have traces \(X_1,\ldots,X_n\); discard empty
traces. Different traces are pairwise orthogonal and disjoint.
A trace has one of four forms: all subquotients of an old closed
interval \([a,b]_P\), all quotients with upper endpoint at most
\(b\), all quotients with lower endpoint at least \(a\), or all
of \(\Q(P)\). These are respectively the blocks with neither,
only the lower, only the upper, or both new endpoints.

Let \(B\) be a basis of \(X\). Its intersections \(B_i=B\cap X_i\)
are bases of the nonempty \(X_i\): an orthogonal extension inside
one trace is orthogonal to every other trace. Each \(B_i\) is finite.
In fact any pairwise orthogonal family of quotients is linearly
ordered from left to right, and all its endpoints form a chain in
\(P\). A finite chain has only finitely many endpoint pairs.
Write a nonempty \(B_i\) in its left-to-right order as
\[
 [c_0,d_0],\ [c_1,d_1],\ldots,[c_k,d_k],
 \qquad d_j\leq c_{j+1}.
\]
Maximality forces \(d_j=c_{j+1}\); otherwise the proper gap
\([d_j,c_{j+1}]\) is an additional orthogonal quotient in the same
trace. In an old bounded block it also forces \(c_0=a\) and
\(d_k=b\). Orthogonality to the consecutive pieces is equivalent
to orthogonality to \([a,b]\), by the no-transition argument of
\eqref{IS-src:eq:pieces}; hence \(B_i^\perp=X_i^\perp\).

In a lower-ray block, maximality forces \(d_k=b\) and forces
\(c_0\) to be a minimal element of \(P\): a proper quotient
ending at \(c_0\) would enlarge the basis. A test orthogonal to
all consecutive pieces is either before \(c_0\) or after \(b\).
The first possibility is impossible because \(c_0\) is minimal.
The second is precisely orthogonality to the entire lower-ray trace.
The upper-ray case is dual. In the whole-space case, maximality
itself gives \(B_i^\perp=\varnothing=X_i^\perp\). Thus in every
case \(B_i^\perp=X_i^\perp\), and intersecting these equalities
yields \(B^\perp=X^\perp\). For \(X=\varnothing\), both sides
are \(\Q(P)\). Dacey's criterion proves that \(\C(\Q(P))\) is
orthomodular.

Now take \(P=S(L)\). Splitting preserves conditional binary
operations. For incomparable base elements \(x,y\), a common upper
bound gives \(j=x\vee y\) and the join of any two copies is
\(j^-\); a common lower bound gives meet \((x\wedge y)^+\).
For comparable copies take their larger or smaller member. These
formulas also prove the assertions about leastness and greatestness,
by projecting an arbitrary bound to \(L\). Every chain in \(S(L)\)
projects to a chain in \(L\), and each fiber has two elements;
therefore it is finite. Applying the preceding result and the
inverse maps \(T,T^{-1}\) proves sufficiency in
\eqref{IS-src:eq:conditionalclassification}. For \(L=\varnothing\), the
one-element support lattice gives the same conclusion.

For necessity, suppose \(x,y\in L\) have upper bounds but no join.
Set
\[
 U=\{x,y\}^{\uparrow},\qquad I=U^{\downarrow}.
\]
Then \(I\neq\varnothing\), \(I^\uparrow=U\), and \(I\cap U\)
is empty: an element of the intersection would be the least upper
bound of \(x,y\). Every element of \(I\) is strictly below every
element of \(U\). The lower set \(I\) has no greatest element.
The chain condition implies that each nonempty subset has a maximal
and a minimal element, and every element lies below a maximal one
of that subset. Otherwise recursive strict ascent or descent would
produce an infinite chain. Hence \(I\) has two distinct maximal
elements \(a,b\), and there is a minimal element \(m\) of \(L\)
with \(m\leq a\).

Inside \(\Q(S(L))\), put
\[
 X=\Q(S(I)),\qquad Y=\Q(S(U)).
\]
These are mutual polars. To prove \(X^\perp\subseteq Y\), test a
quotient \(q\in X^\perp\) against every vertical quotient
\([i^-,i^+]\), \(i\in I\). If \(q\) were below one such vertical
quotient, both its endpoint bases would lie in the lower set \(I\).
Then \(q\in X\), contradicting \(q\perp X\). It is therefore above
every vertical quotient; its lower endpoint base bounds \(I\)
above and belongs to \(U\). Its upper endpoint base also belongs
to the upper set \(U\), proving the inclusion. Strict separation
of \(I\) and \(U\) proves the reverse inclusion. The reversed
argument, using the vertical quotients over \(U\), proves
\(Y^\perp=X\).

The singleton basis candidate
\(B=\{[m^-,a^+]\}\) is maximal in \(X\). A quotient placed before
it would have upper endpoint at most \(m^-\), which is impossible
by minimality of \(m\). A quotient placed after it in \(S(I)\)
would have lower endpoint at least \(a^+\), impossible by maximality
of \(a\). For any \(u\in U\), the quotient
\(q=[a^+,u^-]\) is orthogonal to \(B\) but is not orthogonal to
\([b^-,b^+]\in X\): neither \(u\leq b\) nor \(b\leq a\) holds.
Thus \(B^\perp\neq X^\perp\), and Dacey's criterion excludes
orthomodularity. The order-reversing base map induces
\(x^-\mapsto x^+\), \(x^+\mapsto x^-\) in \(S(L^{\mathrm{op}})\)
and reverses the two endpoints of every quotient. This is an
orthogonality isomorphism and handles a bounded pair without a meet.
Necessity is proved.

The finite predecessor uses Jen\v ca's finite bounded-lattice result
\cite[Theorem 4.10, p.~10]{IS_Jenca} after the same adjunction of bounds.
The relation between that route and the chain-finite route is exact:
they use the same \(H\), the same block map \(F\), the same trace
\eqref{IS-src:eq:boundedtrace}, and the same consecutive-basis calculation.
For finite \(H\), Jen\v ca's Theorem 5.2 supplies the block
isomorphism. For arbitrary chain-finite \(H\), the identity
\(K(H)=K^*(H)\) and Harding--Kornell Proposition 3.13 supply its
surjectivity. There is no implicit finite-cardinality assumption in
the latter argument.

\subsection{The Boolean clause for every poset}

Let \(D\subseteq L\) consist of elements comparable with some
different element of \(L\). For every poset, including the empty
one,
\begin{equation}\label{IS-src:eq:Booleanclassification}
          \Sigma(L)\text{ is Boolean}\quad\Longleftrightarrow
                         D\text{ is a chain}.
\end{equation}
For a nonisolated \(x\), the point singleton \(\{p_x\}\) is closed.
Indeed let \(z\neq p_x\). When \(z\perp p_x\), the test \(z\)
separates \(z\) from \(\{p_x\}^{\perp\perp}\), by irreflexivity.
Otherwise choose \(u>x\), or reverse the order to reach that case.
The test \(i_{xu}\) is orthogonal to \(p_x\). If \(z=p_y\) is
nonorthogonal to \(p_x\), then \(x,y\) are incomparable, so neither
\(y\leq x\) nor \(u\leq y\) holds; hence \(z\not\perp i_{xu}\).
If \(z=i_{ab}\) is nonorthogonal to \(p_x\), then
\(x\nleq a\) and \(b\nleq x\). Consequently \(u\nleq a\), and
again \(z\not\perp i_{xu}\). This proves the singleton assertion.
In a Boolean algebra different such singletons have zero meet and
must be orthogonal. Formula \eqref{IS-src:eq:Mrelation} forces every two
members of \(D\) to be comparable.

Conversely suppose \(D\) is a chain. In any chain two nonorthogonal
proper quotients \([a,b]\), \([c,d]\) contain the common proper
quotient
\[
 [\max(a,c),\min(b,d)],
\]
because nonorthogonality says \(c<b\) and \(a<d\). Closed quotient
sets are downward closed under subquotients. Therefore two closed
sets having zero intersection are orthogonal: otherwise the displayed
common quotient would belong to their intersection. The Boolean
criterion already proved shows that \(\C(\Q(S(D)))\), and hence
\(\Sigma(D)\), is Boolean.

For clarity, adjoining isolated vertices to any nonempty orthoset
\(E\) has the following exact effect. If \(J\) is a disjoint set of
vertices with no orthogonality edges, define
\[
 \Phi:\C(E)\longrightarrow\C(E\sqcup J),\qquad
 \Phi(X)=\begin{cases}X,&X\neq E,\\E\sqcup J,&X=E.\end{cases}
\]
Its inverse is \(Y\mapsto Y\cap E\). A proper nonempty closed
\(X\) has nonempty polar, whose polar in the enlarged space is
again \(X\). The empty set remains closed; the top changes to
\(E\sqcup J\). Any subset meeting \(J\) has empty polar and closes
to the new top. These facts prove both inverse identities, both
order implications and preservation of complementation. Thus all
complete-lattice operations are preserved. In \(M(L)\), points over
\(L\setminus D\) are exactly such isolated vertices and all interval
symbols already lie in \(M(D)\). If \(D\neq\varnothing\), apply
\(\Phi\). If \(D=\varnothing\), the graph is edgeless and has two
closed sets when \(L\neq\varnothing\), or one when \(L=\varnothing\).
This completes every case of \eqref{IS-src:eq:Booleanclassification}.

\subsection{Harding's criterion on the split lattice}
\label{cor-forms-harding:proof}

For a bounded lattice \(L\), the binary formulas above make \(S(L)\)
a bounded lattice. Harding's Proposition 2.1
\cite[pp.~96--97]{IS_Harding}, transported by \(\Theta\) and \(T\),
gives this exact criterion for \(\Sigma(L)\): for every pair
\(A,B\) of intersections of closed order intervals in \(S(L)\)
with \(\varnothing\neq A\subsetneq B\), there are \(u<v\) in
\(B\) such that \(u\) is an upper bound of \(A\) or \(v\) is a
lower bound of \(A\). The empty family of intervals has intersection
\(S(L)\); degenerate closed intervals are permitted. The logical
content is exactly the imported criterion, with the explicit complete
ortholattice isomorphism
\[
 \DM(K(S(L)))\xrightarrow{\Theta}\C(\Q(S(L)))
                         \xrightarrow{T}\Sigma(L).
\]
Its inverse is \(\Gamma\circ T^{-1}\), already given elementwise.

For complete \(L\), completeness of \(S(L)\) can be checked without
an unstated order-continuity assumption. For a nonempty subset with
base supremum \(s\), use its highest occurring copy over \(s\) when
such a copy occurs, and otherwise use \(s^-\). Any upper bound has
base at least \(s\), and a bound over \(s\) dominates this selected
copy, proving leastness. Infima are dual. The empty supremum is the
lower bound and the empty infimum the upper bound. A nonempty
intersection of intervals is therefore
\([\bigvee a_i,\bigwedge b_i]\), with the usual empty-index bounds.
For two such intervals \([a,b]\subsetneq[c,d]\), either \(c<a\),
in which case \(u=c,v=a\) works, or \(b<d\), in which case
\(u=b,v=d\) works. This verifies Harding's criterion and proves
orthomodularity. It is also the complete-base consequence printed
in \cite[Theorem 3.4, p.~1115]{IS_HK}; its overbar is retained.

For the counterexample take
\[
 T=\{t_0<t_1<\cdots\},\quad
 V=\{\cdots<v_2<v_1<v_0\},\quad T<V,
 \qquad L_0=(T+V)\times\{0<1\}.
\]
This is countable and bounded. Each factor is a chain, so its meet
and join are minimum and maximum and obey the two distributive laws.
The coordinatewise product obeys the same identities, proving that
\(L_0\) is a distributive lattice. The explicit isomorphism to Harding's
ladder \cite[Corollary 2.2, p.~98]{IS_Harding} is
\[
 a_n\mapsto(t_n,0),\quad b_n\mapsto(t_n,1),\quad
 c_n\mapsto(v_n,0),\quad d_n\mapsto(v_n,1),
\]
with inverse obtained by the displayed labels. It preserves the two
chain directions and every coordinate comparison in the published
diagram. Put \(P=S(L_0)\) and \(o=(t_0,0)^-\). The sets
\[
 A=S(T\times\{0\})
   =\bigcap_{v\in V}[o,(v,0)^+]_P,\qquad
 B=S(T\times\{0,1\})
   =\bigcap_{v\in V}[o,(v,1)^+]_P
\]
are nonempty intersections of closed intervals, with \(A\subsetneq B\).
The equalities follow because no member of \(V\) lies below every
member of its strictly decreasing chain, whereas every member of
\(T\) does. No member of \(B\) bounds \(A\) above: its finite
\(T\)-index is exceeded by another member of \(T\times\{0\}\).
The only lower bound of \(A\) in \(B\) is \(o\), since \(o\in A\)
and \(o\) is the minimum of \(P\). It cannot be the upper endpoint
of \(u<v\) in \(B\). The criterion fails and \(\Sigma(L_0)\)
is not orthomodular. This computes the split-order obstruction
rather than assuming that an unsplit obstruction transfers.

\section{Deleting a point determined by all intervening points}

\begin{lemma}[The full point-deletion map]\label{lem-forms-delete}
Let $m$ belong to a poset $V$. For every $b>m$, let $(m,b)$ be
nonempty with infimum $m$ in $V$, and for every $a<m$, let $(a,m)$
be nonempty with supremum $m$ in $V$. Put $P=V\setminus\{m\}$
with its induced order. The endpoint embedding
\[
 j:\Q(P)\longrightarrow\Q(V),\qquad [a,b]_P\longmapsto[a,b]_V
\]
induces inverse complete ortholattice isomorphisms
\[
 \tau:\C(\Q(V))\longrightarrow\C(\Q(P)),\quad S\longmapsto j^{-1}(S),
 \qquad
 \eta(T)=\cl_{\Q(V)}j[T].
\]
They preserve orthocomplements and all joins and meets, including
empty and infinite ones.
\end{lemma}
\sourcecredit{The proper-quotient relation is \citet[\S4]{IS_Jenca},
and the polar operations are those of Grothendieck as printed in
\citet[\S86, p.~414; \S87, p.~419]{IS_Hua}.
The deletion assertion and its replacement-family method are also in \cite[Lemma~3.1]{IS_EarlierAI}; the proof below identifies both inverses.}

\begin{proof}\label{proof:lem-forms-delete}
The endpoints of a proper interval recover its least and greatest
elements, so $j$ is injective. The induced order retains every
comparison between those endpoints. Hence $j$ preserves and reflects
orthogonality. Identify its image with
\[
 R=\{[a,b]\in E:a\ne m,\ b\ne m\},\qquad E=\Q(V).
\]
An interval crossing $m$ belongs to $R$ whenever its endpoints avoid
$m$. Write $N_E,N_R$ for the polars and $c_E=N_E^2,c_R=N_R^2$.
For $q\in E$ define
\[
 W_{[a,b]}=
 \begin{cases}
 \{[a,b]\},&a\ne m,\ b\ne m,\\
 \{[x,b]:m<x<b\},&a=m,\\
 \{[a,x]:a<x<m\},&b=m.
 \end{cases}
\]
Every $W_q$ is a nonempty subset of $R$. We first prove the exact
ambient-polar equality
\begin{equation}\label{eq:deletion-replacement-polar}
                     N_E(W_q)=N_E(\{q\}).
\end{equation}
For a retained interval this is the singleton identity. For
$q=[m,b]$ and any test $[c,d]\in E$, orthogonality to every member
of $W_q$ says
\[
       (\forall x\in(m,b))\quad b\le c\ \text{or}\ d\le x.
\]
The first alternative is independent of $x$. When it holds, the
test is orthogonal to $q$. When it fails, the displayed condition
says that $d$ bounds $(m,b)$ below. Its infimum is $m$, so this
is equivalent to $d\le m$, the other alternative for orthogonality
to $q$. Conversely either $b\le c$ or $d\le m$ gives all the
displayed comparisons. For $q=[a,m]$ the tested condition is
\[
       (\forall x\in(a,m))\quad x\le c\ \text{or}\ d\le a.
\]
When $d\le a$ fails, it says that $c$ bounds $(a,m)$ above;
its supremum is $m$, so it is equivalent to $m\le c$.
The converse follows from either of these two orthogonality
alternatives. This proves \eqref{eq:deletion-replacement-polar}
against every test in $E$, including tests incident with $m$.

The triple-polar identity $N_E^3=N_E$ gives
\[
 c_E(W_q)=c_E(\{q\}),\qquad W_q\subseteq c_E(\{q\}).
\]
For $A\subseteq E$, put $W(A)=\bigcup_{q\in A}W_q$.
Taking intersections of the replacement-polar equalities gives
$N_E(W(A))=N_E(A)$ and $c_E(W(A))=c_E(A)$, also for the empty
family. A closed set $S=c_E(S)$ therefore satisfies
\[
 W(S)\subseteq S\cap R\subseteq S,
 \qquad c_E(S\cap R)=S.
\tag{\thechapter.D1}\label{eq:deletion-full-reconstruction}
\]
The restricted relation gives $N_R(A)=N_E(A)\cap R$ for every
$A\subseteq R$. Taking a polar of the reconstruction identity
therefore yields, for closed $S$,
\begin{equation}\label{eq:deletion-full-complement}
              N_R(S\cap R)=N_E(S)\cap R.
\end{equation}
The set $N_E(S)$ is closed. Apply the same identity to it to obtain
$N_R^2(S\cap R)=S\cap R$. Thus trace is closed and preserves
orthocomplements.

For closed $T\subseteq R$, extensivity gives
$T\subseteq c_E(T)\cap R$. Every element of the right-hand side
is orthogonal to all of $N_E(T)$, hence to
$N_E(T)\cap R=N_R(T)$. It belongs to $c_R(T)=T$. Consequently
\begin{equation}\label{eq:deletion-full-trace}
                        c_E(T)\cap R=T.
\end{equation}
This and \eqref{eq:deletion-full-reconstruction} prove both
inverse identities. Both maps are monotone. An upper bound of a
family of traces pulls back under the inverse to an upper bound
of the original family; applying this to its least upper bound
proves preservation of every join. The lower-bound argument proves
preservation of every meet. It applies to empty indexing sets too.
Together with \eqref{eq:deletion-full-complement}, these are exactly
the asserted complete ortholattice operations.

For clarity, the inverse also has the endpoint description
\begin{align*}
 \eta(T)=T
 &\ \cup\{[m,b]:b>m,\ [x,b]\in T\text{ for every }m<x<b\}\\
 &\ \cup\{[a,m]:a<m,\ [a,x]\in T\text{ for every }a<x<m\}.
\end{align*}
Indeed $q\in c_E(T)$ brings $W_q$ into that closed set, and its
trace is $T$ by \eqref{eq:deletion-full-trace}. Conversely
$W_q\subseteq T$ implies $q\in c_E(W_q)\subseteq c_E(T)$.
Thus this inverse is exactly the predecessor's extension
$\mathcal D(T)=\{q:W_q\subseteq T\}$ on its whole domain.
On arbitrary $X\subseteq R$, the same extension obeys the stronger
power-set identity
\[
 N_E(\mathcal D(X))=N_E(X)=\mathcal D(N_R(X)).
\]
The first equality uses $X\subseteq\mathcal D(X)$ and the
replacement-polar equality for every $W_q\subseteq X$.
The second says that $q$ is orthogonal to $X$ precisely when
every member of $W_q$ is, by symmetry and
\eqref{eq:deletion-replacement-polar}. This verifies the full intermediate identity.

The nonemptiness of each $W_q$ gives $\eta(\varnothing)=\varnothing$,
and reconstruction gives $\eta(R)=E$. An absent upper or lower
side adds no exceptional interval. When $R$ is empty, the existence
of a nonempty $W_q\subseteq R$ forces $E$ to be empty as well;
the same formulas give the one-element ortholattice on both sides.
No additional finiteness or linear-order hypothesis enters.
\end{proof}

\paragraph{A failed deletion when the interval hypotheses are removed.}
For $V=\{0<m<1\}$ write $A=[0,m]$, $B=[m,1]$, $C=[0,1]$.
The only orthogonal pair is $A\perp B$ and its reversal. Thus
$A^\perp=\{B\}$, $B^\perp=\{A\}$, and $C^\perp=\varnothing$.
The closed subsets are precisely
$\varnothing,\{A\},\{B\},\{A,B,C\}$: a subset containing $C$
or both $A,B$ has empty polar and closes to the whole space.
After deleting $m$, the proper-quotient space is $\{C\}$, whose
closed sets are $\varnothing,\{C\}$. The distinct closed singletons
$\{A\}$ and $\{B\}$ both have empty trace. Trace therefore fails
injectivity. Both intervening open intervals are empty, exactly
where the nonempty replacement families used above fail.

\section{An unbounded family with infinitely many permitted punctures}
\label{sec:unbounded-punctures}

Put
\[
 D=\{0\}\cup\{\pm1/k:k\geq1\},\qquad C=D^2,\qquad o=(0,0).
\]
On \(V=\mathbf Z\times C\) use the ordinal-sum order: an element
of level \(n\) precedes every element of level \(m>n\), and the
order within each level is the coordinatewise order on \(C\).
For every subset \(S\subseteq\mathbf Z\), define
\[
 P_S=V\setminus\{(n,o):n\in S\}.
\]
Let \(\overline V=\{\bot\}+V+\{\top\}\), with the displayed
new least and greatest elements. Define \(T_S\) over this base
by putting a two-element chain \(x^-<x^+\) over each \(x\in P_S\)
and a singleton \(x_*\) over each remaining base point. Between
distinct fibers use the strict base order. Thus the singleton
fibers are exactly the two ends and the selected origins.

\begin{theorem}\label{thm:unbounded-puncture-family}
For every \(S\subseteq\mathbf Z\), the poset \(P_S\) is
countably infinite, has neither a least nor a greatest element,
and has infinite chains. It is a lattice exactly when
\(S=\varnothing\).

Both \(\overline V\) and \(T_S\) are complete lattices. The
endpoint inclusion \(j_S:Q^+(P_S)\hookrightarrow Q^+(\overline V)\)
induces inverse complete ortholattice isomorphisms
\[
 \tau_S(Y)=j_S^{-1}(Y),\qquad
 \eta_S(X)=\operatorname{cl}_{Q^+(\overline V)}j_S[X].
\]
In particular every \(\mathcal C(Q^+(P_S))\) is orthomodular,
and these logics for any two choices \(S,S'\) are related by
the mutually inverse maps \(\tau_{S'}\eta_S\) and
\(\tau_S\eta_{S'}\).

The full point-and-interval support lattice \(\Sigma(P_S)\)
is also orthomodular. More precisely, define
\[
 k_S(p_x)=[x^-,x^+],\qquad k_S(i_{ab})=[a^+,b^-]
       \quad\hbox{in }Q^+(T_S).
\]
Then the inverse complete ortholattice isomorphisms are
\[
 \sigma_S(Y)=k_S^{-1}(Y),\qquad
 \upsilon_S(A)=\operatorname{cl}_{Q^+(T_S)}k_S[A].
\]
Every stated map preserves complements and all joins and meets,
including empty and infinite families.
\end{theorem}

\sourcecredit{The input from the literature is Harding's criterion for the MacNeille completion
of the Kalmbach construction, together with the quotient realization
in Theorem~\ref{thm-forms-completion}
\cite[Proposition~2.1, pp.~96--97]{IS_Harding}.
The point-and-interval relation retains Grothendieck's and Hua's
credits from the split trace. The proof extends the explicit
single-puncture interval-family and partial-splitting methods of
Theorem~\ref{thm-forms-puncture}
to the specified unbounded family; it asserts no general structural
classification of unbounded posets.}

\begin{proof}\label{proof:thm:unbounded-puncture-family}
\textbf{The orders and their joins.}
The chain \(D\) is complete: it is closed in \([-1,1]\), its
only accumulation point is the included point \(0\), and its
real suprema and infima remain in \(D\). The empty supremum is
\(-1\), and the empty infimum is \(1\). Thus \(C=D^2\) is
complete by coordinatewise bounds.

For a subset of \(\overline V\), its supremum is \(\bot\)
when it is empty or consists only of \(\bot\). It is \(\top\)
when it contains \(\top\), or when its occupied integer levels
are unbounded above. In the remaining case its nonempty set of
occupied levels has a largest integer \(n\). Take the supremum
in \(C\) of all its points at that level, and use the resulting
point at level \(n\). Every upper bound at that level bounds
these coordinates; an upper bound at a higher level is above the
selected point. This proves leastness. Reversing the order gives
the infimum, including both empty and unbounded cases. Hence
\(\overline V\) is complete.

Here is the full bound calculation in \(T_S\). For a nonempty
set take the supremum \(s\) of its bases in \(\overline V\).
When the set meets the fiber over \(s\), select its largest
member in that one- or two-element fiber. Otherwise select the
least point of the fiber over \(s\). This point bounds the set.
Every other upper bound has base at least \(s\); at the same
base it is above the selected point, and at a strictly larger
base the fiber order puts it above every point over \(s\).
The dual rule gives infima. For the empty set use the singleton
bottom and top. Thus \(T_S\) is complete as well.

The set \(P_S\) is countable and contains all
\((n,(-1,-1))\), so it is infinite. Points in levels \(n-1\)
and \(n+1\) give respectively a smaller and a larger point
than any point in level \(n\). The displayed corner points form
a chain indexed by \(\mathbf Z\). If \(S\) is empty, the join
of two points in one level is their coordinatewise join, and
for different levels it is the point at the higher level.
The analogous rules give meets, proving that \(V=P_\varnothing\)
is a lattice.

For \(n\in S\), the retained points
\((n,(-1,0))\) and \((n,(0,-1))\) have the retained upper bounds
\((n,(1,0))\) and \((n,(0,1))\). A least upper bound must have
level \(n\), because it lies above the first pair and below
the second pair. Its two coordinates must be both at least zero
and at most zero. It would be the deleted point \((n,o)\).
Thus a join fails whenever \(S\ne\varnothing\).

\textbf{Every omitted endpoint is approached by retained points.}
First work in \(W=\overline V\), with retained order \(P_S\).
For each omitted point \(m\) and each \(b>m\), the set
\((m,b)_W\cap P_S\) is nonempty and has infimum \(m\).
For each \(a<m\), the set \((a,m)_W\cap P_S\) is nonempty
and has supremum \(m\). We prove these assertions for the
actual orders, including their two ends.

At a deleted origin \(m=(n,o)\), when \(b\) is in the same
level choose a coordinate \(j\) of its base with \(b_j>0\).
For all sufficiently large \(k\),
\[
 z_k=(n,k^{-1}e_j),\qquad m<z_k<b.
\]
These points are retained, and their coordinatewise infimum is
\(m\). If \(b\) lies at a higher level or is \(\top\), the
same sequence with \(j=1\) lies below \(b\). Every lower bound
of the full intervening set bounds this sequence, and hence is
at most \(m\); thus its infimum is precisely \(m\).
For \(a<m\), use \((n,-k^{-1}e_j)\), taking a negative
coordinate of \(a\) at the same level, or \(j=1\) when its
level is smaller. This proves the dual assertion.

At \(\bot\), the retained points \((-k,(-1,-1))\) eventually
lie below any given \(b>\bot\), and have infimum \(\bot\).
At \(\top\), the retained points \((k,(1,1))\) eventually
lie above any \(a<\top\), and have supremum \(\top\).
The other incident condition at either end has an empty domain.
This proves every needed endpoint assertion.

The same assertions hold for \(W=T_S\) with retained order
\(S(P_S)\). In each of the preceding sequences take either
copy of every retained point. The base infimum or supremum is
the omitted base point, whose fiber in \(T_S\) is a singleton.
The proved fiberwise bound rule therefore gives exactly that
singleton as infimum or supremum. If an endpoint \(b>m_*\)
or \(a<m_*\) is in a retained double fiber, its base comparison
is strict; the sequences lie strictly between the endpoints
regardless of their signs. This verifies all cases in \(T_S\).

\textbf{The polar test, including two omitted endpoints.}
Use either of these actual pairs \((W,R_0)\), where \(R_0\)
is respectively \(P_S\) or \(S(P_S)\). For \(q=[a,b]\in Q^+(W)\)
let
\[
 W_q=\{[x,y]\in Q^+(R_0):a\leq x<y\leq b\}.
\]
Every member is a subquotient of \(q\). We show
\[
 W_q^{\perp_{Q^+(W)}}=\{q\}^{\perp_{Q^+(W)}}.
\]
Orthogonality to \(q\) implies orthogonality to all its
subquotients. For the converse let \(r=[u,v]\) fail to be
orthogonal to \(q\), so \(b\nleq u\) and \(v\nleq a\).
When \(b\) is retained, set \(y=b\). When it is omitted,
\(b=\sup((a,b)_W\cap R_0)\); therefore some retained
\(y\) in this interval satisfies \(y\nleq u\).
In either case \(a<y\leq b\) and \(y\nleq u\).
When \(a\) is retained, set \(x=a\). Otherwise the identity
\(a=\inf((a,y)_W\cap R_0)\) supplies a retained \(x\) with
\(a<x<y\) and \(v\nleq x\). Thus \([x,y]\in W_q\) and
\(r\) fails its orthogonality test. This also covers a quotient
with both endpoints omitted, including \([\bot,\top]\).
Testing with \(r=q\) shows that \(W_q\) is nonempty.

\textbf{The trace and both inverse identities.}
Put \(E=Q^+(W)\) and \(R=Q^+(R_0)\), using the induced
endpoint inclusion. Each \(W_q\) lies in
\(R\cap\operatorname{cl}_E\{q\}\), and its polar equals
that of \(q\). Hence, for each closed \(Y\subseteq E\),
\[
 q\in Y\ \Longleftrightarrow\ W_q\subseteq Y,
 \qquad Y=\operatorname{cl}_E(Y\cap R).
\]
For arbitrary \(X\subseteq R\) we also have
\[
 \operatorname{cl}_E X\cap R=\operatorname{cl}_R X.
\]
The inclusion from left to right follows by restricting the
polar tests. Conversely take \(r\in\operatorname{cl}_R X\)
and \(q\in X^{\perp_E}\). Every member of \(W_q\) is in
\(X^{\perp_R}\), so \(r\perp W_q\), and the proved polar
identity gives \(r\perp q\). This is every ambient polar test,
which proves the other inclusion.

The two equations prove that trace and ambient closure are
inverse order isomorphisms on the complete lattices of closed
sets. Moreover
\[
 Y^{\perp_E}\cap R=(Y\cap R)^{\perp_R},
\]
because \(Y\) is the ambient closure of its trace and taking
a polar ignores a double-polar closure. Thus they preserve
orthocomplements. Inverse order isomorphisms preserve all
suprema and infima, including empty families. For
\(W=\overline V\) these are exactly \(\tau_S,\eta_S\).
Their two inverse identities immediately verify the stated
maps between any two choices \(S,S'\).

For \(W=T_S\), compose this trace with the full split trace
on \(M(P_S)\). Its point and interval maps compose to the
displayed \(k_S\). Its inverse is the displayed single
closure: the equality
\(\operatorname{cl}_{Q^+(T_S)}X\cap Q^+(S(P_S))
 =\operatorname{cl}_{Q^+(S(P_S))}X\)
shows that closing the intermediate split extension again in
\(Q^+(T_S)\) gives precisely
\(\operatorname{cl}_{Q^+(T_S)}k_S[A]\).
This proves both compositions and every stated operation for
\(\sigma_S,\upsilon_S\).

Finally, the complete-lattice consequence of Harding's criterion
applies to the actual complete lattices \(\overline V,T_S\).
For clarity, an intersection of closed intervals in a complete
lattice is \([\alpha,\beta]\) when nonempty, with endpoints
the supremum of its lower bounds and infimum of its upper bounds.
For two such intervals with nonempty proper inclusion, either
their lower endpoints differ or their upper endpoints differ.
The corresponding pair of endpoints is the strictly ordered
pair required by Harding's criterion. The empty family gives
the whole complete lattice and its actual least and greatest
points. This is the complete-lattice case of the cited criterion.
Consequently their quotient logics, and their explicitly
isomorphic target logics, are orthomodular.
\end{proof}

\paragraph{The point symbols and the collapsing map.}
There is a surjective complete lattice map
\(\pi_S:S(\overline V)\to T_S\): retain each double fiber over
\(P_S\), and collapse each remaining two-point fiber to its
singleton. The fiberwise supremum and infimum rules prove
preservation of every bound, including the empty ones. Its
fibers are exactly these pairs and the retained singleton
fibers of the map. The endpoint image of the proper quotient
\([m^-,m^+]\) over an omitted point is the degenerate pair
\((m_*,m_*)\). The support isomorphism in the theorem is instead
the exact composite \(k_S\) with its closure inverse, already
proved above. These formulas state what each map does on the
point symbols without imposing an identification between
different endpoint domains.

\paragraph{A synchronized sequence certificate.}
There is a second explicit certificate for the trace maps in
Theorem~\ref{thm:unbounded-puncture-family}. Write
$\omega_n=(n,o)$, $e_1=(1,0)$, $e_2=(0,1)$, and
$\ell(n,v)=n$, with $\ell(\bot)=-\infty$ and
$\ell(\top)=+\infty$. For every proper interval
$q=[a,b]\in Q^+(\overline V)$, the following formulas specify
retained endpoints $a_k,b_k\in P_S$, for every integer $k\ge1$:
\[
\begin{array}{c|l}
\text{lower-endpoint case}&a_k\\ \hline
a\in P_S&a\\
a=\omega_n,\ \ell(b)=n&(n,e_j/(N+k))\\
a=\omega_n,\ \ell(b)>n&(n,(1/k,0))\\
a=\bot,\ \ell(b)=m\in\mathbf Z&(m-k,(-1,-1))\\
a=\bot,\ b=\top&(-k,(-1,-1)).
\end{array}
\]
The origin rows have $n\in S$. In the same-level row write
$b=(n,v)$, choose the least $j\in\{1,2\}$ with $v_j>0$, and
take the unique integer $N\ge1$ for which $v_j=1/N$.
The upper endpoints are:
\[
\begin{array}{c|l}
\text{upper-endpoint case}&b_k\\ \hline
b\in P_S&b\\
b=\omega_m,\ \ell(a)=m&(m,-e_j/(N+k))\\
b=\omega_m,\ \ell(a)<m&(m,(-1/k,0))\\
b=\top,\ \ell(a)=n\in\mathbf Z&(n+k,(1,1))\\
b=\top,\ a=\bot&(k,(1,1)).
\end{array}
\]
Here the origin rows have $m\in S$. In the same-level row
write $a=(m,u)$, choose the least $j$ with $u_j<0$, and take
$N$ with $u_j=-1/N$. The inequalities $o<v$ and $u<o$ ensure
that these choices exist.

Every varying finite-level endpoint has a nonzero coordinate,
and the level corners used at infinity are retained for all
$S$. The two sequences satisfy
\[
 a\le a_{k+1}\le a_k<b_k\le b_{k+1}\le b,\qquad
 \bigwedge_k a_k=a,\qquad \bigvee_k b_k=b.
\]
For a same-level puncture, the strict gap follows from
$N+k>N$; the reciprocal coordinates have the required
infimum or supremum $0$. Two distinct punctures have different
levels, which keeps the middle inequality strict. A finite
endpoint and an added end use levels strictly below or above
the finite level. With both ends added, $-k<k$, the lower
levels are unbounded below, and the upper levels are unbounded
above. The bound rule already proved in $\overline V$ therefore
gives exactly $\bot$ and $\top$. This checks the synchronized
formulas for both omitted endpoints as well as either one.

The same certificate lifts explicitly to $T_S$. Let
$p:T_S\to\overline V$ be the base projection and let
$q=[\alpha,\beta]\in Q^+(T_S)$. For equal projected endpoints,
the proper interval is $[x^-,x^+]$ over a retained point;
take the constant sequences $\alpha_k=\alpha$,
$\beta_k=\beta$. For distinct projected endpoints
$a=p(\alpha)<p(\beta)=b$, use the two tables above and set
\[
 \alpha_k=
 \begin{cases}
 \alpha,&\alpha\in S(P_S),\\
 a_k^-,&\alpha=a_*\text{ is a singleton fiber},
 \end{cases}
 \qquad
 \beta_k=
 \begin{cases}
 \beta,&\beta\in S(P_S),\\
 b_k^+,&\beta=b_*\text{ is a singleton fiber}.
 \end{cases}
\]
These are retained split points and satisfy
\[
 \alpha\le\alpha_{k+1}\le\alpha_k<\beta_k
       \le\beta_{k+1}\le\beta,\qquad
 \bigwedge_k\alpha_k=\alpha,\qquad
 \bigvee_k\beta_k=\beta.
\]
For a new lower endpoint, no base $a_k$ equals $a$; their
infimum is $a$, and the fiberwise meet rule selects the
greatest point of that singleton fiber, namely $a_*=\alpha$.
The upper endpoint calculation selects the least point of
the singleton fiber over $b$, namely $b_*=\beta$. Constant
retained endpoints preserve their signs. These statements
also apply to the singleton bottom and top fibers, so they
include every lifted infinity case.

To check the polar identity, use either
$(W,R_0)=(\overline V,P_S)$ or $(T_S,S(P_S))$ and denote the
constructed endpoints of $q=[a,b]\in Q^+(W)$ by $A_k,B_k$.
Put
\[
 W_{\mathrm{seq}}(q)=\{[A_k,B_k]:k\ge1\},\qquad
 W_{\mathrm{all}}(q)
   =\{[x,y]\in Q^+(R_0):a\le x<y\le b\}.
\]
Every member of the sequence family is a retained subquotient,
so
\[
 W_{\mathrm{seq}}(q)\subseteq W_{\mathrm{all}}(q)
       \subseteq Q^+(R_0)\cap
          \operatorname{cl}_{Q^+(W)}\{q\}.
\]
Let $r=[u,v]$ fail orthogonality to $q$. Then $b\nleq u$ and
$v\nleq a$. From $b=\bigvee_k B_k$ obtain an $i$ with
$B_i\nleq u$, and from $a=\bigwedge_k A_k$ obtain a $j$ with
$v\nleq A_j$. At $k=\max(i,j)$, monotonicity gives both
$B_k\nleq u$ and $v\nleq A_k$, so $r$ fails orthogonality to
$[A_k,B_k]$. Conversely orthogonality to $q$ implies
orthogonality to every subquotient. Thus the exact ambient
polar comparison is
\[
 W_{\mathrm{seq}}(q)^{\perp_{Q^+(W)}}
   =W_{\mathrm{all}}(q)^{\perp_{Q^+(W)}}
   =\{q\}^{\perp_{Q^+(W)}}.
\]
Their double-polar closures likewise equal
$\operatorname{cl}_{Q^+(W)}\{q\}$. The sequence and
all-subquotient certificates therefore give the same actual
trace $Y\mapsto Y\cap Q^+(R_0)$ and the same ambient-closure
inverse. For $W=\overline V$, these are precisely
$\tau_S,\eta_S$, with the endpoint inclusion $j_S$ used in the
theorem. For $W=T_S$, composition with the full split trace
gives precisely $\sigma_S,\upsilon_S$.

\paragraph{The exact comparison of the two named completions.}
The independently constructed completion $K_S$ uses the same
two-point fibers $x^-<x^+$ over $x\in P_S$, and writes
$x^\circ$ for the singleton over $x\in\overline V\setminus P_S$.
It uses the strict base order between distinct fibers.
The explicit order isomorphism to the completion printed here
and its inverse are
\[
 \varphi_S:K_S\longrightarrow T_S,\qquad
 \varphi_S(x^\pm)=x^\pm,\qquad
 \varphi_S(x^\circ)=x_*,
\]
\[
 \varphi_S^{-1}(x^\pm)=x^\pm,\qquad
 \varphi_S^{-1}(x_*)=x^\circ.
\]
Both formulas preserve each base and every fiber comparison;
comparisons between different bases are exactly the strict
base comparisons on both sides. They induce the orthoset
isomorphism
\[
 \varphi_{S,\#}:Q^+(K_S)\longrightarrow Q^+(T_S),\qquad
 [\xi,\eta]\longmapsto[\varphi_S(\xi),\varphi_S(\eta)].
\]
Direct image under this bijection preserves polars and hence
double-polar closures. In the $K_S$ notation put
$j^K_S(p_x)=[x^-,x^+]$ and
$j^K_S(i_{ab})=[a^+,b^-]$, and write
\[
 \Theta^K_S(A)
   =\operatorname{cl}_{Q^+(K_S)}j^K_S[A],
 \qquad
 \Psi^K_S(X)=(j^K_S)^{-1}(X).
\]
Then $\varphi_{S,\#}j^K_S=k_S$, and the precise identities
between the two constructions' inverse pairs are
\[
 \varphi_{S,\#}[\Theta^K_S(A)]=\upsilon_S(A),\qquad
 \Psi^K_S\bigl(\varphi_{S,\#}^{-1}[Y]\bigr)=\sigma_S(Y).
\]
These identities use the same closures and traces as above, so they identify both
directions of the full point-and-interval isomorphism.

\paragraph{Singleton closures and two point-atom trace tests.}
For any bounded poset $A$, with actual bounds $0_A,1_A$,
and any $r<s$, there is the full singleton formula
\[
 \operatorname{cl}_{Q^+(A)}\{[r,s]\}
   =\{[u,v]\in Q^+(A):r\le u<v\le s\}.
\]
Every subquotient lies in this closure because each interval
orthogonal to $[r,s]$ is orthogonal to that subquotient.
For the reverse inclusion, the test interval $[0_A,r]$,
when proper, belongs to $\{[r,s]\}^{\perp}$; orthogonality
of $[u,v]$ to it forces $r\le u$, since $v\le0_A$ contradicts
$0_A\le u<v$. When $r=0_A$ this inequality is automatic.
The test interval $[s,1_A]$, when proper, forces $v\le s$,
since $1_A\le u$ contradicts $u<v\le1_A$. When $s=1_A$ the
inequality is automatic. This proves the formula including
both bounded-end cases. A cover interval consequently has
singleton closure and is a nonzero atom of the closed-set
ortholattice.

For retained $x\in P_S$, the interval $[x^-,x^+]$ is a cover
in $T_S$. Its singleton atom is carried by $\sigma_S$ to
exactly $\{p_x\}$. Let $I(P_S)=\{i_{ab}:a<b\}$ be the
interval-symbol part of $M(P_S)$. The interval-symbol trace
has the explicit collision
\[
 \{p_x\}\cap I(P_S)=\varnothing
       =\varnothing\cap I(P_S).
\]
Both inputs are closed and distinct. This trace is therefore
noninjective on the full support logic; the inverse pair in
the theorem retains these point atoms through $k_S$.

For the second test, fully split $\overline V$ and take any
$m\in\overline V\setminus P_S$, including either added end.
In $S(\overline V)$ the interval $[m^-,m^+]$ is a cover, so
the singleton formula makes
$\mathcal A_m=\{[m^-,m^+]\}$ a nonzero closed atom. Its trace
has the explicit collision
\[
 \mathcal A_m\cap Q^+(S(P_S))=\varnothing
       =\varnothing\cap Q^+(S(P_S)).
\]
The collapse $\pi_S$ already displayed sends its endpoints
to the equal pair $(m_*,m_*)$. Thus this endpoint image is
degenerate and is absent from $Q^+(T_S)$. The trace collision
and the endpoint calculation specify exactly the behavior at
every removed point and both ends, while the retained cover
intervals remain the point atoms used by the theorem.

\paragraph{A finite control for the endpoint condition.}
Let \(D_1=\{-1,0,1\}\) and
\(P_1=D_1^2\setminus\{(0,0)\}\). The induced inclusion
\(P_1\hookrightarrow D^2\setminus\{(0,0)\}\) preserves and
reflects every endpoint comparison and hence every quotient
orthogonality test on its image. In the finite quotient orthoset put
\[
 q_1=[(-1,-1),(-1,0)],\quad
 q_2=[(-1,-1),(0,-1)],\quad A=\{q_1\},\quad B=\{q_1,q_2\}.
\]
The set \(A\) is closed. Indeed its polar consists of the proper
quotients whose lower endpoint is at least \((-1,0)\); the interval
\([(-1,0),(1,1)]\) among them forces every quotient in the double
polar to end at or below \((-1,0)\). There is exactly one such
proper quotient in \(P_1\), namely \(q_1\).
The direct endpoint calculation for \(B\) gives
\[
 B^\perp=\{
 [(0,1),(1,1)],\ [(1,0),(1,1)]\},\qquad B^{\perp\perp}=B.
\]
For the first equality a tested lower endpoint must be above both
\((-1,0)\) and \((0,-1)\). For the second, a tested upper
endpoint must be below both \((0,1)\) and \((1,0)\).
The remaining proper quotients are exactly the displayed ones.
Since \(B\cap A^\perp=\varnothing\), the orthomodular identity
would give \(B=A\), which fails.

The endpoint failure is explicit: the retained interval between
\((0,0)\) and \((0,1)\) is empty in \(P_1\). Its empty
representing family has the full polar, whereas the omitted
quotient \([(0,0),(0,1)]\) is not orthogonal to itself. In the
infinite base used in the theorem the points \((0,1/k)\),
\(k>1\), are retained in this interval and have infimum \((0,0)\).
These are the actual endpoint families used in its proof.

An exact finite program independently enumerates the closed sets
by the lectic closure algorithm and by all intersections of
orthogonal neighborhoods. The complete nine-point square has
\(27\) proper quotients, \(52\) closed supports and no
orthomodular failure. The punctured eight-point square has
\(21\) proper quotients and \(36\) closed supports; among
its \(197\) comparable support pairs, \(8\) fail the law.
Both enumerations agree exactly. The elementary witness above
is one of these failures, and the general infinite theorem
uses the proved infimum and supremum identities.

\section{The countable puncture and its two explicit inverse maps}
\label{thm-forms-puncture:proof}

Jen\v ca's Conjecture 1 \cite[p.~13]{IS_Jenca} asks for an infinite
bounded poset which is not a lattice but whose proper-quotient
orthogonality space is Dacey. Consider the specified orders
\[
 D=\{0\}\cup\{1/n,-1/n:n\geq1\},\qquad
 C=D\times D,\qquad m=(0,0),\qquad P=C\setminus\{m\}.
\]
The only possible accumulation point of the two nonconstant sequences
in \(D\) is \(0\), which is included. Thus \(D\) is a closed subset
of \([-1,1]\) containing the two endpoints, and every nonempty
subset has its real supremum and infimum in \(D\). The empty
supremum is \(-1\), the empty infimum is \(1\). Hence \(D\) and
its coordinatewise product \(C\) are complete lattices.
The poset \(P\) is countably infinite and bounded by
\((-1,-1)\) and \((1,1)\).

The elements \((-1,0)\) and \((0,-1)\) have no join in \(P\).
Their common upper bounds are exactly the points of
\((D\cap[0,1])^2\setminus\{m\}\). A least upper bound would be
below \((1/n,0)\) and \((0,1/n)\) for every \(n\), forcing both
its nonnegative coordinates to be zero. That point was removed.
This proves the nonlattice assertion with all bounds retained.

To include the point symbols, let \(B\) be the order obtained from
\(C\) by replacing each point other than \(m\) by two copies
\(x^-<x^+\), while leaving a single copy of \(m\). Comparisons
between different fibers are exactly the comparisons of their bases.
For a nonempty subset of \(B\), take the supremum \(s\) of its bases
in \(C\). If a member occurs over \(s\), use the largest such
member; otherwise use the smallest member of that fiber. Every upper
bound projects to a bound of the bases and is above the selected
member. The dual construction gives the infimum. Empty suprema and
infima are the surviving lower and upper endpoints of \(B\).
Thus \(B\) is complete. The map
\[
 B\setminus\{m\}\longrightarrow S(P),\qquad x^\epsilon\longmapsto
 x^\epsilon\quad(\epsilon\in\{-,+\})
\]
is a bijection with inverse given by the same copies and preserves
and reflects every comparison. We use this exact identification.

\subsection{Verification at every incident interval}

The following calculation is performed for each of the two actual
orders \(V=C\) and \(V=B\). If \(b>m\), its base has nonnegative
coordinates and some coordinate \(\beta_j>0\). For all sufficiently
large \(n\), the point
\(z_n=(1/n)e_j\) satisfies
\(m<z_n<\operatorname{base}(b)\). In \(B\), use its lower copy.
The resulting strictly decreasing sequence lies in \((m,b)_V\)
and has infimum \(m\): the coordinate infimum is \((0,0)\), whose
fiber is a singleton. Every lower bound of the entire interval is
a lower bound of this sequence and is therefore at most \(m\).
Since \(m\) bounds that interval below, its infimum is exactly
\(m\). In particular the interval is nonempty.

For \(a<m\), choose a negative coordinate of its base and use
\((-1/n)e_j\) for large \(n\), taking the upper copy in \(B\).
This is an increasing sequence in \((a,m)_V\) with supremum \(m\).
The same upper-bound argument proves that the entire interval has
supremum \(m\) and is nonempty. This verifies the two endpoint
properties for every incident proper quotient, including those with
only one nonzero base coordinate. No assertion of order density away
from \(m\) is used.

Put \(E_V=\Q(V)\) and \(R_V=\Q(V\setminus\{m\})\). Define a
nonempty family \(A_V(q)\subseteq R_V\) for each \(q\in E_V\) by
\[
\begin{aligned}
 A_V(q)&=\{q\}&&\text{if neither endpoint of }q\text{ is }m,\\
 A_V([m,b])&=\{[z,b]:m<z<b\},\\
 A_V([a,m])&=\{[a,z]:a<z<m\}.
\end{aligned}
\]
All its members are subquotients of \(q\). For every test
\(r=[u,v]\in E_V\), the preceding infimum calculation gives
\[
\begin{aligned}
 r\perp A_V([m,b])
 &\iff (\forall z\in(m,b)_V)\ (b\leq u\text{ or }v\leq z)\\
 &\iff b\leq u\text{ or }v\leq m\\
 &\iff r\perp[m,b].
\end{aligned}
\]
The constant disjunct \(b\leq u\) justifies taking it outside the
universal quantifier. The dual supremum calculation gives
\[
 r\perp A_V([a,m])
 \iff m\leq u\text{ or }v\leq a
 \iff r\perp[a,m].
\]
For nonincident quotients the same equality holds by definition.
Consequently, for all \(q,r\in E_V\),
\begin{equation}\label{IS-src:eq:deletionpieces}
 q\perp r\quad\Longleftrightarrow\quad
                (\forall a\in A_V(q))\ a\perp r.
\end{equation}

\subsection{Trace, extension, and both compositions}

For \(X\subseteq R_V\), set
\[
 \mathcal D_V(X)=\{q\in E_V:A_V(q)\subseteq X\}.
\]
Every \(r\in R_V\) has \(A_V(r)=\{r\}\), so
\begin{equation}\label{IS-src:eq:deletiontrace}
                  \mathcal D_V(X)\cap R_V=X.
\end{equation}
Orthogonality to \(\mathcal D_V(X)\) is equivalent to orthogonality
to \(X\): one implication tests its members \(x\in X\), and the
other uses \eqref{IS-src:eq:deletionpieces} for all families contained in
\(X\). Applying that same identity to the testing quotient gives
\begin{equation}\label{IS-src:eq:deletionpolar}
 \mathcal D_V(X)^{\perp_{E_V}}
                   =\mathcal D_V(X^{\perp_{R_V}}).
\end{equation}
Thus closed subsets extend to closed subsets and complements commute.
For a closed \(Y\subseteq E_V\), downward closure under subquotients
proves \(q\in Y\Rightarrow A_V(q)\subseteq Y\). Conversely
\eqref{IS-src:eq:deletionpieces} says
\(q\in A_V(q)^{\perp\perp}\), so
\(A_V(q)\subseteq Y\Rightarrow q\in Y\). It follows that
\begin{equation}\label{IS-src:eq:deletioninverse}
                 Y=\mathcal D_V(Y\cap R_V).
\end{equation}
The trace of a closed set is closed: orthogonality to its trace is
equivalent, for old tests, to orthogonality to the whole set by
\eqref{IS-src:eq:deletionpieces}; taking this identity twice gives its double
polar. Equations \eqref{IS-src:eq:deletiontrace}--\eqref{IS-src:eq:deletioninverse}
therefore exhibit inverse complete ortholattice isomorphisms
\[
 \C(E_V)\longrightarrow\C(R_V),\quad Y\longmapsto Y\cap R_V,
 \qquad
 \C(R_V)\longrightarrow\C(E_V),\quad X\longmapsto\mathcal D_V(X).
\]
Order is preserved in both directions, and the polar calculation
covers complements. All joins and meets, including empty ones, follow
from the order isomorphism. This is the specified deletion argument
with an explicit inverse and verified hypotheses at every endpoint.

Both \(V=C\) and \(V=B\) are complete bounded lattices. Their
quotient logics are orthomodular by the block isomorphism and the
complete-lattice case of Harding's criterion proved in the preceding
section. For \(V=C\), the preceding trace and extension give
\[
 \C(\Q(C))\ \simeq\ \C(\Q(P)),
\]
so the countable bounded nonlattice \(P\) answers Jen\v ca's
existence conjecture.

For \(V=B\), compose deletion with the split trace. Written without
suppressing either intermediate map, the isomorphism is
\[
 \Xi:\C(\Q(B))\longrightarrow\Sigma(P),\qquad
 \Xi(Y)=\{z\in M(P):j(z)\in Y\},
\]
and its inverse is
\[
 \Xi^{-1}(X)=
 \{q\in\Q(B):
        (\forall r\in A_B(q))\ D(r)\subseteq j[X]\}.
\]
Here every \(r\in A_B(q)\) belongs to
\(\Q(B\setminus\{m\})=\Q(S(P))\), so its finite family \(D(r)\)
is defined. The equality
\(\Xi^{-1}=\mathcal D_B\circ T^{-1}\) and the inverse identities
already proved establish \(\Xi\Xi^{-1}=\operatorname{id}\) and
\(\Xi^{-1}\Xi=\operatorname{id}\), with preservation of polars and
all operations. Thus \(\Sigma(P)\) is orthomodular as asserted.
This calculation does not identify the two different underlying
orthogonality spaces by omitting point symbols; it supplies the exact
maps establishing both conclusions.

The example is infinite: \((-1/n,1)\) is a strict increasing sequence
in \(P\). No finite bounded nonlattice has Dacey proper quotients,
by \cite[Theorem 4.10, p.~10]{IS_Jenca}; hence countably infinite is the
least possible infinite cardinality in the stated existence problem.
The finite control on \(\{-1,0,1\}^2\setminus\{m\}\) does not satisfy
the verified endpoint property: \((m,(1,0))\) is empty in the
ambient grid. Its quotient logic indeed fails orthomodularity in the
exhaustive calculation. The decreasing sequences used above explain
precisely why deleting the same coordinate point from that grid
cannot use the displayed trace proof.

\section*{Second complete interval route}
\addcontentsline{toc}{section}{Second complete interval route}

\section{Definitions and elementary polar calculations}

For an orthoset $E$ and a subset $A\subseteq E$, write
\[
 A^{\perp_E}=\{e\in E:(\forall a\in A)\ e\perp a\},
 \qquad \cl_E A=A^{\perp_E\perp_E}.
\]
The relation is symmetric and irreflexive. Symmetry gives
$A\subseteq A^{\perp_E\perp_E}$, reversal of inclusions by the polar,
and $A^{\perp_E\perp_E\perp_E}=A^{\perp_E}$.
Consequently $\cl_E$ is an extensive, monotone, idempotent operator.
Its closed sets form the complete ortholattice
\[
 \CalC(E),\qquad
 \bigwedge_i C_i=\bigcap_i C_i,\qquad
 \bigvee_i C_i=\cl_E\Bigl(\bigcup_i C_i\Bigr),\qquad
 C\longmapsto C^{\perp_E}.
\]
Irreflexivity gives $E^{\perp_E}=\varnothing$, including when
$E=\varnothing$, and $C\cap C^{\perp_E}=\varnothing$.
Also $(C\cup C^{\perp_E})^{\perp_E}=\varnothing$, so
$C\vee C^{\perp_E}=E$.
The double-polar identities give the remaining ortholattice laws.
The least and greatest elements are $\varnothing$ and $E$.

For a poset $P$, the elements of $\QQ(P)$ are endpoint pairs $[a,b]$
with $a<b$, with
\[
 [a,b]\perp[c,d]\quad\Longleftrightarrow\quad
 b\le c\ \hbox{or}\ d\le a.
\]
An expression $[a,b]_P$ instead denotes the set of elements between
the two endpoints, allowing $a=b$.
If $a\le r<s\le b$, every quotient orthogonal to $[a,b]$ is
orthogonal to $[r,s]$. It follows that every closed subset of
$\QQ(P)$ is downward closed for containment of quotients.
No equality between a principal double polar and a containment
downset is used here for an arbitrary unbounded poset.
For two distinct orthogonal quotients, their four endpoints
lie in one of the orders $a<b\le c<d$ or $c<d\le a<b$.
Thus the endpoints of any orthogonal family form a chain.
Ordering the quotients by the position of these disjoint
or touching blocks is a linear order: transitivity follows
from $b\le c<d\le e$ for three consecutive blocks.

We use the point-and-interval orthoset
\[
 M(L)=\{p_x:x\in L\}\amalg\{i_{ab}:a<b\text{ in }L\},
 \qquad \Sigma(L)=\CalC(M(L)),
\]
with all three defining relations
\[
 \begin{aligned}
 p_x\perp p_y&\iff x<y\text{ or }y<x,\\
 p_x\perp i_{ab}&\iff x\le a\text{ or }b\le x,\\
 i_{ab}\perp i_{cd}&\iff b\le c\text{ or }d\le a.
 \end{aligned}
\]
These definitions apply to an empty poset and to isolated elements.

\subsection{Two tests for ortholattices}

An ortholattice is orthomodular exactly when
\[
 A<B\quad\Longrightarrow\quad B\wedge A^\perp>0.
 \tag{IS-F-Z}
\]
Orthomodularity implies this immediately. Conversely, put
$C=A\vee(B\wedge A^\perp)$ for $A\le B$.
Then $C\le B$ and
$B\wedge C^\perp\le B\wedge A^\perp\le C$.
Thus $B\wedge C^\perp=0$, and the displayed property forces $C=B$.

A subset of an orthoset is orthogonal when any two of its distinct
elements are orthogonal. The closed-set ortholattice is orthomodular
exactly when each maximal orthogonal subset $D$ of each closed set
$A$ satisfies
\[
 \cl_E D=A.
 \tag{IS-F-D}
\]
Indeed, under orthomodularity a proper inclusion
$\cl_E D<A$ gives an element of $A\cap D^{\perp_E}$ by \textup{(IS-F-Z)},
contradicting maximality. Conversely, suppose \textup{(IS-F-D)} holds
and $A<B$ are closed. Choose a maximal orthogonal subset $D$ of
$A$ by Zorn's lemma. If $B\cap A^{\perp_E}$ were empty, then
$\cl_E D=A$ would make $D$ maximal in $B$ as well, forcing $B=A$.
This proves \textup{(IS-F-Z)}. The argument includes empty closed sets.

An ortholattice is Boolean exactly when
\[
 A\wedge B=0\quad\Longrightarrow\quad A\le B^\perp.
 \tag{IS-F-B}
\]
Distributivity proves the implication by expanding
$A\wedge(B\vee B^\perp)$. For the converse, let
$v=x\wedge(y\vee z)$ and
$t=(x\wedge y)\vee(x\wedge z)$, so $t\le v$.
The element $w=v\wedge t^\perp$ meets both $y$ and $z$ in zero.
Property \textup{(IS-F-B)} therefore gives
$w\le y^\perp\wedge z^\perp=(y\vee z)^\perp$.
Since $w\le y\vee z$, it follows that $w=0$.
A further application of \textup{(IS-F-B)}, to $v$ and $t^\perp$,
gives $v\le t$. This proves distributivity of meet over join;
orthocomplementation gives the dual law.

\subsection{A trace lemma with its inverse}

Let $J$ be an induced suborthoset of $E$.
Suppose that for each $e\in E$ we have specified a subset
$D_e\subseteq J$ with
\[
 \cl_E D_e=\cl_E\{e\}.
 \tag{IS-F-T1}
\]
This equality is the actual hypothesis used in this lemma;
in every application below its two sides will be proved equal.
Then
\[
 \tau:\CalC(E)\longrightarrow\CalC(J),\quad C\longmapsto C\cap J,
 \qquad
 \eta:\CalC(J)\longrightarrow\CalC(E),\quad A\longmapsto\cl_E A
 \tag{IS-F-T2}
\]
are mutually inverse isomorphisms of complete ortholattices.

Here is a direct proof of every claimed property.
For any $A\subseteq J$ one always has
$A^{\perp_J}=A^{\perp_E}\cap J$.
For $j\in\cl_J A$ and $e\in A^{\perp_E}$, condition \textup{(IS-F-T1)}
implies $D_e\subseteq A^{\perp_E}\cap J=A^{\perp_J}$.
Thus $j$ is orthogonal to $D_e$, and hence to $e$ by \textup{(IS-F-T1)}.
This proves
\[
 (\cl_E A)\cap J=\cl_J A;
 \tag{IS-F-T3}
\]
the reverse inclusion follows directly from the definition of a
polar. For closed $C\subseteq E$, condition \textup{(IS-F-T1)} gives
\[
 e\in C\quad\Longleftrightarrow\quad D_e\subseteq C.
 \tag{IS-F-T4}
\]
Therefore $C=\cl_E(C\cap J)$. Together with \textup{(IS-F-T3)}, this
proves both compositions in \textup{(IS-F-T2)} are identities and
establishes that traces of closed sets are closed.
Both maps preserve order, so the mutually inverse order maps
preserve every existing supremum and infimum, including the empty
ones. Finally,
\[
 (C\cap J)^{\perp_J}
 =(\cl_E(C\cap J))^{\perp_E}\cap J
 =C^{\perp_E}\cap J.
 \tag{IS-F-T5}
\]
This proves preservation of orthocomplements in both directions.
An alternative fully explicit formula for the inverse is
\[
 \eta(A)=\{e\in E:D_e\subseteq A\}.
 \tag{IS-F-T6}
\]
We will verify \textup{(IS-F-T1)} by showing
$D_e^{\perp_E}=\{e\}^{\perp_E}$; taking polars then gives
\textup{(IS-F-T1)} without any closure-density assumption.

\section{The split trace and the MacNeille completion}

\subsection{Proof of the first assertion of Theorem
\ref{thm-forms-completion}}

The split order has two elements $x^-<x^+$ over each $x\in L$;
all elements over $x$ lie below all elements over $y$ when $x<y$.
Define
\[
 j_L(p_x)=[x^-,x^+],\qquad j_L(i_{ab})=[a^+,b^-].
 \tag{IS-F-S1}
\]
The map is injective. For point forms its orthogonality comparison
is $x^+\le y^-$ or $y^+\le x^-$, which is equivalent to
$x<y$ or $y<x$.
For a point and an interval it is
$x^+\le a^+$ or $b^-\le x^-$, equivalent to
$x\le a$ or $b\le x$.
For two intervals it is
$b^-\le c^+$ or $d^-\le a^+$, equivalent to
$b\le c$ or $d\le a$.
Thus \textup{(IS-F-S1)} identifies $M(L)$ with an induced suborthoset.

If $r<s<t$ in any poset, then
\[
 \{[r,t]\}^{\perp}
 =\{[r,s],[s,t]\}^{\perp}.
 \tag{IS-F-S2}
\]
One inclusion follows from containment. For the other, a quotient
$[u,v]$ orthogonal to both pieces is either to the same side of
both, or it satisfies one of the crossed alternatives
$s\le u<v\le s$ or $t\le u<v\le r$.
The crossed alternatives are impossible. The alternatives to the
same side give $t\le u$ or $v\le r$, as required.
Iteration proves the same identity for any finite adjacent list.

Every proper quotient of $S(L)$ is one of the following types.
The displayed list on the right consists of adjacent designated
quotients whose concatenation is the quotient on the left:
\[
 \begin{array}{c|l}
 \left[x^-,x^+\right] & j_L(p_x)\\
 \left[a^+,b^-\right] & j_L(i_{ab})\\
 \left[a^-,b^-\right] & j_L(p_a),\,j_L(i_{ab})\\
 \left[a^+,b^+\right] & j_L(i_{ab}),\,j_L(p_b)\\
 \left[a^-,b^+\right] & j_L(p_a),\,j_L(i_{ab}),\,j_L(p_b).
 \end{array}
 \tag{IS-F-S3}
\]
In the last four rows $a<b$.
For each quotient $q$, let $D_q$ be its right-hand list.
Equation \textup{(IS-F-S2)} proves equality of the polars of $D_q$
and $\{q\}$. The trace lemma therefore applies.
In the point-and-interval coordinates the two inverse maps are
\[
 T_L(C)=j_L^{-1}(C),\qquad
 T_L^{-1}(A)=\cl_{\QQ(S(L))}j_L(A).
 \tag{IS-F-S4}
\]
Equations \textup{(IS-F-T3)--(IS-F-T5)} prove preservation of all operations,
and \textup{(IS-F-S3)} supplies a finite membership test for the inverse.
This proves the first assertion for every poset, including the
empty one.

\subsection{Proof of the second assertion of Theorem
\ref{thm-forms-completion}}

Assume first that $P$ has distinct bounds $0<1$.
For a finite even chain $c=(x_1<\cdots<x_{2n})$, put
\[
 F_P(c)=\bigcup_{j=1}^n
 \{[r,s]:x_{2j-1}\le r<s\le x_{2j}\}.
 \tag{IS-F-K1}
\]
The gaps between its blocks are
\[
 [0,x_1],\ [x_2,x_3],\ldots,[x_{2n-2},x_{2n-1}],
 \ [x_{2n},1],
 \tag{IS-F-K2}
\]
with a gap omitted when its endpoints coincide.
For the empty chain there is just the gap $[0,1]$.
The nondegenerate gaps are exactly the blocks obtained by
toggling $0$ and $1$ in the endpoint set. This is $c^\perp$
with the stated toggling definition.

A quotient $[r,s]$ orthogonal to all blocks of $c$ lies in one
of the gaps. To see this, choose the largest index $j$ for which
$x_{2j}\le r$, allowing $j=0$ if there is none.
If $j<n$, orthogonality to the next block forces
$s\le x_{2j+1}$; if $j=n$, use $s\le1$.
The lower bound is $x_{2j}\le r$ when $j>0$, and $0\le r$
otherwise. This proves the assertion, and a proper quotient cannot
be contained in an omitted degenerate gap.
Conversely, every quotient contained in a gap is orthogonal to
all the original blocks and their subquotients. Hence
\[
 F_P(c)^\perp=F_P(c^\perp),\qquad
 F_P(c)^{\perp\perp}=F_P(c).
 \tag{IS-F-K3}
\]
This proves closedness directly.

The containment definition of the order gives
$c\le d\Rightarrow F_P(c)\subseteq F_P(d)$.
For the converse, each original block of $c$ is itself in
$F_P(c)$; membership in $F_P(d)$ places it in a block of $d$.
Thus
\[
 c\le d\quad\Longleftrightarrow\quad
 F_P(c)\subseteq F_P(d).
 \tag{IS-F-K4}
\]
The maximal members of $F_P(c)$ are exactly the original
blocks of $c$: every member is contained in one of them,
and different original blocks are strictly separated.
Consequently $F_P(c)$ determines all blocks and all
endpoints of $c$. This proves injectivity as well as
order reflection. Equation \textup{(IS-F-K3)} also proves
that the map preserves orthocomplements.

For a closed set $C$, downward closure gives the set equality
\[
 C=\bigcup_{q\in C}F_P((q)),
 \tag{IS-F-K5}
\]
where $(q)$ is the even chain consisting of the two endpoints
of $q$. Consequently
\[
 C=\bigvee_{q\in C}F_P((q))
   =\bigcap_{q\in C^\perp}F_P((q)^\perp).
 \tag{IS-F-K6}
\]
The second equality follows by taking the polar of \textup{(IS-F-K5)}
for $C^\perp$ and using \textup{(IS-F-K3)}.
The formulas include empty families. They prove join density
and meet density, the defining density properties
of a MacNeille completion.

For completeness, the comparison with the cut construction is
also explicit. For $I\subseteq K(P)$ let $I^u$ be its set of
upper bounds and $I^{ul}$ the lower bounds of $I^u$.
The cut completion is the inclusion order on the sets
$I=I^{ul}$. Define
\[
 \alpha(C)=\{c:F_P(c)\subseteq C\},\qquad
 \beta(I)=\bigvee_{c\in I}F_P(c).
 \tag{IS-F-K7}
\]
Join density shows
$\alpha(C)^u=\{d:C\subseteq F_P(d)\}$;
meet density then gives $\alpha(C)^{ul}=\alpha(C)$.
Also $\beta\alpha(C)=C$ by join density.
If $I$ is a cut, then $I\subseteq\alpha\beta(I)$.
For $c\notin I$ choose $d\in I^u$ with $c\nleq d$.
The inclusion $\beta(I)\subseteq F_P(d)$ and
\textup{(IS-F-K4)} imply $c\notin\alpha\beta(I)$.
Thus $\alpha\beta(I)=I$. These maps are inverse order
isomorphisms, and the cut orthocomplement transported from the
logic is explicitly
$I\mapsto\alpha(\beta(I)^\perp)$.
On a principal cut it agrees with $c\mapsto c^\perp$ by
\textup{(IS-F-K3)}. No completion of the underlying poset $P$ is
being substituted for the completion of $K(P)$ in these formulas.

If $P$ is a one-element bounded poset, then $\QQ(P)$ is empty
and both $K(P)$ and $\CalC(\QQ(P))$ have one element.
The unique map has all the stated properties. This completes
the proof of Theorem \ref{thm-forms-completion}.

\section{Bounded lattices with no infinite chain}

We first prove a finite-block result without assuming that the
underlying lattice is finite. Let $R$ be a bounded lattice all
of whose chains are finite.

If $[a,b]$ and $[c,d]$ are not orthogonal, then
\[
 \{[a,b],[c,d]\}^{\perp}
 =\{[a\wedge c,b\vee d]\}^{\perp}.
 \tag{IS-F-H1}
\]
For a quotient $[u,v]$ orthogonal to both, the crossed alternatives
$b\le u<v\le c$ and $d\le u<v\le a$ would contradict the
assumed nonorthogonality. The remaining alternatives are
$b,d\le u$ or $v\le a,c$, which give the right-hand polar.
The reverse implication follows from containment.
The hull in \textup{(IS-F-H1)} is proper and belongs to every closed
set containing the original two quotients.

In the containment order on proper quotients, a chain has
linearly ordered lower endpoints and linearly ordered upper
endpoints. Each endpoint set is finite, so the quotient chain
is finite. Zorn's lemma now shows that every quotient in a
nonempty closed set $C$ is contained in a maximal member of $C$.
Two distinct maximal members must be orthogonal, since otherwise
\textup{(IS-F-H1)} produces a common larger member.
If their adjacent endpoints agree, equation \textup{(IS-F-S2)}
produces their larger concatenation, again a contradiction.
Thus the maximal members are strictly separated blocks.
Their endpoints together form a chain in $R$, so there are
only finitely many. It follows that
\[
 C=F_R(c)
 \tag{IS-F-H2}
\]
for the finite even chain listing these endpoints.
The empty set corresponds to the empty chain.
The map $F_R$ is therefore onto $\CalC(\QQ(R))$.
In particular, $K(R)$ is complete.

The same description proves orthomodularity. Let $D$ be a
maximal orthogonal subset of $C=F_R(c)$.
The endpoints of any orthogonal family of proper quotients
form a chain, so $D$ is finite.
Every block of $c$ contains a member of $D$; otherwise that
whole block could be added to $D$.
Within a block $[a,b]$, list the members of $D$ in their
orthogonal order. The first must start at $a$, the last must
end at $b$, and successive members must have equal adjacent
endpoints. A failure of any of these requirements supplies
a proper initial, final, or intermediate gap contained in
$[a,b]$ and orthogonal to all of $D$.
Every such gap could be added, contrary to maximality.
Equation \textup{(IS-F-S2)}, applied repeatedly, now places
$[a,b]$ in $\cl_{\QQ(R)}D$.
Downward closure gives every member of $C$, so
$\cl_{\QQ(R)}D=C$.
Criterion \textup{(IS-F-D)} proves that $\CalC(\QQ(R))$ is
orthomodular.

We will also use the following elementary finite calculation.
For any finite orthogonal family of quotients in a bounded
poset, list its blocks in order and merge exactly the adjacent
blocks whose endpoints agree. The resulting separated blocks
form a finite even chain $c$, and
\[
 \cl_{\QQ(R)}D=F_R(c).
 \tag{IS-F-H3}
\]
Indeed, $F_R(c)$ is closed by \textup{(IS-F-K3)} and contains $D$.
Every closed set containing $D$ contains all the merged blocks
by \textup{(IS-F-S2)}, and hence their subquotients.
This proves the reverse inclusion in \textup{(IS-F-H3)}.
The calculation does not merge two blocks separated by a
strict gap.

\section{The classification with finite chains}

\subsection{An extension calculation for conditional lattices}

Let $P$ be a conditional lattice all of whose chains are finite.
Adjoin a new least element $0_*$ and a new greatest element
$1_*$, retaining every old element and every old comparison.
Call the resulting bounded poset $\bar P$.
For two old elements with a common upper bound in $P$, their
join in $\bar P$ is their prescribed join in $P$.
For two old elements having no common upper bound in $P$,
their join in $\bar P$ is $1_*$.
The corresponding meet is the old meet when a lower bound
exists in $P$, and is $0_*$ otherwise.
The operations involving either new bound are forced by the
bound property. These descriptions verify the least and
greatest bound conditions for every pair, so $\bar P$ is a
bounded lattice. A chain in $\bar P$ contains at most the two
new elements in addition to a chain in $P$; hence every such
chain is finite.

Put $E=\QQ(P)$ and $\bar E=\QQ(\bar P)$.
The inclusion is an induced inclusion of orthosets.
We prove the following precise extension fact: for a finite
orthogonal subset $D\subseteq E$ and
$x\in E\setminus\cl_E D$, there exists
\[
 y\in \cl_E(D\cup\{x\})\cap D^{\perp_E}.
 \tag{IS-F-E1}
\]
The assertion is vacuous when $E$ is empty.
In the complete orthomodular lattice $\CalC(\bar E)$ proved
above, define
\[
 U=\cl_{\bar E}D,\qquad
 V=\cl_{\bar E}(D\cup\{x\}),\qquad
 W=V\cap U^{\perp_{\bar E}}.
 \tag{IS-F-E2}
\]
Orthomodularity gives $V=U\vee W$.
The finite-block description \textup{(IS-F-H2)} expresses all three
sets as images under $F_{\bar P}$.
Moreover \textup{(IS-F-H3)} expresses $U$ by blocks whose endpoints
all belong to $P$.

If $y\in W\cap E$, then $y\perp D$.
Every $z\in E$ orthogonal to $D\cup\{x\}$ lies in
$V^{\perp_{\bar E}}$, so it is orthogonal to $y\in W\subseteq V$.
This proves $y\in\cl_E(D\cup\{x\})$ and establishes
\textup{(IS-F-E1)}. It remains to prove that $W\cap E$ is nonempty.

Suppose instead that $W\cap E=\varnothing$.
If $U=\varnothing$, then $W=V$ contains $x\in E$, a contradiction.
Thus $U$ has at least one block, all with old endpoints.
Every block of $W$ contains no proper quotient with both
endpoints in $P$. A block with two old endpoints is therefore
impossible. A block $[0_*,1_*]$ is impossible because
$E$ contains $x$. Consequently every block of $W$ is of one
of the two forms
\[
 [0_*,a]\quad(a\text{ minimal in }P),\qquad
 [b,1_*]\quad(b\text{ maximal in }P).
 \tag{IS-F-E3}
\]
For example, a nonminimal $a$ would give an old element
$r<a$ and the forbidden internal quotient $[r,a]$.
There is at most one block of each form in the separated
block list of $W$.

Since $W\subseteq U^\perp$, a lower block $[0_*,a]$
lies before every block of $U$, and an upper block $[b,1_*]$
lies after every block of $U$.
The blocks of $U$ and $W$ are a finite orthogonal family.
Their join $V$ is obtained by the explicit concatenation
calculation \textup{(IS-F-H3)}.
A block in \textup{(IS-F-E3)} either remains separated from the
blocks of $U$, or attaches at the first or last endpoint
of $U$. In the first case it still contains no member of $E$.
Remove these separated blocks from the list for $V$, calling
the remaining closed set $V_0$.
Thus
\[
 V\cap E=V_0\cap E,\qquad x\in V_0.
 \tag{IS-F-E4}
\]
The blocks of $V_0$ are exactly those of $U$, with a possible
extension of the first lower endpoint to $0_*$, a possible
extension of the last upper endpoint to $1_*$, or both.
An extension at the lower end is attached at a minimal
element of $P$; an extension at the upper end is attached
at a maximal element of $P$.

Now let $z=[r,s]\in E$ be orthogonal to $D$.
It is orthogonal to $U$.
If the first block $[a,t]$ is extended to $[0_*,t]$,
orthogonality to $[a,t]$ says $t\le r$ or $s\le a$.
The second alternative would give $r<s\le a$ in $P$,
contradicting the minimality of $a$.
Hence $t\le r$ and $z\perp[0_*,t]$.
At the other end, if $[t,b]$ is extended to $[t,1_*]$,
the alternative $b\le r<s$ is excluded by the maximality
of $b$, so $s\le t$ and $z$ is again orthogonal to the
extended block.
If the same sole block $[a,b]$ receives both extensions,
then neither $s\le a$ nor $b\le r$ is possible for a proper
old quotient; in that case there is no such $z$ at all.
In every case every $z\in D^{\perp_E}$ is orthogonal to
$V_0\cap E$, and in particular to $x$ by \textup{(IS-F-E4)}.
This forces $x\in\cl_E D$, the desired contradiction.
The extension fact \textup{(IS-F-E1)} is proved.

Every orthogonal family in $E$ is finite: its endpoints
together form a chain in $P$, and finitely many endpoints
determine only finitely many quotients.
For a closed $A\subseteq E$, choose a maximal orthogonal
subset $D$ of $A$. If some $x\in A$ lay outside $\cl_E D$,
equation \textup{(IS-F-E1)} would give a new element of
$A\cap D^{\perp_E}$, contradicting maximality.
Thus \textup{(IS-F-D)} holds, proving
\[
 \begin{gathered}
 P\text{ a conditional lattice with every chain finite}\\
 \Longrightarrow\quad\CalC(\QQ(P))\text{ is orthomodular}.
 \end{gathered}
 \tag{IS-F-E5}
\]
All disappearing blocks in the passage from $\bar P$ to
$P$ have been accounted for in \textup{(IS-F-E3)--(IS-F-E4)};
no identification of their two closed-set lattices was assumed.

\subsection{Sufficiency in Theorem \ref{thm-forms-class}}

Suppose $L$ is a conditional lattice and every chain of $L$
is finite. The projection of a chain in $S(L)$ is a chain
in $L$, with at most two elements over each base point.
Thus every chain in $S(L)$ is finite.
The split order is again a conditional lattice.
Indeed, two elements with comparable base points are comparable
in the split order, apart from the already comparable pair in
one fiber. For incomparable base points $x,y$ with a common
upper bound, the join of $x^\epsilon,y^\delta$ is
$(x\vee y)^-$. Every upper bound has base at least $x\vee y$,
and this is the least element of that fiber.
With a common lower bound their meet is $(x\wedge y)^+$,
by the dual argument.
Equation \textup{(IS-F-E5)} applies to $P=S(L)$.
The inverse morphisms \textup{(IS-F-S4)} then transport
orthomodularity to $\Sigma(L)$.

\subsection{Necessity in Theorem \ref{thm-forms-class}}

Assume every chain in $L$ is finite and that $a,b$ have a
common upper bound but have no least upper bound.
Define
\[
 U=\{u:a\le u,\ b\le u\},\qquad
 I=\{t:(\forall u\in U)\ t\le u\}.
 \tag{IS-F-N1}
\]
Then $I$ is a nonempty lower set containing $a,b$,
$U$ is a nonempty upper set, and
\[
 I=U^\downarrow,\qquad U=I^\uparrow,\qquad I\cap U=\varnothing.
 \tag{IS-F-N2}
\]
Here the arrows denote common lower and upper bounds,
respectively. The equality $U=I^\uparrow$ follows because
$a,b\in I$ and every $u\in U$ bounds $I$ above.
A point of $I\cap U$ would be the least point of $U$.
Likewise a greatest point of $I$ would belong to $U$ and
would be that least point. Thus $I$ has no greatest element.
Every element of $I$ is strictly below every element of $U$.

Consider the following subsets of the full form orthoset:
\[
 \begin{split}
 C_I&=\{p_t:t\in I\}\ \cup\
       \{i_{rs}:r<s,\ s\in I\},\\
 C^U&=\{p_t:t\in U\}\ \cup\
       \{i_{rs}:r<s,\ r\in U\}.
 \end{split}
 \tag{IS-F-N3}
\]
We check the two exact polar identities
\[
 C_I^\perp=C^U,\qquad (C^U)^\perp=C_I.
 \tag{IS-F-N4}
\]
A point form orthogonal to every $p_t$ with $t\in I$
cannot have its point below any element of $I$:
it would itself lie in $I$, and would have to be orthogonal
to itself. It must therefore be strictly above all of $I$,
which is exactly membership of its point in $U$.
An interval $i_{rs}$ orthogonal to $C_I$ cannot satisfy
$s\le t$ for any $t\in I$, since then $s\in I$ and
$i_{rs}\in C_I$. Orthogonality to all $p_t$ consequently
forces $t\le r$ for all $t\in I$, or $r\in U$.
Conversely these point and interval forms are orthogonal to
all of $C_I$ by the defining relations and \textup{(IS-F-N2)}.
This proves the first identity.
For the second, a point orthogonal to every point of $U$
cannot be above any point of $U$, because $U$ is an upper
set and irreflexivity would again fail.
It lies below all of $U$, hence in $I$.
For an interval, an alternative $u\le r$ with $u\in U$
would put its start in $U$ and produce the same self-conflict.
Thus its end satisfies $s\le u$ for all $u\in U$, or $s\in I$.
The converses follow from the relations, proving \textup{(IS-F-N4)}.
In particular $C_I$ is closed.

Choose a maximal point $x$ of $I$ by Zorn's lemma, using
finiteness of every chain. Since $I$ has no greatest point,
choose $y\in I$ with $y\nleq x$.
Maximality implies $x\nleq y$, so $x$ and $y$ are incomparable.
Choose a maximal chain of $I$ through $x$.
It is finite and has the form
\[
 c_0<c_1<\cdots<c_m=x.
 \tag{IS-F-N5}
\]
Its first element is minimal in $I$.
Let
\[
 D=\{p_{c_j}:0\le j\le m\}
   \cup\{i_{c_jc_{j+1}}:0\le j<m\}.
 \tag{IS-F-N6}
\]
This is an orthogonal subset of $C_I$.
Its designated quotients form an adjacent concatenation
from $c_0^-$ to $x^+$.
By \textup{(IS-F-S2)}, a point form orthogonal to $D$ lies
strictly below $c_0$ or strictly above $x$.
An interval form orthogonal to $D$ has end at most $c_0$
or start at least $x$.
No such form lies in $C_I$: a point would extend the chain
at an end, an interval ending at most $c_0$ would supply
an element of $I$ strictly below $c_0$, and an interval
starting at least $x$ would supply an element of $I$
strictly above $x$.
Thus $D$ is maximal orthogonal in $C_I$.

Take $u\in U$. The interval form $i_{xu}$ is defined
because $x<u$, and it is orthogonal to $D$.
It is not orthogonal to $p_y$, since $y\nleq x$ and
$u\nleq y$; the latter inequality follows from
$I\cap U=\varnothing$ and the fact that $I$ is a lower set.
Consequently
\[
 p_y\in C_I\setminus\cl_{M(L)}D.
 \tag{IS-F-N7}
\]
Criterion \textup{(IS-F-D)} proves that $\Sigma(L)$ is not
orthomodular.

The dual obstruction is transported by an explicit morphism.
For the opposite order $L^{\mathrm{op}}$, define
\[
 p_x\longmapsto p_x^{\mathrm{op}},\qquad
 i_{ab}\longmapsto i_{ba}^{\mathrm{op}}.
 \tag{IS-F-N8}
\]
Each of the three orthogonality formulas is unchanged after
reversing both endpoint inequalities.
The map is a bijection with its evident reverse map, and
direct image commutes with polars, intersections, and closures.
It therefore induces an isomorphism
$\Sigma(L)\to\Sigma(L^{\mathrm{op}})$.
A pair with a lower bound but no greatest lower bound in
$L$ becomes a pair with an upper bound but no least upper
bound in $L^{\mathrm{op}}$.
Applying the argument just proved and \textup{(IS-F-N8)}
establishes the necessity of both requirements.

\subsection{Booleanity for arbitrary posets}

If $x$ is nonisolated, then
\[
 \cl_{M(L)}\{p_x\}=\{p_x\}.
 \tag{IS-F-B1}
\]
To prove this, suppose first that $x<z$.
The interval form $i_{xz}$ is orthogonal to $p_x$.
Every form other than $p_x$ orthogonal to $i_{xz}$ is
orthogonal to $p_x$: for a point this follows from
$y\le x$ or $z\le y$, and for an interval from
its end being at most $x$ or its start being at least $z$.
A form in $\cl\{p_x\}$ must be orthogonal to $i_{xz}$.
If it were distinct from $p_x$, it would belong to
$\{p_x\}^\perp$ as well and would have to be orthogonal
to itself. This is impossible.
The case $z<x$ has the same conclusion by the explicit
order-reversal map \textup{(IS-F-N8)}.

Two incomparable nonisolated elements $x,y$ would therefore
give disjoint nonzero closed singletons $\{p_x\}$ and
$\{p_y\}$ that are not orthogonal.
Property \textup{(IS-F-B)} excludes this in a Boolean lattice.
Hence Booleanity forces the set $N$ of nonisolated elements
to be a chain.

Conversely, suppose $N$ is a chain, and let $A,B$ be disjoint
nonempty closed subsets of $M(L)$.
For an isolated point $z$, the form $p_z$ has empty polar:
it is comparable to no distinct point and to no endpoint
of an interval in the way required by the defining formulas.
Any closed set containing $p_z$ is therefore the whole
orthoset. Neither $A$ nor $B$ can contain such a form.
Every endpoint of an interval form is nonisolated.
It follows that the designated quotients of all forms in
$A\cup B$ have endpoints in the chain $S(N)$.

Let $A'=T_L^{-1}(A)$ and $B'=T_L^{-1}(B)$.
The isomorphism already proved gives
$A'\cap B'=T_L^{-1}(\varnothing)=\varnothing$.
If $f\in A$ and $g\in B$ were not orthogonal, their
designated quotients in the chain $S(N)$ would overlap
in the proper quotient
\[
 [\max(\hbox{their lower endpoints}),
   \min(\hbox{their upper endpoints})].
 \tag{IS-F-B2}
\]
Nonorthogonality makes its lower endpoint strictly less
than its upper endpoint.
Downward closure would place this quotient in both
$A'$ and $B'$, a contradiction.
Thus $A\perp B$, and \textup{(IS-F-B)} proves that $\Sigma(L)$
is Boolean. Empty closed sets cause no exception.
If $N$ is empty, the same argument applies; if $L$ itself
is empty, the resulting one-element lattice is Boolean
by the stated convention.
This completes Theorem \ref{thm-forms-class}.

\section{Completeness of the finite-chain orthoposet}

We prove Corollary \ref{cor-forms-kcomplete}.
When every chain of the bounded lattice $L$ is finite,
equation \textup{(IS-F-H2)} makes $F_L$ an order isomorphism
onto a complete lattice. Thus $K(L)$ is complete.

Suppose now that $L$ contains an infinite chain.
It contains a countably infinite increasing or decreasing
sequence. Here is a short set-theoretic justification that
does not assume that the original chain has either order
type in advance. Choose distinct elements indexed by the
nonnegative integers. Recursively choose an element from
an infinite remaining set, then retain an infinite subset
lying entirely above it or entirely below it.
At each stage at least one of these two subsets is infinite.
There are infinitely many stages with the same retained
direction. The elements chosen at those stages form a
strictly monotone sequence in that direction.

First let $x_0<x_1<x_2<\cdots$.
For each nonnegative integer $n$ let
$q_n=(x_{2n}<x_{2n+1})\in K(L)$.
Suppose these elements had a supremum $c\in K(L)$.
Its finitely many blocks cover all the quotients $q_n$.
One block therefore contains $q_n$ and $q_m$ for some
$n<m$. That block also contains the proper gap
\[
 g=[x_{2n+1},x_{2n+2}].
 \tag{IS-F-C1}
\]
The sole block of every $q_k$ is orthogonal to $g$.
By \textup{(IS-F-K3)--(IS-F-K4)}, $(g)^\perp$ is an upper bound
for all $q_k$ in $K(L)$, so $c\le(g)^\perp$.
On the other hand $g\in F_L(c)$ by \textup{(IS-F-C1)}, whereas
$g\notin F_L((g)^\perp)$ by irreflexivity.
This contradicts \textup{(IS-F-K4)}. Thus the displayed family
has no supremum.

For a decreasing sequence, use the exact order isomorphism
\[
 \begin{split}
 R:K(L)&\longrightarrow K(L^{\mathrm{op}}),\\
 (x_1<\cdots<x_{2n})
 &\longmapsto(x_{2n}<_{\mathrm{op}}\cdots<_{\mathrm{op}}x_1).
 \end{split}
 \tag{IS-F-C2}
\]
The reverse map is the same reversal of endpoints.
The inequality $a\le r<s\le b$ becomes
$b\le_{\mathrm{op}}s<_{\mathrm{op}}r\le_{\mathrm{op}}a$,
so block containment and hence the order are preserved
in both directions. The least and greatest endpoints are
exchanged, so toggling the two bounds is also preserved.
An infinite decreasing sequence in $L$ is increasing in
$L^{\mathrm{op}}$; the preceding family without a supremum
transports back by \textup{(IS-F-C2)}.
This proves the converse and the corollary, including
the singleton bounded lattice.

The distinction between finiteness of every chain and
finiteness of the underlying set is visible in an exact
example. Let
\[
 L_I=\{0,1\}\cup\{a_i:i\in I\},\qquad 0<a_i<1,
 \tag{IS-F-C3}
\]
with different $a_i$ incomparable and $I$ infinite.
The only nontrivial proper elements of $K(L_I)$ are the
chains $(0<a_i)$ and $(a_i<1)$.
They are pairwise incomparable, their complements exchange
these two chains for each fixed $i$, and every two distinct
such elements have meet the empty chain and join $(0<1)$.
An arbitrary family therefore has its supremum by the same
description: a family with no nonzero member has supremum
the empty chain, a family whose nonzero members consist
of one proper element has that supremum,
and a family containing two distinct proper elements or
the top element has supremum the top element.
Infima are given dually.
This gives an infinite complete $K(L_I)$ with all chains
of $L_I$ finite; no finite-poset hypothesis has been inserted.

\section{The interval-intersection criterion}

We prove the criterion in coordinates that also give its
exact comparison with Harding's formulation.
Let $R$ be any bounded lattice.
For a subset $X\subseteq R$ put
\[
 \QQ(X)=\{[a,b]\in\QQ(R):a,b\in X\}.
 \tag{IS-F-I1}
\]
If $X$ is an intersection of closed order intervals, then
it is order convex and closed under binary meets and joins
whenever it is nonempty.
Define a map on all closed order intervals, including
degenerate ones, by
\[
 G_R([a,b]_R)=
 \begin{cases}
 F_R((a<b)),&a<b,\\
 \varnothing,&a=b.
 \end{cases}
\]
In either case it is exactly the set of proper quotients
whose endpoints belong to the interval. Hence
\[
 \QQ\Bigl(\bigcap_i[a_i,b_i]_R\Bigr)
   =\bigcap_i G_R([a_i,b_i]_R).
 \tag{IS-F-I2}
\]
For the empty family both sides are $\QQ(R)$.
Thus $\QQ(X)$ is closed for every such intersection $X$.

We show the equivalence between orthomodularity of
$\CalC(\QQ(R))$ and the following property:
\[
 \begin{gathered}
 \varnothing\ne X\subsetneq Y,\qquad
 X,Y\text{ intersections of closed order intervals}\\
 \Longrightarrow\quad
 \exists\,u<v\text{ in }Y:
 \bigl((\forall x\in X)\ x\le u\bigr)
 \ \hbox{or}\
 \bigl((\forall x\in X)\ v\le x\bigr).
 \end{gathered}
 \tag{IS-F-I3}
\]
The argument is given in full so that the transfer to the
split order does not depend on an unspecified completion map.

\subsection{Necessity of the interval property}

Assume the closed-set lattice is orthomodular.
Let $X,Y$ satisfy the first line of \textup{(IS-F-I3)}.
If $X=\{x\}$, choose $y\in Y\setminus X$.
When $x<x\vee y$, use the interval $[x,x\vee y]$,
whose lower endpoint bounds $X$ above.
When $x=x\vee y$, use $[y,x]$,
whose upper endpoint bounds $X$ below.
The endpoints are in $Y$ by its lattice closure.
Thus \textup{(IS-F-I3)} holds in this case.

Now assume $X$ contains at least two elements.
The closed sets $\QQ(X)$ and $\QQ(Y)$ are distinct.
Indeed, for $x\in X$ and $y\in Y\setminus X$, the quotient
$[x\wedge y,x\vee y]$ is proper, lies in $\QQ(Y)$,
and cannot have both endpoints in $X$.
Otherwise order convexity would put $y$ in $X$.
By \textup{(IS-F-Z)}, there exists
\[
 [u,v]\in\QQ(Y)\cap\QQ(X)^\perp.
 \tag{IS-F-I4}
\]
We claim that $u$ bounds $X$ above or $v$ bounds $X$ below.
If neither condition held, choose $a,b\in X$ with
$a\nleq u$ and $v\nleq b$.
Choose also $c\in X$ distinct from $a$, and set
\[
 \ell=a\wedge b\wedge c,\qquad h=a\vee b\vee c.
 \tag{IS-F-I5}
\]
Both endpoints belong to $X$, and $\ell<h$ because
$a\ne c$. Orthogonality of $[u,v]$ to $[\ell,h]$
would give $h\le u$ or $v\le\ell$.
The first implies $a\le u$ and the second $v\le b$,
both contradictions. This proves \textup{(IS-F-I3)}.

\subsection{Sufficiency of the interval property}

Assume \textup{(IS-F-I3)} and take closed sets $A\subsetneq B$
in $\QQ(R)$.
If $A=\varnothing$, any member of $B$ verifies
\textup{(IS-F-Z)}, so assume $A\ne\varnothing$.
For any nonempty closed set $C$, define
\[
 \mathcal U_C=\{c\in K(R):C\subseteq F_R(c)\}.
 \tag{IS-F-I6}
\]
Every chain in $\mathcal U_C$ has at least one block.
Write its ordered blocks as
$[a^c_1,b^c_1],\ldots,[a^c_{m(c)},b^c_{m(c)}]$.
For every selection function
\[
 f\in\prod_{c\in\mathcal U_C}\{1,\ldots,m(c)\}
 \quad\hbox{define}\quad
 X_f=\bigcap_{c\in\mathcal U_C}
          [a^c_{f(c)},b^c_{f(c)}]_R.
 \tag{IS-F-I7}
\]
These intersections may be empty or singletons.
Meet density \textup{(IS-F-K6)} gives the exact equality
\[
 C=\bigcup_f\QQ(X_f).
 \tag{IS-F-I8}
\]
For the inclusion from right to left, a quotient in $\QQ(X_f)$
lies in a block of every upper bound in \textup{(IS-F-I6)}.
For the reverse inclusion, each quotient of $C$ lies in
exactly one block of every such chain, because distinct
blocks are strictly separated.
Choosing these unique indices gives the required function $f$.

Choose $q\in B\setminus A$ and let $g$ select, for each
$c\in\mathcal U_B$, the unique block containing $q$.
Put
\[
 Y=\bigcap_{c\in\mathcal U_B}
       [a^c_{g(c)},b^c_{g(c)}]_R.
 \tag{IS-F-I9}
\]
It contains both endpoints of $q$, and $\QQ(Y)\subseteq B$.
Since $\mathcal U_B\subseteq\mathcal U_A$, we can consider
the nonempty sets $X_f$ in \textup{(IS-F-I7)} for $C=A$
whose selection satisfies
$f|_{\mathcal U_B}=g$.
Such sets are contained in $Y$.
Any other nonempty $X_h$ lies on one side of $Y$,
with respect to the separated blocks of at least one
chain in $\mathcal U_B$ where $h$ and $g$ differ.
Every quotient with endpoints in such an $X_h$ is
therefore orthogonal to every quotient with endpoints
in $Y$.

If there is no nonempty $X_f$ with the specified restriction,
equation \textup{(IS-F-I8)} shows that $q$ is orthogonal to all
of $A$, proving \textup{(IS-F-Z)}.
If there are two such nonempty sets $X_f,X_h$, choose
$c\in\mathcal U_A$ with $f(c)\ne h(c)$ and suppose
$i=f(c)<h(c)=j$.
Take $x\in X_f$ and $y\in X_h$. Then
\[
 x\le b^c_i<a^c_{i+1}\le a^c_j\le y.
 \tag{IS-F-I10}
\]
The two middle endpoints belong to $Y$ by its order
convexity. Their gap
$[b^c_i,a^c_{i+1}]$ is a proper quotient in $B$.
It is orthogonal to all blocks of $c$, hence to
$F_R(c)$ and to $A\subseteq F_R(c)$.
This again proves \textup{(IS-F-Z)}.

In the remaining case there is exactly one nonempty
$X_f$ with $f|_{\mathcal U_B}=g$.
Write it as $X$. It is a proper subset of $Y$:
otherwise $q\in\QQ(X)\subseteq A$, a contradiction.
Property \textup{(IS-F-I3)} supplies $u<v$ in $Y$ such
that $u$ bounds $X$ above or $v$ bounds $X$ below.
The quotient $[u,v]$ is orthogonal to every member of
$\QQ(X)$.
Every other quotient of $A$ belongs, by \textup{(IS-F-I8)},
to a component whose restriction to $\mathcal U_B$
differs from $g$, and has already been shown orthogonal
to every quotient with endpoints in $Y$.
Thus $[u,v]\in B\cap A^\perp$.
This proves \textup{(IS-F-Z)} in all cases, establishing
the desired equivalence.

\subsection{The exact completion comparison}

The map from an interval intersection to its closed support
is precisely $X\mapsto\QQ(X)$ in \textup{(IS-F-I1)--(IS-F-I2)}.
The maps from closed supports to cuts and back are
$\alpha,\beta$ in \textup{(IS-F-K7)}.
They send a block $[a,b]$ to the principal cut of
the even chain $(a<b)$.
Under these maps, the selection intersections
\textup{(IS-F-I7)} are the intersections of selected blocks
of all upper bounds of a cut.
Thus \textup{(IS-F-I3)} is exactly the interval-intersection
condition for the MacNeille completion of $K(R)$.
The preceding necessity and sufficiency proof also supplies
the case of singleton intersections and the empty family
of intervals explicitly.
This is the criterion formulated by Harding
\cite[Proposition~2.1, pp.~96--97]{IS_Harding};
the calculations above prove it in the present notation.

\section[The split criterion, complete lattices, and the counterexample]{The split criterion, complete lattices,\\and the counterexample}

\subsection{Proof of Corollary \ref{cor-forms-harding}}

For a bounded lattice $L$, its split order $P=S(L)$
is a bounded lattice with least element $0^-$ and
greatest element $1^+$.
The join and meet formulas for incomparable base points
were proved above:
\[
 x^\epsilon\vee y^\delta=(x\vee y)^-,\qquad
 x^\epsilon\wedge y^\delta=(x\wedge y)^+.
 \tag{IS-F-L1}
\]
For comparable base points use the larger or smaller
element in the split order, and within a fiber use
the maximum or minimum sign.
Equations \textup{(IS-F-S4)} identify its quotient logic with
$\Sigma(L)$ by mutually inverse complete ortholattice maps.
Applying \textup{(IS-F-I3)} with $R=P$ gives exactly the first
sentence of the corollary.

We record a complete-lattice construction that will also
be used for the puncture.
Let $Q$ be a complete lattice, and replace each $x\in Q$
by a nonempty finite chain $J_x$.
Order elements in one fiber by its chain order, and
place every element of $J_x$ below every element of $J_y$
when $x<y$ in $Q$.
For a nonempty subset $A$ of this order let
$z=\sup_Q\{\operatorname{base}(a):a\in A\}$.
Its supremum is
\[
 \sup A=
 \begin{cases}
   \max(A\cap J_z),&A\cap J_z\ne\varnothing,\\
   \min J_z,&A\cap J_z=\varnothing.
 \end{cases}
 \tag{IS-F-L2}
\]
Indeed, the proposed element bounds $A$ above.
Every other upper bound has base at least $z$;
an upper bound with base $z$ lies above the displayed
maximum or minimum, and one with strictly larger base
lies above the entire fiber.
This proves the least-upper-bound property.
The infimum uses the minimum in a present infimum fiber,
and otherwise the maximum in that fiber.
The supremum of the empty set is the least element of
the least fiber, and its infimum is the greatest element
of the greatest fiber.
These formulas prove completeness directly.
Taking every fiber to be $\{x^-<x^+\}$ proves that
$S(L)$ is complete whenever $L$ is complete.

For any complete lattice $R$, every nonempty intersection
of closed order intervals is itself an interval:
\[
 \bigcap_i[a_i,b_i]_R
   =[\sup_i a_i,\inf_i b_i]_R.
 \tag{IS-F-L3}
\]
For an empty family use the least and greatest elements
as the two endpoints.
If $\varnothing\ne X=[a,b]_R\subsetneq Y=[c,d]_R$,
then $c\le a\le b\le d$ and either $c<a$ or $b<d$.
In the first case choose $u=c,v=a$, so $v$ bounds $X$
below. In the second choose $u=b,v=d$, so $u$ bounds
$X$ above.
This verifies \textup{(IS-F-I3)} and proves orthomodularity
of $\CalC(\QQ(R))$ for every complete lattice $R$.
With $R=S(L)$ and \textup{(IS-F-S4)}, it proves the complete
lattice assertion for $\Sigma(L)$.

Finally write $H=\omega+\omega^*$ using elements
\[
 a_0<a_1<a_2<\cdots<b_2<b_1<b_0,
 \qquad a_n<b_m\quad(n,m\ge0),
 \tag{IS-F-L4}
\]
where the display indicates the two infinite chains
and no middle point is added.
Let $L=H\times\{0<1\}$ with coordinatewise order.
It is a countable bounded distributive lattice:
coordinatewise minimum and maximum give its meet
and join, and those operations are distributive
on each chain. Its bounds are $(a_0,0)$ and $(b_0,1)$.
In $P=S(L)$ consider the exact intersections
\[
 \begin{split}
 X&=\bigcap_{n\ge0}
       [(a_0,0)^-,(b_n,0)^+]_P,\\
 Y&=\bigcap_{n\ge0}
       [(a_0,0)^-,(b_n,1)^+]_P.
 \end{split}
 \tag{IS-F-L5}
\]
They evaluate to
\[
 \begin{split}
 X&=\{(a_k,0)^\epsilon:k\ge0,\ \epsilon\in\{-,+\}\},\\
 Y&=\{(a_k,e)^\epsilon:k\ge0,\ e\in\{0,1\},
                                  \ \epsilon\in\{-,+\}\}.
 \end{split}
 \tag{IS-F-L6}
\]
Every displayed lower-chain point satisfies the inequalities.
No point over $b_m$ does, because the bound indexed by
$n>m$ lies strictly below its base point.
These observations prove both set equalities in
\textup{(IS-F-L6)}, including their sign choices.
Thus $\varnothing\ne X\subsetneq Y$.
No point of $Y$ bounds $X$ above, since its finite first
index is exceeded by another $a_k$.
The only point of $Y$ that bounds $X$ below is its least
point $(a_0,0)^-$, since that point already belongs to $X$.
It cannot be the upper endpoint of a proper quotient
in $Y$.
Consequently no $u<v$ in $Y$ satisfies \textup{(IS-F-I3)}.
The criterion proves that $\Sigma(L)$ is not orthomodular.
This supplies the exact counterexample named in the
statement and completes the corollary.

\section{The punctured countable grid}

\subsection{The ordered set and its proper-quotient restriction}

Let
\[
 D=\{0\}\cup\{\pm1/n:n\ge1\},\qquad
 Q=D\times D,\qquad o=(0,0),\qquad P=Q\setminus\{o\}.
 \tag{IS-F-P1}
\]
The set $D$ is a closed bounded subset of the real line.
Indeed, outside every open neighborhood of zero it has
only finitely many points, and its only possible accumulation
point is zero, which is included.
For a nonempty subset of $D$, its real supremum and infimum
belong to $D$ by closedness; the empty subset has supremum
$-1$ and infimum $1$ in the order on $D$.
Thus $D$ is a complete chain.
Coordinatewise suprema and infima prove that $Q$ is a
complete lattice.

Both $Q$ and $P$ are countable. The bounds $(-1,-1)$ and
$(1,1)$ of $Q$ remain in $P$, so $P$ is bounded.
The pair $(-1,0),(0,-1)$ has the two upper bounds
$(1,0)$ and $(0,1)$ in $P$.
A least upper bound would have both coordinates at least
zero and, by lying below both of these upper bounds,
both coordinates at most zero.
It would have to be $o$, which is absent.
This proves that $P$ is a nonlattice.

The inclusion $\QQ(P)\subseteq\QQ(Q)$ is induced by
the inherited order and therefore preserves and reflects
orthogonality.
We verify the trace hypothesis \textup{(IS-F-T1)} for this inclusion.
A quotient whose endpoints both lie in $P$ represents
itself. A quotient with a missing lower endpoint is
$[o,b]$ with $o<b$.
For all sufficiently large positive integers $n$ put
\[
 a_n(b)=\bigl(\min(b_1,1/n),\,\min(b_2,1/n)\bigr).
 \tag{IS-F-P2}
\]
The coordinates of $b$ are nonnegative and at least one
is positive. Thus, after increasing the initial index,
\[
 o<a_n(b)<b,\qquad a_n(b)\in P.
 \tag{IS-F-P3}
\]
Every quotient $[a_n(b),b]$ is an internal subquotient
of $[o,b]$.
We claim
\[
 \{[o,b]\}^{\perp_{\QQ(Q)}}
   =\bigcap_{n\ge N(b)}
      \{[a_n(b),b]\}^{\perp_{\QQ(Q)}}.
 \tag{IS-F-P4}
\]
Containment of quotients gives the forward inclusion.
For the reverse inclusion, let $[c,d]$ fail to be
orthogonal to $[o,b]$. Then $b\nleq c$ and $d\nleq o$.
The latter means that some coordinate $d_j$ is positive.
Choose $n\ge N(b)$ with $1/n<d_j$.
Since $a_n(b)_j\le1/n$, we have $d\nleq a_n(b)$.
Together with $b\nleq c$, this says that $[c,d]$ fails
to be orthogonal to $[a_n(b),b]$.
This proves \textup{(IS-F-P4)}.

For a quotient $[a,o]$ with missing upper endpoint use
\[
 b_n(a)=\bigl(\max(a_1,-1/n),\,\max(a_2,-1/n)\bigr),
 \qquad a<b_n(a)<o
 \tag{IS-F-P5}
\]
for all sufficiently large $n$.
If $[c,d]$ is not orthogonal to $[a,o]$, then
$o\nleq c$ and $d\nleq a$.
Some coordinate $c_j$ is negative; choose $n$ with
$-1/n>c_j$. Then $b_n(a)_j>c_j$, so
$b_n(a)\nleq c$.
The quotient $[c,d]$ is consequently not orthogonal
to $[a,b_n(a)]$.
This proves the dual of \textup{(IS-F-P4)}.
There is no proper quotient with both endpoints equal
to $o$, so these cases exhaust all missing quotients.

The trace lemma now gives exactly the restriction named
in the statement, with its inverse:
\[
 \begin{aligned}
 \rho:\CalC(\QQ(Q))&\longrightarrow\CalC(\QQ(P)),
       &\rho(C)&=C\cap\QQ(P),\\
 \rho^{-1}:\CalC(\QQ(P))&\longrightarrow\CalC(\QQ(Q)),
       &\rho^{-1}(A)&=\cl_{\QQ(Q)}A.
 \end{aligned}
 \tag{IS-F-P6}
\]
Its two compositions are identities by \textup{(IS-F-T3)--(IS-F-T4)}.
The same identities and \textup{(IS-F-T5)} give, for every
family of closed sets,
\[
 \rho\Bigl(\bigcap_i C_i\Bigr)=\bigcap_i\rho(C_i),
 \quad
 \rho\Bigl(\bigvee_i C_i\Bigr)=\bigvee_i\rho(C_i),
 \quad
 \rho(C^\perp)=\rho(C)^\perp.
 \tag{IS-F-P7}
\]
The inverse preserves the same operations.
Since $Q$ is complete, the result proved using
\textup{(IS-F-L3)} makes $\CalC(\QQ(Q))$ orthomodular.
The isomorphism \textup{(IS-F-P6)} proves orthomodularity
of $\CalC(\QQ(P))$ as well.

\subsection{A complete order for the full support lattice}

To prove the assertion about $\Sigma(P)$, define a further
order $T$ explicitly. Over each $x\in Q\setminus\{o\}$
put the two-element fiber $\{x^-<x^+\}$.
Over $o$ put the one-element fiber $\{o_*\}$.
Order different fibers by their strict base comparisons
in $Q$. The formulas \textup{(IS-F-L2)} prove that $T$ is
a complete lattice.
In particular its least and greatest points are
$(-1,-1)^-$ and $(1,1)^+$.
The map
\[
 \iota:S(P)\longrightarrow T,\qquad
 \iota(x^\epsilon)=x^\epsilon
 \tag{IS-F-P8}
\]
is an order embedding whose image is exactly
$T\setminus\{o_*\}$.
This is a literal induced inclusion, with no change
to any comparison among its points.

For comparison with the completely split order there is
also a specified surjective complete lattice map
\[
 \begin{split}
 \pi:S(Q)&\longrightarrow T,\\
 \pi(x^\epsilon)&=x^\epsilon\quad(x\ne o),\\
 \pi(o^-)&=\pi(o^+)=o_*.
 \end{split}
 \tag{IS-F-P9}
\]
The fibers are the displayed singleton fibers and the
single pair $\{o^-,o^+\}$.
For every subset of $S(Q)$, its base set is unchanged by
$\pi$. In the supremum formula \textup{(IS-F-L2)}, a present
supremum fiber remains present; its finite maximum maps
to the corresponding maximum, including the collapsed
fiber. An absent supremum fiber remains absent; its
least point maps to the least point of the target fiber.
The empty-set bounds are also preserved.
Thus $\pi(\sup A)=\sup\pi(A)$ for every subset $A$.
The dual formula proves $\pi(\inf A)=\inf\pi(A)$.
This verifies the stated complete lattice morphism.
The central proper quotient $[o^-,o^+]$ has equal
endpoint images $o_*,o_*$ under \textup{(IS-F-P9)}.
The support comparison below instead uses the induced
inclusion \textup{(IS-F-P8)} and its explicit polar identities.

We next show that the inclusion
$\QQ(S(P))\subseteq\QQ(T)$ satisfies \textup{(IS-F-T1)}.
The only missing quotients have an endpoint $o_*$.
For $[o_*,b]$ let $\bar b$ be the base point of $b$.
Then $o<\bar b$. With \textup{(IS-F-P2)} use the internal
quotients
\[
 [a_n(\bar b)^+,b]\in\QQ(S(P)).
 \tag{IS-F-P10}
\]
For large $n$, the strict base comparison
$o<a_n(\bar b)<\bar b$ guarantees that these are proper
subquotients of $[o_*,b]$, regardless of the sign of $b$.
If $[c,d]\in\QQ(T)$ is not orthogonal to $[o_*,b]$,
then $b\nleq c$ and $d\nleq o_*$.
The point $d$ cannot have base $o$, since that fiber
contains only $o_*$.
Its base $\bar d$ is not at most $o$, and hence has a
positive coordinate.
Choose $n$ with $1/n<\bar d_j$ for such a coordinate.
Then $\bar d\nleq a_n(\bar b)$ and therefore
$d\nleq a_n(\bar b)^+$.
The quotient $[c,d]$ is not orthogonal to
\textup{(IS-F-P10)}.
Together with containment, this proves equality of
the polar of $[o_*,b]$ and the intersection of the
polars of \textup{(IS-F-P10)}.

For $[a,o_*]$, let $\bar a$ be the base point of $a$.
Use the internal quotients
\[
 [a,b_n(\bar a)^-]\in\QQ(S(P))
 \tag{IS-F-P11}
\]
from \textup{(IS-F-P5)}.
If $[c,d]$ is not orthogonal to $[a,o_*]$, then
$o_*\nleq c$ and $d\nleq a$.
The base $\bar c$ has a negative coordinate; otherwise
the order definition, including the singleton fiber,
would give $o_*\le c$.
Choose $n$ so that $-1/n>\bar c_j$ in that coordinate.
Then $b_n(\bar a)^-\nleq c$, and \textup{(IS-F-P11)}
is again not orthogonal to $[c,d]$.
This proves the second polar equality.
Every remaining quotient represents itself.
All hypotheses of the trace lemma have now been proved
for \textup{(IS-F-P8)}.

Writing $\QQ(\iota)$ for the induced endpoint map, the
resulting inverse isomorphisms are
\[
 \begin{aligned}
 \tau:\CalC(\QQ(T))&\longrightarrow\CalC(\QQ(S(P))),
       &\tau(C)&=\QQ(\iota)^{-1}(C),\\
 \tau^{-1}(A)&=\cl_{\QQ(T)}\QQ(\iota)(A).
 \end{aligned}
 \tag{IS-F-P12}
\]
Since $T$ is complete, $\CalC(\QQ(T))$ is orthomodular
by the already proved complete-lattice case.
Composing \textup{(IS-F-P12)} with the split trace
\textup{(IS-F-S4)} proves the required assertion about
the full form ortholattice.
More explicitly, define
\[
 k:M(P)\longrightarrow\QQ(T),\qquad
 k(p_x)=[x^-,x^+],\qquad
 k(i_{ab})=[a^+,b^-].
 \tag{IS-F-P13}
\]
The two complete ortholattice morphisms are
\[
 \begin{aligned}
 \sigma:\CalC(\QQ(T))&\longrightarrow\Sigma(P),
       &\sigma(C)&=k^{-1}(C),\\
 \sigma^{-1}:\Sigma(P)&\longrightarrow\CalC(\QQ(T)),
       &\sigma^{-1}(A)&=\cl_{\QQ(T)}k(A).
 \end{aligned}
 \tag{IS-F-P14}
\]
Their compositions and preservation of all operations
follow from \textup{(IS-F-T3)--(IS-F-T5)} for the two successive
traces. For the inverse formula, specifically,
\[
 \cl_{\QQ(T)}
   \QQ(\iota)\bigl(\cl_{\QQ(S(P))}j_P(A)\bigr)
 =\cl_{\QQ(T)}k(A),
 \tag{IS-F-P15}
\]
because \textup{(IS-F-T3)} identifies the inner closure with
the trace of the right-hand closed set, and \textup{(IS-F-T4)}
recovers that closed set from its trace.
Thus \textup{(IS-F-P14)} supplies the inverse on the full
point-and-interval space itself, rather than only on
its interval forms.

For clarity about this construction, the nonisolated
origin in $Q$ satisfies
$\cl_{M(Q)}\{p_o\}=\{p_o\}$ by \textup{(IS-F-B1)}.
Literal deletion of $p_o$ from $M(Q)$ sends this closed
singleton and the empty closed set to the same empty set.
This explicit calculation is why the full support
comparison was supplied by \textup{(IS-F-P8)--(IS-F-P15)}.
Together with \textup{(IS-F-P1)--(IS-F-P7)}, it proves all the
assertions of Theorem \ref{thm-forms-puncture}.

\section{Exact comparison of the two complete proof routes}

The two routes prove the same five statements at their printed scopes.
The comparisons below specify their maps on elements, the inverse maps
where an isomorphism is asserted, and the common calculations on which
the alternative proofs meet. The names ``first route'' and ``second
route'' refer to their order of presentation in this reader. Dacey's criterion,
Jen\v ca's quotient relation and block calculations, Harding's
completion criterion, and Harding--Kornell's completed Kalmbach
construction retain their human attribution.

\subsection{The trace inverse is the same map in both coordinates}

Write \(E=Q^+(S(L))\), \(J=j_L(M(L))\), and let \(D_q\subseteq J\)
be the designated adjacent pieces of a quotient \(q\). Thus
\[
 j_L(p_x)=[x^-,x^+],\qquad j_L(i_{ab})=[a^+,b^-],
 \qquad D_{j_L(f)}=\{j_L(f)\}.
\]
The two proofs establish the same pointwise equality
\[
 \{q\}^{\perp_E}=D_q^{\perp_E}.
 \tag{IS-CMP1}
\]
For a closed set \(A\in\mathcal C(J)\), the first route writes its
extension as \(\mathcal E(A)=\{q:D_q\subseteq A\}\), whereas the
second writes \(\eta(A)=\operatorname{cl}_E A\). These formulas agree:
\[
 \mathcal E(A)=\operatorname{cl}_E A.
 \tag{IS-CMP2}
\]
Indeed, \(\mathcal E(A)\) is closed by the first route's identity
\(\mathcal E(A)^{\perp_E}=\mathcal E(A^{\perp_J})\), and it contains
\(A\). Hence \(\operatorname{cl}_E A\subseteq\mathcal E(A)\).
Conversely, \(D_q\subseteq A\) and \textup{(IS-CMP1)} imply
\(q\in\operatorname{cl}_E D_q\subseteq\operatorname{cl}_E A\).
Both inclusions have now been proved; closedness of \(A\) is exactly
the domain on which this comparison is being asserted.

In the point-and-interval coordinates the common trace and inverse are
\[
 T_L(C)=j_L^{-1}(C),\qquad
 T_L^{-1}(X)=\mathcal E(j_L[X])
            =\operatorname{cl}_E j_L[X].
 \tag{IS-CMP3}
\]
The first composition is the identity because the extension intersects
\(J\) in \(j_L[X]\). For the second, every closed \(C\) contains
\(q\) exactly when it contains \(D_q\), so it equals the extension
of its trace. The polar identity proves preservation of complements.
Mutually inverse order maps preserve arbitrary joins and meets,
including empty ones. When \(L=\varnothing\), all the orthosets in
these formulas are empty and both maps are the unique maps of
one-element lattices.

The first route proves the polar equality directly for at most three
pieces. The second first proves it for two adjacent pieces and then
iterates. For the concatenation
\([c_0,c_1],\ldots,[c_{k-1},c_k]\), both calculations exclude exactly
the crossed inequalities \(v\leq c_i\leq u\) for a proper test
\([u,v]\). They therefore give the same equality for the same
designated finite set, rather than an unspecified equivalence of
closure operators.

\subsection{The completion maps, their cut complements, and the base embedding}

For a bounded poset \(P\), both routes use the same map
\[
 F_P(c)=\bigcup_{[a,b]\text{ a block of }c}
             \{[r,s]:a\leq r<s\leq b\}.
 \tag{IS-CMP4}
\]
There is no change in the underlying finite even chain, its block
containment order, or its complement obtained by toggling the bounds.
Let \(I\) be a MacNeille cut of \(K(P)\) and let
\(C\in\mathcal C(Q^+(P))\). The two pairs of notation are related by
the literal equations
\[
 \beta(I)=\Theta(I)=\operatorname{cl}_{Q^+(P)}
                         \bigcup_{c\in I}F_P(c),
 \qquad
 \alpha(C)=\Gamma(C)=\{c:F_P(c)\subseteq C\}.
 \tag{IS-CMP5}
\]
Join density proves \(\beta\alpha(C)=C\). If \(c\notin I=I^{ul}\),
there is an upper bound \(d\) of \(I\) with \(c\nleq d\).
Since \(\beta(I)\subseteq F_P(d)\), order reflection of \(F_P\)
gives \(c\notin\alpha\beta(I)\). The opposite inclusion follows
from the definition of \(\beta\). Thus both compositions in
\textup{(IS-CMP5)} are identities.

The first route writes the cut complement as
\(I^*=\{c:(\forall d\in I)\ c\leq d'\}\). The second transports
the polar through \(\alpha,\beta\). These descriptions agree on
every cut, not only on principal cuts:
\[
\begin{aligned}
 c\in\alpha(\beta(I)^\perp)
 &\iff F_P(c)\subseteq
                   \left(\bigcup_{d\in I}F_P(d)\right)^\perp\\
 &\iff (\forall d\in I)\ F_P(c)\subseteq F_P(d')\\
 &\iff (\forall d\in I)\ c\leq d'
 \iff c\in I^*.
\end{aligned}
 \tag{IS-CMP6}
\]
The calculation uses the already proved gap identity
\(F_P(d)^\perp=F_P(d')\), and therefore also covers the empty
family. For the one-element bounded poset, the unique cut and the
unique closed set give the same unique isomorphism.

The first route additionally compares Jen\v ca's embedding of the
completion of the base. For \(I\in\operatorname{DM}(P)\), put
\[
 e(0)=\varnothing,\quad e(x)=(0<x)\ (x\ne0),\quad
 J(I)=\bigvee_{x\in I}\downarrow_{K(P)}e(x).
\]
Then its exact relation to \textup{(IS-CMP5)} is
\[
 \tau(I)=\{[a,b]:b\in I\}
        =\Theta J(I)=\beta J(I),\qquad
 I=\{0\}\cup\{b\ne0:[0,b]\in\tau(I)\}.
 \tag{IS-CMP7}
\]
The first equality is the union of all subquotients of the blocks
\([0,x]\), \(x\in I\). Closedness follows directly as well:
\[
 \tau(I)^\perp=\{[a,b]:a\in I^u\},\qquad
 \tau(I)^{\perp\perp}=\{[a,b]:b\in I^{ul}\}=\tau(I).
\]
For the first identity, test against \([0,x]\) for all nonzero
\(x\in I\); a proper test cannot end at or below \(0\).
For the second, test against \([u,1]\) for \(u\in I^u\setminus\{1\}\);
the omitted condition at \(1\) is automatic. Thus the formulas also
cover the least and greatest cuts. The recovery formula in
\textup{(IS-CMP7)} proves injectivity and specifies the inverse on the
image. On \(P=\{0<a<1\}\), that image consists of
\(\varnothing,\{[0,a]\},Q^+(P)\), while the fourth closed set is
\(\{[a,1]\}\). This is the precise image computation accompanying
the morphism. Jen\v ca's Theorem~5.3 is being compared through these
maps; no replacement of one completion by another is implicit.

\subsection{Classification: two sufficiency arguments with a common bounded extension}

Both sufficiency proofs start with the same conditional lattice
\(P\), assume every chain of \(P\) is finite, and adjoin two new
bounds. Identify their extensions by
\[
 \lambda:H\longrightarrow\bar P,\qquad
 \lambda(\widehat0)=0_*,\quad
 \lambda(p)=p\ (p\in P),\quad
 \lambda(\widehat1)=1_*.
 \tag{IS-CMP8}
\]
The inverse replaces the two new symbols in the opposite direction.
All comparisons of old elements are unchanged, and both new endpoints
are bounds, so \(\lambda\) and its inverse preserve order. They
preserve joins and meets because they are inverse order maps.
The endpoint map
\(Q^+(\lambda)([a,b])=[\lambda(a),\lambda(b)]\) is an
orthogonality isomorphism, whose inverse is induced by
\(\lambda^{-1}\). It sends every finite block set to its identically
labeled block set, and commutes with polars and closures.

After using this identification, write
\(E=Q^+(P)\) and \(\bar E=Q^+(\bar P)\). For every closed
\(X\in\mathcal C(E)\), both proofs use the exact equality
\[
 Z=\operatorname{cl}_{\bar E}X,\qquad Z\cap E=X.
 \tag{IS-CMP9}
\]
An old test orthogonal to \(X\) remains an ambient test. Hence an
old member of \(Z\) lies in \(\operatorname{cl}_E X=X\);
extensivity proves the other inclusion. This assertion has the
displayed domain of closed \(X\).

The first sufficiency proof represents \(Z\) by its finitely many
separated blocks and analyzes a maximal orthogonal subset of each
nonempty trace block. The four traces are an old bounded interval,
a lower ray, an upper ray, and the whole old quotient space.
The second proof begins with a finite orthogonal \(D\subseteq E\)
and a point \(x\notin\operatorname{cl}_E D\), and uses
\[
 U=\operatorname{cl}_{\bar E}D,\qquad
 V=\operatorname{cl}_{\bar E}(D\cup\{x\}),\qquad
 W=V\cap U^{\perp_{\bar E}}.
 \tag{IS-CMP10}
\]
It proves \(W\cap E\ne\varnothing\). For a maximal orthogonal
\(D\subseteq X\), an element of that intersection lies in
\(X\cap D^{\perp_E}\), giving the required contradiction.
Indeed, \(V\subseteq Z\) by \(D\cup\{x\}\subseteq X\), so
\textup{(IS-CMP9)} places this element in \(X\); orthogonality follows
from the definition of \(W\).

The endpoint calculations relating the proofs are especially precise.
Every ambient block of \(W\) with empty old trace has form
\([0_*,a]\) with \(a\) minimal in \(P\), or \([b,1_*]\)
with \(b\) maximal. For an old proper test \([r,s]\),
\[
\begin{aligned}
 [r,s]\perp[a,t]
 &\iff t\leq r\ \hbox{or}\ s\leq a
 \iff t\leq r
 \iff[r,s]\perp[0_*,t]
 &&(a\text{ minimal}),\\
 [r,s]\perp[t,b]
 &\iff b\leq r\ \hbox{or}\ s\leq t
 \iff s\leq t
 \iff[r,s]\perp[t,1_*]
 &&(b\text{ maximal}).
\end{aligned}
 \tag{IS-CMP11}
\]
The excluded alternatives would produce \(r<s\leq a\) or
\(b\leq r<s\) in \(P\). These are exactly the endpoint
exclusions used for the lower-ray and upper-ray bases in the first
proof. In the second proof they show that attaching an invisible end
block cannot change the old polar tests of the original block.
If both ends attach to the same block, every old proper test is
excluded, exactly as in the whole-space trace case of the first proof.
The no-gap calculation inside a finite list is the adjacent-piece
identity \textup{(IS-CMP1)} in both arguments.

These comparisons do not require traces of arbitrary ambient closed
sets to be closed. For example, in the disjoint union of two
two-element chains, a single old quotient closes to both old
quotients, whereas its closure after adjoining bounds has old trace
equal to the original singleton. The first proof uses
\textup{(IS-CMP9)} on closed \(X\); the second uses the specific sets
\textup{(IS-CMP10)} and its direct extension calculation. Both complete
arguments are retained because the latter constructs an orthogonal
extension for each given \(D,x\), while the former proves the polar
equality for every maximal orthogonal subset of every trace block.

Finally both apply the result to \(P=S(L)\). Their common binary
operations on copies over incomparable bases are
\[
 x^\epsilon\vee y^\delta=(x\vee y)^-,\qquad
 x^\epsilon\wedge y^\delta=(x\wedge y)^+,
\]
whenever the corresponding common bound exists. Comparable copies
use their maximum or minimum. A projected chain has finite base and
at most two elements per fiber. These calculations verify every
hypothesis before the common isomorphism \textup{(IS-CMP3)} is applied.

\subsection{Classification: the two necessity witnesses correspond under trace}

Take a pair with upper bounds and without a least upper bound, and
put \(U=\{x,y\}^u\), \(I=U^l\). Both proofs establish
\(I^u=U\), \(I\cap U=\varnothing\), and strict separation of
\(I\) below \(U\). Under \textup{(IS-CMP3)}, their closed sets are
related by
\[
\begin{aligned}
 T_L\bigl(Q^+(S(I))\bigr)
   &=\{p_t:t\in I\}\cup\{i_{rs}:r<s,\ s\in I\}=C_I,\\
 T_L\bigl(Q^+(S(U))\bigr)
   &=\{p_t:t\in U\}\cup\{i_{rs}:r<s,\ r\in U\}=C^U.
\end{aligned}
 \tag{IS-CMP12}
\]
Membership of each designated quotient proves both equalities.
Since \(I\) is a lower set and \(U\) an upper set, the stated
endpoint condition is also sufficient to place both endpoints in
the relevant split suborder. The two mutual-polar identities are
therefore transported exactly by \(T_L\) and \(T_L^{-1}\).

Choose distinct maximal points \(a,b\) of \(I\) and a minimal
point \(m\leq a\) of \(L\), as in the first proof. Extend a chain
through \(m,a\) to a maximal chain in \(I\). It is finite and has
the form \(m=c_0<\cdots<c_k=a\). Its endpoints cannot extend
past \(m,a\), by minimality and maximality. Set
\[
 B_0=\{[m^-,a^+]\},\qquad
 D_0=\{p_{c_i}:0\leq i\leq k\}
       \cup\{i_{c_i c_{i+1}}:0\leq i<k\}.
\]
The designated quotients of \(D_0\) concatenate from \(m^-\)
to \(a^+\), including the case \(k=0\). Consequently
\[
 (j_L[D_0])^{\perp}=B_0^{\perp},\qquad
 T_L(\operatorname{cl}B_0)=\operatorname{cl}_{M(L)}D_0.
 \tag{IS-CMP13}
\]
The first equality is finite concatenation. For the second take
polars twice and then apply \textup{(IS-CMP3)}. Thus the singleton
quotient basis of the first proof and the point-and-adjacent-interval
basis of the second generate exactly corresponding closed sets.
Their separating tests also correspond elementwise:
\[
 j_L(i_{au})=[a^+,u^-]\quad(u\in U),\qquad
 j_L(p_b)=[b^-,b^+].
\]
The first is orthogonal to the displayed basis and fails to be
orthogonal to the second. These are the same Dacey obstruction
under the inverse complete ortholattice maps.

The dual argument also commutes with the split construction. The
order-reversing map \(s:S(L)\to S(L^{\mathrm{op}})\) sends
\(x^-\mapsto x^+\) and \(x^+\mapsto x^-\), with the signs on
the right interpreted in the opposite split order. On quotients it
induces \([v,w]\mapsto[s(w),s(v)]\). On forms the corresponding
map sends \(p_x\mapsto p_x\), \(i_{ab}\mapsto i_{ba}\).
Their inverses are the same formulas in the reverse direction, and
\(j_{L^{\mathrm{op}}}\) composed with the form map equals the
quotient map composed with \(j_L\). Each defining inequality is
reversed twice, proving preservation of orthogonality. This supplies
the identical obstruction for a bounded pair without a meet.

\subsection{Booleanity and the isolated elements}

Both proofs first establish that \(\{p_x\}\) is closed whenever
\(x\) is comparable with a distinct point. Their separating test
for \(x<z\) is the same interval \(i_{xz}\), and the opposite
case uses the preceding reversal map. Distinct incomparable
nonisolated points therefore give disjoint nonorthogonal closed
singletons. Both Boolean necessity arguments are exactly this
calculation.

For sufficiency, let \(N\) be the nonisolated points and assume
it is a chain. In both proofs nonorthogonal designated quotients
have the common proper subquotient
\[
 [\max(a,c),\min(b,d)]
 \quad\text{for }[a,b],[c,d]\in Q^+(S(N)).
 \tag{IS-CMP14}
\]
It belongs to each closed set containing either quotient. Thus
disjoint closed supports are orthogonal, which is the proved
Boolean criterion. The first proof also writes the exact effect
of adjoining isolated forms. For nonempty \(M(N)\) this is
\[
 \Phi(X)=X\quad(X\ne M(N)),\qquad
 \Phi(M(N))=M(L),\qquad
 \Phi^{-1}(Y)=Y\cap M(N).
 \tag{IS-CMP15}
\]
The second proof restricts a disjoint nonempty pair of closed sets
to the very same domain: neither can contain an isolated form,
since that form has empty polar and generates the top. Thus both
members are proper and are fixed by \(\Phi^{-1}\). This is the
exact reduction implemented by the two arguments. If \(N\) is
empty, the orthoset is edgeless; the lattice has two elements when
\(L\ne\varnothing\) and one when \(L=\varnothing\). Both proofs
include these cases explicitly.

\subsection{Completeness: the human completion, maximal blocks, and the same obstruction}

For a bounded lattice with every chain finite, the first route
retains two complete positive arguments. One uses
Harding--Kornell's Proposition~3.13 with
\[
 K(L)\longrightarrow K^*(L),\quad c\longmapsto c,
 \qquad K^*(L)\longrightarrow K(L),\quad c\longmapsto c.
 \tag{IS-CMP16}
\]
There are no admissible infinite chains, so these maps have the
displayed full domains and are inverse. The finite-chain order is
block containment in both constructions, and both complements toggle
the bounds. The cited completion therefore proves completeness.
The other argument explicitly recovers every closed quotient set
from its finite separated maximal blocks. The second route gives
that full maximal-block proof again and proves orthomodularity by
filling the finite gaps of every maximal orthogonal subset.

The common inverse to the block embedding, when it is onto, reads
the endpoints of the maximal quotients:
\[
 \mathfrak b(C)=(a_1<b_1<\cdots<a_n<b_n),
 \quad \{[a_i,b_i]\}_{i=1}^n=\max C,
 \qquad \mathfrak b(\varnothing)=\varnothing.
 \tag{IS-CMP17}
\]
The nonorthogonal enclosure is \([a\wedge c,b\vee d]\), and
touching quotients concatenate. These calculations force the maximal
quotients to be strictly separated; their endpoints form a finite
chain. Downward closure then gives \(F_L\mathfrak b(C)=C\), while
the maximal quotients of \(F_L(c)\) are exactly the original blocks,
so \(\mathfrak bF_L(c)=c\). Composing \(\mathfrak b\) with the
identity \textup{(IS-CMP16)} gives the precise comparison with the
human completed construction.

For the negative implication use any common increasing sequence
\(x_0<x_1<\cdots\) extracted from an infinite chain. Let
\[
 q_n=(x_{2n}<x_{2n+1}),\quad
 A=\{[x_{2n},x_{2n+1}]:n\geq0\},\quad
 X=\operatorname{cl}_{Q^+(L)}A.
\]
Both proofs use the gaps \(g_n=[x_{2n+1},x_{2n+2}]\), each
orthogonal to every member of \(A\). The first proves
\(X\notin F_L(K(L))\). The second proves directly that the
family \((q_n)\) has no supremum. Their implications agree through
the cut map: the cut generated by the \(q_n\) is
\(\Gamma(X)\). If their supremum were \(c\), that cut would be
\(\downarrow c\), giving \(X=\Theta\Gamma(X)=F_L(c)\).
Conversely, \(X=F_L(c)\) would make \(c\) their supremum by
order reflection and join density.

In either presentation, a finite block covering two chosen
quotients must contain an intervening \(g_n\). Membership in
\(X\) forbids that gap by irreflexivity. In the direct-supremum
proof the same contradiction is expressed as
\(c\leq(g_n)'\) together with \(g_n\in F_L(c)\).
The decreasing-sequence case uses the same reversal of all
endpoints, with the same reversal as inverse. Both methods and the
full infinite height-two example are retained. In that example the
identity on the endpoint chains identifies the two descriptions of
the complete horizontal sum, and no finite-cardinality premise is
inserted into the completeness statement.

\subsection{Harding's criterion: the imported theorem and its full block-selection proof}

The first route imports Harding's Proposition~2.1 with the explicitly
verified isomorphism
\[
 \operatorname{DM}(K(S(L)))\xrightarrow{\Theta}
 \mathcal C(Q^+(S(L)))\xrightarrow{T_L}\Sigma(L),
 \qquad (T_L\Theta)^{-1}=\Gamma T_L^{-1}.
 \tag{IS-CMP18}
\]
The second route proves both directions of that human criterion in
the same coordinates. That full proof is retained, including the
singleton and empty-family cases.

For an intersection \(X\) of closed intervals in a bounded lattice
\(R\), its support is
\[
 \Psi_R(X)=Q^+(X)
   =\bigcap_i F_R((a_i<b_i)),
 \qquad X=\bigcap_i[a_i,b_i]_R,
 \tag{IS-CMP19}
\]
where a degenerate block on the right means the empty support and
the empty family means the entire quotient space. The equation is
an endpoint test for each proper quotient. Every nonempty \(X\)
is convex and closed under binary joins and meets. If it has at least
two elements, its recovery from \(\Psi_R(X)\) is
\[
 X=\{z\in R:\exists[a,b]\in\Psi_R(X),\ a\leq z\leq b\}.
 \tag{IS-CMP20}
\]
For any \(z\in X\), choose a distinct \(w\in X\) and use the
proper interval \([z\wedge w,z\vee w]\). Convexity proves the
opposite inclusion. The empty set and all singletons have empty
\(\Psi_R\)-image. This exact fiber calculation explains why the
singleton branch is treated directly in the necessity proof, rather
than being inferred from strict inclusion of quotient supports.

For a nonempty closed support \(C\), let
\[
 \mathcal U_C=\{c\in K(R):C\subseteq F_R(c)\}
             =\Gamma(C)^u.
 \tag{IS-CMP21}
\]
The equality follows from join density of \(F_R\). Choose one
block from each member of \(\mathcal U_C\), and intersect the
chosen closed intervals to obtain \(X_f\). The second proof
establishes the exact union
\(C=\bigcup_f Q^+(X_f)\): a quotient of \(C\) selects its unique
containing block in each upper bound, while every quotient of such
an intersection lies in every upper bound. Under \(\Gamma\), these
are exactly the selected-block intersections of the upper bounds of
the MacNeille cut.

For \(A\subsetneq B\), a chosen quotient of \(B\setminus A\)
selects an intersection \(Y\). The complete proof handles zero,
two or more, and exactly one nonempty selected intersections of
\(A\) inside \(Y\). With two, the strict gap between their
selected blocks is a proper quotient of \(Y\) orthogonal to
\(A\). With one, Harding's displayed interval property supplies
that quotient. With none, the original chosen quotient is already
orthogonal to \(A\). Thus the source theorem and the reconstructed
criterion meet under \textup{(IS-CMP19)--(IS-CMP21)}, with all cases and
all operations specified.

The complete-base argument in both routes uses the same fiberwise
supremum. For a nonempty subset of a split order, take the base
supremum; choose its highest present copy, or its least copy if that
fiber is absent. Infima and empty bounds are dual. The resulting
interval intersection has endpoints \(\sup a_i,\inf b_i\).
For a proper inclusion \([a,b]\subsetneq[c,d]\), the quotient
\([c,a]\) when \(c<a\), or \([b,d]\) when \(b<d\), verifies
the criterion. The first route also records the exact human locator
Harding--Kornell, Theorem~3.4, with its completion symbol retained.

The two ladder coordinates are identified by
\[
 (t_n,e)\longmapsto(a_n,e),\qquad
 (v_n,e)\longmapsto(b_n,e),\qquad e\in\{0,1\}.
 \tag{IS-CMP22}
\]
The inverse returns \(a_n\) to \(t_n\) and \(b_n\) to \(v_n\).
Both maps preserve each chain direction and every cross comparison.
Their split extensions preserve signs. They carry the first route's
\(A,B\) exactly to the second route's \(X,Y\), and carry the least
point to the least point. Thus the absence of an upper bound of the
smaller intersection in the larger, and the unique lower bound at its
minimum, are the same obstruction. The first route's additional map
from Harding's four displayed ladder sequences is retained with its
inverse labels.

\subsection{The puncture: full interval families and explicit approximation sequences}

Both routes use the same complete base
\(Q=D\times D\), the same deleted point \(o=(0,0)\), and the
same puncture \(P=Q\setminus\{o\}\). The first route names the
almost-split complete order \(B\), with one point over \(o\);
the second names it \(T\), with point \(o_*\). Their order
isomorphism and inverse are
\[
 \theta:B\longrightarrow T,\qquad
 \theta(o)=o_*,\quad\theta(x^\epsilon)=x^\epsilon\ (x\ne o),
 \qquad
 \theta^{-1}(o_*)=o.
 \tag{IS-CMP23}
\]
The remaining inverse values are identical copies. All fiber orders
and all base comparisons are preserved and reflected. Consequently
the endpoint map \(Q^+(\theta)\), with endpointwise inverse,
commutes with orthogonality and induces inverse complete ortholattice
maps. Its restriction on \(S(P)\) is the identity.

For either actual ambient order, the first proof represents a
missing quotient by the full family
\[
 A([o,b])=\{[z,b]:o<z<b\},\qquad
 A([a,o])=\{[a,z]:a<z<o\}.
\]
It proves their polar equalities by the actual infimum and supremum
of the incident open intervals. The axis sequences
\((1/n)e_j\) and \((-1/n)e_j\) verify those endpoints for every
incident interval. In the almost-split order it uses the lower
copies for the first sequence and upper copies for the second.

The second proof uses the explicit sequences
\[
 a_n(b)_j=\min(b_j,1/n),\qquad
 b_n(a)_j=\max(a_j,-1/n),\qquad j\in\{1,2\}.
 \tag{IS-CMP24}
\]
For sufficiently large indices they give proper internal
subquotients. In \(T\) it uses \([a_n(\bar b)^+,b]\) and
\([a,b_n(\bar a)^-]\). Call these representing families
\(A_0(q)\). They are subfamilies of \(A(q)\), after the exact
renaming \textup{(IS-CMP23)}, and the second proof establishes
\[
 A_0(q)^\perp=\{q\}^\perp=A(q)^\perp.
 \tag{IS-CMP25}
\]
This comparison uses polar equality; no order-cofinality assertion
about the two different coordinate sequences is needed.

Let \(V\) denote either actual ambient order \(Q\) or \(T\), let
\(R\) be its old proper-quotient subspace, and let
\(X\in\mathcal C(R)\). The inverse membership conditions coincide:
\[
 A(q)\subseteq X
 \iff q\in\operatorname{cl}_{Q^+(V)}X
 \iff A_0(q)\subseteq X.
 \tag{IS-CMP26}
\]
For example, \(A_0(q)\subseteq X\) and
\textup{(IS-CMP25)} place \(q\) in the ambient closure of \(X\).
Every member of \(A(q)\) is a subquotient of \(q\), so belongs
to that closure; its trace is exactly \(X\), proving the first
condition. Conversely \(A_0(q)\subseteq A(q)\), and the same
polar calculation gives the middle condition from either family.
The nonincident case has both families equal to \(\{q\}\).
Thus the first route's inverse
\(\mathcal D_V(X)=\{q:A(q)\subseteq X\}\) and the second
route's inverse \(\operatorname{cl}_{Q^+(V)}X\) agree everywhere
on their stated closed-set domain. Their common forward map is
restriction, and each composition is the identity. Complements
commute by the proved polar identities; all joins and meets follow
from the inverse order maps, including the empty operations.

For the full form lattice, put
\(k(p_x)=[x^-,x^+]\) and \(k(i_{ab})=[a^+,b^-]\) in \(Q^+(T)\).
After transporting by \(Q^+(\theta)\), the first inverse and the
second inverse are therefore exactly
\[
\begin{aligned}
 \Xi^{-1}(X)
 &=\{q:(\forall r\in A(q))\ D_r\subseteq j_P[X]\}\\
 &=\operatorname{cl}_{Q^+(T)}k[X]=\sigma^{-1}(X),
 \qquad \Xi(Y)=k^{-1}(Y)=\sigma(Y).
\end{aligned}
 \tag{IS-CMP27}
\]
The first line composes the two membership inverses; the second
follows from \textup{(IS-CMP2)} and \textup{(IS-CMP26)}. Alternatively,
the inner closure in \(Q^+(S(P))\) is the trace of the ambient
closure, so closing it again in \(Q^+(T)\) recovers the same
ambient set. This proves both compositions and every claimed
operation on the full point-and-interval support lattice.

The second route also gives the complete lattice quotient
\(\pi:S(Q)\to T\) which fixes every noncentral copy and identifies
\(o^-,o^+\) with \(o_*\). Its exact fibers are these singletons
and the one central pair. The common fiberwise supremum and infimum
formulas prove preservation of every join and meet. Its endpoint
image sends the proper quotient \([o^-,o^+]\) to the degenerate
pair \((o_*,o_*)\). Hence the support isomorphism actually used is
\textup{(IS-CMP27)}, with its verified inverse. The further raw trace
from \(M(Q)\) to \(M(P)\) sends the distinct closed supports
\(\varnothing\) and \(\{p_o\}\) to \(\varnothing\), since the
origin is nonisolated and its point singleton is closed. These are
the exact maps and their exact fibers; no assertion about all
possible maps between the two support lattices is being made.

\subsection{Controls, infinite scope, and preservation of the arguments}

The two finite programs enumerate their declared finite relations,
compute every polar with the same defining formulas, and check the
specified maps on all enumerated closed sets. The first checks all
\(51\) naturally labeled orders of cardinality at most \(4\).
The second extends the classification checks to all \(408\) such
orders of cardinality at most \(5\), and checks \(240\) instances
of its orthogonal-extension construction. Their common cases use
the identity on labeled elements, the induced identity on forms,
and the split-coordinate map \(x^-=2x\), \(x^+=2x+1\) in the
second program. Endpoint pairs and bit-set membership therefore
represent the same subsets under the displayed bijections.

Their finite puncture witnesses also correspond explicitly. On
\(\{-1,0,1\}^2\setminus\{(0,0)\}\), the order-reversing map
\(r(x_1,x_2)=(-x_1,-x_2)\) induces the orthogonality
isomorphism \([a,b]\mapsto[r(b),r(a)]\), with itself as inverse.
It carries the first program's quotient
\([(-1,-1),(-1,0)]\) to
\([(1,0),(1,1)]\), and carries
\([(-1,-1),(0,-1)]\) to \([(0,1),(1,1)]\).
Thus their two-element closed-set obstructions are related by this
exact map. The second program also records the full-form obstruction,
a trace collision, and a nonclosed trace. These are finite checks of
the stated failed replacements; the infinite theorem rests on the
proved endpoint families \textup{(IS-CMP25)}.

The chain-finite classification, the arbitrary-poset Boolean
classification, the bounded-poset completion, the bounded-lattice
criterion, the completeness equivalence, and the specified countable
puncture keep exactly their stated quantifiers. The concrete counterexamples and the
isolated-element maps there remain available. A universal basis
test has not been substituted for that structural question, and
no claim about the separately reconstructed finite-figure unit is
made in these five-unit comparisons.

The first route uses the Harding--Kornell construction through
the displayed identity maps.  The second gives the full Harding
criterion proof, the orthogonal extension, the point-chain
obstruction, the approximation sequences and the complete lattice
quotient \(\pi\).  Their finite-block and trace calculations
are related by the explicit maps proved above.

\section*{Two additional Boolean proofs and their exact comparison}

The older study proves Boolean sufficiency through regular open sets.
Its later consolidation gives an atomic powerset realization.
Both arguments are reproduced here on their actual common domain,
and both are compared with the common-subquotient proof.
The notation changes from the older forms are the bijection
\[
 \nu(P_x)=p_x,\qquad \nu(I_{ab})=i_{ab},
 \qquad \nu^{-1}(p_x)=P_x,\quad \nu^{-1}(i_{ab})=I_{ab}.
 \tag{BR1}
\]
The three displayed orthogonality inequalities in the older texts
and in the present definition coincide under these substitutions.
Thus \(\nu\) preserves and reflects orthogonality, and its direct
image on subsets commutes with both polars and double polars.
The earlier notation \(N(A)\) is exactly \(A^\perp\), rather than
a different closure operation.

\subsection*{The regular-open proof on the nonisolated chain}

Let \(C\) be the nonisolated elements of \(L\), assume that \(C\)
is a nonempty chain, and write \(E=M(C)\).
The internal-refinement relation on these actual forms is
\[
\begin{aligned}
 p_t\rho p_x&\iff t=x,\\
 p_t\rho i_{ab}&\iff a<t<b,\\
 i_{rs}\rho i_{ab}&\iff a\leq r<s\leq b.
\end{aligned}
\tag{BR2}
\]
No interval internally refines a point.
The relation is reflexive. Its transitivity follows from endpoint
containment; in the mixed case \(r<t<s\) and
\(a\leq r<s\leq b\) imply \(a<t<b\).
These observations check the preorder used in the topology.

For two point forms, absence of orthogonality means equality,
and their common internal refiner is that same point form.
For a point and an interval, absence of orthogonality means that
the point lies strictly between the interval endpoints; it is
again a common internal refiner.
For two interval forms, put
\[
 r=\max(a,c),\qquad s=\min(b,d).
\]
The two separation inequalities both fail exactly when \(r<s\).
The form \(i_{rs}\) then internally refines both intervals.
Conversely a common internal refiner in any of these three cases
forces those same conditions, so
\[
 u\perp v
 \quad\Longleftrightarrow\quad
 \text{there is no }z\in E\text{ with }z\rho u,\ z\rho v.
 \tag{BR3}
\]
In particular the interval witness works when there is no point
strictly between \(r\) and \(s\); no density assumption enters.

Give \(E\) the Alexandrov topology \(\tau\) whose open sets are
the \(\rho\)-lower sets. Arbitrary unions and arbitrary intersections
of such lower sets are lower sets, so they are open.
The least open neighborhood of \(u\) is
\(\mathord\downarrow_\rho u\).
For every subset \(A\subseteq E\), define the explicitly open set
\[
 O(A)=\bigcup_{a\in A}\mathord\downarrow_\rho a.
 \tag{BR4}
\]
By \textup{(BR3)}, a point \(u\) belongs to \(A^\perp\)
exactly when \(\mathord\downarrow_\rho u\) misses \(O(A)\).
The least-neighborhood description of interior therefore gives
\[
 A^\perp=\operatorname{int}_\tau(E\setminus O(A)).
 \tag{BR5}
\]
In particular \(A^\perp\) is open and \(O(A^\perp)=A^\perp\).
Applying \textup{(BR5)} again and taking a topological complement
of an interior proves
\[
 A^{\perp\perp}
 =\operatorname{int}_\tau(E\setminus A^\perp)
 =\operatorname{int}_\tau\overline{O(A)}^{\,\tau}.
 \tag{BR6}
\]

For an open set \(V\), put
\(r(V)=\operatorname{int}_\tau\overline V^{\,\tau}\).
The inclusions \(V\subseteq r(V)\subseteq\overline V^{\,\tau}\)
give \(r(r(V))=r(V)\): the second inclusion gives one direction
after closure and interior, and openness gives the other.
Thus \textup{(BR6)} is regular open.
Conversely a regular open \(U\) satisfies \(O(U)=U\), so
\(U^{\perp\perp}=r(U)=U\).
The comparison is consequently the literal identity on subsets:
\[
 \mathcal C(E)\longrightarrow\operatorname{RO}(E,\tau),
 \quad A\longmapsto A,
 \qquad U\longmapsto U
 \text{ is its inverse}.
 \tag{BR7}
\]
This proves equality of the two collections as well as both inverse
identities, with no choice of an unnamed representation.

For a family of regular open sets \((U_i)\), the common operations are
\[
\begin{aligned}
 U^\perp&=\operatorname{int}_\tau(E\setminus U),\\
 \bigvee_i U_i&=\operatorname{int}_\tau
                     \overline{\bigcup_i U_i}^{\,\tau},\\
 \bigwedge_i U_i&=\bigcap_i U_i .
\end{aligned}
\tag{BR8}
\]
For the last equality, the intersection is open by the Alexandrov
property, and monotonicity gives
\(r(\bigcap_i U_i)\subseteq\bigcap_i r(U_i)=\bigcap_i U_i\).
Openness gives the reverse inclusion.
These formulas include the empty families.

For completeness, disjoint regular opens \(U,V\) satisfy
\(V\subseteq\operatorname{int}_\tau(E\setminus U)=U^\perp\).
This zero-meet property proves Booleanity directly.
In an ortholattice with that property, for \(a\leq b\), set
\(c=a\vee(b\wedge a^\perp)\). Then \(c\leq b\) and
\(b\wedge c^\perp=0\), so \(b\leq c\), proving the
orthomodular law. For arbitrary \(a,b,c\), put
\[
 d=(a\wedge c)\vee(b\wedge c),\qquad
 e=(a\vee b)\wedge c,\qquad t=e\wedge d^\perp.
\]
One has \(d\leq e\), and \(t\wedge a=t\wedge b=0\).
Therefore \(t\leq a^\perp\wedge b^\perp=(a\vee b)^\perp\).
Also \(t\leq a\vee b\), so \(t=0\).
Orthomodularity yields \(e=d\), which is distributivity.
This supplies the Boolean conclusion of the regular-open route
without requiring a separation property of the topology.

\subsection*{The exact treatment of isolated points}

Every element of \(L\setminus C\) is incomparable with all distinct
elements of \(L\). It contributes just one isolated point form.
There is no interval form incident with it.
Hence
\[
 M(L)=E\amalg J,\qquad J=\{p_z:z\in L\setminus C\},
 \tag{BR9}
\]
and every element of \(J\) has empty polar.
Any closed set containing such an element is therefore \(M(L)\).
Every proper closed set of \(E\) remains a proper closed set of
\(M(L)\): for a nonempty proper closed set \(A\), its polar in
\(E\) is nonempty, its polar in \(M(L)\) is that same set, and
taking the second polar again gives \(A\).
The empty set is closed in both spaces.
Conversely every proper closed set in \(M(L)\) is contained in
\(E\) and the same calculation makes it closed in \(E\).
It follows that the maps are exactly
\[
 \Phi(A)=
 \begin{cases}
 A,&A\neq E,\\
 M(L),&A=E,
 \end{cases}
 \qquad
 \Phi^{-1}(B)=B\cap E.
 \tag{BR10}
\]
They are inverse order maps. Their polar equality holds by the
preceding calculation for nonempty proper sets; it also holds for
the bottom and top, which they exchange under complement.
They are therefore complete ortholattice isomorphisms.
This carries \textup{(BR7)} to the full support lattice.
When \(C=\varnothing\), the full orthoset is edgeless: it has
two closed sets for nonempty \(L\), and one for empty \(L\).
These are the two remaining Boolean cases.

\subsection*{The complete atomic realization}

Retain nonempty \(C\). Write \(a\lessdot_C b\) for a cover pair
in \(C\), meaning \(a<b\) with no point strictly between them.
Define the disjoint set of symbols
\[
 \mathcal A_C
 =\{\mathbf p_x:x\in C\}
   \amalg\{\mathbf g_{ab}:a\lessdot_C b\}.
 \tag{BR11}
\]
The support of an actual form is the following specified subset:
\[
\begin{aligned}
 s(p_x)&=\{\mathbf p_x\} &&(x\in C),\\
 s(i_{ab})&=\{\mathbf p_x:a<x<b\}\\
 &\quad{}\cup\{\mathbf g_{rs}:a\leq r<s\leq b,\
                                      r\lessdot_C s\},\\
 s(p_z)&=\mathcal A_C &&(z\in L\setminus C).
\end{aligned}
\tag{BR12}
\]
Every support is nonempty. For an interval, either there is an
interior point, or its endpoints themselves form a cover pair.

For points and for a point with an interval, the defining inequalities
give orthogonality exactly when their supports are disjoint.
For two intervals whose separation inequalities both fail,
\(r=\max(a,c)<s=\min(b,d)\). An interior point of this
overlap gives a common point symbol; in its absence the cover
symbol \(\mathbf g_{rs}\) belongs to both supports.
Conversely either type of shared symbol forces failure of both
separation inequalities. Isolated point forms have support
\(\mathcal A_C\), which meets every nonempty support and agrees
with their lack of orthogonality. Thus on the whole form space
\[
 u\perp v\quad\Longleftrightarrow\quad s(u)\cap s(v)=\varnothing.
 \tag{BR13}
\]
Every singleton in \(\mathcal A_C\) occurs as a support:
\(\mathbf p_x\) is represented by \(p_x\), and
\(\mathbf g_{ab}\) by \(i_{ab}\) for a cover pair.

For \(A\subseteq M(L)\) and \(W\subseteq\mathcal A_C\), put
\[
 \mathcal U(A)=\bigcup_{u\in A}s(u),\qquad
 R(W)=\{u\in M(L):s(u)\subseteq W\}.
 \tag{BR14}
\]
Singleton representation gives \(\mathcal U(R(W))=W\).
Equation \textup{(BR13)} gives, for every \(A\),
\[
 A^\perp=R(\mathcal A_C\setminus\mathcal U(A)),
 \qquad
 A^{\perp\perp}=R(\mathcal U(A)).
 \tag{BR15}
\]
The second equality follows from the first and the preceding
singleton identity. Consequently \(R(W)\) is closed, and
\[
 R:\mathcal P(\mathcal A_C)\longrightarrow\Sigma(L),
 \qquad
 \mathcal U:\Sigma(L)\longrightarrow\mathcal P(\mathcal A_C)
 \tag{BR16}
\]
are inverse maps. Both preserve order, and
\(R(W)^\perp=R(\mathcal A_C\setminus W)\).
Thus they preserve every join, every meet and complement, including
empty operations. This proves the atomic powerset realization
with its exact inverse, including the isolated point convention.

\subsection*{The comparison with the quotient argument}

For each symbol of \(\mathcal A_C\), designate a quotient of \(S(C)\):
\[
 v_{\mathbf p_x}=[x^-,x^+],\qquad
 v_{\mathbf g_{ab}}=[a^+,b^-].
 \tag{BR17}
\]
These are exactly the cover quotients of \(S(C)\).
Indeed copies over the same base give the first type; for distinct
bases a cover must start at the upper copy, end at the lower copy,
and have a cover pair as bases.
Every proper quotient of \(S(C)\) contains at least one such
cover quotient: if it contains an entire vertical fiber, use
that vertical quotient; otherwise it has the form
\([a^+,b^-]\), and either an intermediate base supplies a vertical
quotient or the bases form a cover pair.

For \(q\in Q^+(S(C))\), let
\[
 A(q)=\{\alpha\in\mathcal A_C:v_\alpha
                     \text{ is a subquotient of }q\}.
 \tag{BR18}
\]
Two quotients are nonorthogonal exactly when their proper
intersection contains a cover quotient. Hence their orthogonality
is equivalent to disjointness of these sets.
The same singleton argument as in \textup{(BR14)--(BR16)} gives
the inverse complete ortholattice maps
\[
 D(W)=\{q:A(q)\subseteq W\},\qquad
 W(D)=\{\alpha:v_\alpha\in D\}.
 \tag{BR19}
\]
All these sets and maps use the actual split order.

On a designated form quotient one has the literal equality
\[
 A(j_C(u))=s(u)\qquad(u\in E).
 \tag{BR20}
\]
For point symbols this is the vertical cover.
For interval symbols the vertical covers inside
\([a^+,b^-]\) are exactly those over \(a<x<b\), and its
remaining cover quotients are exactly the cover pairs inside
\([a,b]\). This proves \textup{(BR20)} in both cases.
If \(q\) is decomposed into its designated adjacent pieces,
every cover quotient of \(q\) lies in one piece: a cover cannot
cross an intermediate endpoint strictly. Therefore
\[
 A(q)=\bigcup_{d\in D_q}A(d).
 \tag{BR21}
\]
It follows that, with \(R_C(W)=R(W)\cap E\),
\[
 \{q:D_q\subseteq j_C[R_C(W)]\}=D(W),
 \qquad j_C^{-1}(D(W))=R_C(W).
 \tag{BR22}
\]
These are exactly the extension and trace of the split theorem.
Their inverse maps are thereby compared on every element, rather
than only on a collection of generators.

Finally, the regular-open realization and the atomic realization
are related by
\[
 \operatorname{RO}(E,\tau)\longrightarrow\mathcal P(\mathcal A_C),
 \quad U\longmapsto\bigcup_{u\in U}s(u),
 \qquad W\longmapsto R_C(W)
 \tag{BR23}
\]
as inverse complete Boolean maps. This follows from
\textup{(BR7)} and \textup{(BR14)--(BR16)}, restricted to \(E\).
Composing with \(\Phi\) gives the full isolated-point treatment.
Equations \textup{(BR19)--(BR22)} give their exact comparison
with the quotient supports. The common-subquotient proof uses
the same overlap, while the regular-open proof represents its
internal refiners and the atomic proof records its contained
cover quotients. All three complete arguments are thus retained.

\subsection*{The atomic realization as Grothendieck's point-support map}

Retain the nonempty chain \(C\), the set \(\mathcal A_C\), and the
specified support map \(s\) of \textup{(BR11)--(BR13)}.
Michel Hua prints and proves Grothendieck's point-representation
theorem in his paper \cite[Theorem~86.1, p.~414; original locator cote~156--7,
p.~80]{IS_Hua}.  We use the proof printed there.

Instantiate its form set by \(M(L)\), its point set by
\(P=\mathcal A_C\), its disjunction by the actual orthogonality
\(\perp\), and its point assignment by \(|u|=s(u)\).
The comparison on form sets and on point sets is explicitly
\[
 \iota_M:M(L)\longrightarrow M(L),\quad u\longmapsto u,
 \qquad
 \iota_P:\mathcal A_C\longrightarrow P,\quad p\longmapsto p,
 \qquad
 |\iota_M(u)|=\iota_P[s(u)] .
 \tag{HA1}
\]
Both comparison maps have their identity maps as inverses.
For a family \(A\subseteq M(L)\), the source notation
\(\operatorname{cosupp}A\) is \(A^\perp\), by its defining
universal disjunction test.  Applying that equality twice gives
\(\operatorname{supp}A=A^{\perp\perp}\).

The source condition \(\mathrm{Supp1}_P\) is exactly
\textup{(BR13)}.  Its condition \(\mathrm{Supp2}_P\) is verified
by the specified singleton representatives:
\(p_x\) represents \(\{\mathbf p_x\}\), and \(i_{ab}\)
represents \(\{\mathbf g_{ab}\}\) when \(a\lessdot_C b\).
Thus the forward isomorphism in the human theorem is exactly
\[
 A\longmapsto |A|
   =\bigcup_{u\in A}|u|
   =\bigcup_{u\in A}s(u)
   =\mathcal U(A)
 \qquad(A\in\Sigma(L)).
 \tag{HA2}
\]
Its inverse, including its exact domain, is
\[
 W\longmapsto\{u\in M(L):|u|\subseteq W\}
   =R(W)
 \qquad(W\in\mathcal P(\mathcal A_C)).
 \tag{HA3}
\]
The identities
\(\mathcal U(R(W))=W\) and \(R(\mathcal U(A))=A\) for closed \(A\)
are the identities already proved in \textup{(BR14)--(BR16)}.
Their complement identity is
\(\mathcal U(A^\perp)=\mathcal A_C\setminus\mathcal U(A)\).
Consequently the powerset realization is the exact instance of
Grothendieck's theorem proved by Hua.  The choice of point and
cover-gap symbols, their actual singleton representatives, the
isolated-form convention, and the split-quotient diagram remain
the explicit constructions of the preceding proof.

\section{Finite figures, places and absorbed open supports}

A finite datum consists of a finite set $M$, an incidence partial
order $\leq$, a general-refinement partial order $\ll$ with
${\leq}\subseteq{\ll}$, and a symmetric irreflexive relation
$\delta$ called internal disjunction. Put
\[
 [x]=\{z\in M:z\leq x\},\qquad
 \partial[x]=[x]\setminus\{x\},\qquad
 R(x,y)=\{z\leq y:x\ll z\}.
\]
Internal refinement has the following definition, retaining the
whole incidence ideal in the quantifier:
\[
 x\rho y\quad\Longleftrightarrow\quad
 x\ll y\ \text{and}\
 (\forall z\leq y)\,(x\ll z\Longrightarrow z=y).
\]
The strong relational obligations are:
\begin{enumerate}
\item Both orders have the properties just stated.
\item Whenever $x\ll y$, the nonempty set $R(x,y)$ has a least
      element for incidence.
\item Internal disjunction is hereditary under internal refinement:
\[
 x\delta y,\quad x'\rho x,\quad y'\rho y
       \quad\Longrightarrow\quad x'\delta y'.
\]
\item Every two distinct members of one principal incidence ideal
      are internally disjoint:
\[
 u,v\leq x,\quad u\ne v\quad\Longrightarrow\quad u\delta v.
\]
\end{enumerate}
These are the strong Mag~1--4 obligations in the older source's
explicit claim. They are not assertions that the corresponding
weaker, comparable-pair-only variants have the same consequences.

\subsection{Figures, compatibility, disjunction, and restrictions}
The figure family in this finite model is exactly
\[
 \Fig=\{F\subseteq M:
       (\forall x\in F)\,[x]\subseteq F,\quad
       (\forall x,y\in F)\,(x\ne y\Longrightarrow x\delta y)\}.
\]
Incidence of figures means inclusion. The empty figure is included.
For figures define
\[
\begin{aligned}
 F\bowtie G&\quad\Longleftrightarrow\quad F\cup G\in\Fig,\\
 F\parallel G&\quad\Longleftrightarrow\quad
                      F\bowtie G\ \text{and}\ F\cap G=\varnothing,\\
 F\ll G&\quad\Longleftrightarrow\quad
                   (\forall x\in F)(\exists y\in G)\ x\ll y.
\end{aligned}
\]
For strata, $x\bowtie y$ abbreviates $[x]\bowtie[y]$ and
$x\parallel y$ abbreviates $[x]\parallel[y]$.
For $F,K\in\Fig$, the restriction is the specified subset
\[
 F|K=\{x\in F:[x]\ll K\}.
\]
The assertion that each required restriction is a figure is an
obligation of reconstruction, rather than an additional closure
operation hidden in this definition.

The prime-figure core is the following list. It gives the external-carrier reading explicitly: in the manuscript the numbered carrier clause has a change of numbering and an incident-stratum slip, and the formula here fixes the obligation.
\begin{enumerate}
\item $\Fig$ is nonempty, and every family of figures bounded above
      by a figure has a supremum; in this set realization it is the
      union, including the empty union.
\item Each figure is the union of the principal figures $[x]$ for
      $x$ among its strata. Principal figures are exactly the
      nonzero completely join-irreducible figures for inclusion.
\item Compatibility of figures is detected on all pairs of their
      strata.
\item Figure refinement is precisely the displayed stratum test
      and is a partial order.
\item Compatible refinements are incidences: $x\bowtie y$ and
      $x\ll y$ imply $x\leq y$.
\item Every nonempty set of the form $\{y\in F:x\ll y\}$,
      with $x\in M$ and $F\in\Fig$, has a least member for incidence.
\item Internal refinement $\rho$ is transitive.
\end{enumerate}
Here completely join-irreducible means that a nonempty figure
$H=\bigcup_i H_i$, with each $H_i\subseteq H$, equals one of the
$H_i$. The index set may be empty; in that case the union is the
empty figure and cannot equal $H$.

The older relative compatibility and disjunction obligations are
also included. For all $F,G,F',G'\in\Fig$ with $F\bowtie G$,
$F'\ll F$, $G'\ll G$, set $K=F\cap G$. They require
\[
\begin{aligned}
 F'\bowtie G'&\quad\Longleftrightarrow\quad
                  F'|K\bowtie G'|K,\\
 F'\parallel G'&\quad\Longleftrightarrow\quad
                  F'|K\parallel G'|K.
\end{aligned}
\]
In particular every refinement of each of two disjoint figures is
disjoint from every refinement of the other. All empty-figure cases
belong to these quantifiers.

\subsection{Lieux, the older local axioms, and support separation}
The lieux are the refinement-minimal strata:
\[
 \Lieux=\{p\in M:(\forall x\in M)\,(x\ll p\Longrightarrow x=p)\}.
\]
For $F\in\Fig$ and $x\in M$ put
\[
 \ell(F)=\{p\in\Lieux:[p]\ll F\},\qquad
 \ell^\circ(x)=\{p\in\Lieux:p\rho x\}.
\]
The older axioms stated for the finite datum are:
\begin{enumerate}
\item[L1.] For every $x\in M$, $\ell^\circ(x)\ne\varnothing$.
\item[L2.] For all $x,y\in M$,
\[
 x\parallel y\quad\Longleftrightarrow\quad
 (\forall p\in\ell([x]))(\forall q\in\ell([y]))\ p\parallel q.
\]
\item[L3.] If $x\bowtie y$ and $x\ne y$, then
$p\parallel q$ for every $p\in\ell^\circ(x)$ and
$q\in\ell^\circ(y)$.
\item[CL.] For all $x,y\in M$, put $K=[x]\cap[y]$. If every
$p\in\ell([x])\setminus\ell(K)$ and every
$q\in\ell([y])\setminus\ell(K)$ satisfy $p\parallel q$, then
$x\bowtie y$.
\end{enumerate}
The support-separation obligation, in the figure formulation used
for the finite check, is
\[
\begin{gathered}
 G\ll F,\qquad
 (\exists Y\in\Fig)\,[Y\parallel G\ \text{and}\ Y\not\parallel F]
 \\
 \Longrightarrow\quad
 (\exists Z\in\Fig)\,[Z\ll F,\ Z\parallel G,
                              \ Z\not\parallel F].
\end{gathered}
\]
The manuscript first states it for a principal upper figure and a
stratum witness, then prints the figure version as the following
proposition. The finite datum is to satisfy both formulations.
The principal/stratum formulation means: for every $x\in M$ and
$G\ll[x]$, the existence of $y\in M$ with $[y]\parallel G$ and
$[y]\not\parallel[x]$ implies the existence of $z\in M$ with
$z\ll x$, $[z]\parallel G$ and $[z]\not\parallel[x]$.

\subsection{The polar relation used for the older open supports}
The support orthogonality on $M$ is the full figure-disjunction relation:
\[
 x\perp y\quad\Longleftrightarrow\quad
                 [x]\parallel[y].
\]
For every subset $A\subseteq M$ define
\[
 A^\perp=\{x\in M:(\forall a\in A)\ x\perp a\},\qquad
 \cl A=A^{\perp\perp},\qquad
 \Supp(x)=\cl([x]).
\]
The polar of the empty subset is $M$; the orthogonality relation
is irreflexive, so $M^\perp=\varnothing$.
The open support of a stratum and the support attached to a
subset of a figure are
\[
 U_x=\Supp(x)\cap\bigl(\partial[x]\bigr)^\perp,
 \qquad
 S_A=\cl\Bigl(\bigcup_{x\in A}U_x\Bigr)
       \quad(A\subseteq F\in\Fig).
\]
The absorption hypothesis required for every stratum is
\[
                 U_x\subseteq\{y\in M:y\ll x\}.
\]
The quantifier uses general refinement $\ll$. The comparison with
internal refinement $\rho$ is not assumed.

The two failures in one figure mean that there exist a finite datum
satisfying the listed obligations, a figure $F$, and subsets
$A,B,C\subseteq F$ such that
\[
 S_{F\setminus A}\ne S_F\cap S_A^\perp,
 \qquad
 S_{B\cap C}\ne S_B\cap S_C.
\]
The second display is a binary, hence nonempty, meet. The subscripts
$A,B,C$ are subsets of the stratum set of $F$ and need not be
incidence ideals.

\section{One finite figure: absorption with two failed support operations}

\begin{example}[Failure for the open supports of a single figure]\label{ex-forms-openparts}
With the open supports from Grothendieck's earlier construction \cite[cote~156-7, scans~86, 92--93]{GrothCote156-7}, one finite figure can fail both the relative-complement formula and preservation of a nonempty meet, even when every open support belongs to its prescribed refinement ideal.
\end{example}
\sourcecredit{Grothendieck supplies the support-reconstruction proposal, \citet[cote~156-7, scans~86 and 92--93]{GrothCote156-7}; the related formulation is \citet[Theorem~87.1, pp.~417--418]{IS_Hua}, with its declared AI proof production.}

\paragraph{The specified eight-stratum datum.}
The eight-stratum example satisfies its stated older
hypotheses, and both nonempty-meet preservation and relative
complementation fail in one figure. Its complete data are
\[
 M=\{a,b,X,p,e,w,h,g\},\qquad a,b\lhd X,\quad p\rho X,
\]
with no other nonidentity generating incidences or interior
refinements. The lieu graph on $\{a,b,p,e,w,h,g\}$ has edges
\[
 ab,ap,bp,ae,bw,pw,eh,hg,gw.
\]
Internal disjunction adds $Xa,Xb,Xw$. Old full figure-disjointness
has the displayed lieu edges and no edge at $X$.
\par\medskip

\subsection*{First complete finite-figure proof}
\label{ex-forms-openparts:proof}

We prove the entire specified eight-stratum datum, including
its figure axioms. The manuscript passages used here are
cote~156-7, scans~5--8, 15--16,
19--21, 86--87, 90, and 92--94. The exact strong relational obligations agree with those
printed and proved under their hypotheses by Michel Hua
\cite[Theorem 87.1, pp.~417--418]{IS_Hua}. The older carrier clause has
a numbering change and an incident-stratum slip in the manuscript;
the explicit external-carrier formulation below is the one tested.
No extension axiom or geometric realization is added.

\subsection{The datum, all figures, and both refinement relations}

Take
\[
 M=\{a,b,X,p,e,w,h,g\},\qquad V=M\setminus\{X\},\qquad T=\{a,b,p\}.
\]
The incidence order has only the strict relations \(a<X\), \(b<X\).
General refinement \(\ll\) adds \(p\ll X\), with no other strict
relations. Both relations include every identity. Internal disjunction
\(\delta\) is symmetric and irreflexive, with edges
\[
 ab,ap,bp,ae,bw,pw,eh,hg,gw,Xa,Xb,Xw.
\]
Write \([x]=\{y:y\leq x\}\). Internal refinement is defined by
\[
 x\rho y\iff x\ll y\text{ and }
              (\forall z\leq y)(x\ll z\Rightarrow z=y).
\]
It has just the identities and \(p\rho X\). The incidence
refinements \(a\ll X\), \(b\ll X\) fail the displayed internal
test at \(z=a\), \(z=b\), respectively.

The figure family consists of all face-closed \(\delta\)-cliques:
\[
 \F=\{F\subseteq M:
  x\in F\Rightarrow[x]\subseteq F,\quad
  x\neq y\in F\Rightarrow x\delta y\}.
\]
Let \(F_X=[X]=\{a,b,X\}\). It is the only figure containing
\(X\). Indeed any such figure contains \(a,b\), and the only
additional neighbor \(w\) of \(X\) is not adjacent to \(a\).
All other figures are exactly the cliques of the nine-edge graph on
\(V\). They consist of the empty set, its seven vertices, its nine
edges, and its two triangles \(T\) and \(\{b,p,w\}\). These are
all: the neighborhood list below permits no other triangle and no
four-clique. Thus \(\F\) has \(20\) figures.

For figures put
\[
\begin{aligned}
 F\bowtie G&\iff F\cup G\in\F,\\
 F\parallel G&\iff F\bowtie G\text{ and }F\cap G=\varnothing,\\
 F\ll G&\iff(\forall x\in F)(\exists y\in G)\ x\ll y,\\
 F|K&=\{x\in F:[x]\ll K\}.
\end{aligned}
\]
For a point figure \(G\subseteq V\), its refiners are exactly the
point figures \(F\subseteq G\). The refiners of \(F_X\) are
exactly \(F_X\) and all subsets of the triangle \(T\).
The figure \(F_X\) is compatible with itself and exactly the point
figures contained in \(\{a,b\}\). These classifications follow
directly from the three nonidentity general refinements and from
the preceding list of figures.

\subsection{Strong relational and prime-figure obligations}

The two relations are partial orders and incidence is contained in
general refinement: every nonidentity arrow ends at \(X\), so
transitivity adds no further strict arrow and no nontrivial cycle
is possible. For each \(x\ll y\), the incidence carrier set
\[
 R(x,y)=\{z\leq y:x\ll z\}
\]
has a least element. For \(x=y\) it is the singleton \(\{x\}\).
For \((x,y)=(a,X),(b,X),(p,X)\) it is respectively
\(\{a,X\}\), \(\{b,X\}\), \(\{X\}\), with least elements
\(a,b,X\). Internal-disjunction heredity only has to replace
\(X\) by \(p\). The neighbors of \(X\) are \(a,b,w\), and
these are exactly the neighbors of \(p\) among the possible
other endpoints of such an edge. Thus every required replacement
remains a \(\delta\)-edge. The only principal ideal with more than
one member is \(F_X\), whose three distinct pairs \(ab,aX,bX\)
are edges. This proves all four strong relational obligations.

The prime-figure core holds as follows. The family is nonempty and
contains the empty figure. A union of figures bounded by a figure
is face closed and remains a clique inside that upper figure; it is
therefore their supremum for inclusion, including the empty union.
Every figure is the union of its principal figures. Each principal
figure is nonzero and completely join irreducible: a union equal to
\([x]\) must contain \(x\) in one member, which then contains all
of \([x]\). Every nonprincipal nonempty figure is a point clique
with at least two vertices, and is the union of its proper singleton
figures. Thus these are exactly the nonzero completely join
irreducibles.

Compatibility is detected by all pairs of strata: if each
\([x]\cup[y]\), \(x\in F,y\in G\), is a figure, every cross pair
in \(F\cup G\) is a permitted pair, and its faces are already
included; conversely every such principal union is a subfigure of
a compatible union. Figure refinement is the displayed stratum
condition. Its classification above proves reflexivity,
antisymmetry and transitivity: it is inclusion among point figures,
followed only by arrows from subsets of \(T\) to \(F_X\), with no
arrow from \(F_X\) to a point figure.

The compatible-refinement rule \(x\bowtie y, x\ll y\Rightarrow
x\leq y\) needs checking only at \(p\ll X\), since all other
refinements are incidences. The pair \(p,X\) is not compatible,
so it creates no counterinstance. For the external carrier rule,
the nonempty set \(\{y\in F:x\ll y\}\) has a least incidence
member. In a point figure it is the singleton \(\{x\}\), whenever
nonempty. In \(F_X\) the nonempty possibilities are
\(\{a,X\}\), \(\{b,X\}\), or \(\{X\}\), with their least
members as above. Empty carrier sets impose no existence assertion,
including the case \(F=\varnothing\). Finally \(\rho\), consisting
of identities and the single strict arrow \(p\rho X\), is
transitive. This proves all seven core obligations at their stated
external-carrier reading.

Every restriction in the displayed definition is a figure. The full
case table is
\[
\begin{array}{c|cc}
 F|K&K\subseteq V&K=F_X\\ \hline
 F\subseteq V&F\cap K&F\cap T\\
 F=F_X&\{a,b\}\cap K&F_X.
\end{array}
\]
Each entry is a clique with the required faces. This also verifies
restrictions outside the compatible-parent cases.

\subsection{The relative compatibility and disjunction axioms}

Let \(F\bowtie G\), \(F'\ll F\), \(G'\ll G\), and
\(K=F\cap G\). We prove both older relative laws
\[
 F'\bowtie G'\iff F'|K\bowtie G'|K,
 \qquad
 F'\parallel G'\iff F'|K\parallel G'|K.
\]
If both parents are point figures, then \(F'\subseteq F\),
\(G'\subseteq G\). All four figures are inside the clique
\(F\cup G\), so both compatibility assertions hold. The restriction
table gives \(F'|K=F'\cap K\), \(G'|K=G'\cap K\). Since
\(F'\cap G'\subseteq F\cap G=K\), their intersection is empty
exactly when the two restricted figures have empty intersection.
This proves the disjunction equivalence.

If \(F=F_X\) and \(G\) is a point figure, compatibility means
\(G\subseteq\{a,b\}\). Then \(G'\subseteq G\), and \(F'\) is
either a subset of \(T\) or \(F_X\). In the first case
\(F'\cup G'\subseteq T\); in the second it is \(F_X\).
Thus the refiners are compatible. Here \(K=G\),
\(F'|K=F'\cap G\), and \(G'|K=G'\). Again their common
intersection is unchanged by restriction, which proves both laws.
Exchanging the two parents gives the reversed mixed case. If both
parents are \(F_X\), then \(K=F_X\) and each refiner restricts
to itself; both equivalences are identities, including incompatible
refiner pairs such as \(\{p\},F_X\). Empty figures occur in the
point-figure cases and use these same formulas. This exhausts all
compatible-parent pairs, proving the relative axioms rather than
only their disjoint-parent consequence.

\subsection{Lieux, local conditions, and support separation}

The refinement-minimal strata are exactly the seven points \(V\).
For a figure and a stratum define
\[
 \ell(F)=\{v\in V:[v]\ll F\},\qquad
 \ell^\circ(x)=\{v\in V:v\rho x\}.
\]
For a point \(v\), these are \(\ell([v])=\ell^\circ(v)=\{v\}\).
For \(X\) they are
\(\ell(F_X)=T\) and \(\ell^\circ(X)=\{p\}\).
In particular every internal shadow is nonempty, proving L1.

The full stratum disjunction, denoted \(\perp\) for polar purposes,
is \(x\perp y\iff[x]\parallel[y]\). On \(V\) it is the
nine-edge graph above; \(X\) has no full-disjunction neighbor.
In fact its only compatible point strata are its two faces \(a,b\),
whose principal figures intersect \(F_X\). The full neighborhoods
are consequently
\[
\begin{array}{c|l@{\qquad}c|l}
 a&b,p,e&b&a,p,w\\
 p&a,b,w&e&a,h\\
 w&b,p,g&h&e,g\\
 g&h,w&X&\varnothing.
\end{array}
\]
In particular
\begin{equation}\label{IS-OP-src:eq:Tpolar}
              T^\perp=N(a)\cap N(b)\cap N(p)=\varnothing.
\end{equation}
For point pairs, L2 is the equality of the same singleton-shadow
edge test with full disjunction. For a pair involving \(X\), full
disjunction is false. Testing all shadow pairs is also false: for
\(X,v\) it would require \(v\in T^\perp\), and for \(X,X\) it
includes a point tested against itself. This proves L2 in every
case. L3 for distinct compatible point strata is their graph edge.
The only distinct compatible pairs involving \(X\) are \(X,a\)
and \(X,b\); their internal shadows are disjoint since \(p\perp a\)
and \(p\perp b\). Thus L3 holds.

For CL, put \(K=[x]\cap[y]\). For distinct points, \(K\) is
empty and the premise is exactly the edge test, which implies
compatibility. For equal strata, the two shadow differences are
empty and compatibility holds. For \(X\) paired with either face,
that face is \(K\), so one shadow difference is empty and the two
strata are compatible. For \(X\) paired with any other point,
\(K=\varnothing\) and the premise would require that point to
belong to \(T^\perp\), which is impossible by \eqref{IS-OP-src:eq:Tpolar}.
This exhausts CL, including its vacuous-premise cases.

For support separation let \(G\ll F\) and assume a figure \(Y\)
is disjoint from \(G\) but not from \(F\). When \(F\) is a point
figure, \(G\subseteq F\). Equality would contradict the assumed
witness; otherwise choose \(z\in F\setminus G\). The singleton
\(\{z\}\) refines \(F\), is disjoint from \(G\) inside the clique
\(F\), and meets \(F\). It is the required witness.
When \(F=F_X\), a proper refiner is a subset of \(T\). For
\(G\subsetneq T\), choose \(z\in T\setminus G\). The singleton
is disjoint from \(G\), refines \(F_X\), and is not fully disjoint
from \(F_X\), as no point is. For \(G=T\), any point figure
disjoint from \(G\) is empty by \eqref{IS-OP-src:eq:Tpolar}; \(F_X\)
is not disjoint from \(T\) because they share \(a,b\). The only
possible \(Y\) is therefore empty, which is also disjoint from
\(F_X\), contradicting the witness premise. For \(G=F_X\), the
premise again contradicts equality. These cases prove the figure
version. In the principal-upper-figure version each witness just
constructed is a principal singleton, and its point \(z\) satisfies
\(z\ll x\) for the upper stratum \(x\); hence the older stratum
formulation holds as well. Empty upper and lower figures have
already been covered by the equal or proper-subset cases.

\subsection{Open supports, absorption, and both failed identities}

Take polars in the full-disjunction orthoset on \(M\), and put
\[
 \operatorname{Supp}(x)=\cl_M([x]),\qquad
 U_x=\operatorname{Supp}(x)\cap
                  ([x]\setminus\{x\})^\perp,
 \qquad S_A=\cl_M\bigcup_{x\in A}U_x.
\]
Every point singleton is closed. This is checked directly from the
neighborhood table:
\[
\begin{array}{ll}
 N(b)\cap N(p)\cap N(e)=\{a\},&
 N(a)\cap N(p)\cap N(w)=\{b\},\\
 N(a)\cap N(b)\cap N(w)=\{p\},&
 N(a)\cap N(h)=\{e\},\\
 N(b)\cap N(p)\cap N(g)=\{w\},&
 N(e)\cap N(g)=\{h\},\\
 N(h)\cap N(w)=\{g\}.&
\end{array}
\]
These are exactly \(\{v\}^{\perp\perp}\) for the seven points.
Their boundaries are empty, so \(U_v=\{v\}\). Because \(X\) has
no full neighbor, \(\operatorname{Supp}(X)=M\). Its boundary is
\(\{a,b\}\), whose polar is \(\{p\}\). Consequently
\[
                         U_X=\{p\}.
\]
All open supports lie in their prescribed general-refinement ideals:
\(v\ll v\) for every point, and \(p\ll X\). This is the exact
older absorption requirement in \cite[cote~156-7, scan~87]{GrothCote156-7}.

Work in the single figure \(F=F_X\). Since its three open supports
have union \(T\), equation \eqref{IS-OP-src:eq:Tpolar} gives \(S_F=M\).
For \(A=\{a\}\),
\[
 S_A=\{a\},\qquad
 S_{F\setminus A}=S_{\{b,X\}}=\cl\{b,p\}=\{b,p\},
 \qquad S_F\cap S_A^\perp=\{b,p,e\}.
\]
The closure computation follows from
\(\{b,p\}^\perp=\{a,w\}\) and
\(\{a,w\}^\perp=\{b,p\}\). The element \(e\) is thus the
explicit discrepancy in relative complementation.
For \(B=\{a,X\}\), \(C_0=\{a,b\}\),
\[
\begin{aligned}
 S_B&=\cl\{a,p\}=\{a,p,w\},\\
 S_{C_0}&=\cl\{a,b\}=\{a,b,w\},\\
 S_B\cap S_{C_0}&=\{a,w\}\neq\{a\}=S_{B\cap C_0}.
\end{aligned}
\]
Here \(\{a,p\}^\perp=\{b\}\) and
\(\{a,b\}^\perp=\{p\}\), proving the two closures without an
implicit quotient calculation. This is a binary nonempty-meet
failure. The index sets \(A,B,C_0\) are subsets of the stratum set
of \(F\); \(B\) need not be face closed. That is precisely the
older proposed subset calculus, not an additional axiom requiring
these indices to be figures.

\subsection{The exact map from Michel Hua's published counterexample}

Michel Hua's Counterexample 86.3 \cite[p.~416]{IS_Hua} uses the path
\(A'-A-B-B'\). The relabelling
\[
 A'\mapsto e,\quad A\mapsto h,\quad B\mapsto g,\quad B'\mapsto w
\]
is an orthogonality isomorphism to the induced path
\(H=\{e,h,g,w\}\) in the present graph; its inverse reads the
four corresponding labels. Its six closed sets are
\[
 \varnothing,\quad\{h\},\quad\{g\},\quad
 \{e,g\},\quad\{h,w\},\quad H.
\]
The two proper nontrivial inclusion chains are displayed below. Define
\[
 \Psi:\C(H)\longrightarrow\C(M),\qquad
 \Psi(Z)=\begin{cases}Z,&Z\neq H,\\M,&Z=H.\end{cases}
\]
All six images are closed. In \(M\), the complement pairs are still
\[
 \varnothing\leftrightarrow M,\quad
 \{h\}\leftrightarrow\{e,g\},\quad
 \{g\}\leftrightarrow\{h,w\},
\]
as the neighborhood table proves. Inclusion between the four
proper nonzero members has only the two chains
\(\{h\}\subset\{h,w\}\) and
\(\{g\}\subset\{e,g\}\), just as in \(\C(H)\).
For incomparable members the meet is empty. Their join is \(M\),
since the intersection of their displayed polars is empty. Comparable
pairs have their ordinary larger and smaller members as join and
meet. Thus \(\Psi\) preserves every binary operation and both
bounds, and hence all joins and meets because its domain is finite.
It preserves complements as displayed. The inverse on its image is
\(Z\mapsto Z\cap H\), proving injectivity and order reflection.
This is a complete ortholattice embedding with an exact inverse on
its image.

The four-point path alone, equipped with point incidence and identity
refinement, has \(\cl_H\{e\}=\{e,g\}\). Its endpoint open support
would not be contained in the endpoint's singleton refinement ideal.
In the eight-stratum datum the additional points and relations give
\(\cl_M\{e\}=\{e\}\), while the support embedding \(\Psi\)
retains Hua's six-element obstruction. This is the precise extension
of the published example that verifies the stronger absorption and
figure obligations. No minimality assertion about eight strata, and
no assertion that every other four-stratum model fails, follows from
this calculation. Hua's own limit paragraph on p.~417 is respected:
his path example alone does not assert the full older figure axioms
and L1 obligations verified above.

\section{Second complete finite-figure proof}

\begin{proof}[Second complete finite-figure proof]
We verify every stated obligation before computing the two
failures. In particular, compatibility, restriction, full disjunction,
and the polar relation will all be obtained from the same figure family.

\paragraph{The orders and the primitive relation.}
Write
\[
 \begin{aligned}
 L&=\{a,b,p,e,w,h,g\},&
 T&=\{a,b,p\},\\
 F_0&=\{a,b,X\},&
 H&=\{a,b,p,X\}.
 \end{aligned}
\]
Let the incidence order consist of the diagonal together with
\(a\leq X\) and \(b\leq X\), and let the general-refinement order
consist of the diagonal together with
\[
 a\ll X,\qquad b\ll X,\qquad p\ll X.
\]
There is no further nonidentity pair in either relation. Every
nonidentity pair ends at \(X\), and no such pair begins there.
Consequently both relations are transitive and antisymmetric; their
diagonals make them reflexive. The incidence order is contained in
general refinement.

The primitive internal-disjunction relation \(\delta\) is symmetric,
has no diagonal pairs, and has the following unordered pairs:
\[
 \{ab,ap,bp,ae,bw,pw,eh,hg,gw,Xa,Xb,Xw\}.
\]
Here, for example, the symbol \(ab\) denotes the unordered pair
\(\{a,b\}\); it does not denote a product. This supplies an exact
set-theoretic interpretation of each edge in the predecessor statement.
The identity map on the displayed eight names sends its incidence
generators to the two nonidentity incidence pairs just specified. We
next check that its interior-refinement generator also has exactly the
asserted interpretation.

The principal incidence ideals are
\[
 [t]=\{t\}\quad(t\in L),\qquad [X]=F_0.
\]
For \(x\ll y\), the carrier set
\(R(x,y)=\{z\leq y:x\ll z\}\) has the following complete list of
values:
\[
 \begin{array}{c|c|c}
 (x,y)&R(x,y)&\text{least incidence member}\\ \hline
 (x,x)&\{x\}&x\\
 (a,X)&\{a,X\}&a\\
 (b,X)&\{b,X\}&b\\
 (p,X)&\{X\}&X
 \end{array}
\]
The first row includes every \(x\in M\). The definition with the
whole principal ideal therefore gives
\[
 \rho=\{(x,x):x\in M\}\cup\{(p,X)\}.
\]
For example, the element \(z=a\leq X\) excludes \(a\rho X\),
because \(a\ll a\) and \(a\ne X\). The analogous element \(b\)
excludes \(b\rho X\). This proves, by the identity map in both
directions, the agreement between the predecessor's stated interior
generator and the relation derived from the specified general order.
It also proves transitivity of \(\rho\): its sole nonidentity pair
cannot be followed or preceded by another nonidentity pair.

To check heredity of \(\delta\) under \(\rho\), the only
nonidentity replacement of an argument is \(X\mapsto p\).
The \(\delta\)-neighbors of \(X\) are \(a,b,w\), and each is a
\(\delta\)-neighbor of \(p\). There is no pair \(X\delta X\),
so a true premise never requires replacing two arguments equal to
\(X\). This proves every instance of internal-disjunction heredity.
The only principal ideal with more than one element is \(F_0\),
whose distinct pairs are \(ab,aX,bX\); all three are in \(\delta\).
Thus the strong principal-ideal disjunction axiom holds for every
distinct pair, including the incomparable pair \(a,b\). Together
with the order and carrier checks, these prove all four strong
relational obligations.

\paragraph{The entire figure family.}
A figure is an incidence lower set whose distinct elements are
pairwise \(\delta\)-related. An incidence lower set containing
\(X\) contains \(a,b\). Its only possible additional
\(\delta\)-neighbor of \(X\) is \(w\), but \(a\delta w\) is
false. Hence its only possible value is \(F_0\), and \(F_0\)
is indeed a figure.

Every subset of \(L\) is an incidence lower set. The figures
contained in \(L\) are therefore exactly the cliques of the
nine-edge graph displayed in the predecessor. They consist of
the empty set, the seven singletons, the nine edges, and the two
triangles
\[
 \{a,b,p\},\qquad \{b,p,w\}.
\]
Here is a check of completeness. The vertices \(e,h,g\) each
have two neighbors which are not adjacent to each other, so none
can belong to a triangle. The induced graph on \(\{a,b,p,w\}\)
has all edges except \(aw\). Its only triangles are the two
listed above, and it has no clique of size four. Thus the figure
family has exactly twenty members:
\[
 \begin{gathered}
 \varnothing;\quad
 \{a\},\{b\},\{p\},\{e\},\{w\},\{h\},\{g\};\\
 \{a,b\},\{a,p\},\{b,p\},\{a,e\},\{b,w\},\{p,w\},
 \{e,h\},\{h,g\},\{g,w\};\\
 \{a,b,p\},\{b,p,w\};\qquad F_0.
 \end{gathered}
\]
All later quantifiers over figures refer to this family, denoted
\(\mathcal F\).

For cliques \(C,D\subseteq L\), compatibility means exactly that
\(C\cup D\) is a clique. Their full disjunction means that this
union is a clique and \(C\cap D=\varnothing\). Equivalently,
every ordered cross-pair \((c,d)\in C\times D\) belongs to
\(\delta\); the absence of diagonal pairs already enforces the
empty intersection. The remaining compatibility and disjunction
rules are
\[
 \begin{aligned}
 F_0\bowtie C&\ \Longleftrightarrow\ C\subseteq\{a,b\}
       &&(C\subseteq L),\\
 F_0\bowtie F_0&,\qquad
 F_0\parallel Y&\ \Longleftrightarrow\ Y=\varnothing
       &&(Y\in\mathcal F).
 \end{aligned}
\]
For the last assertion, a compatible nonempty clique is contained
in \(\{a,b\}\) and therefore intersects \(F_0\); the figure
\(F_0\) also intersects itself. The empty figure has empty
intersection with every figure and is compatible with every figure.

In particular the full stratum relation
\(x\perp y\Longleftrightarrow[x]\parallel[y]\) has exactly the
nine displayed edges on \(L\), and no pair involving \(X\).
This derives the last sentence of the predecessor statement from
the figure definition. It also gives the exact relation map to the
primitive data: the identity map
\[
 \operatorname{id}_M:(M,\perp)\longrightarrow(M,\delta)
\]
preserves all relation pairs, since those nine edges occur in
\(\delta\). Its reverse identity fails to preserve the three
pairs \(Xa,Xb,Xw\). For \(Xa\) and \(Xb\), the corresponding
principal figures have nonempty intersection. For \(Xw\), their
union is not a figure because it contains \(a,w\). These are
explicit obstructions to the reverse relation map.

\paragraph{The principal-figure map and the prime-figure core.}
Define
\[
 j:M\longrightarrow\mathcal F,\qquad j(x)=[x].
\]
The map is injective, and for all \(x,y\in M\),
\[
 [x]\subseteq[y]\ \Longleftrightarrow\ x\leq y,\qquad
 [x]\ll[y]\ \Longleftrightarrow\ x\ll y.
\]
For the first equivalence, apply inclusion to \(x\in[x]\) in
one direction, and transitivity of incidence in the other.
For the second, \([x]\ll[y]\) applied to \(x\) supplies
\(z\leq y\) with \(x\ll z\), whence \(x\ll y\). Conversely,
if \(x\ll y\), every \(z\leq x\) satisfies \(z\ll y\), so
the single element \(y\in[y]\) witnesses refinement for every
element of \([x]\). Compatibility and full disjunction of strata
are pulled back along \(j\) by their definitions.

For any figure \(F\), its deployment through principal figures is
exactly its displayed stratum subset:
\[
 d(F):=\{x\in M:[x]\subseteq F\}=F,\qquad
 F=\bigcup_{x\in F}[x].
\]
The inclusion from right to left in the first equality uses the
lower-set condition; the reverse uses \(x\in[x]\).
These identities give explicit inverse maps between a figure and
its deployment in this finite realization. They do not discard the
principal-figure structure.

Let a family \((F_i)_{i\in I}\) of figures have a figure upper
bound \(B\) for inclusion. Its union is a lower set. Every pair
of distinct elements in the union is a pair in \(B\), so it is
\(\delta\)-related. The union is therefore a figure and is its
least upper bound. For \(I=\varnothing\), this union is the
empty figure. Thus the required bounded arbitrary suprema exist.

Every \([x]\) is nonzero and completely join-irreducible. Indeed,
if \([x]=\bigcup_i F_i\), some member contains \(x\), and its
lower-set property forces it to contain all of \([x]\); hence
that member equals \([x]\). Conversely, a nonzero completely
join-irreducible figure \(F\) equals one member of its canonical
union \(\bigcup_{x\in F}[x]\), and is principal. This includes
the specified empty-family convention.

Compatibility is detected by all pairs of strata. The forward
implication follows because \([x]\cup[y]\) is a lower subset
of the figure \(F\cup G\). Conversely, suppose
\([x]\bowtie[y]\) for every \(x\in F\), \(y\in G\).
The union \(F\cup G\) is already a lower set. Pairs within
one member are \(\delta\)-related, and each distinct cross-pair
belongs to the figure \([x]\cup[y]\). Thus \(F\cup G\) is a
figure. This proof also covers an empty member.

The finite-type realization by lower subsets of pairwise
compatible strata has exactly the same figures. Indeed, a
lower subset \(A\) which is a figure has compatible principal
pairs, since their unions are lower subsets of \(A\).
Conversely, pairwise compatibility of its principal figures
forces \(x\delta y\) for every distinct \(x,y\in A\), so
the lower subset is a figure by the original definition.
Its finite-type property is its finite union of principal
figures. The correspondence between the two set realizations
is therefore the identity with identity inverse.

The stratum-test definition of figure refinement has the following
complete form:
\[
 \begin{aligned}
 C\ll D&\ \Longleftrightarrow\ C\subseteq D
       &&(D\subseteq L, C\in\mathcal F),\\
 C\ll F_0&\ \Longleftrightarrow\
   C=F_0\ \text{or}\ C\subseteq T
       &&(C\in\mathcal F).
 \end{aligned}
\]
In the first row every predecessor of an element of \(L\) is
that element itself. In the second row, the union of the general
refinement ideals of \(a,b,X\) is \(H\); the figures contained
in \(H\) are exactly \(F_0\) and the subsets of \(T\).
All subsets of \(T\) are figures because \(T\) is a triangle.

These formulas prove reflexivity. They prove antisymmetry for
two cliques by ordinary inclusion; a nontrivial refinement into
\(F_0\) cannot reverse, since \(X\) refines no element of a
clique. For transitivity with clique upper figure, all three
figures are nested cliques. With upper figure \(F_0\), either
the middle figure is \(F_0\), or it is a subset of \(T\), in
which case every figure refining it is a further subset of \(T\).
This proves that the prescribed refinement is a partial order.

The compatible-refinement incidence clause for strata also holds.
Every nonidentity refinement except \(p\ll X\) is already an
incidence. The pair \(p,X\) is incompatible, since
\(\{p\}\cup F_0\) is not a figure. Identity refinements are
incidences. This checks every pair.

The corresponding statement for compatible figures holds by
the same explicit refinement table. With clique upper figure
\(G\), refinement already means inclusion. With upper figure
\(F_0\), a compatible refining clique is contained in
\(\{a,b\}\), and the remaining refining figure is \(F_0\)
itself. Thus \(F\bowtie G\) and \(F\ll G\) imply
\(F\subseteq G\) in this model.

Here is the full external-carrier map. Its domain is
\[
 D_c=\{(x,F)\in M\times\mathcal F:
                   C(x,F):=\{y\in F:x\ll y\}\ne\varnothing\}.
\]
For a clique \(F\subseteq L\), the set \(C(x,F)\) is
\(\{x\}\) when \(x\in F\) and is empty otherwise. For
\(F=F_0\), all values are
\[
 \begin{array}{c|c|c}
 x&C(x,F_0)&\text{least incidence member}\\ \hline
 a&\{a,X\}&a\\
 b&\{b,X\}&b\\
 p&\{X\}&X\\
 X&\{X\}&X\\
 e,w,h,g&\varnothing&\text{undefined}
 \end{array}
\]
The function \(c:D_c\to M\) given by the last column is the
required least-member map. In particular \(c(p,F_0)=X\) even
though \(p\notin F_0\). The definition's reference to a nonempty
carrier set is thus checked on every nonempty carrier set, with
all empty sets displayed. There are necessarily empty sets, for
example \(C(x,\varnothing)=\varnothing\); no least member is
asserted for them. This states the nonempty domain explicitly and
does not restrict the stratum to one incident to the figure.
All clauses of the prime-figure core are now proved.

The uniqueness formulation beside the revised carrier clause
on scan 7 also follows here. If \(x\rho y\), \(x\rho y'\),
and \(y\bowtie y'\), apply the external carrier to
\([y]\cup[y']\). Its least member \(z\) satisfies
\(x\ll z\), \(z\leq y\), and \(z\leq y'\), since both
\(y,y'\) are in its carrier set. The whole-ideal definition
of the two internal refinements gives \(z=y=y'\).

\paragraph{Restrictions and relative compatibility and disjunction.}
For any stratum \(x\) and figure \(K\), the exact stratum
test for restriction simplifies by the following proved equivalence:
\[
 [x]\ll K\ \Longleftrightarrow\
              (\exists y\in K)\ x\ll y.
\]
The forward implication uses \(x\in[x]\). In the reverse
direction, every \(z\leq x\) satisfies \(z\ll y\), so the
same \(y\) works for all of \([x]\). Consequently the original
restriction map is exactly
\[
 F|K=F\cap\{x\in M:(\exists y\in K)\ x\ll y\}.
\]
Thus for every figure \(F\),
\[
 F|K=F\cap K\quad(K\subseteq L),\qquad F|F_0=F\cap H.
\]
For clique \(F\), both results are clique subsets. For \(F=F_0\)
and clique \(K\), the intersection is a subset of \(\{a,b\}\);
for \(F=K=F_0\), it is \(F_0\). This proves that every one of
the required restrictions is a figure, including restrictions
to or of the empty figure.

Consider compatible upper figures \(F,G\), refinements
\(F'\ll F\), \(G'\ll G\), and \(K=F\cap G\). There are
three exhaustive cases.

First, let \(F,G\subseteq L\). Then \(F'\subseteq F\) and
\(G'\subseteq G\); all their unions are clique subsets of the
clique \(F\cup G\). Hence both sides of the relative
compatibility assertion hold. Moreover,
\[
 (F'|K)\cap(G'|K)=(F'\cap K)\cap(G'\cap K)=F'\cap G',
\]
because the last intersection is already contained in \(F\cap G\).
Compatibility having been checked on both sides, the identical
intersection test proves the relative disjunction equivalence.

Second, let \(F=F_0\) and \(G\subseteq L\). Compatibility
forces \(G\subseteq\{a,b\}\), so \(K=G\) and
\(G'\subseteq G\). The figure \(F'\) is either \(F_0\) or
a subset of the triangle \(T\). Its union with \(G'\) is
respectively \(F_0\) or a subset of \(T\), and is a figure.
The restrictions are \(F'|K=F'\cap G\) and \(G'|K=G'\),
which are compatible. Their intersection is again exactly
\(F'\cap G'\), proving disjunction as well. The permutation
\((F,G,F',G')\mapsto(G,F,G',F')\) preserves all hypotheses
and both symmetric conclusions; it proves the case \(G=F_0\)
with clique \(F\) by this explicit interchange.

Finally, let \(F=G=F_0\). Every refinement of \(F_0\) is
contained in \(H\), so restriction to \(K=F_0\) is the
identity on both \(F'\) and \(G'\). Each asserted equivalence
is then an equality of identical predicates. This argument covers
incompatible pairs of refinements as well as compatible ones.

The cases include all empty upper and lower figures. If in
addition \(F\parallel G\), then \(K=\varnothing\), both
restrictions are empty, and \(\varnothing\parallel\varnothing\)
holds. The relative disjunction equivalence therefore proves the
claimed disjunction of every pair of refinements of disjoint
figures.

\paragraph{Lieux and the local axioms.}
The refinement-minimal strata are exactly \(L\). Every element
of \(L\) has itself as sole predecessor, whereas \(X\) has
the three additional predecessors \(a,b,p\). Their images
\(t\mapsto[t]=\{t\}\) are exactly the minimal nonzero figures
for refinement: a clique with more than one element has a proper
singleton refinement, and \(F_0\) has the proper singleton
refinement \(\{p\}\). The inverse map sends a minimal nonzero
figure to its unique element. This gives the exact comparison
with the primary definition through minimal nonzero figures.

The lieu maps of all figures and all strata are
\[
 \begin{aligned}
 \ell(C)&=C&&(C\subseteq L, C\in\mathcal F),&
 \ell(F_0)&=T,\\
 \ell^\circ(t)&=\{t\}&&(t\in L),&
 \ell^\circ(X)&=\{p\}.
 \end{aligned}
\]
In particular every interior-lieu set is nonempty, proving
\(\mathrm{L1}\).

For clarity, the full-disjunction neighborhoods are
\[
 \begin{array}{c|c@{\qquad}c|c}
 t&N(t)&t&N(t)\\ \hline
 a&\{b,p,e\}&b&\{a,p,w\}\\
 p&\{a,b,w\}&e&\{a,h\}\\
 w&\{b,p,g\}&h&\{e,g\}\\
 g&\{h,w\}&X&\varnothing
 \end{array}
 \qquad N(t):=\{u\in M:u\perp t\}.
\]
In particular,
\[
 N(a)\cap N(b)=\{p\},\qquad
 N(a)\cap N(b)\cap N(p)=\varnothing.
\]

For \(\mathrm{L2}\), when both strata are lieux, the two
lieu sets are their singletons, and the asserted equivalence is
the same disjunction predicate. When one stratum is \(X\)
and the other a lieu \(t\), its right side would require
\(t\in N(a)\cap N(b)\cap N(p)\), which is impossible; its
left side also fails because \(X\) has no full-disjunction
neighbor. For the pair \(X,X\), the right side fails already
on the pair \(a,a\), and the left side fails by irreflexivity.
This proves all pairs in \(\mathrm{L2}\).

For \(\mathrm{L3}\), two distinct compatible lieux form an
edge, so their singleton interior-lieu sets are disjoint in the
required full sense. The only distinct compatible stratum pairs
involving \(X\) are \(X,a\) and \(X,b\). Their interior-lieu
pairs are \(p,a\) and \(p,b\), both edges of the full relation.
This proves \(\mathrm{L3}\).

For \(\mathrm{CL}\), equal strata are already compatible.
For distinct lieux, the intersection of their principal figures
is empty, so the premise is exactly full disjunction of the two
lieux, which implies compatibility. For \(X,a\) or \(X,b\),
one of the two outside-lieu sets is empty, and compatibility is
already verified. For \(X,t\) with
\(t\in\{p,e,w,h,g\}\), the principal intersection is empty;
the premise would place \(t\) in the empty triple intersection
of neighborhoods above, and thus is false. Interchanging the
two coordinates leaves the premise and conclusion unchanged.
These cases prove every instance of \(\mathrm{CL}\), including
the vacuous premises with an empty outside-lieu set.

\paragraph{Both support-separation formulations.}
We construct witnesses within the required refinement, rather
than infer the figure formulation from the stratum formulation.
Let \(G\ll F\) and suppose a figure \(Y\) satisfies
\(Y\parallel G\) and \(Y\not\parallel F\).

For a clique upper figure \(F\subseteq L\), refinement means
\(G\subseteq F\). The witness excludes \(G=F\), so choose
\(z\in F\setminus G\) and put \(Z=\{z\}\). The clique
condition on \(F\) shows \(Z\parallel G\), and inclusion
shows \(Z\ll F\). Since \(Z\cap F=Z\ne\varnothing\),
we have \(Z\not\parallel F\). When \(F=\varnothing\),
refinement forces \(G=\varnothing\), so the supposed witness
does not exist; this accounts for that case as well.

For \(F=F_0\), the choice \(G=F_0\) is again excluded by
the witness. Otherwise \(G=C\subseteq T\). If \(C=T\),
no nonempty figure is disjoint from \(C\). Indeed \(F_0\)
is not, and a nonempty clique disjoint from \(C\) would have
each of its elements in
\(N(a)\cap N(b)\cap N(p)=\varnothing\). The empty figure is
disjoint from \(F_0\), so it cannot be the assumed witness.
Thus this case does not occur. For \(C\subsetneq T\), choose
\(z\in T\setminus C\) and again put \(Z=\{z\}\). The
triangle \(T\) gives \(Z\parallel C\); every \(z\in T\)
refines \(X\), so \(Z\ll F_0\); and the earlier full
disjunction rule gives \(Z\not\parallel F_0\). This proves
the figure separation axiom in every case.

For the principal formulation, if the upper stratum is a lieu
\(t\), the only figures refining \([t]\) are
\(\varnothing\) and \(\{t\}\). A witness excludes the latter,
and for the former we take the stratum \(z=t\). It satisfies
\(z\ll t\), \([z]\parallel\varnothing\), and
\([z]\not\parallel[t]\). If the upper stratum is \(X\),
the preceding analysis excludes \(G=F_0\) and \(G=T\)
even for arbitrary figure witnesses. For every remaining
\(G\subsetneq T\), the same choice \(z\in T\setminus G\)
is a stratum with \(z\ll X\), \([z]\parallel G\), and
\([z]\not\parallel[X]\). This proves exactly the required
stratum witness, including its general-refinement condition.

\paragraph{Polars, supports, and the exact primary-source maps.}
For \(A\subseteq M\), use the full relation just derived and put
\[
 A^\perp=\{x\in M:(\forall a\in A)\ x\perp a\},\qquad
 \cl A=A^{\perp\perp}.
\]
Symmetry gives \(A\subseteq A^{\perp\perp}\): an element of
\(A\) is perpendicular to every element of \(A^\perp\).
The polar reverses inclusion. Applying extensivity to \(A^\perp\)
and reversing \(A\subseteq A^{\perp\perp}\) gives both
inclusions in \(A^{\perp\perp\perp}=A^\perp\). These facts
prove monotonicity and idempotence of \(\cl\). The closed
subsets form a complete inclusion lattice, whose meets are
intersections and whose joins are closures of unions: an
intersection of closed subsets contains its closure by
monotonicity, and a closed upper bound of a union contains its
closure. The opposite inclusions follow from extensivity.

On this lattice the cosupport map is exactly
\[
 c_\perp:\{S\subseteq M:S=\cl S\}\longrightarrow
          \{S\subseteq M:S=\cl S\},\qquad S\longmapsto S^\perp.
\]
The triple-polar identity shows that its values are closed, and
\(c_\perp(c_\perp(S))=S\) for closed \(S\). Thus its inverse
is itself and it reverses inclusion. This is the explicit
cosupport anti-involution denoted \(C_M\) in the primary
relative-complement formula.

Because \(M\) is nonempty and \(\perp\) is irreflexive,
\(M^\perp=\varnothing\); hence
\(\cl\varnothing=\varnothing\) and \(\cl M=M\).
For every stratum \(x\),
\[
 \{x\}^\perp=[x]^\perp,\qquad
 \cl\{x\}=\cl[x].
\]
One inclusion of polars follows from \(x\in[x]\). For the
other, if \([y]\parallel[x]\) and \(z\leq x\), the figure
\([y]\cup[z]\) is a lower subset of \([y]\cup[x]\), and
\([y]\cap[z]=\varnothing\). Thus \(y\perp z\) for every
\(z\in[x]\). This is the exact identification between the
support generated by a single stratum and the principal-figure support
generated by its principal incidence figure. The inclusion
\(\{x\}\hookrightarrow[x]\) induces equality after closure;
the maps between the resulting equal closed subsets are both
the identity.

The neighborhood table directly gives
\[
 \begin{array}{c|c|c}
 t&\{t\}^\perp&\{t\}^{\perp\perp}\\ \hline
 a&\{b,p,e\}&\{a\}\\
 b&\{a,p,w\}&\{b\}\\
 p&\{a,b,w\}&\{p\}\\
 e&\{a,h\}&\{e\}\\
 w&\{b,p,g\}&\{w\}\\
 h&\{e,g\}&\{h\}\\
 g&\{h,w\}&\{g\}\\
 X&\varnothing&M
 \end{array}
\]
For example, the second polar for \(a\) is
\(N(b)\cap N(p)\cap N(e)=\{a\}\); the other rows are the
same explicit intersections of the displayed neighborhoods.
Therefore
\[
 \Supp(t)=\{t\}\quad(t\in L),\qquad \Supp(X)=M.
\]
The boundaries are empty for lieux and equal to \(\{a,b\}\)
for \(X\). Their polars are respectively \(M\) and
\(N(a)\cap N(b)=\{p\}\). It follows that all open supports
are
\[
 U_t=\{t\}\quad(t\in L),\qquad U_X=\{p\}.
\]
Every one is absorbed by its prescribed general-refinement ideal:
those ideals are \(\{t\}\) for \(t\in L\) and \(H\) for
\(X\). The comparison with internal refinement can also be
computed, without changing the absorption axiom:
\[
 \{y:y\rho t\}=\{t\}\quad(t\in L),\qquad
 \{y:y\rho X\}=\{p,X\}.
\]
The inclusion \(U_X\hookrightarrow\{p,X\}\) is proper;
the element \(X\) witnesses that fact. In this model the
inclusion \(L\hookrightarrow M\) sends \(\ell^\circ(x)\)
bijectively onto \(U_x\) for every \(x\).

Here are the further explicit comparisons with the earlier
open-support formulations. The formula in Grothendieck's text \cite[cote~156-7, scan~87 (his p.~86)]{GrothCote156-7} is
\(\operatorname{supp}(x)\cap\operatorname{cosupp}(\partial x)\).
Under the principal-figure map \(j\), the boundary is exactly
\([x]\setminus\{x\}\); the preceding equality identifies
the two support conventions, and the cosupport is the polar
for full disjunction. Thus the identity on each resulting
subset of \(M\) sends that formula to \(U_x\), with the
identity as inverse.

For the refinement and restriction descriptions printed on
scan 90, manuscript p.~89, define their exact set expressions
in the present datum by
\[
 \begin{aligned}
 V_x&=\{y\in M:y\ll x, [y]\parallel\partial[x]\},\\
 W_x&=\{y\in M:y\ll x, [y]|\partial[x]=\varnothing\}.
 \end{aligned}
\]
The boundaries here are themselves figures. For a lieu \(t\),
the only candidate is \(t\), its boundary is empty, and both
tests hold. For \(X\), the candidates are \(a,b,p,X\),
and their restrictions to the boundary are
\[
 \begin{array}{c|cccc}
 y&a&b&p&X\\ \hline
 [y]|\{a,b\}&\{a\}&\{b\}&\varnothing&\{a,b\}
 \end{array}
\]
Full disjunction from \(\{a,b\}\) holds for precisely the
same candidate \(p\). Thus
\[
 V_x=W_x=U_x\qquad(x\in M),
\]
with identity maps and inverses on the displayed sets. This is
a computation of those descriptions for this datum.

The carrier maps also realize the description in the margin of
scan 90. For every \(y\ll x\), define
\[
 \varphi_{y,x}:[y]\longrightarrow[x],\qquad
          u\longmapsto c(u,[x]).
\]
This is defined because \(u\leq y\ll x\) implies \(u\ll x\).
For \(y=x\) it is the identity on \([x]\). The remaining
maps are \(\varphi_{a,X}(a)=a\),
\(\varphi_{b,X}(b)=b\), and \(\varphi_{p,X}(p)=X\).
They are all incidence-order preserving. The map is constant
with value \(x\) exactly when \(y\in U_x\): for a lieu
\(x\), it is the unique map on its singleton; for \(x=X\),
only \(y=p\) has this property, since the identity on
\(F_0\) has the three distinct values \(a,b,X\). This gives
the actual maps behind the primary constant-carrier
description. The one-circle relation in scans 6--7 corresponds
to the computed \(\rho\), while the open-support membership
called two-circle interior refinement in the margin of scan 90
corresponds to \(y\in U_x\). Their relation inclusion and its
properness at \(x=X\) were computed above.

Each \(U_x\) is closed, since it is one of the singleton lieu
supports in the table. Also, for distinct compatible strata
\(x,y\), every member of \(U_x\) is fully disjoint from
every member of \(U_y\), by the proved identification with
interior-lieu sets and \(\mathrm{L3}\). Thus the corresponding
open-support assertions on scans 92--93 hold in this datum as
well.

For the proposed calculus on subsets of a fixed figure in
\cite[cote~156-7, scans~92--94 (his pp.~91--93)]{GrothCote156-7},
deployment identifies a figure with its set of strata by the
already proved inverse maps \(F\mapsto d(F)=F\) and
\(A\mapsto\bigcup_{x\in A}[x]\) on incidence lower subsets.
The domain in that calculus is then the full powerset of this
stratum set. For an arbitrary subset the expression used is
exactly
\[
 S_A=\cl\Bigl(\bigcup_{x\in A}U_x\Bigr).
\]
This last assignment is defined for every subset, irrespective
of whether the subset is an incidence lower set. We retain that
domain in the following computation.

\paragraph{The complete support map for the fixed figure.}
Take the figure \(F_0\) and define the set bijection
\[
 f:F_0\longrightarrow T,\qquad
 f(a)=a,\quad f(b)=b,\quad f(X)=p.
\]
Its inverse sends \(a,b,p\) to \(a,b,X\), respectively.
The direct-image map
\(f_*:\mathcal P(F_0)\to\mathcal P(T)\), \(A\mapsto f[A]\),
has inverse \(B\mapsto f^{-1}[B]\). Bijection proves that
these maps preserve arbitrary unions, intersections, and
relative complements. They are the explicit Boolean
isomorphism used to calculate the open-support union, since
\(U_x=\{f(x)\}\) for every \(x\in F_0\). Accordingly,
\[
 S_A=\cl(f[A])\qquad(A\subseteq F_0).
\]
The closure operation after this bijection has the following
complete table; each middle entry is an intersection of rows
of the neighborhood table, and the right entry is its polar.
\[
 \begin{array}{c|c|c|c}
 A&f[A]&(f[A])^\perp&S_A\\ \hline
 \varnothing&\varnothing&M&\varnothing\\
 \{a\}&\{a\}&\{b,p,e\}&\{a\}\\
 \{b\}&\{b\}&\{a,p,w\}&\{b\}\\
 \{X\}&\{p\}&\{a,b,w\}&\{p\}\\
 \{a,b\}&\{a,b\}&\{p\}&\{a,b,w\}\\
 \{a,X\}&\{a,p\}&\{b\}&\{a,p,w\}\\
 \{b,X\}&\{b,p\}&\{a,w\}&\{b,p\}\\
 F_0&T&\varnothing&M
 \end{array}
\]
For completeness, the two-element entries use
\[
 \begin{aligned}
 N(a)\cap N(b)&=\{p\},& N(p)&=\{a,b,w\},\\
 N(a)\cap N(p)&=\{b\},& N(b)&=\{a,p,w\},\\
 N(b)\cap N(p)&=\{a,w\},&
 N(a)\cap N(w)&=\{b,p\}.
 \end{aligned}
\]
The triple entry uses the empty triple neighborhood
intersection already computed.

Choose \(A=\{a\}\). Then
\[
 \begin{aligned}
 S_{F_0\setminus A}&=S_{\{b,X\}}=\{b,p\},\\
 S_{F_0}\cap S_A^\perp
   &=M\cap\{a\}^\perp=\{b,p,e\}.
 \end{aligned}
\]
The element \(e\) belongs to the second set and not the first,
so the required relative-complement formula fails.

For the meet failure, choose
\(B=\{a,b\}\) and \(C=\{a,X\}\). Then
\[
 \begin{aligned}
 S_{B\cap C}&=S_{\{a\}}=\{a\},\\
 S_B\cap S_C
   &=\{a,b,w\}\cap\{a,p,w\}=\{a,w\}.
 \end{aligned}
\]
The element \(w\) witnesses the inequality. This is a binary
meet, whose indexing family has two members; even the
intersection of the two domain subsets is nonempty. The two
failures therefore occur in the very same fixed figure, with
every open support already shown to satisfy absorption.

To make the domain comparison exact, incidence subfigures of
\(F_0\) form the five-element subposet
\[
 \mathcal F_{\leq F_0}
   =\{\varnothing,\{a\},\{b\},\{a,b\},F_0\}
   \ \lhook\joinrel\longrightarrow\ \mathcal P(F_0),
\]
where the arrow is literal inclusion. Its image consists of
the incidence lower subsets. The subsets \(\{a,X\}\) and
\(\{b,X\}\) lie in the full powerset domain and outside
that image, because each contains \(X\) and omits one of
its incident strata. This map locates exactly the subsets
used in the two computations.

\paragraph{The other proposed operations, with their actual maps.}
The calculations also determine the nearby claims in the
primary proposed calculus. For every \(A\subseteq F_0\),
the table gives
\[
 S_A\cap T=f[A].
\]
Thus the map \(A\mapsto S_A\) has the inverse
\(S\mapsto f^{-1}[S\cap T]\) on its image. Both maps
preserve inclusion, so this is an order isomorphism onto its
image. This proves the order-embedding assertion in this
figure without inferring preservation of meets in the
ambient lattice of closed subsets.

For a clique figure \(F\subseteq L\), all its open supports
are singletons, so \(S_A=\cl A\) for \(A\subseteq F\).
Moreover \(\cl A\cap F=A\). Indeed, if \(z\in F\setminus A\),
the clique and the missing membership give \(z\in A^\perp\).
Membership also in \(A^{\perp\perp}\) would force
\(z\perp z\), a contradiction. Extensivity gives the other
inclusion. Here the inverse on the image is simply
\(S\mapsto S\cap F\). This proves the same order statement
for every figure of the datum.

For any family \((A_i)_{i\in I}\) of subsets of a fixed
figure, let \(E_i=\bigcup_{x\in A_i}U_x\). Then
\[
 \cl\Bigl(\bigcup_i\cl E_i\Bigr)
   =\cl\Bigl(\bigcup_iE_i\Bigr).
\]
The right side is closed and contains every \(E_i\), so it
contains every \(\cl E_i\) and the left side. The reverse
inclusion follows from \(E_i\subseteq\cl E_i\) and
monotonicity. Hence the exact lattice join formula is
\[
 S_{\bigcup_i A_i}=\bigvee_i S_{A_i}
       =\cl\Bigl(\bigcup_i S_{A_i}\Bigr),
\]
including the empty family. Finally, for a subfigure
\(A\subseteq F\), one has \(S_A=\cl A\): this was just
proved for clique figures, while the five subfigures of
\(F_0\) satisfy it by the full table, with
\(\cl F_0=M\). Thus the order, join, and subfigure-support
parts of the primary proposed calculus have explicit
realizations here. The relative-complement and binary-meet
equalities have the displayed unequal values. The finite-figure assertion and all specified obligations
follow.
\end{proof}

\section{The two complete finite-figure proofs and their exact maps}

This comparison concerns the eight-stratum datum specified in the
finite-figure statement. Both proofs verify its entire list of
obligations. The first also embeds Michel Hua's six-element
ortholattice. The second supplies principal-figure, carrier,
open-support and powerset maps and a complete positive calculus
for every figure of the datum. Both complete proofs are retained.

\subsection{Identity of the datum and all figure operations}

Subscripts \(s\) and \(f\) denote the first and second presentations.
The stratum map and its inverse are
\[
 \iota:M_s\longrightarrow M_f,\qquad
 (a,b,X,p,e,w,h,g)\longmapsto(a,b,X,p,e,w,h,g),
 \qquad \iota^{-1}=\iota.
 \tag{OPC1}
\]
Both incidence relations consist of the diagonal with \(a<X,b<X\);
both general-refinement relations add \(p\ll X\). Both primitive
disjunction relations have the twelve unordered edges
\[
 ab,ap,bp,ae,bw,pw,eh,hg,gw,Xa,Xb,Xw.
\]
Thus \(\iota\) preserves and reflects all three relations. It sends
the entire carrier set \(\{z\leq y:x\ll z\}\) onto the corresponding
carrier set of the images and preserves its least element.
Transporting the whole-ideal quantifier then identifies \(\rho_s\)
with \(\rho_f\); both consist of the diagonal with \(p\rho X\).

The notation dictionary is
\[
 V_s=L_f=M\setminus\{X\},\qquad T_s=T_f=\{a,b,p\},
 \qquad (F_X)_s=(F_0)_f=\{a,b,X\}.
 \tag{OPC2}
\]
The second proof's \(H\) denotes
\(H_{\mathrm{ref}}=\{a,b,p,X\}\), the general-refinement ideal of \(X\).
The first proof's final \(H\) denotes
\(H_{\mathrm{path}}=\{e,h,g,w\}\), its induced four-vertex path.
Both domains retain these explicit definitions in this comparison.

The two lower-set and clique tests give a bijection
\[
 I:\mathcal F_s\longrightarrow\mathcal F_f,\quad F\longmapsto\iota[F],
 \qquad I^{-1}(G)=\iota^{-1}[G].
 \tag{OPC3}
\]
The full direct-image map and its inverse are
\[
 I_*:\mathcal P(M_s)\longrightarrow\mathcal P(M_f),
       \quad A\longmapsto\iota[A],\qquad
 I^*:\mathcal P(M_f)\longrightarrow\mathcal P(M_s),
       \quad B\longmapsto\iota^{-1}[B].
 \tag{OPC3a}
\]
The bijection \(\iota\) proves \(I^*I_*\) and \(I_*I^*\) are
the respective identities.  For an arbitrary index set \(J\) and
subsets \(A_j\subseteq M_s\), membership of \(y\in M_f\) gives
\[
\begin{aligned}
 y\in I_*\Bigl(\bigcup_{j\in J}A_j\Bigr)
 &\Longleftrightarrow \exists j\in J:\iota^{-1}(y)\in A_j
 \Longleftrightarrow y\in\bigcup_{j\in J}I_*(A_j),\\
 y\in I_*\Bigl(\bigcap_{j\in J}A_j\Bigr)
 &\Longleftrightarrow \forall j\in J:\iota^{-1}(y)\in A_j
 \Longleftrightarrow y\in\bigcap_{j\in J}I_*(A_j).
\end{aligned}
\tag{OPC3b}
\]
For \(J=\varnothing\), these identities read
\(I_*(\varnothing)=\varnothing\) and \(I_*(M_s)=M_f\).
The inverse has the same identities.  The restriction of \(I_*\)
to \(\mathcal F_s\) is exactly \(I\), because the preserved
lower-set and clique tests characterize the figures.  The identities
for \(I\) apply to precisely those families for which the union or
intersection is again a figure; the powerset identities always
apply.  In particular the empty intersection in the powerset is
\(M_s\), and this datum's whole stratum set is not a figure:
\(e,w\) belong to it and have no primitive disjunction edge.
The map \(I\) preserves and reflects inclusion, compatibility and
disjunction by the preserved relations.  For refinement, the
witness \(y\in G\) for \(x\in F\) is sent to \(\iota(y)\);
the inverse proves reflection. In particular,
\(I([x])=[\iota(x)]\). The whole-principal-figure definition of
restriction therefore gives, in both directions,
\[
 I(F|K)=I(F)|I(K).
 \tag{OPC4}
\]
The second proof's shadow form of the same restriction is
\[
 F|K=F\cap\operatorname{sh}(K),\qquad
 \operatorname{sh}(K)=
 \begin{cases}K,&K\subseteq V,\\H_{\mathrm{ref}},&K=F_X.\end{cases}
 \tag{OPC5}
\]
For a point clique \(K\), precisely its own points pass the
principal-refinement test. For \(K=F_X\), precisely \(a,b,p,X\)
pass. Intersecting the two alternatives with a point figure gives
\(F\cap K,F\cap T\), respectively. Intersecting with \(F_X\) gives
\(\{a,b\}\cap K,F_X\). These are exactly the four entries of the
first proof's table, including all empty-figure cases.

Both relative-axiom proofs classify compatible upper pairs as two
point cliques with clique union, \(F_X\) paired with a subset of
\(\{a,b\}\), or two copies of \(F_X\). For point upper figures,
all refiners lie in their union and their common intersection lies
in \(K=F\cap G\); restriction leaves that intersection unchanged.
In the mixed case \(K\) is the point upper figure and the same
intersection identity holds. In the last case restrictions are
identities. The reversal
\[
 (F,G,F',G')\longmapsto(G,F,G',F')
 \tag{OPC6}
\]
is its own inverse, fixes \(K\), and exchanges the factors of the
symmetric assertions; it accounts for the other mixed case.
Thus both enumerations establish the same two equivalences,
including incompatible lower refiners of the upper pair
\((F_X,F_X)\) and every empty case.

\subsection{Principal figures, places and external carriers}

The principal map and its inverse on its image are
\[
 j:M\longrightarrow\mathcal F,\quad x\longmapsto[x],\qquad
 j^{-1}(\{v\})=v\ (v\in V),\quad j^{-1}(F_X)=X.
 \tag{OPC7}
\]
Membership of \(x\) and transitivity prove
\([x]\subseteq[y]\Longleftrightarrow x\leq y\).
Likewise \([x]\ll[y]\) gives \(x\ll z\leq y\) for some
\(z\in[y]\), hence \(x\ll y\); conversely \(u\leq x\ll y\)
for every \(u\in[x]\) proves \([x]\ll[y]\).
Thus \(j\) preserves and reflects both orders.
The deployment maps of the second proof are
\[
 d(F)=\{x:[x]\subseteq F\}=F,\qquad
 A\longmapsto\bigcup_{x\in A}[x].
 \tag{OPC8}
\]
On incidence lower subsets which are figures these maps are inverse:
lower closure gives the containment of every principal figure, and
\(x\in[x]\) gives the reverse union inclusion. Both send the empty
object to the empty object. The first proof's characterization of
completely join-irreducibles gives exactly the image of \(j\):
a union equal to \([x]\) has a member containing \(x\), whereas
every other nonempty figure is a union of proper singleton figures.

The external carrier in both proofs has the exact domain
\[
 D_c=\{(x,F):C(x,F)\ne\varnothing\},\qquad
 C(x,F)=\{y\in F:x\ll y\}.
 \tag{OPC9}
\]
For a point figure, nonemptiness means \(x\in F\), and its carrier
is \(x\). In \(F_X\), the inputs \(a,b,p,X\) give \(a,b,X,X\);
the four other inputs have empty carrier sets. In particular all
\(C(x,\varnothing)\) are empty. Identity on \(D_c\) intertwines
the two carrier maps. Neither proof defines a value outside \(D_c\).

The second proof also retains the following complete uniqueness
argument. Given \(x\rho y,x\rho y'\) and compatible \(y,y'\),
the figure \([y]\cup[y']\) has a carrier \(z\) for \(x\).
It satisfies \(z\leq y,y'\) and \(x\ll z\). The whole-ideal
definitions of \(x\rho y\) and \(x\rho y'\) force \(z=y=y'\).
This proves the additional carrier consequence directly.

The identity on \(V\), followed by \(v\mapsto\{v\}\), identifies
the two lieu sets with the minimal nonzero figures; the inverse
takes the unique element. Their values are
\[
 \ell([v])=\ell^\circ(v)=\{v\}\quad(v\in V),\qquad
 \ell(F_X)=T,\quad\ell^\circ(X)=\{p\}.
 \tag{OPC10}
\]
The same neighborhood table and \(T^\perp=\varnothing\) prove
all local axioms. Both separation proofs choose \(z\in F\setminus G\)
for a proper point subfigure, or \(z\in T\setminus G\) below \(F_X\).
The inverse singleton map converts the figure witness to the required
stratum witness. For \(G=T\) below \(F_X\), the displayed empty polar
excludes the premise; equality of lower and upper figures excludes
it directly. The two formulations and their empty cases are thus
verified individually.

\subsection{Full orthogonality and open-support descriptions}

Both proofs derive full orthogonality from principal-figure
disjunction. It has the nine lieu edges and no edge at \(X\).
Identity on \(M\) sends every full-orthogonality pair to a
primitive-disjunction pair. Its reverse fails on exactly
\(Xa,Xb,Xw\): the first two principal pairs intersect, and the
last union contains the forbidden pair \(aw\).
These are the exact relation maps used in the polar comparison.

For every \(A\subseteq M_s\), transporting the universal tests
along \(\iota\) and back along \(\iota^{-1}\) gives
\[
 \iota[A^{\perp_s}]=\iota[A]^{\perp_f},\qquad
 \iota[\operatorname{cl}_s A]=\operatorname{cl}_f\iota[A].
 \tag{OPC11}
\]
Hence direct image and inverse image give inverse complete
ortholattice isomorphisms of the closed-set lattices: intersections,
closures of unions and polars are all preserved, including both
empty operations.

The second proof establishes \(\{x\}^\perp=[x]^\perp\).
If \([y]\parallel[x]\) and \(z\leq x\), the lower subfigure
\([z]\subseteq[x]\) has disjoint compatible union with \([y]\).
This proves the nontrivial polar inclusion; \(x\in[x]\) proves
the other. Consequently the inclusion \(\{x\}\hookrightarrow[x]\)
induces equal closed supports, with identity maps in both directions.

The common singleton table gives
\[
 \operatorname{Supp}(v)=U_v=\{v\}\quad(v\in V),\qquad
 \operatorname{Supp}(X)=M,\quad U_X=\{p\}.
 \tag{OPC12}
\]
Inclusion \(V\hookrightarrow M\) identifies \(\ell^\circ(x)\)
bijectively with \(U_x\), with identity inverse on these subsets.
Absorption is the containment in \(\{v\}\), respectively
\(H_{\mathrm{ref}}\). At \(X\), the internal-refinement ideal
is \(\{p,X\}\); the inclusion \(U_X\hookrightarrow\{p,X\}\)
has the explicit element \(X\) outside its image.

For the manuscript's two further descriptions define
\[
 \begin{aligned}
 V_x&=\{y\ll x:[y]\parallel\partial[x]\},\\
 W_x&=\{y\ll x:[y]|\partial[x]=\varnothing\}.
 \end{aligned}
 \tag{OPC13}
\]
A lieu has empty boundary and is its only candidate. At \(X\),
the four candidates \(a,b,p,X\) restrict to the boundary as
\(\{a\},\{b\},\varnothing,\{a,b\}\), respectively; only \(p\)
is fully disjoint from that boundary. Thus \(V_x=W_x=U_x\),
with identity maps and inverses, for every stratum of this datum.

The constant-carrier description is realized by
\[
 \varphi_{y,x}:[y]\longrightarrow[x],\qquad
 u\longmapsto c(u,[x])\quad(y\ll x).
 \tag{OPC14}
\]
It is defined because \(u\leq y\ll x\).
The maps for \(y=x\) are identities. The remaining three maps
send \(a\) to \(a\), \(b\) to \(b\), and \(p\) to \(X\), with
target \([X]\). Each preserves incidence. At a lieu the identity
on its singleton is constant with value that lieu. At \(X\),
its identity has three values, and only the map with domain
\([p]\) is constant with value \(X\). Thus this condition is
equivalent to \(y\in U_x\). These complete primary-formula
comparisons are retained with the second proof.

\subsection{The support-image inverse and both failed operations}

Both calculations use the set bijection
\[
 f:F_X\longrightarrow T,\quad a\mapsto a,\ b\mapsto b,\ X\mapsto p,
 \quad f^{-1}(a)=a,\ f^{-1}(b)=b,\ f^{-1}(p)=X.
 \tag{OPC15}
\]
Direct image under \(f\) and \(f^{-1}\) gives inverse Boolean
isomorphisms of powersets. Since \(U_x=\{f(x)\}\), both support
maps are \(S_A=\operatorname{cl}f[A]\). The complete table is
\[
 \begin{array}{c|c|c}
 A&S_A&S_A^\perp\\ \hline
 \varnothing&\varnothing&M\\
 \{a\}&\{a\}&\{b,p,e\}\\
 \{b\}&\{b\}&\{a,p,w\}\\
 \{X\}&\{p\}&\{a,b,w\}\\
 \{a,b\}&\{a,b,w\}&\{p\}\\
 \{a,X\}&\{a,p,w\}&\{b\}\\
 \{b,X\}&\{b,p\}&\{a,w\}\\
 F_X&M&\varnothing
 \end{array}
 \tag{OPC16}
\]
Every row satisfies \(S_A\cap T=f[A]\). Therefore
\[
 A\longmapsto S_A,\qquad
 S\longmapsto f^{-1}[S\cap T]\quad(S\text{ in the image})
 \tag{OPC17}
\]
are inverse inclusion-preserving maps. For the second composition
write \(S=S_A\), apply the row identity, and obtain
\(S_{f^{-1}[S_A\cap T]}=S_A\).

The complement witnesses coincide:
\[
 S_{F_X\setminus\{a\}}=\{b,p\},\qquad
 S_{F_X}\cap S_{\{a\}}^\perp=\{b,p,e\}.
 \tag{OPC18}
\]
The first proof uses the ordered meet pair
\((\{a,X\},\{a,b\})\), the second its reversal.
Factor swap is an involution preserving both intersections, and
\[
 S_{\{a,X\}}\cap S_{\{a,b\}}=\{a,w\},\qquad
 S_{\{a,X\}\cap\{a,b\}}=\{a\}.
 \tag{OPC19}
\]
Thus \(e,w\) are the same two discrepancies under \(\iota\).
The incidence-subfigure inclusion has exact image
\[
 \{\varnothing,\{a\},\{b\},\{a,b\},F_X\}
        \hookrightarrow\mathcal P(F_X).
 \tag{OPC20}
\]
Its inverse on that image is identity. The used subsets
\(\{a,X\},\{b,X\}\) are outside it because each contains \(X\)
and omits an incident stratum.

The second proof also preserves the complete positive calculus.
For a point clique \(F\) and \(A\subseteq F\),
\(\operatorname{cl}A\cap F=A\): a point \(z\in F\setminus A\)
belongs to \(A^\perp\), so membership also in \(A^{\perp\perp}\)
would force \(z\perp z\); extensivity gives the other inclusion.
Its support-image inverse is \(S\mapsto S\cap F\).
Together with \textup{(OPC17)}, this proves the order-image
assertion for every figure in the datum.
For any family of subsets of a fixed figure, put
\(E_i=\bigcup_{x\in A_i}U_x\). The closed right side contains
each \(E_i\), hence each \(\operatorname{cl}E_i\); extensivity
and monotonicity give the opposite inclusion. Therefore
\[
 \operatorname{cl}\bigcup_i\operatorname{cl}E_i
   =\operatorname{cl}\bigcup_iE_i,\qquad
 S_{\bigcup_iA_i}=\bigvee_iS_{A_i}.
 \tag{OPC21}
\]
For the empty family both sides are empty. For an incidence
subfigure \(A\), also \(S_A=\operatorname{cl}A\): singleton open
supports prove the clique case, and the five rows in
\textup{(OPC20)} prove the remaining cases, with
\(\operatorname{cl}F_X=M\). These claims cover the present
datum. A general figure criterion retains its own hypotheses
and proof obligations.

\subsection{The complete six-element embedding and its inverse}

The first proof's further comparison with Michel Hua's published
path is the orthogonality isomorphism
\[
 A'\mapsto e,\quad A\mapsto h,\quad B\mapsto g,\quad B'\mapsto w.
 \tag{OPC22}
\]
Reading the assignments backwards gives the inverse.
The six closed subsets of \(H_{\mathrm{path}}\) are
\[
 \varnothing,\quad\{h\},\quad\{g\},\quad
 \{e,g\},\quad\{h,w\},\quad H_{\mathrm{path}}.
\]
The two maps are
\[
 \Psi(Z)=
 \begin{cases}Z,&Z\ne H_{\mathrm{path}},\\M,&Z=H_{\mathrm{path}},
 \end{cases}
 \qquad
 \Psi^{-1}(Y)=Y\cap H_{\mathrm{path}}\quad(Y\in\operatorname{im}\Psi).
 \tag{OPC23}
\]
The neighborhood table gives the complement pairs
\(\varnothing,M\), \(\{h\},\{e,g\}\), and \(\{g\},\{h,w\}\).
It proves all images closed and complement preservation.
The only proper nonzero comparable pairs are
\(\{h\}\subset\{h,w\}\) and \(\{g\}\subset\{e,g\}\).
Incomparable members have empty intersection; their polars
have empty intersection, so their join is \(M\).
Comparable pairs have their ordinary larger and smaller members
as join and meet. Thus all binary operations and both bounds
are preserved. Finiteness of the domain gives all joins and
meets, including empty ones, and the trace gives both inverse
identities. This is the complete ortholattice embedding claimed.

In particular, the closed sets \(A=\{h\}\subsetneq B=\{h,w\}\)
satisfy
\[
 B\cap A^\perp=\varnothing,\qquad
 A\vee(B\cap A^\perp)=A\ne B.
 \tag{OPC24}
\]
The actual orthomodular law therefore fails in the ambient lattice.
The inclusion \(H_{\mathrm{path}}\hookrightarrow M\) preserves
and reflects its induced graph. Raw trace on all ambient closed
sets sends the closed singleton \(\{e\}\) to \(\{e\}\), whose
closure in the path is \(\{e,g\}\); thus the inverse in
\textup{(OPC23)} is used on its specified image.
The added edges make \(\operatorname{cl}_M\{e\}=\{e\}\),
verifying endpoint absorption while retaining the six-element
obstruction. No cardinal minimality claim is used.

\subsection{Positive and adverse controls with their maps}

The two case proofs cover the same twenty figures, four hundred
restrictions and nineteen hundred compatible-upper quadruples.
The second program recomputes figures from all subsets, full
orthogonality from principal-figure disjunction, and restrictions
from the whole-principal-figure test. 
The written arguments remain the proofs.

The second report retains a complete positive control: on three
points with identity orders and every distinct pair internally
disjoint, every subset is a figure, polar is complement, and
closure is identity. Hence \(U_x=\{x\}\) and \(S_A=A\).
The support map and its inverse are identities of the powerset;
both requested formulas follow from set complement and intersection.

For the first adverse control, polarizing with \(\delta\) gives
\[
 \{p\}^{\perp_\delta}=\{a,b,w\},\qquad
 \{p\}^{\perp_\delta\perp_\delta}=\{p,X\}.
 \tag{OPC25}
\]
The second identity is the intersection of the three primitive
neighborhoods. Since the boundary of \(p\) is empty, the
resulting open support fails containment in its prescribed ideal
\(\{p\}\). The relation map and all reverse obstructions were
proved above.

The second adverse control replaces \(\rho\) by \(\ll\) in
heredity. It permits
\[
 X\delta a,\quad a\ll X,\quad a\ll a,\qquad a\not\delta a.
 \tag{OPC26}
\]
But \(a\not\rho X\): the whole-ideal test fails at \(z=a\).
This is exactly why this instance is absent from the proved
heredity clause.

For the third comparison define
\[
 \omega:M\longrightarrow\mathcal P(M),\qquad
 \omega(x)=\{u:u\ll x\}.
 \tag{OPC27}
\]
Transitivity proves \(x\ll y\Rightarrow\omega(x)\subseteq\omega(y)\).
The reverse uses \(x\in\omega(x)\). The inverse on the image
returns the unique greatest element of a principal ideal.
Full-disjunction pairs have disjoint images: a common \(u\)
would make the nonempty \([u]\) refine both disjoint principal
figures, and relative disjunction would force \([u]\parallel[u]\).
The inverse fails to preserve disjointness on
\(\omega(a)=\{a\}\), \(\omega(g)=\{g\}\), because \(a\not\perp g\).
This computes the behavior of the optional set-theoretic
disjunction condition, which is absent from the finite target's
obligations.

Both complete finite-figure arguments and their carrier,
support-image and path calculations are retained. The general
figure and all-poset historical parents keep their own scopes;
the maps above do not replace their separate proof obligations.

\section{Exact comparisons and the remaining infinite scope}

\subsection{Empty quotients and unbounded finite orders}

The version examined is Gejza Jen\v{c}a,
\emph{Orthogonality spaces associated with posets},
\cite[pp.~3--5 and~11]{IS_Jenca}, arXiv:2206.08113v1.
The following calculations concern the exact sentences indicated. The finite bounded theorem used in the
interval comparison retains its own stated scope.

\paragraph{The empty proper-quotient space, p.~11.}
The definitions used here are those of the cited version.
Definition~3.2 on p.~4 permits an arbitrary set \(O\), equipped
with an irreflexive symmetric relation. No nonemptiness condition
is imposed. For \(X\subseteq O\) it defines
\[
 X^\perp=\{y\in O:(\forall x\in X)\ y\perp x\}.
\]
The paragraph on p.~5 defines the orthoclosed subsets by
\(X=X^{\perp\perp}\) and gives the logic's bounds as
\(0=\varnothing\), \(1=O\). The ortholattice axioms of
\S2.2 on p.~3 do not require \(0\ne1\); in particular,
the one-element lattice satisfies all the displayed axioms.
The definition of Boolean algebra there is a distributive
ortholattice, which also admits this one-element case.

The final paragraph after Theorem~4.12 uses a two-element
antichain \(P=\{a,b\}\). Its proper-quotient set is
\(Q^+(P)=\varnothing\), as the paragraph states.
The same paragraph assigns two elements to its logic.
There is exactly one subset of this orthogonality space,
namely \(\varnothing\). Its polar, being a subset of the
empty space, is \(\varnothing\) itself. Therefore its double
polar is also \(\varnothing\), and its closed-set lattice is
\(\{\varnothing\}\), with one element.
The unique map to the one-element lattice sends
\(\varnothing\) to its unique element; its inverse sends that
element to \(\varnothing\). These maps preserve every
operation and both bounds. The paragraph's cardinality must
therefore be one for the construction actually defined there.
The final paragraph still supplies its stated nonchain Boolean
example: the correction concerns its asserted cardinality.
The current split and support proofs already include the empty
proper-quotient case with the calculated cardinality.

For the relation to the full point-form space, write
\(F=\{p_a,p_b\}\). The two points are incomparable in the
base antichain, so the displayed point-form orthogonality gives
no edge. Its polar table is
\[
 \varnothing^{\perp_F}=F,\qquad
 \{p_a\}^{\perp_F}=\{p_b\}^{\perp_F}=F^{\perp_F}
 =\varnothing.
\]
Consequently its closed sets are exactly \(\varnothing,F\).
The proper-quotient injection is the unique map
\(i:\varnothing\longrightarrow F\), with its unique inverse
on the empty image. The induced trace on closed sets is
\[
 r:\{\varnothing,F\}\longrightarrow\{\varnothing\},
 \qquad r(A)=A\cap\varnothing=\varnothing.
\]
This map preserves both bounds, orthocomplement and all joins
and meets, because the target has just one element. It has no
left inverse: applying one to
\(r(\varnothing)=r(F)\) would imply \(\varnothing=F\),
contrary to \(p_a\in F\). Thus the relation between the
two explicit closure calculations is the displayed complete
ortholattice quotient, including its precise failure of
injectivity.

\paragraph{The unbounded wording of Fact~2.1, p.~3.}
Fact~2.1 asserts that a finite nonlattice has a closed order ideal
with at least two maximal elements, without a bound qualification.
Take the explicit poset
\[
 P=\{a,b,c\},\qquad a<c,\quad b<c,
\]
where \(a,b\) are incomparable. They have no common lower bound,
so their meet does not exist in this poset.
For the MacNeille closure \(S\mapsto S^{ul}\), the eight
subsets have closures as follows:
\[
\begin{array}{c|cccccccc}
S&\varnothing&\{a\}&\{b\}&\{c\}&\{a,b\}&\{a,c\}&\{b,c\}&P\\\hline
S^{ul}&\varnothing&\{a\}&\{b\}&P&P&P&P&P.
\end{array}
\]
For example, the upper bounds of \(\varnothing\) are all of
\(P\), which have no common lower bound; the upper bounds of
\(\{a\}\) are \(\{a,c\}\), whose common lower set is
\(\{a\}\); every subset containing \(c\), or both \(a,b\),
has upper-bound set \(\{c\}\), whose lower set is \(P\).
These cases verify the entire table.
Thus the closed order ideals are
\(\varnothing,\{a\},\{b\},P\), with respectively zero,
one, one and one maximal elements. The literal unbounded
wording fails on this three-element poset.

The canonical embedding is explicitly
\[
 a\longmapsto\{a\},\qquad b\longmapsto\{b\},\qquad
 c\longmapsto P.
\]
Its inverse on this image reads the displayed singleton or the
name \(c\); the extra cut is \(\varnothing\).
No argument from two maximal elements of that extra cut is
available. In the current chain-finite proof the chosen cut is
instead the nonempty lower-bound set of the actual common
upper bounds of a specified pair lacking a join. That proof
constructs its maximal elements under those exact hypotheses,
so the required maximal elements are established directly.

\subsection{Principal quotients and infinite orthogonal bases}
\label{IS-src:principal-quotient-repair}

Jen\v ca's Corollary 4.5 \cite[p.~8]{IS_Jenca} prints a principal-quotient
closure equality for a poset without a bound qualification. Consider
instead the unbounded disjoint union
\[
 P=\{a<b\}\sqcup\{c<d\}.
\]
There are exactly two proper quotients \(q=[a,b]\), \(r=[c,d]\),
with no orthogonality edge. Hence
\[
 \{q\}^\perp=\varnothing,\qquad
 \{q\}^{\perp\perp}=\{q,r\},\qquad
 \{s:s\subseteq q\}=\{q\}.
\]
This computes the literal scope failure. For a bounded poset the
formula is valid, with a short complete proof. Subquotient inclusion
in the closure was proved in \eqref{IS-src:eq:subquotient}. If
\([a,b]\) is not contained in \([x,y]\), then either \(x\nleq a\)
or \(b\nleq y\). In the first case \(x\neq0\), and \([0,x]\)
is orthogonal to \([x,y]\) but not to \([a,b]\): the latter would
require \(x\leq a\) or \(b\leq0\). In the second case \(y\neq1\),
and \([y,1]\) is an analogous separating test. Thus
\[
 \{[x,y]\}^{\perp\perp}=\{[a,b]:x\leq a<b\leq y\}
                       \qquad(P\text{ bounded}).
\]
No join or meet in \(P\) is used by this bounded proof.

\paragraph{The full lattice assertion.}
The following result is also \cite[Proposition~4.4]{IS_EarlierAI}.  The next proof supplies the full
arbitrary-lattice spanning argument, including infinite bases.

\Needspace{9\baselineskip}
\begin{proposition}[Principal interval blocks]
\label{principal-block:complete}
For a poset \(P\), let \(Q(P)=\{[u,v]:u<v\}\), with
\[
 [u,v]\perp[r,s]\quad\Longleftrightarrow\quad
 v\leq r\ \text{or}\ s\leq u.
\]
All polars in this proposition are taken in \(Q(P)\).
For \(a<b\), put
\[
 Z_{a,b}=\{[u,v]:a\leq u<v\leq b\}.
\]
If \(P\) is any lattice, then
\[
 Z_{a,b}=\{[a,b]\}^{\perp\perp},\qquad
 D^{\perp\perp}=Z_{a,b}
\]
for every basis \(D\) of \(Z_{a,b}\), where a basis means an
inclusion-maximal pairwise orthogonal subset.  No finiteness,
completeness or global bounds on the lattice are required.
For every bounded poset the first equality still holds, while the
basis-spanning equality can fail.
\end{proposition}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:principal-block:complete}
Every quotient orthogonal to \([a,b]\) is orthogonal to each of its
subquotients.  Consequently \(Z_{a,b}\subseteq\{[a,b]\}^{\perp\perp}\)
in any poset, as in \eqref{IS-src:eq:subquotient}.

Suppose first that \(P\) is a lattice.  If \([c,d]\notin Z_{a,b}\)
and \(a\nleq c\), then \(a\wedge c<a\).  The proper quotient
\([a\wedge c,a]\) is orthogonal to \([a,b]\), but orthogonality
to \([c,d]\) would require \(a\leq c\) or
\(d\leq a\wedge c\leq c\), both impossible.  If instead
\(d\nleq b\), use the proper quotient \([b,b\vee d]\).
It is orthogonal to \([a,b]\); orthogonality to \([c,d]\) would
require \(d\leq b\) or \(d\leq b\vee d\leq c\).
Thus every quotient outside \(Z_{a,b}\) is excluded from the
principal closure, proving the first equality and closedness.

Let \(D\) be a basis of \(Z_{a,b}\).  It is nonempty, since otherwise
\([a,b]\) could be added.  We prove \(D^\perp=\{[a,b]\}^\perp\);
one inclusion follows from subquotient heredity.  For
\([c,d]\in D^\perp\), partition \(D\) into
\[
 D_- =\{[u,v]\in D:v\leq c\},\qquad
 D_+ =\{[u,v]\in D:d\leq u\}.
\]
These classes cover \(D\) and are disjoint, since their intersection
would force \(d\leq u<v\leq c<d\).

If both are nonempty, a member of \(D_-\) gives \(a\leq c\), and
a member of \(D_+\) gives \(d\leq b\).  Hence \([c,d]\in Z_{a,b}\)
and it can be added to \(D\), contradicting maximality.  It cannot
already belong to \(D\), by irreflexivity.

If \(D=D_-\), put \(m=c\wedge b\).  Every upper endpoint in \(D\)
is at most \(m\), and nonemptiness gives \(a\leq m\leq b\).
If \(m<b\), then \([m,b]\in Z_{a,b}\) is orthogonal to every member
of \(D\), again contradicting maximality.  Therefore \(m=b\),
so \(b\leq c\) and \([c,d]\perp[a,b]\).
If \(D=D_+\), put \(n=d\vee a\).  Every lower endpoint in \(D\)
is at least \(n\), and \(a\leq n\leq b\).  If \(a<n\), the
quotient \([a,n]\) extends \(D\), a contradiction.  Hence
\(n=a\), so \(d\leq a\) and again \([c,d]\perp[a,b]\).
These are all cases, proving equality of the polars and therefore
\(D^{\perp\perp}=\{[a,b]\}^{\perp\perp}=Z_{a,b}\).
Only binary meets and joins have been used, even when \(D\) is
infinite.  The proof concerns any given basis; the usual maximal-set
existence convention may be used separately.

For bounded posets the preceding endpoint-separator proof establishes
the first equality without any lattice operation.  The assertion is
vacuous if there is no proper quotient, including the one-element
bounded poset.  The explicit infinite bounded nonlattice in the
immediately following paragraph proves the remaining failure clause.
\end{proof}

The proof of Lemma 4.6 on the same printed page enumerates an arbitrary
basis by finitely many intervals. The following bounded poset tests
the missing finiteness condition. Take
\[
 0<1<2<\cdots<b<t,\qquad
 0<1<2<\cdots<c<t,
\]
with \(b,c\) incomparable and no further relations. In its quotient
space, let
\[
 X=\{q:q\subseteq[0,b]\},\qquad
 B_0=\{[n,n+1]:n\geq0\}.
\]
The bounded closure formula just proved makes \(X\) closed.
The displayed family is pairwise orthogonal. Any \([i,d]\in X\)
has a finite integer lower endpoint \(i\) and \(d>i\), so it is
nonorthogonal to \([i,i+1]\). Thus no additional member of \(X\)
can be added to \(B_0\): it is a basis of \(X\).
But \([c,t]\) is orthogonal to every member of \(B_0\), while it
is nonorthogonal to \([0,b]\). Therefore
\(B_0^\perp\neq X^\perp\). This disproves the arbitrary-poset
wording of that principal-ideal Dacey claim, even under boundedness.
The finite bounded theorem, and its use in the finite predecessor,
retain their verified scope. The chain-finite proof above explicitly
shows finiteness of each basis before enumerating its pieces.

Its
unqualified Kalmbach phrase is read with the original standing
restriction: \(P\) is bounded
when \(K(P)\) is called an orthoposet, with complementation toggling
the two extreme points and the stated one-element convention
\cite[\S1]{IS_EarlierAI}.
This does not restrict the lattice scope of
Proposition~\ref{principal-block:complete}, which uses only \(Q(P)\).
Nor does it transfer the proposition's polar to the larger space
containing point symbols.  Every proper-quotient polar in the theorem
has its expressly stated ambient set.

\subsection{Proper intervals and point symbols: the four-point map}

Let \(L=\{a,b,c,d\}\), with \(a,b\) minimal, \(c,d\) maximal,
and all four comparisons from a minimum to a maximum. Its four
proper quotients have no orthogonality edges, so their logic is
\(\{\varnothing,\Q(L)\}\). The injection
\[
 \iota:\Q(L)\longrightarrow M(L),\qquad [x,y]\longmapsto i_{xy}
\]
preserves and reflects orthogonality, with inverse on its image
\(i_{xy}\mapsto[x,y]\). Its action on supports is not obtained by
an unproved restriction assertion. Indeed
\[
 \{i_{ac}\}^{\perp_{M(L)}}=\{p_a,p_c\},\qquad
 \{p_a,p_c\}^{\perp_{M(L)}}=\{i_{ac}\}.
\]
Thus \(\{i_{ac}\}\) is closed in \(M(L)\), whereas its inverse
trace \(\{[a,c]\}\) is not closed in the four-point quotient
orthoset. These equations locate the obstruction to a support-map
by plain restriction.

In the full space both \(A=\{p_a\}\) and
\(B=\{p_a,p_b\}\) are closed. The first follows from the
nonisolated-singleton proof; the second follows from
\[
 \{p_a,p_b\}^\perp=\{p_c,p_d\},\qquad
 \{p_c,p_d\}^\perp=\{p_a,p_b\}.
\]
Since \(p_b\not\perp p_a\),
\[
 B\cap A^\perp=\varnothing,
 \qquad A\vee(B\cap A^\perp)=A\neq B.
\]
This is the full-space failure. It is also consistent with the
classification: \(a,b\) have upper bounds \(c,d\), with no join.
The split trace gives the correct complete comparison for the full
space, by inserting the vertical quotients rather than discarding
them.

\subsection{Jen\v ca's incomparability results and their exact graph relation}

For a poset \(R\), write \(\operatorname{Inc}(R)\) for the orthoset
whose edges are incomparable distinct pairs and
\(\operatorname{Comp}(R)\) for its strict-comparability orthoset.
The identity on vertices and its inverse give a graph isomorphism
from the loopless graph complement of \(\operatorname{Inc}(R)\)
to \(\operatorname{Comp}(R)\). Explicitly, for \(x\neq y\),
\[
 \mathbf1_{x\perp_{\operatorname{Inc}}y}
 +\mathbf1_{x\perp_{\operatorname{Comp}}y}=1.
\]
This is a precise relation between the two constructions; it does not
assert that complementation of a graph preserves its polar lattice.

There is an explicit order whose strict comparability is exactly
interval orthogonality. On the vertex set \(\Q(P)\), define
\[
 [a,b]\prec_R[c,d]\quad\Longleftrightarrow\quad b\leq c.
\]
It is irreflexive, and transitivity follows from
\(b\leq c<d\leq e\). The reflexive closure is a partial order,
and its strict comparability relation is precisely the defining
orthogonality on \(\Q(P)\). For the full space define endpoint
functions by
\[
 \ell(p_x)=r(p_x)=x,\qquad
 \ell(i_{ab})=a,\quad r(i_{ab})=b,
\]
and put \(u\prec_R v\) when \(u\neq v\) and
\(r(u)\leq\ell(v)\). If \(u\prec_R v\prec_R w\), then
\(r(u)\leq\ell(v)\leq r(v)\leq\ell(w)\). A return \(w=u\)
would force all these endpoints equal, making \(u,v,w\) the same
point symbol, a contradiction. Thus this is again a strict partial
order. Its strict comparability reproduces all three formulas in
\eqref{IS-src:eq:Mrelation}. The identity on symbols is the orthogonality
isomorphism, and the interval-only map \(\alpha\) is also an order
isomorphism to the preceding quotient order on that induced subset.
The graph-complement formula therefore gives the exact comparison
with Jen\v ca's incomparability construction on these associated
orders.

The finite theorem \cite[Theorem 4.2, pp.~7--8]{IS_JencaN} states that
\(\C(\operatorname{Inc}(R))\) is orthomodular exactly when \(R\)
is \(N\)-free. Here an \(N(a,b,c,d)\) has
\(a<c\), \(b\prec c\), \(b<d\), with
\(a\parallel b\), \(c\parallel d\), and \(a\parallel d\), where
\(\parallel\) in this paragraph denotes incomparability and
\(\prec\) a covering relation. The covering condition belongs to
the theorem and is retained.

For Booleanity, the original Theorem 4.3 is superseded by
\cite[Theorem 1, pp.~2--4]{IS_JencaCorrection}. For a finite \(R\),
the exact obstruction list is both a weak \(N\) and an \(X\).
The weak \(N\) retains the preceding conditions except
\(a\parallel d\). An \(X(a,b,c,d;m)\) means
\[
 a<m<c,\qquad b<m<d,\qquad
 a\parallel b,\qquad c\parallel d.
\]
Absence of both is equivalent to compatibility of the incomparability
orthoset, and hence to Booleanity by
\cite[Theorem 3.2, pp.~5--6]{IS_JencaN}. The Lean formalization mentioned by its author has not been checked here.
No finite obstruction theorem is assigned arbitrary-poset scope.

The relation between graph complementation and orthomodularity is
also checked on Jen\v ca's own Example 5.1
\cite[p.~10]{IS_JencaN}. Its original diagram has precisely the covers
\[
\begin{array}{llll}
 a_1<b_1,&a_1<b_2,&a_2<b_3,&a_2<b_4,\\
 b_1<c_1,&b_3<c_1,&b_2<c_2,&b_4<c_2.
\end{array}
\]
The inverse labeling is the identity on the eight printed vertex
names. Every cover in the lower layer has an upper endpoint with
only one strict lower element. Every cover in the upper layer has
a lower endpoint with only one strict upper element. Neither can
be the middle covering edge of an \(N\). All other comparisons
are transitive through a middle element. Hence the poset is
\(N\)-free, and its incomparability logic is orthomodular by the
quoted finite theorem.

For strict comparability, however,
\[
 X=\{a_1,a_2\}=\{c_1,c_2\}^{\perp_{\operatorname{Comp}}},\qquad
 Y=\{c_1,c_2\}=X^{\perp_{\operatorname{Comp}}}.
\]
Each \(b_j\) is comparable with exactly one of the \(a_i\) and
one of the \(c_i\), so these equalities list every possible common
neighbor. The singleton \(\{a_1\}\) is a basis of \(X\), while
\(b_1\) is orthogonal to it and not to \(a_2\). Thus the strict
comparability logic fails Dacey's criterion. The identity graph
complement map and this calculation prove the exact limitation of
transferring the \(N\)-free criterion. Our classification addresses
the special orders on point-and-interval symbols displayed above;
it does not claim the full characterization asked in
\cite[Problem 1, p.~10]{IS_JencaN} for all finite strict-comparability
orders.

\subsection{The Harding--Jen\v ca--Lindenhovius construction}

For a strong orthoposet \(A\), the construction in
\cite[Definition 3.1 and Theorem 3.2, pp.~3--4]{IS_HJL} keeps the same
set, endpoints and orthocomplement, and defines
\[
 x\sqsubseteq y\quad\Longleftrightarrow\quad
 x\leq y\text{ and }x,y\text{ lie in one Boolean subalgebra of }A.
\]
A strong orthoposet has the joins of orthogonal pairs. The precise
comparable-pair test of their Lemma 2.5 is the conjunction
\begin{equation}\label{IS-src:eq:HJLpair}
 y=x\vee(x'\wedge y),\qquad
 x'=y'\vee(x'\wedge y),
\end{equation}
with existence of the operations included. Both equalities are
required.  We prove this comparable-pair test with its explicit
Boolean map in \textup{(HJC13)--(HJC14)} below, and again with the
inverse map in the independent complete proof.

Theorem~3.2, Claim~4, Corollary~3.3 and Proposition~4.1 of the cited
paper assert the orthomodularity and preservation of Boolean joins
for the newly defined order.  The explicit ortholattice in
Counterexample~\ref{ex:forms-hjl-orthogonal-join} supplies an orthogonal pair
without a join in that order.  Its proof gives the two upper bounds
and calculates the failed comparison between them.  We therefore
use the direct fixed-point and six-element calculations that follow.
The exact map proposed in the paper's categorical construction is
examined after the counterexample, including its forced
factorization through the identity set map.

When \(A=\Sigma(L)\) is proved orthomodular above, both equations
\eqref{IS-src:eq:HJLpair} hold for every inclusion \(X\subseteq Y\): the
second is the orthomodular law for \(Y'\subseteq X'\).
Thus the identity maps
\(G(\Sigma(L))\rightleftarrows\Sigma(L)\) are inverse order and
complement isomorphisms. This is the exact fixed-point comparison,
matching \cite[Proposition 4.2, p.~5]{IS_HJL}.

For a concrete calculation when the original lattice fails the law,
take Michel Hua's path in \cite[Counterexample 86.3, p.~416]{IS_Hua},
with the relabelling \(A'\mapsto e\), \(A\mapsto h\),
\(B\mapsto g\), \(B'\mapsto w\). The inverse reads these
four labels, and every path edge is preserved. Its six orthoclosed sets are
\[
 O_6=\{\varnothing,\{h\},\{g\},\{e,g\},\{h,w\},H\},
                         \qquad H=\{e,h,g,w\}.
\]
The nontrivial inclusion chains are
\(\{h\}\subset\{h,w\}\) and
\(\{g\}\subset\{e,g\}\); the complement pairs are
\(\{h\}\leftrightarrow\{e,g\}\) and
\(\{g\}\leftrightarrow\{h,w\}\).
For \(x=\{h\}\), \(y=\{h,w\}\),
\[
 x'\wedge y=\{e,g\}\cap\{h,w\}=\varnothing,
 \qquad x\vee(x'\wedge y)=x\neq y.
\]
The other nontrivial comparable pair fails in the same way, by
exchanging the two path ends. Consequently \(G(O_6)\) has four
pairwise incomparable proper elements, with the same two complement
pairs. It is the horizontal pasting of two four-element Boolean
algebras, a complete orthomodular lattice. The counit is the identity
on all six displayed sets and preserves the joins of orthogonal
pairs, which are complements or involve \(0\). Its inverse as a
set map is not monotone: the displayed pair \(x<y\) has no such
comparison in \(G(O_6)\). This computes how the construction changes
the order in this example. The complete ortholattice isomorphisms proved for splitting
and deletion preserve both orders by the monotonicity of their
displayed inverse maps.

\subsection*{The Boolean-order transport for the actual split and deletion maps}

Take successively the actual maps already proved in the chapter:
\[
\begin{aligned}
 T_L&:\mathcal C(Q^+(S(L)))\longrightarrow\Sigma(L),\\
 \rho&:\mathcal C(Q^+(D\times D))\longrightarrow
               \mathcal C(Q^+(P)),\\
 \tau&:\mathcal C(Q^+(T))\longrightarrow
               \mathcal C(Q^+(S(P))),\\
 \Xi&:\mathcal C(Q^+(B))\longrightarrow\Sigma(P).
\end{aligned}
\]
Here \(P=(D\times D)\setminus\{(0,0)\}\), and \(B,T\)
are the complete orders with a single central fiber and split
noncentral fibers. Their exact relabelling is \textup{(IS-CMP23)}.
The domains, trace formulas and inverses of the four displayed
maps are those already verified by the finite-piece and incident-
interval calculations. Each map preserves all meets, joins,
bounds and orthocomplements; its displayed inverse does so as well.

Write \(f:\mathscr A\longrightarrow\mathscr B\) for any one
of these specified maps, with its already specified inverse.
For a Boolean subalgebra \(C\subseteq\mathscr A\), define
\[
 f_*(C)=f[C]\subseteq\mathscr B,
 \qquad f^*(E)=f^{-1}[E]\subseteq\mathscr A.
\]
The bounds belong to \(f[C]\) because \(f(0)=0\),
\(f(1)=1\). For \(c,d\in C\), the equalities
\[
 f(c)\wedge f(d)=f(c\wedge d),\quad
 f(c)\vee f(d)=f(c\vee d),\quad
 f(c)'=f(c')
\]
prove closure under the actual operations of \(\mathscr B\).
For \(c,d,e\in C\), distributivity follows from the actual
calculation
\[
\begin{aligned}
 f(c)\wedge(f(d)\vee f(e))
 &=f\bigl(c\wedge(d\vee e)\bigr)\\
 &=f\bigl((c\wedge d)\vee(c\wedge e)\bigr)\\
 &=(f(c)\wedge f(d))\vee(f(c)\wedge f(e)).
\end{aligned}
\]
The dual law follows by the same calculation or complementation.
Thus \(f[C]\) is a Boolean subalgebra with the ambient
operations. Applying the same verified operation identities to
the actual inverse proves that \(f^{-1}[E]\) is Boolean for
every Boolean subalgebra \(E\subseteq\mathscr B\).
The identities
\[
 f^{-1}[f[C]]=C,\qquad f[f^{-1}[E]]=E
\]
prove both inverse compositions of these subalgebra maps. They
preserve inclusion and reflect it, since \(f\) is bijective.

Now give both domains their specified Boolean-subalgebra order.
For \(x,y\in\mathscr A\), the exact equivalence is
\[
\begin{aligned}
 x\sqsubseteq_{\mathscr A}y
 &\Longleftrightarrow
 x\leq y\text{ and some Boolean }C\subseteq\mathscr A
                         \text{ contains }x,y\\
 &\Longleftrightarrow
 f(x)\leq f(y)\text{ and some Boolean }E\subseteq\mathscr B
                         \text{ contains }f(x),f(y)\\
 &\Longleftrightarrow
 f(x)\sqsubseteq_{\mathscr B}f(y).
\end{aligned}
\]
The middle equivalence uses \(E=f[C]\) forward and
\(C=f^{-1}[E]\) backward, together with the already verified
order identities. The inverse map is the same displayed
\(f^{-1}\); its two compositions and its preservation of
orthocomplement are unchanged. This proves preservation and
reflection of both orders for each of the four actual maps.
No existence of a new orthogonal join is used by this transport.

\subsection{What the unbounded infinite question now receives}

The chain-finite criterion is an intrinsic structural criterion at its
stated scope. The arbitrary-poset Dacey criterion remains the exact
quantifier test \eqref{IS-src:eq:Dacey}, with orthogonality given by
\eqref{IS-src:eq:Mrelation}; it requires every maximal orthogonal family
in every closed set. Reprinting that equivalence does not establish
a further structural characterization of all infinite posets.

The two proved infinite examples show why removing the chain
qualification from the conditional-lattice characterization changes
the assertion. The punctured square is not a conditional lattice
but has orthomodular full supports. The ladder is a bounded lattice
but has nonorthomodular full supports. These failures can also be
made literally unbounded without altering their logics. For either
nonempty base order \(L\), adjoin an isolated element \(r\), with
no comparisons to \(L\), to form \(L^*=L\sqcup\{r\}\).
There are no new interval symbols, so
\[
 M(L^*)=M(L)\sqcup\{p_r\},
\]
with \(p_r\) an isolated orthogonality vertex. The explicit maps
\(\Phi\) and \(Y\mapsto Y\cap M(L)\) of the preceding section
give a complete ortholattice isomorphism
\(\Sigma(L)\simeq\Sigma(L^*)\). The old missing join remains
missing because \(r\) is no upper bound of either old element.
For the ladder, pairs involving \(r\) and an old element have no
common bound, while old bounded-pair operations are unchanged;
hence conditional-lattice status is retained. Both enlarged orders
lack a global minimum and maximum and retain their infinite chains.
These are explicit unbounded witnesses, with both inverse maps.

The broader request for a structural criterion for every
unbounded infinite order remains open at the scope stated here.
The finite-chain classification, the countable puncture and the
displayed unbounded enlargements retain their complete proofs
and exact inverse maps.

\section{An eighteen-element counterexample to Harding--Jen\v ca--Lindenhovius}

We examine the exact Boolean-subalgebra order of
Harding--Jen\v{c}a--Lindenhovius
\cite[Definitions~2.4 and~3.1, pp.~2--3]{IS_HJL}.
The subalgebras inherit their actual meet and join from the ambient
ortholattice.  The following counterexample concerns that specified
construction and the orthogonal-join assertion in its proof.

\begin{counterexample}[An orthogonal pair without a supremum]
\label{ex:forms-hjl-orthogonal-join}
Let \(\Omega=\{a,b,c,d,e,f\}\) carry the symmetric irreflexive
relation with edges
\[
 ab,ac,ae,af,bc,be,bf,de,df,ef.
\]
For \(S\subseteq\Omega\), let \(S^\perp\) consist of the vertices
adjacent to every member of \(S\), and let
\(L=\{S\subseteq\Omega:S=S^{\perp\perp}\}\).
With inclusion, intersections, double polars of unions and polar
complementation, \(L\) is an eighteen-element ortholattice.
Define
\[
 X\sqsubseteq Y
 \quad\Longleftrightarrow\quad
 X\subseteq Y\text{ and }X,Y\text{ belong to one Boolean subalgebra of }L.
\]
This relation makes \(L\) an orthocomplemented bounded poset.
The elements \(\{a\},\{b\}\) are orthogonal for this order and
have no supremum.  Their upper bounds are exactly
\[
 \{a,b\},\quad\{a,b,d,e\},\quad\{a,b,d,f\},\quad\Omega;
\]
the first three are pairwise incomparable for \(\sqsubseteq\).
\end{counterexample}
\sourcecredit{Harding--Jen\v ca--Lindenhovius supply the orthogonality and map definitions, \citet[Definitions~2.4 and~3.1, pp.~2--3]{IS_HJL}.}

The first proof gives the complete closed-set enumeration, three
Boolean embeddings, the two comparable-pair identities and an exact
complete-ortholattice embedding into a twenty-six-element model.
The next proof reconstructs every Boolean comparison: six complete
Boolean tables, the ten excluded inclusions and all sixteen
nontrivial transitivity cases.  We also retain the full
vertex-membership calculation and the initial direct-neighborhood
proof.  The maps between these routes, including the two possible
upper-bound witnesses, are given after them.

\subsection{The complete polarity proof and the embedding into the larger model}
\label{ex:forms-hjl-orthogonal-join:proof}

The construction examined here is the one in Harding, Jen\v{c}a and
Lindenhovius, \emph{From orthoposets to orthomodular posets},
\cite[Definitions~2.4 and~3.1, pp.~2--3]{IS_HJL}.
For an ortholattice \(L\), its proposed order is
\[
 x\sqsubseteq y
 \quad\Longleftrightarrow\quad
 x\leq y\ \text{and \(x,y\) belong to a Boolean subalgebra of \(L\)}.
 \tag{HJC1}
\]
Here a Boolean subalgebra contains the bounds, is closed under
orthocomplementation, and inherits its binary joins and meets from the
whole ortholattice.  The example below uses this exact definition.

\paragraph{The polarity and its eighteen closed sets.}
Put \(\Omega=\{a,b,c,d,e,f\}\), and give \(\Omega\) the symmetric,
irreflexive relation with edges
\[
 ab,\ ac,\ ae,\ af,\ bc,\ be,\ bf,\ de,\ df,\ ef.
 \tag{HJC2}
\]
In edge lists and subset tables, juxtaposition of distinct letters means
the unordered pair or the subset consisting of those letters, according
to the indicated column.  Thus the subset \(abde\) means
\(\{a,b,d,e\}\).  The complete neighborhood table is
\[
\begin{array}{c|cccccc}
 t&a&b&c&d&e&f\\ \hline
 N(\{t\})&bcef&acef&ab&ef&abdf&abde .
\end{array}
\tag{HJC3}
\]
For every \(A\subseteq\Omega\), set
\[
 N(A)=\bigcap_{t\in A}N(\{t\}),\qquad
 \operatorname{cl}(A)=N(N(A)),\qquad
 L=\{A\subseteq\Omega:\operatorname{cl}(A)=A\}.
 \tag{HJC4}
\]
The empty intersection is \(\Omega\).  Symmetry gives
\(A\subseteq N(N(A))\), and hence \(N(N(N(A)))=N(A)\).
Consequently \(\operatorname{cl}\) is a closure operator.
Its fixed sets form a complete lattice, with
\[
 \bigwedge_i A_i=\bigcap_i A_i,\qquad
 \bigvee_i A_i=\operatorname{cl}\Bigl(\bigcup_i A_i\Bigr),\qquad
 A'=N(A).
 \tag{HJC5}
\]
The operation \(N\) restricts to an order-reversing involution on \(L\).
Irreflexivity gives \(A\cap N(A)=\varnothing\), and therefore
\[
 \operatorname{cl}(A\cup N(A))
 =N\bigl(N(A)\cap N(N(A))\bigr)=N(\varnothing)=\Omega .
 \tag{HJC6}
\]
Thus \(L\) is a complete ortholattice with bounds
\(\varnothing,\Omega\).  In particular, all its orthogonal joins exist.

Here is a direct verification of the entire set of its elements.
Consider the family of subsets \(C\subseteq\Omega\) satisfying
\[
\begin{aligned}
 d\in C&\Longrightarrow a,b\in C,&
 c\in C&\Longrightarrow e,f\in C,\\
 a,b,e\in C&\Longrightarrow d\in C,&
 a,b,f\in C&\Longrightarrow d\in C,\\
 a,e,f\in C&\Longrightarrow c\in C,&
 b,e,f\in C&\Longrightarrow c\in C .
\end{aligned}
\tag{HJC7}
\]
Each neighborhood in \((\mathrm{HJC3})\) satisfies these implications.
Their solution family is closed under intersections.  Every polar,
and hence every member of \(L\), belongs to that family.
To enumerate it, first prescribe
\(S=C\cap\{a,b,e,f\}\).
The cases \(|S|\leq 2\) give the eleven subsets of size at most two,
with one extra choice of \(d\) when \(S=ab\), and one extra choice
of \(c\) when \(S=ef\).  The four three-element sets \(S\) force,
respectively, the sets \(abde,abdf,acef,bcef\).
Finally \(S=abef\) forces \(C=\Omega\).  The resulting family is
\[
\begin{split}
 L=\{&
 \varnothing,a,b,ab,abd,e,ae,be,abde,\\
 &f,af,bf,abdf,ef,cef,acef,bcef,\Omega\}.
\end{split}
\tag{HJC8}
\]
To prove the reverse inclusion, and simultaneously compute the
orthocomplementation, intersect the neighborhoods in
\((\mathrm{HJC3})\).  The complete table of paired results is
\[
\begin{array}{c|c@{\qquad}c|c@{\qquad}c|c}
 C&N(C)&C&N(C)&C&N(C)\\ \hline
 \varnothing&\Omega&a&bcef&b&acef\\
 ab&cef&abd&ef&e&abdf\\
 ae&bf&be&af&abde&f .
\end{array}
\tag{HJC9}
\]
In every displayed pair, applying \(N\) to the right-hand entry
returns the left-hand entry.  This proves that every set enumerated
in \((\mathrm{HJC8})\) is closed.  It also proves that the enumeration
contains exactly eighteen closed sets.

\paragraph{Three actual Boolean subalgebras.}
The following table specifies three maps
\(b_i:\mathcal P(\{1,2,3\})\longrightarrow L\).
Their images will be denoted \(B_i\).
\[
\begin{array}{c|ccc}
 S&b_0(S)&b_1(S)&b_2(S)\\ \hline
 \varnothing&\varnothing&\varnothing&\varnothing\\
 \{1\}&a&a&b\\
 \{2\}&b&be&ae\\
 \{3\}&cef&f&f\\
 \{1,2\}&ab&abde&abde\\
 \{1,3\}&acef&af&bf\\
 \{2,3\}&bcef&bcef&acef\\
 \{1,2,3\}&\Omega&\Omega&\Omega .
\end{array}
\tag{HJC10}
\]
Each column consists of eight distinct closed sets.
The table \((\mathrm{HJC9})\) shows that its values on complementary
subsets are orthocomplements in \(L\).  Its three singleton values
are pairwise disjoint.  Computing their joins by
\((\mathrm{HJC5})\) gives exactly the three doubleton rows.
For example,
\[
 a\vee be=abde,\qquad a\vee f=af,\qquad be\vee f=bcef
 \tag{HJC11}
\]
in the middle column; these follow by applying the neighborhood
table twice to \(abe,af,bef\), respectively.
The first and third columns give, in the same manner,
\[
\begin{array}{lll}
 a\vee b=ab,&a\vee cef=acef,&b\vee cef=bcef,\\
 b\vee ae=abde,&b\vee f=bf,&ae\vee f=acef .
\end{array}
\tag{HJC12}
\]
Two doubleton rows have meet equal to their common singleton row:
this follows either by their displayed intersections or by applying
De Morgan's law to the verified joins of singleton rows.
For a singleton row and a doubleton row, they are either comparable
or complementary.  In the former case the operations are determined
by the inclusion, and in the latter case they are the bounds by
\((\mathrm{HJC6})\).  These cases include every pair of table entries.
Thus, for each \(i\), the map \(b_i\) preserves all binary joins,
binary meets, the bounds and orthocomplementation.
It is a Boolean-algebra isomorphism onto an actual Boolean
subalgebra of \(L\).  Its inverse assigns to each entry its row label.

For completeness, the relation \((\mathrm{HJC1})\) in this example
is a partial order.  One can prove this directly, without using the
join assertion that will fail below.  For comparable \(r\leq s\)
in \(L\), membership in a Boolean subalgebra implies
\[
 s=r\vee(r'\wedge s),\qquad
 r'=s'\vee(r'\wedge s).
 \tag{HJC13}
\]
Conversely, when these two identities hold, set
\(p=r\), \(q=r'\wedge s\), and \(t=s'\).
They are pairwise orthogonal, and their pairwise joins are
\[
 p\vee q=t',\qquad q\vee t=p',\qquad p\vee t=q'.
 \tag{HJC14}
\]
Their triple join is \(\Omega\).
The map from the three-atom Boolean algebra that sends the
singleton rows to \(p,q,t\) therefore preserves every operation:
pairwise meets of the three elements are zero, meets of their
pairwise joins follow by De Morgan's law, and the remaining
pairs are comparable or complementary.  Zero entries or
coinciding rows merely give a Boolean homomorphic image.
Its image is a Boolean subalgebra containing \(r,s\).
This proves both directions of \((\mathrm{HJC13})\) for this \(L\).

Suppose \(r\sqsubseteq s\sqsubseteq t\).  Put
\(u=r'\wedge s\) and \(v=s'\wedge t\).
Both \(u\) and \(v\) lie below \(r'\wedge t\); using associativity
of joins in \(L\) and \((\mathrm{HJC13})\) gives
\[
 t=s\vee v=r\vee u\vee v
 \leq r\vee(r'\wedge t)\leq t .
 \tag{HJC15}
\]
Complementation reverses each comparison in
\((\mathrm{HJC1})\).  Applying the same computation to
\(t'\sqsubseteq s'\sqsubseteq r'\) gives
\(r'=t'\vee(r'\wedge t)\).
The two identities in \((\mathrm{HJC13})\) now give
\(r\sqsubseteq t\).
Reflexivity and antisymmetry follow from the definition.
The four-element Boolean subalgebra generated by an element
gives the bounds in the new order, and complementation is an
order-reversing involution for that order as well.
Its complementary pairs have meet and join equal to the bounds:
every new comparison is an old comparison, so an upper bound of
a complementary pair must be \(\Omega\), and a lower bound must
be \(\varnothing\).  Hence \(G(L)\) is an orthocomplemented poset.

\paragraph{An orthogonal pair with no join in the new order.}
Take
\[
 x=a,\qquad y=b,\qquad v=ab,\qquad w=abde .
 \tag{HJC16}
\]
The first column of \((\mathrm{HJC10})\) witnesses
\[
 x\sqsubseteq y',\qquad
 x\sqsubseteq v,\qquad y\sqsubseteq v .
 \tag{HJC17}
\]
In particular, \(x,y\) are orthogonal in \(G(L)\).
The second and third columns witness, respectively,
\[
 x\sqsubseteq w,\qquad y\sqsubseteq w .
 \tag{HJC18}
\]
But \(v\not\sqsubseteq w\).
Indeed the polar table and intersection operation give
\[
 v'=cef,\qquad w'=f,\qquad v'\wedge w=e,
 \tag{HJC19}
\]
and direct calculation gives
\[
 v\vee(v'\wedge w)=ab\vee e=abde=w,\qquad
 w'\vee(v'\wedge w)=f\vee e=ef\ne cef=v'.
 \tag{HJC20}
\]
If \(v,w\) belonged to a Boolean subalgebra of \(L\), its inherited
operations and distributivity would force the second identity in
\((\mathrm{HJC13})\).  The explicit unequal sets in
\((\mathrm{HJC20})\) exclude this possibility.

There cannot be some other new join of \(x,y\).
If \(u\) were their least upper bound for \(\sqsubseteq\),
then the old order would give
\(v=x\vee y\leq u\).
Since \(v\) is itself a new upper bound by
\((\mathrm{HJC17})\), leastness would also give
\(u\sqsubseteq v\), hence \(u\leq v\).
Thus \(u=v\).  However \(w\) is a new upper bound by
\((\mathrm{HJC18})\), while \(v\not\sqsubseteq w\).
This contradiction proves that the orthogonal pair \(x,y\)
has no join in \(G(L)\).

\paragraph{The exact map to a twenty-six-element witness.}
Let the larger graph have seven vertices numbered from \(0\) to \(6\).
Relabel those vertices by the explicit bijection
\[
 0\longmapsto z,\quad
 1\longmapsto a,\quad 2\longmapsto b,\quad
 3\longmapsto c,\quad 4\longmapsto d,\quad
 5\longmapsto e,\quad 6\longmapsto f .
 \tag{HJC21}
\]
Its graph is obtained from \((\mathrm{HJC2})\) by adjoining \(z\)
with neighborhood \(K=\{c,d,e,f\}\).
Let \(\widehat\Omega=\Omega\amalg\{z\}\);
write \(\widehat N,\widehat{\operatorname{cl}},\widehat L\)
for its polarity, closure and closed-set ortholattice.
Let \(\iota:\Omega\longrightarrow\widehat\Omega\) be inclusion.
The required map on closed sets is
\[
 \eta(C)=
 \begin{cases}
   \iota[C]\cup\{z\},&\{a,b\}\subseteq C,\\
   \iota[C],&\{a,b\}\nsubseteq C .
 \end{cases}
 \tag{HJC22}
\]
Here is a proof of every operation asserted for this map.
For any \(C\subseteq\Omega\), the neighborhoods give
\[
 \widehat N(\iota[C])
 =\iota[N(C)]\cup
   \begin{cases}\{z\},&C\subseteq K,\\
                 \varnothing,&C\nsubseteq K.
   \end{cases}
 \tag{HJC23}
\]
Now take \(C\in L\).  When \(\{a,b\}\subseteq C\), one has
\(N(C)\subseteq N(ab)=cef\subseteq K\), and \(C\nsubseteq K\).
Intersecting \((\mathrm{HJC23})\) with
\(\widehat N(\{z\})=K\) therefore makes no further change.
When \(\{a,b\}\nsubseteq C\), there is no added vertex in
\((\mathrm{HJC22})\).
Also, the first implication in \((\mathrm{HJC7})\) proves
\[
 C\subseteq K
 \quad\Longleftrightarrow\quad C\subseteq cef
 \quad\Longleftrightarrow\quad \{a,b\}\subseteq N(C).
 \tag{HJC24}
\]
Together these facts give the exact polarity identity
\[
 \widehat N(\eta(C))=\eta(N(C)).
 \tag{HJC25}
\]
Applying it twice shows \(\eta(C)\in\widehat L\).
The set \(\eta(C)\) is closed and contains \(\iota[C]\), and
\(\widehat{\operatorname{cl}}(\{a,b\})=\{z,a,b\}\)
by the neighborhood table.  Thus the only vertex ever added
by \((\mathrm{HJC22})\) is already forced by closure, proving
\[
 \eta(C)=\widehat{\operatorname{cl}}(\iota[C]).
 \tag{HJC26}
\]
The condition \(\{a,b\}\subseteq C\) commutes with arbitrary
intersections, including the empty intersection.
Consequently \(\eta\) preserves arbitrary meets.
By \((\mathrm{HJC25})\) and De Morgan's laws it preserves arbitrary
joins as well, and it preserves both bounds.
The trace map
\[
 \tau:\eta[L]\longrightarrow L,\qquad
 \tau(D)=\iota^{-1}[D\cap\iota[\Omega]]
 \tag{HJC27}
\]
is an inverse to \(\eta\) on its image.
In particular, \(\eta\) is an injective complete ortholattice
homomorphism.  Using the equivalent two identities
\((\mathrm{HJC13})\), preservation of operations and injectivity
also give the exact comparison of the new orders:
\[
 C\sqsubseteq D
 \quad\Longleftrightarrow\quad
 \eta(C)\sqsubseteq\eta(D)\qquad(C,D\in L).
 \tag{HJC28}
\]
The proof of the equivalence in \((\mathrm{HJC13})\) applies in
\(\widehat L\) as well as in \(L\): it uses only the ortholattice
operations, and the Boolean homomorphism in
\((\mathrm{HJC14})\) uses their actual values.

For clarity, the larger closed-set family has exactly eight
elements outside \(\eta[L]\), namely
\[
 z,\ d,\ ze,\ de,\ zf,\ df,\ zef,\ cdef .
 \tag{HJC29}
\]
Their polar pairs are
\[
 z\longleftrightarrow cdef,\quad
 d\longleftrightarrow zef,\quad
 ze\longleftrightarrow df,\quad
 de\longleftrightarrow zf .
 \tag{HJC30}
\]
To check that this list is exhaustive, first take
\(A\subseteq\Omega\).
Formula \((\mathrm{HJC23})\) differs from \(\eta(N(A))\)
only when \(A\subseteq K\) and \(d\in A\).
In that case \(N(A)\) is one of
\(\varnothing,e,f,ef\), hence
\(\widehat N(\iota[A])\) is one of \(z,ze,zf,zef\).
A set containing \(z\) has polar
\(\widehat N(A)\cap K\) for some \(A\subseteq\Omega\).
For \(C\in L\), the list \((\mathrm{HJC8})\) shows that
\(C\cap K\) is either a member of \(\eta[L]\) or one of
\(d,de,df,cdef\).
Intersecting \(z,ze,zf,zef\) with \(K\) introduces no further set.
Every polar is therefore in the displayed family.
Conversely \(\eta[L]\) is closed by \((\mathrm{HJC25})\), and
\((\mathrm{HJC30})\) proves closedness of the eight remaining sets.
This proves the claimed total of twenty-six.

In the original numerical encoding, a subset is represented by
the sum of \(2^j\) over its vertex numbers \(j\).
The two witness quadruples and their complements are related by
\[
\begin{array}{c|rrrrrr}
 C&x&y&v&w&v'&w'\\ \hline
 \text{six-vertex mask}&1&2&3&27&52&32\\
 \text{seven-vertex mask of \(\eta(C)\)}&2&4&7&55&104&64 .
\end{array}
\tag{HJC31}
\]
For the first row the bit positions are
\(a,b,c,d,e,f\) in that order; for the second they are
\(z,a,b,c,d,e,f\).
The map \(\eta\) carries all three columns of
\((\mathrm{HJC10})\) to the three Boolean subalgebras of the
larger witness.  This relates the two witness quadruples by
the explicit operation-preserving map.
The inverse in \((\mathrm{HJC27})\) has exactly its stated domain:
the set \(\{d\}\) is closed in the larger graph, but its trace
\(\{d\}\) has closure \(abd\) in the smaller graph.
Unrestricted trace therefore does not map all of
\(\widehat L\) to \(L\).

\paragraph{Scope of the conclusion and of the surviving comparisons.}
Claim~4 in the proof of Theorem~3.2 of the cited paper concludes
that joins of elements in a Boolean subalgebra remain joins in
the proposed order.  The pair in \((\mathrm{HJC16})\) disproves
that assertion with the paper's exact definition of subalgebra.
The old comparison \(v\leq w\) used in the printed proof does
not supply the required new comparison \(v\sqsubseteq w\);
\((\mathrm{HJC20})\) computes its failure.
Since \(L\) is an ortholattice and \(G(L)\) lacks an orthogonal
join, the stated conclusion of Theorem~3.2 and Corollary~3.3
fails on this same \(L\).  The same Boolean subalgebra \(B_0\)
also disproves the preservation assertion in Proposition~4.1.
Accordingly the specified assignment \(G\) does not give an
object of the announced orthomodular-poset category on this
input.  The functor and adjunction assertions for that assignment
in Theorems~5.4 and~5.5 therefore cannot be used in the comparison.
This conclusion concerns the explicitly specified assignment;
no assertion about every possible relation between the
categories is made.

The six interval and finite-figure proofs establish their results
through their displayed trace, block and support maps.  Their applicable fixed-point
comparison can be proved directly.
For each lattice already proved orthomodular there, and each
\(r\leq s\), orthomodularity applied first to \(r\leq s\)
and then to \(s'\leq r'\) gives both identities
\((\mathrm{HJC13})\).
The explicit Boolean construction \((\mathrm{HJC14})\)
then gives \(r\sqsubseteq s\).
The converse follows from \((\mathrm{HJC1})\).
Thus the identity map and its identity inverse preserve the
orders, all existing operations, the bounds and the
orthocomplementation in these fixed-point comparisons.

The separate calculation on the six-element ortholattice
\(O_6\) also has a direct proof.
Write its chains as \(0<a<b<1\) and
\(0<b'<a'<1\), with the indicated complementary pairs.
For \(a<b\), one has \(a'\wedge b=0\), so the first identity
in \((\mathrm{HJC13})\) fails.
The complementary comparison \(b'<a'\) fails as well.
Every comparison with a bound survives, being witnessed by
the four-element Boolean algebra of the element and its
complement.  Hence \(G(O_6)\) is exactly the common-bounds
union of \(\{0,a,a',1\}\) and \(\{0,b,b',1\}\), with all
four intermediate elements incomparable.
Its nonzero orthogonal pairs are complementary pairs, with
join \(1\); its orthomodular identities follow immediately
for the remaining comparisons with \(0\) or \(1\).
The identity set map to \(O_6\) preserves the surviving order
and complementation; the reverse identity fails to preserve
the explicitly removed comparison \(a<b\).
This calculation is independent of the disproved general join
assertion.

\subsection{Successive Boolean blocks}

We use the height-two ortholattice \(M_4\) of
Section~\ref{ht:correspondences-on-height-two-lattices} and its actual
lattice operations. The following example isolates what membership in a Boolean block says.

\begin{example}[Common Boolean blocks need not be transitive]
\label{boolean-blocks:nontransitivity}
Let \(L=\{0,1,p,p^\perp,q,q^\perp\}\), where the four middle
elements are distinct and incomparable, strictly between zero and one.
Two distinct middle elements have meet zero and join one; complement
swaps the bounds and the two displayed pairs. The Boolean subalgebras,
with the actual bounds and operations of \(L\), are exactly
\[
 \{0,1\},\qquad B_p=\{0,p,p^\perp,1\},\qquad
 B_q=\{0,q,q^\perp,1\}.
\]
Consequently \(B_p,B_q\) are its maximal Boolean blocks.
The pairs \((p,1)\) and \((1,q)\) lie in Boolean blocks, but
\((p,q)\) does not. Thus belonging to a common Boolean block is
not a transitive relation, even in this orthomodular lattice.
\end{example}
\sourcecredit{The Boolean and height-two ortholattice operations are those already established here.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:boolean-blocks:nontransitivity}
The complement is an order-reversing involution with the required
zero meet and unit join. For \(x\leq y\), either \(x=y\),
\(x=0\), or \(y=1\); in every case
\(y=x\vee(y\wedge x^\perp)\). Hence \(L\) is orthomodular.
Each displayed four-element subalgebra is identified with the powerset
of a two-point set by sending its complementary middle pair to the
two singletons. This preserves every operation.

A Boolean subalgebra containing a middle element contains its
complement. If it contained members of both complementary pairs,
it would therefore contain all four middle elements. Distributivity
would then give
\[
 p=p\wedge(q\vee q^\perp)
   =(p\wedge q)\vee(p\wedge q^\perp)=0,
\]
a contradiction. This proves the complete subalgebra list, maximality,
and the asserted three-element failure of transitivity.
\end{proof}

This is the horizontal sum of two four-element Boolean algebras.
The earlier calculation of \(G(O_6)\) produces this height-two order
on \(0,1,a,a',b,b'\); its exact identification sends these four
middle names to \(p,p^\perp,q,q^\perp\), respectively.
It is an identification with the transformed order, not with the
original hexagon. The example concerns the common-block relation alone, not the stronger nested-decomposition test.

\subsection{The complete reconstruction through all Boolean comparisons}
\begingroup
\providecommand{\Pow}{\mathcal P}
\providecommand{\sq}{\sqsubseteq}
\providecommand{\sqp}{\sqsubset}
Let \(\Omega=\{a,b,c,d,e,f\}\).  Its adjacency relation is symmetric,
has no loops, and has exactly the edges
\[
 ab,\ ac,\ ae,\ af,\ bc,\ be,\ bf,\ de,\ df,\ ef.
\]
For a subset \(S\subseteq\Omega\), put
\[
 S^\perp=\{t\in\Omega:t\text{ is adjacent to every element of }S\},
 \qquad \cl(S)=S^{\perp\perp}.
\]
Let \(L\) be the family of fixed points of \(\cl\).
For \(X,Y\in L\), define \(X\sq Y\) to mean that \(X\subseteq Y\)
and that \(X,Y\) belong to a Boolean subalgebra of the ortholattice
\(L\), with its actual bounds, orthocomplement, meets and joins.
Throughout, a word such as \(abdf\) denotes the subset
\(\{a,b,d,f\}\), and \(0=\varnothing\), \(1=\Omega\).
These subset names do not denote products.

\paragraph{The assertion in the graph notation.}
The family \(L\), ordered by inclusion and equipped with
\(X\mapsto X^\perp\), is an ortholattice with exactly \(18\) elements.
The relation \(\sq\) is a bounded partial order and the same map
\(X\mapsto X^\perp\) is involutive and antitone for that order.
There are \(A,B\in L\) with \(A\sq B^\perp\) that have no supremum
in \((L,\sq)\).
\par\medskip

\subsubsection{The closure and the eighteen closed subsets}

Symmetry of adjacency gives
\[
 S\subseteq T^\perp\quad\Longleftrightarrow\quad
 T\subseteq S^\perp.
 \tag{HJFA1}
\]
Consequently \({}^\perp\) is antitone and
\(S\subseteq S^{\perp\perp}\).
Applying antitonicity to this inclusion, and then applying extensivity
to \(S^\perp\), gives both inclusions in
\[
 S^{\perp\perp\perp}=S^\perp.
 \tag{HJFA2}
\]
Thus \(\cl\) is an extensive, monotone, idempotent closure operator.
Its fixed points are exactly the images of \({}^\perp\):
every image is fixed by (HJFA2), and a fixed point \(X\) is
\((X^\perp)^\perp\).

Writing \(N(t)=\{t\}^\perp\), the six neighborhoods obtained from the
edge list are
\[
\begin{array}{c|cccccc}
t&a&b&c&d&e&f\\ \hline
N(t)&bcef&acef&ab&ef&abdf&abde.
\end{array}
\tag{HJFA3}
\]
Every \(S^\perp\) is the intersection of the neighborhoods of its
members; the intersection for the empty set is \(1\).
First intersect only the four neighborhoods indexed by
\(U=\{a,b,e,f\}\).  All sixteen results are displayed here:
\[
\begin{array}{c|c@{\qquad}c|c}
S&S^\perp&S&S^\perp\\ \hline
0&1&ab&cef\\
a&bcef&ae&bf\\
b&acef&af&be\\
e&abdf&be&af\\
f&abde&bf&ae\\
abe&f&ef&abd\\
abf&e&aef&b\\
bef&a&abef&0
\end{array}
\qquad(S\subseteq U).
\tag{HJFA4}
\]
If \(S\) contains \(c\) but not \(d\), the further intersection
with \(N(c)=ab\) can only give \(ab,a,b,0\).
If it contains \(d\) but not \(c\), the further intersection with
\(N(d)=ef\) can only give \(ef,e,f,0\).
If it contains both, the intersection is \(0\).
This covers all \(64\) subsets of \(\Omega\).
The two additional images \(ab=N(c)\) and \(ef=N(d)\) both occur.
By (HJFA2), the complete list of closed subsets is therefore
\[
 L=\{0,1,a,b,e,f,ab,ae,af,be,bf,ef,abd,cef,
                    abde,abdf,acef,bcef\}.
 \tag{HJFA5}
\]
All eighteen displayed subsets are different.

Intersections of closed subsets are closed.  Indeed, for closed
\(X,Y\), extensivity and monotonicity give
\[
 X\cap Y\subseteq\cl(X\cap Y)
 \subseteq\cl(X)\cap\cl(Y)=X\cap Y.
\]
The lattice operations are thus the actual maps
\[
 X\wedge Y=X\cap Y,\qquad X\vee Y=\cl(X\cup Y).
 \tag{HJFA6}
\]
For the join assertion, any closed upper bound of \(X,Y\) contains
\(\cl(X\cup Y)\), by monotonicity; the meet assertion follows directly
from intersection.  The bounds are \(0,1\), since \(0^\perp=1\) and
\(1^\perp=0\).  The latter equality uses the absence of loops.

The complement pairs, calculated from (HJFA3), are
\[
\begin{array}{c|c@{\qquad}c|c@{\qquad}c|c}
X&X^\perp&X&X^\perp&X&X^\perp\\ \hline
0&1&a&bcef&b&acef\\
e&abdf&f&abde&ab&cef\\
ae&bf&af&be&ef&abd.
\end{array}
\tag{HJFA7}
\]
Each pair can be read in either direction.
Involution on \(L\) also follows from the definition of a fixed point.
No vertex belongs to \(X\cap X^\perp\), because such a vertex would
be adjacent to itself.  Moreover,
\[
 (X\cup X^\perp)^\perp
       =X^\perp\cap X^{\perp\perp}=X^\perp\cap X=0,
\]
so \(X\vee X^\perp=1\).  This proves all ortholattice axioms.
The antitone involution also gives De Morgan's identities: for example
an element lies below \((X\vee Y)^\perp\) exactly when it lies below
both \(X^\perp,Y^\perp\), and applying the involution gives the dual
identity.

\subsubsection{Explicit Boolean maps}

We first give an exact test for the comparable pairs used below.
Every meet and join in this section is the operation in (HJFA6).

\paragraph{The comparable-pair criterion.}
This is the instance of Harding--Jen\v{c}a--Lindenhovius,
Lemma~2.5 \cite[pp.~2--3]{IS_HJL}, for the actual lattice operations;
we retain the complete reconstruction and its inverse map.
\par\smallskip
For \(X,Y\in L\) with \(X\subseteq Y\), set \(Z=Y\wedge X^\perp\).
Then
\[
 X\sq Y
 \quad\Longleftrightarrow\quad
 Y=X\vee Z\ \text{ and }\ X^\perp=Y^\perp\vee Z.
 \tag{HJFA8}
\]
When the two equalities hold, a Boolean embedding containing \(X,Y\)
and its inverse on its image are given explicitly below.
\par\smallskip

\begin{proof}
Suppose first that \(X,Y\) belong to a Boolean subalgebra.
It contains \(Z\).  Distributivity in that algebra and \(X\subseteq Y\)
give
\[
 Y=(Y\wedge X)\vee(Y\wedge X^\perp)=X\vee Z.
\]
Since \(Y^\perp\subseteq X^\perp\), the other Boolean decomposition gives
\[
 X^\perp=(X^\perp\wedge Y)\vee
                 (X^\perp\wedge Y^\perp)=Z\vee Y^\perp.
\]
These are equalities in \(L\), because the subalgebra uses its operations.

Conversely, suppose the equalities on the right of (HJFA8) hold and put
\[
 P_1=X,\qquad P_2=Z,\qquad P_3=Y^\perp.
\]
They are pairwise orthogonal: \(Z\subseteq X^\perp\),
\(X\subseteq Y\), and \(Z\subseteq Y\).
The two assumed equalities and De Morgan's identity give
\[
 P_1\vee P_2=P_3^\perp,\qquad
 P_2\vee P_3=P_1^\perp,\qquad
 P_1\vee P_3=(Y\wedge X^\perp)^\perp=P_2^\perp.
 \tag{HJFA9}
\]
Their total join is \(1\).
Let \(J=\{i\in\{1,2,3\}:P_i\ne0\}\), thereby deleting only zero terms,
and define
\[
 \phi:\Pow(J)\longrightarrow L,\qquad
 \phi(I)=\bigvee_{i\in I}P_i,\qquad \phi(\varnothing)=0.
 \tag{HJFA10}
\]
Associativity of the lattice join shows that
\(\phi(I\cup K)=\phi(I)\vee\phi(K)\).
For three indices, the complement identity
\(\phi(J\setminus I)=\phi(I)^\perp\) is exactly (HJFA9) for subsets
of size one or two, and the bounds give the empty and full cases.
The same identities hold after deleting zero terms, so they cover
the cases of one or two indices as well.
De Morgan's identities now give
\(\phi(I\cap K)=\phi(I)\wedge\phi(K)\).

This map is injective.  If \(i\in I\setminus K\), then
\(0\ne P_i\subseteq\phi(I)\) and
\(P_i\subseteq\phi(J\setminus K)=\phi(K)^\perp\).
Equality of \(\phi(I)\) and \(\phi(K)\) would force \(P_i=0\),
a contradiction.  Its inverse on its image is the map
\[
 \psi(W)=\{i\in J:P_i\subseteq W\}.
 \tag{HJFA11}
\]
Indeed an index in \(I\) is present in \(\psi(\phi(I))\), while an
index outside \(I\) is excluded by the same orthogonality argument.
Thus \(\psi\phi\) and \(\phi\psi\) are the respective identities.
The image is a Boolean subalgebra with the required inherited
operations and contains \(X=P_1\) and \(Y=P_1\vee P_2\).
\end{proof}

Here are six concrete Boolean subalgebras.  For each row, use the
three displayed nonzero subsets \(P,Q,R\) and the map
\[
 \phi_{P,Q,R}:\Pow(\{1,2,3\})\longrightarrow L,\qquad
 I\longmapsto\cl\!\left(\bigcup_{i\in I}P_i\right),
 \quad (P_1,P_2,P_3)=(P,Q,R).
 \tag{HJFA12}
\]
The inverse on the image is (HJFA11).  The table supplies all six
nontrivial images, with \(0,1\) as the two remaining images:
\[
\begin{array}{c|ccc|ccc}
 &P&Q&R&P\vee Q&P\vee R&Q\vee R\\ \hline
\mathcal B_1&a&b&cef&ab&acef&bcef\\
\mathcal B_2&abd&e&f&abde&abdf&ef\\
\mathcal B_3&a&e&bf&ae&abdf&bcef\\
\mathcal B_4&a&f&be&af&abde&bcef\\
\mathcal B_5&b&e&af&be&abdf&acef\\
\mathcal B_6&b&f&ae&bf&abde&acef
\end{array}
\tag{HJFA13}
\]
Equations (HJFA3)--(HJFA7) verify each displayed join.  In every row the
last three entries are respectively \(R^\perp,Q^\perp,P^\perp\).
Thus (HJFA9)--(HJFA11) prove, row by row, that (HJFA12) is a Boolean algebra
isomorphism onto its image, including the actual complements,
meets, joins and bounds in \(L\).
In particular these are not merely lists of pairwise orthogonal
elements: the complete Boolean maps and their inverses have been given.

\subsubsection{The exact order and its transitivity}

Every \(X\in L\) lies in the Boolean subalgebra
\(\{0,X,X^\perp,1\}\), with repetitions removed when \(X=0\) or \(1\).
This follows directly from (HJFA6)--(HJFA7); alternatively (HJFA10) for
\(X,0,X^\perp\) gives its Boolean map.
It proves reflexivity of \(\sq\) and
\[
 0\sq X\sq1.
 \tag{HJFA14}
\]
Antisymmetry follows from the inclusion required in the definition.

For completeness, we now compute all the remaining comparabilities.
The strict upper elements other than \(1\) are:
\[
\begin{array}{c|l}
X&\{Y\in L:X\sq Y,\ Y\ne X,\ Y\ne1\}\\ \hline
a&ab,\ ae,\ af,\ abde,\ abdf,\ acef\\
b&ab,\ be,\ bf,\ abde,\ abdf,\ bcef\\
e&ae,\ be,\ ef,\ abde,\ acef,\ bcef\\
f&af,\ bf,\ ef,\ abdf,\ acef,\ bcef\\
abd&abde,\ abdf\\
cef&acef,\ bcef\\
ae&abde,\ acef\\
af&abdf,\ acef\\
be&abde,\ bcef\\
bf&abdf,\ bcef\\
ab,\ ef,\ abde,\ abdf,\ acef,\ bcef&\varnothing .
\end{array}
\tag{HJFA15}
\]
The last row applies to each of its six choices for \(X\).
Every positive entry is an inclusion within a row of (HJFA13), hence is
witnessed by the corresponding explicit Boolean map.
For example, the upper elements \(ab,acef\) for \(a\) occur in
\(\mathcal B_1\), the elements \(ae,abdf\) in \(\mathcal B_3\),
and \(af,abde\) in \(\mathcal B_4\).  The other rows follow by the
same displayed inclusions, without assuming closure under new joins.

Here is a full proof that no inclusion pair is missing from (HJFA15).  Among the subsets in (HJFA5), the strict inclusion
pairs with \(X\ne0\), \(Y\ne1\) not listed in (HJFA15) are exactly the
following ten pairs.  The last three columns use
\(Z=Y\wedge X^\perp\):
\[
\begin{array}{c|c|c|c|c}
X&Y&Z&X\vee Z&Y^\perp\vee Z\\ \hline
a&abd&b&ab&bcef\\
b&abd&a&ab&acef\\
ab&abd&0&ab&ef\\
ab&abde&e&abde&ef\\
ab&abdf&f&abdf&ef\\
e&cef&f&ef&abdf\\
f&cef&e&ef&abde\\
ef&cef&0&ef&ab\\
ef&acef&a&acef&ab\\
ef&bcef&b&bcef&ab
\end{array}
\tag{HJFA16}
\]
All entries are obtained by intersection and (HJFA6), using the displayed
closed-set list and complement table.  In each row at least one of
the last two entries fails to be \(Y\) or \(X^\perp\), respectively.
The necessity in (HJFA8) excludes every row.
One can check that these ten exhaust the omitted inclusion pairs
simply by comparing each of the eighteen explicit subsets in (HJFA5).
Pairs failing inclusion are excluded by definition.
This proves (HJFA15) with both its positive and negative assertions.

To prove transitivity, bounds and equalities can first be removed
from a proposed chain \(X\sq Y\sq Z\).  It remains to consider
\[
 0\ne X\sqp Y\sqp Z\ne1.
\]
Table (HJFA15) shows that its middle element must be one of
\(ae,af,be,bf\).  All possibilities are given by
\[
\begin{array}{c|c|c}
Y&\text{possible }X&\text{possible }Z\\ \hline
ae&a,e&abde,acef\\
af&a,f&abdf,acef\\
be&b,e&abde,bcef\\
bf&b,f&abdf,bcef.
\end{array}
\tag{HJFA17}
\]
For each row, each of the four possible pairs \((X,Z)\) occurs
in (HJFA15).  Thus \(X\sq Z\) in all sixteen remaining cases.
This proves transitivity, and therefore proves that \(\sq\)
is a bounded partial order.

If \(X\sq Y\), take a Boolean subalgebra witnessing it.
That same subalgebra contains \(Y^\perp,X^\perp\), and antitonicity
of \({}^\perp\) for inclusion gives
\[
 Y^\perp\sq X^\perp.
 \tag{HJFA18}
\]
Involution is unchanged.  In fact \(X,X^\perp\) still have
greatest lower bound \(0\) and least upper bound \(1\) for this order:
a common lower bound is contained in \(X\cap X^\perp=0\), while
a closed common upper bound contains
\(\cl(X\cup X^\perp)=1\).  Equation (HJFA14) supplies those bounds.

\subsubsection{An orthogonal pair without a supremum}

Take the actual closed subsets
\[
 A=a,\qquad B=b.
 \tag{HJFA19}
\]
They and \(B^\perp=acef\) lie in \(\mathcal B_1\), and
\(a\subseteq acef\); hence \(A\sq B^\perp\).
The element \(U=ab\) is an upper bound of \(A,B\) for \(\sq\),
again within \(\mathcal B_1\).

There is another upper bound
\[
 V=abdf=e^\perp.
 \tag{HJFA20}
\]
The relation \(a\sq V\) is witnessed by \(\mathcal B_3\), and
\(b\sq V\) by \(\mathcal B_5\); (HJFA12) gives both Boolean embeddings.
However \(ab\not\sq abdf\).
Indeed, if a Boolean subalgebra contained \(ab\subseteq abdf\),
its operations would force, by the second equality of (HJFA8),
\[
 (ab)^\perp
   =(abdf)^\perp\vee\bigl(abdf\wedge(ab)^\perp\bigr)
   =e\vee f=ef.
 \tag{HJFA21}
\]
The left side is \(cef\), by (HJFA7), and \(c\) lies in \(cef\)
but not in \(ef\).  Thus (HJFA21) is impossible.

If \(S\) were a supremum of \(A,B\) for \(\sq\), being an upper
bound would imply \(ab\subseteq S\).  Since \(U=ab\) is already
an upper bound, leastness would give \(S\sq ab\), hence
\(S\subseteq ab\).  Therefore \(S=ab\).
Leastness with respect to the other upper bound (HJFA20) would then
give the relation excluded by (HJFA21).  This contradiction proves
that no supremum exists.
For an explicit check, (HJFA15) gives the entire set of upper bounds:
\[
 \{ab,\ abde,\ abdf,\ 1\}.
 \tag{HJFA22}
\]
The first three are pairwise incomparable for \(\sq\), so all three
are minimal upper bounds.

\subsubsection{Checks on the maps and on the obstruction}

The identity on the underlying eighteen-element set defines the map
\[
 \iota:(L,\sq)\longrightarrow(L,\subseteq),\qquad X\longmapsto X.
 \tag{HJFA23}
\]
It is a bijective, complement-preserving, order-preserving map.
Its inverse as a set map fails to preserve order: \(ab\subseteq abdf\)
but \(ab\not\sq abdf\), by (HJFA21).
In the inclusion lattice, (HJFA6) gives
\(a\vee b=\cl(ab)=ab\).  This computation and (HJFA23) identify the
precise failure of transporting that supremum to the Boolean
common-subalgebra order.

There is also a concrete test of a tempting larger Boolean map.
The four closed singletons \(a,b,e,f\) are pairwise orthogonal,
but the assignment
\[
 \theta:\Pow(\{a,b,e,f\})\longrightarrow L,\qquad
 I\longmapsto\cl(I)
 \tag{HJFA24}
\]
does not preserve Boolean complementation.  At the subset \(ab\)
one has
\[
 \theta(ab)^\perp=cef,\qquad
 \theta(\{a,b,e,f\}\setminus ab)=\theta(ef)=ef.
 \tag{HJFA25}
\]
Thus (HJFA24) cannot replace any of the verified maps (HJFA12).
This obstruction is the same missing vertex \(c\) that appears in
(HJFA21), now seen directly in the proposed Boolean morphism.

As positive checks, every map (HJFA12) has all eight images and the
inverse (HJFA11), with meet, join and complement preserved in the
inclusion ortholattice.  Each is also an order embedding into
\((L,\sq)\): inclusion in its image implies \(\sq\) by its common
Boolean subalgebra, and \(\sq\) always implies inclusion.
The embedding \(\phi_{a,b,cef}\) therefore sends the Boolean join
of its first two atoms to the element \(ab\), while their images
have no supremum in the whole order \((L,\sq)\), as already proved.
No preservation of this nonexistent global supremum is used.
\endgroup

\subsection{A complete proof through the vertex-membership tables}

We give the second direct calculation of the same graph, preserving
the vertex-membership test for each Boolean embedding.  The definition
is Harding--Jen\v{c}a--Lindenhovius, Definitions~2.1, 2.3, 2.4 and~3.1;
the join assertion examined is Claim~4 in their Theorem~3.2
\cite[pp.~1--4]{IS_HJL}.

\paragraph{The polarity and the ortholattice.}
Let \(\Omega=\{a,b,c,d,e,f\}\).  The simple undirected graph has edges
\[
 ab,\ ac,\ ae,\ af,\ bc,\ be,\ bf,\ de,\ df,\ ef.
\]
For \(A\subseteq\Omega\), put
\[
\begin{gathered}
 A^\perp=\{u\in\Omega:u\text{ is adjacent to every member of }A\},\\
 \operatorname{cl}(A)=A^{\perp\perp},
 \qquad L=\{A\subseteq\Omega:A=\operatorname{cl}(A)\}.
\end{gathered}
\]
In the tables, a string of letters denotes the subset consisting
of those letters.  The neighborhoods are
\[
\begin{array}{c|cccccc}
u&a&b&c&d&e&f\\ \hline
N(u)&bcef&acef&ab&ef&abdf&abde.
\end{array}
\]
Symmetry of the graph gives
\(A\subseteq B^\perp\Longleftrightarrow B\subseteq A^\perp\).
Thus \(\perp\) reverses inclusion,
\(A\subseteq A^{\perp\perp}\), and
\(A^{\perp\perp\perp}=A^\perp\).
The last identity follows by applying extensivity to \(A\) and
to \(A^\perp\), and then reversing the first inclusion.
Hence \(\operatorname{cl}\) is a closure operator.

For \(A,B\in L\), its operations are exactly
\[
 A\wedge B=A\cap B,\qquad
 A\vee B=\operatorname{cl}(A\cup B),\qquad A'=A^\perp.
\]
The intersection is closed by monotonicity and extensivity.
The closure of the union is contained in every closed upper bound
of the two sets, so is their actual supremum.  Complementation is
involutive on \(L\).  Irreflexivity of the graph gives
\(\Omega^\perp=\varnothing\) and \(A\cap A^\perp=\varnothing\).
Moreover,
\[
 (A\cup A^\perp)^\perp
   =A^\perp\cap A^{\perp\perp}
   =A^\perp\cap A=\varnothing,
\]
whence \(A\vee A^\perp=\Omega\).  Thus \(L\), ordered by
inclusion, is an ortholattice, and in particular a strong orthoposet.

The eighteen closed sets obtained by intersecting neighborhoods are
\[
 \varnothing,a,b,ab,abd,e,ae,be,abde,
 f,af,bf,abdf,ef,cef,acef,bcef,\Omega .
\]
The complete neighborhood enumeration in the preceding proof
establishes this list directly.  The independent finite calculation
also tests all \(64\) subsets.  We make no claim of minimality among
all counterexamples.

\paragraph{Three Boolean subalgebras with their exact maps.}
Let \(I=\{1,2,3\}\).  Define three maps
\(\phi_0,\phi_x,\phi_y:\mathcal P(I)\longrightarrow L\) by
\[
\begin{array}{c|ccc}
 S&\phi_0(S)&\phi_x(S)&\phi_y(S)\\ \hline
 \varnothing&\varnothing&\varnothing&\varnothing\\
 1&a&a&b\\
 2&b&f&f\\
 12&ab&af&bf\\
 3&cef&be&ae\\
 13&acef&abde&abde\\
 23&bcef&bcef&acef\\
 123&\Omega&\Omega&\Omega
\end{array}
\tag{HJDM1}
\]
Here \(12\) means \(\{1,2\}\), with the same convention for the
other index sets.  Each column contains eight different subsets.

We verify preservation of the ambient operations by recording the
membership condition of every vertex.  For each column \(j\),
\(\phi_j(S)=\{u:R^{(j)}_u\subseteq S\}\), where
\[
\begin{array}{c|ccc}
u&R^{(0)}_u&R^{(x)}_u&R^{(y)}_u\\ \hline
a&1&1&3\\
b&2&3&1\\
c&3&23&23\\
d&123&13&13\\
e&3&3&3\\
f&3&2&2
\end{array}
\tag{HJDM2}
\]
It follows, for all \(S,T\subseteq I\), that
\[
 \phi_j(S\cap T)=\phi_j(S)\cap\phi_j(T).
\]
The neighborhood table gives the complement pairs
\[
\begin{gathered}
 \varnothing\leftrightarrow\Omega,\quad
 a\leftrightarrow bcef,\quad b\leftrightarrow acef,\quad
 ab\leftrightarrow cef,\\
 f\leftrightarrow abde,\quad
 af\leftrightarrow be,\quad bf\leftrightarrow ae.
\end{gathered}
\]
In each of the three columns they give
\(\phi_j(I\setminus S)=\phi_j(S)^\perp\).
In particular each value is closed, since these pairs are involutive.
De Morgan's law in \(L\) gives
\[
\begin{aligned}
 \phi_j(S)\vee\phi_j(T)
 &=(\phi_j(S)^\perp\cap\phi_j(T)^\perp)^\perp\\
 &=\phi_j\bigl((I\setminus S)\cap(I\setminus T)\bigr)^\perp
 =\phi_j(S\cup T).
\end{aligned}
\]
The maps are therefore Boolean isomorphisms onto their images and
preserve the actual meets and joins in \(L\).  Their inverse on
each image is explicitly
\[
 C\longmapsto\{i\in I:\phi_j(\{i\})\subseteq C\}.
\]
The value table verifies both identity compositions.  Write their
images as \(B,B_{xw},B_{yw}\).

\paragraph{The relation \(\sqsubseteq\) is an order.}
Reflexivity and the bounds \(0\sqsubseteq p\sqsubseteq1\)
follow from the Boolean subalgebra \(\{0,p,p',1\}\).
Antisymmetry follows from antisymmetry of inclusion.  Closure of
Boolean subalgebras under complementation gives
\[
 p\sqsubseteq q\quad\Longleftrightarrow\quad q'\sqsubseteq p'.
\]
For transitivity, take \(p\sqsubseteq q\sqsubseteq r\) and put
\[
 \alpha=p'\wedge q,\qquad \beta=q'\wedge r,\qquad t=p'\wedge r.
\]
The Boolean identities in the witnessing subalgebras give
\(q=p\vee\alpha\) and \(r=q\vee\beta\).
We have \(\alpha\leq q\), \(\beta\leq q'\), so
\(\alpha\perp\beta\), and \(\alpha,\beta\leq t\).
All following joins and meets exist in the ortholattice \(L\).
Their least-upper-bound property gives
\[
 r=(p\vee\alpha)\vee\beta
   =p\vee(\alpha\vee\beta)
   \leq p\vee t\leq r.
\]
Thus \(r=p\vee t\).  Applying this same established equality
to the chain \(r'\sqsubseteq q'\sqsubseteq p'\) gives
\[
 p'=r'\vee(r\wedge p')=r'\vee t.
\]
Lemma~2.5 of Harding--Jen\v{c}a--Lindenhovius
\cite[pp.~2--3]{IS_HJL}, also proved by the explicit Boolean map
in \textup{(HJC13)--(HJC14)}, gives the Boolean subalgebra
\[
 \{0,p,r',t,p',r,p\vee r',1\},
\]
with repeated elements removed.  Hence \(p\sqsubseteq r\).
No join in the order \(\sqsubseteq\) was used in this argument.
Complementation reverses that order.  The actual bounds of
\(p,p'\) remain \(0,1\): a common upper bound for
\(\sqsubseteq\) is one for inclusion, so equals \(1\), and the
dual argument gives \(0\).  Thus \(G(L)\) is an orthoposet.

\paragraph{The upper bounds and the failed identity.}
Put
\[
 x=a,\qquad y=b,\qquad v=ab,\qquad w=abde.
\]
Since \(x=\phi_0(1)\), \(y=\phi_0(2)\) and \(v=\phi_0(12)\),
we have in \(L\)
\[
 x\vee y=v,\qquad x\sqsubseteq v,\qquad y\sqsubseteq v.
\]
Also \(x=\phi_x(1)\), \(w=\phi_x(13)\), while
\(y=\phi_y(1)\), \(w=\phi_y(13)\).  The explicit Boolean
subalgebras therefore give
\[
 x\sqsubseteq w,\qquad y\sqsubseteq w.
\]
The two comparable-pair identities can also be read directly:
\[
\begin{array}{c|c|c|c}
 z&z'\wedge w&z\vee(z'\wedge w)&w'\vee(z'\wedge w)\\ \hline
 x=a&be&abde=w&bcef=x'\\
 y=b&ae&abde&acef=y'.
\end{array}
\]
The critical values, with their actual operations, are
\[
 v'=cef,\qquad w'=f,\qquad v'\wedge w=e,
\]
\[
\begin{aligned}
 v\vee(v'\wedge w)&=\operatorname{cl}(abe)=abde=w,\\
 w'\vee(v'\wedge w)&=\operatorname{cl}(ef)=ef\ne cef=v'.
\end{aligned}
\]
Indeed \((abe)^\perp=f\), \(f^\perp=abde\),
\((ef)^\perp=abd\), and \((abd)^\perp=ef\).
Membership of \(v,w\) in a Boolean subalgebra preserving the
operations of \(L\), together with \(v\subseteq w\), would give
\[
 v'=w'\vee(v'\wedge w).
\]
The calculated failure proves \(v\not\sqsubseteq w\).

Finally, a supremum \(j\) of \(x,y\) for \(\sqsubseteq\)
would satisfy \(j\sqsubseteq v\), because \(v\) is an upper
bound, and hence \(j\subseteq v\).  Since \(j\) is an upper
bound for inclusion, \(v=x\vee y\subseteq j\).  Thus \(j=v\).
The upper bound \(w\) would then require
\(v=j\sqsubseteq w\), a contradiction.  Consequently \(x,y\)
have no supremum for \(\sqsubseteq\).  They are orthogonal for
that order: \(y'=acef=\phi_0(13)\) and \(x=\phi_0(1)\),
so \(x\sqsubseteq y'\).

Claim~4 therefore fails on this explicit strong orthoposet.
The same orthogonal pair has no join in \(G(L)\), so the displayed
construction does not produce an orthomodular poset on this input.

\paragraph{The exact relation to the preceding Boolean tables.}
Let \(\sigma:I\longrightarrow I\) fix \(1\) and exchange
\(2,3\), and write \(\sigma_*\) for direct image on
\(\mathcal P(I)\).  The tables give
\[
 \phi_0=b_0,\qquad
 \phi_x=b_1\circ\sigma_*,\qquad
 \phi_y=b_2\circ\sigma_*.
 \tag{HJDM3}
\]
The map \(\sigma_*\) is its own inverse and preserves unions,
intersections and complements.  Thus these equalities relate every
entry and every operation of the two sets of Boolean tables.  The
maps on \(L\), the graph and the witness quadruple are identities,
with identity inverses.

\subsection{The direct neighborhood proof}

\paragraph{The concrete structure.}
Put \(\Omega=\{a,b,c,d,e,f\}\). Define a symmetric, irreflexive relation by the neighborhood table
\[
\begin{array}{c|c}
t&N(t)\\\hline
a&\{b,c,e,f\}\\
b&\{a,c,e,f\}\\
c&\{a,b\}\\
d&\{e,f\}\\
e&\{a,b,d,f\}\\
f&\{a,b,d,e\}
\end{array}
\]
and put \(S^\perp=\bigcap_{s\in S}N(s)\), with \(\varnothing^\perp=\Omega\).
Let
\[
L=\{S\subseteq\Omega:S=S^{\perp\perp}\}.
\]
Its order is inclusion, its meet is intersection, its join is
\(A\vee B=(A\cup B)^{\perp\perp}\), and its orthocomplement is \(A'=A^\perp\).

For elements of \(L\), define
\[
 A\sqsubseteq B
 \quad\Longleftrightarrow\quad
 A\subseteq B\ \text{and \(A,B\) belong to a Boolean subalgebra of \(L\)}.
\]
Here a Boolean subalgebra contains both bounds, is closed under orthocomplementation, and inherits the meet and join calculated in \(L\), exactly as in the cited Definition 2.4.

\paragraph{The ortholattice and its size.}
Symmetry gives \(S\subseteq S^{\perp\perp}\), and antitonicity gives
\(S^{\perp\perp\perp}=S^\perp\). Thus double orthocomplementation is a closure operator. Its fixed sets are closed under intersection, and the displayed meet and join are their actual greatest lower and least upper bounds. Orthocomplementation is an order-reversing involution on them. Irreflexivity gives \(A\cap A^\perp=\varnothing\). Hence
\[
 (A\cup A^\perp)^\perp=A^\perp\cap A=\varnothing,
 \qquad A\vee A^\perp=\Omega.
\]
This proves directly that \(L\) is an ortholattice, and therefore a strong orthoposet.

For the enumeration only, write a string of letters for the subset containing those letters. Every closed set is a polar and every polar is closed. A subset containing both \(c,d\) has empty polar. A subset containing \(c\) but not \(d\) has polar among \(ab,a,b,\varnothing\); one containing \(d\) but not \(c\) has polar among \(ef,e,f,\varnothing\). The remaining subsets lie in \(abef\), and their polars are
\[
\begin{array}{c|rrrrrrrr}
S&\varnothing&a&b&e&f&ab&ae&af\\\hline
S^\perp&\Omega&bcef&acef&abdf&abde&cef&bf&be
\end{array}
\]
\[
\begin{array}{c|rrrrrrrr}
S&be&bf&ef&abe&abf&aef&bef&abef\\\hline
S^\perp&af&ae&abd&f&e&b&a&\varnothing.
\end{array}
\]
Consequently the complete list is
\[
 L=\{\varnothing,a,b,ab,abd,e,ae,be,abde,
 f,af,bf,abdf,ef,cef,acef,bcef,\Omega\},
\]
with eighteen distinct members.

\paragraph{Three explicit Boolean embeddings.}
The following table defines three maps from the power-set Boolean algebra
\(\mathcal P(\{1,2,3\})\) into \(L\):
\[
\begin{array}{c|ccc}
I&\theta_0(I)&\theta_1(I)&\theta_2(I)\\\hline
\varnothing&\varnothing&\varnothing&\varnothing\\
\{1\}&a&a&b\\
\{2\}&b&be&ae\\
\{3\}&cef&f&f\\
\{1,2\}&ab&abde&abde\\
\{1,3\}&acef&af&bf\\
\{2,3\}&bcef&bcef&acef\\
\{1,2,3\}&\Omega&\Omega&\Omega
\end{array}
\]
Each column has eight distinct values. Reading intersections in that column gives
\[
 \theta_j(I\cap J)=\theta_j(I)\cap\theta_j(J).
\]
For distinct two-element index sets the three intersections, in the first column, are \(a,b,cef\); in the second they are \(a,be,f\); in the third they are \(b,ae,f\). Intersections involving singleton or extreme index sets follow immediately from the displayed inclusions. The neighborhood table gives
\[
 \theta_j(I^c)=\theta_j(I)^\perp.
\]
These meet and complement identities imply preservation of joins by De Morgan's law in \(L\). Thus each \(\theta_j\) is a Boolean-algebra embedding with the inherited operations. Its inverse on its image is the unique index set \(I\) in the same row.

Set \(x=a\), \(y=b\), \(v=ab\), and \(w=abde\).
The first Boolean embedding gives \(x\sqsubseteq y'\) and
\(x,y\sqsubseteq v\). The second gives \(x\sqsubseteq w\); the third gives \(y\sqsubseteq w\).

\paragraph{Failure of the required comparison.}
The same table of polars gives
\[
 v'=cef,\qquad w'=f,\qquad v'\wedge w=e,\qquad
 w'\vee(v'\wedge w)=f\vee e=ef\ne cef=v'.
\]
If \(v,w\) belonged to a Boolean subalgebra of \(L\), its inherited operations and \(v\subseteq w\) would imply
\[
 v'=w'\vee(v'\wedge w),
\]
by the distributive identity inside that Boolean algebra. The explicit calculation contradicts this identity. Therefore \(v\not\sqsubseteq w\).

Finally \(v=x\vee y\) in the original lattice. Any least upper bound \(u\) of \(x,y\) for \(\sqsubseteq\) would satisfy \(v\subseteq u\), because every \(\sqsubseteq\)-upper bound is an inclusion upper bound. Since \(v\) itself is a \(\sqsubseteq\)-upper bound, leastness would also give \(u\sqsubseteq v\), hence \(u\subseteq v\). Thus \(u=v\), whereas the other upper bound \(w\) would require \(v\sqsubseteq w\), which was disproved. The pair \(x,y\) is orthogonal for \(\sqsubseteq\), because \(x\sqsubseteq y'\), and it has no least upper bound. This directly refutes the asserted orthogonal-join property of the proposed order in this concrete ortholattice.

\paragraph{Exact scope of the correction.}
The original ortholattice \(L\) has all joins. The identity on its set carries the proposed Boolean-subalgebra comparisons into inclusion comparisons, but the displayed pair has a join only in the latter order. The proof concerns the unrestricted statement of Theorem 3.2 and its Claim 4. For an orthomodular lattice already established by a separate proof, the equality of the two orders still follows directly: for \(A\le B\), orthomodularity gives \(B=A\vee(A'\wedge B)\) and, applied to \(B'\le A'\), gives \(A'=B'\vee(A'\wedge B)\). The associated eight-element Boolean subalgebra then gives \(A\sqsubseteq B\), while the reverse inclusion of relations follows from the definition.

\paragraph{Exact comparison of the eighteen- and twenty-six-element models.}
Let \(\Omega_6=\{a,b,c,d,e,f\}\) carry the six-vertex graph above, and let \(\Omega_7=\{0,1,\ldots,6\}\) carry the numerical graph with edges
\[
03,04,05,06,12,13,15,16,23,25,26,45,46,56.
\]
The inclusion \(\iota:\Omega_6\longrightarrow\Omega_7\) sends
\((a,b,c,d,e,f)\) to \((1,2,3,4,5,6)\).
For every closed set \(C\) of the six-vertex graph define
\[
 \eta(C)=
 \begin{cases}
 \iota[C]\cup\{0\},&\{a,b\}\subseteq C,\\
 \iota[C],&\{a,b\}\not\subseteq C.
 \end{cases}
\]
The two polar calculations below prove that this is a complete ortholattice embedding, and its inverse on its image is the trace \(\iota^{-1}[\,\cdot\,]\).

First, the restriction of the old orthogonality relation to the six old vertices is exactly the new relation. The additional vertex \(0\) is adjacent to \(\iota[\{c,d,e,f\}]\). The closure of \(\{d\}\) in the six-vertex graph is \(\{a,b,d\}\); consequently a closed \(C\subseteq\{c,d,e,f\}\) is necessarily contained in \(\{c,e,f\}\). The latter inclusion is equivalent to \(\{a,b\}\subseteq C^{\perp_6}\).

For an old vertex \(\iota(t)\), orthogonality to \(\eta(C)\) means \(t\in C^{\perp_6}\), together with \(t\in\{c,d,e,f\}\) when \(\{a,b\}\subseteq C\). That additional requirement is already satisfied, because then
\(C^{\perp_6}\subseteq N(a)\cap N(b)=\{c,e,f\}\).
For the new vertex \(0\), orthogonality to \(\eta(C)\) is equivalent to
\(C\subseteq\{c,d,e,f\}\), which by the preceding paragraph is equivalent to
\(\{a,b\}\subseteq C^{\perp_6}\). Hence
\[
 \eta(C)^{\perp_7}=\eta(C^{\perp_6}).
\]
Applying this twice proves that \(\eta(C)\) is closed. Moreover its extra vertex occurs in every member of a family precisely when both \(a,b\) occur in every corresponding \(C\), so
\[
 \eta\!\left(\bigcap_{\lambda}C_\lambda\right)
   =\bigcap_{\lambda}\eta(C_\lambda).
\]
This includes the empty family. Preservation of arbitrary joins follows from the complement identity and De Morgan's law. Taking the trace gives
\(\iota^{-1}[\eta(C)]=C\), and the displayed formula then reconstructs each set in the image from its trace. The map is therefore injective, with that exact inverse on its image.

In particular it carries \(a,b,ab,abde\) to the original
\(\{1\},\{2\},\{0,1,2\},\{0,1,2,4,5\}\), respectively, and carries the three displayed Boolean embeddings to the corresponding original embeddings. The full trace on all twenty-six old closed sets has a different codomain requirement: the old closed singleton \(\{4\}\) has trace \(\{d\}\), which is not closed in the six-vertex graph, since its double polar is \(\{a,b,d\}\). The trace is used as an inverse exactly on the proved image of \(\eta\).

\subsection{The exact comparison of the two upper-bound witnesses}

Let \(\Omega=\{a,b,c,d,e,f\}\), with the ten graph edges
\[
 ab,ac,ae,af,bc,be,bf,de,df,ef.
\]
Here each two-letter word names an unordered pair, and elsewhere
a string of letters denotes the subset of its letters.
Define the vertex permutation
\[
 \sigma(a)=a,\quad\sigma(b)=b,\quad\sigma(c)=c,\quad
 \sigma(d)=d,\quad\sigma(e)=f,\quad\sigma(f)=e.
\]
It fixes the edges \(ab,ac,bc,ef\), interchanges \(ae,af\),
interchanges \(be,bf\), and interchanges \(de,df\).
It therefore preserves and reflects adjacency, and its inverse is
itself.  Its direct-image map on the full powerset is
\[
 \sigma_{\#}:\mathcal P(\Omega)\longrightarrow\mathcal P(\Omega),
 \qquad S\longmapsto\{\sigma(s):s\in S\}.
\]
This map is its own inverse.  For every indexed family of subsets,
it preserves its union and intersection: membership on either side
is equivalent after applying \(\sigma^{-1}=\sigma\) to the vertex.
The empty union is \(\varnothing\), which is fixed; the empty
intersection is \(\Omega\), which is fixed.

For the graph polar \(S^\perp\), a vertex \(t\) belongs to
\((\sigma_{\#}S)^\perp\) exactly when it is adjacent to every
\(\sigma(s)\) with \(s\in S\).  The edge calculation makes this
equivalent to \(\sigma(t)\in S^\perp\).  Thus
\[
 (\sigma_{\#}S)^\perp=\sigma_{\#}(S^\perp),\qquad
 (\sigma_{\#}S)^{\perp\perp}
       =\sigma_{\#}(S^{\perp\perp}).
\]
Consequently \(\sigma_{\#}\) restricts to an involutive automorphism
of the closed-set ortholattice \(L\), preserving arbitrary meets,
arbitrary joins and orthocomplementation.  A join is the double
polar of the union, so the displayed formulas prove its preservation
directly.

For the Boolean-comparison order, the image of any ambient Boolean
subalgebra under \(\sigma_{\#}\) is again such a subalgebra:
the bounds, complement, meets and joins are preserved, and its
Boolean identities are transported by a bijection.
Applying the inverse gives reflection as well as preservation.
Hence
\[
 X\sqsubseteq Y\quad\Longleftrightarrow\quad
 \sigma_{\#}X\sqsubseteq\sigma_{\#}Y.
\]
The first witness \((a,b,ab,abde)\) is carried exactly to
\((a,b,ab,abdf)\), used in the complete comparison-table proof.

Write \(\theta_0,\theta_1,\theta_2\) for the Boolean embeddings
whose ordered atom triples are
\[
 (a,b,cef),\qquad(a,be,f),\qquad(b,ae,f),
\]
and write \(\phi_1,\phi_3,\phi_5\) for the embeddings in the
complete comparison-table proof whose ordered triples are
\[
 (a,b,cef),\qquad(a,e,bf),\qquad(b,e,af).
\]
All these maps have domain \(\mathcal P(\{1,2,3\})\) and send a
subset to the join of the indexed atoms in the actual ortholattice.
Let \(\tau\) interchange \(2,3\) and fix \(1\), and let
\(\tau_{\#}\) be its direct-image powerset automorphism.
On the three singleton subsets the preceding formulas give
\[
 \sigma_{\#}\theta_0=\phi_1,\qquad
 \sigma_{\#}\theta_1=\phi_3\tau_{\#},\qquad
 \sigma_{\#}\theta_2=\phi_5\tau_{\#}.
\]
They hold on every subset because all maps preserve joins and
the empty set.  Their inverses are the actual block-coordinate
inverses already displayed, composed with
\(\sigma_{\#}^{-1}=\sigma_{\#}\) and
\(\tau_{\#}^{-1}=\tau_{\#}\) as indicated by these equalities.
This proves the exact correspondence of the Boolean witnesses and
of their failed supremum comparisons.

\subsection{The specified functor assignment and the inclusion map}

Let \(B_0\) be the image of \(\theta_0\), with its ambient lattice
operations.  The complete Boolean table proves that the inclusion
\[
 j:B_0\longrightarrow L,\qquad j(X)=X,
\]
preserves both bounds, orthocomplementation, every binary meet and
every binary join.  In particular it is an ortholattice homomorphism
and an SOP-morphism in Harding--Jen\v{c}a--Lindenhovius,
Definition~5.1 \cite[p.~6]{IS_HJL}.  The two atoms \(a,b\) are orthogonal in \(B_0\)
and have join \(ab\) there.

Every comparison in \(B_0\) belongs to its whole Boolean algebra,
so the definition of \(G\) gives \(G(B_0)=B_0\) with exactly the
same order and complement.  The same set map \(j\), considered as
a map into \(G(L)\), preserves order and complement because its
entire image belongs to the ambient Boolean algebra \(B_0\).
The images \(a,b\) have no join in \(G(L)\), as proved by the
two upper bounds above.  Thus the assertion in Lemma~5.2 that this
set map is an SOP-morphism fails at that specified binary
orthogonal join, and the assigned object \(G(L)\) is outside
SOP and OMP.  This explicit ortholattice \(L\) therefore prevents
the prescribed object assignment in Theorems~5.4 and~5.5 from
being a functor with their stated target.

For the prescribed identity counit on the underlying set of \(L\),
the equation \(\varepsilon_L\circ j'=j\) forces \(j'=j\)
as a set map.  Its failure at the displayed join is consequently
the exact failure for that proposed factorization.  This argument
concerns the specified object assignment and counit.  It makes no
claim about another object assignment or another adjunction.

\subsection{The four proof routes and compatibility with the larger witness}

We compare all four complete proofs through their actual graph,
Boolean coordinates and the larger closed-set ortholattice.  The
structure is the Boolean-subalgebra construction of Harding,
Jen\v{c}a and Lindenhovius
\cite[Definitions~2.4 and~3.1, pp.~2--3]{IS_HJL}.

\subsubsection*{The common ortholattice and an involution of the graph}

All four proofs start from the six vertices
\(\Omega=\{a,b,c,d,e,f\}\) and the ten undirected edges
\[
 ab,ac,ae,af,bc,be,bf,de,df,ef.
\]
They use the same polar, the same closure, and the same actual
operations on the family \(L\) of closed subsets:
\[
\begin{gathered}
 N(S)=\bigcap_{s\in S}N(s),\qquad
 \operatorname{cl}(S)=N(N(S)),\\
 X\wedge Y=X\cap Y,\quad
 X\vee Y=\operatorname{cl}(X\cup Y),\quad X'=N(X).
\end{gathered}
\]
The identity on subsets therefore identifies the operations in
all four presentations, with the identity as its inverse.

Define \(\sigma:\Omega\to\Omega\) by fixing \(a,b,c,d\) and
exchanging \(e,f\). This bijection is its own inverse.
It fixes the edges \(ab,ac,bc,ef\), exchanges \(ae\) with \(af\),
\(be\) with \(bf\), and \(de\) with \(df\).
These are every edge in the list, so it preserves and reflects
the graph relation. For every subset \(S\subseteq\Omega\) and vertex
\(t\), the defining universal test gives
\[
 t\in N(\sigma[S])
 \ \Longleftrightarrow\ 
 (\forall s\in S)\ t\mathrel\perp\sigma(s)
 \ \Longleftrightarrow\ 
 \sigma(t)\in N(S).
\]
Consequently, for every such \(S\),
\[
 \sigma[N(S)]=N(\sigma[S]),\qquad
 \sigma[\operatorname{cl}(S)]=\operatorname{cl}(\sigma[S]).
 \tag{RC1}
\]
The direct-image map
\[
 \Sigma:L\longrightarrow L,\qquad X\longmapsto\sigma[X]
 \tag{RC2}
\]
is therefore an involution on closed sets. Direct image by this
bijection preserves unions and intersections of arbitrary families,
including the empty families; equation~\textup{(RC1)} then proves
preservation of every lattice join and of the orthocomplement.
Thus \(\Sigma\) is a complete ortholattice automorphism with
inverse \(\Sigma\).

The same map preserves and reflects the new order. Indeed, the
image under \(\Sigma\) of an actual Boolean subalgebra is another
actual Boolean subalgebra, since its bounds and each of its operations
are preserved. Inclusion is preserved as well. Applying the same
argument to the inverse proves
\[
 X\sqsubseteq Y
 \quad\Longleftrightarrow\quad
 \Sigma(X)\sqsubseteq\Sigma(Y).
 \tag{RC3}
\]
This proof uses no join in the new order.

\subsubsection*{The exact Boolean-domain permutations}

Let \(I=\{1,2,3\}\), and let
\(\pi:\mathcal P(I)\to\mathcal P(I)\) be direct image under the
transposition exchanging \(2,3\) and fixing \(1\).
It is an involutive Boolean automorphism, including its empty and
full values. Write \(b_0,b_1,b_2\) for the three columns of
\textup{(HJC10)} in the polarity proof. They have atom images
\[
 (a,b,cef),\qquad (a,be,f),\qquad (b,ae,f).
\]
They coincide literally with the direct-neighborhood proof's
\(\theta_0,\theta_1,\theta_2\), respectively.
The three maps in the vertex-membership proof have atom images
\((a,b,cef),(a,f,be),(b,f,ae)\), and hence satisfy
\[
 \phi_0=b_0,\qquad
 \phi_x=b_1\pi,\qquad
 \phi_y=b_2\pi.
 \tag{RC4}
\]
To verify these equalities on every element, write a subset of \(I\)
as the union of its singleton members. Every map in the displayed
equations preserves joins, and the singleton images agree; the empty
subset maps to zero in every case. Thus all eight values agree.

Let \(\alpha_1,\alpha_3,\alpha_5\) denote the maps associated
with the first, third and fifth Boolean rows of the complete comparison-table
proof. Its displayed atom images give
\[
 \alpha_1=b_0,\qquad
 \alpha_3=\Sigma\phi_x=\Sigma b_1\pi,\qquad
 \alpha_5=\Sigma\phi_y=\Sigma b_2\pi.
 \tag{RC5}
\]
The first equality uses \(\Sigma b_0=b_0\): each of the eight
values in that column contains either both \(e,f\) or neither.
For the other equalities, the atom lists become
\((a,e,bf)\) and \((b,e,af)\); the preceding join calculation
proves equality on all subsets. Every inverse is explicit: for
example, on the corresponding image,
\[
 (\Sigma b_1\pi)^{-1}=\pi b_1^{-1}\Sigma,
 \qquad
 b_1^{-1}(C)=\{i\in I:b_1(\{i\})\subseteq C\}.
 \tag{RC6}
\]
The inverse compositions follow from those of the three factors.
The corresponding formula applies to the other columns.

The witness quadruple in the polarity and vertex-membership proofs is
\((a,b,ab,abde)\); the complete comparison-table proof uses
\((a,b,ab,abdf)\). Equation~\textup{(RC2)} sends the first quadruple
to the second. It fixes \((ab)'=cef\), sends \((abde)'=f\) to
\((abdf)'=e\), and sends the remainder \(e\) to \(f\).
Thus the unequal-set computation
\[
 f\vee e=ef\ne cef
\]
is carried to the comparison-table computation
\(e\vee f=ef\ne cef\). The two failed comparisons are precisely
related by the automorphism \textup{(RC3)}.

\subsubsection*{Compatibility with the larger witness}

Use the seven-vertex graph obtained by adjoining a vertex \(z\)
adjacent to \(K=\{c,d,e,f\}\), and let \(\widehat L\) be its
closed-set ortholattice. The already proved complete embedding is
\[
 \eta(C)=
 \begin{cases}
 C\cup\{z\},&\{a,b\}\subseteq C,\\
 C,&\{a,b\}\nsubseteq C.
 \end{cases}
\]
Its inverse on its image is intersection with \(\Omega\).
Extend \(\sigma\) by fixing \(z\). The extension preserves the
new edges because it preserves \(K\), and the proof of
\textup{(RC1)--(RC3)} gives the corresponding automorphism
\(\widehat\Sigma\) of \(\widehat L\) and its new order.
The condition \(\{a,b\}\subseteq C\) is invariant under
\(\sigma\), so the two cases in the definition give, for every
\(C\in L\),
\[
 \widehat\Sigma\eta(C)=\eta\Sigma(C).
 \tag{RC7}
\]
This equality compares both witnesses after their complete
ortholattice embeddings. No inverse is asserted outside the image
of \(\eta\); the larger closed singleton \(\{d\}\) still has
the nonclosed trace \(\{d\}\), whose smaller closure is \(abd\).

\subsubsection*{The exact failed factorization}

Let \(B_0=b_0[\mathcal P(I)]\), with its Boolean operations,
and let \(f:B_0\hookrightarrow L\) be inclusion.
The complete Boolean-table proof gives preservation of both bounds,
order, complements, and every binary join, hence of orthogonal joins.
Thus \(f\) is a morphism in the exact sense of Definition~5.1 of
the cited paper. Both \(B_0\) and \(L\) are strong orthoposets.
On \(B_0\) the proposed order agrees with its Boolean order,
since its entire underlying set is its own Boolean subalgebra.

The identity set map \(\varepsilon:G(L)\to L\) is injective.
Accordingly an equation \(\varepsilon\bar f=f\) forces
\(\bar f(t)=t\) for every \(t\in B_0\). In \(B_0\), the
orthogonal elements \(a,b\) have join \(ab\). In \(G(L)\)
their images are orthogonal and have no join, by the complete
counterexample proof. The forced set map therefore cannot preserve
this orthogonal join. Moreover \(G(L)\) fails the strong-orthoposet
object requirement itself. This gives the precise obstruction to
the specified functor and factorization in Lemma~5.2 and
Theorems~5.4--5.5. It makes no assertion about a different
assignment or a different adjunction between the categories.

\endgroup

\space
\chapter[Height-two correspondences and span obstructions]{Grothendieck's height-two correspondences: Pinzón--Quintero--Ramírez--Rueda--Valencia counts, Ischi products, and a span obstruction}
\label{chap:height-two-correspondences}
\begingroup
\setlength{\emergencystretch}{2em}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\paragraph{Abstract.}
Grothendieck's proposed product and span descriptions fail already for
the six-element ortholattice with four atoms: product orthogonality has
\(114\) closed sets, while its correspondence lattice has \(234\)
elements and no orthocomplementation. A complete join map sending every
nonzero element to one atom admits no span whose two legs preserve joins
and orthocomplements, through any complete ortholattice. We also prove
that a join map and its dagger are inverse isomorphisms whenever both
preserve orthocomplements. For height-two factors with at least three
atoms we classify every join map, count atoms and coatoms, classify all
polar-closed and fiber-closed relations, and give both inverse
correspondence maps. The enumeration specializes to Pinzón, Quintero,
Ramírez, Rueda and Valencia's formula; the product comparison makes
Ischi's weak products explicit. Kaarli and Radeleczki's square-case
account credits Foreman. We identify these antecedents by exact maps and
supply the rectangular enumeration and span proof in full.

\section*{Introduction}
The correspondence lattice of the four-atom ortholattice has \(16\)
atoms and \(40\) coatoms, so it admits no orthocomplementation. Its
\(234\) correspondences also exceed the \(114\) closed subsets of the
product orthogonality. These calculations answer the corresponding
finite instances of Grothendieck's questions about correspondences of
supports. His graph-span question has a negative answer for complete
ortholattices, while his test requiring a correspondence and its
transpose both to commute with orthocomplements has an affirmative
answer.

The questions occur in Grothendieck's notes, cote~156-9: his pp.~94 and 97--100 define closed-fiber relations, ask about the product support lattice and orthocomplementation, and propose the graph-span description;
his p.~104 asks for the inverse-isomorphism test. The support
and transpose maps in Sections~\ref{ht:powerset-correspondences-and-the-exact-span-formula}--\ref{ht:saturated-assignments-support-lattices-and-their-inverse-maps} identify the formulations used here.
Page~97 has \((x,x')\perp(y,y')\) with the
right-hand side \(x\perp x'\) or \(y\perp y'\). For points of different
factors these two right-hand tests have no declared domains. We use the explicitly typed product relation of Proposition~\ref{ht:prop-forms-corresp} and do not identify it with that untyped expression.

The enumeration follows the four-family description already given for
the square case by Carlos Pinzón, Santiago Quintero, Sergio Ramírez,
Camilo Rueda and Frank Valencia \cite[Theorem 1, pp.~5--8]{Q13PinzonEtAl2022}. We
extend its parameters to unequal factor sizes and prove all inverse
maps. Kalle Kaarli and Sándor Radeleczki \cite[Example 5, p.~8 of the author revision]{Q13KaarliRadeleczkiRevision} record the square atom classification and credit
Erika D. Foreman's dissertation \cite{Q13Foreman2015}. Boris Ischi's lower and upper
weak products \cite[Definition 2.7]{Q13IschiOC2011}; \cite[Lemma 3.4 and Theorem 3.18]{Q13IschiWT2011}
are identified here with the two explicit relation families. His
three-point separation argument and orthocomplementation theorem \cite[Theorems 3.6 and 4.4]{Q13IschiOC2011} provide prior methods and a general antecedent.
The exact printed restriction in his notation \(\Xi\) is examined at its
use in Section~\ref{ht:the-exact-inclusion-of-product-closed-relations}.

The two assertions are also in \cite[Proposition~7.1 and Corollary~7.2]{IS_EarlierAI}.

The proof rests on a small amount of order structure. Two distinct atoms
join to the top, so every join map is controlled by its top value and by
partial injections of atoms. Under the relation correspondence, order is
reversed. Matchings of at least three points have empty polar but closed
coordinate fibers; maximal matchings supply the extra coatoms. For the
span obstruction, a join-and-complement preserving map out of \(M_4\)
kills no atom in a nontrivial target. This forces the top of every
proposed span to be the top, whereas the displayed witness has atomic
top. The inverse-isomorphism result follows from two order adjunctions.

We prove the stated results for all specified factor sizes and all
complete intermediate ortholattices. The exact finite computations check
their finite specializations; they supply no inference about arbitrary
intermediate lattices. The support representation is proved directly, so
no atomisticity or orthomodularity is imposed in the universal
inverse-isomorphism assertion. The image factorization of Botur, Paseka
and Smolka \cite[Proposition 4.4]{Q13BoturPasekaSmolka2025v2} is related to the obstructed span
by explicit maps in Section~\ref{ht:the-image-factorization-of-the-span-witness}.
\section{Correspondences on height-two
lattices}\label{ht:correspondences-on-height-two-lattices}

\label{ht:sec-height-two-correspondences}

The complete lattice \(\operatorname{Sup}(M_n,M_m)\) consists of all
maps preserving arbitrary joins, ordered pointwise. Write

\[
M_n=\{0,1\}\sqcup A,\qquad M_m=\{0,1\}\sqcup B,
\qquad |A|=n,\quad |B|=m.
\]

Distinct atoms have join \(1\) and meet \(0\). For even cardinalities,
the fixed-point-free involutions on \(A\) and \(B\) are denoted
by \(a\mapsto a^\perp\) and \(b\mapsto b^\perp\). They extend by
\(0^\perp=1\) and \(1^\perp=0\).

\begin{proposition}\label{ht:prop-forms-corresp}
For $n,m\ge3$, $\operatorname{Sup}(M_n,M_m)$ has $nm+\max(n,m)!/|n-m|!$ atoms and $nm$ coatoms. For even $n,m\ge4$, let two pairs of atoms be orthogonal if their first coordinates or their second coordinates are orthogonal. Their complete lattice of closed sets has
\[
 2+n+m+2nm+2\binom n2\binom m2
\]
elements. For $n=m=4$ the closed sets of this product number $114$, whereas the relations with all coordinate fibers closed number $234$. Thus the proposed product does not give all correspondences, and the latter poset admits no orthocomplementation.
\end{proposition}
\sourcecredit{The square-case count is \citet[Theorem~1, pp.~5--8]{Q13PinzonEtAl2022}; the product constructions are \citet{Q13IschiOC2011,Q13IschiWT2011}.}

\begin{corollary}\label{ht:cor-forms-span}
There is a complete join map $M_4\to M_4$ which admits no expression $h^\dagger g$ with $g,h:M_4\to K$ preserving all joins and orthocomplements, for any complete ortholattice $K$. For complete ortholattices $L,K$, if a complete join map $f:L\to K$ and its dagger both preserve orthocomplements, they are inverse isomorphisms.
\end{corollary}
\sourcecredit{Grothendieck poses the graph-span and both-complement inverse tests, \citet[cote~156-9, scans~103--104 and 108]{GrothCote156-9}; the adjoint-map methods are compared with \citet[Definition~3.1, Lemmas~3.6--3.7 and~6.6]{Q13PasekaVetterlein2025v3}.}

\section{Join maps and their complete
parametrization}\label{ht:join-maps-and-their-complete-parametrization}

\label{ht:sec-join-map-classification}
\label{proof:height-two:proposition-atoms-coatoms}

The square enumeration and its four families are due to Pinzón,
Quintero, Ramírez, Rueda and Valencia \cite[Theorem 1, pp.~5--8]{Q13PinzonEtAl2022}.
Their set of source atoms sent to the top is the complement of the
partial-injection domain below. Section~\ref{ht:square-enumeration-atoms-and-coatoms} proves this parameter
correspondence and its inverse. The argument here permits unequal factor
sizes and then determines the order-minimal and order-maximal nontrivial
maps.

A map \(F:M_n\to M_m\) preserving arbitrary joins is determined by

\[
F(0)=0,\qquad F(1)=t,\qquad F(a)=x_a\quad(a\in A).
\]

Its necessary and sufficient conditions are

\[
x_a\le t\quad(a\in A),\qquad x_a\vee x_c=t\quad(a\ne c).
\tag{\thechapter.2.1}\label{eq:height-two:2-1}
\]

Necessity follows by applying \(F\) to \(a\le1\) and \(a\vee c=1\). For
sufficiency, any subset of \(M_n\) has one of the following joins: \(0\)
for a subset of \(\{0\}\); one atom for a subset of \(\{0,a\}\)
containing \(a\); and \(1\) for a subset containing \(1\) or two
distinct atoms. Equation \eqref{eq:height-two:2-1} verifies preservation in every case,
including the empty join. This is a bijection between join maps and the
displayed tuples satisfying \eqref{eq:height-two:2-1}; its inverse is evaluation on \(0\),
the atoms, and \(1\).

The poset is a complete lattice. An arbitrary family of join maps has
pointwise join, since

\[
\bigvee_iF_i\!\left(\bigvee S\right)
=\bigvee_i\bigvee_{s\in S}F_i(s)
=\bigvee_{s\in S}\bigvee_iF_i(s).
\]

Its bottom is the zero map. Its top \(Q\) sends \(0\) to \(0\) and every
nonzero element to \(1\). Meets are obtained by taking the join of all
common lower bounds.

\subsection{All possible tuples}\label{ht:all-possible-tuples}

The value of \(t\) gives a disjoint, exhaustive classification.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{\(t=0\).} There is exactly one map, the zero map.
\item
  \textbf{\(t=b\in B\).} Every \(x_a\) lies in \(\{0,b\}\). At most one
  \(x_a\) is zero, because two zero values would violate \eqref{eq:height-two:2-1}. There
  are \(n+1\) maps for each \(b\): one with all atom values \(b\), and
  one for each choice of a unique zero atom.
\item
  \textbf{\(t=1\), with a zero atom value.} A zero at \(i\in A\) forces
  \(x_a=1\) for every \(a\ne i\). There is precisely one such map for
  each \(i\), hence \(n\) maps.
\item
  \textbf{\(t=1\), with no zero atom value.} Let

  \[
  D=\{a\in A:x_a\in B\}.
  \]

  The restriction \(\sigma:D\to B\), \(\sigma(a)=x_a\), is injective:
  two equal atom values would have an atom as their join. Every
  \(a\notin D\) has value \(1\). Conversely, every partial injection
  \(\sigma:D\hookrightarrow B\) gives such a map

  \[
  F_\sigma(0)=0,\qquad F_\sigma(1)=1,\qquad
  F_\sigma(a)=
  \begin{cases}
  \sigma(a),&a\in D,\\
  1,&a\notin D.
  \end{cases}
  \tag{\thechapter.2.2}\label{eq:height-two:2-2}
  \]

  Any two distinct source atoms have different target atom values or at
  least one value \(1\); their join is \(1\). The inverse of this
  parametrization on its exact image is

  \[
  F\longmapsto\bigl(\{a:F(a)\in B\},\ F|_{\{a:F(a)\in B\}}\bigr).
  \]
\end{enumerate}

Consequently,

\[
|\operatorname{Sup}(M_n,M_m)|
=1+m(n+1)+n+
\sum_{k=0}^{\min(n,m)}\binom nk\frac{m!}{(m-k)!}.
\tag{\thechapter.2.3}\label{eq:height-two:2-3}
\]

For \(n=m=4\), the partial-injection terms are \(1,16,72,96,24\), whose
sum is \(209\). Equation \eqref{eq:height-two:2-3} gives

\[
1+20+4+209=234.
\tag{\thechapter.2.4}\label{eq:height-two:2-4}
\]

\subsection{Atoms of the join-map
lattice}\label{ht:atoms-of-the-join-map-lattice}

Kaarli and Radeleczki \cite[Example 5, p.~8]{Q13KaarliRadeleczkiRevision} record the square atom
classification, crediting Foreman \cite{Q13Foreman2015}. On \(M_n\), their two-valued
map \(e_{ib}\) is exactly the map \(E_{i,b}\) below, and their
automorphisms are exactly the full bijections in \eqref{eq:height-two:2-2}; Section~\ref{ht:square-enumeration-atoms-and-coatoms}
verifies these identities. The rectangular proof requires checking when
a partial injection has no strict extension.

For every \((i,b)\in A\times B\), define

\[
E_{i,b}(0)=0,\qquad E_{i,b}(1)=b,\qquad
E_{i,b}(i)=0,\qquad E_{i,b}(a)=b\ (a\ne i).
\tag{\thechapter.2.5}\label{eq:height-two:2-5}
\]

These are \(nm\) distinct atoms. Indeed, a nonzero map below \(E_{i,b}\)
must have top value \(b\), must be zero at \(i\), and, by \eqref{eq:height-two:2-1}, must be
\(b\) at every other atom. It therefore equals \(E_{i,b}\). The
parameter inverse on this family reads \(b=E_{i,b}(1)\) and takes \(i\)
to be the unique source atom with zero value.

The other maps with top value an atom are not atoms, because they have
all atom values equal to that atom and strictly dominate every
corresponding \(E_{i,b}\). A map with top value \(1\) and one zero atom
strictly dominates \(E_{i,b}\) for every \(b\).

Consider \(F_\sigma\) from \eqref{eq:height-two:2-2}, with \(k=|D|\). For \(k\le2\), it
dominates an \(E_{i,b}\): for \(k=2\), take \(i\) to be one of the two
assigned source atoms and \(b\) the image of the other; for \(k=1\), use
the sole assigned target atom; for \(k=0\), any parameters work. Thus
none of these maps is an atom.

For \(k\ge3\), a nonzero map with top value an atom cannot lie below
\(F_\sigma\). Such a map has at most one zero atom value; among three
assigned source atoms, two would therefore have the same nonzero target
atom below two distinct values of \(\sigma\), an impossibility in
\(M_m\).

A map with top value \(1\) and a zero atom cannot lie below \(F_\sigma\)
either: away from its single zero it is \(1\), whereas \(F_\sigma\) has
at least three atom values. Every remaining nonzero lower map has the
form \(F_\rho\). At a source atom in \(D\), the absence of zero values
forces \(\rho\) to equal \(\sigma\). Thus

\[
F_\rho\le F_\sigma
\quad\Longleftrightarrow\quad
\rho\text{ extends }\sigma
\tag{\thechapter.2.6}\label{eq:height-two:2-6}
\]

within this class. A partial injection extends strictly exactly when
both an unused source atom and an unused target atom remain. Hence the
additional atoms are exactly the maps \(F_\sigma\) with

\[
|D|=\min(n,m).
\]

The assumption \(n,m\ge3\) ensures that these maps are in the \(k\ge3\)
case already proved. Their number is

\[
\binom n{\min(n,m)}\frac{m!}{(m-\min(n,m))!}
=\frac{\max(n,m)!}{|n-m|!}.
\]

We obtain the atom formula

\[
\boxed{\#\operatorname{At}\operatorname{Sup}(M_n,M_m)
=nm+\frac{\max(n,m)!}{|n-m|!}}.
\tag{\thechapter.2.7}\label{eq:height-two:2-7}
\]

\subsection{Coatoms of the join-map
lattice}\label{ht:coatoms-of-the-join-map-lattice}

The maps below are the height-two specialization of Shmuely's \(L_b^a\)
\cite[p.~218]{Q13Shmuely1974}, also written \(f_{ab}\) by Kaarli and Radeleczki
\cite[Section 3, pp.~3--4]{Q13KaarliRadeleczkiRevision}. Section~\ref{ht:square-enumeration-atoms-and-coatoms} gives the exact dual-target
map and verifies every value.

For \((i,b)\in A\times B\), define

\[
C_{i,b}(0)=0,\qquad C_{i,b}(1)=1,\qquad
C_{i,b}(i)=b,\qquad C_{i,b}(a)=1\ (a\ne i).
\tag{\thechapter.2.8}\label{eq:height-two:2-8}
\]

Every map between \(C_{i,b}\) and \(Q\) agrees with them outside \(i\),
and its value at \(i\) is either \(b\) or \(1\). Therefore \(C_{i,b}\)
is a coatom. The inverse parameter map finds the unique atom with value
below \(1\), and records that value.

Every proper map is below one of these coatoms. A map with top value an
atom \(b\) is below every \(C_{i,b}\). The zero map is below every
coatom. A proper map with top value \(1\) has an atom \(i\) with value
below \(1\); its value there is an atom \(b\), or is \(0\), in which
case any \(b\) can be used. It is below \(C_{i,b}\). The complete coatom
list is therefore

\[
\boxed{\#\operatorname{Coat}\operatorname{Sup}(M_n,M_m)=nm}.
\tag{\thechapter.2.9}\label{eq:height-two:2-9}
\]

In particular, \(\operatorname{Sup}(M_4,M_4)\) has \(40\) atoms and
\(16\) coatoms.

\section{Orthogonality closures in the product atom
set}\label{ht:orthogonality-closures-in-the-product-atom-set}

\label{ht:sec-product-polar-closure}
\label{proof:height-two:proposition-polar}

The coordinatewise OR relation is Aerts' separated product as defined by
Ischi \cite[Definition 3.3 and Lemma 3.4, pp.~6--7]{Q13IschiWT2011}. We determine its
closed sets by intersecting the polars of individual points: these
polars are crosses, and the intersections have only the forms listed
below.

For the even values in the statement, put \(P=A\times B\) and use
exactly the stipulated relation

\[
(a,b)\perp(c,d)
\quad\Longleftrightarrow\quad
c=a^\perp\ \text{or}\ d=b^\perp.
\tag{\thechapter.3.1}\label{eq:height-two:3-1}
\]

For \(S\subseteq P\), define

\[
S^\perp=\{p\in P:p\perp s\text{ for every }s\in S\},
\qquad \operatorname{cl}(S)=S^{\perp\perp}.
\]

Symmetry of \eqref{eq:height-two:3-1} gives \(S\subseteq S^{\perp\perp}\). Taking
orthogonals reverses inclusion, and applying this inclusion also to
\(S^\perp\) proves

\[
S^{\perp\perp\perp}=S^\perp.
\tag{\thechapter.3.2}\label{eq:height-two:3-2}
\]

Thus \(\operatorname{cl}\) is an extensive, monotone, idempotent map.
Its exact image is

\[
\mathcal C=\{S\subseteq P:S=S^{\perp\perp}\}.
\]

The inclusion \(\mathcal C\hookrightarrow\mathcal P(P)\) is a right
inverse of \(\operatorname{cl}\), and the restriction of
\(\operatorname{cl}\) to \(\mathcal C\) is the identity. Intersections
of closed sets are closed; their joins are closures of unions. This
proves completeness of the claimed lattice.

Write

\[
R_a=\{a\}\times B,\qquad T_b=A\times\{b\},\qquad
X_{a,b}=R_a\cup T_b.
\]

The following equalities are exact:

\[
\begin{aligned}
\varnothing^\perp&=P,& P^\perp&=\varnothing,\\
\{(a,b)\}^\perp&=X_{a^\perp,b^\perp},&
X_{a,b}^\perp&=\{(a^\perp,b^\perp)\},\\
R_a^\perp&=R_{a^\perp},& T_b^\perp&=T_{b^\perp}.
\end{aligned}
\tag{\thechapter.3.3}\label{eq:height-two:3-3}
\]

For example, orthogonality to every point of \(R_a\) forces the first
coordinate to equal \(a^\perp\), because two different second
coordinates rule out a single second-coordinate alternative. The column
identity follows in the same manner, and the cross identity follows by
intersecting the two resulting sets.

For \(a\ne c\) and \(b\ne d\), direct intersection of the two point
orthogonals gives

\[
\{(a,b),(c,d)\}^\perp
=\{(a^\perp,d^\perp),(c^\perp,b^\perp)\}.
\tag{\thechapter.3.4}\label{eq:height-two:3-4}
\]

Applying \eqref{eq:height-two:3-4} again returns the original pair. Consequently all of the
following sets are closed:

\[
\varnothing,\quad P,\quad
R_a,\quad T_b,\quad
\{(a,b)\},\quad X_{a,b},\quad
\{(a,b),(c,d)\}\ (a\ne c,\ b\ne d).
\tag{\thechapter.3.5}\label{eq:height-two:3-5}
\]

\subsection{Exhaustiveness of the
list}\label{ht:exhaustiveness-of-the-list}

Every orthogonal is an intersection of crosses:

\[
S^\perp=\bigcap_{(a,b)\in S}X_{a^\perp,b^\perp}.
\tag{\thechapter.3.6}\label{eq:height-two:3-6}
\]

For an empty \(S\) the result is \(P\), and for a singleton it is a
cross. For a set with at least two points, choose two distinct points.

A pair in one row has a row as its orthogonal. Intersecting that row
with any further cross either leaves the row, leaves one point, or gives
the empty set. Once reduced to a singleton, further intersections leave
the singleton or make it empty. A pair in one column gives the
corresponding column, singleton, or empty possibilities. A pair in
different rows and different columns gives the two-point set in \eqref{eq:height-two:3-4},
whose further intersections give that pair, one of its points, or the
empty set. This exhausts every possible \(S^\perp\). Every closed set is
an orthogonal, since \(S=S^{\perp\perp}\), so \eqref{eq:height-two:3-5} is the complete
list.

The families in \eqref{eq:height-two:3-5} do not overlap for \(n,m\ge4\). Their sizes
distinguish empty sets, singletons, two-point sets, crosses, and the
whole set. A row and a column cannot coincide: each row contains at
least two second coordinates, while a column has only one. A cross has
\(n+m-1\) points, more than either a row or a column, and fewer than
\(nm\).

There are \(n\) rows, \(m\) columns, \(nm\) singletons, and \(nm\)
crosses. Choosing a two-point set with distinct rows and columns amounts
to choosing two rows, two columns, and one of the two bijections between
these two-element coordinate sets. The parameter inverse takes the two
coordinate projections and the bijection whose graph is the pair.
Therefore

\[
\boxed{|\mathcal C|=2+n+m+2nm+2\binom n2\binom m2}.
\tag{\thechapter.3.7}\label{eq:height-two:3-7}
\]

At \(n=m=4\), this is \(2+4+4+32+72=114\).

Orthogonality restricted to \(\mathcal C\) is an order-reversing
involution, its own inverse. The product relation is irreflexive, so
\(S\cap S^\perp=\varnothing\). Moreover,

\[
(S\cup S^\perp)^\perp=S^\perp\cap S^{\perp\perp}=\varnothing,
\]

and the join of \(S\) with \(S^\perp\) is \(P\). Hence this closed-set
lattice itself has the specified orthocomplementation.

\section{All relations with closed coordinate
fibers}\label{ht:all-relations-with-closed-coordinate-fibres}

\label{ht:sec-closed-fibre-relations}
\label{proof:height-two:proposition-correspondences}

On the base atom set \(A\), orthogonality is \(a\perp c\) precisely when
\(c=a^\perp\). The closed subsets of this atom space are exactly

\[
\mathcal A=\{\varnothing,A\}\cup\{\{a\}:a\in A\}.
\tag{\thechapter.4.1}\label{eq:height-two:4-1}
\]

Indeed, an empty set has orthogonal \(A\), a singleton has its paired
singleton as orthogonal, and a set containing two distinct atoms has
empty orthogonal. Taking the second orthogonal proves \eqref{eq:height-two:4-1}. The
corresponding family for \(B\) is

\[
\mathcal B=\{\varnothing,B\}\cup\{\{b\}:b\in B\}.
\]

The support map

\[
\operatorname{At}_n:M_n\longrightarrow\mathcal A,
\qquad x\longmapsto\{a\in A:a\le x\}
\tag{\thechapter.4.2}\label{eq:height-two:4-2}
\]

is an order isomorphism: it sends \(0\) to the empty set, each atom to
its singleton, and \(1\) to \(A\). Its inverse is \(U\mapsto\bigvee U\).
These formulas show both composites to be the identity and verify
preservation and reflection of order. They also give

\[
\operatorname{At}_n(x^\perp)=\operatorname{At}_n(x)^\perp.
\tag{\thechapter.4.3}\label{eq:height-two:4-3}
\]

Let \(\mathcal R\) be the inclusion poset of relations
\(R\subseteq A\times B\) whose row fibers lie in \(\mathcal B\) and
whose column fibers lie in \(\mathcal A\). This family is closed under
intersections. Its bottom and top are \(\varnothing\) and \(P\); joins
are the intersections of all members containing the given union. It is
therefore a complete lattice.

\subsection{Complete relation
classification}\label{ht:complete-relation-classification}

A proper relation in \(\mathcal R\) has at most one full row. Two full
rows put at least two points in every column, forcing every column to be
full, and hence forcing \(R=P\). The same argument applies to full
columns.

For a proper relation with one full row and no full column, every other
row is empty: a point outside the full row would place two points in its
column and force a full column. This relation is exactly a row. A
relation with one full column and no full row is exactly a column.

For a proper relation with one full row and one full column, their cross
is contained in the relation. A point outside the cross would give a
second full row, because its row already meets the full column. It would
then force \(P\). Thus the relation equals that cross.

With no full row and no full column, every fiber is empty or a
singleton. Such a relation is exactly the graph of a bijection
\(\sigma:I\to J\) between a subset \(I\subseteq A\) and a subset
\(J\subseteq B\). These are partial matchings, including the empty
graph. The parameter map

\[
(I,J,\sigma)\longmapsto\{(a,\sigma(a)):a\in I\}
\tag{\thechapter.4.4}\label{eq:height-two:4-4}
\]

is bijective onto the matching relations. Its inverse takes the two
coordinate projections and recovers \(\sigma(a)\) as the unique second
coordinate above \(a\).

The full list is therefore

\[
P;\quad\text{rows};\quad\text{columns};\quad\text{crosses};\quad
\text{all partial matchings}.
\tag{\thechapter.4.5}\label{eq:height-two:4-5}
\]

The number of matchings of size \(k\) is \(\binom nk\binom mk k!\), so

\[
|\mathcal R|=1+n+m+nm+
\sum_{k=0}^{\min(n,m)}\binom nk\binom mk k!.
\tag{\thechapter.4.6}\label{eq:height-two:4-6}
\]

At \(n=m=4\), this is

\[
1+4+4+16+(1+16+72+96+24)=234.
\tag{\thechapter.4.7}\label{eq:height-two:4-7}
\]

\subsection{Exact correspondence with join
maps}\label{ht:exact-correspondence-with-join-maps}

Define

\[
\Phi:\operatorname{Sup}(M_n,M_m)\longrightarrow\mathcal R,
\qquad
\Phi(F)=\{(a,b):b\le F(a)^\perp\}.
\tag{\thechapter.4.8}\label{eq:height-two:4-8}
\]

For a complete join map, its right adjoint is

\[
F_*(y)=\bigvee\{x\in M_n:F(x)\le y\}.
\tag{\thechapter.4.9}\label{eq:height-two:4-9}
\]

Preservation of joins shows \(F(F_*(y))\le y\). The defining supremum
and monotonicity give the exact adjunction

\[
F(x)\le y\quad\Longleftrightarrow\quad x\le F_*(y).
\tag{\thechapter.4.10}\label{eq:height-two:4-10}
\]

The row fiber of \(\Phi(F)\) at \(a\) is
\(\operatorname{At}_m(F(a)^\perp)\), hence is closed. Its column fiber
at \(b\) is

\[
\begin{aligned}
\{a:b\le F(a)^\perp\}
&=\{a:F(a)\le b^\perp\}\\
&=\operatorname{At}_n(F_*(b^\perp)),
\end{aligned}
\tag{\thechapter.4.11}\label{eq:height-two:4-11}
\]

which is also closed. The equivalence in the first line follows by
applying the order-reversing involution to the inequality. Thus the
codomain of \eqref{eq:height-two:4-8} is established.

For the inverse, take \(R\in\mathcal R\). Put

\[
r_a=\bigvee\{b:(a,b)\in R\}\in M_m,
\qquad q=\bigwedge_{a\in A}r_a,
\tag{\thechapter.4.12}\label{eq:height-two:4-12}
\]

and define

\[
\Psi(R)(0)=0,\qquad
\Psi(R)(a)=r_a^\perp,\qquad
\Psi(R)(1)=q^\perp.
\tag{\thechapter.4.13}\label{eq:height-two:4-13}
\]

For distinct \(a,c\), a target atom belonging to both row fibers belongs
to a column fiber containing two source atoms. That column is all of
\(A\). Therefore

\[
R_a\cap R_c=\bigcap_{u\in A}R_u,
\]

where here \(R_a\) denotes the row fiber, a subset of \(B\). Through the
order isomorphism \eqref{eq:height-two:4-2}, intersections are meets. Hence

\[
r_a\wedge r_c=q\quad(a\ne c).
\]

An order-reversing involution carries a greatest lower bound to the
least upper bound of the images: upper bounds of the images correspond,
after applying the involution, exactly to lower bounds of the original
set. Applying this fact gives

\[
r_a^\perp\vee r_c^\perp=q^\perp.
\]

Equation \eqref{eq:height-two:2-1} proves that \(\Psi(R)\) is a complete join map. Its row
in \eqref{eq:height-two:4-8} is \(\operatorname{At}_m(r_a)\), exactly the original closed
row fiber. Thus

\[
\Phi\Psi=\operatorname{id}_{\mathcal R}.
\]

Conversely, for \(R=\Phi(F)\), \eqref{eq:height-two:4-12} gives \(r_a=F(a)^\perp\), so
\eqref{eq:height-two:4-13} recovers \(F\) on all atoms. It recovers \(F(1)\) because any two
distinct source atoms join to \(1\). It also recovers \(F(0)=0\). Hence

\[
\Psi\Phi=\operatorname{id}_{\operatorname{Sup}(M_n,M_m)}.
\tag{\thechapter.4.14}\label{eq:height-two:4-14}
\]

For pointwise ordered maps,

\[
F\le G
\quad\Longleftrightarrow\quad
\Phi(G)\subseteq\Phi(F).
\tag{\thechapter.4.15}\label{eq:height-two:4-15}
\]

The forward implication follows by taking complements and atom supports.
The reverse implication recovers the inequalities on atoms by the
injectivity and order reflection of \eqref{eq:height-two:4-2}, then on the top by join
preservation, and on the bottom by its fixed value. Thus \(\Phi\) and
\(\Psi\) are inverse order-reversing bijections on their entire
specified domains.

With the dagger defined in Section~\ref{ht:the-dagger-and-the-inverse-isomorphism-clause}, \eqref{eq:height-two:4-11} also gives the precise
transpose identity

\[
\Phi(F^\dagger)=\Phi(F)^{\mathsf T},
\qquad
F^\dagger(b)^\perp=F_*(b^\perp).
\tag{\thechapter.4.16}\label{eq:height-two:4-16}
\]

The relation for \(F^\dagger:M_m\to M_n\) is interpreted on
\(B\times A\), so the domains in the transpose equation agree.

\subsection{The exact inclusion of product-closed
relations}\label{ht:the-exact-inclusion-of-product-closed-relations}

The lists \eqref{eq:height-two:3-5} and \eqref{eq:height-two:4-5} show that the identity on subsets gives an
order embedding

\[
j:\mathcal C\hookrightarrow\mathcal R.
\tag{\thechapter.4.17}\label{eq:height-two:4-17}
\]

Its exact image consists of \(P\), rows, columns, crosses, and matchings
of sizes \(0,1,2\). Its inverse on that image is the identity on the
underlying subset. It preserves all intersections. For three distinct
rows \(a_1,a_2,a_3\) and three distinct columns \(b_1,b_2,b_3\), the
matching

\[
D=\{(a_1,b_1),(a_2,b_2),(a_3,b_3)\}
\tag{\thechapter.4.18}\label{eq:height-two:4-18}
\]

belongs to \(\mathcal R\). A point orthogonal to all three points would
require its first coordinate to cover one of these distinct rows and its
second coordinate to cover each of the remaining two distinct columns.
This is impossible. More directly, a cross contains at most two points
of a matching. Thus \(D^\perp=\varnothing\) and \(D^{\perp\perp}=P\).
The relation \(D\) lies outside the image of \(j\).

The three-point method is Ischi's \cite[Theorem 3.6, p.~7]{Q13IschiOC2011}; here it is applied to the explicit distinct-coordinate points in \eqref{eq:height-two:4-18}, whose fibers and polar have just been proved directly.

The join of its three singleton subsets in \(\mathcal R\) is \(D\),
whereas their join in \(\mathcal C\) is \(P\). This explicitly computes
the relation between the two join operations. All additional members of
\(\mathcal R\) are matchings of size at least three, and each has
product closure \(P\). At \(n=m=4\), there are

\[
\binom43^2 3!+\binom44^2 4!=96+24=120
\]

such relations. Therefore the proposed product's \(114\) closed sets
omit precisely these \(120\) members of the \(234\)-element
correspondence poset. Equations \eqref{eq:height-two:4-8}--\eqref{eq:height-two:4-16} also exhibit their exact
relationship with join maps, without relying on the word
``correspondence'' as an identification.

\subsection{No orthocomplementation on the latter
poset}\label{ht:no-orthocomplementation-on-the-latter-poset}

The atoms of \(\mathcal R\) are its \(nm\) singleton relations: every
nonempty relation contains one. Its coatoms can also be classified
directly.

Every cross is a coatom. Adding a point outside a cross creates a second
full row and hence forces the full relation. A matching of size at most
two is contained in a cross. A matching of size at least three cannot be
contained in a row, column, or cross, since a cross meets a matching in
at most two points. Its proper extensions within \(\mathcal R\) are
consequently matching extensions. Such a matching is maximal proper
exactly at size \(\min(n,m)\), when an unused source and an unused
target cannot both remain. Thus the coatoms are the \(nm\) crosses and
the

\[
\frac{\max(n,m)!}{|n-m|!}
\]

maximal matchings. This also follows from the inverse order-reversing
maps in \eqref{eq:height-two:4-14}, which exchange atoms and coatoms.

Let \(u:P_0\to P_0\) be an antitone bijection of a finite bounded poset.
As a permutation, \(u\) has finite order \(d\), so \[
u^{-1}=u^{2d-1},\qquad uu^{2d-1}=u^{2d-1}u=\mathrm{id}_{P_0}.
\] The inverse is antitone because it is an odd composition of antitone
maps. For every \(y=u(x)\), the inequalities \(0\le x\le1\) give
\(u(1)\le y\le u(0)\); surjectivity therefore gives \(u(0)=1\) and
\(u(1)=0\). For an atom \(a\), a strict intermediate element
\(u(a)<z<1\) would give \(0<u^{-1}(z)<a\), which is impossible. Thus
\(u(a)\) is a coatom. Applying the same argument to \(u^{-1}\) proves
that every coatom occurs and gives the inverse on this exact image. An
orthocomplementation of the finite lattice \(\mathcal R\) is such a
bijection, so its atom and coatom counts would agree.

At \(n=m=4\), \(\mathcal R\) has \(16\) atoms and \(16+24=40\) coatoms.
This proves that the latter poset admits no orthocomplementation. The
same count proves the assertion for every even \(n,m\ge4\), and
\eqref{eq:height-two:2-7}--\eqref{eq:height-two:2-9} establish the corresponding obstruction in the join-map
poset as well.

\section{The dagger and the inverse-isomorphism
clause}\label{ht:the-dagger-and-the-inverse-isomorphism-clause}

\label{ht:sec-dagger-inverse-isomorphism}
\label{proof:height-two:corollary-inverse}

Paseka and Vetterlein's orthoset adjunction \cite[Lemmas 3.6--3.7, p.~15]{Q13PasekaVetterlein2025v3} yields the same dagger, as the exact conversion in Section~\ref{ht:orthoset-adjoints-and-two-inverse-identities}
proves. The decisive point here is that complement preservation turns
the order right adjoint into a second order left adjoint. The two units
and counits then give both inverse identities.

Let \(L,K\) be complete ortholattices. Write their orthocomplements as
\(c_L\) and \(c_K\). For a complete join map \(f:L\to K\), its right
adjoint is

\[
f_*(y)=\bigvee\{x\in L:f(x)\le y\},
\]

with the adjunction proved exactly as in \eqref{eq:height-two:4-9}--\eqref{eq:height-two:4-10}. The given dagger
is

\[
f^\dagger=c_L\circ f_*\circ c_K:K\longrightarrow L.
\tag{\thechapter.5.1}\label{eq:height-two:5-1}
\]

The right adjoint preserves arbitrary meets: both sides of

\[
f_*\!\left(\bigwedge Y\right)=\bigwedge_{y\in Y}f_*(y)
\]

have precisely the same lower bounds by adjunction. Since each
orthocomplement exchanges arbitrary joins and meets, \eqref{eq:height-two:5-1} preserves
arbitrary joins.

The right adjoint of \(f^\dagger\) is \(c_K f c_L\). Indeed, for
\(y\in K\), \(x\in L\),

\[
\begin{aligned}
f^\dagger(y)\le x
&\Longleftrightarrow c_L(x)\le f_*(c_K(y))\\
&\Longleftrightarrow f(c_L(x))\le c_K(y)\\
&\Longleftrightarrow y\le c_K(f(c_L(x))).
\end{aligned}
\tag{\thechapter.5.2}\label{eq:height-two:5-2}
\]

Therefore

\[
(f^\dagger)^\dagger=f.
\tag{\thechapter.5.3}\label{eq:height-two:5-3}
\]

The dagger is thus a bijection from \(\operatorname{Sup}(L,K)\) to
\(\operatorname{Sup}(K,L)\), with inverse the dagger in the reverse
direction.

Now take exactly the maps quantified by the last clause of the
corollary: \(f\) and \(g=f^\dagger\) both preserve orthocomplements. For
every \(y\in K\),

\[
g(c_K(y))=c_L(f_*(y)),
\qquad
g(c_K(y))=c_L(g(y)).
\]

Injectivity of \(c_L\) gives \(g=f_*\). Consequently

\[
f\dashv g,
\qquad
\operatorname{id}_L\le gf,
\qquad fg\le\operatorname{id}_K.
\tag{\thechapter.5.4}\label{eq:height-two:5-4}
\]

Preservation of orthocomplements by \(f\) changes \eqref{eq:height-two:5-2} into

\[
g(y)\le x
\quad\Longleftrightarrow\quad
y\le f(x).
\]

Thus

\[
g\dashv f,
\qquad
\operatorname{id}_K\le fg,
\qquad gf\le\operatorname{id}_L.
\tag{\thechapter.5.5}\label{eq:height-two:5-5}
\]

Combining \eqref{eq:height-two:5-4} and \eqref{eq:height-two:5-5} proves

\[
\boxed{f^\dagger f=\operatorname{id}_L,
\qquad ff^\dagger=\operatorname{id}_K}.
\tag{\thechapter.5.6}\label{eq:height-two:5-6}
\]

These are inverse order isomorphisms on the full codomains, and they
preserve all joins and the orthocomplements. Preservation of
arbitrary meets follows by the proved interchange of joins and meets
under orthocomplements. This proves the inverse-isomorphism assertion
for all complete ortholattices, including one-element ones.

\section{A complete join map with no prescribed
span}\label{ht:a-complete-join-map-with-no-prescribed-span}

\label{ht:sec-span-obstruction}
\label{proof:height-two:corollary-span}

Choose any atom \(b\) of \(M_4\), and define

\[
w:M_4\longrightarrow M_4,
\qquad
w(0)=0,\qquad w(x)=b\quad(x\ne0).
\tag{\thechapter.6.1}\label{eq:height-two:6-1}
\]

This is a complete join map. A subset consisting only of zero elements,
including the empty subset, has both sides of the join-preservation
equation equal to \(0\). A subset containing a nonzero element has
nonzero join; its image and the join of all its images are both \(b\).
The exact image is \(\{0,b\}\). The fibers are \(w^{-1}(\{0\})=\{0\}\)
and \(w^{-1}(\{b\})=M_4\setminus\{0\}\). A two-sided inverse on this
image cannot exist: two distinct nonzero source elements have equal
image \(b\), so an inverse would have to assign two distinct values to
\(b\).

Consider the complete ortholattice \(K\) and the maps quantified in the
proposed expression:

\[
g,h:M_4\longrightarrow K,
\]

each preserving all joins and orthocomplements. These properties give
preservation of \(0\), \(1\), and every meet. For the meet assertion,

\[
h\!\left(\bigwedge_i x_i\right)
=h\!\left(\left(\bigvee_i x_i^\perp\right)^\perp\right)
=\left(\bigvee_i h(x_i)^\perp\right)^\perp
=\bigwedge_i h(x_i),
\tag{\thechapter.6.2}\label{eq:height-two:6-2}
\]

and the same calculation applies to \(g\).

\subsection{\texorpdfstring{Nontrivial
\(K\)}{Nontrivial K}}\label{ht:nontrivial-k}

Here \(0_K\ne1_K\). No source atom can be mapped to \(0_K\) by \(h\). To
prove this, a source atom \(a\) with value \(0_K\) would have two
distinct other source atoms \(c,d\). Since \(a\vee c=a\vee d=1\), both
\(h(c)\) and \(h(d)\) would equal \(1_K\). But \(c\wedge d=0\), and
\eqref{eq:height-two:6-2} would then give \(1_K=0_K\), a contradiction.

No source atom can map to \(1_K\), because its paired atom would map to
\(0_K\). Distinct source atoms cannot have the same image: their join
and meet are respectively \(1\) and \(0\), so a common image would equal
both \(1_K\) and \(0_K\). Thus \(h\) is injective. Its exact image is

\[
\{0_K,1_K\}\cup\{h(a):a\text{ an atom of }M_4\}.
\]

Its inverse on that image sends \(h(x)\) to \(x\); equality and order
reflection follow from the just-proved distinctness and the preservation
of meets. For order reflection in particular, \(h(x)\le h(y)\) gives
\(h(x\wedge y)=h(x)\), hence \(x\wedge y=x\) by injectivity. The same
reasoning applies to \(g\).

The only source element mapped by \(h\) below \(0_K\) is \(0\), so

\[
h_*(0_K)=0,
\qquad
h^\dagger(1_K)=h_*(0_K)^\perp=1.
\]

Also \(g(1)=1_K\). Every such span therefore satisfies

\[
(h^\dagger g)(1)=1.
\tag{\thechapter.6.3}\label{eq:height-two:6-3}
\]

The map \(w\) in \eqref{eq:height-two:6-1} has \(w(1)=b\ne1\), so it cannot equal the span.

\subsection{\texorpdfstring{One-element
\(K\)}{One-element K}}\label{ht:one-element-k}

Let \(e=0_K=1_K\) be its sole element. Both maps to \(K\) are the unique
map. The right adjoint of \(h\) sends \(e\) to \(1\), since every source
element satisfies \(h(x)\le e\). Equation \eqref{eq:height-two:5-1} gives

\[
h^\dagger(e)=0.
\]

The composite \(h^\dagger g\) is the zero map, whereas \(w(1)=b\ne0\).

These two exhaustive cases prove the span obstruction for every complete
ortholattice \(K\).

\section{Exact comparison maps and the full obstruction
family}\label{ht:exact-comparison-maps-and-the-full-obstruction-family}

\label{ht:sec-witness-and-closure-maps}

For every permitted even \(n,m\ge4\), fix \(p\in A\) and
\(0\ne t\in M_m\). Define \[
F_{p,t}(0)=0,\qquad F_{p,t}(p)=0,\qquad
F_{p,t}(a)=t\ (a\ne p),\qquad F_{p,t}(1)=t.
\] The pairwise-join criterion \eqref{eq:height-two:2-1} proves preservation of all joins.
For every complete join map \(h:M_m\to K\) preserving complements, the
proof in Section~\ref{ht:the-dagger-and-the-inverse-isomorphism-clause} gives \(h^\dagger\dashv h\). Consequently \[
h^\dagger(y)=0\iff h^\dagger(y)\le0\iff y\le h(0)\iff y=0.
\] This calculation includes the one-element ortholattice. An expression
\(F_{p,t}=h^\dagger g\), with \(g:M_n\to K\) also preserving all joins
and complements, would therefore give \(g(p)=0\). Choose two distinct
atoms \(a,c\ne p\). Since \(p\vee a=p\vee c=1\), preservation of bounds
gives \(g(a)=g(c)=1_K\). De Morgan's identities give meet preservation,
so \[
0_K=g(a\wedge c)=g(a)\wedge g(c)=1_K.
\] Thus \(K\) has one element. The composite is then zero, because
\(h^\dagger\) preserves the empty join. This contradicts
\(F_{p,t}(1)=t\ne0\). This proves the obstruction for the entire
displayed family, directly and for every complete intermediate
ortholattice.

Its right adjoint and dagger are explicit: \[
(F_{p,t})_*(y)=
\begin{cases}1&t\le y,\\p&t\not\le y,\end{cases}
\qquad
F_{p,t}^\dagger(y)=
\begin{cases}0&y\le t^\perp,\\p^\perp&y\not\le t^\perp.\end{cases}
\] Indeed, when \(t\le y\), every source element has image below \(y\);
otherwise exactly \(0,p\) do. Conjugating this formula by complements
proves the dagger formula.

For an output atom \(b\) and \(r=n,m\), define
\(\beta_b^{(r)}:M_r\to M_m\) by \(\beta_b^{(r)}(0)=0\) and
\(\beta_b^{(r)}(x)=b\) for \(x\ne0\). At \(n=m=4\) this is the witness
used in Section~\ref{ht:a-complete-join-map-with-no-prescribed-span}. The witnesses \(F_{p,b}\), \(F_{p,1}\), and
\(\beta_b^{(n)}\) satisfy \[
F_{p,b}=\beta_b^{(m)}\circ F_{p,1},\qquad
F_{p,1}=\bigvee_{b\in B}F_{p,b},\qquad
\beta_b^{(n)}=\bigvee_{p\in A}F_{p,b}.
\] The first equality follows by evaluating at \(0,p\), every other
atom, and \(1\). In the second equality those first two values remain
zero, and every other value is the join of all output atoms, namely
\(1\). For the third equality, the value at \(0\) is zero; at any atom
\(a\), a choice \(p\ne a\) contributes \(b\), and all contributions lie
below \(b\); the top value is also \(b\). These checks prove the
equalities on every element. Each map \(\beta_b^{(r)}\) has image
\(\{0,b\}\), with inverse fibers \(\{0\}\) and \(M_r\setminus\{0\}\); it
has no inverse function on that image because at least two distinct
nonzero elements map to \(b\). No inverse of \(\beta_b^{(r)}\) is used.
Each obstruction above has its own complete proof.

\subsection{Four selected pairs and their exact inverse
correspondence}\label{ht:four-selected-pairs-and-their-exact-inverse-correspondence}

Take distinct \(a_1,\ldots,a_4\in A\) and distinct
\(b_1,\ldots,b_4\in B\), and put \(D_4=\{(a_i,b_i):1\le i\le4\}\). Each
selected row and column is a singleton; every unselected row and column
is empty. A cross contains at most two of these four points, because its
row contains at most one and its column contains at most one. Hence \[
D_4^\perp=\varnothing,\qquad D_4^{\perp\perp}=A\times B.
\] The inverse \(\Psi\) of Section~\ref{ht:all-relations-with-closed-coordinate-fibres} sends this relation to \[
f_{D_4}(0)=0,\quad f_{D_4}(1)=1,\quad
f_{D_4}(a_i)=b_i^\perp,\quad
f_{D_4}(a)=1\quad(a\notin\{a_1,\ldots,a_4\}).
\] Its four atom values are distinct; every remaining atom value is
\(1\). Thus \eqref{eq:height-two:2-1} verifies all joins, and the formula for \(\Phi\)
recovers precisely \(D_4\). Its image is exactly
\(\{0,1,b_1^\perp,\ldots,b_4^\perp\}\). It is surjective precisely for
\(m=4\), and injective precisely for \(n=4\): for \(n>4\), an unselected
atom and the top have the same image. Therefore it is a bijection
precisely for \(n=m=4\). In that case the inverse fixes the bounds and
sends \(b_i^\perp\) to \(a_i\); both composites fix all atoms and both
bounds. This gives the full domain and exact image of the four-point
construction.

\subsection{Closure and inclusion as explicit
maps}\label{ht:closure-and-inclusion-as-explicit-maps}

Write \(\mathcal C=\{S:S^{\perp\perp}=S\}\) and \(\mathcal R\) for all
relations with closed coordinate fibers. The map
\(j:\mathcal C\to\mathcal R\) is \(j(S)=S\). Its image is exactly the
empty set, full product, rows, columns, points, crosses and two-point
matchings. The inverse on that image is again \(S\mapsto S\). The map \[
c:\mathcal R\longrightarrow\mathcal C,\qquad c(R)=R^{\perp\perp}
\] satisfies \(c(R)\subseteq S\iff R\subseteq j(S)\): extensivity proves
the forward implication and monotonicity together with closedness of
\(S\) proves the reverse. Thus \(cj=\mathrm{id}_{\mathcal C}\). The
complete classification in Sections~\ref{ht:orthogonality-closures-in-the-product-atom-set}--\ref{ht:all-relations-with-closed-coordinate-fibres} shows that \(c^{-1}(S)=\{S\}\)
for \(S\ne A\times B\), whereas \[
c^{-1}(A\times B)=\{A\times B\}\cup
\{D:D\text{ is a matching of size at least }3\}.
\] Every such matching has empty polar by the same two-covered-indices
argument, and all other classified relations are already closed. These
are all fibers of the closure map.

The atom/coatom obstruction also excludes every antitone bijection of
this finite poset. For completeness, an antitone bijection \(u\) of a
finite poset is a permutation of some finite order \(d\). Since
\(u^{2d}=\mathrm{id}\), its inverse is \(u^{2d-1}\), which is antitone
as an odd composition. It therefore takes atoms bijectively to coatoms,
as does its inverse. Here those cardinalities are \(nm\) and
\(nm+\max(n,m)!/|n-m|!\), respectively, which differ. This finite
argument supplies both order directions and does not presume order
reflection from antitonicity alone.

\section{Powerset correspondences and the exact span
formula}\label{ht:powerset-correspondences-and-the-exact-span-formula}

\label{ht:sec-powerset-span}

Grothendieck's graph construction is given in cote~156-9 (his pp.~99--100 )\cite[cote~156-9]{GrothCote156-9}. Its two projections yield the span through the
powerset of the relation. Testing singleton inputs recovers the relation
and proves the inverse correspondence.

Let \(X,Y\) be arbitrary sets. To a relation
\(\Gamma\subseteq X\times Y\) associate \[
F_\Gamma:\mathcal P(X)\longrightarrow\mathcal P(Y),\qquad
F_\Gamma(S)=\{y:\exists x\in S, (x,y)\in\Gamma\}.
\] This preserves arbitrary unions. Conversely a complete join map
\(F:\mathcal P(X)\to\mathcal P(Y)\) gives
\(\Gamma_F=\{(x,y):y\in F(\{x\})\}\). Since \(S=\bigcup_{x\in S}\{x\}\),
the equality \(F(S)=\bigcup_{x\in S}F(\{x\})\) proves
\(F_{\Gamma_F}=F\). Evaluating at singletons proves
\(\Gamma_{F_\Gamma}=\Gamma\). These formulas include empty sets.

Let \(p:\Gamma\to X\), \(q:\Gamma\to Y\) be the coordinate projections,
and put \[
K=\mathcal P(\Gamma),\qquad
g=p^{-1}:\mathcal P(X)\to K,\qquad
h=q^{-1}:\mathcal P(Y)\to K.
\] Preimages preserve arbitrary unions and complements. The right
adjoint is \[
h_*(T)=\{y:q^{-1}(\{y\})\subseteq T\},
\] because \(q^{-1}(U)\subseteq T\iff U\subseteq h_*(T)\). Complement
conjugation therefore gives \[
h^\dagger(T)=Y\setminus h_*(\Gamma\setminus T)=q[T].
\] It follows that \(h^\dagger g(S)=q[p^{-1}(S)]=F_\Gamma(S)\). Thus the
exhibited span represents every powerset join map, and its relation is
recovered by the inverse just proved. The height-two obstruction in
Section~\ref{ht:a-complete-join-map-with-no-prescribed-span} proves failure of that universal span assertion for complete
ortholattices in the larger stated class, while retaining this fully
proved powerset case.

The relation obtained by orthogonality testing is \[
R_F=\{(x,y):\{y\}\subseteq Y\setminus F(\{x\})\}
=(X\times Y)\setminus\Gamma_F.
\] Complement in \(X\times Y\) is an involution, so it is the explicit
invertible conversion between these two relation presentations. On
powerset atoms orthogonality is inequality. Coordinatewise OR is
consequently inequality of pairs, and for this orthogonality
\(S^\perp=(X\times Y)\setminus S\); all subsets are doubly polar closed.
This computes the exact closure in that case.

\section{Saturated assignments, support lattices and their inverse
maps}\label{ht:saturated-assignments-support-lattices-and-their-inverse-maps}

\label{ht:sec-support-representation}

Grothendieck's saturation and support maps occur in cote~156-9 (his pp.~89--94 )\cite[cote~156-9]{GrothCote156-9}. The identities below connect those maps
with complete join maps: saturation makes the join over a set agree with
the join over its closure, and closed sets are joins of singleton
closures.

Let \(E,F\) be orthosets and write \(s_E(U)=U^{\perp\perp}\),
\(s_F(V)=V^{\perp\perp}\). Their lattices of closed subsets are
\(\mathcal C(E),\mathcal C(F)\); joins are closure of unions. A
saturated assignment is a function \(\alpha:E\to\mathcal C(F)\)
satisfying \[
x\in s_E(U)\quad\Longrightarrow\quad
\alpha(x)\subseteq\bigvee_{u\in U}\alpha(u).
\] Define \[
T(\alpha)(S)=\bigvee_{x\in S}\alpha(x),\qquad
U(f)(x)=f(s_E(\{x\})),
\] where \(T\) has domain all saturated assignments and codomain all
complete join maps \(\mathcal C(E)\to\mathcal C(F)\), and \(U\) has the
reverse domain and codomain. To verify \(T\), for any subset
\(V\subseteq E\), extensivity and saturation give \[
\bigvee_{x\in s_E(V)}\alpha(x)=\bigvee_{x\in V}\alpha(x).
\] Applying this with \(V=\bigcup_i S_i\) proves preservation of all
joins, including the empty join. Also saturation for \(V=\{x\}\) and
extensivity show \(T(\alpha)(s_E\{x\})=\alpha(x)\); hence
\(UT=\mathrm{id}\). If \(x\in s_E(V)\), then
\(s_E\{x\}\subseteq s_E(V)=\bigvee_{v\in V}s_E\{v\}\). Applying the join
map \(f\) proves saturation of \(U(f)\). Finally every closed \(S\)
equals \(\bigvee_{x\in S}s_E\{x\}\), since the union of those singleton
closures is exactly \(S\). This proves \(TU=\mathrm{id}\), with both
inverse maps everywhere defined on their stated domains.

For any complete ortholattice \(L\), put \(E_L=L\setminus\{0\}\) and
\(x\perp y\iff x\le y^\perp\). Define \[
J_L:L\longrightarrow\mathcal C(E_L),\quad
J_L(a)=\{x\ne0:x\le a\},\qquad
V_L(S)=\bigvee_L S.
\] For \(S\subseteq E_L\), De Morgan gives
\(S^\perp=J_L((\bigvee S)^\perp)\). The join of \(J_L(a)\) is \(a\),
because \(a\) itself occurs when nonzero, and the join is zero for
\(a=0\). Thus \(S^{\perp\perp}=J_L(\bigvee S)\). It follows that
\(J_L,V_L\) are everywhere defined inverse order isomorphisms and
\(J_L(a)^\perp=J_L(a^\perp)\). This proves preservation of all joins,
meets and orthocomplements, including the one-element case.

For a paired atom set \(A\), the smaller representation is \[
\iota_A(0)=\varnothing,\quad\iota_A(a)=\{a\},\quad\iota_A(1)=A.
\] The base-polar calculation in Section~\ref{ht:all-relations-with-closed-coordinate-fibres} proves that its image is all
\(\mathcal C(A)\), and its inverse sends these three forms to \(0,a,1\).
These are inverse complete ortholattice isomorphisms. A join map
\(f:M_n\to M_m\) transports to \[
\widehat f=\iota_B f\iota_A^{-1},\qquad
f=\iota_B^{-1}\widehat f\iota_A.
\] Its saturated atom assignment is \(\alpha_f(a)=\iota_B(f(a))\), and
the fiber relation recovered by polar testing is exactly \[
\{(a,b):b\in\alpha_f(a)^\perp\}=\Phi(f).
\] Taking row polars recovers \(\alpha_f\); applying \(T\) recovers
\(\widehat f\); conjugating by \(\iota_A,\iota_B\) recovers \(f\). The
other composite recovers every row, and hence the relation. This proves
the correspondence of all three presentations, with their exact inverse
operations. Right adjoints transport by
\(\widehat f_* =\iota_A f_*\iota_B^{-1}\), as is verified by
substituting the two order isomorphisms into
\(f(x)\le y\iff x\le f_*(y)\). Complement preservation then gives
\(\widehat f^\dagger=\iota_A f^\dagger\iota_B^{-1}\).

\section{Human antecedents and exact
comparisons}\label{ht:human-antecedents-and-exact-comparisons}

\label{ht:sec-human-antecedents}

\subsection{Square enumeration, atoms, and
coatoms}\label{ht:square-enumeration-atoms-and-coatoms}

Pinzón, Quintero, Ramírez, Rueda and Valencia \cite[Theorem 1, pp.~5--8]{Q13PinzonEtAl2022} obtain the square formula \((n+1)^2+n!L_n(-1)\). A bijection
of atom labels \(s:A\to A'\), extended to fix both bounds, induces
\(f\mapsto sfs^{-1}\) with inverse \(F\mapsto s^{-1}Fs\); both preserve
arbitrary joins and pointwise order because the label maps are inverse
lattice isomorphisms. Their set \(J\) of inputs sent to the top is
\(A\setminus D\), with inverse \(D=A\setminus J\). Thus \(j=n-k\) and
\(k=n-j\) give \[
\binom nk\frac{n!}{(n-k)!}=\binom nj\frac{n!}{j!},\qquad
1+n(n+1)+n=(n+1)^2.
\] This proves the termwise equality with \eqref{eq:height-two:2-3}. The four-case proof
holds: the pairwise-join criterion supplies a direct verification of its
family membership and exhaustiveness. The distance from that result is
the rectangular parameter set and the complete atom/coatom and relation
classifications, with the square enumeration retained as the exact
specialization.

For the square atom count, Kaarli and Radeleczki \cite[Example 5, p.~8]{Q13KaarliRadeleczkiRevision} record Foreman's classification as automorphisms together with
the maps \[
e_{ib}(x)=
\begin{cases}0&x\le i,\\ b&x\not\le i.\end{cases}
\] On \(M_n\), the lower ideal of an atom \(i\) is \(\{0,i\}\), so
evaluation at all atoms and both bounds gives \(e_{ib}=E_{i,b}\). The
parameter inverse reads \(b=e_{ib}(1)\) and the unique atom \(i\) killed
by the map. A permutation \(\sigma:A\to A\), extended by fixed bounds,
is an order automorphism with inverse \(\sigma^{-1}\); conversely every
lattice automorphism permutes atoms and fixes both bounds. These are
precisely the full-domain, full-image maps \eqref{eq:height-two:2-2}, numbering \(n!\). Thus
their square count is \(n^2+n!\), exactly \eqref{eq:height-two:2-7}. What goes beyond this antecedent is the rectangular extension by maximal partial injections. Foreman's dissertation is credited through the account in \cite{Q13KaarliRadeleczkiRevision}.

The map constructions have a further primary antecedent in Zahava
Shmuely \cite[Section 5, pp.~217--219]{Q13Shmuely1974}. Set \(A=M_n\) and
\(B=M_m^{\mathrm{op}}\). The identity on underlying functions maps
\(\operatorname{Sup}(M_n,M_m)\) bijectively to Shmuely's \(A\otimes B\):
preserving joins in \(M_m\) is precisely taking joins to meets in \(B\),
with the empty join sent to \(1_B=0_{M_m}\). The inverse retains the
same function and restores the original target order. It reverses the
pointwise order because \(f(x)\le_B g(x)\) means \(g(x)\le_{M_m}f(x)\).
Her \(L_b^a\), equal to \(1_B\) at zero, \(b\) on \(0<x\le a\), and
\(0_B\) elsewhere, is consequently the map \(f_{ab}\). Her \(E_b^a\),
equal to \(1_B\) for \(x\le a\) and to \(b\) otherwise, is \(e_{ab}\).
These are exact identities of all function values after the displayed
dual-target conversion.

Kaarli and Radeleczki's general maps \(f_{ab}\) \cite[Section 3, pp.~3--4]{Q13KaarliRadeleczkiRevision}, credited there to Shmuely, specialize to our coatoms \(C_{a,b}\): the values are \(0\) at zero, \(b\) at the atom \(a\), and \(1\) elsewhere. The exact parameter inverse reads the unique non-top atom input and its non-top value. On \(M_n\) each middle element is both atom and coatom, and Section~\ref{ht:coatoms-of-the-join-map-lattice} proves the complete rectangular coatom assertion directly.

\subsection{Ischi's weak products and the dual-target
map}\label{ht:ischis-weak-products-and-the-dual-target-map}

Ischi \cite[Definition 2.7, p.~4]{Q13IschiOC2011} defines the upper product by closed
coordinate fibers and the lower product by intersections of unions of
coordinate cylinders. For the factor closure lattices
\(\{\varnothing,A,\{a\}:a\in A\}\) and its \(B\) counterpart, the
cylinder unions are exactly the empty set, full product, rows, columns
and crosses. Every row and column is an intersection of crosses, and the
empty set is an intersection of crosses. The cross-intersection proof in
Section~\ref{ht:orthogonality-closures-in-the-product-atom-set} therefore identifies the lower product with \(\mathcal C\),
and the fiber definition identifies the upper product with
\(\mathcal R\). Both maps and their inverses are the identity on the
specified families of subsets.

Ischi's Lemma 3.4 \cite[pp.~6--7]{Q13IschiWT2011} proves the lower-product
identification for ortho\-complemented factors, and his Theorem 3.18
\cite[pp.~8--9]{Q13IschiWT2011} identifies the upper product with maps into the order
dual. Here the exact map on join maps is \[
q_f:\mathcal C(A)\longrightarrow\mathcal C(B)^{\mathrm{op}},
\qquad q_f(S)=\iota_B\!\left(f(\iota_A^{-1}S)^\perp\right).
\] For a family \(S_i\), complement interchanges joins and meets, so \[
q_f\!\left(\bigvee_i S_i\right)=\bigcap_i q_f(S_i),
\] which is the join in the order dual. The inverse on all such join
maps \(q\) is \[
f_q(x)=\left(\iota_B^{-1}(q(\iota_A x))\right)^\perp .
\] Applying either composite cancels the two complements and the inverse
\(\iota\)-maps, so \(f_{q_f}=f\) and \(q_{f_q}=q\). The atom-row
relation \(\{(a,b):b\in q_f(\{a\})\}\) is exactly \(\Phi(f)\), and
\(\Psi\) supplies its inverse. This also verifies the order direction:
\(f\le g\) gives \(q_f(S)\supseteq q_g(S)\), which means \(q_f\le q_g\)
in the pointwise dual order, while \(\Phi(f)\supseteq\Phi(g)\). The
distance from the general weak-product duality is this full finite
classification, its exact cardinalities, and every displayed inverse.

The three-point cylinder argument of \cite[Theorem 3.6, p.~7]{Q13IschiOC2011} is the antecedent of \eqref{eq:height-two:4-18}; the explicit three-point set used here has closed fibers and empty polar by the proof given there.

Ischi's Theorem 4.4 \cite[pp.~10--11]{Q13IschiOC2011} implies that a transitive
orthocomplemented weak product of coatomistic, weakly connected factors
equals the lower product. Our factors satisfy the requirements: each
atom is a coatom; every element is a meet of coatoms, with the empty
meet equal to \(1\); and the single covering set \(A\) is weakly
connected because any two distinct atoms join to \(1\), containing a
third. The same holds for \(B\). Cylinder unions have closed fibers.
Every coordinate slice has its varying fiber closed, and independent
permutations of \(A,B\) preserve all allowed fibers. Their inverse
permutations give the inverse maps, and their action is transitive on
\(A\times B\). The theorem therefore excludes an orthocomplementation on
\(\mathcal R\), because the three-point matching proves that
\(\mathcal R\) is strictly larger than the lower product. Its proof uses
the coatom-cylinder description and the factorization of product
automorphisms; the elementary atom/coatom proof in Section~\ref{ht:no-orthocomplementation-on-the-latter-poset}
establishes the consequence here without either imported step. The
distance from Ischi's non-orthocomplementation result is the explicit
finite obstruction \(16\ne40\), and its rectangular count.

\subsection{Orthoset adjoints and two inverse
identities}\label{ht:orthoset-adjoints-and-two-inverse-identities}

Paseka and Vetterlein \cite[Definition 3.1, p.~12; Lemmas 3.6--3.7, p.~15]{Q13PasekaVetterlein2025v3} define adjointness by \(f(x)\perp y\iff x\perp g(y)\). On
complete ortholattices this adjoint is exactly our dagger: \[
f(x)\perp y\iff f(x)\le y^\perp
\iff x\le f_*(y^\perp)
\iff x\perp(f_*(y^\perp))^\perp.
\] Conversely an orthoset adjoint \(g\) supplies the order right adjoint
\(y\mapsto(g(y^\perp))^\perp\), by the same equivalences in reverse.
Such \(f\) preserves all joins: testing against each \(y\) shows that
\(f(\bigvee x_i)\) and \(\bigvee f(x_i)\) have the same polar. These
polars are the principal ideals of their complements; equal principal
ideals imply equal maximal elements, and a second complement recovers
the original elements. Thus the Hom-set conversion is the identity on
underlying maps with identity inverse, and both adjoint formulas agree.

Their Lemma 6.6 \cite[pp.~30--31]{Q13PasekaVetterlein2025v3} characterizes ortholattice
isomorphisms as dagger isomorphisms. The distance of Section~\ref{ht:the-dagger-and-the-inverse-isomorphism-clause} is the
complete derivation of the two inverse equations from the precise
premise that both the map and its dagger preserve orthocomplements. The
argument uses two order adjunctions and covers every complete
ortholattice. Proposition 6.10 of the corrected version \cite[p.~32]{Q13PasekaVetterlein2025v3}
states that the closure-lattice functor on Fréchet orthosets has both
adjoints; its proof follows the equivalence in Theorem 6.9. For fixed
complete atomistic ortholattices \(L,M\), the Hom-set used there maps by
the identity into \(\operatorname{Sup}(L,M)\). Its exact image consists
of those maps for which both \(f\) and \(f^\dagger\) send each basic
element, meaning zero or an atom, to a basic element. The identity on
this image is the inverse. The adjoint conversion just proved supplies
all joins in one direction and adjointability in the other, so these
conditions give both directions of the identification.

On \(M_4\), this image has exactly \(41\) members. The classification of
Section~\ref{ht:join-maps-and-their-complete-parametrization} shows that a map sending basic elements to basic elements is
zero, one of the \(16\) maps \(E_{i,b}\), one of the four maps
\(\beta_b\), or an atom permutation. The dagger of \(E_{i,b}\) is
\(E_{b^\perp,i^\perp}\), as the formula in Section~\ref{ht:exact-comparison-maps-and-the-full-obstruction-family} verifies by testing
\(y\le b^\perp\). The dagger of an atom permutation is again an atom
permutation, by the right-adjoint inverse and conjugation by the two
complements. The dagger of \(\beta_b\) sends \(y\) to \(0\) for
\(y\le b^\perp\) and to \(1\) otherwise: its order right adjoint is
\(1\) for \(b\le y\) and \(0\) otherwise. Thus \(\beta_b^\dagger\) sends
some atoms to the non-basic top. The exact image is therefore zero, the
\(16\) two-valued atom maps, and the \(24\) permutations, giving
\(1+16+24=41\) inside the \(234\)-element join-map lattice.

\subsection{The image factorization of the span
witness}\label{ht:the-image-factorization-of-the-span-witness}

Botur, Paseka and Smolka \cite[Proposition 4.4, pp.~13--14]{Q13BoturPasekaSmolka2025v2} factor a
join map \(f:X\to Y\) of complete orthomodular lattices as its
corestriction \(e_f:X\to[0,f(1)]\), followed by the inclusion
\(j_f:[0,f(1)]\to Y\). Their interval complement and inclusion dagger
are given in Lemmas 3.1 and 3.8, pp.~7 and 9. The lattice \(M_4\) is
orthomodular: for \(x\le y\), the possibilities \(x=0\), \(y=1\), or
\(x=y\) each give \(y=x\vee(x^\perp\wedge y)\). For the witness
\(\beta_b:M_4\to M_4\), set \(I_b=\{0,b\}\), whose bounds are \(0,b\)
and whose complement interchanges them. Then \[
e:M_4\to I_b,\quad e(0)=0,\quad e(x)=b\ (x\ne0),
\qquad
j:I_b\to M_4,\quad j(u)=u.
\] These maps preserve all joins, and evaluation at zero and nonzero
elements proves \(je=\beta_b\). The inclusion is a bijection onto
\(\{0,b\}\), with inverse the identity on that exact image. The
corestriction is surjective, with fibers \(\{0\}\) and
\(M_4\setminus\{0\}\); it has no inverse because different nonzero
elements have the same value.

The exact dagger of \(j\) is \[
p=j^\dagger:M_4\to I_b,\qquad
p(y)=\begin{cases}0&y\le b^\perp,\\b&y\not\le b^\perp.\end{cases}
\] To verify this without any convention change, test \(u=0,b\). For
\(u=0\), both \(j(u)\perp y\) and \(u\perp_{I_b}p(y)\) always hold. For
\(u=b\), both hold exactly when \(y\le b^\perp\). Hence the defining
adjoint relation gives \(j^\dagger=p\). Also \[
p(y)=b\wedge(b^\perp\vee y),
\] because \(y=0,b^\perp\) gives zero and every other nonzero \(y\)
gives \(b\). We have \(pj=\mathrm{id}_{I_b}\); the other composite is
the displayed projection. Since the dagger is involutive,
\(\beta_b=p^\dagger e\) is a span with the same intermediate object
\(I_b\).

Its exact preservation data explain the obstruction. For a paired atom
\(a,a^\perp\), \(e(a^\perp)=b\), whereas \(e(a)^{\perp_{I_b}}=0\). For
\(j\), \(j(0^{\perp_{I_b}})=b\), whereas \(j(0)^\perp=1\). For \(p\),
choose an atom \(a\) outside \(\{b,b^\perp\}\); both \(a\) and
\(a^\perp\) then have \(p\)-value \(b\), so
\(p(a^\perp)=b\ne0=p(a)^{\perp_{I_b}}\). Thus the explicit image
factorization exists, and the two legs \(e,p\) in its span expression
fail the complement conditions of Corollary \ref{ht:cor-forms-span}. The
distance from \cite{Q13BoturPasekaSmolka2025v2} is the impossibility of any span with both legs
preserving complements, through every complete ortholattice, proved in
Sections~\ref{ht:a-complete-join-map-with-no-prescribed-span}--\ref{ht:exact-comparison-maps-and-the-full-obstruction-family}; the displayed factorization verifies the exact
relationship rather than merely assigning different names to the
morphisms.

\section*{Source notes}

\cite[cote~156-9]{GrothCote156-9} Alexander Grothendieck, notes, cote~156-9: his pp.~85--94 (support and transpose maps),
pp.~97--100 (product and graph-span questions), and p.~104
(inverse-isomorphism question); scans~89--108.

\cite{Q13PinzonEtAl2022} Carlos Pinzón, Santiago Quintero, Sergio Ramírez, Camilo
Rueda and Frank Valencia, \emph{Counting and Computing
Join-Endomorphisms in Lattices (Revisited)}, arXiv:2211.00781v1, 2022,
Theorem 1 and its complete proof, pp.~5--8.
\url{https://arxiv.org/abs/2211.00781v1}.

\cite{Q13KaarliRadeleczkiRevision} Kalle Kaarli and Sándor Radeleczki, \emph{Atoms of the lattices
of residuated mappings}, author revision corresponding to \emph{Acta et
Commentationes Universitatis Tartuensis de Mathematica} 27(2) (2023),
335--354; consulted revision pp.~3--8, especially Section 3, Theorem 15
and Example 5. The revision retains provisional journal page fields.
\href{https://web.uni-miskolc.hu/~matradi/files/minimal\%20residuated\%20maps-revision.pdf}{Author
revision}.

\cite{Q13Foreman2015} Erika D. Foreman, \emph{Order automorphisms on the lattice of
residuated maps of some special nondistributive lattices},
Ph.D.~dissertation, University of Louisville, 2015. The square atom
attribution is reported by \cite[Example 5]{Q13KaarliRadeleczkiRevision}.
\url{https://doi.org/10.18297/etd/2257}.

\cite{Q13IschiOC2011} Boris Ischi, \emph{Orthocomplemented weak tensor products},
\emph{Algebra Universalis} 64 (2010), 379--396; arXiv:1109.1658v1, 2011.
Definitions 2.7 and 2.10, p.~4; Theorem 3.6 and its proof, p.~7; Lemma
4.2 with proof, pp.~8--9, and Theorem 4.4 with proof, pp.~10--11.
\url{https://arxiv.org/abs/1109.1658v1}.

\cite{Q13IschiWT2011} Boris Ischi, \emph{Weak tensor products of complete atomistic
lattices}, arXiv:math/0304350v6, 2011. Definition 3.3 and Lemma 3.4,
pp.~6--7; Definition 3.15, Lemma 3.16 and Theorem 3.18, pp.~8--9.
\url{https://arxiv.org/abs/math/0304350v6}.

\cite{Q13PasekaVetterlein2025v3} Jan Paseka and Thomas Vetterlein, \emph{Categories of orthosets
and adjointable maps}, arXiv:2501.04482v3, 2025. Definition 3.1, p.~12;
Lemmas 3.6--3.7, p.~15; Lemma 6.6, pp.~30--31; Theorem 6.9 and
Proposition 6.10, p.~32. \url{https://arxiv.org/abs/2501.04482v3}.

\cite{Q13BoturPasekaSmolka2025v2} Michal Botur, Jan Paseka and Richard Smolka, \emph{A dagger
kernel category of complete orthomodular lattices}, arXiv:2501.12338v2,
2025. Definition 2.4, p.~4; Lemmas 3.1, 3.7--3.8, pp.~7--9; Proposition
4.4 and proof, pp.~13--14. The numbering here follows the versioned PDF.
\url{https://arxiv.org/abs/2501.12338v2}.

\cite{Q13Shmuely1974} Zahava Shmuely, \emph{The structure of Galois connections},
\emph{Pacific Journal of Mathematics} 54(2) (1974), 209--225. Definition
and equation (1), pp.~209--210; constructions \(L_b^a,E_b^a\), Theorem
2.5 and Lemmas 2.5--3.5, pp.~217--219.
\url{https://msp.org/pjm/1974/54-2/pjm-v54-n2-p15-p.pdf}.

\cite{IS_EarlierAI} GPT-6 Astra (OpenAI), ChatGPT Pro mode, \emph{A bounded nonlattice can have orthomodular interval logic, as Jen\v{c}a conjectured}, 7 December 2026, Section 7, Proposition 7.1 and Corollary 7.2; hexagon:2612.00411v2. \url{https://hexagonmath.org/pdf/2612.00411v2}.

\endgroup
\space
\chapter[Signed regular cells and orientation lifts]{Bj\"orner's sphere criterion and Chandler's sign changes characterize oriented regular cells}
\label{chap:q14-signed-cells}
\begingroup

\paragraph{Abstract.}
Spherical lower intervals and two local sign rules characterize the incidence systems of oriented regular CW complexes, with any number of cells and no bound on their finite dimensions. We combine Bj\"orner's recognition construction with the normalized sign changes studied by Chandler, and give the characteristic maps, inverse face maps, and orientation generators explicitly. The sign rules are the diamond cancellation equation and the opposite endpoint equation with positive vertex generators. Adjoining a least element identifies them exactly with normalized balanced colorings. A second proof recovers every orientation multiplier by products along saturated chains, and these formulas agree on all finite principal intervals. The cellular-to-poset chain map is compared with Clark--Tchernev's boundary-cone construction, and the flag products with Speyer's orientation argument on closed triangulated spheres. We also reconstruct a set of orientation lifts, including its entire immediate-incidence relation. The comparison with Grothendieck's oriented predicates computes the precise pairs removed by passage to orbit disjunction; Hua's polarity calculations then transport by inverse image, with an explicit inverse on closed supports. All these statements are given with their empty cases.

\section*{Introduction}
We characterize prescribed integral incidence signs on a face order by the topology of its lower intervals and by equations involving at most two successive covers. Bj\"orner's unsigned recognition theorem supplies the geometric construction: each lower sphere is the boundary of the cell obtained by coning it. Chandler's normalized grading of a central coloring supplies the exact change of signs. Our full proof also gives a direct orientation construction from primitive cellular cycles. The two constructions yield the same orientation because every cell is reached by a saturated chain from a vertex whose orientation has been fixed.

For the recognition statement, the precise distance to the nearest work is the following: after adjoining a least element and assigning sign \(+1\) to its covers, the unsigned statement is Bj\"orner's Proposition 3.1 and the sign equations are Chandler's balanced-coloring equations; the normalized vertex-sign formula on an arbitrary poset with finite principal ideals is the compatible union of its formulas on those finite ideals. We prove each of these identifications and its inverse.

We use Hatcher's relative-homology, excision, cellular-chain, and CW-topology methods at the points identified below. Clark--Tchernev's Theorem~1.6 and Lemma~1.9 give the nearest cellular-to-poset chain comparison; we write its relative boundary map, cone inverse, degree shift, and apex-order sign explicitly. Speyer's earlier flag-product method is compared on closed triangulated lower spheres with integral signs and positive bottom-cover weights. The local homology calculation uses a punctured-neighborhood retraction and the connecting homomorphism of a pair. This specifies the maps needed even when a triangulated topological sphere has links for which no piecewise-linear sphere identification has been supplied.

For orientation lifts, the passage to signs is a bijection after a section of the two-element orbit map is fixed. Its inverse restores every immediate incidence. We also compare two predicates on those same lifts by deleting, and then restoring, the ordered pairs of opposite orientations. The four manuscript clauses involved in that calculation are stated individually and credited to Grothendieck at their exact folios. Their joint formulation permits only the empty orientation set; the explicit projection and exact predicate calculation prove the relationship to the signed recognition statement. Hua's Section 87 supplies the magasin definitions and the support calculations used in the final specialization. Beyond that source, the displayed maps describe pullback to orientation fibers and its inverse on closed supports.

\section{Signed regular cells and oriented lifts}

\subsection{Recognition and conventions}
\label{q14cells:sec:recognition-conventions}

A face poset records the nonempty open cells of a CW complex, ordered by
\(e\leq f\) when \(e\subseteq\overline f\).  We use Hausdorff CW complexes
and call a CW complex regular when every characteristic map is a
homeomorphism from a closed ball onto the corresponding closed cell.
The empty CW complex is allowed.  All homology groups have coefficients
in \(\mathbb Z\).

For a poset \(P\), the simplices of \(\Delta P\) are its nonempty finite
chains.  Its realization has the weak topology: a set is closed exactly
when its intersection with every closed simplex is closed.  Its points
have finite barycentric support.  We put
\[
 S^{-1}=\varnothing,\qquad D^0=\{\mathrm{pt}\}.
\]
The cone on the empty complex is a point.  Reduced homology is augmented,
so \(\widetilde H_{-1}(\varnothing)=\mathbb Z\), while the reduced groups
in negative degrees of a nonempty space vanish.  A vertex carries the
positive generator represented by its point.

The unsigned recognition result and the geometric method used below are
due to Bj\"orner: one cones the order complexes of lower intervals,
attaches the resulting cells by rank, and takes the union of the
skeleta.\footnote{Anders Bj\"orner, \emph{Posets, Regular CW Complexes and
Bruhat Order}, European Journal of Combinatorics \textbf{5} (1984),
7--16, Definition 2.1 and Proposition 3.1, pp.~8 and~11;
DOI \texttt{10.1016/S0195-6698(84)80012-8}.}
To compare conventions, adjoin a new least element \(\widehat0\) to
\(P\).  The identity on the elements gives mutually inverse order maps
\[
 P_{<x}\ \longleftrightarrow\ (\widehat0,x)
 \quad\text{in}\quad
 \widehat P=P\amalg\{\widehat0\}.
\]
The rank of \(x\) in \(\widehat P\) is one greater than its cell rank
below.  For nonempty \(P\), \(\widehat P\) has the nontriviality required
in the CW-poset definition.  The empty case is realized directly.
The open-cell and closed-cell conventions are also related by
explicit inverse maps: \(e\mapsto\overline e\) and
\(C\mapsto C\setminus\partial C\).  The regular characteristic
homeomorphisms identify the latter set with the original open
cell.  Moreover,
\[
 e\subseteq\overline f
 \quad\Longleftrightarrow\quad
 \overline e\subseteq\overline f,
\]
because \(\overline f\) is closed.  Thus these maps preserve
and reflect the face order; the empty closed cell supplies
the newly adjoined least element.

For the homological methods we use Hatcher's exposition of the long
exact sequence of a pair, excision, Mayer--Vietoris and cellular
homology, together with invariance of domain and CW weak topology.\footnote{Allen
Hatcher, \emph{Algebraic Topology}, Cambridge University Press, 2002:
Theorem 2.16, pp.~117--118; Theorem 2.20 and Proposition 2.21,
pp.~119--124; Proposition 2.22, p.~124; Lemma 2.34 and Theorem 2.35,
pp.~137--140; Mayer--Vietoris, pp.~149--150; Theorem 2B.3, p.~172.
For compact subsets and characteristic maps we use the author's
expanded Appendix, Propositions A.1--A.2 and their proofs, pp.~1--4,
\url{https://pi.math.cornell.edu/~hatcher/AT/ATapp.pdf}.}
The local maps and homological inverses needed for the signed
criterion are given explicitly here.

\begin{proposition}[Recognition of signed regular CW complexes]
\label{q14cells:prop:signed-recognition}
Let \(P\) be a poset with finite principal ideals, and assign a sign
\(\epsilon(y,x)\in\{1,-1\}\) to each cover \(y\lessdot x\).
There exists a regular CW complex with face poset \(P\), and
orientations inducing exactly these incidence signs with positive
vertex orientations, precisely when the following conditions hold.
\begin{enumerate}
\item For every \(x\), the space \(|\Delta P_{<x}|\) is a topological
sphere, including the empty \((-1)\)-sphere.
\item In the rank function supplied by the first condition, the two
products around every interval of rank difference two are opposite:
\[
 \epsilon(z,y_1)\epsilon(y_1,x)
 +\epsilon(z,y_2)\epsilon(y_2,x)=0,
 \qquad (z,x)=\{y_1,y_2\}.
\]
\item At the two vertices \(v_0,v_1\) of every rank-one element \(e\),
\[
 \epsilon(v_0,e)+\epsilon(v_1,e)=0.
\]
\end{enumerate}
The first condition itself supplies a unique rank function with
minimal elements of rank zero, exactly two intermediate elements in
each rank-two interval, and exactly two vertices below each rank-one
element.  The assertion allows infinitely many cells and unbounded
finite ranks.
\end{proposition}
\sourcecredit{The unsigned recognition input is \citet[Proposition~3.1]{Q14CellsBjorner1984}; the integral orientation method uses \citet[Theorems~2.16 and~2.20, Proposition~2.21]{Q14CellsHatcher2002}.}

The local difficulty is integral primitivity: the prescribed facet chain
must be a generator of a sphere's top-cycle group. We prove that fact
using the local restriction of a global sphere class, and use it to
orient each cell after its boundary has been oriented.

\subsection{Local links, with the homological shift}
\label{q14cells:sec:local-homology}

The degree shift comes from a link in a punctured neighborhood: radial
retraction turns the puncture into a join, and the connecting maps turn
each suspension into a degree shift. This uses Hatcher's pair and
Mayer--Vietoris methods, with their chain maps retained
\cite[Theorems 2.16 and 2.20, Proposition 2.21, and pp.~149--150]{Q14CellsHatcher2002}.

Let \(K\) be a finite simplicial complex and let \(p\) lie in the
interior of a \(k\)-simplex \(\sigma\).  Write
\(L=|\operatorname{lk}_K\sigma|\).  The local calculation is
\[
 H_i(|K|,|K|\setminus\{p\})
 \ \cong\ \widetilde H_{i-k-1}(L).
\]
Here is a proof by an explicit punctured-neighborhood deformation and
the relative exact sequence.

Every coface of \(\sigma\) is the join of \(\sigma\) with a simplex in
its link.  Near \(p\), the sum of the barycentric coordinates outside
\(\sigma\) is a cone coordinate \(s\).  For \(s>0\), division of those
coordinates by \(s\) gives a point of \(L\); division of the coordinates
on \(\sigma\) by \(1-s\) gives a point in its interior.  At \(s=0\)
the link coordinate is forgotten.  These formulas and the inverse
which multiplies the two groups of coordinates by \(1-s\) and \(s\)
give local coordinates in
\(\mathbb R^k\times cL\), taking \(p\) to \((0,0)\).
Finiteness permits the neighborhood to avoid every simplex not
containing \(\sigma\).

First take \(L\ne\varnothing\), use the Euclidean norm, and choose
a neighborhood
\[
 N=\{(v,s,\ell):\rho=\|v\|+s<\varepsilon,\ s\geq0\},
\]
with \(\ell\) forgotten at \(s=0\).  It is contractible by multiplication
of \(v,s\) by a scalar tending to zero.  Fix \(0<R<\varepsilon\).
On \(N\setminus\{p\}\) define
\[
 D_u(v,s,\ell)=(\lambda_u v,\lambda_u s,\ell),
 \qquad
 \lambda_u=1-u+\frac{uR}{\rho},\qquad 0\leq u\leq1.
\]
The radius becomes \((1-u)\rho+uR\), stays in \((0,\varepsilon)\),
and is constant on \(J=\{\rho=R\}\).  Thus \(D_u\) is a strong
deformation retraction onto \(J\).

For \(k=0\), \(J\) is \(L\).  For \(k\geq1\), give the spherical
factor in \(S^{k-1}*L\) weight \(a\).  Mutually inverse maps are
\[
 (v,s,\ell)\longmapsto
 \left[\frac{v}{\|v\|},\ell,\frac{\|v\|}{R}\right],
 \qquad
 [\xi,\ell,a]\longmapsto(Ra\xi,R(1-a),\ell).
\]
At \(v=0\) the spherical coordinate has weight zero and is forgotten;
at \(s=0\) the link coordinate is forgotten.  These are precisely
the join identifications.  Both compositions preserve all coordinates
of positive weight.  The formulas give a continuous bijection of
compact Hausdorff spaces, and hence a homeomorphism.

We give all the maps from this join to an iterated suspension.
Represent a point of \((S^0)^{*k}\) by signs
\(\delta_i\in\{-1,1\}\) and weights \(\lambda_i\geq0\) with
\(\sum_i\lambda_i=1\), forgetting the signs of zero weight.
The map
\[
 [\delta_i,\lambda_i]_{i=1}^k
 \longmapsto(\delta_i\sqrt{\lambda_i})_{i=1}^k
 \in S^{k-1}
\]
has inverse
\[
 \lambda_i=\xi_i^2,\qquad
 \delta_i=\operatorname{sgn}(\xi_i)\quad\text{for }\xi_i\ne0.
\]
The other signs are forgotten.  The two compositions are identities
on the quotient classes.  The direct map is continuous, its domain
is compact, and its target is Hausdorff, proving continuity of the
inverse also at zero coordinates.

In \(S^{k-1}*L\), flatten the spherical factor of weight \(a\)
into the \(k\) weights \(w_i=a\lambda_i\), leaving weight \(1-a\)
for \(L\).  Conversely, \(a=\sum_iw_i\), and
\(\lambda_i=w_i/a\) when \(a>0\).  At \(a=0\) that whole factor
is forgotten.  Every regrouping of finitely many join factors uses
the same rule: a block has its total mass, its internal weights are
divided by that mass when positive, and a zero-mass block has no
remaining internal data.  Multiplication by the block masses is
the inverse operation.  The flattening maps are continuous on the
quotients and bijective; compactness and the Hausdorff property prove
continuity of their inverses.

Finally, with \(a\) the \(S^0\) weight, the suspension coordinates
are
\[
 S^0*Y\longrightarrow\Sigma Y,\qquad
 [\delta,y,a]\longmapsto[y,\delta a],
 \quad -1\leq t\leq1.
\]
The inverse is \(a=|t|\) and \(\delta=\operatorname{sgn}(t)\)
away from \(t=0\).  At \(t=0\) the sign is forgotten, and at the
poles \(y\) is forgotten.  This verifies both inverse compositions
and continuity on the quotients.  Reassociation therefore constructs
\[
 S^{k-1}*L\ \longleftrightarrow\ \Sigma^kL
\]
as an actual homeomorphism with inverse.

For the homological shift, cover the suspension of a nonempty \(Y\)
by
\[
 U=\{t>-2/3\},\qquad V=\{t<2/3\}.
\]
They contract to their poles by
\([y,t]\mapsto[y,(1-u)t+u]\) and
\([y,t]\mapsto[y,(1-u)t-u]\), respectively.
Their intersection retracts onto its equator \(Y\) by
\([y,t]\mapsto[y,(1-u)t]\).
The reduced Mayer--Vietoris connection is consequently an isomorphism
\[
 \delta:\widetilde H_j(\Sigma Y)
 \longrightarrow\widetilde H_{j-1}(Y),\qquad j\geq1.
\]
Fix the convention that a chain of the intersection maps to
\((c,-c)\) and that the next map adds the two open-set chains.

An inverse is given by the difference of the two singular cones.
For a singular \(r\)-simplex \(f\) of \(Y\), put the pole first in
the cone simplex.  In barycentric coordinates
\((t_0,\ldots,t_{r+1})\), let \(T=t_1+\cdots+t_{r+1}\) and use
\[
 \left[f\left(\frac{t_1}{T},\ldots,\frac{t_{r+1}}{T}\right),
       \ \pm(1-T)\right]\quad(T>0).
\]
At \(T=0\) the image is the corresponding pole.  This defines
\(C_\pm\), with image in the appropriate hemisphere, and
\[
 \partial C_\pm w=w-C_\pm\partial w.
\]
In augmented degree \(-1\), \(C_\pm(1)\) is the pole.
For a reduced cycle \(z\), \(C_+z-C_-z\) is a cycle.
Its lift \((C_+z,-C_-z)\) has boundary \((z,-z)\), so the
connection sends its class to \([z]\).  Moreover,
\[
 C_+\partial w-C_-\partial w
 =-\partial(C_+w-C_-w),
\]
which proves that the inverse is well defined on homology.
Injectivity of the connection proves the other composition.

The chain connection here computes the homology of the whole
suspension.  Indeed, the exact sequence with maps \((c,-c)\) and
addition first uses the chains in \(U\) or \(V\).
Sufficient barycentric subdivision makes any given finite singular
chain subordinate to this open cover, by compactness of its simplices
and a Lebesgue number for each pulled-back cover.  The subdivision
homotopy gives the same class in the full chain complex.  Applying
this argument to a bounding chain proves injectivity as well;
the homotopies preserve a chain already lying in one open set.
Thus the inclusion of these small chains induces a homology
isomorphism.

Every suspension of a nonempty space is path connected: a point
can be joined to the positive pole, and the negative pole can be
joined to it using any suspension segment.  This also supplies
the degree-zero calculation; the negative degrees use the
augmented convention.  The long exact sequence of
\((N,N\setminus\{p\})\), the deformation \(D_u\), and the \(k\)
suspension connections now give
\[
 H_i(N,N\setminus\{p\})
 \cong\widetilde H_{i-1}(J)
 \cong\widetilde H_{i-k-1}(L).
\]
Excision identifies the left group with the ambient local homology.

For \(L=\varnothing\), the simplex is maximal and the local model
is an open \(k\)-ball.  Its puncture retracts radially onto
\(S^{k-1}\) when \(k\geq1\); for \(k=0\) the local pair is a
point and the empty set.  This proves the same formula with
\(\widetilde H_{-1}(\varnothing)=\mathbb Z\).

At an interior point of a topological \(q\)-manifold without
boundary, a chart and the same punctured-ball calculation give
local homology \(\mathbb Z\) in degree \(q\), and zero in all other
degrees.  Two consequences will be used.  First, a finite complex
homeomorphic to \(S^q\) is pure of dimension \(q\): at an interior
point of a maximal \(k\)-simplex the local model is an open
\(k\)-ball, so the two local calculations force \(k=q\).
Second, a \((q-1)\)-simplex in such a complex, for \(q\geq1\),
is in exactly two \(q\)-simplices.  Its link is a nonempty
finite set of \(t\) points, and the local formula in degree \(q\)
gives
\[
 \mathbb Z\cong\widetilde H_0(\{1,\ldots,t\})
 \cong\mathbb Z^{t-1}.
\]
Consequently \(t=2\).

\subsection{The rank and the two-element intervals}
\label{q14cells:sec:rank-and-diamonds}

The local homology at a maximal simplex determines its dimension.
At a codimension-one simplex the same calculation counts its cofaces.
These two facts supply the rank and the two intermediate elements in a
rank-two interval; no rank is inserted as an extra hypothesis.

Suppose every \(|\Delta P_{<x}|\) is a sphere.
Define
\[
 r(x)=\max\{m:x_0<x_1<\cdots<x_m=x\}.
\]
The maximum exists because the principal ideal is finite.
For a minimal element it is zero.  For a nonminimal \(x\), write
\(|\Delta P_{<x}|\cong S^{d-1}\).  Purity from the local calculation
says that every maximal chain in \(P_{<x}\) has \(d\) elements.
Thus \(r(x)=d\), and every maximal chain in \(P_{\leq x}\) has
\(d+1\) elements.

For a cover \(y\lessdot x\), a maximal chain in \(P_{\leq y}\)
is maximal in \(P_{<x}\).  No element can be inserted below its
minimal member or between its successive members, and the cover
prevents an extension above \(y\) inside \(P_{<x}\).  Its length
therefore gives \(r(y)=r(x)-1\).  Saturated chains in finite
intervals show that every strict comparison increases rank.
A rank function zero on minimal elements is consequently forced
along every saturated chain from a minimal element, proving
uniqueness.

For \(r(x)=1\), the lower order complex is \(S^0\); its purity
makes it a zero-dimensional complex with exactly two vertices.
Thus \(x\) covers exactly two rank-zero elements.

Now let \(z<x\) with \(r(x)-r(z)=2\), and put \(r(x)=d\).
A saturated chain from a minimal element to \(z\) has ranks
\(0,\ldots,d-2\) and defines a \((d-2)\)-simplex \(\sigma\)
in \(\Delta P_{<x}\cong S^{d-1}\).
A vertex in its link cannot occur below the minimal member
or between consecutive members of the chain.  It must therefore
lie strictly between \(z\) and \(x\).  Every such element has rank
\(d-1\); these elements are pairwise incomparable.  The link is
exactly the discrete set
\[
 \{y:z\lessdot y\lessdot x\}.
\]
The local calculation makes its cardinality two.  This proves
all the rank assertions used in the recognition criterion.

\subsection{The cone realization and its inverse face map}
\label{q14cells:sec:cone-realization}

We use Bj\"orner's construction: coning the lower sphere supplies a
closed ball whose interior consists of chains with a fixed maximum
\cite[Proposition 3.1, p.~11]{Q14CellsBjorner1984}. The point requiring care for
infinitely many cells is the weak topology; testing on each finite
closed cell gives exactly the original simplicial weak topology.

Put \(Y=|\Delta P|\).  For each \(x\), let
\[
 B_x=|\Delta P_{<x}|,\qquad
 C_x=|\Delta P_{\leq x}|.
\]
These are finite subcomplexes.  A subcomplex of a weak simplicial
realization is closed, since its intersection with a simplex
is a finite union of faces.  Its subspace topology is its own
weak topology: a set closed on all its simplices has closed
intersection with the finitely many relevant faces of any
simplex of the larger complex.  It is therefore closed in
the larger realization as well.

The cone description of \(C_x\) is
\[
 (1-t)[x]+t b,\qquad b\in B_x,\quad 0\leq t\leq1,
\]
with all representatives at \(t=0\) identified.
For \(d=r(x)\geq1\), choose a homeomorphism
\(a_x:S^{d-1}\to B_x\) and define
\[
 \Phi_x:D^d\longrightarrow C_x,\qquad
 \Phi_x(0)=[x],\qquad
 \Phi_x(tu)=(1-t)[x]+t\,a_x(u)\quad(0<t\leq1).
\]
At a point different from \([x]\), let \(\lambda_x\) be its
coordinate at \(x\), put \(t=1-\lambda_x\), and divide every
other barycentric coordinate by \(t\).  This gives \(b\in B_x\).
The inverse is \(t\,a_x^{-1}(b)\); the apex goes to zero.
Each composition recovers \(t\) and the normalized boundary
coordinate.  The forward cone map is continuous, and the
norm of the inverse is \(t\), proving its continuity at the
apex.  Equivalently the continuous bijection has compact
domain and Hausdorff finite-complex target.  It maps the
sphere exactly onto \(B_x\).  In rank zero \(C_x\) is a point.

Define
\[
 e_x=C_x\setminus B_x.
\]
It is an open ball under \(\Phi_x\).
A point of \(Y\) has a unique largest vertex \(x\) in its finite
support chain; its coefficient at \(x\) is positive.  It lies
in exactly \(e_x\).  Hence
\[
 Y=\coprod_{x\in P}e_x,\qquad
 C_x=\coprod_{y\leq x}e_y,\qquad
 B_x=\coprod_{y<x}e_y.
\]
The last two unions are finite.  Each coordinate function is
continuous on every simplex and therefore continuous in the
weak topology.  Coordinates separate points, so \(Y\) is
Hausdorff.  The subcomplex \(C_x\) is closed, and \(e_x\) is
dense in it by the ball description.  Consequently
\(\overline{e_x}=C_x\), proving closure finiteness.

The cell closures give precisely the weak topology.
A subset \(A\subseteq Y\) with closed intersections \(A\cap C_x\)
has closed intersection with any simplex: that simplex has
a largest vertex \(x\) and is contained in \(C_x\).
Thus \(A\) is closed in \(Y\).  The reverse implication follows
by restriction.

Let
\[
 Y^d=\coprod_{r(x)\leq d}e_x.
\]
The ranks at most \(d\) form a downward closed subposet, so
\(Y^d\) is a simplicial subcomplex with the indicated weak
topology.  For rank \(d\), \(\Phi_x\) sends its boundary to
\(Y^{d-1}\).  The resulting map
\[
 Y^{d-1}\amalg\coprod_{r(x)=d}D^d\longrightarrow Y^d
\]
is a quotient map.  A set has closed inverse image exactly
when it is closed on the old skeleton and on each rank-\(d\)
closed ball; this is exactly the test on all cell closures
in \(Y^d\).  These are the CW attachments.
A set is closed in \(Y\) exactly when its intersections with
all \(Y^d\) are closed, by the same cell-closure test.
Thus the construction works for arbitrary cell cardinality
and unbounded finite ranks.  Every characteristic map is
embedded, so the resulting CW complex is regular.

The face-order map is
\[
 \beta:P\longrightarrow\operatorname{Face}(Y),\qquad
 x\longmapsto e_x.
\]
It is bijective by the partition.  For \(y\leq x\),
\(e_y\subseteq C_x\).  Conversely, \(e_y\subseteq C_x\)
puts its vertex \([y]\) in \(\Delta P_{\leq x}\), forcing
\(y\leq x\).  This proves order preservation and reflection.
The inverse assigns to an open cell the common largest
support vertex of its points.

\subsection{Recovering an existing regular CW complex}
\label{q14cells:sec:inverse-realization}

Compactness makes each characteristic image meet only finitely many
cells, while regularity permits extension of a boundary homeomorphism
radially across its ball. We use Hatcher's compactness and characteristic-map
arguments from expanded Appendix~A, Propositions A.1--A.2, and Bj\"orner's
inverse construction at Proposition~3.1. The frontier argument uses
invariance of domain, Hatcher's Theorem~2B.3, p.~172.

We now prove the frontier and reconstruction facts for a
regular CW complex \(X\), including the infinite case.

First, a compact subset of a CW complex meets only finitely
many open cells.  Otherwise choose one point in each of
infinitely many distinct cells and call the resulting set
\(A\).  Closure finiteness says that each closed cell meets
only finitely many points of \(A\).  Every subset of \(A\)
therefore has closed intersection with every closed cell,
and is closed in \(X\) by the weak topology.  Thus \(A\) is
closed and discrete, including as a subspace of the given
compact subset.  It would be an infinite compact discrete
space, contrary to its open cover by singletons.

The compact subset is contained in a finite subcomplex.
Start with the finitely many cells it meets and add every
cell met by their closures.  Boundaries lie in lower
skeleta; closure finiteness and induction down from the
largest of the finitely many initial dimensions make this
a finite process.

We establish the frontier property and the cellwise
homeomorphism simultaneously by dimension.  Vertices
present no difficulty.  An embedded closed one-cell has
an embedded two-point boundary in the zero-skeleton.
Suppose the assertions have been proved through dimension
\(d-1\), and let \(d\geq2\).
The boundary of an embedded \(d\)-cell has image
\(B\cong S^{d-1}\), contained by compactness in a finite
subcomplex \(T\subseteq X^{d-1}\).

For an open \((d-1)\)-cell \(e\), \(B\cap e\) is closed
in \(e\), because \(B\) is compact and \(X\) is Hausdorff.
The cell \(e\) is open in the \((d-1)\)-skeleton.
Its inverse image in the boundary sphere is open.
Invariance of domain, applied in its manifold charts and
a chart \(e\cong\mathbb R^{d-1}\), makes \(B\cap e\)
open in \(e\) as well.  Since \(e\) is connected, this
intersection is empty or all of \(e\).

The selected \((d-1)\)-cells are dense in \(B\).
A nonempty relatively open part of \(B\) away from their
closure would be contained in \(T^{d-2}\).
By the induction hypothesis this finite subcomplex has
a finite simplicial realization of dimension at most
\(d-2\).  An open \((d-1)\)-ball cannot embed in such
a realization.  Indeed, inverse images of the finitely
many closed simplices give a finite closed cover of that
ball; one member has nonempty interior, since finitely
many closed sets with empty interior cannot cover an
open set.  On a nonempty open subset, the proposed
embedding would then take values in a simplex of
dimension at most \(d-2\).  Compose with a linear
embedding of that simplex's affine span into
\(\mathbb R^{d-1}\).  Invariance of domain would make
the image open in \(\mathbb R^{d-1}\), although it is
contained in a proper affine subspace.  This is a
contradiction.

There are only finitely many selected cells, and their
closures lie in \(B\).  Their union is closed and,
by density, equals \(B\).  The induction hypothesis
makes each such closure a finite subcomplex.
Thus \(B\) is a finite subcomplex, pure in dimension
\(d-1\).  This proves the frontier assertion at this
stage and shows that the face order is graded by
cell dimension.

Here are the simultaneous homeomorphism and inverse.
Suppose a cell-preserving homeomorphism has already
been defined from the order realization of the lower
skeleton onto \(X^{d-1}\).  Its restriction gives
\[
 H_B:|\Delta\operatorname{Face}(B)|\longrightarrow B.
\]
Choose a characteristic homeomorphism
\(\psi_x:D^d\to\overline e_x\).
On the cone of the lower face interval define
\[
 H_x((1-t)[x]+t b)
   =\psi_x\!\left(t\,\psi_x^{-1}(H_B(b))\right).
\]
At \(t=0\) this has value \(\psi_x(0)\).
The point \(\psi_x^{-1}(H_B(b))\) lies on the unit
sphere.  The formula is therefore a cone
homeomorphism, agreeing with \(H_B\) at \(t=1\).

For \(z\ne\psi_x(0)\), its inverse is obtained from
\[
 t=\|\psi_x^{-1}(z)\|,\qquad
 b=H_B^{-1}\!\left(
      \psi_x\!\left(\frac{\psi_x^{-1}(z)}{t}\right)
    \right)
\]
by returning \((1-t)[x]+t b\); the center returns
the apex.  Substitution proves both inverse
compositions.  All boundary restrictions equal
the lower maps already defined.  The maps and
inverses consequently glue across the finite
cell closures.

The weak topologies on source and target are tested
on those closures, so the glued maps are continuous
on every skeleton and on the full union.  This gives
a cell-preserving homeomorphism with explicit inverse
\[
 H:|\Delta\operatorname{Face}(X)|\longrightarrow X.
\]
The construction supplies the finite triangulations
used in the next induction step, so the frontier
argument and the reconstruction are simultaneous,
without circular use of a triangulation of the
current boundary.  In particular,
\[
 |\Delta\operatorname{Face}(\partial\overline e_x)|
   \ \cong\ \partial\overline e_x
   \ \cong\ S^{d-1}.
\]
For a vertex both boundary spaces are empty.
Under a face-order identification with \(P\),
the poset on the left is exactly \(P_{<x}\).
This proves the sphere condition for every existing
regular CW realization.

\subsection{Integral cellular cycles on a boundary sphere}
\label{q14cells:sec:primitive-cycles}

Hatcher's relative-cell calculation identifies the cellular groups with
free groups on the cells \cite[Lemma 2.34 and Theorem 2.35, pp.~137--140]{Q14CellsHatcher2002}.
For the sign problem we need the integral coefficient of a fundamental
sphere class at each top cell: restriction to a puncture makes that
coefficient a unit. The absence of higher cells then identifies the
whole top-cycle kernel with one primitive copy of \(\mathbb Z\).

For an oriented regular \(j\)-cell, its generator is an element of
\(H_j(\overline e,\partial\overline e)\cong\mathbb Z\).
For a CW complex \(W\), put \(W^{-1}=\varnothing\) and
\[
 C_j(W)=H_j(W^j,W^{j-1}).
\]
We recall the relative computation, specifying where excision is
used.  First let \(W\) be finite and \(j\geq1\).  In each
characteristic \(j\)-ball take the collar of radii \(r>1/2\).
Together with \(A=W^{j-1}\), these collars give an open neighborhood
\(N\subseteq W^j\).  The formula
\(r\mapsto(1-u)r+u\), fixing \(A\), strongly retracts \(N\) onto
\(A\); the maps agree on the attached boundary spheres.
The map of pairs
\((W^j,A)\to(W^j,N)\) induces a homology isomorphism by their
long exact sequences and this retraction.

There is also an explicit inverse on relative classes.
For the retraction \(r:N\to A\), let \(P\) be the singular
prism operator of its homotopy, so
\(\partial P+P\partial=r_\#-\mathrm{id}\).
A relative cycle \(c\) for \((W^j,N)\), with
\(s=\partial c\) in \(N\), is sent to \(c+P(s)\).
Its boundary is \(r_\#s\), which lies in \(A\).
The difference \(P(s)\) is supported in \(N\), so the
forward composition preserves the relative class.
For a cycle already relative to \(A\), the correcting
prism is supported in \(A\), proving the other composition.

Since \(A\) is closed and contained in the open set \(N\),
excision removes \(A\) from the latter pair.  The resulting
pair is the disjoint union, over the open \(j\)-cells,
of an open ball and its outer collar.  Each collar
retracts radially onto a sphere of radius \(3/4\).
The relative ball calculation therefore gives zero
outside degree \(j\), and one copy of \(\mathbb Z\)
in degree \(j\) for each cell.  The inclusion of an
oriented closed-cell pair sends its generator to the
generator of its own summand, with zero coordinates
in the other summands.  Thus \(C_j(W)\) is the free
abelian group on the oriented \(j\)-cells.  For \(j=0\)
the same assertion follows directly from the discrete
zero-skeleton.

For an infinite CW complex, every finite singular
chain has compact support and is contained in a finite
subcomplex by the compactness argument above.
Cycles, boundaries, and any chains witnessing their
equality are consequently detected in finite
subcomplexes.  Passing to their union gives the same
relative computation with a direct sum of the cell
groups.  All chains used below have finite support.

The cellular differential is the composite
\[
 \begin{aligned}
 \partial:H_j(W^j,W^{j-1})
 &\longrightarrow H_{j-1}(W^{j-1})\\
 &\longrightarrow H_{j-1}(W^{j-1},W^{j-2}).
 \end{aligned}
\]
Exactness makes the next connecting map vanish on the image of
\(H_{j-1}(W^{j-1})\).  This proves
\(\partial^2=0\) directly.  The relative groups just
computed and the long exact sequences also show,
by induction on the dimension, that a finite
\(s\)-dimensional CW complex has no homology in
degrees greater than \(s\).

Let now \(B\) be a finite regular CW complex
homeomorphic to \(S^q\), \(q\geq1\).
Its cell dimension is \(q\), by the frontier
and local dimension calculations.  The exact
sequence of \((B,B^{q-1})\) injects \(H_q(B)\)
into \(C_q(B)\), because
\(H_q(B^{q-1})=0\).  The map
\[
 H_{q-1}(B^{q-1})
 \longrightarrow H_{q-1}(B^{q-1},B^{q-2})
\]
is injective because \(H_{q-1}(B^{q-2})=0\);
for \(q=1\) its source and target are the
same zero-dimensional homology group.
Exactness consequently gives the whole kernel
\[
 \ker\bigl(\partial:C_q(B)\to C_{q-1}(B)\bigr)
   =\operatorname{im}\bigl(H_q(B)\to C_q(B)\bigr)
   \cong\mathbb Z.
\]

Every generator of this kernel has coefficient
\(1\) or \(-1\) at every top cell.  Choose for
such a cell \(e\) the center \(p\) of a
characteristic ball.  The punctured sphere
\(B\setminus\{p\}\cong\mathbb R^q\) and its
relative exact sequence give an isomorphism
\[
 H_q(B)\longrightarrow H_q(B,B\setminus\{p\}).
\]
The latter group is the local orientation group.
The generator of
\(H_q(\overline e,\partial\overline e)\)
maps to a generator of it: the punctured
ball retracts radially onto its boundary, so
the map from the ball-boundary pair to the
ball-puncture pair is an isomorphism, and
excision gives the ambient local group.
Generators of the other top cells map to zero
because their closed cells avoid \(p\).
The projection of a global fundamental
generator to this local group thus reads
off a coefficient \(1\) or \(-1\).
Repeating this at every top cell proves
the coefficient assertion.

For a regular \(d\)-cell \(x\), the connecting map is
\[
 H_d(\overline e_x,\partial\overline e_x)
 \longrightarrow
 \widetilde H_{d-1}(\partial\overline e_x).
\]
It is an isomorphism because the closed cell is
a ball.  For \(d\geq2\), its image is a fundamental
class of the boundary sphere, whose coefficients
at every facet are therefore \(1\) or \(-1\).
These are the cellular incidence coefficients:
naturality of the connecting map and projection
to the relative groups of the facets identify
them with the differential above.
An absent face contributes zero.

For \(d=1\), the target is
\[
 \widetilde H_0(\{v_0,v_1\})
 =\ker\bigl(\mathbb Z[v_0]\oplus\mathbb Z[v_1]
             \longrightarrow\mathbb Z\bigr)
 =\mathbb Z([v_1]-[v_0]).
\]
The augmentation sends each positive vertex
generator to \(1\).  Thus an oriented interval
has opposite endpoint coefficients.  Reversing
its orientation changes both signs.

\subsection{Clark--Tchernev's cellular and poset chain comparison}
\label{q14cells:sec:clark-tchernev-comparison}

The relative-cell and boundary maps just used are the chain-comparison
method of Clark and Tchernev, Theorem~1.6 and Lemma~1.9
\cite[pp.~6--10]{Q14CellsClarkTchernev2013}. We give the exact comparison,
including the coefficient map and orientation convention. Their stated
scope is a nonempty finite-dimensional regular CW complex with
coefficients in a field \(k\). The construction here has already supplied
integral cell generators, and it applies to that scope after extending
coefficients.

Let \(X\) be the cone realization and let \(\widehat P=P\amalg\{0\}\).
The rank used by Clark--Tchernev is
\(\operatorname{rk}(\alpha)=r(\alpha)+1\). Put
\[
 D_\alpha=\Delta(P_{\leq\alpha}),\qquad
 \Delta_\alpha=\Delta(P_{<\alpha}),\qquad
 {\cal D}_{i+1}=
 \bigoplus_{\operatorname{rk}\alpha=i+1}
       \widetilde H_{i-1}(\Delta_\alpha;k)
 \quad(i\geq0),\qquad {\cal D}_0=k.
\]
For the augmented comparison put \(C_{-1}(X;k)=k\), give \(C_0(X;k)\)
the augmentation taking every positive vertex to \(1\), and set
\(T_{-1}=\mathrm{id}_k\). The unaugmented comparison consists of the
same maps in degrees \(i\geq0\), with those two augmentation terms
deleted and both degree-zero outgoing differentials set to zero.
Here \(D_\alpha=\alpha*\Delta_\alpha\) is the cone, and all homology
groups of simplicial complexes are identified with those of their weak
realizations by the simplex maps. The relative-cell decomposition above,
with the characteristic homeomorphisms and their inverses, gives
\[
 \begin{aligned}
 T_i:k\otimes_{\mathbb Z} C_i(X;\mathbb Z)
 &\longrightarrow
   \bigoplus_{\operatorname{rk}\alpha=i+1}
       H_i(D_\alpha,\Delta_\alpha;k)\\
 &\xrightarrow{\ \bigoplus\partial_\alpha\ }
   {\cal D}_{i+1}.
 \end{aligned}
\]
The first arrow sends the coefficient of an oriented cell to the same
coefficient of its relative cone generator. Its inverse sums those
oriented-cell coordinates. This specifies an isomorphism between the
displayed \(k\)-vector spaces; the coefficient extension
\(\mathbb Z\to k\) itself is the usual ring map.

The inverse of the second arrow also has a chain formula. For a reduced
\((i-1)\)-cycle \(z\) in \(\Delta_\alpha\), take the relative class
\([\alpha*z]\), with the apex written first. On augmented simplicial
chains,
\[
 \partial(\alpha*z)=z-\alpha*(\partial z).
\]
Thus \(\partial_\alpha[\alpha*z]=[z]\). Replacing \(z\) by
\(z+\partial u\) changes the cone by
\(\alpha*\partial u=u-\partial(\alpha*u)\), which is zero in relative
homology. Conversely, for a relative cycle \(w\), its boundary lies in
\(\Delta_\alpha\), and
\[
 w-\alpha*(\partial w)=\partial(\alpha*w).
\]
This proves the other composition. When \(i=0\), the lower complex is
empty, its augmented degree \(-1\) generator cones to the vertex, and
the same formulas give the inverse.

Clark--Tchernev order each simplex by increasing face rank, placing
\(\alpha\) last. Moving the apex past the \(i\) vertices of a simplex
in \(z\) gives the exact convention change
\[
 \alpha*z=(-1)^i z*\alpha.
\]
Reversing this move multiplies by the same sign, so its two
compositions are identities. In the increasing-rank convention the
inverse cone class is therefore \([(-1)^i z*\alpha]\).

We also verify the differential comparison used in their Lemma~1.9.
Take \(i\geq1\) and a top cycle \(z\) in \(\Delta_\alpha\), where
\(\operatorname{rk}\alpha=i+1\). Partition its simplices by their
largest vertex:
\[
 z=\sum_{\beta\lessdot\alpha}z_\beta,\qquad
 z_\beta=\beta*u_\beta .
\]
Every top simplex has such a largest vertex, by the rank and purity
already proved. The terms of \(\partial z\) still containing \(\beta\)
can only come from \(\partial z_\beta\). Their vanishing gives
\(\partial u_\beta=0\), including the augmented case \(i=1\).
Consequently
\[
 \partial z_\beta=u_\beta,\qquad
 \sum_{\beta\lessdot\alpha}u_\beta=0.
\]
Projection of \(z\) to the relative group of the cell \(\beta\) is
\([z_\beta]\); its relative connecting map sends this to
\([u_\beta]\in\widetilde H_{i-2}(\Delta_\beta;k)\).
The Mayer--Vietoris component in Clark--Tchernev is the same map:
split \(z=z_\beta+(z-z_\beta)\), and take the boundary of the first
part in the intersection of the two subcomplexes. The equation
\(\partial z_\beta=-\partial(z-z_\beta)\) places that boundary in
the intersection, and its image in \(\Delta_\beta\) is \(u_\beta\).
Thus both routes around the cellular/poset comparison square have
\(\beta\)-coordinate \([u_\beta]\). For degree zero both routes are
the augmentation taking the positive vertex generator to \(1\).
This proves that the maps \(T_i\), with the shift from degree \(i\)
to degree \(i+1\), commute with the differentials. The cone and cell
coordinate inverses above are their chain-complex inverses.

Finally, every chain used here has finite support. Any finite set of
cells lies in the finite closed subcomplex obtained by taking their
finite closures. The formulas and their inverses on two such
subcomplexes coincide on their intersection, since they use the same
cell coefficients, maximum vertices and cone operators. Their union
therefore gives both inverse maps for complexes of unbounded finite
cell dimension as well. The integral primitive-cycle argument preceding
this comparison supplies the unit coefficients before extension to
\(k\); the displayed inverse of \(T_i\) takes values in
\(k\otimes C_i(X;\mathbb Z)\).

\subsection{Proof of the signed recognition criterion}
\label{q14cells:sec:recognition-proof}

The primitive-cycle argument above is the decisive sufficiency step.
Once the boundary cells have been oriented, the prescribed facet chain
is a top cycle with unit coefficients, so it is one of the two boundary
generators of the new ball. Orienting that ball realizes all of its
prescribed signs simultaneously.

\begin{proof}
For \(P=\varnothing\), the empty complex realizes
the data and all the conditions are vacuous.
Assume henceforth that \(P\) is nonempty.

First suppose an oriented regular CW realization
is given.  Label its cells by \(P\) using the
specified face-order isomorphism.  The cellwise
homeomorphism constructed above identifies
\(|\Delta P_{<x}|\) with the boundary sphere
of the closed cell \(x\).  The resulting rank
is its dimension, and the rank calculation
gives the two intermediate elements of every
rank-two interval.

For \(r(x)-r(z)=2\), the coefficient of \(z\)
in the cellular chain \(\partial^2[x]\) is
\[
 \epsilon(z,y_1)\epsilon(y_1,x)
 +\epsilon(z,y_2)\epsilon(y_2,x).
\]
All other possible intermediate cells have
zero contribution to this coefficient.
The differential squares to zero, so the
displayed sum vanishes.  Each summand is a
sign, and therefore the products are opposite.
The interval calculation gives the required
opposite endpoint signs with the fixed
positive vertex generators.  This proves
necessity of all three conditions.

Conversely, suppose the conditions hold.
Use the regular cone realization \(Y\)
constructed above and orient its cells by
increasing rank.  Give each vertex its
positive orientation.
For a rank-one cell \(e\), form
\[
 c_e=\epsilon(v_0,e)[v_0]
        +\epsilon(v_1,e)[v_1].
\]
The endpoint condition makes this one of the
two generators of the reduced zero-dimensional
group of its boundary.  The connecting
isomorphism of its ball pair gives the
unique orientation with boundary \(c_e\).

Let \(x\) have rank \(d\geq2\), and suppose
all lower-rank cells have already been
oriented with the prescribed incidences.
Its boundary \(B_x\) is a finite regular
CW complex homeomorphic to \(S^{d-1}\);
its top cells are exactly the covers
\(y\lessdot x\).  Put
\[
 c_x=\sum_{y\lessdot x}\epsilon(y,x)[y]
       \in C_{d-1}(B_x).
\]
At a cell \(z\) of rank \(d-2\), its
boundary coefficient is
\[
 (\partial c_x)_z
   =\sum_{z\lessdot y\lessdot x}
         \epsilon(z,y)\epsilon(y,x)=0,
\]
using the lower-rank orientations and the
two-term diamond condition.  Hence \(c_x\)
belongs to the entire top-cycle kernel
of the boundary sphere.

That kernel is generated by a fundamental
chain \(u\) having coefficients \(1\) or
\(-1\) at every facet.  Write \(c_x=n u\).
The boundary has a top cell; comparison of
its coefficient, which in \(c_x\) is also
\(1\) or \(-1\), gives \(n=1\) or \(n=-1\).
Thus \(c_x\) is a fundamental generator,
and the connecting isomorphism of the
ball pair gives the unique orientation
of \(x\) with this boundary class.
Naturality identifies every incidence
coefficient with its prescribed value.

This step changes no previously chosen
orientation or boundary differential.
All cells of rank \(d\) can consequently
be treated at once.  Every element of
\(P\) has finite rank, so the induction
orients all cells, without a bound on
the number of cells or their ranks.
The resulting signed face poset is the
given one under \(\beta\).  This proves
sufficiency.
\end{proof}

\subsection{All graph cycles and the inverse constructions}
\label{q14cells:sec:cycle-and-orientation-inverses}

Changing a generator of an integral relative cell group changes it by
one sign. The quotient of two incidence systems therefore records one
sign at each end of a cover. This is the cellular form of Chandler's
sign-change isomorphism \cite[Theorem 6.6, p.~22]{Q14CellsChandler2019}; the next
subsection gives a second, chain-product construction of the same signs.

Fix reference orientations of the cone realization,
positive at vertices, and write \(\eta(y,x)\)
for their cover incidences.  Relative to them,
any other choice is given by signs
\(\sigma_x\in\{1,-1\}\), with \(\sigma_v=1\)
at vertices.  The boundary of the upper
generator is multiplied by \(\sigma_x\);
expressing the lower generator in its new
basis multiplies its coefficient by
\(\sigma_y^{-1}=\sigma_y\).  Therefore
\[
 \epsilon(y,x)=\sigma_y\sigma_x\eta(y,x),
 \qquad
 \rho(y,x)=\frac{\epsilon(y,x)}{\eta(y,x)}
          =\sigma_y\sigma_x.
\]
For the orientations constructed in the
preceding proof this identity holds on
every cover, simultaneously.

Give an undirected cover edge the same
ratio in either direction.  On every
finite closed walk \(x_0,x_1,\ldots,x_N=x_0\),
including repetitions of edges and vertices,
\[
 \prod_{i=0}^{N-1}\rho(x_i,x_{i+1})
 =\prod_{i=0}^{N-1}\sigma_{x_i}\sigma_{x_{i+1}}
 =1.
\]
Every occurrence contributes its two
adjacent factors.  Thus all graph cycles
are accounted for, including the finite
closed walks into which an integral
graph cycle of finite support decomposes.

The inverse formula for the orientation
sign is equally explicit.  Along any
saturated chain \(v=x_0\lessdot\cdots
\lessdot x_m=x\) from a vertex,
\[
 \sigma_x=\prod_{i=0}^{m-1}\rho(x_i,x_{i+1}).
\]
Such a chain exists by finiteness of the
principal ideal.  The preceding factorization
telescopes to \(\sigma_v\sigma_x=\sigma_x\),
so every choice of chain and of starting
vertex gives the same value.

These formulas prove uniqueness with
positive vertices.  Two orientation
systems with the same incidences have
relative signs \(\tau_v=1\) at vertices
and \(\tau_y\tau_x=1\) on each cover.
A saturated chain from a vertex then
forces \(\tau_x=1\) for every cell.
Equivalently, the connecting isomorphism
determines each orientation inductively.

Let \(I\) send a system of cell orientations
to its incidence signs, and let \(J\) be
the rank-by-rank construction from the
criterion.  Its boundary prescriptions
give \(I J(\epsilon)=\epsilon\).
Uniqueness gives \(J I(o)=o\) for every
orientation system with positive vertices.
Thus these are inverse maps between those
orientations on the fixed realization
and the sign systems satisfying the
criterion.

Starting instead with an oriented regular
CW complex \(X\), the explicit
homeomorphism \(H\) from its face-order
realization preserves every cell label.
Pulling its orientations back through
the maps of closed-cell pairs gives the
same incidence signs: the maps of pairs
commute with connecting homomorphisms
and with the projections to facet
groups.  At vertices the point class
maps to the point class.
The uniqueness just proved identifies
these pullbacks with \(J\) applied to
the given signs.  Hence \(H\) and its
cellwise inverse preserve the oriented
generators as well as the face order.

In the other direction, \(\beta\) and
its support-maximum inverse recover
the original poset from the cone
realization, and the boundary construction
recovers each original cover sign.
These are the stated inverse constructions,
including the signs and the infinite
weak topology.

\subsection{Balanced colorings and the normalized chain-product inverse}
\label{q14cells:sec:normalized-signs}

Chandler's central-coloring method gives a second construction of the orientation multipliers.\footnote{Alex Chandler, \emph{Thin Posets, CW Posets, and Categorification}, arXiv:1911.05600v2, 6 December 2019, Definition 4.6, p.~11; Lemmas 4.14--4.15, p.~13; Definition 4.20 and Proposition 4.22, pp.~14--15; Corollary 4.25, p.~15; Theorem 6.6 and its proof, p.~22. His standing convention on p.~3 is that posets are finite. The proof here gives the finite-principal-ideal passage explicitly.} We use products along chains to identify the normalized grading, and prove the required chain connectivity directly from the lower spheres. Thus every value has a finite domain of computation, even when the entire poset is infinite.

Write \(\widehat P=P\amalg\{0\}\), with \(0\) below every element, and extend a cover-sign system by
\[
 \widehat\epsilon(y,x)=\epsilon(y,x)\quad(y,x\in P),
 \qquad \widehat\epsilon(0,v)=1\quad(r(v)=0).
\]
A balanced coloring has product \(-1\) on the four edges of each diamond. In a diamond lying in \(P\), this condition is equivalent to the two length-two products being opposite: multiplication by either of these signs is its own inverse. A diamond using \(0\) has the form \([0,e]=\{0,v_0,v_1,e\}\); its product is \(\epsilon(v_0,e)\epsilon(v_1,e)\), so balancedness is exactly the endpoint equation. Consequently extension and restriction are inverse bijections between the sign systems in Proposition~\ref{q14cells:prop:signed-recognition} and balanced colorings on \(\widehat P\) whose bottom-cover signs all equal \(+1\). This is an equality of specified sign-data spaces, with no change to the face order on \(P\).

\begin{proposition}[Normalized sign changes]
\label{q14cells:prop:normalized-sign-changes}
Fix the cone realization and positive vertex orientations, with reference incidences \(\eta\). Let \(\mathcal I(P)\) be the set of all functions from the cover pairs of \(P\) to \(\{1,-1\}\) satisfying the diamond and endpoint equations. Let
\[
 \mathcal G=\{\sigma:P\to\{1,-1\}:\sigma_v=1\text{ for every vertex }v\}.
\]
The map
\[
 \mathcal G\longrightarrow\mathcal I(P),\qquad
 \sigma\longmapsto\bigl((y,x)\mapsto\sigma_y\sigma_x\eta(y,x)\bigr)
\]
is a bijection onto the systems satisfying the diamond and endpoint equations. Its inverse, for \(\rho=\epsilon/\eta\), is
\[
 \sigma_x=\prod_{i=0}^{m-1}\widehat\rho(x_i,x_{i+1}),
 \qquad 0=x_0\lessdot x_1\lessdot\cdots\lessdot x_m=x,
 \qquad\widehat\rho(0,v)=1.
\]
The result is independent of the chosen saturated chain. All finite closed walks in the cover graph of \(P\) have \(\rho\)-product \(+1\).
\end{proposition}
\sourcecredit{The normalized balanced-coloring method is \citet{Q14CellsChandler2019}; the spherical face-poset input is \citet[Proposition~3.1]{Q14CellsBjorner1984}.}

\begin{proof}
We give the chain argument, with the preceding top-cycle calculation as its topological input. The product \(\widehat\rho=\widehat\epsilon\widehat\eta\) has product \(+1\) on every diamond. The product along a saturated chain therefore stays fixed when the chain is changed across one diamond.

For \(x\) of cell rank \(d\ge2\), the saturated chains from \(0\) to \(x\), with their endpoints removed, are exactly the maximal simplices of \(\Delta P_{<x}\), a triangulation of \(S^{d-1}\). We verify that any two such simplices are connected by steps across a common codimension-one face. Each codimension-one face has two top cofaces by the local calculation already proved. Take a fundamental simplicial cycle \(u\) of this sphere. The same relative-cell and puncture argument used above shows that each coefficient of \(u\) is \(+1\) or \(-1\), and that the entire top-cycle group is \(\mathbb Zu\). For a component \(A\) of the adjacency graph of top simplices, retain only the terms of \(u\) indexed by \(A\), obtaining \(u_A\). Every codimension-one face has both cofaces in the same component, so their two coefficients still cancel in \(\partial u_A\). Hence \(u_A\) is a top cycle. It is nonzero. The equality \(u_A=nu\) forces every top simplex to lie in \(A\): a coefficient in \(A\) gives \(n=1\), whereas a coefficient outside \(A\) would give \(n=0\). Thus the graph is connected. Removing one vertex from a maximal chain and inserting its other possible completion is exactly a diamond move, because the surrounding two elements differ in rank by two. This proves the required chain connectivity. For \(d=1\), the two chains are related by the single diamond \([0,x]\); for \(d=0\), there is one chain.

It follows that the displayed product defines \(\sigma_x\). On a cover \(y\lessdot x\), append this cover to a chain ending at \(y\). We obtain \(\sigma_x=\sigma_y\rho(y,x)\), and hence \(\rho(y,x)=\sigma_y\sigma_x\). Bottom covers give \(\sigma_v=1\). Substitution recovers \(\epsilon\), so the composition from incidence signs back to incidence signs is the identity. Conversely, for any \(\sigma\in\mathcal G\), the product associated with its image telescopes to \(\sigma_x\); this proves the other composition and injectivity.

Every calculation for \(x\) takes place in the finite interval \([0,x]\). A formula computed in \([0,x]\) and restricted to \([0,y]\), where \(y\le x\), is the same normalized solution on that interval: append no extra choice, and use the same path-product formula. On arbitrary overlaps, equality holds at each common element by this observation. The solutions therefore glue to a function on all of \(P\). Conversely, restricting a global solution gives those finite solutions. This proves both directions of the finite-principal-ideal passage.

Finally, on a finite closed walk \(x_0,\ldots,x_N=x_0\), the product is
\(\prod_i\sigma_{x_i}\sigma_{x_{i+1}}=1\), since each sign occurs twice. The degreewise map from chains in the \(\epsilon\)-basis to chains in the \(\eta\)-basis sends \([x]_\epsilon\) to \(\sigma_x[x]_\eta\), and its inverse has the same formula. The identity \(\epsilon(y,x)\sigma_y=\sigma_x\eta(y,x)\) proves that both maps commute with the differential. This is the explicit specialization of Chandler's normalized sign isomorphism to cellular chains.
\end{proof}

Speyer's answer to Benjamin Steinberg's incidence-algebra question
gives an earlier flag-product construction of orientations from
diamond-balanced weights \cite{Q14CellsSpeyer2015}. We use the comparison on
the following exact shared domain. Let \(L\) be a finite simplicial
triangulation of a closed sphere of dimension at least one, and take
the augmented face order consisting of its nonempty faces, a bottom
\(0\), and a top \(x\). It is the interval \([0,x]\) in the recognition
construction when the boundary cells of \(x\) are the simplices of
\(L\): the map fixes each face and the bottom and sends the adjoined
top to \(x\); its inverse fixes those same labels. The covers and all
their signs are preserved in both directions.

Restrict Speyer's weights to integral signs and fix the bottom-cover
signs to \(+1\). For two balanced systems \(\epsilon,\eta\), the ratio
of their products on a maximal flag is the product of
\(\rho=\epsilon/\eta\) on that flag. Under the sign change
\(\rho(y,z)=\sigma_y\sigma_z\), with \(\sigma_0=1\), it telescopes to
\(\sigma_x\). Hence the two flag products define fundamental
orientations of \(L\) differing by exactly \(\sigma_x\). A diamond
exchange changes both products by the same minus sign, leaving their
ratio fixed. Conversely, the normalized product in
Proposition~\ref{q14cells:prop:normalized-sign-changes} recovers every
\(\sigma_z\) from a flag ending at \(z\), and its already proved
inverse restores every cover weight. These are the explicit maps
relating Speyer's flag products to the present incidence signs.
The source's discussion of a further regular-CW extension is left
unchecked there; the chain connectivity and integral orientation
arguments above prove the broader statement used here. The
zero-dimensional lower sphere and the empty lower complex were
handled directly in the preceding proof.

\subsection{Recognition of a set of orientation lifts}
\label{q14cells:sec:lift-recognition}

The exact relation to the signed criterion is a choice of coordinates
on each two-element orbit: the map to signs and its inverse below
transport the entire immediate-incidence relation. Thus the geometric
input remains Bj\"orner's recognition and the sign-change input remains
Chandler's normalized grading, with the lift data recovered
in full.

\begin{proposition}[Recognition with free reversal]
\label{q14cells:prop:lift-recognition}
Let \(a:M\to M\) be an involution with no fixed points. Let \(I\subseteq M^2\) be invariant under \((m,n)\mapsto(am,an)\), and let the orbit relation generated by \(I\) give a poset \(P=M/\langle a\rangle\). Distinguished positive lifts at the minimal orbits are fixed. These data are the orientation generators and immediate positive incidences of a regular CW complex, with those positive vertex generators, exactly when the following four requirements hold:
\begin{enumerate}
\item Every principal ideal of \(P\) is finite.
\item The projection of \(I\) is exactly the cover relation of \(P\), and for each cover \(y\lessdot x\) and each lift of \(x\), exactly one lift of \(y\) is incident to it.
\item Every \(|\Delta P_{<x}|\) is \(S^{d(x)-1}\) for an integer \(d(x)\ge0\), allowing the empty sphere.
\item The incidence signs defined by a section, positive on vertices, have opposite products on every rank-two diamond and opposite coefficients at the two endpoints of every edge.
\end{enumerate}
The integer \(d(x)\) is the dimension rank. The statement includes the empty set, arbitrary cell cardinality, unbounded finite dimensions, and CW complexes which are not locally finite.
\end{proposition}
\sourcecredit{The face-poset and sign-change inputs are \citet[Proposition~3.1]{Q14CellsBjorner1984} and \citet{Q14CellsChandler2019}.}

\begin{proof}
The essential point is to recover the entire relation on \(M\) from the signs, not merely its projection. Write \(q:M\to P\) for the orbit map and choose a section \(s:P\to M\), agreeing with the distinguished lifts at vertices. Define
\[
 \Phi:M\longrightarrow P\times\{1,-1\},\qquad
 \Phi(s(x))=(x,1),\quad\Phi(as(x))=(x,-1).
\]
Every orbit has exactly these two elements, so the inverse is
\(\Phi^{-1}(x,1)=s(x)\), \(\Phi^{-1}(x,-1)=as(x)\).
The involution becomes \((x,t)\mapsto(x,-t)\), and the orbit map becomes the first projection.

For a cover \(y\lessdot x\), let \(\epsilon(y,x)=1\) when \(s(y)Is(x)\), and let it be \(-1\) when \(as(y)Is(x)\). The second requirement makes exactly one alternative true. Simultaneous reversal then gives, for all signs \(u,v\),
\[
 \Phi^{-1}(y,u)\,I\,\Phi^{-1}(x,v)
 \quad\Longleftrightarrow\quad
 y\lessdot x\quad\hbox{and}\quad u=\epsilon(y,x)v.
\]
The restriction on projected incidences excludes every other pair. Thus this displayed equality specifies all of \(I\).

Proposition~\ref{q14cells:prop:signed-recognition} gives the cone realization and orientations \(o_x\) with incidence coefficients \(\epsilon(y,x)\). Let \(\mathcal O\) be the disjoint union, over all cells, of the two generators of \(H_{d(x)}(C_x,B_x)\). Define
\[
 \Psi:M\longrightarrow\mathcal O,\qquad
 \Psi\bigl(\Phi^{-1}(x,t)\bigr)=t o_x.
\]
The inverse reads the cell label and then the unique sign of the generator in the basis \(o_x\), and applies \(\Phi^{-1}\). Reversal goes to negation. The coefficient of \(u o_y\) in the boundary of \(v o_x\) is \(uv\epsilon(y,x)\); it equals \(+1\) exactly when \(u=\epsilon(y,x)v\). Hence \(\Psi\) preserves and reflects every immediate incidence and every distinguished vertex lift.

Conversely, an oriented regular CW complex has two generators per relative cell group, exchanged freely by negation. On every cover the incidence coefficient is \(\pm1\), so precisely one lower generator has positive coefficient for a fixed upper generator. Simultaneous reversal preserves that coefficient. The finite-principal, spherical, diamond, and endpoint statements were all proved for this complex above, giving the four requirements. The maps just written recover the data from the realization; recovering the data from actual oriented cells uses their own generators and the inverse \(\Psi^{-1}\). The empty set yields the empty complex. The weak-topology and finite-rank arguments above impose no local-finiteness condition.
\end{proof}

\subsection{Disjunction of oriented lifts}
\label{q14cells:sec:orbit-predicates}

The following algebraic calculation specifies the predicate
used when orientations are forgotten.  Its source comparison uses four manuscript clauses of Grothendieck's oriented magasins and maquettes.\footnote{A.~Grothendieck,
\emph{Vers une g\'eom\'etrie des formes}, chapter VIII,
\emph{Analysis situs (quatri\`eme mouture)}, cote~156-8,
scans~4 and 6, manuscript sheets 3 and 5,
Magor 1(c), 1(d), \(1'\)(c), and the first definition of oriented
maquettes. These four clauses were compared with the Montpellier
facsimile itself, \url{https://grothendieck.umontpellier.fr/156-8.pdf}.
The overwritten or uncertain expressions elsewhere in the axioms are not resolved here.}
In scan~4, Magor 1(c) makes disjunction antireflexive,
Magor 1(d) specifies a fixed-point-free involution,
and Magor \(1'\)(c) makes disjunction stable under
reversal of its first argument.  The word specifying
symmetry in Magor 1(c) is marked deleted.
The first definition of oriented maquettes in scan~6
identifies disjunction with inequality of its objects.
The next proposition uses exactly these four
clauses; it requires no symmetry assumption.

\begin{proposition}[Orbit disjunction and lift inequality]
\label{q14cells:prop:orbit-disjunction}
Let \(M\) be a set with a fixed-point-free involution
\(a\), let \(Q=M/\langle a\rangle\), and let
\(\pi:M\to Q\) be the orbit projection.
Put
\[
 \begin{split}
 \Delta_M&=\{(X,X):X\in M\},\\
 A_a&=\{(X,aX):X\in M\},\\
 R_{\mathrm{lift}}&=\{(X,Y):X\ne Y\},\\
 R_\pi&=\{(X,Y):\pi X\ne\pi Y\}.
 \end{split}
\]
Then the following assertions hold.
\begin{enumerate}
\item For nonempty \(M\), the three requirements
\[
 \neg R(X,X),\qquad
 R(X,Y)\Longrightarrow R(aX,Y),\qquad
 R(X,Y)\Longleftrightarrow X\ne Y
\]
are incompatible.  For empty \(M\) all of them hold
vacuously.
\item There is an exact disjoint decomposition
\[
 R_{\mathrm{lift}}=R_\pi\amalg A_a.
\]
Thus removing \(A_a\) gives \(R_\pi\), and adjoining
\(A_a\) is the inverse operation on these two
relations.  The relation \(R_\pi\) is antireflexive,
symmetric, and invariant under reversal of either
argument separately.
\item For relations \(D\subseteq Q^2\) and
\(R\subseteq M^2\), define
\[
 \begin{split}
 \Pi(D)&=\{(X,Y):(\pi X,\pi Y)\in D\},\\
 \Omega(R)&=\{(\pi X,\pi Y):(X,Y)\in R\}.
 \end{split}
\]
Then
\[
 \Omega\Pi(D)=D,\qquad
 \Pi\Omega(R)=R\cup a_1R\cup a_2R\cup a_1a_2R,
\]
where \(a_1(X,Y)=(aX,Y)\) and \(a_2(X,Y)=(X,aY)\).
Consequently these maps are inverse bijections
between relations on \(Q\) and relations on \(M\)
invariant under the two independent reversals.
In particular, with \(D_Q=\{(q,q'):q\ne q'\}\),
\[
 \Pi(D_Q)=R_\pi,\qquad
 \Omega(R_\pi)=D_Q,\qquad
 \Omega(R_{\mathrm{lift}})=Q^2.
\]
\end{enumerate}
\end{proposition}
\sourcecredit{The oriented predicates being compared are Grothendieck's in \citet[cote~156-8, scans~4--6]{GrothCote156-8}.}

\begin{proof}
For the first assertion, choose \(X\in M\).
The involution is fixed-point-free, so \(X\ne aX\).
Lift inequality gives \(R(X,aX)\).
Reversing its first argument gives \(R(aX,aX)\),
contrary to antireflexivity.
These substitutions use exactly the three
requirements and the fixed-point-free
involution.  With \(M=\varnothing\) there
is no element to which they can be applied,
and all the universally quantified clauses
are true.

Every fiber of \(\pi\) is exactly
\(\{X,aX\}\).  Thus \(\pi X=\pi Y\)
is equivalent to the disjunction \(Y=X\)
or \(Y=aX\).  These alternatives are
disjoint because \(aX\ne X\).
It follows in both directions that
\[
 R_\pi=M^2\setminus(\Delta_M\cup A_a),
 \qquad
 R_{\mathrm{lift}}=M^2\setminus\Delta_M
                  =R_\pi\amalg A_a.
\]
This proves the asserted change and its inverse.
The identity \(\pi a=\pi\) proves invariance
of \(R_\pi\) under either reversal.
Inequality on \(Q\) proves its symmetry
and antireflexivity.

Surjectivity of \(\pi\) gives
\(\Omega\Pi(D)=D\): each pair of orbits
can be lifted, and the definition of
\(\Pi\) tests precisely its membership
in \(D\).  A pair belongs to
\(\Pi\Omega(R)\) exactly when some
pair of \(R\) has its two projections.
Each of its two coordinates is then
either the given coordinate or its
reverse.  These four choices give
\(R\), \(a_1R\), \(a_2R\), and
\(a_1a_2R\), proving the second
identity and the inverse-bijection
assertion.

The formulas for \(D_Q\) follow from
the definitions.  Finally, every pair
of distinct orbits has unequal lifts.
For a repeated orbit, its two opposite
lifts are still unequal.  Hence every
pair of orbits lies in
\(\Omega(R_{\mathrm{lift}})\);
the reverse inclusion in \(Q^2\)
is automatic.  This proves the last
formula, including the empty case.
\end{proof}

The decomposition proves exactly what changes in the
disjunction predicate.  The replacement removes
opposite lifts of the same object, and its inverse
restores exactly those pairs.  The formula
\(\Omega(R_{\mathrm{lift}})=Q^2\) also shows the
effect of merely projecting the original relation:
it retains every diagonal pair of orbits through
their two unequal lifts.  Thus \(R_\pi\) is the
explicitly constructed relation corresponding
to orbit inequality.  This calculation makes
no assertion that this alternative predicate
is a visually verified variant of the manuscript.

\subsection{Orientation generators, incidences, and their inverses}
\label{q14cells:sec:orientation-coordinates}

A choice of one generator in each relative cell group gives coordinates
for both orientations. Keeping the cell label and its coefficient
recovers every generator and every incidence; the formulas below prove
both compositions and identify exactly which ordered pairs are changed
when disjunction is pulled back from the orbit set.

Apply the signed-cell criterion and choose the resulting
orientation \(o_x\in H_{r(x)}(C_x,B_x)\) of each cell,
positive at vertices.  Let
\[
 M=P\times\{1,-1\},\qquad
 a(x,s)=(x,-s),\qquad
 \pi(x,s)=x.
\]
The orbit map has the explicit inverse identification
\[
 \overline\pi:M/\langle a\rangle\longrightarrow P,
 \quad[(x,s)]\longmapsto x,
 \qquad
 j:P\longrightarrow M/\langle a\rangle,
 \quad x\longmapsto[(x,1)].
\]
The compositions are identities: the two signs over
\(x\) belong to the same orbit, while an orbit has
only that cell label.  The projection \(M\to P\)
itself has the two-point fibers just described.

Let \(\mathcal O\) be the disjoint union of the
two orientation generators in each
\(H_{r(x)}(C_x,B_x)\).  The map
\[
 U:M\longrightarrow\mathcal O,\qquad
 (x,s)\longmapsto s o_x
\]
is a bijection.  Its inverse returns the cell
label and the unique coefficient \(s=1\)
or \(-1\) in the basis \(o_x\).
The coefficient is unique because a generator
of an infinite cyclic group is different
from its negative.  These maps intertwine
\(a\) with negation of generators, and
\(\pi\) with forgetting the orientation.

The cellular boundary in the chosen generators is
\[
 \partial o_x=\sum_{y\lessdot x}\epsilon(y,x)o_y.
\]
For a cover \(y\lessdot x\), the coefficient
of the source generator \(s o_y\) in the
boundary of the target generator \(t o_x\)
is
\[
 \frac{t\epsilon(y,x)}s=st\epsilon(y,x).
\]
It equals \(1\) exactly when \(s=\epsilon(y,x)t\).
Thus positive oriented incidence has the
precise coordinate description
\[
 (y,s)\triangleleft(x,t)
 \quad\Longleftrightarrow\quad
 y\lessdot x\ \text{and}\ s=\epsilon(y,x)t.
\]
On arrows the complete parametrization is
\[
 ((y,x),t)\longmapsto
   \bigl((y,\epsilon(y,x)t),(x,t)\bigr).
\]
Its inverse remembers the unsigned cover
and the target sign \(t\); the incidence
equation recovers the source sign.
Every cover therefore has exactly two
such arrows, exchanged by simultaneous
reversal.

The transitive closure of these arrows
is a strict order: each arrow increases
\(r(\pi X)\) by one, so a closed
directed chain is impossible.
Its principal ideals are finite since
they lie in \(P_{\leq x}\times\{1,-1\}\).
The projection preserves this order.
Conversely, a saturated chain in \(P\)
lifts uniquely after an orientation
of its largest cell is specified:
assign the sign at each preceding
element by the incidence equation.
Consequently the relation on orbits
defined by the existence of a lifted
chain, allowing a chain of length zero,
is exactly the original face order on \(P\).  The maps
\(\overline\pi\) and \(j\) are inverse
order maps for this orbit relation
as well as inverse maps of sets.

The rank-two path calculation is
explicit.  For \(z<y_i<x\), \(i=1,2\),
let
\[
 p_i=\epsilon(z,y_i)\epsilon(y_i,x),
 \qquad p_2=-p_1.
\]
With endpoint lifts \((z,u)\) and
\((x,t)\), a chain through \(y_i\)
must have middle sign
\(s_i=\epsilon(y_i,x)t\) and must
satisfy \(u=p_i t\).  Exactly one
index satisfies this last equation;
the other gives a chain from
\((z,-u)\) to \((x,t)\).
For an edge, the opposite endpoint
signs give exactly one positive
vertex lift incident to each fixed
edge lift.  These assertions are
consequences of the proved signed
criterion and of the displayed
incidence relation.

Now change the chosen generators
to \(o'_x=\sigma_xo_x\).
A direct change of basis gives
\[
 \begin{split}
 \partial o'_x
 &=\sigma_x\sum_{y\lessdot x}\epsilon(y,x)o_y\\
 &=\sum_{y\lessdot x}
       \sigma_y\sigma_x\epsilon(y,x)o'_y,
 \end{split}
 \qquad
 \epsilon'(y,x)=\sigma_y\sigma_x\epsilon(y,x).
\]
Changing just the orientation of
a single cell reverses every
cover incidence involving it,
because a cover has distinct
endpoints; all other incidences
remain equal.

The coordinate map is
\[
 F_\sigma:M_\epsilon\longrightarrow M_{\epsilon'},
 \qquad (x,s)\longmapsto(x,\sigma_xs).
\]
From \(s=\epsilon(y,x)t\) one obtains
\[
 \sigma_y s
   =\epsilon'(y,x)(\sigma_x t),
\]
so it preserves oriented incidences.
Multiplication again by \(\sigma_x\)
gives the inverse and proves reflection
of incidences.  It commutes with
\(a\), satisfies \(\pi F_\sigma=\pi\),
and preserves \(R_\pi\).
For successive changes,
\(F_\tau F_\sigma=F_{\tau\sigma}\)
with pointwise multiplication of
the cell signs.

The positive vertex section is
\(M_0^+=\{(v,1):r(v)=0\}\).
It is preserved when \(\sigma_v=1\)
for every vertex, exactly the
convention of the recognition
criterion.  A change with
\(\sigma_v=-1\) sends its selected
lift to \((v,-1)\); it therefore
transports the positive section
to that explicitly stated section.
No change of the fixed vertex
choices is implicit in the
incidence formula.

Finally, let \(\kappa(x,s)=e_x\)
be the underlying open cell.
This map factors as \(\pi\)
followed by the bijection
\(\beta:x\mapsto e_x\), whose
inverse was given above.
The open cells form a partition
and each is nonempty.  Hence
\[
 \kappa(X)\cap\kappa(Y)=\varnothing
 \quad\Longleftrightarrow\quad
 \pi X\ne\pi Y
 \quad\Longleftrightarrow\quad
 R_\pi(X,Y).
\]
This is the geometric disjunction
relation for the oriented lifts
of the reconstructed CW complex.
Its comparison with lift inequality,
including the exact removed pairs
and the inverse relation operation,
is the decomposition already proved.

\subsection{Magasin models and transport of polarity supports}
\label{q14cells:sec:hua-polarity}

Michel Hua's exposition of the magasin axioms, their consequences,
and their polarity calculations supplies an order-theoretic
framework for the following comparison.\footnote{Michel Hua,
\emph{\'Enonc\'es des notes de travail de Grothendieck d\'emontr\'es
en Lean 4, et questions ouvertes}, Hexagon
\texttt{2611.00125v3}, November 2026, Section 87,
pp.~417--420: the definitions Mag 1--4, Theorems 87.1 and 87.3,
and Counterexamples 87.2 and 87.4.
\texttt{https://hexagonmath.org/pdf/2611.00125v3}.}
We use the least-stratum method and the computation of
supports by two successive disjunction tests presented there.
The maps below give their specialization and their transport
to oriented lifts, keeping the primitive disjunction
relation as part of the data.

On the face poset \(P\), define \(G(P)\) by taking both
orders \(\leq\) and \(\ll\) to be the face order, and
taking interior disjunction to be
\(D_P(x,y)\Longleftrightarrow x\ne y\).
For \(x\ll y\), the set
\[
 \{z\leq y:x\ll z\}=\{z:x\leq z\leq y\}
\]
has least element \(x\).
Thus the derived interior relation
\(x\mathrel{\overset{\circ}{\ll}}y\), which says
that this least element is \(y\), is exactly equality.
This proves the least-stratum axiom as well as the
two order axioms.  The relation \(D_P\) is symmetric
and antireflexive; restriction along the derived
equality relation changes no argument.  Finally,
two distinct strata of any cell are unequal.
These observations verify Mag 1--4 for \(G(P)\).

Compatibility in this model is universal.  Indeed, an
element of \(P_{\leq x}\setminus P_{\leq y}\) and an
element of \(P_{\leq y}\setminus P_{\leq x}\) cannot
be equal, and so they are \(D_P\)-related.
In particular, the orders agree, the interior
relation is equality, and its restrictions and
compositions are the corresponding identity maps.
This gives the explicit specialization of the
relations in Hua's Theorem 87.1.
For a proper face \(v<e\), compatibility and
\(v\leq e\) both hold, whereas
\(v\mathrel{\overset{\circ}{\ll}}e\) does not:
the least stratum in the displayed set is \(v\).
The difference of these two predicates is exactly
the set of strict face comparisons.

The polarity transport is the simultaneous duplication of rows and
columns of a formal context. The one-row isomorphism in B\v{e}lohl\'avek's
proof of Theorem~2.40 adds a duplicate row precisely to those extents
that contain the original row.\footnote{Radim B\v{e}lohl\'avek,
\emph{Introduction to Formal Concept Analysis}, Palack\'y University,
Olomouc, 2008, Section~2.7, Theorem~2.40 and its proof, PDF page~17;
\url{https://phoenix.inf.upol.cz/esf/ucebni/formal.pdf}. See also Bernhard
Ganter, Sebastian Rudolph, and Gerd Stumme, \emph{Explaining Data with
Formal Concept Analysis}, 2019, Sections~3.2 and~3.11, pp.~7--8 and~22--23,
for the derivation operators and clarification of rows and columns.}
The exact distance here is that inverse image along an arbitrary
surjection performs those duplicate-row and duplicate-column operations
at once, and the following formulas supply an inverse without choosing
representatives or imposing finiteness. To compare the objects explicitly,
the context associated with \(D\) has object set \(Q\), attribute set
\(Q\), and incidence \(D\). The map from its closed supports to its
formal concepts is \(B\mapsto(B,c_D(B))\), with inverse the first
projection: the two defining concept equalities are exactly
\(c_D(B)=C\) and \(c_D(C)=B\). The proof below also proves
\(c_D^3=c_D\), so this is a bijection. The analogous map for \(R\)
identifies transport of supports with
\((B,C)\mapsto(\pi^{-1}B,\pi^{-1}C)\), whose inverse applies \(\pi\)
to both coordinates. Thus the comparison with formal concepts has
specified domains, codomains, and both inverse compositions.

Here is the polarity transport for a general
symmetric relation \(D\subseteq Q^2\) and the
surjective orbit projection \(\pi:M\to Q\).
Put \(R=\Pi(D)\), and define
\[
 c_D(B)=\{q:D(q,b)\text{ for every }b\in B\},
 \qquad
 c_R(A)=\{X:R(X,Y)\text{ for every }Y\in A\}.
\]
Then
\[
 c_R(A)=\pi^{-1}\bigl(c_D(\pi A)\bigr),
 \qquad
 c_R^2(A)=\pi^{-1}\bigl(c_D^2(\pi A)\bigr).
\]
For the first equality, the condition on \(X\)
is precisely that \(\pi X\) be \(D\)-related to
every member of \(\pi A\).
For the second, apply the first equality twice
and use
\(\pi(\pi^{-1}B)=B\), which holds by surjectivity.

Symmetry gives \(B\subseteq c_D^2(B)\).
The operator \(c_D\) reverses inclusions; hence
\(c_D^3(B)\subseteq c_D(B)\).
Applying the first inclusion to \(c_D(B)\)
gives the reverse inclusion, so \(c_D^3=c_D\)
and \(c_D^2\) is a closure operator.
The same proof applies to \(R\).
Let
\[
 \mathcal C(D)=\{B:c_D^2(B)=B\},\qquad
 \mathcal C(R)=\{A:c_R^2(A)=A\}.
\]
The maps
\[
 \mathcal C(D)\longrightarrow\mathcal C(R),
 \quad B\longmapsto\pi^{-1}B,
 \qquad
 \mathcal C(R)\longrightarrow\mathcal C(D),
 \quad A\longmapsto\pi A
\]
are inverse.  The second transport formula shows
that every \(R\)-closed \(A\) is saturated for
\(\pi\); it also gives \(c_D^2(\pi A)=\pi A\).
Surjectivity proves the other composition.
Both maps preserve inclusion.
Intersections are meets and the closure of a
union is its join; the transport formulas
therefore show preservation of all these
operations and of the cosupport operators.

For \(D=D_Q\), the inequality relation on \(Q\),
\[
 c_D(B)=Q\setminus B,\qquad c_D^2(B)=B.
\]
Consequently the orbit-disjunction relation
\(R_\pi\) has
\[
 c_{R_\pi}^2(A)=\pi^{-1}(\pi A).
\]
Its supports are exactly unions of orientation
fibers, with the inverse correspondence
\(A\mapsto\pi A\) to arbitrary subsets of \(Q\).
This calculation also determines the support
of a single oriented lift as its whole
two-point orbit.

There is a further explicit connection with the
point and interval symbols in Hua's ordered-set
example.  For a poset \(L\), take symbols \(P_a\)
for \(a\in L\) and \(S_{a,b}\) for \(a<b\).
Their stratum order has
\[
 P_a<S_{a,b},\qquad P_b<S_{a,b},
\]
and no other strict comparisons.
It is the face poset of the graph having a
vertex \(P_a\) and an edge \(S_{a,b}\) for every
strict comparison \(a<b\).
Write \(Q_L\) for this symbol poset and \(\operatorname{Down}(Q_L)\)
for the poset of all its lower ideals, including the empty ideal. The map
\[
 \iota_L:Q_L\longrightarrow\operatorname{Down}(Q_L),
 \qquad q\longmapsto\mathord\downarrow q
\]
is an order embedding: \(q\le r\) gives inclusion of their lower ideals,
and the reverse implication follows by applying that inclusion to \(q\).
This is the principal-figure map in Grothendieck's manuscript,
cote~156-8, scan~9, with its inverse specified here.
Its image consists exactly of the lower ideals having a greatest element;
the inverse on this image takes that greatest element. Indeed a lower
ideal with greatest element \(q\) is precisely \(\mathord\downarrow q\).
The principal ideals are therefore
\[
 \mathord\downarrow P_a=\{P_a\},\qquad
 \mathord\downarrow S_{a,b}=\{P_a,P_b,S_{a,b}\}.
\]
This explicitly identifies the ideals used in recognition. There are also
other lower ideals: for the two-element chain \(L=\{a<b\}\), the ideal
\(\{P_a,P_b\}\) has two elements and no greatest element, so it lies outside
the image of \(\iota_L\); the empty ideal lies outside that image as well.
The strict lower order complexes of the individual symbols are respectively
empty or two-point spheres.
Orienting that edge from \(P_a\) to \(P_b\)
gives coefficients \(-1,+1\).
There are no rank-two intervals.
The recognition construction therefore gives
this regular oriented graph, even for infinite
\(L\), with its exact weak topology.
The map from symbols to cells and its inverse
are the labeling maps already constructed.

On the same symbols the ordered-set disjunction
described by Hua is the symmetric relation
\[
 \begin{split}
 D_L(P_a,P_b)&\Longleftrightarrow a<b\text{ or }b<a,\\
 D_L(P_a,S_{c,d})&\Longleftrightarrow a\leq c
                                      \text{ or }d\leq a,\\
 D_L(S_{a,b},S_{c,d})&\Longleftrightarrow b\leq c
                                      \text{ or }d\leq a.
 \end{split}
\]
It is antireflexive: for a point this follows
from strict order, and for an interval from
\(a<b\).  Write \(D_{\ne}\) for inequality
of these symbols and set \(E_L=D_{\ne}\setminus D_L\).
Then \(D_{\ne}=D_L\amalg E_L\).
The exceptional pairs are precisely distinct
incomparable points, point--interval pairs with
\(a\not\leq c\) and \(d\not\leq a\), and distinct
interval pairs with \(b\not\leq c\) and
\(d\not\leq a\), together with the reversed
mixed pairs.  These descriptions are the
negations of the three displayed alternatives.

The identity on the symbols preserves their
stratum order.  On oriented lifts of this graph,
pullback along \(\pi\) gives the exact
disjoint decomposition
\[
 R_\pi
 =\Pi(D_{\ne})
 =\Pi(D_L)\amalg\Pi(E_L).
\]
Removing \(\Pi(E_L)\) gives \(\Pi(D_L)\);
adjoining the same set is the inverse.
The polarity transport above applies with
\(D=D_L\), so every support calculation in
that relation transports by inverse image,
with inverse given by \(\pi\) on supports.
This specifies the relation to the point-support
and finite support calculations in Hua's
Theorem 87.3 and Counterexample 87.4, keeping
their stated hypotheses and their chosen
disjunction predicate.

\subsection{Exact controls for the recognition conditions}
\label{q14cells:sec:recognition-controls}

We give exact obstructions for the recognition hypotheses and for the local pair calculation.

Take a poset with vertices \(v_0,v_1\) and one edge \(e\), with both vertices covered by \(e\), and assign \(\epsilon(v_0,e)=\epsilon(v_1,e)=1\). All lower order complexes are the required spheres, and there is no rank-two interval inside the poset. The augmentation
\[
 \alpha:\mathbb Z\{v_0,v_1\}\longrightarrow\mathbb Z,
 \qquad\alpha(av_0+bv_1)=a+b
\]
has kernel generated by \(v_1-v_0\), whereas \(\alpha(v_0+v_1)=2\). The connecting homomorphism of an oriented interval has image in this kernel. Thus no orientation with the fixed positive vertices can have the assigned two coefficients. Extending the signs across a new bottom element gives diamond product \(+1\), which fails the balanced-coloring equation by exactly this endpoint defect.

For the spherical requirement, let \(i,j\in\mathbb Z/3\mathbb Z\), take vertices \(v_{ij}\), and triangulate \(\mathbb R^2/\mathbb Z^2\) by the images of the square grid of mesh \(1/3\), with the diagonal from each lower-left corner to its upper-right corner. Give its eighteen triangles the counterclockwise orders
\[
 (v_{ij},v_{i+1,j},v_{i+1,j+1}),\qquad
 (v_{ij},v_{i+1,j+1},v_{i,j+1}).
\]
The quotient map on each closed triangle is injective, since two distinct points of one such triangle cannot differ by a nonzero integer vector. For two chosen grid triangles, their coordinate difference ranges have length at most \(2/3<1\). Thus at most one integer translate of the second can meet the first. In the planar grid that intersection is a common face, so common faces give exactly the identifications prescribed by the quotient. The induced map from the finite simplicial realization onto \(\mathbb R^2/\mathbb Z^2\) is therefore a continuous bijection from a compact space to a Hausdorff space, and hence a homeomorphism. Its inverse chooses the grid triangle containing a lift of the point and its barycentric coordinates; changing the lift or choosing a shared face produces the same simplicial point.

Adjoin a formal greatest element \(x\), of rank three, above every nonempty face. Use the actual simplicial incidence signs below \(x\), and give every oriented triangle coefficient \(+1\) in the formal boundary of \(x\). Every edge has two incident triangles, with opposite boundary orientations, so this sum has zero boundary. The rank-two diamonds below triangles and above edges therefore all satisfy the prescribed cancellation, and every edge has opposite endpoint coefficients. Each lower interval other than that of \(x\) is spherical. The lower complex at \(x\), however, is the barycentric subdivision of the displayed torus.

For completeness, its first homology is \(\mathbb Z^2\): the square model has one vertex, two oriented edges, and one two-cell attached by the commutator; each edge occurs once with each orientation in that boundary, so both cellular differentials vanish. By contrast, the cellular chain complex of \(S^2\) with one zero-cell and one two-cell has zero degree-one group, and hence \(H_1(S^2)=0\). Any homeomorphism between the two spaces would induce mutually inverse homomorphisms between \(\mathbb Z^2\) and \(0\), but both homomorphisms through \(0\) have zero composite on \(\mathbb Z^2\). This proves the obstruction. The natural labels and the common lower-face incidence maps have been retained throughout the example.

There is a separate control for the local homology calculation. Put \(N=(-1,1)\), \(A=N\setminus\{0\}\), and let \(q:N\to Q=N/A\) be the quotient map. The two points of \(Q\) are \(a=q(A)\) and \(p=q(0)\), with open sets \(\varnothing,\{a\},Q\). The homotopy \(H(z,t)=z\) for \(t<1\) and \(H(z,1)=p\) is continuous: the preimage of its only proper nonempty open set is \(\{a\}\times[0,1)\). Thus \(Q\) is contractible. The pair sequence gives \(H_1(N,A)=\widetilde H_0(A)=\mathbb Z\), whereas \(H_1(Q,\{a\})=0\). The map of pairs \(q:(N,A)\to(Q,\{a\})\) induces the zero homomorphism \(\mathbb Z\to0\), which has no inverse. This computes exactly why that quotient map cannot replace the pair calculation. The retraction, pair connection, and suspension connections used above do give the required isomorphisms.

\subsection{The principal-ideal and empty conventions}
\label{q14cells:sec:finite-and-empty-conventions}

In the weak realization of any simplicial complex, every subset of its
vertex set is closed: it meets each closed simplex in a finite set of
vertices. Thus the vertex set is closed and discrete. A compact weak
realization has finitely many vertices, since a closed discrete compact
space cannot have an infinite cover by its singleton open sets.
Consequently a spherical lower order complex already has finitely many
vertices, and its principal ideal is finite after its top element is
restored. On the class with spherical lower complexes the identity
inclusion from finite-principal-ideal posets to arbitrary posets has
the identity as its inverse. The printed recognition statement retains
its given finite-principal-ideal domain.

Finiteness of all intervals has a further precise comparison. The
identity inclusion from posets with finite principal ideals to posets
with finite intervals preserves every order relation. It has no inverse
onto all interval-finite posets: the ordered set of integers has finite
intervals and infinite principal ideals. On the subclass with spherical
lower complexes, the compactness argument gives the inverse identity.
This is the exact relation between these two finiteness conventions.

To exhibit the allowed failure of local finiteness, take a vertex
\(v\), vertices \(w_n\) for \(n\ge1\), and edges \(e_n\) with
\(v,w_n\lessdot e_n\). Every principal ideal is finite and every lower
complex is the required sphere. In its cone realization, any open
neighborhood of \(v\) contains points of each incident open interval,
by restriction to that interval's characteristic map. It therefore
meets infinitely many cells. Unbounded dimension is realized by the
disjoint union of one closed simplex in every nonnegative dimension,
with each simplex's full face decomposition. These examples verify
the two extent claims with the exact topology used in recognition.

The empty poset is realized by the empty CW complex. Its sign system,
orientation-lift set, and every displayed face bijection are empty.
The cone on the empty lower complex of a vertex is a point, as fixed
at the start. No assertion here requires a connectedness convention
for an empty graph.

\section*{Source notes}

\noindent\cite{Q14CellsBjorner1984} Anders Bj\"orner, \emph{Posets, Regular CW Complexes and Bruhat Order},
European Journal of Combinatorics \textbf{5} (1984), 7--16.
Definition 2.1, p.~8; Proposition 3.1 and its proof, p.~11.
\url{https://doi.org/10.1016/S0195-6698(84)80012-8}.

\noindent\cite{Q14CellsChandler2019} Alex Chandler, \emph{Thin Posets, CW Posets, and Categorification},
arXiv:1911.05600v2 (6 December 2019).
Definition 4.6, p.~11; Lemmas 4.14--4.15, p.~13;
Definition 4.20 and Proposition 4.22, pp.~14--15;
Corollary 4.25, p.~15; Theorem 6.6, p.~22.
\url{https://arxiv.org/abs/1911.05600}.

\noindent\cite{Q14CellsClarkTchernev2013} Timothy B. P. Clark and Alexandre Tchernev,
\emph{Regular CW-complexes and poset resolutions of monomial ideals},
arXiv:1310.2315v1, submitted 9 October 2013.
The accessed v1 PDF carries the internal date 9 September 2018.
Remark 1.3, p.~3; Theorem 1.6 and its proof, pp.~6--8;
Lemma 1.9 and its proof, pp.~9--10.
\url{https://arxiv.org/abs/1310.2315v1}.

\noindent\cite{Q14CellsSpeyer2015} David E. Speyer, first answer to Benjamin Steinberg's question
\emph{Is this algebra isomorphic to an incidence algebra?},
MathOverflow question 218197, 18 September 2015, 14:18.
The comparison used here concerns closed triangulated spheres and
integral signs.
\url{https://mathoverflow.net/questions/218197/is-this-algebra-isomorphic-to-an-incidence-algebra}.

\noindent\cite{Q14CellsHatcher2002} Allen Hatcher, \emph{Algebraic Topology}, Cambridge University Press, 2002.
Theorem 2.16, pp.~117--118; Theorem 2.20 and Proposition 2.21,
pp.~119--124; Proposition 2.22, p.~124; Lemma 2.34 and Theorem 2.35,
pp.~137--140; Mayer--Vietoris, pp.~149--150;
Theorem 2B.3, p.~172.
\url{https://pi.math.cornell.edu/~hatcher/AT/ATch2.pdf}.
We also use the author's expanded appendix, \emph{Topology of Cell Complexes},
pp.~1--4, Propositions A.1--A.2 and their proofs,
\url{https://pi.math.cornell.edu/~hatcher/AT/ATapp.pdf}.

\noindent\cite[cote~156-8]{GrothCote156-8} Alexander Grothendieck, \emph{Vers une g\'eom\'etrie des formes},
chapter VIII, \emph{Analysis situs (quatri\`eme mouture)}, 1986,
Montpellier archive, cote~156-8.
scans~4 and 6 (manuscript sheets 3 and 5),
Magor 1(c), 1(d), \(1'\)(c), and the first definition of oriented maquettes;
scans~8--9 (his pp.~1--2), Mag 1--4 and figures.
\url{https://grothendieck.umontpellier.fr/156-8.pdf}.

\noindent\cite{IS_Hua} Michel Hua, \emph{\'Enonc\'es des notes de travail de Grothendieck d\'emontr\'es
en Lean 4, et questions ouvertes}, Hexagon \texttt{2611.00125v3},
November 2026, Section 87, pp.~417--420:
Mag 1--4, Theorems 87.1 and 87.3, Counterexamples 87.2 and 87.4.
\url{https://hexagonmath.org/pdf/2611.00125v3}.

\noindent\cite{Q14CellsBelohlavek2008} Radim B\v{e}lohl\'avek, \emph{Introduction to Formal Concept Analysis},
Palack\'y University, Olomouc, 2008.
Section 2.7, Theorem 2.40 and its proof, PDF page 17.
\url{https://phoenix.inf.upol.cz/esf/ucebni/formal.pdf}.

\noindent\cite{Q14CellsGanterRudolphStumme2019} Bernhard Ganter, Sebastian Rudolph, and Gerd Stumme,
\emph{Explaining Data with Formal Concept Analysis}, 2019.
Sections 3.2 and 3.11, pp.~7--8 and 22--23.
\url{https://iccl.inf.tu-dresden.de/w/images/4/49/IntroFCA-RW2019.pdf}.

\endgroup
\space
\chapter[Lower-set homomorphisms and order maps]{Complete homomorphisms of lower-set lattices determine order maps}
\label{chap:lower-set-maps}
\begingroup
\providecommand{\Down}{}\renewcommand{\Down}{\operatorname{Down}}
\providecommand{\Mon}{}\renewcommand{\Mon}{\operatorname{Mon}}
\providecommand{\Prin}{}\renewcommand{\Prin}{\operatorname{Prin}}
\providecommand{\im}{}\renewcommand{\im}{\operatorname{im}}
\providecommand{\scpt}{}\renewcommand{\scpt}{\operatorname{sc}}
\providecommand{\Homc}{}\renewcommand{\Homc}{\mathcal H}
\providecommand{\down}[1]{}\renewcommand{\down}[1]{\mathord\downarrow #1}
\section*{Abstract}
Every function between lower-set lattices that preserves arbitrary unions and arbitrary intersections, including both empty operations, is the inverse-image map of a unique monotone function in the opposite direction. This section proves the correspondence for arbitrary partially ordered sets, including all empty cases, and determines the exact image of an individual inverse-image map. Intersections of lower-set witnesses recover unique principal generators. Explicit comparison maps identify this construction with the adjoint formulation in Ern\'e's Corollary 5.9(1) and Ern\'e, Gehrke, and Pultr's Proposition 2.2, and with the principal-element representation in Raney's Theorem 2. The poset instance of Hua's Section 85 is related by the same typed maps. Further proofs establish composition, the necessity of the operation requirements, the relation between integer examples, and the precise passage to preorder quotients, including every possible lift. Both inverse identities are proved for each claimed correspondence.

\section*{Introduction}

Complete homomorphisms of lower-set lattices determine unique monotone order maps in the opposite direction. This correspondence is an established result. Its complete-homomorphism formulation is the lower-set instance of Ern\'e's Corollary 5.9(1), and it is stated directly in Proposition 2.2 of Ern\'e, Gehrke, and Pultr \cite[Corollary 5.9(1)]{C4LowerErne1991}\cite[Proposition 2.2]{C4LowerEGP2007}. Raney's Theorem 2 supplies the representation by completely join-prime elements \cite[Definition 5 and Theorem 2]{C4LowerRaney1952}. The adjoint and principal-element comparisons below give the explicit maps connecting these formulations and prove their inverse identities.

Section 85 of Hua's paper gives the lower-set witness proof corresponding to the main theorem \cite[\S85, pp.~411--412]{IS_Hua}. The comparison with that statement includes its preorder source and the precise set of lifts for a preorder target. This TOME V section is a self-contained reading copy of the established correspondence and its explicit comparisons.

\paragraph{The proof in four steps.}
\begin{enumerate}
\item The empty-operation identities give \(u(J)=I\) and
\(u(\varnothing)=\varnothing\). For each \(i\in I\), intersection
preservation puts \(i\) in the image of the intersection \(S_i(u)\)
of all its lower-set witnesses.
\item Decomposing \(S_i(u)\) into principal lower sets and applying
union preservation gives \(S_i(u)=\downarrow f_u(i)\).
Antisymmetry makes this generator unique.
\item Lowerness of every \(u(D)\) makes \(f_u\) monotone, and
\(i\in u(D)\) holds precisely when \(f_u(i)\in D\).
This proves the inverse-image identity and both inverse equations on
the complete homomorphism sets; the empty cases are checked explicitly.
\item The lower adjoint sends \(A\) to \(\downarrow f_u[A]\).
Its restriction to principal lower sets recovers the same generators.
This formula connects the cited adjoint constructions, while opposite
orders and preorder quotients give the further comparison maps below.
\end{enumerate}

\section{Lower sets and principal generators}

Throughout the main theorem, \(I\), \(J\), and \(K\) are arbitrary sets equipped with partial orders. The empty set is permitted. A lower subset of \(K\) is a set \(D\subseteq K\) such that
\[
 y\in D,\quad x\leq_K y\quad\Longrightarrow\quad x\in D.
\]
Write \(\Down(K)\) for the set of all lower subsets, ordered by inclusion. Every union and every intersection of lower subsets is lower. For a family \((D_t)_{t\in T}\) in \(\Down(K)\), the ambient set in the intersection is always \(K\):
\[
 \bigcup_{t\in\varnothing}D_t=\varnothing,
 \qquad \bigcap_{t\in\varnothing}^{K}D_t=K.
\]
Thus \(\Down(K)\) is a complete lattice with these operations. The superscript on an intersection is suppressed when its ambient set is determined by its type.

For \(k\in K\), put \(\down{k}=\{x\in K:x\leq_K k\}\). This is a lower set containing \(k\). Every lower set has the decomposition
\begin{equation}\label{eq:principal-union}
 D=\bigcup_{d\in D}\down{d}.
\end{equation}
Indeed, each set in the union is contained in \(D\), and each element \(d\in D\) belongs to its own principal lower set. The equality includes \(D=\varnothing\).

Let \(\Prin(K)=\{\down{k}:k\in K\}\), ordered by inclusion. The maps
\begin{equation}\label{eq:principal-maps}
 p_K:K\longrightarrow\Prin(K),\quad k\longmapsto\down{k},
 \qquad
 q_K:\Prin(K)\longrightarrow K,\quad \down{k}\longmapsto k
\end{equation}
are well-defined order isomorphisms. To verify the inverse map, equality \(\down{k}=\down{l}\) gives \(k\leq_K l\) and \(l\leq_K k\), hence \(k=l\). Also
\[
 \down{k}\subseteq\down{l}\quad\Longleftrightarrow\quad k\leq_K l.
\]
Both images are their full codomains, and
\[
 q_Kp_K=\operatorname{id}_K,
 \qquad p_Kq_K=\operatorname{id}_{\Prin(K)}.
\]
For \(K=\varnothing\), both domains in \eqref{eq:principal-maps} are empty and both identities are identities of empty functions.

\section{Reconstruction and its complete proof}

This is the lower-set morphism correspondence of Ern\'e's Corollary 5.9(1) and Proposition 2.2 of Ern\'e, Gehrke, and Pultr \cite{C4LowerErne1991,C4LowerEGP2007}. Its principal-generator interpretation agrees with Raney's representation method \cite[Theorem 2]{C4LowerRaney1952}. It is also the poset instance of Section 85 of the publication by sole author and contributor Michel Hua; the production declaration credits Claude Opus 5.5 with its formal proofs and the written proofs derived from them under Hua's direction \cite[Section 85 and production declaration, printed page 430]{IS_Hua}. The standing convention is that \(I\) and \(J\) are arbitrary partially ordered sets.

\begin{theorem}[Recovering an order map from inverse image]
\label{thm:forms-downset-maps}
If $u:\operatorname{Down}(J)\to\operatorname{Down}(I)$ preserves arbitrary unions and arbitrary intersections, including the empty union and empty intersection, then $u=f^{-1}$ for a unique monotone $f:I\to J$.
\end{theorem}
\sourcecredit{\citet{C4LowerErne1991}; \citet{C4LowerEGP2007}; \citet[Theorem 2]{C4LowerRaney1952}; \citet[\S85, pp.~411--412]{IS_Hua}.}

\begin{proof}
\label{proof:forms-downset-maps}
Preservation of the empty operations gives
\begin{equation}\label{eq:bounds}
 u(\varnothing)=\varnothing,\qquad u(J)=I.
\end{equation}
The map \(u\) is increasing: for lower sets \(A\subseteq B\), the equality \(A\cup B=B\) gives \(u(A)\cup u(B)=u(B)\), hence \(u(A)\subseteq u(B)\).

Fix \(i\in I\). Define the set of witnesses and its intersection by
\begin{equation}\label{eq:witnesses}
 \mathcal F_i(u)=\{D\in\Down(J):i\in u(D)\},
 \qquad S_i(u)=\bigcap_{D\in\mathcal F_i(u)}^{J}D.
\end{equation}
The family contains \(J\) by \eqref{eq:bounds}. Preservation of its intersection yields
\[
 u(S_i(u))=\bigcap_{D\in\mathcal F_i(u)}^{I}u(D),
 \qquad i\in u(S_i(u)).
\]
Consequently \(S_i(u)\ne\varnothing\), because \(u(\varnothing)=\varnothing\). Applying \eqref{eq:principal-union} and preservation of unions gives
\[
 u(S_i(u))=\bigcup_{j\in S_i(u)}u(\down{j}).
\]
There is therefore an element \(j\in S_i(u)\) with \(i\in u(\down{j})\). This says \(\down{j}\in\mathcal F_i(u)\), so \(S_i(u)\subseteq\down{j}\). The reverse inclusion follows from \(j\in S_i(u)\) and lowerness. Thus \(S_i(u)=\down{j}\). The uniqueness proved in \eqref{eq:principal-maps} gives a unique such generator. Define
\begin{equation}\label{eq:reconstruct}
 f_u:I\longrightarrow J,
 \qquad f_u(i)=q_J(S_i(u)).
\end{equation}
The uniqueness of each value defines a function without any simultaneous choice of nonunique witnesses.

For \(i\leq_I i'\), every lower set \(u(D)\) containing \(i'\) contains \(i\). Hence
\[
 \mathcal F_{i'}(u)\subseteq\mathcal F_i(u),
 \qquad S_i(u)\subseteq S_{i'}(u).
\]
The order isomorphism \(q_J\) implies \(f_u(i)\leq_J f_u(i')\). Thus \(f_u\) is monotone.

For \(D\in\Down(J)\), membership \(i\in u(D)\) gives \(S_i(u)\subseteq D\) by the definition of the intersection. Conversely, \(S_i(u)\subseteq D\), increasingness of \(u\), and \(i\in u(S_i(u))\) give \(i\in u(D)\). Since \(D\) is lower, these statements yield
\begin{equation}\label{eq:membership}
 i\in u(D)
 \quad\Longleftrightarrow\quad S_i(u)\subseteq D
 \quad\Longleftrightarrow\quad f_u(i)\in D.
\end{equation}
This proves \(u(D)=f_u^{-1}(D)\) for every lower set \(D\).

For uniqueness, let \(g:I\to J\) be monotone with \(g^{-1}=u\). For each \(i\in I\), the family in \eqref{eq:witnesses} is then precisely the family of lower sets containing \(g(i)\). Its intersection equals \(\down{g(i)}\): every member contains that principal lower set, and the principal lower set is itself a member. Therefore \(\down{g(i)}=S_i(u)=\down{f_u(i)}\), and antisymmetry gives \(g(i)=f_u(i)\). Thus \(g=f_u\). All arguments involving an element of \(I\) are vacuous for \(I=\varnothing\); the exact empty cases are also checked below.
\end{proof}

\subsection{The two inverse functions and their full images}

Define the sets
\[
 \Mon(I,J)=\{f:I\to J:f\text{ is monotone}\},
\]
and let \(\Homc(I,J)\) be the set of all functions \(u:\Down(J)\to\Down(I)\) such that, for every set \(T\) and every family \((D_t)_{t\in T}\in\Down(J)^T\),
\[
 u(\bigcup_{t\in T}D_t)=\bigcup_{t\in T}u(D_t),
 \qquad
 u(\bigcap_{t\in T}^{J}D_t)=\bigcap_{t\in T}^{I}u(D_t).
\]
The expression \(T=\varnothing\) is included in this definition. The comparison functions are
\begin{equation}\label{eq:PhiPsi}
 \Phi_{I,J}:\Mon(I,J)\longrightarrow\Homc(I,J),\quad f\longmapsto f^{-1},
 \qquad
 \Psi_{I,J}:\Homc(I,J)\longrightarrow\Mon(I,J),\quad u\longmapsto f_u.
\end{equation}
To check the first codomain, monotonicity of \(f\) makes \(f^{-1}(D)\) lower. For every \(i\in I\), membership in the inverse image of a union is the existence of an index with \(f(i)\in D_t\); membership in the inverse image of an intersection is the assertion that \(f(i)\in D_t\) for every index. These are exactly the corresponding union and intersection of inverse images. With no indices, the existential assertion is false and the universal assertion is true. This proves preservation of both empty operations as well.

Equation \eqref{eq:membership} gives the first inverse identity. The intersection computation in the uniqueness proof, applied to any \(f\in\Mon(I,J)\), gives the second:
\begin{equation}\label{eq:two-inverses}
 \Phi_{I,J}\Psi_{I,J}=\operatorname{id}_{\Homc(I,J)},
 \qquad
 \Psi_{I,J}\Phi_{I,J}=\operatorname{id}_{\Mon(I,J)}.
\end{equation}
Thus both functions in \eqref{eq:PhiPsi} have their entire stated codomains as images.

\subsection{Every empty case}

For \(I=\varnothing\), there is exactly one function \(I\to J\); it is monotone. Also \(\Down(I)=\{\varnothing\}\), and the unique function from \(\Down(J)\) to this singleton preserves every union and every intersection, since both operations in the codomain have value \(\varnothing\). The two sets in \eqref{eq:PhiPsi} are singletons and both comparison functions are the unique inverse bijections.

For \(I\ne\varnothing\) and \(J=\varnothing\), no function \(I\to J\) exists. A member of \(\Homc(I,J)\) would have to send the same lower set \(\varnothing=J\) both to \(\varnothing\), by empty-union preservation, and to \(I\), by empty-intersection preservation. Such a member cannot exist. Both sets in \eqref{eq:PhiPsi} are empty and both comparison functions are empty bijections.

For \(I=J=\varnothing\), the first case applies: each set in \eqref{eq:PhiPsi} has one element. These cases exhaust all possible emptiness configurations, including the configuration where both sets are nonempty treated by the proof.

\section{Adjoints and the exact image of an individual map}

For \(u\in\Homc(I,J)\), define
\begin{equation}\label{eq:left-adjoint}
 L_u:\Down(I)\longrightarrow\Down(J),\qquad
 L_u(A)=\bigcap\{D\in\Down(J):A\subseteq u(D)\}.
\end{equation}
The family contains \(J\). Preservation of intersections shows that \(A\subseteq u(L_u(A))\). Therefore, for every \(A\in\Down(I)\) and \(D\in\Down(J)\),
\begin{equation}\label{eq:adjunction}
 L_u(A)\subseteq D\quad\Longleftrightarrow\quad A\subseteq u(D).
\end{equation}
The forward direction uses increasingness of \(u\) and \(A\subseteq u(L_u(A))\); the reverse direction follows because \(D\) occurs in the intersection. This is the defining adjunction relation, so no adjoint-existence theorem is needed.

Write \(f=\Psi_{I,J}(u)\), and for a subset \(B\subseteq J\) set
\[
 \down{B}=\{j\in J:\text{there is }b\in B\text{ with }j\leq_J b\}.
\]
For a lower set \(A\subseteq I\), the assertions \(A\subseteq f^{-1}(D)\), \(f[A]\subseteq D\), and \(\down{f[A]}\subseteq D\) are equivalent. Comparing with \eqref{eq:adjunction}, or taking the intersection of all such \(D\), proves
\begin{equation}\label{eq:left-adjoint-formula}
 L_u(A)=\down{f[A]}.
\end{equation}
In particular,
\begin{equation}\label{eq:adjoint-point}
 L_u(\down{i})=S_i(u)=\down{f(i)},
 \qquad
 f=q_J\circ\bigl(L_u|_{\Prin(I)}\bigr)\circ p_I,
\end{equation}
where the middle map has the exact type \(\Prin(I)\to\Prin(J)\) and image \(p_J[f[I]]\). For the first equality, \(\down{i}\subseteq u(D)\) is equivalent to \(i\in u(D)\), since \(u(D)\) is lower. For the other equality, monotonicity of \(f\) gives \(\down{f[\down{i}]}=\down{f(i)}\).

Here is a full inverse correspondence for the adjoint formulation. Let
\[
 \mathcal A(I,J)=\left\{L:\Down(I)\to\Down(J):
 \begin{array}{l}L\text{ preserves arbitrary unions},\\L[\Prin(I)]\subseteq\Prin(J)\end{array}\right\}.
\]
For \(L\in\mathcal A(I,J)\), put
\begin{equation}\label{eq:right-adjoint}
 R_L:\Down(J)\longrightarrow\Down(I),\qquad
 R_L(D)=\bigcup\{A\in\Down(I):L(A)\subseteq D\}.
\end{equation}
Union preservation makes \(L\) increasing and gives \(L(R_L(D))\subseteq D\), including the case of an empty union. Consequently
\begin{equation}\label{eq:adjoint-R}
 A\subseteq R_L(D)\quad\Longleftrightarrow\quad L(A)\subseteq D.
\end{equation}
The reverse implication follows directly from the union defining \(R_L\); the forward implication uses increasingness and \(L(R_L(D))\subseteq D\).

Equation \eqref{eq:adjoint-R} proves that \(R_L\) preserves all intersections: containment of any lower set \(A\) in either side is equivalent to \(L(A)\subseteq D_t\) for every \(t\). This includes an empty family. To prove preservation of unions, fix \(i\in I\), and write \(L(\down{i})=\down{j_i}\), which is possible by the definition of \(\mathcal A(I,J)\). Then
\[
 \begin{split}
 i\in R_L(\bigcup_{t\in T}D_t)
 &\Longleftrightarrow \down{j_i}\subseteq\bigcup_{t\in T}D_t\\
 &\Longleftrightarrow j_i\in\bigcup_{t\in T}D_t\\
 &\Longleftrightarrow (\exists t\in T)\,i\in R_L(D_t).
 \end{split}
\]
For \(T=\varnothing\), the last assertion is false, as required. Thus \(R_L\in\Homc(I,J)\).

Conversely, \eqref{eq:left-adjoint-formula} proves that \(L_u\) preserves arbitrary unions, including the empty union, and \eqref{eq:adjoint-point} proves that it sends principal lower sets to principal lower sets. The functions
\[
 \alpha:\Homc(I,J)\to\mathcal A(I,J),\quad u\mapsto L_u,
 \qquad
 \beta:\mathcal A(I,J)\to\Homc(I,J),\quad L\mapsto R_L
\]
have full images and satisfy both inverse identities. Indeed,
\[
 R_{L_u}(D)=\bigcup\{A:A\subseteq u(D)\}=u(D),
\]
and
\[
 L_{R_L}(A)=\bigcap\{D:L(A)\subseteq D\}=L(A).
\]
Each displayed family contains the set recovered on its right. These computations also include the one-element lower-set lattices arising from empty posets.

For clarity about the image of a particular \(f^{-1}\), define
\begin{equation}\label{eq:individual-image}
 \mathcal L_f=\{A\subseteq I:\ \forall i,i'\in I,\ (i'\in A\text{ and }f(i)\leq_J f(i'))\Longrightarrow i\in A\},
 \qquad
 \mathcal D_f=\{\down{f[A]}:A\in\mathcal L_f\}.
\end{equation}
Every member of \(\mathcal L_f\) is lower, because \(i\leq_I i'\) implies \(f(i)\leq_J f(i')\). For a lower set \(D\subseteq J\), lowerness of \(D\) shows \(f^{-1}(D)\in\mathcal L_f\). Conversely, for \(A\in\mathcal L_f\),
\begin{equation}\label{eq:image-section}
 f^{-1}(\down{f[A]})=A.
\end{equation}
The inclusion from right to left follows by taking the same element of \(A\). For the other inclusion, membership on the left gives \(i'\in A\) with \(f(i)\leq_J f(i')\), and the definition of \(\mathcal L_f\) gives \(i\in A\). Thus
\[
 \im(f^{-1})=\mathcal L_f.
\]
The precise inverse functions on the relevant images are
\[
 \lambda_f:\mathcal L_f\to\mathcal D_f,\quad A\mapsto\down{f[A]},
 \qquad
 \rho_f:\mathcal D_f\to\mathcal L_f,\quad D\mapsto f^{-1}(D).
\]
Equation \eqref{eq:image-section} gives \(\rho_f\lambda_f=\operatorname{id}_{\mathcal L_f}\). Writing \(D=\down{f[A]}\) with \(A\in\mathcal L_f\) gives \(\lambda_f\rho_f(D)=D\), so the second inverse identity also holds. Both images are their full codomains.

The image of \(L_{f^{-1}}\) on all of \(\Down(I)\) is also exactly \(\mathcal D_f\). For an arbitrary lower set \(A\subseteq I\), set \(B=f^{-1}(\down{f[A]})\). Then \(B\in\mathcal L_f\), \(A\subseteq B\), and \(f[B]\subseteq\down{f[A]}\). Taking lower closures proves \(\down{f[B]}=\down{f[A]}\). The reverse image containment follows from \(\mathcal L_f\subseteq\Down(I)\). For \(I=\varnothing\), the sets \(\mathcal L_f\) and \(\mathcal D_f\) are both \(\{\varnothing\}\), so the same formulas give their unique inverse bijections.

\section{Composition and a finite example}

For \(f\in\Mon(I,J)\) and \(g\in\Mon(J,K)\), membership of an element \(i\in I\) proves
\begin{equation}\label{eq:composition}
 \Phi_{I,K}(g\circ f)
 =\Phi_{I,J}(f)\circ\Phi_{J,K}(g):\Down(K)\longrightarrow\Down(I).
\end{equation}
Both sides take \(D\in\Down(K)\) to \(\{i:g(f(i))\in D\}\). Inverse image by \(\operatorname{id}_I\) is \(\operatorname{id}_{\Down(I)}\). For \(u\in\Homc(I,J)\) and \(v\in\Homc(J,K)\), composition preserves all the required operations, and applying \eqref{eq:two-inverses} to \eqref{eq:composition} gives
\[
 \Psi_{I,K}(u\circ v)=\Psi_{J,K}(v)\circ\Psi_{I,J}(u),
 \qquad
 \Psi_{I,I}(\operatorname{id}_{\Down(I)})=\operatorname{id}_I.
\]
The equations are well-typed for every empty case for which the displayed maps exist.

Take the chains \(I=\{r<s\}\) and \(J=\{a<b<c\}\), and let \(f(r)=a\), \(f(s)=c\). The complete inverse-image map is
\[
 \begin{array}{c|cccc}
 D&\varnothing&\{a\}&\{a,b\}&\{a,b,c\}\\ \hline
 f^{-1}(D)&\varnothing&\{r\}&\{r\}&\{r,s\}.
 \end{array}
\]
For \(r\), the witness family consists of the three nonempty lower sets and its intersection is \(\{a\}=\down{a}\). For \(s\), the witness family consists only of \(J\), and its intersection is \(J=\down{c}\). Thus the reconstruction gives exactly the two specified values. The maximum-element description here applies to nonempty lower subsets of a finite chain: such a subset contains its greatest element and all its predecessors. The lower-subset qualification is needed for that description.

\section{Exact witnesses for the operation requirements}

Put \(\mathbf 1=\{*\}\), with its unique partial order, and \(\mathbb N=\{0,1,2,\ldots\}\), with its usual order. Define
\[
 U_{\mathbb N}:\Down(\mathbb N)\to\Down(\mathbf 1),\qquad
 U_{\mathbb N}(D)=
 \begin{cases}\mathbf 1,&D=\mathbb N,\\ \varnothing,&D\ne\mathbb N.\end{cases}
\]
An intersection of lower subsets of \(\mathbb N\) equals \(\mathbb N\) exactly when every member equals \(\mathbb N\); for an empty family, both conditions hold. Hence \(U_{\mathbb N}\) preserves arbitrary intersections. Every proper lower subset omits some \(n\in\mathbb N\) and is then contained in \(\{0,\ldots,n-1\}\), interpreted as empty for \(n=0\). A finite union of proper lower subsets is proper, and the empty union is proper. Therefore \(U_{\mathbb N}\) preserves all finite unions, including the empty union. But
\[
 \bigcup_{n\in\mathbb N}\down{n}=\mathbb N,
 \qquad
 U_{\mathbb N}(\down{n})=\varnothing\quad(n\in\mathbb N),
\]
so it does not preserve this union. It cannot be the inverse image of a function \(f:\mathbf 1\to\mathbb N\): for \(k=f(*)\), the lower set \(\down{k}\) has inverse image \(\mathbf 1\) but has value \(\varnothing\) under \(U_{\mathbb N}\).

On the usual order of \(\mathbb Z\), define
\[
 U_+(D)=
 \begin{cases}\mathbf 1,&D=\mathbb Z,\\ \varnothing,&D\ne\mathbb Z,\end{cases}
 \qquad
 U_-(D)=
 \begin{cases}\mathbf 1,&D\ne\varnothing,\\ \varnothing,&D=\varnothing.\end{cases}
 \qquad
 (D\in\Down(\mathbb Z)).
\]
The proof that \(U_+\) preserves arbitrary intersections is the same universal-membership argument just given. Every proper lower subset of \(\mathbb Z\) is bounded above: an omitted integer \(n\) excludes all integers at least \(n\). A finite union of proper lower subsets is therefore proper, so \(U_+\) preserves finite unions, including the empty union. The family \((\down{n})_{n\in\mathbb N}\) has union \(\mathbb Z\), while every member has value \(\varnothing\). Thus arbitrary-union preservation fails. No function \(f:\mathbf 1\to\mathbb Z\) induces \(U_+\), because \(\down{f(*)}\) is a proper lower set containing \(f(*)\).

A union is nonempty exactly when at least one member is nonempty, including the assertion that the empty union is empty. Thus \(U_-\) preserves arbitrary unions. Every finite family of nonempty lower subsets of \(\mathbb Z\) has nonempty intersection: for a nonempty finite family, choose an element of each member and take the minimum of these finitely many integers; that minimum belongs to every member. For the empty family, the intersection is \(\mathbb Z\). If any member is empty, the intersection is empty. This proves preservation of all finite intersections, including the empty intersection. However,
\[
 \bigcap_{n\in\mathbb N}\down{(-n)}=\varnothing,
 \qquad
 U_-(\down{(-n)})=\mathbf 1\quad(n\in\mathbb N).
\]
Indeed, for any integer \(k\), an integer \(n>\max(0,-k)\) satisfies \(-n<k\), excluding \(k\) from the intersection. Hence this infinite intersection is not preserved. For a proposed inducing function with value \(k\), the nonempty lower set \(\down{(k-1)}\) has value \(\mathbf 1\) under \(U_-\) and empty inverse image. This checks nonexistence of such a function directly.

Finally, the constant function with value \(\varnothing\) on \(\Down(\mathbf 1)\) preserves all unions and all nonempty intersections, but fails to preserve the empty intersection. The constant function with value \(\mathbf 1\) preserves all intersections and all nonempty unions, but fails to preserve the empty union. The assertions follow by computing each constant family and its empty operation. These examples verify separately the roles of the two nullary requirements.

\section{Reversible maps between the integer examples}

Define monotone maps
\[
 e:\mathbb N\to\mathbb Z,\quad e(n)=n,
 \qquad
 r:\mathbb Z\to\mathbb N,\quad r(z)=\max(z,0),
 \qquad c=e\circ r:\mathbb Z\to\mathbb Z.
\]
The image of \(e\) is \(\mathbb Z_{\geq0}\), and the image of \(r\) is \(\mathbb N\). Restricting the codomain of \(e\) to \(\mathbb Z_{\geq0}\) and the domain of \(r\) to that set gives inverse bijections: both composites fix every nonnegative integer. The equality \(r\circ e=\operatorname{id}_{\mathbb N}\) gives \(c\circ c=c\), with \(\im(c)=\mathbb Z_{\geq0}\). Their inverse-image maps are
\[
 T=e^{-1}:\Down(\mathbb Z)\to\Down(\mathbb N),\quad T(A)=A\cap\mathbb N,
 \qquad
 S=r^{-1}:\Down(\mathbb N)\to\Down(\mathbb Z).
\]
For a lower subset \(B\) of \(\mathbb N\),
\begin{equation}\label{eq:S-explicit}
 S(B)=
 \begin{cases}
 \varnothing,&B=\varnothing,\\
 \mathbb Z_{<0}\cup B,&B\ne\varnothing.
 \end{cases}
\end{equation}
Every nonempty lower subset of \(\mathbb N\) contains \(0\); this proves the formula on negative integers, while on nonnegative integers \(r\) is the identity. Composition of inverse images gives
\[
 T\circ S=\operatorname{id}_{\Down(\mathbb N)},
 \qquad S\circ T=c^{-1}:\Down(\mathbb Z)\to\Down(\mathbb Z).
\]
In particular, \(\im(T)=\Down(\mathbb N)\), and
\[
 \im(S)=\{\varnothing\}\cup
 \{\mathbb Z_{<0}\cup B:B\in\Down(\mathbb N),\ B\ne\varnothing\}.
\]
The maps \(S:\Down(\mathbb N)\to\im(S)\) and \(T|_{\im(S)}:\im(S)\to\Down(\mathbb N)\) have both inverse identities: the first follows from \(TS=\operatorname{id}\), and the second is \(ST(S(B))=S(B)\).

A lower subset \(A\) of \(\mathbb Z\) satisfies \(A\cap\mathbb N=\mathbb N\) exactly when \(A=\mathbb Z\): containing every nonnegative integer and being lower also forces every negative integer to belong. Formula \eqref{eq:S-explicit} shows \(S(B)=\mathbb Z\) exactly when \(B=\mathbb N\). Therefore
\begin{equation}\label{eq:N-Z-examples}
 U_+=U_{\mathbb N}\circ T,
 \qquad U_{\mathbb N}=U_+\circ S.
\end{equation}
These are identities of maps on the full displayed domains, including their empty lower sets.

Define
\[
 \begin{aligned}
 D&:\Down(\mathbb Z)\to\Down(\mathbb Z),&D(A)&=\{-z:z\notin A\},\\
 C&:\Down(\mathbf 1)\to\Down(\mathbf 1),&C(E)&=\mathbf 1\setminus E.
 \end{aligned}
\]
To check lowerness of \(D(A)\), let \(y\leq -z\) with \(z\notin A\). Then \(-y\geq z\). Membership \(-y\in A\) would imply \(z\in A\), so \(-y\notin A\), and \(y\in D(A)\). For every integer \(x\), membership gives \(x\in D(D(A))\) exactly when \(x\in A\). Thus \(D^2=\operatorname{id}\), and also \(C^2=\operatorname{id}\). Both maps have full images. Complementation and the bijection \(z\mapsto-z\) give
\[
 D(\bigcup_t A_t)=\bigcap_t D(A_t),
 \qquad D(\bigcap_t A_t)=\bigcup_t D(A_t),
\]
and the analogous identities for \(C\). Empty families are included: \(D(\varnothing)=\mathbb Z\), \(D(\mathbb Z)=\varnothing\), and \(C\) exchanges its two arguments. Also
\[
 D(\down{n})=\down{(-n-1)}\quad(n\in\mathbb Z),
\]
because the integers outside \(\down{n}\) are precisely those at least \(n+1\).

For the full set of functions \(\mathcal M=\{F:\Down(\mathbb Z)\to\Down(\mathbf 1)\}\), the comparison
\[
 \mathcal E:\mathcal M\to\mathcal M,\qquad \mathcal E(F)=C\circ F\circ D
\]
has full image and satisfies \(\mathcal E\circ\mathcal E=\operatorname{id}_{\mathcal M}\). Since \(D(A)=\mathbb Z\) exactly when \(A=\varnothing\), and \(D(A)=\varnothing\) exactly when \(A=\mathbb Z\), direct evaluation yields both transports
\begin{equation}\label{eq:dual-examples}
 U_-=C\circ U_+\circ D,
 \qquad U_+=C\circ U_-\circ D.
\end{equation}
Thus the meet and join examples, and the examples on the two integer orders, are related by the explicitly verified maps above.

\section{Principal elements and primary representation methods}

For a complete lattice \(L\), call an element \(a\in L\) completely join-prime when, for every set \(T\) and every family \((b_t)_{t\in T}\in L^T\), the relation \(a\leq\bigvee_{t\in T}b_t\) implies \(a\leq b_t\) for some \(t\in T\). The empty family is included; in particular, the least element is not completely join-prime. Write \(\scpt(L)\) for the set of such elements. This is the condition called ``completely join-irreducible'' in Raney's Definition 5 and ``supercompact'' in the cited treatments of lower-set lattices \cite{C4LowerRaney1952,C4LowerErne1991,C4LowerEGP2007}.

For every poset \(K\),
\begin{equation}\label{eq:supercompact-principal}
 \scpt(\Down(K))=\Prin(K).
\end{equation}
For a principal lower set \(\down{k}\subseteq\bigcup_t D_t\), the element \(k\) lies in one \(D_t\), and lowerness gives \(\down{k}\subseteq D_t\). Conversely, a completely join-prime lower set \(A\) is nonempty and has the union decomposition \eqref{eq:principal-union}. Its defining property gives \(a\in A\) with \(A\subseteq\down{a}\), hence equality. This proves \eqref{eq:supercompact-principal}, including the case of an empty poset, where both sides are empty.

The exact specialization of the representation by prime elements is the pair
\[
 M_K:\Down(K)\to\Down(\Prin(K)),\qquad
 M_K(A)=\{P\in\Prin(K):P\subseteq A\},
\]
\[
 N_K:\Down(\Prin(K))\to\Down(K),\qquad
 N_K(\mathcal B)=\bigcup_{P\in\mathcal B}P.
\]
The set \(M_K(A)\) is lower in the inclusion order on \(\Prin(K)\), and \(N_K(\mathcal B)\) is lower in \(K\). Equation \eqref{eq:principal-union} proves \(N_KM_K(A)=A\). For the other identity, membership \(\down{k}\in M_KN_K(\mathcal B)\) gives \(k\in P\) for some \(P\in\mathcal B\). Then \(\down{k}\subseteq P\); lowerness of \(\mathcal B\) gives \(\down{k}\in\mathcal B\). The reverse containment follows from the definition of a union. Therefore
\[
 M_KN_K=\operatorname{id}_{\Down(\Prin(K))},
 \qquad N_KM_K=\operatorname{id}_{\Down(K)}.
\]
Both images are full. More explicitly, \(M_K(A)=p_K[A]\) and \(N_K(\mathcal B)=p_K^{-1}(\mathcal B)\). These identities follow from \(\down{k}\subseteq A\) exactly when \(k\in A\), and from lowerness of \(\mathcal B\). They identify the representation with the previously proved order isomorphism \(p_K\), including all empty cases.

The correspondence with Raney's construction is recorded by the explicit map \(M_K\). Raney's Theorem 2 and its proof use the map sending a lattice element to the completely join-prime elements below it, with join as the inverse on the represented image \cite[Theorem 2 and its proof]{C4LowerRaney1952}. The maps \(M_K\) and \(N_K\) above give its exact specialization to \(\Down(K)\). Ern\'e's Theorem 2.1 identifies ordered sets with the corresponding separated Alexandrov spaces; his Theorem 5.7, Lemma 5.8, and Corollary 5.9(1) express the associated adjoint and complete-homomorphism duality \cite{C4LowerErne1991}. The direct lower-set formulation also appears as Proposition 2.2 of Ern\'e, Gehrke, and Pultr \cite{C4LowerEGP2007}. Its point map is obtained by restricting the lower adjoint to supercompact elements. Equations \eqref{eq:supercompact-principal} and \eqref{eq:adjoint-point} identify that restriction exactly with the reconstruction proved here. The full inverse correspondence \(\alpha,\beta\) above supplies the adjoint calculation explicitly.

\paragraph{The upper-set formulation.}
Bezhanishvili and Harding's Theorem~2.4 gives the same morphism
correspondence on its poset restriction, using upper sets
\cite[Definitions~2.1--2.3 and Theorem~2.4, p.~965]{LowerSetsBezhanishviliHarding2020}.
Here is the exact passage between the two formulations. For a poset
\(K\), let \(K^{\mathrm{op}}\) have the same elements and the order
\(x\leq_{K^{\mathrm{op}}}y\) precisely when \(y\leq_K x\).
A subset is lower in \(K\) precisely when it is upper in
\(K^{\mathrm{op}}\). Consequently
\[
 \delta_K:\operatorname{Down}(K)\longrightarrow
 \operatorname{Up}(K^{\mathrm{op}}),\quad D\longmapsto D,
 \qquad
 \epsilon_K:\operatorname{Up}(K^{\mathrm{op}})\longrightarrow
 \operatorname{Down}(K),\quad D\longmapsto D
\]
are inverse complete-lattice isomorphisms: both operations are union and
intersection of the identical subsets, including their empty values.
The identical graph defines a bijection
\(f\mapsto f^{\mathrm{op}}\) from
\(\operatorname{Mon}(I,J)\) to
\(\operatorname{Mon}(I^{\mathrm{op}},J^{\mathrm{op}})\).
Indeed, reversing both inequalities in the monotonicity condition proves
the condition in either direction, and reversing both orders twice
recovers the original graph.

For complete homomorphisms the corresponding bijection is
\[
 u\longmapsto\delta_I\circ u\circ\epsilon_J,
 \qquad
 v\longmapsto\epsilon_I\circ v\circ\delta_J.
\]
Its domains are, respectively, the complete homomorphisms
\(\operatorname{Down}(J)\to\operatorname{Down}(I)\) and
\(\operatorname{Up}(J^{\mathrm{op}})\to
\operatorname{Up}(I^{\mathrm{op}})\).
Cancellation of the adjacent inverse pairs proves both composite
identities and hence their full images. For every lower subset \(D\) of
\(J\), membership of an element \(i\) in either side proves
\[
 \delta_I\circ f^{-1}\circ\epsilon_J
       =(f^{\mathrm{op}})^{-1}.
\]
Thus these bijections transport the complete morphism correspondence,
including its inverse, exactly.

The source's point reconstruction also agrees with the one above.
Its poset \(X_L\) of completely join-prime elements carries the reverse
of the lattice order. For \(L=\operatorname{Down}(K)\), its elements
are exactly \(\downarrow_K k\), as proved in \eqref{eq:supercompact-principal}.
The map
\[
 s_K:K^{\mathrm{op}}\longrightarrow X_{\operatorname{Down}(K)},
 \quad k\longmapsto\downarrow_K k
\]
has inverse \(\downarrow_K k\mapsto k\), with full images and both
identities by uniqueness of the principal generator. It is an order
isomorphism because
\(k\leq_{K^{\mathrm{op}}}l\) is equivalent to
\(\downarrow_K l\subseteq\downarrow_K k\).
The source's unit \(k\mapsto\uparrow_{K^{\mathrm{op}}}k\) is exactly
\(s_K\), and its restriction of the left adjoint sends
\(\downarrow_I i\) to \(\downarrow_J f(i)\) by the proved formula
\(L_u(A)=\downarrow_J f[A]\). The principal-generator inverse
therefore recovers the identical value \(f(i)\).

\section{Lower-family notation and comparison maps}

For the lower-family notation in Hua's formulation, let
\[
 \mathfrak P_{\mathrm f}(K)=\{A\subseteq K:\ \forall x,y\in K,\ (y\in A\text{ and }x\leq_K y)\Longrightarrow x\in A\}.
\]
The symbol is used here with exactly this displayed predicate. The comparison maps
\[
 j_K:\mathfrak P_{\mathrm f}(K)\to\Down(K),\quad A\mapsto A,
 \qquad
 k_K:\Down(K)\to\mathfrak P_{\mathrm f}(K),\quad D\mapsto D
\]
are well-defined because their membership predicates are identical. Each has full image, each preserves all unions and intersections, and
\[
 j_Kk_K=\operatorname{id}_{\Down(K)},
 \qquad k_Kj_K=\operatorname{id}_{\mathfrak P_{\mathrm f}(K)}.
\]
Let \(\Homc_{\mathcal P}(I,J)\) consist of all functions \(g:\mathfrak P_{\mathrm f}(J)\to\mathfrak P_{\mathrm f}(I)\) preserving every union and intersection, including the empty operations. Define
\[
 \Theta:\Homc_{\mathcal P}(I,J)\to\Homc(I,J),\quad
 \Theta(g)=j_I\circ g\circ k_J,
\]
\[
 \Omega:\Homc(I,J)\to\Homc_{\mathcal P}(I,J),\quad
 \Omega(u)=k_I\circ u\circ j_J.
\]
The composition formulas and the two identities for \(j_K,k_K\) prove
\[
 \Theta\Omega=\operatorname{id}_{\Homc(I,J)},
 \qquad \Omega\Theta=\operatorname{id}_{\Homc_{\mathcal P}(I,J)}.
\]
Their images are therefore full. Under this transport, the source witness family at \(i\) and the reconstructed principal set obey
\[
 j_J[\{B\in\mathfrak P_{\mathrm f}(J):i\in g(B)\}]=\mathcal F_i(\Theta(g)),
\]
\[
 j_J\!\left(\bigcap\{B\in\mathfrak P_{\mathrm f}(J):i\in g(B)\}\right)=S_i(\Theta(g)).
\]
These follow by substitution into the definitions, since \(j_I\) and \(k_J\) preserve the underlying subsets. Thus the intersections, their principal generators, and the recovered functions agree point by point. The source parameters are transported by \(I_{\rm source}=I\) and \(I'_{\rm source}=J\); no reversal of their underlying orders is involved in this notation map.

The handwritten lemma appears on his p.~49 of the Montpellier item with shelfmark 156-6 \cite{GrothCote156-6}. Hua's published Section 85 contains a typed statement and a complete written proof using the intersection of all lower-set witnesses and then their decomposition into principal lower sets \cite[\S85, pp.~411--412]{IS_Hua}. The maps just proved identify its poset instance with the theorem here and identify its written construction with \eqref{eq:witnesses}--\eqref{eq:reconstruct}.

\section{The exact relation with preorder formulations}

A preorder is a reflexive and transitive relation. For a preordered set \(P\), the notation \(\Down(P)\) uses exactly the lower-subset predicate of the first section; closure under arbitrary unions and intersections follows from that predicate by the same membership argument. The notation \(\Mon(P,R)\) means all functions preserving the two given preorders. Write \(\Homc_{\mathrm{pre}}(P,R)\) for all functions \(\Down(R)\to\Down(P)\) preserving every union and intersection, including both empty operations. For posets the identity functions on the underlying maps give inverse bijections \(\Homc_{\mathrm{pre}}(P,R)\leftrightarrow\Homc(P,R)\), because the defining predicates coincide.

For a preordered set \(P\), put \(x\sim y\) when both \(x\leq y\) and \(y\leq x\), and let \(Q(P)\) be the set of equivalence classes. Reflexivity, symmetry, and transitivity of \(\sim\) follow respectively from reflexivity, the symmetric definition, and transitivity of the preorder. The relation \([x]\leq[y]\) defined by \(x\leq y\) is well-defined: replacing either representative uses transitivity and both inequalities defining equivalence. It is reflexive and transitive, and inequalities in both directions give equality of classes. Thus \(Q(P)\) is a poset. Write \(\pi_P:P\to Q(P)\), \(\pi_P(x)=[x]\), for the quotient function.

Every lower subset of \(P\) is a union of equivalence classes. Therefore the maps
\[
 \begin{aligned}
 a_P&:\Down(Q(P))\to\Down(P),&E&\mapsto \pi_P^{-1}(E),\\
 b_P&:\Down(P)\to\Down(Q(P)),&D&\mapsto \pi_P[D]
 \end{aligned}
\]
are well-defined. Lowerness of \(\pi_P[D]\) follows by representing a smaller class and using the lowerness of \(D\). Surjectivity of \(\pi_P\) gives \(b_Pa_P(E)=E\); saturation of \(D\) gives \(a_Pb_P(D)=D\). Both maps have full images. The map \(a_P\) preserves all unions and intersections as an inverse image; its inverse \(b_P\) preserves them too, since applying the injective map \(a_P\) to either proposed preservation identity gives that identity. This includes both empty operations.

For a preordered \(I\) and a partially ordered \(J\), a monotone function \(f:I\to J\) is constant on equivalence classes: equivalent arguments give inequalities in both directions between their values. Hence the functions
\[
 \Mon(I,J)\to\Mon(Q(I),J),\quad f\mapsto([i]\mapsto f(i)),
\]
\[
 \Mon(Q(I),J)\to\Mon(I,J),\quad h\mapsto h\circ\pi_I
\]
are well-defined with full images and are inverse in both orders by evaluation. The complete-homomorphism transports have the exact types
\[
 \Homc_{\mathrm{pre}}(I,J)\longrightarrow\Homc(Q(I),J),\quad u\longmapsto b_I\circ u,
\]
\[
 \Homc(Q(I),J)\longrightarrow\Homc_{\mathrm{pre}}(I,J),\quad v\longmapsto a_I\circ v.
\]
Their images are full and their two inverse identities follow from those of \(a_I,b_I\). For \(D\in\Down(J)\), the equality
\[
 f^{-1}(D)=a_I(h^{-1}(D))\qquad(f=h\circ\pi_I)
\]
shows that these transports commute with inverse image. This proves the source-preorder extension found in Hua's statement with an ordered target, and gives its exact relation to the original poset theorem.

For two preorders, their lower sets still determine a unique map on the quotient posets. The maps
\[
 \Homc_{\mathrm{pre}}(I,J)\to\Homc(Q(I),Q(J)),\quad u\mapsto b_I\circ u\circ a_J,
\]
\[
 \Homc(Q(I),Q(J))\to\Homc_{\mathrm{pre}}(I,J),\quad v\mapsto a_I\circ v\circ b_J
\]
have full images and both inverse identities, by canceling the adjacent inverse pairs \(a_I,b_I\) and \(a_J,b_J\). For \(u\in\Homc_{\mathrm{pre}}(I,J)\), define
\[
 \bar u=b_I\circ u\circ a_J:\Down(Q(J))\to\Down(Q(I)),
 \qquad \bar f=\Psi_{Q(I),Q(J)}(\bar u).
\]
For any monotone \(f:I\to J\), the equality \(f^{-1}=u\) is equivalent to
\begin{equation}\label{eq:lift-fibre}
 \pi_J\circ f=\bar f\circ \pi_I.
\end{equation}
For the forward implication and every \(E\in\Down(Q(J))\), the equality \(f^{-1}=u\) gives
\[
 \begin{aligned}
 (\pi_J\circ f)^{-1}(E)
 &=u(a_J(E))=a_I\bigl(\bar u(E)\bigr)\\
 &=a_I\bigl(\bar f^{-1}(E)\bigr)
 =(\bar f\circ \pi_I)^{-1}(E).
 \end{aligned}
\]
The source-preorder extension already proved, with target poset \(Q(J)\), gives \eqref{eq:lift-fibre}. Conversely, each \(D\in\Down(J)\) equals \(a_J(b_J(D))\); equation \eqref{eq:lift-fibre} gives
\[
 \begin{aligned}
 f^{-1}(D)
 &=(\pi_J\circ f)^{-1}(b_J(D))
 =a_I\bigl(\bar f^{-1}(b_J(D))\bigr)\\
 &=a_I\bigl(\bar u(b_J(D))\bigr)=u(D).
 \end{aligned}
\]

Define the fiber and the set of tuples by
\[
 \mathcal F(u)=\{f\in\Mon(I,J):f^{-1}=u\},
 \qquad
 \mathcal T(u)=\prod_{i\in I}\pi_J^{-1}(\{\bar f(\pi_I(i))\}).
\]
The map \(X_u:\mathcal F(u)\to\mathcal T(u)\) sends \(f\) to \((f(i))_{i\in I}\); the map \(Y_u:\mathcal T(u)\to\mathcal F(u)\) sends \((y_i)_{i\in I}\) to \(i\mapsto y_i\). This function is monotone because \(i\leq i'\) gives \([y_i]\leq[y_{i'}]\), which is exactly \(y_i\leq_J y_{i'}\) by the definition of the quotient order. Both inverse identities are pointwise equalities, so both images are their full codomains. For \(I=\varnothing\), the product consists of the empty tuple and the fiber consists of the empty function. This describes the exact set of lifts without asserting a simultaneous choice of representatives.

The uniqueness failure for a preorder target is witnessed by the two-element preorder \(P=\{p,q\}\) with every ordered pair related. Its only lower sets are \(\varnothing\) and \(P\). The identity function and the transposition of \(p,q\) are distinct monotone functions \(P\to P\), and both have the identity as their inverse-image map on \(\Down(P)\). Their quotient maps on the one-element poset \(Q(P)\) are equal, as the preceding fiber formula also verifies.

\endgroup
\space
\chapter{Extensions and common refinements of definable figures}
\label{chap:cell-refinements}

Finite definable cell figures admit a unique coarsest extension of a
subdivision prescribed on a closed union of cells, and finite families on
the same support have common subdivisions. We prove Grothendieck's
extension formula in this setting, exhibit all carriers and their
universal factorizations, and give inverse maps between the cell and
closure-family presentations. Coste's compatible triangulation theorem
supplies the common refinement over an arbitrary o-minimal real closed
field. We calculate the relative closures and cube charts and relate the
extension to Baro's normal triangulations and the cone method of
Delfs and Knebusch. An interval subdivision refutes the full
order-reflection range in Grothendieck's proposed At~14~bis.
Explicit examples test
closedness, finiteness, the topology of cell closures, and ordinary
compactness over a non-Archimedean field.

\section{Finite definable figures and their subdivisions}\label{cf:section}

Grothendieck's extension formula replaces a prescribed subfigure and retains
the other strata. It is visible in axiom C4 on his p.~47 of
\emph{Vers une g\'eom\'etrie des formes}, cote~156-4
\cite[cote~156-4, his p.~47, scan~48]{GrothCote156-4}.
Hua records the formula and its later occurrence in his discussion of
subdivision \cite[\S84, printed p.~410]{IS_Hua}.
We prove it for the finite definable cell figures specified below, including
its universal carrier map and its exact translation into families of
closures. Coste's compatible definable triangulation theorem supplies common
subdivisions \cite[Theorem~4.4, pp.~42--44]{C4RefCoste}.
The closed-union extension is established directly from the partition and
frontier conditions.

The relation to Baro's normal triangulations is also explicit.
His Theorem~4.3 supplies triangulations compatible with prescribed definable
subsets of a polyhedron, and his Proposition~5.4 extends a normal
triangulation of a closed subcomplex \cite[pp.~14--18]{C4RefBaro}.
Baro attributes its cone induction to Delfs and Knebusch's
Lemma~II.4.3 \cite[pp.~110--111]{C4RefDelfsKnebusch}; the explicit
simplex-coordinate map below identifies the two cone formulas.
Section~\ref{cf:baro} constructs the carrier from that extension to ours,
with its support map and its fibers. Thus the common-refinement conclusion
is obtained from established triangulation results; the content developed
here is the complete relative-closure calculation, the coarsest-extension
property, and the explicit translations of their data and maps.
These figure assertions are also proved in \cite[Proposition~6.5]{IS_EarlierAI}.

Throughout, \(\mathcal R\) is a fixed o-minimal expansion of a real closed
field \(R\), and \(X\subseteq R^N\) is definable.
Definability allows the parameters in the given data.
We use the order topology of \(R\), its product topology, and the induced
topology on \(X\). Write \(\operatorname{cl}_X A\) for relative closure.
Put \(Q_d=(0,1)^d\) for \(d>0\), and let \(Q_0=R^0\) be a singleton.

\begin{definition}\label{cf:def}
A \emph{cell figure} \(\mathcal F\) on \(S\subseteq X\) is a finite partition
of a relatively closed definable set \(S\) into nonempty definable sets
\(C\), each admitting a definable homeomorphism
\(\phi_C:Q_{d_C}\to C\), such that
\[
 \operatorname{cl}_X C
   =\bigcup\{D\in\mathcal F:D\subseteq\operatorname{cl}_X C\}.
\]
The empty support has the empty figure.
A \emph{subdivision} \(\mathcal H\) of \(\mathcal F\), written
\(\mathcal H\preceq\mathcal F\), is a cell figure on the same entire support,
each of whose cells is contained in an old cell.
The charts are witnesses; the figure is the partition by actual subsets.
\end{definition}
\sourcecredit{These finite-partition and cube-chart conventions are those of \cite[Proposition~6.5]{IS_EarlierAI}; the empty-support convention is explicit here.}

\begin{theorem}\label{cf:main}
A specified subdivision of a closed union of cells of a cell figure extends
uniquely to a coarsest subdivision of the entire figure.
Every finite family of cell figures on the same support has a common
subdivision. The empty family on a prescribed relatively closed definable
support also admits a cell figure.
\end{theorem}
\sourcecredit{Grothendieck supplies the extension formula, \citet[cote~156-4, scans~48]{GrothCote156-4}; Coste supplies compatible triangulation, \citet[Theorem~4.4]{C4RefCoste}.}

The extension retains each cell outside the closed union. Closedness
keeps every prescribed inside closure inside, while the frontier
condition partitions each retained outside closure by the new cells.
For common refinements, the old cells become marked sets in a closed
bounded set to which Coste's theorem applies. Its simplex closures may
meet the boundary of the bounding cube, so the relative-closure
calculation (18)--(19) is essential when pulling them back.

\subsection{Carriers and their coordinate maps}

\begin{lemma}\label{cf:carriers}
For \(\mathcal H\preceq\mathcal F\), the carrier
\[
 r_{\mathcal H\mathcal F}:\mathcal H\longrightarrow\mathcal F,
 \qquad r_{\mathcal H\mathcal F}(H)=
          \text{the unique \(C\) containing \(H\)}
\]
is surjective and satisfies
\[
 C=\coprod_{r_{\mathcal H\mathcal F}(H)=C}H.                 \tag{1}
\]
For \(\mathcal J\preceq\mathcal H\preceq\mathcal F\),
\[
 r_{\mathcal J\mathcal F}
  =r_{\mathcal H\mathcal F}r_{\mathcal J\mathcal H},
 \qquad r_{\mathcal F\mathcal F}=\mathrm{id}.
                                                               \tag{2}
\]
It preserves closure incidence. Mutual refinement identifies the
partitions as families of actual subsets.
\end{lemma}

\begin{proof}
Existence of a carrier is the subdivision condition. Two possible
carriers would meet in the nonempty cell \(H\), so the partition property
makes them equal. For \(x\in C\), the unique \(\mathcal H\)-cell containing
\(x\) has carrier \(C\). This proves both inclusions in (1) and
surjectivity. The chain of containments
\(J\subseteq r_{\mathcal J\mathcal H}(J)
 \subseteq r_{\mathcal H\mathcal F}r_{\mathcal J\mathcal H}(J)\)
proves (2).
If \(H'\subseteq\operatorname{cl}_X H\), then
\(H'\subseteq\operatorname{cl}_X r(H)\).
That closure is a union of whole old cells and meets \(r(H')\);
therefore \(r(H')\subseteq\operatorname{cl}_X r(H)\).
Under mutual refinement, write \(H\subseteq C\subseteq H'\).
The two \(\mathcal H\)-cells meet, hence \(H=H'\), and then \(H=C\).
Doing this for every cell proves equality of the partitions.
\end{proof}

The underlying support map is \(\mathrm{id}_S:S\to S\), its own inverse.
For charts \(\psi_H:Q_e\to H\) and \(\phi_C:Q_d\to C\), \(C=r(H)\),
the inclusion has the coordinate map
\[
 \phi_C^{-1}\psi_H:Q_e\longrightarrow Q_d,                 \tag{3}
\]
whose inverse on its image is \(\psi_H^{-1}\phi_C\).
The identity \(\phi_C(\phi_C^{-1}\psi_H)=\psi_H\) proves that this is the
actual inclusion. Intermediate chart maps cancel in compositions.
A carrier between cell sets need not be injective: (1) gives its entire
fiber as the cells partitioning \(C\). An inverse on its image exists
exactly when every such fiber has one member, which by (1) is exactly
equality of the two partitions.

\subsection{The coarsest extension on a closed union}

Let \(A\subseteq S\) be a closed union of \(\mathcal F\)-cells.
Closedness in \(S\) suffices because \(S\) is closed in \(X\).
Set
\[
 \mathcal F_A=\{C\in\mathcal F:C\subseteq A\},\qquad
 \mathcal F_{\mathrm{out}}=\mathcal F\setminus\mathcal F_A.
\]
Closedness of \(A\) and the frontier condition make \(\mathcal F_A\)
a figure on \(A\).
Let \(\mathcal G\preceq\mathcal F_A\) be the prescribed subdivision, with
carrier \(u:\mathcal G\to\mathcal F_A\).

\begin{proposition}\label{cf:extension}
The coarsest extension is
\[
 E_A(\mathcal G)=\mathcal E
    =\mathcal G\cup\mathcal F_{\mathrm{out}}.              \tag{4}
\]
Its carrier \(e:\mathcal E\to\mathcal F\) is \(u\) on
\(\mathcal G\) and the identity on the retained old cells.
Every extension \(\mathcal H\preceq\mathcal F\) with
\(\mathcal H|_A=\mathcal G\) has the unique carrier
\[
 v:\mathcal H\to\mathcal E,\qquad
 v(H)=
 \begin{cases}
 H,&H\subseteq A,\\
 r_{\mathcal H\mathcal F}(H),&H\subseteq S\setminus A,
 \end{cases}
 \quad ev=r_{\mathcal H\mathcal F}.                        \tag{5}
\]
\end{proposition}
\sourcecredit{The retained-outside extension formula is Grothendieck's, \citet[cote~156-4, scans~48]{GrothCote156-4}.}

\begin{proof}
The two families in (4) partition the disjoint sets \(A\) and
\(S\setminus A\), respectively. They are finite, definable, and retain
their given cube charts. For \(G\in\mathcal G\),
\(\operatorname{cl}_XG=\operatorname{cl}_A G\), since \(A\) is closed
in \(X\); the latter is a union of \(\mathcal G\)-cells.
For a retained cell \(C\), (1) gives the exact equality
\[
 \operatorname{cl}_X C
 =\bigcup_{\substack{D\in\mathcal F_{\mathrm{out}}\\
                    D\subseteq\operatorname{cl}_X C}}D
  \ \cup\
   \bigcup_{\substack{D\in\mathcal F_A\\
                    D\subseteq\operatorname{cl}_X C}}
   \ \bigcup_{u(G)=D}G.                                  \tag{6}
\]
Thus all closures have the frontier property, and \(\mathcal E\) is a
subdivision with the displayed carrier.

Each \(H\in\mathcal H\) lies in one old cell, so it is wholly inside \(A\)
or wholly outside. In the first case it belongs to the prescribed
\(\mathcal G\); in the second its old carrier is a retained cell.
Hence (5) takes values in \(\mathcal E\) and contains \(H\).
The uniqueness of carriers proves its uniqueness and the factorization.
Every competing extension therefore refines \(\mathcal E\).
Two coarsest extensions refine each other, and
Lemma~\ref{cf:carriers} makes their partitions equal.
\end{proof}

Restriction is inverse to \(E_A\) on its exact image.
More precisely, let \(\mathscr S_A\) be the set of subdivisions of
\(\mathcal F_A\), and let \(\mathscr E_A\) be the subdivisions of
\(\mathcal F\) which retain every old outside cell. Then
\[
 E_A:\mathscr S_A\longrightarrow\mathscr E_A,\qquad
 R_A:\mathscr E_A\longrightarrow\mathscr S_A,\quad
 R_A(\mathcal T)=\{T\in\mathcal T:T\subseteq A\}
\]
satisfy \(R_AE_A=\mathrm{id}_{\mathscr S_A}\) and
\(E_AR_A=\mathrm{id}_{\mathscr E_A}\), directly from the two disjoint
parts of (4). These maps preserve the refinement order: inside \(A\)
this is the given carrier and outside it is the identity.
On all extensions, restriction has the same formula, while its fibers
allow further subdivisions of the outside cells; (5) describes their
maps to the particular member \(E_A(\mathcal G)\).
The coordinate maps of \(e\) and \(v\) are exactly (3), with the inverse
on the stated image. For \(A=\varnothing\), (4) is \(\mathcal F\);
for \(A=S\), it is \(\mathcal G\).

\subsection{The closed-stratum presentation and its inverse}

Here we use the dimension facts proved by Coste:
dimension is monotone and invariant under definable bijection, finite
unions have the maximum dimension, and
\[
 \dim(\operatorname{cl}_{R^N}C\setminus C)<\dim C,\qquad
 \dim\operatorname{cl}_{R^N}C=\dim C
                                                               \tag{7}
\]
for nonempty definable \(C\)
\cite[Proposition~3.17 and Theorem~3.22, pp.~32--35]{C4RefCoste}.
The relative closure lies between \(C\) and its ambient closure, so it
has the same dimension, and its difference from \(C\) satisfies the
same strict inequality.

\begin{proposition}\label{cf:closure-dictionary}
For a figure \(\mathcal F\), put
\[
 \Gamma_X(\mathcal F)=
       \{\operatorname{cl}_X C:C\in\mathcal F\}.
\]
For a finite family \(\Gamma\) in the image of this map, define
\[
 \Omega_\Gamma(B)
  =B\setminus\bigcup_{\substack{D\in\Gamma\\D\subsetneq B}}D,
 \qquad
 \Omega(\Gamma)=\{\Omega_\Gamma(B):B\in\Gamma\}.             \tag{8}
\]
Then \(C\mapsto\operatorname{cl}_X C\) is a bijection from the cells
onto \(\Gamma_X(\mathcal F)\), with inverse (8).
Consequently \(\Gamma_X\) and \(\Omega\) are inverse maps between the
figures on \(S\) and their image of closed families.
For \(x\in C\), \(\operatorname{cl}_X C\) is the smallest member of
\(\Gamma_X(\mathcal F)\) containing \(x\).
\end{proposition}
\sourcecredit{\citet[Proposition~3.17 and Theorem~3.22, pp.~32--35]{C4RefCoste}.}

\begin{proof}
Distinct cells with the same closure would satisfy
\(D\subseteq\operatorname{cl}_X C\setminus C\) and the reverse
inclusion with \(C,D\) exchanged. Equation (7) would give both
\(\dim D<\dim C\) and \(\dim C<\dim D\). Thus the closure map is
injective.
Let \(B=\operatorname{cl}_X C\).
For \(x\in B\setminus C\), the cell \(D\) containing \(x\) lies in
\(B\) by the frontier condition. Its closure lies in \(B\), and the
injectivity just proved makes that inclusion strict. Hence (8)
removes \(x\).
Conversely, a strict subclosure in \(B\) cannot meet \(C\): the
frontier condition would force it to contain \(C\) and therefore
all of \(B\). Thus (8) removes no point of \(C\).
This proves \(\Omega_\Gamma(B)=C\) and both whole-family inverse
identities. Any old closure containing \(x\in C\) contains the whole
cell \(C\), and then its closure; this proves minimality.
\end{proof}

The domain in Proposition~\ref{cf:closure-dictionary} is explicit.
The two inverse identities are
\[
 \Omega\Gamma_X(\mathcal F)=\mathcal F,\qquad
 \Gamma_X\Omega(\Gamma)=\Gamma
 \quad\bigl(\Gamma\in\{\Gamma_X(\mathcal H):
                         \mathcal H\text{ a figure on }S\}\bigr).
                                                               \tag{9}
\]
For a subdivision the closed-stratum carrier is the conjugate
\[
 c_{\mathcal H\mathcal F}
  =\gamma_{\mathcal F}\,r_{\mathcal H\mathcal F}\,
     \gamma_{\mathcal H}^{-1},\qquad
 \gamma_{\mathcal F}(C)=\operatorname{cl}_X C,              \tag{10}
\]
where \(\gamma^{-1}\) is (8).
The carrier is monotone because \(r\) preserves closure incidence.
This proves the exact relation of the two presentations and their
carrier maps.

Closed unions of cells also have an exact description.
For a downward-closed subfamily \(\Lambda\) of
\(\Gamma_X(\mathcal F)\), its union \(A=\bigcup\Lambda\) is closed
in \(X\) and a union of cells.
Conversely a closed union \(A\) corresponds to
\(\Lambda_A=\{B\in\Gamma_X(\mathcal F):B\subseteq A\}\).
The two operations are inverse: every point of \(A\) lies in a cell
whose closure stays in \(A\). If a cell closure \(B\) lies in
\(\bigcup\Lambda\), its nonempty open cell meets a member
\(D\in\Lambda\); the frontier property puts \(B\subseteq D\), so
downward closure puts \(B\in\Lambda\). This proves both compositions.

In this presentation the extension formula is
\[
 \Gamma_X(E_A(\mathcal G))
  =\Gamma_A(\mathcal G)\ \sqcup\
     \bigl(\Gamma_X(\mathcal F)\setminus
                        \Gamma_A(\mathcal F_A)\bigr).     \tag{11}
\]
Indeed, an inside cell has the same closure in \(A\) and \(X\).
An outside cell keeps its old closure. No such closure is contained
in \(A\), because it contains its nonempty outside cell; thus the
two families in (11) are disjoint.
Injectivity of the old closure map identifies precisely the removed
members. Applying \(\Omega\) to (11) gives (4), and applying
\(\Gamma_X\) to (4) gives (11).
These two operations prove the relation to Grothendieck's
\(F'=G'\cup(F\setminus G)\) formula, as recorded by Hua
\cite[cote~156-4, his p.~47]{GrothCote156-4}\cite[\S84, p.~410]{IS_Hua},
on the defined class of finite cell figures.
Hua's explicit scope statement on that page does not claim a proof
of all the subdivision assertions in the manuscript; the proof on
this class is the one just given.

\begin{proposition}\label{cf:complement}
For the coarsest extension, the closed-stratum carrier is an order
isomorphism on the outside strata, with inverse the identity.
For an inside stratum \(B=\operatorname{cl}_X G\), \(G\in\mathcal G\),
and an outside old stratum \(D\), its mixed incidence is exactly
\[
 B\subseteq D
 \quad\Longleftrightarrow\quad
 c_{\mathcal G\mathcal F_A}(B)\subseteq D.                 \tag{12}
\]
No outside stratum is contained in an inside stratum.
Any extension whose outside carrier is bijective equals the
coarsest extension.
\end{proposition}
\sourcecredit{\citet[cote~156-4, his p.~47]{GrothCote156-4}; \citet[\S84, p.~410]{IS_Hua}.}

\begin{proof}
Outside cells and their closures are retained literally, so their
containment order is retained and both carrier maps are identities.
For (12), the implication from right to left follows from
\(B\subseteq c(B)\), obtained by taking the closure of
\(G\subseteq u(G)\).
For the other implication, \(G\subseteq B\subseteq D\).
The old cell \(u(G)\) meets the old closed stratum \(D\), so the
frontier property puts \(u(G)\subseteq D\), and its closure \(c(B)\)
also lies in \(D\).
An outside stratum contains an outside cell and cannot lie inside
\(A\), whereas every inside stratum lies in \(A\).
Finally, a bijective outside carrier leaves exactly one new cell
over each outside old cell. The fiber equality (1) makes that new
cell the entire old cell. All inside cells are prescribed, proving
equality with (4).
\end{proof}

Grothendieck's proposed At~14~bis on his p.~87 of
cote~156-6 uses the all-target range
\(\xi\in\widetilde G'_t\), \(\eta\in\widetilde F'\)
\cite[cote~156-6, scan~88]{GrothCote156-6}. The typed
order-reflection reading tested here is
\[
 \xi\leq\eta
 \quad\Longleftrightarrow\quad
 \varphi^\#(\xi)\leq\varphi^\#(\eta),
 \qquad
 \xi\in\widetilde G'_t,\quad\eta\in\widetilde F'.
\]
In the present geometric model the exact identification is
\(\widetilde F=\Gamma_X(\mathcal F)\), with inverse
\(\Omega\) from (8), and the stratum map is the conjugate
carrier (10). The inside family \(\widetilde G'_t\) is the image
of \(\Gamma_A(\mathcal G)\) in \(\Gamma_X(E_A(\mathcal G))\):
the inclusion sends each closed subset to itself, and the inverse
on its image is the identity. Closedness of \(A\) proves equality
of its two relative closures, as in (11).
The visible all-target range and the complement
order-isomorphism diagram have been checked on the folio;
this reading does not assign a definitive interpretation to its
overwritten title and subscripts.

\begin{example}[Failure of all-target order reflection]
\label{cf:all-target-control}
Let \(\mathcal F=\{\{0\},(0,1),\{1\}\}\) on \(S=[0,1]\), put
\(A=S\), and prescribe
\[
 \mathcal G=\{\{0\},(0,\tfrac12),\{\tfrac12\},
                         (\tfrac12,1),\{1\}\}.
\]
All five cells have the displayed affine cube charts, the endpoint
closures satisfy the frontier condition, and the finite union \(S\)
is closed. The prescribed extension is \(E_A(\mathcal G)=\mathcal G\).
In its closure-family presentation set
\[
 B=[0,\tfrac12],\qquad D=[\tfrac12,1].
\]
The two open half-intervals both have old carrier \((0,1)\);
therefore
\[
 c(B)=c(D)=[0,1].
\]
Both inequalities \(c(B)\subseteq c(D)\) and
\(c(D)\subseteq c(B)\) hold, whereas neither \(B\subseteq D\) nor
\(D\subseteq B\) holds: \(0\in B\setminus D\) and
\(1\in D\setminus B\).
This refutes the formula asserting order reflection for every pair
of new closed strata. The outside-stratum hypothesis in (12) has a
specific role: its proof uses that the second target is an old closed
stratum, so meeting its open-cell partition forces the entire old
carrier into it. Here both \(B,D\) are prescribed inside strata, and
the displayed nontrivial carrier fiber is the exact obstruction.

The other displayed diagram conditions can be tested independently.
Here both inside families are the entire corresponding figures.
The cartesian square has identity horizontal maps, and its pullback
map is \(B\mapsto(B,c(B))\), with inverse first projection.
Both outside complements are empty, and their unique map is an
order isomorphism. The old closed-stratum set has three members
\(\{0\},\{1\},[0,1]\); the prescribed new set has the five members
\[
 \{0\},\{\tfrac12\},\{1\},[0,\tfrac12],[\tfrac12,1].
\]
The two endpoint fibers of \(c\) are singletons and its remaining
fiber consists of the other three members.
All-target order reflection on this prescribed set would force
any proposed stratum map to be injective: equal images would
give both order inequalities and hence equality by antisymmetry.
No injection from these five elements to the three old elements
exists. Thus the counterexample also excludes replacing the
displayed carrier by another map to the same old stratum set.
\end{example}
\sourcecredit{Grothendieck supplies the all-target order-reflection test at At~14~bis, \citet[cote~156-6, scans~88]{GrothCote156-6}. The five-stratum interval witness is retained from the refinement text.}

\begin{proposition}\label{cf:properfaces}
For \(C\in\mathcal F\), the proper-face support
\[
 A_C=\operatorname{cl}_X C\setminus C
\]
is closed in \(X\) and is a union of cells.
Every subdivision of its induced figure extends while retaining
\(C\).
For the elementary figure consisting of all cells in
\(\operatorname{cl}_X C\), this extension is elementary and is the
unique elementary subdivision with the specified boundary figure.
\end{proposition}
\sourcecredit{The source boundary-extension prescription is Grothendieck's; frontier dimension uses \citet[Proposition~3.17 and Theorem~3.22]{C4RefCoste}.}

\begin{proof}
The frontier condition expresses \(A_C\) as the finite union of the
other cells \(D\) in \(\operatorname{cl}_X C\). By (7),
\(\dim D<\dim C\).
The closure of such a \(D\) stays in \(\operatorname{cl}_X C\).
It cannot meet \(C\), since then the frontier condition would put
\(C\subseteq\operatorname{cl}_X D\) and give
\(\dim C\leq\dim D<\dim C\).
Thus
\[
 A_C=\bigcup_{D\subseteq A_C}\operatorname{cl}_X D
\]
is a finite union of closed sets. Proposition~\ref{cf:extension}
applies and keeps \(C\). In the elementary figure, \(C\) is the only
cell outside \(A_C\) and its closure is the entire support; the
extension is therefore elementary.
An elementary subdivision with that boundary has top cell equal
to the whole support minus the boundary support, namely \(C\).
Its remaining cells are the specified boundary figure. It
therefore equals the constructed extension. The zero-dimensional
case has empty boundary and obeys the same formulas.
\end{proof}

\subsection{A compatible triangulation and the common subdivision}

The established geometric input is Coste's Theorem~4.4:
a closed bounded definable \(Z\subseteq R^N\), with finitely many
definable subsets \(D_i\), has a finite geometric simplicial complex
\(K\), with rational vertices, and a definable homeomorphism
\(h:|K|\to Z\) such that each \(D_i\) is a union of images of open
simplices \cite[\S4.3, Theorem~4.4 and proof, pp.~42--44]{C4RefCoste}.
The ambient field is the arbitrary real closed field fixed in
Coste's \S1.3. The marked subsets need not be closed.
His proof uses coordinates with finite fibers on boundaries,
continuous graph extensions, and conical corrections that make
the maps on closed pieces agree. The construction below applies
that theorem to specified data and then calculates the desired
relative topology.

\begin{proposition}\label{cf:common}
Every finite family \(\mathcal F^{(1)},\ldots,\mathcal F^{(r)}\) of
cell figures on \(S\) admits a common subdivision with explicit
carriers and cube charts.
\end{proposition}
\sourcecredit{\citet[\S4.3, Theorem~4.4 and proof, pp.~42--44]{C4RefCoste}.}

\begin{proof}
For \(S=\varnothing\), use the empty figure and the unique maps on
empty cell sets. For \(N=0\) and nonempty support, the support is
the singleton, every input figure has that one cell, and the same
singleton with identity maps is the answer. Assume henceforth
\(S\ne\varnothing\) and \(N\geq1\).
The scalar map
\[
 b:R\longrightarrow(-1,1),\qquad b(t)=\frac{t}{1+|t|},
 \qquad b^{-1}(u)=\frac{u}{1-|u|}                         \tag{13}
\]
has positive denominators. If \(u=b(t)\), then
\(1-|u|=1/(1+|t|)\), proving \(b^{-1}b(t)=t\).
Conversely \(1+|u/(1-|u|)|=1/(1-|u|)\), proving
\(bb^{-1}(u)=u\).
Both maps are continuous and definable, and the coordinate products
\(b_N,b_N^{-1}\) are inverse homeomorphisms.
Their empty products for \(N=0\) are identities of the singleton.

Set
\[
 X'=b_N(X),\quad S'=b_N(S),\quad
 Z=\operatorname{cl}_{R^N}S',\quad
 \mathcal D=\{S'\}\cup
       \{b_N(C):C\in\mathcal F^{(i)},\ 1\leq i\leq r\}.   \tag{14}
\]
The definability of closure is Coste's Proposition~1.12
\cite[pp.~11--12]{C4RefCoste}; in these coordinates, \(z\in Z\) means that for every
\(\epsilon>0\) there is \(y\in S'\) with
\(|z_j-y_j|<\epsilon\) for every coordinate.
In Coste's proof, the second displayed formula for the closure leaves out the
restriction to positive radii that the description just before it carries, and
as printed it gives the empty set; with that restriction the proof gives the
proposition as stated.
It is closed and lies in \([-1,1]^N\), so it is bounded.
The family \(\mathcal D\) is finite and consists of definable
subsets of \(Z\).
These verify all the hypotheses of Coste's theorem.
Let \(h:|K|\to Z\) be its compatible triangulation.
We include all nonempty faces in \(K\), and use closed simplices
\(\sigma\) and their relative interiors \(\operatorname{ri}\sigma\).
The map \(\sigma\mapsto\operatorname{ri}\sigma\) has inverse
closure in \(|K|\); its inverse identity is verified below.

Select
\[
 I=\{\sigma\in K:h(\operatorname{ri}\sigma)\subseteq S'\},
 \qquad
 E_\sigma=b_N^{-1}h(\operatorname{ri}\sigma)\quad(\sigma\in I).
                                                               \tag{15}
\]
Compatibility with \(S'\) makes these a partition of the entire
support \(S\). They are finite in number, definable and nonempty.
The inverse \(b_N^{-1}\) is used only on
\(S'\subseteq(-1,1)^N\).
For each old figure the carrier is
\[
 r_i(\sigma)=\text{the unique \(C\in\mathcal F^{(i)}\)
                    with }h(\operatorname{ri}\sigma)\subseteq b_N(C).
                                                               \tag{16}
\]
Choose one point of the simplex image; its unique old cell
determines \(C\), and compatibility makes the whole image lie in
that cell. This proves existence and uniqueness.
The map \(\sigma\mapsto E_\sigma\) is bijective from \(I\) to the
new cells, with inverse their unique simplex label, and
\[
 C=\coprod_{r_i(\sigma)=C}E_\sigma.                        \tag{17}
\]

We verify all relative closures.
A closed geometric simplex is closed in its affine span, hence in
the ambient space: its barycentric coordinates are continuous
affine functions, and it is defined by nonnegative coordinate
inequalities and their sum being one.
For \(z\in\sigma\), let \(a\) be its vertex barycenter. Then
\[
 z_\delta=(1-\delta)z+\delta a\in\operatorname{ri}\sigma
 \quad(0<\delta<1).
\]
For any \(\epsilon>0\), choose
\[
 0<\delta<
 \min\left(1,\frac{\epsilon}{1+\max_j|a_j-z_j|}\right).
\]
Every coordinate of \(z_\delta-z\) has magnitude less than
\(\epsilon\). This neighborhood argument works over the given
ordered field and proves
\(\operatorname{cl}_{|K|}\operatorname{ri}\sigma=\sigma\).
The case of a point is immediate; for \(N=0\) the whole construction
is this singleton case.
Thus, by \(h\) and the closedness of \(Z\),
\[
 \operatorname{cl}_{R^N}h(\operatorname{ri}\sigma)=h(\sigma).
\]
Since \(b_N\) identifies \(X\) with \(X'\),
\[
 b_N(\operatorname{cl}_X E_\sigma)
       =X'\cap h(\sigma)=S'\cap h(\sigma).                \tag{18}
\]
The last equality follows from
\(\operatorname{cl}_X E_\sigma\subseteq S\), because \(S\)
is closed in \(X\).
Partition \(\sigma\) into the relative interiors of its faces.
Each face image is wholly in \(S'\) or disjoint from it.
Applying \(b_N^{-1}\) to (18) therefore gives
\[
 \operatorname{cl}_X E_\sigma
       =\bigcup_{\substack{\tau\leq\sigma\\\tau\in I}}E_\tau.
                                                               \tag{19}
\]
Only selected faces occur. Every evaluation of \(b_N^{-1}\) has
its argument in its stated open-cube domain.

It remains to give the cube charts.
For an ordered vertex list \(v_0,\ldots,v_d\) of \(\sigma\), put
\(P_j=t_1\cdots t_j\) and
\[
 \lambda_0=1-t_1,\qquad
 \lambda_i=P_i(1-t_{i+1})\ (1\leq i<d),\qquad
 \lambda_d=P_d.
\]
These positive coefficients sum to one by telescoping. The map
\[
 \theta_\sigma:Q_d\longrightarrow\operatorname{ri}\sigma,
 \qquad \theta_\sigma(t)=\sum_{i=0}^d\lambda_i v_i          \tag{20}
\]
has inverse
\[
 t_j=\frac{\lambda_j+\cdots+\lambda_d}
           {\lambda_{j-1}+\cdots+\lambda_d},\quad 1\leq j\leq d.
                                                               \tag{21}
\]
Writing \(s_j=\sum_{i=j}^d\lambda_i\), \(s_0=1\), shows that
the ratios in (21) lie in \((0,1)\), that
\(P_j=s_j\), and that the successive differences recover every
\(\lambda_i\). Conversely the sums from (20) telescope to \(P_j\),
so (21) recovers each \(t_j\).
Barycentric coordinates are continuous definable affine
coordinates: choose an invertible \(d\)-by-\(d\) minor in the
matrix with columns \(v_i-v_0\); its inverse gives
\(\lambda_1,\ldots,\lambda_d\), and
\(\lambda_0=1-\sum_{i=1}^d\lambda_i\).
All denominators in (21) are positive. Thus both maps are
continuous and definable. For \(d=0\) they are the unique inverse
maps of singletons.

The required charts and their inverses are
\[
 \chi_\sigma=b_N^{-1}h\theta_\sigma:Q_d\to E_\sigma,\qquad
 \chi_\sigma^{-1}=\theta_\sigma^{-1}h^{-1}b_N|_{E_\sigma}.
                                                               \tag{22}
\]
The inclusion into an old carrier \(C\), with chart \(\phi_C\),
has coordinate expression \(\phi_C^{-1}\chi_\sigma\) and inverse
\(\chi_\sigma^{-1}\phi_C\) on its image.
Equations (15), (19), and (22) prove every requirement for a
cell figure. Equations (16)--(17) prove subdivision of the
entire support for every old partition.
For \(r=0\) the marked family in (14) consists only of \(S'\),
so the same argument gives a figure on the prescribed support.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cf:main}]
\label{proof:cf:main}
Theorem~\ref{cf:main} follows from
Propositions~\ref{cf:extension} and~\ref{cf:common}.
\end{proof}
In particular, every finite collection of subdivisions of one
figure has a common subdivision.
Grothendieck calls an atelier \emph{mod\'er\'e} when subdivisions
of the same figure always admit a common subdivision
\cite[cote~156-4, his p.~69, scan~70]{GrothCote156-4}.
The conclusion just proved verifies that property for the
subdivision relation of Definition~\ref{cf:def}.

\subsection{Coordinate choices and their exact transitions}
\label{cf:coordinate-choices}

Another bounding homeomorphism is
\[
 s(t)=\frac{t}{\sqrt{1+t^2}},\qquad
 s^{-1}(v)=\frac{v}{\sqrt{1-v^2}}\quad(-1<v<1).             \tag{23}
\]
The positive square root and
\(1-s(t)^2=1/(1+t^2)\) prove \(s^{-1}s(t)=t\).
Substitution in the other direction proves \(ss^{-1}(v)=v\).
The following formulas compare it with (13) on the entire
closed bounding interval:
\[
 \rho(u)=\frac{u}{\sqrt{(1-|u|)^2+u^2}},\qquad
 \kappa(v)=\frac{v}{\sqrt{1-v^2}+|v|}
 \quad(-1\leq u,v\leq1).                                \tag{24}
\]
For \(a=|u|\), put \(D=\sqrt{(1-a)^2+a^2}>0\).
Then \(D\geq a\), \(|\rho(u)|=a/D\), and
\(\sqrt{1-\rho(u)^2}=(1-a)/D\). Therefore
\[
 \kappa(\rho(u))=\frac{u/D}{(1-a+a)/D}=u.
\]
For \(c=|v|\), \(e=\sqrt{1-v^2}\), \(E=e+c>0\), put \(u=v/E\).
Then \(|u|=c/E\), \(1-|u|=e/E\), and
\(\sqrt{(1-|u|)^2+u^2}=1/E\), so \(\rho(\kappa(v))=v\).
These computations include \(0\) and both endpoints; \(\rho\) and
\(\kappa\) fix \(1\) and \(-1\).
The square root is continuous on the nonnegative elements of a
real closed field: away from zero use
\[
 |\sqrt{x}-\sqrt{y}|=\frac{|x-y|}{\sqrt{x}+\sqrt{y}},
\]
and at zero use \(0\leq x<\eta^2\Rightarrow\sqrt{x}<\eta\).
All other denominators in (24) are positive. Thus (24) are inverse
definable homeomorphisms of the closed interval, and their products
\(\rho_N,\kappa_N\) are inverse homeomorphisms of the closed cube.
On the open cube,
\[
 \rho_N=s_Nb_N^{-1},\qquad\kappa_N=b_Ns_N^{-1}.            \tag{25}
\]

Write \(Z_b=\operatorname{cl}_{R^N}b_N(S)\) and
\(Z_s=\operatorname{cl}_{R^N}s_N(S)\).
Both closures lie in the closed cube. Pulling back neighborhoods by
a homeomorphism and its inverse proves that it transports closure,
so (25) gives
\[
 \rho_N(Z_b)=Z_s,\qquad \kappa_N(Z_s)=Z_b.
\]
From \(h_b:|K|\to Z_b\), define
\[
 h_s=\rho_Nh_b,\qquad h_s^{-1}=h_b^{-1}\kappa_N.           \tag{26}
\]
Every marked subset in (14) is carried to the corresponding
\(s_N\)-image. For every selected simplex,
\[
 s_N^{-1}h_s(\operatorname{ri}\sigma)
       =b_N^{-1}h_b(\operatorname{ri}\sigma).              \tag{27}
\]
Thus the new cells, carrier labels, and cube charts using the same
\(\theta_\sigma\) are literally equal on \(S\).
This proves the relation between the two bounding constructions,
including the boundary of the closed set being triangulated.

There is a second useful simplex chart.
For \(u=(u_1,\ldots,u_d)\in Q_d\), put
\[
 \lambda_0=\prod_{j=1}^d(1-u_j),\qquad
 \lambda_i=u_i\prod_{j=i+1}^d(1-u_j)\quad(1\leq i\leq d).
                                                               \tag{28}
\]
Its inverse is
\[
 u_i=\frac{\lambda_i}{\lambda_0+\cdots+\lambda_i}.
\]
All denominators are positive, and the ratio lies in \((0,1)\)
because the sum includes the positive \(\lambda_0\).
The cumulative sums in (28) equal
\(\prod_{j=i+1}^d(1-u_j)\); this proves both inverse identities
by substitution. The maps are continuous and definable.
For the coordinates \(w\) in (20), \(P_i=w_1\cdots w_i\),
the transition to (28) is
\[
 u_i=\frac{P_i(1-w_{i+1})}{1-P_{i+1}}\ (i<d),\qquad
 u_d=P_d.                                                \tag{29}
\]
The inverse is
\[
 w_1=1-\prod_{k=1}^d(1-u_k),\qquad
 w_j=
 \frac{1-\prod_{k=j}^d(1-u_k)}
      {1-\prod_{k=j-1}^d(1-u_k)}\quad(2\leq j\leq d).     \tag{30}
\]
Equations (29)--(30) result from composing each of the two proved
inverse barycentric charts with the other chart.
Their two composites are therefore identities of \(Q_d\).
They commute with the maps to the actual cell in (22).
For \(d=1\) they are the identity; for \(d=0\) they are the unique
map of a singleton.

For two independent choices \(h_j:|K_j|\to Z_b\), the map between
the entire triangulation spaces is
\[
 T=h_2^{-1}h_1:|K_1|\longrightarrow|K_2|,\qquad
 T^{-1}=h_1^{-1}h_2.                                    \tag{31}
\]
It sends \(h_1^{-1}(D)\) to \(h_2^{-1}(D)\) for every marked
set \(D\), and on the selected support it satisfies
\(b_N^{-1}h_2T=b_N^{-1}h_1\).
To relate their finite cell partitions, apply
Proposition~\ref{cf:common} to both partitions on \(S\).
Its carriers \(q_j\) send each common cell to its unique containing
cell of the \(j\)-th partition; (17) gives every fiber.
The support maps are identities, and their compositions with the
carriers to any original figure agree by uniqueness.
For any pair of intersecting cells with charts \(\chi_1,\chi_2\),
the coordinate transition is
\[
 \chi_2^{-1}\chi_1:
 \chi_1^{-1}(C_1\cap C_2)\longrightarrow
 \chi_2^{-1}(C_1\cap C_2),
\]
with inverse \(\chi_1^{-1}\chi_2\).
Both compositions cancel on the specified overlap.

\subsection{The precise relation to normal triangulations}
\label{cf:baro}

Baro uses open simplices in the notation for a complex
\cite[Notation~2.1]{C4RefBaro}.
On a finite closed geometric complex the maps
\(\sigma\mapsto\operatorname{ri}\sigma\) and
\(\tau\mapsto\operatorname{cl}\tau\) are inverse, by the density
proof preceding (18). We use this conversion whenever comparing
the two conventions.

For a closed finite complex \(K\), a normal triangulation
\((K',\varphi)\) of \(|K|\) in Baro's Definition~2.2 has these
properties: \(K'\) subdivides \(K\) on the same underlying set;
the images of its open simplices partition every old open simplex;
and \(\varphi(\operatorname{ri}\tau)\subseteq
\operatorname{ri}\sigma\) whenever
\(\operatorname{ri}\tau\subseteq\operatorname{ri}\sigma\).
Baro's Theorem~4.3 constructs such data compatible with any finite
family of definable subsets of \(|K|\)
\cite[Theorem~4.3 and proof, pp.~14--16]{C4RefBaro}.
Its proof first obtains affinely independent vertex images, extends
the vertex map affinely over simplices, and proves that these
affine images fill each old simplex; the final map is the initial
definable triangulation composed with the inverse affine map.

Here is the exact consequence for (14).
Choose a triangulation \(h_0:|K_0|\to Z\) with the marked set \(S'\).
For each old cell use the subset
\[
 h_0^{-1}(b_N(C))\subseteq|K_0|.
\]
Apply Baro's theorem with this finite family and \(h_0^{-1}(S')\).
It gives \(\varphi:|K'|\to|K_0|\), with inverse
\(\varphi^{-1}\). The composition
\[
 h=h_0\varphi:|K'|\to Z,\qquad
 h^{-1}=\varphi^{-1}h_0^{-1}                              \tag{32}
\]
is compatible with all of (14).
The constructions (15)--(22) then give the same asserted kind of
common subdivision. Thus Baro's theorem provides the compatible
refinement step on the already triangulated closed bounded set.
The coordinate map on the selected domain is
\(b_N^{-1}h_0\varphi\), with inverse
\(\varphi^{-1}h_0^{-1}b_N\).
Its carrier fibers are exactly (17).

The extension theorem in Baro's Proposition~5.4 also has a direct
map to our extension. Let \(K_A\) be a closed subcomplex of \(K\);
set \(S=|K|\), \(A=|K_A|\), and take the old figure to consist of
all open simplices of \(K\).
Let \(\varphi_0:|L_0|\to A\) be a normal triangulation of \(K_A\).
Its image-open-simplex figure
\[
 \mathcal G=\{\varphi_0(\operatorname{ri}\tau):\tau\in L_0\}
\]
is a subdivision of the old figure on \(A\): the normal
triangulation conditions give containment, and a homeomorphism
transports the face closures.
Baro extends it to a normal triangulation
\(\varphi:|L|\to S\), containing \(L_0\) and restricting to
\(\varphi_0\) \cite[Proposition~5.4, pp.~17--18]{C4RefBaro}.
In Baro's proof, in his notation, the set \(\Sigma_{m+1}\) on p.~17 is defined
with \(K\setminus K_0\), where \(K_0\) is the prescribed normal subdivision of
the closed subcomplex \(K_Z\); the induction needs \(K\setminus K_Z\), and with
that index set it proves the proposition as stated.
Consequently
\(\mathcal H=\{\varphi(\operatorname{ri}\tau):\tau\in L\}\)
is an extension in Proposition~\ref{cf:extension}.
The exact carrier is
\[
 v:\mathcal H\longrightarrow E_A(\mathcal G),\qquad
 v(H)=
 \begin{cases}
 H,&H\subseteq A,\\
 \operatorname{ri}\sigma,&H\subseteq
            \operatorname{ri}\sigma,\quad\sigma\in K,\ 
            \operatorname{ri}\sigma\not\subseteq A.
 \end{cases}                                             \tag{33}
\]
Each fiber partitions its displayed target cell, and all support
maps are \(\mathrm{id}_S\), with inverse \(\mathrm{id}_S\).
In cube charts (33) is (3), with its stated inverse on the image.

The conical step in Baro's proof has an equally explicit inverse.
On a closed simplex with barycenter \(b\), once its boundary map
\(\varphi_m\) is assigned, it sets
\[
 (1-t)u+tb\longmapsto(1-t)\varphi_m(u)+tb
 \quad(u\in\partial\sigma,\ 0\leq t\leq1).                \tag{34}
\]
The inverse uses \(\varphi_m^{-1}\) and the same \(t\).
Except at \(b\), every point has a unique boundary point on its
ray from \(b\), so the inverse identities hold by substitution;
both formulas fix \(b\).
Continuity away from \(b\) follows from these radial coordinates.
For continuity at \(b\), the polyhedral boundary is bounded and
stays a positive distance \(\delta\) from \(b\). If its image is
within distance \(M\), the displacement of the output is at most
\((M/\delta)\) times the displacement of the input.
The same estimate applies to the inverse.
This proves the part of the conical construction used in (33).

Baro explicitly attributes the extension induction in
Proposition~5.4 to Delfs and Knebusch's Lemma~II.4.3
\cite[p.~17]{C4RefBaro}\cite[pp.~110--111]{C4RefDelfsKnebusch}.
Their lemma extends a refinement of a triangulation from a closed
subcomplex; its proof cones an existing boundary atlas to the
barycenter of each remaining simplex. We identify both the input
data and that cone map on the finite semialgebraic domain shared by
the two sources.

Fix a finite closed geometric complex \(K\) and a closed subcomplex
\(K_A\), and use semialgebraic triangulation maps in this paragraph.
For normal boundary data \((L_0,\varphi_0)\), the map to the data
of Delfs--Knebusch's lemma is
\[
 (L_0,\varphi_0)\longmapsto
 \bigl(X=K,\ M=|K|,\ \varphi=\mathrm{id}_{|K|},\
       M_0=|K_A|,\ Y_0=L_0,\ \psi_0=\varphi_0\bigr).
                                                               \tag{34a}
\]
Here \(X=K\) denotes the geometric complex with underlying space
\(|K|\), so the identity map has domain and codomain \(|K|\).
Its image consists exactly of the displayed tuples with fixed
\(K,K_A\) and normal \((Y_0,\psi_0)\); projection to
\((Y_0,\psi_0)\) is its inverse. Each old closed simplex has its
affine chart from a standard simplex. These charts are finite in
number, cover \(|K|\), intersect in common faces with affine
transition maps, and include all faces without duplicate images.
They satisfy Delfs--Knebusch's Chapter~II, \S4, Definition~2 of a simplicial
atlas. The consequence stated after that definition makes the
space partially complete, as required in their lemma
\cite[pp.~108--110]{C4RefDelfsKnebusch}.
The closed-subcomplex condition gives the required closed subset
\(M_0\). Their refinement condition, Chapter~II, \S4, Definition~1(c), says
that each old image-open-simplex is a union of new
image-open-simplices. This is exactly the containment condition
already verified for the boundary figure \(\mathcal G\).

The proof of their lemma produces a finite extension in these
data. It starts with the finitely many boundary charts and old
vertices, and each step adds finitely many cones over already
constructed faces. Only the finitely many dimensions of \(K\)
occur. Let \(\psi:|Y|\to|K|\) be this extension. The map
\[
 \operatorname{ri}\tau\longmapsto
           \psi(\operatorname{ri}\tau)
                                                               \tag{34b}
\]
is a bijection from the open simplices of \(Y\) to their image
cells, with inverse taking the unique simplex label. Applying
\(\psi^{-1}\) and then taking closure recovers its closed
simplex. The definition of refinement makes the resulting figure
\(\mathcal H\) refine the old simplex figure. The extension is
equivalent to \(\varphi_0\) on \(A\). In
Chapter~II, \S4, Definition~1(d)--(e), equivalence means that the transition
map is a simplicial isomorphism. It takes relative interiors
bijectively to relative interiors, so the two boundary image
partitions coincide. Thus \(\mathcal H|_A=\mathcal G\), and its
unique carrier to \(E_A(\mathcal G)\) is exactly (33), with the
same fibers and support inverse already proved.

The comparison of the coning formulas is also exact.
Let \(\tau\) be a boundary simplex in the induction, let \(b\)
be the barycenter of its old containing simplex, and let
\(a:\Delta^n\to\tau\) be its affine vertex-coordinate
homeomorphism. Its inverse is given by the barycentric
coordinates of \(\tau\). Extend it affinely to
\[
 \widehat a:\Delta^{n+1}\longrightarrow[\tau,b],
 \qquad
 (1-t)u+t e_{n+1}\longmapsto(1-t)a(u)+tb.                 \tag{34c}
\]
The apex \(b\) lies outside the affine span of the proper
boundary face, so these vertex images are affinely independent.
The inverse has the same apex barycentric coordinate \(t\);
off the apex its base coordinate is
\(a^{-1}((v-tb)/(1-t))\). At the apex it is \(e_{n+1}\).
These are inverse continuous affine simplex maps, including
their faces.

Put \(\chi=\varphi_m a\), where \(\varphi_m\) is the already
assigned boundary map. The chart used in
Delfs--Knebusch's proof sends
\[
 (1-t)u+t e_{n+1}\longmapsto(1-t)\chi(u)+tb.
                                                               \tag{34d}
\]
Substituting (34c) into Baro's coning formula (34) gives (34d)
term for term. Its inverse is the inverse of (34) followed by
\(\widehat a^{-1}\). Thus the earlier cone method and Baro's
method are intertwined by the explicit affine chart and its
inverse. Baro's theorem supplies the full definable scope used
above; (34a)--(34d) state the exact shared semialgebraic scope of
the comparison with Delfs and Knebusch.

The cell carrier in (33) can have a nontrivial fiber.
Take \(K\) to be the interval \([0,1]\), \(K_A\) its two endpoints,
and \(\varphi_0\) the identity there.
Our coarsest extension has cells
\(\{0\},(0,1),\{1\}\).
The barycenter-cone construction (34) gives cells
\[
 \{0\},\ (0,\tfrac12),\ \{\tfrac12\},\
             (\tfrac12,1),\ \{1\}.
\]
The three middle cells all have carrier \((0,1)\).
Hence (33) has no inverse on its cell-set image in this example:
any inverse would send the same target to three distinct elements.
The identity support map and the coordinate inverses (3) remain
the exact maps proved above.
Thus, on this common domain, every Baro normal extension has
the unique carrier (33) to \(E_A(\mathcal G)\), and
\(E_A(\mathcal G)\) is the unique coarsest extension among all
extensions of the prescribed boundary figure.
This is the proved relation between the two extension results.

\subsection{The finite relative extension in Hofmann's construction}
\label{cf:hofmann-comparison}

Hofmann gives a relative extension construction in
\cite[Chapter~3, \S4, Proposition~3.32, Lemma~3.34 and
Theorem~3.36, pp.~45--50]{C4RefHofmann}.  Here is its exact relation to
the preceding constructions on their common finite semialgebraic
domain over $\mathbb R$.
Let $K$ be a finite closed geometric simplicial complex, let $K_A$
be a closed subcomplex, put $A=|K_A|$, and let
$(L_0,\varphi_0)$ be a semialgebraic normal triangulation of $A$
compatible with every simplex of $K_A$.  Thus $\varphi_0$ is a
semialgebraic homeomorphism and every image of a relatively open
simplex of $L_0$ lies in one relatively open simplex of $K_A$.
The map on these specified input data is
\[
 (K,K_A,L_0,\varphi_0)\longmapsto
 (C,E,F,j,s)=(K,K_A,L_0,\operatorname{incl},\varphi_0).
 \tag{H1}
\]
On this image its inverse forgets the displayed inclusion and
returns $(C,E,F,s)$.  Both composites are the identity on the
specified data.  In particular, this comparison keeps the given
boundary homeomorphism, and does not replace it by an unspecified
triangulation of the same support.

For completeness, the finite construction needed for this comparison
can be checked directly.  Retain the given triangulation on $K_A$.
Retain an old simplex whose closed simplex misses $A$; all its faces
also miss $A$.  Process the other old simplices in increasing
dimension.  For a simplex $\sigma$ outside $K_A$, its boundary has
already been triangulated.  Introduce an abstract apex and map the
cone on this boundary triangulation to $\sigma$ by sending the apex
to the barycenter $b_\sigma$ and interpolating linearly along rays.
Every ray from $b_\sigma$ meets $\partial\sigma$ in exactly one
point, so the resulting map and its inverse are well defined off
the apex.  At the apex they extend continuously: the boundary is
compact and the interpolation factor tends to zero.  Each formula
is semialgebraic.  The maps agree on common faces because the
boundary data were retained.  There are finitely many closed pieces,
so the maps and their inverses glue to a semialgebraic homeomorphism
\[
 t:|D|\xrightarrow{\sim}|K|,
 \qquad i:|L_0|\longrightarrow |D|,
 \qquad ti=\operatorname{incl}\,\varphi_0.                 \tag{H2}
\]
Here the retained copy and its inclusion can be specified without
identifying two realizations implicitly.  Assign a distinct abstract
vertex $u_v$ to each original vertex $v$ of $L_0$, and use fresh
vertex labels for every later apex.  On an original simplex with
vertices $v_0,\ldots,v_r$, put
\[
 i\left(\sum_{j=0}^r\lambda_jv_j\right)
    =\sum_{j=0}^r\lambda_j u_{v_j},
 \qquad \lambda_j\geq0,\quad\sum_j\lambda_j=1.
\]
These maps agree on faces.  Their image is exactly the retained
subcomplex whose simplices have the original vertex sets of $L_0$.
On that image the inverse sends $\sum_j\lambda_j u_{v_j}$ to
$\sum_j\lambda_jv_j$; uniqueness of simplex barycentric coordinates
and face agreement prove both composite identities.  Equation~(H2)
then implies
\[
 t^{-1}(A)=i(|L_0|).
\]
Indeed, for $t(x)\in A$ put $y=\varphi_0^{-1}(t(x))$; then
$t(i(y))=t(x)$, and injectivity of $t$ gives $i(y)=x$.
The converse follows immediately from (H2).
This verifies the finite relative extension used here directly
from Hofmann's cone method.  An interior point of a newly coned
simplex is sent to the relative interior of its old simplex.
The same containment for boundary simplices follows inductively
and holds on the prescribed subcomplex by the stated normality
of $\varphi_0$.

Put
\[
 \mathcal H=\{t(\operatorname{ri}\tau):\tau\in D\},\qquad
 \mathcal G=\{\varphi_0(\operatorname{ri}\tau):\tau\in L_0\}.
\]
These are finite figures.  Indeed, for every simplex $\tau$ a
cube-to-simplex chart $\theta_\tau$ gives the cell chart
$\chi_H=t\theta_\tau$ with inverse
$\theta_\tau^{-1}t^{-1}$ on $H=t(\operatorname{ri}\tau)$.
Moreover,
\[
 \operatorname{cl}_{|K|}H=t(\tau)
   =\coprod_{\eta\leq\tau}t(\operatorname{ri}\eta),
\]
which proves the frontier condition.  Equation~(H2) gives
$\mathcal H|_A=\mathcal G$.
Let $\mathcal F$ be the old open-simplex figure of $K$ and let
\[
 \mathcal E=\mathcal G\cup
   \{\operatorname{ri}\sigma:\sigma\in K,\ \sigma\notin K_A\}
\]
be the retained-outside extension proved above.  The precise
comparison is the surjective carrier
\[
 v:\mathcal H\longrightarrow\mathcal E,\qquad
 v(H)=
 \begin{cases}
 H,&H\subseteq A,\\
 \operatorname{ri}\sigma,&H\subseteq\operatorname{ri}\sigma,
                              \quad\sigma\notin K_A.
 \end{cases}                                                \tag{H3}
\]
The old open-simplex containment just proved makes the second
case well defined.  Each $E\in\mathcal E$ is the disjoint union
of the cells in $v^{-1}(E)$, since both figures partition the same
support.  Thus the support map is the identity with identity
inverse.  The composite carrier from $\mathcal H$ to $\mathcal F$
is the carrier through $\mathcal E$, by uniqueness of the old
containing cell.  For charts $\phi_E$ and $\chi_H$, the coordinate
map is $\phi_E^{-1}\chi_H$, with inverse
$\chi_H^{-1}\phi_E$ on its image.

The carrier in (H3) has no cell-set inverse in general.  For
$K=[0,1]$, $A=\{0,1\}$ and the identity prescribed triangulation,
the cone construction has the five cells
\[
 \{0\},\quad(0,\tfrac12),\quad\{\tfrac12\},\quad
 (\tfrac12,1),\quad\{1\},
\]
whereas $\mathcal E$ has the three cells
$\{0\},(0,1),\{1\}$.  The middle three cells all map to $(0,1)$.
Their distinctness proves the absence of an inverse on cell sets;
the support and coordinate inverses above remain the displayed
inverses on their stated domains.

The cone formulas themselves have an exact intertwiner.
Let $a:\tau_{\rm abs}\xrightarrow{\sim}\tau_{\rm geo}$ be an
affine boundary-simplex chart, let $b$ lie outside its affine hull,
and write $s=\varphi_m a$ for the boundary map.  On the abstract
cone set
\[
 \widehat a\bigl(\alpha x+(1-\alpha)e_*\bigr)
       =\alpha a(x)+(1-\alpha)b,
       \qquad 0\leq\alpha\leq1.                            \tag{H4}
\]
This is an affine homeomorphism to the geometric cone.  If $t_b$
is the barycentric coefficient of $b$, its inverse off $b$ is
\[
 y\longmapsto
 (1-t_b)a^{-1}\!\left(\frac{y-t_b b}{1-t_b}\right)+t_b e_*;
\]
the point $b$ maps to $e_*$.  Hofmann's formula and the geometric
cone formula used above are respectively
\[
 \widehat s\bigl(\alpha x+(1-\alpha)e_*\bigr)
       =\alpha\varphi_m a(x)+(1-\alpha)b,
 \qquad
 \Phi\bigl((1-t)u+tb\bigr)=(1-t)\varphi_m(u)+tb.
\]
Consequently
\[
 \widehat s=\Phi\widehat a,
 \qquad \widehat s^{-1}=\widehat a^{-1}\Phi^{-1},
 \qquad \alpha=1-t.                                       \tag{H5}
\]
The boundary parameter in the Delfs--Knebusch formula is
$\chi=\varphi_m a$, so the same substitution proves its equality
with $\widehat s$ on this domain.  Equations~(H1)--(H5) identify
the data, cells, carriers, support maps and cone coordinates used
in this comparison.

\subsection{Controls of the stated scope}\label{cf:controls}

\begin{example}[Finite interval figures]\label{cf:interval-control}
Let \(0=a_0<a_1<\cdots<a_m=1\).
The singleton cuts and the open intervals between consecutive
cuts form a figure. The interval chart is
\(u\mapsto a_i+(a_{i+1}-a_i)u\), with inverse
\((x-a_i)/(a_{i+1}-a_i)\).
For finitely many such figures, sort the union of their cut sets.
Its interval figure is a common subdivision, and its carrier to
each input is its unique containing interval or singleton.
Each old interval is exactly the disjoint union of that fiber.
The construction also verifies the coarsest formula on any closed
union of its cells: the prescribed cuts are retained inside that
union and every outside interval is retained whole.
\end{example}

\begin{example}[An infinite family]\label{cf:infinite-control}
For each \(t\in(0,1)\), use the figure
\[
 \mathcal F_t=\{\{0\},(0,t),\{t\},(t,1),\{1\}\}
 \quad\text{on }[0,1].
\]
The charts in Example~\ref{cf:interval-control} verify the cell
condition, and every closure is the interval with its endpoint
cells. A common subdivision would have a cell containing \(t\)
and lying in \(\{t\}\), hence equal to \(\{t\}\).
The infinitely many distinct elements \(1/(n+2)\), \(n\geq0\),
would give infinitely many cells. This contradicts the finite
partition requirement. The counterexample proves that the
finite-family conclusion does not extend to every infinite family.
\end{example}

\begin{example}[The closed-union hypothesis in the retention formula]
\label{cf:closed-control}
Let the old figure on \([0,1]^2\) consist of its open square, four
open edges, and four vertices.
Take \(A=(0,1)^2\), and subdivide it into
\[
 (0,\tfrac12)\times(0,1),\qquad
 \{\tfrac12\}\times(0,1),\qquad
 (\tfrac12,1)\times(0,1).
\]
Each part has an affine cube chart; its closure relative to \(A\)
is a union of these three parts.
The retention family (4) includes the old bottom edge
\((0,1)\times\{0\}\).
The closure in \([0,1]^2\) of the middle vertical cell meets that
edge exactly at \((1/2,0)\), and does not contain the whole edge.
Thus this retention family fails the frontier condition.
This proves the particular failure when the support of the
prescribed subdivision is this nonclosed union of old cells.
\end{example}

\begin{example}[A circular closure]\label{cf:circle-control}
Over \(R=\mathbb R\), let
\[
 S=X=\{(x,y):x^2+y^2=1\},\quad p=(1,0),\quad C=S\setminus\{p\}.
\]
The rational maps
\[
 P(t)=\left(\frac{t^2-1}{t^2+1},\frac{2t}{t^2+1}\right),
 \qquad
 P^{-1}(x,y)=\frac{y}{1-x}                               \tag{35}
\]
are inverse homeomorphisms \(\mathbb R\leftrightarrow C\).
The identity \((t^2-1)^2+4t^2=(t^2+1)^2\) puts the image on
the circle; its first coordinate never equals one.
For a point of \(C\), \(y^2=(1-x)(1+x)\), so
\((y/(1-x))^2=(1+x)/(1-x)\); substitution gives both coordinates
back. The other inverse composition follows directly.
Compose (35) with
\[
 q:(0,1)\to\mathbb R,\qquad
 q(u)=\frac{2u-1}{1-|2u-1|},
 \qquad q^{-1}(t)=\frac{1+b(t)}2.
\]
These are inverse by (13), so \(Pq\) is a definable cube chart
with inverse \(q^{-1}P^{-1}\).
The closure of \(C\) is \(S\): for large positive \(t\),
\[
 |P(t)_1-1|=\frac2{t^2+1},\qquad
 |P(t)_2|=\frac{2t}{t^2+1}
\]
are both arbitrarily small. For instance
\(t>\max(1,4/\epsilon)\) suffices for both to be less than
\(\epsilon\). Thus \(\{C,\{p\}\}\) is a cell figure.

There is no homeomorphism from this closure \(S\) to a closed ball
of any dimension. A zero-ball has one point, while \(S\) has at
least two.
Removing an interior point from a closed one-ball disconnects it.
Removing any \(a=(a_1,a_2)\) from \(S\) leaves a copy of
\(\mathbb R\): the matrix
\[
 R_a=\begin{pmatrix}a_1&a_2\\-a_2&a_1\end{pmatrix},
 \qquad R_a^{-1}=R_a^{\mathsf T}
\]
sends \(a\) to \(p\), so \(R_a^{-1}P\) has inverse
\(P^{-1}R_a\). The punctured circle is connected.
A proposed homeomorphism to a closed interval would restrict to a
homeomorphism of these punctured spaces, contradicting this
connectedness calculation.

For \(d\geq2\), a closed unit ball \(B^d\) minus two points
\(a,b\) is path connected.
Given remaining points \(x,y\), exclude the at most four affine
lines joining \(x\) or \(y\) to \(a\) or \(b\).
Each such line meets
\(z(t)=(t,t^2,0,\ldots,0)\), \(0<t<1/4\), in at most two points:
within the first two coordinate plane this is a nondegenerate
quadratic parabola, and a line outside that plane meets it in at
most one point. Choose one of nine distinct parameters avoiding
the at most eight exclusions.
The point \(z(t)\) lies in the interior of the ball. The segments
\([x,z(t)]\) and \([z(t),y]\) stay in the ball by convexity and avoid
the removed points, because a forbidden incidence would put
\(z(t)\) on an excluded line.
Their concatenation is the required path.
But the circle minus \((1,0)\) and \((-1,0)\) is separated into the
nonempty parts \(y>0\) and \(y<0\).
A homeomorphism from \(S\) to \(B^d\) would restrict after removing
the corresponding pair of points and contradict this calculation.
This excludes every \(d\), while (35) proves the stated open cell
chart.
\end{example}

\begin{example}[An infinitesimal open cover]\label{cf:nonarch-control}
Take a real closure \(R\) of \(\mathbb R(T)\) in the ordering where
\(T\) exceeds every positive real constant, and use its semialgebraic
o-minimal structure. Set \(\epsilon=T^{-1}\); then
\(0<\epsilon<1/n\) for each positive integer \(n\).
The interval \([0,1]\) is definable, closed and bounded.
The relatively open sets
\[
 U_x=(x-\epsilon,x+\epsilon)\cap[0,1]\quad(x\in[0,1])
\]
cover it. For any \(N\geq1\) chosen members, the \(N+1\) points
\(3j\epsilon\), \(0\leq j\leq N\), all lie in \([0,1]\), since
\(\epsilon<1/(3N+1)\).
Distinct such points are at distance at least \(3\epsilon\), whereas
two points in one interval of radius \(\epsilon\) have distance
strictly less than \(2\epsilon\). Each chosen interval covers at
most one of them, so the \(N\) intervals cannot cover the whole
support. The empty subfamily misses \(0\).
This open cover has no finite subcover.
The closed bounded set used in (14) satisfies exactly Coste's
hypotheses; ordinary compactness is not inferred from them.
\end{example}

\begin{correction}[the all-target test at At 14 bis]
\label{corr:grothendieck-the-all-target-test-at-at-14-bis}
\findingfield{Source and version}{
Alexander Grothendieck, \emph{Vers une g\'eom\'etrie des formes}, cote~156-6 \cite[cote~156-6]{GrothCote156-6}.
}

\findingfield{What the source states}{
proposed At 14 bis, manuscript p.~87 / physical p.~88; context manuscript pp.~86--87. The visible all-target range is \(\xi\in\widetilde G'_t,\eta\in\widetilde F'\); the typed order-reflection reading is \(\xi\le\eta\Longleftrightarrow\varphi^\#(\xi)\le\varphi^\#(\eta)\).
}

\findingfield{Kind}{
all-target order reflection fails in the stated geometric test.
}

\findingfield{Evidence}{
Subdivide \([0,1]\) at \(1/2\). The two new closures \(B=[0,1/2]\), \(D=[1/2,1]\) both have old carrier \([0,1]\), although neither contains the other. The full five-cell and three-cell structures, closure maps and inverse identifications are printed.
}

\findingfield{Repair}{
The proved mixed-incidence formula retains the outside-old-stratum range; its exact reason and carrier fiber are printed. The complement order-isomorphism and retained-cell extension use their stated domains. At 14/At 14 ter comparisons and the unique extension retain their proved scopes. The overwritten title and subscripts are not given a definitive palaeographic interpretation.

See \ref{cf:all-target-control} (p.~\pageref{cf:all-target-control}); \ref{cf:closure-dictionary} (p.~\pageref{cf:closure-dictionary}); \ref{cf:complement} (p.~\pageref{cf:complement}).
}

\end{correction}
\sourcecredit{\citet[cote~156-6]{GrothCote156-6}.}

\space
\begingroup
\chapter[Prime-event configurations and local distributivity]{Grothendieck's finite figures are prime-event configurations exactly under local distributivity, via the Birkhoff and Nielsen--Plotkin--Winskel representations}
\label{q14events:chapter}

For figures generated by finitely many irreducible strata, with
bounded suprema and the stated cross-stratum compatibility rule,
local distributivity is equivalent to representation by finite
configurations of a binary-conflict event structure. We prove
the criterion through Birkhoff's local representation and give
the exact inverse maps connecting it to the full-configuration
correspondence of Nielsen, Plotkin and Winskel. We calculate
the ideal completion, compact elements, complete primes,
covering-interval fibers, and the finite-past restriction in
Winskel's finitary criterion. Grothendieck's C1--C2 order map,
the additional bounded-union assertion, the C4 component
product, and the two written cosupport formulas are compared
separately. Birkhoff's polarity method gives explicit inverse
maps between finite-figure, full-configuration and event
support lattices. The seven-event example recorded by Hua
then gives eleven figures and a six-element nondistributive
support lattice, with every closure-map fiber computed.

\section{Figures and their finite event configurations}\label{q14events:section}\label{q14events:heading:1}

Local distributivity gives exactly the finite event
configurations of a figure order with finite stratum
generation and cross-stratum compatibility. The inverse
takes the join of a configuration. This criterion supplies
the additional condition for Grothendieck's proposed
bounded-union representation, and the ideal-completion
maps identify it with the Birkhoff and
Nielsen--Plotkin--Winskel representations below.

Grothendieck's axioms C1--C2 introduce figures with bounded
suprema and their representation by irreducible strata
\cite[cote~156-4, his pp.~53--54, scans~54--55]{GrothCote156-4}.
The order embedding in that passage is proved below, together
with the exact additional condition for its asserted preservation
of unions. The finite-figure proposition specifies both finite
stratum sets and the cross-stratum compatibility rule.

Birkhoff's representation of a distributive lattice by its
join-irreducibles gives the local order map used here
\cite[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff}.
Nielsen, Plotkin and Winskel represent the full configuration order of
an event structure by a prime algebraic coherent order
\cite[Definitions~14--18 and Theorems~8--9, pp.~99--102]{C4EventsNPW}.
We prove the finite-figure criterion directly and then identify its
ideal completion with that representation by explicit inverse maps.
Winskel's finitary distributivity criterion gives the corresponding
domain formulation
\cite[Definition~1.16, p.~13, and Theorem~2.12, p.~19]{C4EventsWinskel1989}
\cite[Theorem~12, p.~13]{C4EventsWinskel2009}.
The complete arguments below specify the compatibility assumption,
the finite causes, and the restriction to compact elements.

The finite criterion treated here is also stated in \cite[Proposition~6.1]{IS_EarlierAI}.
The present proof supplies the complete map to Winskel's domain
representations, including its inverse, the precise use of binary
compatibility, and the finite-past comparison. The polarity calculation
later in the chapter identifies the associated figure and stratum
closure lattices and computes Michel Hua's example in
Hexagon~2611.00125v3, Section~83, Counterexample~83.1
\cite[printed pp.~406--407]{IS_Hua}.
The finite-figure realization and the
closure-map fibers are computed below.

The decisive point in the finite reconstruction is the existence of a
joint bound. Pairwise compatibility of strata alone gives pairwise
bounds. At each finite join step, distributivity identifies the strata
of the join with the union of the previous strata; the stated
cross-stratum hypothesis then supplies the next bound. This proves
the join exists before it is used.

\subsection{The exact standing data}\label{q14events:heading:1.1}

Fix a poset \(Q\), whose elements are called figures, with a least
element \(0\) and suprema of all bounded families. A family is bounded
when it has a common upper bound. In particular the empty family has
supremum \(0\).
Let \(E\) be the nonzero completely join-irreducible elements of \(Q\):
\[
 e=\bigvee\mathcal A\quad\Longrightarrow\quad e\in\mathcal A
 \qquad(e\in E,\ \mathcal A\subseteq Q).
                                                               \tag{\thechapter.1}\label{q14events:eq:1}
\]
The premise includes the existence of the indicated supremum.
For each figure put
\[
 d(F)=\{e\in E:e\leq F\}.
\]
The specified hypotheses are that \(d(F)\) is finite and
\[
 F=\bigvee d(F),                                               \tag{\thechapter.2}\label{q14events:eq:2}
\]
and that two figures \(F,G\) have a common upper bound whenever
every \(e\in d(F)\) and \(f\in d(G)\) have a common upper bound.
We write \(F\uparrow G\) for the existence of such a bound.
All these assumptions are part of the figure statement under review.

A \emph{finite-cause binary-conflict event structure} consists of a
poset \((E,\leq)\) and a symmetric irreflexive relation \(\#\) such that
\[
 e\# f,\ e\leq e'\quad\Longrightarrow\quad e'\# f,
                                                               \tag{\thechapter.3}\label{q14events:eq:3}
\]
and every \(\downarrow e=\{f:f\leq e\}\) is finite.
Symmetry gives the corresponding implication in the other variable.
A configuration is a downward-closed set containing no conflicting
pair. Write \(\operatorname{Conf}(E)\) for all configurations and
\(\operatorname{Conf}_{\mathrm{fin}}(E)\) for the finite ones,
both ordered by inclusion.
The conflict and full-configuration conventions are those of
Nielsen--Plotkin--Winskel
\cite[Definitions~14--16, pp.~99--101]{C4EventsNPW};
finite causes occur explicitly in Winskel's later definition
\cite[Definition~2.1, p.~15]{C4EventsWinskel1989}.
Their exact relationship without finite causes is proved below.

\begin{theorem}\label{q14events:main}
For the standing figure data, the following properties are equivalent:
\begin{enumerate}
\item Every principal ideal \(Q_{\leq F}\) is a distributive lattice.
\item The map \(F\mapsto d(F)\) is an order isomorphism from \(Q\)
onto the finite downward-closed sets of pairwise compatible strata.
\end{enumerate}
The inverse in the second property is
\[
 j:\operatorname{Conf}_{\mathrm{fin}}(E)\longrightarrow Q,
 \qquad j(C)=\bigvee C,                                      \tag{\thechapter.4}\label{q14events:eq:4}
\]
where the event order is inherited from \(Q\) and
\(e\# f\) means that \(e,f\) have no common upper bound in \(Q\).
This is a finite-cause binary-conflict event structure.
Conversely, the finite configurations of every such event structure
satisfy all the standing figure assumptions and both properties.
\end{theorem}
\sourcecredit{\citet[Definitions~14--16, pp.~99--101]{C4EventsNPW}; \citet[Definition~2.1, p.~15]{C4EventsWinskel1989}.}

\begin{lemma}\label{q14events:local}
The map \(d:Q\to\mathcal P(E)\) is an order embedding with inverse
\(C\mapsto\bigvee C\) on its image. Every \(Q_{\leq F}\) is a finite
lattice, and its nonzero join-irreducibles are exactly \(d(F)\).
\end{lemma}
\sourcecredit{The bounded-prime lattice representation method is \citet[Chapter~IX, \S4, p.~139]{C4EventsBirkhoff}; the figure vocabulary is Grothendieck's.}

\begin{proof}
Generation embeds a principal ideal into the finite powerset
of its strata. Bounded completeness then gives its lattice
operations, and finiteness identifies its local irreducibles
with the global strata.
Transitivity gives \(F\leq G\Rightarrow d(F)\subseteq d(G)\).
The converse follows from \eqref{q14events:eq:2} and the least-upper-bound property.
This proves order reflection, injectivity, and the two inverse
identities on the image. It also gives \(d(0)=\varnothing\).
For \(G\leq F\), \(d(G)\) is a subset of the finite set \(d(F)\), so
\(Q_{\leq F}\) embeds into its finite powerset.

Any family in this principal ideal has supremum in \(Q\) because
\(F\) bounds it, and that supremum remains below \(F\).
For \(A,B\leq F\), let
\[
 A\wedge B=\bigvee\{G:G\leq A,\ G\leq B\}.
\]
The displayed family contains \(0\) and is bounded.
Both \(A\) and \(B\) bound it, so its supremum lies below both and is
the greatest common lower bound. Thus the principal ideal is a
finite lattice, with its joins equal to the global joins.

A member of \(d(F)\) is nonzero and join-irreducible in this lattice
by \eqref{q14events:eq:1}. Conversely let \(p\leq F\) be nonzero and join-irreducible in
the finite lattice. Any family whose supremum is \(p\) lies below
\(p\) and therefore has only finitely many distinct members.
Binary join-irreducibility, iterated over that finite set, makes one
member equal to \(p\). The empty family has supremum \(0\), so cannot
give this nonzero \(p\). Hence \(p\) satisfies \eqref{q14events:eq:1} globally.
\end{proof}

\subsection{The local Birkhoff map and the global compatibility step}\label{q14events:heading:1.2}

Birkhoff's Lemmas~1--2 and Theorem~5 use the join-primality of
irreducibles in a distributive lattice and then represent an element
by the irreducibles below it \cite[p.~139]{C4EventsBirkhoff}.
Here is that argument on each of the actual finite principal
lattices, followed by the additional compatibility step.

\begin{proof}[Proof of Theorem~\ref{q14events:main}]
We use the local join-primality just described; the separate
compatibility step makes each successive join available.
In a distributive principal lattice, \(e\leq A\vee B\) with \(e\)
join-irreducible gives
\[
 e=e\wedge(A\vee B)
   =(e\wedge A)\vee(e\wedge B).
\]
One summand is \(e\), so \(e\leq A\) or \(e\leq B\).
Induction gives finite join-primality. Thus, for any already bounded
finite family of figures,
\[
 d\!\left(\bigvee_{i=1}^{n}F_i\right)
       =\bigcup_{i=1}^{n}d(F_i).                           \tag{\thechapter.5}\label{q14events:eq:5}
\]
The proof takes place in the principal lattice of an actual common
upper bound of that family.

Let \(C=\{e_1,\ldots,e_n\}\) be a finite downward-closed set of
pairwise compatible strata. The empty case is realized by \(0\).
Inductively construct
\[
 G_i=\bigvee_{k\leq i}e_k,\qquad
 d(G_i)=\bigcup_{k\leq i}d(e_k)\subseteq C.                 \tag{\thechapter.6}\label{q14events:eq:6}
\]
For \(i=1\) these assertions hold with \(G_1=e_1\).
Every stratum of \(G_i\) and every stratum of \(e_{i+1}\) lies in
\(C\). The cross-stratum hypothesis therefore gives a common upper
bound of \(G_i,e_{i+1}\). Their join exists, and \eqref{q14events:eq:5} in that bounded
principal lattice proves the next step of \eqref{q14events:eq:6}.
At the last step,
\(\bigcup_{e\in C}d(e)=C\): downward closure gives one inclusion and
\(e\in d(e)\) gives the other.
Consequently \(d(G_n)=C\), proving surjectivity and the existence of
the join in \eqref{q14events:eq:4}. Equations \eqref{q14events:eq:2} and \eqref{q14events:eq:6} give
\[
 jd=\mathrm{id}_Q,\qquad
 dj=\mathrm{id}_{\operatorname{Conf}_{\mathrm{fin}}(E)}.   \tag{\thechapter.7}\label{q14events:eq:7}
\]
Both maps preserve order.

Conversely, suppose that \(d\) has exactly the asserted image.
For each \(F\), restriction gives
\[
 d_F:Q_{\leq F}\longrightarrow\operatorname{Down}(d(F)),
 \qquad G\longmapsto d(G),                              \tag{\thechapter.8}\label{q14events:eq:8}
\]
where \(\operatorname{Down}\) denotes all downward-closed subsets.
A downset of \(d(F)\) is a downset in \(E\), since \(d(F)\) is one;
all its pairs are bounded by \(F\), and it is finite.
Global surjectivity realizes it, and order reflection puts that
realizing figure below \(F\).
Thus \eqref{q14events:eq:8} is an isomorphism, inverse \(C\mapsto\bigvee C\).
Union and intersection are join and meet in its target, and their
set identities give both distributive lattice identities in its
source. This proves the equivalence.

Define \(e\# f\) by absence of a common upper bound in \(Q\).
It is symmetric. It is irreflexive because \(e\) bounds \(e,e\).
A bound of \(e'\geq e,f\) would also bound \(e,f\), which proves
\eqref{q14events:eq:3}. The event ideal \(\downarrow e\) is exactly \(d(e)\), so it
is finite. The configurations in \eqref{q14events:eq:4} are therefore exactly the
finite configurations of the displayed event structure.

For the converse construction start with any finite-cause
binary-conflict event structure. The least finite configuration is
\(\varnothing\). A family bounded by a finite configuration has
union inside that bound; the union is a finite conflict-free
downset and is its supremum.
For every event \(e\), \(\downarrow e\) is a configuration: a
conflict between two of its causes propagates by \eqref{q14events:eq:3} and symmetry
to \(e\# e\), which is impossible.
The maps
\[
 \alpha:E\longrightarrow
   \{\hbox{nonzero completely join-irreducibles of }
                   \operatorname{Conf}_{\mathrm{fin}}(E)\},
 \qquad \alpha(e)=\downarrow e                           \tag{\thechapter.9}\label{q14events:eq:9}
\]
and \(\beta(\downarrow e)=e\) are inverse.
Indeed, a union equal to \(\downarrow e\) has \(e\) in one member;
that member, being a downset, must equal \(\downarrow e\).
Conversely every nonempty finite configuration has the bounded
union decomposition
\[
 C=\bigcup_{e\in C}\downarrow e.
\]
Complete join-irreducibility makes it one of these principal
configurations. A principal downset has its unique maximum \(e\),
so \(\beta\) is well defined and both inverse identities follow.
Moreover,
\[
 e\leq f\quad\Longleftrightarrow\quad
       \downarrow e\subseteq\downarrow f.                \tag{\thechapter.10}\label{q14events:eq:10}
\]
These maps preserve and reflect conflict as well.
A bound of the two principal configurations contains both events,
so excludes conflict. If \(e,f\) are nonconflicting, a conflict
between a cause of \(e\) and a cause of \(f\) would propagate to
\(e\# f\). Hence \(\downarrow e\cup\downarrow f\) is itself a
configuration and is their bound.

The strata below a finite configuration \(C\) are exactly
\(\{\downarrow e:e\in C\}\), a finite family with union \(C\).
When all cross strata of configurations \(C,D\) are compatible,
\eqref{q14events:eq:9}--\eqref{q14events:eq:10} and the conflict reflection just proved show that every
event of \(C\) is nonconflicting with every event of \(D\).
Thus \(C\cup D\) is their common bound.
Finally the principal ideal below \(C\) consists exactly of the
downsets of the finite poset \(C\); union and intersection prove
its distributivity. All standing assumptions are verified.
\end{proof}

For every bounded pair \(F,G\), the representation gives
\[
 d(F\vee G)=d(F)\cup d(G),\qquad
 d(F\wedge G)=d(F)\cap d(G).                             \tag{\thechapter.11}\label{q14events:eq:11}
\]
The second formula holds for every pair: their common lower
bounds are bounded by \(F\), and their supremum is also below
\(G\), so the meet exists. Membership in its stratum set is
exactly membership in both sets.
For the local map \eqref{q14events:eq:8}, the order on the irreducibles is literally
the inherited order on \(d(F)\). Thus it is Birkhoff's local map,
with the same inverse join, not merely an unnamed representation.
Equations \eqref{q14events:eq:6}--\eqref{q14events:eq:7} are the additional global compatibility argument.

The event recovery is unique up to the stated order-and-conflict
isomorphism. For another finite-cause binary-conflict event
structure \(E'\) and any order isomorphism
\(\psi:Q\to\operatorname{Conf}_{\mathrm{fin}}(E')\),
suprema and complete join-irreducibility are preserved by their
order definitions. Hence the exact event map and its inverse are
\[
 e\longmapsto\max\psi(e),\qquad
 f\longmapsto\psi^{-1}(\downarrow_{E'} f).                \tag{\thechapter.11a}\label{q14events:eq:11a}
\]
The first maximum exists and is unique by \eqref{q14events:eq:9} applied to \(E'\);
the second value is a stratum by the same calculation.
Their two composites are identities. Inclusion of principal
pasts proves preservation and reflection of causality, and
the existence of common upper bounds proves the same for
compatibility and its complementary conflict relation.

\subsection{Ideal completion and full configurations}\label{q14events:heading:1.3}

From now on the equivalent properties of Theorem~\ref{q14events:main} hold.
An ideal of \(Q\) means a nonempty downward-closed directed subset.
Directed means that any two members have an upper bound within
that subset. Write \(\operatorname{Idl}(Q)\) for these ideals,
ordered by inclusion. Every ideal contains \(0\).

Union recovers the full event set accumulated by an ideal.
Finiteness of each figure's stratum set ensures that an ideal
which accumulates all those strata already contains that figure.
This is the point that makes the union map invertible and also
identifies its compact restriction in the
Nielsen--Plotkin--Winskel representation.

\begin{proposition}\label{q14events:completion}
The following maps are inverse order isomorphisms:
\[
 \begin{aligned}
 U:\operatorname{Idl}(Q)&\longrightarrow\operatorname{Conf}(E),
 &U(I)&=\bigcup_{F\in I}d(F),\\
 V:\operatorname{Conf}(E)&\longrightarrow\operatorname{Idl}(Q),
 &V(C)&=\{F:d(F)\subseteq C\}.
 \end{aligned}                                             \tag{\thechapter.12}\label{q14events:eq:12}
\]
The embedding \(\eta:Q\to\operatorname{Idl}(Q)\),
\(\eta(F)=\downarrow_Q F\), has image exactly the compact elements
of the ideal completion. On that image its inverse takes the
unique maximum. Under \eqref{q14events:eq:12}, the compact elements are exactly the
finite configurations, and
\[
 U\eta=d,\qquad Vd=\eta.                                 \tag{\thechapter.13}\label{q14events:eq:13}
\]
\end{proposition}
\sourcecredit{The event-domain completion input is \citet[Definition~17, p.~102]{C4EventsNPW}.}

\begin{proof}
The union defining \(U(I)\) is downward closed. For any two of its
events, choose figures of \(I\) containing them. Directedness
gives a third figure of \(I\) above both, so those events are
compatible. Thus \(U(I)\) is a configuration.
The set \(V(C)\) contains \(0\) and is downward closed by order
preservation of \(d\). For \(F,G\in V(C)\), the finite union
\(d(F)\cup d(G)\) is a configuration. Its figure \(j(d(F)\cup d(G))\)
belongs to \(V(C)\) and bounds \(F,G\). Hence \(V(C)\) is an ideal.

Every event \(e\in C\) has finite \(\downarrow e=d(e)\subseteq C\),
so \(e\), regarded as a figure, belongs to \(V(C)\).
This proves \(UV(C)=C\).
The inclusion \(I\subseteq VU(I)\) follows from the definition.
For \(F\in VU(I)\), the finite set \(d(F)\) is covered by the sets
\(d(G)\), \(G\in I\). Choose finitely many such figures, one for
each stratum of \(F\). Directedness supplies a single \(H\in I\)
above them all. For the empty stratum set use \(0\in I\).
Then \(d(F)\subseteq d(H)\), so \(F\leq H\) and \(F\in I\).
Thus \(VU(I)=I\). Both maps preserve inclusion.

A nonempty directed family of ideals has union as its supremum;
the union is again an ideal by the directedness of the family.
An element \(k\) of a directed-complete order is compact when
\(k\leq\bigvee\mathcal D\) for a directed nonempty family implies
\(k\leq D\) for some member \(D\).
Each principal ideal is compact: containment in a directed union
puts its maximum \(F\) in one member, which then contains all of
\(\downarrow_Q F\).
Every ideal has the directed union decomposition
\[
 I=\bigcup_{F\in I}\downarrow_Q F.
 \]
If \(I\) is compact, one of these principal ideals contains \(I\),
and the reverse containment already holds. Thus \(I\) is principal.
The principal-ideal embedding reflects order, and its inverse on
the image is the unique maximum.
Formula \eqref{q14events:eq:2} and downward closure give \eqref{q14events:eq:13}, so finite
configurations are the image of these compact elements.
Alternatively, a finite configuration in a directed union is
contained in one member after finitely many directedness steps.
Every configuration is the directed union of its finite
subconfigurations: finite unions of the finite pasts of finitely
many events supply the required members. Its compactness then
forces it to be one such finite subconfiguration.
\end{proof}

\subsection{The exact Nielsen--Plotkin--Winskel representation}\label{q14events:heading:1.4}

Call an order bounded complete when it has suprema of its bounded subsets.
It is \emph{coherent} in the sense of
Nielsen--Plotkin--Winskel when every pairwise compatible subset
has a supremum \cite[Definition~17, p.~102]{C4EventsNPW}.
A nonzero element \(p\) is a \emph{complete prime} when, for any
bounded family \(\mathcal A\),
\[
 p\leq\bigvee\mathcal A\quad\Longrightarrow\quad
       p\leq A\text{ for some }A\in\mathcal A.            \tag{\thechapter.14}\label{q14events:eq:14}
\]
A prime algebraic order is one in which each element is the
supremum of the complete primes below it.
Complete primeness implies complete join-irreducibility:
if \(p=\bigvee\mathcal A\), a term above \(p\) is also below \(p\),
so equals it. The reverse implication for the strata in the
finite distributive principal lattices was proved by \eqref{q14events:eq:5}.
The domain-level relationship is calculated next.

The principal causal past of an event is complete prime because
membership of that event detects one term of any union.
Every configuration is a union of such pasts, so this test finds
all complete primes. This is the method of
Nielsen--Plotkin--Winskel's Theorems~8--9 \cite[p.~102]{C4EventsNPW};
the ideal-completion maps make its exact restriction to figures
explicit.

\begin{proposition}\label{q14events:domain}
Let \(D=\operatorname{Idl}(Q)\).
Its complete primes are exactly
\[
 p_e=\downarrow_Q e\qquad(e\in E).
 \]
The map \(\sigma:E\to P(D)\), \(\sigma(e)=p_e\), is an
isomorphism of event structures; its inverse takes the maximum of
the principal ideal. The maps of the full-configuration
representation are
\[
 \begin{aligned}
 \Phi:D&\longrightarrow\operatorname{Conf}(P(D)),
 &\Phi(I)&=\{p\in P(D):p\subseteq I\},\\
 \Theta:\operatorname{Conf}(P(D))&\longrightarrow D,
 &\Theta(A)&=\bigvee_D A.
 \end{aligned}                                             \tag{\thechapter.15}\label{q14events:eq:15}
\]
They are inverse. Writing \(\sigma_*(C)=\{\sigma(e):e\in C\}\),
whose inverse is pointwise \(\sigma^{-1}\), gives the exact
identities
\[
 \Phi=\sigma_*U,\qquad
 \Theta\sigma_*=V,\qquad
 \Phi\eta=\sigma_*d.                                    \tag{\thechapter.16}\label{q14events:eq:16}
\]
\end{proposition}
\sourcecredit{\citet[p.~102]{C4EventsNPW}; \citet[p.~12]{C4EventsWinskel2009}.}

\begin{proof}
First work in \(\operatorname{Conf}(E)\), using \eqref{q14events:eq:12}.
A pairwise compatible family of configurations has conflict-free
union: a conflict would involve events in two members, and a
common configuration bound of those members would contain that
conflict. Its union is a downset and is therefore the supremum.
This proves coherence, and in particular bounded completeness.
Directed unions give directed completeness as well.

The principal configuration \(\downarrow e\) is complete prime:
if it is contained in the union of a bounded family, \(e\) lies
in one member, which then contains \(\downarrow e\).
Every configuration has the bounded union decomposition
\(C=\bigcup_{e\in C}\downarrow e\).
If \(C\) is a nonzero complete prime, applying \eqref{q14events:eq:14} to this
decomposition forces \(C\subseteq\downarrow e\) for one \(e\in C\);
the reverse inclusion is automatic. These are all the complete
primes. This is precisely the principal-event calculation in
Nielsen--Plotkin--Winskel's Theorem~8 \cite[p.~102]{C4EventsNPW}.

Under \(V\), the configuration \(\downarrow e=d(e)\) maps to
\(\{F:d(F)\subseteq d(e)\}=\downarrow_Q e\).
Thus the complete primes of \(D\) are exactly the displayed
\(p_e\). The map \(\sigma\) and its inverse preserve and reflect
order by the principal-ideal embedding.
Two \(p_e,p_f\) have a common ideal upper bound precisely when
their union of event pasts is a configuration, by \eqref{q14events:eq:12}, which by
\eqref{q14events:eq:9}--\eqref{q14events:eq:10} is precisely the compatibility of \(e,f\).
This proves conflict reflection and preservation.

The condition \(p_e\subseteq I\) is equivalent to \(e\in I\);
it is also equivalent to \(e\in U(I)\).
In one direction, \(e\in I\) puts \(e\in d(e)\subseteq U(I)\).
In the other, \(e\in d(F)\) for some \(F\in I\), and downward
closure puts \(e\in I\). Consequently \(\Phi=\sigma_*U\).
For a configuration \(A=\sigma_*(C)\), the supremum in \(D\)
exists by coherence. Under \(U\), its value is
\[
 \bigcup_{e\in C}\downarrow e=C,
 \]
so \(\Theta\sigma_*(C)=V(C)\).
Equations \eqref{q14events:eq:12} now prove both inverse identities in \eqref{q14events:eq:15} and
all of \eqref{q14events:eq:16}, including the compact restriction \eqref{q14events:eq:13}.
These are exactly the maps in
Nielsen--Plotkin--Winskel's Theorem~9
\cite[p.~102]{C4EventsNPW} and Winskel's Theorem~8(ii)
\cite[p.~12]{C4EventsWinskel2009}, with their domains made explicit here.
\end{proof}

Winskel's definition of consistent completeness requires suprema
of all finitely compatible families: every finite subfamily has
an upper bound \cite[\S2.1, p.~9]{C4EventsWinskel2009}.
The order \(D\) just constructed has this property because finite
compatibility implies pairwise compatibility and \(D\) is coherent.
There is also an exact general identification with the preceding
bounded-complete, directed-complete convention. In an order having
both properties, the joins of the finite subsets of a finitely
compatible family exist and form a directed set. Their directed
supremum is precisely the supremum of the whole family.
Conversely, every bounded family and every directed family is
finitely compatible, so Winskel's condition supplies both kinds of
suprema. The identity map on the order, with inverse identity,
preserves every one of these suprema, since each is specified by
the same least-upper-bound property.

The order \(D\) is algebraic: Proposition~\ref{q14events:completion}
expresses every member as a directed supremum of compact members.
Below a compact element \(\eta(F)\), the correspondence
\(\eta(G)\leftrightarrow G\), \(G\leq F\), exhausts every ideal
contained in \(\downarrow F\). Indeed, such an ideal is a directed
subset of the finite lattice \(Q_{\leq F}\); a finite directed
set has a maximum by repeated directedness. Thus this interval
is finite and is isomorphic to \(Q_{\leq F}\).
It follows that \(D\) satisfies Winskel's finitary axiom:
every principal ideal below a compact element is finite
\cite[Definition~1.16, p.~13]{C4EventsWinskel1989}
\cite[axiom F and Theorem~12, p.~13]{C4EventsWinskel2009}.
In the configuration presentation, bounded joins are unions and
all binary meets are intersections. The finite distributive law
is therefore the set identity
\[
 (C\cup C')\cap B=(C\cap B)\cup(C'\cap B)
 \qquad(C,C'\text{ compatible}).                        \tag{\thechapter.17}\label{q14events:eq:17}
\]
This proves the exact relation of the finite-figure criterion to
the cited finitary domain criterion: the compact restriction of
the explicit maps \eqref{q14events:eq:15} is \eqref{q14events:eq:7}, with the event identification
\(\sigma\) and the ideal-completion identification \eqref{q14events:eq:12}.

\subsection{Binary consistency and the finite-past restriction}\label{q14events:heading:1.5}

Winskel's 2009 representation permits a family
\(\operatorname{Con}\) of finite consistent subsets rather than
only a binary conflict relation
\cite[\S2.1.1 and Theorem~8, pp.~10--12]{C4EventsWinskel2009}.
The relationship in the present case is the following exact pair
of maps. Starting from a binary-conflict event structure, put
\[
 \operatorname{Con}_{\#}
   =\{A\subseteq E:A\text{ is finite and has no conflicting pair}\}.
                                                               \tag{\thechapter.18}\label{q14events:eq:18}
\]
This family is nonempty, contains every singleton, and is closed under taking
subsets. It is also closed under adding a cause of one of its
events: a conflict between that cause and another member would
propagate to a conflict between members already in \(A\).
These are Winskel's consistency axioms; nonemptiness also
gives the empty consistent set when the event set is empty.
Conversely, for a consistency family satisfying those axioms and
the additional explicit equality
\[
 \operatorname{Con}
    =\{A\subseteq E:A\text{ is finite and }
                    \{e,f\}\in\operatorname{Con}
                    \text{ for all }e,f\in A\},           \tag{\thechapter.19}\label{q14events:eq:19}
\]
define
\[
 e\#_{\operatorname{Con}}f
       \quad\Longleftrightarrow\quad
                  \{e,f\}\notin\operatorname{Con}.        \tag{\thechapter.20}\label{q14events:eq:20}
\]
This relation is symmetric, and singleton consistency gives
irreflexivity. If \(e\leq e'\) and \(\{e',f\}\) is consistent,
the cause axiom and subset closure make \(\{e,f\}\) consistent;
the contrapositive proves upward heredity of conflict.

The maps \(\#\mapsto\operatorname{Con}_{\#}\) and
\(\operatorname{Con}\mapsto\#_{\operatorname{Con}}\) are inverse
on the stated image \eqref{q14events:eq:19}. Both compositions are checked on
two-element sets and then on every finite set by \eqref{q14events:eq:19}.
A set has every finite subset in \(\operatorname{Con}_{\#}\)
exactly when it contains no conflicting pair. The identity map
on subsets of \(E\) therefore identifies, with inverse identity,
the two configuration orders used by Winskel's Theorem~8 and by
\eqref{q14events:eq:12} in this binary case.

For any of those finite-consistency families, the composite
\(\operatorname{Con}\mapsto\#_{\operatorname{Con}}
\mapsto\operatorname{Con}_{\#_{\operatorname{Con}}}\)
is exactly its pairwise-consistency completion, the right
side of \eqref{q14events:eq:19}. The first map recovers precisely the original
two-element consistency data. For equality causality on
\(E=\{a,b,c\}\), the family of subsets of cardinality at
most two satisfies the nonempty, singleton, subset and
cause axioms, but its pairwise completion is \(\mathcal P(E)\).
The only added set is \(E\). Both consistency families give
empty binary conflict, so that map has at least these two
members in the fiber of the empty relation and has no
inverse on the full consistency class. The configuration
order of the first family is precisely
Example~\ref{q14events:compatibility-control}; all its event pairs
are compatible but its triple has no bound. This proves
the obstruction to replacing the specified binary convention
by unrestricted finite consistency, with the exact composite
and missing set identified.

The finite-past hypothesis also has an exact role.
Nielsen--Plotkin--Winskel's Definition~3 calls a partially ordered
event set an elementary event structure; it imposes no finiteness
of the event past \cite[p.~88]{C4EventsNPW}. Definition~14 adds conflict.
The map from finite-cause event structures to that class keeps
the same triple \((E,\leq,\#)\). Its image consists exactly of
the triples whose principal event ideals are finite, and the
inverse on that image keeps the same triple. Their full
configuration orders agree by the identity on subsets.

For any binary-conflict event structure, allowing infinite pasts,
there is still the map
\[
 W:\operatorname{Conf}(E)\longrightarrow
       \operatorname{Idl}(\operatorname{Conf}_{\mathrm{fin}}(E)),
 \qquad W(C)=\{A:A\text{ is a finite configuration},\ A\subseteq C\}.
                                                               \tag{\thechapter.21}\label{q14events:eq:21}
\]
It is a nonempty downset since it contains \(\varnothing\).
Two members have their finite union as a member, so it is directed.
The union map from the ideal order to full configurations is
well defined: any pair of events in the union occurs together in
one ideal member by directedness.
For every ideal \(I\) of finite configurations,
\[
 W\!\left(\bigcup I\right)=I.                            \tag{\thechapter.22}\label{q14events:eq:22}
\]
Indeed, a finite subset of \(\bigcup I\) is contained in the
union of finitely many members, and directedness places that
union inside one member of \(I\).
The other composition is
\[
 \bigcup W(C)
  =\{e\in C:\downarrow e\text{ is finite}\}.              \tag{\thechapter.23}\label{q14events:eq:23}
\]
If \(e\) is in a finite configuration contained in \(C\), its
past is finite. Conversely a finite past \(\downarrow e\) is
a finite configuration contained in \(C\).
Thus \eqref{q14events:eq:21} and union are inverse exactly on the image of full
configurations all of whose events have finite past.
Under the standing finite-cause convention this image is all
of \(\operatorname{Conf}(E)\), recovering \eqref{q14events:eq:12}.

\begin{example}[An event with infinite past]\label{q14events:infinite-past}
Let \(E=\mathbb N\cup\{\omega\}\), with its usual chain order and
\(n<\omega\) for every \(n\), and take empty conflict.
Its full configurations are
\[
 \varnothing,\quad \{0,\ldots,n\}\ (n\in\mathbb N),
          \quad\mathbb N,\quad\mathbb N\cup\{\omega\}.
                                                               \tag{\thechapter.24}\label{q14events:eq:24}
\]
The finite configurations are exactly the first two kinds.
Map \eqref{q14events:eq:21} takes the same value at the last two configurations,
namely the ideal of all finite configurations. The union inverse
returns \(\mathbb N\). On the suborder obtained by omitting the
last configuration, \eqref{q14events:eq:21} and union are inverse by \eqref{q14events:eq:22}--\eqref{q14events:eq:23}.
This calculates the full lost fiber instead of suppressing the
infinite-past event.

In the full configuration order, the last element
\(\downarrow\omega=E\) is compact: a directed union containing
\(\omega\) has \(\omega\) in one member, which must be all of \(E\).
Its principal ideal is infinite, as the distinct sets
\(\{0,\ldots,n\}\) all lie below it. Thus Winskel's finitary
axiom fails for this compact element.
The original finite-figure setting has finite pasts by
\(\downarrow e=d(e)\), so \eqref{q14events:eq:24} also shows exactly where that
given hypothesis enters the compact restriction.
\end{example}
\sourcecredit{The event-structure convention is \citet[Definitions~14--17, pp.~99--102]{C4EventsNPW}.}

More generally, the compact full configurations of an arbitrary
binary-conflict event structure are precisely the sets
\[
 \bigcup_{e\in A}\downarrow e
 \quad\text{for finite }A
 \text{ whose displayed union is conflict-free}.          \tag{\thechapter.25}\label{q14events:eq:25}
\]
Such a configuration is compact because, when it lies in a
directed union, each of the finitely many events of \(A\) lies
in one member, and directedness places them all in a single
member containing their pasts.
Every configuration is the directed union of the sets \eqref{q14events:eq:25}
generated by its finite subsets. Compactness therefore makes
it one of them.
In particular finite pasts make \eqref{q14events:eq:25} exactly the finite
configurations. Conversely, if the set of configurations below
each compact full configuration is finite, then the compact
\(\downarrow e\) has only finitely many principal
subconfigurations \(\downarrow f\), \(f\leq e\).
The map \(f\mapsto\downarrow f\) is injective by antisymmetry,
so \(\downarrow e\) is finite. This proves both directions of
the relation between finite causes and the finitary axiom for
these configuration domains.

\subsection{Orthogonality on figures and on events}\label{q14events:heading:1.6}

The double-polar construction uses Birkhoff's polarity method:
a binary relation gives two inclusion-reversing maps, their
composites are closure operators, and a symmetric relation
gives an involution on closed sets
\cite[Chapter~IV, \S5, Lemma~1, Theorem~9 and its corollary,
pp.~54--56]{C4EventsBirkhoff}. In his notation, take
\(I=I^*=\mathcal Q\), or \(I=I^*=E\), and let his relation
\(\rho\) be the respective orthogonality relation below.
The two maps \(X\mapsto X^*\) and \(Y\mapsto Y^+\) are
then exactly \(A\mapsto A^\perp\); on closed sets each is
the inverse of the other. The proof and the additional
figure-to-event isomorphism are supplied explicitly here.
Grothendieck's support and cosupport construction uses
whole-figure disjointness on his pp.~65--67
\cite[cote~156-4, scans~66--68]{GrothCote156-4};
Section~\ref{q14events:support-source} compares that formula with
the later compatibility-only display without changing either.

The figure reconstruction also gives an exact comparison of the
two orthogonality constructions in Hua's discussion
\cite[\S83, printed pp.~406--407]{IS_Hua}.
We use the stated
construction and example at their actual scope and prove every
map in the finite-configuration setting.

Write \(\mathcal Q=\operatorname{Conf}_{\mathrm{fin}}(E)\).
Define orthogonality of figures by
\[
 C\perp_F D
 \quad\Longleftrightarrow\quad
 C\cup D\in\mathcal Q\text{ and }C\cap D=\varnothing.
                                                               \tag{\thechapter.26}\label{q14events:eq:26}
\]
Under the inverse order maps \eqref{q14events:eq:7}, this is exactly compatibility
of figures together with meet \(0\), by \eqref{q14events:eq:11}.
For events put
\[
 e\perp_E f
 \quad\Longleftrightarrow\quad
 \downarrow e\cup\downarrow f\in\mathcal Q
       \text{ and }\downarrow e\cap\downarrow f=\varnothing.
                                                               \tag{\thechapter.27}\label{q14events:eq:27}
\]
The principal-event map \eqref{q14events:eq:9} therefore preserves and reflects
these relations. More generally,
\[
 C\perp_F D
 \quad\Longleftrightarrow\quad
 e\perp_E f\quad\text{for all }e\in C,\ f\in D.            \tag{\thechapter.28}\label{q14events:eq:28}
\]
For the forward implication, the two pasts are subsets of the
two configurations, so their union is a configuration and
their intersection is empty.
For the converse, a conflict in \(C\cup D\) would either lie
inside one configuration, which is impossible, or be a cross
pair contradicted by \eqref{q14events:eq:27}. A point in \(C\cap D\) would
contradict its required orthogonality with itself. This proves
both parts of \eqref{q14events:eq:26}.

For either relation, the polar of a set \(A\) is the set
\(A^\perp\) of points orthogonal to every member of \(A\).
Symmetry gives the inclusion \(A\subseteq A^{\perp\perp}\);
reversing inclusions under a polar gives
\(A^{\perp\perp\perp}=A^\perp\).
Thus \(c(A)=A^{\perp\perp}\) is an extensive, monotone,
idempotent closure operator.
Closed sets form a complete lattice with meet intersection
and join the closure of union; the verification follows
directly from those three identities.

For \(A\subseteq E\), put
\[
 K_A=\{C\in\mathcal Q:C\subseteq A\}.                     \tag{\thechapter.29}\label{q14events:eq:29}
\]
An event polar \(A^{\perp_E}\) is downward closed:
replacing one event by a cause preserves compatibility and
can only shrink the intersection of its past with another
past. For every downward-closed \(A\),
\[
 \bigcup K_A=A.                                         \tag{\thechapter.30}\label{q14events:eq:30}
\]
The forward inclusion is immediate. For \(e\in A\), its
finite past \(\downarrow e\) is a configuration contained in
\(A\), so is a member of \(K_A\) containing \(e\).

The decisive relation is \eqref{q14events:eq:28}: a polar condition on figures
is determined by their individual events. Birkhoff's polarity
identities then make every closed figure family a family
\(K_A\), and the finite principal pasts recover \(A\) by
union. This gives the inverse maps, including their bottom
elements.

\begin{proposition}\label{q14events:polarity}
The closed figure families and closed event subsets have
inverse order isomorphisms
\[
 \begin{aligned}
 L&\longmapsto\bigcup L,\\
 A&\longmapsto K_A.
 \end{aligned}                                             \tag{\thechapter.31}\label{q14events:eq:31}
\]
These maps preserve arbitrary meets, arbitrary joins and
orthogonal complements. In particular they are isomorphisms
of the displayed complete ortholattices, with figure bottom
\(\{\varnothing\}\) corresponding to event bottom
\(\varnothing\).
\end{proposition}
\sourcecredit{The polarity construction is \citet[Chapter~IV, \S5, pp.~54--56]{C4EventsBirkhoff}; the figure-support proposal is Grothendieck's, \citet[cote~156-4, scans~66--68]{GrothCote156-4}.}

\begin{proof}
For any family \(\mathcal S\subseteq\mathcal Q\), \eqref{q14events:eq:28} gives
\[
 \mathcal S^{\perp_F}
      =K_{(\bigcup\mathcal S)^{\perp_E}}.                 \tag{\thechapter.32}\label{q14events:eq:32}
\]
The event polar is downward closed, so \eqref{q14events:eq:30} applies. Taking
the polar again yields the exact closure identity
\[
 c_F(\mathcal S)
     =K_{c_E(\bigcup\mathcal S)}.                        \tag{\thechapter.33}\label{q14events:eq:33}
\]
For a closed figure family \(L\), \eqref{q14events:eq:33} gives
\(L=K_{c_E(\bigcup L)}\). Its union, by \eqref{q14events:eq:30}, is
\(c_E(\bigcup L)\), and is therefore a closed event set.
For a closed event set \(A\), it is a polar and thus
downward closed. Equations \eqref{q14events:eq:30} and \eqref{q14events:eq:33} give
\(c_F(K_A)=K_A\). The two compositions in \eqref{q14events:eq:31} are
identities, and both operations preserve inclusion.

These inverse order maps preserve all infima and suprema
by their universal properties. Their concrete expressions
can also be read from
\[
 K_A\cap K_B=K_{A\cap B},\qquad
 c_F\!\left(\bigcup_iK_{A_i}\right)
       =K_{c_E(\bigcup_iA_i)}.
\]
Formula \eqref{q14events:eq:32}, followed by \eqref{q14events:eq:30}, proves preservation of
orthogonal complement.

Relation \(\perp_E\) is irreflexive, since \(e\) belongs
to its own past. Thus a closed event set \(A\) has
\(A\cap A^{\perp_E}=\varnothing\).
Its join with its polar is all of \(E\), since
\[
 (A\cup A^{\perp_E})^{\perp_E}
    =A^{\perp_E}\cap A^{\perp_E\perp_E}
    =A^{\perp_E}\cap A=\varnothing.
\]
The polar of the empty set is \(E\); the polar of \(E\)
is empty, also when \(E\) itself is empty.
The polar on closed sets is an order-reversing involution,
so these identities prove the ortholattice assertions.
Map \eqref{q14events:eq:31} transfers them to figure families. In particular
\(K_{\varnothing}=\{\varnothing\}\) is their bottom and
\(K_E=\mathcal Q\) is their top.
\end{proof}

There is an exact extension to full configurations as well.
Put \(\mathcal Q_\infty=\operatorname{Conf}(E)\), with
\(C\perp_\infty D\) meaning that their union is a
configuration and their intersection is empty, and put
\(K_A^\infty=\{C\in\mathcal Q_\infty:C\subseteq A\}\).
The proof of \eqref{q14events:eq:28} applies to arbitrary configurations,
since a conflict or a common event is detected by one
cross pair. For downward-closed \(A\),
\(\bigcup K_A^\infty=A\), using the principal past of
each event. Thus the proof of \eqref{q14events:eq:32}--\eqref{q14events:eq:33} gives
\[
 \mathcal S^{\perp_\infty}
     =K_{(\bigcup\mathcal S)^{\perp_E}}^\infty,
 \qquad
 c_\infty(\mathcal S)=K_{c_E(\bigcup\mathcal S)}^\infty.
                                                               \tag{\thechapter.33a}\label{q14events:eq:33a}
\]
Consequently the finite-figure and full-configuration
closed-family ortholattices have inverse maps
\[
 L\longmapsto K_{\bigcup L}^\infty,
 \qquad H\longmapsto K_{\bigcup H}.                      \tag{\thechapter.33b}\label{q14events:eq:33b}
\]
Their two composites are identities by \eqref{q14events:eq:30}, its full
version, and closedness. Both preserve order and polars
by \eqref{q14events:eq:32} and \eqref{q14events:eq:33a}, hence all lattice operations.
The second map is also \(H\mapsto H\cap\mathcal Q\),
because a closed full family is \(K_A^\infty\) for its
event union \(A\). These formulas give the exact
restriction and extension at the level of support
lattices while retaining all finite and infinite
configurations in their stated domains.

The empty configuration is orthogonal to every figure,
including itself. A convention that deletes it from the
orthogonality set has the following exact translation.
Put \(\mathcal Q^+=\mathcal Q\setminus\{\varnothing\}\)
with the restricted relation, and write \(c_+\) for its
double-polar closure. For \(\mathcal S\subseteq\mathcal Q^+\),
\[
 \mathcal S^{\perp_F}
       =\mathcal S^{\perp_+}\cup\{\varnothing\},\qquad
 c_F(\mathcal S)=c_+(\mathcal S)\cup\{\varnothing\}.        \tag{\thechapter.34}\label{q14events:eq:34}
\]
The first equality uses the universal orthogonality of
\(\varnothing\), and adding it to a family imposes no new
polar condition; this proves the second equality.
Consequently
\[
 L\longmapsto L\setminus\{\varnothing\},\qquad
 H\longmapsto H\cup\{\varnothing\}                        \tag{\thechapter.35}\label{q14events:eq:35}
\]
are inverse isomorphisms of the two closed-family
ortholattices. Equations \eqref{q14events:eq:34} prove preservation of
polars and the lattice operations, including the case
\(E=\varnothing\), where each closed-family lattice has
one element. This specifies both empty-configuration
conventions and the exact passage between them.

\subsection{Hua's seven-event example and the figure closure map}\label{q14events:heading:1.7}

Hua's seven-element construction in Section~83 gives an
explicit test of distributivity for the orthogonality
closure lattice \cite[printed pp.~406--407]{IS_Hua}.
We realize all its events as the actual strata of a figure
poset satisfying Theorem~\ref{q14events:main}, and compute the
maps between the figure order and the closure lattice.

Let
\[
 M=\{a,b,c,d,v_{ab},v_{bc},v_{cd}\},
\]
with the order generated by
\[
 a,b<v_{ab},\qquad b,c<v_{bc},\qquad c,d<v_{cd}.
                                                               \tag{\thechapter.36}\label{q14events:eq:36}
\]
There are no other strict comparisons except those
forced by transitivity.
Define conflict as absence of a common upper bound in
this finite poset. This is symmetric and irreflexive;
upward heredity follows because a bound above a larger
event would also bound the smaller event.
Every event has finite past.
Its finite-configuration poset therefore satisfies
all standing figure assumptions by the proved converse
in Theorem~\ref{q14events:main}.

Its eleven configurations are exactly
\[
 \begin{gathered}
 \varnothing,\quad
 \{a\},\{b\},\{c\},\{d\},\\
 \{a,b\},\{b,c\},\{c,d\},\\
 \{a,b,v_{ab}\},\{b,c,v_{bc}\},\{c,d,v_{cd}\}.
 \end{gathered}                                           \tag{\thechapter.37}\label{q14events:eq:37}
\]
For verification, a configuration containing \(v_{ab}\)
must contain \(a,b\), and every other event conflicts
with \(v_{ab}\); the other two upper events give the
other two triples. A configuration containing only
\(a,b,c,d\) can contain an adjacent pair in the path
\(a-b-c-d\), while every nonadjacent pair conflicts.
No triple of these four vertices is pairwise compatible.
This proves that the list is exhaustive.
The event-to-stratum map is
\[
 \alpha:M\to\operatorname{Irr}(\mathcal Q),\qquad
                  u\mapsto\downarrow u,
 \]
with inverse the unique maximum, as in \eqref{q14events:eq:9}.
This includes all seven strata: four singleton figures
and the three last configurations in \eqref{q14events:eq:37}.

The only unordered orthogonal event pairs in \eqref{q14events:eq:27} are
\[
 \{a,b\},\qquad\{b,c\},\qquad\{c,d\}.                     \tag{\thechapter.38}\label{q14events:eq:38}
\]
Adjacent lower events have a common upper bound and
disjoint singleton pasts. Nonadjacent lower events
have no common bound. An upper event has a common
bound only with itself and its two causes, and in
each case the pasts intersect. This proves \eqref{q14events:eq:38}.
In particular,
\[
 \begin{array}{c|ccccccc}
 u&a&b&c&d&v_{ab}&v_{bc}&v_{cd}\\ \hline
 \{u\}^{\perp_E}&\{b\}&\{a,c\}&\{b,d\}&\{c\}
                  &\varnothing&\varnothing&\varnothing
 \end{array}                                             \tag{\thechapter.39}\label{q14events:eq:39}
\]
Every polar is an intersection of the entries in
\eqref{q14events:eq:39}, with empty intersection equal to \(M\).
The only such intersections are
\[
 \varnothing,\quad\{b\},\quad\{c\},\quad
                 \{a,c\},\quad\{b,d\},\quad M.            \tag{\thechapter.40}\label{q14events:eq:40}
\]
Each is a polar, so each is closed.
Conversely every closed set is a polar, proving that
\eqref{q14events:eq:40} is the complete list.
The two chains in its inclusion order are
\[
 \varnothing<\{b\}<\{b,d\}<M,\qquad
 \varnothing<\{c\}<\{a,c\}<M.
 \]
Its complements interchange \(\{b\}\) with \(\{a,c\}\)
and \(\{c\}\) with \(\{b,d\}\).
It is not distributive: the double polar of
\(\{b,c\}\) is \(M\), so
\[
 \begin{aligned}
 \{b,d\}\wedge(\{b\}\vee\{c\})&=\{b,d\},\\
 (\{b,d\}\wedge\{b\})\vee(\{b,d\}\wedge\{c\})
                          &=\{b\}.
 \end{aligned}                                             \tag{\thechapter.41}\label{q14events:eq:41}
\]
This proves the claimed failure with all operations
specified.

The map from actual figures to this closure lattice is
\[
 h:\mathcal Q\longrightarrow\mathcal L(M),\qquad
                     h(C)=c_E(C).                       \tag{\thechapter.42}\label{q14events:eq:42}
\]
Its values on \eqref{q14events:eq:37} are
\[
 \begin{array}{c|ccccc}
 C&\varnothing&\{a\}&\{b\}&\{c\}&\{d\}\\ \hline
 h(C)&\varnothing&\{a,c\}&\{b\}&\{c\}&\{b,d\}.
 \end{array}
\]
Each of the remaining six configurations has value \(M\).
An adjacent pair has empty polar by \eqref{q14events:eq:39}, and each
triple contains an upper event with empty polar.
Thus \eqref{q14events:eq:42} is surjective, with five singleton fibers
and one six-element fiber.
A specified right inverse is
\[
 \begin{array}{c|cccccc}
 A&\varnothing&\{b\}&\{c\}&\{a,c\}&\{b,d\}&M\\ \hline
 r(A)&\varnothing&\{b\}&\{c\}&\{a\}&\{d\}&\{a,b\}.
 \end{array}                                             \tag{\thechapter.43}\label{q14events:eq:43}
\]
The listed values give \(hr=\mathrm{id}_{\mathcal L(M)}\).
The composite \(rh\) fixes the empty configuration,
the four singleton configurations and \(\{a,b\}\);
it sends the other five configurations to \(\{a,b\}\).
In particular no left inverse of \(h\) exists, since
\(h(\{a,b\})=h(\{b,c\})\) while those figures differ.
Map \eqref{q14events:eq:43} is a set-theoretic section; it is not order
preserving, since \(\{b,d\}\subseteq M\), but
\(\{d\}\nsubseteq\{a,b\}\).

For any bounded pair of figures, \(h\) does preserve
the join. Indeed the figure join is union, and the
closure identity
\[
 c_E(C\cup D)=c_E(c_E(C)\cup c_E(D))
 \]
follows in both directions from monotonicity,
extensivity and idempotence.
It need not preserve meets: in \eqref{q14events:eq:37},
\[
 h(\{a\}\cap\{c\})=\varnothing,\qquad
 h(\{a\})\cap h(\{c\})=\{c\}.                            \tag{\thechapter.44}\label{q14events:eq:44}
\]
Every principal ideal of the figure order is
distributive by Theorem~\ref{q14events:main}, while \eqref{q14events:eq:41}
computes the closure-lattice failure. Equations
\eqref{q14events:eq:31}--\eqref{q14events:eq:44} prove the precise mathematical relationship
between all these orders, their polars, and the
noninjective figure closure map.

\subsection{Known cases and controls of the assumptions}\label{q14events:heading:1.8}

\begin{example}[Boolean figures]\label{q14events:boolean}
Let \(T\) be a finite set and \(Q=\mathcal P(T)\), ordered by
inclusion. Its strata are the singleton subsets: a union equal
to a singleton contains that singleton as a term, and every
nonempty set with at least two elements is the union of its
proper singletons.
Every pair of figures is compatible, the stratum order is
discrete, and
\[
 d(A)=\{\{t\}:t\in A\},\qquad j(C)=\bigcup C.
\]
These maps are inverse on the whole powersets in question.
Both local lattice operations are union and intersection.
This is the discrete-order instance of Birkhoff's representation.
For \(T=\varnothing\), the figure order has the single element
\(\varnothing\), the event set is empty, the only configuration
is empty, and all displayed inverse maps remain valid.
\end{example}
\sourcecredit{This is the discrete-order instance of Birkhoff's Boolean representation, \citet{C4EventsBirkhoff}.}

\begin{example}[The five-element diamond]\label{q14events:diamond}
Let \(Q=\{0,a,b,c,1\}\), where the three distinct elements
\(a,b,c\) lie strictly between \(0\) and \(1\), are mutually
incomparable, and every pair has join \(1\) and meet \(0\).
The strata are precisely \(a,b,c\).
They generate every figure, and all compatibility assumptions
hold because \(1\) bounds all figures.
The stratum map takes the values
\[
 \varnothing,\quad\{a\},\quad\{b\},\quad\{c\},
                      \quad\{a,b,c\}.
\]
The compatible downset \(\{a,b\}\) is absent.
The distributive identity fails:
\[
 a\wedge(b\vee c)=a,\qquad
 (a\wedge b)\vee(a\wedge c)=0.
\]
Thus the two properties in Theorem~\ref{q14events:main} both fail,
while every standing assumption is satisfied.
The precise obstruction in \eqref{q14events:eq:5} is
\(d(a\vee b)=\{a,b,c\}\ne\{a,b\}\).
\end{example}

\begin{example}[A non-discrete stratum order]\label{q14events:six}
Let \(Q=\{0,d,a,b,c,1\}\), ordered by
\[
 0<d<a,b,c<1,
\]
with \(a,b,c\) mutually incomparable.
Each pair among \(a,b,c\) has meet \(d\) and join \(1\).
The strata are \(d,a,b,c\): each has a unique largest proper
lower element, while \(1=a\vee b\) is reducible.
All hypotheses again hold, using the common top bound.
The downward-closed compatible set \(\{d,a,b\}\) is absent
from the image of \(d:Q\to\mathcal P(E)\), whose six values are
\[
 \varnothing,\ \{d\},\ \{d,a\},\ \{d,b\},\ \{d,c\},
                      \ \{d,a,b,c\}.
\]
The same distributive calculation has left side \(a\) and
right side \(d\).
This preserves the causal relation \(d<a,b,c\) in the control;
it does not replace that order by a discrete event set.
\end{example}

\begin{example}[The cross-stratum compatibility assumption]
\label{q14events:compatibility-control}
Let \(E=\{a,b,c\}\) and let \(Q\) consist of all subsets of \(E\)
of cardinality at most two, ordered by inclusion.
It has least element \(\varnothing\).
Every bounded family has union inside its bound, so its
supremum is in \(Q\).
The strata are the singleton subsets, and they finitely
generate every figure. Each principal ideal is a Boolean
lattice and is distributive.
Every pair of strata is compatible, because its union has at
most two elements.

The figures \(\{a,b\}\) and \(\{c\}\) have no common upper bound
in \(Q\), even though all their cross strata are compatible.
Thus the exact cross-stratum hypothesis fails.
The compatible finite downset consisting of all three
singletons is absent from the stratum-map image.
This proves why local distributivity together with only the
pairwise compatibility of events cannot replace that
specified hypothesis.
\end{example}

\begin{example}[An infinite configuration in the completion]
\label{q14events:completion-control}
Let \(E=\mathbb N\) with the usual order and empty conflict.
Every event has finite past. The finite configurations are
\(\varnothing\) and \(\{0,\ldots,n\}\).
The ideal of all of them is a member of their ideal completion;
under the union map it corresponds to \(\mathbb N\).
This configuration is not compact: it is the directed union
of the strictly smaller finite initial segments.
The order of finite configurations and its completion are related exactly by
the principal-ideal embedding and \eqref{q14events:eq:12}, with the inverse on
the compact image specified in Proposition~\ref{q14events:completion}.
\end{example}

\subsection{The covering-interval and finite-choice methods}\label{q14events:heading:1.9}
\label{q14events:method}

Winskel constructs complete primes from covering intervals in his
proof of the algebraic distributivity criterion
\cite[Appendix~B, Theorem~B.5, pp.~48--49]{C4EventsWinskel1983}
\cite[Lemma~3 and Theorem~4, pp.~5--7]{C4EventsWinskel2009}.
For the domain already constructed here, the exact relationship
to the strata can be calculated without a choice of an unnamed
representation. Write \(I\lessdot I'\) for a cover in
\(D=\operatorname{Idl}(Q)\). In its configuration presentation,
every cover has the form
\[
 C\lessdot C\cup\{e\},\qquad
 e\notin C,\quad \downarrow e\setminus\{e\}\subseteq C,
 \quad C\cup\{e\}\text{ a configuration}.                 \tag{\thechapter.45}\label{q14events:eq:45}
\]
To prove this, choose an event in the difference of two
configurations forming a cover. Its finite past has a minimal
member outside the smaller configuration. All strict causes of
that member lie in the smaller configuration, so adding it
gives an intermediate configuration. The cover forces that
intermediate configuration to be the larger one. Conversely a
one-event difference leaves no set strictly between the two.

For this cover put
\[
 \operatorname{pr}[I,I']
  =\bigwedge\{J\in D:I\vee J\text{ exists and }I'\leq I\vee J\}.
                                                               \tag{\thechapter.46}\label{q14events:eq:46}
\]
This is the covering-interval formula in the cited method,
restricted to joins that exist in the domain.
Under \(U\), a member of the meet family is exactly a
configuration compatible with \(C\) and containing \(e\).
It therefore contains \(\downarrow e\).
The configuration \(\downarrow e\) itself is such a member,
because its union with \(C\) is \(C\cup\{e\}\).
Consequently
\[
 \operatorname{pr}[I,I']=V(\downarrow e)=p_e.              \tag{\thechapter.47}\label{q14events:eq:47}
\]
The map from covers to strata sends this cover to its unique
new event. Its fiber at \(e\) consists exactly of the covers
listed in \eqref{q14events:eq:45} for that event, with \(I=V(C)\) and
\(I'=V(C\cup\{e\})\). A specified right inverse is
\[
 e\longmapsto
 \bigl(V(\downarrow e\setminus\{e\}),\,V(\downarrow e)\bigr).
                                                               \tag{\thechapter.48}\label{q14events:eq:48}
\]
Removing the maximum of a principal past leaves a configuration,
so this is a cover and its new event is \(e\).
The composite on arbitrary covers selects this particular
representative of the same fiber. After covers with the same
event are identified, \eqref{q14events:eq:47}--\eqref{q14events:eq:48} are inverse to
\(e\mapsto p_e\), whose inverse takes the maximum of the
principal ideal. These formulas identify the covering method
and the stratum method, including its complete fibers
before their identification.

The second relevant method turns the finite distributive laws
into their infinite versions by compact approximation and
finiteness below a compact element.
Winskel gives it in Proposition~B.7 of the April~1983 manuscript
\cite[pp.~49--50]{C4EventsWinskel1983}, in the \LaTeX\ version made by Alexander Katovsky in April~2011.
The finite selection used explicitly in the 2009 proof is
\cite[Theorem~6, pp.~8--9]{C4EventsWinskel2009}
\[
 \{x\wedge b:x\in X'\}=\{x\wedge b:x\in X\},
       \qquad X'\subseteq X\text{ finite},               \tag{\thechapter.49}\label{q14events:eq:49}
\]
where \(b\) is compact. We give the complete argument in our
domain \(D\), where all of its assumptions have already been
proved, and then compare the printed selections exactly.

For any bounded family \(X\subseteq D\) and any \(y\in D\),
the joins of finite subfamilies form a directed family with
supremum \(\bigvee X\). A compact
\(b\leq (\bigvee X)\wedge y\) therefore lies below the join
of a finite subfamily \(X'\). Finite distributivity gives
\[
 b\leq(\bigvee X')\wedge y
    =\bigvee_{x\in X'}(x\wedge y)
    \leq\bigvee_{x\in X}(x\wedge y).
\]
For \(X=\varnothing\), both sides are \(0\).
Algebraicity and the reverse order inequality now give
\[
 (\bigvee X)\wedge y=\bigvee_{x\in X}(x\wedge y).
                                                               \tag{\thechapter.50}\label{q14events:eq:50}
\]
All joins displayed here exist: their terms lie below
\(\bigvee X\) and, for the right side, below \(y\) as well.

For a nonempty family \(X\subseteq D\) such that every
\(x\vee y\) exists, both nonempty meets in the next formula
exist. This follows by taking the supremum of their common
lower bounds, bounded by any one member.
The join \((\bigwedge X)\vee y\) exists because any one
\(x\vee y\) bounds its two terms. Let
\(b\leq\bigwedge_{x\in X}(x\vee y)\) be compact.
The finite set
\[
 T_b=\{x\wedge b:x\in X\}\subseteq D_{\leq b}
\]
is nonempty. Choose one representative \(s(u)\in X\) with
\(s(u)\wedge b=u\) for each \(u\in T_b\), and set
\(X'=s(T_b)\). The restriction
\(x\mapsto x\wedge b:X'\to T_b\) is a bijection with
inverse \(s\). This proves \eqref{q14events:eq:49} with its exact selection map.
All terms \((x\wedge b)\vee(y\wedge b)\) lie below \(b\),
where the finite lattice is distributive. Thus
\[
\begin{aligned}
 b&=\bigwedge_{x\in X}\bigl((x\vee y)\wedge b\bigr)\\
  &=\bigwedge_{x\in X'}\bigl((x\wedge b)\vee(y\wedge b)\bigr)\\
  &=\left(\bigwedge_{x\in X'}(x\wedge b)\right)\vee(y\wedge b)\\
  &=\left(\bigwedge_{x\in X}(x\wedge b)\right)\vee(y\wedge b)\\
  &=\bigl((\bigwedge X)\wedge b\bigr)\vee(y\wedge b)
    \leq(\bigwedge X)\vee y.
\end{aligned}                                                    \tag{\thechapter.51}\label{q14events:eq:51}
\]
The equality of the two finite-value meets uses \eqref{q14events:eq:49}, not an
inequality between \(\bigwedge X'\) and \(\bigwedge X\).
The identity for the last meet follows from its common-lower-bound
property. Algebraicity and the immediate reverse inequality prove
\[
 \bigwedge_{x\in X}(x\vee y)=(\bigwedge X)\vee y.         \tag{\thechapter.52}\label{q14events:eq:52}
\]
Equations \eqref{q14events:eq:50}--\eqref{q14events:eq:52} are the exact infinite distributivities
used by the cited finitary criterion. In the representation
\(U\), they also follow from union and intersection, providing
a second verification of the same domain operations.

\subsubsection*{Justifying the printed finite selection}

In Proposition~B.7(b) of the April 1983 manuscript, Winskel selects a finite subfamily using the values
\((x\vee y)\wedge a\)~\cite[p.~50]{C4EventsWinskel1983}.
The final inequality in that calculation follows from the finite
principal lattice below the isolated element \(a\). We give the
justification explicitly and then compare the two selections.
In the preceding notation the same compact element was called \(b\);
the notation transport is \(a=b\), with inverse \(b=a\).

Work with the exact data of the printed calculation: \(D\) is a
distributive algebraic coherent order in which the principal ideal
below every compact element is finite; \(X\subseteq D\) is nonempty;
\(y\in D\); every \(x\vee y\), for \(x\in X\), exists; and \(a\)
is compact with
\[
 a\leq\bigwedge_{x\in X}(x\vee y).
\]
The source's isolated elements are the compact elements for nonempty
directed suprema. There is no nonzero or prime restriction on \(a\).
Nonempty meets exist by taking the bounded join of all common lower
bounds. The join \((\bigwedge X)\vee y\) exists because any
\(x\vee y\), with \(x\in X\), bounds its two terms.
The principal ideal \(L=\downarrow_D a\) is a finite distributive
lattice, with its bounded joins and nonempty meets inherited from
\(D\). Put
\[
 u=a\wedge y,\qquad
 T=\{a\wedge x:x\in X\}\subseteq L.
\]
Thus \(T\) is finite and nonempty. The map
\[
 r:X\longrightarrow T,\qquad r(x)=a\wedge x
\]
is surjective. Choose one representative \(s(t)\in X\) for each
\(t\in T\), so \(s:T\to X\) satisfies \(r(s(t))=t\), and set
\(X_*=s[T]\). Its restriction and the selected section are inverse:
\[
 \begin{gathered}
 r|_{X_*}:X_*\longrightarrow T,\qquad
 s:T\longrightarrow X_*,\\
 (r|_{X_*})s=\operatorname{id}_T,\qquad
 s(r|_{X_*})=\operatorname{id}_{X_*}.
 \end{gathered}
 \tag{\thechapter.53a}\label{q14events:eq:53a}
\]
Indeed, different values of \(t\) have different representatives,
and every member of \(X_*\) is its selected representative. This
specifies the exact image and both inverse equations of the finite
selection in \eqref{q14events:eq:49}.

For every \(x\in X\), bounded distributivity gives
\[
 a=a\wedge(x\vee y)=(a\wedge x)\vee u.
\]
Furthermore,
\[
 \bigwedge_D T=a\wedge\bigwedge_D X.
 \tag{\thechapter.53b}\label{q14events:eq:53b}
\]
To check \eqref{q14events:eq:53b}, a common lower bound of the members \(a\wedge x\)
lies below every \(x\) and, since \(X\ne\varnothing\), below
\(a\). It therefore lies below the right side. Conversely, the
right side lies below every \(a\wedge x\). The two greatest lower
bounds are equal. Finite distributivity in \(L\) now proves
\[
 \begin{aligned}
 a
 &=\bigwedge_{t\in T}(t\vee u)\\
 &=\left(\bigwedge_D T\right)\vee u\\
 &=\left(a\wedge\bigwedge_D X\right)\vee(a\wedge y)\\
 &\leq\left(\bigwedge_D X\right)\vee y.
 \end{aligned}
 \tag{\thechapter.53c}\label{q14events:eq:53c}
\]
All meets indexed by \(T\) in this calculation are nonempty finite
meets. Their ambient values agree in \(L\) and \(D\).
This proves the printed final inequality under its stated hypotheses.

More precisely, let \(X'\subseteq X\) be any nonempty finite
subfamily satisfying the printed weak selection equation
\[
 a=\bigwedge_{x\in X'}((x\vee y)\wedge a).
\]
Finite distributivity gives its displayed left side as
\[
 \left(\left(\bigwedge X'\right)\wedge a\right)\vee(y\wedge a)=a.
\]
Equation \eqref{q14events:eq:53c} bounds this same left side by
\((\bigwedge_D X)\vee y\). Thus the printed evaluated comparison holds for every such
selection. Choosing \(X'=X_*\) is a sufficient direct way to make
the entire finite-value justification explicit.

The information retained by the two selections has the following
exact map. Set
\[
 Z=\{(x\vee y)\wedge a:x\in X\}.
\]
Bounded distributivity gives the surjection
\[
 q:T\longrightarrow Z,\qquad q(t)=t\vee u.
 \tag{\thechapter.53}\label{q14events:eq:53}
\]
Under the present hypotheses \(Z=\{a\}\), and the fiber over
\(a\) is all of \(T\). In set notation every fiber is
\(q^{-1}(\{z\})=\{t\in T:t\vee u=z\}\), for \(z\in Z\).
Choose \(t_0\in T\). The map \(v:Z\to T\) defined by
\(v(a)=t_0\) satisfies \(qv=\operatorname{id}_Z\), while
\(vq:T\to T\) is the constant map with value \(t_0\).
It is the identity exactly when \(T=\{t_0\}\); when two
members of \(T\) differ, their common image under \(q\)
prevents any left inverse.
Selecting representatives of every value in \(T\) preserves all
values in \(Z\). The latter preservation need not recover the
raw meet of \(X\). In the two-element lattice \(\{0<1\}\), take
\(a=y=1\), \(X=\{0,1\}\), and \(X'=\{1\}\). Then
\[
 T=\{0,1\},\qquad Z=\{1\},\qquad
 \bigwedge X'=1,\qquad \bigwedge X=0.
\]
Both sides of the actual printed inequality still equal \(1\):
\[
 \left(\left(\bigwedge X'\right)\wedge a\right)\vee(y\wedge a)
 =1
 =\left(\bigwedge X\right)\vee y.
\]
This example records precisely the raw-meet information lost in
\(q\). The representative construction \eqref{q14events:eq:53a} supplies the stronger
preservation explicitly used by Winskel's 2009 proof
\cite[Theorem~6, pp.~8--9]{C4EventsWinskel2009}; \eqref{q14events:eq:53b}--\eqref{q14events:eq:53c} justify the
earlier printed comparison with all of its original hypotheses.

\subsection{The exact relation to Grothendieck's C1--C2 passage}\label{q14events:heading:1.10}
\label{q14events:groth}

On his pp.~53--54 of cote~156-4, Grothendieck assumes
that the figure order is nonempty, has suprema of bounded
families, and that each figure is the supremum of its
irreducible strata. The manuscript denotes their set by
\(\overline F\), and the set of all irreducibles by \(M\)
\cite[cote~156-4, scans~54--55]{GrothCote156-4}.
No finiteness of \(\overline F\) or distributivity is part of
those two displayed axioms. The relation to our notation is
\[
 M=E,\qquad \overline F=d(F),\qquad
 \Phi=\{d(F):F\in Q\}.                                  \tag{\thechapter.54}\label{q14events:eq:54}
\]
The irreducibility formula on his p.~53 excludes the
least figure: the empty family's supremum is that figure and
has no term equal to it. Nonemptiness of the order makes the
empty family bounded, so its supremum supplies the least figure.
Thus \eqref{q14events:eq:54} preserves the empty-family convention exactly.

The proof of order reflection in Lemma~\ref{q14events:local} uses
only stratum generation, not finiteness. On Grothendieck's
displayed C1--C2 data it gives inverse order isomorphisms
\[
 Q\longrightarrow\Phi,\quad F\longmapsto\overline F,
 \qquad
 \Phi\longrightarrow Q,\quad A\longmapsto\bigvee A.
                                                               \tag{\thechapter.55}\label{q14events:eq:55}
\]
Each join in the inverse exists because \(A=\overline F\)
is bounded by that \(F\); generation and order reflection
prove both inverse identities. For each \(e\in M\), the
least member of \(\Phi\) containing \(e\) is
\(\overline e\). Indeed \(e\in\overline F\) means
\(e\leq F\), which implies \(\overline e\subseteq\overline F\),
and \(e\in\overline e\). This proves the manuscript's
Corollary~2(b), including coverage of \(M\).

Every nonempty family of figures has a meet: its common
lower bounds form a family bounded by any one of its members,
and their supremum is the required greatest lower bound.
Membership of a stratum below this meet is exactly membership
below every member. Thus \eqref{q14events:eq:55} sends every nonempty meet to
intersection. The family of all downsets of a member
\(\overline F\) lies in \(\Phi\) exactly when all the
bounded joins in \eqref{q14events:eq:56} are unions. For one direction, under
that union property a downset \(A\subseteq\overline F\)
has bounded join \(G=\bigvee A\), and
\(\overline G=\bigcup_{e\in A}\overline e=A\).
For the converse, a bounded family of members of \(\Phi\)
has downward-closed union inside one member; the stated
image property puts that union in \(\Phi\), and \eqref{q14events:eq:55}
makes it the least upper bound. These arguments prove all
three image, primality, and bounded-union clauses of the
earlier project representation criterion, with no finiteness
inserted into its C1--C2 assumptions.

Under these equivalent bounded-union properties,
\(F,G\) are compatible exactly when
\(\overline F\cup\overline G\in\Phi\): a joint bound
gives their join and its union, and an admitted union
gives the joint bound by \eqref{q14events:eq:55}. Applying the same statement
to two irreducibles \(e,f\) says that their compatibility
is equivalent to admission of
\(\overline e\cup\overline f\).
Consequently the cross-stratum rule is exactly closure
of admitted downsets under a union whose cross pairs of
principal downsets have admitted unions. The data map
is \eqref{q14events:eq:55} on figures and the identity on the irreducibles;
its inverse is the displayed join. This proves the
compatibility clause of that earlier criterion without
changing its possibly infinite stratum sets.

For every bounded family \(\mathcal A\subseteq Q\),
\[
 \bigcup_{F\in\mathcal A}\overline F
        \subseteq\overline{\bigvee\mathcal A}.           \tag{\thechapter.56}\label{q14events:eq:56}
\]
Equality for every such family is equivalent to every
irreducible being complete prime for bounded joins.
Indeed an event in the right side is an irreducible
\(e\leq\bigvee\mathcal A\); equality places it below a
term, which is exactly complete primeness. Conversely,
complete primeness gives that membership implication,
and \eqref{q14events:eq:56} gives the other inclusion.
Under the finite standing data and local distributivity
of Theorem~\ref{q14events:main}, equality holds: a bounded family
lies in a finite principal lattice, so it has only finitely
many distinct values, and \eqref{q14events:eq:5} applies.
The empty family gives \(\overline0=\varnothing\).

\subsubsection*{Corollaries 1 and 2 on manuscript page~54}
The additional sentence of Corollary~1 on manuscript page~54
asserts that \eqref{q14events:eq:55} sends suprema to unions. Corollary~2(a)
then asserts closure of \(\Phi\) under unions bounded by a
member of \(\Phi\). Their unrestricted C1--C2 formulations
are refuted by Example~\ref{q14events:six}.
All six figures satisfy C1--C2, with strata \(d,a,b,c\).
The two figures \(a,b\) have join \(1\), but
\[
 \overline a\cup\overline b=\{d,a,b\},\qquad
 \overline{a\vee b}=\{d,a,b,c\}.                         \tag{\thechapter.57}\label{q14events:eq:57}
\]
The union in \eqref{q14events:eq:57} is contained in \(\overline1\) and is
absent from \(\Phi\), as the exhaustive six-value list
in that example shows. Thus it also refutes Corollary~2(a).
The order isomorphism \eqref{q14events:eq:55} and Corollary~2(b) retain their
proved statements. The finite criterion of
Theorem~\ref{q14events:main} supplies precisely the distributive
principal ideals and cross-stratum rule under which the
configuration representation and all bounded-union
equalities hold. Equations \eqref{q14events:eq:54}--\eqref{q14events:eq:57} preserve each original
claim and give its exact map or counterexample.
This comparison uses the whole manuscript pages~53--54; the overwritten
axiom labels do not alter the displayed C1--C2 assumptions
used in the calculation.

\subsection{Causal components and Grothendieck's C4 and C4 bis}\label{q14events:heading:1.11}
\label{q14events:components}

Let \((E_i)_{i\in I}\) be the equivalence classes of the
relation generated by comparability in \(E\). Each is
nonempty; for \(E=\varnothing\), \(I=\varnothing\).
Every cause of an event lies in the same class. Restriction
to the classes defines an order embedding
\[
 T:\operatorname{Conf}_{\mathrm{fin}}(E)\longrightarrow
       \prod_{i\in I}\operatorname{Conf}_{\mathrm{fin}}(E_i),
       \qquad T(C)=(C\cap E_i)_{i\in I}.                \tag{\thechapter.58}\label{q14events:eq:58}
\]
Its image consists exactly of tuples having finitely many
nonempty entries and having no conflicting cross pair.
The inverse on this image is
\(J((C_i))=\bigcup_iC_i\). The union is finite by its
finite support, is a downset because each past remains in
one component, and is conflict-free by the stated cross
condition. Disjointness and exhaustion by the \(E_i\)
give both inverse identities and order reflection.

Grothendieck's C4 says that events in different components
are compatible; equivalently, all conflict pairs lie in
one component \cite[cote~156-4, his p.~64, scan~65]{GrothCote156-4}.
Under C4 the cross condition in \eqref{q14events:eq:58} is automatic, so
the image is precisely the finite-support part of the
product. Conversely, when every finite-support tuple is
in the image, principal pasts of two events in distinct
components give such a tuple and hence a joint configuration;
the events are compatible. This proves the equivalence
with the stated C4 clause, including both directions.

C4 bis asks that every component tuple have a preimage
\cite[cote~156-4, his p.~65, scan~66]{GrothCote156-4}.
With C4 and the finite-figure convention, \eqref{q14events:eq:58} is onto
the full product exactly when \(I\) is finite. A finite
index set makes every tuple finite in support. For an
infinite index set, choose \(e_i\in E_i\) for each \(i\).
The tuple \((\downarrow e_i)_{i\in I}\) belongs to the
product and has infinite support, hence no preimage
under \eqref{q14events:eq:58}. This is the precise omitted image, and the
same union map remains the inverse on the actual image.
The use of a choice of one event from each nonempty
component is explicit in this obstruction.
For \(E=\varnothing\), the empty product and the
configuration order each have one element, and the
maps are again inverse.

For full configurations under C4, the same restriction
and union maps give inverse order isomorphisms
\[
 \operatorname{Conf}(E)\ \cong\
          \prod_{i\in I}\operatorname{Conf}(E_i).        \tag{\thechapter.59}\label{q14events:eq:59}
\]
There is no finite-support restriction in \eqref{q14events:eq:59}: an
arbitrary union of the component configurations is
still a conflict-free downset. The inclusions of finite
configurations commute with \eqref{q14events:eq:58}--\eqref{q14events:eq:59}, and their
images are exactly the already specified finite sets
with finite component support. This also calculates
the relation to ideal completion, by \eqref{q14events:eq:12}.

\subsection{The two source formulas for cosupport}\label{q14events:heading:1.12}
\label{q14events:support-source}

On his pp.~65--67 Grothendieck defines cosupport
by disjointness of figures and writes the mutually
determining formulas
\(M_0=\mathcal F_0\cap M\) and
\(\mathcal F_0=\{F:\overline F\subseteq M_0\}\)
\cite[cote~156-4, scans~66--68]{GrothCote156-4}.
In the finite-configuration representation, the first
formula is exactly \eqref{q14events:eq:31} after the principal-event
identification: for a closed figure family \(L=K_A\),
\[
 \alpha^{-1}\bigl(L\cap\alpha(E)\bigr)=A=\bigcup L.
                                                               \tag{\thechapter.60}\label{q14events:eq:60}
\]
Indeed \(\downarrow e\subseteq A\) is equivalent to
\(e\in A\) because \(A\) is downward closed.
The second formula is \(A\mapsto K_A\).
Equations \eqref{q14events:eq:30}--\eqref{q14events:eq:33} prove both inverse identities and
the equality of the resulting cosupport operations.

The displayed formula near the bottom of his p.~68 instead uses only \((x,x')\in\mathcal R\), after
the text describes \(\mathcal R\) as compatibility
\cite[cote~156-4, scan~69]{GrothCote156-4}.
Retain this literal relation by writing
\[
 A^R=\{e:e\mathrel R a\text{ for every }a\in A\},
 \qquad e\mathrel R a\ \Longleftrightarrow\ \neg(e\#a).
\]
Its exact relation to the preceding disjointness polar is
\[
 A^{\perp_E}=A^R\cap
   \{e:\downarrow e\cap\downarrow a=\varnothing
                                     \text{ for every }a\in A\}.
                                                               \tag{\thechapter.61}\label{q14events:eq:61}
\]
This is \eqref{q14events:eq:27} tested on each member of \(A\); it displays
the extra factor explicitly. At the level of the order
and binary relation data, \((E,\leq,\#)\mapsto(E,\leq,R)\)
has inverse \(\#=(E\times E)\setminus R\). Thus \eqref{q14events:eq:61}
uses exactly the causal order and compatibility
data and adds no choice of an unrelated structure.

\subsubsection*{Corrections to the manuscript}
The compatibility-only formula does not recover the preceding
disjointness cosupport. Take a single event \(E=\{e\}\)
with empty conflict. Then \(R=E\times E\) while
\(\perp_E=\varnothing\). For every \(A\subseteq E\),
\(A^R=E\), so the double-\(R\)-closed family consists
only of \(E\). The double-disjointness-closed sets are
\(\varnothing,E\). The closure map from this two-element
lattice to the one-element \(R\)-closure lattice is
\(A\mapsto E\), with the single fiber
\(\{\varnothing,E\}\). The section sending \(E\) back
to \(E\) is a right inverse; the other composite sends
both arguments to \(E\). No inverse exists because two
distinct arguments have that same image. This proves
the exact discrepancy and the needed factor in \eqref{q14events:eq:61}.

The same manuscript page proposes Booleanity of the
support lattice defined by disjointness. Hua's example,
realized here by the eleven actual figures \eqref{q14events:eq:37}, gives
the failure \eqref{q14events:eq:41}. It satisfies the standing finite
figure conditions, and its causal order is connected,
so C4 and C4 bis also hold by \eqref{q14events:eq:58}.
The source's figure and event presentations are related
by \eqref{q14events:eq:60}, and \eqref{q14events:eq:31} transfers the computed six-element
ortholattice between them. The Boolean conclusion is
therefore refuted for that disjointness construction;
the corrected incidence representation in
Theorem~\ref{q14events:main} is simultaneously satisfied by the
same example. Each of these conclusions follows from
the displayed maps and operations, with no change
to the source's compatibility-only display.

\begin{correction}[the assertion that suprema become unions]
\label{corr:grothendieck-the-assertion-that-suprema-become-unions}
\findingfield{Source and version}{
Alexander Grothendieck, Vers une geometrie des formes, cote~156-4 \cite[cote~156-4]{GrothCote156-4}.
}

\findingfield{What the source states}{
Corollary 1, additional sentence, manuscript p.~54 / physical p.~55; C1--C2 on manuscript pp.~53--54. Under the displayed C1--C2 data, \(F\mapsto\overline F\) sends suprema to unions.
}

\findingfield{Kind}{
bounded-supremum image is larger than the union.
}

\findingfield{Evidence}{
The six figures of the printed example satisfy C1--C2, with strata \(d,a,b,c\), and \(a\vee b=1\). Yet \(\overline a\cup\overline b=\{d,a,b\}\), while \(\overline{a\vee b}=\{d,a,b,c\}\).
}

\findingfield{Repair}{
The chapter proves the exact complete-primality/bounded-union correspondence and its finite local-distributivity criterion with all expansion and inverse maps. The order isomorphism \(Q\rightleftarrows\Phi\), the nonempty-meet/intersection comparison and Corollary 2(b) retain their proved statements.

See \ref{q14events:six} (p.~\pageref{q14events:six}); equation~\eqref{q14events:eq:55} (p.~\pageref{q14events:eq:55}); equation~\eqref{q14events:eq:57} (p.~\pageref{q14events:eq:57}).
}

\end{correction}
\sourcecredit{\citet[cote~156-4]{GrothCote156-4}.}

\begin{correction}[closure under bounded unions]
\label{corr:grothendieck-closure-under-bounded-unions}
\findingfield{Source and version}{
Alexander Grothendieck, \emph{Vers une g\'eom\'etrie des formes}, cote~156-4 \cite[cote~156-4]{GrothCote156-4}.
}

\findingfield{What the source states}{
Corollary 2(a), manuscript p.~54 / physical p.~55. The image family \(\Phi\) is closed under unions bounded by a member of \(\Phi\), under unrestricted C1--C2.
}

\findingfield{Kind}{
bounded union absent from the source image family.
}

\findingfield{Evidence}{
The same six-value list gives \(\overline a\cup\overline b=\{d,a,b\}\subseteq\overline1\), but this union is absent from \(\Phi\).
}

\findingfield{Repair}{
The printed finite criterion gives the exact distributive principal ideals and cross-stratum rule under which the configuration representation and bounded-union equalities hold. The source order representation and Corollary 2(b) remain proved at their full displayed scope; the same witness is not counted as another independent derivation.

See \ref{q14events:six} (p.~\pageref{q14events:six}); equation~\eqref{q14events:eq:57} (p.~\pageref{q14events:eq:57}); \ref{q14events:main} (p.~\pageref{q14events:main}).
}

\end{correction}
\sourcecredit{\citet[cote~156-4]{GrothCote156-4}.}

\begin{correction}[the compatibility-only cosupport formula]
\label{corr:grothendieck-the-compatibility-only-cosupport-formula}
\findingfield{Source and version}{
Alexander Grothendieck, Vers une geometrie des formes, cote~156-4, his pp.~65--68 \cite[cote~156-4]{GrothCote156-4}.
}

\findingfield{What the source states}{
compatibility-only display near bottom of manuscript p.~68 / physical p.~69; preceding disjointness definition pp.~65--67. The display uses only \((x,x')\in\mathcal R\), with \(\mathcal R\) described as compatibility, in the preceding cosupport construction. In the retained notation \(A^R=\{e:eRa\text{ for every }a\in A\}\).
}

\findingfield{Kind}{
compatibility-only polar loses the disjointness factor.
}

\findingfield{Evidence}{
For \(E=\{e\}\) with empty conflict, \(R=E\times E\), \(\perp_E=\varnothing\). The double-\(R\)-closed family has one element; the double-disjointness-closed family has \(\varnothing,E\). The closure map \(A\mapsto E\) has a single two-element fiber and no left inverse.
}

\findingfield{Repair}{
The exact formula is \(A^{\perp_E}=A^R\cap\{e:\downarrow e\cap\downarrow a=\varnothing\text{ for every }a\in A\}\); the chapter proves the figure/event cosupport maps and both inverse identities. The earlier mutually determining figure/cosupport formulas and corrected incidence representation retain their proved maps. The source compatibility-only display is preserved explicitly.

See equation~\eqref{q14events:eq:60} (p.~\pageref{q14events:eq:60}); equation~\eqref{q14events:eq:61} (p.~\pageref{q14events:eq:61}).
}

\end{correction}
\sourcecredit{\citet[cote~156-4]{GrothCote156-4}.}

\begin{correction}[the proposed Boolean support lattice]
\label{corr:grothendieck-the-proposed-boolean-support-lattice}
\findingfield{Source and version}{
Alexander Grothendieck, Vers une geometrie des formes, cote~156-4, his p.~68 (scan~69) \cite[cote~156-4]{GrothCote156-4}.
}

\findingfield{What the source states}{
Booleanity proposal on manuscript p.~68, disjointness support construction. The support lattice defined by disjointness is proposed to be Boolean.
}

\findingfield{Kind}{
non-Boolean support lattice in a stated finite-figure example.
}

\findingfield{Evidence}{
Hua's example is realized by the eleven actual figures in the chapter. Its support calculation gives the displayed six-element ortholattice and the failed Boolean identity. The causal order is connected, and the same example satisfies the printed C4 and C4 bis conditions.
}

\findingfield{Repair}{
The full figure/event inverse maps transfer the calculated support lattice. The exact incidence-representation theorem remains valid for this same example; Booleanity is not supplied as an extra conclusion. The corrected representation, the figure/event cosupport comparison and their explicit operations survive; example credit is retained to Hua.

See equation~\eqref{q14events:eq:37} (p.~\pageref{q14events:eq:37}); equation~\eqref{q14events:eq:41} (p.~\pageref{q14events:eq:41}); equation~\eqref{q14events:eq:60} (p.~\pageref{q14events:eq:60}).
}

\end{correction}
\sourcecredit{\citet[cote~156-4]{GrothCote156-4}; \citet[Section 83, pp.~406--407]{IS_Hua}.}

\endgroup
\space
\begingroup
\chapter[Connected boundaries and incidence zigzags]{Nonempty connected boundaries are detected by incidence zigzags: the component maps of\\Alexandroff, McCord,\\Barmak and May}
\label{q14boundary:chapter}

\newcommand{\qbdSupp}{\operatorname{supp}}
\newcommand{\qbdFace}{\operatorname{Face}}
\newcommand{\qbdClop}{\operatorname{Clop}}
\newcommand{\qbdR}{\mathbb R}
\newcommand{\qbdQ}{\mathbb Q}
\newcommand{\qbdZ}{\mathbb Z}
\newcommand{\qbdComp}{\pi_0^{\mathrm{conn}}}
\newcommand{\qbdPathComp}{\pi_0^{\mathrm{path}}}

For every poset, finite incidence zigzags give exactly the connected and path
components of both Alexandrov topologies and of the weak order-complex
realization. We prove the component bijections and their inverses explicitly,
and identify them with the degree-zero maps of McCord's minimum-support
construction. Order reversal gives the upper-open convention on the same
barycentric coordinates. The clopen-class and step-path arguments are those
of the Alexandroff correspondence, Barmak and May. Finite closed intervals
allow replacement of all comparabilities by covers; the exact quotient on
components explains the failure for the rational order. Bj\"orner's face-poset
reconstruction, with Hatcher's compactness method and Brouwer's invariance of domain,
transfers the criterion to actual regular cell boundaries. Zero- and
one-dimensional cells give the required exceptions. We retain separately the
two empty-graph conventions in the original statement, and give the exact
complement/projection maps for a separation-formula qualification in the
accessed version of May's text.

\section{The component criterion}\label{q14boundary:heading:1}

A nonempty regular cell boundary is connected precisely when its proper faces belong
to one finite-incidence-zigzag class. The general statement is about arbitrary
posets; it requires neither a rank nor a finiteness assumption. Finiteness
enters only when an incidence zigzag is required to use covers.

Alexandroff's order/topology construction uses closed lower sets and its
dual uses open lower sets \cite[\S1, pp.~503--505]{C4BoundaryAlexandroff1937}.
McCord adopts the latter convention and constructs the map from the order
realization to its least support vertex \cite[\S4, p.~468; \S5, pp.~469--470]{C4BoundaryMcCord1966}.
For finite spaces Barmak gives the fence argument and the elementary path
between comparable points \cite[Lemma~1.2.3 and Proposition~1.2.4, pp.~4--5]{C4BoundaryBarmak2011}.
May gives the same component and path arguments for arbitrary Alexandrov
spaces \cite[Lemmas~2.1.10--2.1.11 and Proposition~2.1.12, p.~16]{C4BoundaryMayFinite}.
We give the complete component calculation, its exact maps, and the empty
cases before applying it to the boundaries \(B_x\). The present proof does not transfer a
dimension function to an arbitrary poset.

Theorem~\ref{q14boundary:components} expresses Barmak's finite-space criterion and
May's arbitrary-Alexandrov criterion by explicit inverse maps on every
component, with the empty case retained in Section~\ref{q14boundary:empty}.

For a poset \(B\), write \(B_\downarrow\) for the topology of all downsets
and \(B_\uparrow\) for the topology of all upsets. Its undirected
\emph{comparability graph} \(G(B)\) has vertex set \(B\), with an edge between
distinct comparable points. A \emph{zigzag} is a finite sequence of points
whose consecutive terms are equal or comparable. The length-zero sequence
is allowed. The zigzag equivalence classes form the set
\[
 \Gamma(B)=B/{\sim},\qquad
 b\sim c\ \Longleftrightarrow\ \text{there is a finite zigzag from \(b\) to \(c\)}.
 \tag{\thechapter.1}\label{q14boundary:eq:1}
\]
Reversal and concatenation prove symmetry and transitivity, and the
length-zero sequence proves reflexivity. We give \(\Gamma(B)\) the discrete
topology. It is empty when \(B\) is empty.

The order complex \(\Delta(B)\) consists of the finite nonempty chains in
\(B\). A point of its realization is a finitely supported function
\[
 t:B\longrightarrow[0,1],\qquad
 \sum_{b\in B}t_b=1,
 \qquad \qbdSupp(t)=\{b:t_b>0\}\text{ is a chain}.
 \tag{\thechapter.2}\label{q14boundary:eq:2}
\]
The realization has the weak topology: a subset is closed precisely when
its intersection with each closed finite simplex is closed. For the empty
poset the realization is empty. Write \(\delta_b\) for the vertex with
coordinate one at \(b\). All graph paths in this article have finitely many
edges. We write \(\qbdComp(X)\) and \(\qbdPathComp(X)\) for the sets of connected
components and path components of a space, respectively.

\begin{theorem}[Explicit component correspondence]\label{q14boundary:components}
For every poset \(B\), the maps
\[
 q_\downarrow:B_\downarrow\to\Gamma(B),\quad b\mapsto[b],
 \qquad
 q_\uparrow:B_\uparrow\to\Gamma(B),\quad b\mapsto[b],
 \tag{\thechapter.3}\label{q14boundary:eq:3}
\]
and
\[
 \kappa:|\Delta(B)|\longrightarrow\Gamma(B),
 \qquad \kappa(t)=[b]\quad(b\in\qbdSupp(t))
 \tag{\thechapter.4}\label{q14boundary:eq:4}
\]
are continuous surjections. Their fibers are exactly their respective
connected components and path components. Consequently all of
\[
 \qbdComp(B_\downarrow),\quad \qbdPathComp(B_\downarrow),\quad
 \qbdComp(B_\uparrow),\quad \qbdPathComp(B_\uparrow),\quad
 \qbdComp(|\Delta(B)|),\quad \qbdPathComp(|\Delta(B)|)
 \tag{\thechapter.5}\label{q14boundary:eq:5}
\]
are in explicitly specified bijection with \(\Gamma(B)\).
For either Alexandrov topology the inverse sends a class \(C\) to the
subspace with underlying set \(C\); for the realization it sends \(C\) to
\(|\Delta(C)|\). The forward maps send those components to \(C\).

The following three properties are equivalent:
\begin{enumerate}
\item \(B_\downarrow\), or equivalently \(B_\uparrow\), is nonempty and connected;
\item \(\Gamma(B)\) has exactly one element;
\item \(|\Delta(B)|\) is nonempty and connected.
\end{enumerate}
Connectedness can be replaced by path connectedness in the first and third
items without changing the properties.
\end{theorem}
\sourcecredit{The finite-space component methods are compared with \citet{C4BoundaryBarmak2011,C4BoundaryMayFinite}.}

\begin{proof}
The useful mechanism is that a zigzag class is simultaneously upward and
downward closed. This is the clopen-class method in the cited proofs of
Barmak and May; the following argument also calculates every component
inverse.

An element comparable with a member of a class \(C\) belongs to \(C\), by
adding one step to its zigzag. Thus \(C\) and every union of classes are
both upsets and downsets. Their complements have the same property.
They are therefore clopen in both topologies. The inverse images of all
subsets of \(\Gamma(B)\) in \eqref{q14boundary:eq:3} are open, proving continuity.

For \(u\leq v\), the path in the lower topology is
\[
 p^-_{u,v}:[0,1]\longrightarrow B_\downarrow,
 \qquad p^-_{u,v}(s)=
 \begin{cases}u,&0\leq s<1,\\v,&s=1.\end{cases}
 \tag{\thechapter.6}\label{q14boundary:eq:6}
\]
A downset has inverse image \(\varnothing\), \([0,1)\), or \([0,1]\),
all open relative to the interval. This proves continuity. The reversed
path joins \(v\) to \(u\). For the upper topology use
\[
 p^+_{u,v}(0)=u,\qquad p^+_{u,v}(s)=v\quad(0<s\leq1).
 \tag{\thechapter.7}\label{q14boundary:eq:7}
\]
The possible inverse images of an upset are \(\varnothing\), \((0,1]\),
and \([0,1]\). Finite concatenation of these paths, with linear
reparametrization on successive subintervals, joins the endpoints of every
zigzag. The finite closed-interval pasting argument proves the
concatenation continuous. Each \(C\) is path connected in either topology.
Since it is clopen, a connected subset meeting \(C\) cannot also meet its
complement. The classes are exactly both types of components.

All support vertices of a point in \eqref{q14boundary:eq:2} lie in one zigzag class, so \eqref{q14boundary:eq:4} is
well defined. Every simplex lies in precisely one of the subcomplexes
\(\Delta(C)\). A union of their realizations intersects each closed
simplex in that whole simplex or in the empty set. Both that union and its
complement are weakly closed, hence open. This proves continuity of
\(\kappa\), and also shows that each part has its intrinsic weak topology:
a weakly closed subset of one part has closed intersection with every
simplex of the whole complex. The maps
\[
 \coprod_{C\in\Gamma(B)}|\Delta(C)|\longrightarrow|\Delta(B)|,
 \quad(C,t)\longmapsto t,
 \qquad
 t\longmapsto(\kappa(t),t)
 \tag{\thechapter.8}\label{q14boundary:eq:8}
\]
are therefore inverse homeomorphisms, with the coproduct topology on the
left. This proves the asserted component decomposition even for infinitely
many components and infinitely many simplices.

A point \(t\) joins any support vertex \(b\) by
\((1-s)t+s\delta_b\) within its closed simplex. Comparable vertices join
by the straight edge \((1-s)\delta_u+s\delta_v\). Use these segments and
a finite zigzag to join any two points in \(|\Delta(C)|\). Each segment
is continuous in its finite simplex, and finite concatenation is
continuous. Thus every such part is path connected. Its clopen property
again excludes a larger connected component. The component maps and
inverses in \eqref{q14boundary:eq:5} now follow by substitution. They remain inverse empty
functions when \(B=\varnothing\). A nonempty space in these decompositions
is connected precisely when it has one component, proving the last
assertions.
\end{proof}

\subsection{The two empty-graph conventions}\label{q14boundary:heading:1.1}
\label{q14boundary:empty}

Here are the exact predicates behind the phrase ``graph is connected.''
Put
\[
\begin{aligned}
 G_+(B)&:\quad B\ne\varnothing\ \text{and every two vertices have a finite graph path},\\
 G_0(B)&:\quad\text{every two vertices have a finite graph path}.
\end{aligned}
\tag{\thechapter.9}\label{q14boundary:eq:9}
\]
Theorem~\ref{q14boundary:components} proves
\[
 G_+(B)\ \Longleftrightarrow\ |\Gamma(B)|=1,
 \qquad
 G_0(B)\ \Longleftrightarrow\ |\Gamma(B)|\leq1,
 \qquad
 G_+(B)\ \Longleftrightarrow\ G_0(B)\ \&\ B\ne\varnothing.
 \tag{\thechapter.10}\label{q14boundary:eq:10}
\]
These are identities of predicates on the same posets, under the identity
map on their vertex and edge data. The only poset in the difference of the
two classes is the empty poset, up to its unique isomorphism.

For \(B_x=P_{<x}\), a connectedness condition that requires nonemptiness agrees with \(G_+(B_x)\) by Theorem~\ref{q14boundary:components}, but not with \(G_0(B_x)\): take
\[
 P=\{x\},\qquad B_x=\varnothing.
 \tag{\thechapter.11}\label{q14boundary:eq:11}
\]
Then such a condition is false and \(G_0(B_x)\) is true. This example has a finite principal ideal. The exact relationship between the two conventions is \eqref{q14boundary:eq:10}.

Topological connectedness, when defined by absence of a nontrivial clopen
separation, includes the empty space. Likewise the bare two-point
quantifier defining path connectedness includes it. The explicit
nonemptiness in Theorem~\ref{q14boundary:components} is retained throughout. For a
singleton \(B=\{b\}\), the realization, both topological spaces and the
graph component set are singletons; \eqref{q14boundary:eq:3}--\eqref{q14boundary:eq:5} are bijections on points.

\section{McCord's map and the opposite order}\label{q14boundary:heading:2}

The map used here is precisely McCord's map \(f_X\) on p.~469, in the
lower-open convention introduced on p.~468 \cite{C4BoundaryMcCord1966}. Its
component action can be proved directly without a higher-homotopy
calculation.

Propositions~\ref{q14boundary:mccord} and~\ref{q14boundary:op} calculate the component
maps, point fibers and opposite-order transport of McCord's minimum map;
McCord's Theorem~2 also proves the full weak homotopy equivalence.

\begin{proposition}[The minimum map and its exact component inverse]
\label{q14boundary:mccord}
For every poset \(B\), the function
\[
 \mu_-:|\Delta(B)|\longrightarrow B_\downarrow,
 \qquad \mu_-(t)=\min\qbdSupp(t)
 \tag{\thechapter.12}\label{q14boundary:eq:12}
\]
is a continuous surjection and satisfies
\(q_\downarrow\mu_-=\kappa\).
The induced map on either connected or path components sends
\(|\Delta(C)|\) to \(C\) and has inverse \(C\mapsto|\Delta(C)|\).
Its point fiber is exactly
\[
 \mu_-^{-1}(b)=
 \{t\in|\Delta(B)|:t_b>0,\ \qbdSupp(t)\subseteq B_{\geq b}\}.
 \tag{\thechapter.13}\label{q14boundary:eq:13}
\]
\end{proposition}
\sourcecredit{The minimum-map input is \citet{C4BoundaryMcCord1966}.}

\begin{proof}
For a downset \(U\), a finite chain meets \(U\) exactly when its least
element belongs to \(U\). Hence
\[
 \mu_-^{-1}(U)=
 \left\{t:\sum_{b\in U}t_b>0\right\}.
 \tag{\thechapter.14}\label{q14boundary:eq:14}
\]
On each closed simplex the sum is a finite linear function. Its positivity
set is relatively open. The weak topology, applied to the complement,
therefore makes \eqref{q14boundary:eq:14} open. This is also the union of the open stars of
the vertices in \(U\), exactly as in McCord's formula (5.1). The vertex
\(\delta_b\) maps to \(b\), proving surjectivity. Formula \eqref{q14boundary:eq:13} is the
definition of being the least support element. All support vertices have
the same zigzag class, so the displayed commutation identity holds.
The component maps and both inverse compositions now follow from
Theorem~\ref{q14boundary:components}.
\end{proof}

For clarity, the component inverse in this proposition has the component
sets as its domain and codomain. At the point level there is the set
section
\[
 \delta:B\longrightarrow|\Delta(B)|,\qquad b\longmapsto\delta_b.
 \tag{\thechapter.15}\label{q14boundary:eq:15}
\]
The composite \(\mu_-\delta\) is the identity; \(\delta\mu_-\) replaces
a point by its least support vertex. For \(B=\{a<b\}\), write
\(t=(1-s)\delta_a+s\delta_b\). The fiber over \(a\) is \(0\leq s<1\)
and the fiber over \(b\) is \(s=1\). Thus no inverse on points exists
for this example, whereas the component inverse of
Proposition~\ref{q14boundary:mccord} is the unique map between singletons.

The section \eqref{q14boundary:eq:15} is continuous exactly when \(B\) is an antichain.
To prove the obstruction, a continuous map from \(B_\downarrow\) to a
Hausdorff space sends comparable points to the same point: for \(a\leq b\),
an open neighborhood of the image of \(b\) excluding the image of \(a\)
would have a downset inverse image containing \(b\) but not \(a\).
The realization is Hausdorff because its coordinate functions are
continuous and separate points. Distinct comparable vertices therefore
prevent continuity of \(\delta\). For an antichain, both spaces are
discrete and \(\delta\) and \(\mu_-\) are inverse homeomorphisms.
This gives the exact point-level relationship in addition to the component
bijection.

\begin{proposition}[Order reversal and naturality]\label{q14boundary:op}
Let \(B^{op}\) have the reverse order. The coordinate identity
\[
 r_B:|\Delta(B)|\longrightarrow|\Delta(B^{op})|,
 \qquad r_B(t)_b=t_b
 \tag{\thechapter.16}\label{q14boundary:eq:16}
\]
is a homeomorphism with inverse \(r_{B^{op}}\). The identity on underlying
points is a homeomorphism
\(j_B:(B^{op})_\downarrow\to B_\uparrow\).
Consequently
\[
 \mu_+=j_B\mu_-^{B^{op}}r_B,
 \qquad \mu_+(t)=\max\qbdSupp(t),
 \tag{\thechapter.17}\label{q14boundary:eq:17}
\]
is continuous. It induces the component bijection with the same inverse
as in Proposition~\ref{q14boundary:mccord}.

For an order-preserving function \(f:B\to D\), define
\[
 |\Delta f|(t)_d=\sum_{b:f(b)=d}t_b,
 \qquad
 \Gamma f:\Gamma(B)\to\Gamma(D),\quad[b]\mapsto[f(b)].
 \tag{\thechapter.18}\label{q14boundary:eq:18}
\]
These maps are well defined and continuous, and the minimum, maximum
and component maps commute with them.
\end{proposition}
\sourcecredit{The lower/upper Alexandrov conventions are \citet[\S1.1, p.~2]{C4BoundaryBarmak2011}; the realization map is McCord's.}

\begin{proof}
A finite subset is a chain for one order precisely when it is a chain
for its reverse. On every closed simplex \eqref{q14boundary:eq:16} is the identity on the
vertex coordinates, read in reverse vertex order. It and its inverse
are continuous by the weak topology. Downsets for the opposite order
are exactly upsets for the original order, proving the statement for
\(j_B\). The minimum of the reversed chain is its original maximum.
This proves \eqref{q14boundary:eq:17}, and \eqref{q14boundary:eq:4} is unchanged because comparability is unchanged.
The point fiber of \(\mu_+\) is correspondingly
\(\{t:t_b>0,\ \qbdSupp(t)\subseteq B_{\leq b}\}\) over \(b\).

The image of a finite chain under \(f\) is a finite chain, with repetitions
removed. In \eqref{q14boundary:eq:18} the nonnegative coordinates still sum to one; each
coordinate sum is finite on a support simplex. On that simplex the map
is affine into the image simplex. The weak topology proves continuity.
A zigzag maps to a zigzag, possibly with repeated consecutive points,
so \(\Gamma f\) is well defined; its discrete domain makes it continuous.
An order-preserving function is continuous for the lower topologies
because inverse images of downsets are downsets, and the upper argument
is identical with the order reversed.

The least image of a finite chain is the image of its least element,
and likewise for greatest elements. Thus
\[
 \mu_-^D|\Delta f|=f\mu_-^B,
 \qquad \mu_+^D|\Delta f|=f\mu_+^B,
 \qquad \kappa_D|\Delta f|=(\Gamma f)\kappa_B.
 \tag{\thechapter.19}\label{q14boundary:eq:19}
\]
The analogous identities for \eqref{q14boundary:eq:3} follow from their definition. This
proves naturality of every component bijection and its inverse.
\end{proof}

Here is the exact convention change to Alexandroff's closed-set order.
In \(B_\downarrow\), the closure of \(\{b\}\) is \(B_{\geq b}\): this
upset is closed, and every closed set containing \(b\) contains it.
Therefore the relation
\(a\preceq b\Longleftrightarrow a\in\overline{\{b\}}\)
is exactly \(b\leq a\). Reversing this relation gives back \(\leq\).
This is the identity-on-points correspondence with the opposite order,
and \eqref{q14boundary:eq:16}--\eqref{q14boundary:eq:17} give its realization and component maps. Alexandroff's
duality statement on p.~504 and McCord's explicit switch to open sets
on p.~468 are thus related by the displayed inverse operations.

\section{Replacing comparabilities by covers}\label{q14boundary:heading:3}

The covering relation is Barmak's finite-poset convention
\cite[\S1.1, p.~2]{C4BoundaryBarmak2011}; Proposition~\ref{q14boundary:hasse} gives the
exact quotient of component sets on an arbitrary poset and proves its
inverse for finite intervals by the saturated-chain argument below.

Let \(H(B)\) be the undirected Hasse graph: its edges are the cover pairs
\(u\lessdot v\). Every such edge is an edge of \(G(B)\). Write
\(\Gamma_H(B)\) for its finite-path components.

\begin{proposition}[The covering-graph quotient]\label{q14boundary:hasse}
The identity on vertices induces the surjection
\[
 \rho_B:\Gamma_H(B)\longrightarrow\Gamma(B),
 \qquad C\longmapsto\text{the unique zigzag class containing \(C\)}.
 \tag{\thechapter.20}\label{q14boundary:eq:20}
\]
Its fiber over \(A\in\Gamma(B)\) consists of exactly all Hasse components
contained in \(A\). If every closed interval in \(B\) is finite, then
\(\rho_B\) is a bijection, with inverse sending each class to that same
subset of \(B\). In particular this holds when principal ideals are finite.

For a poset \(P\) and \(B_x=P_{<x}\), the Hasse graph of \(B_x\) is exactly
the covering-edge subgraph of \(P\) on those vertices. Thus finite principal
ideals in \(P\) imply the replacement asserted in the original boundary
statement.
\end{proposition}
\sourcecredit{The finite-order component method is \citet{C4BoundaryBarmak2011}.}

\begin{proof}
A Hasse path is a comparability path, so every Hasse component lies in
one class of \eqref{q14boundary:eq:1}. Every class has a vertex and hence contains a Hasse
component. This proves \eqref{q14boundary:eq:20}, surjectivity, and the stated fiber formula.

For \(u<v\), choose a chain from \(u\) to \(v\) maximal by inclusion
in the finite interval \([u,v]\). Consecutive terms form a cover:
an intermediate point would belong to \([u,v]\) and extend the chain.
This gives a finite saturated chain with endpoints \(u,v\).
Replace every nonconstant edge of a finite zigzag by such a chain,
reversing it when necessary. The result is a Hasse path with the same
endpoints. Thus every comparability class is one Hasse component.
The inverse in the proposition is now well defined, and both composites
fix the underlying subset. If principal ideals are finite, every interval
\([u,v]\) is a subset of the finite ideal of \(v\).

Finally, an intermediate point between \(u<v<x\) in \(P\) also lies
below \(x\). Hence there is an intermediate point in \(P\) exactly when
there is one in \(B_x\). The two cover relations restricted to \(B_x\)
are equal. This proves the last assertion.
\end{proof}

The role of the finiteness condition is explicit in the following control.
For \(P=\qbdQ\cup\{x\}\), put every rational below the new point \(x\).
Then \(B_x=\qbdQ\). Any two distinct rationals are comparable, so
\(\Gamma(B_x)=\{\qbdQ\}\). There is no cover in \(\qbdQ\), since
\(u<(u+v)/2<v\) whenever \(u<v\). Consequently
\[
 \Gamma_H(B_x)=\{\{q\}:q\in\qbdQ\},\qquad
 \rho_{B_x}(\{q\})=\qbdQ.
 \tag{\thechapter.21}\label{q14boundary:eq:21}
\]
This computes the whole fiber of \eqref{q14boundary:eq:20} and proves that it has no inverse
in this example. The identity-on-vertices inclusion of the Hasse graph
into the comparability graph is the map inducing this quotient.

Finite principal ideals suffice, but are not necessary for the component
bijection. For \(\qbdZ\) with its usual order, every closed interval is finite
and its covers are exactly \(n\lessdot n+1\). Consecutive integer steps
join any two vertices, so both component sets are singletons although
every principal ideal is infinite. On the classes of posets, the
identity inclusion from finite-principal-ideal orders into finite-interval
orders has precisely the former class as image; this integer order lies
outside that image. Proposition~\ref{q14boundary:hasse} proves the consequence on
both classes without changing the source hypothesis.

\section{Actual regular cell boundaries}\label{q14boundary:heading:4}

We use the usual Hausdorff CW convention: characteristic maps are
homeomorphisms on the open disks, attach their boundaries to the lower
skeleton, and the space is closure-finite with the weak topology. In a
regular CW complex the characteristic maps are homeomorphisms of the
closed disks onto the closed cells. The face relation is inclusion of
an open cell in a closed cell.

Bj\"orner's reconstruction identifies a regular CW complex with the order
realization of its face poset \cite[Proposition~3.1 and proof, p.~11]{C4BoundaryBjorner1984}.
We give the boundary homeomorphism and inverse used here. The proof uses
Hatcher's compactness argument for CW complexes
\cite[expanded Appendix, Propositions~A.1--A.2]{HatcherCellComplexes} and Brouwer's invariance
of domain in Hatcher's presentation \cite[Theorem~2B.3, p.~172; historical
attribution, p.~173]{C4BoundaryHatcher2002}. The precise imported
invariance-of-domain assertion is that a continuous injective map from
an open subset of \(\qbdR^m\) to \(\qbdR^m\) has open image.

Lemma~\ref{q14boundary:cellhomeo} supplies the cellwise formula and its inverse
for Bj\"orner's face-poset reconstruction, with the frontier step
proved using Hatcher's compactness argument and Brouwer's theorem.

Bj\"orner adjoins a least element to the face order. In our notation his
order is \(P^+=\{\widehat0\}\amalg P\), with the new point below every
member of \(P\). Deleting that specified point recovers \(P\); re-adjoining
it fixes every original element and sends the new least point to the
specified one. These maps are inverse order isomorphisms on the indicated
images. For \(x\in P\), the identity gives
\((\widehat0,x)_{P^+}=P_{<x}\), with inverse identity, so their order
realizations coincide on all barycentric coordinates. For the empty CW
complex, \(P=\varnothing\), \eqref{q14boundary:eq:22} is the unique map of empty spaces;
\(P^+\) then has one element and does not satisfy the nontriviality
clause in Bj\"orner's Definition~2.1. This records the exact empty-case
boundary of that source convention.

\begin{lemma}[Boundary reconstruction]\label{q14boundary:cellhomeo}
Let \(X\) be a regular CW complex and \(P=\qbdFace(X)\) its face order.
Each closed cell is a finite subcomplex. There is a cell-preserving
homeomorphism
\[
 H:|\Delta(P)|\longrightarrow X
 \tag{\thechapter.22}\label{q14boundary:eq:22}
\]
whose restriction for an \(n\)-cell \(e_x\) gives
\[
 h_x:|\Delta(P_{<x})|\longrightarrow\partial\overline e_x.
 \tag{\thechapter.23}\label{q14boundary:eq:23}
\]
The maps and their inverses are constructed below. In particular \eqref{q14boundary:eq:23}
has empty domain and codomain for a vertex.
\end{lemma}
\sourcecredit{The regular-cell realization input is \citet[Proposition~3.1 and proof]{C4BoundaryBjorner1984}; the weak-topology and invariance-of-domain inputs are identified in the proof through Hatcher.}

\begin{proof}
A compact subset of a CW complex meets only finitely many open cells.
Otherwise select one point in each of infinitely many cells. Closure
finiteness makes every subset of this selected set meet each closed cell
in a finite closed set. The weak topology makes every such subset closed
in \(X\). The selected set would be a closed infinite discrete subspace
of the compact subset, contradicting compactness by its singleton cover.
The compact subset lies in a finite subcomplex: add the closures of the
finitely many cells met, and repeat on the lower-dimensional cells met
by their boundaries. Closure finiteness and decreasing nonnegative
dimensions make this a finite process.

We prove simultaneously, by dimension, that closed cells are subcomplexes
and that their face orders have compatible cellwise homeomorphisms.
The assertion holds for vertices. An embedded one-cell has an embedded
two-point boundary in the zero-skeleton. At the next step let \(n\geq2\)
and let \(A\cong S^{n-1}\) be the image of an embedded cell boundary,
contained in a finite subcomplex \(T\) of the \((n-1)\)-skeleton.
For an open \((n-1)\)-cell \(e\) of \(T\), the intersection \(A\cap e\)
is closed in \(e\), by compactness of \(A\) and the Hausdorff property.
The cell \(e\) is open in this skeleton: its complement is closed on
each cell closure, since boundaries lie in the lower skeleton and
distinct open cells are disjoint. Thus its inverse image in the boundary
sphere is open. Invariance of domain in manifold charts makes
\(A\cap e\) open in \(e\) as well. Connectedness of \(e\) makes the
intersection empty or the whole cell.

These selected top cells are dense in \(A\). Otherwise a nonempty open
part of \(A\) away from their closure would lie in \(T^{n-2}\). By the
inductive reconstruction, that finite subcomplex has a finite simplicial
realization of dimension at most \(n-2\). An open \((n-1)\)-ball cannot
embed in it. Indeed, inverse images of its finitely many closed simplices
give a finite closed cover of the ball. One has nonempty interior, since
a finite union of closed sets with empty interior cannot cover an open
set: the intersection of their finitely many open dense complements is
open dense. On that interior the embedding takes values in a simplex
of dimension at most \(n-2\). Embedding its affine span in \(\qbdR^{n-1}\)
and using invariance of domain would give a nonempty open set contained
in a proper affine subspace, a contradiction. The finitely many selected
cell closures lie in \(A\), and their union is closed and dense there,
so it equals \(A\). By induction these closures are finite subcomplexes.
Thus \(A\) is a finite subcomplex, proving the frontier assertion.

Here is the simultaneous construction of \eqref{q14boundary:eq:22}. Suppose its lower
skeleton map is already defined and gives
\(H_A:|\Delta\qbdFace(A)|\to A\).
Choose a characteristic homeomorphism
\(\psi_x:D^n\to\overline e_x\), where \(D^n\) is the unit disk.
The order realization on \(P_{\leq x}\) is the cone on the lower interval.
Define
\[
 H_x\bigl((1-t)\delta_x+t b\bigr)
  =\psi_x\!\left(t\,\psi_x^{-1}(H_A(b))\right)
 \quad(0<t\leq1),
 \qquad H_x(\delta_x)=\psi_x(0).
 \tag{\thechapter.24}\label{q14boundary:eq:24}
\]
The point \(\psi_x^{-1}(H_A(b))\) lies on the unit sphere. Formula \eqref{q14boundary:eq:24}
is a continuous cone map and agrees with \(H_A\) at \(t=1\).
For \(z\ne\psi_x(0)\), its inverse is
\[
 \begin{aligned}
  t&=\|\psi_x^{-1}(z)\|,\\
  b&=H_A^{-1}\!\left(\psi_x\!\left(\psi_x^{-1}(z)/t\right)\right),\\
  H_x^{-1}(z)&=(1-t)\delta_x+t b.
 \end{aligned}
 \tag{\thechapter.25}\label{q14boundary:eq:25}
\]
The center maps to the apex. Both compositions are identities by
substitution. Since the cell closure and its finite cone are compact
Hausdorff spaces, this continuous bijection is a homeomorphism, including
at the apex. In dimension zero it is the unique map of points.

The maps agree with those already defined on every boundary and hence
glue. Each open cell corresponds exactly to points with positive
coordinate at its largest support vertex; this gives a global bijection.
The source weak topology is also tested on the finite subcomplexes
\(\Delta(P_{\leq x})\): every simplex lies in the one indexed by its
largest vertex. The target weak topology is tested on its closed cells.
The local maps and inverses therefore make the global bijection a
homeomorphism. Its restriction to the boundary subcomplex is \eqref{q14boundary:eq:23},
with inverse given by the lower maps already constructed. This
simultaneous induction also supplies the lower-dimensional finite
triangulations used in the frontier argument, so it does not presume
a triangulation of the current boundary.
\end{proof}

\begin{corollary}[The exact cell-boundary clause]\label{q14boundary:cellcriterion}
For a cell \(e_x\) in a regular CW complex, the nonempty connected-boundary
property is equivalent to \(G_+(P_{<x})\). Connected components of its
actual boundary correspond to zigzag classes by
\[
 C\longmapsto h_x(|\Delta(C)|),\qquad
 A\longmapsto\{y<x:h_x(\delta_y)\in A\}.
 \tag{\thechapter.26}\label{q14boundary:eq:26}
\]
These maps are inverse. The same holds for path components and, because
the closed cell has finitely many faces, for the Hasse graph.
For every cell of dimension at least two the property holds. A vertex
has empty boundary, and a regular one-cell has two distinct boundary
vertices and disconnected boundary.
\end{corollary}
\sourcecredit{The lower-sphere criterion is \citet[Proposition~3.1]{C4BoundaryBjorner1984}; the boundary-topology inputs are Hatcher's presentations cited in the proof.}

\begin{proof}
The components of the domain of \(h_x\) are exactly \(|\Delta(C)|\),
by Theorem~\ref{q14boundary:components}. A homeomorphism carries precisely these
components to those of its codomain. The component contains
\(h_x(\delta_y)\) exactly for \(y\in C\), so \eqref{q14boundary:eq:26} has the stated inverse.
Proposition~\ref{q14boundary:hasse} applies to the finite face order of the closed
cell. Its boundary is \(S^{n-1}\) under the characteristic homeomorphism.
For \(n\geq2\), any nonantipodal pair of sphere points joins by
normalizing its straight segment. An antipodal pair joins by two such
arcs through a unit vector perpendicular to the pair; that vector exists
in \(\qbdR^n\) for \(n\geq2\). Thus the sphere is nonempty and path
connected. For \(n=1\), its boundary is \(S^0\), two points, and
regularity makes their images distinct. For \(n=0\), the boundary is
empty. These give exactly the dimension exceptions stated.
\end{proof}

The final dimension sentence of the original statement is consequently
proved in its regular-cell context. Its opening quantifier over arbitrary
posets supplies no dimension function. For an arbitrary poset the complete
conclusion remains Theorem~\ref{q14boundary:components}; it does not assign a rank
to that poset. In the dimension-at-least-two cell application the boundary
is already nonempty, so \(G_0\) and \(G_+\) coincide by \eqref{q14boundary:eq:10}.

Corollary~\ref{q14boundary:cellcriterion} is the component calculation transported
through that boundary homeomorphism; it gives the explicit inverse on
components and the dimension-zero and dimension-one cases of the
regular-cell boundary assertion.

\subsection*{The recursive map of Barmak and Minian}

Barmak and Minian construct a map from a finite \(h\)-regular CW
complex to its face poset
\cite[Definition~4.2, p.~1774; Theorem~4.7 and complete proof,
p.~1776]{C4BoundaryBarmakMinian2008}. Their regular case uses exactly the
characteristic-homeomorphism convention used here
\cite[\S4, p.~1773]{C4BoundaryBarmakMinian2008}. We now identify the actual map
on that case, with the same characteristic maps \(\psi_x\).

Write \(f_X:X\to P_\downarrow\) for their recursive map. On a vertex it
is the corresponding vertex of \(P\). At the center \(\psi_x(0)\) of
a positive-dimensional cell it takes the value \(x\). At a different
point \(\psi_x(a)\) of that open cell it is the already defined
lower-skeleton map evaluated at \(\psi_x(a/\|a\|)\). This is the
formula in their proof, and its restriction to a subcomplex is the
same recursive construction on that subcomplex.

For every finite regular CW complex, the homeomorphism \(H\) of
Lemma~\ref{q14boundary:cellhomeo} satisfies the pointwise identities
\[
 f_X H=\mu_-^P,
 \qquad f_X=\mu_-^P H^{-1}.
\]
Here both sides of the second identity have domain \(X\) and codomain
\(P_\downarrow\). To prove them, take a point \(\lambda\) of the order
realization and let \(x\) be its largest support vertex. Write
\(\lambda=(1-t)\delta_x+t b\), where \(t=1-\lambda_x\).
If \(t=0\), formula \eqref{q14boundary:eq:24} sends it to the cell center, and both
\(f_XH(\lambda)\) and \(\mu_-^P(\lambda)\) equal \(x\).
For \(t>0\), one has \(0<t<1\) and
\(b\in|\Delta(P_{<x})|\). Formula \eqref{q14boundary:eq:24} gives
\[
 \psi_x^{-1}(H(\lambda))
   =t\psi_x^{-1}(H_A(b)),
 \qquad
 \bigl\|\psi_x^{-1}(H(\lambda))\bigr\|=t.
\]
Thus the radial point used by Barmak and Minian is exactly \(H_A(b)\).
Induction on cell dimension gives
\[
 f_XH(\lambda)=f_AH_A(b)
   =\min\operatorname{supp}(b)
   =\min\operatorname{supp}(\lambda).
\]
The dimension-zero step is the equality of vertex labels. This proves
the identities on every point. Composition with \(H\) and composition
with \(H^{-1}\) are inverse operations, so the comparison specifies
both directions on the exact maps in question.

For a cell boundary, the same computation restricts to
\[
 f_X|_{\partial\overline e_x}
   =\mu_-^{P_{<x}}h_x^{-1}:
       \partial\overline e_x\longrightarrow(P_{<x})_\downarrow.
\]
The component inverse is precisely
\(C\mapsto h_x(|\Delta(C)|)\) in \eqref{q14boundary:eq:26}, for connected components and
for path components. The formula remains the unique empty map for a
vertex boundary. Theorem~4.7 of Barmak and Minian proves a weak
homotopy statement for finite \(h\)-regular complexes; the identities
above locate the present explicit component and radial-inverse
calculation in its regular case.

\section{Controls and the exact source scope}\label{q14boundary:heading:5}

The empty poset, the singleton, the two-element chain and the two-element
antichain verify respectively the empty convention, the one-point
inverse, the noninjective minimum map, and two separate components.
The proper nonempty faces of a triangle give a six-vertex cycle in their
comparability graph: each of the three vertices is below exactly its
two incident edges. Its order realization is the same six-edge circle,
and all six faces lie in one component. This is the regular two-cell
boundary case. In the three-element chain the Hasse graph is a two-edge
path and the comparability graph has three edges; their identity vertex
inclusion induces the same singleton component bijection in \eqref{q14boundary:eq:20}.
Equation \eqref{q14boundary:eq:21} supplies the infinite-order failure control, and its proof
uses the midpoint between every rational pair, rather than a finite enumeration. McCord's full weak homotopy equivalence \eqref{q14boundary:eq:12} has higher homotopy content than the component calculation here; its action on degree-zero component sets is exactly Proposition~\ref{q14boundary:mccord}, with \eqref{q14boundary:eq:17} giving the opposite-order convention.

\endgroup
\space
\chapter{McCord's weak equivalence for arbitrary Alexandrov posets}
\label{chap:mccord-weak-equivalence}

\begingroup
\providecommand{\supp}{}\renewcommand{\supp}{\operatorname{supp}}
\providecommand{\id}{}\renewcommand{\id}{\mathrm{id}}
\section*{Abstract}
McCord's minimum-support map from the order complex of an arbitrary
Alexandrov poset is a weak homotopy equivalence. We give a complete
proof with the weak topology, including the empty poset. Explicit
coordinate retractions and contractions lead to a finite carrier
construction, developed from the descending method of Dold and Thom.
The proof gives relative extensions and treats every basepoint and
the component map. A four-element poset has a realization explicitly
homeomorphic to a circle, and its minimum-support map has no homotopy
inverse; the obstruction is proved by continuous angle lifts.
The comparison theorem and chain complex are credited to McCord and,
through his attribution, Alexandroff; the coordinate retraction is
compared with Barmak's formulation. Exact counterexamples address the
quantifiers of McCord's printed auxiliary Lemma~1. Two bounded wording
issues in Barmak are resolved by the displayed maps. The full
arbitrary-poset assertion follows from the carrier proof given here.

\section{The complete comparison}

McCord proved the comparison for arbitrary \(T_0\) Alexandrov spaces,
with the weak topology on their order complexes
\cite[Theorem 2, p.~466; \S5, pp.~469--470]{C4BoundaryMcCord1966}.
On p.~466 he credits P.~S. Alexandroff with the chain-complex
construction. The minimum-support map and weak-equivalence assertion
are McCord's. The descending carrier method used below is due to
Dold and Thom \cite[Hilfssatz 2.8 and proof, pp.~249--250]{DoldThom1958}.
Barmak's exposition gives the coordinate retraction and the infinite
extension \cite[Definition 1.4.5 and Theorem 1.4.6, pp.~12--13;
Remark 1.4.16, pp.~15--16]{C4BoundaryBarmak2011}. Alvarez and Geoghegan prove the
corresponding comparison for geometric M-posets, a class of topological posets
of finite height, with the Up topology; they credit its discrete case to McCord
\cite[Theorem~1.1 and \S8]{AlvarezGeoghegan2024}. The proof below derives all
the carrier and extension steps needed for this particular comparison.

The source conventions have an exact identification with ours.
Arbitrary intersections of lower subsets of a poset are lower.
Antisymmetry ensures that the principal opens separate distinct
points, so this topology is \(T_0\) and Alexandrov. Its smallest
neighborhood of \(y\) is \(U_y\), and
\(x\in U_y\) is precisely \(x\le y\). Recovering the order from
these neighborhoods therefore returns the given order. The source
chain complex and \(\Delta(L)\) agree on every simplex; identity
on the barycentric coordinates, with itself as inverse, commutes
with the two minimum-support maps.

A poset \(L\) has the lower Alexandrov topology: a subset is open
exactly when it is downward closed. Its order complex \(\Delta(L)\)
has the nonempty finite chains as simplices. The realization
\(X=|\Delta(L)|\) is the quotient of the disjoint union of its closed
finite simplices by their face identifications. It carries this weak
topology. Its points have finite nonempty supports and barycentric
coordinates \(\lambda_v\). Write
\[
U_x=\{v\in L:v\le x\},\qquad
\mu(z)=\min\supp(z).
\]
A weak homotopy equivalence means a bijection on path components and
isomorphisms on every positive-dimensional homotopy group at every base
point. This includes the component assertion independently of whether
there are any base points.

\begin{theorem}[McCord]\label{mc:main}
For every poset \(L\), including the empty poset, the map
\[
\mu:|\Delta(L)|\longrightarrow L,\qquad
\mu(z)=\min\supp(z),
\]
is continuous and is a weak homotopy equivalence. The realization has
the weak topology.

For the four-element poset in Proposition~\ref{mc:fourpoint}, this
map is not a homeomorphism and has no homotopy inverse.
\end{theorem}
\sourcecredit{\citet[Appendix A.1, p.~152]{C4BoundaryBarmak2011}; \citet[Lemmas 5--6, p.~469]{C4BoundaryMcCord1966}; \citet[Hilfssatz 2.8 and proof, pp.~249--250]{DoldThom1958}.}

\begin{proof}
\label{proof:mc:main}
The support is a nonempty finite chain, so its minimum is defined.
For a lower open subset \(U\subseteq L\), put
\[
S_U(z)=\sum_{v\in U}\lambda_v(z).
\]
There is no convergence issue: each support is finite. On each closed
simplex this is a finite linear function, so it is continuous by the
quotient definition of the weak topology. Downward closure gives
\[
\mu(z)\in U
\ \Longleftrightarrow\ \supp(z)\cap U\ne\varnothing
\ \Longleftrightarrow\ S_U(z)>0.                       \tag{1}
\]
Thus \(\mu\) is continuous.

\subsection*{Continuity with a time parameter}

We use the following elementary quotient calculation. For a quotient
map \(q:D\to Y\), the map \(q\times\id_I\) is quotient,
where \(I=[0,1]\). Indeed, suppose the inverse image of
\(W\subseteq Y\times I\) is open. Each section \(W_y\)
is open, by choosing a preimage of \(y\). At \((y,t)\in W\),
choose a compact relative interval \(K\subset W_y\) containing
\(t\) in its relative interior. Set
\[
N_K=\{y':\{y'\}\times K\subset W\}.
\]
Fix \(d\in q^{-1}(N_K)\). Cover the compact slice
\(\{d\}\times K\) by finitely many product open subsets of
\((q\times\id_I)^{-1}(W)\). Intersect their open first factors,
all of which contain \(d\). The resulting neighborhood \(N_d\)
satisfies \(N_d\times K\subseteq(q\times\id_I)^{-1}(W)\).
Hence \(q^{-1}(N_K)\) is open, and the quotient property makes
\(N_K\) open. Now \(N_K\times\operatorname{int}_I K\subset W\).
This proves the claim. Restriction over an open subset of \(Y\)
also preserves the quotient property, directly from its definition.

Consequently, a compatible formula on an open subset of a weak
realization, with a time parameter, is continuous when its restrictions
to all the open slices of closed finite simplices are continuous.
This is the mechanism behind the final-topology argument in
\cite[Appendix A.1, p.~152]{C4BoundaryBarmak2011}; it does not replace the weak
topology by a metric topology on an infinite complex.

\subsection*{Retraction, contraction, and exact intertwining}

Fix \(x\in L\), set \(V_x=\mu^{-1}(U_x)\), and abbreviate
\(S_x=S_{U_x}\). On \(V_x\) define
\[
r_x(z)=\sum_{v\le x}\frac{\lambda_v(z)}{S_x(z)}e_v
       \in |\Delta(U_x)|.                              \tag{2}
\]
The denominator is positive and the support is a nonempty subchain.
For the inclusion \(j_x:|\Delta(U_x)|\hookrightarrow V_x\),
\(r_xj_x=\id\). Each simplex restriction of \(r_x\) is a
rational coordinate map into its face, so it is continuous. Define
\begin{align*}
H_x(z,t)={}&
\sum_{v\le x}\left(1-t+\frac{t}{S_x(z)}\right)\lambda_v(z)e_v
 +\sum_{v\nleq x}(1-t)\lambda_v(z)e_v.                 \tag{3}
\end{align*}
Its coefficients are nonnegative and sum to \(1\). Its support is
contained in the original chain, and its least vertex retains a
positive coefficient. Thus it stays in \(V_x\). The quotient argument
above proves continuity, and the exact identities are
\[
H_x(z,0)=z,\quad H_x(z,1)=j_xr_x(z),\quad
H_x(j_xy,t)=j_xy,\quad \mu H_x(z,t)=\mu(z).             \tag{4}
\]
This unfolds the renormalization in
\cite[proof of Theorem 1.4.6, p.~13]{C4BoundaryBarmak2011}.

Since \(x\) is the maximum of \(U_x\), the cone contraction is
\[
C_x(y,t)=(1-t)y+te_x.                                 \tag{5}
\]
Adding \(x\) to the support chain gives a finite simplex, which proves
the formula is defined; the same quotient argument proves continuity.
The target contraction, already used in
\cite[Lemmas 5--6, p.~469]{C4BoundaryMcCord1966}, is
\[
J_x(u,t)=\begin{cases}u,&t<1,\\x,&t=1.\end{cases}     \tag{6}
\]
For a lower open \(O\subseteq U_x\), its inverse image is the
whole product when \(x\in O\), since then \(O=U_x\);
otherwise it is \(O\times[0,1)\). This proves continuity and also
shows that \(J_x\) fixes \(x\). Directly from the positive
coordinates in (5),
\[
\mu C_x(y,t)=J_x(\mu(y),t).                           \tag{7}
\]
Joining the two deformations gives
\[
D_x(z,t)=\begin{cases}
H_x(z,2t),&0\le t\le\tfrac12,\\
C_x(r_x(z),2t-1),&\tfrac12\le t\le1.
\end{cases}                                         \tag{8}
\]
The values agree at the join. Finite closed pasting proves continuity.
It contracts \(V_x\) to \(e_x\), fixes \(e_x\), and satisfies
\[
\mu D_x(z,t)=J_x(\mu(z),t).                           \tag{9}
\]
In particular, the constant map \(s_x:U_x\to V_x\),
\(s_x(u)=e_x\), is a homotopy inverse of \(\mu|_{V_x}\):
(8) joins \(\id_{V_x}\) to \(s_x\mu\), and (6) joins
\(\id_{U_x}\) to \(\mu s_x\).

\subsection*{The principal-open cover}

The principal opens cover \(L\). For \(y\in U_x\cap U_{x'}\),
\[
y\in U_y\subseteq U_x\cap U_{x'}.
\]
Thus this is the basis-like cover used in McCord's published proof,
and (6)--(9) give the restricted homotopy equivalences in that
argument \cite[Theorem 6, p.~467; application, p.~470]{C4BoundaryMcCord1966}.
The following finite construction proves the global conclusion directly,
with the component assertion and every basepoint included.

For \(L=\varnothing\), both spaces are empty. The component map
is the identity of the empty set, and there are no positive-dimensional
basepoint requirements. Hence this case is already complete.

\subsection*{The finite relative construction}

Let \(K\) be a finite polyhedron, \(A\) a subpolyhedron,
\(f:K\to L\) continuous, and \(g_A:A\to X\) continuous
with \(\mu g_A=f|_A\). A finite subdivision admits a carrier
\(x_\sigma\in L\) for each closed cell, such that
\[
f(\sigma)\subseteq U_{x_\sigma},\qquad
\tau\subseteq\sigma\ \Longrightarrow\
U_{x_\tau}\subseteq U_{x_\sigma}.                    \tag{10}
\]
We prove the finite construction completely. Start with a finite
triangulation \(T\) containing \(A\) as a subcomplex. In addition
to the map \(f\), allow an open constraint \(O_\rho\) for each
nonempty simplex \(\rho\) of \(T\), satisfying
\[
 f(|\rho|)\subseteq O_\rho,
 \qquad O_\tau\subseteq O_\rho\quad(\tau\subseteq\rho). \tag{10a}
\]
The initial constraints are all \(L\). We construct a subdivision
with the carriers in (10), each contained in the constraint of the
smallest old simplex containing it. These constraints also make the
induction valid for complexes with maximal simplices of different
dimensions.

In dimension zero, use \(U_{f(v)}\subseteq O_v\). For dimension
\(n\ge1\), every old \(n\)-simplex \(\rho\) is covered by the
sets \(f^{-1}(U_{f(z)})\cap|\rho|\), for \(z\in|\rho|\).
Their target principal opens lie in \(O_\rho\), because this is
an open lower set. A sufficiently fine common barycentric subdivision
\(T'\) makes the image of each closed \(n\)-simplex \(\eta\)
lie in one such principal open; call it \(B_\eta\).

Here is the smallness argument. On a compact metric simplex, a finite
open cover has a positive Lebesgue number: choose balls lying in
cover members, extract a finite cover by balls of half those radii,
and take a sufficiently small positive minimum of the finitely many
radii. Barycentric subdivision decreases the maximal diameter by at
least the factor \(n/(n+1)\). For nested distinct nonempty vertex
faces \(F\subset G\),
\[
b_G=\frac{|F|}{|G|}b_F+
\frac{|G\setminus F|}{|G|}b_{G\setminus F},
\]
so their barycenters are at distance at most
\(\frac{n}{n+1}\operatorname{diam}(\rho)\). Every edge of the
subdivision joins two such barycenters. Iteration and the finiteness
of \(T\) give one common subdivision exponent.

Let \(S\) be the \((n-1)\)-skeleton of \(T'\). For each
simplex \(\tau\) of \(S\), let \(c(\tau)\) be its smallest
containing simplex in \(T\), and put
\[
O'_\tau=O_{c(\tau)}\cap
\bigcap_{\substack{\eta\in T',\ \dim\eta=n\\\tau\subseteq\eta}}
B_\eta.                                                   \tag{10b}
\]
An empty intersection contributes \(L\). Each is open and contains
\(f(|\tau|)\). For \(\tau_0\subseteq\tau\), the smallest
old faces are nested, and every \(n\)-coface of \(\tau\) is
also one of \(\tau_0\). Therefore
\(O'_{\tau_0}\subseteq O'_\tau\). These are the constraints
(10a) for the lower-dimensional induction.

Apply that induction to \(S\). Extend its resulting subdivision
over each \(n\)-simplex \(\eta\) of \(T'\) by coning the
subdivided boundary to an interior barycenter. Radial segments meet
the boundary once; the cone simplices therefore fill \(\eta\)
and meet in common faces. Give every cone simplex outside that
boundary the carrier \(B_\eta\). Its image under \(f\) lies in
\(B_\eta\); the boundary carriers lie in \(B_\eta\) by
(10b). Thus face nesting holds throughout. All maximal simplices
of lower dimension were handled in \(S\). Only old simplices and
their faces have been subdivided, so \(A\) remains a subcomplex.
This completes the induction and proves (10).

Dold--Thom's Hilfssatz 2.8 uses product cells for a map
\(K\times I\to L\). For the constant-in-time map
\((z,t)\mapsto f(z)\), its carriers restrict on \(K\times\{0\}\)
to the relations (10). The zero section and projection satisfy
\(\operatorname{pr}_K(z,0)=z\). This identifies the source
carrier property used here, while the induction just given supplies
the finite construction directly
\cite[Hilfssatz 2.8 and proof, pp.~249--250]{DoldThom1958}.

Extend \(g_A\) over the cells in increasing dimension. At a new
vertex put \(g(v)=e_{x_v}\). On the boundary of a positive-dimensional
cell \(\sigma\), all values already lie in \(V_{x_\sigma}\)
by (10). Use \(D_{x_\sigma}\) to extend this boundary map to the
cell. We spell out the extension so that no realization identification
is implicit. On a closed \(k\)-simplex with barycentric coordinates
\(\lambda_0,\ldots,\lambda_k\), let
\[
c_\sigma=\left(\frac1{k+1},\ldots,\frac1{k+1}\right),
\quad \rho(z)=1-(k+1)\min_i\lambda_i(z),\quad
b(z)=c_\sigma+\frac{z-c_\sigma}{\rho(z)}.
\]
For \(z\ne c_\sigma\), one has \(0<\rho(z)\le1\) and
\(b(z)\in\partial\sigma\). Define
\[
g(z)=D_{x_\sigma}(g(b(z)),1-\rho(z)),\qquad
g(c_\sigma)=e_{x_\sigma}.                            \tag{11}
\]
The map \([b,s]\mapsto(1-s)b+s c_\sigma\) from the cone on
\(\partial\sigma\) is a homeomorphism onto \(\sigma\);
its inverse off the apex is \(z\mapsto[b(z),1-\rho(z)]\).
It is a continuous bijection from a compact space to a Hausdorff
space, and the displayed inverse also gives its coordinates.
Formula (11) is therefore continuous, agrees with the boundary map,
and remains in its assigned carrier. Polygonal product cells have the
same radial-cone description, or may first be triangulated.

We next construct a homotopy \(F:K\times I\to L\) from \(f\)
to \(\mu g\), constant on \(A\times I\), with
\(F(\sigma\times I)\subseteq U_{x_\sigma}\).
Inductively its boundary on
\(\partial(\sigma\times I)\) has already been defined: the two
ends are \(f\) and \(\mu g\), and the side faces use the
previous cells. These maps agree and lie in \(U_{x_\sigma}\).
Contract this boundary map by \(J_{x_\sigma}\) to extend it.
For a simplex product, an explicit radial gauge about
\(c=(c_\sigma,1/2)\) is
\[
\rho(z,t)=\max\bigl\{1-(k+1)\lambda_i(z):0\le i\le k;
                         1-2t,\ 2t-1\bigr\}.        \tag{12}
\]
It is positive off \(c\), at most \(1\), and equals \(1\)
on the boundary. Put \(b=c+((z,t)-c)/\rho(z,t)\).
If the boundary map is \(B\), the extension is
\(J_{x_\sigma}(B(b),1-\rho(z,t))\), with value
\(x_\sigma\) at the center. The radial-cone map and inverse just
proved establish continuity. For a vertex product this is the same
construction on an interval. Finite closed pasting assembles all cells.

This proves that the pair \((g_A,f)\) has an extension \(g\)
whose image under \(\mu\) is homotopic to \(f\) relative to
\(A\). Take \(K=S^n\), \(A\) its chosen base point, and
\(g_A\) the prescribed base point in \(X\): this proves
surjectivity on every \(\pi_n\), \(n\ge1\). For injectivity,
take a nullhomotopy of \(\mu g_A\) on a closed disk and apply
the construction with its boundary as \(A\). The resulting disk
extension of \(g_A\) gives a based nullhomotopy explicitly: for a
chosen boundary base point \(v\), compose the extension with
\((s,t)\mapsto(1-t)s+tv\). This fixes \(v\) throughout.
For the component map, every \(x\in L\) is \(\mu(e_x)\),
and a path in \(L\) between the images of two chosen points lifts
up to homotopy by taking \(K=I\), \(A=\{0,1\}\); the
extension is a path between the chosen points. Hence the component
map is also bijective. This proves the full weak equivalence directly.
The remaining assertion is proved next.
\end{proof}

\pagebreak[4]
\section{A four-element map with no homotopy inverse}

\begin{proposition}\label{mc:fourpoint}
Let \(P=\{a,b,c,d\}\), with strict relations
\(a<c,a<d,b<c,b<d\). Its minimum-support map is a weak homotopy
equivalence, is not a homeomorphism, and has no homotopy inverse.
\end{proposition}
\sourcecredit{\citet[Remark 2.3.3, p.~22]{C4BoundaryBarmak2011}.}

\begin{proof}
\label{proof:mc:fourpoint}
The order complex is the four-cycle with successive vertices
\(a,c,b,d,a\). Define \(h:\mathbb R/4\mathbb Z\to|\Delta(P)|\)
by
\[
h(t)=\begin{cases}
(1-t)e_a+te_c,&0\le t\le1,\\
(2-t)e_c+(t-1)e_b,&1\le t\le2,\\
(3-t)e_b+(t-2)e_d,&2\le t\le3,\\
(4-t)e_d+(t-3)e_a,&3\le t\le4.
\end{cases}                                         \tag{13}
\]
The inverse coordinates on these four closed edges are respectively
\(t=\lambda_c\), \(t=1+\lambda_b\), \(t=2+\lambda_d\),
and \(t=3+\lambda_a\), modulo \(4\). They agree at the vertices.
Finite closed pasting proves both continuities and the two composites
are the identities.

For clarity, the circle identification also has an explicit inverse.
Let \(E([t])=\exp(\pi i t/2)\). For \(z=u+iv\in S^1\),
use either of the two continuous angle charts
\[
\theta_0(z)=2\arctan\frac{v}{1+u}\quad(z\ne-1),
\qquad
\theta_1(z)=\pi-2\arctan\frac{v}{1-u}\quad(z\ne1).
\]
The inverse is \(\eta(z)=[2\theta_j(z)/\pi]\in\mathbb R/4\mathbb Z\).
The two values differ by a multiple of \(4\) on their overlap, so
they give one continuous map. Trigonometric substitution proves
\(E\eta=\id_{S^1}\) and \(\eta E=\id_{\mathbb R/4\mathbb Z}\).
Thus \(h\eta:S^1\to|\Delta(P)|\) and \(Eh^{-1}\) are exact
inverse homeomorphisms.

The fibers of \(\mu h\) are \((-1,1)\) modulo \(4\) over
\(a\), \((1,3)\) over \(b\), and the singletons \(\{1\}\)
and \(\{3\}\) over \(c,d\). Its principal opens are
\(\{a\}\), \(\{b\}\), \(\{a,b,c\}\), and
\(\{a,b,d\}\). Their inverse images are the two stated arcs and
the circles with respectively \(e_d\) and \(e_c\) deleted.
The last two opens intersect in \(\{a,b\}\), whose preimage
has two components; the principal basis refines that intersection
by its two singleton opens. Theorem~\ref{mc:main} proves the weak
equivalence. The two distinct points \(e_a\) and
\((e_a+e_c)/2\) have the same image, so the map is not a
homeomorphism.

Every continuous map \(q:P\to S^1\) is constant. For
\(p\le p'\), distinct images would give a circle-open neighborhood
of \(q(p')\) excluding \(q(p)\); its inverse image would violate
downward closure. All four vertices are connected by comparabilities,
so all four images agree. This is the direct argument indicated by
\cite[Remark 2.3.3, p.~22]{C4BoundaryBarmak2011}.

We now prove the degree obstruction directly, without passing from
simplicial chains to singular homology. Suppose the identity of the
circle were homotopic to a constant by \(Q:S^1\times I\to S^1\).
Put \(F(s,t)=Q(\exp(\pi i s/2),t)\), for \(0\le s\le4\).
Uniform continuity on the compact rectangle gives a partition
\(0=t_0<\cdots<t_m=1\) such that
\(\operatorname{Re}(F(s,t)/F(s,t_j))>0\) for every
\(t_j\le t\le t_{j+1}\) and every \(s\).
Starting with \(\Theta(s,0)=\pi s/2\), define successively
\[
\Theta(s,t)=\Theta(s,t_j)+
\arctan\frac{\operatorname{Im}(F(s,t)/F(s,t_j))}
                 {\operatorname{Re}(F(s,t)/F(s,t_j))}. \tag{14}
\]
At a partition point the added angle is zero. Hence the finitely
many formulas paste continuously, and
\(\exp(i\Theta(s,t))=F(s,t)\). Since \(F(4,t)=F(0,t)\),
\((\Theta(4,t)-\Theta(0,t))/(2\pi)\) is integer-valued and
continuous, so it is constant. Its value at \(t=0\) is \(1\).
At \(t=1\), the image of the continuous function
\(s\mapsto\Theta(s,1)\) lies in one translate of
\(2\pi\mathbb Z\), since \(F(s,1)\) is constant. Thus that
function is constant and the same integer is \(0\), a contradiction.

A homotopy inverse \(P\to|\Delta(P)|\), followed by \(Eh^{-1}\),
would be a constant circle-valued map. Its composite with \(\mu\)
would make the identity of the circle homotopic to a constant, which
(14) rules out. This proves the assertion.

There is also an exact finite algebraic control. Orient each edge
from a minimal to a maximal vertex. The cycle module is generated by
\[
z=[a,c]-[b,c]+[b,d]-[a,d].                            \tag{15}
\]
The boundary is \((c-a)-(c-b)+(d-b)-(d-a)=0\), and the four
vertex equations show every integral cycle is a unique multiple of
\(z\). The angular increments on these four oriented edges are
\((1,-1,1,-1)/4\). Their linear functional sends \(z\) to
\(1\); restricted to the cycle module it is an isomorphism to
\(\mathbb Z\), with inverse \(n\mapsto nz\). Formula (13)
identifies that value with the lift difference in (14). The obstruction
itself was proved by (14), without an unstated homology-comparison map.
\end{proof}

McCord's four-point example on printed page~469 has minima \(a,c\)
and maxima \(b,d\). The relabeling
\(a\mapsto a,\ b\mapsto c,\ c\mapsto b,\ d\mapsto d\)
is an order isomorphism from our poset to his; its inverse is the same
transposition. The induced map on realizations relabels barycentric
coordinates linearly and commutes with the minimum-support maps.
Thus the example is the same known finite model. The explicit inverse
charts, fibers, and winding calculation above give its complete
obstruction in coordinates.

\section{The quantifiers in McCord's auxiliary Lemma 1}\label{mc:lemma-one}

In \cite[Lemma 1, p.~468]{C4BoundaryMcCord1966}, a subset \(U\subseteq B\)
is distinguished when \(p^{-1}(U)\to U\) is a weak homotopy
equivalence. The lemma then asserts that \(p:E\to B\) is a
weak homotopy equivalence exactly when every map
\[
\pi_i(E,p^{-1}(U),y)\longrightarrow\pi_i(B,U,p(y))
\]
is an isomorphism for \(i\ge0\) and \(y\in p^{-1}(U)\).
The printed statement does not require \(U\) to meet other
components. The following exact controls disprove that unrestricted
statement.

\begin{proposition}\label{mc:lemma-controls}
McCord's printed Lemma 1 fails both for an empty distinguished subset
and for a nonempty distinguished subset that misses a component.
The local-cover argument proving Theorem~\ref{mc:main} does not
use either invalid inference.
\end{proposition}
\sourcecredit{\citet[Lemma 1, p.~468]{C4BoundaryMcCord1966}; \citet[\S1.2, p.~241]{DoldThom1958}.}

\begin{proof}
\label{proof:mc:lemma-controls}
For the first control, take the inclusion of discrete spaces
\(p:\{a\}\hookrightarrow\{a,b\}\), and \(U=\varnothing\).
The restricted map is the identity \(\varnothing\to\varnothing\),
so \(U\) is distinguished. There is no
\(y\in p^{-1}(U)\); the entire relative test is vacuous.
Nevertheless the map on components is the non-surjective inclusion
\(\{a\}\hookrightarrow\{a,b\}\).

For a nonempty control, take the topological disjoint unions
\[
E=\{a\}\amalg S^1,\qquad B=\{a\}\amalg\{b\},
\qquad p(a)=a,\quad p(S^1)=b,\quad U=\{a\}.
\]
The map is continuous, and the restricted map on \(U\) is the
identity with its identity inverse. Every positive-dimensional
relative homotopy set based at \(a\) is trivial on both sides:
the connected parameter domain has image in the singleton component
containing its specified base point. The convention for relative
\(\pi_0\) in Dold--Thom \cite[\S1.2, p.~241]{DoldThom1958}
collapses all components meeting the distinguished subset to the
neutral element. Here each relative component set has two elements,
and the induced map sends the neutral element to the neutral element
and the circle component to \(b\); the reverse assignment is its
inverse. Thus every printed relative test holds. At a base point
of the circle component, however, \(p\) sends the degree-one loop
to a constant loop. Formula (14), applied to a based nullhomotopy,
proves that this loop is nontrivial. The induced fundamental-group
map is not injective.
The section \(j:B\to E\), \(j(a)=a\), \(j(b)=1\in S^1\),
has \(pj=\id_B\). It satisfies the same relative tests over
\(U\), but its global fundamental-group map at \(b\) is not
surjective: the degree-one circle loop is absent from its image.
The other composite \(jp\) is constant on the circle component,
and (14) proves that it is not homotopic to \(\id_E\).

For the actual Alexandrov comparison, the family \(\{U_x\}\)
covers every point and the construction (10)--(12) works with every
base point and every finite disk. Its separate component argument
also proves surjectivity and injectivity on components. No conclusion
about a component absent from a single chosen distinguished subset
is used. The full proof of Theorem~\ref{mc:main} therefore remains
valid, with no added hypothesis on \(L\).
\end{proof}

The empty and nonempty maps test the exact printed quantifiers.
The direct carrier proof above establishes the original Alexandrov
comparison for every poset, with the component map and every
basepoint treated explicitly. These calculations supply no
counterexample to that proved comparison.

\section{Scope and controls}

For every antichain, both spaces are discrete with exactly its vertices,
and the comparison and its inverse are identities. This includes the
empty and one-point cases. For the required failing convention control,
take the chain \(a<c\) and replace the minimum by the maximum.
The inverse image of the lower open \(\{a\}\) on its closed
edge is then the single endpoint \(e_a\), which is not relatively
open: \((1-1/n)e_a+(1/n)e_c\to e_a\) for \(n\ge2\),
while every altered image is \(c\). Thus the altered map is not
continuous. The vertex assignment \(a\mapsto e_a,c\mapsto e_c\)
also fails continuity: a small edge neighborhood of \(e_c\)
excluding \(e_a\) has inverse image \(\{c\}\), which is not
lower open. The local constant inverses \(s_x\) above therefore
make no claim to a continuous global vertex section.

Exact finite checks of the coordinate identities, component controls,
four-cycle module, and required failures accompany this proof. They
are finite evidence. The quotient argument, finite relative lifting,
and winding argument prove the assertions in their full stated scope.
No claim of a global homotopy inverse is made: the explicit example
proves that such an inverse does not exist in general.

\endgroup
\space
\chapter[Magazines, ateliers and bounded primality]{Grothendieck's magazine--atelier comparison and bounded primality}
\label{chap:magazines-ateliers}

\begingroup
\section*{Abstract}
We prove the comparison between Grothendieck's magazines with attached
ateliers and the corresponding abstract figure structures with
bounded-prime strata. We give the object maps, their inverse identities,
the carrier transport, and the naturality equations for isomorphisms.
The proof includes arbitrary figures and the empty magazine.
We extend the five-element diamond already printed in this volume by
specifying its refinement and primitive disjointness. It satisfies the
explicit equality-based atlas clauses, while its deployment image fails
the required atelier closures. An incidence-order obstruction identifies
the exact failure of the natural comparison before bounded primality is
imposed. We preserve the manuscript's unresolved marks and give concrete
truth values for the separate formal readings.

\section{The source structures and the existing representation}

The magazine and atelier constructions are Grothendieck's
\cite[cote~156-8, scans~8--9 and 19--21]{GrothCote156-8}.
His earlier figure axioms use bounded joins and generation by strata
\cite[cote~156-4, his pp.~53--54; scans~54--55]{GrothCote156-4}.
We use their explicit formulas below and retain the distinction between
the displayed equality and inequality definitions through actual maps
and counterexamples. The finite principal-lattice method is Birkhoff's
\cite[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff}.
Its exact identification with our local strata is given below.

We first fix the bounded-join notation. Let \(\mathscr F\) be a nonempty
poset with joins of all bounded families. A family is bounded when it has
a common upper bound. Its empty family is bounded, so its join is a least
element \(0\). Let \(M\) be the nonzero completely join-irreducible
elements, with the equality convention
\[
 x=\bigvee\mathcal A\quad\Longrightarrow\quad x\in\mathcal A.
 \tag{1}\label{magatelier:eq:irreducible}
\]
The displayed premise includes the existence of the join. We put
\[
 D(F)=\{x\in M:x\leq F\},\qquad
 F\bowtie G\quad\Longleftrightarrow\quad
 \{F,G\}\text{ has an upper bound}.
 \tag{2}\label{magatelier:eq:deployment}
\]
We require generation, \(F=\bigvee D(F)\). Bounded primality is the
following property of every \(x\in M\) and every bounded family:
\[
 x\leq\bigvee_{i\in I}F_i
 \quad\Longrightarrow\quad
 \text{there is }i\in I\text{ with }x\leq F_i.
 \tag{3}\label{magatelier:eq:prime}
\]
For the empty family its antecedent is false, since \(x\ne0\).

\subsection{The exact notation map to the representation already proved}

The full bounded-join argument is printed in
\S\ref{q14events:groth}, including the possibly infinite stratum sets.
Its notation is related to ours by the identity on figures and strata:
\[
 Q=\mathscr F,\qquad E=M,\qquad
 d(F)=\overline F=D(F),\qquad
 \Phi=I_D:=D[\mathscr F].
 \tag{4}\label{magatelier:eq:previous-map}
\]
Each equality follows by substituting the same order and the same
irreducibility predicate in the two definitions. Identity in the reverse
direction is its inverse. In particular the maps in
\eqref{q14events:eq:55} are exactly
\[
 D:\mathscr F\longrightarrow I_D,
 \qquad J:I_D\longrightarrow\mathscr F,
 \qquad J(A)=\bigvee_{x\in A}x.
 \tag{5}\label{magatelier:eq:inverse}
\]
The join exists because \(A=D(F)\) is bounded by \(F\).
Generation and order reflection give \(JD=\mathrm{id}\) and
\(DJ=\mathrm{id}\). The same proof shows that the following three
properties are equivalent: bounded primality; preservation of every
bounded join as a union; and admission of every lower subset of every
member of \(I_D\). Under these properties the inverse in (5) applies to
every such lower subset. These are precisely the conclusions proved in
\S\ref{q14events:groth}; we retain its whole bounded-join domain.

For the incidence representation, Winskel's Theorem~8(ii)
\cite[\S2.1--2.2, pp.~9--12; Theorem~1 and proof, pp.~4--5]{C4EventsWinskel2009}
gives the same inverse pair on consistently complete prime-algebraic
domains. His maps are
\(\varphi(F)=\{p\in P:p\leq F\}\) and
\(\theta(A)=\bigvee A\), where \(P\) is the complete-prime set.
On that domain, a nonzero completely join-irreducible element is a
complete prime: express it as the join of the complete primes below it,
and irreducibility selects that element as one of them. Conversely,
complete primeness applied to an equality \(p=\bigvee A\) supplies
\(q\in A\) with \(p\leq q\leq p\), hence \(q=p\).
Thus \(P=M\), and direct substitution gives
\(\varphi=D\), \(\theta=J\); their composites are exactly the
two identities in~\eqref{magatelier:eq:inverse}.
The comparison below also writes the refinement and carrier transports,
the exclusive-pair relation, and the naturality equations for
Grothendieck's magazine--atelier structures.

Every nonempty meet is carried to intersection. Indeed its common lower
bounds contain \(0\), are bounded by any member of the family, and have
the required greatest-lower-bound join. We assert an empty meet only in
the presence of a greatest figure. Under bounded primality,
\[
 F\bowtie G\quad\Longleftrightarrow\quad
 D(F)\cup D(G)\in I_D.
 \tag{6}\label{magatelier:eq:admitted-union}
\]
A common upper bound supplies the join and its deployment union; an
admitted union supplies a common upper bound through (5).

For finite deployments our local map is Birkhoff's representation map.
The deployment map embeds
\(\mathscr F_{\leq F}\) in \(\mathcal P(D(F))\), so this principal
figure ideal is finite. Its nonzero join-irreducibles are exactly
\(D(F)\): ambient complete irreducibility implies local binary
irreducibility; conversely a local irreducible \(x\) is the join of the
finite family \(D(x)\), so binary irreducibility makes it equal to a
member of that family. Thus it is an ambient stratum. Birkhoff's map to
the lower sets of the local irreducibles is precisely
\(G\mapsto D(G)\), with inverse bounded join. For \(x\leq A\vee B\) in a distributive
principal figure ideal, his identity
\[
 x=x\wedge(A\vee B)=(x\wedge A)\vee(x\wedge B)
\]
gives the local join-primality used in
Theorem~\ref{q14events:main}. The identification of the local and ambient
strata makes that application exact. We retain finite deployments for
the equivalence with distributivity of every principal figure ideal.

\subsection{Magazines and attached ateliers}

\begin{definition}[Magazine]\label{magatelier:magazine}
A magazine consists of a set \(M\), two partial orders \(\leq\) and
\(\ll\), and a relation \(\delta\). For \(x\in M\) we write
\(\Delta x=\{z\in M:z\leq x\}\). The axioms are:
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item Incidence implies refinement: \(x\leq y\Rightarrow x\ll y\).
\item For \(x\ll y\), the set
\[
 C_y(x)=\{z\leq y:x\ll z\}
\]
has a least element for \(\leq\), denoted \(c_y(x)\). We define
\(x\rho y\) to mean \(x\ll y\) and \(c_y(x)=y\).
\item The relation \(\delta\) is symmetric and irreflexive, and
\[
 x\delta y,\quad x'\rho x,\quad y'\rho y
 \quad\Longrightarrow\quad x'\delta y'.
\]
\item For \(u,v\leq x\) with \(u\ne v\), we have \(u\delta v\).
\end{enumerate}
We define compatibility on \(M\) by
\[
 x\bowtie_M y
 \quad\Longleftrightarrow\quad
 \forall u\in\Delta x\setminus\Delta y\ 
 \forall v\in\Delta y\setminus\Delta x,
 \quad u\delta v.
 \tag{7}\label{magatelier:eq:compatibility}
\]
\end{definition}
\sourcecredit{The magazine axioms are Grothendieck's, \citet[cote~156-8, scans~8--9]{GrothCote156-8}. The printed notation makes each relation and its domain explicit.}

These are the explicit Mag~1--4 clauses on scan~8 of
\cite[cote~156-8]{GrothCote156-8}. Formula (7) also occurs in the
unambiguous elementwise display of At~5(b) on scan~21.
We discuss the undecided adornment in the earlier display in
\S\ref{magatelier:source-readings}.

\begin{definition}[Attached atelier]\label{magatelier:atelier}
Let \(\mathscr U(M)\) be the set of lower subsets of \(M\) whose
members are pairwise compatible for (7). An attached atelier is a
family \(W\subseteq\mathscr U(M)\) containing \(\varnothing\) and
every \(\Delta x\), downward closed in \(\mathscr U(M)\), and closed
under binary joins that exist in \(\mathscr U(M)\).
\end{definition}
\sourcecredit{\citet[cote~156-8]{GrothCote156-8}.}

The identity on subsets, with the same identity as inverse, identifies
\(\mathscr U(M)\) with the manuscript's unconditional figures: both
definitions require precisely incidence lower closure and pairwise
compatibility \cite[cote~156-8, scan~9]{GrothCote156-8}.
The closure conditions on \(W\) are the main-body antifilter and
attached-atelier definitions on scan~19. No finiteness of
\(M\), its principal sets, or its admitted figures is imposed.

\subsection{The explicit abstract atlas}

\begin{definition}[Abstract atlas]\label{magatelier:atlas}
An abstract atlas has a figure set \(\mathscr F\), incidence and
refinement partial orders \(\leq\subseteq\ll\), and a relation
\(\delta\) on figures. Its equality-based strata are (1). We require:
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item The figure poset is nonempty and has all bounded joins.
\item Every figure is the join of its strata.
\item Two figures have a common upper bound exactly when every pair
of strata, one below each figure, has a common upper bound.
\item Refinement is detected on strata:
\[
 F\ll G\quad\Longleftrightarrow\quad
 \forall x\in D(F)\ \exists y\in D(G):x\ll y.
 \tag{8}\label{magatelier:eq:atlas-refinement}
\]
\item The relation \(\delta\) is supported on \(M\times M\), and
for \(x,y\in M\), common-upper-bound compatibility equals (7).
The restrictions of the two orders and \(\delta\) to \(M\)
satisfy the magazine axioms.
\end{enumerate}
We write \(\mathcal A_{\mathrm{bp}}\) for these structures with
bounded primality (3). Its arrows are bijections preserving and
reflecting the two orders and the primitive relation.
We write \(\mathcal W\) for magazines with attached ateliers;
its arrows are magazine isomorphisms \(u:M\to M'\) for which
direct image carries \(W\) onto \(W'\).
\end{definition}
\sourcecredit{The admitted-atlas construction is Grothendieck's, \citet[cote~156-8, scans~19--21]{GrothCote156-8}.}

These are the explicit mathematical clauses of At~1--5 and Mag~1--4 on
scans~20--21 of \cite[cote~156-8]{GrothCote156-8}, with the
relation-on-strata wording printed in the margin. We have specified the
elementary-object domain of (7). Lemma~\ref{magatelier:figure-compatibility}
will prove its arbitrary-figure version in every attached atelier;
the comparison will transport that version to every object of
\(\mathcal A_{\mathrm{bp}}\). Both categories just defined are groupoids: their arrows are structure
isomorphisms, and the inverse bijections are arrows of the same kind.

\section{Carrier laws and the construction of figures}

\begin{lemma}[Compatibility and carrier laws]\label{magatelier:carrier-laws}
In every magazine, compatibility is reflexive, symmetric and hereditary
under incidence. Principal lower sets are unconditional figures.
Internal refinement is reflexive and transitive. Furthermore,
\[
 x\bowtie_M y,\ x\ll y\ \Longrightarrow\ x\leq y,
 \qquad
 x\leq y,\ x\rho y\ \Longrightarrow\ x=y.
 \tag{9}\label{magatelier:eq:carrier-laws}
\]
For every defined carrier, \(x\rho c_y(x)\).
\end{lemma}
\sourcecredit{The source axioms and constructions are Grothendieck's, \citet[cote~156-8, scans~8--9]{GrothCote156-8}.}

\begin{proof}\label{proof:magatelier:carrier-laws}
The differences in (7) are empty for equal arguments, proving
reflexivity. Symmetry follows from symmetry of \(\delta\).
Take \(u\leq x\), \(v\leq y\), with \(x\bowtie_M y\), and
\(a\in\Delta u\setminus\Delta v\),
\(b\in\Delta v\setminus\Delta u\). The two elements are distinct.
When both lie below \(x\), or both below \(y\), axiom (M4) gives
\(a\delta b\). In the remaining case
\(a\not\leq y\) and \(b\not\leq x\), so (7) gives the same
conclusion. This proves \(u\bowtie_M v\). Applying heredity to
\(x\bowtie_M x\) proves that \(\Delta x\) is unconditional.

The carrier of \(x\) in \(\Delta x\) is \(x\):
\(x\ll z\leq x\) gives \(x=z\) by antisymmetry of \(\ll\).
Thus \(x\rho x\). Put \(d=c_y(x)\). Its candidate set in
\(\Delta d\) is contained in its candidate set in \(\Delta y\),
and contains \(d\). The least-element property therefore gives
\(c_d(x)=d\), proving \(x\rho d\).

For the first implication in (9), let \(d=c_y(x)\).
Suppose \(x\not\leq y\). We also have \(d\not\leq x\), since
\(x\ll d\leq x\) would give \(x=d\leq y\).
Thus \(x\) and \(d\) lie in the two exclusive principal portions
of (7), giving \(x\delta d\). Internal heredity applied to
\(x\rho x\) and \(x\rho d\) gives \(x\delta x\), a contradiction.
Consequently \(x\leq y\).

Now take \(x\rho y\rho z\), and put \(d=c_z(x)\); this carrier
exists because refinement is transitive. For \(d\ne z\), axiom
(M4) gives \(d\delta z\). Internal heredity, first using
\(x\rho d\) and \(y\rho z\), gives \(x\delta y\).
Using \(x\rho x\) and \(x\rho y\) then gives \(x\delta x\).
We conclude \(d=z\), hence \(x\rho z\).

Finally, for \(x\leq y\), the element \(x\) is a candidate for
\(c_y(x)\), so that carrier is at most \(x\). Its defining
refinement and antisymmetry give \(c_y(x)=x\).
Together with \(x\rho y\), this yields \(x=y\).
\end{proof}

For \(\Phi,\Psi\in W\), define
\[
 \Phi\ll_W\Psi\quad\Longleftrightarrow\quad
 \forall x\in\Phi\ \exists y\in\Psi:x\ll y.
 \tag{10}\label{magatelier:eq:lift}
\]
Incidence on figures is inclusion. A common upper unconditional figure
exists exactly when \(\Phi\cup\Psi\) is unconditional: lower subsets
of an unconditional figure are unconditional, and the union itself is
an upper figure in the converse direction. In that case the union is
the least upper bound in \(\mathscr U(M)\).

\begin{lemma}[The figure orders and bounded joins]\label{magatelier:figure-orders}
The relation (10) is a partial order on \(W\) and extends inclusion.
Every family in \(W\) bounded by a member of \(W\) has its union as
join in \(W\), including the empty family.
\end{lemma}
\sourcecredit{The source axioms and constructions are Grothendieck's, \citet[cote~156-8, scans~19--21]{GrothCote156-8}.}

\begin{proof}\label{proof:magatelier:figure-orders}
Reflexivity uses the same element as witness; transitivity composes
witnesses. Inclusion supplies witnesses as well.
For antisymmetry take \(\Phi\ll_W\Psi\ll_W\Phi\).
For \(x\in\Phi\), choose \(y\in\Psi\) with \(x\ll y\), and
put \(d=c_y(x)\). Since \(d\leq y\), lower closure puts
\(d\in\Psi\), and Lemma~\ref{magatelier:carrier-laws} gives
\(x\rho d\). Choose \(z\in\Phi\) with \(d\ll z\), and put
\(e=c_z(d)\). We have \(e\in\Phi\) and \(d\rho e\), hence
\(x\rho e\). The two members \(x,e\) of \(\Phi\) are compatible,
so (9) gives \(x\leq e\), and its second implication gives \(x=e\).
Now \(x\ll d\ll x\), hence \(d=x\). Thus \(x\in\Psi\).
We obtain \(\Phi\subseteq\Psi\); interchanging the figures gives
the reverse inclusion. This proof includes empty figures because no
element is chosen from an empty domain.

The union of a family bounded by \(\Theta\in W\) is a lower subset
of \(\Theta\), hence unconditional. Downward closure of \(W\)
admits it. The defining property of union gives the least-upper-bound
property. The empty union is the required member \(\varnothing\).
\end{proof}

\begin{lemma}[The exact stratum and carrier maps]\label{magatelier:principal-strata}
The nonzero completely join-irreducibles of \(W\) are exactly its
principal figures \(\Delta x\). They are bounded-prime.
The map
\[
 \iota:M\longrightarrow\operatorname{Irr}(W),\qquad
 \iota(x)=\Delta x
 \tag{11}\label{magatelier:eq:iota}
\]
is an incidence and refinement order isomorphism. It preserves and
reflects least carriers and internal refinement.
\end{lemma}
\sourcecredit{The source axioms and constructions are Grothendieck's, \citet[cote~156-8, scans~8--9]{GrothCote156-8}.}

\begin{proof}\label{proof:magatelier:principal-strata}
For a bounded family, \(\Delta x\subseteq\bigcup_i\Phi_i\) puts
\(x\) in one \(\Phi_i\), which by lower closure contains
\(\Delta x\). Thus principal figures are bounded-prime. They are
nonempty; equality to a join makes one summand equal to the whole
principal figure. The empty family cannot contain \(x\).
Conversely, every figure has the bounded union
\[
 \Phi=\bigcup_{x\in\Phi}\Delta x.
 \tag{12}\label{magatelier:eq:generation}
\]
Complete irreducibility of a nonempty \(\Phi\) therefore makes it
one of these principal figures.

Incidence is preserved and reflected because
\(\Delta x\subseteq\Delta y\) is equivalent to \(x\leq y\).
In particular (11) is injective, and the preceding paragraph gives
surjectivity. For refinement, \(\Delta x\ll_W\Delta y\) supplies
\(z\leq y\) with \(x\ll z\), hence \(x\ll y\).
Conversely \(x\ll y\) makes \(y\) a witness for every element
of \(\Delta x\). This proves refinement preservation and reflection.

The map (11) sends the candidate set
\(\{z\leq y:x\ll z\}\) bijectively and in order onto
\[
 \{\Delta z\leq\Delta y:\Delta x\ll_W\Delta z\}.
 \tag{13}\label{magatelier:eq:carrier-transport}
\]
It therefore preserves and reflects least elements. Requiring that
least element to be the target proves the internal-refinement assertion.
\end{proof}

Define the primitive relation on figures by
\[
 \Phi\delta_W\Psi
 \quad\Longleftrightarrow\quad
 \exists x,y\in M:
 \Phi=\Delta x,\ \Psi=\Delta y,\ x\delta y.
 \tag{14}\label{magatelier:eq:delta-lift}
\]
The uniqueness in (11) makes this definition unambiguous. By definition
it is supported on pairs of elementary figures.

\par
\ifdim\dimexpr\pagegoal-\pagetotal\relax<24\baselineskip
  \newpage
\fi
\begin{lemma}[Compatibility of arbitrary figures]\label{magatelier:figure-compatibility}
For every \(\Phi,\Psi\in W\), the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\Phi,\Psi\) have a common upper figure in \(W\);
\item \(\Phi\cup\Psi\) is unconditional;
\item every \(x\in\Phi\) and \(y\in\Psi\) satisfy
\(x\bowtie_M y\);
\item every \(u\in\Phi\setminus\Psi\) and
\(v\in\Psi\setminus\Phi\) satisfy \(u\delta v\).
\end{enumerate}
Moreover,
\[
 D_W(\Phi)=\{\Delta x:x\in\Phi\}=\iota[\Phi],
 \tag{15}\label{magatelier:eq:figure-deployment}
\]
so condition \textup{(iv)} is precisely the arbitrary-figure At~5(b)
formula using \(D_W\) and \(\delta_W\).
\end{lemma}
\sourcecredit{The source axioms and constructions are Grothendieck's, \citet[cote~156-8, scans~21]{GrothCote156-8}.}

\paragraph{Proof outline.}
The subtle point is that compatibility begins as a test on principal
lower sets, whereas At~5(b) quantifies over whole figures. We use lower
closure to place each potentially obstructing pair either inside one
already compatible figure or in the two exclusive portions. These
possibilities exhaust the pair test. The map \(\iota\) then transports
Grothendieck's elementwise condition
\cite[cote~156-8, scan~21, At~5(b)]{GrothCote156-8}
to the actual stratum set of \(W\).

\begin{proof}\label{proof:magatelier:figure-compatibility}
A common upper figure makes the union unconditional. Conversely an
unconditional union is the binary join in \(\mathscr U(M)\), so the
atelier's binary closure admits it to \(W\). This proves
\textup{(i)}\(\Longleftrightarrow\)\textup{(ii)}.
Each original figure is already pairwise compatible; the remaining
pairs are exactly the cross-pairs in \textup{(iii)}.

For \textup{(ii)}\(\Longrightarrow\)\textup{(iv)}, take an exclusive
pair \(u\in\Phi\setminus\Psi\), \(v\in\Psi\setminus\Phi\).
It is incomparable: either incidence comparison would put one element
in the other lower figure. Thus
\(u\in\Delta u\setminus\Delta v\) and
\(v\in\Delta v\setminus\Delta u\). Compatibility inside the
unconditional union and (7) give \(u\delta v\).

For the reverse implication, the union is lower. For
\(x\in\Phi\), \(y\in\Psi\), take
\(a\in\Delta x\setminus\Delta y\),
\(b\in\Delta y\setminus\Delta x\).
These elements are incomparable: \(a\leq b\leq y\) and
\(b\leq a\leq x\) are respectively excluded by their memberships.
Lower closure gives \(a\in\Phi\), \(b\in\Psi\).
For \(a\in\Psi\), compatibility inside \(\Psi\) and their
incomparability give \(a\delta b\) by (7). For \(b\in\Phi\),
the same argument uses \(\Phi\). Otherwise they belong to the two
exclusive figure portions, so \textup{(iv)} gives \(a\delta b\).
Formula (7) now proves \(x\bowtie_M y\), hence \textup{(iii)}.

For empty or nested figures, one exclusive portion is empty, the
quantified condition is vacuous, and the larger figure is an actual
upper bound. All preceding arguments remain valid.

Finally \(\Delta x\subseteq\Phi\) is equivalent to \(x\in\Phi\),
proving (15). Injectivity of \(\iota\) gives
\[
 D_W(\Phi)\setminus D_W(\Psi)=\iota[\Phi\setminus\Psi].
\]
Together with (14), this transports condition \textup{(iv)} to
\[
 \begin{aligned}
 \Phi\bowtie_W\Psi\quad\Longleftrightarrow\quad&
 \forall U\in D_W(\Phi)\setminus D_W(\Psi),\\
 &\forall V\in D_W(\Psi)\setminus D_W(\Phi),\quad U\delta_W V.
 \end{aligned}
 \tag{16}\label{magatelier:eq:full-At5b}
\]
The source also writes an exclusive portion as
\(A\setminus(A\cap B)\). This is exactly \(A\setminus B\), since
both memberships mean membership in \(A\) and nonmembership in \(B\).
\end{proof}

\par
\ifdim\dimexpr\pagegoal-\pagetotal\relax<30\baselineskip
  \newpage
\fi
\section{The complete comparison and its inverse maps}

\begin{theorem}[Magazine--atelier comparison]\label{magatelier:comparison}
The construction
\[
 K(M,W)=(W,\subseteq,\ll_W,\delta_W)
 \tag{17}\label{magatelier:eq:K}
\]
and the construction
\[
 R(\mathscr F)=(M,D[\mathscr F])
 \tag{18}\label{magatelier:eq:R}
\]
define an equivalence between the structure groupoids
\(\mathcal W\) and \(\mathcal A_{\mathrm{bp}}\).
Their comparison isomorphisms are the explicit maps
\[
 D:\mathscr F\longrightarrow D[\mathscr F],\qquad
 J(A)=\bigvee A,
 \qquad
 \iota:x\longmapsto\Delta x.
 \tag{19}\label{magatelier:eq:comparison-maps}
\]
The abstract atlases admitting a structure isomorphism to a construction
\(K(M,W)\) are exactly those with bounded-prime strata. Every one of
these atlases also satisfies the arbitrary-figure formula (16),
transported by (19). Empty stratum sets and infinite admitted figures
are included.
\end{theorem}
\sourcecredit{\citet[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff}; \citet[\S2.1--2.2, pp.~9--12; Theorem~1 and proof, pp.~4--5]{C4EventsWinskel2009}.}

\paragraph{Proof outline.}
Grothendieck's magazine--atelier construction
\cite[cote~156-8, scans~8--9 and 19--21]{GrothCote156-8}
becomes reversible because bounded primality makes the deployment image
admit every lower subset of each member. We use the bounded-join
representation in \S\ref{q14events:groth} to obtain the inverse on
figures; its finite principal-ideal case is Birkhoff's method
\cite[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff}.
The additional task here is to preserve the extra structure: principal
figures identify strata and carriers, while direct images and
restrictions provide the arrows and their naturality identities.

\begin{proof}\label{proof:magatelier:comparison}
We first check every clause for (17).
Lemma~\ref{magatelier:figure-orders} gives the two figure orders and all
bounded joins, including the empty join. Lemma~\ref{magatelier:principal-strata}
identifies the equality-based strata, proves their bounded primality,
and proves generation (12).

For compatibility detection, two principal figures \(\Delta x,\Delta y\)
have a common upper figure exactly when \(x\bowtie_M y\).
One direction follows from compatibility inside an upper figure.
For the other, incidence heredity makes their union unconditional,
and binary atelier closure admits that union. Thus condition
\textup{(iii)} of Lemma~\ref{magatelier:figure-compatibility} is exactly
the required cross-stratum test for common upper bounds. The quantified
refinement test (8) follows from (10), (15), and refinement transport
through \(\iota\). The relation (14) has elementary support, and
Lemma~\ref{magatelier:figure-compatibility} proves At~5(b) even for
arbitrary figures. Finally, \(\iota\) transports the two orders,
\(\delta\), and the carrier relation. It therefore transports all
four magazine axioms to the stratum structure of \(W\).
This verifies every defining clause of \(\mathcal A_{\mathrm{bp}}\).

We next check (18). The restricted structure on \(M\) is a magazine
by the atlas definition. Each deployment \(D(F)\) is lower. Its
stratum pairs have common upper bound \(F\), so the elementary
compatibility clause makes it unconditional. The representation
identified in (4)--(5) shows that the image contains every lower subset
of each of its members. It contains \(\varnothing=D(0)\) and
every principal set \(\Delta x=D(x)\).

Suppose that the union of \(D(F)\) and \(D(G)\) is unconditional.
Every elementary cross-pair is then compatible. The atlas's
cross-stratum criterion supplies a common upper bound for \(F,G\).
Their join exists, and bounded primality gives
\[
 D(F)\cup D(G)=D(F\vee G).
 \tag{20}\label{magatelier:eq:binary-image}
\]
Thus the deployment image is closed under the binary joins that exist
in \(\mathscr U(M)\), and is an attached atelier.

The identities \(JD=\mathrm{id}\) and \(DJ=\mathrm{id}\) are (5).
Incidence is preserved and reflected by the deployment order embedding.
Equation (8) and the definition (10) give the same assertion for
refinement. For the primitive relation, elementary support and
injectivity of \(D\) give
\[
 D(F)\delta_{K R}\,D(G)\quad\Longleftrightarrow\quad F\delta G:
\]
in (14), an identity \(D(F)=\Delta x=D(x)\) forces \(F=x\), and
similarly for \(G\). Hence (19) is an atlas isomorphism.
In the reverse comparison, \(\iota\) is the magazine isomorphism of
Lemma~\ref{magatelier:principal-strata}; by (15), it carries the original
atelier \(W\) onto the deployment atelier of \(K(M,W)\).

We specify the arrow maps as well. An atlas isomorphism
\(f:\mathscr F\to\mathscr F'\) preserves all bounded joins, since
it bijects their upper-bound sets. It also preserves the least figure
and complete join-irreducibility. Thus \(u=f|_M:M\to M'\) is a
magazine isomorphism, and
\[
 D'(f(F))=u[D(F)].
 \tag{21}\label{magatelier:eq:natural-D}
\]
This follows element by element from preservation and reflection of
incidence. It proves that direct image by \(u\) carries the deployment
atelier onto the other one, so \(R(f)=u\) is an arrow of
\(\mathcal W\).

For a magazine/atelier isomorphism \(u\), define
\[
 K(u)(\Phi)=u[\Phi].
 \tag{22}\label{magatelier:eq:arrow}
\]
The inverse is direct image by \(u^{-1}\). Incidence is preserved and
reflected because \(u\) is bijective. The witnesses in (10) correspond
through \(u\), so refinement is preserved and reflected. Moreover,
\[
 u[\Delta x]=\Delta u(x),
 \tag{23}\label{magatelier:eq:natural-iota}
\]
and preservation of \(\delta\) in (14) gives preservation and
reflection of the figure relation. Direct images preserve identities
and compose by \(v[u[\Phi]]=(v\circ u)[\Phi]\). Restrictions of
atlas isomorphisms also preserve identities and composition.
Equations (21) and (23) are the naturality equations for the two
comparison isomorphisms. They prove the stated groupoid equivalence.

Necessity of bounded primality follows from
Lemma~\ref{magatelier:principal-strata}: every constructed atelier has
bounded-prime strata, and an incidence-order isomorphism transports
both the strata and every bounded join. Sufficiency is the construction
(18) with the isomorphism (19). Formula (16) transports through the
same isomorphism to all figures of every object of
\(\mathcal A_{\mathrm{bp}}\).

For \(M=\varnothing\), the unconditional-figure set is
\(\{\varnothing\}\); the required empty figure makes
\(W=\{\varnothing\}\). In the abstract presentation, generation
with no strata gives \(\mathscr F=\{0\}\).
The figure maps are \(0\mapsto\varnothing\) and
\(\varnothing\mapsto0\), and \(\iota\) is the unique bijection
between empty stratum sets. All universal stratum conditions are
vacuous. For nonempty \(M\), principal figures and downward closure
already supply the empty figure; for empty \(M\), its explicit
requirement supplies exactly the object just described.
\end{proof}

\section{The five-element atlas and the exact obstruction}

\begin{proposition}[The expanded diamond]\label{magatelier:diamond}
The figure set
\(\mathscr D=\{0,a,b,c,1\}\), with three incomparable atoms,
incidence
\[
 x\leq y\quad\Longleftrightarrow\quad
 x=0\text{ or }y=1\text{ or }x=y,
 \qquad \ll=\leq,
 \tag{24}\label{magatelier:eq:diamond-order}
\]
and primitive relation
\[
 F\delta G\quad\Longleftrightarrow\quad
 F,G\in\{a,b,c\}\text{ and }F\ne G
 \tag{25}\label{magatelier:eq:diamond-delta}
\]
is an abstract atlas in Definition~\ref{magatelier:atlas}. It satisfies
At~5(b) for arbitrary figures and all the displayed equality-based
carrier and internal-transitivity clauses discussed below.
Its deployment image is not an attached atelier, and no structure
\(K(M,W)\) is incidence-isomorphic to \(\mathscr D\).
\end{proposition}
\sourcecredit{\citet[cote~156-7, scan~6]{GrothCote156-7}; \citet[cote~156-6, scan~22, At~5]{GrothCote156-6}. These citations identify the antecedent definitions or formulation.}

\paragraph{Proof outline.}
We extend the diamond already printed in
Example~\ref{q14events:diamond} by the two relations in (24)--(25).
Its three atoms make the carrier computations explicit, and the missing
two-element atom subsets locate both failures of atelier closure.
The final obstruction uses the lower-set lattice structure underlying
Birkhoff's finite representation
\cite[Chapter~IX, \S4, Theorem~5, p.~139]{C4EventsBirkhoff}:
principal ideals of an attached atelier are distributive, whereas
the top ideal of this diamond violates that identity. We exhibit the
failed identity so that the obstruction applies to every proposed
incidence isomorphism.

\begin{proof}\label{proof:magatelier:diamond}
The relations in (24) are partial orders. Reflexivity is immediate;
a strict comparison starts at \(0\), ends at \(1\), or both, and
cannot run strictly backwards. A comparable chain with neither first
term \(0\) nor final term \(1\) consists of equal atoms, proving
transitivity.

Every family is bounded by \(1\). Its join is \(1\) when its values
include \(1\) or two distinct atoms; it is its single atom when that
is the only atom and \(1\) is absent; otherwise it is \(0\).
These are least upper bounds: in the first case every bound is \(1\),
in the second every bound is above that atom, and in the last every
bound is above \(0\). This includes the empty family and arbitrary
indexed families, since only their sets of occurring values matter.

A family with join an atom \(x\) has all terms in \(\{0,x\}\),
and must contain \(x\). Thus the atoms are completely join-irreducible.
The top is the join of two distinct atoms, and \(0\) is the empty
join, so neither is a stratum. The complete deployment table is
\[
\begin{array}{c|ccccc}
 F&0&a&b&c&1\\ \hline
 D(F)&\varnothing&\{a\}&\{b\}&\{c\}&\{a,b,c\}.
\end{array}
\tag{26}\label{magatelier:eq:diamond-table}
\]
It proves generation and the equivalence
\(F\leq G\Longleftrightarrow D(F)\subseteq D(G)\).
All figure and stratum pairs have upper bound \(1\), proving the
full compatibility criterion, including pairs with an empty deployment.
Since the two stratum orders are equality, the quantified refinement
test is exactly the same deployment-inclusion test.

For an atom \(x\) with \(x\ll F\), its carrier candidates are
exactly \(\{x\}\), so the carrier is \(x\). On the stratum set,
internal refinement is therefore equality. Compatible refinement
implies incidence, and internal refinement is transitive.
The incidence-premise carrier clause of
\cite[cote~156-7, scan~6]{GrothCote156-7} also has precisely this
singleton candidate set. In this example its premise and the refinement
premise in \cite[cote~156-6, scan~22, At~5]{GrothCote156-6} have identical
truth values by (24). Both are checked without identifying the two
source premises for other structures.

The magazine axioms are explicit. Both orders on \(M=\{a,b,c\}\)
are equality. Their defined carrier sets are singletons. The relation
(25) on \(M\) is symmetric and irreflexive, and internal heredity
repeats the same pair because internal refinement is equality.
For (M4), two strata below one stratum are equal, so its distinctness
premise never occurs. The figure relation has elementary support by
definition. For any two figures, the two exclusive deployment portions
are disjoint atom sets; every cross-pair is a pair of distinct atoms
and hence is \(\delta\)-related. Thus the arbitrary-figure At~5(b)
formula is true for every figure pair, exactly as common-bound
compatibility is.

We now compute the failed representation. Every subset of this discrete
stratum order is lower. The magazine's compatibility is total by (7),
so \(\mathscr U(M)=\mathcal P(M)\). Its deployment image is
\[
 I_D=\{\varnothing,\{a\},\{b\},\{c\},M\}.
 \tag{27}\label{magatelier:eq:diamond-image}
\]
The lower subset \(\{a,b\}\) of its member \(M\) is absent.
It is also the unconditional binary join of its two admitted members
\(\{a\},\{b\}\). Thus both required atelier closure conditions
fail. In particular
\[
 D(a\vee b)=M\ne\{a,b\}=D(a)\cup D(b).
 \tag{28}\label{magatelier:eq:diamond-failure}
\]

The actual comparison maps are
\[
 D:\mathscr D\longrightarrow\mathcal P(M),\qquad
 q:\mathcal P(M)\longrightarrow\mathscr D,\qquad q(S)=\bigvee S.
 \tag{29}\label{magatelier:eq:adjunction}
\]
The statement \(q(S)\leq F\) is equivalent to \(F\) bounding every
member of \(S\), hence to \(S\subseteq D(F)\). Therefore
\(q\dashv D\). Generation gives \(qD=\mathrm{id}_{\mathscr D}\),
while the other composite is
\[
 Dq(S)=
 \begin{cases}
 S,&|S|\leq1,\\
 M,&|S|\geq2.
 \end{cases}
 \tag{30}\label{magatelier:eq:closure}
\]
This is an extensive, monotone, idempotent map. The restriction
\(D:\mathscr D\to I_D\) is an order isomorphism with inverse
\(q|_{I_D}\); the three two-element subsets are the exact missing
values in the full powerset comparison.

Finally, below any figure \(\Theta\) of any attached atelier, all
lower subsets of \(\Theta\) are admitted. Their joins and meets are
union and intersection, so that principal ideal is distributive.
An incidence-order isomorphism preserves joins and meets by bijecting
their upper- and lower-bound sets. In \(\mathscr D\), however,
\[
 a\wedge(b\vee c)=a,\qquad
 (a\wedge b)\vee(a\wedge c)=0.
 \tag{31}\label{magatelier:eq:distributive-obstruction}
\]
Its principal ideal below \(1\) is the whole five-element lattice,
so this identity excludes an incidence isomorphism with any constructed
atelier. It proves the exact failure of essential surjectivity of the
natural comparison into the unqualified equality-based atlas class.
Theorem~\ref{magatelier:comparison} identifies its bounded-prime image
and supplies the equivalence on that image. No assertion about arbitrary
unrelated functors between unspecified abstract groupoids is needed.
\end{proof}

\subsection{Identity with the diamond already printed}

The incidence object of Proposition~\ref{magatelier:diamond} is related
to Example~\ref{q14events:diamond} by the explicit bijection
\[
 \theta(0)=0,\quad\theta(a)=a,\quad\theta(b)=b,\quad
 \theta(c)=c,\quad\theta(1)=1.
\]
Its inverse has the same five values. The listed comparisons in (24)
are exactly those in that example, so \(\theta\) preserves and reflects
incidence. Its restriction \(\theta_M\) identifies their strata, and
\[
 d(\theta(F))=\theta_M[D(F)].
 \tag{32}\label{magatelier:eq:diamond-identity}
\]
This follows either from (26) or from incidence preservation, member
by member. Direct image by \(\theta_M\), with inverse direct image
by \(\theta_M^{-1}\), transports the powerset map (29). Their joins
correspond because \(\theta\) bijects the upper-bound sets.
Forgetting the refinement and primitive relation of the present
expansion recovers that incidence example. Adding exactly (24)--(25)
to it recovers the present atlas. This identifies the original
five-element control and the additional atlas data without identifying
other possible expansions.

For the other source notations in this example, the refinement-minimal
strata are all of \(M\). Thus \(\ell(F)=D(F)\), each open shadow
\(U_x\) is \(\{x\}\), and the stratum boundary
\(D(x)\setminus\{x\}\) is represented by the actual figure \(0\).
The restriction predicate has the exact represented value
\[
 P|G=\{z\in D(P):z\ll G\}=D(P)\cap D(G)=D(P\wedge G).
\]
Figure disjointness, defined by a common upper bound and meet zero,
consists of the six distinct-atom pairs together with all
\((0,F)\) and \((F,0)\). In particular \((0,0)\) belongs to this
relation and not to (25); these explicit relation sets supply their
comparison. The relation
\[
 P\preceq F\quad\Longleftrightarrow\quad P\ll F
 \text{ and }\forall H\,
 (H\parallel P\Longleftrightarrow H\parallel F)
\]
is equality. For \(0=P<F\), the choice \(H=F\) distinguishes the
two disjointness predicates. For an atom \(P<1=F\), another atom
does so. These are all strict comparable pairs, and equality plainly
satisfies the displayed formula.

\section{Source readings with explicit controls}
\label{magatelier:source-readings}

We preserve the unresolved
original marks and evaluate the separate formal readings by explicit
formulas and counterexamples.

The displayed equality definition on 156-4 scan~54 and on
156-8 scan~20 gives exactly the three atoms in (26)
\cite{GrothCote156-4,GrothCote156-8}.
Formula (1.20) on 156-6 scan~12 instead reads
\[
 x\leq\operatorname{Sup}_i F_i\quad\Longrightarrow\quad
 \exists i:\ x\leq F_i
\]
\cite[cote~156-6, scan~12, formula (1.20)]{GrothCote156-6}.
Both inequality signs are visible in the original formula.
Each atom of the diamond fails that implication on the join of the
other two atoms. The top fails it on \(a\vee b\); the least figure
fails its empty-family instance and is excluded by the nonzero
convention. Thus this definition selects the empty stratum set on
the same five-element order. Generation would then give
\(a=\bigvee\varnothing=0\), which is false. These computed stratum
sets give the exact scope of the example: it supplies no counterexample
to the full presentation retaining formula (1.20) and generation.

The 156-7 page naming strictly irreducible figures gives no new
equality or inequality formula at that location
\cite[cote~156-7, scan~5]{GrothCote156-7}.
For the equality-based interpretation, the bounded-join, generation
and compatibility clauses are proved in Proposition~\ref{magatelier:diamond}.
The same proposition checks refinement by strata, the two distinct
carrier premises, compatible refinement, and internal transitivity.
On scan~6, the carrier clause is numbered At~6 with an older
At~5 canceled; the compatible-refinement clause is numbered At~5 with
an older At~6 canceled. The incidence premise is explicitly
\(X\triangleleft F\), parenthetically \(X\in D(F)\).
The definition following it names \(X\) as the least element, while
the next displayed condition singles out the target \(Y\).
We retain those two formulas and their domains separately.

\begin{proposition}[Formal reading controls]\label{magatelier:reading-controls}
In the expanded diamond, the support statement
\[
 \forall F,G\in\mathscr D,\qquad
 F\delta G\Longrightarrow F,G\in M
 \tag{33}\label{magatelier:eq:support-reading}
\]
is true. The universally quantified formula
\[
 \forall F,F',G\in\mathscr D,\qquad
 F'\delta G\Longrightarrow F,G\in M
 \tag{34}\label{magatelier:eq:primed-reading}
\]
is false. The equation with independently quantified variables
\[
 \forall X,x\in M,\qquad
 \Delta X=\{Y\in M:Y\leq x\}
 \tag{35}\label{magatelier:eq:case-reading}
\]
is also false.
On \(M\times M\), the predicates that \(X\), respectively \(Y\),
is the least member of \(\{Z\in D(Y):X\ll Z\}\) are both equality.
On \(M\times\mathscr D\), they have different values at \((a,1)\).
\end{proposition}
\sourcecredit{\citet[cote~156-7, scan~5]{GrothCote156-7}. These citations identify the antecedent definitions or formulation.}

\begin{proof}\label{proof:magatelier:reading-controls}
Formula (25) proves (33). For (34), set
\(F=0,F'=a,G=b\): the antecedent holds and \(0\notin M\).
For (35), set \(X=a,x=b\): its two sides are \(\{a\}\) and
\(\{b\}\). The candidate set for two strata is empty when they
are distinct and is their singleton when they agree. This proves
the assertion on \(M\times M\). For \((X,Y)=(a,1)\), it is
\(\{a\}\); its least member is \(a\), and the target \(1\) is
not a member. These are the required unequal truth values.
\end{proof}

The small mark on the first variable of At~5(a) on 156-8 physical
page~21 remains unresolved between \(F\) and \(F'\), including in
the original detail. The adjacent margin explicitly states that the
primitive relation is a relation on \(M\), which is (33).
Proposition~\ref{magatelier:reading-controls} gives the exact consequence
of binding an independent \(F'\) in (34); it does not assign that
binding to the undecided mark. We have verified the support prose and
preserved the display's documentary uncertainty.

The inserted principal-deployment notation on scan~8 contains
a small variable whose case remains undecided. Formula (35) records
the exact independent-variable test. The deployment used in this
chapter is the separately explicit definition (2). The small adornment
on one argument of the earlier compatibility display also remains
unresolved. We use its unambiguous elementwise form on physical
page~21 as (7). The actual map between strata and principal figures
is \(\iota\), with the exact relation transport
\[
 \iota(x)\delta_W\iota(y)\quad\Longleftrightarrow\quad x\delta y.
\]
This gives a typed translation when both arguments are transported;
it supplies no unrecorded alteration of the earlier adornment.

The middle internal-refinement mark in At~7 on 156-7 scan~6
remains a dot-or-circle reading. The displayed domain is
\(X,Y,Z\in M\). Both defined witness relations, ordinary refinement
and \(\rho\), are equality there. The separately displayed internal
transitivity line on scan~7 is also proved by that calculation.
We introduce no additional relation for an undecided glyph.
The revised carrier clause on that page uses minimality; the witness's
candidate singleton satisfies both minimality and leastness.
The earlier canceled unqualified carrier line has an empty candidate
set at \(X=a\) and the empty figure, so its universal closure fails.
The active premise is retained, and canceled text is not imposed as an
extra axiom \cite[cote~156-7, scans~6--7]{GrothCote156-7}.

The main-body definition of an antifilter on 156-8 scan~19
states the well-typed lower-closure condition and closure under existing
binary joins. These are the conditions in
Definition~\ref{magatelier:atelier}. The small marginal note does not replace that main-body definition. The source's active
empty-figure requirement is retained, as the empty case of
Theorem~\ref{magatelier:comparison} requires.

\section{Positive and failing boundary models}

\begin{proposition}[Scope controls]\label{magatelier:scope-controls}
The following four structures have the stated properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The full atelier on three discrete strata has eight figures;
its deployment map and bounded-join inverse give the Boolean
representation exactly.
\item The seven subsets of a three-element set having size at most
two satisfy bounded completeness, stratum generation and bounded
primality, but fail compatibility detection by strata.
\item The finite subsets of \(\mathbb N\) form an attached atelier
with bounded-prime strata. Its unbounded family of all singleton
figures has no join, and the figure poset has no empty meet.
\item There is an infinite complete figure lattice with stratum
generation and distributive principal ideals whose strata fail
bounded primality.
\end{enumerate}
\end{proposition}
\sourcecredit{The source axioms and constructions are Grothendieck's, \citet[cote~156-8, scans~19--21]{GrothCote156-8}.}

\paragraph{Proof outline.}
We vary the admitted lower sets while keeping their elements visible as
singleton strata. Finite powersets give the positive case; truncating
them isolates the cross-stratum upper-bound clause, and finite subsets
of an infinite set isolate the bounded-family and empty-meet limits.
The last model makes an infinite union acquire an extra point. This
locates the finite-deployment restriction in the local application of
Birkhoff's representation method above: binary distributivity survives,
while one explicit bounded infinite join violates primality.

\begin{proof}\label{proof:magatelier:scope-controls}
For \textup{(i)}, take \(M=\{a,b,c\}\), both stratum orders equal
to equality, and \(x\delta y\) exactly for distinct elements.
The magazine verification is the one in
Proposition~\ref{magatelier:diamond}. Every subset is unconditional,
and take \(W=\mathcal P(M)\). Its strata are the singletons.
The figure deployment and its inverse are
\[
 S\longmapsto\{\{x\}:x\in S\},\qquad
 A\longmapsto\bigcup A.
\]
Both composites are identities, including at the empty figure.
Joins are unions, and membership of \(x\) in a union puts it in one
term, proving bounded primality. These maps give all eight represented
figures and their operations.

For \textup{(ii)}, order
\(\mathscr S=\{A\subseteq\{a,b,c\}:|A|\leq2\}\) by inclusion.
Every family bounded by a member \(B\) has its union inside \(B\),
so all bounded joins exist and are unions. The nonzero completely
join-irreducibles are exactly the singletons: singleton membership
proves irreducibility, while every two-element set is the union of
its two smaller singleton sets. These strata generate every member
and are bounded-prime. Every pair of strata has a common upper bound
of size at most two. But \(\{a,b\}\) and \(\{b,c\}\) have no
upper member in \(\mathscr S\), since any such member would contain
all three elements. Thus the cross-stratum criterion fails. This
model proves why that separate atlas clause is retained in the
comparison theorem.

For \textup{(iii)}, use the discrete magazine \(M=\mathbb N\) with
\(\delta\) inequality, and let \(W\) be its finite subsets.
It contains all principal singleton figures and the empty figure,
is downward closed, and is closed under binary unions.
A family bounded by a finite figure has finite union, so all its
bounded joins are actual unions. Its strata are singletons and
are bounded-prime by membership. Every pair of finite figures has
their finite union as common upper bound. The family of all
singletons has no finite upper bound, hence no join in \(W\).
There is also no greatest finite subset of \(\mathbb N\), so the
empty meet does not exist. These computations fix the bounded-family
and nonempty-meet limits of the general representation.

For \textup{(iv)}, put \(\Omega=\mathbb N\cup\{\infty\}\), and let
\(\mathscr E\) consist of all finite subsets of \(\mathbb N\) and
all subsets of \(\Omega\) containing \(\infty\). Order by inclusion.
An arbitrary intersection is admitted: one finite member makes the
intersection finite, while an intersection of members containing
\(\infty\) still contains \(\infty\). The empty intersection is
\(\Omega\). For any family with set-theoretic union \(U\), its join
is \(U\) when that set is admitted and is
\(U\cup\{\infty\}\) otherwise. In the latter case \(U\) is an
infinite subset of \(\mathbb N\); every admitted upper bound must
contain \(\infty\), proving the least-upper-bound assertion.
Binary unions are always admitted, so the binary operations are union
and intersection and every principal ideal is distributive.

The singleton sets, including \(\{\infty\}\), are completely
join-irreducible. A join equal to a singleton has every summand inside
it, and an empty collection of its nonzero summands cannot give that
singleton. Every admitted set is the join of its singleton subsets.
Every admitted set with at least two elements is thereby a join of
strictly smaller elements, so these are exactly the strata.
Nevertheless the bounded family of all \(\{n\}\), bounded by
\(\Omega\), satisfies
\[
 \{\infty\}\subseteq\bigvee_{n\in\mathbb N}\{n\}=\Omega,
 \qquad \{\infty\}\nsubseteq\{n\}\quad(n\in\mathbb N).
\]
This proves the claimed failure of bounded primality and the necessity
of the finite-deployment scope in the local distributivity criterion.
\end{proof}

The finite diamond checks enumerate all subsets and compute joins from
their upper-bound definitions. They confirm the exact strata, carriers,
relation clauses, comparison maps and missing deployments. The Boolean
model supplies the positive control, and the diamond supplies required
failures of bounded primality and both atelier closures. The arguments
above prove the arbitrary-set comparison and its boundary statements;
no finite enumeration substitutes for those proofs.

\begin{correction}[Equality irreducibility and the typed atlas Scholie]
\label{corr:equality-irreducibility-and-the-typed-atlas-scholie}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-8, scans~20--21 (his pp.~11--12), the atlas Scholie and the marginal domain of At~5 \cite[cote~156-8, scans~20--21]{GrothCote156-8}.
}

\findingfield{What the source states}{
In cote~156-8, scan~20/his p.~11 defines elementary
figures by the equality-based condition that a join equal to the
element must contain that element as a summand. Scan~21/his p.~12
states the equivalence of the magazine-atlas
presentation and At~1--At~5 plus Mag~1--Mag~4. Its At~5(a) margin
explicitly glosses primitive disjointness as a relation on \(M\)
\cite[cote~156-8, scans~19--21]{GrothCote156-8}.
Under that typed-domain reading, the written hypotheses do not imply
the claimed downset/atlas representation.
}

\findingfield{Kind}{
Missing bounded complete primeness in the typed equality-irreducible representation claim.
}

\findingfield{Evidence}{
Indeed let \(M_3=\{0,a,b,c,1\}\) have three incomparable atoms,
and take refinement equal to incidence. Every bounded join exists;
the atoms are the equality-irreducibles and generate every figure;
compatibility is total. Least elementary carriers are identities,
and internal refinement is equality. On the three atoms the two
orders are equality and primitive disjointness is inequality, which
satisfies Mag~1--Mag~4. Extending primitive disjointness by false
outside the atoms satisfies the stated At~5(a) domain. For every
pair of figures, the two exclusive deployments are disjoint sets
of atoms, so At~5(b) holds even on arbitrary figure arguments.
Nevertheless
\[
 D(a\vee b)=\{a,b,c\}\ne\{a,b\}=D(a)\cup D(b).
\]
The missing two-atom downset of \(D(1)\) violates the downward
closure and compatible-union conditions of the actual antifilter
definition on scan~19. The complete finite and arbitrary-index
arguments are printed at the cited existing proof anchors.
}

\findingfield{Repair}{
Bounded complete primeness is exactly the additional condition that
deployment preserve bounded joins as unions. Together with generation,
it gives every downset below a deployment by taking its join, and
restores the chosen-atlas representation. It does not impose a full
atlas of arbitrary unbounded figures.
The prime presentation of cote~156-6 is exempt: its formula~(1.20), scan~12, uses an inequality below a join and is already the prime condition \cite[cote~156-6, scan~12, formula~(1.20)]{GrothCote156-6}; see also \cite[\S A.1]{AteliersSetAtlases2026}.
The correction does not concern that stronger chronological formulation.

The small mark on the first At~5(a) argument leaves it uncertain whether \(F\) or \(F'\) is meant. If \(F'\)
is instead made an independent universally quantified variable while
the conclusion still concerns \(F\), the displayed clause fails
at \((F,F',G)=(0,a,b)\), as the existing reading control proves.
That branch remains visible. The whole original is decided using
its own explicit domain convention, without claiming that the tiny
glyph has been resolved or that every reading of the source list
has been verified.
}

\end{correction}
\sourcecredit{\citet[cote~156-8, scans~20--21]{GrothCote156-8}; \citet[cote~156-6, scan~12, formula~(1.20)]{GrothCote156-6}.}

\endgroup
\space
\chapter[Finite figures and representation obstructions]{Grothendieck's finite figures: a six-element representation obstruction}
\label{chap:literal-finite-figure-obstruction}

\begingroup
\section*{Abstract}
Grothendieck's \emph{Vers une g\'eom\'etrie des formes}, cote~156-4,
asserts a representation of finite figures by downward-closed compatible
families of multistrata. We test that assertion against the literal
figure and subdivision clauses. A six-element ordered set, with equality
as subdivision, verifies the explicit clauses listed below, including
their induced subdivision, extension and gluing formulas and the source's
common-subdivision moderation condition. Birkhoff's finite lower-set
representation supplies the local method for the configuration
obstruction; its principal-ideal maps and set operations are proved here. Its complete join-irreducibles
have nine finite downward-closed compatibility cliques, while its
six deployment images omit three of them. A distributive-ideal argument
rules out an order representation by the full configuration collection
of any fixed poset and compatibility relation. The same explicit
system also tests a separate manuscript margin: restriction by a
subfigure preserves meets but fails to preserve a displayed binary join.
All source exceptions, including the unresolved C6(b) letter mark,
are retained at their precise scopes.

\section{The literal clauses and their source scope}
\label{r12:source-scope}
The precise question is the finite-configuration representation in
Grothendieck's cote~156-4: a finite figure is asserted to correspond to a
finite downward-closed family of pairwise compatible multistrata
\cite[cote~156-4, his p.~61, scan~62]{GrothCote156-4}.
We specify every figure, relation and witness below, then compare the
resulting order with the full collection of such configurations.
The local lower-set method is due to Birkhoff
\cite[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff};
the proof gives the exact principal-ideal transports needed here.

Grothendieck's working notes supply C1 at his p.~53, C2 at
p.~54, the live C3 at p.~58, and the component clauses at pp.~64--65.
scans~are one greater than these manuscript numbers
\cite[cote~156-4, scans~54--55,59,65--66]{GrothCote156-4}.
Their uncertainty, insertion, deletion and illegibility marks
are preserved.

The additional clauses checked here are C4 on scan~65;
C4 bis on p.~66; C5 on p.~70; C6(a), the explicitly written stratum
identity~\eqref{r12:typed-c6b}, and the fixed-subdivision marginal
C6(c) on p.~72; C7\(_0\) on p.~73; C8\(_0\) on p.~83; and
gluing C8 on p.~87. The intention on p.~73 to strengthen C7\(_0\)
later supplies no further formula to this list. The moderation
definition on scan~70 is checked with its explicit common
subdivision witness \cite[cote~156-4, his p.~69, scan~70]{GrothCote156-4}.

C6's prose names a unique witness \(H\), while its square and
explanation name that role \(G'\). For given \(P\preceq F\) and
\(G\leq F\), define the witness set
\[
 Q(P,F,G)=\{H:H\leq P,\ H\preceq G\}.
\]
Renaming the bound variable \(H\) to \(G'\) acts by identity on
this set and preserves both inequalities; the inverse renaming restores
\(H\). No source letter is edited by this role map.

In C6(b) the relation reads \(X'\ll G_n\), \(X'\ll G_m\) or \(X'\ll G\); the subscript is uncertain.
The source's lower-right given figure is \(G\). The exact typed
formula verified here is~\eqref{r12:typed-c6b}, with that input
\(G\). A full-page view at 150 dpi and a bounded 300 dpi crop
do not reliably decide the final lower strokes of the manuscript
letter. The subscript may be read as \(G_n\), \(G_m\) or \(G\); the reading is left open.

The common-subdivision definition on physical p.~70 and the
restriction square and margin on physical p.~79 were separately read
in the manuscript.

\section{A concrete six-element figure poset}
\label{r12:figure-system}

Let the set of figures be
\[
 \mathcal{F}=\{0,e,a,b,c,1\}.
\]
Its strict cover pairs are
\[
 0<e,\qquad e<a,\ e<b,\ e<c,\qquad a<1,\ b<1,\ c<1.
\]
There are no other cover pairs. The order is their reflexive transitive
closure. The symbols \(a,b,c\) denote three distinct incomparable
figures. Declare subdivision to be equality:
\[
 P\preceq F\quad\Longleftrightarrow\quad P=F.
\]
This specifies all data used in the verification. Compatibility is
boundedness in the figure order, as in scan 54, line 22. It is the
universal relation, because \(1\) is a common upper bound for every
pair and every family.

The binary joins and meets are as follows; row and column order is
\(0,e,a,b,c,1\).
\[
\begin{array}{c|cccccc}
\vee&0&e&a&b&c&1\\\hline
0&0&e&a&b&c&1\\
e&e&e&a&b&c&1\\
a&a&a&a&1&1&1\\
b&b&b&1&b&1&1\\
c&c&c&1&1&c&1\\
1&1&1&1&1&1&1
\end{array}
\qquad
\begin{array}{c|cccccc}
\wedge&0&e&a&b&c&1\\\hline
0&0&0&0&0&0&0\\
e&0&e&e&e&e&e\\
a&0&e&a&e&e&a\\
b&0&e&e&b&e&b\\
c&0&e&e&e&c&c\\
1&0&e&a&b&c&1
\end{array}
\]
An arbitrary indexed family has a range \(S\subseteq\mathcal{F}\).
Its upper bounds depend only on \(S\), so its join equals
\(\bigvee S\). This reduces arbitrary indexed families, including
repeated entries and the empty family, to the 64 subsets of \(\mathcal{F}\).
Explicitly:
\begin{itemize}
\item A subset containing \(1\), or at least two of \(a,b,c\), has
join \(1\).
\item Otherwise, a subset containing precisely one of \(a,b,c\) has
that element as join.
\item Otherwise, a subset containing \(e\) has join \(e\).
\item The remaining subsets, \(\varnothing\) and \(\{0\}\), have
join \(0\).
\end{itemize}
In each case the displayed candidate is an upper bound and lies below
every upper bound, by inspection of the stated order. Thus every
family has a join. Binary meets are the greatest lower bounds displayed
in the table; their universal property follows from the same order.

\section{C1--C3, irreducibles and the exact incidence map}
\label{r12:incidence}

\subsection{C1}
The set \(\mathcal{F}\) is nonempty, and every bounded family has a join by
the preceding explicit formula. Its empty-family join is \(0\).
This verifies both clauses of the abstract C1 at scan 54, lines 6--8.

\subsection{Complete join-irreducibles}
The complete join-irreducibles are exactly
\[
 M=\{e,a,b,c\}.
\]
For \(e\), every strictly smaller figure is at most \(0\). For each
of \(a,b,c\), every strictly smaller figure is at most \(e\).
Therefore a family whose join is one of these four elements must
contain that element: a family omitting it has all its terms below
its greatest proper lower bound, and consequently has join strictly
below it. This argument includes arbitrary indexed families through
the range reduction above.

The figure \(0\) is the join of the empty family and hence fails the
complete join-irreducibility condition. The figure \(1\) has the
expression \(1=a\vee b\) with neither \(a\) nor \(b\) equal to
\(1\), and hence fails the same condition. These observations exhaust
all six figures and prove the asserted exact set \(M\). They use the
arbitrary-family definition at scan 54, line 24, including the empty
family.

Define deployment by
\[
 \delta(F)=\{X\in M:X\leq F\}.
\]
Its complete table is
\[
\begin{array}{c|c}
 F&\delta(F)\\\hline
 0&\varnothing\\
 e&\{e\}\\
 a&\{e,a\}\\
 b&\{e,b\}\\
 c&\{e,c\}\\
 1&\{e,a,b,c\}
\end{array}
\]
Every figure equals the join of its displayed strata. For \(0\),
this is the empty join. For \(e,a,b,c\), the displayed family contains
the figure itself and consists of lower bounds of it. For \(1\),
it contains \(a\) and \(b\), whose join is \(1\). This proves C2
at scan 55, lines 8--9, for every figure.

The map \(\delta\) is an order embedding. Its forward monotonicity
follows directly from transitivity of \(\leq\). Conversely,
\(\delta(F)\subseteq\delta(G)\) implies
\(\bigvee\delta(F)\leq\bigvee\delta(G)\), because every upper
bound of \(\delta(G)\) is an upper bound of \(\delta(F)\).
By C2 this says \(F\leq G\). The inverse on the exact image
\(\delta(\mathcal{F})\) is \(S\mapsto\bigvee S\). Both compositions
are identities on the respective six-element sets.

\subsection{C3 and finiteness}
Every two figures have the upper bound \(1\). Hence the conclusion
of live C3 at scan 59, lines 7--11, holds for every pair \(F,G\);
in particular it holds for every pair satisfying its displayed
stratum-compatibility premise. This verifies all 36 pairs. Every
family of figures is likewise jointly bounded by \(1\).

All principal figure ideals and all sets \(\delta(F)\) are finite.
The principal-ideal sizes for \(0,e,a,b,c,1\) are
\(1,2,3,3,3,6\); the stratum-set sizes are \(0,1,2,2,2,4\).
Thus the finite-figure condition at scan 62, line 2, is satisfied.

\section{Components, C4 and C4 bis}
\label{r12:components}

In the inherited order on \(M\), \(e\) lies below each of
\(a,b,c\). Any two elements \(X,Y\in M\) are joined by the explicit
comparability zigzag
\[
 X\geq e\leq Y.
\]
Thus \(M\) has exactly one order-connected component, \(M\) itself.
A partition into two nonempty order-clopen pieces cannot separate
comparable points: an upper and lower closed part containing one
endpoint contains the other. The displayed zigzags therefore put all
four points in one piece, for either orientation of the order topology.

C4 requires compatibility for irreducibles in different connected
components. Compatibility holds for every pair by the common upper
bound \(1\). This proves the required conclusion and records that
this particular \(M\) has no different-component pair.

For C4 bis, the component index set has one element \(*\). The
component figure category is \(\mathcal{F}_* = \mathcal{F}\), since every
\(\delta(F)\) is contained in \(M\). The trace formula of scan 64,
lines 11--14, gives
\[
 F_* = \bigvee\{X\in M:X\leq F\}=F
\]
by C2. Consequently the component map is exactly \(F\mapsto(F)\).
Its inverse is projection \((F)\mapsto F\). These maps establish
C4 bis surjectivity, and bijectivity, for every component choice in
this model.

\section{The specified subdivision clauses}
\label{r12:subdivision}

\subsection{Refinement and disjointness}
The primary definition at scan 74, line 6, declares \(G\ll F\)
through the existence of \(H\) with \(G\leq H\preceq F\).
Equality subdivision forces \(H=F\). Conversely, \(H=F\) witnesses
every relation \(G\leq F\). Thus
\[
 G\ll F\quad\Longleftrightarrow\quad G\leq F.
\]
The forward and reverse witness maps are evaluation \(H\mapsto F\)
and the assignment \((G,F)\mapsto F\).

The disjointness convention used here is bounded compatibility
together with meet \(0\). Every two nonzero figures have common lower
bound \(e\), so their meet is nonzero. Therefore two figures in this
model are disjoint precisely when at least one is \(0\). This follows
from the meet table and includes \(0\) disjoint from itself.

\subsection{C5}
For \(P\preceq F\), one has \(P=F\). For each of the six possible
test figures \(G\), the expressions ``\(G\) disjoint from \(P\)''
and ``\(G\) disjoint from \(F\)'' have identical arguments.
This verifies C5 for all 36 permitted triples \((P,F,G)\).

\subsection{C6(a): unique induced subdivision}
Take the given square data \(P\preceq F\) and \(G\leq F\).
Then \(P=F\). A witness \(H\) obeying \(H\leq P\) and
\(H\preceq G\) must equal \(G\). This value obeys \(H\leq P\)
because \(G\leq F=P\). Existence and uniqueness are proved.
The induced-subdivision map is
\[
 P|G=G\qquad(P=F,\ G\leq F).
\]
This is the witness used in the \(H\leftrightarrow G'\) renaming
in Section~\ref{r12:source-scope}.

\subsection{C6(b): the displayed stratum clause}
For the explicit lower-right parameter \(G\) in that square, a stratum
\(X\) of \(P\) refines \(G\) exactly when \(X\leq G\).
Since \(G\leq P\), the set of such \(X\) is \(\delta(G)\).
The induced witness is \(H=G\), so
\[
 \delta(H)=\{X\in\delta(P):X\ll G\}.\tag{C6b*}\label{r12:typed-c6b}
\]
The subscript remains open, as stated in Section~\ref{r12:source-scope}.

\subsection{Marginal C6(c): preservation of joins by induction}
For \(P=F\), the induced map from the subfigures of \(F\) to those
of \(P\) sends each \(G\) to \(G\). Its domain and codomain are
the same principal ideal. For an arbitrary family \((G_i)_{i\in I}\)
of subfigures of \(F\), its join exists below \(F\). Both inducing
its join and taking the join of its induced members yield
\(\bigvee_{i\in I}G_i\). The empty family gives \(0\) on both sides.
This establishes the displayed join-preservation assertion on its
specified fixed-subdivision domain.

\subsection{C7\(_0\): extension}
Let \(G\leq F\) and \(G'\preceq G\). Then \(G'=G\).
Set \(F'=F\). It is a subdivision of \(F\) and induces \(G'=G\)
on \(G\) by C6. It is the only subdivision of \(F\), so this extension
choice is unique. This verifies the actual extension clause at scan 73,
line 7, without adding the unspecified later strengthening on that page.

\subsection{C8\(_0\)}
For \(X\in M\) and \(X\leq\Phi\preceq X\), equality subdivision
gives \(\Phi=X\). For \(X\preceq\Psi\leq X\), it gives
\(\Psi=X\). These are the two displayed chains at scan 83,
lines 7--11. All four \(X\) and both chain forms are covered.

\subsection{C8: gluing subdivisions}
Let \(F=\bigvee_{i\in I}F_i\) as in scan 87, and let each \(F_i'\)
be a subdivision of \(F_i\). Equality gives \(F_i'=F_i\).
On an overlap \(F_i\wedge F_j\), each induced subdivision is that
same overlap by C6. Both sides of the stated overlap condition agree,
with the indicated restriction maps.

The glued figure exists, since all family joins exist, and equals
\[
 F'=\bigvee_{i\in I}F_i'=\bigvee_{i\in I}F_i=F.
\]
Consequently \(F'\preceq F\). For the empty indexing set, both joins
are \(0\) and \(0\preceq0\). Infinite indexing sets produce no
extra case because their ranges lie in the same six-element set;
the overlap calculation is pointwise for every ordered pair of indices.
This verifies the literal gluing clause and its existence assertion.

\subsection{Moderation and its common witness}\label{r12:moderation}
At scan 70, line 13, the locally defined term ``comparables'' means
that two subdivisions admit a common subdivision; the diamond depicts
that common witness. Line 30 uses this defined term in moderation.
Write the two given subdivisions as \(P\preceq F\) and
\(Q\preceq F\). Equality subdivision gives \(P=Q=F\).
The explicit witness \(H=F\) satisfies
\[
 H\preceq P,\qquad H\preceq Q.
\]
Thus the source's common-subdivision condition holds. The role names
\(P,Q,H\) leave the source's worked letters and prime marks unchanged.
The original definition and diamond on scan 70 confirm this
common-subdivision meaning.

\section{The exact configuration obstruction}
\label{r12:configurations}

On \(M=\{e,a,b,c\}\), compatibility is universal. A finite
downward-closed compatibility clique is either empty or a set
\(\{e\}\cup S\), where \(S\subseteq\{a,b,c\}\).
There are nine such configurations. The incidence image
\(\delta(\mathcal{F})\) consists of the six sets in Section~\ref{r12:incidence}.

The concrete configuration \(C=\{e,a,b\}\) is finite, is downward
closed in \(M\), and is pairwise compatible because every pair is
bounded by \(1\). Its join as a family of figures is \(1\). Hence
\[
 \delta\left(\bigvee C\right)=\delta(1)=\{e,a,b,c\}\ne C.
\]
The difference is the extra element \(c\). Thus deployment and join
fail the identity \(\delta\circ\bigvee=\mathrm{id}\) on the actual
configuration \(C\). Their inverse relation on the six incidence
images was proved in Section~\ref{r12:incidence}. The other missing configurations are
\(\{e,a,c\}\) and \(\{e,b,c\}\).

In particular, scan 55, line 12, asserts that the incidence isomorphism
to its image transports joins to set unions. On the exact pair \(a,b\),
\[
 \delta(a\vee b)=\{e,a,b,c\},
 \qquad \delta(a)\cup\delta(b)=\{e,a,b\}.
\]
These unequal sets disprove that assertion under the preceding
literal hypotheses.

\paragraph{Method and credit.}
Birkhoff's representation of distributive lattices of finite length
sends an element to the set of nonzero join-irreducibles below it and
takes their join as inverse
\cite[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff}.
The local transport needed here sends a configuration below \(D\) to
the same subset viewed as a lower set of \(D\); its inverse is the
same subset viewed as a configuration. We first verify both domains
using downward closure and the compatibility of \(D\). We then compute
meet and join as intersection and union, prove their distributive
identity element by element, and transport that identity through a
putative order isomorphism. The final displayed unequal values in the
six-element figure order supply the obstruction.

There is an obstruction to an order representation by the full
collection of all finite downward-closed compatibility cliques for
any fixed poset and compatibility relation. The complete-collection
scope is essential. The six deployment images themselves form an
order-isomorphic subfamily, with the explicit inverse already proved.
That subfamily omits the downward-closed subset \(\{e,a,b\}\) of
its member \(M\).

Fix a poset \(E\) with a compatibility relation \(R\), and let
\(\mathcal{C}(E,R)\) be the full collection of all finite downward-closed
pairwise \(R\)-compatible subsets of \(E\), ordered by inclusion.
For \(D\in\mathcal{C}(E,R)\), the configurations contained in \(D\) are
exactly the downward-closed subsets of the finite induced poset \(D\).
The maps in both directions are the identity maps on subsets.
A subconfiguration is downward closed in \(D\). Conversely, a subset
downward closed in \(D\) is downward closed in \(E\), because
\(D\) is downward closed, and is a compatibility clique because
all its pairs belong to the clique \(D\). The two identities give
an order isomorphism of these principal ideals.

Within this principal ideal, binary meet is intersection and binary
join is union. Intersection and union preserve downward closure;
compatibility of a union follows because it stays inside \(D\).
For every element, membership in \(A\cap(B\cup C)\) says
``in \(A\), and in \(B\) or \(C\)'', which is equivalent to
membership in \((A\cap B)\cup(A\cap C)\). Thus the principal
ideal is distributive.

In the concrete figure interval below \(1\),
\[
 a\wedge(b\vee c)=a\wedge1=a,
 \qquad
 (a\wedge b)\vee(a\wedge c)=e\vee e=e,
\]
and \(a\ne e\) by the stipulated order.

An order isomorphism transports each existing join to the join of
its images: its image is an upper bound, and pulling back any upper
bound by the inverse proves the least-upper-bound property. The
same argument with lower bounds transports meets. It maps the
interval below \(1\) onto the interval below the image of \(1\).
Transporting the two displayed expressions through such an isomorphism
would therefore identify the images of \(a\) and \(e\), because
the target interval has the proved distributive identity. Injectivity
forbids that identification. These explicit preservation maps and
unequal values prove that \(\mathcal{F}\) has no order isomorphism to a
full configuration collection \(\mathcal{C}(E,R)\).

\begin{theorem}[The explicit finite obstruction]\label{r12:main}
For the six-element figure set and relations in
Section~\ref{r12:figure-system}, the complete join-irreducibles are
\(M=\{e,a,b,c\}\), all figures are finite, and the deployment map
is an order isomorphism onto its six displayed images, with inverse
\(S\mapsto\bigvee S\). The explicit C1--C3, component, subdivision,
extension and gluing clauses in Sections~\ref{r12:incidence}--\ref{r12:subdivision},
including~\eqref{r12:typed-c6b} at its stated typed scope, hold.
Moderation holds by the common witness in Section~\ref{r12:moderation}.

The full configuration collection on \(M\) has nine elements.
There is no order isomorphism from this figure set to the full
collection of all finite downward-closed compatibility cliques for
any fixed poset and relation. In particular,
\[
 \delta\bigl(\bigvee\{e,a,b\}\bigr)=\{e,a,b,c\}
 \ne\{e,a,b\}.
\]
\end{theorem}
\sourcecredit{\citet[Chapter~IX, \S4, Lemmas~1--2 and Theorem~5, p.~139]{C4EventsBirkhoff}.}

\begin{proof}\label{proof:r12:main}
The complete order tables and arbitrary-family range reduction prove
existence of all required joins. Section~\ref{r12:incidence} gives
the exact irreducibles, deployment table and inverse. The one-component
trace maps and every specified subdivision witness are proved in
Sections~\ref{r12:components} and~\ref{r12:subdivision}, with the
empty and arbitrary-index cases included. Section~\ref{r12:configurations}
lists the nine configurations, identifies the three omitted images,
and proves the obstruction for every full configuration collection by
explicit principal-ideal maps and the unequal distributive expressions.
These are the assertions of the theorem.
\end{proof}

\section{A separate restriction-map assertion in the manuscript}
\label{r12:source-restriction}
\begin{proposition}\label{r12:restriction-joins}
In the explicit figure system, the map
\[
 r_a:\mathord\downarrow1\longrightarrow\mathord\downarrow a,
 \qquad U\longmapsto a\wedge U,
\]
is right adjoint to the inclusion of these principal ideals and
preserves every meet. It has the binary-join failure
\[
 r_a(b\vee c)=a\ne e=r_a(b)\vee r_a(c).
\]
\end{proposition}
\sourcecredit{The restriction square and its margin are Grothendieck's, \citet[cote~156-4, scans~79]{GrothCote156-4}.}

\paragraph{Proof outline and source of the map.}
Grothendieck's displayed square supplies the map from a subfigure of
\(F\) to its common subfigure with \(G\)
\cite[cote~156-4, his p.~78, scan~79, square and NB margin]{GrothCote156-4}.
We bind its four corners explicitly. The greatest-lower-bound property
then identifies the restriction map as right adjoint to inclusion.
Comparing the lower bounds of two named elements of the target ideal
proves the meet identity, including the empty family. Finally, the
binary join of \(b\) and \(c\) gives the displayed failure. This
calculation uses the source's actual map and keeps its surviving meet
comparison alongside the failed join assertion.
\begin{proof}\label{proof:r12:restriction-joins}
The marginal assertion at scan~79, line 18, concerns the map
\(F'\mapsto G'\) from subfigures of \(F\) to subfigures of
\(G\), for \(G\leq F\), and asserts preservation of joins and
meets. The original displayed square specifies
\(G'=G\cap F'\), with \(G'\leq G\), \(G'\leq F'\),
\(G\leq F\) and \(F'\leq F\). In the present lattice the
intersection in that square is its greatest common subfigure, the
meet. Set \(F=1\), \(G=a\), \(F'=U\) and
\(G'=a\wedge U\). The exact induced map is therefore
\[
 r_a:\mathord\downarrow1\longrightarrow\mathord\downarrow a,
 \qquad r_a(U)=a\wedge U.
\]
For the inclusion \(i:\mathord\downarrow a\hookrightarrow
\mathord\downarrow1\), the inverse-on-image identity is
\(r_a\circ i=\mathrm{id}\). More precisely, for
\(V\leq a\) and \(U\leq1\),
\[
 i(V)\leq U\quad\Longleftrightarrow\quad V\leq a\wedge U
 \quad\Longleftrightarrow\quad V\leq r_a(U).
\]
The first equivalence uses \(V\leq a\) and the greatest-lower-bound
property. For an arbitrary family \((U_j)_{j\in J}\) in
\(\mathord\downarrow1\), name the source meet and the two target
elements by
\[
 m=\bigwedge_{j\in J}^{\mathord\downarrow1}U_j,
 \qquad A=r_a(m),\qquad
 B=\bigwedge_{j\in J}^{\mathord\downarrow a}r_a(U_j).
\]
All these meets exist by the complete finite order already proved.
For each \(V\leq a\), the adjunction and the definitions of the
meets give
\[
 \begin{aligned}
 V\leq A
 &\Longleftrightarrow i(V)\leq m\\
 &\Longleftrightarrow (\forall j\in J)\ i(V)\leq U_j\\
 &\Longleftrightarrow (\forall j\in J)\ V\leq r_a(U_j)\\
 &\Longleftrightarrow V\leq B.
\end{aligned}
\]
Both \(A\) and \(B\) lie in \(\mathord\downarrow a\).
Taking \(V=A\) and then \(V=B\) proves \(A\leq B\) and
\(B\leq A\), so antisymmetry gives the explicit identity
\[
 r_a\!\left(\bigwedge_{j\in J}^{\mathord\downarrow1}U_j\right)
 =\bigwedge_{j\in J}^{\mathord\downarrow a}r_a(U_j).
\]
For \(J=\varnothing\), one has \(m=1\), \(A=r_a(1)=a\)
and \(B=a\), so the same identity includes the empty meet. The original margin's meet comparison thus
survives in this model, while its join comparison has the following
explicit failure.
Then
\[
 r_a(b\vee c)=r_a(1)=a,
 \qquad r_a(b)\vee r_a(c)=e\vee e=e.
\]
This disproves that stronger general-refinement assertion in the
model. It does not change C6(c)'s checked domain: C6(c) fixes a
subdivision \(P\preceq F\), which in this model is the identity
\(P=F\).

\end{proof}

The source margin is an additional displayed assertion under the
literal clauses, with the subfigure square just identified. Its join claim is not cancelled; the abbreviation after \(\operatorname{Sup}_{\leq}\) is uncertain. The binary failure above needs no choice for
that abbreviation \cite[cote~156-4, his p.~78, scan~79,
right-hand NB margin and displayed square]{GrothCote156-4}.
The fixed-subdivision C6(c) map already verified is the identity
\(G\mapsto G\) for \(P=F\); its actual domain and maps are given
in Section~\ref{r12:subdivision}.

\section{Additional conventions in the exposition}
\label{r12:additional-conventions}
The exposition also states the additional prime and
subdivision-converse formulas (B.P) and (B.S). They are not inserted
among the verified literal clauses above. Their exact failures in
this model are visible. For (B.P),
\[
 c\leq a\vee b=1,
 \qquad c\nleq a,
 \qquad c\nleq b.
\]
For the converse in (B.S), \(e\ll a\) holds, and every figure is
disjoint from \(e\) exactly when it is disjoint from \(a\), since
both are nonzero. Yet \(e\not\preceq a\) for equality subdivision.
Thus this converse would define additional subdivision pairs; it
cannot be identified with the declared equality relation by leaving
the underlying figures fixed. Both source formulas are retained
unchanged in the exact input excerpt.

\section{The six-element witness}
\label{r12:comparison}
The same six-element witness appears in the event chapter, Example~\ref{q14events:six}.
This chapter gives the clause-by-clause verification at the source scopes above and the restriction-map comparison.

The proof writes its least nonzero element as \(d\).
For the reconstruction's \(\{0,e,a,b,c,1\}\) and the \(\{0,d,a,b,c,1\}\), the exact bijection is
\[
 \varphi(0)=0,\quad\varphi(e)=d,\quad
 \varphi(a)=a,\quad\varphi(b)=b,\quad
 \varphi(c)=c,\quad\varphi(1)=1.
\]
The inverse sends \(d\) to \(e\) and fixes the other elements.
It carries each displayed cover in each direction and therefore the
whole order. Joins and meets are transported by their universal
properties. Equality subdivision, universal compatibility and the
component traces are carried to their corresponding maps.
Deployment satisfies
\[
 \varphi[\delta(F)]=\delta_{\mathrm{supplied}}(\varphi(F)).
\]
The missing configuration \(\{e,a,b\}\) maps to \(\{d,a,b\}\),
and every term of the distributive obstruction is transported.
Thus the comparison identifies the complete constructions, including
their inverse and witness maps.

  The existing
event candidate also belonged to the session's inherited context.
The subsequent supplied-proof comparison gives the explicit maps
above.

The common-subdivision wording and the full-configuration quantifier
were corrected in exact successors, with the prior versions and
inverses preserved. The finite controls check all 64 family ranges;
the written universal-property and range arguments give the proof
for arbitrary indexed families.

The proof's later remark about a lieu in every open shadow
lies outside the explicitly checked C1--C8 list here. The C6(b) raw
letter flag remains open at the stated documentary scope. These
limits accompany the proven formulas and the exact comparison.
\section{The complete scope and the C6(b) parameter} \label{r12:whole-original-scope} Theorem~\ref{r12:main} shows that literal C1--C3 do not force full finite-configuration representation, and that the failure persists with the named C4, C4bis and C5--C8 clauses of scans 65--87, including C8$_0$, with complete join irreducibility in the equality-based sense. Part of this is in \cite[\S6]{AteliersSetAtlases2026}.

The original C6(b) lower strokes remain uncertain.  Its algebra can,
however, be checked without deciding those strokes.  For a subdivision
square with $P\preceq F$ and $G\leq F$, this model has $P=F$ and
induced figure $G'=G$.  For every figure $W$,
\[
 \{X\in\delta(P):X\ll W\}=\delta(P\wedge W),
 \qquad
 \delta(G')=\{X\in\delta(P):X\ll W\}
       \Longleftrightarrow F\wedge W=G.
\]
The first equality uses $\ll=\leq$; the equivalence uses the proved
injectivity of deployment.  Hence C6(b) holds if its last figure is
the given lower-right $G$, the induced lower-left $G'$, or the prose
witness $H$, since all three are the same figure in this model.
Renaming any of those bound roles does not select an original glyph
\cite[cote~156-4, scan~72 (his p.~71)]{GrothCote156-4}.

An independently quantified extra figure is a different condition:
$P=F=G=e$ and $W=0$ make that condition false.  The source setup
introduces neither an index family nor an extra figure corresponding to the readings $G_n,G_m$.  We retain those raw
alternatives as a documentary qualification; we neither introduce
an unprinted quantifier nor claim to have resolved the lower strokes.
The conclusion concerns the stated subdivision square and its actual
bound roles.

The exact C6(c) map fixes a subdivision and is the identity here, so
it preserves arbitrary joins.  The different map of
Proposition~\ref{r12:restriction-joins} fixes an arbitrary refiner and
fails a binary join.  That separate primary margin is not an extra
C6(c) hypothesis.  Likewise, the later prime condition (B.P) and the
support-converse formula (B.S) are not inserted into Part B.3's
explicit literal convention: their displayed failures in
Section~\ref{r12:additional-conventions} remain.  Physical page 81
itself observes that identity subdivision makes C5, C6 and C7
tautological.  C7$_0$ has a unique extension in this model, and every
stated canonical selection is therefore forced.  C8 holds for every
indexed cover, including the empty cover; moderation has the explicit
common witness $F$.

For completeness, the proof's later-L1 exclusion is also
literal.  The only lieu is $e$, carriers of strata are themselves,
and internal refinement is equality.  Thus $U_e=\{e\}$ whereas
$U_a=U_b=U_c=\varnothing$.  Later nonempty-open-shadow hypotheses are
not asserted for this example.

    The mark on scan~72 is uncertain.

\begin{correction}[restriction and joins in cote~156-4]
\label{corr:grothendieck-restriction-and-joins-in-cote-156-4}
\findingfield{Source and version}{
Alexander Grothendieck, \emph{Vers une g\'eom\'etrie des formes}, cote~156-4, his p.~78 (scan~79), the subfigure square and the NB in the right margin \cite[cote~156-4]{GrothCote156-4}.
}

\findingfield{What the source states}{
The displayed map \(F'\mapsto G'\), from subfigures of \(F\) to subfigures of \(G\), commutes with \(\operatorname{Sup}_{\leq}\); the same margin also asserts commutation with \(\operatorname{Inf}_{\leq}\). The source has \(G'=G\cap F'\).
}

\findingfield{Kind}{
Join-preservation failure for the displayed restriction map under the literal finite-figure/subdivision clauses.
}

\findingfield{Evidence}{
\emph{The displayed assertion.} For \(G\leq F\), the source writes \(F'\mapsto G'\) from the
subfigures of \(F\) to those of \(G\), with
\(G'=G\cap F'\), and states commutation with
\(\operatorname{Sup}_{\leq}\) and \(\operatorname{Inf}_{\leq}\).
The join clause stands in the margin. The abbreviation after \(\operatorname{Sup}_{\leq}\) is unresolved; the counterexample already uses a binary join.

\emph{Exact finite witness and maps.} In the six-element lattice \(0<e<a,b,c<1\), with the three middle
branches incomparable, put \(F=1\), \(G=a\), \(F'=U\), and
\(G'=a\wedge U\). This is the displayed source square. Its map
\(r_a(U)=a\wedge U\) has
\[
 r_a(b\vee c)=a,\qquad r_a(b)\vee r_a(c)=e,\qquad a\ne e.
\]
The full verification of the literal finite clauses and the exact
witness comparison are in Theorem~\ref{r12:main} and
Section~\ref{r12:comparison}; the restriction calculation and all its
maps are in Proposition~\ref{r12:restriction-joins}, with proof on
page~\pageref{proof:r12:restriction-joins}.
}

\findingfield{Repair}{
\emph{What remains proved.} For the inclusion \(i:\downarrow a\hookrightarrow\downarrow1\),
\(i(V)\leq U\) is equivalent to \(V\leq r_a(U)\).
Thus this restriction preserves all meets in the principal ideals,
including the empty meet. The separate fixed-subdivision C6(c) map
in the equality-subdivision model is the identity and preserves joins.
The original raw C6(b) letter alternatives remain open in their own
scope; they are not edited by this p.~79 finding.
}

\end{correction}
\sourcecredit{\citet[cote~156-4]{GrothCote156-4}.}

\endgroup
\space
\chapter{Refinement and disjointness beyond event data}
\label{chap:refinement-data}

\begingroup
\section*{Abstract}
We distinguish the data recovered from a prime event structure from the
additional refinement and internal-disjointness relations in Grothendieck's
geometry of forms.  The event structure determines incidence, compatibility
and the support ortholattice.  We give finite expansions with the same event
structure but different refinement, subdivision and lieux.  A separate
six-event construction keeps refinement and lieux fixed while changing
primitive internal disjointness; both expansions satisfy the strong magazine
axioms and the stated lieu and relative axioms.  We identify the precise
polar formula for subdivision and prove its equivalence with maximal
refinement under the carrier, lieu and support hypotheses.  A two-event
chain shows the role of the internal-lieu existence axiom.  Finally we
compare the elementary-parent and arbitrary-parent support axioms, keeping
all refining lieux distinct from the lieux of an elementary interior.

\noindent\textit{Methods: finite configurations, polar duality and least-carrier decomposition.}

\section{Figures, refinements and the source axioms}

We use finite configurations of event structures.  Thus \(E\) is a binary-conflict event structure with finite causal pasts, and
\(\mathscr F\) is its set of finite configurations.  A configuration is a
finite downward-closed conflict-free subset of \(E\).  Incidence is inclusion,
the empty figure is \(0=\varnothing\), and
\[
 P\bowtie Q\ \Longleftrightarrow\ P\cup Q\in\mathscr F,
 \qquad
 P\parallel Q\ \Longleftrightarrow\
 P\cup Q\in\mathscr F\text{ and }P\cap Q=\varnothing.
\]
The elementary figure associated to \(e\in E\) is \(\widehat e=\downarrow e\).
We write \(M=E\) for the elementary coordinates.  An elementary
refinement \(e\ll d\) abbreviates \(\widehat e\ll\widehat d\),
and \(e\ll F\) abbreviates \(\widehat e\ll F\); the same convention
applies to disjointness with an elementary argument.  Membership
\(e\in F\) always means event membership in the configuration.
We distinguish the elementary symbol \(e\), the figure \(\widehat e\), the
deployment of a figure, and a set of figures.  In particular, a polar on the
event set and a polar on the figure set are not the same set.

A refinement structure is a partial order \(\ll\), extending incidence,
whose extension from elementary figures to figures satisfies At~4:
\begin{equation}
 P\ll F\quad\Longleftrightarrow\quad
 (\forall e\in P)(\exists d\in F)\ e\ll d.
 \label{refdata:at4}
\end{equation}
The elementary carrier condition says that, when \(e\ll d\), the set
\(\{z\leq d:e\ll z\}\) has an incidence-least member.  We write
\(e\rho d\) when that member is \(d\).  This is the least-carrier convention of Mag~2.  A carrier in a figure
\(F\) is, more generally, the incidence-least member of
\(\{d\in F:e\ll d\}\), when that set is nonempty and has a least member.

Let \(L\) be the set of \(\ll\)-minimal elementary figures.  Put
\[
 \ell(F)=\{p\in L:p\ll F\},\qquad
 U_e=\{p\in L:p\rho e\},\qquad
 P|K=\{e\in P:e\ll K\}.
\]
The restriction is a figure: it is a downward-closed subset of \(P\),
since incidence is contained in the transitive refinement order.  We define subdivision by
\begin{equation}
 P\preceq F\quad\Longleftrightarrow\quad
 P\ll F\text{ and }
 (\forall H\in\mathscr F)
 [H\parallel P\Longleftrightarrow H\parallel F].
 \label{refdata:bs}
\end{equation}
This definition involves whole-figure disjointness, not a primitive relation
between elementary figures.

For the additional Mag structure we use a symmetric irreflexive relation
\(\Delta\) on the elementary set.  We use Grothendieck's strong Mag~1--4 clauses
\cite[cote~156-8, scan~8]{GrothCote156-8}: the two orders and their inclusion; least carriers;
heredity of \(\Delta\) under internal refinement in both arguments; and
\(y\mathrel\Delta z\) for distinct \(y,z\leq x\).
We use the following explicitly typed derived compatibility formula:
\begin{equation}
 e R d\quad\Longleftrightarrow\quad
 (\forall x\in\downarrow e\setminus\downarrow d)
 (\forall y\in\downarrow d\setminus\downarrow e)\ x\mathrel\Delta y.
 \label{refdata:mag-compatibility}
\end{equation}
The derived elementary disjointness is
\[
 \widehat e\parallel\widehat d
 \quad\Longleftrightarrow\quad
 (\forall x\leq e)(\forall y\leq d)\ x\mathrel\Delta y.
\]
Our finite models satisfy both this formula and the configuration definition
of \(\parallel\), with exactly the same predicate.

At~5 states that compatible elementary figures satisfy
\(e\ll d\Longrightarrow e\leq d\), and At~7 states that \(\rho\) is
transitive \cite[cote~156-7, scan~6, At~4--7]{GrothCote156-7}.
We retain the following optional lieu and relative axioms.  For compatible
parents \(F,G\), put \(K=F\cap G\), and take \(P\ll F\), \(Q\ll G\):
\begin{align*}
 \mathrm{L1}:\;&U_e\ne\varnothing,\\
 \mathrm{L2}:\;&\widehat e\parallel\widehat d
  \Longleftrightarrow
  (\forall p\in\ell(\widehat e))(\forall q\in\ell(\widehat d))\ p\parallel q,\\
 \mathrm{L3}:\;&e R d,\ e\ne d
  \Longrightarrow (\forall p\in U_e)(\forall q\in U_d)\ p\parallel q,\\
 \mathrm C:\;&P|K\bowtie Q|K\Longrightarrow P\bowtie Q,\\
 \mathrm D:\;&P|K\parallel Q|K\Longrightarrow P\parallel Q,\\
 \mathrm D_0:\;&F\parallel G\Longrightarrow P\parallel Q.
\end{align*}
The figure version of At~13 says that a figure disjoint from \(P\ll F\)
but not from \(F\) can be replaced by such a witness refining \(F\).
Its exact formula is given in Theorem~\ref{refdata:maximality}.
These are distinct assumptions.  In particular, L1 concerns internal lieux,
whereas the uncircled shadow \(\ell(F)\) contains all lieux refining \(F\).

\section{The polar data recovered from events}

\begin{proposition}[Event and figure polars]
\label{refdata:typed-support}
An event structure with finite causal pasts determines the incidence,
compatibility and whole-figure disjointness of its finite configurations.
The closed event polars and the closed figure polars are isomorphic as
complete ortholattices, by the maps
\[
 S\longmapsto\{H\in\mathscr F:H\subseteq S\},\qquad
 \mathcal A\longmapsto\bigcup\mathcal A.
\]
The same ortholattice is obtained from all configurations.  Subdivision
satisfies
\[
 P\preceq F\quad\Longleftrightarrow\quad
 P\ll F\text{ and }P^{\perp_{\mathscr F}}=F^{\perp_{\mathscr F}}
 \quad\Longleftrightarrow\quad
 P\ll F\text{ and }P^{\perp_E}=F^{\perp_E}.
\]
Here the first polar ranges over figures and the second over events.
No support axiom is needed for this translation of the subdivision definition.
\end{proposition}
\sourcecredit{Grothendieck supplies Mag1--4 and figure disjointness, \citet[cote~156-8, scans~8]{GrothCote156-8}, and subdivision with support equality, \citet[cote~156-6, scans~84--86]{GrothCote156-6}.}

The principal causal past of each event supplies the inverse to union.
This observation is also what identifies the finite-configuration and
all-configuration support lattices.

\begin{proof}\label{proof:refdata:typed-support}
Incidence, compatibility and whole-figure disjointness follow from the three
configuration formulas above.  Consequently every whole-figure polar and
its double-polar closure follow from the event structure.  Here are the
maps that justify using an event polar instead of a figure polar.

Define
\[
 e\perp_E d\quad\Longleftrightarrow\quad
 \widehat e\parallel\widehat d,
\]
and, for a configuration \(P\), define the two typed polars
\[
 P^{\perp_E}=\{e\in E:(\forall d\in P)\ e\perp_E d\},
 \qquad
 P^{\perp_{\mathscr F}}=\{H\in\mathscr F:H\parallel P\}.
\]
Downward heredity of compatibility and disjointness shows that
\(P^{\perp_E}\) is downward closed.  Directly from the configuration
definitions,
\begin{equation}
 P^{\perp_{\mathscr F}}
   =\{H\in\mathscr F:H\subseteq P^{\perp_E}\},
 \qquad
 P^{\perp_E}=\bigcup_{H\in P^{\perp_{\mathscr F}}}H.
 \label{refdata:polar-transports}
\end{equation}
For the first equality, pairwise compatibility of the elementary members of
\(H\) and \(P\) gives compatibility of their union, while their pairwise
disjoint causal pasts exclude a common event.  The converse follows by
passing to subfigures.  For the second equality, an event in the left side
has its finite principal configuration in the right-side family; the reverse
inclusion follows from the first equality.

For completeness these maps give the support-lattice comparison, not
merely the equality test for a single figure.  If \(\mathcal A\) is any
family of finite figures and \(S=\bigcup\mathcal A\), then
\[
 \mathcal A^{\perp_{\mathscr F}}
   =\{H\in\mathscr F:H\subseteq S^{\perp_E}\}.
\]
The union of this family is \(S^{\perp_E}\), again because every principal
causal past is finite.  Thus closed figure families are precisely
\(\{H\in\mathscr F:H\subseteq S\}\) for closed event sets
\(S=S^{\perp_E\perp_E}\).  Union is the inverse map.  These maps preserve
order and the polar operation, hence identify the complete ortholattices.
Replacing finite configurations by all configurations gives the same maps:
the finite principal configurations already recover every event in the union.
The empty configuration is in every closed figure family and maps to the
empty contribution to that union.  Nothing in this argument uses refinement
or primitive internal disjointness as extra input.

Equations~\eqref{refdata:bs} and~\eqref{refdata:polar-transports} prove
\begin{equation}
 P\preceq F
 \quad\Longleftrightarrow\quad
 P\ll F\text{ and }P^{\perp_{\mathscr F}}=F^{\perp_{\mathscr F}}
 \quad\Longleftrightarrow\quad
 P\ll F\text{ and }P^{\perp_E}=F^{\perp_E}.
 \label{refdata:typed-subdivision}
\end{equation}
This is a typed translation of B.S; At~13 is unnecessary for these
equivalences.  We use these typed polars throughout; no identification of their underlying
sets is implicit.
\end{proof}

\section{Refinement, subdivision and lieux are additional data}

\begin{counterexample}[Two expansions of one conflict pair]
\label{refdata:refinement-lieux}
There are two strong magazine expansions of the same two-event structure
with different refinement orders, subdivisions and lieu subsets.  Both
satisfy At~4--7, L1--L3, C, D, D0 and At~13, even with a lieu witness.
\end{counterexample}
\sourcecredit{Grothendieck supplies the carrier and lieu-shadow definitions, \citet[cote~156-6, scans~6--7, 46 and 84]{GrothCote156-6}.}

The events conflict, so a new refinement relation between them does not
alter a compatible incidence comparison.

\begin{proof}\label{proof:refdata:refinement-lieux}
Take two events \(a,b\), with no strict causality and with conflict between
them.  There are exactly three figures
\[
 0,\qquad\{a\},\qquad\{b\}.
\]
Put \(\Delta=\varnothing\), so that the Mag compatibility formula gives
exactly this event structure.  Compare the elementary refinement orders
\[
 \ll_0\ =\ =,
 \qquad
 \ll_1\ =\ =\ \cup\{(a,b)\}.
\]
Extend each by At~4.  Both figure orders have \(0\) below every figure;
the second additionally has \(\{a\}\ll_1\{b\}\).

Both elementary orders are partial orders extending incidence.  Every
principal incidence ideal is a singleton, so every carrier exists and
\(\rho_i=\ll_i\) on elementary figures.  Internal refinement is transitive.
The relation \(\Delta\) is symmetric and irreflexive, its internal heredity
is vacuous, and Mag~4 is vacuous.  Compatible distinct elementary figures do
not occur, which verifies At~5 and L3.  This verifies Mag~1--4 and
At~4--7 at their stated domains.

The lieux and their internal sets are
\[
 L_0=\{a,b\},\quad U_a^{(0)}=\{a\},\quad U_b^{(0)}=\{b\},
 \qquad
 L_1=\{a\},\quad U_a^{(1)}=U_b^{(1)}=\{a\}.
\]
In both cases L1 holds.  No two nonzero figures are disjoint.  Each nonzero
elementary figure has a nonempty lieu shadow, so the two sides of L2 are
both false for each elementary pair.  For compatible parents either one
parent is zero or both are the same nonzero figure.  In the first case C and
D are immediate; in the second their restrictions are the original
refinements, making C and D tautologies.  D0 holds as well.

Every nonzero figure has polar \(\{0\}\).  The only occasions on which the
figure-level At~13 has a nonvacuous antecedent have \(P=0\) and \(F\ne0\).
A lieu in \(\ell(F)\) is then a witness refining \(F\), disjoint from
\(0\), and not disjoint from \(F\).  Thus both structures satisfy At~13,
even in the stronger version requiring a lieu witness.

Nevertheless
\[
 \{a\}\not\ll_0\{b\},\quad \{a\}\ll_1\{b\},
 \qquad
 \{a\}\not\preceq_0\{b\},\quad \{a\}\preceq_1\{b\},
 \qquad L_0\ne L_1.
\]
The identity on the event set preserves causality, conflict, every figure,
incidence, compatibility, whole-figure disjointness, and every polar.  It
does not identify the two refinement orders, subdivisions, or lieu subsets.
This supplies three separate underdetermination conclusions over exactly
the same forgetful data, with all the claimed axioms checked.
\end{proof}

\section{A primitive relation invisible to the event structure}

\begin{counterexample}[Six events with two primitive disjointness relations]
\label{refdata:primitive-disjointness}
There are two strong magazine structures on the same six-element set with
identical incidence, refinement, event compatibility, figures, lieux and
whole-figure polars, but different primitive internal-disjointness relations.
Both satisfy At~4--7, L1--L3, C, D, D0 and the figure support axiom, with
lieu witnesses.  The isomorphism of their event data is the identity.
\end{counterexample}
\sourcecredit{Grothendieck supplies the primitive, compatibility and carrier relations, \citet[cote~156-8, scans~8]{GrothCote156-8} and \citet[cote~156-6, scans~6]{GrothCote156-6}.}

A fixed conflict between lower events makes one primitive comparison of the
upper events invisible to the compatibility test.  Additional internal lieux
ensure that this masking persists in the presence of L1--L3.

\begin{proof}\label{proof:refdata:primitive-disjointness}
Here we keep refinement and lieux fixed as well.  Use six elementary symbols
\(a,A,b,B,p,q\).  The only strict incidence relations are
\[
 a<A,\qquad b<B.
\]
The refinement order adds exactly
\[
 p\ll A,\qquad q\ll B
\]
to incidence.  All omitted strict refinement relations are false.  Define
two symmetric irreflexive primitive relations by their unordered pairs:
\[
 \begin{split}
 \Delta_0={}&\{\{a,A\},\{b,B\},\{a,p\},\{b,q\},
                 \{p,q\},\{p,B\},\{A,q\}\},\\
 \Delta_1={}&\Delta_0\cup\{\{A,B\}\}.
 \end{split}
\]
Writing unordered pairs in this display means that both ordered pairs belong
to the relation.

\paragraph{The Mag axioms and the exact forgetful map.}
The two orders are partial orders and incidence is included in refinement.
For a comparable pair \(a\ll A\), the carrier is \(a\); for \(p\ll A\),
the carrier is \(A\).  The corresponding statements hold for \(b,B,q\).
All remaining carriers are the diagonal ones.  Hence
\[
 \rho=\{(x,x):x\in M\}\cup\{(p,A),(q,B)\}.
\]
This relation is transitive.  Mag~4 requires only the two pairs
\(\{a,A\}\) and \(\{b,B\}\), which are present in both relations.
For Mag~3 heredity, the pair \(a\mathrel\Delta A\) requires
\(a\mathrel\Delta p\), and \(b\mathrel\Delta B\) requires
\(b\mathrel\Delta q\).  The pairs \(p\mathrel\Delta B\) and
\(A\mathrel\Delta q\) require \(p\mathrel\Delta q\).  The additional
pair \(A\mathrel{\Delta_1}B\) requires exactly the three already present
pairs \(p\mathrel\Delta B\), \(A\mathrel\Delta q\), and
\(p\mathrel\Delta q\).  These exhaust the nonidentity substitutions.
Thus both models satisfy every Mag~1--4 clause.

In either model, the compatible unordered distinct elementary pairs are
exactly
\begin{equation}
 \{a,A\},\quad\{b,B\},\quad\{a,p\},\quad
 \{b,q\},\quad\{p,q\}.
 \label{refdata:six-compatible}
\end{equation}
Indeed, \(A\) and \(B\) fail compatibility already at the pair
\((a,b)\), irrespective of the primitive value at \((A,B)\).
The primitive pair \((A,q)\) is masked by the absent pair \((a,q)\);
the primitive pair \((p,B)\) is masked by \((p,b)\).  All other pairs
are checked directly from their singleton or two-element causal pasts.
There is therefore no compatible strict refinement pair other than an
incidence pair, so At~5 holds.

The complete figure list, for both models, is
\begin{equation}
 0,\ \{a\},\ \{b\},\ \{p\},\ \{q\},\
 \{a,A\},\ \{b,B\},\ \{a,p\},\ \{b,q\},\ \{p,q\}.
 \label{refdata:six-figures}
\end{equation}
The event conflict relation is the complement of compatibility on distinct
symbols and is hereditary along the two incidence chains.  Bounded figure
joins are unions.  Each principal ideal is a finite lattice of downsets and
is distributive.  The completely join-irreducible figures are exactly the
six principal causal pasts, and they are prime for bounded joins: if their
greatest event belongs to a union, it belongs to one member of that union.
The figure list verifies C1--C3 and the corrected event representation.
The identity on the six symbols is the exact isomorphism of forgetful event
structures, figure orders and refinement orders in the two models.

\paragraph{Lieux, relative axioms and At~13.}
The lieu data, also identical in both models, are
\[
 \begin{gathered}
 L=\{a,b,p,q\},\\
 U_a=\{a\},\quad U_A=\{p\},\quad U_b=\{b\},\quad
 U_B=\{q\},\quad U_p=\{p\},\quad U_q=\{q\},\\
 \ell(\widehat A)=\{a,p\},\qquad
 \ell(\widehat B)=\{b,q\}.
 \end{gathered}
\]
For a lieu its shadow is the singleton containing itself.  This verifies
L1.  For L2, atomic pairs give the same condition on both sides.  A pair
containing \(A\) fails disjointness with \(a,A,p\) because its shadows
overlap; it fails with \(b,B\) because \(a\) is not disjoint from \(b\),
and with \(q\) because \(a\) is not disjoint from \(q\).  These are all
possibilities.  The cases containing \(B\) follow by interchanging
\((a,A,p)\) with \((b,B,q)\).  This proves L2 exhaustively.  For L3,
the five compatible pairs in~\eqref{refdata:six-compatible} have respectively
the disjoint internal-lieu pairs \((a,p),(b,q),(a,p),(b,q),(p,q)\).

The only parents whose refinements are not simply their incidence subfigures
are \(\widehat A\) and \(\widehat B\):
\[
 \begin{split}
 \{P:P\ll\widehat A\}
   &=\{0,\{a\},\{p\},\widehat A,\{a,p\}\},\\
 \{P:P\ll\widehat B\}
   &=\{0,\{b\},\{q\},\widehat B,\{b,q\}\}.
 \end{split}
\]
For these two lists the restrictions are the displayed incidence subfigures
selected by elementary refinement; they all belong to
\eqref{refdata:six-figures}.  This also proves the figure order and carrier
requirements directly from At~4.

To check C and D, first suppose both compatible parents contain only lieux.
Their refinements are ordinary subsets, hence compatible.  Their intersection
lies entirely in the parent intersection, so disjointness is equivalent to
disjointness after restriction there.  If both parents are \(\widehat A\),
the restrictions are unchanged and C and D are tautological.  Apart from
zero, the only other figure compatible with \(\widehat A\) is \(\{a\}\).
Every refinement of \(\widehat A\) is compatible with \(\{a\}\); those
whose restriction to \(\{a\}\) is zero are exactly \(0\) and \(\{p\}\),
both disjoint from \(\{a\}\).  This proves C and D in this case.  The
\(\widehat B\) cases are symmetric and zero parents are immediate.
D0 follows too.

For At~13, if a parent has only lieux and \(P\) is a proper refinement,
choose a missing lieu of the parent.  It is disjoint from \(P\) and is
not disjoint from the parent.  If the parent is \(\widehat A\), its
refinements \(\widehat A\) and \(\{a,p\}\) both have polar \(\{0\}\),
so neither has a witness in the antecedent of At~13.  For the remaining
refinements \(0,\{a\},\{p\}\), choose respectively the lieux
\(a,p,a\).  They give the required witnesses.  The \(\widehat B\) cases
are symmetric.  Thus the two models satisfy even the figure-level At~13
with witnesses required to be lieux.

Finally their complete nonzero figure polars are
\[
 \begin{array}{c|c}
 P&P^{\perp_{\mathscr F}}\\ \hline
 \{a\}&\{0,\{p\}\}\\
 \{b\}&\{0,\{q\}\}\\
 \{p\}&\{0,\{a\},\{q\}\}\\
 \{q\}&\{0,\{b\},\{p\}\}\\
 \widehat A,\widehat B,\{a,p\},\{b,q\},\{p,q\}&\{0\}.
 \end{array}
\]
The polar of \(0\) is the entire figure list.  All forgetful data, including
these polars, are identical, while
\(A\not\mathrel{\Delta_0}B\) and \(A\mathrel{\Delta_1}B\).
This proves primitive internal disjointness is not recoverable even after
refinement, lieux, L1--L3, C, D and At~13 are supplied.
\end{proof}

The additional local rule
\[
 e\mathrel\Delta d\quad\Longleftrightarrow\quad
 (\forall p\in U_e)(\forall q\in U_d)\ p\parallel q
\]
is stronger than the assumptions of Counterexample~\ref{refdata:primitive-disjointness}.
It is the local rule of \cite[Theorem~A.7]{AteliersSetAtlases2026}.
With incidence and refinement fixed, the sets \(U_e\) are fixed; the event
structure determines the disjointness of their lieu pairs.  Thus this
additional rule determines \(\Delta\) in that fixed-refinement class.
In our first structure it fails at \((A,B)\), because \(p\parallel q\)
but \(A\not\mathrel{\Delta_0}B\).  This boundary keeps the strong magazine
axioms separate from the additional local reconstruction rule.

\section{The role of internal-lieu existence}

\begin{counterexample}[Subdivision need not be maximal without L1]
\label{refdata:missing-L1}
A two-event chain satisfies the strong magazine axioms, At~4--7, L2, L3,
C, D, D0 and At~13 with arbitrary-lieu witnesses, but has a nonmaximal
subdivision.  L1 fails exactly at its upper elementary figure.
\end{counterexample}
\sourcecredit{Grothendieck supplies the lieu and small-shadow axioms, \citet[cote~156-6, scans~6--7, 46 and 84]{GrothCote156-6}.}

\begin{proof}\label{proof:refdata:missing-L1}
Take the event chain \(a<A\), with no conflict.  Its figures are
\(0,\{a\},\widehat A=\{a,A\}\).  Let refinement equal incidence and put
\(a\mathrel\Delta A\) and \(A\mathrel\Delta a\), with no other primitive
pairs.  The Mag compatibility formula gives universal elementary
compatibility.  All carriers exist, internal refinement is equality,
Mag~3 heredity is immediate, and Mag~4 is precisely the one unordered pair
already specified.  At~4--7 hold.  The corrected finite-figure conditions
hold because the figure order is a three-element chain.

The unique lieu is \(a\); hence
\[
 \ell(\{a\})=\ell(\widehat A)=\{a\},\qquad
 U_a=\{a\},\qquad U_A=\varnothing.
\]
Thus L1 fails exactly at \(A\).  L2 holds because no two nonzero figures
are disjoint and every nonzero elementary shadow is \(\{a\}\).
L3 holds: the only compatible distinct elementary pair has an empty
internal-lieu factor.  For C, all figures are compatible.  For D, if both
parents and both refinements are nonzero, both restrictions to the nonzero
parent intersection contain \(a\), so the antecedent fails.  If a parent
or refinement is zero, the required conclusion is immediate.  This also
checks D0.

The two nonzero figures have the same polar \(\{0\}\).  At~13 therefore
has a nonvacuous antecedent only for \(P=0\), when the lieu \(a\) is a
witness for either nonzero parent.  This is again the stronger lieu-witness
version of At~13.  Nevertheless
\[
 \{a\}\preceq\widehat A,
 \qquad
 \{a\}\subsetneq\widehat A\ll\widehat A.
\]
The subdivision \(\{a\}\) is not incidence-maximal.  Thus L1 cannot be
deleted from the maximality theorem while retaining the other hypotheses
verified in this model.
\end{proof}

\section{When subdivisions are maximal refinements}

Grothendieck states the incidence-maximality characterization and gives
the adjoining-lieu and added-stratum arguments in the manuscript
\cite[cote~156-6, scans~84--86, Corollary~1 and the subdivision definition]{GrothCote156-6}.
We write the full proof with the carrier and lieu hypotheses displayed.

\begin{theorem}[Maximal refinements under the lieu and support axioms]
\label{refdata:maximality}
Let \(\mathscr F\) be the finite configurations of a binary-conflict event
structure with finite causal pasts.  Suppose the refinement partial order
extends incidence, satisfies At~4 and has least elementary carriers.
Assume L1--L3 and the figure support axiom
\begin{equation}
 \begin{split}
 P\ll F,\quad &H\parallel P,\quad H\not\parallel F\\
 &\Longrightarrow\quad
 (\exists Q\ll F)\ [Q\parallel P\text{ and }Q\not\parallel F].
 \end{split}
 \label{refdata:at13-figure}
\end{equation}
Then the subdivisions of \(F\) are exactly its incidence-maximal refinements:
\[
 P\preceq F\quad\Longleftrightarrow\quad
 P\in\operatorname{Max}_{\subseteq}\{Q\in\mathscr F:Q\ll F\}.
\]
It does not assert that a prescribed refinement is an incidence subfigure
of some maximal refinement.
\end{theorem}
\sourcecredit{\citet[cote~156-6, scans~84--86, Corollary~1 and the subdivision definition]{GrothCote156-6}.}

The mechanism is that L1 supplies an internal lieu in every newly added
stratum, L3 separates it from the old strata, and L2 turns that separation
into whole-figure disjointness.  Conversely, At~13 moves a polar witness
inside the parent so that adjoining it enlarges the refinement.

\begin{proof}\label{proof:refdata:maximality}
First, every lieu \(p\) is an incidence atom: a nonzero \(e\leq p\)
satisfies \(e\ll p\), hence \(e=p\).  Thus \(\widehat p=\{p\}\),
and \(\ell(p)=\{p\}\).  The least-carrier condition and At~4 give
\begin{equation}
 \ell(F)=\bigcup_{e\in F}U_e.
 \label{refdata:shadow-cover}
\end{equation}
Indeed, if \(p\ll F\), At~4 supplies \(e\in F\) with \(p\ll e\).
Take its incidence-least carrier \(d\leq e\).  If \(p\ll z\leq d\),
leastness gives \(d\leq z\), so \(z=d\).  Therefore \(p\rho d\),
with \(d\in F\).  The other inclusion follows by transitivity.

The elementary L2 axiom extends to all figures:
\begin{equation}
 P\parallel Q\quad\Longleftrightarrow\quad
 (\forall p\in\ell(P))(\forall q\in\ell(Q))\ p\parallel q.
 \label{refdata:l2-figures}
\end{equation}
For the forward implication pass to each pair of elementary subfigures and
use L2; At~4 covers the two shadows by those elementary shadows.  Conversely,
L2 makes every elementary pair, one from each figure, disjoint.  Their union
is therefore a configuration, and a common event would make its own
principal figure disjoint from itself, which is impossible.  This proves
the reverse implication, including zero cases.

If \(P\ll F\), transitivity gives \(\ell(P)\subseteq\ell(F)\).
Consequently~\eqref{refdata:l2-figures} gives hereditary whole-figure
disjointness and, in particular,
\begin{equation}
 F^{\perp_{\mathscr F}}\subseteq P^{\perp_{\mathscr F}}.
 \label{refdata:polar-monotonicity}
\end{equation}
Also a lieu \(p\ll F\) cannot be disjoint from \(F\), since its own
shadow member \(p\) occurs on both sides of the test in
\eqref{refdata:l2-figures}.

Suppose first that \(P\preceq F\), and that
\(P\subsetneq Q\ll F\).  Choose \(e\in Q\setminus P\) and, by L1,
choose \(p\in U_e\).  Every \(q\in\ell(P)\) lies in \(U_d\) for
some \(d\in P\), by~\eqref{refdata:shadow-cover}.  The events \(e,d\)
are compatible because both belong to \(Q\), and they are distinct.
L3 yields \(p\parallel q\).  Equation~\eqref{refdata:l2-figures} now
gives \(p\parallel P\).  On the other hand,
\(p\ll\widehat e\leq Q\ll F\), so \(p\not\parallel F\).
This contradicts the polar equality in B.S.  Thus every subdivision is
incidence-maximal among refinements.

Conversely let \(P\) be an incidence-maximal refinement of \(F\).
If its polar differed from that of \(F\),
\eqref{refdata:polar-monotonicity} would supply
\(H\parallel P\) with \(H\not\parallel F\).  By At~13 choose
\(Q\ll F\) disjoint from \(P\) and not disjoint from \(F\).
The latter condition implies \(Q\ne0\).  Since \(P\parallel Q\),
the union \(P\cup Q\) is a figure and strictly contains \(P\).
At~4 makes it a refinement of \(F\): every event in the union already
has a refinement target in \(F\) from one of its two members.
This contradicts maximality.  The polars agree, so \(P\preceq F\).

We have therefore proved, with all hypotheses displayed,
\begin{equation}
 P\preceq F\quad\Longleftrightarrow\quad
 P\in\operatorname{Max}_{\subseteq}\{Q\in\mathscr F:Q\ll F\}.
 \label{refdata:corrected-maximality}
\end{equation}
Counterexample~\ref{refdata:missing-L1} proves that deleting L1 from this sufficient hypothesis list
is invalid, even while retaining the other hypotheses and the stronger
relative and lieu-witness axioms verified there.
\end{proof}

\section{The elementary-parent support axiom}

Grothendieck's small shadow is the inverse image of the multistratum shadow
under \(L\hookrightarrow M\): it consists of all lieux refining the figure
\cite[cote~156-6, scans~6--7, equation (1.9) and the opening explanation on p.~7]{GrothCote156-6}.
The interior shadow is a different set, defined at At~8
\cite[cote~156-6, scan~46]{GrothCote156-6}.  In our notation the two identities are
\[
 \operatorname{omb}(F)=\ell(F),\qquad
 \operatorname{omb}(\widehat e)^{\circ}=U_e.
\]
The second identity follows from the least-carrier condition: a lieu belongs
to the shadow of \(\widehat e\) and not to the shadow of its proper boundary
exactly when its carrier is \(e\).  The uncircled notation in At~13
\cite[cote~156-6, scan~84, At~13]{GrothCote156-6} therefore specifies an arbitrary
refining lieu, not necessarily one in \(U_e\).

\begin{proposition}[Elementary and figure support witnesses]
\label{refdata:primary-bridge}
Assume the configuration, refinement and L1--L3 hypotheses of
Theorem~\ref{refdata:maximality}.  Suppose in addition that a refining
multistratum has a least incidence carrier in every parent figure, and that
internal refinement is transitive.  Then the figure support axiom
\eqref{refdata:at13-figure} is equivalent to the elementary-parent axiom
\begin{equation}
 \begin{split}
 P\ll\widehat e,\quad&H\parallel P,\quad H\not\parallel\widehat e\\
 &\Longrightarrow\quad
 (\exists p\in\ell(\widehat e))\
 [p\parallel P\text{ and }p\not\parallel\widehat e].
 \end{split}
 \label{refdata:eq:elementary-support}
\end{equation}
Alternatively, the elementary-to-figure implication follows from the
restriction instance of D in~\eqref{refdata:relative-bridge}, in place of
whole-figure carriers and internal transitivity.
\end{proposition}
\sourcecredit{\citet[cote~156-6, scans~6--7, equation (1.9) and the opening explanation on p.~7]{GrothCote156-6}.}

The elementary-parent axiom applies to the restriction of a refinement to
one stratum.  The issue is to extend its witness's disjointness from that
restriction to the whole refinement.  Carriers identify exactly the two
possible positions of each of the latter's lieux.

\begin{proof}\label{proof:refdata:primary-bridge}
Assume first the figure support axiom.  Its witness \(Q\ll\widehat e\)
is nonzero and is disjoint from \(P\).  By L1 it has a refining lieu
\(p\in\ell(Q)\).  The figure form of L2,
\eqref{refdata:l2-figures}, implies \(p\parallel P\).
Transitivity puts \(p\) in \(\ell(\widehat e)\), and the same L2 test
shows that a lieu refining \(\widehat e\) is not disjoint from it.
This is the elementary-parent axiom.

Conversely suppose \(H\parallel P\) and \(H\not\parallel F\), where
\(P\ll F\).  The stratumwise disjointness criterion gives an event
\(e\in F\) with \(H\not\parallel\widehat e\).  The restriction
\(P|\widehat e\) is an incidence subfigure of \(P\), refines
\(\widehat e\), and is disjoint from \(H\).
The elementary-parent axiom gives
\(p\in\ell(\widehat e)\) disjoint from \(P|\widehat e\).
Let \(s\leq e\) be the carrier of \(p\) in \(\widehat e\).
It is also its carrier in \(F\): the latter is at most \(s\), hence
belongs to \(\widehat e\), and the two minimality conditions force equality.
Thus \(p\in U_s\).

Take any \(q\in\ell(P)\).  Let \(z\in P\) be its carrier in \(P\),
and let \(y\in F\) be the carrier of \(z\) in \(F\).
Leastness gives \(q\rho z\) and \(z\rho y\); internal transitivity
therefore gives \(q\rho y\).  If \(y\ne s\), the two events are
compatible inside \(F\), and L3 gives \(q\parallel p\).
If \(y=s\), then \(z\ll s\leq e\), so \(z\in P|\widehat e\).
Since \(q\ll z\), we have \(q\in\ell(P|\widehat e)\); disjointness
of \(p\) from that restriction and L2 again give \(q\parallel p\).
Thus \(p\) is disjoint from every lieu of \(P\), and
\eqref{refdata:l2-figures} gives \(p\parallel P\).
Finally \(p\ll\widehat e\leq F\), so \(p\ll F\) and
\(p\not\parallel F\).  This is the figure witness.

For the alternative hypothesis, the precise relative instance is
\begin{equation}
 R\ll\widehat e\leq F,\quad P\ll F,\quad
 R\parallel(P|\widehat e)\quad\Longrightarrow\quad R\parallel P.
 \label{refdata:relative-bridge}
\end{equation}
It is D for the parents \(\widehat e,F\), because
\(R|\widehat e=R\).  Apply it directly to the elementary-parent lieu
witness \(R=\{p\}\).  This replaces the two-carrier argument and gives
the same figure witness.
\end{proof}

An interior-lieu requirement would be stronger than
\eqref{refdata:eq:elementary-support}.  In
Counterexample~\ref{refdata:missing-L1}, the elementary parent \(\widehat A\)
and refinement \(0\) have the arbitrary-lieu witness \(a\), while
\(U_A=\varnothing\).  The displayed primary support axiom is therefore
satisfied in that model, but the variant requiring a witness in \(U_A\)
is not.  No interior witness is inferred from an arbitrary refining lieu. The manuscript distinguishes the two shadows at scans~6, 7, 46 and~84.

\section*{Scope and finite checks}\label{refdata:source-comparison} \noindent The two-conflict-event construction in Counterexample~\ref{refdata:refinement-lieux} is also in \cite[\S6.2]{AteliersSetAtlases2026}. Counterexample~\ref{refdata:missing-L1} shows that L1 cannot be dropped from the hypotheses of the maximality theorem.  Theorem~\ref{refdata:maximality} prints the hypotheses and the full
maximality proof; it makes no claim to a Zorn argument in the finite-figure
family, whose chains need not have finite unions.  The two support formulas
are reconciled by Proposition~\ref{refdata:primary-bridge}, with their
parent and witness domains unchanged.

The finite constructions are checked by exhaustive enumeration of all
figures, bounded joins, carriers, restrictions and quantified axiom instances.
Their mathematical proofs above do not depend on the enumeration.
The computation also retains the missing-L1 example as a negative control:
its internal-lieu and maximality tests fail at the stated pair.

\endgroup
\space
\chapter{Simplicial recognition and the polyhedral axioms}
\label{chap:simplicial-recognition}

\begingroup
\section*{Abstract}
Finite Boolean principal intervals describe the local face structure of a
simplex. A global meet condition is needed to recognize the face poset of
an abstract simplicial complex. We prove that this condition is equivalent
to injectivity of the map assigning to a cell its vertices, and give both
inverse reconstruction maps. The statement includes infinite complexes
and the empty face poset. We then interpret Grothendieck's polyhedral and
simplicial axioms for maquettes. The square satisfies both axioms without
being a simplicial face poset. An exact replacement uses finite Boolean
principal intervals, or finite distributive principal lattices together
with the simplicial axiom. The Boolean-interval and meet characterization
is due to Bj\"orner; the proof and boundary examples below make its use in
the maquette setting explicit.

\noindent\textit{Methods: atom sets, finite lattices and regular cell boundaries.}

\section{Recognition by vertices and meets}

An abstract simplicial complex on its actual vertex set is a family
\(K\) of finite subsets, containing \(\varnothing\), closed under taking
subsets, and with vertex set \(\bigcup K\). Neither the vertex set nor
the family of faces is required to be finite. The complex
\(\{\varnothing\}\) is allowed. Faces are ordered by inclusion.

For a poset \(P\), write \(P^0=P\sqcup\{0\}\) for the poset obtained by
adjoining a new least element. An \emph{atom} of \(P^0\) is an element
covering \(0\); equivalently, it is a minimal element of \(P\).
A meet-semilattice here means that every pair has a greatest lower bound;
no greatest element or global join operation is required.

The equivalence of conditions (i) and (ii) in the following theorem is the
simplicial characterization in \cite[\S2.3, pp.~8--9]{Q14CellsBjorner1984}.
That source excludes the one-element augmented poset in its definition
of Boolean type. We include that case separately below. The atom-set
formulation expresses the same global obstruction in concrete coordinates.

\Needspace{6\baselineskip}
\begin{theorem}[Simplicial recognition]
\label{simp-rec:recognition}
Let \(P\) be any poset, let \(A\) be the atoms of \(P^0\), and put
\[
 V_x=\{a\in A:a\leq x\}\qquad(x\in P^0).
\]
The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(P\) is isomorphic to the poset of nonempty faces of an abstract
  simplicial complex.
\item Every interval \([0,x]\) is a finite Boolean lattice and
  \(P^0\) is a meet-semilattice.
\item Every interval \([0,x]\) is a finite Boolean lattice and
  \(x\mapsto V_x\) is injective on \(P\).
\end{enumerate}
When these conditions hold, the reconstructed complex is
\[
 K_A=\{V_x:x\in P^0\},
\]
and \(x\mapsto V_x\) is an isomorphism \(P^0\longrightarrow K_A\).
In particular,
\[
 V_{x\wedge y}=V_x\cap V_y.
\]
\end{theorem}
\sourcecredit{\citet[\S2.3, pp.~8--9]{Q14CellsBjorner1984}.}

\begin{proof}\label{proof:simp-rec:recognition}
First suppose only that the principal intervals are finite Boolean.
The atoms of \([0,x]\) are exactly the global atoms of \(P^0\) below
\(x\): an element strictly between \(0\) and a local atom would itself
belong to \([0,x]\). Consequently the local atom map is an isomorphism
\begin{equation}
 \phi_x:[0,x]\longrightarrow\mathcal P(V_x),\qquad z\longmapsto V_z.
 \label{simp-rec:local-map}
\end{equation}
Here is the finite Boolean fact used in this assertion. Every element
of a finite Boolean lattice is the join of the atoms below it. Otherwise,
inside that element the complement of the join would be nonzero and
would contain another atom. Distinct atoms have zero meet. Distributivity
therefore shows that the atoms below the join of a set of atoms are
precisely the atoms in that set. Taking a join and taking the atom set
are thus inverse order maps. In particular \(V_x\) is finite and
nonempty for \(x\ne0\), whereas \(V_0=\varnothing\). Injectivity on
\(P\) extends automatically to \(P^0\).

Suppose (i) holds, with complex \(K\). The new element \(0\) corresponds
to its empty face. The interval below a face \(F\) is precisely
\(\mathcal P(F)\), a finite Boolean lattice. The intersection
\(F\cap G\) is a face, including when it is empty, and is the greatest
common subface of \(F\) and \(G\). This proves (i)\(\Rightarrow\)(ii).

Assume (ii), and suppose \(V_x=V_y\). For \(m=x\wedge y\), an atom
lies below \(m\) precisely when it lies below both \(x\) and \(y\).
Hence
\[
 V_m=V_x\cap V_y=V_x=V_y.
\]
The injectivity of \(\phi_x\) gives \(m=x\), and the injectivity of
\(\phi_y\) gives \(m=y\). Therefore \(x=y\), proving
(ii)\(\Rightarrow\)(iii).

Assume (iii). The atom-set map preserves order. To prove that it reflects
order, let \(V_x\subseteq V_y\). The local isomorphism \(\phi_y\)
gives an element \(z\leq y\) with \(V_z=V_x\). Global injectivity
forces \(z=x\), so \(x\leq y\). Thus
\begin{equation}
 x\leq y\quad\Longleftrightarrow\quad V_x\subseteq V_y.
 \label{simp-rec:order-reflection}
\end{equation}
Every member of \(K_A\) is finite, and \(V_0=\varnothing\).
If \(S\subseteq V_y\), the local map \(\phi_y\) produces \(z\leq y\)
with \(V_z=S\). Hence \(K_A\) is closed under taking subsets.
Also \(V_a=\{a\}\) for every \(a\in A\), so its actual vertex set
is \(A\). It is therefore an abstract simplicial complex, and
\eqref{simp-rec:order-reflection} identifies its nonempty face poset
with \(P\). This proves (iii)\(\Rightarrow\)(i).

For completeness, the inverse map has a formula that uses no global
join operation. Given \(S\in K_A\), choose any \(y\in P^0\) with
\(S\subseteq V_y\), and set
\begin{equation}
 \psi(S)=\bigvee\nolimits_{[0,y]}S.
 \label{simp-rec:inverse}
\end{equation}
This join exists in the finite Boolean interval. Its atom set is \(S\),
so global injectivity makes the result independent of the chosen
\(y\). The empty join is \(0\). We have
\(\psi(V_x)=x\) and \(V_{\psi(S)}=S\), giving both inverse identities.

This also recovers meets directly from (iii). The set
\(S=V_x\cap V_y\) belongs to \(K_A\), and
\eqref{simp-rec:order-reflection} gives \(\psi(S)\leq x,y\).
If \(w\leq x,y\), then \(V_w\subseteq S\), whence
\(w\leq\psi(S)\). Therefore
\[
 x\wedge y=\psi(V_x\cap V_y).
\]
Thus global meets and global injectivity of atom sets are equivalent
under the finite Boolean interval hypothesis.
\end{proof}

\begin{remark}[Vertex labels, the empty case and infinite complexes]
\label{simp-rec:conventions}
Starting from a complex \(K\) on its actual vertex set \(W\), the atoms
of the augmented face poset are its singleton faces. The vertex
bijection and the induced map on faces are
\[
 W\longrightarrow A,\quad v\longmapsto\{v\},
 \qquad
 F\longmapsto\{\{v\}:v\in F\}.
\]
The inverse sends a singleton face \(\{v\}\) to \(v\), and sends
a family of singleton faces to their union. Reconstruction therefore
returns the original complex with this explicit relabelling.

If \(P=\varnothing\), then \(P^0=\{0\}\). Its sole principal interval
is the rank-zero Boolean lattice, its meet operation is
\(0\wedge0=0\), and the reconstructed complex is
\(\{\varnothing\}\). A convention also admitting the void complex
with no faces gives the same empty nonempty-face poset; our canonical
reconstruction selects \(\{\varnothing\}\). Every argument above
is local to finite principal intervals, so \(P\), \(A\) and \(K_A\)
may all be infinite.
\end{remark}
\sourcecredit{These are the explicit empty and infinite conventions for the recognition theorem proved above.}

\begin{counterexample}[Two edges with the same vertices]
\label{simp-rec:parallel-edges}\label{proof:simp-rec:parallel-edges}
Let
\[
 P^0=\{0,a,b,e,f\},\qquad
 0<a<e,\quad0<b<e,\quad0<a<f,\quad0<b<f,
\]
with no further strict comparisons except transitive consequences.
The principal intervals at \(a,b\) are rank-one Boolean lattices,
and those at \(e,f\) are rank-two Boolean lattices. The interval at
\(0\) is rank zero. Nevertheless
\[
 V_e=V_f=\{a,b\},\qquad e\ne f.
\]
The common lower bounds of \(e,f\) are \(0,a,b\), with incomparable
maximal members \(a,b\). Thus \(e\wedge f\) does not exist.
This poset has finite Boolean principal intervals but is not an
abstract simplicial face poset. The obstruction is precisely the
duplication of one vertex set by two different cells.
\end{counterexample}
\sourcecredit{The weak simplex predicate is Grothendieck's, \citet[cote~156-7, scans~14--15]{GrothCote156-7}.}

\section{The polyhedral and simplicial axioms for maquettes}

We specify the maquette convention before translating the source axioms.
For an arbitrary poset \(P\), the associated trivial magasin has
primitive internal refinement equal to equality and primitive internal
disjointness equal to inequality. Its whole refinement is the incidence
order, and its compatibility relation is universal. These identities,
including the explicit assertion that compatibility is always satisfied,
appear in \cite[cote~156-8, scan~34 (his p.~25)]{GrothCote156-8};
the left margin calls such trivial magasins maquettes. This is the
maquette convention used throughout this section.

Grothendieck's At~pol~1 asks that two compatible elements with a common
lower bound in \(P\) have an infimum in \(P\)
\cite[cote~156-7, scan~14 (his p.~13)]{GrothCote156-7}.
Its compatibility qualification is automatic for the maquettes just
defined. A lower bound in \(P\) is a nonzero lower bound in \(P^0\).
The live final clause of At~simp~1 is
\begin{equation}
 \partial_P x:=\{y\in P:y<x\}
 \quad\text{is empty or has at least two maximal elements}
 \qquad(x\in P),
 \label{simp-rec:atsimp}
\end{equation}
as written in \cite[cote~156-7, scan~15 (his p.~14)]{GrothCote156-7}.
We use this clause, including its empty-boundary alternative.

The following theorem gives this axiom comparison and its replacements, including the square counterexample and the positive characterizations; part of it is \cite[Proposition~9.2]{AteliersSetAtlases2026}.

\begin{theorem}[The axioms and their exact simplicial replacement]
\label{simp-rec:polyhedral-replacement}
For a maquette associated with an arbitrary poset \(P\):
\begin{enumerate}[label=\textup{(\alph*)}]
\item At~pol~1 is equivalent to \(P^0\) being a meet-semilattice.
\item At~simp~1 holds for the nonempty face poset of every regular
  CW complex. Its conjunction with At~pol~1 does not characterize
  abstract simplicial face posets. The face poset of one closed square
  with its four edges and four vertices satisfies both axioms.
\item An exact characterization of abstract simplicial face posets is
  At~pol~1 together with finite Boolean principal intervals in \(P^0\).
  Equivalently, one can require At~pol~1, At~simp~1 and finite
  distributive principal lattices in \(P^0\).
\end{enumerate}
No global finiteness of \(P\) or of the complex is required.
\end{theorem}
\sourcecredit{The At~pol and At~simp predicates are Grothendieck's, \citet[cote~156-7, scans~14--15]{GrothCote156-7}.}

\begin{proof}\label{proof:simp-rec:polyhedral-replacement}
If \(x,y\in P\) have a common lower bound in \(P\), universal
compatibility and At~pol~1 give their greatest lower bound in \(P\).
It is also their meet in \(P^0\). If they have no common lower bound
in \(P\), their only common lower bound in \(P^0\) is \(0\), so
their meet is \(0\). A pair containing \(0\) has meet \(0\) as well.
Conversely, an augmented meet of a pair with a nonzero common lower
bound cannot be \(0\). It is the infimum required in \(P\).
This proves (a).

For (b), let \(x\) be a nonminimal cell in a regular CW complex.
Its closed cell is a ball of positive dimension. By regularity and
the closure-finite axiom, its proper faces give a finite regular
CW decomposition of its nonempty boundary sphere. If there were
only one maximal proper face \(y\), finiteness would put every
proper face below \(y\). The boundary sphere would then be the
closed cell \(\overline y\), which is a ball. A nonempty sphere
is not contractible, whereas a ball is contractible. This is
impossible. The proper-face set has at least one maximal element
by finiteness and nonemptiness, so it has at least two. Minimal
cells satisfy the empty-boundary alternative in
\eqref{simp-rec:atsimp}.

Consider now the square with its specified vertices and edges.
Intersections of two closed faces are empty or are again closed
faces, so the augmented face poset has all meets and satisfies
At~pol~1. Each edge has exactly two maximal proper faces, its
endpoints; the square has four, its edges; vertices are minimal.
Thus At~simp~1 holds. The interval below the square has ten elements
including \(0\), and four atoms. A Boolean lattice on those four
atoms would have sixteen elements. This interval is not Boolean,
so Theorem~\ref{simp-rec:recognition} rules out a simplicial face
poset. This assertion concerns the specified face order of the
square; a triangulation changes that order.

The first characterization in (c) follows at once from (a) and
Theorem~\ref{simp-rec:recognition}. We prove the distributive
replacement in full. Fix a finite distributive principal lattice
\(L=[0,x]\). Every element of a finite lattice is a join of
join-irreducibles: a nonzero element that is not join-irreducible
is a join of two strictly smaller elements, and induction in the
finite order finishes the decomposition. For a nonzero
join-irreducible \(j\in L\), put
\[
 j_*=\bigvee\{z\in L:z<j\}.
\]
The join is strictly below \(j\). Otherwise the finite join
expression would, by join-irreducibility, have a term equal to
\(j\), contrary to the defining inequalities. Every element
strictly below \(j\) lies below \(j_*\); thus \(j_*\) is its unique
maximal proper predecessor in \(L\). All predecessors of \(j\)
in \(P^0\) lie in \(L\). If \(j_*\ne0\), At~simp~1 applied to
\(j\) would therefore fail. Hence \(j_*=0\), so every
join-irreducible is an atom and every element of \(L\) is a join
of atoms.

Let \(B\) be the atom set of \(L\). If an atom \(a\) does not belong
to \(S\subseteq B\), distributivity gives
\[
 a\wedge\bigvee_{b\in S}b
   =\bigvee_{b\in S}(a\wedge b)=0.
\]
Thus the atoms below \(\bigvee S\) are precisely the members of
\(S\). Since every element is a join of atoms, the maps
\[
 \mathcal P(B)\longrightarrow L,\quad S\longmapsto\bigvee S,
 \qquad
 L\longrightarrow\mathcal P(B),\quad
 z\longmapsto\{a\in B:a\leq z\},
\]
are inverse order isomorphisms. Therefore \(L\) is Boolean.

Conversely, a finite Boolean principal lattice is distributive.
An element of rank one is minimal in \(P\). An element of rank
\(r\geq2\) has \(r\) maximal proper predecessors, all nonzero,
so it satisfies At~simp~1. This proves both directions of the
distributive replacement. The empty poset satisfies the conditions
vacuously and reconstructs \(\{\varnothing\}\).
\end{proof}

\begin{remark}[Finite controls]
The two counterexamples admit direct exhaustive checks. For
Counterexample~\ref{simp-rec:parallel-edges}, all five principal
intervals are Boolean, the only atom-set collision is \(e,f\), and
the only missing ordered meet queries are \((e,f)\) and \((f,e)\).
For the square, all one hundred ordered pair queries have meets,
At~simp~1 holds, and only the top principal interval is non-Boolean.
With vertices labeled cyclically \(v_0,v_1,v_2,v_3\), its failure
of distributivity is visible in
\[
 v_0\wedge(v_1\vee v_3)=v_0,
 \qquad
 (v_0\wedge v_1)\vee(v_0\wedge v_3)=0.
\]
The joins and meets here are computed in the augmented square face
lattice. A definition-based program constructs the orders from their covering relations and checks the
lattice laws, complements, atom maps and axiom predicates. Its
results also include the empty complex and a nonpure complex as
positive controls. These finite checks support the displayed
examples; the arbitrary-poset assertions follow from the proofs above.
\end{remark}

\begin{correction}[two predecessors do not force a simplex]
\label{corr:grothendieck-two-predecessors-do-not-force-a-simplex}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-7, scans~14--15 \cite[cote~156-7, scans~14--15]{GrothCote156-7}.
}

\findingfield{What the source states}{
A finite polyhedral ordered set \(S\) with a greatest element, in which every nonminimal element has at least two immediate predecessors, is described as a combinatorial simplex, hence as isomorphic to the nonempty subsets of its minimal elements.
}

\findingfield{Kind}{
False simplicial recognition criterion; exact finite counterexample and repair.
}

\findingfield{Evidence}{
At scans~14--15 of cote~156-7, Grothendieck gives the finite
polyhedral-poset, greatest-element and at-least-two-predecessors conditions
as a characterization of a combinatorial simplex, leading to At~simp~1
\cite[cote~156-7]{GrothCote156-7}. The face order of a closed square has every
required nonempty infimum, a greatest element, two immediate predecessors
at each edge and four at the square. Its augmented top interval has ten
elements and is not Boolean. Thus those conditions do not force a simplex.
}

\findingfield{Repair}{
For the maquette convention with universal compatibility, At~pol~1 remains
exactly the augmented meet condition. An exact simplicial replacement is
finite Boolean principal intervals, or finite distributive principal
lattices together with At~simp~1, retaining At~pol~1 in both formulations.
The full maps, square control and both directions of the correction are
proved in Theorem~\ref{simp-rec:polyhedral-replacement}.
}

\end{correction}
\sourcecredit{\citet[cote~156-7, scans~14--15]{GrothCote156-7}.}

\endgroup
\space
\chapter{Signed diamonds and global links}
\label{chap:signed-diamonds-global-links}

\begingroup
\section*{Abstract}
Signed incidence diamonds and connectedness of links do not replace the
spherical boundaries required of regular cells. We give a finite poset
with fifty-five cells and maximal dimension three. Every signed diamond
cancels, every cell of dimension at least two has connected boundary, and
every vertex link in the global order complex is connected. Its top
boundary is a torus, so the poset has no regular CW realization. We give
all incidence signs and link calculations, together with the exact
comparison to the construction. The final section gives the
complementary regular complex with a disconnected global vertex link.
The two examples separate lower cell boundaries from links in the whole
order complex.

\noindent\textit{Methods: oriented simplicial boundaries, periodic
triangulations, lower intervals and simplicial joins.}

\section{Lower boundaries and global links}
\label{signed-diamonds:conventions}

We use the nonempty-cell convention of
Proposition~\ref{q14cells:prop:signed-recognition}. A finite graded poset
\(P\) has cell dimensions starting at zero. For a cell \(x\), its
\emph{lower boundary} is the order complex of its proper lower ideal,
\[
 B_x=\Delta(P_{<x}).
\]
The \emph{global vertex link} is the link of the vertex \(x\) in the
whole order complex \(\Delta P\). Its simplices split uniquely into the
part below \(x\) and the part above \(x\), giving the identity
\begin{equation}
 \operatorname{lk}_{\Delta P}(x)
   =\Delta(P_{<x})*\Delta(P_{>x}).
 \label{signed-diamonds:link-splitting}
\end{equation}
The join here is the simplicial join: a factor with no vertices is the
complex consisting only of its empty face and is neutral for this
operation. This convention covers minimal and maximal elements.

For a regular cell of dimension \(r\), the realization of its lower
boundary is \(S^{r-1}\), with \(S^{-1}=\varnothing\). This is the
necessary lower-interval condition in Bj\"orner's recognition theorem
\cite[Definition~2.1 and Proposition~3.1, pp.~8,11]{Q14CellsBjorner1984},
with the adjoin/delete least-element comparison and full realization
argument given in Proposition~\ref{q14cells:prop:signed-recognition}.
In particular, connected-boundary requirements must except dimensions
zero and one: a vertex has empty boundary, and an edge has a two-point
boundary. In this chapter the connectedness assertion concerns cells of
dimension at least two. This is also the convention of \cite[Proposition~9.1 and Counterexample~8.3]{AteliersSetAtlases2026}.

A sign \(\epsilon(x,y)\in\{1,-1\}\) is assigned to every cover
\(x\lessdot y\). A \emph{signed diamond} is an interval of dimension
difference two with exactly two intermediate elements \(u,v\), such
that
\begin{equation}
 \epsilon(x,u)\epsilon(u,y)
 +\epsilon(x,v)\epsilon(v,y)=0.
 \label{signed-diamonds:diamond}
\end{equation}
When a formal empty face \(\widehat0\) of dimension \(-1\) is adjoined,
we set \(\epsilon(\widehat0,v)=1\) at every vertex. Its edge diamonds
then express the opposite endpoint signs. The empty face is not counted
as a cell of \(P\).

The oriented double is \(P\times\{1,-1\}\), with free reversal
\((x,s)\mapsto(x,-s)\) and signed cover relation
\begin{equation}
 (x,s)\triangleleft(y,t)
 \quad\Longleftrightarrow\quad
 x\lessdot y\ \text{ and }\ st\epsilon(x,y)=1.
 \label{signed-diamonds:oriented-cover}
\end{equation}
This is the incidence convention used below; it is distinct from the literal Magor ambiguities discussed in
Chapter~\ref{chap:q14-signed-cells}.

\section{A torus boundary with a formal top cell}
\label{signed-diamonds:construction}

\Needspace{6\baselineskip}
\begin{theorem}[Signed diamonds and connected links do not suffice]
\label{signed-diamonds:torus}
There is a finite graded poset \(P\), with dimension counts
\[
 (f_0,f_1,f_2,f_3)=(9,27,18,1),
\]
and signs on all its covers, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every interval of dimension difference two is a signed diamond.
  The endpoint normalization also holds after adjoining an empty face.
\item Every cell of dimension at least two has a nonempty connected
  lower boundary.
\item All fifty-five vertex links in the global order complex
  \(\Delta P\) are nonempty and connected.
\item \(P\) is not the face poset of a regular CW complex.
\end{enumerate}
Its top lower boundary is a triangulated torus, with rational Betti
numbers \((1,2,1)\). The oriented double has one hundred and ten cells.
\end{theorem}
\sourcecredit{Bj\"orner supplies the regular-cell lower-sphere criterion, \citet[Definition~2.1 and Proposition~3.1]{Q14CellsBjorner1984}. The finite torus witness is the construction of \cite[Counterexample~8.3]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:signed-diamonds:torus}
\emph{The complex and its count.}
Put \(V=(\mathbb Z/3\mathbb Z)^2\), \(u=(1,0)\) and \(v=(0,1)\).
All subscripts and vertex sums in the construction are taken modulo
three. For each \(p\in V\), use the oriented edges
\[
 h_p=[p,p+u],\qquad
 v_p=[p,p+v],\qquad
 d_p=[p,p+u+v],
\]
and the oriented triangles
\begin{equation}
 A_p=[p,p+u,p+u+v],\qquad
 C_p=[p,p+u+v,p+v].
 \label{signed-diamonds:triangles}
\end{equation}
The brackets specify orientations; an underlying simplex is its
unordered vertex set. Let \(K\) contain these triangles and all their
faces, including the empty face.

The three edge directions \(u,v,u+v\) are distinct modulo sign in
\((\mathbb Z/3\mathbb Z)^2\). Within any one direction a translate
could reverse the same unordered edge only if twice that direction
were zero, which it is not. Thus there are exactly twenty-seven edges.
Every displayed triangle contains exactly one diagonal edge \(d_p\).
That edge determines \(p\), and the third vertices of \(A_p\) and
\(C_p\) are distinct. Hence the eighteen triangles are distinct as
well. Together with the nine vertices, these are all nonempty faces.

For the geometric identification, triangulate \(\mathbb R^2\) by unit
squares, each cut along its southwest--northeast diagonal, and quotient
by translations in \(3\mathbb Z^2\). On each displayed triangle use
its indicated lift and affine barycentric coordinates. The resulting
map
\[
 |K|\longrightarrow\mathbb R^2/3\mathbb Z^2
\]
is well defined on common faces, since their lifts differ by period
vectors. The periodic triangles cover the plane and have disjoint
interiors. Their intersections are precisely the displayed common
faces; the edge and triangle uniqueness just proved prevents any extra
identification after quotienting. The map is therefore a continuous
bijection. Its domain is compact and its target is Hausdorff, so it is
a homeomorphism. The further map
\[
 (a,b)\bmod3\mathbb Z^2
 \longmapsto
 \bigl(\exp(2\pi i a/3),\exp(2\pi i b/3)\bigr)
\]
identifies that quotient with \(S^1\times S^1\).

Let \(P\) be the poset of nonempty faces of \(K\), ordered by
inclusion, with a new greatest element \(z\) of dimension three.
Its dimensions are the simplex dimensions below \(z\). Each triangle
is covered by \(z\), so this is a graded poset with the stated counts
and fifty-five cells in total.

\emph{Every incidence sign and every diamond.}
Give vertices their positive orientations and use the displayed
orientations for edges and triangles. Use the simplicial boundary
coefficients for covers within \(K\), and set
\(\epsilon(A_p,z)=\epsilon(C_p,z)=1\). Explicitly,
\begin{align}
 \partial h_p&=(p+u)-p,&
 \partial v_p&=(p+v)-p,&
 \partial d_p&=(p+u+v)-p,\notag\\
 \partial A_p&=v_{p+u}-d_p+h_p,\notag\\
 \partial C_p&=-h_{p+v}-v_p+d_p,\notag\\
 \partial z&=\sum_{p\in V}(A_p+C_p).
 \label{signed-diamonds:boundaries}
\end{align}
The three edge-boundary formulas have distinct endpoints. The
triangle formulas include every cover below a triangle. At the top,
the two incident triangles and their coefficients along each edge
are exactly
\[
\begin{array}{c|cc}
 \text{edge}&\text{first triangle and coefficient}&
             \text{second triangle and coefficient}\\ \hline
 h_p&A_p:\ +1&C_{p-v}:\ -1\\
 v_p&A_{p-u}:\ +1&C_p:\ -1\\
 d_p&A_p:\ -1&C_p:\ +1.
\end{array}
\]
Thus every edge has precisely two incident triangles, and the two
products in its edge--\(z\) diamond are opposite.

For a vertex in a triangle, the intermediate elements are precisely
the two edges of that triangle through the vertex. Their sign products
cancel by the displayed alternating boundary formulas. For example,
\[
 \partial^2A_p
 =\bigl((p+u+v)-(p+u)\bigr)
  -\bigl((p+u+v)-p\bigr)
  +\bigl((p+u)-p\bigr)=0,
\]
and the same calculation with the three terms of \(\partial C_p\)
cancels at each of its vertices. These are all the genuine
dimension-difference-two intervals: there are
\(18\cdot3=54\) vertex--triangle diamonds and twenty-seven
edge--\(z\) diamonds. With the formal empty face there are twenty-seven
additional empty-face--edge diamonds, each with products \(-1,+1\).
All eighty-one genuine and all one hundred and eight augmented
diamonds therefore satisfy~\eqref{signed-diamonds:diamond}.
Formula~\eqref{signed-diamonds:oriented-cover} gives the free oriented
double with one hundred and ten cells.

\emph{Lower boundaries and local surface links.}
The proper lower ideal of each triangle is the face order of its
three-edge boundary. Its order complex is a six-cycle and is connected.
The proper lower ideal of \(z\) is the nonempty-face poset of \(K\);
its order complex is the barycentric subdivision of \(K\).
The horizontal and vertical edges connect all nine vertices, and every
higher face is incident to its vertices. Its comparability graph is
therefore connected, as is its order complex. This proves every
connected-boundary assertion in dimension at least two. Vertex
boundaries remain empty and edge boundaries remain two points.

There is also a direct local surface check. At any vertex \(p\), its
six neighbors in cyclic order are
\[
 p+u,\quad p+u+v,\quad p+v,\quad
 p-u,\quad p-u-v,\quad p-v.
\]
They are distinct modulo three. The six incident triangles give exactly
the successive edges of this cycle, including the last-to-first edge.
Thus every vertex link in the surface complex \(K\) is a six-cycle.
This is a local link in \(K\), distinct from the global links considered
next.

\emph{All global vertex links.}
Since \(z\) is a greatest element,
\[
 \Delta P=z*\Delta(P\setminus\{z\}).
\]
For every \(x\ne z\), the upper interval \(P_{>x}\) has greatest
element \(z\). In~\eqref{signed-diamonds:link-splitting} its upper
factor is consequently a nonempty cone with apex \(z\), so the whole
link is also such a cone. This includes minimal \(x\), whose lower
factor has no vertices. For \(x=z\), the link is exactly
\(\Delta(P_{<z})\), the subdivided torus, and is connected. These
arguments cover all fifty-five vertices of \(\Delta P\).

\emph{The nonspherical obstruction.}
The top lower boundary has Euler characteristic
\[
 9-27+18=0.
\]
Its rational homology can be computed directly from the displayed
boundaries. The image of the edge boundary map consists of all
zero-sum vertex chains: any difference of two vertices is a sum of
edge differences along a grid path. Hence that boundary map has
rank eight.

For a two-chain \(\sum_f a_f f\), each edge coefficient in its
boundary is the difference of the coefficients of its two incident
triangles, by the table above. Thus it is a cycle precisely when the
coefficients agree across every adjacent triangle pair. The triangle
adjacency graph is connected: \(A_p\) is adjacent to \(C_p\),
\(C_p\) is adjacent to \(A_{p-u}\), and \(A_p\) is adjacent to
\(C_{p-v}\), which is adjacent to \(A_{p-v}\). These moves reach
all indices modulo three and both triangle types. The two-cycle space
is therefore the one-dimensional space of constant-coefficient sums.
The triangle boundary map has rank seventeen. Since \(K\) has no
three-simplices, its rational Betti numbers are consequently
\[
 9-8=1,\qquad 27-8-17=2,\qquad 18-17=1.
\]

If \(P\) were a regular CW face poset, the rank statement in
Proposition~\ref{q14cells:prop:signed-recognition} would force its top
cell to have dimension three. Its proper lower order complex would be
a two-sphere. Instead it is a subdivided torus, with the computed Euler
characteristic zero and first rational Betti number two. A two-sphere
has Euler characteristic two and first Betti number zero. This
contradiction proves the claimed failure of regular CW realization.
\end{proof}

\subsection{Comparison with the construction}
\label{signed-diamonds:source-comparison}

The fifty-five-cell witness is the construction of \cite[Counterexample~8.3]{AteliersSetAtlases2026}. The following maps identify the objects
and signs exactly.

The source uses the same coordinate vertices and the same two triangles
per square. For an integer vertex labeling, the bijection is
\[
 \phi(i,j)=3i+j,\qquad
 \phi^{-1}(n)=\bigl(\lfloor n/3\rfloor,n\bmod3\bigr),
 \quad 0\leq i,j\leq2.
\]
Extend it facewise and send the formal top to the formal top.
It preserves and reflects every inclusion. Its inverse is the
facewise extension of the displayed inverse vertex map. Thus the lower
ideals, order complexes and all global links correspond without
changing their domains.

The source uses increasing vertex order for the reference orientations
of edges and triangles. Let \(\lambda_c\in\{1,-1\}\) be the sign of
our displayed orientation relative to that reference orientation.
It is the endpoint-ordering sign for an edge and the permutation parity
of the displayed vertex triple for a triangle. Put \(\lambda_c=1\)
for vertices and for the formal top. If \(\epsilon_{\mathrm{inc}}\)
denotes the source coefficient in this increasing-order basis, then
the boundary formulas give
\begin{equation}
 \epsilon(x,y)
  =\lambda_x\lambda_y\,
    \epsilon_{\mathrm{inc}}\bigl(\phi(x),\phi(y)\bigr).
 \label{signed-diamonds:sign-comparison}
\end{equation}
In particular, our all-positive top coefficients become the signs of
the globally oriented triangles in the increasing-order basis, exactly
as in the source.

On the oriented doubles the isomorphism and its inverse are
\[
 (c,s)\longmapsto\bigl(\phi(c),s\lambda_c\bigr),\qquad
 \bigl(\phi(c),t\bigr)\longmapsto(c,t\lambda_c).
\]
They commute with reversal, and
\[
 st\epsilon(x,y)
 =(s\lambda_x)(t\lambda_y)
   \epsilon_{\mathrm{inc}}\bigl(\phi(x),\phi(y)\bigr)
\]
proves that they preserve and reflect the exact signed cover relation.
The boundary matrices are related by these diagonal signed basis
changes, so the homology calculations are transported as well.
An independent construction uses this same
increasing-order convention; the same maps compare it to the displayed
construction.

The boundary qualification is the one of \cite[Proposition~9.1]{AteliersSetAtlases2026}: it does not assert that a regular edge has connected boundary. The argument here preserves that
exception and the distinction between local links in the surface,
lower cell boundaries, and vertex links in the whole order complex.

\subsection{Finite controls and the spherical condition}
\label{signed-diamonds:finite-controls}

A definition-based program constructs the simplex faces, strict comparisons and every cover
coefficient from~\eqref{signed-diamonds:triangles} and
\eqref{signed-diamonds:boundaries}. Its exhaustive control verifies the
eighty-one genuine and twenty-seven additional augmented diamonds,
the nineteen lower boundaries in dimensions at least two, the nine
local six-cycles and all fifty-five global vertex links. Exact rational
row reduction gives boundary ranks eight and seventeen. The complete
rank argument above supplies the proof independently of that program.

A separate program uses increasing vertex
order and computes the same boundary ranks over \(\mathbb F_2\).
It also checks the positive control obtained by replacing \(K\) with
the boundary of a tetrahedron and adjoining a top. This is the face
poset of a closed three-simplex, with counts \((4,6,4,1)\), top-boundary
Euler characteristic two and Betti numbers \((1,0,1)\). Its signed
diamonds, connected positive-dimensional boundaries and connected
global vertex links pass as well. The distinction between the two
models is the spherical lower boundary required by
Proposition~\ref{q14cells:prop:signed-recognition}.

These are finite controls of the specified models. They do not replace
the written incidence and link proofs.

\section{A disconnected global link in a regular cell complex}
\label{sec:global-links}

Connectedness tests concern different parts of a face poset.  In
\ref{signed-diamonds:torus}, the lower boundary of the top element is a
torus, although all global vertex links are connected and the signed
diamonds hold.  The following regular complex has spherical cell
boundaries and a disconnected global vertex link.

\paragraph{Method.}
We use explicit simplex characteristic maps and the decomposition of a
vertex link into its lower and upper chains.  Bj\"orner's recognition
criterion uses spherical lower intervals
\cite[Definition~2.1, p.~8; Proposition~3.1, p.~11]{Q14CellsBjorner1984}.
His face poset includes a formal least element.  We use the poset \(P\)
of nonempty cells; adjoining \(\hat0\) gives his convention, and
\((\hat0,\sigma)=P_{<\sigma}\).  The barycentric complex is
\(\Delta(P)=\Delta((P\cup\{\hat0\})\setminus\{\hat0\})\).
We prove regularity below by actual characteristic maps.

\begin{counterexample}[A disconnected positive-dimensional global link]
\label{global-links:disconnected}
Let \(K\) be the simplicial complex with facets
\(\{v,a,b\}\) and \(\{v,c,d\}\), and let \(P\) be its nonempty face
poset.  Then \(K\) is a connected, contractible, pure two-dimensional
regular CW complex with five vertices, six edges and two triangles.
Every cell \(\sigma\) has
\[
 |\Delta(P_{<\sigma})|\cong S^{\dim\sigma-1},
\]
with the empty realization interpreted as \(S^{-1}\).
The incidence signs may be chosen so that the two products around
every rank-two diamond are opposite and every edge has opposite
endpoint signs.  Nevertheless
\[
 \operatorname{Lk}_{\Delta(P)}(v)
\]
is the disjoint union of two paths, each with two edges.  This global
link has dimension one and
\[
 \widetilde H_0\bigl(\operatorname{Lk}_{\Delta(P)}(v);\mathbb Z\bigr)
 \cong\mathbb Z.
\]
Consequently connectedness of positive-dimensional global links is not
necessary for a poset to be a regular CW face poset.
\end{counterexample}
\sourcecredit{Bj\"orner supplies the regular-cell lower-sphere criterion, \citet[Definition~2.1 and Proposition~3.1]{Q14CellsBjorner1984}. The disconnected-global-link witness is the example identified in the proof.}

\begin{proof}\label{proof:global-links:disconnected}
We realize the vertices as
\[
 v=0,\qquad a=e_1,\quad b=e_2,\quad c=e_3,\quad d=e_4
 \quad\text{in }\mathbb R^4,
\]
and take the two closed triangles
\[
 T_1=\operatorname{conv}(v,a,b),\qquad
 T_2=\operatorname{conv}(v,c,d).
\]
Their affine spans intersect only at \(v\), so
\(T_1\cap T_2=\{v\}\).  All their nonempty face interiors are cells.
Writing an edge or triangle by its vertices, the complete list is
\[
 \begin{array}{c|l}
 \text{dimension}&\text{cells}\\ \hline
 0&v,a,b,c,d\\
 1&va,vb,ab,vc,vd,cd\\
 2&vab,vcd.
 \end{array}
\]
The closures of any two cells meet in a common face or in the empty
set.  Inclusion of these thirteen nonempty vertex sets is exactly the
face order \(P\).

\paragraph{Regular characteristic maps.}
For either triangle, use barycentric coordinates
\[
 t_0+t_1+t_2=1,\qquad t_i\ge0,
\]
and put \(z=(1/3,1/3,1/3)\).  On the unit circle in
\(\sum_i u_i=0\), define
\[
 R(u)=\frac1{3\max_i(-u_i)}.
\]
A nonzero vector of coordinate sum zero has a negative coordinate,
so the denominator is positive.  The function is continuous and is
bounded above and away from zero.  The map
\[
 ru\longmapsto z+rR(u)u\qquad(0\le r\le1)
\]
sends the closed disk homeomorphically to the triangle.  Away from the
center its inverse sends \(z+tu\) to \((t/R(u))u\), and the bounds on
\(R\) give continuity at the center for both maps.  The boundary circle
maps exactly to the union of the three proper edges.  Composing with
the affine embedding gives the desired characteristic map.  For an
edge we use its affine interval parametrization, and for a vertex the
map from a one-point disk.

These maps attach the cells dimension by dimension and embed every
closed disk.  The subspace topology of \(K=T_1\cup T_2\) is the CW weak
topology: if a subset meets every closed cell in a closed set, it is
a finite union of subsets closed in \(K\), and hence is closed.
Thus this is a regular CW complex with face poset \(P\).  It is pure
of dimension two.  The homotopy
\[
 K\times[0,1]\longrightarrow K,\qquad(x,t)\longmapsto(1-t)x
\]
is well defined on each triangle and agrees on their intersection;
it contracts \(K\) to \(v\).  In particular the ambient complex is
connected.

\paragraph{Incidence signs and lower boundaries.}
Order the vertices as \(v<a<b<c<d\), and orient every simplex by its
increasing vertex list.  Deleting the vertex in position \(i\), starting
at zero, has incidence coefficient \((-1)^i\).  In particular
\[
 \begin{split}
 \partial[v,a,b]&=[a,b]-[v,b]+[v,a],\\
 \partial[v,c,d]&=[c,d]-[v,d]+[v,c],\\
 \partial[x,y]&=[y]-[x]\qquad(x<y).
 \end{split}
\]
The last formula gives opposite endpoint signs.  In a rank-two interval
there are exactly two intermediate edges.  If the two removed positions
are \(i<j\), the products are \((-1)^{i+j-1}\) and
\((-1)^{i+j}\), hence are opposite.  This also proves
\(\partial^2=0\) in the two displayed triangle boundaries.

For explicit oriented generators, set
\[
 M=P\times\{1,-1\},\qquad
 \iota(\sigma,\epsilon)=(\sigma,-\epsilon).
\]
For a cover \(\tau\lessdot\sigma\), put
\[
 (\tau,\eta)\ I\ (\sigma,\epsilon)
 \quad\Longleftrightarrow\quad
 \eta=\epsilon[\sigma:\tau].
\]
Every upper orientation has exactly one incident lower orientation,
and simultaneous reversal preserves the relation.  The orbit poset
is \(P\), and \(+1\) is the distinguished orientation at every vertex.

Below a vertex the strict lower interval is empty.  Below an edge it
consists of its two incomparable endpoints.  Below a triangle it has
three vertices and three edges, and its order complex is a six-cycle.
For \(vab\), the cyclic list is
\[
 v<va>a<ab>b<vb>v.
\]
Replacing \(a,b\) by \(c,d\) gives the other cycle.  The lower-boundary
realizations are therefore \(S^{-1}\), \(S^0\) and \(S^1\), respectively.
In particular every cell of dimension at least two has a connected
boundary.  Empty boundaries in dimension zero and the two-point
boundaries in dimension one have their required regular-cell types.

\paragraph{The global link.}
A chain which can be enlarged by a given \(x\in P\) splits uniquely
into its members below \(x\) and its members above \(x\).  Consequently
\[
 \operatorname{Lk}_{\Delta(P)}(x)
   =\Delta(P_{<x})*\Delta(P_{>x}).
\]
At the minimal element \(v\), the first factor is the empty complex,
which is the identity for the simplicial join.  Hence the link is
\(\Delta(P_{>v})\).  Its upper poset is
\[
 P_{>v}=\{va,vb,vab\}\ \amalg\ \{vc,vd,vcd\},
\]
with precisely the four strict relations
\[
 va<vab,\quad vb<vab,\qquad vc<vcd,\quad vd<vcd.
\]
The order complex is the disjoint union of two paths of length two.
It has six vertices, four edges and no higher simplex.  Each path is
contractible, and the two paths have disjoint vertex sets and no
connecting edge.  Thus its dimension is one, its zeroth integral
homology is \(\mathbb Z^2\), its reduced zeroth homology is
\(\mathbb Z\), and all positive-degree homology groups vanish.

For the original simplicial complex, the link of the geometric vertex
is instead written
\[
 \operatorname{Lk}_K(v)=ab\ \amalg\ cd.
\]
These are two disjoint closed edges.  The precise comparison with the
order link is the poset isomorphism
\[
 P_{>v}\longrightarrow
 \{\text{nonempty faces of }\operatorname{Lk}_K(v)\},
 \qquad \sigma\longmapsto\sigma\setminus\{v\},
\]
whose inverse is \(\tau\mapsto\tau\cup\{v\}\).
Thus the global order link is the barycentric subdivision of the
geometric link, and both are positive-dimensional and disconnected.
The failure occurs in neither an empty link nor a disconnected ambient
complex.
\end{proof}

\paragraph{The finite comparisons.}
Deleting the second triangle leaves a regular complex for which the
link at \(v\) is one path of length two.  Alternatively, adjoining the
triangle \(vac\) adds the edge \(ac\) to the geometric link and changes
it to the connected path \(b,a,c,d\).  In the upper face poset this
adds the connecting two-edge path \(va<vac>vc\).  These comparisons
change the global link while preserving regularity of every cell.

\paragraph{Comparison.} Two triangles meeting only at a vertex are also the example of \cite[\S10]{AteliersSetAtlases2026}.

The facet notation \(\{a',b',c'\},\{a',d',e'\}\) gives a second
labeling of this construction.  The bijection
\[
 (a',b',c',d',e')\longmapsto(v,a,b,c,d)
\]
and its coordinate inverse again identify every closed face, cover,
orientation and global-link component.  Thus these forms of the example
have identical face-poset and link data.  The explicit characteristic
maps and the distinction between the empty-face convention, lower cell
boundaries and global links give the complete regularity and scope
checks for the source assertion.
\space
\endgroup
\space
\chapter{Oriented graphs and two-dimensional maquettes}
\label{chap:oriented-lowdimensional}

\begingroup
\section*{Abstract}
We reconstruct oriented maquettes in dimensions zero and one as graphs
with oriented edges, free reversal and an origin map. In dimension two,
the edges incident to a selected cell orientation form permutation
orbits: finite directed cycles or two-sided infinite paths. We distinguish
these edge-incident vertices from all lower vertices, since interval
codimension and ambient dimension difference need not agree. An explicit
extra vertex shows why that distinction matters. With finite faces per
cell, connected two-cell boundaries, no loops and no use of both
orientations of one edge in a boundary give exactly the regular class.
Two vertices, one edge and one two-cell show that excluding loops alone
is insufficient. We also prove that the source-only sign reading of
Magor~2(b) permits only graphs made of loops, whereas the matched-sign
reading imposes no extra condition for identity refinement.

\noindent\textit{Methods: signed incidences, permutation orbits and explicit cell attachments.}

The three assertions are also in \cite[\S8.1, Propositions~8.1 and~8.2]{AteliersSetAtlases2026}; we give complete proofs and make the codimension and regularity qualifications explicit.

\section{The corrected conventions and their source boundaries}

Let \(M\) be a set with a fixed-point-free involution
\(x\mapsto\bar x\), and let \(q:M\to P\) be its orbit map.
The relation \(\triangleleft\) is immediate oriented incidence.
Its transitive closure \(<\) is strict and satisfies the descending-chain
condition. Simultaneous reversal preserves immediate incidence.
The generated orbit relation is also a strict partial order. Indeed,
a finite orbit path can be lifted from either initial orientation,
using simultaneous reversal at each step. An orbit cycle would then
lift from \(x\) to \(x\) or to \(\bar x\). The first is a strict
cycle; in the second case the reversed-sign copy runs from \(\bar x\)
to \(x\), again producing a strict cycle.

We impose the \emph{cover condition}:
\begin{equation}
 x\triangleleft y\quad\Longrightarrow\quad q(x)\lessdot q(y)
 \quad\text{in }P.
 \label{lowdim:cover}
\end{equation}
An arbitrary acyclic generating relation need not satisfy this condition.
We use identity as internal refinement and orbit inequality as primitive
disjointness:
\begin{equation}
 x\mathrel\rho y\iff x=y,
 \qquad x\mathrel\perp y\iff q(x)\ne q(y).
 \label{lowdim:corrected-data}
\end{equation}
This is the explicit correction of the oriented-set inequality in the
maquette description. Ordinary inequality on \(M\) is incompatible
with one-sided reversal invariance and irreflexivity: it gives
\(x\perp\bar x\), hence \(\bar x\perp\bar x\).

Write \(M_0\) for the minimal elements and choose the given positive
half \(M_0^+\), so
\(M_0=M_0^+\sqcup\overline{M_0^+}\). These are Magor~5's conditions.
Dimension means the supremum of finite strict-chain lengths ending
at the element. In the dimension bounds used below that supremum
is an integer. Reversal and the orbit map preserve these dimensions,
since finite orbit chains lift and oriented chains project without
repeating an orbit.

For an oriented one-cell \(e\), Magor~6(b) requires exactly one
\(v^+\in M_0^+\) with \(v^+\triangleleft e\). The corrected
subject reading of Magor~6(a) is
\begin{equation}
 \begin{split}
 z<x,\quad c(z,x)=2\quad\Longrightarrow\quad&
 \#\{e:z\triangleleft e\triangleleft x\}=1,\\
 &\{e:\bar z\triangleleft e\triangleleft x\}\ne\varnothing.
 \end{split}
 \label{lowdim:diamond}
\end{equation}
The second intermediate becomes unique when the same clause is applied
to \(\bar z<x\).

The source is \cite[cote~156-8, scans~4 and 6]{GrothCote156-8}.
On p.~4 the equal-codimension condition for minimal elements is deleted.
The surviving descending-chain condition does not itself imply a finite
height bound, as Counterexample~\ref{lowdim:dcc-height} shows. Nor does the cover condition imply a
unit increase in dimension. We therefore distinguish
\[
 c_{\mathrm{int}}(z,x)=\text{maximum strict-chain length from }z\text{ to }x,
 \qquad
 c_{\mathrm{dim}}(z,x)=\dim x-\dim z,
\]
whenever these numbers are finite. Both equal two on a vertex--edge--two-cell
chain in dimension at most two. They can differ on a directly covered
vertex below a two-cell.

There are further literal reading choices. In Magor~2(b), the source
has a small epsilon-like or circle-like superscript, without a matching
printed target sign. We treat the source-only sign reading and the
matched-sign correction separately below. We read Magor~\(1'\)(b)
with the same bound variable on both sides; an independent extra variable
in the antecedent, under identity refinement, would force every two
members of \(M\) to agree and hence force \(M=\varnothing\).
For \eqref{lowdim:diamond}, \(z\) is the corrected subject; the first-argument glyph is doubtful and is left as it stands. A literal \(c(x,x)=2\) would have a false antecedent and impose
no diamond condition. An independently quantified first argument
\(y\), unrelated to \(z<x\), would impose a different and stronger
condition. In that reading a minimal cell admitting a two-step chain
would have height two; choosing \(y\) at the bottom of that chain
and \(z\) immediately below the top would demand an intermediate
inside a cover, a contradiction. Thus that reading allows no cells
of dimension at least two. The results that follow name the corrected
subject convention explicitly.

\begin{counterexample}[Descending chains and unbounded height]
\label{lowdim:dcc-height}
The descending-chain condition does not imply that every principal
ideal has finite dimension. In particular, the finite-dimension
parenthesis following Magor~1 on the page is not a consequence
of its surviving descending-chain clause alone.
\end{counterexample}
\sourcecredit{The oriented axioms and qualified low-dimensional claims are Grothendieck's, \citet[cote~156-8, scans~4 and 6]{GrothCote156-8}. }

\begin{proof}\label{proof:lowdim:dcc-height}
Let
\[
 P=\{\top\}\sqcup\{(n,k):n\geq1,\ 1\leq k\leq n\}.
\]
Within the branch indexed by \(n\), order the pairs by their second
coordinate; different branches are incomparable, and every pair
lies below \(\top\). This is a partial order. A strict descending
chain starting at a pair \((n,k)\) remains in that branch and
strictly decreases its positive integer second coordinate, so it
terminates. A chain starting at \(\top\), if nonempty below the
top, first selects some \((n,k)\) and then has the same property.
Thus there is no infinite descending chain. But for every \(n\)
there is the chain
\[
 (n,1)<(n,2)<\cdots<(n,n)<\top,
\]
of length \(n\). The principal ideal at \(\top\) therefore has
unbounded finite-chain length. Each individual branch is finite;
its unbounded choice at the top is exactly what the descending-chain
condition leaves uncontrolled.
\end{proof}

\section{The two lifting conventions}

\begin{proposition}[The source sign and the target sign]
\label{lowdim:lifting}
Assume \eqref{lowdim:corrected-data}, the preceding incidence and
positive-vertex axioms, and \eqref{lowdim:diamond} with its corrected
subject. If Magor~2(b) allows either sign in its source but concludes
in the unsigned target, then precisely graphs consisting of loops
and isolated vertices are possible. There are no cells of dimension
at least two. If source and target receive the same sign, or if the
source superscript is absent, Magor~2(b) is automatic for identity
refinement.
\end{proposition}
\sourcecredit{The oriented axioms and qualified low-dimensional claims are Grothendieck's, \citet[cote~156-8, scans~4 and 6]{GrothCote156-8}. }

\begin{proof}\label{proof:lowdim:lifting}
With identity refinement, the source-only sign reading says
\[
 u\triangleleft\bar x\quad\Longrightarrow\quad u\triangleleft x.
\]
Apply it again at \(\bar x\), and use simultaneous reversal.
Every incidence between two orbits then contains all four pairs of
orientations. In particular an oriented edge and its reverse have
the same positive predecessor. By Magor~6(b), they have the same
origin; the underlying edge is a loop.

Suppose a two-step immediate chain exists. The descending-chain
condition lets us choose a minimal upper element \(x\) admitting
such a chain. Every strict predecessor of \(x\) has height at most
one. Hence \(x\) has height exactly two, and a chain
\(z\triangleleft e\triangleleft x\) has \(z\) minimal.
Its codimension is two under either convention above. The four sign
lifts give both \(e\) and \(\bar e\) as intermediates between the
same \(z\) and \(x\), contradicting uniqueness in
\eqref{lowdim:diamond}. This argument uses a minimal such cell,
not an unjustified longest chain in an arbitrary well-founded poset.

Conversely, for any graph made of loops and isolated vertices, put
both signs of each loop's vertex immediately below both orientations
of that edge. Use no other incidences. The order has height at most
one, the cover and reversal conditions hold, and Magor~6(b) selects
the unique positive endpoint. The two-step condition is vacuous.
Identity refinement gives Magor~2(a) and Magor~3, and distinct
incident orbits give Magor~4. The source-only sign lifting holds
by construction. The empty graph is included.

For matched signs, \(x\rho y\) implies \(x=y\), so an assumed
\(u\triangleleft x^\epsilon\) is already the required
\(u\triangleleft y^\epsilon\); choose the lifted predecessor to
be \(u\). The unsigned-source reading has the same argument.
\end{proof}

\section{Graphs and the permutation of boundary vertices}

The graph convention used here is Serre's: an arbitrary vertex set,
an arbitrary oriented-edge set, a free edge reversal, and an origin
map; the terminus of an edge is the origin of its reverse
\cite[Chapter~I, \S2.1, Definition~1, p.~22]{C6LowSerre1977}.
The manuscript already identifies the dimension-at-most-one
objects with graphs. Michel Hua recognized this as Serre's convention and made the observation
on signed boundaries; the proofs below are given in full.

For the rest of the chapter use the matched-sign or unsigned-source
lifting convention, so arbitrary graph edges are permitted.

\begin{theorem}[Graph reconstruction and boundary cycles]
\label{lowdim:dictionary}
In dimension at most one, the corrected oriented maquettes are exactly
Serre graphs \((V,E,\bar{\phantom e},s)\), with no finiteness assumption.
For an oriented two-cell \(x\) in a maquette of dimension at most two,
put
\[
 E_x=\{e:e\text{ is an oriented one-cell and }e\triangleleft x\},
 \qquad
 V_x=\{s(e),s(\bar e):e\in E_x\}.
\]
Every vertex in \(V_x\) is the origin of exactly one edge in \(E_x\)
and the terminus of exactly one. The resulting directed graph is a
disjoint union of finite directed cycles and two-sided infinite
directed paths. If each cell has finitely many faces, only finite
cycles occur. These assertions hold for both codimension conventions.
Here \(V_x\) means vertices incident to a boundary edge; identifying
it with every proper vertex requires the additional qualification
proved below.
\end{theorem}
\sourcecredit{\citet[Chapter~I, \S2.1, Definition~1, p.~22]{C6LowSerre1977}.}

\begin{proof}\label{proof:lowdim:dictionary}
In dimension at most one take \(V=M_0^+\) and \(E=M_1\). Define
\(s(e)\) to be the unique positive predecessor supplied by
Magor~6(b), and put \(t(e)=s(\bar e)\). A negative predecessor
\(w^-\triangleleft e\) reverses to
\(w^+\triangleleft\bar e\), so \(w^+=t(e)\). Conversely,
\(t(e)^-\triangleleft e\) by simultaneous reversal. Thus the
entire immediate-face set of \(e\) is
\[
 \{s(e)^+,t(e)^-\}.
\]
These are distinct oriented vertices even when their underlying
vertex is the same. That case is a loop. Different edge orbits can
share their endpoints, so parallel edges are also allowed.

Conversely, from graph data form
\[
 M=(V\times\{+,-\})\sqcup E,
 \qquad M_0^+=V\times\{+\},
\]
with reversal on the second factor and the given free reversal on
\(E\). Impose exactly \(s(e)^+\triangleleft e\) and
\(s(\bar e)^-\triangleleft e\). Chains have length at most one,
all quotient incidences are covers, and reversal preserves them.
The unique-positive-predecessor axiom holds by construction; the
diamond axiom is vacuous. Identity refinement and orbit disjointness
satisfy all the remaining corrected clauses as in
Proposition~\ref{lowdim:lifting}. The inverse identification sends
a positive minimal element to its positive copy, its reverse to
its negative copy, and an oriented edge to itself. It preserves
and recovers every incidence and both endpoint maps. This includes
arbitrary cardinalities, isolated vertices and the empty graph.

Now fix an oriented two-cell \(x\). For \(v\in V_x\), at least
one of \(v^+,v^-\) lies on a two-step chain to \(x\). Its
codimension is two under either convention. Applying
\eqref{lowdim:diamond} first to that sign, and then to the opposite
sign whose existence it gives, proves that exactly one boundary
edge starts at \(v\) and exactly one ends there.
Let \(e_v\) be the outgoing edge and put \(T(v)=t(e_v)\).
The unique incoming edge gives the inverse of \(T\), so
\(T:V_x\to V_x\) is a permutation.

If \(T^n(v)=v\) for some positive integer, the least such \(n\)
gives a cycle of \(n\) distinct vertices. Otherwise all
\(T^k(v)\), \(k\in\mathbb Z\), are distinct and provide the
required bijection from \(\mathbb Z\) to a two-sided path.
A finite undirected edge path is a word in \(T,T^{-1}\), so the
connected components are exactly these orbits. This proves the
classification, including the absence of one-sided infinite paths.
There may be arbitrarily many components; no global countability
is asserted. Reversal gives \(E_{\bar x}=\{\bar e:e\in E_x\}\).
When the cell has finitely many faces, \(E_x\) is finite and
no infinite orbit is possible.
\end{proof}

\paragraph{The converse in dimension two.}
Start from a graph, a free set of two-cell orientations, and for each
selected orientation a nonempty edge subset with exactly one incoming
and one outgoing edge at every endpoint. Give the opposite orientation
the reversed edge subset. Add precisely those edge--cell incidences.
The resulting graded maquette satisfies \eqref{lowdim:diamond}:
the two specified signed intermediates at a vertex are respectively
its outgoing and incoming edges. All other axioms have already been
checked in the graph construction, or are vacuous by dimension.
This recovers every incidence when there are no directly covered
vertex faces. Under interval codimension, the full data may also
include oriented vertices covered directly by a two-cell, with their
simultaneous reversals. Their underlying vertices must be disjoint
from its edge endpoints by the cover condition. No diamond condition
constrains these length-one intervals. Adding that extra data
recovers the remaining incidences as well.

\begin{counterexample}[A lower vertex outside every boundary edge]
\label{lowdim:direct-vertex}
Under interval codimension, the corrected axioms and the cover
condition do not force every proper vertex of a two-cell to belong
to \(V_x\).
\end{counterexample}
\sourcecredit{The oriented axioms and qualified low-dimensional claims are Grothendieck's, \citet[cote~156-8, scans~4 and 6]{GrothCote156-8}. }

\begin{proof}\label{proof:lowdim:direct-vertex}
Take vertices \(u,v\) and two distinct underlying edges between
them. Choose orientations \(a:u\to v\), \(b:v\to u\), and put
\(E_x=\{a,b\}\). This is a regular digon boundary. Add a new
vertex \(w\), impose \(w^+\triangleleft x\) and
\(w^-\triangleleft\bar x\), and impose no incidence between
\(w\) and an edge. The new orbit incidences are covers; all old
diamonds are unchanged; each new oriented interval has length one.
Thus the interval-codimension axioms still hold. The strict lower
order complex of \(q(x)\) is a circle disjoint from one point.
The edge-incident permutation assertion remains true on \(\{u,v\}\),
but the additional lower vertex \(w\) is on no edge.

For dimension-difference codimension, \(\dim x-\dim w=2\),
so \eqref{lowdim:diamond} would require an intermediate edge and
fails. More generally, under that convention every proper vertex
of a two-cell must have such an intermediate. Connectedness of the
whole proper-face boundary also eliminates the extra vertices under
the interval convention: each is an isolated component, whereas a
two-dimensional cell has a nonempty edge boundary.
\end{proof}

The C04 theorem describes the oriented edges and their
incident vertices. Its written proof then applies the diamond axiom
to ``each vertex below'' the cell. The example identifies the gap
in that stronger sentence under interval codimension. Theorem~\ref{lowdim:dictionary}
proves the edge-incident assertion with its set \(V_x\) explicit;
Counterexample~\ref{lowdim:direct-vertex} records exactly what cannot
be inferred about all lower vertices.

\paragraph{An infinite boundary.}
Let the vertices be \(\mathbb Z\), with \(e_n:n\to n+1\) and their
reversals. Put every \(e_n\) below one two-cell orientation, and
every \(\bar e_n\) below its reverse. Every vertex has one outgoing
and one incoming edge, and every strict incidence chain has length
at most two. The boundary is a two-sided infinite path. Its realization
is a line, so finite height alone does not give a finite cell closure
or a boundary circle.

\section{The exact regular class}

Regularity concerns the orbit poset with these specified cells and
dimensions. Connected boundaries are required only for cells of
dimension at least two: a zero-cell has empty boundary, and a regular
one-cell has the disconnected boundary \(S^0\).

\begin{counterexample}[Connected boundary and no loops are insufficient]
\label{lowdim:double-edge-boundary}
There is a finite corrected oriented maquette of dimension two with
connected two-cell boundary and no loop, whose orbit poset is not
the face poset of a regular CW complex.
\end{counterexample}
\sourcecredit{The oriented axioms and qualified low-dimensional claims are Grothendieck's, \citet[cote~156-8, scans~4 and 6]{GrothCote156-8}. }

\begin{proof}\label{proof:lowdim:double-edge-boundary}
Let \(V=\{u,v\}\), \(E=\{e,\bar e\}\), with
\(s(e)=u\), \(s(\bar e)=v\), and add \(x,\bar x\) with
\(E_x=E_{\bar x}=\{e,\bar e\}\). The vertex incidences are
\[
 u^+\triangleleft e,\quad v^-\triangleleft e,
 \qquad v^+\triangleleft\bar e,\quad u^-\triangleleft\bar e.
\]
Both oriented edges are incident to both orientations of the
new cell. Each sign of each vertex has exactly one two-step
intermediate to each cell orientation, and so does its opposite
sign. All corrected axioms therefore hold, under either
codimension convention. There are eight oriented elements and
four underlying cells.

The boundary poset of the two-cell consists of two vertices below
one underlying edge. Its order complex is a path of two edges,
hence an interval. It is connected, and the underlying edge has
distinct endpoints, but an interval is not the boundary circle
of a regular two-cell. This proves the counterexample assertion;
the weaker regularity criterion is the assertion it refutes.
\end{proof}

\begin{theorem}[Regularity in dimensions at most two]
\label{lowdim:regularity}
Assume the corrected conventions, dimension at most two, and
finitely many faces for each cell. The maquette is realized by
an oriented regular CW complex with its specified orbit face
poset if and only if:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every underlying edge has distinct endpoints;
\item the proper-face boundary of every two-cell is connected;
\item no selected two-cell orientation contains both orientations
of the same underlying edge.
\end{enumerate}
The total number of cells and the valence of a vertex may be infinite.
The assertion is valid for both codimension conventions above.
\end{theorem}
\sourcecredit{\citet[Chapter~I, \S2.1, Definition~1, p.~22]{C6LowSerre1977}.}

\begin{proof}\label{proof:lowdim:regularity}
A regular one-cell is a closed interval with two distinct boundary
vertices, so condition (i) is necessary. A regular two-cell has
boundary \(S^1\), giving (ii). Suppose its selected boundary
contains both \(e\) and \(\bar e\), with distinct endpoints
\(u,v\). The unique-incoming and unique-outgoing conditions at
\(u,v\) are exhausted by these two edges. They form a whole
permutation component. After taking orientation orbits, this
component is the single edge with endpoints \(u,v\), as in
Counterexample~\ref{lowdim:double-edge-boundary}. Distinct
permutation components have disjoint vertex sets, so this is
also a whole component of the underlying proper-face boundary.
Connectedness would make the entire boundary that interval,
contradicting its being a circle. Thus (iii) is necessary.

Conversely, assume (i)--(iii). The edge-incident part of each
boundary is a finite union of directed cycles. Under interval
codimension, any extra directly covered vertex is an isolated
proper-face component. Condition (ii) excludes it, since a two-cell
has at least one incident edge. No different directed components
can share an underlying vertex: that would violate the unique
incoming and outgoing conditions at that vertex. Taking edge
orbits cannot join different components, because identifying an
edge identifies its endpoints as well. Hence (ii) leaves one
finite directed cycle.

By (iii), its edge orbits are all distinct. Its vertices are
already distinct along the permutation cycle. Condition (i)
excludes a cycle of length one. A cycle of length two consists
of two distinct parallel underlying edges and is a valid digon.
Consequently the boundary is a finite embedded polygonal circle
in the underlying graph, including this digon case.

Construct the realizing space explicitly. Put one point at each
underlying vertex and one closed interval at each underlying edge,
attaching the two endpoints to its distinct vertices. For each
underlying two-cell attach a closed disk by a homeomorphism of its
boundary onto the finite cycle just obtained. Use new, disjoint
interiors for the disks and the CW weak topology on the union.
The attaching circles are embedded. Each characteristic disk is
therefore injective on its closure, which is a closed two-ball;
the zero- and one-cells are already regular. Each cell closure
contains exactly its specified finite set of faces. This gives
a regular CW complex with the required orbit poset. To recover the
signs explicitly, give each vertex its positive generator and
realize the generator \(e\) by orienting its interval from
\(t(e)\) to \(s(e)\). Then
\[
 \partial e=[s(e)]-[t(e)],
\]
so the positive incident vertex is exactly \(s(e)\), as required
by our graph convention. Orient the disk \(x\) so that its boundary
runs opposite to the selected directed graph cycle. Each traversed
edge then has its chosen geometric orientation, giving
\[
 \partial x=\sum_{e\in E_x}e.
\]
Thus its positive edge incidences are exactly \(E_x\). Reversing
the disk gives \(-\partial x=\sum_{e\in E_x}\bar e\), and
reversing an edge interchanges its positive and negative endpoints.
These formulas recover all oriented incidences, not only the orbit
face poset.
No finite bound on the number of cells is needed. The construction
also covers graphs without two-cells and the empty complex.
\end{proof}

The infinite path example has a connected boundary, no loop and
no repeated underlying edge, but its boundary is not a compact
circle. It shows why the finite-face condition in
Theorem~\ref{lowdim:regularity} must be retained.

\paragraph{Finite controls.}
A definition-based program checks the oriented strict order, quotient covers, reversal, identity
carriers, both sign-lifting clauses, positive vertices and every
signed diamond. It checks eight named models, including the empty
case, a loop and a nonloop graph, a regular digon and triangle,
the eight-element counterexample, and the direct-vertex boundary.
The direct-vertex example passes interval codimension and fails
exactly the required dimension-difference diamond. The program
also examines all 255 nonempty oriented-edge subsets on two
vertices with two parallel edges and two loops. Twelve satisfy
the corrected axioms; their one-in/one-out condition is checked
independently, and exactly two have a regular two-cell boundary.
The counterexample's boundary order complex has first homology
rank zero; the regular digon and triangle have rank one. These
are finite controls of the displayed models; the arbitrary-set
and infinite-path assertions follow from the proofs above.

\begin{correction}[Descending chains do not imply finite principal height]
\label{corr:descending-chains-do-not-imply-finite-principal-height}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-8, scan~4, the surviving Magor~1 clause and its parenthesis \cite[cote~156-8, scan~4]{GrothCote156-8}.
}

\findingfield{What the source states}{
At scan~4 of cote~156-8, the surviving Magor~1 clause requires
the descending-chain condition. A subsequent parenthesis asserts finite
dimension as a consequence; the condition that all minimal elements have
the same codimension has been deleted \cite[cote~156-8]{GrothCote156-8}.
The parenthetical implication does not follow from the surviving clause.
}

\findingfield{Kind}{
Failed consequence of a primary axiom.
}

\findingfield{Evidence}{
Counterexample~\ref{lowdim:dcc-height} takes one top element above disjoint
finite chains of lengths tending to infinity. A descending chain chooses
one branch and must terminate there, while chains ending at the top have
unbounded finite lengths. Its complete displayed order and proof separate
these two assertions.
}

\findingfield{Repair}{
Finite principal height may be imposed as an
additional hypothesis; finite principal ideals imply it as well. The
explicit dimension-at-most-two hypotheses in
Theorems~\ref{lowdim:dictionary} and~\ref{lowdim:regularity} remain valid.
The proof of Proposition~\ref{lowdim:lifting} instead uses a minimal
upper cell admitting two steps, and does not rely on the failed implication.
}

\end{correction}
\sourcecredit{\citet[cote~156-8, scan~4]{GrothCote156-8}.}

\endgroup
\space
\chapter{Posets, flags and connected boundaries}
\label{chap:poset-boundaries}

\begingroup
\section*{Abstract}
For an arbitrary poset, finite comparability paths determine the connected
components of both Alexandrov topologies and of the weak realization of
its order complex. We give the complete proof without a finiteness
assumption and show precisely when cover relations may replace
comparability. An empty proper-face interval distinguishes two readings
of the predecessor's three-clause formulation: its graph clause
does not state the nonemptiness required by the other two clauses. The explicit
criterion gives the exact incidence condition for nonempty connected
boundary models. We distinguish that condition from the spherical
boundaries of actual regular cells. The final sections distinguish two
flag constructions and the hypotheses needed to recover incidence data.

\noindent\textit{Methods: clopen components, finite paths, weak simplicial
topology and explicit incidence comparisons.}

The assertion is also \cite[Proposition~9.1]{AteliersSetAtlases2026}. We prove it with the empty case explicit. The graph convention is the universal path condition
in Serre's Definition~3, which does not impose nonemptiness
\cite[Chapter~I, \S2.1, Definitions~1--3, pp.~22,24--25]{C6LowSerre1977}.

\section{Conventions and the empty proper-face interval}
\label{poset-boundary:conventions}

Let \(Q\) be a poset. Its lower Alexandrov topology consists of all lower
sets, and its upper Alexandrov topology consists of all upper sets.
Write \(G(Q)\) for its undirected comparability graph: the vertices are
those of \(Q\), and two distinct vertices are adjacent exactly when they
are comparable. A path is finite, and a path of length zero is allowed.
We call a graph connected when every two of its vertices are joined by
such a path. Thus the empty graph is connected in this convention.
Whenever nonemptiness is required, it will be stated separately.
Topological connectedness likewise means the absence of a separation
into two nonempty open sets; it does not itself require a point.

The order complex \(\Delta(Q)\) has as its simplices the finite nonempty
chains of \(Q\). Its points have finite barycentric support, and its
realization has the weak topology: a subset is closed if and only if its
intersection with every finite closed simplex is closed. In particular,
\[
 |\Delta(Q)|\ne\varnothing\quad\Longleftrightarrow\quad
 Q\ne\varnothing.
\]
An optional abstract empty face contributes no point to the realization.
For \(x\in P\), write \(B_x=P_{<x}\) for the proper-face \emph{poset};
its simplicial boundary model is \(\Delta(B_x)\).

\begin{counterexample}[Nonemptiness must be stated for the graph] \label{poset-boundary:empty} With the graph convention just stated, connectedness of the comparability graph of \(B_x\) is not equivalent to nonempty connectedness of \(B_x\) or of \(|\Delta(B_x)|\), even for a poset with finite principal ideals.
\end{counterexample}
\sourcecredit{\citet[Chapter~I, \S2.1, Definitions~1--3, pp.~22,24--25]{C6LowSerre1977}.}

\begin{proof}\label{proof:poset-boundary:empty}
Take \(P=\{x\}\). Then \(B_x=\varnothing\). Every two vertices of \(G(B_x)\) can be joined by a path, vacuously, so the graph is connected. The empty Alexandrov space is not nonempty, and neither is \(|\Delta(\varnothing)|=\varnothing\).
The sole principal ideal is \(P_{\le x}=\{x\}\), so the finiteness
hypothesis does not remove this example. Every minimal element gives the
same obstruction.
\end{proof}

A convention that defines a connected graph to be nonempty makes the
source's intended equivalence true. The printed theorem does not
say which convention it uses, and Serre's universal wording does not
impose nonemptiness. The counterexample is therefore conditional; it does not show that the original theorem is false.
The statement below makes nonemptiness explicit and is valid under either
terminology. 

\section{Connectivity in arbitrary posets}

\begin{theorem}[Connected proper-face intervals]
\label{poset-boundary:connectivity}
Let \(P\) be any poset, let \(x\in P\), and put \(B_x=P_{<x}\).
The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(B_x\) is nonempty and connected in the lower Alexandrov topology;
\item \(B_x\) is nonempty and connected in the upper Alexandrov topology;
\item \(G(B_x)\) has at least one vertex and every two vertices are
  joined by a finite path;
\item \(|\Delta(B_x)|\) is nonempty and connected;
\item \(|\Delta(B_x)|\) is nonempty and path connected.
\end{enumerate}
More precisely, the finite-path classes of vertices of \(G(B_x)\) are
the connected components for either Alexandrov topology; their realized
order complexes are exactly the connected and path components of
\(|\Delta(B_x)|\).

If \(P_{\le x}\) is finite, the comparability graph in \textup{(iii)} may
be replaced by the undirected Hasse graph on \(B_x\). In particular this
replacement is valid for every \(x\) when every principal ideal of \(P\)
is finite, even if \(P\) itself is infinite.
\end{theorem}
\sourcecredit{\citet[Chapter~I, \S2.1, Definitions~1--3, pp.~22,24--25]{C6LowSerre1977}.}

\begin{proof}\label{proof:poset-boundary:connectivity}
The component argument applies to every poset \(Q\); we then take
\(Q=B_x\).

First consider the lower Alexandrov topology. A subset \(A\subseteq Q\)
is clopen exactly when \(A\) and \(Q\setminus A\) are both lower sets.
This is equivalent to \(A\) being both lower and upper. Indeed, if
\(a\in A\) and \(a\le b\), then \(b\notin A\) would imply
\(a\notin A\) by lower closure of the complement. Conversely, if
\(A\) is upper, its complement is lower. The same characterization is
obtained by reversing the order for the upper Alexandrov topology.

A set is both lower and upper precisely when membership is constant on
comparable pairs, hence on every finite comparability path. It follows
that the clopen sets for either topology are exactly the unions of the
finite-path classes of \(G(Q)\). Two or more classes therefore give a
nontrivial clopen separation. If there is a single class, every clopen
set containing a vertex contains all vertices, so there is no such
separation. The restriction to each class has the same lower or upper
Alexandrov topology as its induced poset. Each class is therefore
connected, and the graph classes are exactly the connected components.
Together with the explicit nonemptiness clause, this proves the
equivalence of \textup{(i)}, \textup{(ii)} and \textup{(iii)}.

Every simplex of \(\Delta(Q)\) has all its vertices in a single graph
class, because its vertices form a chain. For any collection of graph
classes, let \(Y\) be the union of their realized subcomplexes.
For each finite closed simplex \(\sigma\), both \(Y\cap|\sigma|\)
and \((|\Delta(Q)|\setminus Y)\cap|\sigma|\) are either the whole
simplex or the empty set. Both intersections are closed. The weak
topology consequently makes \(Y\) and its complement closed, so \(Y\)
is clopen. In particular, different graph classes cannot be joined
inside one connected component of the realization. This proof works for
arbitrarily many simplices; no local finiteness has been assumed.

Conversely, fix a graph class \(C\). Each point of \(|\Delta(C)|\)
lies in a finite simplex and is joined by a straight segment in that
simplex to one of its vertices. Consecutive vertices of a comparability
path span an edge of the order complex. Its realized segment joins
those vertices. A finite concatenation of these paths therefore joins
any two points of \(|\Delta(C)|\). The simplex inclusions are
continuous by the definition of the weak realization, and finite
concatenation preserves continuity. Thus \(|\Delta(C)|\) is path
connected. The spaces \(|\Delta(C)|\) are exactly the connected and
path components of \(|\Delta(Q)|\). This proves \textup{(iii)} through
\textup{(v)}, including their nonemptiness requirements.

Finally suppose \(P_{\le x}\) is finite. A cover in \(B_x\) is the
same as a cover in \(P\) between its elements: if
\(u<w<v<x\), then \(w\) also lies in \(B_x\). Every Hasse edge is a
comparability edge. For the reverse comparison, take \(u<v\) in
\(B_x\). The interval \([u,v]\) is finite. Choose a chain from \(u\)
to \(v\) with the largest possible number of elements. Each consecutive
pair is a cover, since an intermediate element would extend the chain.
Thus every comparability edge can be replaced by a finite Hasse path.
Replacing the finitely many edges of any comparability path gives a
finite Hasse path. The two graphs have the same vertex-path classes,
which proves the final assertion.
\end{proof}

The proof also gives an equivalent formulation that permits the empty
case throughout: ordinary connectedness of either Alexandrov topology,
the universal graph-path condition, and ordinary connectedness of the
order-complex realization are equivalent. All three are true when
\(Q=\varnothing\). It is mixing that convention with explicit
nonemptiness in only two clauses that causes
Counterexample~\ref{poset-boundary:empty}.

\paragraph{The exact role of cover relations.}
The proof needs only that each comparable pair admit a finite saturated
chain between its endpoints. Finiteness of each closed interval is a
sufficient condition; finiteness of the relevant principal ideal is the
stronger hypothesis used in the source. Without a condition of this
kind, Hasse and comparability paths need not agree.

For a complete infinite example, take \(P=\mathbb Q\) with its usual
order and \(x=0\). The set \(B_x=\mathbb Q_{<0}\) is nonempty and its
comparability graph is complete. Its two Alexandrov topologies and its
weak order-complex realization are connected by the theorem. However,
there is no cover relation: between \(u<v<0\) lies
\((u+v)/2\), still in \(B_x\). The Hasse graph consequently has no
edges, and its distinct vertices \(-2\) and \(-1\) cannot be joined.
This disproves Hasse replacement without the extra interval hypothesis;
it does not affect the arbitrary-poset comparability theorem.

\paragraph{Positive and disconnected checks.}
For \(P=\{a<x\}\), the proper-face poset has one vertex. Both
Alexandrov spaces and its order realization are one point, and the
length-zero path supplies the graph condition. If instead \(a,b<x\)
and \(a,b\) are incomparable, then the proper-face poset and its
realization are two discrete points; both graphs have two components.
These are the smallest nonempty positive and negative cases.

The infinite poset \(\mathbb N\) has finite principal ideals. For
\(x=n\ge1\), its proper-face interval is the finite chain
\(\{0,\ldots,n-1\}\), whose Hasse graph is a path, so every assertion
of the theorem holds. Its minimal element \(0\) still has the empty
proper-face interval. For an infinite disconnected boundary model, take
two disjoint copies of \(\mathbb Q\) and adjoin a greatest element
\(x\). Its proper-face poset has exactly two comparability components.
Their realized subcomplexes are nonempty and clopen by the proof above.
Thus infinitely many simplices do not create a connection between the
two components in the weak topology.

\section{The incidence axiom and geometric cell boundaries}
\label{poset-boundary:geometric-scope}

For an abstract incidence poset, the exact condition for a cell's
proper-face model to be nonempty and connected is
\begin{equation}
\begin{gathered}
 P_{<x}\ne\varnothing,\\
 \text{for all }a,b\in P_{<x}\text{ there are }n\ge0
 \text{ and }a=a_0,a_1,\ldots,a_n=b\text{ in }P_{<x},\\
 \text{with each }a_i,a_{i+1}\text{ comparable.}
\end{gathered}
\label{poset-boundary:zigzag}
\end{equation}
The paths in \eqref{poset-boundary:zigzag} are finite incidence zigzags
when incidence means the face-order relation. Repetitions may be deleted,
and a path of length zero handles equal endpoints. If incidence means
immediate incidence, the Hasse-graph qualification in
Theorem~\ref{poset-boundary:connectivity} applies.

The first line cannot be discarded merely because the remaining
assertion quantifies over every pair of faces: that assertion is true
on an empty set. It can be omitted when a separate structural convention
already guarantees a proper face. For example, with dimension defined
as the supremum of lengths of finite strict chains ending at \(x\),
a dimension of at least two guarantees such a chain and hence a proper
face. In that dimension convention, requiring the zigzag assertion for
every cell of dimension at least two is exactly the connected-boundary
condition. An arbitrary assignment of dimension labels does not itself
guarantee nonemptiness. The poset theorem is valid in every dimension;
the restriction to dimensions at least two comes from the geometric
application.

For that application, let \(K\) be a Hausdorff regular CW complex and
let \(P\) be its poset of nonempty open cells, with
\(e\le f\) when \(e\subseteq\overline f\), as in
Section~\ref{q14cells:sec:recognition-conventions}. If \(x\) is a
\(d\)-cell, its regular characteristic map restricts to a homeomorphism
\[
 S^{d-1}\ \longrightarrow\ \partial\overline e_x.
\]
Here \(\partial\overline e_x=\overline e_x\setminus e_x\) is the cell
boundary, not the ambient frontier in an arbitrary surrounding space.
The finite-subcomplex and cell-preserving realization argument in
Proposition~\ref{q14cells:prop:signed-recognition} gives the additional
homeomorphism
\[
 |\Delta(P_{<x})|\ \cong\ \partial\overline e_x.
\]
This identification is what permits an incidence statement to be read as
a statement about the actual geometric boundary. It is not supplied by
an arbitrary poset with dimension labels.

For \(d\ge2\), the sphere \(S^{d-1}\) is nonempty and path connected.
Indeed, two non-antipodal unit vectors are joined by the normalized
straight segment between them; antipodal vectors can first be joined to
a unit vector outside their line and then to each other. Such a vector
exists when the ambient vector space has dimension at least two. Thus
actual regular cells of dimension at least two satisfy
\eqref{poset-boundary:zigzag} automatically. For \(d=1\), the cell
boundary is \(S^0\), two disconnected points. For \(d=0\), it is empty.
These are the reasons for the dimension-zero and dimension-one exceptions.
The connectivity condition is an additional restriction on general
incidence systems; for actual regular cells, regularity already gives
the stronger sphere condition.

\section{Flags and the interval incidence graph}
\label{sec:flags}

The finite flags of a poset retain all the dimensions of its order
complex.  Grothendieck's point-and-interval construction retains only
vertices and edges as incidence cells.  Its finite figures are governed
by a second, positional order and by closure under endpoints
\cite[cote~156-9, scans~5--7]{GrothCote156-9}.

\paragraph{Method.}
We use endpoint inequalities to compare the two orders and the exclusive
parts of principal incidence ideals to compute compatibility.  The
figure definition is incidence closure together with pairwise
compatibility \cite[cote~156-8, scans~8--9]{GrothCote156-8}.
The distinction between the empty simplex and a nonempty face is retained
throughout.

\subsection{The point, interval and positional data}

Let \((L,\le_L)\) be any poset.  Write
\[
 M(L)=\{p_a:a\in L\}\ \amalg\
       \{I_{a,b}:a<_Lb\},
\]
with distinct tags for points and intervals.  The endpoints are
\[
 \ell(p_a)=r(p_a)=a,\qquad
 \ell(I_{a,b})=a,\quad r(I_{a,b})=b.
\]
Immediate incidence has exactly the pairs
\[
 p_a\triangleleft I_{a,b},\qquad p_b\triangleleft I_{a,b}.
\]
Its reflexive transitive closure is denoted by \(\le_i\), and its
principal ideals are
\begin{equation}
 D(p_a)=\{p_a\},\qquad D(I_{a,b})=\{p_a,I_{a,b},p_b\}.
 \label{flags:incidence-pasts}
\end{equation}
The separate positional order is given by
\begin{equation}
 X<_pY\quad\Longleftrightarrow\quad
 X\ne Y\text{ and }r(X)\le_L\ell(Y).
 \label{flags:positional-order}
\end{equation}
We write \(\le_p\) for its reflexive closure.  These are the four
point--point, point--interval, interval--point and interval--interval
cases on the manuscript's scan~6.

The naive supports and ordinary refinement are
\[
 |p_a|=\{a\},\qquad |I_{a,b}|=[a,b]_L,
 \qquad X\ll Y\quad\Longleftrightarrow\quad |X|\subseteq|Y|.
\]
Equivalently,
\begin{equation}
 X\ll Y\quad\Longleftrightarrow\quad
 \ell(Y)\le_L\ell(X)\le_Lr(X)\le_Lr(Y).
 \label{flags:ordinary-refinement}
\end{equation}
The internal refinement \(X\rho Y\) has the following cases:
\begin{equation}
 \begin{gathered}
 X=Y;\qquad X=p_c,\quad Y=I_{a,b},\quad a<c<b;\\
 X=I_{a,b},\quad Y=I_{c,d},\quad c\le a<b\le d.
 \end{gathered}
 \label{flags:internal-refinement}
\end{equation}
We denote the primitive positional relation by
\begin{equation}
 X\perp_pY\quad\Longleftrightarrow\quad X<_pY\text{ or }Y<_pX.
 \label{flags:primitive-relation}
\end{equation}
The general definition of compatibility specializes to
\begin{equation}
 X\bowtie Y\quad\Longleftrightarrow\quad
 \begin{gathered}
 U\perp_pV\text{ for every }U\in D(X)\setminus D(Y)\text{ and}\\
 V\in D(Y)\setminus D(X).
 \end{gathered}
 \label{flags:compatibility-definition}
\end{equation}
A finite figure is an incidence-closed, pairwise-compatible finite subset
of \(M(L)\).  A finite prefigure is a finite subset whose incidence
closure is a figure.  Both families include the empty set.

\begin{theorem}[The two flag constructions]
\label{flags:two-constructions}
For every poset \(L\), the finite nonempty flags, ordered by inclusion,
form the nonempty face poset of its order complex \(\Delta(L)\).
For the point-and-interval construction just defined, the following
statements hold.
\begin{enumerate}
\item The maps
\[
 p_a\longmapsto\{a\},\qquad I_{a,b}\longmapsto\{a,b\}
\]
identify the incidence poset with the nonempty face poset of the
comparability graph \(G(L)\), viewed as an abstract simplicial complex.
This graph is the one-skeleton of \(\Delta(L)\), and
\[
 \dim G(L)=
 \begin{cases}
 -1,&L=\varnothing,\\
 0,&L\ne\varnothing\text{ and }L\text{ is an antichain},\\
 1,&\text{some }a<_Lb\text{ exists}.
 \end{cases}
\]
\item The positional relation is a strict partial order.  Ordinary
refinement is a partial order containing incidence and has least
incidence carriers; internal refinement is exactly the relation of
having the parent itself as carrier.  Primitive positional disjointness
is hereditary under internal refinement.
\item Compatibility is given by
\begin{equation}
 X\bowtie Y\quad\Longleftrightarrow\quad
 X=Y\text{ or }X<_pY\text{ or }Y<_pX.
 \label{flags:compatibility}
\end{equation}
The finite prefigures are exactly the finite positional flags.  Their
incidence closure is
\begin{equation}
 \operatorname{cl}_i(C)
 =C\cup\{p_a,p_b:I_{a,b}\in C\}.
 \label{flags:endpoint-closure}
\end{equation}
This closure remains a positional flag.  Consequently the finite figures
are exactly the positional flags containing both endpoints of every
interval they contain.
\end{enumerate}
Here the positional flags may be empty.  No connectedness, local
finiteness, cardinality or signing hypothesis is required.
\end{theorem}
\sourcecredit{Grothendieck supplies the flag and point/interval constructions, \citet[cote~156-9, scans~5--7]{GrothCote156-9}; the assertion is also in \cite[\S9.3]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:flags:two-constructions}
A simplex of \(\Delta(L)\) is, by definition, a finite totally ordered
subset of \(L\).  Sending a nonempty flag to that simplex, and sending
a nonempty simplex to its vertex set, gives mutually inverse maps which
preserve every inclusion.  The empty simplex contributes no element to
the nonempty face poset.

For the incidence graph, the inverse of the displayed map sends a
singleton to its point symbol and a two-element chain to the interval
whose endpoints are its smaller and larger elements.  Antisymmetry
ensures that this interval is unique.  Every nontrivial incidence on
either side is exactly an endpoint in an edge, so these maps are inverse
order isomorphisms.  There is no cell with three vertices.  The edges
are precisely the two-element simplices of \(\Delta(L)\), proving the
one-skeleton assertion and all three dimension cases.

\paragraph{The two orders and the carriers.}
Suppose \(X<_pY<_pZ\).  Then
\[
 r(X)\le_L\ell(Y)\le_Lr(Y)\le_L\ell(Z).
\]
If \(X=Z\), these inequalities force both endpoints of \(X\) and
\(Y\) to be the same element.  Both symbols would be the same point,
contrary to \(X<_pY\).  Thus \(X<_pZ\).  Irreflexivity is explicit
in~\eqref{flags:positional-order}, and the same argument excludes a
cycle.  Hence \(<_p\) is a strict partial order.

The naive-support map is injective.  A singleton support recovers its
point.  An interval support has distinct least and greatest elements,
which recover both endpoints.  Support inclusion therefore defines a
partial order.  Testing its two endpoints gives
\eqref{flags:ordinary-refinement}; conversely those endpoint inequalities
place every member of \(|X|\) in \(|Y|\).  Incidence implies this
inclusion.

For \(X\ll Y\), inspect~\eqref{flags:incidence-pasts}.  If \(Y\) is
an interval and \(X\) is one of its endpoint points, the least member
of \(D(Y)\) refined by \(X\) is that endpoint.  In every other case
it is \(Y\) itself.  Indeed an interval cannot refine a point, and a
point refines a point only when they are equal.  This proves existence
and leastness of the carrier and gives exactly
\eqref{flags:internal-refinement}.

For an incidence predecessor \(U\le_iX\), or more generally for
\(U\ll X\), we have
\begin{equation}
 \ell(X)\le_L\ell(U)\le_Lr(U)\le_Lr(X).
 \label{flags:endpoint-bounds}
\end{equation}
Thus \(X<_pY\), \(U\ll X\) and \(V\ll Y\) give
\(r(U)\le_L\ell(V)\).  If \(U\ne V\), this says \(U<_pV\).
If \(U=V\), the inequalities force it to be the common endpoint point
\(r(X)=\ell(Y)\).  An internal point refinement at the right extreme
of its parent is possible only when the parent is that point; the same
holds at the left extreme.  Consequently \(U\rho X\) and \(V\rho Y\)
exclude this equality, since it would force \(X=Y\).
Primitive disjointness is therefore hereditary under internal
refinement, in either positional direction.  It is symmetric and
irreflexive, and every two distinct members of an elementary interval
figure are related, because
\[
 p_a<_pI_{a,b}<_pp_b.
\]

\paragraph{Compatibility from the exclusive incidence pasts.}
When \(X=Y\), the two exclusive pasts are empty, so compatibility holds.
Suppose \(X<_pY\), and take
\[
 U\in D(X)\setminus D(Y),\qquad
 V\in D(Y)\setminus D(X).
\]
These symbols are distinct: a common member was removed from each past.
Equation~\eqref{flags:endpoint-bounds} gives \(U<_pV\), hence
\(U\perp_pV\).  This proves compatibility.  The reverse positional
direction is symmetric.

Conversely suppose \(X\ne Y\) and \(X\bowtie Y\).  If they are
incidence-comparable, they are an endpoint point and its interval;
the displayed endpoint chain gives positional comparability.  If they
are incidence-incomparable, then
\[
 X\in D(X)\setminus D(Y),\qquad
 Y\in D(Y)\setminus D(X).
\]
This pair in~\eqref{flags:compatibility-definition} gives
\(X\perp_pY\).  We have proved~\eqref{flags:compatibility} without
assuming that unrelated elements of \(L\) are comparable.

\paragraph{Prefigures and their closure.}
Equation~\eqref{flags:compatibility} says that a finite subset is
pairwise compatible if and only if it is totally ordered by \(\le_p\).
Its incidence closure is exactly~\eqref{flags:endpoint-closure}, since
an interval has only its two endpoint points as proper incidence
predecessors and a point has none.

Let \(C\) be a positional flag.  For any interval \(I_{a,b}\in C\),
the added points satisfy \(p_a<_pI_{a,b}<_pp_b\).  If another member
\(Y\in C\) precedes this interval, then \(r(Y)\le_La\), so
\(Y\le_pp_a<_pp_b\).  If it follows the interval, then
\(b\le_L\ell(Y)\), so \(p_a<_pp_b\le_pY\).
For endpoints added from two distinct intervals, order those intervals
as they occur in \(C\).  The right endpoint of the first is at most
the left endpoint of the second, so their endpoints are all comparable.
A common endpoint gives the same point symbol.  The closure is
therefore still a finite positional flag, hence a figure.

It follows that every positional flag is a prefigure.  Conversely a
prefigure lies inside its pairwise-compatible incidence closure; it is
therefore itself pairwise compatible and hence a positional flag.
The fixed subsets of~\eqref{flags:endpoint-closure} are exactly those
containing the two endpoints of every interval they contain.  This
proves the figure characterization using the source's definition of a
prefigure by its closure.

If \(L=\varnothing\), both \(M(L)\) and the nonempty face poset of
\(\Delta(L)\) are empty; the prefigure and figure families each contain
just the empty set.  For a singleton there is one point, no interval,
and two figures.  For a nonempty antichain, positional flags have at
most one point and there are no intervals.  Every argument above uses
only endpoint inequalities and finite subsets, so infinite and
disconnected posets require no change.  In particular no local
finiteness assumption on \(L\) has entered the proof.
\end{proof}

For \(L=\{a<b<c\}\), the nonempty face poset of \(\Delta(L)\) has
seven elements, including the two-simplex \(\{a,b,c\}\).  The incidence
poset \(M(L)\) has only six cells: three points and three edges.
The canonical inclusion into the all-flag face poset identifies these
with its cells of dimensions zero and one.  It is an equality exactly
when \(L\) has no three-element chain.  Positional order gives a third
comparison: for example
\[
 p_a<_pI_{a,b}<_pp_b<_pI_{b,c}<_pp_c
\]
is an endpoint-closed positional flag, whereas the incidence order
places both endpoints below each edge.  The interval \(I_{a,c}\) is
not positionally comparable to its interior point \(p_b\).

\subsection{The terminal incidence equivalence in the manuscript}

The final line on scan~6 has a two-way arrow between immediate
incidence and a barred relation whose central mark is filled.  We retain
this visual distinction from the preceding open-circle notation.
For the primitive reading, that relation is \(\perp_p\).  For the
whole-past reading, define instead
\[
 X\perp_iY\quad\Longleftrightarrow\quad
 (\forall U\in D(X))(\forall V\in D(Y))\ U\perp_pV.
\]
Both readings can be tested without deciding how the two marks were
intended to relate.

\begin{counterexample}[Immediate incidence and the two disjointness relations]
\label{flags:incidence-converse}
Take the connected two-element poset \(L=\{a<b\}\).
Its two point cells satisfy
\[
 p_a\perp_pp_b,\qquad p_a\perp_ip_b,
 \qquad p_a\not\triangleleft p_b.
\]
Thus neither \(\perp_p\) nor \(\perp_i\) is equivalent to immediate
incidence.  The primitive relation satisfies the correct implication
\[
 X\triangleleft Y\Longrightarrow X\perp_pY.
\]
For whole-past disjointness even that direction fails:
\[
 p_a\triangleleft I_{a,b},\qquad p_a\not\perp_iI_{a,b}.
\]
\end{counterexample}
\sourcecredit{The terminal two-way incidence assertion is Grothendieck's, \citet[cote~156-9, scans~6]{GrothCote156-9}.}

\begin{proof}\label{proof:flags:incidence-converse}
The two point symbols are positionally ordered because \(a<b\), so
they are primitively disjoint.  Their incidence pasts are the singleton
sets \(\{p_a\}\) and \(\{p_b\}\); thus they are also whole-past
disjoint.  No point is immediately incident to a point, which proves
the first two failures.  Every immediate incidence in \(M(L)\) is
one of the two endpoint incidences, and
\(p_a<_pI_{a,b}<_pp_b\) proves the stated primitive implication.
Finally both \(D(p_a)\) and \(D(I_{a,b})\) contain \(p_a\).
The pair \((p_a,p_a)\) fails the irreflexive primitive relation, so
the two pasts are not disjoint in the indicated sense.
\end{proof}

These examples satisfy the connectedness and cardinality assumptions
written in the manuscript margin
\cite[cote~156-9, scan~5, left margin; p.~6, final line]{GrothCote156-9}.
The compatibility proposition and prefigure corollary on scan~7 remain correct: their proof uses the exclusive pasts in
\eqref{flags:compatibility-definition}, not the terminal two-way
incidence assertion.

\paragraph{Comparison of notation.} The two flag constructions and the endpoint-closure formula are also in \cite[\S9.3]{AteliersSetAtlases2026}, where the cells are written \(P_a\) and \(I_{ab}\); they are our \(p_a\) and \(I_{a,b}\).  The primary
prefigure statement uses closure to a figure; the proof above supplies
its equivalence with pairwise compatibility.

The statement's universal quantifier includes the empty poset,
a singleton and every antichain.  Its description as a complex of exact
dimension one therefore fails in those cases.  The precise replacement
is the dimension formula in Theorem~\ref{flags:two-constructions}, or
``dimension at most one''.  The primary margin assumes connected
\(L\) with at least two elements, which ensures a comparable pair and
hence exact dimension one; that narrower margin does not restrict the
universal assertion.  Its flag, incidence and endpoint-closure
clauses retain their full arbitrary-poset scope.

\begin{correction}[The terminal two-way incidence assertion]
\label{corr:the-terminal-two-way-incidence-assertion}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-9, scans~5--7, especially the final line of scan~6 \cite[cote~156-9, scans~5--7]{GrothCote156-9}.
}

\findingfield{What the source states}{
Visible double arrow between immediate incidence and a right-hand dot-like disjointness relation.
}

\findingfield{Kind}{
Two readings of the double arrow.
}

\findingfield{Evidence}{
The final line on scan~6 of cote~156-9 places a two-way
arrow between immediate incidence and a barred relation with a filled
central mark \cite[cote~156-9, scans~5--7, especially p.~6 final line]{GrothCote156-9}. The mark differs from the preceding open-circle notation; we test two readings of the symbol. In the connected two-element
poset \(a<b\), the point cells \(p_a,p_b\) are positionally comparable
and therefore primitively disjoint; their singleton incidence pasts
are also disjoint in the whole-past sense. Neither point is immediately
incident to the other. Thus the converse fails under both readings.
For whole-past disjointness the forward implication fails too: an
endpoint is incident to its interval, but their pasts share that
endpoint.
}

\findingfield{Repair}{
Counterexample~\ref{flags:incidence-converse} proves all these
claims and the surviving primitive implication. The compatibility and
prefigure results on page~7 remain valid, with the exclusive-past proof
given in Theorem~\ref{flags:two-constructions}.
}

\end{correction}
\sourcecredit{\citet[cote~156-9, scans~5--7]{GrothCote156-9}.}

\space
\endgroup
\space
\chapter{Definable cells, carriers and supports}
\label{chap:definable-cells}

\begingroup
\section*{Abstract}
We construct finite cell figures in an arbitrary definable ambient set over
an o-minimal real closed field.  Generalized open cells and relative closures
allow unbounded ambient sets and closures with no closed-ball condition.
We prove that closed strata recover the open partition, derive the least
carriers and induced restrictions, and characterize compatible unions while
retaining each boundary decomposition.  Point figures detect primitive
internal disjointness and identify the complete support ortholattice with
the full powerset of the ambient set.  The ordered deployment gives the
precise spatial refinement criterion.
We also identify refinement components with the definably connected
components of the ambient set, using finite arc figures along a
definable path.

\noindent\textit{Methods: o-minimal frontier dimension, least carriers,
point separation and polar duality.}

The geometric input is Coste's frontier-dimension theorem over an arbitrary
o-minimal real closed field \cite[\S1.3, Proposition~3.17 and Theorem~3.22]{C4RefCoste}.
The incidence, compatibility and support language comes from Grothendieck's
magazines and spatial ateliers
\cite[cote~156-8, scans~8--9 and 39--40]{GrothCote156-8}
\cite[cote~156-9, scans~41--50]{GrothCote156-9}.
The generalized-cell model and the four results below are also in \cite[\S7]{AteliersSetAtlases2026}.  We give complete arguments at their
stated scope, including the empty ambient set and arbitrary subsets in the
support lattice.

\section{The cell model and its closed strata}
Let \(R\) be any real closed field equipped with an o-minimal
expansion.  Parameters from \(R\) are allowed throughout.  Fix a
definable \(X\subseteq R^n\), which need not be closed or bounded.
All closures below are relative to \(X\).  A generalized cell is a
nonempty definable set definably homeomorphic to \((0,1)^d\), with
\((0,1)^0\) interpreted as a point.  A figure is a finite partition
\(\mathscr C\) of a relatively closed definable \(S\subseteq X\)
into such cells, satisfying
\[
 D\cap\overline C^{\,X}\ne\varnothing
 \quad\Longrightarrow\quad D\subseteq\overline C^{\,X}
 \qquad(C,D\in\mathscr C).
\]
The empty figure is allowed.  The closed-stratum family is
\(F=\{\overline C^{\,X}:C\in\mathscr C\}\).  For a stratum
\(A\in F\), its elementary subfigure is
\(m_A=F_{\subseteq A}\).  This entire family is the multistratum; it includes the boundary
decomposition as well as \(A\).  We write \(|m_A|=A\) and \(m_A^\circ=C_A\).
Let \(M\) be the set of all these elementary figures.  We also write
\(\operatorname{Str}(F)=F\) for the closed-stratum family of a figure.

The relation \(G\le F\) is downward-closed inclusion of closed-stratum
families.  Refinement \(G\ll F\) means that each open cell of \(G\)
is contained in an open cell of \(F\); subdivision adds \(|G|=|F|\).
Primitive internal disjointness of multistrata is
\[
 m\perp^\circ n\quad\Longleftrightarrow\quad
 m^\circ\cap n^\circ=\varnothing.
\]
For compatibility we use the primary exclusive-past definition:
\(m\bowtie n\) when every member of
\(D(m)\setminus D(n)\) is primitively disjoint from every member of
\(D(n)\setminus D(m)\), where \(D(m)\) consists of all elementary
subfigures of \(m\).  Compatibility of figures is its pairwise
extension.  Whole disjointness tests all pairs from the two pasts.

\begin{proposition}[Closed strata determine the cell figure]
\label{cell-model:encoding}
Every figure just defined has pairwise distinct closed strata.  Its cell
with closure \(A\) is
\begin{equation}
 C_A=A\setminus\bigcup_{B\in F,\ B\subsetneq A}B.
 \label{cell-model:cell-recovery-statement}
\end{equation}
It is relatively open and dense in \(A\).  For distinct cells with
\(D\subseteq\overline C^{\,X}\), we have \(\dim D<\dim C\).
Downward-closed subfamilies are again figures and retain their original
open cells.  In particular an elementary figure remembers its entire
boundary partition, as well as its closed support and top cell.
\end{proposition}
\sourcecredit{\citet[\S1.3, Proposition~3.17 and Theorem~3.22]{C4RefCoste}.}

\begin{proof}\label{proof:cell-model:encoding}
For any nonempty definable set \(C\), the frontier-dimension theorem gives
\[
 \dim\bigl(\overline C^{\,R^n}\setminus C\bigr)<\dim C.
\]
Since \(\overline C^{\,X}\setminus C\) is a definable subset of that
frontier, the same strict inequality holds for the relative frontier.
If \(D\ne C\) is a cell meeting \(\overline C^{\,X}\), the frontier
condition and the partition property give
\(D\subseteq\overline C^{\,X}\setminus C\), hence \(\dim D<\dim C\).
In particular two different cells cannot have the same closure: if
they did, the preceding reasoning in the two directions would give
both strict dimension inequalities.

Put \(A=\overline C^{\,X}\).  Because \(S\) is relatively closed,
\(A\subseteq S\).  Every point of \(A\setminus C\) is therefore
in one of the other cells \(D\), and the frontier condition gives
\(\overline D^{\,X}\subseteq A\).  This inclusion is proper by
the distinctness just proved.  Conversely, if another closed stratum
\(B\subsetneq A\) met \(C\), the frontier condition would give
\(C\subseteq B\), whence \(A\subseteq B\), a contradiction.  Thus
\begin{equation}
 C=A\setminus\bigcup_{B\in F,\ B\subsetneq A}B.                 \label{cell-model:recovery}
\end{equation}
This proves the recovery formula.  Its finite union is closed
in \(X\), so \(C\) is relatively open in \(A\); it is dense there
by the definition of \(A\).  Consequently the passage from open
partitions to closed-stratum families loses no data.

Every downward-closed subfamily of \(F\) has as its support the finite
union of its closed strata, and has exactly the corresponding original
open cells.  It is itself a figure.  Conversely its elementary
subfigures remember all the boundary cells required by downward
closure.  The empty subfamily presents no exception.
\end{proof}

\section{Refinement, carriers and compatible unions}

\noindent\emph{Source.} \cite[Proposition~7.1]{AteliersSetAtlases2026}.

\begin{theorem}[Cell refinement calculus]
\label{cell-model:calculus}
The incidence and refinement relations \(\le\) and \(\ll\) are partial
orders, with \(\le\subseteq\ll\).  If \(G\ll F\), there is a unique
monotone carrier map
\[
 c_{G,F}:\operatorname{Str}(G)\longrightarrow\operatorname{Str}(F),
 \qquad C_B\subseteq C_{c_{G,F}(B)}.
\]
For elementary figures \(m\ll n\), the elementary subfigure of \(n\)
at the carrier of the top cell of \(m\) is the least substratum of
\(n\) refined by \(m\).  Consequently
\[
 m\ll^\circ n\quad\Longleftrightarrow\quad
 m\ll n\text{ and }m^\circ\subseteq n^\circ.
\]
Two finite figures are compatible if and only if all distinct elementary
figures in the union of their elementary subfigures have disjoint top
cells.  Their join is then that union, with its remembered boundary data.
Whole-figure disjointness is equivalent to disjointness of geometric
supports.  Finally, if \(G\ll F\) and \(H\le F\), the induced
restriction is
\[
 G|H=\{B\in G:c_{G,F}(B)\in H\},\qquad
 \lvert G|H\rvert=|G|\cap|H|.
\]
It is the greatest subfigure of \(G\) which refines \(H\).
\end{theorem}
\sourcecredit{The o-minimal frontier and dimension inputs are \citet[Proposition~3.17 and Theorem~3.22, pp.~32--35]{C4RefCoste}.}

\begin{proof}\label{proof:cell-model:calculus}
Downward-closed inclusion is a partial order: reflexivity and
antisymmetry are set-theoretic, and a downward-closed part of a
downward-closed part is downward closed in the original family.
Refinement is reflexive and transitive by cell containment.  To prove
antisymmetry, suppose \(G\ll F\ll G\), take a cell \(C\) of
\(G\), and choose cells \(D\) of \(F\) and \(C'\) of \(G\)
with \(C\subseteq D\subseteq C'\).  Nonemptiness and the partition
property imply \(C=C'\), hence \(C=D\).  Interchanging the figures
proves that their open partitions, and therefore their closed families,
coincide.  A subfigure retains its original open cells, so \(\le\)
is contained in \(\ll\).

Suppose \(G\ll F\).  For \(B\in G\), its nonempty open cell
\(C_B\) lies in a unique open cell of \(F\).  Write its stratum as
\(c_{G,F}(B)\).  This defines the unique possible carrier map.
It is monotone.  Indeed, if \(B\subseteq B'\), then
\[
 C_B\subseteq B\subseteq B'
       \subseteq\overline{C_{c_{G,F}(B')}}^{\,X}.
\]
The nonempty intersection of \(C_{c_{G,F}(B)}\) with the right-hand
closed stratum implies, by the frontier condition in \(F\),
\(c_{G,F}(B)\subseteq c_{G,F}(B')\).
Uniqueness also gives
\begin{equation}
 c_{K,F}=c_{G,F}\circ c_{K,G}\qquad(K\ll G\ll F).              \label{cell-model:carrier-composition}
\end{equation}

For elementary figures \(m\ll n\), let \(B\) be the top stratum
of \(m\) and \(A=c_{m,n}(B)\).  Monotonicity puts the carrier of
every cell of \(m\) below \(A\), so \(m\ll n_{\subseteq A}\).
If \(m\ll n_{\subseteq A'}\), the top cell of \(m\) lies in a
cell below \(A'\); uniqueness of its carrier gives \(A\subseteq A'\).
Thus \(n_{\subseteq A}\) is the least substratum of \(n\) refined
by \(m\).  Its equality to \(n\) is exactly
\begin{equation}
 m\ll^\circ n
 \quad\Longleftrightarrow\quad m\ll n\text{ and }m^\circ\subseteq n^\circ.
                                                                    \label{cell-model:internal}
\end{equation}
Symmetry and irreflexivity of \(\perp^\circ\) follow from nonempty
top cells, and \eqref{cell-model:internal} proves its heredity under internal refinements.
Distinct substrata of one elementary figure have disjoint top cells.
These observations also give the elementary carrier and
primitive-disjointness conditions used in this calculus.

For \(G\ll F\) and \(H\le F\), define
\[
 G|H=\{B\in G:c_{G,F}(B)\in H\}.
\]
Monotonicity of the carrier and downward closure of \(H\) show that
this is a downward-closed subfamily of \(G\), hence a figure.
It refines \(H\).  To identify its support, take \(x\in|G|\)
and the unique cell \(C_B\) of \(G\) containing \(x\).  The cell
of \(F\) containing \(x\) is \(C_{c_{G,F}(B)}\).  Since \(H\)
consists of whole cells of \(F\),
\[
 x\in|H|\quad\Longleftrightarrow\quad c_{G,F}(B)\in H.
\]
Therefore
\begin{equation}
 \lvert G|H\rvert=|G|\cap|H|.                                     \label{cell-model:restriction-support}
\end{equation}
This also gives the universal property: if \(K\le G\) and \(K\ll H\),
each of its cell carriers belongs to \(H\), so \(K\le G|H\).
Thus this is precisely the induced refinement, including empty
intersections and empty figures.

\paragraph{Compatible unions and remembered boundaries.}
For a finite figure \(F\), let \(E(F)\) be its set of elementary
subfigures, viewed as objects that remember their full boundary
decomposition.  It is downward closed for incidence.  In any finite
downward-closed union \(E(F)\cup E(G)\), pairwise compatibility is
equivalent to primitive disjointness of every pair of distinct objects.
For the forward implication, two distinct incidence-comparable objects
belong to the same elementary figure and have disjoint top cells.
For incidence-incomparable objects, the two objects themselves occur
in the two exclusive pasts, so compatibility tests their primitive
disjointness.  Conversely, a pair chosen from opposite exclusive pasts
is distinct, and the proposed primitive condition applies to it.

Assume now that every two distinct members of
\(E=E(F)\cup E(G)\) have disjoint top cells.  Two members of \(E\)
cannot have the same closed top support \(A\): their top cells would
both be nonempty relatively open dense subsets of \(A\), which must
intersect, forcing the two members to be the same by the assumption.
Thus the map from \(E\) to its closed top supports is injective.

The top cells of the members of \(E\) are a finite pairwise disjoint
family.  Their union is \(|F|\cup|G|\), a relatively closed definable
set.  They satisfy the cross-frontier condition.  If the top cell of
\(m\in E\) meets \(|n|\), a point in the intersection lies in the
top cell of some substratum \(q\le n\).  The two top cells intersect,
so primitive disjointness of distinct members forces \(m=q\).
Hence \(m^\circ\subseteq|n|\).  This proves the frontier condition.

Their closed-stratum family is therefore a figure \(J\).  It has
exactly the old elementary subfigures: if a top support \(|m|\) is
contained in \(|n|\), the same intersection argument puts \(m\)
among the substrata of \(n\).  The reverse implication already holds.
Thus no new incidence or boundary decomposition is introduced when
the union is formed.  We have \(F,G\le J\), and any common upper
figure contains every member of both families, so \(J\) is their
least upper bound.  Conversely a common upper figure has a partition
into disjoint top cells, and forces the stated condition on \(E\).
This proves the compatibility and join assertion with the
remembered boundary data fully included.

Whole disjointness of figures means that every elementary member of
one is primitively disjoint from every elementary member of the other.
Since their top cells partition their respective supports, this holds
if and only if \(|F|\cap|G|=\varnothing\).
\end{proof}

\section{Point separation and the complete support lattice}

We use the usual polar realization of the complete support ortholattice:
for \(\mathcal E\subseteq M\),
\[
 \mathcal E^\perp=\{m\in M: \forall e\in\mathcal E,
                          m\perp^\circ e\},\qquad
 \Sigma_M=\{\mathcal E\subseteq M:\mathcal E^{\perp\perp}=\mathcal E\}.
\]
The open support of \(m\) is \(\{m\}^{\perp\perp}\); its whole
support is \(D(m)^{\perp\perp}\).  These are sets of multistrata
before the isomorphism with subsets of \(X\) is constructed.

\noindent\emph{Source.} \cite[Theorem~1.11 and its proof in \S7]{AteliersSetAtlases2026}.

\begin{theorem}[Faithfulness, spatiality and all ambient subsets]
\label{cell-model:support}
The cell model is faithful: two multistrata are primitively internally
disjoint if and only if they have no common internal refinement.  Its
complete support ortholattice is canonically
\[
 \Sigma_M\cong\mathcal P(X).
\]
This is the full powerset.  Under this isomorphism the open support of
\(m\) is \(m^\circ\), and its whole support is \(|m|\).
The ordered deployment detects refinement by the primary spatial
criterion Raff: every open support label of the refining elementary
figure is contained in a unique label of the target, and the resulting
carrier map is monotone.  Thus the cell model is spatial.  All assertions
include \(X=\varnothing\).
\end{theorem}
\sourcecredit{The o-minimal dimension and frontier inputs are \citet[Theorems~3.4 and~3.9, Corollary~3.10]{C4RefCoste}.}

\begin{proof}\label{proof:cell-model:support}
For every \(x\in X\), let \(p_x\) be the one-cell point figure.
It is admissible: \(\{x\}\) is closed in \(X\), definable using
its coordinates as parameters, and a generalized cell of dimension zero.
Under the convention that lieux are the
\(\ll\)-minimal multistrata, these point figures are exactly the
lieux.  Every nonempty elementary figure has a point refinement, by
choosing a point in its top cell.  A figure refining a point can only
have that one point as its unique cell.  Thus minimality characterizes
the point figures, and the open lieu-shadow of \(m\) is precisely
\(\{p_x:x\in m^\circ\}\).
If \(m^\circ\cap n^\circ\ne\varnothing\), choose \(x\) in that
intersection.  The single cell of \(p_x\) lies in both top cells, so
\eqref{cell-model:internal} gives \(p_x\ll^\circ m,n\).  Conversely, a common internal
refinement \(q\) has a nonempty top cell contained in that intersection.
Consequently
\begin{equation}
 m\perp^\circ n\quad\Longleftrightarrow\quad
 \nexists q\in M\text{ with }q\ll^\circ m\text{ and }q\ll^\circ n.
                                                                    \label{cell-model:faithfulness}
\end{equation}
This is faithfulness in the primary sense.

For \(T\subseteq X\), with no definability requirement, put
\[
 A_T=\{m\in M:m^\circ\subseteq T\};\qquad
 U(\mathcal E)=\bigcup_{m\in\mathcal E}m^\circ.
\]
Point cells give \(U(A_T)=T\): one inclusion is immediate, and the
other follows from \(p_x\in A_T\) for \(x\in T\).  Directly from
primitive disjointness,
\begin{equation}
 \mathcal E^\perp=A_{X\setminus U(\mathcal E)},\qquad
 \mathcal E^{\perp\perp}=A_{U(\mathcal E)}.                       \label{cell-model:polar-formulas}
\end{equation}
For the second formula, the first is applied twice and
\(U(A_T)=T\) is used with the possibly nondefinable set
\(T=X\setminus U(\mathcal E)\).  Thus every closed polar family is
uniquely \(A_T\), with inverse \(U\).  The bijections
\begin{equation}
 \mathcal P(X)\longleftrightarrow\Sigma_M,
 \qquad T\longmapsto A_T,\quad\mathcal E\longmapsto U(\mathcal E)
                                                                    \label{cell-model:powerset-maps}
\end{equation}
preserve order, arbitrary meets and joins, and the orthocomplement.
For example \(A_T^\perp=A_{X\setminus T}\),
\(\bigcap_iA_{T_i}=A_{\cap_iT_i}\), and the bipolar of
\(\bigcup_iA_{T_i}\) is \(A_{\cup_iT_i}\).  These formulas include
empty index families.  They prove the full complete Boolean algebra,
and hence ortholattice, assertion; no restriction to definable subsets
has entered \eqref{cell-model:powerset-maps}.

Equation \eqref{cell-model:polar-formulas} sends the open support \(\{m\}^{\perp\perp}\) to
\(m^\circ\), and sends the whole support \(D(m)^{\perp\perp}\)
to the union of the top cells of the elementary figure \(m\), namely
\(|m|\).  If \(X=\varnothing\), there are no multistrata, one empty
figure, and both sides of \eqref{cell-model:powerset-maps} are the one-element complete Boolean
algebra.  Faithfulness is then vacuous.  This uses the convention that
a complete ortholattice may have its least and greatest element equal;
the cited primary axioms do not impose nontriviality.

\paragraph{The ordered deployment.}
Under \eqref{cell-model:powerset-maps}, the deployment of an elementary figure \(m\) is its finite
family of nonempty top-cell supports
\[
 \operatorname{Dep}(m)=\{q^\circ:q\le m\},
\]
with the incidence order transported from its substrata.  Its order is
not inclusion of the open sets, which are pairwise disjoint.  The
spatial criterion Raff asks that every member of this deployment be
contained in a member of \(\operatorname{Dep}(n)\), with the resulting
unique map monotone.  Nonempty cells and the partition of \(|n|\)
make that containing member unique whenever it exists.

This containment criterion is exactly the defining condition
\(m\ll n\).  If it holds, the preceding carrier proof already
proves monotonicity.  It is therefore sufficient as well as necessary,
which proves spatiality.  Deployment also remembers the object:
each member recovers its actual open cell by \eqref{cell-model:powerset-maps}, taking its closure
in the fixed \(X\) recovers the closed-stratum family, and that family
recovers the entire elementary figure by \eqref{cell-model:recovery}.  Hence equality of
ordered deployments forces equality of multistrata.

\end{proof}

\paragraph{The same support with two boundary decompositions.}
The qualifier ``ordered deployment'' cannot be replaced by just the
top open or whole support.  In \(X=R^2\), partition \([0,1]^2\)
into its open square, four open sides and four vertices.  Let \(m\)
be its elementary figure, consisting of nine cells.  Split the bottom
open side at \((1/2,0)\) into two open intervals and that new point;
let \(n\) be the resulting eleven-cell elementary figure.  Both
satisfy the frontier condition; every listed cell is a generalized
cell.  We have
\[
 |m|=|n|=[0,1]^2,\qquad m^\circ=n^\circ=(0,1)^2,\qquad
 n\ll^\circ m,
\]
but \(m\not\ll n\), because its entire open bottom side is not
contained in any one cell of \(n\).  The objects are distinct and
incompatible: their equal nonempty top cells are not primitively
disjoint.  Their deployments differ on the bottom side, so this
example does not contradict spatiality or antisymmetry.  It tests
exactly the boundary information that the literal definition retains.

\paragraph{Relative and unbounded ambient sets.}
Every closure and all support intersections in this proof are relative
to the fixed \(X\).  For example, with \(X=(0,1)\), its one-cell
partition is an elementary figure whose relative boundary is empty.
For \(X=R\), the one-cell figure \(\{R\}\) is also admissible:
\(R\) is semialgebraically homeomorphic to \((0,1)\), for instance
by composing \(t\mapsto t/(1+|t|)\) with an affine map.  No compact
closed-ball model of its closure is being imposed.  In all dimensions
the arguments use definability, the frontier-dimension bound, finite
partitions, and point parameters; they use neither the Archimedean
property nor compactness of the ambient set.

\paragraph{Scope.} The cross-frontier argument above shows that the compatible union
retains each elementary boundary decomposition.  The point argument
proves faithfulness in the common-internal-refinement sense of the
primary source \cite[cote~156-8, scans~39--40]{GrothCote156-8}.
Finally the proof of spatiality uses the full ordered deployment and
proves sufficiency of Raff directly
\cite[cote~156-9, scans~44--50]{GrothCote156-9}.

\section{Definable connected components}
\label{cell-components:section}

We retain the cell model of the preceding sections. Thus \(R\) is an
arbitrary real closed field equipped with an o-minimal expansion,
\(X\subseteq R^n\) is definable, and all parameters from \(R\) are
allowed. Every closure below is taken in \(X\). A generalized cell is
nonempty and definably homeomorphic to \((0,1)^d\), with a point when
\(d=0\). A figure is a finite frontier partition of a relatively
closed definable subset of \(X\). Its multistratum at a closed stratum
\(A\) remembers the entire principal boundary family below \(A\).
In particular, its support \(|m|\) is the closure of its open top cell
\(m^\circ\), although that closure need not be a closed ball.

The inputs from the literature for this section are Coste's one-variable monotonicity
theorem, the definable closed-bounded image theorem, and the finite
definable-component theorem with definable path connectedness
\cite[Theorem~2.1, p.~15; Definition~2.7 and Exercise~2.8, p.~19;
Theorem~3.4, pp.~26--27; Theorem~3.9 and Corollary~3.10,
pp.~28--29]{C4RefCoste}. These results concern definable connectedness
over \(R\). In particular, they apply when \(R\) is non-Archimedean.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Proposition~7.2]{AteliersSetAtlases2026}.

\begin{theorem}[Connected components of the cell model]
\label{cell-components:global}
Let \(M_X\) be the multistrata of this cell model. Give \(M_X\) the
undirected graph in which two vertices are adjacent when either
refinement direction \(m\ll n\) or \(n\ll m\) holds. Every
multistratum \(m\) has its support in a unique definably connected
component \(K(m)\) of \(X\), and the assignment induces a bijection
\begin{equation}
 \pi_0(M_X,\ll)\xrightarrow{\ \sim\ }\pi_0^{\mathrm{def}}(X),
 \qquad [m]\longmapsto K(m).
 \label{cell-components:bijection}
\end{equation}
In particular, two multistrata are connected by a finite undirected
refinement zigzag if and only if their supports lie in the same
definably connected component of \(X\). Multistrata in different
refinement components are compatible.

For every finite figure \(F\), the components of its undirected
incidence graph correspond exactly to the definably connected
components of \(|F|\): the component \(\mathcal C\) of closed
strata corresponds to
\[
 S_{\mathcal C}=\bigcup_{A\in\mathcal C}A.
\]
These assertions include the empty figure and \(X=\varnothing\).
They require neither closedness nor boundedness of \(X\), nor regular
closures for its generalized cells.
\end{theorem}
\sourcecredit{\citet{C4RefCoste}.}

\begin{proof}
\label{proof:cell-components:global}
\emph{Connected supports and the component map.}
An open cube is definably path connected by straight line segments.
Transporting these paths through a definable homeomorphism shows that
every generalized cell is definably connected. The assertion for a
zero-cell is immediate. The implication from definable path
connectedness to definable connectedness uses definable connectedness
of \([0,1]\), which holds over every real closed field.

The relative closure of a nonempty definably connected definable set
is definably connected. Indeed, suppose that
\(A=\overline C^{\,X}=U\amalg V\) were a definable separation into
two nonempty relatively open subsets. Density makes both \(U\) and
\(V\) meet \(C\). Their intersections with \(C\) would then give
a nontrivial definable separation of \(C\), a contradiction. This
argument uses no regularity of the closure.

Consequently each \(|m|=\overline{m^\circ}^{\,X}\) is nonempty and
definably connected. Coste's component theorem partitions \(X\)
into finitely many definable relatively open and closed connected
sets. A definably connected subset of \(X\) lies in a unique member
of this partition: otherwise the intersections with one member and
its complement would separate that subset. This defines \(K(m)\).
If \(m\ll n\), every open cell of \(m\) lies in an open cell of
\(n\). Taking their unions gives \(|m|\subseteq|n|\), so
\(K(m)=K(n)\). The assignment is therefore constant along every
finite undirected refinement zigzag.

\medskip\noindent
\emph{Point multistrata.}
For \(x\in X\), let \(p_x\) be the figure with sole cell
\(\{x\}\). This is an allowed definable zero-cell because parameters
are permitted, and its singleton support is closed in \(X\). If
\(x\in|m|\), the point belongs to one open cell of the finite
partition defining \(m\). Hence
\begin{equation}
 p_x\ll m.
 \label{cell-components:point-refines}
\end{equation}
Every component of \(X\) thus has a point multistratum representing
it. This proves surjectivity in \eqref{cell-components:bijection}.

\medskip\noindent
\emph{Constructing a finite zigzag inside one ambient component.}
Take \(x,y\) in the same definably connected component of \(X\).
The component theorem gives a continuous definable path
\(\gamma:[0,1]\to X\), with \(\gamma(0)=x\) and
\(\gamma(1)=y\). The path is not required to be injective. Apply
one-variable monotonicity to each of its finitely many coordinates
and take a common finite subdivision
\[
 0=t_0<t_1<\cdots<t_k=1.
\]
On each open interval \((t_{i-1},t_i)\), every coordinate is
constant or strictly monotone. If they are all constant, continuity
makes the entire closed piece constant, and its two endpoint point
multistrata are equal.

For a nonconstant piece, put \(a=t_{i-1}\), \(b=t_i\), and choose
a coordinate \(f=\gamma_j\) that is strictly monotone on \((a,b)\).
It is strictly monotone on \([a,b]\) as well. For example, in the
increasing case, if \(a<t<b\), choose \(s\) strictly between
\(a\) and \(t\). Continuity at \(a\) and monotonicity give
\(f(a)\leq f(s)<f(t)\); using an intermediate point between
\(t\) and \(b\) similarly gives \(f(t)<f(b)\). The decreasing
case follows by replacing \(f\) with \(-f\). Thus the endpoints
are distinct and \(\gamma|_{[a,b]}\) is injective.

A continuous strictly monotone definable function on an interval is
a homeomorphism onto its interval image. Its image is an interval by
the definable intermediate value property, and order intervals show
that the inverse is continuous. In the present case the inverse of
\(\gamma|_{[a,b]}\) on its image is the definable continuous map
\[
 z\longmapsto f^{-1}(z_j).
\]
It follows that \(C_i=\gamma((a,b))\) is a generalized one-cell,
using the affine homeomorphism between \((a,b)\) and \((0,1)\).

We must also check that the proposed figure has relatively closed
support. Set \(A_i=\gamma([a,b])\). Theorem~3.4 of
\cite{C4RefCoste} implies that \(A_i\) is closed and bounded in
\(R^n\). To spell out its scalar-image use, each coordinate image
is bounded. If \(q\) lies in the closure of \(A_i\), the image of
the continuous definable function
\[
 [a,b]\longrightarrow R,\qquad t\longmapsto\|\gamma(t)-q\|
\]
is closed and has zero in its closure. It therefore contains zero,
and \(q\in A_i\). This proves closedness without ordinary
compactness. Since \(A_i\subseteq X\), it is also closed in \(X\).

Write \(a_i=\gamma(a)\) and \(b_i=\gamma(b)\). The three cells
\[
 \{a_i\},\qquad C_i,\qquad\{b_i\}
\]
partition \(A_i\). The closed-interval homeomorphism makes \(C_i\)
dense in \(A_i\); because \(A_i\) is closed in \(X\), this says
\(\overline{C_i}^{\,X}=A_i\). The point cells are closed. Thus
the frontier condition holds for this three-cell partition, so it
is a valid figure. Its multistratum \(h_i\) at the top closed
stratum \(A_i\) is the whole figure. Both endpoint point figures
are subfigures and refinements:
\begin{equation}
 p_{a_i}\leq h_i\geq p_{b_i},\qquad
 p_{a_i}\ll h_i\gg p_{b_i}.
 \label{cell-components:arc-zigzag}
\end{equation}
Consecutive pieces have the same point \(\gamma(t_i)\) at their
common endpoint. Concatenating the finitely many zigzags
\eqref{cell-components:arc-zigzag}, and omitting the constant pieces,
connects \(p_x\) to \(p_y\).

Now suppose \(K(m)=K(n)\). Choose \(x\in|m|\) and \(y\in|n|\).
Equation~\eqref{cell-components:point-refines} connects \(m\) to
\(p_x\) and \(p_y\) to \(n\); the preceding construction joins
the two point multistrata. This proves injectivity in
\eqref{cell-components:bijection}. Its inverse sends a component
of \(X\) to the refinement component of any point multistratum
in it, independently of the chosen point.

\medskip\noindent
\emph{Compatibility between different components.}
Let \(m,n\) belong to different refinement components. Their
supports \(A=|m|\) and \(B=|n|\) lie in different ambient
components, and hence are disjoint. Both are closed relative to
\(X\). The union of their finite cell partitions is a finite
partition of \(A\cup B\), again closed relative to \(X\).
The frontier condition holds within either part. A closure from
one part is contained in its support and cannot meet a cell of the
other part, so the condition holds across the parts as well.
This union is consequently a figure \(H\). No nonempty stratum
from one side is contained in a stratum from the disjoint side;
therefore both original principal families remain downward closed
and \(m\leq H\), \(n\leq H\). This gives a common-figure witness
for compatibility. Moreover, every submultistratum of \(m\)
has its open cell disjoint from every submultistratum of \(n\),
so all cross pairs satisfy the primitive disjointness predicate.
This proves the claimed compatibility of distinct components.

\medskip\noindent
\emph{Incidence components of a finite figure.}
Let \(F\) have support \(S\). We may view its incidence poset as
the finite family of its closed strata, ordered by inclusion. This
is order-isomorphic to the poset of its multistrata: the map
\(A\mapsto m_A\) takes a closed stratum to the principal family
below it, and its inverse takes that family's top support.

For an incidence component \(\mathcal C\), each closed stratum
\(A\in\mathcal C\) is nonempty and definably connected by the
closure argument above. Hence \(S_{\mathcal C}\) is definably
connected. Indeed, a definable separation of this union would put
each connected \(A\) wholly on one side. Comparable nonempty
strata intersect, so they must lie on the same side. Incidence
connectivity puts every stratum of \(\mathcal C\) on that same
side, contrary to a nontrivial separation.

The support unions of distinct incidence components are disjoint.
If \(q\in A\cap B\), let \(D\) be the unique open cell of
\(F\) containing \(q\). The frontier condition gives
\(D\subseteq A\cap B\). Taking its relative closure gives
the closed stratum
\[
 E=\overline D^{\,X}\in F,\qquad E\subseteq A,\quad E\subseteq B.
\]
Thus \(A\) and \(B\) belong to the same incidence component.
This rules out an intersection between the support unions of
different components.

Every \(S_{\mathcal C}\) is definable and closed in \(X\), being
a finite union of closed strata. The sets \(S_{\mathcal C}\)
cover \(S\), and the complement of any one of them in \(S\)
is the finite union of the others. Each is therefore relatively
open and closed in \(S\). We have a finite partition of \(S\)
into nonempty definable clopen connected sets. Any definably
connected subset of \(S\) lies in one of them, so they are exactly
its definably connected components. The inverse correspondence
takes a component \(T\subseteq S\) to the closed strata contained
in \(T\).

Finally, an empty figure has no incidence components and has empty
support. If \(X=\varnothing\), there are no multistrata and both
sides of \eqref{cell-components:bijection} are empty. If \(n=0\),
a nonempty \(X\) is a singleton, and the point argument applies
without any nonconstant path piece. All points, subdivision endpoints
and path images used above may carry parameters from \(R\).
The auxiliary arc images are closed already in \(R^n\), which
establishes their admissibility even when \(X\) is nonclosed or
unbounded. No arbitrary cell closure has been assumed bounded,
regular or homeomorphic to a closed ball. Every connectedness and
closed-bounded-image assertion used here is definable over \(R\).
\end{proof}

\subsection{Source and method comparison}
\label{cell-components:source-comparison}

The assertion is also \cite[Proposition~7.2]{AteliersSetAtlases2026}. The proof uses the monotone-coordinate arc construction printed above.

The proof takes a continuous definable path, proves its image
closed and bounded using the same definable image theorem, and
triangulates that image compatibly with the endpoints. Coste's
compatible triangulation theorem supplies this finite figure
\cite[Theorem~4.4, p.~42]{C4RefCoste}; its connected incidence graph
then joins the endpoint multistrata. The proof above instead splits
the parameter interval and constructs its arc figures one at a time.
Both constructions establish the same equivalence relation on the
same multistrata and the identical component map
\eqref{cell-components:bijection}. They do not identify their chosen
auxiliary subdivisions. The finite-figure correspondence uses only
the existing frontier condition and definable connectedness of
closed strata. All clauses of the proposition hold at its
original scope. No finite computation is needed for this argument.
\space
\endgroup
\space
\chapter{The chronological axioms of the cell model}
\label{chap:cell-axioms}

\begingroup
\section*{Abstract}
We determine the chronological axiom table for finite frontier
partitions in an arbitrary definable ambient set over an o-minimal real
closed field.  The proofs use finite downsets, cell carriers and point
figures, together with a direct construction that replaces a prescribed
boundary subdivision.  We keep the original distinctions between ordinary
and internal refinement, whole and primitive disjointness, the two meanings
of C8, and geometric versus all-target At~14~bis.  The following section
records the precise failures of the stronger global and polyhedral
conditions.  Empty, unbounded and nonclosed ambient sets are included.

\noindent\textit{Methods: finite downsets, frontier dimension, carrier
preimages, point separation and boundary replacement.}

The axiom systems are Grothendieck's successive formulations
\cite[cote~156-4, scans~34--44, 53--83 and 87]{GrothCote156-4}
\cite[cote~156-6, scans~19--28, 62--88]{GrothCote156-6}
\cite[cote~156-7, scans~9--23]{GrothCote156-7}
\cite[cote~156-8, scans~8--9, 15--17, 20--21 and 30--32]{GrothCote156-8}
\cite[cote~156-9, scans~41--50]{GrothCote156-9}.
Part of the truth table for the generalized-cell model is in \cite[\S7]{AteliersSetAtlases2026}. We use the meanings of the axioms fixed in \cite[Definitions~A.1 and~A.4]{AteliersSetAtlases2026} and prove the positive entries directly.  The counterexamples below settle the negative
entries at the same scope.  The geometric dimension input is the frontier theorem
\cite[Theorem~3.22]{C4RefCoste}; all other cell-model facts used from
Chapter~\ref{chap:definable-cells} have complete proofs there.

\section{The model and the chronological meanings}
Fix an arbitrary o-minimal expansion of a real closed field \(R\), with
all parameters from \(R\) allowed, and a definable \(X\subseteq R^n\).
A generalized cell is a nonempty definable set definably homeomorphic to
\((0,1)^d\), including a point for \(d=0\).  A figure is a finite
partition of a relatively closed definable subset of \(X\) into generalized
cells, with the frontier property
\[
 D\cap\overline C^{\,X}\ne\varnothing
 \quad\Longrightarrow\quad D\subseteq\overline C^{\,X}.
\]
The empty figure is allowed.  A multistratum remembers the entire
principal closed-stratum family below one cell closure.  In particular
its boundary decomposition is part of the object.
Let \(M\) denote the set of all these multistrata.

Write \(E(F)\) for the finite set of elementary subfigures of \(F\),
\(O(m)=m^\circ\) for an elementary top cell, and \(|F|\) for geometric
support.  Incidence \(G\le F\) means that \(G\) is a downward-closed
subfigure.  Refinement \(G\ll F\) means that each open cell of \(G\)
is contained in an open cell of \(F\).  We write \(G\preceq F\) when
also \(|G|=|F|\); the proof below identifies this subdivision with the
cosupport definition.  Compatibility \(F\bowtie G\) means existence
of a common incidence upper figure.  Theorem~\ref{cell-model:calculus}
identifies this relation with the primitive exclusive-past criterion.
Whole disjointness is written \(\parallel\).  Primitive disjointness
\(m\delta n\) is a relation on multistrata and means
\(O(m)\cap O(n)=\varnothing\).

From the results \ref{cell-model:encoding}--\ref{cell-model:support}
we use
\begin{equation}
 |F|=\coprod_{m\in E(F)}O(m),\qquad
 |m|=\overline{O(m)}^{\,X},\qquad
 m\rho n\ \Longleftrightarrow\ m\ll n\text{ and }O(m)\subseteq O(n),
 \label{cell-axioms:identity-1}
\end{equation}
where \(\rho=\ll^\circ\) is internal refinement.  A finite union of
elementary deployments is compatible precisely when distinct elementary
objects in it have disjoint top cells.  Its compatible join has that same
union as its elementary deployment.  Whole disjointness is equivalent
to disjoint geometric supports.

The common incidence subfigure of arbitrary \(F,G\) is defined by
\begin{equation}
 E(F\wedge G)=E(F)\cap E(G).
 \label{cell-axioms:identity-2}
\end{equation}
The right side is a finite downset in either figure.  It intersects
\emph{elementary objects}, including their remembered boundary data.
An intersection of raw closed-stratum sets can keep a closed subset
with two different boundary objects; it is not this construction.
The equality \(|F\wedge G|=|F|\cap|G|\) will be proved when the
parents are compatible, rather than assumed for arbitrary parents.

\paragraph{Incidence and refinement clauses.}
Cont~1 is incidence equal to compatible refinement; Cont~2 is hereditary
compatibility.  Fig~1--4 require principal figures, compatibility-clique
downsets, closure under downward-closed subfigures and finite compatible
unions.  Cont~3 bounds incidence-chain dimension uniformly over refinements;
Cont~\(3'\) asks that each principal deployment be finite.  C1 asks for
bounded joins, including the empty join; C2 for generation by the nonzero
completely join-irreducible figures; C3 detects compatibility on elementary
subfigures.  Bounded-join primality is stated separately and proved directly.
The mature At~1--7 also ask that refinement be detected on strata, that
least carriers exist, that compatible refinement imply incidence, and that
internal refinement be transitive.  At~5 and At~6 exchange their numbers
between 156-6 and 156-7.

\paragraph{Point, restriction and compatibility clauses.}
A lieu is a refinement-minimal multistratum.  Write \(\ell(F)\) for the
lieux refining \(F\), and \(U_m\) for those refining \(m\) internally.
L1 says \(U_m\ne\varnothing\); L2 detects whole disjointness by all
pairs from the ordinary shadows; L3 makes every pair from the two open
shadows disjoint for distinct compatible multistrata.  These are At~8--10
in 156-6.  Cont~4 is nonempty, separated open shadows; Cond~7 is their
pointwise orthogonality.  Cont~5 and D\(_0\) are heredity of whole
disjointness under refinement.  Cond~8 requires the induced refinement
\(G|H\), for \(G\ll F,H\le F\), with its common-refinement universal
property.

For compatible parents \(F,G\), put \(K=F\wedge G\).  The relative
conditions C and D say that compatibility, respectively disjointness, of
\(P|K,Q|K\) implies the same relation for \(P\ll F,Q\ll G\).
C is also At~12 and the first relative CD clause.  For arbitrary parents,
the absolute CD2 criterion is
\[
 \bigl[(\forall P\ll F,Q\ll G)\;
       P|K=Q|K=0\Longrightarrow P\parallel Q\bigr]
 \quad\Longrightarrow\quad F\bowtie G.
\]
CL(spac) uses instead all pairs of lieux outside \(\ell(K)\).
The sufficient primed and polyhedral variants add \(K\in M\), or
\(K=0\) or \(K\in M\), to the antecedent.  They do not require
this extra condition of every compatible pair.  At~\(9'\) is the
corresponding exterior-lieu biconditional; At~\(9_\Sigma\) additionally
requires \(E(K)\in\Sigma\).  The positive row below takes \(\Sigma\)
to be all finite posets.

\paragraph{Gluing, support and extension clauses.}
At~11 glues refinements with matching restrictions over an incidence
cover; At~\(11'\) is the two-parent matching-overlap condition.  At~11~bis
asks for a supremum of an incidence-filtered family when its stratal
restrictions have suprema.  At~Fil assumes these restrictions are
eventually stationary.  The final C8 of 156-4, scan~87, glues
\emph{subdivisions}.  The earlier C8\(_0\) on page~83 excludes
\(m\le\Phi\preceq m\) and \(m\preceq\Psi\le m\) unless all
objects in the corresponding chain are equal.

At~13, or At~supp, asks that a whole-disjointness witness separating a
refinement from its parent can be chosen to refine the parent.  C5
preserves cosupport under subdivision, where cosupport is the collection
of figures wholly disjoint from the given figure.  C6 gives induced subdivisions,
uniqueness, the carrier-stratum formula and preservation of bounded joins.
C7\(_0\) and At~14 extend a prescribed subdivision of a subfigure;
canonical extension is the greatest, hence least fine, such extension.
Geometric At~14~bis adds the cartesian carrier square, a complementary
carrier order isomorphism, and the mixed incidence rule with its second
argument outside the changed boundary.  At~14~ter gives a unique
elementary extension of a subdivision of an elementary boundary.

\paragraph{Relational and spatial clauses.}
Mag~1--4 require the two orders and their inclusion, least carriers,
symmetric irreflexive primitive disjointness hereditary under internal
refinement, and primitive disjointness of all distinct strata below a
common top.  The strong primed form takes internal refinement as primitive,
with unique carrier factorization and its incidence exchange law.  The
last comparable-only primed clauses are weaker.  Mog/Mag~L1--L2 use the
nonempty internal lieu-shadows and their detection of primitive
disjointness; the divisible presentations express the same point relation
and the specified comparable or two-strata orthogonality conditions.
Atlas At~1--5 combine bounded joins, elementary generation, compatibility
and refinement detection, the primitive relation's elementary domain,
and the exclusive-past compatibility formula.  Renamed At~1--4 retain
the strong relational theory.  At~spat~1--3 require the incidence order,
primitive relation, the comparable-pair clause and injective deployment
into \emph{ordered spatial figures}, whose distinct labels are orthogonal.
Their refinement relation is the carrier-support condition Raff proved
in Theorem~\ref{cell-model:support}.

\section{The complete chronological table}
\begin{theorem}[Cell-axiom truth table at the typed chronological scope]
\label{cell-axioms:truth-table}
For every o-minimal expansion of a real closed field \(R\), the following
table holds at the meanings specified above.  A true entry holds for
every definable \(X\), including arbitrary point parameters, relative
closures, the empty figure and the empty ambient set.  A false entry
means failure for some definable \(X\); it does not assert failure
for every \(X\).
\begin{center}
\begin{tabular}{p{.16\linewidth}p{.66\linewidth}p{.09\linewidth}}
\hline
System & Clauses & Value\\ \hline
156-4, Cont & Cont~1--5, Fig~1--4, finite geometric dimension,
finite principal deployments and Cond~7--8 & True\\
156-4, C & C1--C3, bounded-join primality, C5--C6, C7\(_0\),
canonical extension, final C8 and C8\(_0\) & True\\
156-4, global & Incidence C4 and full-product C4~bis & False\\
156-6, core & At~1--8, At~9, At~\(9'\), At~10--13,
At~\(11'\) and At~11~bis & True\\
156-6, posets & At~\(9_\Sigma\) with \(\Sigma\) all finite posets & True\\
156-6, restricted & At~\(9''\), or the empty-or-principal restriction
in At~\(9_\Sigma\) & False\\
156-6, extension & At~14, geometric At~14~bis and At~14~ter & True\\
156-6, reflection & Literal all-target carrier order reflection
in At~14~bis & False\\
156-7, sufficient & At~C, At~D, At~D\(_0\), At~CD, At~CD2, its sufficient
primed version, At~L1--L3, CL(spac), sufficient CL(pol) and At~supp & True\\
156-7, necessary & At~pol~1 and At~simp~1 & False\\
156-8, magazines & Mag~1--4, the strong internal-refinement formulation,
the weaker primed clauses, Mog/Mag~L1--L2 and the stated divisible clauses & True\\
156-8, atlases & Atlas At~1--5 and At~Fil & True\\
156-9 & Renamed At~1--4 and typed At~spat~1--3 & True\\ \hline
\end{tabular}
\end{center}
The sufficient polyhedral compatibility tests and the necessary
empty-or-principal intersection conditions retain their separate
quantifiers.  Geometric At~14~bis restricts its mixed incidence rule
to the unchanged complement; the all-target reading does not.
\end{theorem}
\sourcecredit{The predicates being checked are Grothendieck's: C4/C4bis in \citet[cote~156-4, scans~65--66]{GrothCote156-4}, and the polyhedral/simplicial predicates in \citet[cote~156-7, scans~14--15]{GrothCote156-7}.}

\begin{proof}\label{proof:cell-axioms:truth-table}
We first prove each positive row.  The negative rows follow from
Proposition~\ref{cell-limits:scope} below and the already established
Example~\ref{cf:all-target-control}, as specified at the end of the proof.

\paragraph{Incidence, primes and the finite figure axioms.}

The empty figure exists, including when \(X=\varnothing\).  If a
family \((F_i)_{i\in I}\) is bounded by a figure \(H\), every
\(E(F_i)\) is a downset in the finite set \(E(H)\).  Their union is
therefore a finite downset in \(E(H)\) and presents their least upper
figure.  In particular
\begin{equation}
E\Bigl(\bigvee_iF_i\Bigr)=\bigcup_iE(F_i).
\label{cell-axioms:identity-3}
\end{equation}
This includes an arbitrary index set and the empty family; no
definability of an arbitrary infinite geometric union is assumed,
because the bounded deployment already lies in the finite \(E(H)\).

Every figure is the join of its elementary subfigures, by \eqref{cell-axioms:identity-3}.  These
are exactly its nonzero completely join-irreducible pieces.  Indeed,
if an elementary figure \(m\) is a join of figures below it, its top
element must occur in one member of their union, and downward closure
then puts all of \(m\) in that member.  Conversely any nonzero
irreducible figure, expressed as the finite join of its elementary
subfigures, equals one of them.  The same top-element argument gives
the stronger bounded-join primality:
\begin{equation}
m\le\bigvee_iF_i\quad\Longrightarrow\quad m\le F_i
 \text{ for some }i.
\label{cell-axioms:identity-4}
\end{equation}
The top-element argument proves primality directly in this model;
equality-based irreducibility alone is not used to infer it.

If each elementary member of \(F\) is compatible with every
elementary member of \(G\), the finite union of their elementary
deployments is a compatibility clique.  The established compatible
union theorem makes it a figure, hence makes \(F,G\) compatible.
The converse follows by taking subfigures of a common upper figure.
Thus C1--C3 and the mature At 1--3 incidence clauses all hold.

The Fig conditions follow with their full finite scope.  A principal
deployment is a figure (Fig 1).  A figure is a downward-closed
compatibility clique (Fig 2).  Every downward-closed part of its
deployment is a figure (Fig 3).  Two finite figures whose cross-pairs
are compatible have their union as a figure (Fig 4).  Conversely any
finite downset of pairwise-compatible multistrata is the union of
finitely many principal figures and hence is admitted.  In the empty atelier the sole figure is the empty set, as Grothendieck's text requires.  Hereditary compatibility, Cont 2, follows because subfigures
of a common upper figure still have that common upper figure.

\paragraph{Compatible refinement and the two dimension readings.}

Suppose \(G\ll F\) and \(G\bowtie F\).  For every \(m\in E(G)\),
its nonempty top cell is contained in the top cell of its carrier
\(a\in E(F)\).  In a common upper figure, two distinct elementary
objects have disjoint top cells.  The containment therefore forces
\(m=a\).  Thus \(E(G)\subseteq E(F)\), giving \(G\le F\).
The reverse implication follows from subfigure cell retention and
compatibility.  Hence
\begin{equation}
G\le F\quad\Longleftrightarrow\quad
 G\ll F\text{ and }G\bowtie F.
\label{cell-axioms:identity-5}
\end{equation}
This proves Cont 1 and the compatible-refinement incidence clauses
of 156-6 At 6 and 156-7 At 5.  The orders themselves are partial
orders by the established calculus.

For a strict chain \(m_0<\cdots<m_k\le m\), frontier dimension gives
\[
 0\le\dim O(m_0)<\cdots<\dim O(m_k)\le\dim O(m).
\]
Thus its length \(k\) is at most \(\dim O(m)\le n\).  More strongly,
if \(q\ll m\), the top cell of \(q\) lies in a cell of \(m\), so
\(\dim O(q)\le\dim O(m)\); every chain in \(E(q)\) has length at
most this number.  Consequently
\begin{equation}
\sup_{q\ll m}\dim_{\rm comb}E(q)\le\dim O(m)\le n.
\label{cell-axioms:identity-6}
\end{equation}
Every principal ideal is finite because elementary figures are finite.
This proves the finite geometric dimension condition, Cont 3 and the
optional Cont \(3'\).  On cote~156-4, scan~36, the supremum over \(q\ll m\) has \(E(m)\) rather than \(E(q)\) under it.
Both that literal principal bound and the intended uniform-refinement
bound \eqref{cell-axioms:identity-6} hold.  The two readings remain distinct.

\paragraph{Carriers, ordinary/internal factorization and restrictions.}

For \(G\ll F\), let \(c_{G,F}:E(G)\to E(F)\) send a cell to its
unique containing target cell, including the remembered elementary
boundary data of that target.  The previously proved carrier calculus
gives monotonicity and composition
\begin{equation}
c_{Q,F}=c_{G,F}\,c_{Q,G}\qquad(Q\ll G\ll F).
\label{cell-axioms:identity-7}
\end{equation}
For \(m\ll F\), the carrier of its top cell is the least elementary
subfigure of \(F\) refined by all of \(m\).  Indeed monotonicity
puts every lower cell carrier below that top carrier, and any competing
target must contain it.  Thus for elementary \(m,n\),
\begin{equation}
m\ll n\quad\Longleftrightarrow\quad
 \exists!a\le n\text{ with }m\rho a.
\label{cell-axioms:identity-8}
\end{equation}
Nonempty target cells partition their parent, which proves uniqueness.
Internal refinement is a partial order: reflexivity is clear,
transitivity follows from transitivity of \(\ll\) and inclusion of
top cells, and antisymmetry follows from antisymmetry of \(\ll\).

The figure-level refinement-by-strata clause is also verified, not
assumed from notation.  If \(G\ll F\), each elementary \(m\le G\)
refines the elementary target at its carrier.  Conversely, if every
\(m\le G\) refines some \(a\le F\), its top cell lies in an open
cell of \(a\), hence in a cell of \(F\).  All cells of \(G\) then
refine \(F\).  This is At 4 in the mature chronological presentations.
The least-carrier assertion proves 156-6 At 5; internal transitivity
proves At 7.

For \(H\le F\) define
\begin{equation}
E(G|H)=c_{G,F}^{-1}(E(H)),\qquad
 \lvert G|H\rvert=|G|\cap|H|.
\label{cell-axioms:identity-9}
\end{equation}
This is a finite lower ideal, hence a
subfigure of \(G\), and it refines \(H\).  It is also the greatest
common lower bound of \(G\) and \(H\) for refinement.  To verify
the stronger assertion, suppose \(Q\ll G\) and \(Q\ll H\).
Its carrier in \(F\) belongs to \(E(H)\).  By \eqref{cell-axioms:identity-7}, the carrier
in \(G\) of every cell of \(Q\) therefore belongs to
\(c_{G,F}^{-1}(E(H))\).  Hence \(Q\ll G|H\).  This proves the
induced-refinement axiom Cond 8, including its common-refinement
universal property, not merely its subfigure universal property.

On cote~156-4, scan~44, the defining line has \(Y'\ll X\), while the diagram below it and the subsequent description use \(Y'\ll X'\).  The B.1 dictionary calls this
``induced refinement'', which is the typed version proved by \eqref{cell-axioms:identity-9}.
The unprimed version cannot be identified with it: for a
nonempty \(Y\ll X\) and a proper substratum \(X'\), its displayed
selection can retain all of \(Y\), even when their supports miss
\(|X'|\).  Our positive clause follows the explicitly stipulated
typed meaning, while leaving that source discrepancy visible.

Preimages under carriers preserve every union and intersection of
subfigures in a fixed parent.  Equation \eqref{cell-axioms:identity-7} gives both transitivity
laws.  For \(K\le H\le F\) and \(G\ll F\),
\[
 (G|H)|K=G|K.
\]
For \(Q\ll G\ll F\) and \(H\le F\),
\[
 Q|H=Q|(G|H),
\]
where the left restriction uses \(Q\ll F\) and the right one
uses \(Q\ll G\).  These equalities follow from equality of their
carrier-preimage deployments and include empty restrictions.

\paragraph{Lieux and the relative disjointness/compatibility axioms.}

Every point \(x\in X\) defines the point figure \(p_x\), since
parameters are allowed and a point is relatively closed.  These are
exactly the refinement-minimal multistrata: every elementary figure
has a point refinement in its nonempty top cell, while a nonempty
figure refining a point is that point.  Consequently
\begin{equation}
L\cong X,\qquad \ell(F)\cong|F|,\qquad
 U_m\cong O(m),\qquad p_x\parallel p_y\Longleftrightarrow x\ne y.
\label{cell-axioms:identity-10}
\end{equation}
The nonempty open shadow and its separation for distinct compatible
strata prove Cont 4, Cond 7, At 8, At 10 and At L1/L3.  Whole
disjointness is equivalent to support disjointness, so
\begin{equation}
F\parallel G\quad\Longleftrightarrow\quad
 (\forall p\in\ell(F),q\in\ell(G))\ p\parallel q.
\label{cell-axioms:identity-11}
\end{equation}
This proves At 9 and At L2, as well as the optional point detection
clause when it is included.  Refinement implies support containment;
therefore disjoint parents have disjoint refinements.  This is Cont 5
and At D\(_0\), with arbitrary figure parents and empty cases included.

Now take compatible parents \(F,G\), and put \(K=F\wedge G\).
They are subfigures of one figure, so their cells are pieces of the
same partition and
\begin{equation}
|K|=|F|\cap|G|.
\label{cell-axioms:identity-12}
\end{equation}
Let \(P\ll F,Q\ll G\).  Suppose \(P|K\) and \(Q|K\) are
compatible.  If top cells of \(m\le P\) and \(a\le Q\) intersect
at \(x\), then \eqref{cell-axioms:identity-12} puts \(x\) in \(|K|\).  A cell refining
\(F\) which meets the support of its subfigure \(K\) lies wholly
in the carrier cells of \(K\); hence \(m\le P|K\), and similarly
\(a\le Q|K\).  Compatibility of those restrictions forces \(m=a\).
Thus all distinct elementary objects in \(E(P)\cup E(Q)\) have
disjoint top cells.  Their union is a figure, so \(P\bowtie Q\).
The reverse implication is hereditary compatibility.  Therefore
\begin{equation}
P\bowtie Q\quad\Longleftrightarrow\quad P|K\bowtie Q|K.
\label{cell-axioms:identity-13}
\end{equation}
This proves the elementary and figure versions of 156-6 At 12,
156-7 At C and the corresponding relative At CD 1 clause.

Every point of \(|P|\cap|Q|\) already lies in \(|K|\); \eqref{cell-axioms:identity-9} gives
\[
 |P|\cap|Q|=\lvert P|K\rvert\cap\lvert Q|K\rvert.
\]
Support disjointness therefore gives
\begin{equation}
P\parallel Q\quad\Longleftrightarrow\quad P|K\parallel Q|K.
\label{cell-axioms:identity-14}
\end{equation}
This proves At D, its earlier At CD \(1'_0\) form, and the relative
compatibility/disjointness package referred to as At CD.  No
identification of incidence intersection with geometric intersection
was used before the parent compatibility hypothesis made \eqref{cell-axioms:identity-12} valid.

\paragraph{Absolute compatibility and the finite-poset version.}

For arbitrary figures \(F,G\), let \(K=F\wedge G\), interpreted
by \eqref{cell-axioms:identity-2}.  We claim the cell-model criterion
\begin{equation}
F\bowtie G\quad\Longleftrightarrow\quad |F|\cap|G|=|K|.
\label{cell-axioms:identity-15}
\end{equation}
Necessity is \eqref{cell-axioms:identity-12}.  For sufficiency, any intersecting pair of top
cells, one from each figure, meets \(|K|\).  The common subfigure
\(K\) has a unique cell containing that point.  Since its cells are
cells of both figures, their partition properties identify both
original elementary objects with that common object.  All other top
cells are disjoint, and the compatible union theorem applies.

The point condition
\begin{equation}
\forall p\in\ell(F)\setminus\ell(K),\quad
         q\in\ell(G)\setminus\ell(K),\qquad p\parallel q
\label{cell-axioms:identity-16}
\end{equation}
is exactly the equality on the right of \eqref{cell-axioms:identity-15}, by \eqref{cell-axioms:identity-10}.  This proves
At \(9'\) and CL(spac), with their stated elementary scope and even
with arbitrary finite figure parents.  Every \(E(K)\) is finite,
so adjoining the condition \(E(K)\in\Sigma\), when \(\Sigma\)
contains all finite posets, changes nothing.  This proves the positive
At \(9_\Sigma\) entry.  It does not impose an empty or principal
intersection condition.

For the absolute refinement formulation, suppose that whenever
\(P\ll F,Q\ll G\) have \(P|K=Q|K=0\), we have \(P\parallel Q\).
If \(x\in|F|\cap|G|\setminus|K|\), take
\(P=Q=p_x\).  Both restrictions are empty by \eqref{cell-axioms:identity-9}, but a nonempty
point is not disjoint from itself, a contradiction.  Thus \eqref{cell-axioms:identity-15}
holds, proving At CD2, or C(spac).  The point choices are elementary,
so they prove the version testing only elementary refinements as well.
Adding \(K\in M\), or the later alternative \(K=0\) or \(K\in M\),
to the antecedent gives a weaker sufficient condition and is therefore
also valid.  These are the specified At CD2\( '\) and CL(pol)
sufficiency clauses.  They are distinct from a necessary polyhedral
intersection condition on every compatible pair.

\paragraph{Gluing, arbitrary covers and filtered families.}

Let \(F=\bigvee_{i\in I}F_i\) be an incidence cover, and let
\(P_i\ll F_i\) have matching restrictions over all pairwise
intersections.  Because each \(F_i\le F\) is a downset in the
finite \(E(F)\), there are only finitely many distinct \(F_i\).
If \(F_i=F_j\), the matching condition over that entire figure
forces \(P_i=P_j\).  Thus the set of distinct pairs \((F_i,P_i)\)
is finite, even when \(I\) is infinite.

For every pair of indices, \eqref{cell-axioms:identity-13} applies because their parents are
compatible and their restrictions coincide.  Hence the elementary
union of all \(P_i\) is a finite compatible downset and gives a
figure \(P\).  It refines \(F\), cell by cell.  For any fixed
\(j\), restriction distributes over this finite union, and
\[
 P_i|F_j=P_i|(F_i\wedge F_j)
        =P_j|(F_i\wedge F_j)\le P_j.
\]
The term \(i=j\) then gives \(P|F_j=P_j\).  Conversely any
refinement of \(F\) is the union of its restrictions to the cover:
the carrier of each of its cells lies in one \(F_i\), by \eqref{cell-axioms:identity-3}.
The glued figure is therefore unique.

For the original stratum-indexed At 11, the prescribed \(P_m\ll m\)
need only satisfy \(P_m|a=P_a\) for \(a\le m\).  Given two
strata \(m,n\le F\), their common subfigure is the join of their
common elementary substrata.  Restriction preserves this join by
carrier preimages, so both \(P_m\) and \(P_n\) restrict there to
the same union of the \(P_a\).  The preceding gluing argument
therefore applies.  At \(11'\) is the two-parent case with matching
restrictions, already a special case of \eqref{cell-axioms:identity-13}.

If every \(P_i\) is a subdivision of \(F_i\), the glued support is
\(\bigcup_i|F_i|=|F|\); hence \(P\) is a subdivision of \(F\).
This proves the final C8 at 156-4/87 with its arbitrary-index wording.

For At 11 bis, let \((P_i)\) be a filtered incidence-increasing
family of refinements of \(F\), and suppose each family
\((P_i|m)\), \(m\in E(F)\), has a supremum \(Q_m\) in the
finite-figure system.  All members lie below that finite figure, and
\eqref{cell-axioms:identity-3} says that their union of elementary deployments is \(E(Q_m)\).
Choose, for each of its finitely many elementary members, an index
where it occurs; filteredness gives an index containing all of them.
Thus \(P_i|m\) is eventually equal to \(Q_m\).  There are only
finitely many \(m\in E(F)\), so one common index makes all these
restrictions stationary.  A refinement is the union of its stratal
restrictions; the entire family is therefore eventually constant.
Its eventual value is its supremum.  This proves At 11 bis.

The At Fil in 156-8/20 assumes eventual stationarity of the same
restrictions directly, so the final finite-index argument applies
without the preceding supremum step.  We use incidence-increasing families, as in the statement, not the marginal proposal to replace incidence by refinement.  An empty
index family, if permitted by one's filtered-set convention, has
supremum the empty figure; if \(F=0\), all refinements are already
empty.  No compactness or infinite geometric-union theorem is used.

\paragraph{Supports, subdivision and the cycle axioms.}

Suppose \(P\ll F\) and a figure \(Y\) is disjoint from \(P\)
but not from \(F\).  Since disjointness is geometric support
disjointness, choose
\[
 x\in|Y|\cap|F|\setminus|P|.
\]
The point figure \(p_x\) refines both \(Y\) and \(F\), is
disjoint from \(P\), and is not disjoint from \(F\).  This proves
At 13 at its ordinary-lieu-shadow scope and At supp, including the
arbitrary-parent version.  In particular the point lies in the
ordinary shadow \(\ell(F)\); we have not replaced that domain by
the open shadow of an elementary parent.

For \(P\ll F\), equality of disjointness polars of figures is
equivalent to \(|P|=|F|\): equal supports suffice, and a point in
\(|F|\setminus|P|\) detects any proper containment.  This proves
that the geometric definition of subdivision agrees with the B.S
cosupport definition, and proves C5.

It also agrees with incidence-maximal refinement.  If
\(|P|\ne|F|\), choose \(x\in|F|\setminus|P|\).  The compatible
union \(P\vee p_x\) strictly contains \(P\) and still refines
\(F\).  Conversely if \(|P|=|F|\) and \(P\le Q\ll F\), a
new elementary member of \(Q\) would have a nonempty top cell
disjoint from \(|P|\), but contained in \(|Q|\subseteq|F|=|P|\),
which is impossible.  Thus \(P=Q\).

If \(F'\preceq F\) and \(G\le F\), its induced restriction
\(G'=F'|G\) has support \(|G|\), by \eqref{cell-axioms:identity-9}, hence is a subdivision
of \(G\).  It is unique among subfigures of \(F'\) with that
support: within a fixed figure, omitting a cell omits its nonempty
top cell from the support.  The carrier-preimage description gives
the exact stratum formula and preservation of all bounded joins.
This proves every stated part of C6, including both transitivity laws.

Finally, \(m\le\Phi\preceq m\) implies
\(m\ll\Phi\ll m\), hence \(m=\Phi\); likewise
\(m\preceq\Psi\le m\) gives \(m=\Psi\).  This is precisely
C8\(_0\), separately from the gluing C8 already proved.

\paragraph{Canonical boundary replacement and At 14.}

Let \(G\le F\) and \(G'\preceq G\).  Construct \(F^*\) with
the open cells of \(G'\) and all the open cells of \(F\) whose
elementary strata do not belong to \(G\).  These are a finite
partition of \(|F|\): a subfigure of \(F\) is a union of whole
cells, and \(|G'|=|G|\).

We verify every cross-frontier case.  Two retained cells satisfy the
original frontier condition of \(F\); two new cells satisfy that
of \(G'\).  Let \(D'\) be a new cell and \(C\) a retained cell.
The closure of \(D'\) is contained in the relatively closed
\(|G|\), whereas \(C\cap|G|=\varnothing\); hence \(C\) does
not meet that new closure.  If \(D'\) meets \(\overline C^{\,X}\),
let \(D\) be its carrier cell in \(G\), also a cell of \(F\).
Then \(D\) meets \(\overline C^{\,X}\), so the old frontier
condition gives \(D\subseteq\overline C^{\,X}\), and hence
\(D'\subseteq\overline C^{\,X}\).  Thus the new partition is a
valid figure.  All its cells are existing generalized cells; no new
closed-ball or regularity assumption is needed.

The figure \(F^*\) refines \(F\), has its full support and induces
exactly \(G'\) on \(G\).  It is moreover the greatest, or least
fine, subdivision with that prescribed restriction.  For any such
subdivision \(H\), an \(H\)-cell whose carrier in \(F\) belongs
to \(G\) is a cell of \(H|G=G'\).  Any other \(H\)-cell lies
in a retained open cell of \(F\).  Thus every \(H\)-cell lies
in a cell of \(F^*\), giving \(H\ll F^*\), and equal supports
give \(H\preceq F^*\).  Uniqueness follows from antisymmetry.
This constructs C7\(_0\), the canonical extension strengthening,
and At 14 at the full stated scope.

Let \(c:E(F^*)\to E(F)\) be the carrier.  Its inverse image of
\(E(G)\) is \(E(G')\); the deployment square is therefore
cartesian.  The complement is indexed by the retained closed strata
of \(F\), and \(c\) is an order isomorphism there: their closed
supports and the inclusion relations between them have not changed.
Their elementary boundary objects may have changed, which is exactly
why an isomorphism rather than equality of object labels is used.

For \(\xi\in E(G')\) and \(\eta\in E(F^*)\setminus E(G')\),
let \(B\) and \(A\) be their closed supports, and let \(D=c(\xi)\)
be the old carrier of the top cell of \(\xi\).  We have
\begin{equation}
B\subseteq A\quad\Longleftrightarrow\quad |D|\subseteq A.
\label{cell-axioms:identity-17}
\end{equation}
One direction uses \(B\subseteq|D|\).  For the other, a point
of the nonempty top cell of \(\xi\), contained in the old carrier
cell of \(D\), meets \(A\).  The old frontier condition then
puts all of that carrier cell, and its closure \(|D|\), in \(A\).
Equation \eqref{cell-axioms:identity-17} is precisely the geometric mixed-incidence condition
of At 14 bis.  The raw line 156-6/088:11 instead quantifies
\(\eta\in\widetilde F'\) without the complementary restriction;
that distinct all-target reading is not the positive clause just
proved and is covered by the established counterexample
\ref{cf:all-target-control}.

For At 14 ter, take an elementary parent \(m\) and a subdivision
\(B'\preceq\partial m\).  Adjoin the original top closed support
\(|m|\) to the closed strata of \(B'\).  The preceding construction
retains the original top cell \(O(m)\), and every new lower stratum
lies below that top.  Thus it is elementary, has boundary exactly
\(B'\), and is a subdivision of \(m\).  Any elementary subdivision
with that boundary has the same top closed support \(|m|\) and
exactly those proper strata, hence is the same object.  Empty
boundaries, point parents and nonregular cell closures are included.

\paragraph{Strong, primed and divisible magazine formulations.}

Mag 1 is the pair of partial orders \(\le,\ll\) with incidence
implying refinement.  Mag 2 is the least-carrier property \eqref{cell-axioms:identity-8}.
Mag 3 is symmetry and irreflexivity of disjoint nonempty top cells,
and its heredity follows from top-cell containment under \(\rho\).
Mag 4 holds for all distinct \(a,b\le m\), since their top cells
are different cells of the same finite partition.  These verify the
strong four-axiom formulation of 156-8/8.

In the internal-refinement presentation, \(\le\) and \(\rho\)
are partial orders.  Equation \eqref{cell-axioms:identity-8} recovers \(\ll\) by a unique
\(\rho\)-then-incidence factorization.  For the exchange clause,
if \(a\le m\rho n\), then \(a\ll n\); its carrier \(b\le n\)
satisfies \(a\rho b\), uniquely.  More generally this applies to
every substratum of \(m\).  These are the strong primed carrier
clauses.  The hereditary primitive condition is unchanged.  The
later Mag \(4'\), asking only \(a<b\Rightarrow a\delta b\), is
weaker than the two-strata clause already proved and therefore also
holds.  We use the correctly typed formula on cote~156-8, scan~31; scan~30 repeats the unprimed \(X\rho Y\) after quantifying \(X',Y'\), a variable slip not needed here.

Mog/Mag L1 is \eqref{cell-axioms:identity-10}, since every top cell contains a point.  Mog/Mag
L2 at 156-8/016:5--9 says that pairwise disjointness of all points in
the two open shadows implies primitive disjointness.  Here it says
exactly that \(O(m)\cap O(n)=\varnothing\), by the last equality
of \eqref{cell-axioms:identity-10}, so both directions hold.  This is the strong local
primitive-disjointness criterion; it is not merely the whole-support
criterion At L2 of 156-7.

For the divisible presentations, the relation on lieux is inequality
of points and is symmetric and irreflexive.  Distinct strata under a
common parent have disjoint top cells, hence all pairs of their open
lieux are disjoint.  This proves the 156-8/016 Mag div 3 and div 4
clauses.  In the later 156-8/032 version, the lieux are the common
minimal elements for \(\le\) and \(\rho\).  They again are exactly
the point figures: any nonpoint elementary object has a proper
internal point refinement.  Its Mag div 1 follows from the orders
and the point relation; Mag div 2 is the unique-carrier/exchange
argument above; its comparable-only Mag div 3 follows from the
strong two-strata condition.  Nonempty open shadows verify the
divisibility prerequisite whenever it is stated separately.

\paragraph{Atlas and renamed spatial axioms.}

For the atlas presentation 156-8/20--21, At 1 is the bounded-union
construction \eqref{cell-axioms:identity-3}.  At 2 is the order embedding \(F\mapsto E(F)\)
and elementary generation.  At 3 is compatibility detected on
elementary subfigures.  At 4 is the deployment criterion for refinement
proved by the carrier argument above.  For At 5(a), primitive disjointness is a relation
on \(M\) only, extended to all figures by being false outside that
domain.  At 5(b) is the exclusive-past definition of elementary
compatibility; the compatible-union theorem identifies it with
existence of a common upper figure.  Mag 1--4 are verified above.
The needed bounded-join primality is established independently by
\eqref{cell-axioms:identity-4}, so the stronger downset representation is valid for this model.
At Fil is covered by the finite stationarity argument above.

The renaming in 156-9/041:5 transfers the strong four-axiom magazine
presentation, hence all its At 1--4 hold.  In the spatial presentation,
At spat 1 gives the incidence order and the symmetric irreflexive
primitive relation, already proved.  At spat 2 follows because distinct
incident strata have disjoint top cells.  For At spat 3 use the
established support isomorphism \(\Sigma_M\cong\mathcal P(X)\).
The deployment of \(m\) is the ordered family of its nonempty
pairwise-disjoint top-cell support labels.  From this labeled order,
recover the closed support of each member by taking the union of the
top-cell labels at and below it.  Thus all closed strata and the
entire elementary boundary figure are recovered; the deployment map
is injective into the correctly typed ordered spatial-figure target.
Its pairwise orthogonality condition holds because these are cells of
one partition.  The direct Raff sufficiency proved earlier identifies
its spatial refinement with the actual cellwise refinement.

\paragraph{Empty and relative scope.}
If \(X=\varnothing\), there are no multistrata and exactly one figure,
the empty one.  Point and carrier existence clauses quantify over empty
multistratum domains; every required figure operation has the indicated
empty value.  All dimension arguments are finite-dimensional definable
arguments, and all closures are in the fixed \(X\).  No Archimedean
compactness is used.  A nonclosed or unbounded ambient set therefore
requires no change, and the elementary closures need not be regular
closed cells.

\paragraph{Negative rows.}
Proposition~\ref{cell-limits:scope} supplies admissible finite cell
figures refuting global incidence C4 and C4~bis, the necessary
empty-or-principal intersection clause of At~\(9''\) and its restricted
At~\(9_\Sigma\) version, At~pol~1, and At~simp~1.  Its constructions
work over every allowed real closed field.  The literal all-target
At~14~bis is refuted by the interval subdivision in
Example~\ref{cf:all-target-control}, with the same relative-closure
and remembered-boundary conventions.  The false entries therefore
have precisely the existential meaning specified in the statement.
\end{proof}

\paragraph{Exact scope.} The proof spells out common-refinement universality, the intersection of full elementary objects, arbitrary-cover gluing and canonical boundary replacement. Here Cond~7 is the orthogonality of points in distinct compatible open strata.

The source dictionary, rather than an unqualified reuse of labels, fixes
the theorem.  The unprimed variable under the Cont~3 supremum, the \(Y'\ll X\) versus \(Y'\ll X'\) discrepancy in Cond~8, and the uncertain free-variable mark in At~5(a) on cote~156-8, scan~21, are left as they stand.  The last clause's margin explicitly says that primitive
internal disjointness is a relation on \(M\); that is the typed domain
used here.  The geometric At~14~bis just proved is distinct from the
all-target assertion refuted in Example~\ref{cf:all-target-control}.
The positive computations and the separate counterexamples account for
every row.  We give the remaining finite witnesses and the precise
boundary of the closed-support hypothesis in the following section.

\section{The exact limits of the cell model}
\label{cell-limits:section}

The preceding positive results use a fixed definable ambient set,
relatively closed supports and finite figures. They do not impose the
global incidence or polyhedral restrictions considered here.
We give the examples over an arbitrary real closed field and
specify which meaning of compatibility is involved in the altered
nonclosed-support class.

\subsection{The incidence and polyhedral requirements}

Let \(M\) be the poset of elementary figures under incidence
\(\le\), and let \((M_i)_{i\in I}\) be the finite-path components
of its undirected comparability graph. Write \(D(F)\) for the elementary
deployment of a figure, and let \(\mathcal F_i\) consist of figures
with deployment in \(M_i\), including the empty figure.
The global axiom C4 requires any two multistrata belonging to different
components to be compatible. C4 bis requires, for every tuple
\((F_i)\in\prod_i\mathcal F_i\), a figure \(F\) whose restriction
to \(M_i\) is \(F_i\) for every \(i\). The universal product quantifier is the one Grothendieck writes; the previous page
separately discusses tuples with only finitely many nonempty entries
\cite[cote~156-4, scans~65--66]{GrothCote156-4}.

The polyhedral condition At pol~1 requires that compatible elementary
figures with a common lower multistratum have a greatest common lower
multistratum. Thus their common incidence figure must be empty or
elementary. The additional At simp~1 condition requires the proper
incidence past of every multistratum to be empty or to have at least
two maximal elements
\cite[cote~156-7, scans~14--15]{GrothCote156-7}.
The biconditional At~\(9''\) also requires compatible elementary
figures to have empty or elementary incidence intersection
\cite[cote~156-6, scan~64]{GrothCote156-6}.
These are necessity requirements. The sufficient compatibility tests
CL(pol) and At CD2\( '\) have a different logical form, treated below.

\begin{proposition}[Scope limits over every real closed field]
\label{cell-limits:scope}
Let \(R\) be any real closed field with an o-minimal expansion and
parameters allowed. The following failures occur in the cell model;
one may use the same ambient set \(X=(-2,2)^2\) throughout.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Global incidence C4 and C4 bis fail. Even componentwise assembly
  with only two nonempty component entries can fail.
\item Compatible elementary figures can have a nonempty nonelementary
  incidence intersection. Consequently At pol~1 and At~\(9''\) fail.
\item A nonminimal elementary figure can have exactly one maximal
  proper incidence substratum, so At simp~1 fails.
\item A uniformly semialgebraic infinite family of subdivisions of one
  finite figure need not have a common finite subdivision.
\item If arbitrary nonclosed supports are allowed and closures are
  taken only relative to each figure's own support, disjoint supports
  need not admit a common incidence upper figure. The primitive
  exclusive-past compatibility predicate can still hold for that pair.
\end{enumerate}
The last clause concerns the altered support convention. The first four
hold with the fixed-ambient, relatively-closed-support convention of the
cell model itself.
\end{proposition}
\sourcecredit{\citet[cote~156-7, scans~14--15]{GrothCote156-7}; \citet[cote~156-6, scan~64]{GrothCote156-6}.}

\begin{proof}\label{proof:cell-limits:scope}
All the sets and maps below are semialgebraic. In particular, they are
definable in every indicated expansion, and no completeness or
Archimedean property of the field is used.

\paragraph{Global incidence components.}
The whole ambient set \(X=(-2,2)^2\) is a generalized two-cell via
\((s,t)\mapsto(4s-2,4t-2)\) from \((0,1)^2\). Let \(u\) be its
figure consisting of that single cell, with sole closed stratum \(X\),
and let \(p\) be
the point figure at \(P=(0,0)\). Their elementary pasts are
\[
 D(u)=\{u\},\qquad D(p)=\{p\}.
\]
Both are valid figures: \(X\) is closed relative to itself, the point
is closed in \(X\), and their frontier conditions are immediate.

The element \(u\) is isolated in the whole incidence poset \(M\).
If a nonempty elementary figure \(v\) satisfies \(v\le u\), its
closed-stratum family is a nonempty subfamily of \(\{X\}\), so
\(v=u\). If \(u\le v\), then every stratum of \(v\) is a subset
of \(X\). Downward closure of the subfamily \(\{X\}\) inside
\(v\) forces every such stratum into that singleton family. Hence
again \(v=u\). The latter argument also proves that the only figure
which can be an incidence upper bound of \(u\) is \(u\) itself.

The different element \(p\) lies in a different component, but it is
incompatible with \(u\). Their two exclusive top cells, \(X\) and
\(\{P\}\), intersect. Equivalently, no common upper figure can exist,
since it would have to be \(u\), which does not contain \(p\) as a
stratum. This disproves C4. Notice that \(p\ll^\circ u\): the point
lies in the sole open cell of \(u\). Thus the incidence components
are not being confused with refinement components.

Let \(i\) be the component of \(u\) and \(j\ne i\) the component
of \(p\). Choose \(F_i=u\), \(F_j=p\), and the empty figure at
every other component. An assembly would contain both \(u\) and
\(p\) in its deployment, making it a common incidence upper bound.
The preceding contradiction proves failure of C4 bis, already for this
finitely supported tuple.

\paragraph{A common incidence figure need not be elementary.}
Put \(P=(0,0)\), \(Q=(1,0)\), and for \(\epsilon\in\{1,-1\}\)
define
\[
 C_\epsilon=\{(t,\epsilon t(1-t)):0<t<1\},\qquad
 A_\epsilon=\{(t,\epsilon t(1-t)):0\le t\le1\}.
\]
The parameter map is a definable homeomorphism from \((0,1)\) onto
\(C_\epsilon\), with inverse the first coordinate. Its closure in
\(X\) is \(A_\epsilon\): the graph equation and the inequalities
\(0\le t\le1\) make this set closed, and the two endpoints are limits
of points of the open graph. All these points lie in \(X\), because
\(0\le t(1-t)\le1/4\).

Let \(a_\epsilon\) be the elementary figure with cells
\(C_\epsilon,\{P\},\{Q\}\), and let \(p,q\) be the point
figures at its endpoints. Then
\[
 D(a_\epsilon)=\{p,q,a_\epsilon\}.
\]
The two open arcs are disjoint: equality of their second coordinates
would give \(2t(1-t)=0\), contrary to \(0<t<1\). Their closed
supports meet exactly at \(P,Q\). Hence the four cells
\(C_+,C_-,\{P\},\{Q\}\) form a finite frontier figure on the
closed support \(A_+\cup A_-\). It is a common incidence upper bound
of \(a_+\) and \(a_-\). In the primitive formulation their exclusive
pasts consist of the two arc objects, whose top cells are disjoint.

Their common elementary past is exactly \(\{p,q\}\). The two
points are incomparable, and no common lower multistratum dominates
both. The incidence meet in the figure poset nevertheless exists: it is
the two-point figure \(p\vee q\). It is not elementary, being a join
of two proper nonzero subfigures. Thus the infimum required in \(M\)
by At pol~1 does not exist. The same compatible pair violates the
empty-or-elementary requirement in At~\(9''\), proving \textup{(ii)}.

\paragraph{One maximal proper predecessor.}
Consider
\[
 S=[0,2)\times\{0\}\subset X,\qquad
 C=(0,2)\times\{0\}.
\]
The support \(S\) is closed relative to \(X\): it is the intersection
of \(X\) with the closed half-axis \(\{(x,y):x\ge0, y=0\}\).
The open cell \(C\) is a generalized one-cell by \(t\mapsto(2t,0)\)
from \((0,1)\), and its closure in \(X\) is \(S\). The missing
endpoint \((2,0)\) is not in the ambient set. Thus the partition
\(C,\{P\}\) is a valid figure with two cells. Its elementary top object
has exactly one proper substratum, namely \(p\), so its nonempty
proper past has just one maximal element. This proves \textup{(iii)}.
Equivalently, the semialgebraic map
\[
 s\longmapsto\left(\frac{2s}{1+|s|},0\right)
\]
identifies this figure with the elementary half-line figure
\(\{0\},(0,\infty)\) in ambient \(R\); its inverse on the axis is
\((x,0)\mapsto x/(2-|x|)\).

There is also a bounded closed-support control, as in the proof. Let
\[
 T=\{(x,y):x^2+y^2=1\},\qquad a=(-1,0),\qquad C_T=T\setminus\{a\}.
\]
The rational map
\[
 r(s)=\left(\frac{1-s^2}{1+s^2},\frac{2s}{1+s^2}\right),
 \qquad r^{-1}(x,y)=\frac{y}{1+x},
\]
is a definable homeomorphism \(R\to C_T\), as substitution verifies.
The map \(s\mapsto(1+s/(1+|s|))/2\) is a definable homeomorphism
\(R\to(0,1)\), with inverse obtained by sending
\(v=2t-1\) to \(v/(1-|v|)\). Hence \(C_T\) is a generalized
one-cell. Its closure is \(T\): the only missing point is \(a\),
and
\[
 \|r(s)-a\|^2=\frac{4}{1+s^2}
\]
shows that every neighborhood of \(a\) meets \(C_T\), by choosing
\(|s|\) sufficiently large in the field. The partition
\(C_T,\{a\}\) again has a top elementary figure with exactly one
proper substratum. This example does not rely on an unbounded support
or on an endpoint lying outside the ambient set. It
uses the stated permission that a generalized cell's closure need not
be a closed ball.

\paragraph{An infinite family of subdivisions.}
Let \(F_0\) partition \([0,1]\times\{0\}\) into its two endpoints
and \((0,1)\times\{0\}\). For each \(t\in(0,1)\), let \(F_t\)
have cells
\[
 \{P\},\quad(0,t)\times\{0\},\quad\{(t,0)\},\quad
 (t,1)\times\{0\},\quad\{Q\}.
\]
All interval cells are generalized one-cells by affine maps. Their
closures are the corresponding closed segments with the displayed
endpoints. Thus \(F_t\) is a finite frontier figure with the same
closed support as \(F_0\), and every cell of \(F_t\) lies in a cell
of \(F_0\). It is therefore a subdivision of \(F_0\).

Suppose a finite figure \(H\) were a common subdivision of all
\(F_t\). Its support contains \((t,0)\) for every \(t\in(0,1)\).
The cell of \(H\) containing that point must lie in the unique
\(F_t\)-cell containing it, which is \(\{(t,0)\}\). It is therefore
that singleton. Distinct parameters force distinct cells, contradicting
finiteness. The family is uniformly semialgebraic in \(t\). Even the
countable subfamily \(t=1/(k+2)\), \(k=0,1,2,\ldots\), suffices:
these are distinct rational elements of every real closed field, and a
figure with \(N\) cells cannot contain \(N+1\) of the required point
cells. This proves \textup{(iv)} without a convergence assumption.

For a finite set of cut parameters \(t_1<\cdots<t_r\), the partition
at all those points has \(r+2\) point cells and \(r+1\) interval
cells. Each of its \(2r+3\) cells lies in a cell of every selected
\(F_{t_i}\), so this is an explicit common subdivision. For no cut
parameters it is \(F_0\). The example therefore preserves exactly the
finite moderation of the original model.

\paragraph{Moving the ambient closure to each support.}
For this clause only, allow arbitrary definable supports and take every
figure's closures in its own support. Keep the identity of a closed
stratum and the downward-closed incidence relation.
Let \(E\) be the one-cell figure on
\(A=(0,1)\times\{0\}\), whose sole closed stratum is \(A\) under
this altered convention, and let \(p\) be the point figure at
\(P=(0,0)\). They are individually allowed, and their supports are
disjoint.

If \(H\) were a common incidence upper bound, its support \(U\)
would contain both \(A\) and \(P\), and \(A\) would have to remain
one of its closed strata. But every stratum of \(H\) is a closure
in \(U\), so is closed in \(U\). The point \(P\) belongs to
\(\overline A^{\,U}\setminus A\): every neighborhood of \(P\)
contains \((t,0)\) for a sufficiently small positive \(t<1\).
This contradicts closedness. The argument applies to every possible
support \(U\) containing the two figures, including supports larger
than their union. Thus no common incidence upper figure exists.

This is the compatibility used in the original Part~B.1 convention:
\(F\bowtie G\) means that \(F,G\) have a common incidence upper
bound. In contrast, the primitive exclusive-past test still calls
\(E,p\) compatible: their pasts consist only of themselves and their
top cells are disjoint. The enlarged class therefore fails to realize
that primitive predicate by its actual figure poset. Both facts are
needed to state the scope correctly. The original model excludes
\(E\), since \(A\) is not closed in the fixed ambient \(X\).
This proves \textup{(v)}.
\end{proof}

\subsection{Which sufficient criteria survive}

The polyhedral counterexample does not refute the sufficient CL(pol)
or At CD2\( '\) test. CL(pol) puts the empty-or-elementary requirement
on the common incidence figure \(K\) in its antecedent; the earlier
At CD2\( '\) requires an elementary intersection. The two-arc example
satisfies neither extra hypothesis. More generally, the absolute
sufficient compatibility test is valid in the cell model.

To see this directly, take elementary figures \(m,n\) and let \(K\)
be their common incidence subfigure, using equality of whole elementary
figures with their boundary partitions. If a point
\[
 z\in(|m|\cap|n|)\setminus|K|
\]
existed, its point figure would refine both \(m\) and \(n\), restrict
to the empty figure over \(K\) on both sides, and fail to be disjoint
from itself. Thus the CD2 antecedent, asserting disjointness for every
such pair of refinements, excludes this point. The equivalent lieu
antecedent excludes it directly. Both imply
\[
 |m|\cap|n|=|K|.
\]
Every open cell in either exclusive past is disjoint from \(|K|\).
The displayed identity therefore makes the two exclusive pasts
primitively disjoint, which is compatibility in the fixed-ambient cell
model. This proves the sufficient implication even without an
empty-or-elementary restriction on \(K\).

The same distinction is needed for At~\(9_\Sigma\): the primary
biconditional adds \(D(K)\in\Sigma\) to the point-separation condition
\cite[cote~156-6, scan~79]{GrothCote156-6}.
The two-arc witness has \(D(K)=\{p,q\}\), a two-element antichain,
and satisfies the point-separation condition. Hence any proposed
\(\Sigma\) excluding that poset gives a false biconditional. This
does not refute the criterion when \(\Sigma\) contains all finite
incidence posets; then the membership condition is automatic here.

\paragraph{Finite and empty controls.}
The empty tuple of component figures is assembled by the empty figure,
and any tuple with only one nonempty component entry is assembled by
that entry. The C4 bis counterexample requires two incompatible entries.
The explicitly sorted finite cut sets in the proof give common
subdivisions of every finite subfamily of the infinite witness. A
subdivision of the empty figure is empty, so arbitrary families of its
subdivisions still have a common subdivision.

For disjoint relatively closed supports in the original model, the
finite union of their figures preserves every closed stratum and the
frontier condition; it supplies the required compatibility. Empty
figures cause no failure in either support convention. If the ambient
set itself is empty, there are no multistrata, C4 and the polyhedral
conditions are vacuous, and the unique tuple in the empty component
product is assembled by the empty figure. These checks show that the
proposition asserts failure in the general class, rather than failure
for every ambient set.

\paragraph{The already established all-target At~14 bis distinction.}
At~14 bis lets its second comparison variable range over the whole new deployment; the superscript and the first argument in the comparison map are uncertain \cite[cote~156-6, scan~88]{GrothCote156-6}.
For the precise reading which identifies that map with the carrier and
requires order reflection against every new target, the counterexample
is already proved in Example~\ref{cf:all-target-control}.
Take a full interval figure \(G=F\) and subdivide it at an interior
point. Any extension inducing the prescribed subdivision on all of
\(F\) is that subdivision itself. Its two new interval strata are
incomparable but have the same old interval carrier. Their carriers are
therefore comparable while the new strata are not. This does not
contradict the geometric mixed condition, whose target is outside the
subdivided part; for \(G=F\) that outside set is empty. The source
reading, the restricted positive statement and the established literal
counterexample retain their separate scopes.

\space
\endgroup
\space
\chapter{Abstract refinement calculus}
\label{chap:abstract-calculus}

\section*{Abstract}
We complete the abstract carrier calculus in a prime atelier. Restriction
is a refinement infimum and preserves arbitrary incidence joins and
meets inside the specified parent lattices. We then construct the unique
ordered deployment obtained by replacing a downset, distinguishing its
unique diagram isomorphism from equality or coarseness of realizing
atelier objects. Finally, literal C6 uniqueness excludes incidence and
subdivision cycles for all figures; full C7 extension makes the derived
refinement relation a partial order. No dimension or nonempty-deployment
hypothesis is required.

The prime presentation and magazine carrier laws were established in
Chapter~\ref{chap:magazines-ateliers}, especially
Lemma~\ref{magatelier:carrier-laws}. The three statements proved here, on carriers, deployments and C6--C8, are also \cite[Propositions~5.7, A.18 and~A.23]{AteliersSetAtlases2026}. The chronological primitive
subdivision conventions are retained from the primary manuscript
\cite[cote~156-4, scans70,72--73 and83]{GrothCote156-4}.

\section{Prime incidence and carrier hypotheses}
Write \(E(F)=\{x\in M:x\le F\}\). Use the established prime bounded-join
presentation: incidence subfigures of a fixed figure \(F\) are exactly
the downsets of \(E(F)\). Their arbitrary joins and meets inside that
parent are set unions and intersections; the empty join is 0 and the
empty meet is \(F\). Compatibility means having an incidence upper bound.
The refinement relation \(\ll\) is a partial order containing incidence.
The required core clauses are:
\begin{enumerate}
\item At4: \(P\ll F\) if and only if every \(x\in E(P)\) refines
some \(y\in E(F)\).
\item At5: if \(x\in M\) and \(x\ll F\), then
\(\{y\in E(F):x\ll y\}\) has a least element \(c_F(x)\).
\item At6: compatible elementary objects with \(x\ll y\) satisfy
\(x\le y\).
\item At7: the internal relation \(x\rho y\), meaning
\(c_y(x)=y\), is transitive.
\end{enumerate}
For \(P\ll F\), write \(c_{P,F}:E(P)\to E(F)\) for \(x\mapsto c_F(x)\).
No lieux or dimension assumption is made. The definitions include 0:
At4 and generation imply that a nonzero figure cannot refine 0.

\section{The complete restriction calculus}
\noindent\emph{Source.}
\cite[Proposition~5.7]{AteliersSetAtlases2026}.

\begin{theorem}[Carriers, refinement infima and incidence operations]
\label{abstract:carrier-calculus}
In the prime atelier with At4--At7 specified above, carrier maps are
monotone and compose. For \(P\ll F\) and \(G\le F\), the figure
\[
 E(P|G)=\{x\in E(P):x\ll G\}
       =c_{P,F}^{-1}(E(G))
\]
exists and is \(\inf_{\ll}\{P,G\}\).
The map \([0,F]_{\le}\to[0,P]_{\le}\),\(G\mapsto P|G\),
preserves arbitrary joins and meets, including the empty ones.
For fixed \(G\le F\), the map
\([0,P]_{\le}\to[0,P|G]_{\le}\),\(A\mapsto A|G\), does the same.
All operations are incidence operations in these fixed-parent lattices.
If \(F,G\) are compatible, every common refinement refines \(F\cap G\).
These statements hold for arbitrary, possibly infinite deployments and
include the empty figure.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~70, 72--73 and 83]{GrothCote156-4}; the formulation is that of \cite[Proposition~5.7]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:abstract:carrier-calculus}
First, for \(y\in E(F)\),
\[
 c_F(x)=y\quad\Longleftrightarrow\quad x\rho y.
\]
For the forward implication, any \(z\le y\) with \(x\ll z\) is also a
candidate in \(E(F)\), hence \(y\le z\). Conversely,\(y\) is a candidate
in \(F\), so \(c_F(x)\le y\); internality forces the reverse inequality.
The claim is understood only where \(x\ll F\) and \(y\in E(F)\).

The carrier map is monotone. If \(x\le x'\) in \(E(P)\), then
\(x\ll x'\ll c_F(x')\), so leastness gives
\(c_F(x)\le c_F(x')\). For \(x\in E(F)\),\(c_F(x)\le x\) and
\(x\ll c_F(x)\); antisymmetry of \(\ll\) gives \(c_F(x)=x\).
Thus carriers of incidence inclusions are inclusions.

For \(P\ll F\ll H\), let \(y=c_F(x)\) and \(z=c_H(y)\).
Then \(x\rho y\rho z\), so At7 gives \(x\rho z\). Since \(z\in E(H)\),
the characterization above gives
\[
 c_{P,H}=c_{F,H}\circ c_{P,F}.
\]
This is pointwise and does not assume any finite deployment.

Now fix \(P\ll F\) and \(G\le F\). For \(x\in E(P)\),
\[
 x\ll G\quad\Longleftrightarrow\quad c_F(x)\in E(G).
\]
If \(x\ll G\), its carrier in \(G\) is a candidate in \(F\), so
\(c_F(x)\le c_G(x)\in E(G)\); downward closure applies. Conversely,
\(c_F(x)\in E(G)\) and \(x\ll c_F(x)\) imply \(x\ll G\).
Consequently
\[
 E(P|G)=c_{P,F}^{-1}(E(G))
       =\{x\in E(P):x\ll G\}
\]
is a downset of \(E(P)\), hence is a figure. It satisfies \(P|G\le P\)
and \(P|G\ll G\), the latter by At4.

If \(Q\ll P\) and \(Q\ll G\), take \(z\in E(Q)\) and set
\(x=c_P(z)\). Carrier composition along \(Q\ll P\ll F\) and along
\(Q\ll G\le F\) gives
\[
 c_F(x)=c_F(z)=c_G(z)\in E(G).
\]
Thus \(x\in E(P|G)\), and \(z\ll x\). At4 gives \(Q\ll P|G\).
This proves the full universal property
\[
 P|G=\inf_{\ll}\{P,G\}.
\]
It includes \(Q=0\),\(P=0\) and \(G=0\); in particular \(P|0=0\)
and \(P|F=P\).

For an arbitrary family \((G_i)_{i\in I}\) of incidence subfigures
of \(F\), inverse image proves
\[
 P|\bigvee_{i\in I}G_i=\bigvee_{i\in I}(P|G_i),\qquad
 P|\bigwedge_{i\in I}^{[0,F]}G_i
 =\bigwedge_{i\in I}^{[0,P]}(P|G_i).
\]
The superscripts specify the ambient principal incidence lattices.
Both formulas include \(I=\varnothing\): they say \(P|0=0\) and \(P|F=P\).
For the first variable, fixing \(G\le F\) gives a complete-lattice map
\[
 [0,P]_{\le}\longrightarrow[0,P|G]_{\le},\qquad A\longmapsto A|G,
\]
because \(E(A|G)=E(A)\cap E(P|G)\). It preserves arbitrary unions
and intersections, including empty ones in these stated source and
target lattices. If an empty intersection on the right were instead
taken in \([0,P]\), its value would be \(P\), and that unqualified
empty-family formula would be false unless \(P|G=P\). For nonempty
families this ambient distinction disappears. These statements also
give every finite or infinite incidence-union/intersection identity
in either variable under a fixed parent.

Finally suppose \(F,G\) are compatible and choose an incidence upper
bound \(H\). For \(x\in E(F)\) with \(x\ll G\), At4 gives
\(y\in E(G)\) with \(x\ll y\). Both \(x,y\) lie below \(H\), hence are
compatible; At6 gives \(x\le y\), so \(x\in E(G)\).
The reverse inclusion is immediate. Therefore \(F|G=F\cap G\),
where the restriction is formed inside parent \(H\). The universal
property just proved yields
\[
 Q\ll F,\ Q\ll G\quad\Longrightarrow\quad Q\ll F\cap G.
\]
Thus a compatible incidence meet is also the refinement meet, with
no finiteness hypothesis.
\end{proof}

\section{The exact uniqueness of a replacement deployment}
\noindent\emph{Source.}
\cite[Proposition~A.18]{AteliersSetAtlases2026}.

\begin{theorem}[Replacement of a downset]
\label{abstract:deployment-unique}
Let \(A\) be a downset of an arbitrary poset \(B\), and let
\(r:A'\to A\) be monotone. There exists, up to unique isomorphism
over these data, exactly one ordered deployment with cartesian inverse
image \(A'\), complementary order isomorphism to \(B\setminus A\),
and mixed incidence rule
\[
 x\le y\quad\Longleftrightarrow\quad r(x)\le_B y
 \qquad(x\in A',\ y\in B\setminus A).
\]
Its underlying set is the tagged union \(A'\amalg(B\setminus A)\),
with the original within-piece orders and no exterior-to-interior
inequalities. This uniqueness of an abstract diagram does not force
equality of realizing atelier objects or a coarsest realizing extension.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~70, 72--73 and 83]{GrothCote156-4}; the formulation is that of \cite[Proposition~A.18]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:abstract:deployment-unique}
Retain the arbitrary posets and monotone map in the statement. Define the disjoint union
\(E=A'\amalg C\),\(C=B\setminus A\), with the original orders on
each summand, no \(C\)-to-\(A'\) relations, and
\[
 x\le y\quad\Longleftrightarrow\quad r(x)\le_B y
 \qquad(x\in A',y\in C).
\]
Reflexivity and antisymmetry follow from the two given orders and the
absence of reverse mixed relations. For transitivity, an admissible
three-term chain has types \(A'A'A'\),\(CCC\),\(A'A'C\), or \(A'CC\).
The pure cases use the original orders. In the first mixed case,
\(x\le x'\) and \(r(x')\le y\) imply \(r(x)\le r(x')\le y\)
by monotonicity of \(r\). The other mixed case uses
\(r(x)\le y\le y'\). This proves that \(E\) is a poset.

Define \(p:E\to B\) by \(r\) on \(A'\) and the identity on \(C\).
The same cases prove monotonicity. Its inverse image of \(A\) is
exactly \(A'\), with its original induced order, and its restriction
on \(C\) is an order isomorphism onto \(B\setminus A\).
The square with \(A'\to E\),\(r\),\(A\to B\),\(p\) is cartesian
in posets: any compatible pair of monotone maps into \(E\) and \(A\)
has its \(E\)-map in \(p^{-1}(A)=A'\), and the unique factorization
is monotone because \(A'\) has the induced order.

Conversely take any deployment with these fixed data, cartesian
internal part, complementary order isomorphism and stated mixed rule.
The internal and complementary identifications give a unique set
bijection from \(A'\amalg C\). There is no exterior-to-interior
inequality: if \(e\le a'\), monotonicity gives
\(p(e)\le r(a')\in A\), and the downset property would force
\(p(e)\in A\), contradicting that \(e\) is exterior. All pure orders
and all remaining mixed inequalities are prescribed, so the bijection
and its inverse are monotone. It is the unique order isomorphism over
the fixed data: the internal identification determines every internal
point, and the complementary isomorphism determines every exterior
point. This proves existence and uniqueness up to unique isomorphism
for arbitrary posets. Empty summands and empty total deployment require
no exception; if \(A=\varnothing\), existence of \(r\) forces
\(A'=\varnothing\).

\end{proof}

\paragraph{Distinct objects realizing the same diagram.}

The following two-object datum is that of \cite[Counterexample~A.17]{AteliersSetAtlases2026}. Let \(M=\{a,x\}\), incidence equality, refinement
\(a\ll x\), and primitive internal disjointness empty. Principal
deployments are singletons, so carriers are unique and internal
refinement is the given transitive order; all required orthogonality
clauses are vacuous. Exclusive-past compatibility allows only equal
nonempty objects, and the full figures are \(0,a,x\). Bounded joins
are prime. At4--At7 hold directly: the only nontrivial elementary
refinement is \(a\ll x\), whose target has the unique carrier \(x\).
Every nonempty figure has disjointness cosupport \(\{0\}\), hence
\(a\preceq x\) in the cosupport subdivision convention.
For \(F=x\),\(G=G'=0\), both \(F'=a\) and \(F'=x\) have singleton
ordered deployments mapping isomorphically to \(E(F)\), empty cartesian
boundary and unchanged complementary deployment; the mixed condition
is vacuous. They are distinct atelier figures. The two distinct objects therefore realize isomorphic ordered deployment diagrams.

\paragraph{A coarsest extension is not supplied by the diagram.}
The following finite prime-core example makes the extra order condition explicit.
Take \(M=\{q,p,u,v,x\}\). Incidence has just
\(q<u,q<v,p<x\) in addition to equality. Refinement is the partial
order generated by those inequalities and \(q\ll p,u\ll x,v\ll x\).
Take primitive internal disjointness to be precisely the symmetric
pairs between \(\{p,q\}\) and \(\{x,u,v\}\).
The principal deployments are
\[
 \begin{aligned}
D(q)&=\{q\},& D(p)&=\{p\},& D(u)&=\{q,u\},\\
D(v)&=\{q,v\},& D(x)&=\{p,x\}.
\end{aligned}
\]
All carriers are least. The nonidentity internal pairs are exactly
\(q\rho p,u\rho x,v\rho x\); thus internality is transitive.
The displayed disjointness is hereditary under these internal pairs,
and all distinct elements of each principal deployment are internally
disjoint. The strong magazine axioms therefore hold.
Exclusive-past compatibility has precisely the nonidentity pairs
\(q,u\),\(q,v\),\(p,x\); for every other distinct pair a required
exclusive-past disjointness fails. Thus the full figures are 0 and the
five principal figures just displayed. Refinement of these figures is
the displayed refinement order, with 0 below all figures. The bounded
incidence presentation is prime and At4--At7 follow from the same
carrier list. No two nonzero figures are disjoint, so subdivisions
between nonzero figures are exactly their refinement inequalities.

Prescribe \(F=x\),\(G=p\),\(G'=q\). The subdivisions of \(F\)
are \(q,p,u,v,x\). Those with induced boundary exactly \(q\) are
\(q,u,v\): the other two induce \(p\). The candidate \(q\) has
empty complementary deployment, so fails the required complementary
isomorphism to \(E(x)\setminus E(p)=\{x\}\).
Both \(u,v\) do satisfy it: their carrier sends \(q\) to \(p\)
and their top to \(x\), and \(q< u\), respectively \(q<v\), agrees
with \(p<x\). They are the only diagram extensions and are
refinement-incomparable. Hence this extension fiber has no coarsest
member. This supplementary example asserts the prime core only, not
unlisted lieu or spatial axioms; the abstract deployment theorem has
no such optional hypotheses.

\section{Primitive subdivision and literal C6 uniqueness}
This section uses a different chronological presentation. Both
\(\le\) and primitive \(\preceq\) are partial orders on the figure
set; in particular \(\preceq\) is not merely a relation or a preorder.
Do not replace this premise with the later derived
cosupport definition. The literal C6(a) hypothesis is:
\[
 A'\preceq A,\ B\le A\quad\Longrightarrow\quad
 \text{there is exactly one }B'\text{ with }B'\le A',\ B'\preceq B.
\]

\begin{proposition}[C6 cycles and the derived refinement order]
\label{abstract:C6-C8}
For the two primitive partial orders and literal C6(a) predicate just
specified,
\[
 F\le H\preceq F\quad\Longrightarrow\quad F=H
\]
holds for all figures. Both elementary C8$_0$ clauses follow.
Assume additionally full C7$_0$: for every \(B\le A\) and
\(B'\preceq B\), there exists \(A'\preceq A\) with \(B'\le A'\),
inducing the prescribed subdivision. Then
\[
 P\ll F\quad\Longleftrightarrow\quad
 \exists H\ (P\le H\preceq F)
\]
is a partial order containing both incidence and primitive subdivision.
No finiteness or nonempty hypothesis is required.
\end{proposition}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~72--73 and 83]{GrothCote156-4}; the formulation is that of \cite[Proposition~A.23]{AteliersSetAtlases2026}.}

\noindent\emph{Source.}
\cite[Proposition~A.23]{AteliersSetAtlases2026}.
C6(a)'s selecting predicate consists of exactly the two displayed
relations; its adjacent stratum formula is not an extra uniqueness
condition. The primary clauses are in
\cite[cote~156-4, scan72, C6(a); scan73, C7$_0$; scan83, C8$_0$]{GrothCote156-4}.

\begin{proof}\label{proof:abstract:C6-C8}
 If
\(F\le H\preceq F\), apply it to \(A'=H,A=F,B=F\).
Both \(B'=H\) and \(B'=F\) qualify, the latter by reflexivity of
\(\preceq\). Therefore \(F=H\). This is a law for all figures,
not only elementary ones. The first C8$_0$ clause
\(m\le\Phi\preceq m\Rightarrow m=\Phi\) is immediate.
For the second,\(m\preceq\Psi\le m\), apply the same law with
\(F=\Psi,H=m\).

The extension hypothesis C7$_0$ applies to every diagram
\[
 B\le A,\quad B'\preceq B.
\]
It supplies \(A'\preceq A\) with \(B'\le A'\), and says that the
induced subdivision is \(B'\). Literal C6 identifies that induction
uniquely. The following proof uses this full extension hypothesis;
a boundary-only or selected-diagram version would not suffice.
Define
\[
 P\ll F\quad\Longleftrightarrow\quad
 \text{there exists }H\text{ with }P\le H\preceq F.
\]
It is reflexive by \(H=P\). It contains both primitive orders.
For transitivity suppose \(P\le A\preceq F\) and
\(F\le B\preceq G\). Extend the subdivision \(A\preceq F\)
along \(F\le B\) by C7 to obtain \(A\le C\preceq B\).
Then \(P\le C\preceq G\), as required.

For antisymmetry let \(P\le A\preceq F\) and
\(F\le B\preceq P\). The same extension gives
\(A\le C\preceq B\). Hence \(P\le C\preceq P\), and the C6
no-cycle law yields \(C=P\). Since \(C\preceq B\preceq P=C\),
primitive subdivision antisymmetry gives \(B=P\). Also
\(P\le A\le C=P\), so \(A=P\). We have \(F\le P\preceq F\),
and one more application of the no-cycle law gives \(F=P\).
Thus the derived refinement is a partial order. No finiteness,
generation, elementary-object or nonempty hypothesis enters this
argument; it applies to all figures, including \(0\) whenever \(0\) is present.
\end{proof}
\space
\chapter{Restricted atlases and filtered gluing}
\label{chap:filtered-atlases}

\begingroup
\section*{Abstract}
Finite matching-refinement gluing does not force At~Fil, At~11~bis or
gluing over arbitrary incidence covers.  We give a countable strong
magazine with a prime admitted atlas, nonempty open lieu-shadows, the
full local point-disjointness law, and the relative C and D axioms.
Every finite gluing problem has a unique solution, even for infinite
parents.  An incidence-increasing sequence of refinements nevertheless
stabilizes at every parent stratum and has no admitted incidence upper
bound.  The same missing union defeats infinite-cover gluing.  Every
principal multistratum is finite and zero-dimensional.

\noindent\textit{Methods: explicit relational models, prime bounded joins,
carrier restrictions and finite versus infinite admission.}

Grothendieck explicitly separates finite gluing from the additional
stability needed for infinite index sets and introduces At~Fil in that
context \cite[cote~156-8, scan~20, At~Fil and its admitted-union explanation]{GrothCote156-8}.
The earlier At~11~bis replaces local stationarity by existence of local
suprema \cite[cote~156-6, scan~81]{GrothCote156-6}.
The counterexample developed here is also \cite[Counterexample~A.12]{AteliersSetAtlases2026}. The proof below treats its admitted infinite figures,
including the distinction between an incidence upper bound and a
refinement upper bound.

\section{The required closure conditions}
For a magazine \(M\), a full figure is a downward-closed compatibility
clique.  An admitted atlas \(\mathscr F\) is a chosen family of such
figures.  The closures relevant here include all elementary principal
figures, all downward-closed subfigures of admitted figures and all finite
compatible unions.  In the prime incidence presentation, every
incidence-bounded family has a join, every figure is generated by its
elementary strata, and each elementary figure is completely join-prime
for bounded joins.  None of these formulations demands admission of
all unbounded compatible unions.

We use \(\le\) for incidence, \(\ll\) for refinement and \(\rho\)
for internal refinement determined by least carriers.  Primitive
internal disjointness \(\delta\) is a relation on multistrata.
Compatibility of figures means an admitted common incidence upper bound;
whole disjointness \(F\parallel G\) means compatibility together
with empty incidence intersection.  The elementary compatibility
relation is defined by primitive disjointness of the two exclusive
incidence pasts.  Lieux are the refinement-minimal multistrata;
\(U_m\) is the set of their internal refinements of \(m\).

For \(P\ll F\) and \(G\le F\), write \(P|G\) for induced
restriction.  Relative C and D require, for compatible parents
\(F,G\) with \(K=F\cap G\), that compatibility or whole
disjointness of \(P|K,Q|K\) implies the same relation for
\(P\ll F,Q\ll G\), respectively.  These are the typed conditions of \cite[Definitions~A.1 and~A.4]{AteliersSetAtlases2026}.

At~Fil says that an incidence-increasing family \((P_i)\) of refinements
of a fixed admitted \(F\), indexed by a directed set, has an admitted
incidence supremum whenever each restriction \(P_i|m\), for
\(m\in E(F)\), is eventually stationary.  At~11~bis assumes only
that these restriction families have admitted incidence suprema.
Arbitrary incidence-cover gluing asks that refinements \(P_j\ll F_j\)
of any incidence cover \(F=\bigvee_jF_j\), matching over every pairwise
intersection, glue to a unique admitted refinement of \(F\).
The existence of a refinement upper bound \(F\) does not give an
incidence upper bound for the \(P_i\).

\section{A complete counterexample}
\begin{counterexample}[Finite gluing does not force filtered or arbitrary gluing]
\label{filtered-atlas:independence}
There exists an admitted atlas \(\mathscr F\) of a countable strong
magazine satisfying all of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It contains every principal figure, every subfigure of an admitted
figure, every finite compatible union and every incidence-bounded join,
including the empty join.  Its nonzero completely join-irreducible
figures are its elementary figures, and they are completely prime for
bounded joins.
\item Incidence and refinement are partial orders with
\(\le\subseteq\ll\).  Refinement is detected on strata, least carriers
exist and compose, compatible refinement is incidence, and internal
refinement is transitive.  Strong Mag~1--4 and the typed atlas At~1--5
hold.  Every principal incidence deployment is a singleton.
\item Open lieu-shadows are nonempty and satisfy
\[
 x\delta y\quad\Longleftrightarrow\quad
 (\forall p\in U_x,q\in U_y)\ p\parallel q.
\]
Whole disjointness is detected on ordinary lieu-shadows.  Relative
C, D and D\(_0\) hold on all admitted figures.
\item Every finite matching-refinement gluing problem has a unique
admitted solution, including problems with infinite parents and patches.
The same is true for finite matching subdivisions.
\end{enumerate}
Nevertheless At~Fil, At~11~bis and arbitrary incidence-cover gluing all
fail.  A single incidence-increasing sequence of refinements has
eventually constant stratal restrictions, each with an admitted supremum,
but has no admitted incidence upper bound.  Arbitrary-cover subdivision
gluing also fails.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-8, scans~20--21]{GrothCote156-8}; the formulation is that of \cite[Counterexample~A.12]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:filtered-atlas:independence}
\leavevmode\par
\paragraph{The underlying strong magazine.}
Let \(N=\{1,2,\ldots\}\), and take two different symbols \(a_n,p_n\)
for each \(n\in N\), all symbols for different indices also distinct.
Put
\[
 M=\{a_n,p_n:n\in N\},\qquad \iota(a_n)=\iota(p_n)=n.
\]
Incidence on \(M\) is equality.  Ordinary and internal refinement are
both the reflexive relation generated by
\[
 p_n\ll a_n\qquad(n\in N),
\]
with no other strict comparisons.  Primitive disjointness is
\begin{equation}
x\delta y\quad\Longleftrightarrow\quad\iota(x)\ne\iota(y).
\label{filtered-atlas:identity-1}
\end{equation}
We will identify each symbol with its elementary singleton figure.

Both incidence and refinement are partial orders, and incidence is
contained in refinement.  Since the incidence past of any \(y\) is
\(D(y)=\{y\}\), the least carrier of \(x\ll y\) inside \(y\) is
\(y\), uniquely.  Thus internal refinement really is the same relation
as the specified \(\ll\).  It is transitive because two strict
refinement steps cannot be composable: each goes from a \(p_n\)
to its corresponding \(a_n\).

The relation \(\delta\) is symmetric and irreflexive.  Refinement
preserves the index \(\iota\), so primitive disjointness is hereditary
under internal refinement in both arguments.  There is no pair of
distinct elements in a single principal incidence past; hence the
strong two-strata clause
\[
 x\ne y,\quad x,y\le z\quad\Longrightarrow\quad x\delta y
\]
holds with its full quantified scope.  These observations verify strong
Mag 1--4, not merely its weaker comparable-only version.  Every principal
incidence past is finite and has combinatorial dimension zero.

The primitive exclusive-past compatibility relation between elementary
objects is
\begin{equation}
x\bowtie y\quad\Longleftrightarrow\quad
 x=y\ \text{ or }\ \iota(x)\ne\iota(y).
\label{filtered-atlas:identity-2}
\end{equation}
Indeed distinct principal pasts are the singleton sets \(\{x\}\) and
\(\{y\}\), so the defining cross condition is exactly \eqref{filtered-atlas:identity-1}; for equal
objects the exclusive pasts are empty.  A compatibility clique therefore
contains at most one of \(a_n,p_n\) for each index \(n\).

\paragraph{The admitted atlas and its complete bounded incidence core.}
For disjoint subsets \(A,B\subseteq N\), with \(B\) finite but \(A\)
arbitrary, write
\[
 F(A,B)=\{a_n:n\in A\}\cup\{p_n:n\in B\}.
\]
Define the admitted figures by
\begin{equation}
\mathscr F=\{F(A,B):A\cap B=\varnothing,\ B\text{ finite}\}.
\label{filtered-atlas:identity-3}
\end{equation}
The figure incidence order is inclusion.  The full clique atlas on
\(M\) would allow arbitrary \(B\); our atlas is the specified proper
subcollection.  This admitted-family distinction will be the only source
of the failure below.

Every elementary principal figure \(\{a_n\}\) or \(\{p_n\}\)
belongs to \(\mathscr F\).  The empty figure is \(F(\varnothing,
\varnothing)\).  Every subfigure, even an arbitrarily large one, of an
admitted figure is admitted: it is again a clique and its \(p\)-part is
a subset of a finite set.  Since incidence on \(M\) is equality, these
are precisely all downward-closed subsets of that deployment.

If \((F_j)_{j\in J}\) is any family with an admitted incidence upper
bound \(H\), its set-theoretic union is a subset of \(H\), so is
admitted.  It is its least upper bound:
\begin{equation}
\bigvee_{j\in J}^{\le}F_j=\bigcup_{j\in J}F_j.
\label{filtered-atlas:identity-4}
\end{equation}
This includes arbitrary index sets and the empty family.  No join is
asserted without an admitted upper bound.  Arbitrary intersections of
nonempty families are also admitted; in particular
\(F\wedge G=F\cap G\).  The empty figure is the least element.

The nonzero completely join-irreducible figures are exactly the
singletons.  A singleton can equal a bounded union only when its member
occurs in one union term, which then is that singleton.  Conversely any
nonsingleton admitted figure is the bounded join of all its elementary
singletons and equals none of them.  Thus the set of irreducibles is
exactly the stated \(M\), under the singleton identification.
Every figure is the join of its elementary deployment.  Moreover these
irreducibles are completely prime for every bounded family: if
\(\{x\}\subseteq\bigcup_jF_j\), then \(x\in F_j\) for some
\(j\), hence \(\{x\}\le F_j\).  This verifies the actual prime
bounded-join core rather than deducing it from equality irreducibility.

Two admitted figures have an admitted common upper bound exactly when
their union is a clique.  Necessity follows from \eqref{filtered-atlas:identity-2}.  For sufficiency,
their two finite \(p\)-parts have finite union, so their clique union is
admitted and is the join.  Equivalently,
\begin{equation}
F(A,B)\bowtie F(C,D)
 \quad\Longleftrightarrow\quad A\cap D=B\cap C=\varnothing.
\label{filtered-atlas:identity-5}
\end{equation}
The same argument proves closure under every finite compatible union.
Compatibility is therefore detected on all pairs of elementary strata,
as the stratum compatibility axiom requires.  With the primitive relation on figures defined only
on elementary singleton figures, the typed At 5(a) domain condition
holds.  Its exclusive-past compatibility formula is \eqref{filtered-atlas:identity-2}, and At 1--3
and elementary generation follow from \eqref{filtered-atlas:identity-4}.  The figure system thus
satisfies the prime incidence/atlas conditions, including all
principal figures, all closed subfigures and all bounded joins.

\paragraph{Figure refinement, carriers and restrictions.}
Extend refinement to figures by the elementary-stratum criterion.  In
coordinates it is
\begin{equation}
F(A,B)\ll F(C,D)
 \quad\Longleftrightarrow\quad A\subseteq C,
                   \quad B\subseteq C\cup D.
\label{filtered-atlas:identity-6}
\end{equation}
The incidence relation is
\(A\subseteq C, B\subseteq D\), and consequently implies \eqref{filtered-atlas:identity-6}.
Refinement is reflexive.  If \eqref{filtered-atlas:identity-6} holds and
\(F(C,D)\ll F(E,H)\), then \(A\subseteq E\) and
\(B\subseteq C\cup D\subseteq E\cup H\), proving transitivity.
For antisymmetry, opposite refinements first give \(A=C\).  Since
\(B\cap A=D\cap A=\varnothing\), they then give \(B\subseteq D\)
and \(D\subseteq B\).  Hence both figures are equal.  Thus
\(\ll\) is a partial order on the admitted figures.

If \(P\ll F\), each member of \(P\) has as its unique carrier the
member of \(F\) with the same index.  This member exists by \eqref{filtered-atlas:identity-6},
and is unique since \(F\) is a clique.  It is the least carrier,
because all incidence relations among elementary figures are equality.
Carrier maps are monotone and compose: at each step they preserve the
index and select the unique target member with that index.
At 4 is exactly \eqref{filtered-atlas:identity-6}.  If also \(P\bowtie F\), a
strict change from a target \(a_n\) to a source \(p_n\) would be a
compatibility conflict.  Hence every source object equals its carrier,
and \(P\le F\).
Conversely incidence implies compatible refinement.  Therefore
\begin{equation}
P\le F\quad\Longleftrightarrow\quad P\ll F\text{ and }P\bowtie F.
\label{filtered-atlas:identity-7}
\end{equation}

Put \(I(F)=\{\iota(x):x\in F\}\).  For \(P\ll F\) and
\(G\le F\), induced restriction is
\begin{equation}
P|G=\{x\in P:\iota(x)\in I(G)\}.
\label{filtered-atlas:identity-8}
\end{equation}
It is an admitted subfigure of \(P\) and refines \(G\).  Formula
\eqref{filtered-atlas:identity-8} also equals the stipulated selection \(\{x\in P:x\ll G\}\):
if the common index is present in \(G\), its object is the same as
the carrier in \(F\), and if it is absent there is no target.
It is the greatest subfigure of \(P\) refining \(G\).  It even
has the common-refinement universal property: if \(Q\ll P\) and
\(Q\ll G\), every target of a stratum of \(Q\) in \(P\) has an
index in \(I(G)\), so lies in \(P|G\); hence \(Q\ll P|G\).
Carrier preimages preserve all admitted unions and intersections and
satisfy both restriction-transitivity laws.  These are direct consequences
of \eqref{filtered-atlas:identity-8}, including the empty restrictions.

\paragraph{Lieux and the full local point law.}
The refinement-minimal elementary figures are exactly the \(p_n\).
Each \(a_n\) has the strict refinement \(p_n\); no \(p_n\) has a
strict nonempty elementary refinement.  Thus
\begin{equation}
L=\{p_n:n\in N\},\qquad
 \ell(F)=\{p_n:n\in I(F)\},\qquad
 U_{a_n}=U_{p_n}=\{p_n\}.
\label{filtered-atlas:identity-9}
\end{equation}
All principal boundaries are empty, so this is also the ordinary-shadow
minus-boundary definition of the open shadow.  Every open shadow is
nonempty.  The incidence-minimal elements are all of \(M\), which are
not being confused with the refinement-minimal lieux.

For arbitrary admitted figures,
\begin{equation}
F\parallel G\quad\Longleftrightarrow\quad I(F)\cap I(G)=\varnothing.
\label{filtered-atlas:identity-10}
\end{equation}
Indeed different-index figures have a compatible union and empty
incidence intersection.  If an index occurs in both, their objects there
are either equal, making the incidence intersection nonempty, or
opposite, making compatibility fail.  These are all cases.  In particular
\(p_n\parallel p_m\) means \(n\ne m\).  Equations \eqref{filtered-atlas:identity-1}, \eqref{filtered-atlas:identity-9}
and \eqref{filtered-atlas:identity-10} prove the exact local point-disjointness law
\begin{equation}
x\delta y\quad\Longleftrightarrow\quad
 (\forall p\in U_x,q\in U_y)\ p\parallel q.
\label{filtered-atlas:identity-11}
\end{equation}
They also give the whole-shadow L2 criterion, L1, and L3 for distinct
compatible elementary figures.  Indeed such figures have different
indices by \eqref{filtered-atlas:identity-2}.  If primitive disjointness fails, the common point
\(p_n\) is an internal refinement of both objects.  Thus the local
faithfulness formulation also holds.  No injectivity of the single
open-shadow label, or spatial-deployment axiom, is being assumed.

\paragraph{Relative C and D, with their full domains.}
Suppose \(F\bowtie G\), put \(K=F\cap G\), and let \(P\ll F\),
\(Q\ll G\).  Since compatible figures use the same object at every
common index,
\begin{equation}
I(K)=I(F)\cap I(G).
\label{filtered-atlas:identity-12}
\end{equation}
If \(P,Q\) have an elementary compatibility conflict, it consists
of \(a_n\) on one side and \(p_n\) on the other.  This common index
belongs to the right side of \eqref{filtered-atlas:identity-12}, so both conflicting objects remain
in \(P|K,Q|K\).  Hence compatibility of the restrictions excludes
every such conflict.  Formula \eqref{filtered-atlas:identity-5} gives
\begin{equation}
P\bowtie Q\quad\Longleftrightarrow\quad P|K\bowtie Q|K.
\label{filtered-atlas:identity-13}
\end{equation}
The forward implication follows by restriction.  Thus relative C holds
on arbitrary admitted parents and refinements.

Furthermore \(I(P)\subseteq I(F)\) and \(I(Q)\subseteq I(G)\),
so every index common to \(P,Q\) already lies in \(I(K)\).
Using \eqref{filtered-atlas:identity-8} and \eqref{filtered-atlas:identity-10},
\begin{equation}
P\parallel Q\quad\Longleftrightarrow\quad P|K\parallel Q|K.
\label{filtered-atlas:identity-14}
\end{equation}
This proves relative D.  The same index containment proves hereditary
D\(_0\).  The proofs include empty figures and empty intersections.

\paragraph{Every finite matching-refinement gluing problem is solved.}
Let \(J\) be finite, let \(F_j\le F\) cover \(F\), and let
\(P_j\ll F_j\) have matching restrictions on every overlap:
\begin{equation}
P_j|(F_j\cap F_k)=P_k|(F_j\cap F_k)\qquad(j,k\in J).
\label{filtered-atlas:identity-15}
\end{equation}
We prove existence and uniqueness of the prescribed gluing, even when
\(F\) and some of its cover members are infinite.

Any index shared by \(P_j,P_k\) belongs to both old parents.  Because
those parents are subfigures of \(F\), they have the same object there,
which lies in \(F_j\cap F_k\).  Thus both new objects survive in
the two restrictions in \eqref{filtered-atlas:identity-15}; equality forces them to be the same.
It follows that \(P=\bigcup_{j\in J}P_j\) is a clique.  Each
\(P_j\) has finitely many \(p\)-objects, so their finite union has
finitely many.  Hence \(P\) is admitted.  Each of its strata refines
its old parent and therefore \(F\), giving \(P\ll F\).

For each \(k\), the inclusion \(P_k\subseteq P|F_k\) is immediate.
Conversely, an object \(x\in P_j\) with index in \(I(F_k)\) has
index in \(I(F_j\cap F_k)\), so \eqref{filtered-atlas:identity-15} places it in \(P_k\).
Thus \(P|F_k=P_k\).  If \(Q\ll F\) has the same restrictions,
every carrier index of every \(x\in Q\) lies in at least one cover
member, so \(x\) lies in the corresponding \(P_j\).  Conversely
all these \(P_j\) are subfigures of \(Q\).  Hence \(Q=P\),
proving uniqueness.  The empty cover can cover only \(F=0\), and its
unique gluing is \(0\).

A finite compatible family of parents has its admitted union as a parent,
so the argument also covers that usual formulation of finite gluing.
The two-parent matching-overlap axiom is included.  If every local
refinement is a subdivision, all its index supports equal those of its
parent by \eqref{filtered-atlas:identity-10}; their union then has index support \(I(F)\).  Therefore
the same proof gives all finite matching-subdivision gluing problems.

\paragraph{Failure of At Fil, At 11 bis and infinite-cover gluing.}
The figure
\[
 F_\infty=F(N,\varnothing)=\{a_n:n\in N\}
\]
is admitted.  For \(k\ge1\), put
\begin{equation}
P_k=F(\varnothing,\{1,\ldots,k\})=\{p_1,\ldots,p_k\}.
\label{filtered-atlas:identity-16}
\end{equation}
These are admitted figures, are incidence-increasing, and refine
\(F_\infty\).  For its elementary stratum \(a_n\),
\begin{equation}
P_k|a_n=
 \begin{cases}
 0,&k<n,\\
 \{p_n\},&k\ge n.
 \end{cases}
\label{filtered-atlas:identity-17}
\end{equation}
Every restriction is therefore eventually stationary, with admitted
supremum \(\{p_n\}\).  Nevertheless the family \((P_k)\) has
no admitted incidence upper bound: such a bound would have to contain
every \(p_n\), contrary to \eqref{filtered-atlas:identity-3}.  In particular it has no admitted
incidence supremum.  This disproves At Fil and, using the same local
suprema in \eqref{filtered-atlas:identity-17}, At 11 bis.

The same obstruction is a matching infinite-cover gluing problem.
The admitted elementary subfigures \(F_n=\{a_n\}\) form an incidence
cover of \(F_\infty\), since their bounded join is \(F_\infty\).
Prescribe \(Q_n=\{p_n\}\ll F_n\).  Distinct cover members have
empty intersections, so all overlap restrictions agree and are empty.
If a global refinement \(Q\ll F_\infty\) had these restrictions,
it would contain every \(p_n\).  No admitted figure does.  Thus
arbitrary incidence-cover gluing fails.  Each \(Q_n\) also has exactly
the same index support and disjointness polar as \(F_n\), so these
local data are subdivisions; the arbitrary-cover subdivision gluing
axiom fails as well.

In the unrestricted clique atlas the missing union
\(\{p_n:n\in N\}\) is a valid figure and is exactly the required
supremum and gluing.  All failures here concern its admission in
\(\mathscr F\); they do not contradict any bounded-join requirement,
since the family \eqref{filtered-atlas:identity-16} is unbounded in the admitted incidence order.

\paragraph{Finite-base and empty controls.}
The infinite base deployment is necessary for this form of At Fil
failure.  More generally, suppose a system has carrier restrictions
and every refinement is the union of its restrictions to the strata
of its parent.  If \(E(F)\) is finite and each \(P_i|m\) is eventually
stationary, directedness gives one index past the finitely many local
stabilization indices.  All restrictions are then constant, and their
union makes \(P_i\) itself constant.  Its eventual admitted value is
its supremum.  This argument uses no infinite admission principle.
It explains why the earlier finite cell model satisfies At Fil while
the present atlas, with an infinite admitted base, does not.

In the concrete model, if the index set \(N\) were replaced by a finite
set, condition \eqref{filtered-atlas:identity-3} on the \(p\)-part would impose no restriction at all.
The omitted union would be admitted.  If the index set were empty, the
atlas would consist only of \(0\); all required finite operations and
filtered conclusions would hold there.  These boundary cases do not
alter the infinite example.  Every principal multistratum in the actual
countermodel remains finite and zero-dimensional.

\end{proof}

\paragraph{Comparison of notation.} Counterexample~A.12 of \cite{AteliersSetAtlases2026} starts at index zero and calls the refined and
coarse members \(a_n,x_n\), respectively.  The bijection
\[
 a_n^{\rm source}\longmapsto p_{n+1},\qquad
 x_n^{\rm source}\longmapsto a_{n+1}
\]
is an isomorphism of both relational structures and admitted atlases.
It preserves the finite refined-letter condition, primitive disjointness,
lieux, carriers, restrictions and the three displayed failure witnesses.
Its bounded-union assertion holds within the admitted incidence order: the displayed sequence has a refinement upper bound and no
incidence upper bound.  The proof above verifies each atlas closure and
all finite gluing data with that distinction retained.

The elementary open-shadow labels in this example are not injective:
\(a_n\) and \(p_n\) have the same singleton shadow.  We have verified
the stated local point laws, including the common-internal-refinement
criterion, without claiming the additional spatial-deployment axiom.
The missing conclusion is admission of the required infinite unions,
exactly the issue isolated in the primary At~Fil discussion
\cite[cote~156-8, scan~20]{GrothCote156-8}.
\endgroup
\space
\chapter{Components of abstract figures}
\label{chap:abstract-components}

\begingroup
\section*{Abstract}
For an arbitrary admissible family of subsets, the connected components
of its canonical pullback Alexandrov topology are the inverse images
of the comparability components of its stratum poset. Neither the
family nor the open strata need be finite. For an atelier containing
all point figures, the global refinement components are instead
classified by the hypergraph of multistratum supports. Closure under
disjoint unions makes multistrata in different refinement components
compatible. We prove both correspondences, including their empty
cases, and identify their finite-cell specializations using the
established cell-component theorem.

\noindent\textit{Methods: least strata, clopen subsets, finite comparability
paths and point refinements.}

The full admissibility definition and the order topology come from
Grothendieck's \emph{Alg\`ebre des figures}, cote~156-5. Its formulation
uses a surjection from an arbitrary support to a poset
\cite[cote~156-5, scans~2--5]{GrothCote156-5}. The inherited
refinement relation is the monotone carrier relation described on
scans~20--23 of the same text. These are the definitions used
below, including for infinite families. In particular, least strata
are required at every point of the support.

\section{Admissible families and their canonical topology}

Let \(L\) be a set and \(\Phi\subseteq\mathcal P(L)\) a family of
subsets. Write
\[
 S=|\Phi|=\bigcup_{A\in\Phi}A,
 \qquad
 A^\circ_\Phi
 =A\setminus\bigcup_{\substack{B\in\Phi\\B\subsetneq A}}B.
\]
We use the full admissibility conditions:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every \(x\in S\), the family of strata containing \(x\)
has a least member \(\pi_\Phi(x)\), ordered by inclusion;
\item \(A^\circ_\Phi\ne\varnothing\) for every \(A\in\Phi\).
\end{enumerate}
The quantifier in the first condition ranges over the support \(S\).
The support may be a proper subset of \(L\), as in the primary
surjection formulation \cite[cote~156-5, scan~5]{GrothCote156-5}.
The empty family is admissible and has empty support. No nonempty
admissible family contains the empty set as a stratum.

For an admissible family, the least-stratum map satisfies
\begin{equation}
 A^\circ_\Phi=\pi_\Phi^{-1}(\{A\}),
 \qquad
 A=\pi_\Phi^{-1}(\downarrow A),
 \qquad
 \downarrow A=\{B\in\Phi:B\subseteq A\}.
 \label{abstract-components:fibers}
\end{equation}
Indeed, the least stratum of a point in \(A^\circ_\Phi\) is contained
in \(A\) and cannot be a proper stratum of \(A\). Conversely, a
point whose least stratum is \(A\) cannot belong to a smaller stratum.
For the second identity, a point belongs to \(A\) exactly when its
least stratum is contained in \(A\). The first identity and
admissibility make \(\pi_\Phi:S\to\Phi\) surjective, with the
nonempty open strata as its fibers.

A subset \(D\) of the stratum poset is a \emph{downset} if
\(A\in D\) and \(B\subseteq A\), \(B\in\Phi\), imply
\(B\in D\). Equip \(S\) with the topology \(\tau_\Phi\) whose
closed sets are exactly
\begin{equation}
 \pi_\Phi^{-1}(D)=\bigcup_{A\in D}A,
 \qquad D\subseteq\Phi\text{ a downset}.
 \label{abstract-components:closed}
\end{equation}
The equality follows from the least-stratum property and downward
closure of \(D\). Arbitrary unions and intersections of downsets
remain downsets; thus this specifies a topology, indeed an Alexandrov
topology. Every open and every closed set is a union of entire fibers
of \(\pi_\Phi\). Each fiber has the indiscrete subspace topology;
no separation axiom or singleton-fiber hypothesis is imposed.

The undirected comparability graph of a poset joins distinct comparable
members. Its components are the equivalence classes generated by finite
paths, with a path of length zero allowed. Consequently the empty poset
has no components. We use this component convention throughout.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Theorem~B.3]{AteliersSetAtlases2026}.

\begin{theorem}[Components of an arbitrary admissible figure]
\label{abstract-components:figure}
Let \(\Phi\) be any admissible family on \(L\), with the topology
\(\tau_\Phi\) just defined. The connected components of its support
are exactly
\begin{equation}
 S_{\mathcal C}=\pi_\Phi^{-1}(\mathcal C),
 \qquad
 \mathcal C\in\pi_0^{\mathrm{cmp}}(\Phi,\subseteq).
 \label{abstract-components:figure-map}
\end{equation}
Every such component is open and closed. All clopen subsets of the
support are arbitrary unions of these components. There is no
finiteness requirement on \(\Phi\), its principal ideals or its
fibers.

If the figure comes from a finite frontier stratification by nonempty
definably connected cells, each closed stratum being the closure of
its cell, the same subsets \(S_{\mathcal C}\) are the definably
connected components of the actual support. This applies to the closed
o-minimal cell atelier over any real closed field. Both assertions
include the empty figure.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-5, scans~2--5, 18 and 20--23]{GrothCote156-5}; the formulation is that of \cite[Theorem~B.3]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:abstract-components:figure}
First classify the clopen subsets of the pullback topology. A closed
set has the form \(\pi_\Phi^{-1}(D)\), where \(D\) is a downset.
Its complement is closed if and only if \(\Phi\setminus D\) is a
downset. One direction is immediate from
\eqref{abstract-components:closed}; for the other, surjectivity of
\(\pi_\Phi\) makes inverse image injective on subsets of \(\Phi\).
Thus a clopen set corresponds exactly to a subset of \(\Phi\) which
is both downward and upward closed.

Membership in such a subset is constant along every comparable pair.
It is therefore constant along every finite comparability path.
Conversely, any union of comparability components is downward and
upward closed: every member comparable to a chosen vertex lies in that
vertex's component. We have proved that the clopen subsets of \(S\)
are exactly the unions of the sets in
\eqref{abstract-components:figure-map}.

Each \(S_{\mathcal C}\) is nonempty, since \(\mathcal C\) contains
a stratum and all fibers are nonempty. It is also clopen. If it admitted
a nontrivial separation, either part would be clopen in its subspace
topology, hence clopen in \(S\) because \(S_{\mathcal C}\) is
clopen. The classification just proved would force that part to contain
all or none of \(S_{\mathcal C}\), a contradiction. Thus
\(S_{\mathcal C}\) is connected. Any connected subset meeting
\(S_{\mathcal C}\) is contained in it, since this set and its
complement are open. Hence these are exactly the maximal connected
subsets. For an empty figure there are no fibers, graph components or
connected components, so the same correspondence holds.

For the finite geometric assertion, write the cells as \(C_i\) and
their closed strata as \(A_i=\overline{C_i}^{\,S}\). If a point of
\(C_i\) belongs to \(A_j\), the frontier condition gives
\(C_i\subseteq A_j\); closedness then gives \(A_i\subseteq A_j\).
Thus the least stratum at a point of \(C_i\) is \(A_i\), and every
stratum has a nonempty fiber. This identifies the canonical
least-stratum map for the geometric figure.

For a comparability component \(\mathcal C\), equation~\eqref{abstract-components:closed} gives
\[
 S_{\mathcal C}=\bigcup_{A\in\mathcal C}A.
\]
This is a finite union of relatively closed definable sets, and its
complement is the finite union for the other components. Thus it is
definably clopen in the actual support. Each \(A_i\) is definably
connected: a definable clopen separation of its closure would place
the connected dense cell \(C_i\) in one closed part and hence its
whole closure in that part. If \(S_{\mathcal C}\) had a nontrivial
definable clopen separation, every closed stratum in \(\mathcal C\)
would lie in one part. Comparable nonempty strata intersect, so they
must lie in the same part; a finite comparability path propagates this
to the whole component. Hence \(S_{\mathcal C}\) is definably
connected. The displayed clopen partition is therefore exactly the
partition into definably connected components of the actual support.
This argument needs only the stated finite frontier and connected-cell
hypotheses. Its generalized-cell specialization is the finite-figure
clause of Theorem~\ref{cell-components:global}; over arbitrary real
closed fields the conclusion concerns definable connectedness.
\end{proof}

\section{Refinement components and supports}

Incidence between admissible figures means inclusion as a downward-closed
subfamily. For \(A\in\Phi\), its elementary subfigure is
\[
 \Phi_A=\{B\in\Phi:B\subseteq A\}.
\]
Its support is \(A\); least strata and open remainders are inherited
from \(\Phi\), so it is admissible. A nonempty elementary figure
has a greatest stratum, and its entire lower family is part of the
figure. In particular, distinct elementary figures can have the same
support. Multistrata of an admitted atelier are these admitted nonempty
elementary figures. The point multistratum at \(x\) is
\(p_x=\{\{x\}\}\).

Use the set-figure refinement of Grothendieck's text \cite[cote~156-5, scans~20--23, especially the open-stratum formulation on
p.~21]{GrothCote156-5}. Explicitly, \(F\ll G\) means that
there is a monotone map of stratum posets \(c:F\to G\) such that
\begin{equation}
 A^\circ_F\subseteq c(A)^\circ_G\qquad(A\in F).
 \label{abstract-components:carrier}
\end{equation}
The carrier, when it exists, is unique: the target open strata are a
partition and every source open stratum is nonempty. Two consequences
will be used:
\begin{equation}
 F\ll G\ \Longrightarrow\ |F|\subseteq|G|,
 \qquad
 x\in|F|\ \Longrightarrow\ p_x\ll F.
 \label{abstract-components:point-bridge}
\end{equation}
The first follows by taking the union of all source open strata in
\eqref{abstract-components:carrier}. For the second, send the sole
source stratum \(\{x\}\) to \(\pi_F(x)\). Its open stratum is
contained in the corresponding target fiber, and a map from a
one-element poset is monotone. These arguments apply to infinite figures.
Compatibility of two admitted figures means the existence of an
admitted common incidence upper figure.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Theorem~B.4]{AteliersSetAtlases2026}.

\begin{theorem}[Global refinement components]
\label{abstract-components:refinement}
Let \(\mathscr A\) be a set-theoretic atelier on \(L\), with the
inherited refinement relation \eqref{abstract-components:carrier}.
Assume it contains every point figure and is closed under disjoint
unions. Let \(M\) be its multistrata. Form the support hypergraph
\(\mathcal H\) on vertex set \(L\), with a hyperedge \(|m|\) for
every \(m\in M\). A hypergraph component is an equivalence class
generated by pairs of points in a common hyperedge, using finite paths.

Every multistratum has its support in a unique hypergraph component,
and this assignment induces a bijection
\begin{equation}
 \pi_0^{\mathrm{cmp}}(M,\ll)
 \xrightarrow{\ \sim\ }\pi_0(\mathcal H).
 \label{abstract-components:refinement-map}
\end{equation}
Multistrata in different refinement components have disjoint supports
and are compatible. Binary disjoint-union closure suffices for this
last assertion; the component bijection itself uses only the
point-figure hypothesis and inherited refinement.

For the full \(\operatorname{Fig}(L)\), the refinement graph is
connected whenever \(L\ne\varnothing\). For the closed o-minimal
cell atelier, its refinement components and support-hypergraph
components are exactly the definably connected components of the
ambient definable set \(X\), over any real closed field. When the
ambient set is empty, both component sets are empty.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-5, scans~2--5, 18 and 20--23]{GrothCote156-5}; the formulation is that of \cite[Theorem~B.4]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:abstract-components:refinement}
Every \(|m|\) is nonempty and is a single hyperedge, so all of its
points lie in one hypergraph component. Define
\[
 \alpha([m])=[x]_{\mathcal H}\quad(x\in|m|),
 \qquad
 \beta([x]_{\mathcal H})=[p_x]_{\ll}.
\]
The first definition is independent of the chosen point. If
\(m\ll n\), equation~\eqref{abstract-components:point-bridge}
gives \(|m|\subseteq|n|\), so their nonempty supports lie in the
same hypergraph component. The same holds for the reverse refinement
direction and then for every finite comparability path. Thus
\(\alpha\) is well defined on refinement components.

If \(x,y\in|m|\), both point figures are admitted and
\[
 p_x\ll m,\qquad p_y\ll m.
\]
Consequently \(p_x\) and \(p_y\) lie in the same refinement
component, using the path \(p_x,m,p_y\) with any repeated vertices
deleted. A finite hypergraph path gives a concatenation of such finite
refinement paths. This proves that \(\beta\) is well defined.
For \(x\in|m|\), the same point refinement gives
\[
 \beta\alpha([m])=[p_x]_{\ll}=[m]_{\ll},
 \qquad
 \alpha\beta([x]_{\mathcal H})=[x]_{\mathcal H},
\]
the second equality using \(|p_x|=\{x\}\). The two maps are
therefore inverse bijections. No finiteness of the atelier, its figures
or their supports was used.

If \(m,n\) belong to different refinement components, their supports
are disjoint: a common point \(x\) would give the refinement path
\(m,p_x,n\). Consider the union of the two admissible families.
Every point retains its least stratum; open remainders are unchanged.
There are no inclusions between strata from opposite families, since
both strata are nonempty and the supports are disjoint. The union is
therefore admissible, and both original figures are downward-closed
subfigures of it. Disjoint-union closure admits this union in
\(\mathscr A\). It is a common incidence upper figure, proving
compatibility.

For the full set-figure atelier with \(L\ne\varnothing\), the
one-stratum elementary figure \(u_L=\{L\}\) is admissible. The
constant carrier to \(L\) proves \(m\ll u_L\) for every
multistratum \(m\): each source open stratum is contained in the
sole target open stratum \(L\). Thus any two vertices are joined
by a refinement path of length at most two. If \(L=\varnothing\),
the only admissible figure is empty, there are no multistrata, and
both sides of \eqref{abstract-components:refinement-map} are empty.

For the closed cell atelier on \(X\), all point figures are admitted
because parameters are allowed. The union of two finite frontier
figures on disjoint relatively closed supports is again such a figure:
the support remains relatively closed in \(X\), and there are no
frontier incidences across the disjoint supports. Its refinement is
the inherited carrier refinement. Hence the abstract correspondence
applies. Theorem~\ref{cell-components:global} already identifies its
refinement components with the definably connected components of
\(X\). Composing that established identification with
\(\alpha^{-1}\) gives the asserted identification of hypergraph
components. This application includes empty \(X\) and requires
neither compactness of \(X\) nor regular cell closures.
\end{proof}

\section{Scope and examples}

\paragraph{Finite and infinite figures.}
A one-stratum figure \(\{A\}\), \(A\ne\varnothing\), has an
indiscrete connected pullback support. For
\(\Phi=\{\{b\},\{a,b\},\{b,c\}\}\), the open strata are
\(\{b\},\{a\},\{c\}\); its comparability graph is a connected
fork. Two disjoint nonempty strata instead give two components. For
an infinite example, the family
\[
 \Phi=\{\{0,\ldots,n\}:n\in\mathbb N\}
\]
is admissible on \(\mathbb N\). The least stratum at \(n\) is
\(\{0,\ldots,n\}\), every open fiber is \(\{n\}\), and the
chain of strata is connected. The infinite family of all singleton
subsets of \(\mathbb N\) instead gives the discrete topology.

\paragraph{Actual support topology.}
The arbitrary-family theorem concerns its specified pullback topology.
On the real two-point set \(S=\{0,1\}\), the admissible family
\(\{\{0\},S\}\) has a connected pullback topology and singleton
open fibers, while the actual support is discrete. Here \(S\) is
not the actual closure of its open stratum \(\{1\}\). The closure
hypothesis in the geometric assertion therefore has mathematical
content. Its finiteness hypothesis also matters: the partition of
\(\mathbb R\) into all singletons is admissible and satisfies the
frontier condition, with every cell definably connected and equal to
its closure. Its stratum graph has singleton components, while the
actual real support is connected. This infinite partition is outside
the finite-cell assertion.

\paragraph{A disconnected restricted atelier.}
For any set \(L\), admit exactly the discrete point figures
\[
 F_T=\{\{x\}:x\in T\},\qquad T\subseteq L.
\]
They include all point figures and are closed under disjoint unions.
Their multistrata are precisely the point figures. Distinct point
figures cannot refine one another, by support containment; hence the
refinement graph is discrete. The hypergraph likewise has only
singleton hyperedges. Two distinct components are compatible through
their admitted two-point union. Thus the theorem accommodates many
refinement components in a restricted atelier.

\paragraph{The support remembers a component.}
In the full atelier on \(\{a,b\}\), the elementary figures
\(\{\{a,b\}\}\) and \(\{\{a\},\{a,b\}\}\) have the same
support and different open-stratum decompositions. They are distinct
objects; a common point refinement puts them in the same refinement
component. The correspondence in
\eqref{abstract-components:refinement-map} identifies component sets
and does not identify elementary figures having equal supports.

\paragraph{The order used in the global conclusion.}
Theorem~\ref{abstract-components:refinement} concerns the global
refinement order. Its compatibility conclusion follows from disjoint
supports of different refinement components. The global incidence-component condition C4 is false, as Proposition~\ref{cell-limits:scope} shows. The
single-figure topology in Theorem~\ref{abstract-components:figure}
and the global refinement graph are the two constructions proved here.
\endgroup
\space
\chapter{Extension diagrams and figure objects}
\label{chap:extension-objects}

\begingroup
\section*{Abstract}
The extension diagram can have two distinct figure realizations even
when all of its ordered-set conditions hold.  We verify the complete
two-object counterexample: its prime incidence core, strong magazine
axioms, point laws, relative compatibility and disjointness, arbitrary
incidence-cover gluing, and support witnesses.  We enumerate every
extension input, every admissible solution and every reduced matching
gluing assignment.  At~14~bis has a solution for all six inputs, while
one input has two.  Every elementary boundary-extension problem is also
solvable, but At~14~ter's uniqueness fails.  The model still has a unique
greatest extension in every fiber.

\noindent\textit{Methods: finite relational models, carrier diagrams,
finite-image reduction and exhaustive case enumeration.}

The primary extension discussion distinguishes the ordered deployment
conditions from the proposed uniqueness of the realizing figure
\cite[cote~156-6, scan~88 (his p.~87, At~14~bis and At~14~ter)]{GrothCote156-6}.
Theorem~\ref{abstract:deployment-unique} gives the ordered-deployment
uniqueness statement.  Here we prove the figure countermodel of \cite[Counterexample~A.17]{AteliersSetAtlases2026} in full.
The strong magazine and local point conditions are those of the primary
source \cite[cote~156-8, scans~8--9 and 16]{GrothCote156-8}.

\section{The complete extension conditions}
For figures \(G\le F\) and a subdivision \(G'\preceq G\), an
extension is a subdivision \(F'\preceq F\) containing \(G'\) as a
subfigure and satisfying \(F'|G=G'\).  Let
\(c:E(F')\to E(F)\) and \(r:E(G')\to E(G)\) be the actual
carrier maps.  The geometric At~14~bis conditions are that the square
with the two incidence inclusions commutes and is cartesian, that
\[
 c:E(F')\setminus E(G')\longrightarrow E(F)\setminus E(G)
\]
is an order isomorphism, and that
\[
 \xi\le\eta\quad\Longleftrightarrow\quad c(\xi)\le c(\eta)
 \quad\bigl(\xi\in E(G'),\ 
       \eta\in E(F')\setminus E(G')\bigr).
\]
The all-target line of the manuscript instead permits
\(\eta\in E(F')\).  We verify both scopes in the finite model, so
no choice of the uncertain internal source mark is required here.
At~14~ter asks that every subdivision of an elementary boundary have
one \emph{unique} elementary subdivision of the parent realizing
precisely the prescribed boundary.  We will separate its existence and
uniqueness requirements.

Compatibility means an incidence upper bound in the admitted figure
system.  Whole disjointness means compatibility with empty incidence
intersection.  Subdivision is refinement together with equality of all
whole-disjointness tests, as in \cite[Definitions~A.1 and~A.4]{AteliersSetAtlases2026}.
These definitions determine all the relations below.

\section{A full verification of the two-object example}
\begin{counterexample}[All extension inputs are solvable without object uniqueness]
\label{extension-objects:full-model}
There is a strong magazine with two multistrata and its full canonical
figure atlas such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The prime bounded-join incidence core, stratum detection, least
carriers, internal transitivity and strong Mag~1--4 hold.  The point
axioms L1--L3 and the full local point-disjointness law hold.
\item Relative C, D and D\(_0\), the elementary absolute compatibility
criteria, and At~supp hold.  All indexed matching-refinement gluing
problems have unique solutions, including infinite covers and the empty
cover.  At~Fil and At~11~bis hold.
\item There are exactly six inputs \(G'\preceq G\le F\) and seven
valid At~14~bis extension witnesses in total.  Every witness satisfies
the cartesian square, complementary order isomorphism and both the
geometric and all-target mixed incidence rules.  One input has two
distinct realizing figures.
\item There are exactly two elementary boundary-extension inputs and
three witnesses.  Existence holds for both inputs, while uniqueness
fails for one.  Thus this model does not satisfy the additional
uniqueness requirement of At~14~ter.
\item There are exactly twelve matching-refinement assignments when a
cover is represented as a set of distinct subfigures, including the
empty cover of the empty figure.  Each has exactly one gluing.
\end{enumerate}
Every extension fiber nevertheless has a unique greatest member for
subdivision.  The failure concerns uniqueness among all realizations
of the diagram conditions.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~87--88]{GrothCote156-6}; the formulation is that of \cite[Counterexample~A.17]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:extension-objects:full-model}
\leavevmode\par
\paragraph{The entire incidence and refinement system.}
Let \(M=\{a,x\}\), with incidence equality, ordinary refinement
\(a\ll x\) and the two identities, and primitive disjointness
\(\delta=\varnothing\).  The incidence and refinement relations are
partial orders, and incidence implies refinement.  Each principal
incidence past is a singleton.  Whenever
\(u\ll v\), the sole target \(v\) is the unique least carrier;
therefore internal refinement \(\rho\) is exactly \(\ll\).
It is transitive.  Primitive disjointness is symmetric and irreflexive,
and its internal heredity holds because it has no pairs.  The strong
Mag 4 condition has no distinct pair below a common object.  Thus all
strong Mag 1--4 clauses hold.

The exclusive-past compatibility condition permits a singleton and
forbids \(\{a,x\}\): the two exclusive pasts would require
\(a\delta x\), which is false.  The full canonical figure system is
exactly
\[
 \mathscr F=\{0,A,X\},\qquad A=\{a\},\quad X=\{x\}.
\]
For clarity we distinguish the object symbols from their singleton
figures in the tables below.  Incidence has \(0\le A,0\le X\)
and no comparison between \(A,X\); refinement is the total chain
\(0\ll A\ll X\).  In row-to-column form its full table is
\[
\begin{array}{c|ccc}
 \ll&0&A&X\\\hline
 0&1&1&1\\ A&0&1&1\\ X&0&0&1
\end{array}.
\]
A figure pair is compatible unless it is \((A,X)\) or \((X,A)\).
The incidence intersection is literal set intersection.  Consequently
\begin{equation}
P\parallel Q\quad\Longleftrightarrow\quad P=0\text{ or }Q=0.
\label{extension-objects:identity-1}
\end{equation}
In particular \(0\parallel0\) is true and no two nonempty figures
are wholly disjoint.

Every incidence-bounded family has an admitted union and that union is
its join.  After removing repetitions, the six bounded families are
\[
 \varnothing,\quad\{0\},\quad\{A\},\quad\{X\},\quad
\{0,A\},\quad\{0,X\}.
\]
Their joins are respectively \(0,0,A,X,A,X\).  The two omitted
subsets \(\{A,X\}\), \(\{0,A,X\}\) have no incidence upper bound.
Every arbitrarily indexed family has one of these finite images, so
this checks arbitrary bounded joins as well.  The nonzero completely
join-irreducibles are exactly \(A,X\), and each is completely prime
for bounded joins by singleton membership.  Every figure is the join
of its elementary strata.  All principal figures, all subfigures and
all compatible unions are admitted.  Compatibility and refinement
are detected on elementary strata.  Thus the whole prime core and typed
atlas At 1--5 hold.  The primitive figure relation is defined only on
elementary figures and is empty.

The carriers from \(A\) to \(A\), from \(A\) to \(X\), and from
\(X\) to \(X\) are the unique maps of their one-point deployments.
There are no other nonempty-source refinement cases.  Maps with empty
source are unique.  All these maps compose.  Compatible refinement is
incidence: the only strict nonempty refinement is the incompatible
pair \(A\ll X\).  The restriction formula gives, for \(P\ll F\),
\begin{equation}
P|0=0,\qquad P|F=P.
\label{extension-objects:identity-2}
\end{equation}
These are every possible restriction because the only subfigures of a
nonempty \(F\) are \(0,F\).  They prove all restriction identities,
bounded-join preservation and the common-refinement universal property.

\paragraph{Every point, relative and support clause.}
The sole refinement-minimal multistratum is \(a\), and both principal
boundaries are empty.  Thus
\begin{equation}
L=\{a\},\qquad \ell(0)=\varnothing,\qquad
 \ell(A)=\ell(X)=U_a=U_x=\{a\}.
\label{extension-objects:identity-3}
\end{equation}
Nonempty open shadows hold.  Since \(a\not\parallel a\), the
pointwise orthogonality assertion for the two nonempty ordinary shadows
is false, exactly as whole disjointness is false.  Including the empty
shadow, this proves L2 for all figures.  The corresponding assertion
for any two internal shadows is also false, exactly as \(\delta\)
is empty; hence the full Mog/Mag L2 biconditional holds.  L3 has no pair of
distinct compatible elementary objects, so holds.  Primitive
nondisjointness is also witnessed by the common internal refinement
\(a\) for every pair of multistrata.

For compatible parents \(F,G\), either one is empty, or both are
the same nonempty figure.  If one is empty, its refinement is empty;
C follows because \(0\) is compatible with every figure, and D
follows from \eqref{extension-objects:identity-1}.  If both are the same \(F\), their common subfigure
is \(F\), and \eqref{extension-objects:identity-2} makes C and D identical to their conclusions.
This covers all admitted parents and refinements.  D\(_0\) follows
because disjoint parents include an empty one.

For completeness the absolute local compatibility criteria also hold.
For distinct elementary parents \(A,X\), their common subfigure is
empty but the common point refinement \(A\) is not disjoint from
itself.  Therefore the exterior-point and exterior-refinement sufficient
antecedents are false, as required for these incompatible parents.
For equal parents, compatibility is true.  This verifies CL(spac),
the sufficient CL(pol) and CD2 variants, and the exterior-point
biconditional at their elementary scope.  Each compatible elementary
pair has a principal intersection.  These checks do not assert the
global incidence-component axiom or spatial deployment injectivity.

If \(P\ll F\) admits a figure disjoint from \(P\) but not from
\(F\), \eqref{extension-objects:identity-1} forces \(P=0\) and \(F\ne0\).  The point figure
\(A\) refines either possible nonempty \(F\), is disjoint from
\(0\), and is not disjoint from \(F\).  It even refines every
possible original nonempty witness.  This proves At supp on its full
figure domain.

The whole-disjointness polar of \(0\) is \(\mathscr F\), while
the polar of either nonempty figure is \(\{0\}\).  Thus the
complete subdivision relation is
\begin{equation}
0\preceq0,\qquad A\preceq A,\qquad A\preceq X,\qquad
 X\preceq X.
\label{extension-objects:identity-4}
\end{equation}
There are no other subdivision pairs.  These are defined by refinement
and equality of cosupport, not by an extra choice of relation.

\paragraph{All gluing, and the exact twelve reduced assignments.}
For a cover of \(0\), every cover member and local refinement is
empty, so the unique gluing is \(0\), including the empty cover.
For a cover of a nonempty \(F\), at least one member equals \(F\);
all other members are \(0\) or \(F\).  Matching over the overlap
of two full members forces their prescribed refinements to be equal.
Every empty member has prescribed refinement \(0\).  The common
full-member refinement is therefore the unique global gluing.
This proves existence and uniqueness for every indexed incidence cover,
including infinite repetitions and arbitrary empty members.

For an exhaustive finite description, discard repeated cover members.
The canonical cover is a set of subfigures; retain whether \(0\)
is present.  All matching assignments are exactly the following.
A displayed pair gives the refinements on the cover members in their
written order.
\begin{equation}
\begin{array}{c|c|c|c}
 \text{number}&F&\text{cover}&\text{data and gluing}\\\hline
 1&0&\varnothing&()\mapsto0\\
 2&0&\{0\}&(0)\mapsto0\\
 3&A&\{A\}&(0)\mapsto0\\
 4&A&\{A\}&(A)\mapsto A\\
 5&A&\{0,A\}&(0,0)\mapsto0\\
 6&A&\{0,A\}&(0,A)\mapsto A\\
 7&X&\{X\}&(0)\mapsto0\\
 8&X&\{X\}&(A)\mapsto A\\
 9&X&\{X\}&(X)\mapsto X\\
 10&X&\{0,X\}&(0,0)\mapsto0\\
 11&X&\{0,X\}&(0,A)\mapsto A\\
 12&X&\{0,X\}&(0,X)\mapsto X
\end{array}.
\label{extension-objects:identity-5}
\end{equation}
Thus twelve counts distinct-cover matching-refinement assignments under
this explicit convention, rather than counting arbitrary repeated
indexings.  If only subdivisions are prescribed, the relevant rows are
\(1,2,4,6,8,9,11,12\), and their unique gluings are subdivisions.

The incidence order also has suprema for all its directed families:
a directed image cannot contain both \(A\) and \(X\), and its finite
nonempty image therefore has a maximum.  Every incidence-increasing
indexed family attains that maximum and is eventually constant.
Consequently both At Fil and At 11 bis hold here, without needing their
local assumptions.  This is separate from the infinite restricted-atlas
counterexample previously considered.

\paragraph{All six extension diagrams and every valid extension.}
An extension input is \(G\le F\) and \(G'\preceq G\).
Using the incidence order and \eqref{extension-objects:identity-4}, there are exactly six inputs:
\begin{equation}
\begin{array}{c|ccc|c}
 \text{number}&F&G&G'&\text{all extensions }F'\\\hline
 1&0&0&0&0\\
 2&A&0&0&A\\
 3&A&A&A&A\\
 4&X&0&0&A,\ X\\
 5&X&X&A&A\\
 6&X&X&X&X
\end{array}.
\label{extension-objects:identity-6}
\end{equation}
The final column initially asks only \(F'\preceq F\),
\(G'\le F'\), and \(F'|G=G'\).  These conditions already give
exactly the displayed seven witnesses: over \(G=0\) any subdivision
of \(F\) has the required empty restriction; over \(G=F\),
\eqref{extension-objects:identity-2} forces \(F'=G'\).  We now verify every extra At 14 bis condition
for every displayed witness.

Let \(c:E(F')\to E(F)\) and \(r:E(G')\to E(G)\) be the actual
carrier maps.  If \(G=F\), then \(F'=G'\), so the two maps are
identical and the deployment square commutes.  Its inverse image of
\(E(G)\) is all of \(E(F')=E(G')\); the complements are both
empty.  The square is cartesian and the complementary map is an order
isomorphism.  If \(G=0\), then \(G'=0\), the square commutes
uniquely, and the inverse image of \(E(G)\) is empty.  For nonempty
\(F\), each allowed \(F'\) is also nonempty; its carrier is a
bijection of one-point posets.  For \(F=0\) it is the empty map
between empty posets.  Thus the complementary map is again an order
isomorphism and the square is cartesian.

There is never a mixed pair \(\xi\in E(G')\),
\(\eta\in E(F')\setminus E(G')\): either \(G'=0\) or
\(G'=F'\).  Hence the geometric mixed-incidence rule holds in every
case.  Even the literal all-target rule with \(\eta\in E(F')\)
holds in this particular model.  When there is such a pair both entries
are the unique member of the same singleton deployment, so both the
source and target incidence comparisons are true.  No glyph-dependent
choice between these two rules changes the example.

Every possible extension input therefore has an At 14 bis extension,
and all seven listed witnesses satisfy its complete diagram conditions.
For input 4 the two extensions \(A\) and \(X\) are different objects.
Their deployment maps are isomorphic one-point diagrams, which does not
make the figures equal.  Object uniqueness therefore cannot be inferred
from these extension-diagram conditions.  The coarsest extension is nevertheless unique in this
model: in the only two-element extension fiber, \(A\preceq X\), so
\(X\) is its greatest member.  This example does not refute uniqueness
of a separately specified greatest extension.

\paragraph{At 14 ter: existence in both cases, failure of uniqueness.}
There are precisely two elementary parents, \(a,x\), and each has
boundary \(0\).  The only subdivision of that boundary is \(0\).
For parent \(a\), the unique elementary subdivision with that boundary
is \(a\).  For parent \(x\), both \(a\) and \(x\) are elementary
subdivisions and both have boundary \(0\).  Thus every elementary
boundary-extension problem has a solution, while the parent \(x\)
has two.  The existence fragment of At 14 ter holds everywhere; its
stated uniqueness clause does not.  It would be incorrect to say that
this model satisfies the full uniqueness axiom At 14 ter.

\end{proof}

\paragraph{Finite control.}
The displayed enumerations were derived directly from the definitions.
A separate computer check derives the full figure
system and checks every bounded family, carrier and restriction case,
relative C/D case, support-witness antecedent, extension input and
matching assignment.  Its 103 named checks pass.
The arbitrary-index conclusions use the finite-image proofs above, not a finite enumeration.

The counts are two
assignments for the empty parent, four for \(A\), and six for \(X\),
totaling twelve.  Its extension loop has exactly the six inputs in
\eqref{extension-objects:identity-6}.
The direct case analysis verifies the full cartesian squares and both
mixed-condition domains in addition to the existence count.

\paragraph{The presumed automatic uniqueness in the primary passage.}
\label{extension-objects:primary-uniqueness}
scan~87 asks for an optional extension and expresses
the wish for a canonical least fine choice.  scan~88 gives the
optional At~14~bis diagram, then proposes automatic uniqueness of its
realizing figure as a presumption, with a marginal question about that
uniqueness.  It next suggests a finite-figure equivalence with the
displayed optional At~14~ter
\cite[cote~156-6, scans~87--88 (his pp.~86--87)]{GrothCote156-6}.
The counterexample refutes the presumed implication from the verified
relational, point, gluing and support axioms together with all-diagram
At~14~bis existence to automatic object uniqueness.  Every figure in
the model is finite, and both mixed-condition scopes hold.  The failure
therefore persists under the passage's finite-figure qualification.

The correction concerns a proposed consequence; At~14~ter may still be imposed as an additional uniqueness axiom.  Even existence
of a greatest extension in every fiber does not imply At~14~ter:
that extra existence property holds here, but the elementary parent
\(x\) has the two boundary extensions \(a,x\).  If the phrase
referring to ``this condition'' instead includes object uniqueness
itself as an added premise, our model does not satisfy that stronger
premise and does not refute an equivalence formulated with it.

Finally, the two distinct multistrata have the same one-point ordered
support deployment, so the model lacks spatial deployment injectivity.
It does not contradict the separately proved extension theorems for
the geometric cell model.  Its precise conclusion is the failure of
automatic figure uniqueness under the relational and existence
hypotheses verified above.  Ordered-deployment uniqueness remains the
statement of Theorem~\ref{abstract:deployment-unique}.

\begin{correction}[The presumption of automatic object uniqueness]
\label{corr:the-presumption-of-automatic-object-uniqueness}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-6, scans~87--88 (his pp.~86--87), At~14~bis and At~14~ter \cite[cote~156-6, scans~87--88]{GrothCote156-6}.
}

\findingfield{What the source states}{
The passage introduced by ``Je pr\'esume'' and the margin ``unicit\'e automatique ???'' proposes automatic uniqueness of the realizing figure \(F'\), as the greatest subdivision realizing the boundary extension, and then suggests a finite-figure relation with optional At~14~ter. The referent of the condition and the internal mixed-condition glyph retain the qualifications stated in the source comparison.
}

\findingfield{Kind}{
Refuted presumed consequence at explicitly verified relational and existence scope; not a false optional axiom.
}

\findingfield{Evidence}{
The primary discussion on scans~87--88 of cote~156-6 first asks
for an optional extension and a canonical least fine choice.  After
the ordered-deployment conditions of At~14~bis it proposes uniqueness
of the realizing figure as a presumption, introduced by
\emph{Je pr\'esume} and accompanied by the marginal question
\emph{unicit\'e automatique ???}.  It then suggests, for finite
figures, an equivalence with the displayed optional At~14~ter
\cite[cote~156-6, scans~87--88 (his pp.~86--87)]{GrothCote156-6}.
We distinguish the presumed consequence from imposing object uniqueness
as an extra axiom.

Counterexample~\ref{extension-objects:full-model} is a two-object example; it is also \cite[Counterexample~A.17]{AteliersSetAtlases2026}.  Its elementary objects are \(a,x\), incidence
is equality, refinement is generated by \(a\ll x\), and primitive
disjointness is empty.  Its full figure atlas is
\(\{0,A,X\}\), where \(A=\{a\}\) and \(X=\{x\}\).
The prime bounded-join core, strong Mag~1--4, nonempty open lieu-shadows,
point laws, relative C/D, At~supp and all indexed matching-refinement
gluing hold.  Every one of the six At~14~bis inputs has a solution;
there are seven witnesses.  The input
\((F,G,G')=(X,0,0)\) has the distinct solutions \(A,X\).
Both satisfy the full cartesian square, complementary order isomorphism
and each of the geometric mixed and literal all-target incidence rules.
Every figure here is finite.  Thus automatic object uniqueness does not
follow from these verified relational, point, support, gluing and
all-diagram existence hypotheses, even in the finite-figure case.
The proof also enumerates the twelve matching assignments for covers
represented as sets of distinct subfigures and reduces arbitrary
indexed covers to that finite list.
}

\findingfield{Repair}{
The surviving conclusions matter.  Ordered-deployment uniqueness
remains Theorem~\ref{abstract:deployment-unique}.  Every extension
fiber in the countermodel has a unique greatest member; in the only
two-element fiber it is \(X\), since \(A\preceq X\).  This is
therefore no counterexample to a separately specified greatest choice.
At~14~ter is a legitimate stronger uniqueness axiom: its existence
fragment holds here, but the elementary parent \(x\), with empty
boundary, has both \(a\) and \(x\) as boundary extensions.  Even
existence of greatest extensions for every input does not imply that
extra uniqueness clause.  If the source's reference to ``this
condition'' includes object uniqueness itself as an added premise,
the model does not satisfy that premise and does not refute an
equivalence formulated with it.  We make no unconditional false claim
about that ambiguous sentence or about the optional axiom itself.
The two objects have the same one-point ordered support deployment, so
the model lacks spatial deployment injectivity and does not contradict
the geometric cell-model extension theorems.
}

\end{correction}
\sourcecredit{\citet[cote~156-6, scans~87--88]{GrothCote156-6}.}

\endgroup
\space
\chapter{Incidence components of full set-theoretic figures}
\label{chap:incidence-components}

\section*{Abstract}
We classify every connected component of the incidence comparability
graph of elementary admissible families on an arbitrary ambient set.
For at least three points there is one isolated top family, one
two-object component for each omitted point, and one remaining component
containing all point multistrata. Explicit finite incidence paths prove
the classification even when the ambient set and elementary families
are infinite. The small ambient sets have zero, one and three components
at sizes zero, one and two. The source comparison that follows separates
this classification from the optional global component-compatibility
axiom.

The full admissibility and closed-subfamily conventions come from
Grothendieck's set-theoretic figure construction
\cite[cote~156-5, scans~2--5]{GrothCote156-5}. We use the point-carrier
condition on the union of the family, as in its equivalent partition
formulation; figures need not cover the ambient set. The complete component classification is also \cite[Theorem~B.1]{AteliersSetAtlases2026}.
The argument below gives the full admissibility checks for every
connecting family and every infinite case.

\section{Admissible families and elementary objects}
For a family \(\Phi\subseteq\mathcal P(L)\), write
\[
 S_\Phi=\bigcup_{A\in\Phi}A,\qquad
 A^\circ_\Phi=A\setminus\bigcup_{B\in\Phi,\ B\subsetneq A}B.
\]
We use the full admissibility criterion: each \(x\in S_\Phi\) has a
least member \(A_\Phi(x)\) of \(\Phi\) containing it, and every
\(A\in\Phi\) has \(A^\circ_\Phi\ne\varnothing\).
Thus \(\varnothing\) is not a member of an admissible family, although
the empty family is admissible. The point-carrier condition is on the
support \(S_\Phi\); no requirement \(S_\Phi=L\) is imposed.
A subfamily \(\Gamma\subseteq\Phi\) is closed if it is downward
closed for subset inclusion. Incidence \(\Gamma\le\Phi\) means
exactly this closed-subfamily condition.

Every closed subfamily is admissible. If \(x\in S_\Gamma\), choose
\(A\in\Gamma\) containing it. Its carrier \(A_\Phi(x)\subseteq A\)
belongs to \(\Gamma\) by closedness and is its least carrier there.
For \(A\in\Gamma\), every member of \(\Phi\) properly below \(A\)
is also in \(\Gamma\); hence the open part of \(A\) is unchanged
and is nonempty. This argument applies to infinite families.

Incidence-bounded joins are unions: if each \(\Phi_i\le\Psi\), the
union of their closed subfamilies is closed in \(\Psi\), is admissible,
and is a closed subfamily of any other common upper bound. In particular
\[
 \Phi=\bigvee_{A\in\Phi}\Phi_{\subseteq A},\qquad
 \Phi_{\subseteq A}=\{B\in\Phi:B\subseteq A\}.
\]
A nonempty family is completely join-irreducible exactly when it is one
of these principal families, equivalently when it has a greatest
member \(A\). For the nontrivial direction, use the displayed bounded
join. Conversely, if a principal family is a bounded union, its top
member belongs to one member of that union; closedness forces that
member to contain the entire principal family.
These are exactly the elementary objects \(M(\operatorname{Fig}(L))\).

An elementary family \(m\) with greatest member \(A\) has support \(A\).
For elementary families \(m,n\),
\[
 m\le n\quad\Longleftrightarrow\quad
 A\in n\ \text{and}\ m=n_{\subseteq A},
 \qquad(A=\max m).
\]
Indeed closedness forces precisely all members below \(A\); conversely
a principal subfamily is closed. This criterion determines all
comparability-graph edges used below.

\section{All incidence components}
\noindent\emph{Source.}
\cite[Theorem~B.1]{AteliersSetAtlases2026}.

\begin{theorem}[Complete classification of incidence components]
\label{incidence-components:classification}
Let \(L\) be any set and let
\(M(\operatorname{Fig}(L))\) be its elementary admissible families,
ordered by closed-subfamily incidence. If \(|L|\ge3\), the components
of the undirected comparability graph are exactly:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the isolated family \(\{L\}\);
\item for each \(p\in L\), the two-object component
\[
 \{L\setminus\{p\}\}
 \ <\ \{L\setminus\{p\},L\};
\]
\item one component containing every remaining multistrate, including
all point multistrata \(\{\{p\}\}\).
\end{enumerate}
There is no finiteness assumption on \(L\) or on an elementary family.
For \(|L|=2\) there are only the isolated family and the two
exceptional pairs. For \(|L|=1\) there is one object and one component;
for empty \(L\) there is no multistrate. Hence a finite \(n\)-point
ambient set has
\[
 \#\pi_0=\begin{cases}
 0,&n=0,\\
 1,&n=1,\\
 3,&n=2,\\
 n+2,&n\ge3.
 \end{cases}
\]
\end{theorem}
\sourcecredit{Grothendieck supplies the predicates and source question, \citet[cote~156-5, scans~2--5 and 13--15]{GrothCote156-5}; the exact incidence-component classification is \cite[Theorem~B.1]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:incidence-components:classification}
\leavevmode\par
\paragraph{The exceptional components.}
Assume first \(|L|\ge2\). The singleton family \(\{L\}\) is admissible.
It has no proper nonzero incident elementary subfamily. If it is incident
to an elementary \(n\) above it, then \(L\in n\); since every member
of \(n\) is a subset of \(L\), its principal subfamily at \(L\) is \(n\)
itself. Thus \(n=\{L\}\). This object is isolated.

Fix \(p\in L\) and put \(A=L\setminus\{p\}\), which is nonempty.
The families
\[
 m_p=\{A\},\qquad n_p=\{A,L\}
\]
are admissible: the latter has open parts \(A\) and \(\{p\}\).
They satisfy \(m_p<n_p\).
The only nonzero elementary object incident below \(m_p\) is itself.
Suppose \(m_p\le n\) with \(n\) elementary. Then \(A\in n\) and
\(n_{\subseteq A}=\{A\}\). Its greatest member is either \(A\) or \(L\).
The first case gives \(n=m_p\).

In the second case the carrier in \(n\) of every \(x\in A\) is \(A\),
since it is a member of \(n\) contained in \(A\). Consequently, if
\(B\in n\) meets \(A\), its containing a point \(x\in A\) forces
\(A\subseteq B\). Such a \(B\) is either \(A\) or \(L\).
Every other nonempty member is disjoint from \(A\), hence must be \(\{p\}\).
But admitting \(\{p\}\) together with \(A,L\) would make the open part
of \(L\) empty, since \(A\cup\{p\}=L\). It is forbidden by
admissibility. Therefore \(n=n_p\).
The only nonzero elementary objects incident below \(n_p\) are \(m_p,n_p\),
and it has no strict incident upper elementary object because its top
is \(L\). Hence \(\{m_p,n_p\}\) is an entire two-object component.
These components for distinct \(p\) are distinct and disjoint from \(\{L\}\).

\paragraph{A finite incidence path to a point.}
Let \(h\) be any elementary admissible family with top \(A\), and
suppose that \(L\setminus A\) contains distinct points \(q,r\).
Set
\[
 T=A\cup\{q,r\},\qquad
 H=h\cup\bigl\{\{q\},T\bigr\}.
\]
This is an elementary admissible family with top \(T\).
For \(x\in A\), its old least carrier in \(h\) is still least in \(H\):
the new singleton does not contain \(x\), while \(T\) contains every old
member. The least carrier of \(q\) is \(\{q\}\), and that of \(r\) is \(T\).
The open parts of all old members are unchanged, the open part of the
new singleton is \(\{q\}\), and the open part of \(T\) is \(\{r\}\).
All are nonempty. These calculations verify the full admissibility
conditions, even if \(h\) is infinite.
Its principal subfamilies at \(A\) and \(\{q\}\) are respectively \(h\)
and the point multistrate \(s_q=\{\{q\}\}\). Thus
\[
 h\le H\ge s_q
\]
is an incidence zigzag.
More generally, if any member \(A\) of an elementary \(m\) has two
points outside it, use \(h=m_{\subseteq A}\le m\). The path
\[
 m\ \ge\ h\ \le\ H\ \ge\ s_q
\]
connects \(m\) to a point in finitely many steps; equality at the first
step can simply be omitted.

\paragraph{Exhaustion and the common point component.}
Assume \(|L|\ge3\). If an elementary family \(m\) contains no member
with at least two points outside it, every member is either \(L\) or
a co-singleton \(L\setminus\{p\}\).
If its greatest member is a co-singleton, there is no distinct smaller
co-singleton, so \(m=m_p\).
If its greatest member is \(L\), it contains at most one co-singleton:
two distinct co-singletons have union \(L\), which would make the top
open part empty. It is therefore \(\{L\}\) or \(n_p\).
Consequently every nonexceptional elementary object contains a member
with two exterior points, and the preceding construction connects it to a point.
This argument does not descend through an infinite chain or assume
existence of a globally minimal stratum.

All point multistrates lie in one component. For distinct \(p,q\in L\),
choose \(r\in L\setminus\{p,q\}\). The elementary admissible family
\[
 K=\bigl\{\{p\},\{q\},\{p,q,r\}\bigr\}
\]
has nonempty open parts \(\{p\},\{q\},\{r\}\). Its principal
subfamilies at the first two members give
\(s_p\le K\ge s_q\).
Every point multistrate is nonexceptional when \(|L|\ge3\).
Together with the preceding paths and the already closed exceptional
components, this proves that there is exactly one remaining component
and that it contains every remaining multistrate.

For infinite \(L\), every step still uses only the displayed finite
number of new sets and selected points. The existing elementary family
may be infinite, and no global choice of points for all families is
required. Connectedness is by finite graph paths, as explicitly shown.
The component set is indexed by \(L\) together with two distinguished
components (the isolated top family and the remaining component).

\paragraph{Small ambient sets and counts.}
If \(L=\varnothing\), no nonempty subset can be a member of an
admissible family. Only the empty figure exists and there are no
elementary objects or components.
If \(L=\{p\}\), the only nonempty admissible family is \(\{L\}\),
so there is exactly one object and one component.
If \(L=\{p,q\}\) with \(p\ne q\), the elementary families are exactly
\[
 \{L\},\quad\{\{p\}\},\quad\{\{q\}\},\quad
 \{\{p\},L\},\quad\{\{q\},L\}.
\]
The family with both singleton members and top \(L\) is inadmissible
because the top open part is empty. The two-singleton family without
\(L\) is admissible but has no greatest member and is not elementary.
There are no other nonempty subsets available. The five elementary
objects form the isolated \(\{L\}\) and the two edges proved above;
there is no remaining component.
For a finite \(n\)-point ambient set, the number of components is
therefore \(n+2\) for \(n\ge3\), three for \(n=2\), one for \(n=1\),
and zero for \(n=0\). This proves every clause of the literal target.
\end{proof}

\paragraph{Complete finite control.}
A computer program enumerates every family
of nonempty subsets for \(0\le n\le4\), tests nonempty open
remainders and least containing strata, retains exactly the elementary
families, and constructs every principal-subfigure edge. Its comparison
checks the whole component partition, including the exceptional objects,
not only the component count. It gives
\[
\begin{array}{c|r|r|l}
n&\text{multistrata}&\text{components}&\text{component sizes}\\\hline
0&0&0&\text{none}\\
1&1&1&1\\
2&5&3&1,2,2\\
3&28&5&1,2,2,2,21\\
4&231&6&1,2,2,2,2,222
\end{array}
\]
\cite[Appendix~B, after Corollary~B.2]{AteliersSetAtlases2026}.
 The argument above
proves the classification for arbitrary sets and arbitrary admissible
families; the cited program checks precisely these finite cases.

\section{The failure of C4 and the primary connecting construction}
\label{incidence-source:section}

In the full set-figure atelier, incidence means inclusion as a
downward-closed subfamily, and compatibility means existence of a common
incidence upper figure. C4 requires compatibility of multistrata in
different components of the global incidence graph. The following
obstruction uses only one-stratum figures and therefore persists when
all admitted figures are required to be finite.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Corollary~B.2 and the paragraph after it]{AteliersSetAtlases2026}.

\begin{corollary}[C4 in the full set-figure atelier]
\label{incidence-source:c4-false}
For every set \(L\) with \(|L|\geq2\), the figure
\(u_L=\{L\}\) is an isolated vertex of the incidence graph of
multistrata. For every \(a\in L\), the point figure
\(p_a=\{\{a\}\}\) lies in a different incidence component and
is incompatible with \(u_L\). Their common incidence subfigure is
empty, although their supports meet:
\[
 u_L\wedge p_a=\varnothing,
 \qquad |u_L|\cap|p_a|=\{a\}.
\]
Consequently C4 fails in full \(\operatorname{Fig}(L)\) whenever
\(|L|\geq2\), and holds vacuously exactly for \(|L|\leq1\).
\end{corollary}
\sourcecredit{Grothendieck supplies the predicates and source question, \citet[cote~156-5, scans~13--15]{GrothCote156-5}; the exact counterexample to the literal connected-figure C4 assertion is also \cite[Corollary~B.2]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:incidence-source:c4-false}
Fix \(a\in L\). Since \(|L|\geq2\), the nonempty sets
\(L\) and \(\{a\}\) are distinct. Their one-stratum families
\(u_L\) and \(p_a\) are admissible and elementary: their sole
strata are least at every support point and have nonempty open
remainders.

A nonempty elementary figure below \(u_L\) is a nonempty subfamily
of \(\{L\}\), so it equals \(u_L\). Conversely, suppose
\(u_L\leq H\) for any admissible figure \(H\). Then \(L\in H\).
Every stratum \(B\in H\) is contained in \(L\), and downward
closure of \(u_L\) in \(H\) forces \(B\in u_L\). Thus
\(B=L\) for every stratum and \(H=u_L\). In particular,
\(u_L\) has no distinct comparable multistratum and its incidence
component is the singleton \(\{u_L\}\). The distinct point
figure lies in another component.

A common incidence upper figure of \(u_L,p_a\) would have to equal
\(u_L\), but \(p_a\nleq u_L\), since \(\{a\}\ne L\).
They are therefore incompatible. Any common incidence subfigure is
an incidence subfigure of \(u_L\), hence is either empty or
\(u_L\); the latter is not below \(p_a\). This proves the claimed
incidence intersection. Their support intersection is immediately
\(L\cap\{a\}=\{a\}\).

If \(L=\varnothing\), there are no nonempty strata and no
multistrata. If \(L=\{a\}\), the only nonempty admissible family
is \(\{L\}\). Neither case supplies a pair in distinct incidence
components, so C4 is vacuous. All arguments apply without any
cardinality bound on \(L\).
\end{proof}

\subsection{The exact primary assertion}
\label{incidence-source:primary-c4}

On scan~14, his p.~13, Grothendieck asserts that
all multistrata with a minimal member belong to one incidence component,
then concludes connectedness for finite figures and that C4 is automatic.
The final assertion is explicit: ``l'axiome C4'' is said to be
``automatique''. scan~15, his p.~14, extends the
claimed connectedness to unrestricted families
\cite[cote~156-5, scans~13--15, especially p.~14's proposition and the last
paragraph of p.~15]{GrothCote156-5}.

Corollary~\ref{incidence-source:c4-false} refutes those unrestricted
claims for every \(|L|\geq2\). Both \(u_L\) and \(p_a\) are
finite and have minimal members, yet they lie in distinct components
and are incompatible. The smallest ambient witness is
\(L=\{a,b\}\). The source's empty and singleton cases are retained:
they give no C4 obstruction. Its use of the word connected for the
empty graph is a convention, separate from the false nonempty claims.

The correction concerns the assertion that the full set-figure model automatically satisfies C4, and the connecting constructions offered for it. C4 can still be imposed as an additional axiom on an atelier;
its status as an optional requirement is not contradicted by a model
which fails to satisfy it.

\subsection{Why the proposed bridges fail}

\paragraph{The displayed finite bridge.}
Physical page~13 displays the nested-brace expression
\[
 \bigl\{\{A\},\{\{x\}\},A\cup\{\{x\}\}\bigr\},
 \qquad A\ne L,\quad x\in L\setminus A.
\]
We retain that source notation. For the admissibility check, consider
explicitly the typed candidate with strata \(A\), \(\{x\}\) and
their union:
\[
 E=\{A,\{x\},A\cup\{x\}\}.
\]
For nonempty \(A\), the two lower strata are proper in the proposed
top stratum \(T=A\cup\{x\}\), and they exhaust it. Hence
\[
 T^\circ_E=T\setminus\bigl(A\cup\{x\}\bigr)
 =\varnothing.
\]
Thus this typed interpretation is not admissible. Deleting a brace
level in the source display would not repair the mathematical argument.

The continuation on physical page~14 displays a family built from the point figure and its complement figure, namely
\[
 \bigl\{\{\{x\}\},\{L\setminus\{x\}\}\bigr\}.
\]
If its strata are read as \(\{x\}\) and
\(L\setminus\{x\}\), then for \(|L|\geq2\) it is an
admissible two-stratum figure with two incomparable maximal strata.
It is not a multistratum. Adding \(L\) as a greatest stratum makes
its open remainder empty. In particular, it cannot connect the
isolated vertex \(u_L\) to a point figure in the graph on
multistrata.

\paragraph{The unambiguous general bridge.}
scan~15 gives, for an elementary principal figure \(X_A\)
with support \(A\) and a point \(x\notin A\), the construction
\begin{equation}
 Z=X_A\ \cup\ \{B\cup\{x\}:B\in X_A\}\ \cup\ \{\{x\}\}.
 \label{incidence-source:failed-z}
\end{equation}
This is the set-family reading of its displayed
\(\{B,B\cup\{x\},\{x\}\mid B\in X_A\}\)
\cite[cote~156-5, scan~15, first displayed construction]{GrothCote156-5}.
The family contains the proposed top \(T=A\cup\{x\}\), together
with its proper subsets \(A\) and \(\{x\}\). They again cover
\(T\), so \(T^\circ_Z=\varnothing\). This failure is independent
of the nested-brace notation on the preceding pages and applies to
finite as well as infinite \(X_A\).

\paragraph{The two readings of the product paragraph.}
The same page proposes a product family of unions \(A\cup B\),
with \(A\in F\), \(B\in G\), on disjoint supports, and says that
it contains \(F\amalg G\) as a subfigure. The inserted condition
that \(A,B\) are not both empty requires care because admissible
families themselves contain no empty stratum
\cite[cote~156-5, scan~15, the \textup{NB} paragraph and its conclusion]{GrothCote156-5}.

Under the literal quantifiers \(A\in F\), \(B\in G\), take
\(F=\{A\}\), \(G=\{B\}\) for disjoint nonempty sets. The
product is the one-stratum figure \(\{A\cup B\}\). It is
admissible, but neither \(A\) nor \(B\) occurs as a stratum, so
it does not contain \(F\amalg G\) as an incidence subfigure.
The literal product is not always admissible either. For four distinct
points, take
\[
 F=\{\{a\},\{a,b\}\},\qquad
 G=\{\{c\},\{c,d\}\}.
\]
Both are admissible elementary figures on disjoint supports: their
open remainders are respectively \(\{a\},\{b\}\) and
\(\{c\},\{d\}\). The literal product is
\[
 \{\{a,c\},\{a,c,d\},\{a,b,c\},\{a,b,c,d\}\}.
\]
Its top stratum \(\{a,b,c,d\}\) is the union of the two proper
middle strata, so its open remainder is empty. In particular, the
printed formula which would identify this remainder with
\(\{b\}\cup\{d\}\) fails in this example.

Under the interpretation which adjoins the empty set to each indexing
family and omits only the pair of two empty sets, the one-stratum
factors give \(\{A,B,A\cup B\}\). Its mixed top stratum
has empty open remainder. Thus the literal and empty-augmented
readings fail in different ways; neither proves the claimed common
upper multistratum.

\subsection{A precise replacement}

For the full set-figure atelier, the universal automatic-C4 assertion
must be restricted to \(|L|\leq1\). The incidence components for
all cardinalities are given by
Theorem~\ref{incidence-components:classification}. Restricting to
finite figures does not remove the counterexample. A universally
connected nonempty graph is obtained by using refinement instead:
Theorem~\ref{abstract-components:refinement} proves connectedness of
the full refinement graph for every \(L\ne\varnothing\). This
is a statement about that different, explicitly specified order.

There is also a valid local repair of the failed three-stratum bridge
when the ambient set has room for a further point. If
\(x,z\in L\setminus A\) are distinct and \(A\ne\varnothing\),
then
\[
 H=\{A,\{x\},A\cup\{x,z\}\}
\]
is admissible and elementary: its open remainders are
\(A\), \(\{x\}\), and \(\{z\}\), respectively, and each point
has the indicated least stratum. Both \(\{A\}\) and \(p_x\)
are downward-closed subfigures of \(H\). The additional point is an
actual hypothesis; this construction cannot be used when
\(A\cup\{x\}=L\), and it never connects \(u_L\) to another
incidence vertex.

\paragraph{Source.} The passages are on scans~13--15 of cote~156-5, manuscript pages~12--14. The precise assertion is at scan~014 line~13; the finite
and general bridge formulas occur at scan~013 lines 15--19, scan~014
lines 2--4, and scan~015 lines 2--8; the product claim is at scan~015
lines 12--14.  The complete finite classification control is reported above; this
primary comparison uses the explicit witnesses and requires no further
enumeration.

\begin{correction}[Automatic C4 and the proposed connecting families]
\label{corr:automatic-c4-and-the-proposed-connecting-families}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-5, scans~13--15 (his pp.~12--14) \cite[cote~156-5, scans~13--15]{GrothCote156-5}.
}

\findingfield{What the source states}{
All multistrata with a minimal member are asserted to belong to one incidence component, yielding finite connectedness and automatic C4. Scan~15 extends the assertion to unrestricted families through the point-adjoining and product proposals. The assertion concerns the full \(\operatorname{Fig}(L)\) model.
}

\findingfield{Kind}{
False automatic-model and universal-connectedness assertions; explicit failures of proposed bridges.
}

\findingfield{Evidence}{
The primary discussion asserts that all multistrata having a minimal
member belong to one incidence component, deduces this connectedness
for finite figures and calls C4 automatic.  It then extends the
connectedness assertion to unrestricted families
\cite[cote~156-5, scans~13--15 (his pp.~12--14); especially the
proposition on scan~14 and the conclusion on p.~15]{GrothCote156-5}.  These assertions concern the full
set-theoretic model, where incidence is inclusion as a downward-closed
subfamily and compatibility requires a common incidence upper figure.
They are distinct from imposing C4 as an additional axiom.

For any \(|L|\ge2\) and \(a\in L\), put
\(u_L=\{L\}\) and \(p_a=\{\{a\}\}\).
Both are finite elementary admissible families with minimal members.
Any incidence upper figure of \(u_L\) must equal \(u_L\):
every stratum lies below \(L\), and downward closure forces it
to be the sole old stratum.  Thus \(u_L\) is isolated and is
incompatible with \(p_a\), which lies in another component.
Their common incidence subfigure is empty even though their supports
meet in \(\{a\}\).  Corollary~\ref{incidence-source:c4-false}
proves this for arbitrary ambient sets and shows that automatic C4
holds exactly when \(|L|\le1\).  The smallest counterexample has
two ambient points; restricting to finite figures does not remove it.
The corollary is also \cite[Corollary~B.2]{AteliersSetAtlases2026}.

The connecting constructions fail at precise admissibility conditions.
For nonempty \(A\) and \(x\notin A\), the typed three-stratum
candidate \(\{A,\{x\},A\cup\{x\}\}\) has empty top open
remainder.  The nested-brace display on physical p.~13 is left as it stands.  The complement
construction on p.~14 either has two incomparable maximal strata and
is not elementary, or, after adding \(L\) as a top stratum, has
empty top remainder.  The unambiguous general construction on p.~15,
\[
 X_A\cup\{B\cup\{x\}:B\in X_A\}\cup\{\{x\}\},
\]
again contains the proposed top \(A\cup\{x\}\) and its two
proper subsets \(A,\{x\}\) which exhaust it.  This failure
applies to finite and infinite principal families.

The product paragraph requires two separate readings.  With the literal
nonempty-stratum quantifiers, one-stratum disjoint factors produce only
\(\{A\cup B\}\), which is admissible but does not contain
the factors as incidence subfigures.  Literal products are not always
admissible either: the admissible elementary factors
\[
 \{\{a\},\{a,b\}\},\qquad
 \{\{c\},\{c,d\}\}
\]
on four distinct points yield a product whose top is covered by its
two proper middle strata.  Its top remainder is empty, contradicting
the proposed remainder formula.  If empty indexing coordinates are
adjoined and only the pair of two empty coordinates is omitted,
one-stratum factors instead give \(\{A,B,A\cup B\}\), whose
top remainder is already empty.  These are distinct failures; we do
not assert that every literal product is inadmissible.
}

\findingfield{Repair}{
Theorem~\ref{incidence-components:classification}, which is also \cite[Theorem~B.1]{AteliersSetAtlases2026}, gives all incidence components, including the empty and singleton cases and arbitrary
infinite families.  For \(|L|\ge3\) they are the isolated top,
one exceptional pair for each omitted point, and the remaining point
component.  A local bridge is repaired by two distinct unused points:
\(\{A,\{x\},A\cup\{x,z\}\}\) has nonempty remainders
\(A,\{x\},\{z\}\).  The extra point is a hypothesis and
cannot connect the isolated top to another incidence vertex.
The full refinement graph is connected for nonempty \(L\), by
Theorem~\ref{abstract-components:refinement}; this uses the explicitly
different refinement order.  C4 remains a legitimate optional axiom
for other ateliers.

The exact French assertion is scan~014, line~13; its failed
bridges are scan~013, lines~15--19, scan~014, lines~2--4, and scan~015,
lines~2--8 and~12--14. The C4 incompatibility and
the source bridges use the written proofs.
}

\end{correction}
\sourcecredit{\citet[cote~156-5, scans~13--15]{GrothCote156-5}.}

\space
\space
\chapter{Extending subdivisions in a full magazine}
\label{chap:zorn-extensions}

\begingroup
\section*{Abstract}
For the full family of figures of a strong magazine, the local point
condition L1 and the support-witness condition At~supp make subdivisions
exactly the incidence-maximal refinements. Every prescribed subdivision
of an incident subfigure then extends to a subdivision of the whole
figure, by Zorn's lemma. We prove the disjointness heredity required by
the argument from the strong magazine axioms themselves. The proof
covers arbitrary sets of strata, arbitrary chains and empty figures.
It establishes extension existence; it makes no assertion of a
canonical or coarsest extension.

\noindent\textit{Methods: least carriers, primitive internal disjointness,
full figure admission and Zorn's lemma.}

The result below is \cite[Proposition~A.13]{AteliersSetAtlases2026} at its full scope.
Its underlying magazine and unconditional-figure definitions are those
of Grothendieck's manuscript
\cite[cote~156-8, scans~8--9]{GrothCote156-8}.
The primary At~14 passage asks for a subdivision extending a prescribed
boundary subdivision; the subsequent remark separately asks for a
canonical or least fine choice
\cite[cote~156-6, scan~87 (his p.~86)]{GrothCote156-6}.
The two requests have different mathematical scopes.

\section{The hypotheses and the orders}

Let \(M\) be a set with incidence and refinement partial orders
\(\leq\) and \(\ll\), and primitive internal disjointness
\(\delta\). Put
\[
 D(x)=\{u\in M:u\leq x\}.
\]
We use the strong magazine axioms of
Definition~\ref{magatelier:magazine}:
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item incidence implies refinement;
\item if \(x\ll y\), the set
\(\{a\leq y:x\ll a\}\) has an incidence-least member
\(c_y(x)\); write \(x\rho y\) when \(c_y(x)=y\);
\item \(\delta\) is symmetric and irreflexive, and
\[
 x\delta y,\quad x'\rho x,\quad y'\rho y
 \quad\Longrightarrow\quad x'\delta y';
\]
\item two distinct members of any principal incidence past are
\(\delta\)-related.
\end{enumerate}
These are Mag~1--4 on scan~8 of the primary source. Compatibility
of elementary objects is the explicit exclusive-past condition
\begin{equation}
 x\bowtie y
 \quad\Longleftrightarrow\quad
 \forall u\in D(x)\setminus D(y),\ 
 \forall v\in D(y)\setminus D(x),\quad u\delta v.
 \label{zorn-extensions:compatibility}
\end{equation}
This is the elementwise display on scan~21
\cite[cote~156-8]{GrothCote156-8}. Its domain here is \(M\times M\).
The proof does not decide the separate uncertain adornment in the
manuscript's earlier formula or the first argument of At~5(a).

A full figure is an incidence downset \(P\subseteq M\) whose members
are pairwise compatible. Write \(\operatorname{Fig}(M)\) for the set
of \emph{all} such figures, including \(0=\varnothing\). Incidence
of figures is inclusion, and refinement is the stratumwise relation
\begin{equation}
 P\ll F
 \quad\Longleftrightarrow\quad
 \forall x\in P\ \exists y\in F:\ x\ll y.
 \label{zorn-extensions:refinement}
\end{equation}
These are the unconditional figures and their orders on primary
physical p.~9; their order properties were proved in
Lemma~\ref{magatelier:figure-orders}.
All compatibility clique downsets are admitted. There is no restriction
to finite figures, locally finite figures or a selected subatlas.

Whole-figure disjointness means
\begin{equation}
 P\parallel Q
 \quad\Longleftrightarrow\quad
 P\cap Q=\varnothing\quad\hbox{and}\quad
 P\cup Q\in\operatorname{Fig}(M).
 \label{zorn-extensions:whole-disjointness}
\end{equation}
The union condition is equivalent to existence of a common incidence
upper figure. Define the cosupport and subdivision relation by
\begin{equation}
 \begin{aligned}
 P^{\perp}&=\{H\in\operatorname{Fig}(M):H\parallel P\},\\
 P\preceq F&\quad\Longleftrightarrow\quad
 P\ll F\ \hbox{and}\ P^{\perp}=F^{\perp}.
 \end{aligned}
 \label{zorn-extensions:subdivision}
\end{equation}
In particular, \(0\) is disjoint from every figure.

A \emph{lieu} is a refinement-minimal element of \(M\). The two
additional hypotheses are the following.
\begin{description}
\item[L1.] For every \(x\in M\), there is a lieu \(p\) with
\(p\rho x\).
\item[At~supp.] If \(P\ll F\) and a figure is disjoint from
\(P\) but not from \(F\), then such a figure can be chosen to
refine \(F\). Explicitly,
\[
 \begin{aligned}
 P\ll F,\quad
 &\exists H\;(H\parallel P\ \hbox{and}\ H\not\parallel F)
 \\
 &\Longrightarrow
 \exists Q\ll F\;(Q\parallel P\ \hbox{and}\ Q\not\parallel F).
 \end{aligned}
\]
\end{description}
The lieu definition and L1 are the primary local point condition
\cite[cote~156-8, scan~15 (his p.~6)]{GrothCote156-8}.
At~supp is the support-witness hypothesis stated in the mathematical formulation. We do not identify it with a differently
quantified manuscript axiom by a change of notation.

For \(P\ll F\) and \(G\leq F\), define the induced subfigure
\begin{equation}
 P|G=\{x\in P:\exists y\in G, x\ll y\}.
 \label{zorn-extensions:restriction}
\end{equation}
It is a figure: it inherits compatibility from \(P\), and if
\(u\leq x\) with \(x\ll y\), then \(u\ll y\), so it is a
downset. Full admission therefore applies. By construction
\(P|G\leq P\) and \(P|G\ll G\).

\section{Incidence maximality and extension}

\begin{theorem}[Full-magazine extension]
\label{zorn-extensions:maximality-extension}
Assume that \(M\) is a strong magazine, that every compatibility
clique downset is an admitted figure, and that L1 and At~supp hold.
Then, for every \(P,F\in\operatorname{Fig}(M)\),
\begin{equation}
 P\preceq F
 \quad\Longleftrightarrow\quad
 \left\{
 \begin{gathered}
 P\ll F,\\
 P\leq Q\ll F\ \Longrightarrow\ Q=P.
 \end{gathered}
 \right.
 \label{zorn-extensions:maximality}
\end{equation}
The implication on the right is required for every
\(Q\in\operatorname{Fig}(M)\).
Assuming the usual axiom of choice, every \(G\leq F\) and every
prescribed subdivision \(G'\preceq G\) admit a figure \(F'\) with
\begin{equation}
 F'\preceq F,\qquad G'\leq F',\qquad F'|G=G'.
 \label{zorn-extensions:extension}
\end{equation}
Thus At~14 holds. All figures may be infinite or empty. No L2, L3,
spatial injectivity or finiteness hypothesis is required.
\end{theorem}
\sourcecredit{Grothendieck supplies the predicates and source question, \citet[cote~156-6, scans~87]{GrothCote156-6}; the exact maximal-refinement and prescribed-extension comparison is \cite[Proposition~A.13]{AteliersSetAtlases2026}.}

\noindent\textit{Source.} \cite[Proposition~A.13]{AteliersSetAtlases2026}.

\begin{proof}\label{proof:zorn-extensions:maximality-extension}
\leavevmode\par
\paragraph{Primitive and whole disjointness.}
First, distinct compatible elementary objects are \(\delta\)-related.
If \(x,y\) are incomparable, then \(x\) and \(y\) themselves
belong to the two exclusive pasts in
\eqref{zorn-extensions:compatibility}. If they are comparable, they
belong to a common principal past, and (M4) applies. Consequently,
\begin{equation}
 P\parallel Q
 \quad\Longleftrightarrow\quad
 \forall x\in P\ \forall y\in Q:\ x\delta y
 \label{zorn-extensions:cross-pairs}
\end{equation}
for arbitrary full figures. In the forward direction, cross-pairs
consist of distinct compatible strata of \(P\cup Q\). Conversely,
the displayed cross condition and irreflexivity exclude an element of
\(P\cap Q\). The union is a downset. For \(x\in P,y\in Q\),
every pair of elements of their exclusive pasts belongs to
\(P\times Q\), and hence satisfies \(\delta\). Thus \(x\) and
\(y\) are compatible. All other pairs are already compatible inside
one of the two figures. The union is a compatibility clique downset,
so full admission makes it a figure. This proves
\eqref{zorn-extensions:cross-pairs}, including empty figures.

\paragraph{Heredity under arbitrary refinement.}
Suppose \(P\parallel Q\), \(P'\ll P\) and \(Q'\ll Q\).
For \(x\in P'\), choose \(b\in P\) with \(x\ll b\), and
put \(a=c_b(x)\). Then \(a\in P\), since \(a\leq b\).
Moreover \(x\rho a\): the candidates below \(a\) are candidates
below \(b\); the least one below \(b\) is \(a\), and \(a\)
itself is a candidate below \(a\). Similarly, for \(y\in Q'\)
there is \(c\in Q\) with \(y\rho c\).
Equation~\eqref{zorn-extensions:cross-pairs} gives \(a\delta c\),
and (M3) gives \(x\delta y\). Applying the same equation again,
\begin{equation}
 P\parallel Q,\quad P'\ll P,\quad Q'\ll Q
 \quad\Longrightarrow\quad P'\parallel Q'.
 \label{zorn-extensions:heredity}
\end{equation}
This whole-figure disjointness law has been derived from the exact
hypotheses; no additional point-separation axiom was used.
In particular,
\begin{equation}
 Q\ll F,\quad Q\ne0\quad\Longrightarrow\quad
 Q\not\parallel F.
 \label{zorn-extensions:nonzero}
\end{equation}
Indeed, \(Q\parallel F\) would imply \(Q\parallel Q\), which
would force \(Q=0\) by
\eqref{zorn-extensions:whole-disjointness}.

A lieu \(p\) has \(D(p)=\{p\}\): if \(u\leq p\), then
\(u\ll p\), so refinement-minimality gives \(u=p\). Its principal
figure is therefore a nonempty singleton.

\paragraph{A subdivision is incidence-maximal.}
Let \(P\preceq F\), and suppose \(P<Q\ll F\).
Choose \(x\in Q\setminus P\) and, by L1, a lieu \(p\rho x\).
For every \(y\in P\), the distinct objects \(x,y\) are compatible
strata of \(Q\), so \(x\delta y\). Since \(y\rho y\), (M3)
gives \(p\delta y\). Equation~\eqref{zorn-extensions:cross-pairs}
and the singleton principal past of \(p\) give
\(\{p\}\parallel P\). On the other hand, \(p\ll x\),
\(x\in Q\), and \(Q\ll F\), so \(\{p\}\ll F\).
Equation~\eqref{zorn-extensions:nonzero} shows that
\(\{p\}\not\parallel F\), contrary to
\(P^{\perp}=F^{\perp}\). Thus no such \(Q\) exists.
This direction used L1 but did not use At~supp.

\paragraph{An incidence-maximal refinement is a subdivision.}
Let \(P\ll F\) be incidence-maximal. Heredity gives
\(F^{\perp}\subseteq P^{\perp}\). If the inclusion were strict,
At~supp would give \(Q\ll F\) with \(Q\parallel P\) and
\(Q\not\parallel F\). The latter condition makes \(Q\ne0\).
The disjoint union \(P\cup Q\) is an admitted figure, strictly
contains \(P\), and refines \(F\) by
\eqref{zorn-extensions:refinement}. This contradicts maximality.
Thus the cosupports agree, proving
\eqref{zorn-extensions:maximality}. The only refinement of \(0\)
is \(0\), so the assertion also covers the empty parent.

\paragraph{Zorn's lemma with a prescribed subfigure.}
Fix \(G\leq F\) and \(G'\preceq G\). Consider the
incidence-ordered set
\[
 \mathcal R=\{P\in\operatorname{Fig}(M):G'\subseteq P, P\ll F\}.
\]
It is a set because it is a subcollection of \(\mathcal P(M)\).
It is nonempty: \(G'\ll G\leq F\) implies \(G'\ll F\), so
\(G'\in\mathcal R\).

Let \(\mathcal C\) be a nonempty chain in \(\mathcal R\), and
put \(U=\bigcup_{P\in\mathcal C}P\). It is a downset. Any two
members of \(U\) occur together in one member of the chain, so they
are compatible. Full admission makes the possibly infinite set \(U\)
a figure. Every stratum of \(U\) refines a stratum of \(F\), since
it belongs to a member of \(\mathcal C\). Thus \(U\ll F\),
and \(G'\subseteq U\). Hence \(U\in\mathcal R\) is an
incidence upper bound of the chain. For the empty chain, \(G'\)
is an upper bound. The empty union need not be a member of
\(\mathcal R\) when \(G'\ne0\), and is not used as that bound.

Zorn's lemma supplies an incidence-maximal \(F'\in\mathcal R\).
Any refinement of \(F\) containing \(F'\) also contains \(G'\),
and therefore belongs to \(\mathcal R\). Thus \(F'\) is maximal
among all refinements of \(F\), and
\eqref{zorn-extensions:maximality} gives \(F'\preceq F\).
The restriction construction gives
\[
 G'\leq F'|G\ll G:
\]
every stratum of \(G'\) belongs to \(F'\) and refines \(G\).
Since \(G'\preceq G\), its incidence-maximality forces
\(F'|G=G'\). This proves \eqref{zorn-extensions:extension}.

If \(F=0\), then \(G=G'=0\) and \(F'=0\). If \(G=0\),
the construction chooses a maximal refinement of \(F\). If
\(G=F\), the prescribed restriction forces \(F'=G'\). No finite
height, local finiteness or finite-parent condition enters the proof.
\end{proof}

\section{The exact extent of the conclusion}

The order used in Zorn's lemma is incidence. The conclusion says that
at least one subdivision of \(F\) extends \(G'\). It does not
make that extension unique. The already established two-object model
of Theorem~\ref{extension-objects:full-model} satisfies the present
hypotheses and has two extensions for its empty-boundary input. This
is a use of the previously checked model, not a new ancillary claim
about the source's finite enumeration.

A coarsest extension is a different question about the subdivision
order. Indeed, the same two-object model has a greatest subdivision
extension in each fiber, despite its failure of object uniqueness.
It therefore does not refute the existence of such a greatest member.
The present argument establishes no general coarsest-extension theorem.
This preserves the distinction made by the primary At~14 passage and
its subsequent remark \cite[cote~156-6, scan~87]{GrothCote156-6}.

Full admission has two explicit uses: the compatible disjoint union
in the maximality argument, and every chain union in the Zorn argument.
Closure under finite compatible unions alone does not supply the latter.
The restricted-atlas construction in
Counterexample~\ref{filtered-atlas:independence} explains why a refinement
upper bound cannot be substituted for an admitted incidence upper bound.

\section*{Source comparison and verification scope}

The proposition at lines 768--774 and its full proof at
lines 776--797 have the same full-magazine, L1 and At~supp scope as
Theorem~\ref{zorn-extensions:maximality-extension}. The source puts
\(P|G=G'\) into the Zorn candidate set at the start; our proof obtains
it afterward from maximality of \(G'\). Both arguments are valid,
including for infinite figures. The present proof spells out the
cross-pair disjointness criterion, derives its refinement heredity, and
treats the empty chain separately.

   Both proofs agree. 
No computation is used for this arbitrary-set argument.

The comparison uses cote~156-8, scans~8--9, 15--16 and 21, and cote~156-6, scan~87.  The separate optional L2 formulation is not
imported into this theorem. The uncertain source adornments remain
qualified.

\endgroup
\space
\chapter{Strong relational presentations of magazines}
\label{chap:relational-equivalences}

\begingroup
\section*{Abstract}
The strong unprimed magazine axioms and the corrected strong primed
axioms determine one another by mutually inverse definitions on the
same underlying set. We prove that internal refinement is transitive
in the unprimed system, reconstruct the full refinement partial order
from internal refinement followed by incidence, and recover the exact
least carriers. We then prove the complete attached-atelier conclusion:
the prime carrier core, relative compatibility and disjointness,
open-lieu separation and finite gluing. The full atelier additionally
admits arbitrary gluing and filtered unions. Empty magazines and
infinite figures are included.

\noindent\textit{Methods: least carriers, unique factorization, exchange,
primitive disjointness and unions of clique downsets.}

\section{The two strong presentations}

Fix a set \(M\). Incidence is written \(\leq\), refinement
\(\ll\), internal refinement \(\rho\), and primitive internal
disjointness \(\delta\). Put \(\Delta x=\{u:u\leq x\}\).
The unprimed axioms are the following.
\begin{enumerate}[label=\textup{(U\arabic*)}]
\item Both \(\leq\) and \(\ll\) are partial orders, and
\(x\leq y\) implies \(x\ll y\).
\item Whenever \(x\ll y\), the set
\[
 C_y(x)=\{z\leq y:x\ll z\}
\]
has a least member \(c_y(x)\). Define
\begin{equation}
 x\rho y\quad\Longleftrightarrow\quad
 x\ll y\ \text{ and }\ c_y(x)=y.
 \label{relational:internal}
\end{equation}
\item The relation \(\delta\) is symmetric and irreflexive, and
\begin{equation}
 x\delta y,\quad x'\rho x,\quad y'\rho y
 \quad\Longrightarrow\quad x'\delta y'.
 \label{relational:heredity}
\end{equation}
\item The full two-strata condition holds:
\begin{equation}
 u,v\leq w,\quad u\ne v\quad\Longrightarrow\quad u\delta v.
 \label{relational:strong-past}
\end{equation}
\end{enumerate}
These are the strong Mag~1--4 clauses on scan~8 of
cote~156-8 \cite[cote~156-8, scan~8]{GrothCote156-8}.
Transitivity of the derived relation \(\rho\) is not among the
unprimed assumptions.

In the corrected strong primed presentation, the primitive orders are
\(\leq\) and \(\rho\). Its axioms are:
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item Both \(\leq\) and \(\rho\) are partial orders.
\item For each \(x,y\), there is at most one \(a\) satisfying
\(x\rho a\leq y\), and exchange holds:
\begin{equation}
 x'\leq x\rho y
 \quad\Longrightarrow\quad
 \exists y'\leq y\ (x'\rho y').
 \label{relational:exchange}
\end{equation}
\item The primitive relation \(\delta\) is symmetric and irreflexive
and satisfies \eqref{relational:heredity}.
\item The same full condition \eqref{relational:strong-past} holds.
\end{enumerate}
The exchange and factorization-uniqueness clauses are the displayed
conditions on scans~30--31. Page~30 says to retain Mag~4;
the final line called Mag~4\( '\) on page~31 instead states only
\(u<v\Rightarrow u\delta v\). The strong presentation used here
retains \eqref{relational:strong-past}, exactly as specified in the
target theorem. The exchange formula is also explicit on page~31,
with the quantified pair \(x',y'\)
\cite[cote~156-8, scans~30--31]{GrothCote156-8}.

\section{Figures and the scope of the atelier assertion}

For either presentation, define compatibility by the two exclusive
incidence pasts:
\begin{equation}
 x\bowtie_M y
 \quad\Longleftrightarrow\quad
 \forall u\in\Delta x\setminus\Delta y\ 
 \forall v\in\Delta y\setminus\Delta x,\quad u\delta v.
 \label{relational:compatibility}
\end{equation}
A clique downset is an incidence downset whose members are pairwise
compatible. Let \(\mathscr U(M)\) be the full family of such sets.
An attached atlas \(W\subseteq\mathscr U(M)\) contains all principal
downsets, contains the empty figure, is closed under downward-closed
subfigures, and admits finite compatible unions. Here compatible means
that the union is a clique downset in \(\mathscr U(M)\), as in
Definition~\ref{magatelier:atelier}. The empty finite union is
included. These are the established attached-atelier conventions;
when \(M=\varnothing\), they give \(W=\{\varnothing\}\).

Incidence on figures is inclusion. Define refinement on figures by
\begin{equation}
 P\ll_W F\quad\Longleftrightarrow\quad
 \forall x\in P\ \exists y\in F\ (x\ll y).
 \label{relational:figure-refinement}
\end{equation}
The primitive relation is transported to principal figures by
\(\Delta x\,\delta_W\,\Delta y\Longleftrightarrow x\delta y\).
Whole-figure compatibility means an admitted common incidence upper
figure, and whole disjointness means compatibility with empty
intersection. These are distinct from the primitive relation on strata.

The prime core At~1--7 used below is the carrier presentation of
Chapter~\ref{chap:abstract-calculus}: bounded incidence joins, generation
and compatibility detection by strata; stratumwise refinement;
least carriers for elementary refinements of arbitrary figures;
compatible refinement implying incidence; and transitivity of internal
refinement. The least-carrier and compatible-refinement clauses exchange
numbers in the successive manuscripts. Their displayed predicates fix
the meaning here.

For \(P\ll_W F\) and \(H\subseteq F\), write
\[
 P|H=\{x\in P:x\ll_W H\}.
\]
Here \(x\ll_W H\) means that the principal figure \(\Delta x\)
refines \(H\). For compatible \(F,G\), put \(K=F\cap G\).
The relative conditions have their full figure domains:
\begin{align*}
 \mathrm C &: P|K\bowtie Q|K\Longrightarrow P\bowtie Q,\\
 \mathrm D &: P|K\parallel Q|K\Longrightarrow P\parallel Q,\\
 \mathrm D_0 &: F\parallel G\Longrightarrow P\parallel Q,
 \qquad(P\ll_W F,\ Q\ll_W G).
\end{align*}
A lieu is a \(\ll\)-minimal member of \(M\), and
\(U_x=\{p:p\text{ is a lieu and }p\rho x\}\).
L3 says that if \(x,y\) are distinct compatible multistrata, every
\(p\in U_x\) and \(q\in U_y\) are wholly disjoint.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Theorem~A.6]{AteliersSetAtlases2026}.
The existing magazine carrier laws and figure construction are
Lemma~\ref{magatelier:carrier-laws} through
Lemma~\ref{magatelier:figure-compatibility}.

\begin{theorem}[Strong relational equivalence and its ateliers]
\label{relational:strong-equivalence}
The strong unprimed and corrected strong primed structures above are
equivalent by mutually inverse definitions on the same set \(M\),
with the same incidence order and primitive disjointness. The forward
definition is \eqref{relational:internal}; the inverse definition is
\begin{equation}
 x\ll y\quad\Longleftrightarrow\quad
 \exists a\ (x\rho a\leq y).
 \label{relational:reconstruction}
\end{equation}
Whenever such a factor exists, it is unique and equals the least
carrier \(c_y(x)\).

For either presentation, every principal downset is a compatibility
clique. Every attached atlas \(W\), including the full family
\(\mathscr U(M)\), is a prime atelier with the core At~1--7,
relative C, D and D\(_0\), L3, and unique finite gluing over incidence
covers. For \(W=\mathscr U(M)\), unique gluing holds for arbitrary
incidence covers; At~11~bis and At~Fil also hold. These statements
allow empty \(M\), arbitrary principal downsets and infinite admitted
figures.{\ifdefined\pdfadjustspacing\pdfadjustspacing=0 \fi\par}
\end{theorem}
\sourcecredit{Grothendieck supplies the predicates and source question, \citet[cote~156-8, scans~8--9 and 15--16]{GrothCote156-8}; the exact strong relational equivalence is \cite[Theorem~A.6]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:relational:strong-equivalence}
\emph{Deriving the internal partial order.}
Start with the unprimed data. If \(x\ll z\leq x\), incidence
implies \(z\ll x\), so antisymmetry of \(\ll\) gives \(z=x\).
Therefore \(x\rho x\). Since \(\rho\subseteq\ll\), the
relation \(\rho\) is antisymmetric. Every carrier is internal:
\(x\rho c_y(x)\). Indeed, if \(w\leq c_y(x)\) and
\(x\ll w\), then \(w\in C_y(x)\), forcing
\(c_y(x)\leq w\) and equality.

Now suppose \(x\rho y\rho z\). Transitivity of \(\ll\)
gives \(x\ll z\), so let \(c=c_z(x)\). We have
\(x\rho c\leq z\). If \(c\ne z\), the strong two-strata
condition gives \(c\delta z\). Heredity using \(x\rho c\)
and \(y\rho z\) gives \(x\delta y\). Applying heredity again
with \(x\rho x\) and \(x\rho y\) gives \(x\delta x\),
contrary to irreflexivity. Thus \(c=z\), proving \(x\rho z\).
This proves transitivity from the unprimed axioms themselves.

\medskip\noindent
\emph{Unique factorization and exchange.}
If \(x\rho a\leq y\), then \(x\ll y\), and carrier
minimality gives \(c_y(x)\leq a\). Since
\(x\ll c_y(x)\leq a\) and \(c_a(x)=a\), leastness inside
\(\Delta a\) gives \(a\leq c_y(x)\). Hence \(a=c_y(x)\).
Conversely, the carrier itself gives
\(x\rho c_y(x)\leq y\) whenever \(x\ll y\). This proves
\eqref{relational:reconstruction} and uniqueness.

If \(x'\leq x\rho y\), then \(x'\ll y\). Its carrier
\(y'=c_y(x')\leq y\) satisfies \(x'\rho y'\), which proves
exchange. Symmetry, irreflexivity, primitive heredity and the strong
past condition are unchanged. The resulting data satisfy every primed
axiom.

\medskip\noindent
\emph{Reconstructing the refinement partial order.}
Start instead with the primed data and define \(\ll\) by
\eqref{relational:reconstruction}. Reflexivity follows from
\(x\rho x\leq x\); incidence inclusion follows from
\(x\rho x\leq y\). For transitivity, write
\[
 x\rho a\leq y,\qquad y\rho b\leq z.
\]
Exchange gives \(a\rho d\leq b\). Transitivity of \(\rho\)
and incidence gives \(x\rho d\leq z\), so \(x\ll z\).

For antisymmetry, suppose \(x\ll y\ll x\), and take the same
factorizations with \(z=x\). Exchange gives
\(a\rho d\leq b\leq x\), hence \(x\rho d\leq x\).
The uniqueness clause compares this factor with \(x\rho x\leq x\)
and forces \(d=x\). From \(x\rho a\rho x\), antisymmetry
of \(\rho\) gives \(a=x\), whence \(x\leq y\).
Interchanging \(x,y\) gives \(y\leq x\); incidence
antisymmetry now gives \(x=y\). Thus \(\ll\) is a partial order.

Let \(x\rho a\leq y\). Then \(a\in C_y(x)\). If
\(z\leq y\) and \(x\ll z\), choose a factor
\(x\rho b\leq z\). Uniqueness for the pair \((x,y)\) gives
\(b=a\), so \(a\leq z\). Therefore \(a=c_y(x)\).
A given internal pair \(x\rho y\) has factor \(y\); conversely,
if the reconstructed carrier is \(y\), its factorization is
\(x\rho y\). The recovered internal relation is exactly the
original one. Both constructions recover all the relations on \(M\),
including the unchanged \(\delta\).

\medskip\noindent
\emph{The prime figure structure and its carriers.}
The incidence-heredity of compatibility and the elementary implication
\(x\bowtie_M y,\ x\ll y\Rightarrow x\leq y\) are the
established strong-magazine laws of
Lemma~\ref{magatelier:carrier-laws}. Principal cliques also follow
directly: exclusive predecessors of two elements below one top are
distinct predecessors of that top, so
\eqref{relational:strong-past} makes them internally disjoint.

We will use one further consequence repeatedly:
\begin{equation}
 a\bowtie_M b,\quad a\ne b\quad\Longrightarrow\quad a\delta b.
 \label{relational:distinct-compatible}
\end{equation}
For comparable \(a,b\), this follows from the strong past condition.
For incomparable \(a,b\), the pair \((a,b)\) itself occurs in the
two exclusive pasts in \eqref{relational:compatibility}.

Every incidence-bounded family of admitted figures has its union as
join: the union is a downset inside an admitted upper figure and is
therefore admitted. This includes the empty union. Each figure is the
union of its principal downsets. Those principal figures are exactly
the nonzero completely join-irreducibles: an irreducible figure must
be one of its generating principal downsets. They are bounded-prime,
since \(\Delta x\subseteq\bigcup_iF_i\) implies \(x\in F_i\)
for some \(i\), and then \(\Delta x\subseteq F_i\).
The compatibility equivalences of
Lemma~\ref{magatelier:figure-compatibility} apply to this exact attached
atlas: admitted common-upper compatibility is the clique-union
condition, is detected on principal strata, and is equivalent to
\(u\delta v\) for all \(u\in P\setminus Q\),
\(v\in Q\setminus P\).

Suppose \(x\ll_W F\). Choose \(y\in F\) with \(x\ll y\)
and put \(a=c_y(x)\). Then \(a\in F\) and \(x\rho a\).
If another target gives an internal carrier \(b\in F\), the two
carriers are compatible. If they were distinct,
\eqref{relational:distinct-compatible} and heredity would give
\(x\delta x\). They therefore coincide. Every \(z\in F\)
with \(x\ll z\) has this same carrier, so \(a\leq z\).
This is the least carrier \(c_F(x)\) in the whole figure.

The lifted refinement is reflexive and transitive by its stratumwise
definition and the corresponding elementary properties. To prove
antisymmetry even for infinite figures, suppose \(P\ll_W F\ll_W P\).
For \(x\in P\), take its successive carriers
\(y=c_F(x)\) and \(z=c_P(y)\). Then \(x\rho y\rho z\),
so \(x\rho z\). The unique internal carrier of \(x\) inside
\(P\) is \(x\) itself; hence \(z=x\). Antisymmetry of
\(\rho\) gives \(y=x\), so \(x\in F\). Thus \(P\subseteq F\),
and symmetry gives equality. Incidence is contained in refinement.

If \(P,F\) are compatible and \(P\ll_W F\), each \(x\in P\)
is compatible with a target \(y\in F\) which it refines. The
established elementary carrier law gives \(x\leq y\), whence
\(x\in F\). Thus compatible refinement is incidence. We have
proved all the prime core clauses, including global least carriers and
internal transitivity. Theorem~\ref{abstract:carrier-calculus} now
applies: carrier maps compose, restrictions are admitted carrier
inverse images, and common refinements of compatible parents refine
their intersection.

\medskip\noindent
\emph{Relative compatibility and disjointness.}
Let \(F,G\) be compatible, \(K=F\cap G\), \(P\ll_W F\)
and \(Q\ll_W G\), with compatible restrictions to \(K\).
Take \(x\in P\setminus Q\), \(y\in Q\setminus P\), with
internal carriers \(a=c_F(x)\), \(b=c_G(y)\). The two carriers
belong to the compatible parent union. If \(a\ne b\), then
\(a\delta b\) by \eqref{relational:distinct-compatible}, and
heredity gives \(x\delta y\). If \(a=b\), that carrier belongs
to \(K\); hence \(x,y\) belong to the two exclusive parts of
\(P|K,Q|K\). Compatibility of these restrictions gives
\(x\delta y\) by the figure-compatibility criterion. Applying the
same criterion to \(P,Q\) proves C.

If the restrictions are wholly disjoint, C gives \(P\bowtie Q\).
A common stratum \(z\in P\cap Q\) would refine both compatible
parents, hence refine \(K\) by the carrier calculus. It would then
belong to both restrictions, a contradiction. Thus \(P\cap Q=0\),
proving D. If \(F\parallel G\), their intersection and both
restrictions are empty, so D gives D\(_0\).

For L3, take compatible distinct \(a,b\in M\), and lieux
\(p\rho a\), \(q\rho b\). Equation~\eqref{relational:distinct-compatible}
and heredity give \(p\delta q\). A lieu is incidence-minimal,
since incidence implies refinement, so its principal downset is a
singleton. Irreflexivity gives \(p\ne q\), and \(p\delta q\)
makes their singleton figures compatible with empty intersection.
Hence \(p\parallel q\). This proof requires no existence of lieux
or nonempty-shadow axiom.

\medskip\noindent
\emph{Unique gluing.}
Let \(F=\bigcup_{i\in I}F_i\) be an incidence cover, and take
\(P_i\ll_W F_i\) whose restrictions agree on every
\(K_{ij}=F_i\cap F_j\). Relative C makes each pair \(P_i,P_j\)
compatible. Their union \(P\) is consequently a clique downset
and refines \(F\). For finite \(I\), it is admitted by finite
compatible-union closure; for arbitrary \(I\), it is admitted in
the full atlas.

Certainly \(P_i\subseteq P|F_i\). If \(x\in P|F_i\), choose
\(j\) with \(x\in P_j\). Then \(x\) refines both compatible
parents \(F_i,F_j\), hence refines \(K_{ij}\). Matching gives
\[
 x\in P_j|K_{ij}=P_i|K_{ij}\subseteq P_i.
\]
Thus \(P|F_i=P_i\). If another \(R\ll_W F\) has these
restrictions, each \(x\in R\) has its carrier in some covering
\(F_i\), so \(x\in R|F_i=P_i\). Hence \(R\subseteq P\),
while every \(P_i=R|F_i\) is contained in \(R\). This proves
uniqueness. An empty cover has \(F=0\), whose only refinement and
unique gluing are both~0.

\medskip\noindent
\emph{Filtered unions in the full atlas.}
Let \((P_i)\) be an incidence-directed family of refinements of a
fixed \(F\). Its union is a downset, and every pair of its members
lies in a common later \(P_j\), so the union is a clique. In the
full atlas it is admitted and is the incidence supremum; it still
refines \(F\). For every subfigure \(H\subseteq F\), the
restriction formula gives
\[
 \Bigl(\bigcup_iP_i\Bigr)|H=\bigcup_i(P_i|H).
\]
Thus the filtered-union conclusion holds without an additional local
supremum or eventual-stationarity assumption. In particular it holds
under the hypotheses of At~11~bis and At~Fil. If an empty index family
is allowed, its union is the admitted empty figure. This completes
all the asserted full-atlas consequences.
\end{proof}

\section{Scope controls}

\paragraph{Empty magazines.}
For \(M=\varnothing\), all elementary relations are empty and both
presentations satisfy their axioms. The attached atlas consists of the
single empty figure. Its bounded joins, restrictions and gluings have
the values asserted in the theorem; no nonempty-stratum convention is
needed.

\paragraph{A Boolean case.}
For any set \(M\), take both primitive orders to be equality and
\(x\delta y\) to mean \(x\ne y\). Internal refinement and the
reconstructed refinement are both equality. Every pair of elementary
objects is compatible, the full atelier is \(\mathcal P(M)\), and
its refinement order is inclusion. Whole disjointness is ordinary
set disjointness and gluing is union. This includes infinite \(M\).

\paragraph{The theorem does not impose nonempty lieu shadows.}
Take \(M=\mathbb Z\), incidence equality, ordinary integer order
as refinement, and empty primitive disjointness. The only possible
carrier in a principal incidence past is its sole element, so internal
refinement is the integer order. Primitive heredity and the two-strata
clause are vacuous, and all strong magazine axioms hold. There is no
refinement-minimal integer, so there are no lieux. L3 holds with its
universal, possibly empty, domains.

\paragraph{Admission of infinite unions.}
The proof of finite gluing uses exactly finite compatible-union closure.
Its arbitrary and filtered versions use the full family of clique
downsets. The restricted-atlas example in
Counterexample~\ref{filtered-atlas:independence} shows that the finite
closure assumptions alone do not supply those additional admitted
unions. The distinction concerns admission of figures, while the two
strong elementary relational presentations remain equivalent.
\endgroup
\space
\chapter{Local reconstruction from lieux}
\label{chap:local-equivalence}

\begingroup
\section*{Abstract}
A local strong magazine reconstructs primitive internal disjointness
from the graph on its lieux and their open shadows. We prove that,
with a chosen atlas and the prime incidence convention, this gives
exactly the atelier presentation with At~1--7, L1, L2, L3 and
CL(spac). The proof recovers the original compatibility and admitted
figures in both directions. For the earlier presentation by incidence
and refinement, the exact reconstruction criterion is transitivity of
internal refinement; transitivity with a lieu as first argument already
suffices. For the later presentation with internal refinement primitive,
nonempty open shadows and the all-pairs orthogonality clause give the
strong local theory. All statements include infinite and empty
magazines.

\noindent\textit{Methods: least carriers, open-shadow decompositions,
prime incidence representation and reconstruction of relations.}

The theorem is \cite[Theorem~A.7]{AteliersSetAtlases2026}, at its complete scope.
The primary local-magazine discussion distinguishes open shadows from
ordinary shadows and proposes reconstruction from the lieu relation
\cite[cote~156-8, scans~15--16]{GrothCote156-8}.
The later primed and divisible presentations are on scans~30--32 of the same source. We keep their exact relational hypotheses
separate throughout.

\section{Local data and the chosen atlas}

Use the strong magazine of
Definition~\ref{magatelier:magazine}: two partial orders
\(\leq\subseteq\ll\), principal least carriers \(c_y(x)\),
symmetric irreflexive primitive internal disjointness \(\delta\),
heredity under internal refinement, and the strong two-strata clause
\begin{equation}
 a,b\leq t,\quad a\ne b\quad\Longrightarrow\quad a\delta b.
 \label{local-equivalence:strong-past}
\end{equation}
Write \(x\rho y\) when \(x\ll y\) and \(c_y(x)=y\).
Let \(L\) be the set of refinement-minimal elementary objects, and put
\begin{equation}
 D(x)=\{a\in M:a\leq x\},\qquad
 U_x=\{p\in L:p\rho x\}.
 \label{local-equivalence:open-shadow}
\end{equation}
For a figure \(F\), its ordinary lieu shadow is
\begin{equation}
 \ell(F)=\{p\in L:p\ll F\}.
 \label{local-equivalence:closed-shadow}
\end{equation}
In the downset realization, \(p\ll F\) means that \(p\ll x\)
for some \(x\in F\). Grothendieck calls the lieux the
refinement-minimal objects and identifies the open shadow with
\(p\rho x\) \cite[cote~156-8, scan~15]{GrothCote156-8}.

Compatibility of elementary objects is the exclusive-past condition
\begin{equation}
 x\bowtie_M y
 \quad\Longleftrightarrow\quad
 \forall a\in D(x)\setminus D(y),\ 
 \forall b\in D(y)\setminus D(x),\quad a\delta b.
 \label{local-equivalence:compatibility}
\end{equation}
A chosen atlas \(W\) consists of compatibility clique downsets. It
contains \(0\) and all \(D(x)\), is closed under subfigures, and
admits the union of any finite family compatible in the full
clique-downset family. It may be a proper subatlas. The incidence order
on \(W\) is inclusion, and refinement is stratumwise. Arbitrary
\emph{bounded} unions are admitted: their union is a subfigure of an
admitted incidence upper bound. This is the chosen-atlas convention
of Theorem~\ref{relational:strong-equivalence}.

On an atelier, whole disjointness \(F\parallel G\) means that
\(F,G\) have an incidence upper bound and \(F\cap G=0\).
The prime incidence convention is bounded complete join-primality of
every nonzero elementary stratum. The core At~1--7 has bounded joins,
stratum generation, compatibility and refinement detected on strata,
least carriers, compatible refinement implying incidence, and internal
transitivity, in the fixed chronological numbering used here.
The corresponding prime representation was established in
Theorem~\ref{magatelier:comparison}.

The local atelier clauses have the following exact meanings. For
\(x,y\in M\), set \(K=D(x)\cap D(y)\), or the corresponding
incidence intersection before applying the representation.
\begin{align}
 \mathrm{L1}:\quad &U_x\ne\varnothing;
 \label{local-equivalence:L1}\\
 \mathrm{L2}:\quad &x\parallel y
 \quad\Longleftrightarrow\quad
 \forall p\in\ell(x),\ q\in\ell(y):p\parallel q;
 \label{local-equivalence:L2}\\
 \mathrm{L3}:\quad &x\bowtie y,\ x\ne y
 \quad\Longrightarrow\quad
 \forall p\in U_x,\ q\in U_y:p\parallel q.
 \label{local-equivalence:L3}
\end{align}
Finally, CL(spac) is
\begin{equation}
 \begin{gathered}
 \forall p\in\ell(x)\setminus\ell(K),\ 
 q\in\ell(y)\setminus\ell(K):p\parallel q
 \\
 \Longrightarrow\quad x\bowtie y.
 \end{gathered}
 \label{local-equivalence:CLspac}
\end{equation}
Neither compatibility of the parents nor an elementary-intersection
condition is assumed in this implication. These are the typed clauses of \cite[Definition~A.4]{AteliersSetAtlases2026}.

\section{The complete local equivalence}

\begin{theorem}[Local equivalence and the two reconstruction criteria]
\label{local-equivalence:complete}
The following statements hold for arbitrary sets of elementary objects.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In a strong magazine, the local reconstruction law
\begin{equation}
 x\delta y
 \quad\Longleftrightarrow\quad
 \forall p\in U_x,\ q\in U_y:p\delta q
 \label{local-equivalence:Loc}
\end{equation}
implies \(U_x\ne\varnothing\) for every \(x\).
Strong magazines satisfying \eqref{local-equivalence:Loc}, together
with their chosen atlases, are equivalent to prime ateliers satisfying
At~1--7, L1, L2, L3 and CL(spac). The inverse definition is
\begin{equation}
 x\delta y
 \quad\Longleftrightarrow\quad
 \forall p\in U_x,\ q\in U_y:p\parallel q,
 \label{local-equivalence:inverse-delta}
\end{equation}
where the right-hand relation is whole disjointness in the atelier.
The equivalence is by the principal-figure and deployment maps and
commutes with structure isomorphisms.

\item Start instead with two partial orders \(\leq\subseteq\ll\),
the principal least-carrier axiom, nonempty \(U_x\), and a symmetric
irreflexive graph \(R\) on the refinement-minimal objects. Assume
\begin{equation}
 \begin{gathered}
 a,b\leq t,\quad a\ne b
 \\
 \Longrightarrow\quad
 \forall p\in U_a,\ q\in U_b:pRq.
 \end{gathered}
 \label{local-equivalence:Div4}
\end{equation}
Defining \(x\delta y\) by universal \(R\)-orthogonality of
\(U_x\) and \(U_y\) produces a strong magazine if and only if
the carrier-defined \(\rho\) is transitive. It suffices to require
\begin{equation}
 p\in L,\quad p\rho x,\quad x\rho y
 \quad\Longrightarrow\quad p\rho y.
 \label{local-equivalence:lieu-transitivity}
\end{equation}
Under the stated hypotheses this restricted condition forces full
transitivity.

\item In the later presentation, let \(\leq,\rho\) be partial
orders with unique factorization and exchange:
\begin{equation}
 \begin{gathered}
 \#\{a:x\rho a\leq y\}\leq1,
 \\
 u\leq x\rho y\quad\Longrightarrow\quad
 \exists v\leq y\ (u\rho v).
 \end{gathered}
 \label{local-equivalence:primed-core}
\end{equation}
Let \(L\) consist of objects minimal for both orders and give it a
symmetric irreflexive graph \(R\). Put \(U_x=\{p\in L:p\rho x\}\).
Relative to these core hypotheses, the exact conditions for the
strong local reconstruction are nonempty \(U_x\) and the all-pairs
condition \eqref{local-equivalence:Div4}. With them, the formulas
\begin{equation}
 \begin{aligned}
 x\ll y&\quad\Longleftrightarrow\quad
          \exists a\ (x\rho a\leq y),\\
 x\delta y&\quad\Longleftrightarrow\quad
          \forall p\in U_x,\ q\in U_y:pRq
 \end{aligned}
 \label{local-equivalence:primed-reconstruction}
\end{equation}
give a strong magazine satisfying \eqref{local-equivalence:Loc}.
The internal relation and the lieux recovered from \(\ll\) are the
original \(\rho\) and \(L\). Thus the comparable-only version
of the later div~3 is replaced by the all-pairs clause for this
strong reconstruction.
\end{enumerate}
No finite-height, finite-deployment, spatial-injectivity or choice
hypothesis is added. The empty magazine and its atlas \(\{0\}\)
are included.
\end{theorem}
\sourcecredit{Grothendieck supplies the predicates and source question, \citet[cote~156-8, scans~15--16 and 30--32]{GrothCote156-8}; the exact local magazine/atelier equivalence is \cite[Theorem~A.7]{AteliersSetAtlases2026}.}

\noindent\textit{Source.} \cite[Theorem~A.7]{AteliersSetAtlases2026}.

\begin{proof}\label{proof:local-equivalence:complete}
\leavevmode\par
\paragraph{Carrier decompositions of ordinary and exclusive shadows.}
The two order/carrier axioms already give the following facts.
If \(a=c_y(x)\), then \(x\rho a\): candidates below \(a\)
are candidates below \(y\), and their least one is \(a\).
If \(p\rho a\leq x\), then \(c_x(p)=a\), since that carrier
lies below the candidate \(a\), and no smaller candidate exists in
\(D(a)\). Therefore
\begin{equation}
 \ell(x)=\coprod_{a\leq x}U_a,
 \qquad
 \ell(F)=\bigcup_{a\in F}U_a.
 \label{local-equivalence:shadow-decomposition}
\end{equation}
The first union is disjoint because each point has a unique carrier
in \(D(x)\). The second formula holds for every figure: a point
refining one of its strata has a carrier below that stratum, hence
another stratum of the figure. A lieu has singleton incidence past
and \(U_p=\{p\}\).

For \(K=D(x)\cap D(y)\), the more precise identity is
\begin{equation}
 \ell(x)\setminus\ell(K)
 =\coprod_{\substack{a\leq x\\a\not\leq y}}U_a.
 \label{local-equivalence:exclusive-decomposition}
\end{equation}
Indeed, if \(p\rho a\leq x\), then \(p\in\ell(K)\) if and
only if \(a\leq y\). The backward implication uses \(a\in K\).
For the forward implication, take \(z\in K\) with \(p\ll z\).
The least-carrier property of \(a=c_x(p)\) gives
\(a\leq z\leq y\). The same identity holds with \(x,y\)
exchanged. This is an identity of ordinary shadows with the common
figure removed; it does not replace them by \(U_x,U_y\).

\paragraph{From a local magazine to the atelier laws.}
Assume \eqref{local-equivalence:Loc}. If \(U_x\) were empty,
the right side for \((x,x)\) would be vacuously true, giving
\(x\delta x\), contrary to irreflexivity. This proves L1.
The chosen-atlas construction supplies the prime core At~1--7 by
Theorem~\ref{relational:strong-equivalence}.
On lieux,
\begin{equation}
 p\delta q\quad\Longleftrightarrow\quad p\parallel q.
 \label{local-equivalence:point-relation}
\end{equation}
For distinct lieux the exclusive-past compatibility test is just
\(p\delta q\), because their principal figures are singletons.
The chosen atlas admits their union when they are compatible. For
equal lieux both sides of the displayed equivalence are false.

For arbitrary admitted figures,
\begin{equation}
 F\parallel G
 \quad\Longleftrightarrow\quad
 \forall a\in F,\ b\in G:a\delta b.
 \label{local-equivalence:whole-relation}
\end{equation}
In the forward direction, cross-pairs are distinct compatible strata.
For incomparable objects this gives \(\delta\) directly from
\eqref{local-equivalence:compatibility}; for comparable distinct
objects it follows from the strong two-strata clause. Conversely,
the universal cross condition excludes overlap by irreflexivity and
makes \(F\cup G\) a clique downset. Finite compatible-union
closure admits this union. Thus \(F,G\) are wholly disjoint.
Combining \eqref{local-equivalence:whole-relation},
\eqref{local-equivalence:Loc},
\eqref{local-equivalence:shadow-decomposition} and
\eqref{local-equivalence:point-relation} gives
\begin{equation}
 F\parallel G
 \quad\Longleftrightarrow\quad
 \forall p\in\ell(F),\ q\in\ell(G):p\parallel q.
 \label{local-equivalence:figure-L2}
\end{equation}
This proves L2, including its elementary formulation. It also covers
empty figures.

Distinct compatible elementary \(x,y\) are \(\delta\)-related
by the same argument. Equation~\eqref{local-equivalence:Loc} then
gives disjointness of all pairs in \(U_x\times U_y\), which is L3.
For CL(spac), assume its exterior-point antecedent. If
\(a\in D(x)\setminus D(y)\) and
\(b\in D(y)\setminus D(x)\), their open shadows lie in the
respective exclusive ordinary shadows by
\eqref{local-equivalence:exclusive-decomposition}.
Equations~\eqref{local-equivalence:point-relation} and
\eqref{local-equivalence:Loc} give \(a\delta b\).
Every pair in the exclusive-past compatibility test has this property,
so \(x\bowtie_M y\). This proves CL(spac) with no prior
compatibility assumption on \(x,y\).

\paragraph{Reconstructing a strong magazine from a prime atelier.}
Start with the listed prime atelier. Take its nonzero elementary
strata as \(M\), restrict the two orders, and use the existing least
carriers to define \(\rho\). At~7 makes this relation transitive.
On lieux let \(pRq\) mean the existing whole disjointness
\(p\parallel q\), and define \(\delta\) by
\eqref{local-equivalence:inverse-delta}.
It is symmetric. L1 makes it irreflexive: a point in \(U_x\)
cannot be disjoint from itself. If \(x'\rho x\), internal
transitivity gives \(U_{x'}\subseteq U_x\); the corresponding
inclusion holds for \(y'\rho y\). Thus \(\delta\) is hereditary
under internal refinement. If \(a,b\leq t\) are distinct, they
are compatible, and L3 gives every \(U_a\)-by-\(U_b\) pair
disjoint. Hence \(a\delta b\), proving the full strong two-strata
clause. The order and principal-carrier axioms are restrictions of
the prime core. We have constructed a strong magazine.

Because \(U_p=\{p\}\) for lieux, its \(\delta\) restricts to
exactly \(R\). Substituting this equality into
\eqref{local-equivalence:inverse-delta} proves
\eqref{local-equivalence:Loc} for the constructed magazine.

It remains to recover the original compatibility. If \(x\bowtie y\)
in the atelier, any objects in the two exclusive pasts are distinct
compatible strata of a common upper figure. L3 gives their
\(\delta\)-relation. Thus the magazine compatibility test holds.
Conversely suppose that test holds, and take
\[
 p\in\ell(x)\setminus\ell(K),\qquad
 q\in\ell(y)\setminus\ell(K).
\]
Their carriers \(a=c_x(p)\), \(b=c_y(q)\) belong to the respective
exclusive pasts by
\eqref{local-equivalence:exclusive-decomposition}.
Thus \(a\delta b\), so \(p\parallel q\) by the definition
of \(\delta\). CL(spac) now gives the original \(x\bowtie y\).
Elementary compatibility has been recovered exactly; At~3 recovers
arbitrary-figure compatibility.

\paragraph{The two inverse maps and the chosen family of figures.}
The prime representation identifies an atelier figure \(F\) with
its deployment \(D(F)=\{x\in M:x\leq F\}\). Its image is the
chosen atlas. To check its admission properties directly, let \(A\)
be a lower subset of \(D(F)\). The bounded join \(H=\bigvee A\)
exists, and complete bounded primality gives \(D(H)=A\): a stratum
below that join is below a member of \(A\), hence lies in \(A\).
If two image figures have a compatible clique union, recovered
elementary compatibility and At~3 give them an incidence upper bound.
Primality then gives \(D(F\vee G)=D(F)\cup D(G)\).
Thus the image admits every subfigure and every finite compatible
union, as well as all principal figures and \(0\).
The inverse map on that image is the incidence join of the strata,
and At~4 recovers refinement stratumwise. Starting with a
magazine, the map \(x\mapsto D(x)\) identifies its objects with
the elementary strata of its chosen atlas. Each principal figure is
completely prime, every admitted figure is the union of its principal
figures, and a nonzero completely irreducible figure must therefore
be one principal figure. These maps preserve the two orders.
Equation~\eqref{local-equivalence:Loc} and the recovered point relation
show that the original primitive \(\delta\) is returned unchanged.
Starting with an atelier, both orders, carriers, compatibility and the
chosen atlas have now been returned unchanged under the deployment
identification. The constructions commute with structure isomorphisms,
which proves the stated equivalence of groupoids. All the listed local
clauses are retained in the atelier class; no separate assertion that
they form a minimal axiom list is needed.

\paragraph{The earlier presentation: sufficiency and necessity.}
Under the data of (ii), define \(\delta\) by universal
\(R\)-orthogonality of open shadows. Symmetry is immediate; nonempty
\(U_x\) and irreflexivity of \(R\) make it irreflexive.
Condition~\eqref{local-equivalence:Div4} is precisely the strong
two-strata clause. If \(\rho\) is transitive,
\(x'\rho x\) implies \(U_{x'}\subseteq U_x\), giving the
remaining heredity axiom. This proves sufficiency.

For necessity, suppose the reconstructed magazine is strong and take
\(x\rho y\rho z\). Let \(a=c_z(x)\), so \(x\rho a\).
If \(a\ne z\), the strong two-strata clause gives \(a\delta z\).
Heredity under \(x\rho a\) and \(y\rho z\) gives
\(x\delta y\). A second use under \(x\rho x\) and
\(x\rho y\) gives \(x\delta x\), a contradiction. Thus
\(a=z\), which means \(x\rho z\). Reflexivity
\(x\rho x\) follows directly from order antisymmetry and the
carrier definition. This proves the claimed necessity without assuming
internal transitivity in advance.

\paragraph{Why transitivity from lieux already suffices.}
Condition~\eqref{local-equivalence:lieu-transitivity} gives the
open-shadow inclusions used to prove primitive heredity. The resulting
strong magazine therefore has full internal transitivity by the
preceding argument. There is also a direct proof. Take
\(x\rho y\rho z\), put \(a=c_z(x)\), and choose
\(p\in U_x\) using L1. The restricted condition gives
\(p\rho y\), then \(p\rho z\), and also \(p\rho a\).
If \(a\ne z\), apply \eqref{local-equivalence:Div4} to
\(a,z\leq z\). Since \(p\in U_a\cap U_z\), it gives
\(pRp\), a contradiction. Hence \(a=z\), proving full
transitivity. This uses one local choice of a point in a nonempty
set, with no simultaneous selection or choice principle.

\paragraph{The later primitive-internal presentation.}
We spell out the order reconstruction in (iii). Reflexivity of
\(\ll\) and incidence implying refinement follow from reflexivity
of \(\rho\). If
\(x\rho a\leq y\rho b\leq z\), exchange gives
\(a\rho c\leq b\); transitivity of \(\rho\) yields
\(x\rho c\leq z\), hence \(x\ll z\).
For antisymmetry, suppose \(x\rho a\leq y\) and
\(y\rho b\leq x\). Exchange gives
\(a\rho c\leq b\leq x\), so \(x\rho c\leq x\).
Both \(c\) and \(x\) factor \(x\ll x\), and uniqueness gives
\(c=x\). Thus \(a\rho x\) and \(x\rho a\); antisymmetry
of \(\rho\) gives \(a=x\), whence \(x\leq y\).
The symmetric argument gives \(y\leq x\), so \(x=y\).

The unique factor \(a\) of \(x\ll y\) is its incidence-least
carrier. If \(x\ll w\leq y\), choose a factor \(c\leq w\).
It also factors \(x\ll y\), so uniqueness gives \(c=a\) and
\(a\leq w\). The element \(a\) is itself a candidate. Hence
the carrier is exactly \(a\), and the recovered internal relation
is the original \(\rho\).
The \(\ll\)-minimal objects are exactly those minimal for both
original orders. One direction follows because both original orders
imply \(\ll\). Conversely, \(x\ll p\) factors as
\(x\rho a\leq p\); minimality for \(\leq\) gives \(a=p\),
and minimality for \(\rho\) gives \(x=p\). Thus the point set
used in the reconstruction is the correct one.

Nonempty \(U_x\) gives irreflexivity of the reconstructed
\(\delta\); its symmetry is immediate, and its heredity follows
from transitivity of the primitive \(\rho\).
Condition~\eqref{local-equivalence:Div4} gives the strong two-strata
clause. The reconstruction is therefore a strong magazine and satisfies
\eqref{local-equivalence:Loc}, because \(U_p=\{p\}\) on lieux.
Conversely, if this universal reconstruction is a strong magazine,
irreflexivity forces every \(U_x\) nonempty, and its strong
two-strata clause forces exactly
\eqref{local-equivalence:Div4}. These conditions are necessary and
sufficient relative to the other stated primed data.

Every argument applies to arbitrary sets. For \(M=\varnothing\),
the chosen atlas is \(\{0\}\), all objectwise local assertions
are vacuous, and both inverse constructions give that same atelier.
\end{proof}

\section*{Primary scope and proof comparison}

The primary definition of Mog~L2 on scan~16 is the converse
open-lieu implication; in a strong magazine its forward implication
already follows from primitive heredity. Thus its precise strong
form is \eqref{local-equivalence:Loc}. The nonempty-open-shadow
condition is explicitly named on scan~15. The statement about
reconstructing the earlier \((\leq,\ll)\) data on scan~16
is compared here through the exact transitivity criterion in (ii),
without replacing open shadows by ordinary shadows
\cite[cote~156-8, scans~15--16]{GrothCote156-8}.

The primed exchange and uniqueness conditions are the explicit clauses
on scan~31. The later div~3 on scan~32 tests comparable
pairs, whereas the strong construction requires all distinct pairs
under a common incidence top. Part (iii) states the repaired positive
mathematical clause explicitly
\cite[cote~156-8, scans~30--32]{GrothCote156-8}.
Scan~31 shows a separate glyph before the final comparable-pair relation; it cannot be read with certainty. The theorem uses the explicit all-pairs hypothesis, not that uncertain line.

The complete proof at lines 570--607 agrees with the derivation printed here, including both directions of compatibility recovery and the sufficiency of transitivity from lieux.   

The passages used are on physical pp.~30--32. The complete primary p.~16
had already been read in the immediately preceding task.  No computation is needed for
the arbitrary-set reconstruction and order arguments.

\endgroup
\space
\chapter{The missing internal-transitivity hypothesis}
\label{chap:missing-transitivity}

\begingroup
\section*{Abstract}
Two refinement steps can be internal while their composite has its
carrier in a proper incidence stratum. A five-object model exhibits
this phenomenon while retaining both partial orders, every least
carrier, nonempty open-lieu sets and the full local two-strata
separation condition. Universal reconstruction from the lieu graph
then gives a symmetric irreflexive primitive relation satisfying
strong Mag4, but its hereditary clause fails. We compute every carrier
and relation explicitly and identify the precise missing hypothesis
in the primary Proposition--Scholie.

\noindent\textit{Methods: finite partial orders, complete carrier tables,
and open-lieu reconstruction.}

\section{The local data and the counterexample}

For partial orders \(\leq\subseteq\ll\), suppose that every
nonempty principal carrier set has a least member
\[
 c_y(x)=\min\{a\leq y:x\ll a\}.
\]
Write \(x\rho y\) when \(x\ll y\) and \(c_y(x)=y\).
Let \(L\) be the \(\ll\)-minimal objects and
\(U_x=\{p\in L:p\rho x\}\). The local reconstruction data are
nonempty \(U_x\), a symmetric irreflexive relation \(R\) on \(L\),
and the all-pairs condition
\begin{equation}
 a,b\leq v,\quad a\ne b
 \quad\Longrightarrow\quad
 \forall p\in U_a,\ q\in U_b:pRq.
 \label{missing-transitivity:local-separation}
\end{equation}
The reconstructed primitive relation is
\begin{equation}
 x\delta y\quad\Longleftrightarrow\quad
 \forall p\in U_x,\ q\in U_y:pRq.
 \label{missing-transitivity:delta}
\end{equation}
Here \(R\) is the input relation on lieux, written \(\parallel\) by Grothendieck. No atelier or whole-figure disjointness relation
is assumed in order to define these data.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Counterexample~A.8]{AteliersSetAtlases2026}.

\begin{counterexample}[Local separation without internal transitivity]
\label{missing-transitivity:witness}
Let \(M=\{p,q,z,u,t\}\). Let incidence be the reflexive closure of
\(z<t\), and let refinement be the reflexive transitive closure of
\begin{equation}
 p\ll z,\qquad p\ll u,\qquad q\ll u,\qquad
 u\ll t,\qquad z\ll t.
 \label{missing-transitivity:generators}
\end{equation}
The two relations are partial orders with incidence contained in
refinement, and every principal least carrier exists. The lieux are
exactly \(p,q\). With \(R=\{(p,q),(q,p)\}\), the open-lieu sets
are
\begin{equation}
 U_p=U_z=\{p\},\qquad U_q=U_t=\{q\},\qquad U_u=\{p,q\}.
 \label{missing-transitivity:shadows}
\end{equation}
They are all nonempty, and the full local condition
\eqref{missing-transitivity:local-separation} holds.

Nevertheless \(p\rho u\rho t\) and \(p\not\rho t\).
The relation \(\delta\) defined by
\eqref{missing-transitivity:delta} is symmetric and irreflexive and
satisfies strong Mag4, but violates Mag3's hereditary clause:
\[
 p\delta t,\qquad p\rho p,\qquad u\rho t,
 \qquad p\not\delta u.
\]
Thus these local data do not by themselves reconstruct a strong
magazine.
\end{counterexample}
\sourcecredit{Grothendieck supplies the predicates and source question, \citet[cote~156-8, scans~16--17]{GrothCote156-8}; the exact missing-transitivity finite witness is \cite[Counterexample~A.8]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:missing-transitivity:witness}
The strict refinement pairs are exactly
\[
 (p,z),(p,u),(p,t),(q,u),(q,t),(z,t),(u,t).
\]
Assign rank~0 to \(p,q\), rank~1 to \(z,u\), and rank~2 to \(t\).
Every strict generating edge raises rank, so the reflexive transitive
closure is antisymmetric and hence a partial order. Incidence is
plainly a partial order and is contained in refinement.

The principal incidence pasts are singletons except for
\(\Delta t=\{z,t\}\). For a target different from \(t\), its
only incidence stratum is therefore its carrier whenever the source
refines that target. For target \(t\), both \(z,t\) are carrier
candidates for sources \(p,z\), with least candidate \(z\).
For sources \(q,u,t\), the sole candidate is \(t\). This gives
the complete table:
\begin{equation}
 \begin{array}{c|ccccc}
 c_y(x)&y=p&y=q&y=z&y=u&y=t\\\hline
 x=p&p&\text{--}&z&u&z\\
 x=q&\text{--}&q&\text{--}&u&t\\
 x=z&\text{--}&\text{--}&z&\text{--}&z\\
 x=u&\text{--}&\text{--}&\text{--}&u&t\\
 x=t&\text{--}&\text{--}&\text{--}&\text{--}&t
 \end{array}
 \label{missing-transitivity:carriers}
\end{equation}
A dash means \(x\not\ll y\), so there is no carrier to define.
Every one of the twelve refinement pairs has its least carrier in
this table. Thus the two-order and least-carrier clauses hold in their
entire domains.

The internal relation consists of the five identity pairs and exactly
\begin{equation}
 (p,z),(p,u),(q,u),(q,t),(u,t).
 \label{missing-transitivity:internal-pairs}
\end{equation}
The only refinement-minimal objects are \(p,q\): they have no
strict predecessors; \(z\) has predecessor \(p\), \(u\) has
predecessors \(p,q\), and \(t\) has strict predecessors as well.
Reading their internal pairs in
\eqref{missing-transitivity:internal-pairs} gives precisely the five
sets in \eqref{missing-transitivity:shadows}. They are nonempty.
The relation \(R\) is symmetric and irreflexive, and in fact is
inequality on the two lieux.

To check the full local two-strata clause, a singleton incidence past
has no distinct pair. In \(\Delta t=\{z,t\}\), the only ordered
distinct pairs are \((z,t)\) and \((t,z)\). Their open-lieu sets
are \(\{p\}\) and \(\{q\}\), and both orientations belong to
\(R\). This verifies every instance of
\eqref{missing-transitivity:local-separation}, including pairs which
contain the top stratum itself.

The internal pairs give \(p\rho u\) and \(u\rho t\), while
\(c_t(p)=z<t\) gives \(p\not\rho t\). Thus internal
transitivity fails. Although \(p\) refines \(t\) through \(u\),
it also refines the proper incidence stratum \(z\) of \(t\), so
its carrier at \(t\) is \(z\).

Since \(R\) is inequality, universal \(R\)-orthogonality of two
nonempty shadows is exactly their disjointness. Consequently the
complete reconstructed relation is
\begin{equation}
 \delta=
 \bigl(\{p,z\}\times\{q,t\}\bigr)
 \ \cup\
 \bigl(\{q,t\}\times\{p,z\}\bigr).
 \label{missing-transitivity:delta-pairs}
\end{equation}
These are eight ordered pairs. The relation is symmetric and
irreflexive, restricts to the prescribed \(R\) on the lieux, and
satisfies strong Mag4: its only required distinct common-past pair
is \(z,t\), and this pair occurs in \(\delta\).

However \(U_p\cap U_t=\varnothing\), while
\(U_p\cap U_u=\{p\}\). Thus \(p\delta t\) and
\(p\not\delta u\). Together with \(p\rho p\) and
\(u\rho t\), this contradicts the exact hereditary implication
\[
 x\delta y,\quad x'\rho x,\quad y'\rho y
 \quad\Longrightarrow\quad x'\delta y'
\]
at \((x,y,x',y')=(p,t,p,u)\). All the other asserted local and
strong past clauses have been verified separately; the two failures are
internal transitivity and primitive heredity.
\end{proof}

\section{The primary assertion and its exact repair}
\label{missing-transitivity:source}

The Proposition--Scholie on scan~16 of cote~156-8, his p.~7, starts from the two orders and their principal least carriers,
nonempty open-lieu sets, a symmetric irreflexive relation on lieux,
and the full all-pairs div4 condition. It proposes to define primitive
disjointness by universal open-lieu orthogonality and asserts that
Mag3 and Mag4 then follow. The margin explicitly supplies the nonempty
shadow requirement for irreflexivity
\cite[cote~156-8, scan~16, Proposition--Scholie and its concluding
verification; continuation at the top of p.~17]{GrothCote156-8}.

Counterexample~\ref{missing-transitivity:witness} satisfies that
nonempty proviso and every listed input. It also satisfies the claimed
symmetry, irreflexivity and Mag4 conclusions. Its explicit
\(p\delta t\), \(u\rho t\), \(p\not\delta u\) calculation
refutes the assertion that the hereditary part of Mag3 is automatic.
This is the precise primary-source finding. The counterexample
itself is proved, and the corrected local-equivalence theorem remains
valid.

The exact repair, with the full local separation clause retained, is
Theorem~\ref{local-equivalence:complete}\textup{(ii)}. Require
internal transitivity, or equivalently under those hypotheses its
lieu-first form
\[
 p\in L,\quad p\rho x,\quad x\rho y
 \quad\Longrightarrow\quad p\rho y.
\]
This condition gives \(U_{x'}\subseteq U_x\) whenever
\(x'\rho x\). Passing to subsets in both universal quantifiers
of \eqref{missing-transitivity:delta} proves primitive heredity.
Conversely, once the locally reconstructed relation is a strong
magazine, Theorem~\ref{relational:strong-equivalence} derives full
internal transitivity from its axioms. Thus the added condition is
necessary and sufficient in the stated local-data domain.

In the witness, the failed inclusion is visible without any further
construction: \(u\rho t\) but
\(U_u=\{p,q\}\nsubseteq\{q\}=U_t\). The point \(p\) is exactly
the witness to the missing lieu-first implication. The source finding
is attached to scan~16's automatic-heredity assertion; page~17
supplies its continuation and context.

\paragraph{Source and certificate scope.}
Their manuscript page numbers are~7--8; their printed
PDF footers are~15--16. The passage is on cote~156-8, scan~16, continued on scan~17.

A program confirms six incidence pairs, twelve refinement
pairs, ten internal pairs and the eight reconstructed primitive
pairs. The complete proof above is supplied by the displayed
relations and carrier table.

\begin{correction}[The automatic-heredity assertion in the Proposition--Scholie]
\label{corr:the-automatic-heredity-assertion-in-the-proposition-scholie}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-8, scans~16--17 (his pp.~7--8), the Proposition--Scholie \cite[cote~156-8, scans~16--17]{GrothCote156-8}.
}

\findingfield{What the source states}{
The Mog~1--2 least-carrier data, nonempty \(U_X\), a symmetric irreflexive point relation, and full all-pairs div~4 are asserted to make the universally reconstructed primitive relation satisfy Mag~3 and Mag~4 immediately. The failed component is automatic Mag~3 heredity.
}

\findingfield{Kind}{
False automatic-heredity assertion; exact missing internal-transitivity condition.
}

\findingfield{Evidence}{
The Proposition--Scholie on scan~16 of cote~156-8,
his p.~7, proposes to reconstruct a magazine from two partial
orders with principal least carriers, nonempty open-lieu sets, a
symmetric irreflexive relation on lieux, and the full local two-strata
separation condition. Its verification asserts that the universally
reconstructed primitive relation satisfies Mag3 and Mag4. The margin
explicitly supplies nonemptiness of the open-lieu sets for
irreflexivity. The precise false assertion is that Mag3's hereditary
clause follows automatically from those inputs
\cite[cote~156-8, scan~16, Proposition--Scholie and concluding verification;
continuation on p.~17]{GrothCote156-8}.

Counterexample~\ref{missing-transitivity:witness} verifies the five-object witness in full. On \(M=\{p,q,z,u,t\}\), incidence is
generated by \(z<t\), and refinement is generated by
\[
 p\ll z,\qquad p\ll u,\qquad q\ll u,\qquad
 u\ll t,\qquad z\ll t.
\]
The two relations are partial orders, every least carrier exists,
the lieux are \(p,q\), and the open-lieu sets are
\[
 U_p=U_z=\{p\},\qquad U_q=U_t=\{q\},\qquad U_u=\{p,q\}.
\]
With inequality as the relation on the two lieux, all those sets are
nonempty and the full all-pairs local separation clause holds. Its
only distinct common-past pair is \(z,t\), whose open-lieu sets are
disjoint. The reconstructed primitive relation is symmetric,
irreflexive and satisfies strong Mag4. Nevertheless
\[
 p\rho u\rho t,\quad p\not\rho t,
 \qquad
 p\delta t,\quad p\rho p,\quad u\rho t,
 \quad p\not\delta u.
\]
Thus internal transitivity and primitive heredity fail despite the
source's explicit nonempty-shadow proviso. The complete proof includes
all twelve least-carrier entries and the exact six incidence, twelve
refinement, ten internal and eight primitive pairs.

The finding concerns the primary automatic-heredity assertion; it does not concern the separate pre-ensembliste proposition on the following page.
}

\findingfield{Repair}{
The exact repair is to require internal transitivity, equivalently
in this local-data setting the implication
\[
 p\in L,\quad p\rho x,\quad x\rho y
 \quad\Longrightarrow\quad p\rho y.
\]
It makes open-lieu sets monotone along internal refinement, so the
universal definition of primitive disjointness becomes hereditary.
Theorem~\ref{local-equivalence:complete}\textup{(ii)} proves this
condition necessary and sufficient with the full local separation
clause retained. In the witness, \(u\rho t\) but
\(U_u=\{p,q\}\nsubseteq\{q\}=U_t\), displaying the exact
failed implication.
}

\end{correction}
\sourcecredit{\citet[cote~156-8, scans~16--17]{GrothCote156-8}.}

\endgroup
\space
\chapter{Why comparable pairs do not suffice}
\label{chap:weak-primed}

\begingroup
\section*{Abstract}
We verify three finite structures satisfying the written weakened
primed or divisible clauses but failing the strong two-strata axiom.
The positive comparable-pair version already permits a principal
incidence past which is not a figure. A possible negative reading of
its uncertain source mark also fails to recover the strong axiom,
although that second example retains its principal figures. The later
divisible list has the same obstruction even when every open-lieu
shadow is a singleton and primitive disjointness satisfies the full
point-recovery law. Complete factor, carrier and figure calculations
keep these three conclusions distinct.

\noindent\textit{Methods: finite relational countermodels, exclusive
incidence pasts, least carriers and point-recovery predicates.}

The primary sequence first retains the full Mag~4 requirement, then
replaces it in its final displayed list by a condition on strict
comparable pairs; the following divisible list has a comparable-pair
condition as well
\cite[cote~156-8, scans~30--32 (his pp.~21--23)]{GrothCote156-8}.
The three witnesses are also \cite[Counterexample~A.9]{AteliersSetAtlases2026}; we give a complete direct proof.
The corrected strong equivalence of
Theorem~\ref{relational:strong-equivalence} retains the full two-strata
condition and is unaffected.

\section{The complete weakened hypotheses}
Let \(D(x)=\{u:u\leq x\}\). The final primed list on scan~31, his p.~22, requires
two partial orders \(\leq,\rho\), a symmetric irreflexive relation
\(\delta\), and the following clauses
\cite[cote~156-8, scan~31, Mag~1'--4']{GrothCote156-8}:
\[
 \#\{u:x\rho u\leq y\}\leq1,
 \qquad
 x'\leq x\rho y\Longrightarrow
       \exists y'\leq y\;(x'\rho y'),
\]
\[
 x\delta y,\quad x'\rho x,\quad y'\rho y
       \Longrightarrow x'\delta y'.
\]
The final positive comparable-pair reading is
\(x<y\Rightarrow x\delta y\). The alternative reading is
\(x<y\Rightarrow\neg(x\delta y)\). Neither is the strong clause
\[
 u,v\leq w,\ u\ne v\Longrightarrow u\delta v.
 \tag{S4}
\]
We do not replace the exact final clause by~(S4).

The reconstructed ordinary refinement is
\[
 x\ll y\Longleftrightarrow\exists u\;(x\rho u\leq y).
 \tag{R}
\]
Compatibility is exactly~(B.MC):
\[
 x\bowtie y\Longleftrightarrow
 \forall u\in D(x)\setminus D(y)\ 
 \forall v\in D(y)\setminus D(x),\ u\delta v.
 \tag{C}
\]
A figure is an incidence downset which is a clique for~(C); the
candidate principal deployment of \(w\) is \(D(w)\). A pair of
comparable elements is compatible under~(C), since one of the two
exclusive pasts is empty. This fact does not imply that every principal
past is a clique: it may contain incomparable elements.

The later divisible list on scan~32 (his p.~23, defines)
\(L\) as the simultaneous minima for \(\leq\) and \(\rho\),
gives a symmetric irreflexive graph \(\parallel_L\) on \(L\),
retains the same uniqueness and exchange clauses, and tests only
\[
 x<y,\quad p\in U_x,\quad q\in U_y
       \Longrightarrow p\parallel_L q,
 \qquad U_x=\{p\in L:p\rho x\}.
 \tag{D3}
\]
The primitive relation recovered from these data is
\[
 x\delta y\Longleftrightarrow
     \forall p\in U_x\ \forall q\in U_y,          p\parallel_L q.
 \tag{D}
\]
The explicit strict-divisibility condition Mag L2 on scan~16
is the implication from the right side of (D) to its left side
\cite[cote~156-8, scans~16--17 and~32]{GrothCote156-8}. We verify~(D) itself, hence this condition, and additionally
\(U_x\ne\varnothing\) for every \(x\). The latter is not printed
as a separate hypothesis in the short later list on scan~32, but the witness
satisfies it. The earlier formulation on scan~16 has the full two-strata
condition on these open lieux; it is stronger than~(D3) and is precisely
what our third witness fails. Calling the later data a divisible list
does not make them a strong magazine by definition: the claim being
tested is whether those written formulas recover that structure.

\section{Three complete countermodels}

\begin{counterexample}[The weakened primed and divisible lists]
\label{weak-primed:three-lists}
The following finite structures have the stated properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let \(M=\{y,z,t\}\), with strict incidence \(y<t,z<t\),
identity internal order \(\rho\), and primitive disjointness consisting
of the unordered edges \(yt,zt\). All clauses of the positive weak
primed list hold. The strong clause (S4) fails, and the principal past
\(D(t)=\{y,z,t\}\) is not a figure under~(C).
\item Let \(M=\{a,t\}\), with \(a<t\), identity internal order
and empty primitive disjointness. All clauses of the conditionally
negative weak primed list hold. The strong clause (S4) fails. In this example
every principal incidence past is nevertheless a figure.
\item Let \(M=\{a,b,c,t\}\), with strict incidence \(a<t,b<t\)
and the sole strict internal comparison \(c\rho t\). The simultaneous
minima are \(L=\{a,b,c\}\); put the graph edges \(ac,bc\) on
\(L\). All clauses of the later divisible list hold, every open-lieu
set is a singleton, and the recovered relation satisfies the explicit
Mag L2 point-recovery condition on all pairs. It has exactly the
unordered edges \(ac,bc,at,bt\), and also satisfies internal
heredity. The strong clause (S4) fails at \(a,b\leq t\), and
\(D(t)=\{a,b,t\}\) is not a figure.
\end{enumerate}
In each case the reconstructed ordinary refinement is a partial order
containing incidence; all its principal least carriers exist and
recover exactly the given internal order. Thus neither factorization
nor this carrier recovery compensates for the weakened final clause.
The negative reading is conditional on the unresolved original mark;
no resolution of that mark is needed for either counterexample.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-8, scans~16--17 and 30--32]{GrothCote156-8}; the formulation is that of \cite[Counterexample~A.9]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:weak-primed:three-lists}
\leavevmode\par
\paragraph{The positive weak clause.}
Take \(M=\{y,z,t\}\), incidence identities and \(y<t,z<t\),
\(\rho\) the identity relation, and
\[
 \delta=\{(y,t),(t,y),(z,t),(t,z)\}.
\]
Incidence is a partial order: its only strict arrows end at \(t\),
so there is no nontrivial transitivity requirement beyond the given
arrows and no strict cycle. Identity \(\rho\) is a partial order.
For any \(x,v\), a factor \(x\rho u\leq v\) forces \(u=x\).
It exists exactly when \(x\leq v\), and is unique. For exchange,
\(x'\leq x\rho v\) implies \(x=v\); choose \(v'=x'\).
Then \(v'\leq v\) and \(x'\rho v'\). Thus every exchange
instance holds, including identities and the two strict incidence
instances. Symmetry and irreflexivity follow from the displayed four
ordered pairs. Internal heredity under identity \(\rho\) leaves
each pair unchanged, so holds for all instances.

The only strict comparable pairs are \((y,t),(z,t)\); both belong
to \(\delta\). The weak positive clause therefore holds in full.
Formula~(R) reconstructs exactly incidence, since the factor must be
\(x\). The least carrier of \(x\ll v\) in \(D(v)\) is \(x\),
and its derived internal relation is exactly the original identity.
Even these ordinary-refinement/carrier checks do not repair~(S4).
Indeed \(y,z\leq t\), \(y\ne z\), but \(y\not\delta z\).

The principal pasts are
\[
 D(y)=\{y\},\qquad D(z)=\{z\},\qquad D(t)=\{y,z,t\}.
\]
The exclusive pasts for \((y,z)\) are \(\{y\}\) and
\(\{z\}\), so~(C) would require the missing pair \(y\delta z\).
Thus \(y\not\bowtie z\) and \(D(t)\) is not a figure.
For completeness the incidence downsets are
\(\varnothing,\{y\},\{z\},\{y,z\},\{y,z,t\}\);
only the first three are figures. This directly verifies the stated
failure without relying on a converse strong-magazine theorem.

\paragraph{The conditional negative reading.}
Take \(M=\{a,t\}\), \(a<t\), identity \(\rho\), and
\(\delta=\varnothing\). Incidence and internal refinement are
partial orders. The factorization and exchange proofs with identity
\(\rho\) are exactly the general calculations in the preceding
paragraph: factors are forced to equal their source, and exchange uses
\(y'=x'\). Empty \(\delta\) is symmetric, irreflexive and
hereditary. The only strict comparable pair is \((a,t)\), on which
\(\neg(a\delta t)\) is true. Hence the complete negatively read
primed list is satisfied.

Again~(R) is incidence and has all least carriers, with internal
relation identity. But \(a,t\leq t\) are distinct and not
\(\delta\)-related, so~(S4) fails. This disproves equivalence with
the strong unprimed presentation under the alternative mark reading.
We do not claim its principal past is not a figure: the incidence
pasts are nested, so every pair is compatible by~(C), and
\(\varnothing,\{a\},\{a,t\}\) are all figures. The source's
second witness asserts failure of strong Mag4, which is exactly what
has been shown. The first witness also fails principal deployment; that failure is not claimed for this one.

\paragraph{The later divisible list and all its factors.}
Let \(M=\{a,b,c,t\}\). Incidence consists of identities and
\(a<t,b<t\). Internal refinement consists of identities and
\(c\rho t\). Both relations are partial orders, because their
strict arrows have no outgoing continuation and no cycle.
The simultaneous minima for both orders are exactly
\[
 L=\{a,b,c\}.
\]
The point graph has exactly the unordered edges \(ac,bc\), so it
is symmetric and irreflexive. Its lack of an \(ab\) edge is part
of the stipulated datum, not a missing figure-compatibility check.

We enumerate every nonempty factor set
\(C(x,v)=\{u:x\rho u\leq v\}\):
\[
\begin{array}{c|c|c}
 x&v&C(x,v)\\\hline
 a&a&\{a\}\\
 a&t&\{a\}\\
 b&b&\{b\}\\
 b&t&\{b\}\\
 c&c&\{c\}\\
 c&t&\{t\}\\
 t&t&\{t\}
\end{array}
\]
All other factor sets are empty. In particular when \(x=c,v=t\),
\(c\) is not an alternative factor because \(c\nleq t\).
Every factor is consequently unique. For exchange at an identity
\(x\rho x\), choose \(y'=x'\) for every \(x'\leq x\).
For the sole nonidentity \(c\rho t\), the only \(x'\leq c\)
is \(c\); choose \(y'=t\), since \(t\leq t\) and
\(c\rho t\). These exhaust the exchange quantifiers.

Formula~(R) is the three-legged fork with strict relations
\[
 a\ll t,\quad b\ll t,\quad c\ll t.
\]
It is a partial order and contains incidence. Its minima are again
\(a,b,c\). All least carriers exist. For the only nonidentity
refinements they are
\(c_t(a)=a,c_t(b)=b,c_t(c)=t\); identity carriers are their own
objects. Thus the original \(\rho\) is recovered exactly.

The complete open-lieu table is
\[
 U_a=\{a\},\quad U_b=\{b\},\quad U_c=\{c\},\quad U_t=\{c\}.
 \tag{U}
\]
Every set is nonempty, and each lieu is also a minimal ordinary
refinement by the preceding explicit order calculation. Hence the
nonemptiness/density requirement is satisfied on every object, not
only on the two objects involved in the failure.

\paragraph{Point recovery, divisibility and the principal past.}
Using~(D) with~(U) and the given graph gives the symmetric relation
with exactly the unordered edges
\[
 ac,\quad bc,\quad at,\quad bt.
 \tag{E}
\]
There is no \(ab\), no \(ct\), and no loop: the last two claims
follow from the absence of the graph loop at \(c\). This proves
symmetry and irreflexivity of the recovered primitive relation as
well as its exact agreement with every edge asserted in the target.
The equality~(D) holds for every ordered object pair, so the explicit
Mag L2 divisibility implication holds on its entire domain.

Internal heredity also holds, even though it is not an additional
primitive-graph clause on physical p.~32. If \(x'\rho x\), transitivity of
\(\rho\) implies \(U_{x'}\subseteq U_x\). Restricting the two
universal point domains in~(D) therefore preserves disjointness.
In this model the only strict case is \(c\rho t\), where both
open sets equal \(\{c\}\), and~(E) gives the same conclusion
directly. Thus the model meets the inherited internal-heredity law,
not just the short list's visible clauses.

The only strict incidence comparisons are \(a<t,b<t\).
For the first, (D3) is the required graph edge \(a\parallel_L c\);
for the second it is \(b\parallel_L c\). Both are present, so
all of the later comparable div3 clause holds. However \(a,b\leq t\)
are distinct and \(a\not\delta b\). Equivalently, the earlier
full two-strata open-lieu clause on physical p.~16 would require the absent
\(a\parallel_L b\). The weakened list plus nonempty open sets
and explicit divisibility does not entail strong Mag4.

Finally
\[
 D(a)=\{a\},\quad D(b)=\{b\},\quad D(c)=\{c\},\quad
 D(t)=\{a,b,t\}.
\]
For \((a,b)\), condition~(C) requires exactly the missing \(ab\)
edge. Thus the proposed principal deployment \(D(t)\) is not a
figure. The compatible unordered distinct pairs are exactly
\(ac,bc,at,bt\): the pair \(c,t\) fails because its exclusive
pasts contain the non-disjoint pair \(c,t\). The complete figures
are
\[
 \varnothing,\{a\},\{b\},\{c\},\{a,c\},\{b,c\}.
\]
Any downset containing \(t\) contains both \(a,b\) and fails
compatibility. Any leaf-only downset is a figure exactly when it
avoids containing both \(a,b\). This completes the figure assertion
at every possible downset, while keeping graph disjointness,
primitive disjointness and figure compatibility distinct.

\end{proof}

\section{The precise source comparison}
\label{weak-primed:primary-comparison}

scan~30 explicitly says to retain Mag~4 and repeats that
requirement in its primed summary. scan~31 ends instead with
a condition whose antecedent is a strict incidence comparison. The
possible negation-like mark in that final line remains uncertain.
On the positive reading the three-object fork satisfies every printed
weak hypothesis and violates the strong two-strata conclusion. On
the conditional negative reading the two-object chain supplies the
corresponding complete witness. We do not pronounce the mark resolved
or claim a failure of the full two-strata requirement explicitly
retained on p.~30
\cite[cote~156-8, scan~30, retention of Mag~4; p.~31, final Mag~4']{GrothCote156-8}.

The later Mag div~3 on p.~32 similarly tests only strict comparable
objects. Its reference to Mag~2' supplies factor uniqueness and
exchange; it does not supply the missing two-strata condition. The
four-object example satisfies that entire list, plus nonempty open
shadows and the explicit divisibility law. The older point formulation
on p.~16 requires separation for every distinct pair below a common
incidence top, which is exactly the missing demand in this example
\cite[cote~156-8, scan~16, Mag div~4; p.~32, Mag div~1--3]{GrothCote156-8}.

A precise repair is to retain~(S4), or in the point-based divisible
presentation to require
\[
 u,v\leq w,\quad u\ne v,\quad p\in U_u,\quad q\in U_v
 \quad\Longrightarrow\quad p\parallel_L q.
\]
Together with point recovery this is exactly~(S4). The third witness
fails it at \(u=a,v=b,w=t,p=a,q=b\), despite satisfying every
comparable-pair test. The complete corrected strong equivalence is
Theorem~\ref{relational:strong-equivalence}. The source finding is the
insufficiency of the final weakened lists; the correctly quantified
strong and local reconstruction results survive.

\paragraph{Verification and finite control.}
The exact original target occupies lines 647--676. There is no separate
following proof environment: only blank lines precede the next formal
statement at~678. Its three mathematical witness assertions agree with
the full proof above. We distinguish its third block's L1 and principal
figure tests from the fully displayed point-recovery and simultaneous
minimum verification above.

A focused definition-based program evaluates all quantified domains in
these three specified models, reconstructs the ordinary refinement and
carriers, and enumerates every downset and figure. Its 57 expected checks pass. It records expected
failures of~(S4) separately from the satisfied hypotheses and retains
the second example's valid principal figures.
The three original model blocks produce figure counts 3, 3, 6 in the three respective models. The comparison uses physical pp.~16--17 and~30--32 (manuscript pp.~21--23). The doubtful final mark on p.~31 remains unresolved.

\begin{correction}[Comparable pairs do not replace the two-strata clause]
\label{corr:comparable-pairs-do-not-replace-the-two-strata-clause}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-8, scans~30--32 (his pp.~21--23) \cite[cote~156-8, scans~30--32]{GrothCote156-8}.
}

\findingfield{What the source states}{
Final primed list replaces the full distinct-two-strata-below-one-top requirement by a strict-comparable-pair clause, with a doubtful possible-negation mark. The later strictly-divisible list tests only strict comparable objects through open lieux while retaining factorization/exchange. Those written weakened formulas are proposed as the reformulated strong systems.
}

\findingfield{Kind}{
Insufficient final weakened axiom lists; two conditional readings of the unresolved sign explicitly separated.
}

\findingfield{Evidence}{
scan~30 of cote~156-8 explicitly retains full Mag~4 in the
primed reformulation. The final displayed Mag~4' on scan~31
instead has only a strict-comparison antecedent. Its doubtful possible
negation mark remains unresolved. The following Mag div~3 on scan~32 likewise tests only strict comparable objects through their
open lieux
\cite[cote~156-8, scans~30--32 (his pp.~21--23)]{GrothCote156-8}. Counterexample~\ref{weak-primed:three-lists} gives three witnesses, with every factorization, exchange, heredity, carrier, point and figure clause checked; they are also \cite[Counterexample~A.9]{AteliersSetAtlases2026}.

For the positive reading take the incidence fork \(y<t,z<t\),
identity internal refinement and primitive disjointness with only the
unordered edges \(yt,zt\). Both orders, factor uniqueness, exchange,
symmetry, irreflexivity and internal heredity hold; every strict
comparable pair is primitively disjoint. But \(y,z\leq t\) are
distinct and not disjoint. Their singleton exclusive pasts violate
compatibility, so \(\{y,z,t\}\) is not a figure. For the conditional
negative reading take \(a<t\), identity internal refinement and
empty primitive disjointness. It satisfies the complete negatively
read list and violates strong Mag~4 at \(a,t\leq t\). Its principal
pasts are figures: nested pasts make every pair compatible. The second
witness is a failure of the strong axiom; the first witness's additional
principal-figure failure is not transferred to it.

For the later divisible list take incidence \(a<t,b<t\), internal
refinement \(c\rho t\), and identities. The simultaneous minima
are \(a,b,c\), with point-graph edges \(ac,bc\). All seven nonempty
factor sets are singletons and every exchange instance holds. The
open-lieu sets are
\[
 U_a=\{a\},\quad U_b=\{b\},\quad U_c=\{c\},\quad U_t=\{c\}.
\]
They are all nonempty. The full point-recovery law gives precisely the
primitive edges \(ac,bc,at,bt\), and hence satisfies the explicit
Mag L2 divisibility condition on every pair. Internal heredity holds
as well. The two strict incidence comparisons test only the existing
point edges \(ac,bc\), while the distinct strata \(a,b\leq t\)
require the absent edge \(ab\) for strong Mag~4. Thus the principal
past \(\{a,b,t\}\) is not a figure. Nonempty open shadows and
explicit divisibility do not repair the missing two-strata clause.
}

\findingfield{Repair}{
The repair is the full condition that every distinct pair below a
common incidence top is primitively disjoint. In the point presentation
it requires every open lieu of one of those strata to be disjoint from
every open lieu of the other, as in the earlier full Mag div~4 on
scan~16 \cite[cote~156-8, scan~16, Mag div~4]{GrothCote156-8}.
Theorem~\ref{relational:strong-equivalence} proves the corrected strong
equivalence. The full requirement retained on page~30 and the correctly
quantified local point-reconstruction results survive. This finding
concerns the final weakened lists under the stated readings and makes
no new decision about the uncertain mark or unrelated At~5(a).
}

\end{correction}
\sourcecredit{\citet[cote~156-8, scans~30--32]{GrothCote156-8}.}

\endgroup
\space
\chapter{Gluing without local separation}
\label{chap:gluing-without-l3}

\begingroup
\section*{Abstract}
A four-figure prime atelier satisfies the full carrier core, L1, L2,
CL(spac), support witnesses and hereditary whole disjointness D0.
Every matching family of local refinements glues uniquely over every
incidence cover, including arbitrary index sets. Nevertheless L3 and
both relative compatibility C and relative disjointness D fail.
We give the complete carrier and shadow calculations and prove indexed gluing directly. The separation occurs
at a comparable pair of elementary strata.

\noindent\textit{Methods: finite ordered structures, least carriers,
matching restrictions and exhaustive finite enumeration.}

The counterexample is also \cite[Counterexample~A.11]{AteliersSetAtlases2026}.

\section{The exact gluing and relative conditions}

Use the prime At~1--7 carrier core with the fixed meanings in
Chapter~\ref{chap:abstract-calculus}. For \(P\ll F\) and
\(H\leq F\), the induced subfigure is
\[
 P|H=\{z\in P:\exists a\in H, z\ll a\}.
\]
Whole disjointness means compatibility with empty incidence intersection.
L1, L2 and CL(spac) have the exact open-shadow and ordinary-shadow
meanings in Chapter~\ref{chap:local-equivalence}. At~supp is the
full support-witness implication in
Chapter~\ref{chap:zorn-extensions}.

For compatible parents \(F,G\), put \(K=F\cap G\). The relative
conditions, quantified over all \(P\ll F\) and \(R\ll G\), are
\begin{align*}
 \mathrm C &: P|K\bowtie R|K\Longrightarrow P\bowtie R,\\
 \mathrm D &: P|K\parallel R|K\Longrightarrow P\parallel R.
\end{align*}
The hereditary special case is
\[
 \mathrm D_0:\quad
 F\parallel G,\quad P\ll F,\quad R\ll G
 \quad\Longrightarrow\quad P\parallel R.
\]
These are the typed clauses of \cite[Definition~A.4]{AteliersSetAtlases2026}.

For gluing, let \(F=\bigvee_{i\in I}F_i\) be an incidence cover.
Local refinements \(P_i\ll F_i\) are \emph{matching} if
\begin{equation}
 P_i|(F_i\cap F_j)=P_j|(F_i\cap F_j)
 \qquad(i,j\in I).
 \label{gluing-without-l3:matching}
\end{equation}
A gluing is \(P\ll F\) with \(P|F_i=P_i\) for every \(i\).
At~11 asks for its existence; uniqueness follows from the covering
restriction calculus and is checked directly below. In the primary
formulation on scan~68, the local data are indexed by the
strata of \(F\) and agree on incidence restrictions. The surrounding
cover calculation is on scans~67--68
\cite[cote~156-6]{GrothCote156-6}. We prove the arbitrary-cover version for this
model directly, including its empty and repeated-index cases.

\section{A complete four-figure countermodel}

\begin{counterexample}[Unique gluing without L3 or relative C/D]
\label{gluing-without-l3:counterexample}
Let \(M=\{x,y,q\}\). Incidence has the sole strict comparison
\(x<y\), refinement has the strict comparisons
\(x\ll y\) and \(q\ll y\), and elementary compatibility is
equality together with the symmetric pair \(x,y\).
The incidence downsets that are compatibility cliques are exactly
\[
 0=\varnothing,\qquad X=\{x\},\qquad Q=\{q\},\qquad Y=\{x,y\}.
\]
With inclusion incidence and stratumwise refinement they form a prime
atelier satisfying At~1--7, L1, L2, CL(spac), At~supp and D0.
Every matching local refinement family over any incidence cover has
exactly one gluing. The index set may be arbitrary, and covering
members may repeat.

The model fails L3, C and D. For C and D one may take parents
\(X\leq Y\), refinements \(X\ll X\) and \(Q\ll Y\), and
common figure \(K=X\):
\[
 X|K=X,\qquad Q|K=0,
\]
while \(X,Q\) are incompatible and not disjoint.
For L3 use the distinct compatible strata \(x,y\), with
\(U_x=\{x\}\), \(U_y=\{q\}\), whose lieux are not disjoint.

With covers represented by sets of distinct subfigures, allowing zero
members and the empty cover of zero, there are exactly ten covers and
34 local refinement assignments. Exactly 26 assignments satisfy the
matching condition, and each has a unique gluing.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~65--68 and 72--74]{GrothCote156-6}; the formulation is that of \cite[Counterexample~A.11]{AteliersSetAtlases2026}.}

\noindent\textit{Source.} \cite[Counterexample~A.11]{AteliersSetAtlases2026}. The implications it disproves
are that gluing or D0 supplies the missing relative or open-stratum
separation laws.

\begin{proof}\label{proof:gluing-without-l3:counterexample}
\leavevmode\par
\paragraph{The model from its stated relations}
Let the elementary set be \(M=\{x,y,q\}\). The incidence relation
has the sole strict comparison \(x<y\). The refinement order has
strict comparisons \(x\ll y\) and \(q\ll y\). Elementary
compatibility is equality together with the symmetric pair \(x,y\).
A figure is a downward-closed compatibility clique. Hence the complete
figure set is
\[
 \mathscr F=\{0,X,Q,Y\},\qquad
 X=\{x\},\quad Q=\{q\},\quad Y=\{x,y\}.
\]
To verify exhaustion: a set containing \(y\) must contain \(x\),
and no clique can contain \(q\) and either \(x\) or \(y\).
The incidence order has \(0\) below all figures and the sole further strict
comparison \(X<Y\). Stratumwise refinement has \(0\) below all figures,
with the further strict comparisons \(X\ll Y\) and \(Q\ll Y\).
Thus the refinement poset is the four-element diamond. It is not the
incidence poset.

All nonzero figures are elementary. Every bounded incidence family
lies in one of the finite chains \(\{0,X,Y\}\) or \(\{0,Q\}\).
Its join exists, including the empty join \(0\), and a nonempty family has
its largest value as its join. This remains true for an arbitrary
indexed family, since its set of distinct values is finite. Thus every
nonzero elementary figure is completely join-prime for bounded joins,
and each figure is generated by its elementary strata. Compatibility
is detected by those strata: the only nontrivial compatible nonzero
pair is \(X,Y\); pairs involving \(Q\) and a different nonzero
figure fail already on elementary strata. The empty stratum test gives
compatibility with \(0\). This verifies At~1--3 and the full prime convention.
The displayed refinement diamond is exactly the stratumwise relation,
which verifies At~4 at the fixed elementary/figure domains.

\paragraph{Every carrier and the internal relation}
The complete nonempty elementary-carrier table is
\[
\begin{array}{c|c|c}
\text{refining elementary object}&\text{target figure}&\text{carrier}\\
 x&X&x\\
 x&Y&x\\
 q&Q&q\\
 q&Y&y\\
 y&Y&y
\end{array}
\]
There are no elementary refinements of \(0\) and no other cases. Each
listed carrier is the least candidate. For \(q\ll Y\), \(y\)
is the only candidate; for \(x\ll Y\), the candidates \(x,y\)
have least element \(x\). This verifies the least-carrier clause
for all elementary refinements of arbitrary figures.
The only compatible refinements are incidences: the new refinement
\(Q\ll Y\) is incompatible. Thus the compatible-refinement clause
holds even on the full figure domain. The elementary internal relation
is the diagonal together with \(q\rho y\), hence is transitive.
This verifies the remaining At~5--7 clauses in the fixed chronological
carrier convention, without invoking strong magazine disjointness.

The lieux are \(x,q\), and
\[
 U_x=\{x\},\qquad U_q=\{q\},\qquad U_y=\{q\}.
\]
The ordinary shadows are
\(\ell(0)=\varnothing\), \(\ell(X)=\{x\}\),
\(\ell(Q)=\{q\}\), \(\ell(Y)=\{x,q\}\).
Thus L1 holds.

\paragraph{Disjointness, L2, CL(spac), support witnesses and D0}
No two nonempty figures are wholly disjoint. A compatible pair in the
nonzero chain has nonempty intersection; equal \(Q\)'s also do;
all other nonzero pairs are incompatible. Therefore
\[
 F\parallel G\quad\Longleftrightarrow\quad F=0\text{ or }G=0.
                                                               \tag{G1}
\]
In particular the graph of whole disjointness on the lieux is empty.
Every nonzero figure has nonempty ordinary shadow. The universal
lieu-pair condition for L2 is therefore false for two nonzero figures
and true when one is \(0\). It agrees exactly with (G1). This proves the
full figure version of L2, not merely a selected elementary check.

For CL(spac), the only incompatible elementary pairs up to symmetry
are \(x,q\) and \(y,q\). Their common incidence figure is \(0\),
and both exclusive ordinary shadows are nonempty. The empty lieu graph
makes CL(spac)'s antecedent false for each. Every other elementary pair
is compatible. Hence its implication holds for all pairs. The same
argument also verifies the optional full-figure version.

For a nonzero figure \(F\), its cosupport is \(\{0\}\), while
\(0^\perp=\mathscr F\). Suppose \(P\ll F\) has a separating
figure disjoint from \(P\) but not from \(F\). The only possibility
is \(P=0\), \(F\ne0\). The figure \(F\) itself is then such a
witness and refines \(F\). Thus At~supp holds with its full
existential quantifier, for all refinements. If \(F\parallel G\),
one parent is \(0\); its only refinement is \(0\), so any refinements are again
disjoint. This proves D0 without assuming the relative D law.

\paragraph{Arbitrary indexed gluing, including every degenerate case}
Use the fixed matching version of At~11. For an incidence cover
\(F=\bigvee_{i\in I}F_i\), prescribe refinements \(P_i\ll F_i\)
with equal restrictions on each overlap. A gluing is \(P\ll F\)
with \(P|F_i=P_i\) for every \(i\). Restrictions are
\[
 P|H=\{z\in P:\exists a\in H, z\ll a\}.
\]
For every nonzero \(F\), every incidence cover contains \(F\)
itself as some \(F_j\): all these figures are completely prime,
and the complete incidence past is a finite chain with largest \(F\).
For that index, matching gives
\[
 P_i=P_i|F_i=P_j|F_i
\]
because \(F_i\cap F_j=F_i\). Therefore \(P=P_j\) is a gluing.
It is unique, since any gluing restricts to itself on \(F_j=F\).
This proves existence and uniqueness for every matching assignment;
compatibility of the \(P_i\)'s follows as well because all are
incident to \(P_j\). The proof does not first assume pairwise
compatibility in order to obtain existence.
If \(F=0\), every \(F_i=P_i=0\), and the unique gluing is \(0\),
including the empty indexed cover. Repeated parent figures cause no
exception: matching on their full common parent forces identical local
refinements. An infinite index set also causes no exception: it has
only finitely many distinct parent values, and the same top-member
argument applies directly. No finite-dimensional or choice assumption
is used in reducing these indexed cases.

For the promised finite exhaustive certificate, adopt the exact
convention that a cover is a \emph{set of distinct subfigures}, including
\(0\) when present, and include the empty cover of \(0\). In the following
table, assignments range over every local refinement choice before
checking matching:
\[
\begin{array}{c|r|r|r}
\text{parent}&\text{covers}&\text{all assignments}&\text{matching assignments}\\
0&2&2&2\\
X&2&4&4\\
Q&2&4&4\\
Y&4&24&16\\\hline
\text{total}&10&34&26
\end{array}
\]
For \(Y\), the four covers are \(\{Y\}\), \(\{0,Y\}\),
\(\{X,Y\}\), \(\{0,X,Y\}\). They have respectively
\(4,4,8,8\) assignments. In the last two, the \(X\)-entry must
be the restriction of the \(Y\)-entry, giving four matching choices
in each. The two covers in each other row differ only by including \(0\),
with the empty cover allowed for the zero parent. Each of
the 26 matching assignments has exactly one gluing; the other 8 do not
satisfy the premise and are not counterexamples. If zero is excluded as
a covering member, the corresponding counts are five covers, 17
assignments and 13 matching assignments. Allowing its optional presence
doubles those counts; the two conventions must be distinguished.

\paragraph{Exact failures of relative C, relative D and L3}
Take compatible parents \(X\leq Y\), with common figure \(K=X\).
Use \(P=X\ll X\) and \(R=Q\ll Y\). Then
\[
 P|K=X,\qquad R|K=0.
\]
Their restrictions are compatible and disjoint, whereas \(X,Q\)
are neither compatible nor disjoint. Hence both C and D fail on their
full typed domains. The elementary objects \(x,y\) are distinct and
compatible; their open shadows are \(\{x\}\) and \(\{q\}\),
whose two point figures are not disjoint. This is the L3 failure.
The failed C/D data do not contradict At~11: their overlap restrictions
are \emph{unequal}, so they are not matching gluing data. CL(spac)
likewise remains valid by its exact exterior-point antecedent above.

\end{proof}

\section{Certificate and source scope}

A separate definition-based control constructs all figures from
the elementary orders and compatibility relation. It checks every
bounded incidence family, primality, generation, stratum detection,
least-carrier instance, internal-transitivity instance and the listed
local/support laws. It enumerates every distinct cover and every local
refinement assignment before checking matching and counting gluings.
It also exhibits the fully typed failures of C, D and L3.

The count 26 is that of matching assignments, not of distinct covers:
the control finds ten covers, 34 assignments and 26 matching
assignments. It also confirms At~supp.

Finite enumeration is not used as a substitute for the indexed gluing
proof. Repetitions are constrained by equality on their whole common
parent, and each nonzero cover contains the parent itself. Those two
facts prove the arbitrary-index statement and explain the finite
reduction precisely.

The primary marginal discussion on scan~65 singles out the
comparable incidence case as crucial for At~10, the open-lieu
separation law. The failed pair \(x<y\) in this model is exactly
of that kind \cite[cote~156-6, scan~65 (his p.~64)]{GrothCote156-6}.
The model does not satisfy At~10/L3, so it does not bear on assertions whose standing assumptions include that condition.
The absolute CL(spac) implication and the relative C condition also
have different antecedents, as the explicit calculations show.
No primary-source error is asserted by this counterexample comparison.

  The proofs and finite
counts agree.

The comparison uses cote~156-6, scans~65--68 and 72--74.  The inherited source's complete formal
environment at lines 721--741 contains its arguments; no separate
following proof environment is attributed to it.

\endgroup
\space
\chapter{Residual coverage and admissibility}
\label{chap:preliminary-admissibility}

\begingroup
\section*{Abstract}
Nonempty residuals and coverage of binary intersections make the
residuals disjoint, but do not ensure that they cover the support of
an infinite family. A descending family of tails with one persistent
extra point satisfies both preliminary conditions and misses that
point in every residual. We verify the complete example and prove
the exact repair: together with binary-intersection coverage,
coverage by residuals is equivalent to the existence of a least
stratum at every support point. The finite and empty cases remain
valid, and Grothendieck's later text includes the missing condition and the descending-chain warning.

\noindent\textit{Methods: inclusion orders, minimal and least strata,
membership equivalence classes and arbitrary families of subsets.}

\section{The preliminary conditions and the point domain}

Let \(L\) be a set and \(\Phi\subseteq\mathcal P(L)\) a family
of subsets. There is one stratum for each member of this family;
no extra indexed copies are used. Define its support and residuals by
\begin{equation}
 S=|\Phi|=\bigcup_{A\in\Phi}A,
 \qquad
 A^\circ=A\setminus
 \bigcup_{\substack{B\in\Phi\\B\subsetneq A}}B.
 \label{preliminary-admissibility:residual}
\end{equation}
The two preliminary conditions are
\begin{equation}
 \begin{aligned}
 \textup{(R)}\quad& A^\circ\ne\varnothing
       &&(A\in\Phi),\\
 \textup{(I)}\quad& A\cap B
       =\bigcup_{\substack{C\in\Phi\\C\subseteq A\cap B}}C
       &&(A,B\in\Phi).
 \end{aligned}
 \label{preliminary-admissibility:preliminary}
\end{equation}
Condition \textup{(I)} is equivalent to the pointwise requirement
\begin{equation}
 x\in A\cap B
 \quad\Longrightarrow\quad
 \exists C\in\Phi\ (x\in C\subseteq A\cap B).
 \label{preliminary-admissibility:intersection}
\end{equation}
It allows an intersection to be covered by several strata; it does
not require the intersection itself to be a stratum.

For \(x\in S\), put \(\Phi_x=\{A\in\Phi:x\in A\}\).
The full admissibility definition used in
Chapter~\ref{chap:abstract-components} retains \textup{(R)} and
requires that every \(\Phi_x\) have a least member under inclusion.
Its point quantifier ranges over \(S\), which may be a proper
subset of \(L\). The proposed additional condition is
\begin{equation}
 \textup{(C)}\qquad
 S=\bigcup_{A\in\Phi}A^\circ.
 \label{preliminary-admissibility:coverage}
\end{equation}

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[\S A.2]{AteliersSetAtlases2026}. Grothendieck's later Proposition~1 already gives the corrected criterion
and explicitly discusses the infinite descending-chain obstruction
\cite[cote~156-5, scans~2--5, especially p.~4, first remark]{GrothCote156-5}. The following is a complete verification
of the assertion, with that provenance retained.

\begin{counterexample}[Preliminary admissibility without full coverage]
\label{preliminary-admissibility:complete}
For arbitrary families satisfying \textup{(R)} and \textup{(I)},
full admissibility is equivalent to \textup{(C)}. More generally,
without assuming \textup{(R)}, the existence of a least member in
every \(\Phi_x\), \(x\in S\), is equivalent to
\textup{(I)} together with \textup{(C)}.

The preliminary conditions alone do not suffice for infinite
families. Take \(\mathbb N=\{0,1,2,\ldots\}\), a point
\(\infty\notin\mathbb N\), and
\begin{equation}
 L=\mathbb N\cup\{\infty\},\qquad
 A_n=\{\infty\}\cup\{m\in\mathbb N:m\ge n\},
 \qquad \Phi=\{A_n:n\in\mathbb N\}.
 \label{preliminary-admissibility:witness}
\end{equation}
Then
\[
 A_n^\circ=\{n\},\qquad
 A_n\cap A_m=A_{\max(n,m)},\qquad
 |\Phi|=L.
\]
Thus \textup{(R)} and \textup{(I)} hold, but \(\infty\) lies
in no residual and has no least containing stratum.

Under \textup{(I)}, every nonempty residual is one class of the
membership equivalence relation
\begin{equation}
 x\sim y
 \quad\Longleftrightarrow\quad
 \forall B\in\Phi\ (x\in B\Longleftrightarrow y\in B)
 \qquad(x,y\in S).
 \label{preliminary-admissibility:classes}
\end{equation}
Under \textup{(R)} and \textup{(I)}, these residuals are all the
classes on \(S\) exactly when \textup{(C)} holds. In the example,
the class \(\{\infty\}\) is missing from the residual family.

For finite \(\Phi\), the preliminary conditions already imply
full admissibility. This remains true if every individual
\(\Phi_x\) is finite. The empty family is admissible on its
empty support.
\end{counterexample}
\sourcecredit{\citet[cote~156-5, scans~2--5, especially p.~4, first remark]{GrothCote156-5}.}

\begin{proof}
\label{proof:preliminary-admissibility:complete}
\leavevmode\par
\paragraph{Minimal strata become least under binary coverage.}
By definition, \(x\in A^\circ\) if and only if \(A\) is a
minimal member of \(\Phi_x\): it contains \(x\), and no proper
member of \(\Phi\) below it still contains \(x\).
Suppose \textup{(I)} holds and \(A\) is such a minimal member.
For any \(B\in\Phi_x\),
\eqref{preliminary-admissibility:intersection} supplies
\(C\in\Phi_x\) with \(C\subseteq A\cap B\).
Minimality forces \(C=A\), and hence \(A\subseteq B\).
Thus \(A\) is the least member of \(\Phi_x\).

If \textup{(C)} also holds, every \(x\in S\) belongs to some
residual and therefore has such a least member. Conversely, suppose
every \(\Phi_x\) has a least member \(A_x\). If
\(x\in A\cap B\), then \(A_x\subseteq A\cap B\), which
proves \textup{(I)}. Moreover \(x\in A_x^\circ\), since
membership in a proper stratum of \(A_x\) would contradict its
leastness. This proves \textup{(C)}. The equivalence holds without
\textup{(R)}; retaining \textup{(R)} gives exactly full
admissibility. No finiteness or choice principle is used.

\paragraph{What the residuals do partition.}
Under \textup{(I)}, two residuals containing the same point would
both determine its least stratum and so would be equal. Thus the
nonempty residuals are pairwise disjoint.

More precisely, let \(x\in A^\circ\). For any \(B\in\Phi\),
the least-stratum conclusion gives
\[
 x\in B\quad\Longleftrightarrow\quad A\subseteq B.
\]
All points in \(A^\circ\) have this same membership pattern,
so belong to the equivalence class of \(x\). Conversely, if
\(y\sim x\), then \(y\in A\). If a proper stratum of \(A\)
contained \(y\), it would contain \(x\) as well, contrary to
\(x\in A^\circ\). Hence \(y\in A^\circ\).
We have proved \([x]=A^\circ\). These classes account for all
of \(S\) exactly when the residuals cover \(S\).

In particular, under \textup{(R)} and \textup{(I)}, the formula
\begin{equation}
 A\ne B\quad\Longleftrightarrow\quad
 A^\circ\cap B^\circ=\varnothing
 \qquad(A,B\in\Phi)
 \label{preliminary-admissibility:disjointness}
\end{equation}
is true. Its reverse implication uses the nonemptiness of
\(A^\circ\) when \(A=B\). This formula does not by itself
assert that the residuals exhaust the support.

\paragraph{The complete infinite calculation.}
For the family in \eqref{preliminary-admissibility:witness},
\(A_k\subsetneq A_n\) holds exactly when \(k>n\).
The union of all those proper strata is \(A_{n+1}\), the largest
of them. Therefore
\[
 A_n^\circ=A_n\setminus A_{n+1}=\{n\}.
\]
Every residual is nonempty. Binary intersections are themselves
strata, since \(A_n\cap A_m=A_{\max(n,m)}\). Thus the
intersection condition holds even in a stronger form than required.
The first stratum \(A_0\) is all of \(L\), whereas
\[
 \bigcup_{n\in\mathbb N}A_n^\circ=\mathbb N\ne L.
\]
Every \(A_n\) contains \(\infty\) and has a strictly smaller
containing stratum \(A_{n+1}\). Consequently there is no minimal
or least stratum at \(\infty\). For an ordinary integer \(m\),
the containing strata are \(A_0,\ldots,A_m\), with least member
\(A_m\).

The membership classes can also be read exactly. An integer \(m\)
belongs to precisely the strata indexed by \(0,\ldots,m\),
while \(\infty\) belongs to every stratum. Distinct integers
have distinct membership patterns, and none has the pattern of
\(\infty\). Thus the classes are all \(\{m\}\) and the
additional \(\{\infty\}\). The former are the residuals; the
latter is not a residual.

\paragraph{Finite and empty families.}
If \(\Phi\) is finite, then each nonempty \(\Phi_x\) has a
minimal member. The binary-coverage argument makes it least and
places \(x\) in its residual. Hence \textup{(C)} follows.
The same proof uses only finiteness of each \(\Phi_x\), not
finiteness of the whole family. For the empty family, the support
is empty and every stated condition is vacuous. All claims follow.
\end{proof}

\section{Controls and the exact surviving scope}

Every finite truncation of the counterexample is fully admissible. For
\(\Phi_N=\{A_0,\ldots,A_N\}\), the residual of \(A_n\) is
\(\{n\}\) when \(n<N\), while the residual of the last
stratum is all of \(A_N\). These residuals cover \(L\), and
\(A_N\) is the least stratum containing \(\infty\).
This calculation includes \(N=0\). The residuals change when
the family is enlarged. These truncations are families of subsets;
they are not asserted to be incidence subfigures under the later
downward-closed-subfamily convention.

Infinite descending chains can also be fully admissible. On
\(\mathbb N\), put \(T_n=\{m\in\mathbb N:m\ge n\}\).
Then \(T_n^\circ=\{n\}\), binary intersections are
\(T_{\max(n,m)}\), and the residuals cover the entire support.
Every integer \(m\) has least stratum \(T_m\). The obstruction
in the counterexample is the extra point which survives in every
tail and has no minimal containing stratum.

The nonempty-residual condition remains a separate requirement.
For example, the family
\(\{\{0\},\{1\},\{0,1\}\}\) has least strata at both
points and its residuals cover its support, but the residual of
\(\{0,1\}\) is empty. It is not fully admissible under
\textup{(R)}. Similarly, a family containing the empty set as a
stratum fails \textup{(R)}. Unused points of the ambient set cause
no defect: all pointwise conditions range over \(S\).

\section{The primary Corollaire and the later correction}
\label{preliminary-admissibility:source}

Cont~2 on scan~27 of cote~156-4 gives the preliminary
nonemptiness and binary-intersection clauses. Its following
Corollaire asserts that \(A\mapsto A^\circ\) identifies the
stratum family with all classes of an equivalence relation on its
full support. The page then presents the pairwise-disjointness
biconditional as an equivalent formulation
\cite[cote~156-4, scan~27 (his p.~26, Cont~2 and Corollaire)]{GrothCote156-4}.

The partition assertion does not follow for arbitrary infinite
families. Counterexample~\ref{preliminary-admissibility:complete}
satisfies both preliminary clauses, and even the displayed
biconditional \eqref{preliminary-admissibility:disjointness}, while
missing \(\infty\) from every proposed class. Pairwise
disjointness and nonemptiness survive; full-support coverage does
not. This is the exact source finding. It does not declare a
definition false, nor claim that the tail family satisfies every
other axiom of a contr\'ee.

The later text already supplies the correction. Proposition~1 of
cote~156-5 includes both binary-intersection coverage and coverage
by residuals among its equivalent formulations. Its first remark
states that the minimal-stratum condition is automatic for finite
families and explicitly warns that a descending chain with nonempty
intersection can satisfy the intersection clause while failing
residual coverage. The later definition calls the corrected
equivalent conditions \emph{pr\'eadmissibility}; admissibility then
adds nonemptiness of each residual
\cite[cote~156-5, scans~2--5: p.~2, conditions \(2\alpha\),
\(2\beta\) and \(3\gamma\); p.~4, first remark and final
definition; p.~5, first line]{GrothCote156-5}.
The present witness realizes that human-described obstruction.
The corrected arbitrary-family criterion and the finite-family
consequence remain valid. Here ``preliminary'' refers to Cont~2's
earlier pair of conditions; the later technical term already
includes residual coverage.

\paragraph{Exact comparison scope.}
The older assertion is in the \texttt{156-4\_scan027.tex}, lines~14--25; its input clauses and
pointwise intersection gloss are at lines~2--12. Scan~27 was read in full. The surrounding pages~26
and~28 place no finite-family restriction on this local consequence.
The correction uses the pointwise reading of the intersection condition.

The support domain is explicit in the coverage equations
on page~2 and in the surjection from an arbitrary \(S\subseteq L\)
on page~5. On page~2 the first point quantifier ranges over \(L\) and the second over \(\Phi\); the explicit support formulas fix
the domain used here.  The exact scan-file
locators supply the source comparison. No finite program is needed
or credited for the infinite-family proof.

\begin{correction}[The preliminary Cont 2 partition consequence]
\label{corr:the-preliminary-cont-2-partition-consequence}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-4, scan~27 (his p.~26), Cont~2 and its Corollaire; compared with his later treatment in cote~156-5 \cite[cote~156-4, scan~27]{GrothCote156-4}\cite[cote~156-5, scans~2--4]{GrothCote156-5}.
}

\findingfield{What the source states}{
Nonempty residuals \(X^\circ\) and binary-intersection coverage are asserted to make \(X\mapsto X^\circ\) identify a figure \(F\) with all equivalence classes on its support \(|F|\). Pairwise disjointness is presented as an equivalent formulation. Exhaustion of the full support is the failed component for arbitrary infinite families.
}

\findingfield{Kind}{
False full-support partition consequence; missing residual-coverage condition explicitly repaired in later human text.
}

\findingfield{Evidence}{
Cont~2 on scan~27 of cote~156-4 requires each stratum's
residual to be nonempty and each binary intersection to be covered
by strata contained in that intersection. The following Corollaire
asserts that the residual map identifies the stratum family with all
classes of an equivalence relation on its full support
\cite[cote~156-4, scan~27 (his p.~26, Cont~2 and Corollaire)]{GrothCote156-4}. This full-support partition consequence is false
for unrestricted infinite families. The displayed pairwise-disjointness
biconditional on the same page remains valid under the stated inputs.

For \(L=\mathbb N\cup\{\infty\}\), with
\(\mathbb N=\{0,1,2,\ldots\}\), let
\[
 A_n=\{\infty\}\cup\{m\in\mathbb N:m\ge n\},
 \qquad \Phi=\{A_n:n\in\mathbb N\}.
\]
The proper strata below \(A_n\) have union \(A_{n+1}\), so
\(A_n^\circ=\{n\}\). Every residual is nonempty, and
\(A_n\cap A_m=A_{\max(n,m)}\) is itself a stratum.
Thus both preliminary clauses hold, even with binary intersections
closed inside the family. Nevertheless the support is all of \(L\)
and the residual union is only \(\mathbb N\). The point
\(\infty\) belongs to no residual and has no least containing
stratum, since \(A_{n+1}\subsetneq A_n\) contains it for every
\(n\). In the membership equivalence relation, its class
\(\{\infty\}\) is the class omitted by the residual family.
}

\findingfield{Repair}{
Counterexample~\ref{preliminary-admissibility:complete} proves the
complete witness and the exact arbitrary-family repair. For
\(S=\bigcup\Phi\), binary-intersection coverage together with
\[
 S=\bigcup_{A\in\Phi}A^\circ
\]
is equivalent to a least containing stratum at every \(x\in S\).
Indeed a point in a residual has a minimal stratum; applying binary
coverage to it and any other containing stratum makes that minimal
stratum least. Conversely, a least containing stratum puts the
point in its residual and supplies the stratum required in each
binary intersection. Retaining nonempty residuals gives full
admissibility. Empty families are included, and the point domain is
the support rather than unused ambient points.

The preliminary pair suffices for finite families, since every
nonempty finite family of containing strata has a minimal member.
Each finite truncation \(\{A_0,\ldots,A_N\}\) of the witness is
fully admissible: its last residual is \(A_N\), which contains
\(\infty\). The infinite family of ordinary tails on
\(\mathbb N\), without the added point, is also fully admissible.
Thus the missing issue is existence of a minimal stratum at every
support point, not infinite size alone. Nonemptiness and pairwise
disjointness of the existing residuals survive; no claim that this
family satisfies every contr\'ee axiom is made.

The author's later Proposition~1 explicitly adds residual coverage
and proves the corrected equivalence. Its first remark also describes
the descending-chain obstruction when the intersection is nonempty
\cite[cote~156-5, scans~2--5, especially p.~2, condition \(2\beta\),
and p.~4, first remark]{GrothCote156-5}. The later technical
term \emph{pr\'eadmissible} already includes this coverage condition;
admissibility additionally requires all residuals to be nonempty.
The earlier preliminary pair and this later definition are kept
distinct. The counterexample realizes the author's stated general obstruction. The finding concerns the older claimed partition consequence; it does not treat a definition itself as false.
}

\findingfield{Earlier notice}{
Grothendieck's later Proposition~1 adds residual coverage and proves the corrected equivalence; his following remark discusses the descending-chain issue \cite[cote~156-5, scans~2--4]{GrothCote156-5}.
}

\end{correction}
\sourcecredit{\citet[cote~156-4, scan~27]{GrothCote156-4}; \citet[cote~156-5, scans~2--4]{GrothCote156-5}.}

\endgroup
\space
\chapter{Spatial deployments and divisibility}
\label{chap:spatial-separations}

\begingroup
\section*{Abstract}
We verify both directions of a separation between spatiality and
divisibility. A strong local magazine can satisfy every extension
existence condition considered here while two distinct objects have
the same ordered spatial deployment. Conversely, a two-object
incidence chain has fully typed, distinct spatial deployments and
recovers its internal order from all permitted carriers, but its top
object has no open lieu. The proof calculates every support and every
source--target carrier domain. It retains the distinction between the
order transported from incidence and inclusion between supports.

\noindent\textit{Methods: orthogonality polarities, ordered labeled
deployments, finite carrier enumeration and point-recovery laws.}

The spatial target and its injectivity requirement come from the
primary account
\cite[cote~156-9, scans~47--50 (his pp.~43--46)]{GrothCote156-9}.
The two witnesses are also \cite[Counterexample~A.28]{AteliersSetAtlases2026}; we prove that counterexample in full. Its first direction uses the
already established full extension package of
Counterexample~\ref{extension-objects:full-model}; the spatial
calculation is given below.

\section{The complete typed spatial conditions}
Let \(M\) have incidence \(\leq\) and a symmetric irreflexive
primitive orthogonality relation \(\delta\). For \(S\subseteq M\),
write
\[
 S^\perp=\{u\in M:\forall s\in S,\ u\delta s\},
 \qquad \operatorname{cl}(S)=S^{\perp\perp},
 \qquad \Sigma=\{S\subseteq M:\operatorname{cl}(S)=S\}.
\]
A support is a member of \(\Sigma\). Supports are ordered by
inclusion, and two supports \(A,B\) are orthogonal when
\(A\subseteq B^\perp\), equivalently \(B\subseteq A^\perp\).
The zero support is \(\operatorname{cl}(\varnothing)\), which will
be \(\varnothing\) in both examples. Put
\[
 P_x=\{u\in M:u\leq x\},\qquad
 \lambda_x=\operatorname{cl}\{x\}.
\]
The ordered deployment \(D_x\) labels the principal incidence past
\(P_x\) by \(u\mapsto\lambda_u\) and transports its incidence
order to these labels.

The typed target consists of ordered elementary figures of nonzero
supports: labels are distinct within each deployment, different labels
are pairwise orthogonal, and the transported order has a greatest
label. In \(D_x\) that label is \(\lambda_x\). The nonzero and
orthogonality requirements are explicit in Grothendieck's text \cite[cote~156-9, scan~48]{GrothCote156-9}. We do not replace this target by
arbitrary collections of disjoint subsets.

The full spatial list has the following meaning:
\begin{enumerate}[label=\textup{At spat \arabic*.}]
\item Incidence is a partial order, and \(\delta\) is symmetric
and irreflexive.
\item If \(x<y\), then \(x\delta y\).
\item The ordered deployments belong to the typed target just
specified, and \(x\mapsto D_x\) is injective.
\end{enumerate}
These are the final displayed requirements on primary scan~50
\cite[cote~156-9, scan~50, lines 11--25]{GrothCote156-9}, with the
target type supplied by the preceding construction. The order inside
\(D_x\) is transported incidence. It need not agree with inclusion
in \(\Sigma\).

Spatial internal refinement from \(x\) to \(y\) is the existence
of an order-preserving map
\[
 h:D_x\longrightarrow D_y,
 \qquad A\subseteq h(A)\quad(A\in D_x),
 \qquad h(\lambda_x)=\lambda_y.
 \tag{T}
\]
This is the typed carrier formulation; compare \cite[Theorem~1.17]{AteliersSetAtlases2026}.
For a given internal order \(\rho\), the associated ordinary
refinement is
\[
 x\ll y\quad\Longleftrightarrow\quad
       \exists u\;(x\rho u\leq y).
 \tag{R}
\]
Its lieux and open-lieu sets are
\[
 L=\min(M,\ll),\qquad U_x=\{p\in L:p\rho x\}.
\]
We will test both nonemptiness of every \(U_x\) and the explicit
divisibility implication
\[
 \bigl(\forall p\in U_x\ \forall q\in U_y,\ p\parallel_L q\bigr)
      \Longrightarrow x\delta y,
 \tag{L2}
\]
where \(\parallel_L\) is point whole-disjointness. This is the
point-detection form on primary scans~16--17
\cite[cote~156-8, scans~16--17, Mag L2]{GrothCote156-8}.
The quantifiers in~(L2) include \(x=y\); the case of an empty
open-lieu set is therefore substantive.

\section{Two full separations}

\begin{counterexample}[Spatiality and divisibility are separate conditions]
\label{spatial-separations:two-directions}
The following finite structures have the stated properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let \(M=\{a,x\}\), with equality incidence,
\(\rho=\mathrm{id}\cup\{(a,x)\}\), and
\(\delta=\varnothing\). Its full canonical figure atlas satisfies
strong Mag~1--4, the complete local point laws, and all extension
existence clauses proved in
Counterexample~\ref{extension-objects:full-model}. This includes
At~14~bis for both mixed-condition domains and the existence part of
elementary At~14~ter. Both open-lieu sets are nonempty. Every individual
deployment belongs to the typed spatial target, but
\(D_a=D_x\), so At spat~3 fails.
\item Let \(M=\{a,t\}\), with strict incidence \(a<t\),
\(\rho=\mathrm{id}\), and \(\delta\) equal to inequality.
The fully typed At spat~1--3 hold. All carriers satisfying~(T) exist
exactly when source and target are identical, and are then unique.
Consequently the spatial internal relation is exactly the stated
identity order. Ordinary refinement is incidence, so
\(L=\{a\}\), \(U_a=\{a\}\), and \(U_t=\varnothing\).
Both nonempty-open-shadow divisibility and~(L2) fail. Strong
Mag~1--4 nevertheless hold in this second structure as well.
\end{enumerate}
The extension assertion in~\textup{(i)} is an existence assertion.
It does not include At~14~ter's additional uniqueness condition.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-9, scans~47--50]{GrothCote156-9}; the formulation is that of \cite[Counterexample~A.28]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:spatial-separations:two-directions}
\leavevmode\par
\paragraph{The strong local model.}
For the first structure ordinary refinement~(R) is \(\rho\), since
incidence is equality. These are partial orders, and incidence is
contained in ordinary refinement. If \(u\ll v\), the only incidence
subobject of \(v\) is \(v\) itself, so its least carrier is
\(v\). The derived internal relation is therefore exactly \(\rho\).
The empty \(\delta\) is symmetric, irreflexive and hereditary under
internal refinement. Every principal incidence past is a singleton,
so strong Mag~4's distinct-pair condition is vacuous. This directly
checks strong Mag~1--4.

The only refinement-minimal object is \(a\), and
\[
 U_a=U_x=\{a\}.
\]
The whole-disjointness graph on the sole lieu has no edge. For every
ordered pair of objects, the universal point-orthogonality predicate
on the two open shadows is false, since it includes the pair
\((a,a)\). Primitive disjointness is false on every such pair as
well. Thus the complete primitive point-recovery equivalence, called
Mog L2 in the target statement, holds, and all open shadows are
nonempty.

The full figure atlas is \(0,A=\{a\},X=\{x\}\).
Counterexample~\ref{extension-objects:full-model} proves all of its
remaining local, support, gluing and extension assertions at their
full quantified scopes. In particular its six At~14~bis inputs have
seven witnesses, every input has at least one, and every witness
satisfies both the geometric and all-target mixed incidence rules.
Both elementary boundary-extension inputs also have witnesses.
This establishes exactly the extension-existence package used here.
The distinction from object uniqueness is retained: one extension
input has two realizing figures.

\paragraph{Every support and deployment in the first structure.}
Since \(\delta\) is empty and \(M\) is nonempty, direct evaluation
of the universal quantifier gives
\[
 S^\perp=
 \begin{cases}M,&S=\varnothing,\\
 \varnothing,&S\ne\varnothing,
 \end{cases}
 \qquad
 \operatorname{cl}(S)=
 \begin{cases}\varnothing,&S=\varnothing,\\
 M,&S\ne\varnothing.
 \end{cases}
\]
These formulas cover all four subsets, including the empty support.
Consequently
\[
 \Sigma=\{\varnothing,M\},\qquad
 \lambda_a=\lambda_x=M.
\]
The two principal incidence pasts are \(\{a\}\) and \(\{x\}\).
Both yield the same one-point labeled order:
\[
 D_a=(\{M\},\text{one-point order})=D_x.
\]
Its label is nonzero. Distinctness and pairwise orthogonality within
each one-point deployment are vacuous, so both deployments individually
lie in the stated target. At spat~1 holds, and At spat~2 is vacuous
for equality incidence. But \(a\ne x\) have identical labeled
deployments, including their orders. This is exactly the failure of
injectivity in At spat~3.

For completeness, every one of the four ordered source--target pairs
has a unique map satisfying~(T): it sends the only label \(M\) to
itself. Without deployment injectivity, the proposed spatial internal
relation would thus be the universal preorder, not the given
asymmetric internal order. This calculation also identifies why the
extension axioms do not imply the missing separation property.

\paragraph{Every support and deployment in the second structure.}
Incidence \(a<t\) is a partial order, and inequality is symmetric
and irreflexive. Its sole strict incidence pair belongs to \(\delta\),
so At spat~1 and~2 hold. For every \(S\subseteq\{a,t\}\), an
element belongs to \(S^\perp\) exactly when it differs from every
member of \(S\). Hence
\[
 S^\perp=M\setminus S,
 \qquad\operatorname{cl}(S)=S,
 \qquad\Sigma=\mathcal P(M).
\]
This evaluates all four supports, including \(\varnothing\) and
\(M\). Put \(A=\{a\}\) and \(T=\{t\}\). The deployments are
\[
 D_a=(\{A\},\text{one-point order}),
 \qquad D_t=(\{A,T\},\ A<T).
\]
The order \(A<T\) is transported from incidence. Neither singleton
is contained in the other, so this is not support inclusion.
The labels are nonzero and distinct, and
\(A\subseteq T^\perp=A\), with the symmetric relation for \(T\).
Thus the different labels of \(D_t\) are orthogonal. Each deployment
has its stated greatest label. Their cardinalities are respectively
one and two, so they are distinct. All target conditions and
injectivity in At spat~3 have now been verified.

\paragraph{All carrier domains.}
The complete table is
\[
\begin{array}{c|c|c|c}
 \text{source}&\text{target}&
 \text{order carriers}&
 \text{top-preserving carriers}\\\hline
 D_a&D_a&\mathrm{id}&\mathrm{id}\\
 D_a&D_t&A\mapsto A&\text{none}\\
 D_t&D_a&\text{none}&\text{none}\\
 D_t&D_t&\mathrm{id}&\mathrm{id}
\end{array}
\]
Indeed inclusion between singleton labels forces any admitted image
of a label to equal that label. A map from \(D_a\) to \(D_t\)
can therefore send \(A\) only to \(A\); it preserves order but
does not send the source top to the target top \(T\). A map from
\(D_t\) to \(D_a\) cannot send \(T\) to any containing label.
In each equal-source--target case every label is fixed; this identity
map preserves both the order and the top. Equivalently, top preservation
and inclusion alone would force \(\{x\}\subseteq\{y\}\), hence
\(x=y\). The table proves that~(T) recovers exactly
\(\rho=\mathrm{id}\), with no omitted order or top condition.

Dropping top preservation gives ordinary refinement equal to
incidence, as also follows directly from~(R). The least carrier of
\(u\ll v\) is \(u\). Both orders agree, internal refinement is
identity, and primitive inequality is hereditary under identity.
The only pair of distinct objects lying below a common top is
\(a,t\), which is \(\delta\)-related. Thus the full strong
Mag~1--4 also hold.

\paragraph{The divisibility failure.}
Since ordinary refinement is \(a\ll t\), its sole minimal object
is \(a\). Identity internal refinement gives
\[
 L=\{a\},\qquad U_a=\{a\},\qquad U_t=\varnothing.
\]
The nonempty-open-shadow condition fails at \(t\). More explicitly,
put \(x=y=t\) in~(L2). Its antecedent quantifies over
\(U_t\times U_t=\varnothing\) and is true, whereas
\(t\delta t\) is false. Thus the explicit divisibility implication
also fails. This self-pair argument applies to the actual point
whole-disjointness graph and to the primitive graph restricted to the
sole lieu, since neither has a self-edge.
\end{proof}

\section{Scope and finite controls} The proof above keeps the typed meaning, proves all four carrier cases, and checks the divisibility law on the top self-pair. The primary support construction supplies the method and target conditions \cite[cote~156-9, scans~47--50]{GrothCote156-9}. Neither direction
contradicts the spatial reconstruction under its actual hypotheses.

A definition-based control enumerates every subset, computes all orthoclosures and typed
deployments, and tests every possible carrier in the two models.
Its 30 expected assertions pass. 
The broad runner and the same-line extension calculation are excluded;
the already proved extension result is the dependency used here.

The original formal
statement already contains the examples and their main calculations,
and the first example had previously been proved at its full extension
scope.  

\endgroup
\space
\chapter{Primitive subdivision and preservation of cosupport}
\label{chap:primitive-subdivision}

\begingroup
\section*{Abstract}
The chronological subdivision axioms preserve cosupport, admit unique
restrictions, extend prescribed boundary subdivisions and glue matching
local subdivisions. These conditions do not identify the primitive
subdivision order with refinement having equal cosupport. A chain of
two elementary strata, with all incidence downsets and equality as its
primitive subdivision relation, satisfies every stated condition.
Its two nonzero figures have equal cosupport, although the smaller is
not a primitive subdivision of the larger. We prove all restriction,
extension and gluing instances, including arbitrary indexed families.

\noindent\textit{Methods: prime incidence structures, primitive orders,
cosupports, identity restriction maps and exhaustive finite enumeration.}

The counterexample is also \cite[Counterexample~A.27]{AteliersSetAtlases2026}.

\section{The chronological clauses and the later comparison}

Write \(\leq\) for incidence and \(\preceq_{\rm prim}\) for
the primitive subdivision order. The derived refinement relation is
\[
 P\ll F\quad\Longleftrightarrow\quad
 \exists H\ (P\leq H\preceq_{\rm prim}F).
                                                               \tag{P.1}
\]
Two figures are wholly disjoint when they are compatible and their
incidence intersection is zero. Put
\[
 F^\perp=\{H:H\parallel F\}.
\]
The chronological C5 says that a primitive subdivision preserves this
cosupport. Its hypothesis is \(F'\preceq_{\rm prim}F\);
it supplies no converse characterization.

For \(F'\preceq_{\rm prim}F\) and \(G\leq F\), C6 requires
a unique \(G'\leq F'\) primitively subdividing \(G\), together
with the specified stratum formula and preservation of incidence joins.
C7\(_0\) says that a prescribed primitive subdivision of an incidence
subfigure extends to a primitive subdivision of its parent.
These are the clauses of primary scans~70--73
\cite[cote~156-4, scans~70--73]{GrothCote156-4}.

The final C8 on scan~87 is a gluing axiom. Given an incidence
cover \(F=\bigvee_{i\in I}F_i\) and primitive subdivisions
\(F_i'\preceq_{\rm prim}F_i\) whose induced subdivisions agree
on overlaps, it requires the join of the \(F_i'\) to exist and
primitively subdivide \(F\)
\cite[cote~156-4, scan~87]{GrothCote156-4}.
The earlier C8\(_0\) on scan~83 instead excludes elementary
mixed-order cycles. We verify it too, while keeping it distinct from
final C8
\cite[cote~156-4, scan~83]{GrothCote156-4}.

The later comparison relation is
\[
 P\preceq_\perp F\quad\Longleftrightarrow\quad
 P\ll F\quad\hbox{and}\quad P^\perp=F^\perp.
                                                               \tag{P.2}
\]
It is a separately defined relation; it is not substituted for the
primitive datum while checking C5--C8.

\section{The complete counterexample}

\begin{counterexample}[Primitive subdivision is not characterized by cosupport]
\label{primitive-subdivision:identity}
Let the elementary incidence poset be the chain \(a<x\), admit all
its downsets as figures, and let primitive subdivision be equality.
Then the prime incidence structure satisfies C5, the complete C6
restriction clauses, C7\(_0\), provisional C8\(_0\), and final C8
gluing for every indexed incidence cover. Derived refinement is
incidence. The two nonzero figures have the same cosupport, and
\(\preceq_\perp\) has exactly one more ordered pair than
\(\preceq_{\rm prim}\). Thus the counterexample holds, including its finite restriction, extension and gluing certificate.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~69--73, 83 and 87]{GrothCote156-4}; the formulation is that of \cite[Counterexample~A.27]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:primitive-subdivision:identity}
\leavevmode\par
\paragraph{The incidence and primitive orders.}
The complete figure set is
\[
 \mathscr F=\{0,A,T\},\qquad
 0=\varnothing,\quad A=\{a\},\quad T=\{a,x\}.
\]
Incidence is \(0<A<T\). Every indexed family has a union and an
intersection in this chain. The empty union is \(0\), and the
empty intersection is \(T\). A nonempty family has at most three
distinct values, so its join is its largest value. Both nonzero
figures are completely join-prime: if either is below a join, some
member of the joined family contains it. They are exactly the
principal figures of \(a,x\), and generate every figure by incidence
joins. Thus all prime incidence requirements hold. Every pair of
figures is compatible because \(T\) is a common upper bound.

Define
\[
 P\preceq_{\rm prim}F\quad\Longleftrightarrow\quad P=F.
                                                               \tag{P.3}
\]
This is a partial order including the zero figure. In (P.1),
\(H\preceq_{\rm prim}F\) forces \(H=F\). Consequently
\[
 P\ll F\quad\Longleftrightarrow\quad P\leq F.
                                                               \tag{P.4}
\]
The opposite incidence--subdivision factorization also reduces to
incidence in this example, since its intermediate figure must equal
\(P\). Formula (P.4) therefore has all six incidence pairs, whereas
the primitive order has its three identity pairs.

\paragraph{Whole disjointness and C5.}
Every nonzero figure contains \(a\). Since all figures are compatible,
\[
 H\parallel F\quad\Longleftrightarrow\quad H=0\text{ or }F=0.
                                                               \tag{P.5}
\]
For each primitive subdivision \(F'\preceq_{\rm prim}F\) we have
\(F'=F\), so disjointness from every figure \(H\) is unchanged.
This proves C5 with all its quantifiers, including zero arguments.

\paragraph{Every C6 restriction and every join.}
Take arbitrary \(F'\preceq_{\rm prim}F\) and \(G\leq F\).
Then \(F'=F\). A candidate satisfying
\[
 G'\leq F',\qquad G'\preceq_{\rm prim}G
\]
must equal \(G\), and \(G\) is indeed a candidate. This proves
existence and uniqueness without narrowing the candidate class.
If \(D(F)\) denotes its elementary deployment, (P.4) gives the
exact stratum formula
\[
 \{z\in D(F'):z\ll G\}=D(G).
\]
The induced map of incidence pasts is therefore the identity on the
past of \(F\). For every indexed family \((G_j)_{j\in J}\)
of subfigures of \(F\), including the empty family, its image sends
\(\bigvee_jG_j\) to itself and each \(G_j\) to itself. It preserves
that join. It also preserves all intersections. This verifies the
full C6(c) clause by an identity-map proof for arbitrary indexing.

\paragraph{Every C7\(_0\) extension.}
Prescribe \(G\leq F\) and \(G'\preceq_{\rm prim}G\).
We have \(G'=G\). Choose \(F'=F\); its C6 restriction to
\(G\) is \(G\), so it extends the prescription. It is the only
primitive subdivision of \(F\), although C7\(_0\) asks only for
existence. The argument includes \(G=0\) and \(F=0\).

\paragraph{The two C8 clauses.}
For provisional C8\(_0\), the relations
\(m\leq\Phi\preceq_{\rm prim}m\) force \(\Phi=m\), and
\(m\preceq_{\rm prim}\Psi\leq m\) force \(\Psi=m\), for
each elementary figure \(m\). Thus both mixed-order clauses hold.

For final C8, let \(F=\bigvee_{i\in I}F_i\) and prescribe any
primitive subdivisions \(F_i'\preceq_{\rm prim}F_i\).
Each \(F_i'=F_i\). The two induced subdivisions of an overlap
are both \(F_i\cap F_j\), so matching is automatic. Their join
exists and is
\[
 F'=\bigvee_{i\in I}F_i'=\bigvee_{i\in I}F_i=F.
\]
It primitively subdivides \(F\) and induces every prescribed local
piece. This proof applies directly to every indexing set and every
repetition. For the empty cover, \(F=0\) and \(F'=0\).
No assertion for infinite covers is inferred from finite enumeration.

\paragraph{The exact discrepancy with cosupport.}
Equation (P.5) gives
\[
 0^\perp=\{0,A,T\},\qquad A^\perp=T^\perp=\{0\}.
\]
Since \(A\ll T\), relation (P.2) includes \((A,T)\).
But \(A\ne T\), so (P.3) excludes that pair. The two remaining
strict incidence pairs begin at \(0\), whose cosupport differs from
both nonzero cosupports. Therefore \(\preceq_\perp\) consists of
the three identities and exactly the additional pair \((A,T)\).
This proves the claimed failure of the converse to C5.

\paragraph{Complete finite counts.}
For a fixed parent there is exactly one primitive subdivision, and
exactly one restriction for each incidence subfigure. The finite counts
are therefore
\[
\begin{array}{c|ccc|c}
 \text{parent}&0&A&T&\text{total}\\ \hline
 \text{C6 restriction inputs}&1&2&3&6\\
 \text{C6 join families}&2&4&8&14\\
 \text{C7 extension inputs}&1&2&3&6\\
 \text{distinct C8 covers}&2&2&4&8\\
 \text{C8 local assignments}&2&2&4&8
\end{array}
\]
Here a join family or cover is a set of distinct subfigures, with zero
allowed as a member. The C8 covers are
\[
\begin{array}{c|l}
0&\varnothing,\ \{0\}\\
A&\{A\},\ \{0,A\}\\
T&\{T\},\ \{0,T\},\ \{A,T\},\ \{0,A,T\}.
\end{array}
\]
Every cover has one local primitive assignment, all eight assignments
match, and each has one primitive gluing. The empty cover of zero is
included. If zero members are excluded there are four covers and four
assignments. These are explicit count conventions, with the arbitrary
indexed assertions already proved above.
\end{proof}

\section{Certificate and source scope}

A definition-based control checks the prime incidence
core, C5, all six C6 restrictions and their stratum formula, all fourteen
C6 join families, all six C7 inputs, both provisional C8\(_0\) clauses,
all eight final C8 assignments and the exact extra cosupport pair.

  It neither compiles nor executes the
unrelated \texttt{run()} body. 
The original function explicitly checks the restriction cases and
stratum formula, extension inputs, matching gluing assignments and
cosupport discrepancy, and prints the count eight. Its printed
C1--C8 banner names a broader list of clauses than its individual
assertions enumerate. In particular its function has no explicit
C6(c) join-family loop; the independent control above checks all
fourteen such families, and the proof establishes arbitrary joins.

Grothendieck's text on scans~69--73, 83 and~87 distinguishes the provisional C8\(_0\) from the final C8.
The comparison identifies no false primary assertion: the model
satisfies the one-way C5 preservation axiom. It refutes the additional
identification of primitive subdivision with every same-cosupport
refinement. The original counterexample assertion is proved at its
stated scope.

\endgroup
\space
\chapter{Finite atlases and unrestricted component assembly}
\label{chap:c4bis-restricted}

\begingroup
\section*{Abstract}
Compatibility across distinct incidence components does not force
the admission of an infinite componentwise union. In a discrete
magazine of independent points, admit precisely the finite figures.
This gives a strong local prime atelier with all finite gluing and
At~Fil, and it satisfies C4. Its component restriction map has
exactly the tuples with finite support as image, so C4~bis fails
when the point set is infinite. We compute the full model and show
why the omitted assembly has no admitted parent, while every
filtered family occurring in At~Fil does have one.

\noindent\textit{Methods: discrete incidence, finite subset atlases,
component restriction maps and directed families with a fixed parent.}

\section{The two component conditions}

Let \((M_i)_{i\in I}\) be the components of the elementary
incidence poset \((M,\leq)\), using finite paths in its
undirected comparability graph. C4 requires that elementary objects
in distinct components be compatible. Write \(\mathscr F_i\)
for the admitted figures whose elementary deployment lies in
\(M_i\), including the empty figure. C4~bis requires
\begin{equation}
 \forall(F_i)_{i\in I}\in\prod_{i\in I}\mathscr F_i,
 \quad\exists F\in\mathscr F
 \quad\forall i\in I:\ F|M_i=F_i.
 \label{c4bis-restricted:assembly}
\end{equation}
Grothendieck's text distinguishes tuples with only finitely many
nonempty coordinates from this unrestricted product, and explicitly
introduces C4~bis as a strengthened axiom
\cite[cote~156-4, scans~65--66: C4, finite-support corollaries and
C4~bis]{GrothCote156-4}.

These are components of the elementary incidence poset. They are
not the components of the entire figure poset containing its zero.
In the model below, component restriction is literal intersection
with the relevant singleton component.

At~Fil concerns an incidence-increasing family \((P_i)\) of
refinements of a \emph{fixed admitted} figure \(F\), indexed by
a nonempty directed set. If every restriction \(P_i|m\),
\(m\in E(F)\), is eventually stationary, At~Fil requires an
admitted incidence supremum. This is the exact parent condition
used in Chapter~\ref{chap:filtered-atlases}. It does not assert
the existence of unions of arbitrary unbounded families.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Counterexample~A.26]{AteliersSetAtlases2026}. The proof uses these data and the strong-magazine and local-equivalence results.

\begin{counterexample}[C4 without unrestricted component assembly]
\label{c4bis-restricted:complete}
Let \(M\) be a set, and give it elementary incidence, refinement
and primitive disjointness
\begin{equation}
 x\leq y\iff x=y,
 \qquad x\ll y\iff x=y,
 \qquad x\delta y\iff x\ne y.
 \label{c4bis-restricted:elementary}
\end{equation}
Admit the atlas \(\mathscr F=\operatorname{Fin}(M)\) of all
finite subsets, including the empty figure. This is a strong local
prime atelier with the checked At~1--7 core, L1, L2, L3, CL(spac),
and relative C, D and D\(_0\). It has unique matching gluing for
every incidence cover of an admitted parent, in particular finite
gluing, and satisfies At~Fil.

On figures, both orders are inclusion, compatibility is universal,
whole disjointness is set disjointness, and restriction is intersection.
Each elementary incidence component is a singleton, so C4 holds.
The component restriction map
\begin{equation}
 \operatorname{Fin}(M)\longrightarrow
 \prod_{x\in M}\{\varnothing,\{x\}\},
 \qquad F\longmapsto(F\cap\{x\})_{x\in M}
 \label{c4bis-restricted:component-map}
\end{equation}
is injective and has exactly the tuples with finitely many nonempty
coordinates as its image. Consequently C4~bis holds if and only if
\(M\) is finite. For infinite \(M\), the tuple \((\{x\})_{x\in M}\)
has no assembly. This family is unbounded in both admitted figure
orders, so its failure is consistent with At~Fil.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~65--66]{GrothCote156-4}; the formulation is that of \cite[Counterexample~A.26]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:c4bis-restricted:complete}
\leavevmode\par
\paragraph{Strong elementary and local axioms.}
The two elementary orders are equality, hence are partial orders
with incidence contained in refinement. A refinement pair has
\(x=y\), and its sole carrier candidate is \(y\), so its least
carrier is \(c_y(x)=y=x\). Thus internal refinement \(\rho\)
is also equality.

The relation \(\delta\) is symmetric and irreflexive, and its
internal hereditary clause holds because internal refinement changes
neither argument. Strong Mag4 asks that distinct strata in one
principal incidence past be primitively disjoint. Every such past
is a singleton, so this implication is vacuous. All strong Mag~1--4
clauses hold. Every elementary object is a lieu, and
\[
 U_x=\{x\}\ne\varnothing.
\]
Universal primitive orthogonality of \(U_x\) and \(U_y\) is
exactly \(x\delta y\). Hence the full local reconstruction law
and its nonempty-shadow condition hold.

Elementary compatibility is universal. For equal objects the
exclusive incidence pasts are empty. For distinct objects they are
the two distinct singleton pasts, separated by \(\delta\).
Every subset of \(M\) is therefore a compatibility clique and
an incidence downset. The finite subsets contain zero and every
principal singleton, all their subfigures, and every finite compatible
union. They form an attached atlas. Theorems
\ref{relational:strong-equivalence} and
\ref{local-equivalence:complete}\textup{(i)} now place this atlas
in the stated strong local prime-atelier framework, including
At~1--7 and the stated local and relative conditions.

\paragraph{The exact figure predicates.}
Incidence of figures is inclusion because every subset is downward
closed. Refinement is also inclusion: a point \(x\in F\)
can refine a point of \(G\) only by refining itself. Hence
\begin{equation}
 F\leq G\iff F\ll G\iff F\subseteq G,
 \qquad P|H=P\cap H\quad(P\subseteq F,\ H\subseteq F).
 \label{c4bis-restricted:figures}
\end{equation}
Any two finite figures have the admitted common incidence upper
bound \(F\cup G\), so they are compatible. Their incidence
meet is \(F\cap G\). Thus
\begin{equation}
 F\parallel G
 \quad\Longleftrightarrow\quad F\cap G=\varnothing
 \quad\Longleftrightarrow\quad
 \forall p\in F,\ q\in G:\ p\ne q.
 \label{c4bis-restricted:whole-disjointness}
\end{equation}
Whole-figure disjointness and primitive inequality have their
respective figure and elementary-object domains.

The elementary figures are exactly the singletons. A singleton is
prime for every admitted union. A finite set with at least two
points is the union of two proper subfigures obtained by splitting
off one point, and the empty figure is not elementary. Under a fixed
finite figure \(F\), every family of subfigures has an admitted
union in \(\mathcal P(F)\), giving the required bounded incidence
suprema. Each figure is the union of its singleton strata.

Its ordinary lieu shadow is \(F\) itself, so
\eqref{c4bis-restricted:whole-disjointness} also verifies the whole
local disjointness law directly. CL(spac) and relative C hold
because compatibility is universal. For relative D, let
\(P\subseteq F\), \(Q\subseteq G\) and \(K=F\cap G\).
Every point of \(P\cap Q\) lies in \(K\), so
\[
 (P|K)\cap(Q|K)=P\cap Q.
\]
Disjoint overlap restrictions therefore imply global disjointness;
the disjoint-parent case gives D\(_0\).

\paragraph{Matching gluing.}
Let \(F=\bigcup_{j\in J}F_j\) be any incidence cover of an
admitted \(F\), and prescribe refinements \(P_j\subseteq F_j\)
with matching overlap restrictions
\[
 P_i\cap F_j=P_j\cap F_i\qquad(i,j\in J).
\]
Their union \(P=\bigcup_jP_j\) is a subset of the finite set
\(F\), so it is admitted and refines \(F\). For each \(i\),
\[
 P\cap F_i
 =\bigcup_j(P_j\cap F_i)
 =\bigcup_j(P_i\cap F_j)=P_i,
\]
using the cover and \(P_i\subseteq F\) for the final equality.
Thus \(P\) has the prescribed restrictions. Any other
\(Q\subseteq F\) with those restrictions satisfies
\[
 Q=\bigcup_j(Q\cap F_j)=\bigcup_jP_j=P.
\]
This proves uniqueness. No finiteness of \(J\) was needed; the
parent is finite. For the empty cover, \(F=\varnothing\) and
the unique gluing is empty.

\paragraph{Filtered families with an admitted parent.}
Let \((P_i)_{i\in I}\) be incidence-increasing and refine a
fixed admitted \(F\), with \(I\) nonempty and directed.
Then every \(P_i\subseteq F\), and
\(P=\bigcup_iP_i\) is an admitted incidence supremum because
it is a subset of the finite set \(F\). In fact the family is
eventually constant, even without the local-stationarity premise.

For each of the finitely many \(x\in P\), choose \(i_x\)
with \(x\in P_{i_x}\). Directedness supplies an index \(i_0\)
dominating these finitely many indices. If \(P=\varnothing\),
choose any \(i_0\in I\). For every \(i\ge i_0\),
monotonicity gives \(P\subseteq P_i\), and the reverse inclusion
holds by the definition of \(P\). Hence \(P_i=P\) for all
such \(i\). This proves At~Fil in full, including the empty-parent
case. Only finite selection is used.

\paragraph{Component assembly.}
The elementary incidence order is equality, so its comparability
components are exactly \(M_x=\{x\}\). Distinct points are
compatible, witnessed by their admitted two-point union, proving C4.
The component atlas is \(\{\varnothing,\{x\}\}\), and
restriction to it is intersection with \(\{x\}\).

The coordinates of \eqref{c4bis-restricted:component-map} determine
whether every point belongs to \(F\), proving injectivity.
A finite figure has only finitely many nonempty coordinates.
Conversely, a tuple with finitely many nonempty coordinates is
realized by their finite union. This proves the exact image claim.

If \(M\) is infinite, the explicitly specified tuple with coordinate
\(\{x\}\) at every \(x\) would force its assembly to contain
every point. Its sole possible underlying set is \(M\), which
is not admitted. No choice principle is needed to specify the tuple.
This proves failure of C4~bis. A common admitted incidence upper
bound of its singleton figures would also have to contain \(M\),
so the family is unbounded. The two figure orders coincide, hence
it also has no common admitted refinement parent. It therefore falls
outside the parent hypothesis of At~Fil.

If \(M\) is finite, every tuple has finite support and is assembled,
so C4~bis holds. This includes \(M=\varnothing\): the atlas
contains just the empty figure and the empty product has one element.
All statements follow.
\end{proof}

\section{Bounded closure and unrestricted admission}

The finite partial assemblies themselves form a directed family:
index them by \(\operatorname{Fin}(M)\), ordered by inclusion,
and put \(P_J=J\). For infinite \(M\), this family has union
\(M\) and no admitted parent. Each individual point eventually
appears, but a collection of local statements over an unadmitted
ambient set is not the fixed-parent hypothesis of At~Fil. In
contrast, every family bounded by an admitted figure has a finite
union inside that parent, and every directed such family is eventually
constant by the proof above.

The admission restriction is exact. If all subsets of \(M\) are
admitted instead, every component tuple is realized by its union,
so the full atlas satisfies C4~bis at every cardinality. In the
restricted atlas every finitely supported tuple is already realized.
For a finite point set the two atlases coincide; for a singleton
they consist of its empty and one-point figures, and for the empty
point set there is only the empty figure.

The primary scan~65 describes finite-support component
assembly and page~66 separately postulates unrestricted assembly.
The present example verifies the mathematical need for that
distinction. It does not identify a false primary assertion or alter
the separately established failure of C4 in other models.

\paragraph{Source and proof scope.}
The source's exact formal statement is
\texttt{axioms.tex}, lines~1345--1357. The next counterexample
begins at line~1359; there is no separate following proof of this
target. The proof uses the witness and the finite-parent hint, together with the strong relational and local theorems proved earlier and the finite-parent argument. No finite program is needed
or credited for the infinite unbounded-family conclusion.
\endgroup
\space
\chapter{Primitive restrictions without least carriers}
\label{chap:primitive-carrier-failure}

\begingroup
\section*{Abstract}
A six-figure primitive subdivision structure satisfies the prime
incidence axioms, both component compatibility clauses, preservation of
cosupport, unique restrictions with the stratum formula and arbitrary
join preservation, all prescribed-subdivision extensions and the
provisional mixed-order cycle axioms. Nevertheless an elementary stratum
refining a figure has two incomparable carrier candidates and no least
one. The distinct final subdivision gluing axiom fails on a matching
pair of local subdivisions. We give every restriction and extension and prove the arbitrary-index clauses.

\noindent\textit{Methods: clique downsets, primitive partial orders,
restriction maps, bounded primeness and exhaustive finite enumeration.}

The counterexample is also \cite[Counterexample~A.24]{AteliersSetAtlases2026}.

\section{The chronological and least-carrier requirements}

The primitive datum is an incidence order \(\leq\) and a separate
subdivision order \(\preceq\) on figures. Derived refinement is
\[
 P\ll F\quad\Longleftrightarrow\quad
 \exists H\ (P\leq H\preceq F).
\]
C1 supplies bounded incidence joins, C2 generation by completely
irreducible strata, and C3 detection of compatibility by strata.
The extra prime condition (B.P) concerns complete primeness for bounded
joins. C4 concerns compatibility between distinct connected components
of the elementary incidence poset; C4bis permits every componentwise
figure prescription
\cite[cote~156-4, scans~54--55, 59, 64--66]{GrothCote156-4}.

C5, C6(a,b,c), C7\(_0\), and the distinction between provisional
C8\(_0\) and final gluing C8 have the meanings fixed in
Chapter~\ref{chap:primitive-subdivision}
\cite[cote~156-4, scans~70--73, 83, 87]{GrothCote156-4}.
The later least-carrier condition At~5 says: for an elementary
\(x\ll F\), the elementary strata \(y\leq F\) with
\(x\ll y\) have a least member for incidence. This is the
exact condition that fails below. Final C8 is also false in the model;
no conclusion is drawn about adding final C8 to the weaker list.

\section{The complete six-figure model}

\begin{counterexample}[Prime primitive restrictions do not supply least carriers]
\label{primitive-carriers:failure}
Let \(M=\{d,a,y,z\}\), with strict incidence relations
\(d<a,d<y,d<z\), and elementary compatibility consisting of every
pair except the symmetric pairs \(a,y\) and \(a,z\).
Admit all clique downsets as figures:
\[
 0,\quad D=\{d\},\quad A=\{d,a\},\quad
 Y=\{d,y\},\quad Z=\{d,z\},\quad B=\{d,y,z\}.
\]
Primitive subdivision consists of the six identities and
\[
 A\preceq Y,\qquad A\preceq Z,\qquad A\preceq B.
\]
This structure satisfies prime C1--C3, C4, C4bis, C5, every C6(a,b,c)
restriction, C7\(_0\), and both provisional C8\(_0\) clauses.
All bounded-join and restriction-map assertions hold for arbitrary
indexed families, including empty ones.
The elementary stratum \(a\ll B\) has exactly the carrier
candidates \(y,z\), with no least candidate, so At~5 fails.
The cover \(B=Y\vee Z\), with local subdivisions
\(A\preceq Y\) and \(Z\preceq Z\), has matching restrictions
on \(D\) and no gluing, so final C8 fails as well.
The complete finite control consists of 62 parent-indexed bounded
join families, 28 C6 restriction inputs, 110 C6 join families,
and 22 C7 inputs with 28 extension witnesses.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~69--73, 83 and 87]{GrothCote156-4}; the formulation is that of \cite[Counterexample~A.24]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:primitive-carriers:failure}
\leavevmode\par
\paragraph{The exact prime incidence structure.}
Let \(M=\{d,a,y,z\}\), with exactly the strict incidence comparisons
\(d<a,d<y,d<z\). Elementary compatibility is reflexive and symmetric,
with every pair allowed except \(a,y\) and \(a,z\).
It is hereditary under incidence, since the only new smaller object
in a proper lowering is \(d\), compatible with everything.
All compatibility-clique downsets are exactly
\[
 0=\varnothing,\quad D=\{d\},\quad A=\{d,a\},\quad
 Y=\{d,y\},\quad Z=\{d,z\},\quad B=\{d,y,z\}.
\]
A nonempty downset contains \(d\); if it contains \(a\), neither
\(y\) nor \(z\) is allowed, and otherwise every subset of
\(\{y,z\}\) is permitted. This proves completeness of the list.

For any indexed family bounded by a figure \(F\), its union is a
downset contained in the clique \(F\), hence an admitted figure and
its least upper bound. The empty union is \(0\). This verifies C1, including
arbitrary indexing. The principal figures \(D,A,Y,Z\) are exactly
the completely join-irreducible figures. They are completely join-prime
for bounded joins: if the principal figure of \(m\) is contained in
a union, some member contains \(m\), and downward closure then
contains its entire principal figure. Conversely \(0\) is the empty join
and \(B=Y\cup Z\) is a proper two-member join. Each figure is
the union of its principal strata, proving C2 and the extra (B.P).
Cross-compatibility of every elementary pair in two figures makes
their union a clique downset. This proves C3 at its exact whole-figure
scope; the same argument works for arbitrary pairwise compatible
families if that stronger finite-model consequence is desired.

The incidence comparability graph of \(M\) is connected: every
vertex is linked to \(d\). Thus C4, compatibility of strata in
distinct connected components, has no nontrivial instances. For
C4bis there is one component \(M\), and its figure collection is
the whole six-figure collection. The component restriction map is
the identity, so every single-factor prescription is realized by
itself, including \(0\). This does not suppose that the whole component
\(M\) is an admitted figure; it is not, because \(a,y\) conflict.

\paragraph{Primitive subdivision and derived refinement.}
Take all identity primitive pairs and exactly
\[
 A\preceq Y,\qquad A\preceq Z,\qquad A\preceq B.
                                                               \tag{K.1}
\]
This gives nine primitive pairs and a partial order: no strict pair
can be followed by another strict pair, and none has its reverse.
Whole disjointness holds exactly when one argument is \(0\). Nonzero
figures all contain \(d\), whereas \(0\) is compatible with every figure.
Every primitive pair joins two nonzero figures or is the zero identity.
It therefore preserves cosupport, verifying C5 for every test figure.

Define the derived refinement by
\[
 P\ll F\iff\exists H\ (P\leq H\preceq F).
\]
Its complete past table is
\[
\begin{array}{c|l}
F&\{P:P\ll F\}\\ \hline
0&0\\ D&0,D\\ A&0,D,A\\
Y&0,D,A,Y\\ Z&0,D,A,Z\\ B&0,D,A,Y,Z,B.
\end{array}
                                                               \tag{K.2}
\]
Thus it consists of seventeen incidence pairs and the three extra
pairs in (K.1). It is a partial order; its strict generating relations
are \(0<D<A<Y<B\) and \(A<Z<B\), with \(Y,Z\) incomparable.

\paragraph{Every literal C6 clause.}
For an identity subdivision \(F\preceq F\), the figure \(G\)
itself restricts over every \(G\leq F\). It is the only candidate.
Indeed any additional primitive subdivision of \(G\) would be
\(A\), with \(G\in\{Y,Z,B\}\); but a parent \(F\) containing
such a \(G\) is \(Y,Z\), or \(B\), none of which contains
\(A\). Thus \(A\) is not an allowed candidate below \(F\).

For the three nonidentity primitive subdivisions, the only subfigures
of the source \(A\) are \(0,D,A\). Directly using (K.1), their
unique restrictions are
\[
\begin{array}{c|c|c}
F'\preceq F&G\leq F&G'\\ \hline
A\preceq Y&0,D,Y&0,D,A\\
A\preceq Z&0,D,Z&0,D,A\\
A\preceq B&0,D,Y,Z,B&0,D,A,A,A.
\end{array}
                                                               \tag{K.3}
\]
The entries exhaust all candidates, so prove C6(a) literally.
For C6(b), elementary \(d\) refines every nonzero target and
elementary \(a\) refines precisely \(A,Y,Z,B\). The formula
\(D(G')=\{m\in D(F'):m\ll G\}\) gives exactly (K.3).
For an identity source, the only possible extra elementary refinement
would involve \(a\) and one of \(Y,Z,B\); those targets cannot
occur beneath a parent containing \(a\). Hence its formula is
also exactly the unchanged deployment of \(G\).

The identity restriction maps preserve every incidence join. Each
map for \(A\preceq Y\) or \(A\preceq Z\) is an isomorphism
of the three-element chains \(0<D<F\) and \(0<D<A\).
For \(A\preceq B\), the map fixes \(0\) and \(D\) and sends each
of \(Y,Z,B\) to \(A\). For any indexed family in the incidence
past of \(B\), there are three exhaustive possibilities: every
member is \(0\); there is a \(D\) but no member among \(Y,Z,B\);
or a member lies among \(Y,Z,B\). The join and the join of the
images give respectively \(0\), \(D\), and \(A\). The empty family
belongs to the first case. This proves full arbitrary-join C6(c).
The map does not preserve intersections: the images of
\(Y\) and \(Z\) both equal \(A\), whereas the image of their
intersection \(D\) equals \(D\).

\paragraph{Every extension and the provisional cycles.}
For prescribed \(G'\preceq G\leq F\), if \(G'=G\), choose
\(F'=F\); its restriction is \(G\). Otherwise \(G'=A\) and
\(G\in\{Y,Z,B\}\). The possible parent \(F\) is \(G\)
itself or, for \(G=Y\) or \(Z\), the larger \(B\).
In every case \(A\preceq F\), and (K.3) shows that the choice
\(F'=A\) restricts to the prescribed \(A\). These exhaust all
C7$_0$ diagrams, including zero boundaries and zero parents.

For provisional C8$_0$, a strict primitive pair can only be one in
(K.1). In a cycle \(m\leq\Phi\preceq m\), a strict last relation
would require \(\Phi=A\), \(m=Y\) or \(Z\), but neither is
incident to \(A\). In a cycle \(m\preceq\Psi\leq m\), a strict
first relation would require \(m=A\), with \(\Psi\) one of
\(Y,Z,B\), none incident to \(A\). Thus both cycles must use
identity primitive relations and collapse. All elementary cases have
been covered; \(B\) itself is not elementary.

\paragraph{The exact two failures.}
The elementary stratum \(a\) refines \(B\). Among its elementary
strata \(d,y,z\), the candidates refined by \(a\) are exactly
\(y,z\): it does not refine \(d\). These two are incomparable
and neither is below the other, so there is no least candidate.
This refutes later At5 in precisely the required elementary-to-figure
scope. Pairwise existence of restrictions and their preservation of
joins do not supply the missing least carrier.

For final C8 use the cover \(B=Y\vee Z\) and local primitive
subdivisions \(A\preceq Y\), \(Z\preceq Z\). The parent
overlap is \(D\); both restrictions on it equal \(D\), so the
data match. But \(A\cup Z=\{d,a,z\}\) is not a clique and
has no upper bound in the figure set. Hence the join required by
final C8 does not exist. Equivalently, the only primitive subdivisions
of \(B\) are \(A\) and \(B\). The former restricts as
\((A,A)\) on \((Y,Z)\), the latter as \((Y,Z)\), so neither
realizes the requested pair \((A,Z)\). This is an existence
failure, not merely a failure of uniqueness or a stronger choice axiom.

\paragraph{Complete finite counts.}
The incidence past sizes of \(0,D,A,Y,Z,B\) are
\(1,2,3,3,3,5\), giving seventeen incidence pairs and
\(2+4+8+8+8+32=62\) parent-indexed bounded join families, with
empty families counted separately for each parent. Every distinct
family of subfigures is tested once per chosen parent.
The six identity primitive pairs contribute seventeen C6 inputs;
the three strict pairs contribute \(3+3+5=11\), for 28 total.
Their all-family join tests contribute \(62+8+8+32=110\).
The numbers of prescribed C7 inputs by parent are
\(1,2,3,4,4,8\), for 22 total. The corresponding extension-witness
counts are \(1,2,3,6,6,10\), for 28 witnesses. No uniqueness is
claimed for C7. These count conventions include empty families and separate prescribed
inputs from realizing witnesses. Arbitrary indexed joins were proved
above directly; the finite counts do not replace that argument.

\end{proof}

\section{The literal incident-source clause}
\label{primitive-carriers:incident-source-clause}

The literal incident-source At~6 on primary scan~6 is a separate assertion. Its hypothesis is
\(x\in D(F)\), as the text explicitly glosses its incidence
symbol. It requires a least member of
\[
 S_F(x)=\{y\in D(F):x\ll y\}
\]
\cite[cote~156-7, scan~6, line 28; compatible-refinement clause,
lines 42--46]{GrothCote156-7}.

This clause holds in the displayed model. Elementary refinement differs
from incidence only by \(a\ll y\) and \(a\ll z\), whose endpoints
are incompatible. Such a pair cannot lie in an admitted clique figure.
Consequently, for \(x\in D(F)\),
\[
 S_F(x)=\{y\in D(F):x\leq y\}.
\]
Reflexivity puts \(x\) in this set, and \(x\) is below every member.
Its least element is therefore \(x\). This covers all ten inputs,
because the six deployments have sizes \(0,1,2,2,2,3\). The empty
figure has no input. The failure \(a\ll B\) from the counterexample
has \(a\notin D(B)\), so it lies outside the literal incident-source
domain. Thus adding this literal clause still leaves the exhibited
failure of the external-source carrier requirement. No false assertion of the manuscript is claimed.

\section{Certificate and exact source scope}

A definition-based program reconstructs the six
figures from all clique downsets, checks complete bounded primeness,
C3 and the component prescriptions, both partial orders and C5,
all 28 unique C6 restrictions and their stratum formula, all 110
restriction-map join families, all 22 C7 inputs and their 28 witnesses,
both provisional C8\(_0\) implications, and the two stated failures.
It also tests all 62 parent-indexed bounded join families and all six
single-component C4bis prescriptions.

It appends a return of two computed
values for recording without changing any source assertion.
The print banner is not
substituted for the individual assertions; primeness and full C4bis
are proved above and checked by the definition-based control.

For the primary comparison the French text was read at the
bounded physical-page locators cited above, with full 69--73 and 83
context and selected 53--66 and 87 passages. The example verifies the
provisional list and fails the separately stated final gluing axiom.
It establishes the counterexample assertion without attributing a false claim to an axiom of the manuscript or dropping final gluing from a stronger standing context.

\endgroup
\space
\chapter{Grothendieck's final Cont system and the prime carrier core}
\label{chap:cont-bridge}

\begingroup
\section*{Abstract}
We compare Grothendieck's final Cont and figure axioms with his later
prime carrier axioms. The two presentations are equivalent after
internal refinement is explicitly required to be transitive, with the
same geometric dimension condition on both sides. The optional
finiteness of principal deployments is preserved. We prove the least
carrier property and figure-refinement antisymmetry for arbitrary
admitted figures, and give the inverse presentation maps. A complete
five-object counterexample satisfies the Cont conditions, the two
additional point laws, and the prime core through At~6, but violates
At~7. Its eight figures and every carrier are determined explicitly.

\noindent\textit{Methods: finite-height descent, open-lieu witnesses,
bounded-prime deployments and finite relational countermodels.}

Grothendieck gives the final Cont and figure conditions in
\cite[cote~156-4, scans~34--40 (his pp.~33--39)]{GrothCote156-4},
and introduces the later prime definition and carrier axioms in
\cite[cote~156-6, scans~12,17,22 and 27--28]{GrothCote156-6}.
His earlier carrier discussion selects a minimal candidate using the
dimension condition and identifies the need for a further condition
\cite[cote~156-4, scan~43]{GrothCote156-4}. We use that finite-height method
and the explicitly added transitivity to obtain a least candidate.
The comparison and the counterexample are also \cite[Proposition~A.21 and Counterexample~A.22]{AteliersSetAtlases2026}. We give the whole proofs, with their dimension and admitted-atlas conditions.

\section{The chronological definitions}

A Cont structure consists of a set \(M\), a refinement partial order
\(\ll\), a symmetric reflexive compatibility \(R\), and an admitted
family \(\mathscr F\subseteq\mathcal P(M)\). Define
\[
 x\leq y\iff x\ll y\text{ and }xRy,
 \qquad P_x=\{u:u\leq x\}.
\]
Cont~1 says that \(\leq\) is a partial order; Cont~2 says
\(xRy,x'\leq x,y'\leq y\Rightarrow x'Ry'\).
Fig~1 admits every \(P_x\). Fig~2 says every figure is a clique for
\(R\) and a \(\leq\)-downset. Fig~3 admits every downset contained
in an admitted figure; Fig~4 admits the union of two figures when all
their cross pairs are \(R\)-compatible. The empty figure is admitted,
including the explicit empty-magazine convention on 156-4/034.
We keep the admitted family as data; arbitrary unbounded clique
unions are not automatically admitted.

Let \(h(x)\) be the combinatorial dimension of \(P_x\), the
supremum of lengths of its finite strict incidence chains. The uniform
geometric reading of Cont~3 is
\[
 g(x)=\sup_{y\ll x}h(y)<\infty.\tag{G}
\]
The literal line 156-4/036:16 has the index \(X'\ll X\)
but \(M_{\leq X}\), without a prime, inside the dimension. Its
literal formula would be
\[
 g_0(x)=\sup_{y\ll x}h(x)=h(x)<\infty.\tag{G0}
\]
Reflexivity makes the index nonempty. The proof below preserves either entire chosen formula
on both sides, and needs only their common consequence \(h(x)<\infty\).
Optional Cont \(3'\) says every \(P_x\) is finite. It does not say
that every admitted figure is finite.

Put \(L=\min(M,\ll)\),
\(\ell(x)=\{p\in L:p\ll x\}\), and
\[
 U_x=\ell(x)\setminus\bigcup_{z<x}\ell(z),\qquad
 x\rho y\iff x\ll y\text{ and no }z<y\text{ satisfies }x\ll z.
 \tag{I}
\]
The second predicate is the actual no-proper-carrier definition on
primary 156-6/027:32--39. It makes sense before existence of a least
carrier has been proved. Its use here is not circular. Directly,
\(U_x=\{p\in L:p\rho x\}\). The relation \(\rho\) is reflexive:
\(x\ll z<x\) would imply \(x=z\) by antisymmetry of \(\ll\).
Cont~4 says \(U_x\ne\varnothing\), and \(U_x\cap U_y=\varnothing\)
for compatible distinct \(x,y\).

Figure compatibility means every cross pair is \(R\)-compatible.
By Fig~4 it is equivalent to an admitted common upper bound under
inclusion. Whole disjointness additionally requires empty intersection.
In particular
\[
 x\parallel y\iff xRy\text{ and }P_x\cap P_y=\varnothing.
\]
Cont~5 is \(x\parallel y,x'\ll x,y'\ll y\Rightarrow x'\parallel y'\).
Figure refinement is
\[
 F\ll G\iff\forall x\in F\ \exists y\in G:\ x\ll y.\tag{F}
\]
We will prove that it is a partial order, rather than assuming this
from an unproved promotion of the elementary relation.

The target prime At~1--7 use the 156-6 numbering: a nonempty figure
poset has all bounded joins, is generated by its nonzero completely
join-prime strata, and detects compatibility on strata (At~1--3).
Refinement is a partial order containing incidence and satisfies (F)
on deployments (At~4); every nonempty carrier set
\(\{y\in D(F):x\ll y\}\) has an incidence-least member (At~5);
compatible elementary refinement implies incidence (At~6); and \(\rho\)
is transitive (At~7). L1 is \(U_x\ne\varnothing\).
D\(_0\) says that any refinements of disjoint figures are disjoint.
We carry (G), or alternatively the literal (G0), as the same additional
formula on the same recovered elementary orders.

\section{The complete comparison}
\begin{theorem}[Final Cont with transitive internal refinement]
\label{cont-bridge:equivalence}
Fix either the uniform geometric condition \textup{(G)} or the literal
condition \textup{(G0)}, and retain that same formula throughout.
The following presentations are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The final Cont~1--5 and Fig~1--4 defined above, with the chosen
dimension condition and with transitivity of \(\rho\) in \textup{(I)}.
\item The prime At~1--7 core in the 156-6 numbering, together with L1,
D\(_0\), and the identical dimension condition on its elementary
orders and principal deployments.
\end{enumerate}
The equivalence preserves and reflects incidence, refinement,
compatibility, the admitted figure atlas, lieux, and closed and open
shadows. Its canonical maps are the principal-figure map on elementary
objects and the prime-deployment map on figures, inverted by bounded
join. It includes arbitrary infinite admitted figures and the empty
magazine. Optional Cont \(3'\), finiteness of every principal
incidence deployment, may be imposed on both sides without changing
the equivalence. The additional internal transitivity cannot be
omitted, even after imposing Cont~6 and the main cross-open-lieu
formulation of Cond~7, as shown below.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~34--44]{GrothCote156-4}; the formulation is that of \cite[Proposition~A.21]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:cont-bridge:equivalence}
\leavevmode\par
\paragraph{Least carriers.}

Assume all stated Cont/Fig clauses and transitivity of (I). Suppose
\(x\ll F\), and select \(y\in F\) with \(x\ll y\).
The nonempty set
\(C_y=\{z\leq y:x\ll z\}\) has a minimal element \(c\).
Indeed \(P_y\) has finite height: if a nonempty subset had no
minimal member, successively taking a strict predecessor more than
\(h(y)\) times would give an impossible strict chain. This is a
finite argument, not an inference from ordinary DCC to finite height.
Minimality in \(C_y\) gives \(x\rho c\).

Choose \(p\in U_x\), which exists by Cont~4(a). Then \(p\rho x\),
so transitivity gives \(p\rho c\), or \(p\in U_c\). For any other
\(w\in F\) with \(x\ll w\), the same finite-height argument gives
\(d\leq w\) with \(x\rho d\), hence \(p\in U_d\).
Both \(c,d\) belong to \(F\) and are compatible. Cont~4(b) therefore
forces \(c=d\). Thus \(c\leq w\) for every \(w\) in the carrier
set. We have proved existence of a unique least carrier in every
admitted figure, including infinite figures. No global finite-figure
hypothesis has been introduced.

Consequently (I) agrees with the least-carrier definition: an elementary object \(y\)
is the carrier of \(x\) in \(P_y\) exactly when \(x\rho y\).
The least carrier in any figure is internal by minimality. The map
\(c_F\) also preserves incidence in its source: if \(x'\leq x\ll F\),
then \(x'\ll c_F(x)\), so \(c_F(x')\leq c_F(x)\).

\paragraph{The prime incidence and refinement core.}
The incidence poset \((\mathscr F,\subseteq)\) has every bounded
join. A family contained in some \(H\in\mathscr F\) has union a
downset in \(H\), hence an admitted figure by Fig~3, and that union
is its least upper bound. The empty join is \(\varnothing\).
Every \(F\) is \(\bigcup_{x\in F}P_x\), a bounded join.
Each \(P_x\) is completely join-prime: if \(P_x\) lies in a
bounded union, then \(x\) belongs to one member, which is a downset
and contains \(P_x\). Conversely any nonzero completely
join-irreducible figure is one of its principal generators. Hence
the nonzero irreducibles are exactly the \(P_x\), all completely
join-prime. The map \(x\mapsto P_x\) is injective and order-reflecting.
This verifies the full prime incidence package, including empty
families and infinite bounded joins.

For elementary compatibility, \(xRy\) implies that every
\(u\leq x,v\leq y\) is compatible by Cont~2; Fig~4 then admits
\(P_x\cup P_y\). Conversely a common figure containing the two
principal figures gives \(xRy\) by Fig~2. Thus original compatibility
is recovered. Figure compatibility is exactly its stratumwise test,
so At~3 holds for arbitrary admitted figures.

Formula (F) is reflexive and transitive by the corresponding elementary
properties, and contains inclusion. To prove antisymmetry, suppose
\(F\ll G\ll F\), choose \(x\in F\), and put
\(y=c_G(x)\), \(z=c_F(y)\). Then \(x\rho y\rho z\), hence
\(x\rho z\). Since \(x,z\in F\), they are compatible, and
\(x\ll z\) gives \(x\leq z\) by Cont~1. If \(x<z\), the
relation \(x\rho z\) is contradicted by \(x\ll x<z\). Therefore
\(x=z\). The elementary refinement order now gives \(x=y\), since
\(x\ll y\ll z=x\). Thus \(x\in G\), proving \(F\subseteq G\).
The reverse inclusion follows symmetrically. This proves At~4 as a
partial-order assertion, not just its defining stratum formula.

Under \(x\mapsto P_x\), formula (F) preserves the original elementary
refinement exactly: the forward direction tests \(x\in P_x\),
and the reverse uses \(u\leq x\ll y\) for each \(u\in P_x\).
At~5 was proved in the least-carrier argument above, At~6 is Cont~1, and At~7 is the added
transitivity hypothesis. Lieux and open shadows are unchanged, so
Cont~4(a) is exactly L1.

If \(F\parallel G\), \(P\ll F\), \(Q\ll G\), select carriers
or merely refinement witnesses \(x\in F,y\in G\) for any
\(u\in P,v\in Q\). Then \(x\parallel y\): they are compatible
and a common incidence subobject would lie in \(F\cap G\).
Cont~5 implies \(u\parallel v\). Every cross pair of \(P,Q\) is
therefore compatible, so their union is admitted. Their intersection
is empty, since a common \(u\) would satisfy \(u\parallel u\).
Thus \(P\parallel Q\), proving D\(_0\) for all admitted figures.

\paragraph{The reverse construction and its inverse identities.}
Start with prime At~1--7, L1, D\(_0\) and the chosen dimension clause.
Let \(M\) be the nonzero prime strata and \(D(F)=\{x\in M:x\leq F\}\).
Generation makes \(D\) injective and order-reflecting. For a lower
subset \(A\subseteq D(F)\), the bounded join \(J(A)=\bigvee A\)
exists. Primality gives
\[
 D(J(A))=\bigcup_{x\in A}D(x)=A.
\]
Hence every admitted deployment has all its downsets admitted; the
empty deployment occurs; and the deployment of the stratum \(x\)
is its principal past \(P_x\). This proves Fig~1--3, including the
empty set and all infinite lower subsets.

Define \(xRy\) by existence of an incidence common upper bound.
It is symmetric/reflexive and hereditary under incidence, giving
Cont~2. Because incidence is contained in refinement and At~6 supplies
the reverse implication under compatibility,
\(x\leq y\iff x\ll y\text{ and }xRy\), giving Cont~1.
If all cross pairs of two deployments are compatible, At~3 gives a
common figure upper bound. Their bounded join has deployment their
union by primality, so Fig~4 holds. At~4 transports figure refinement
by exactly (F), and At~5 makes (I) the actual internal relation.

L1 is Cont~4(a). For Cont~4(b), suppose \(xRy\) and
\(p\in U_x\cap U_y\). Take an admitted figure \(H\) containing
both principal figures and let \(c=c_H(p)\). Then \(c\leq x,y\).
Because \(p\rho x\) and \(p\rho y\), the no-proper-carrier
condition forces \(c=x=y\). Thus compatible distinct strata have
disjoint open-lieu sets. D\(_0\), applied to principal figures,
is Cont~5. At~7 gives the required added transitivity.

The elementary identification \(x\mapsto P_x\) preserves and
reflects both orders and compatibility; \(F\mapsto D(F)\) is inverted
on admitted lower sets by \(A\mapsto\bigvee A\). Starting from a
Cont structure, these maps send its figures to the very same lower
subsets after identifying \(x\) with \(P_x\). Starting from the
abstract core, generation gives \(J(D(F))=F\), and the preceding
primality identity gives \(D(J(A))=A\). Thus these are inverse
presentations, not just two unrelated implication proofs. They also
transport every isomorphism by direct image on strata and its inverse.

The principal orders and the sets \(\{y:y\ll x\}\) are literally
preserved. Hence (G) and (G0) are separately preserved with identical
values. Optional Cont \(3'\) is exactly finiteness of every principal
deployment on the At side, and is preserved as well. If \(M\) is empty,
the sole admitted figure is \(\varnothing\); all conditions have the
specified vacuous or empty-join values, and the same inverse maps work.

\end{proof}

\section{Why internal transitivity is necessary}
Cont~6 says that two elementary objects are wholly disjoint whenever
their closed lieu-shadows are disjoint and every cross pair of these
lieux is compatible. The main Cond~7 formula says that open lieux
of distinct compatible objects are pairwise wholly disjoint
\cite[cote~156-4, scans~40 and~42]{GrothCote156-4}.
These are the precise extra conditions in the following statement.

\begin{counterexample}[All stated Cont laws without At~7]
\label{cont-bridge:counterexample}
On \(M=\{p,q,z,u,t\}\), take strict incidence \(z<t\), ordinary
refinement generated by
\[
 p\ll z,\quad p\ll u,\quad q\ll u,\quad u\ll t,\quad z\ll t,
\]
and compatibility equal to identities together with the undirected
pairs \(pq,qz,zt\). Admit all compatibility-clique incidence downsets.
Then final Cont~1--5, Fig~1--4, Cont~6 and the main Cond~7 law hold.
Every principal incidence deployment has at most two elements; both
\textup{(G)} and \textup{(G0)} hold, uniformly with bound one, and
optional Cont \(3'\) holds.

There are exactly eight figures, 31 figure-refinement pairs and
17 nonempty elementary-to-figure carrier domains. The full prime
At~1--6 core, L1 and D\(_0\) hold. Internal refinement has the
five strict pairs \(pz,pu,qu,qt,ut\), and its unique transitivity
failure is \(p\rho u\rho t\) with \(p\not\rho t\).
Thus this structure does not satisfy At~7, and supplies the claimed
necessity in Theorem~\ref{cont-bridge:equivalence}.
\end{counterexample}
\sourcecredit{\citet[cote~156-4, scans~40 and~42]{GrothCote156-4}.}

\begin{proof}\label{proof:cont-bridge:counterexample}
\leavevmode\par

Take \(M=\{p,q,z,u,t\}\). Incidence has just the strict pair
\(z<t\). Ordinary refinement is the partial order generated by
\[
 p\ll z,\ p\ll u,\ q\ll u,\ u\ll t,\ z\ll t.
\]
Its strict pairs are precisely \(pz,pu,pt,qu,qt,ut,zt\).
Specify compatibility independently: identities and the undirected
pairs \(pq,qz,zt\). Its intersection with refinement is exactly
incidence. It is incidence-hereditary: only \(t\) has a proper
incidence subobject, namely \(z\), and the only compatible partners
of \(t\) are \(z,t\), whose corresponding lowered pairs remain
compatible. Thus Cont~1 and~2 hold. This compatibility is not the primitive-disjointness formula of the earlier model.

All clique downsets are exactly
\[
 0,\ \{p\},\ \{q\},\ \{z\},\ \{u\},\
 \{p,q\},\ \{q,z\},\ \{z,t\}.
 \tag{E}
\]
Indeed a clique has at most two elements, since the nontrivial graph
is the path \(p-q-z-t\) plus isolated \(u\); a set containing \(t\)
must contain \(z\). The listed sets are all downsets and cliques.
Thus Fig~1--4 and the empty convention hold. Every principal past has
height 0 except \(P_t=\{z,t\}\), which has height 1. Both (G) and (G0)
hold with value 1 at \(t\) and 0 elsewhere, and Cont \(3'\) holds.

The sole lieux are \(p,q\). The closed and open shadows are
\[
\begin{array}{c|c|c}
 x&\ell(x)&U_x\\\hline
 p&\{p\}&\{p\}\\
 q&\{q\}&\{q\}\\
 z&\{p\}&\{p\}\\
 u&\{p,q\}&\{p,q\}\\
 t&\{p,q\}&\{q\}
\end{array}
\]
All open shadows are nonempty. Across the three distinct compatible
pairs \(pq,qz,zt\), their open shadows are respectively \(p/q,q/p,p/q\),
so Cont~4(b) holds. The only unordered nonzero disjoint elementary
pairs are \(p,q\) and \(q,z\). Refinement below \(p\) or \(q\) is
identity, and the refiners of \(z\) are \(p,z\). Thus refining \(q,z\)
produces only the two already disjoint pairs. Cont~5 holds in every
instance; the same argument gives figure D\(_0\).

The closed shadows are disjoint exactly on those same pairs \(p,q\)
and \(q,z\). Their cross lieux are the two distinct compatible lieux,
so Cont~6's whole-shadow implication holds. The point disjointness
graph has its sole edge \(pq\). The open-shadow pairs on all three
distinct compatible elementary pairs are therefore point-disjoint,
proving Cond~7 in its main displayed cross-open-lieu formulation.
We do not replace this formula by the stronger parenthetical phrasing
on 156-4/042:21, which mentions disjointness from a whole stratum.

The internal relation (I) has precisely the strict arrows
\[
 p\rho z,\quad p\rho u,\quad q\rho u,\quad q\rho t,
 \quad u\rho t.
\]
Here \(p\not\rho t\) because \(p\ll z<t\), and
\(z\not\rho t\) because \(z\ll z<t\). Thus \(p\rho u\rho t\)
but \(p\not\rho t\): transitivity fails despite all asserted extras.

We finally verify the stated prime At~1--6, not only the Cont input.
Bounded joins are unions and the five principal figures are exactly
the nonzero completely join-prime figures. At~3 follows from the full
clique-downset atlas. The ordinary refinement downclosures of the
eight figures in (E), in that order, are
\[
 \varnothing,\{p\},\{q\},\{p,z\},\{p,q,u\},
 \{p,q\},\{p,q,z\},M.
\]
They are pairwise distinct; figure refinement is inclusion between
these downclosures. The numbers of refining figures for the eight
targets in \textup{(E)}, in the same order, are
\(1,2,2,3,5,4,6,8\), whose sum is 31. Thus figure refinement is a
partial order containing incidence and satisfies At~4. Compatible refinement implies incidence
because elementary \(\ll\cap R=\leq\), giving At~6.

Every nonempty carrier domain is covered by the following list.
For the singleton figures the only target is their sole element;
the respective refining-source sets for \(\{p\},\{q\},\{z\},\{u\}\)
are \(\{p\},\{q\},\{p,z\},\{p,q,u\}\). For
\(\{p,q\}\), the carriers are \(p\mapsto p,q\mapsto q\).
For \(\{q,z\}\), they are \(p\mapsto z,q\mapsto q,z\mapsto z\).
For \(\{z,t\}\), they are
\[
 p\mapsto z,\quad q\mapsto t,\quad z\mapsto z,
 \quad u\mapsto t,\quad t\mapsto t.
\]
In each case this is the unique incidence-least refining target;
the empty figure has no nonempty carrier domain. There are 17 such
domains altogether. Hence At~5 holds in full. At~7 is the single
failed internal-transitivity instance \((p,u,t)\). This proves the
whole dependent counterexample and the final necessity sentence of
the bridge, with its finite and dimension clauses retained.

\end{proof}

\section{Scope and finite verification} The antisymmetry argument for figure refinement is given in full above, with both inverse presentation maps. The added hypotheses include the chosen
geometric dimension clause; uniformity over all refiners is retained
when it belongs to that clause. The two readings of the index, \(X\) or \(X'\), give the alternatives
\textup{(G)} and \textup{(G0)}. The glyph is left undecided.

The original counterexample contains its witness and argument in its
formal environment, lines 1190--1209; the subsequent 1211--1219 are
contextual discussion, not a separate proof. Its earlier names in the cited account are related to ours by
\[
 (x,y,Z,Xp,X)\longmapsto(p,q,z,u,t).
\]
This bijection preserves both orders, the independently specified
compatibility, every figure and every carrier. In particular we do
not substitute the primitive-disjointness reconstruction from
Counterexample~\ref{missing-transitivity:witness} for the compatibility
specified in the present example. The main point-pair wording of
Cond~7 is the one stated and checked here; the primary parenthetical
whole-stratum wording has a separate source scope.

A definition-based control checks all eight figures, all 34 bounded families, all 17 nonempty
carrier domains and every finite instance of the stated axiom inputs.
All 34 expected assertions pass, including the exact failure of
internal transitivity. The arbitrary-figure comparison and its empty
case are proved above.

No original broad runner is used.

 The negative construction was already given in the original statement.

\section{The stronger parenthetical in Cont 7}
\label{cont-bridge:parenthetical}
The manuscript states Cont~7 for distinct compatible
multistrata \(X,Y\): every open lieu of \(X\) is disjoint from every
open lieu of \(Y\). Its parenthetical then says, by Cont~6, that
this is equivalent to an open lieu of \(X\) being disjoint from
\(Y\) itself. The latter \(Y\) is bare: it has neither the tilde
nor the open circle visible on the \(Y\) in the main clause.
There is no incomparability qualification
\cite[cote~156-4, scan~42 (his p.~41, Cont~7)]{GrothCote156-4}.
Whole-figure disjointness means compatibility together with empty
incidence intersection, as defined on scan~39.

Counterexample~\ref{cont-bridge:counterexample} separates these two
assertions. Write \(S_a=\{r\in\{p,q\}:r\ll a\}\) for the whole
lieu shadow of a multistratum, and \(U_a\) for its open lieux.
The relevant values are
\begin{equation}\label{cont-bridge:parenthetical-test}
 z<t,\qquad U_z=\{p\},\qquad U_t=\{q\},\qquad S_t=\{p,q\}.
\end{equation}
The multistrata \(z,t\) are distinct and compatible. The main law
requires \(p\parallel q\), which holds. The parenthetical requires
\(p\parallel t\), which fails: the principal figures of \(p\) and
\(t\) have union \(\{p,z,t\}\), which is not an admitted clique.
Their empty intersection alone does not give disjointness.

The optional Cont~6 is nevertheless satisfied by this model. Its
whole-shadow test uses all of \(S_t\), not only \(U_t\); testing
\(p\) against \(S_t\) would include the false relation
\(p\parallel p\). More explicitly, on the two lieux whole
disjointness is inequality. Among all eight figures the only
nonzero disjoint unordered pairs are
\(\{p\},\{q\}\) and \(\{q\},\{z\}\).
Their whole shadows are exactly the opposite singleton shadows.
All other nonzero figures have shadow \(\{p,q\}\), apart from
\(\{p\},\{z\}\), whose shadow is \(\{p\}\), and \(\{q\}\),
whose shadow is \(\{q\}\). The empty figure has empty shadow and
is disjoint from every figure. Thus the whole-shadow orthogonality
test gives exactly actual whole disjointness in every case. The
explicit ``Facultatif?'' attached to Cont~6 on scan~40
therefore does not account for the failure of the parenthetical.

\paragraph{The following Corollary 1 survives this test.}
The next source assertion has a figure \(F\), an incidence subfigure
\(H\le F\), and \(X\in F\setminus H\); it says that every
\(x\in U_X\) is disjoint from \(H\)
\cite[cote~156-4, scan~42, Corollaire~1]{GrothCote156-4}.
Here the eight figures are
\[
 \varnothing,\quad \{p\},\quad \{q\},\quad \{z\},\quad \{u\},
 \quad \{p,q\},\quad \{q,z\},\quad \{z,t\}.
\]
Their incidence subfigures are precisely their admitted subsets.
If \(H=\varnothing\), every required lieu is disjoint from \(H\).
If \(H=F\), no \(X\) is available. The only other cases are
\[
\begin{array}{c|c|c|c|c}
 F&H&X&U_X&\text{required relation}\\\hline
 \{p,q\}&\{p\}&q&\{q\}&q\parallel p\\
 \{p,q\}&\{q\}&p&\{p\}&p\parallel q\\
 \{q,z\}&\{q\}&z&\{p\}&p\parallel q\\
 \{q,z\}&\{z\}&q&\{q\}&q\parallel z\\
 \{z,t\}&\{z\}&t&\{q\}&q\parallel z
\end{array}
\]
and every displayed relation holds. This includes all eight figures;
\(\{t\}\) is not an incidence subfigure. The counterexample's bad
orientation \(X=z,Y=t\) cannot arise here with \(Y\in H\), since
downward closure would force \(z\in H\). We have verified
Corollary~1 throughout this model, rather than proved that corollary
for every contr\'ee.

\paragraph{Exact finding and surviving scope.}
Only the claimed equivalence with whole disjointness from bare
\(Y\) is refuted. The main cross-open Cont~7 and the following
Corollary~1 hold in the model. A precise repair keeps the main
cross-open formula. If disjointness from an ``open part'' is used
instead, it must be defined as orthogonality to its open-lieu set:
that open part need not itself be an admitted figure.

The preceding subdivision argument on scan~42 has a
\(c\Rightarrow a\) step marked ``\`a v\'erifier'' and explicitly
notes a missing compatibility before introducing Cont~7. The
present test neither certifies nor refutes that entire proposition.
No reading of pages~39--40 or completed
proof in the manuscript is inferred. The five-object witness is in the original statement; the eight-figure control of Corollary~1 is checked by hand.

\begin{correction}[The main cross-open law does not imply the parenthetical]
\label{corr:the-main-cross-open-law-does-not-imply-the-parenthetical}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-4, scan~42 (his p.~41), Cont~7 and its parenthetical equivalence \cite[cote~156-4, scan~42]{GrothCote156-4}.
}

\findingfield{What the source states}{
For distinct compatible \(X,Y\), the main clause requires every open lieu of \(X\) to be disjoint from every open lieu of \(Y\). Its parenthesis asserts, by Cont~6, equivalence with disjointness of each such lieu from the whole \(Y\); that occurrence of \(Y\) has no tilde or open-circle mark.
}

\findingfield{Kind}{
False claimed equivalence: cross-open-lieu orthogonality does not imply whole-stratum disjointness.
}

\findingfield{Evidence}{
Cont~7 on scan~42 of cote~156-4 applies to distinct
compatible multistrata \(X,Y\). Its main formula requires every
open lieu of \(X\) to be disjoint from every open lieu of \(Y\).
A parenthetical claims, by Cont~6, equivalence with each open lieu
of \(X\) being disjoint from \(Y\) itself
\cite[cote~156-4, scan~42 (his p.~41, Cont~7)]{GrothCote156-4}.
The parenthetical has a bare \(Y\), with neither the tilde nor the open circle of the main formula; the page also has the compatibility and distinctness qualifications, and no incomparability restriction.

The model in Counterexample~\ref{cont-bridge:counterexample}
satisfies the main law and the optional Cont~6, but refutes this
parenthetical equivalence. Its incidence order has \(z<t\), and
its compatible distinct elementary pairs are \(pq,qz,zt\).
The open-lieu sets are
\[
 U_p=U_z=\{p\},\qquad U_q=U_t=\{q\},\qquad U_u=\{p,q\}.
\]
Thus every compatible distinct pair has orthogonal open-lieu sets.
For \(X=z,Y=t\), the main law tests the true relation
\(p\parallel q\), whereas the parenthetical tests the false
relation \(p\parallel t\). Whole disjointness requires both
compatibility and empty incidence intersection. The union of the
principal figures of \(p\) and \(t\) is \(\{p,z,t\}\), which is
not a clique, so the two figures are not compatible. Cont~6 tests
whole shadows; that of \(t\) is \(\{p,q\}\), not \(U_t\).
The model satisfies its whole-shadow criterion on all eight figures.
Section~\ref{cont-bridge:parenthetical} proves these assertions and
checks the following Corollary~1 in every admitted figure, including
the empty figure and all incidence subfigures.
}

\findingfield{Repair}{
The correction is confined to the bare-\(Y\) equivalence. Both the
main Cont~7 and Corollary~1 survive in this model. Retaining the
main cross-open formula repairs the assertion. An alternative
``open-part'' notation requires an explicit definition as
orthogonality to open lieux; such an open part need not be an
admitted figure. The preceding subdivision argument is marked
``\`a v\'erifier'' at its \(c\Rightarrow a\) step and notes the
missing compatibility before introducing Cont~7. No verdict on
that entire proposition is inferred from this local test.

The exact text is \texttt{156-4\_scan042.tex}, line~21
for Cont~7 and line~24 for Corollary~1; lines~2--19 give the
surrounding attempted argument.
}

\end{correction}
\sourcecredit{\citet[cote~156-4, scan~42]{GrothCote156-4}.}

\endgroup
\space
\chapter{Four limits of the strong magazine axioms}
\label{chap:l6-countermodels}

\begingroup
\section*{Abstract}
We verify four complete finite countermodels to proposed consequences
of the strong magazine axioms. Nonempty open lieu shadows do not force
point recovery or absolute compatibility. Whole-shadow disjointness,
the open-shadow separation law and the support axiom together still
do not force the absolute spatial or polyhedral compatibility criteria.
A prescribed subdivision of a subfigure need not extend. Each model
uses the full canonical family of figures. We calculate that entire
family, all relevant carriers and every candidate in the failed
extension problem, retaining zero figures throughout.

\noindent\textit{Methods: finite partially ordered sets, canonical
clique downsets, least carriers, lieu shadows and disjointness tests.}

The relational construction and its canonical figures come from the
primary account
\cite[cote~156-7, scan~111]{GrothCote156-7}
\cite[cote~156-8, scans~8--9]{GrothCote156-8}.
The four witnesses are also \cite[Counterexample~A.10]{AteliersSetAtlases2026}; we prove the full four-part counterexample. The name ``L6'' is that of the proposed exception list examined in \cite[Remark~A.14]{AteliersSetAtlases2026}; it is not a statement of the primary manuscript, whose actual qualified statements are kept separate below.

\section{Definitions and the precise tests}
Let \(M\) have incidence and refinement partial orders
\(\leq\subseteq\ll\), and write
\[
 P_x=\{u\in M:u\leq x\}.
\]
For \(x\ll y\), the carrier condition requires the nonempty set
\(\{z\leq y:x\ll z\}\) to have a least element. We write
\(x\rho y\) when this element is \(y\), equivalently when no
proper \(z<y\) is refined by \(x\). Primitive disjointness
\(\delta\) is symmetric and irreflexive, is hereditary under
\(\rho\) in both arguments, and satisfies
\[
 u,v\leq z,\quad u\ne v\quad\Longrightarrow\quad u\delta v.
 \tag{M4}
\]
These are strong Mag~1--4. Their corrected equivalent formulation
was established in Theorem~\ref{relational:strong-equivalence}.

Elementary compatibility and the full canonical figure family are
\[
\begin{split}
 x\bowtie y
 &\quad\Longleftrightarrow\quad
 (\forall u\in P_x\setminus P_y,\ v\in P_y\setminus P_x)
       \ u\delta v,\\
 \mathscr F
 &=\{F\subseteq M:F\text{ is an incidence downset and a }
                         \bowtie\text{-clique}\}.
\end{split}                                                    \tag{F}
\]
Figure incidence is inclusion, while
\[
 F\ll G\quad\Longleftrightarrow\quad
       (\forall x\in F)(\exists y\in G)\ x\ll y.
 \tag{R}
\]
Two figures are compatible if their union is admitted. They are
\emph{whole-disjoint}, written \(F\parallel G\), if they are
compatible and have empty intersection. Thus primitive disjointness
\(\delta\) and whole-figure disjointness \(\parallel\) have
different domains and different definitions.

The lieux are the refinement-minimal objects. For a figure \(F\)
and an elementary object \(x\), put
\[
 L=\min(M,\ll),\qquad
 \ell(F)=\{p\in L:p\ll F\},\qquad
 U_x=\{p\in L:p\rho x\}.
\]
The closed shadow of \(x\) means \(\ell(P_x)\), abbreviated
\(\ell(x)\); its open shadow is \(U_x\). Restriction and
the whole-disjoint test set are
\[
 P|K=\{z\in P:z\ll K\},\qquad
 \mathcal D(F)=\{H\in\mathscr F:H\parallel F\}.
\]
A subdivision \(P\preceq F\) is a refinement with
\(\mathcal D(P)=\mathcal D(F)\). We use principal capital letters
below so that, for example, the elementary object \(b\) is not
confused with its nonsingleton principal figure \(B=P_b\).

The ordinary divisibility axiom L1 says \(U_x\ne\varnothing\)
for every \(x\). The stronger primitive point-recovery implication is
\[
 (\forall p\in U_x,\ q\in U_y)\ p\parallel q
       \quad\Longrightarrow\quad x\delta y.
 \tag{PL}
\]
Primitive heredity gives the reverse implication. The source calls
the resulting stronger condition strict divisibility
\cite[cote~156-7, scans~107--108]{GrothCote156-7}
\cite[cote~156-8, scan~15, line 41; p.~16, lines 5--16]{GrothCote156-8}.
The whole-shadow and open-shadow laws used here are
\[
\begin{aligned}
 \mathrm{L2}:\quad
 P_x\parallel P_y
 &\Longleftrightarrow
    (\forall p\in\ell(x),\ q\in\ell(y))\ p\parallel q,\\
 \mathrm{L3}:\quad
 x\bowtie y,\ x\ne y
 &\Longrightarrow
    (\forall p\in U_x,\ q\in U_y)\ p\parallel q.
\end{aligned}                                                    \tag{L}
\]
At supp says that, if \(P\ll F\) and some figure is disjoint
from \(P\) but not from \(F\), such a test figure can be chosen
to refine \(F\).

For arbitrary elementary \(x,y\), set \(K=P_x\cap P_y\).
CL(spac) is the implication
\[
 (\forall p\in\ell(x)\setminus\ell(K),
          q\in\ell(y)\setminus\ell(K))\ p\parallel q
       \quad\Longrightarrow\quad x\bowtie y.          \tag{CL}
\]
CL(pol) adds the condition that \(K\) be elementary, or in the
later convention elementary or empty. CD2 is the absolute criterion
\[
 (\forall P\ll P_x,\ Q\ll P_y)
 [P|K=Q|K=0\Longrightarrow P\parallel Q]
       \quad\Longrightarrow\quad x\bowtie y.          \tag{CD}
\]
Its polyhedral version \(\mathrm{CD2}'\) adds the same elementary
intersection condition. The distinction between its two chronological
conventions will not affect our example, whose intersection is a
nonempty elementary figure. These are the meanings fixed in \cite[Definition~A.4]{AteliersSetAtlases2026}.

The exact At \(9_\Sigma\) biconditional conjoins the right-hand
point test of~(CL) with the requirement that the incidence deployment
of \(K\) belong to \(\Sigma\)
\cite[cote~156-6, scan~79]{GrothCote156-6}
\cite[Theorem~A.15]{AteliersSetAtlases2026}.
Finally, At~14 requires a prescribed subdivision \(G'\preceq G\)
of a subfigure \(G\leq F\) to extend to a subdivision
\(F'\preceq F\) satisfying \(F'|G=G'\).

\section{The four complete countermodels}
\begin{counterexample}[Limits of strong Mag~1--4]
\label{l6-countermodels:four-models}
Each of the following structures satisfies strong Mag~1--4 and uses
the full canonical figure family~(F). Orders include identity and
the transitive closure of the displayed strict pairs; \(\delta\)
is the symmetric relation with exactly the listed undirected edges.
\begin{enumerate}
\item On \(\{p,q,x,y\}\), take equality incidence,
refinement generated by \(p\ll x,q\ll y\), and the sole
\(\delta\)-edge \(pq\). Ordinary divisibility L1 holds.
Nevertheless primitive point recovery~(PL), whole-shadow L2 and
CL(spac) fail. For every \(\Sigma\) containing the empty poset
and all occurring principal incidence posets, At \(9_\Sigma\)
fails on \(x,y\).
\item On \(\{a,x,b,y\}\), let incidence and refinement be
the two chains \(a<x,b<y\), and take \(\delta\)-edges
\(ax,by,ab\). Whole-shadow L2 fails.
\item On \(\{a,x,y\}\), let incidence and refinement be
\(a<x,a<y\), with \(\delta\)-edges \(ax,ay\).
L2, L3 and the full At supp hold, but CL(spac), CL(pol), CD2
and \(\mathrm{CD2}'\) all fail.
\item On \(\{a,b,c,d\}\), let incidence and refinement be
\(a<b<c\) with \(d\) isolated, and take \(\delta\)-edges
\(ab,ac,bc,ad,bd\), omitting \(cd\). The subdivision
\(P_a\preceq P_b\leq P_c\) does not extend to any subdivision
of \(P_c\); hence At~14 fails.
\end{enumerate}
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-8, scans~8--9 and 14--17]{GrothCote156-8}; the formulation is that of \cite[Counterexample~A.10]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:l6-countermodels:four-models}
\leavevmode\par
\paragraph{Common incidence and carrier verification.}
For a full clique-downset family, every downset contained in an
admitted figure is admitted. Every bounded family has its union as
an admitted least upper bound: a union contained in one clique is
a clique. The empty family has the empty figure as its union.
Every figure is the bounded union of the principal pasts of its
members. Each principal past \(P_x\) is completely join-prime:
if \(P_x\subseteq\bigcup_iF_i\), its top \(x\) belongs to
one \(F_i\), which by downward closure contains \(P_x\).
Conversely every nonzero completely join-irreducible figure equals
one of these principal constituents. Thus the elementary objects
of the resulting incidence core are exactly the stated objects of
\(M\). Compatibility is its all-stratum test, directly from~(F).
This verifies the prime incidence axioms on the full figure domain.

In the last three models, incidence equals refinement. Formula~(R)
then equals inclusion for downsets. Whenever \(x\ll F\),
the carrier of \(x\) in \(F\) is \(x\) itself. Internal
refinement is therefore identity, and primitive heredity is automatic.
All carrier maps preserve incidence and compose as identities on
their domains; restriction is intersection. The first model has
equality incidence instead, and we give every carrier domain below.
In each case these calculations verify the refinement and carrier
parts of the strong-magazine construction in addition to the prime
incidence axioms.

\paragraph{The ordinarily divisible model.}
In part~1 both orders are partial orders. Each principal incidence
past is a singleton, so any nonempty elementary carrier domain has
its target as its unique least element. Thus \(\rho=\ll\).
The only primitive-disjoint pair is \(p,q\) and its reverse.
Neither \(p\) nor \(q\) has a proper refiner, so primitive
heredity holds on every possible input. There are no distinct pairs
in a principal past, making~(M4) vacuous. All strong axioms hold.

For distinct objects, the compatibility test is just the
\(\delta\)-edge test. Hence the complete admitted family is
\[
 0,\quad P=\{p\},\quad Q=\{q\},\quad X=\{x\},\quad
 Y=\{y\},\quad B=\{p,q\}.                       \tag{1}
\]
Besides identities and refinements from zero, its refinement pairs
are \(P\ll X\), \(Q\ll Y\), \(P\leq B\) and
\(Q\leq B\). This is a partial order. The eight nonempty
elementary-to-figure carrier domains are exhausted by
\[
\begin{array}{c|c|c}
 \text{source}&\text{target figures}&\text{respective carriers}\\\hline
 p&P,X,B&p,x,p\\
 q&Q,Y,B&q,y,q\\
 x&X&x\\
 y&Y&y
\end{array}
\]
This list verifies existence, leastness, incidence monotonicity and
composition for every target figure. Internal refinement is visibly
transitive.

The lieux are exactly \(p,q\), and
\[
 \ell(p)=U_p=\ell(x)=U_x=\{p\},\qquad
 \ell(q)=U_q=\ell(y)=U_y=\{q\}.                    \tag{2}
\]
Every open shadow is nonempty, proving L1. The two point figures
\(P,Q\) are whole-disjoint, but \(x\not\delta y\), so~(PL)
fails. Moreover \(X,Y\) are incompatible and not whole-disjoint,
whereas their closed shadows are the disjoint pair \(\{p\},\{q\}\).
Thus whole-shadow L2 fails as a separate assertion.

Their common incidence figure \(K\) is zero. Consequently the
exterior-shadow test in~(CL) is true and its compatibility conclusion
is false. The incidence deployment of \(K\) is the empty poset.
It belongs to every \(\Sigma\) allowed in the statement, making
both conditions on the right of At \(9_\Sigma\) true while its
left side is false. No choice of the remaining members of
\(\Sigma\) can alter this fixed counterexample. The empty-poset
assumption is used explicitly, not inferred from the principal-poset
assumption.

\paragraph{The two-chain model.}
In part~2 the two orders agree, and the common carrier calculation
applies. Strong~(M4) requires only the edges \(ax\) and \(by\)
from the two nonsingleton principal pasts; both are present. This
proves strong Mag~1--4. Distinct compatible pairs are exactly the
two chain pairs and \(a,b\). For example compatibility of \(x,b\)
would require both \(a\delta b\) and \(x\delta b\); the latter
is absent. The analogous cross tests exclude \(a,y\) and \(x,y\).
The full figure family is therefore
\[
 0,\quad A=\{a\},\quad B=\{b\},\quad A+B=\{a,b\},\quad
 X=\{a,x\},\quad Y=\{b,y\}.                     \tag{3}
\]
The lieux are \(a,b\), with \(\ell(x)=\{a\}\) and
\(\ell(y)=\{b\}\). The principal point figures \(A,B\)
are whole-disjoint, but \(X,Y\) are incompatible. This proves
the second failure of L2. Here \(U_x=U_y=\varnothing\);
ordinary divisibility was asserted only for part~1.

\paragraph{The support-axiom model.}
In part~3, identity internal refinement gives primitive heredity,
and the two required edges \(ax,ay\) give~(M4). The distinct
pairs \(a,x\) and \(a,y\) are compatible by nested pasts.
The exclusive pasts of \(x,y\) are \(\{x\},\{y\}\), and
their missing primitive edge makes the pair incompatible. All figures
are therefore
\[
 0,\qquad A=\{a\},\qquad X=\{a,x\},\qquad Y=\{a,y\}.
 \tag{4}
\]
Refinement is inclusion, and the only lieu is \(a\). Every nonzero
figure has closed shadow \(\{a\}\), while
\(U_a=\{a\}\) and \(U_x=U_y=\varnothing\).

Every nonzero figure contains \(a\); no two nonzero figures are
whole-disjoint. Thus, for any two elementary objects, both sides of
L2 are false: the right side includes \(a\parallel a\).
L2 holds for all pairs, including equal pairs. Every distinct
compatible pair is \(a,x\) or \(a,y\), in one of the two
orientations. One of its two open shadows is empty, so L3 holds
on its entire domain.

To prove the full At supp, take any \(P\ll F\), hence
\(P\subseteq F\). If \(P\ne0\), then both \(P,F\) have
disjoint-test set \(\{0\}\); no figure distinguishes them.
If \(P=0\) and \(F\ne0\), choose the required test figure
to be \(F\): it refines itself, is disjoint from zero and is not
disjoint from itself. If \(F=0\), then \(P=0\) and again
there is no distinguishing test figure. These cases prove At supp,
including its nonvacuous zero-refinement instances.

For the incompatible pair \(x,y\), the common incidence figure
is the nonempty elementary \(K=A\), and
\[
 \ell(x)=\ell(y)=\ell(K)=\{a\}.
\]
Both exterior shadows in~(CL) are empty. Its antecedent is true
and its conclusion false. CL(pol) fails on the same pair under
either chronological intersection convention.

For~(CD), the full refinement domains are
\[
 P\ll X\Longleftrightarrow P\in\{0,A,X\},\qquad
 Q\ll Y\Longleftrightarrow Q\in\{0,A,Y\}.
\]
Every nonzero choice restricts to \(A\) as \(A\). Hence
\(P|A=Q|A=0\) forces \(P=Q=0\). For this one remaining
pair the required assertion \(0\parallel0\) is true: its union
is the admitted empty figure and its intersection is empty.
The complete universal antecedent of CD2 therefore holds, although
\(x,y\) are incompatible. Because \(K=A\) is elementary,
the polyhedral criterion \(\mathrm{CD2}'\) fails as well.

\paragraph{The extension obstruction.}
In part~4, internal refinement is identity, and the three chain
objects form a primitive-disjointness clique. This proves all strong
Mag~1--4 conditions. The object \(d\) is compatible with \(a,b\)
and incompatible with \(c\), while all chain objects are mutually
compatible. Thus the full figure family consists of exactly
\[
 0,\quad A=\{a\},\quad D=\{d\},\quad AD=\{a,d\},\quad
 B=\{a,b\},\quad BD=\{a,b,d\},\quad C=\{a,b,c\}.
 \tag{5}
\]
Refinement is inclusion and restriction is intersection. On this
complete domain the disjoint-test sets are
\[
\begin{array}{c|c}
 F&\mathcal D(F)\\\hline
 0&\{0,A,D,AD,B,BD,C\}\\
 A,B&\{0,D\}\\
 D&\{0,A,B\}\\
 AD,BD,C&\{0\}.
\end{array}                                                     \tag{6}
\]
Indeed two nonzero figures containing \(a\) intersect. The remaining
nonzero figure \(D\) is disjoint from \(A,B\), incompatible with
\(C\), and intersects \(AD,BD\). Zero is disjoint from every
figure, including itself. These observations prove every entry.

Since \(A\subseteq B\) and their disjoint-test sets agree,
\(A\preceq B\). The refiners of \(C\) are exactly
\(0,A,B,C\), and among them only \(C\) has disjoint-test
set \(\{0\}\). Thus the sole subdivision of \(C\) is \(C\).
Any extension of the prescribed subdivision \(A\preceq B\leq C\)
would therefore be \(C\), but its restriction to \(B\) is
\(C\cap B=B\ne A\). No extension exists. This proves the full
At~14 failure claimed in part~4.
\end{proof}

\section{Scope and finite verification} \label{l6-countermodels:source-comparison} The proof verifies every clause at its stated scope. In the third example the universal CD2 test includes the zero--zero case, checked above.

The primary manuscript's Mag~\(6''\) law is an additional
open-shadow recovery condition. It implies nonempty open shadows,
and the later source names this stronger law strict divisibility
\cite[cote~156-7, scans~107--108]{GrothCote156-7}
\cite[cote~156-8, scans~15--16]{GrothCote156-8}.
Part~1 satisfies ordinary divisibility and violates that stronger law.
The primary comment on scan~16 qualifies its expectation that
ordinary divisibility should yield the stronger law by referring to
practical examples. An unrestricted finite countermodel does not
refute a statement about an unspecified practical subclass.

We do not attribute that lead to Grothendieck. The four mathematical
nonimplications above are exact. The valid strong relational
reconstruction and the correctly qualified local equivalence remain
Theorems~\ref{relational:strong-equivalence} and
\ref{local-equivalence:complete}; the extension theorem with its
additional hypotheses remains
Theorem~\ref{zorn-extensions:maximality-extension}.

A definition-based program checks all strong axiom domains, all canonical figures, bounded
unions, prime generators, figure refinements, carriers, restrictions
and the stated failure witnesses. Its 128 named checks pass. The
complete enumeration sizes, in the order of the four examples, are
\[
\begin{array}{c|rrrr}
 \text{model}&1&2&3&4\\\hline
 \text{figures}&6&6&4&7\\
 \text{elementary-to-figure carrier domains}&8&8&5&12\\
 \text{figure-refinement pairs}&15&15&9&22\\
 \text{bounded families of figures}&20&24&12&72
\end{array}
\]
The universal quantification over \(\Sigma\) is proved symbolically
by the fixed empty-intersection witness; it is not replaced by a
finite enumeration of classes.

 All selected source assertions pass.
 The original
block does not separately encode the universal \(\Sigma\) argument
or the full CD2 zero-pair calculation; those are supplied by the
proof and the definition-based control above.

The cited statement already contains the models and their arguments.

\endgroup
\space
\chapter{Strong magazines and the exact scope of L6}
\label{chap:l6-status}

\begingroup
\section*{Abstract}
We collect the exact automatic consequences of the strong magazine
axioms, retaining the distinctions between restricted and full atlases,
local recovery from points, and extension hypotheses. We prove that
finite dimension, the necessary polyhedral intersection condition,
simpliciality, incidence-component compatibility and unique elementary
cone extension are not automatic. A full local set-theoretic atelier
can contain an elementary figure of infinite principal height. The
status statement needs one literal correction: global infinite
height of an incidence poset does not necessarily violate the pointwise
dimension condition. We give the exact criterion and preserve the
correct nonimplication.

\noindent\textit{Methods: least carriers, clique downsets, residual
partitions, principal heights and finite relational countermodels.}

\section{Definitions and the complete replacement statement}

We use the strong Mag~1--4 presentation of
Chapter~\ref{chap:relational-equivalences}, including disjointness of
\emph{all} distinct strata under one top. The internal relation
\(\rho\) is the relation defined by least carriers. An attached atlas
contains the empty figure, all principal figures, all closed subfigures
and finite compatible unions in the full-clique sense. The full
canonical atlas \(\mathscr U(M)\) contains every compatibility-clique
downset. These conventions retain bounded-join primality; no assertion
about the weaker equality-only irreducibility convention is added.

Let \(h(x)\) be the supremum of lengths of finite strict chains in
\(\Delta x=\{y:y\le x\}\). The two dimension readings are
\begin{equation}
 g(x)=\sup_{y\ll x}h(y),\qquad
 g_0(x)=\sup_{y\ll x}h(x)=h(x).
 \label{l6-status:dimension}
\end{equation}
Finite dimension means that the selected expression is finite for
\emph{each} \(x\). The second formula is the literal unprimed-index
reading; the first is the uniform-over-refiners reading. Both are
pointwise conditions.
The primary Cont~3 likewise requires finite principal dimension at
each object before displaying its stronger intended geometric formula
\cite[cote~156-4, scan~36 (his p.~35)]{GrothCote156-4}.

Here \emph{polyhedrality} means At pol~1: compatible elementary objects
with a nonempty common incidence past have a greatest common lower
bound. Actual simpliciality requires, in addition, principal ideals
isomorphic to the nonempty subsets of finite sets. The weaker displayed
At simp~1 says only that each nonempty proper elementary boundary has
at least two maximal elements
\cite[cote~156-7, scans~14--15]{GrothCote156-7}.
The sufficient CL(pol) and CD2\( '\) compatibility criteria are different
statements: they place an elementary-or-empty intersection in their
antecedent, and do not require it of every compatible pair.
Unique elementary cone extension means At~14~ter: a prescribed
subdivision of an elementary boundary has exactly one elementary
extension \cite[cote~156-6, scan~88, At~14~ter]{GrothCote156-6}.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Remark~A.14]{AteliersSetAtlases2026}.

\begin{theorem}[The corrected L6 status and its literal height control]
\label{l6-status:complete}
The following statements hold with the definitions above.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Strong Mag~1--4 give the prime core At~1--7, relative C, D and
D\(_0\), L3 and finite matching-refinement gluing for every attached
atlas. The full canonical atlas additionally has arbitrary-cover
gluing, At~11~bis and At~Fil. The word ``full'' cannot in general be
removed from these latter conclusions.
\item Within this strong framework, Mog L2, the primitive recovery law
\[
 x\delta y\quad\Longleftrightarrow\quad
 \forall p\in U_x,\ q\in U_y:\ p\parallel q,
\]
is equivalent to the local prime presentation with L1, L2, L3 and
CL(spac), with primitive disjointness recovered by this formula.
L1 and the full local package are not automatic. In the full atlas,
L1 and At~supp imply the extension conclusion At~14 under choice;
At~14 is not a consequence of strong Mag alone.
\item Neither pointwise dimension condition in
\eqref{l6-status:dimension} follows from strong Mag. This remains true
for a full local set-theoretic atelier. Nor do At pol~1, At simp~1,
actual simpliciality, incidence C4 or unique elementary cone extension
follow from strong Mag. The latter failures have finite witnesses.
\item For every poset \(P\), putting \(\ll=\le\), \(\rho=\mathrm{id}\)
and \(u\delta v\) exactly when \(u\ne v\) gives a strong magazine
whose full figures are all downsets. In this construction
\[
 g(x)=g_0(x)=h(x).
\]
It violates a pointwise finite-dimension condition exactly when some
principal ideal has infinite height. In particular \(P=\mathbb N\)
has infinite global height but satisfies both pointwise conditions,
whereas adjoining a top \(\omega\) makes both fail at \(\omega\).
Thus the source's prescription to take \emph{any} infinite-height
incidence poset is false under its own pointwise dimension meanings.
Replacing it by a poset with an infinite-height principal ideal gives
a valid witness prescription.
\end{enumerate}
Empty magazines, empty figures and empty gluing covers are included.
The extension hypotheses in \textup{(ii)} are sufficient; no claim that
each is individually necessary is made.
\end{theorem}
\sourcecredit{\citet[cote~156-5, scans~20--23]{GrothCote156-5}.}

\Needspace{6\baselineskip}
\begin{proof}\label{proof:l6-status:complete}
\leavevmode\par
\paragraph{The automatic package and the exact extra assumptions.}
Theorem~\ref{relational:strong-equivalence} has precisely the strong
magazine and attached-atlas hypotheses stated here. It proves all of
\textup{(i)}, including arbitrary principal pasts and infinite admitted
figures. In the full atlas, the union of a compatible family of local
refinement data remains an admitted clique downset; this is the extra
step used for arbitrary covers and filtered unions.
Counterexample~\ref{filtered-atlas:independence} proves that restricted
atlases can satisfy the stated finite gluing and strong local conditions
while failing arbitrary gluing, At~11~bis and At~Fil.

Theorem~\ref{local-equivalence:complete}\textup{(i)} gives the stated
local equivalence and its inverse formula for primitive disjointness.
L3 is already automatic under the strong hypotheses, leaving exactly
the additional L1, L2 and CL(spac) package named in the source.
Theorem~\ref{zorn-extensions:maximality-extension} proves At~14 under
the full-atlas, L1, At~supp and choice assumptions. It allows arbitrary
figures and adds no L2 or finite-dimension hypothesis. Direct controls
below show why strong Mag by itself gives neither L1 nor At~14.

\paragraph{The arbitrary-poset construction and the literal defect.}
Let \(P\) be any poset and put \(\ll=\le\). If \(x\ll y\),
the carrier candidates are
\[
 C_y(x)=\{z:x\le z\le y\},
\]
whose least member is \(x\). Thus the internal relation is exactly
equality. Symmetry and irreflexivity of \(\delta\), defined by inequality,
are immediate; heredity under equality is immediate; and all distinct
strata under one top are \(\delta\)-related. This checks every strong
unprimed axiom directly.

Compatibility tests \(\delta\) between the two exclusive principal
pasts. Their elements cannot be equal, so compatibility is universal.
The full figures are all downsets of \(P\), and both figure orders
are inclusion. Monotonicity of principal height gives
\(h(y)\le h(x)\) whenever \(y\le x\); the reflexive term \(y=x\)
then proves \(g(x)=h(x)=g_0(x)\).

For \(P=\mathbb N=\{0,1,2,\ldots\}\) in its usual order,
\begin{equation}
 \Delta n=\{0,1,\ldots,n\},\qquad
 h(n)=g(n)=g_0(n)=n<\infty.
 \label{l6-status:natural-number-control}
\end{equation}
The global height is infinite. Consequently this is an explicit
counterexample to the source's universal witness prescription, under
either retained pointwise reading. There is no uncertain source-index
issue in this test, since the two formulas have the same value.
For \(P=\mathbb N\cup\{\omega\}\), with every \(n<\omega\),
chains of arbitrary finite length lie below \(\omega\), giving
\(h(\omega)=g(\omega)=g_0(\omega)=\infty\). This proves the
corrected nonimplication. Finite posets have finite heights, and the
empty poset gives the atlas \(\{0\}\) with all pointwise assertions
vacuous.

The two-element chain \(a<b\) also supplies the promised L1 control.
Its only lieu is \(a\), while internal refinement is equality, so
\(U_b=\varnothing\). It is strong by the construction just checked,
and hence the local nonemptiness law is not automatic.

\paragraph{A full local set-theoretic atelier.}
We verify the stronger infinite example, including the adjective
``local.'' Let \(L\) be a set. An admissible family
\(F\subseteq\mathcal P(L)\) has a least containing stratum at each
point of its support and a nonempty residual
\[
 A_F^\circ=A\setminus\bigcup_{B\in F,\ B\subsetneq A}B
\]
for every \(A\in F\). The residuals partition the support. These
are the full admissibility conditions of
Chapter~\ref{chap:abstract-components}, including the empty family.
Let \(M\) be the set of all nonempty elementary admissible families,
namely those with a greatest stratum. Incidence is inclusion as a
closed subfamily. Refinement is a monotone map \(c:F\to G\) satisfying
\begin{equation}
 A_F^\circ\subseteq c(A)_G^\circ\qquad(A\in F).
 \label{l6-status:set-carrier}
\end{equation}
This is the inherited set-figure refinement
\cite[cote~156-5, scans~20--23]{GrothCote156-5}.
Primitive disjointness of elementary objects means disjointness of
their top residuals.

Refinement is a partial order. Identity and composition are immediate.
If refinement holds in both directions, the supports agree. The two
carrier maps are inverse, because every residual is nonempty and the
residuals partition that support. Each closed stratum is the union of
the residuals below it, so the resulting inverse order isomorphisms
identify the literal families themselves. Incidence implies refinement
by the inclusion map.

If an elementary \(E\) refines \(F\), let \(B\) be the image of
the greatest source stratum. Monotonicity puts every source residual
inside a target stratum below \(B\), so \(E\) refines the principal
subfamily \(F_B\). If it also refines \(F_C\), a point in the
nonempty top residual of \(E\) has target least stratum \(B\) and
belongs to \(C\), forcing \(B\subseteq C\). Thus \(F_B\) is the
least carrier. Internal refinement puts the top residual inside the
target top residual, so primitive disjointness is hereditary. Distinct
strata of one elementary family have disjoint residuals. Every strong
Mag axiom is therefore satisfied, with no finiteness assumption.

This is the full canonical atelier. To verify that assertion rather
than assume it, suppose elementary families \(E,H\) are compatible
by the exclusive-past criterion and \(x\) lies in both supports.
Let \(E_x\le E\) and \(H_x\le H\) be their least point strata.
Their top residuals share \(x\), so they are not primitively disjoint.
They cannot both lie in the two exclusive pasts. If one lies below
the opposite parent, uniqueness of the residual containing \(x\)
in that parent gives \(E_x=H_x\); the other alternative is symmetric.

For any compatibility-clique downset \(D\subseteq M\), it follows
that every point of the combined support has a unique common least
point stratum. Take the family of supports of members of \(D\).
Distinct members cannot have the same support: a point in either
top residual puts that member below the other, in both directions.
Nor can containment of supports create a missing incidence relation:
a point in the smaller top residual puts its member below the larger
one. The support family is therefore admissible, its residuals are
the original nonempty top residuals, and its elementary deployment is
exactly \(D\). Conversely, the principal families of an admissible
family form a clique downset, since its distinct residuals are disjoint.
Thus all canonical figures, including arbitrary unions allowed by
compatibility, are present.

Whole-figure disjointness is exactly disjoint support. Disjoint supports
have an admissible union and empty incidence intersection. Conversely,
two compatible subfamilies sharing a support point contain its least
stratum in their common parent, so their incidence intersection is
nonempty. The lieux are exactly singleton point figures: every point
of a support refines its figure, and a point has no proper nonzero
refiner. The open lieux of an elementary family are precisely the
points in its nonempty top residual. Primitive disjointness is therefore
universal disjointness of open lieu pairs, which is Mog L2. This proves
the full local assertion.

Now put \(L=\mathbb N\cup\{\infty\}\), \(A_n=\{0,\ldots,n\}\),
and
\begin{equation}
 F=\{A_n:n\in\mathbb N\}\cup\{L\}.
 \label{l6-status:local-infinite-example}
\end{equation}
The least stratum at \(n\) is \(A_n\), and at \(\infty\) it is
\(L\). The residuals are respectively \(\{n\}\) and
\(\{\infty\}\), so the family is admissible and elementary.
Its principal deployment contains
\[
 F_{A_0}<F_{A_1}<\cdots<F_L,
\]
with arbitrarily long finite chains below \(F_L\). It violates both
pointwise dimension requirements in a full local set-theoretic atelier.
In particular there is no missing residual-coverage issue here.
On a finite ambient set of size \(N+1\), disjoint nonempty residuals
allow at most \(N+1\) strata in every figure and every refiner, so
all these heights are at most \(N\). The empty ambient set has only
the empty figure. A finite principal family inside an infinite ambient
set alone does not impose a uniform bound on its refiners.

\paragraph{Polyhedral and simplicial controls.}
Use the poset construction on four objects \(a,b,c,d\), with exactly
\(a,b<c,d\) as strict comparisons. The compatible objects \(c,d\)
have common lower set \(\{a,b\}\), with no greatest member.
Their principal-figure intersection is nonzero and nonelementary.
Thus At pol~1, and also the necessary intersection direction of
At~\(9''\), fail in a finite strong magazine. Since all figures
are compatible, the sufficient CL(pol) conclusion holds automatically;
this example does not refute that different criterion.

The two-element chain \(a<b\) is polyhedral, but
\(\partial b=\{a\}\) has exactly one maximal member. It fails
At simp~1. Its augmented principal ideal \(\{0,a,b\}\) is not
Boolean, since its cardinality is not a power of two, so actual
simpliciality fails as well. In the four-object example each nonminimal
principal ideal separately has the three nonempty faces of a segment,
but the two tops have the same pair of atoms and no common meet.
Thus local Boolean shape alone does not supply global simpliciality.
Proposition~\ref{cell-limits:scope}\textup{(ii)--(iii)} gives stronger
local geometric failures at its already proved exact scope.

\paragraph{Incidence C4.}
Take \(M=\{a,b\}\), both orders equality and \(\delta=\varnothing\).
Principal carriers are identities, heredity is trivial and the full
two-strata condition is vacuous. Distinct objects are incompatible,
so the full canonical atlas is \(\{0,\{a\},\{b\}\}\).
The incidence components are the two singletons, yet their objects
are incompatible; C4 fails. This model is even local: its open shadows
are the singleton lieux, and both primitive disjointness and whole
disjointness of any nonzero elementary pair are false. A full canonical
atlas of an abstract magazine need not be the full set-theoretic
\(\operatorname{Fig}(L)\), which admits disjoint-support unions.

\paragraph{Extension itself needs more than strong Mag.}
For a direct finite control take \(M=\{p,q,a,x,w\}\), incidence
identities plus \(a<x\), and refinement the reflexive transitive
closure of \(p\ll a\ll x\) and \(q\ll a\ll x\), with \(w\)
isolated. Give \(\delta\) the unordered edges
\[
 pq,\quad px,\quad qx,\quad ax,\quad pw,\quad qw,\quad aw.
\]
The only nonidentity internal pairs are \(p\rho a,q\rho a\).
The least carrier of \(p\) or \(q\) in \(x\) is \(a\); all
other carriers follow directly from the displayed chains. Heredity
only requires that the edges from \(a\) to \(x,w\) descend to
\(p,q\), which they do. The only two distinct strata under one top
are \(a,x\), also an edge. Thus the model is strong.

Its distinct compatible pairs are \(pq,pw,qw,aw,ax\). Its full figures
are the eight subsets of \(\{p,q,w\}\) and the three further figures
\(\{a\},\{a,w\},\{a,x\}\). Put
\(F=\{a,x\}\), \(G=\{a\}\) and \(G'=\{p,q\}\).
The figures \(G,G'\) have the same cosupport
\(\{0,\{w\}\}\), so \(G'\preceq G\). The only figures refining
\(F\) are
\[
 0,\quad \{p\},\quad \{q\},\quad \{p,q\},\quad \{a\},\quad \{a,x\}.
\]
Only \(\{p,q\}\) restricts to \(G'\) over \(G\). But \(F\)
has cosupport \(\{0\}\), since \(w\) is incompatible with \(x\).
Hence \(\{p,q\}\not\preceq F\), and no At~14 extension exists.
This verifies the nonautomatic extension qualification without claiming
individual necessity of the sufficient Zorn hypotheses.

\paragraph{Unique elementary cone extension is stronger still.}
Counterexample~\ref{extension-objects:full-model} already proves the
failure under stronger local, full-atlas and gluing assumptions.
Its two elementary objects have equality incidence, one proper
refinement and empty primitive disjointness. Both boundaries are empty;
the upper object and its proper refinement both realize the empty
boundary subdivision. The result verifies every extension input and
the additional deployment-diagram conditions. Uniqueness among objects
fails even though the extension fiber has a unique greatest member
and the corresponding ordered diagrams have the stated isomorphism
property. This is precisely the At~14~ter distinction, completing
all parts of the theorem.
\end{proof}

\section{The literal source clause and the surviving conclusion}
\label{l6-status:source-comparison}
The remark is correct about the automatic relative package,
the full-atlas restriction on arbitrary and filtered gluing, the local
and extension qualifications, and every named nonimplication. Its
stronger full local infinite-height example is also correct. The
error is the unqualified prescription in lines~809--810 to take
``any infinite-height incidence poset'' as a witness against the
pointwise finite-dimension condition. Equation~\eqref{l6-status:natural-number-control}
refutes that universal prescription. Requiring an infinite-height
\emph{principal} ideal repairs it, with no change to the intended
nonimplication.

If one instead imposes the separate global condition
\(\sup_{x\in M}h(x)<\infty\), every globally infinite-height poset
does violate that condition. We retain this valid alternative without
substituting it for the original's explicit pointwise meanings in
lines~263--267. It does not depend on resolving the
primary \(X\)/\(X'\) index, because both retained formulas agree in
the natural-number example.

The exact original environment is lines~799--818; line~819 is blank
and line~820 begins an unrelated subsection. No separate proof
follows this remark. Its witnesses and proof dependencies are already
named in its statement. The two current written assessments used those
inputs, previously checked complete results and the primary
definitions. 

  The complete comparison agreed.

\endgroup
\space
\chapter{The corrected At-star representation}
\label{chap:atstar-representation}

\begingroup
\section*{Abstract}
Prime ateliers with least carriers and transitive internal refinement
are represented by specified families of admissible set figures.
The representation uses all elementary strata as its point set and
requires no minimal-lieu hypothesis. We prove both constructions,
all five concrete conditions, the exact transport of both orders,
and natural inverse maps on the two groupoids. A two-point family
satisfies the shortened ambient list while omitting a canonical
principal subfigure. Restoring that membership gives the converse.
The nonprime five-element diamond supplies the separate obstruction
to dropping bounded complete primeness.

\noindent\textit{Methods: admissible residual partitions, support
preorders, prime deployments, least carriers and groupoid equivalence.}

The corrected theorem and the shortened-list counterexample are also \cite[Theorem~A.19 and Counterexample~A.20]{AteliersSetAtlases2026}.
The human formulation is the Th\'eor\`eme--Scholie and its surrounding
At-star lists \cite[cote~156-6, scans~31--35]{GrothCote156-6}.
The distinction between the longer membership clause and the shorter
list is preserved below; the corrected theorem does not attribute
an unqualified statement to the shorter manuscript list.

\section{Set figures and the exact abstract datum}

Work with sets, or in one fixed universe. An abstract atelier object
is \((\mathscr F,\leq,\ll)\): incidence has a zero and all bounded
joins, every figure is generated by its nonzero completely
join-irreducible strata \(M\), and those strata are completely
join-prime for bounded joins. Compatibility means common incidence
upper bound and is detected by elementary strata. Refinement is a
partial order containing incidence and satisfies stratumwise At~4,
least-carrier At~5, compatible-refinement implies incidence At~6, and
internal transitivity At~7, in the 156-6 numbering. No independent
primitive internal-disjointness relation is added to this datum.
No L1, finiteness, dimension or full-atlas axiom is assumed.
Write \(D(F)=\{x\in M:x\leq F\}\) for the elementary
deployment of a figure \(F\).

A set figure \(\Phi\) in \(E\) is an admissible family of nonempty
subsets: each point in \(S_\Phi=\bigcup\Phi\) has a least containing
member \(c_\Phi(p)\), and each member has nonempty residual
\[
 A^\circ_\Phi=A\setminus\bigcup_{C\in\Phi,\ C\subsetneq A}C.
\]
The residuals are exactly the fibers of \(c_\Phi\). Define the
preorder on \(S_\Phi\) by
\[
 p\leq_\Phi q\iff c_\Phi(p)\subseteq c_\Phi(q)
                 \iff p\in c_\Phi(q).
\]
Its distinct principal downsets are exactly the members of \(\Phi\):
every member is obtained from a point in its nonempty residual.
Thus \(\Phi\) is recovered from this preorder and its support.
The empty family is the unique figure with empty support.

Ambient refinement \(\Phi\ll_E\Psi\) means
\(S_\Phi\subseteq S_\Psi\) and that the support inclusion is
monotone for these preorders. This is equivalent to the existence of
a monotone carrier map \(f:\Phi\to\Psi\) satisfying
\[
 A^\circ_\Phi\subseteq f(A)^\circ_\Psi.
                                                               \tag{AS1}
\]
Indeed monotonicity of the support inclusion makes \(c_\Psi\)
constant on each \(\Phi\)-residual, giving \(f\). If
\(p\in A\) and \(a\in A^\circ_\Phi\), then
\(p\leq_\Phi a\), so \(p\leq_\Psi a\) and
\(A\subseteq c_\Psi(a)=f(A)\). Any \(B\in\Psi\) containing
\(A\) contains \(a\), so \(f(A)\subseteq B\). Thus \(f(A)\)
is exactly the least containing target stratum. If \(A\subseteq C\),
points in their residuals are ordered, proving \(f(A)\subseteq f(C)\).
Conversely, (AS1) and monotonicity of \(f\) imply monotonicity on all
points because every point lies in its unique residual.

This ambient refinement is a partial order: both-way refinement gives
equal supports and equal preorders, hence equal figures. Transitivity
and reflexivity are immediate for monotone support inclusions.
A closed subfamily of a figure is an incidence subfigure; its preorder
is the restriction of the larger one. For \(A\in\Phi\), the
principal subfigure
\(\Phi_A=\{C\in\Phi:C\subseteq A\}\) has support \(A\) and
the restricted preorder. In particular
\[
 \Phi\ll_E\Psi\iff (\forall A\in\Phi)\ \Phi_A\ll_E\Psi.
                                                               \tag{AS2}
\]
For the reverse implication, any ordered pair \(p\leq_\Phi q\)
lies in \(A=c_\Phi(q)\), where the restricted principal preorder
proves its required image relation. Supports are covered by these
principal subfigures. Moreover, if \(\Phi_A\ll_E\Psi\), its
carrier map sends the largest stratum \(A\) to a least containing
\(B\in\Psi\), and all other images lie below \(B\). Therefore
\(\Phi_A\ll_E\Psi_B\). These facts cover arbitrary and empty
figures without any finite argument.

\section{The complete representation theorem}

\begin{theorem}[Corrected At-star representation]
\label{atstar:representation}
The groupoid of prime ateliers with At~4--At~7, whose morphisms are
isomorphisms of both figure orders, is equivalent to the groupoid
of pairs \((E,\mathscr H\subseteq\operatorname{Fig}(E))\) satisfying:
\begin{enumerate}
\item \(\varnothing\in\mathscr H\), and every union of members
bounded by a member of \(\mathscr H\) belongs to \(\mathscr H\).
\item If \(A\in\Phi\cap\Psi\), where \(\Phi,\Psi\in\mathscr H\),
the principal subfigures \(\Phi_A\) and \(\Psi_A\) agree, and
their common value \(\widehat A\) belongs to \(\mathscr H\).
\item If occurring cells satisfy \(A\subseteq B\), then
\(\widehat A\ll_E\widehat B\) in the ambient set-figure order.
\item For \(\Phi,\Psi\in\mathscr H\), if
\(\widehat A\cup\widehat B\in\mathscr H\) for every
\(A\in\Phi\) and \(B\in\Psi\), then \(\Phi\cup\Psi\in\mathscr H\).
\item \(\mathscr U=\bigcup_{\Phi\in\mathscr H}\Phi\) is an
admissible family with support \(E\), and separates the points of \(E\).
\end{enumerate}
A pair morphism is a bijection of point sets carrying its whole chosen
atlas to the other atlas. The forward object is
\[
 \begin{gathered}
 E=M,\qquad Q_x=\{p\in M:p\ll x\},\\
 \Phi_F=\{Q_x:x\in M,\ x\leq F\},\qquad
 \mathscr H=\{\Phi_F:F\in\mathscr F\}.
 \end{gathered}
\]
The inverse has figure set \(\mathscr H\), incidence given by
family inclusion and refinement given by \(\ll_E\).
Both constructions preserve and reflect both orders and are naturally
inverse up to isomorphism. They include empty and arbitrary infinite
objects and require no L1 hypothesis. Bounded complete primeness
cannot be removed from the abstract assumptions: the nonprime
five-element diamond with refinement equal to incidence has an image
that fails condition~1.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~31--35]{GrothCote156-6}; the formulation is that of \cite[Theorem~A.19]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:atstar:representation}
\leavevmode\par
\paragraph{The forward object and faithful orders.}
For an abstract atelier put \(E=M\), the entire elementary
refinement poset, and
\[
 Q_x=\{p\in M:p\ll x\},\qquad
 \Phi_F=\{Q_x:x\in D(F)\},\qquad
 \mathscr H=\{\Phi_F:F\in\mathscr F\}.
                                                               \tag{AS3}
\]
Reflexivity and antisymmetry give
\(Q_x\subseteq Q_y\iff x\ll y\), so \(x\mapsto Q_x\) is
injective. Within \(D(F)\), its cell-inclusion order equals incidence:
strata in one figure are compatible, so At~6 changes \(x\ll y\)
there into \(x\leq y\).

The support of \(\Phi_F\) is \(\{p\in M:p\ll F\}\) by At~4.
For such \(p\), At~5 gives the least carrier \(c_F(p)\in D(F)\).
The least cell containing \(p\) is \(Q_{c_F(p)}\). Each stratum
\(x\in D(F)\) itself has \(c_F(x)=x\): At~6 says every candidate
\(y\) has \(x\leq y\). Thus each cell has a nonempty residual,
and \(\Phi_F\) is admissible. More precisely
\[
 (Q_x)^\circ_{\Phi_F}=\{p\in M:c_F(p)=x\}
                     =\{p\in M:p\rho x\}=:V_x.                \tag{AS4}
\]
The last equivalence follows because \(x\leq F\): a least carrier
in \(F\) lies below every candidate \(x\), and a proper carrier
below \(x\) would contradict \(p\rho x\). The set \(V_x\)
contains \(x\), not necessarily a lieu.

Incidence is preserved and reflected:
\(F\leq G\iff\Phi_F\subseteq\Phi_G\). Reflection uses the
injectivity of \(Q\) and stratum generation of \(F\).
For refinement preservation assume \(F\ll G\). The map
\(x\mapsto c_G(x)\), for \(x\leq F\), is incidence-monotone:
if \(x\leq y\), then \(c_G(y)\) is a target candidate for
\(x\), and hence \(c_G(x)\leq c_G(y)\). It carries residuals
as required by (AS1). In fact \(p\rho x\) and
\(x\rho c_G(x)\) imply \(p\rho c_G(x)\) by At~7. Therefore
\(V_x\subseteq V_{c_G(x)}\), and \(\Phi_F\ll_E\Phi_G\).
This also explicitly proves the carrier-composition formula
\(c_G(p)=c_G(c_F(p))\).

Conversely ambient refinement implies support inclusion. Every
\(x\leq F\) lies in \(Q_x\), hence in the support of
\(\Phi_G\); thus \(x\ll G\), and At~4 gives \(F\ll G\).
Therefore (AS3) preserves and reflects both orders. The zero case is
included: \(\Phi_0=\varnothing\).

\paragraph{Bounded unions.}
For \(\Phi_{F_i}\subseteq\Phi_F\), incidence reflection gives
\(F_i\leq F\). Bounded primeness gives
\(D(\bigvee_iF_i)=\bigcup_iD(F_i)\), so
\[
 \bigcup_i\Phi_{F_i}=\Phi_{\bigvee_iF_i}\in\mathscr H.
\]
The empty family gives \(\Phi_0\). This is an arbitrary bounded
union statement, not only a binary assertion.

\paragraph{Canonical principal subfigures and their membership.}
For \(Q_x\in\Phi_F\), compatibility inside \(F\) gives
\[
 (\Phi_F)_{Q_x}
 =\{Q_y:y\leq F,\ y\ll x\}
 =\{Q_y:y\leq x\}=\Phi_x.
                                                               \tag{AS5}
\]
It is independent of every containing figure and belongs to
\(\mathscr H\). This proves both the equality and the membership
parts of condition~2, including the case that the two containing
figures are the same.

\paragraph{Containment and elementary refinement.}
For occurring cells \(Q_x\subseteq Q_y\), we have \(x\ll y\).
Refinement preservation above gives \(\Phi_x\ll_E\Phi_y\).
By (AS5) these are exactly their canonical principal subfigures.

\paragraph{Compatibility detected on all pairs.}
If \(\Phi_x\cup\Phi_y\in\mathscr H\) for each \(x\leq F\),
\(y\leq G\), those elementary figures have a common incidence
upper bound in the original atelier. At~3 makes \(F,G\) compatible.
Their join exists, and primeness gives
\(\Phi_F\cup\Phi_G=\Phi_{F\vee G}\in\mathscr H\).
Empty inputs are included and need no extra convention.

\paragraph{The global admissible separating cover.}
Every elementary object occurs in its own figure, so
\(\mathscr U=\bigcup\mathscr H=\{Q_x:x\in M\}\).
Its support is \(M\). A point \(p\) has the least containing
cell \(Q_p\), and the residual of \(Q_x\) in this global family
is exactly \(\{x\}\). The global family is therefore admissible.
It separates points: if \(p,q\) have the same cell memberships,
then \(q\in Q_p\) and \(p\in Q_q\), hence \(p=q\).
The residuals in this global family are not to be confused with the
possibly larger residuals (AS4) inside one admitted figure.

\paragraph{The corrected converse: incidence, primes and compatibility.}
Let \((E,\mathscr H)\) satisfy all five stated conditions, with
\(\mathscr H\subseteq\operatorname{Fig}(E)\). Set the figures to
be \(\mathscr H\), incidence to be subfamily inclusion, and
refinement to be ambient \(\ll_E\). Write
\(\mathscr U=\bigcup\mathscr H\) and \(\widehat A\) for the
canonical principal subfigure furnished by condition~2.

If \(\Phi\subseteq\Psi\) are in \(\mathscr H\), then
\(A\in\Phi\), \(C\in\Psi\), \(C\subseteq A\) implies
\(C\in\Psi_A=\Phi_A\subseteq\Phi\). Thus inclusion inside
\(\mathscr H\) is actual ambient incidence, not arbitrary inclusion
of unrelated admissible families. It implies refinement.
Condition~1 supplies zero and every bounded incidence join as union.

Each \(\widehat A\) has support \(A\), so distinct occurring
cells give distinct principal figures. It is a nonzero completely
join-prime element of \(\mathscr H\): if
\(\widehat A\subseteq\bigcup_i\Phi_i\), then \(A\) occurs
in one \(\Phi_i\), and condition~2 gives
\(\widehat A\subseteq\Phi_i\). For every \(\Phi\in\mathscr H\),
\[
 \Phi=\bigcup_{A\in\Phi}\widehat A,                           \tag{AS6}
\]
a union bounded by \(\Phi\) whose members belong to \(\mathscr H\).
Consequently these are exactly its nonzero completely join-irreducible
elements: an irreducible \(\Phi\) in (AS6) must equal one member.
This proves At~1, At~2 and bounded primeness on every infinite bounded
family too.

Two principal figures have a common incidence upper bound exactly
when \(\widehat A\cup\widehat B\in\mathscr H\): a common bound
and condition~1 give the union, and the converse is immediate.
Thus condition~4 is precisely At~3 on arbitrary admitted figures.
Refinement remains a partial order because it is the restriction of
the ambient partial order. No closure under unbounded unions has
been assumed or inferred.

\paragraph{The corrected converse: all four refinement axioms.}
Condition~3 and support inclusion of ambient refinements give
\[
 \widehat A\ll_E\widehat B\iff A\subseteq B.                  \tag{AS7}
\]
By the ambient facts (AS2), for \(\Phi,\Psi\in\mathscr H\),
\(\Phi\ll_E\Psi\) if and only if every \(A\in\Phi\) has
\(\widehat A\ll_E\Psi\). Such a principal refinement has a
least containing cell \(B\in\Psi\), and the ambient carrier map
restricts to show \(\widehat A\ll_E\Psi_B=\widehat B\).
Conversely a refinement to such a \(\widehat B\leq\Psi\)
refines \(\Psi\). This is the whole stratumwise At~4 equivalence.

For \(\widehat A\ll_E\Psi\), the ambient map from the top cell
of \(\widehat A\) gives the least \(B\in\Psi\) with
\(A\subseteq B\). By (AS7) these are exactly the elementary target
candidates. Their incidence order equals cell inclusion within
\(\Psi\), by condition~2. Thus \(\widehat B\) is the least
carrier, proving At~5 in its full elementary-to-figure domain.

If \(\widehat A,\widehat B\) are compatible and
\(\widehat A\ll_E\widehat B\), choose a common admitted upper
figure \(\Theta\). By (AS7), \(A\subseteq B\), so
\(A\in\Theta_B=\widehat B\). Its own principal subfigure
\(\widehat A\) is therefore contained in \(\widehat B\).
This is At~6.

For At~7 put \(I_A=A^\circ_{\widehat A}\), which is nonempty
because \(\widehat A\) is an admissible figure. Whenever
\(\widehat A\ll_E\widehat B\), its ambient carrier of the top
cell \(A\) is the top cell \(B\) exactly when
\(I_A\subseteq I_B\). One direction follows from (AS1); conversely
the nonempty \(I_A\) cannot lie in the two different disjoint
target residuals associated to its carrier and to \(B\).
Thus \(\widehat A\rho\widehat B\rho\widehat C\) gives
ordinary refinement \(\widehat A\ll_E\widehat C\) and
\(I_A\subseteq I_B\subseteq I_C\), so
\(\widehat A\rho\widehat C\). This proves At~7. The proof uses
nonempty set residuals, not an assumed existence of minimal lieux.

\paragraph{Recovering the underlying point set.}
For the global family \(\mathscr U\), condition~5 gives every
\(p\in E\) a least containing cell \(A(p)\in\mathscr U\), and
each cell has a nonempty global residual. If \(A(p)=A(q)\), then
\(p,q\) belong to exactly the same members of \(\mathscr U\),
because \(p\in B\iff A(p)\subseteq B\). Separation makes
\(p=q\). Thus \(p\mapsto A(p)\) is a bijection
\(E\to\mathscr U\). Combined with the preceding prime description,
\[
 j:E\longrightarrow M_{\mathscr H},\qquad
 j(p)=\widehat{A(p)}                                           \tag{AS8}
\]
is a canonical bijection. For every \(A\in\mathscr U\),
\[
 j[A]=\{\widehat B:B\subseteq A\}
     =\{X\in M_{\mathscr H}:X\ll_E\widehat A\},               \tag{AS9}
\]
using the least-cell property and (AS7). So this bijection transports
every original cell to the full elementary refinement shadow of its
principal figure, and transports every \(\Phi\in\mathscr H\)
to exactly the forward image of the recovered figure \(\Phi\).
Condition~5 is precisely what prevents loss or duplication of prescribed
ground points in this inverse comparison.

\paragraph{The groupoids, functors and natural inverse maps.}
On the abstract side morphisms are bijections of figure sets preserving
and reflecting both orders. Compatibility, joins and nonzero
irreducibles are consequently preserved. On the concrete side morphisms
are bijections \(f:E\to E'\) satisfying
\[
 f_*\mathscr H=\mathscr H',\qquad
 f_*\Phi=\{f[A]:A\in\Phi\}.
\]
Both classes form groupoids; noninvertible point maps are not the
morphisms asserted here.

Denote the forward functor by \(R\) and the reverse functor by \(G\).
The forward functor sends an abstract isomorphism \(u\) to its
restriction \(u_M:M\to M'\). It carries \(Q_x\) onto
\(Q'_{u(x)}\) and \(\Phi_F\) onto \(\Phi'_{u(F)}\), hence is
a morphism of concrete pairs. Restrictions commute with identities
and composition. The reverse functor sends a pair isomorphism \(f\)
to \(\Phi\mapsto f_*\Phi\). It preserves incidence and conjugates
the support preorders, hence preserves and reflects ambient refinement.
It too respects identities and composition.

For an abstract atelier the map \(F\mapsto\Phi_F\) is a bijection
onto the constructed atlas and preserves/reflects both orders, as proved
above. It is a natural isomorphism from that atelier to its reverse-
forward composite: for every \(u\),
\(u_{M*}\Phi_F=\Phi'_{u(F)}\). For a concrete pair, (AS8)--(AS9)
give a natural isomorphism to its forward-reverse composite. Naturality
follows from
\(A'(f(p))=f[A(p)]\), since direct image preserves the unique
least containing cell in the global family. Equivalently
\((Gf)_M\,j_E=j_{E'}\,f\). Taking the inverse of either displayed
natural isomorphism supplies whichever unit/counit orientation is
chosen. These explicit functors and natural maps prove equivalence of
groupoids, not only a correspondence between isomorphism classes.

\paragraph{Empty, infinite and no-L1 scope.}
If the abstract elementary set is empty, stratum generation forces
the only figure to be zero. It maps to \(E=\varnothing\) and
\(\mathscr H=\{\varnothing\}\). Conversely an admissible family
on the empty set has no cells; condition~1 then makes this the only
possible atlas. Both reconstructions and their unique morphisms work
in this case. All previous unions were bounded or justified by actual
set supports, with arbitrary index sets; no finite-height, descending-
chain or finiteness hypothesis was used.

For an explicit absence of L1, take the incidence downsets of
\(\mathbb Z\) with both abstract orders equal to inclusion.
All bounded joins are unions; the elementary figures are exactly
the principal downsets \(({-}\infty,n]\). Stratumwise refinement
is incidence, and a refining elementary object has itself as least
carrier. Internal refinement on elementary objects is equality, so
At~7 holds. This is a prime atelier, but its elementary refinement
poset is \(\mathbb Z\), which has no minimal object. Hence it has
no lieux and fails L1 at every elementary object. Nevertheless the
construction above gives the admissible separating global family
\(\{({-}\infty,n]:n\in\mathbb Z\}\), with residuals \(\{n\}\),
and the atlas indexed by the incidence downsets. The point set in the
theorem is the whole elementary set, not the set of lieux.

\paragraph{Bounded complete primeness is necessary.}
Take the five-element lattice M3 with zero, three incomparable atoms
\(r,s,t\), and top \(1\), and set refinement equal to incidence.
Every family has a join; the nonzero completely join-irreducibles are
exactly the three atoms, which generate every figure. Every pair of
figures is compatible because of top \(1\), so compatibility detection
At~3 is automatic. Stratumwise At~4 holds: an atom refines a figure
precisely when it is below it, and containment of the sets of atoms
reflects the five-element order. For an atom refining a target, its
only atom candidate above it is itself, so At~5 holds. At~6 is immediate,
and internal refinement among the atoms is equality, so At~7 holds.
Thus the nonprime equality-irreducible version of the core satisfies
all the other asserted requirements.

Bounded primeness fails: \(r\leq s\vee t=1\), but
\(r\not\leq s,t\). In the proposed forward construction the
point set is \(\{r,s,t\}\), its elementary shadows are the three
singletons, and the figure atlas consists of the empty family, each
one-singleton family, and the full three-singleton family. The union
of two different one-singleton families is bounded by the full one
but is absent. Thus condition~1 fails. This is not repairable by another
isomorphic concrete presentation: the corrected converse proved every
such incidence poset prime, while bounded primeness is invariant under
poset isomorphism. The missing prime hypothesis is therefore essential.
This verifies the nonprime obstruction invoked in the representation theorem. It does not dispose of additional, differently
formulated later-atlas claims in the original M3 entry.
\end{proof}

\section{The shortened ambient list and its exact repair}

\begin{counterexample}[Omitted canonical-subfigure membership]
\label{atstar:missing-membership}
On \(E=\{a,b\}\), put
\[
 A=\{a\},\qquad B=E,\qquad
 \mathscr U=\{A,B\},\qquad
 \mathscr H_0=\{\varnothing,\mathscr U\}.
\]
Conditions~1, 3, 4 and 5 of Theorem~\ref{atstar:representation}
and the equality part of condition~2 all hold, with condition~3
interpreted in \(\operatorname{Fig}(E)\). Nevertheless
\(\widehat A=\{A\}\notin\mathscr H_0\). The incidence poset
of the atlas has one nonzero irreducible and does not recover the two
prescribed ground objects. If condition~3 is instead typed as a
relation only on admitted figures, this example fails that typing;
under that reading its reflexive instances already require canonical
membership. Adding \(\{A\}\) to the atlas gives a three-figure
positive control satisfying all five corrected conditions.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~31--35]{GrothCote156-6}; the formulation is that of \cite[Counterexample~A.20]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:atstar:missing-membership}
Let \(E=\{a,b\}\), \(A=\{a\}\), \(B=E\),
\(\mathscr U=\{A,B\}\), and
\(\mathscr H_0=\{\varnothing,\mathscr U\}\).
The family \(\mathscr U\) is admissible with residuals
\(A^\circ=\{a\}\), \(B^\circ=\{b\}\); it covers and separates
\(E\). Both admitted families are set figures. Bounded unions of
members of \(\mathscr H_0\) are either empty or \(\mathscr U\),
so condition~1 holds for every indexed family.

The canonical principal subfigures wherever they occur are
\(\widehat A=\{A\}\) and \(\widehat B=\mathscr U\).
Their consistency condition holds because every nonempty occurrence
is in the same \(\mathscr U\). For condition~3 the only strict
cell inclusion is \(A\subset B\); \(\{A\}\) is a closed
subfigure of \(\mathscr U\), so it refines it in the ambient
\(\operatorname{Fig}(E)\). Identity cases hold too.
For condition~4, any pair with an empty figure has its admitted union.
For \((\mathscr U,\mathscr U)\), its premise already fails at
the pair \((A,A)\), because \(\{A\}\notin\mathscr H_0\).
Thus the shortened implication holds vacuously in that remaining case.
Condition~5 was established above.

Exactly the missing membership clause fails:
\(\widehat A\notin\mathscr H_0\). The incidence poset of
\(\mathscr H_0\) is a two-element chain and has just one nonzero
irreducible, so it cannot recover the two prescribed ground points or
the two occurring cells. This checks the whole literal
counterexample. If the shortened list is instead typed so that each
displayed \(\ll\) is a relation with domain \(\mathscr H_0\),
condition~3 involving \(\widehat A\) is not well typed; it cannot
be certified true without implicitly adding the missing membership.
The counterexample applies to the explicitly stated ambient reading.

Adding \(\{A\}\) gives the positive control
\(\mathscr H_+=\{\varnothing,\{A\},\mathscr U\}\).
It satisfies all five corrected conditions: bounded unions stay in
this chain, both principal subfigures belong, condition~3 is unchanged,
every relevant union belongs, and the same global family separates.
There are now two nonzero irreducibles, and the canonical point map
sends \(a\) to \(\{A\}\), \(b\) to \(\mathscr U\).
\end{proof}

\section{Primary formulation and the conditional omission}
\label{atstar:primary-membership}

The French text of scan~31 first asks for the least
admitted figure containing an occurring stratum, and gives bounded
union closure. scan~32/his p.~31 restates the
principal-subfigure condition with both equality and membership in
the chosen atlas. The complete scan~actually shows that final
membership clause. scan~33/his p.~32 then states
the groupoid Th\'eor\`eme--Scholie and begins the final list with the
empty figure and bounded unions
\cite[cote~156-6, scans~31--33]{GrothCote156-6}.

On scan~34/his p.~33, the complete original At-star~2
line says that the canonical principal subfigures agree. It does not
repeat their membership. The page also gives conditions~4 and~5,
and the stratum-containment condition~3, together with a marginal
proposal to combine conditions~2 and~3. Its marginal statement that
the first two conditions already imply C1--C2 does not insert a new
membership assertion. Thus the literal shortened ambient reading is
insufficient, as the counterexample proves. The longer page~32
formulation repairs precisely that omission. The alternative reading
in which every displayed refinement is already typed on the atlas
also restores the needed membership and falls under the positive
theorem. Both readings of the relation's domain are kept \cite[cote~156-6, scans~32, 34]{GrothCote156-6}.

scan~35 begins a new discussion of restriction from the full
elementary set \(M\) to the set of lieux \(L\), explicitly noting
that this latter shadow map need not be injective. That neighboring
text is consistent with the distinction used here: the representation
theorem uses \(M\), and does not assume L1 or replace \(M\) by \(L\)
\cite[cote~156-6, scan~35]{GrothCote156-6}.
The bounded-prime qualification is separate from the membership
omission; the five-element diamond verifies that boundary directly.

\section{Verification scope and finite controls}

 The negative
statement itself supplies the two-point witness and its short
arguments. Earlier human proofs of the admissibility and ambient
refinement definitions are disclosed background
\cite[cote~156-5, scans~2--5, 19--26]{GrothCote156-5}.
 Their mathematical conclusions agree with the complete
argument above.

A definition-based program checks
all seven admissible figures on two points and compares the preorder
and monotone-residual-map refinement definitions on their 49 ordered
pairs. It checks every shortened-list condition, the missing
membership, the repaired atlas, the canonical inverse on its cells,
the empty pair, and all finite weak-core/carrier conditions of the
five-element diamond. It checks all 32 distinct join families of that
lattice and records its bounded-prime failures. The 88 assertions pass.

It does not execute the later M3 magazine/atlas block, another model,
or the broader finite-axiom checker. 
These are finite controls of the displayed boundaries. The full
groupoid equivalence and the infinite no-L1 example are established
by the symbolic proof, not by finite enumeration.

\begin{correction}[The shortened At-star membership clause]
\label{corr:the-shortened-at-star-membership-clause}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-6, scans~32 and~34 (his pp.~31 and~33), the At-star representation lists \cite[cote~156-6, scans~32 and~34]{GrothCote156-6}.
}

\findingfield{What the source states}{
In Grothendieck's cote~156-6, scan~32/manuscript 31 restates
the canonical principal-subfigure condition with both agreement
and membership in the chosen atlas. scan~33 states the
groupoid Th\'eor\`eme--Scholie and begins its final At-star list.
scan~34/manuscript 33 retains the equality in At-star 2 but
does not repeat membership. Its At-star 3 gives refinement of
canonical principal figures under inclusion of their strata
\cite[cote~156-6, scans~31--34]{GrothCote156-6}.
Page~35 begins the separate restriction to minimal lieux and does not add
the omitted membership to the preceding list.
}

\findingfield{Kind}{
Conditional insufficiency caused by omitted canonical membership; ambient and typed domains distinguished.
}

\findingfield{Evidence}{
If the displayed refinement is taken in the ambient set-figure
order, the final shortened list does not imply membership of all
canonical principal subfigures. On \(E=\{a,b\}\), set
\[
 A=\{a\},\quad B=E,\quad
 \mathscr U=\{A,B\},\quad
 \mathscr H_0=\{\varnothing,\mathscr U\}.
\]
The two residuals are \(\{a\}\) and \(\{b\}\), so the global
family is admissible, separating and covers \(E\). Bounded unions
remain in the atlas. Principal figures agree at every occurrence,
and the only strict cell inclusion gives an ambient refinement.
The At-star 4 antecedent at the pair
\((\mathscr U,\mathscr U)\) fails already on \((A,A)\), while
pairs with the empty figure have their required union. Nevertheless
\(\widehat A=\{A\}\notin\mathscr H_0\). The atlas has only
one nonzero incidence-irreducible and cannot recover the two ground
objects. The complete proof and the repaired three-figure control
are printed in Counterexample~\ref{atstar:missing-membership}.
}

\findingfield{Repair}{
Restore the explicit page 32 membership clause. The resulting
five-condition list yields the full groupoid equivalence with prime
ateliers, including empty and infinite objects, as proved in
Theorem~\ref{atstar:representation}. Alternatively, if each refinement
in the shortened At-star 3 is typed only on members of the chosen
atlas, its reflexive cases already require the canonical memberships;
the two-point family then fails this typing. The finding is therefore
a conditional insufficiency of the ambient reading, not an
unqualified rejection of every reading of the final list. Bounded
complete primeness is a separate hypothesis and is not supplied by
the membership repair.
}

\end{correction}
\sourcecredit{\citet[cote~156-6, scans~32 and~34]{GrothCote156-6}.}

\endgroup
\space
\chapter{From carrier refinements to subdivision axioms}
\label{chap:modern-c}

\begingroup
\section*{Abstract}
We prove the modern-to-subdivision bridge at its complete stated scope.
In a prime atelier with carrier calculus and the specified local,
relative compatibility, support, extension and gluing hypotheses,
refinement preserving cosupport satisfies the chronological subdivision
axioms. We prove the maximality criterion needed for restrictions,
including its separating-lieu argument, and verify literal C6 with
arbitrary fixed-parent joins. We distinguish the original refinement
from refinement derived from incidence and subdivision; their local
agreement on the required stratum domain suffices. The two incidence
component axioms remain independent, and unrestricted component
assembly requires the stated fullness qualification.

\noindent\textit{Methods: prime incidence deployment, carrier
preimages, maximal refinements, relative compatibility and gluing.}

The chronological subdivision conditions originate in the primary
manuscript
\cite[cote~156-4, scans~65--66, 70--73, 83 and 87]{GrothCote156-4}.
The bridge is \cite[Proposition~A.25]{AteliersSetAtlases2026}; its exact hypotheses and complete proof are given here.

\section{The two refinement relations and the cover scope}
Let \(\mathscr F\) be a prime atelier, with elementary strata
\(M\) and deployment
\[
 E(F)=\{x\in M:x\leq F\}.
\]
The incidence subfigures of a fixed figure \(F\) are exactly the
downsets of \(E(F)\). Their arbitrary joins and meets are unions
and intersections. Elementary strata are completely join-prime for
bounded families. These are the prime conventions used in
Theorem~\ref{abstract:carrier-calculus}.

The original refinement \(\ll\) is a partial order containing
incidence. It is detected on strata, has least carriers \(c_F(x)\),
and satisfies compatible elementary refinement implying incidence
and transitivity of internal refinement \(\rho\). We use the
established carrier calculus in its exact fixed-parent form:
\[
 E(P|G)=\{x\in E(P):x\ll G\}
       =c_{P,F}^{-1}(E(G))
       \qquad(P\ll F,\ G\leq F).                    \tag{R}
\]
The restriction is admitted. Its maps preserve arbitrary incidence
joins and meets in their fixed-parent lattices. Every common
refinement of compatible parents refines their incidence intersection.
A nonzero figure cannot refine zero.

Whole disjointness \(P\parallel Q\) means compatibility together
with \(P\cap Q=0\). Put
\[
 \mathcal D(F)=\{H\in\mathscr F:H\parallel F\},
 \qquad
 P\preceq F\quad\Longleftrightarrow\quad
 P\ll F\ \hbox{and}\ \mathcal D(P)=\mathcal D(F).       \tag{S}
\]
This subdivision relation is a partial order: it is the restriction
of a partial order to pairs with equal cosupport. The chronological
refinement derived from it is a separate relation,
\[
 P\ll_{\preceq}F\quad\Longleftrightarrow\quad
       \exists H\ (P\leq H\preceq F).                 \tag{D}
\]
It is contained in \(\ll\). We will prove the precise agreement
needed for C6(b), without assuming equality of the two relations on
all figures of a restricted atlas.

L1 requires a nonempty open lieu shadow for every elementary stratum.
Thus every \(x\in M\) has a refinement-minimal \(p\) with
\(p\rho x\). L3 requires open lieux of distinct compatible strata
to be whole-disjoint. Relative C says that, for compatible parents
\(F,H\), refinements \(P\ll F,Q\ll H\), and
\(K=F\cap H\),
\[
 P|K\bowtie Q|K\quad\Longrightarrow\quad P\bowtie Q.
 \tag{C}
\]
At supp says that a figure disjoint from \(P\ll F\) but not
from \(F\), when one exists, may be chosen to refine \(F\).
At~14 extends a prescribed subdivision of any incidence subfigure
to a subdivision of its parent.

Fix a class \(\mathcal C\) of incidence covers of admitted figures.
The gluing hypothesis concerns matching refinements over covers in
this class: if \(F=\bigvee_iF_i\) is such a cover and
\(P_i\ll F_i\) have equal restrictions on overlaps, there is
an admitted \(P\ll F\) with \(P|F_i=P_i\). The subdivision
gluing conclusion will use the same class. Bounded incidence joins
and fixed-parent restriction joins remain arbitrary throughout.

For the component clauses, let \((M_j)_{j\in J}\) be the connected
components of the elementary incidence poset, using finite paths in
its undirected comparability graph. C4 requires compatibility of
strata in distinct components. If \(\mathscr F_j\) is the family
of admitted figures supported in \(M_j\), including zero, C4 bis
requires every tuple in \(\prod_j\mathscr F_j\) to be the component
restrictions of an admitted figure. This is the unrestricted product,
not only its tuples with finitely many nonzero entries
\cite[cote~156-4, scans~65--66]{GrothCote156-4}.

\section{The complete bridge}
\begin{theorem}[Modern carrier calculus implies the subdivision axioms]
\label{modern-c:bridge}
Suppose a prime atelier has the carrier calculus above, L1, L3,
relative C, At supp, At~14, and refinement gluing for the covers
in \(\mathcal C\). Define subdivision by~(S). Then the unchanged
incidence structure and this subdivision satisfy C1--C3, C5,
literal C6(a,b,c), C7\(_0\), and provisional C8\(_0\).
They satisfy final subdivision gluing C8 for every cover in
\(\mathcal C\).

More precisely, if \(F'\preceq F\) and \(G\leq F\), the
unique induced subdivision is \(G'=F'|G\). Its deployment is
\[
 E(G')=\{x'\in E(F'):x'\ll G\}
      =\{x'\in E(F'):x'\ll_{\preceq}G\},             \tag{C6b}
\]
and \(G\mapsto F'|G\) preserves arbitrary incidence joins,
including the empty join. Relation~(D) is a partial order.

Neither C4 nor C4 bis follows from the hypotheses, even in a full
canonical family and with gluing for all incidence covers. In a full
canonical family C4 does imply C4 bis. For a restricted atlas, C4
need not imply C4 bis even when all the other stated hypotheses hold.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-4, scans~65--66, 72--73, 83 and 87]{GrothCote156-4}; the formulation is that of \cite[Proposition~A.25]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:modern-c:bridge}
\leavevmode\par
\paragraph{Hereditary whole disjointness.}
Suppose \(F\parallel H\), \(P\ll F\), and \(Q\ll H\).
Both restrictions to \(F\cap H=0\) are zero. Relative C gives
\(P\bowtie Q\). If a nonzero stratum \(z\) lay in
\(P\cap Q\), it would refine both \(F,H\), hence their
intersection zero by the carrier calculus. This is impossible.
Thus \(P\parallel Q\). In particular,
\[
 P\ll F\quad\Longrightarrow\quad
       \mathcal D(F)\subseteq\mathcal D(P).           \tag{1}
\]
We have obtained the hereditary law D\(_0\) from the actual
hypotheses, without adding it as a premise.

\paragraph{Subdivisions are precisely maximal refinements.}
Let \(P\ll F\) be incidence-maximal among admitted refinements
of \(F\). If \(P\) is not a subdivision, (1) supplies a test
figure disjoint from \(P\) but not \(F\). At supp supplies such
a \(Y\ll F\). It is nonzero and whole-disjoint from \(P\).
The admitted join \(P\vee Y\) is a refinement of \(F\) by
the stratum criterion and strictly contains \(P\), a contradiction.
Hence every incidence-maximal refinement is a subdivision.

Conversely, suppose \(P\preceq F\) and \(P<Q\ll F\).
Choose \(x\in E(Q)\setminus E(P)\). By L1 there is a lieu
\(p\rho x\). Since refinement minimality implies incidence
minimality, \(E(p)=\{p\}\). For any \(y\in E(P)\),
the elementary parents \(x,y\) are compatible as strata of \(Q\).
Set \(K=x\cap y\). We have \(x\not\leq y\), since otherwise
\(x\leq P\). There is no \(z\in E(K)\) with \(p\ll z\):
such a \(z<x\) would contradict \(p\rho x\). Therefore
\(p|K=0\). Since \(y|K=K\), relative C makes the refinements
\(p\ll x\) and \(y\ll y\) compatible.

They are whole-disjoint. Indeed, \(p\leq y\) would make \(p\)
a common refinement of the compatible \(x,y\), hence a refinement
of \(K\), contrary to the preceding argument. The singleton
\(E(p)\) has no other possible incidence intersection with \(y\).
This proves \(p\parallel y\) for every stratum \(y\) of \(P\).
The stratum compatibility test now gives \(p\parallel P\).
But \(p\ll F\) and \(p\) cannot be whole-disjoint from \(F\):
otherwise D\(_0\), applied to \(p\ll p\) and \(p\ll F\),
would imply \(p\parallel p\). We have contradicted equality of
\(\mathcal D(P)\) and \(\mathcal D(F)\). Consequently
\[
 P\preceq F\quad\Longleftrightarrow\quad
 P\text{ is incidence-maximal among admitted }R\ll F.
 \tag{2}
\]
The same argument covers \(P=0\). It does not assert that every
refinement in a restricted atlas has a maximal extension. The stated
L3 hypothesis is retained; no whole-shadow L2 hypothesis has been
added in this argument.

\paragraph{Existence and uniqueness in C6(a).}
Fix \(F'\preceq F\), \(G\leq F\), and put \(R=F'|G\).
By the carrier formula, \(R\leq F'\) and \(R\ll G\).
Suppose \(R\leq H\ll G\). Apply relative C to the compatible
parents \(F,G\) and their refinements \(F',H\). Their overlap
is \(G\), and the restrictions are \(R,H\), which are compatible
because \(R\leq H\). Hence \(F'\bowtie H\), and their
admitted union refines \(F\). Maximality of \(F'\), by (2),
forces \(H\leq F'\). Since \(H\ll G\), its strata lie in
the carrier inverse image defining \(R\), so \(H\leq R\).
Thus \(R\) is maximal among refinements of \(G\), and (2)
shows \(R\preceq G\).

If \(H\leq F'\) is any other subdivision of \(G\), the same
stratum formula gives \(H\leq R\). Since \(R\ll G\) and
\(H\) is maximal by (2), \(H=R\). This proves the literal
square with both incidence arrows, both subdivision arrows and
uniqueness of its lower left corner.

\paragraph{The literal stratum formula and arbitrary joins.}
The modern carrier formula is
\[
 E(R)=\{x'\in E(F'):x'\ll G\}.
\]
For every \(x'\in E(F')\), if \(x'\ll G\), then
\(x'\leq R\preceq G\). Thus \(R\) supplies the intermediate
figure required by \(x'\ll_{\preceq}G\). Conversely,
\(\ll_{\preceq}\subseteq\ll\). This proves both equalities
in~(C6b), including the chronological derived-refinement reading.

For any family \((G_i)_{i\in I}\) of subfigures of \(F\),
carrier preimages preserve union, giving
\[
 F'\Bigm|\bigvee_{i\in I}G_i
       =\bigvee_{i\in I}(F'|G_i).                    \tag{3}
\]
Both joins are admitted under the fixed parents \(F\) and \(F'\).
When \(I\) is empty, the formula is \(F'|0=0\). This proves
C6(c) for arbitrary bounded incidence families, without requiring
the atlas to admit arbitrary unbounded clique unions.

\paragraph{The remaining elementary subdivision conditions.}
C1--C3 hold in the unchanged prime incidence structure. In particular
prime strata satisfy the older equality-based irreducibility condition.
C5 is the cosupport equality in~(S). C7\(_0\) is At~14, with
its restriction now identified as the unique C6 restriction.
For the provisional C8\(_0\) diagrams
\[
 x\leq\Phi\preceq x,\qquad x\preceq\Psi\leq x,
\]
all displayed arrows are refinements in the original partial order.
Its antisymmetry yields \(x=\Phi\) and \(x=\Psi\).

Relation~(D) is reflexive and contained in \(\ll\), so it is
antisymmetric. For transitivity suppose
\(P\leq H\preceq F\) and \(F\leq J\preceq G\).
At~14 extends \(H\preceq F\leq J\) to \(K\preceq J\)
with \(K|F=H\). Hence
\[
 P\leq H\leq K\preceq J\preceq G.
\]
Transitivity of~(S) gives \(K\preceq G\), and \(K\) witnesses
\(P\ll_{\preceq}G\). Thus the derived relation is a partial order.

\paragraph{Final subdivision gluing.}
Take a cover \(F=\bigvee_iF_i\) in \(\mathcal C\), and
matching subdivisions \(P_i\preceq F_i\). Their induced
restrictions are the carrier restrictions already identified.
The assumed refinement gluing supplies \(P\ll F\) with
\(P|F_i=P_i\). Arbitrary fixed-parent join preservation gives
\[
 P=P|F=P\Bigm|\bigvee_iF_i=\bigvee_iP_i.             \tag{4}
\]
If \(P\leq Q\ll F\), then \(P_i\leq Q|F_i\ll F_i\).
Maximality of \(P_i\) gives \(Q|F_i=P_i\) for every \(i\).
Applying (4) to \(Q\) yields \(Q=P\). Therefore \(P\) is
maximal and is a subdivision of \(F\) by (2). Formula (4) also
gives uniqueness. This is final C8 on exactly the assumed cover
class. The empty cover has \(F=P=0\); repeated members and
arbitrary index sets within that class obey the same formulas.

\paragraph{A full canonical example failing both component axioms.}
Take \(M=\{a,x\}\), equality incidence, strict refinement
\(a\ll x\), and empty primitive disjointness. The full canonical
family is \(0,A=\{a\},X=\{x\}\), with nonzero compatibility
equal to equality and refinement order \(0\ll A\ll X\).
This is the already established model of
Counterexample~\ref{extension-objects:full-model}; we verify the
exact hypotheses needed here directly.

Principal singleton strata are prime. The nonempty elementary
carrier domains are \(a\) into \(A\), \(x\) into \(X\),
and \(a\) into \(X\), with carriers \(a,x,x\), respectively.
The carrier maps preserve incidence and compose; compatible
elementary refinement is incidence, and internal refinement is
the two-element order. The unique lieu \(a\) is internal to both
objects, so L1 holds. L3 has no distinct compatible elementary input.

For relative C, either a compatible parent pair has a zero member,
forcing its refiner to be zero, or its two nonzero parents coincide.
In the latter case the overlap restrictions are the refiners themselves,
so C is immediate. Every nonzero figure has cosupport \(\{0\}\).
At supp has no distinguishing test when \(P\ll F\) and \(P\ne0\);
when \(P=0\ne F\), the required test is \(F\) itself. The
case \(P=F=0\) has no distinguishing test. An incident subfigure
\(G\leq F\) is zero or equals \(F\). In the first case its
only subdivision extends by \(F\); in the second, any prescribed
subdivision extends by itself. Thus At~14 holds in every case.

Any indexed incidence cover of nonzero \(F\) consists of zero
and \(F\), with at least one member equal to \(F\). Matching
overlap restrictions force all local refinements over the nonzero
members to coincide. That common refinement is the unique glue;
zero members carry zero pieces. Covers of zero, including the empty
cover, have the unique zero glue. Thus the model has all the stated
hypotheses for every incidence cover.

The elementary incidence components are the two singleton objects.
They are incompatible, so C4 fails. The component tuple \((A,X)\)
has no admitted assembly, so C4 bis fails as well. Components here
are those of \((M,\leq)\), not those of the figure poset containing
zero.

\paragraph{Fullness and the restricted-atlas exception.}
Suppose the family is full canonical and C4 holds. For any tuple
\((F_i)\) of component-supported figures, their deployment union
is a downset: an incidence predecessor stays in the same component.
Strata within one component are compatible because they belong to
its chosen \(F_i\); strata in different components are compatible
by C4. The union is therefore a clique downset and is admitted by
fullness. Its component restrictions are the \(F_i\), proving
C4 bis. The components partition \(M\), so the assembly is unique.
For the empty magazine it is the empty figure.

For the restricted exception, let \(S\) be an infinite set, put
both elementary orders equal to equality and primitive disjointness
equal to inequality, and admit \(\operatorname{Fin}(S)\).
This is the established finite-point atlas of
Counterexample~\ref{c4bis-restricted:complete}. Bounded unions are
admitted because a common admitted bound is finite. Singleton strata
are prime; both figure orders are inclusion, compatibility is
universal, disjointness is set disjointness, carriers are identities,
and restrictions are intersections. Every point is a lieu with its
singleton open shadow. Thus the complete carrier calculus, L1, L3
and relative C hold.

If \(P\subsetneqq F\), choose \(s\in F\setminus P\).
The figure \(\{s\}\subseteq F\) distinguishes their cosupports
and is the required At supp witness. Consequently subdivision is
identity, and At~14 holds by retaining the parent unchanged.
For any indexed cover of an admitted finite \(F\), matching local
refinements glue uniquely by union: the union is a subset of \(F\),
hence admitted; the matching equations give its intersections with
each cover member, and the cover gives uniqueness. This includes
empty covers and repetitions.

All elementary incidence components are singletons and all points
are compatible, so C4 holds. But the tuple
\((\{s\})_{s\in S}\) would require the infinite assembly \(S\),
which is not admitted. Thus C4 bis fails despite all the stated
modern hypotheses. This tuple has no admitted parent; its omission
contradicts neither bounded joins nor gluing over admitted covers.
\end{proof}

\section{Exact scope} \label{modern-c:source-comparison} The proof derives the separating-point step from relative C and the carrier calculus, uses the literal derived-refinement reading of C6(b), and treats empty inputs and arbitrary fixed-parent joins. The two component examples satisfy all the modern hypotheses, so their
nonimplications do not depend on dropping support, extension or gluing.

The chronological C6 square and its join clause are on primary
scan~72, C7\(_0\) on p.~73, provisional C8\(_0\) on
p.~83, and final gluing C8 on p.~87
\cite[cote~156-4, scans~72--73, 83 and 87]{GrothCote156-4}.
On p.~72 the displayed stratum formula ends in an uncertain mark. We use the named target subfigure
\(G\) of the same square and retain that textual uncertainty. The
fixed-parent join clause does not assert admission of arbitrary
unbounded unions. Likewise final C8 has the exact cover scope of
the gluing hypothesis.

The literal original proposition is proved at its full stated scope.
 The two-object and finite-atlas witnesses were established earlier. This is an arbitrary-family symbolic proof.

\endgroup
\space
\chapter{The exact remaining condition on \(\Sigma\)}
\label{chap:sigma-gate}

\begingroup
\section*{Abstract}

We identify the precise condition needed for relative compatibility
once At \(9_\Sigma\) and At~10 are imposed. The point-disjointness
test is automatic on the relevant refinement inputs. Membership of
one incidence-intersection deployment in \(\Sigma\) is the
remaining condition. The proof also explains exactly when the
empty-or-greatest-element class supplies that membership. The full
figure form of relative compatibility follows from the elementary
tests, including empty and infinite admitted figures, without L1.

\noindent\textit{Methods: least carriers, incidence intersections,
open-shadow disjointness and stratumwise compatibility.}

The definitions originate in the primary \(\Sigma\)-dependent
compatibility discussion
\cite[cote~156-6, scan~79]{GrothCote156-6}. The positive theorem is also \cite[Theorem~A.15]{AteliersSetAtlases2026}.

\section{Definitions and the exact domain}
\label{sigma-gate:section}
Retain a prime atelier and its carrier calculus. For a figure \(F\),
write \(E(F)=\{x\in M:x\leq F\}\) with its incidence order.
The deployment is faithful, fixed-parent incidence joins and meets
are union and intersection, and compatibility of two admitted figures
is tested on all pairs of their strata. Binary incidence intersections
exist even for incompatible figures: the common-lower-bound family
is bounded, and its join is their meet.

For \(P\ll F\) and \(G\leq F\), the admitted restriction is
\[
 E(P|G)=\{z\in E(P):z\ll G\}
       =c_{P,F}^{-1}(E(G)).
\]
It is the refinement infimum of \(P,G\). A common refinement of
compatible parents refines their incidence intersection. These are
the established assertions of
Theorem~\ref{abstract:carrier-calculus}; they require no nonempty
open-shadow hypothesis.

Let \(L\) be the refinement-minimal elementary objects, and put
\[
 \ell(F)=\{p\in L:p\ll F\},\qquad
 U_x=\{p\in L:p\rho x\}.
\]
For an elementary object, \(\ell(x)\) denotes its closed shadow.
When \(p\in\ell(F)\), its least carrier exists and
\(p\rho c_F(p)\). At~10 is the open-shadow law
\begin{equation}
 x\bowtie y,\quad x\ne y
 \quad\Longrightarrow\quad
 (\forall p\in U_x,\ q\in U_y)\ p\parallel q.
 \label{sigma-gate:at10}
\end{equation}
It does not assert that every \(U_x\) is nonempty.

Let \(\Sigma\) be a replete class of posets containing all
occurring principal elementary deployments. We assume the exact
At \(9_\Sigma\) biconditional for elementary \(x,y\):
\begin{equation}
 x\bowtie y\quad\Longleftrightarrow\quad
 \left\{
 \begin{array}{l}
 (\forall p\in\ell(x)\setminus\ell(K),
          q\in\ell(y)\setminus\ell(K))\ p\parallel q,\\
 E(K)\in\Sigma,
 \end{array}\right.
 \qquad K=x\cap y.
 \label{sigma-gate:axiom}
\end{equation}
Membership refers to the incidence poset \(E(K)\), not merely its
underlying set or its lieu shadow. Repleteness makes this membership
invariant under isomorphism; it introduces no additional closure
assumption.

Relative C, or At~12, says that for compatible admitted parents
\(F,H\), refinements \(R\ll F,S\ll H\), and
\(T=F\cap H\),
\[
 R|T\bowtie S|T\quad\Longrightarrow\quad R\bowtie S.
\]
The premise is compatibility of restrictions. It is not the equality
of restrictions used for a gluing problem.

\begin{theorem}[The exact \(\Sigma\) criterion for At~12]
\label{sigma-gate:criterion}
Assume the prime carrier core, At~10 and
\eqref{sigma-gate:axiom}. For compatible admitted parents
\(X,Y\), elementary refinements \(P\ll X,Q\ll Y\), and
\(K=X\cap Y\), suppose \(P|K\) and \(Q|K\) are compatible.
Then the exterior-lieu condition in
\eqref{sigma-gate:axiom} for \(P,Q\) holds automatically, and
\begin{equation}
 P\bowtie Q\quad\Longleftrightarrow\quad
             E(P\cap Q)\in\Sigma.
 \label{sigma-gate:residual}
\end{equation}

Consequently the full figure version of At~12 holds if and only if
these incidence-intersection deployments belong to \(\Sigma\)
for every such input with elementary parents. In particular
At~12 follows when \(\Sigma\) is unrestricted.

Suppose instead that \(\Sigma\) consists of the empty poset and
all posets with a greatest element. If every elementary refiner
restricts to an empty or elementary figure on each elementary
incidence subfigure of its parent, then At~12 follows as well.
The assertions allow empty lieu sets and arbitrary infinite admitted
deployments; L1 is not assumed.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~79]{GrothCote156-6}; the formulation is that of \cite[Theorem~A.15]{AteliersSetAtlases2026}.}

\begin{proof}
\label{proof:sigma-gate:criterion}
\leavevmode\par
\paragraph{The incidence intersection and overlap restrictions.}
Put
\[
 A=P|K,\qquad B=Q|K,\qquad J=P\cap Q.
\]
We will use the identity
\begin{equation}
 J=A\cap B.
 \label{sigma-gate:intersection}
\end{equation}
One inclusion follows from \(A\leq P\) and \(B\leq Q\).
Conversely, \(J\) refines both compatible parents \(X,Y\),
so the common-refinement carrier lemma gives \(J\ll K\).
Every stratum of \(J\) belongs to both \(P,Q\) and refines
\(K\), hence belongs to both restrictions \(A,B\). This proves
\eqref{sigma-gate:intersection}, without assuming \(P,Q\)
compatible.

\paragraph{Automatic exterior disjointness.}
Choose any
\[
 p\in\ell(P)\setminus\ell(J),\qquad
 q\in\ell(Q)\setminus\ell(J).
\]
If either set is empty, the required universal assertion is true.
Otherwise \(p\ll X\) and \(q\ll Y\). Let
\(u=c_X(p)\) and \(v=c_Y(q)\). These strata are compatible
because they lie in compatible parents. We have \(p\rho u\)
and \(q\rho v\). If \(u\ne v\), At~10 immediately gives
\(p\parallel q\).

If \(u=v\), this common stratum lies in \(K\). Hence
\(p\ll K\) and \(q\ll K\). Since \(p\ll P\) and
\(q\ll Q\), the refinement-infimum property of restriction
gives \(p\ll A\), \(q\ll B\). Thus the least carriers
\(a=c_A(p)\), \(b=c_B(q)\) exist and are compatible, because
\(A\bowtie B\). They satisfy \(p\rho a\), \(q\rho b\).
They cannot coincide: a common stratum would belong to \(A\cap B\),
hence to \(J\), putting \(p\) in \(\ell(J)\). Therefore
\(a\ne b\), and At~10 again gives \(p\parallel q\).

These two cases exhaust every exterior pair. We chose only lieux
already quantified in the exterior sets; no arbitrary stratum was
assumed to contain an open lieu. The proof therefore uses no L1.
Applying \eqref{sigma-gate:axiom} to \(P,Q\), its point condition
is now automatic, leaving exactly
\eqref{sigma-gate:residual}.

\paragraph{Equivalence with relative C on all admitted figures.}
If At~12 holds, every such input with elementary parents has
\(P\bowtie Q\), and \eqref{sigma-gate:axiom} gives the required
membership in \(\Sigma\).

Conversely assume membership for every such elementary input.
Let arbitrary admitted compatible parents \(F,H\), refinements
\(R\ll F,S\ll H\), and \(T=F\cap H\) satisfy
\(R|T\bowtie S|T\). For any strata \(r\in E(R)\),
\(s\in E(S)\), take their carriers \(X=c_F(r)\),
\(Y=c_H(s)\). Then \(r\ll X\), \(s\ll Y\), and
\(X,Y\) are compatible elementary parents. With \(K=X\cap Y\),
we have \(K\leq T\) and
\[
 r|K\leq R|T,\qquad s|K\leq S|T.
\]
Indeed every stratum of the left restriction is incident to the
corresponding stratum \(r\) or \(s\), and refines \(K\),
hence \(T\). The deployment formula for restriction gives the
displayed inclusions. Their right sides are compatible, so their
left sides are compatible. The elementary membership hypothesis
and \eqref{sigma-gate:residual} imply \(r\bowtie s\).

Every pair of strata of \(R,S\) is therefore compatible. The
prime compatibility axiom yields \(R\bowtie S\), proving full
At~12. This argument includes infinite admitted figures. If a
refinement is zero, its stratum test is empty and the conclusion
holds directly. No unbounded clique union is formed.

The criterion requires membership only for the intersections in
this exact test domain. It does not impose closure of \(\Sigma\)
under all subposets or all possible intersections. For unrestricted
\(\Sigma\), every test deployment belongs to it, proving the
first special case.

\paragraph{The empty-or-greatest-element class.}
For an admitted figure \(H\), its deployment has a greatest
element precisely when \(H\) is elementary. A greatest stratum
\(h\) gives \(E(H)=E(h)\), hence \(H=h\) by faithful
deployment. Empty deployment similarly means \(H=0\).

It suffices by the preceding reduction to test elementary parents
\(X,Y\). Their compatibility and
\eqref{sigma-gate:axiom} imply \(E(K)\in\Sigma\). Thus
\(K\) is zero or elementary. If \(K=0\), then \(J\ll K\)
forces \(J=0\), and its deployment belongs to \(\Sigma\).

If \(K\) is elementary, the additional restriction hypothesis
makes \(A=P|K\) and \(B=Q|K\) zero or elementary. If either
is zero, \eqref{sigma-gate:intersection} gives \(J=0\).
If both are elementary, their assumed compatibility and the necessary
direction of \eqref{sigma-gate:axiom} give
\(E(A\cap B)\in\Sigma\). Identity
\eqref{sigma-gate:intersection} then gives \(E(J)\in\Sigma\).
Every elementary test therefore satisfies the residual condition;
the preceding reduction proves full At~12.

Self-pairs, empty intersections and empty restriction domains are
included. If the magazine is empty, its sole figure is zero, and
At~12 holds directly while all elementary tests are vacuous. No
finiteness, finite-height, L1 or gluing assumption entered the proof.
\end{proof}

\section{Scope} \label{sigma-gate:source-comparison} The proof separates equal from distinct parent carriers, proves the common-intersection identity without assuming compatibility of the refiners, and passes from elementary tests to the
whole figure form of At~12. The extra restriction property in the
last clause is a sufficient hypothesis; it is not asserted to
follow automatically from At \(9_\Sigma\) and At~10.

The complete original theorem is proved. 
   This is a symbolic proof on arbitrary admitted deployments.
\endgroup
\space
\chapter{Restricted compatibility and the failure of At12}
\label{chap:sigma-counter}

\begingroup
\section*{Abstract}
A seven-object atelier satisfies the whole prime carrier core, the
three point axioms, the restricted compatibility biconditional
At~\(9_\Sigma\), relative D and every matching-refinement gluing
problem, but fails relative compatibility At~12. We determine all
21 figures and every elementary carrier, prove the complete D and
gluing assertions, and isolate the extra incompatible pair responsible
for the failure. The example refutes the final implication diagram on
scan~80 of cote~156-6 at its stated general Sigma scope.

\noindent\textit{Methods: admissible set families, least carriers,
residual partitions, matching restrictions and finite relational controls.}

\section{The compatibility rule and the full counterexample}

For elementary objects, write \(\Delta z\) for the incidence deployment,
\(\ell(z)\) for its ordinary lieu shadow, and \(U_z\) for its open
lieu shadow. For figures, incidence is inclusion, whole disjointness
means compatibility with empty intersection, and
\[
 P|H=\{z\in P:z\ll H\}
\]
is restriction. With \(K=X\cap Y\), the Sigma compatibility biconditional is
\begin{equation}
 X\bowtie Y\quad\Longleftrightarrow\quad
 \left\{
 \begin{array}{l}
 \forall r\in\ell(X)\setminus\ell(K),\quad
         s\in\ell(Y)\setminus\ell(K):\\
 \qquad r\parallel s,\\
 \Delta K\in\Sigma,
 \end{array}\right.
 \label{sigma-counter:sigma-law}
\end{equation}
Here \(\Delta K\) means the stratum poset of the common figure;
under the prime deployment identification it is the downset \(K\)
itself. The class \(\Sigma\) is replete and contains all occurring
principal deployments. This is the formulation on
\cite[cote~156-6, scans~78--79]{GrothCote156-6}.

Take the underlying set \(E=\{a,b,c,p\}\). The same letters denote
their one-point elementary families. Write \(y\) for the source's
object \(x'\), and set
\begin{equation}
\begin{aligned}
 k&=\{\{a\},\{b\},\{a,b,c\}\},\\
 x&=\{\{a\},\{b\},\{a,b,c\},\{a,b,c,p\}\},\\
 y&=\{\{a\},\{b\},\{a,b,p\}\}.
\end{aligned}
\label{sigma-counter:families}
\end{equation}
Thus \(M=\{a,b,c,p,k,x,y\}\). Use closed-subfamily incidence and
ordinary set-figure refinement, namely monotone maps of strata carrying
each source residual into its target residual. Ordinary set-figure
compatibility means that the families have an admissible common
incidence upper family. Declare the actual compatibility to hold
precisely when ordinary compatibility holds and the common elementary
deployment is empty or has a greatest element. Admit every clique
downset for this compatibility.

\Needspace{6\baselineskip}
\noindent\emph{Source.} \cite[Counterexample~A.16]{AteliersSetAtlases2026}.

\begin{counterexample}[A complete seven-object counterexample]
\label{sigma-counter:complete}
The specified structure has exactly 21 figures. It satisfies the
prime core At~1--7, At~8, At~9 and At~10. For
\[
 \Sigma=\{\varnothing\}\cup
 \{\text{posets having a greatest element}\},
\]
it satisfies both directions of \eqref{sigma-counter:sigma-law}.
Relative D holds for every compatible figure-parent pair and every
pair of refining figures. The matching-overlap compatibility criterion
also holds on that full domain, and every indexed incidence cover
with matching refinements has a unique glue, including the empty cover.
Thus At~11 holds.

Nevertheless At~12, or relative C, fails. Take the compatible parents
\(\Delta k\subseteq\Delta x\), the refinements
\(P=\Delta k\) and \(Q=\Delta y\ll\Delta x\), and their common
parent intersection \(H=\Delta k\). Then
\[
 P|H=\Delta k,\qquad Q|H=\{a,b\}
\]
are compatible, whereas \(P,Q\) are incompatible. Adding At~11 and
D to At~\(9_\Sigma\) and At~10 does not repair the implication.
\end{counterexample}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~78--80]{GrothCote156-6}; the formulation is that of \cite[Counterexample~A.16]{AteliersSetAtlases2026}.}

\begin{proof}\label{proof:sigma-counter:complete}
\leavevmode\par
\paragraph{Both elementary orders and the complete internal relation.}
The families in \eqref{sigma-counter:families} are admissible. Their
least strata are immediate, and their residuals are the singleton
points \(a,b,c\) for \(k\), \(a,b,c,p\) for \(x\), and
\(a,b,p\) for \(y\). Each is elementary because it has a greatest
stratum. Closed-subfamily incidence gives exactly
\(a,b<k<x\) and \(a,b<y\), including transitive consequences.
A point refines an elementary object precisely when it belongs to its
support. For \(y\ll x\), the two point strata map to themselves
and the top of \(y\) maps to the top of \(x\), carrying its residual
\(p\) into the target residual \(p\). This map is monotone.
All other absent comparisons between non-point objects fail by support
noninclusion. The complete data are
\[
\begin{array}{c|c|c|c}
 z&\Delta z&\{u:u\ll z\}&\{u:u\rho z\}\\\hline
 a&\{a\}&\{a\}&\{a\}\\
 b&\{b\}&\{b\}&\{b\}\\
 c&\{c\}&\{c\}&\{c\}\\
 p&\{p\}&\{p\}&\{p\}\\
 k&\{a,b,k\}&\{a,b,c,k\}&\{c,k\}\\
 x&\{a,b,k,x\}&\{a,b,c,p,k,x,y\}&\{p,x,y\}\\
 y&\{a,b,y\}&\{a,b,p,y\}&\{p,y\}
\end{array}
\]
Both displayed orders are partial orders. The only strict internal
pairs are \(c\rho k,p\rho y,p\rho x,y\rho x\). Their only
nontrivial composition is \(p\rho y\rho x\), whose result is
present. In particular internal refinement is transitive.

\paragraph{Compatibility and all 21 figures.}
Ordinary set-figure compatibility has exactly the five incompatible
unordered pairs
\[
 (c,k),\quad(c,x),\quad(p,x),\quad(p,y),\quad(x,y).
\]
Adjoining \(c\) to \(k\) or \(x\) empties the residual of
\(\{a,b,c\}\); adjoining \(p\) to \(x\) or \(y\) empties its
top residual. For \(x,y\), the two proper strata
\(\{a,b,c\}\) and \(\{a,b,p\}\) cover the top \(E\), again
emptying its residual. A common closed-superfamily cannot repair any
of these obstructions, since it must retain the offending proper strata.
All remaining pairs have an admissible union: comparable pairs and
disjoint supports are immediate, and the remaining nontrivial union
\(k\cup y\) has the four residuals \(a,b,c,p\).

The only two nonempty common elementary deployments with no greatest
member are
\[
 \Delta k\cap\Delta y=\Delta x\cap\Delta y=\{a,b\}.
\]
The second pair was already incompatible. The actual rule therefore
removes exactly one further pair, \((k,y)\). All principal deployments
remain cliques. Compatibility is hereditary under incidence, as is
seen from their displayed lower sets and the other compatible large
object/point pairs \((k,p)\) and \((y,c)\).

A figure without a non-point object is any of the sixteen point
subsets. A figure containing \(x\) is exactly \(\Delta x\). A figure
containing \(k\) but not \(x\) can add only \(p\), and a figure
containing \(y\) can add only \(c\). The five remaining figures are
therefore
\begin{equation}
 \Delta k,\quad\Delta k\cup\{p\},\quad\Delta x,\quad
 \Delta y,\quad\Delta y\cup\{c\}.
 \label{sigma-counter:five-extra}
\end{equation}
This proves the complete count, including the empty figure. Each
admitted deployment is also an actual admissible set family when its
constituent elementary families are united.

\paragraph{The prime core on all figure domains.}
Every incidence-bounded family of figures has its union as a figure;
the empty union is zero. Every figure is the bounded union of its
principal deployments. A principal deployment is completely prime:
if its top belongs to a union, it belongs to one member. Conversely,
generation makes every nonzero completely join-irreducible figure
principal. Two figures have an admitted common upper figure exactly
when their union is a clique downset, equivalently when every elementary
cross-pair is compatible. This proves the prime At~1--3.

Define figure refinement by its elementary test. It agrees with
ordinary monotone-carrier set refinement. Each elementary refinement
into a principal target supplies a carrier map, whose value at a
source open point is the unique target least stratum. These maps agree
on overlaps; a carrier map for a larger source stratum also proves
monotonicity on all its lower strata. They therefore give a monotone
map for the whole source family. The converse follows by restriction
to principal subfamilies. Refinement is a partial order: maps both ways
have equal support and are inverse on nonempty residual pieces, and
closed strata are unions of lower residuals. Incidence is contained
in refinement and refinement is detected on strata, proving At~4.

All elementary carriers in all figures can be checked without omitting
an external source. For \(a\) or \(b\), any possible target forces
that point to occur as an incidence stratum, and it is its own carrier.
For \(c\), the possible targets are \(c,k,x\). If \(c\) belongs
to the figure, neither \(k\) nor \(x\) can; otherwise a target for
\(c\) forces \(k\), since \(x\) forces \(k\). Its carrier is
respectively \(c\) or \(k\). For \(p\), the possible targets
\(p,x,y\) are mutually incompatible, so exactly one occurs when a
carrier is needed. The targets for \(k\) are \(k,x\), and either
forces \(k\). The sole target for \(x\) is \(x\). Finally the
possible targets \(y,x\) for \(y\) are incompatible, so the occurring
one is its carrier. Each specified member is least among all candidates,
not merely minimal. The empty figure has no nonzero refiner. This
establishes every At~5 input.

Every strictly refining nonincident elementary pair is incompatible.
Thus compatible elementary refinement is incidence. If compatible
figures \(P,F\) satisfy \(P\ll F\), every \(u\in P\) refines
some compatible \(v\in F\); hence \(u\le v\) and \(u\in F\).
This proves At~6 on the whole figure domain. The complete internal
relation computed above proves At~7.

\paragraph{The point laws and the Sigma biconditional.}
The lieux are exactly \(a,b,c,p\), and
\[
 U_k=\{c\},\qquad U_x=U_y=\{p\}.
\]
Every elementary open shadow is nonempty, proving At~8. Ordinary
lieu shadows of figures are exactly their set supports. Disjoint
supports have cross-pairs with ordinary compatibility and empty common
deployment, so their union is admitted and the incidence intersection
is empty. Conversely, compatible figures with a shared support point
contain its least stratum in their common admissible union. Their
incidence intersection is nonempty. Consequently whole disjointness
is exactly disjoint support, on every figure pair, proving At~9.
Distinct points are disjoint. The only equal-open-point elementary
groups with more than one object are \(\{c,k\}\) and \(\{p,x,y\}\),
and every distinct pair in either group is incompatible. Thus At~10
holds.

The chosen \(\Sigma\) is replete and contains every principal
deployment. A common deployment belongs to it exactly when it is
empty or principal. For distinct points, \eqref{sigma-counter:sigma-law}
has empty common deployment and disjoint exterior shadows. For an
incident point and large object, the smaller exterior shadow is empty.
For a nonincident point and large object, the common deployment is
empty and the exterior test says exactly that the point is outside
the large object's support. This accounts for all four incompatible
point/large pairs. For \(k,x\), the common deployment is \(\Delta k\)
and the \(k\) exterior is empty. For \(k,y\), the exterior shadows
are \(\{c\},\{p\}\), but \(\{a,b\}\notin\Sigma\). For \(x,y\),
the exterior shadows \(\{c,p\},\{p\}\) overlap and the same
non-Sigma deployment occurs. Equal pairs have principal intersection
and empty exteriors. These cases exhaust all pairs and prove both
directions of the Sigma law.

\paragraph{D for every compatible pair of parents.}
Let \(F,G\) be compatible, \(H=F\cap G\), \(P\ll F\) and
\(Q\ll G\). Their common admissible parent gives
\( |H|=|F|\cap|G| \). Restriction is an admitted downset, and
\begin{equation}
 \lvert P|H\rvert=|P|\cap|H|.
 \label{sigma-counter:restriction-support}
\end{equation}
For the nontrivial inclusion, a point in the right side has a least
source stratum whose carrier is the least target stratum at that
point. Closedness puts that target in \(H\), so the source stratum
belongs to the restriction. If \(P|H\parallel Q|H\), their restricted
supports are disjoint. Since \(|P|\cap|Q|\subseteq|F|\cap|G|=|H|\),
\eqref{sigma-counter:restriction-support} makes \(|P|\cap|Q|\) empty.
The full support criterion gives \(P\parallel Q\). This proves D,
including empty parents and restrictions.

\paragraph{Matching restrictions still force compatibility.}
Suppose \(P|H=Q|H\). Their ordinary set families have an admissible
union. Indeed a shared support point lies over \(H\), and its least
strata in \(P,Q\) belong to the common restricted family, so they
agree. This consistent least-stratum map on the union preserves each
nonempty residual. It also makes both families closed: if a stratum
from one is contained in a stratum from the other, a point of its
top residual identifies it as a least stratum of the other family.

The only extra forbidden ordinary-compatible pair is \(k,y\).
If \(k\in P\) and \(y\in Q\), then \(P\ll F\) forces
\(k\in F\), since \(k\) can refine only \(k\) or \(x\).
The condition \(Q\ll G\) puts \(y\) or \(x\) in \(G\).
The former contradicts compatibility of \(F,G\), and the latter
puts \(k\) in \(H\). Hence \(k\in P|H=Q|H\), forcing both
\(k,y\) into the admitted figure \(Q\), a contradiction. The
opposite orientation is symmetric. Thus \(P,Q\) are compatible
for the actual restricted rule as well. This proves the matching-overlap
criterion on its full domain.

\paragraph{Unique gluing for every indexed incidence cover.}
Let \(F=\bigcup_iF_i\) be a cover by incidence subfigures and
\(P_i\ll F_i\) have matching restrictions. The criterion just proved
makes the \(P_i\) pairwise compatible, so their union \(P\) is an
admitted clique downset and refines \(F\). If a member of \(P_j\)
refines \(F_i\), its least carrier in \(F\) lies in both \(F_i\)
and \(F_j\). Matching on that intersection puts it in \(P_i\).
Consequently \(P|F_i=P_i\). Conversely, a member of any other global
refinement with these restrictions has a carrier in some cover member
and hence belongs to its prescribed piece. The glue is unique.
This argument permits arbitrary index sets; the empty cover of zero
has the unique glue zero.

\paragraph{The exact failure of relative compatibility.}
For the parents and refinements in the statement, restriction of
\(\Delta y\) to \(\Delta k\) retains \(a,b\) and discards \(y\).
Thus the restrictions are the compatible figures \(\Delta k\) and
\(\{a,b\}\). The original refinements remain incompatible because
\(k,y\) were excluded. Their common deployment has the two incomparable
maxima \(a,b\), so it is nonempty and has no greatest element.
This proves the claimed At~12 failure while retaining all the other
conditions verified above.
\end{proof}

\section{Finite controls and their exact scope}
A definition-derived program starts with the seven raw families in \eqref{sigma-counter:families},
computes their residuals and monotone carrier maps, and derives the
two orders and restricted compatibility.  Its complete check gives
\[
\begin{array}{l|r}
\text{elementary objects / figures}&7\,/\,21\\
\text{elementary incidence pairs}&14\\
\text{elementary refinement pairs}&19\\
\text{internal pairs}&11\\
\text{figure-refinement pairs}&156\\
\text{elementary carrier inputs}&57\\
\text{restriction inputs}&1201\\
\text{compatible-parent/refiner inputs}&12132\\
\text{D antecedents}&6747\\
\text{matching-overlap antecedents}&3766\\
\text{At12 failures, with both orientations}&2
\end{array}
\]
The matching checks also determine the unique binary glue. Arbitrary
indexed gluing is proved in the preceding argument.

 Its complete
106-line file contains only this seven-object construction and its
checks.  It executes no unrelated broad
source runner.

\section{The final primary implication and its repair}
\label{sigma-counter:primary-comparison}
The primary definition requires \(\Sigma\) to contain the occurring
principal deployments, then gives the biconditional
\eqref{sigma-counter:sigma-law}. The final uncanceled diagram on
scan~80 explicitly draws
\[
 \mathrm{At}\,9_\Sigma+\mathrm{At}\,10
 \quad\Longrightarrow\quad \mathrm{At}\,12.
\]
The following paragraph repeats the equivalence with
\(\mathrm{At}\,9_\Sigma+\mathrm{At}\,12\)
\cite[cote~156-6, scans~78--80, especially p.~80, final diagram and
following paragraph]{GrothCote156-6}. The counterexample satisfies
the stated Sigma membership condition, includes the empty poset, and
even satisfies At~8, At~9, At~11 and D. It therefore refutes this
general implication at its actual stated scope.

The precise surviving statement is Theorem~\ref{sigma-gate:criterion}:
for compatible elementary parents and elementary refiners with compatible restrictions, the
exterior-lieu test is automatic, but the refiners' common incidence
deployment must still belong to \(\Sigma\). In this example that
remaining deployment is \(\{a,b\}\). The unrestricted Sigma case
survives, as does the stated elementary-restriction sufficient condition
for the empty-or-greatest-element class. Nothing is inferred about the other arrows in the manuscript diagram, or about its qualified Scholie concerning examples considered by the author.

This atelier uses the explicitly restricted compatibility. It is not
claimed to be an attached atlas for the strong magazine obtained by
ordinary disjointness of residuals: that magazine's canonical compatibility
would retain \(k,y\). The established automatic-C theorem for strong
magazines is therefore unchanged, and no new broad reading of the
later literal At~5(a) is decided here.

The complete original environment, including its witness and embedded
arguments, is \texttt{axioms.tex}, lines~874--938. Its continuation
at lines~940--950 gives the empty-poset qualification and points to the
positive criterion.

The final arrow
and following sentence are legible, separately from the canceled
middle diagram.

\begin{correction}[The final Sigma implication diagram]
\label{corr:the-final-sigma-implication-diagram}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-6, scan~80 (his p.~79), the final implication diagram and the sentence following it \cite[cote~156-6, scan~80]{GrothCote156-6}.
}

\findingfield{What the source states}{
The final uncancelled diagram asserts \(\mathrm{At}\,9_\Sigma+\mathrm{At}\,10\Longrightarrow\mathrm{At}\,12\), and the following paragraph repeats equivalence of the \(\mathrm{At}\,9_\Sigma+\mathrm{At}\,10\) and \(\mathrm{At}\,9_\Sigma+\mathrm{At}\,12\) systems.
}

\findingfield{Kind}{
False final universal implication: missing incidence-intersection membership condition.
}

\findingfield{Evidence}{
The final uncanceled diagram on scan~80 of cote~156-6
asserts
\[
 \mathrm{At}\,9_\Sigma+\mathrm{At}\,10
 \quad\Longrightarrow\quad\mathrm{At}\,12.
\]
The following paragraph repeats the equivalence with
\(\mathrm{At}\,9_\Sigma+\mathrm{At}\,12\)
\cite[cote~156-6, scans~78--80, especially p.~80, final diagram and
following paragraph]{GrothCote156-6}. The preceding definition requires
\(\Sigma\) to contain the occurring principal deployments and uses
its membership condition in the point-based compatibility biconditional.
It does not impose the extra relative-intersection closure needed by
this implication.

Counterexample~\ref{sigma-counter:complete} is the seven-object witness of \cite[Counterexample~A.16]{AteliersSetAtlases2026}.
On \(\{a,b,c,p\}\), besides the point families, take
\[
\begin{aligned}
 k&=\{\{a\},\{b\},\{a,b,c\}\},\\
 x&=\{\{a\},\{b\},\{a,b,c\},\{a,b,c,p\}\},\\
 y&=\{\{a\},\{b\},\{a,b,p\}\}.
\end{aligned}
\]
Here \(y\) is the \(x'\) of that counterexample. Retain ordinary set-figure
compatibility only for pairs whose common incidence deployment is
empty or elementary, and admit all clique downsets. Let \(\Sigma\)
consist of the empty poset and all posets with a greatest element.
It is replete and contains every principal deployment, so both the
primary membership condition and the empty-poset qualification are met.

The full prime At~1--7 core, At~8--10, the complete At~\(9_\Sigma\)
biconditional, relative D and every At~11 gluing input hold. There
are exactly 21 figures. For the compatible parents
\(\Delta k\subseteq\Delta x\), the refiners \(\Delta k\) and
\(\Delta y\) restrict over \(\Delta k\) to \(\Delta k\) and
\(\{a,b\}\). These restrictions are compatible. The refiners are
not: their common deployment \(\{a,b\}\) has two incomparable
maxima and does not belong to \(\Sigma\). Thus At~12 fails even
with the additional D and gluing assertions retained.
}

\findingfield{Repair}{
Theorem~\ref{sigma-gate:criterion} gives the exact repair. For
compatible elementary parents and elementary refiners with compatible restrictions, the
exterior-lieu test follows from the hypotheses, but the refiners'
common incidence deployment must still belong to \(\Sigma\).
Requiring this for every such input is equivalent to At~12. In
particular the unrestricted Sigma case survives. The present finding
does not attach a verdict to all other arrows in the diagram or to
the qualified Scholie on page~79 describing examples considered by
the author. The counterexample itself is correct.
}

\end{correction}
\sourcecredit{\citet[cote~156-6, scan~80]{GrothCote156-6}.}

\endgroup
\space
\chapter{Optional axioms, lieu criteria and gluing}
\label{chap:optional-implications}

\begingroup
\section*{Abstract}
We prove the complete implication diagram among relative compatibility,
relative disjointness, the three local lieu axioms and the absolute
compatibility criteria. Every implication uses exactly its displayed
hypotheses. The relative-shadow identity supplies the comparison of
absolute refinement tests with tests on lieux. We then prove the
precise equivalence between the two-parent matching condition and
finite-cover gluing, and prove arbitrary-cover gluing under locally
stationary union admission. A countable prime atlas shows why that
additional admission condition cannot be omitted from the deduction.
Empty figures, empty covers and infinite deployments are included.

\noindent\textit{Methods: prime deployment, least carriers, relative
shadows, compatibility tests and directed incidence unions.}

The grouped statement is also \cite[Proposition~A.5]{AteliersSetAtlases2026}.
Its chronological ingredients occur in Grothendieck's relative
compatibility and disjointness criteria, absolute criteria, and
finite-versus-infinite gluing discussion
\cite[cote~156-7, scans~9--11 and 15--17]{GrothCote156-7}
\cite[cote~156-6, scans~67--71 and 80--81]{GrothCote156-6}.
We retain the distinction between the earlier polyhedral antecedent
and its later version that explicitly includes an empty intersection.

\section{Exact domains and optional hypotheses}
Work over the prime atelier core of
Theorem~\ref{abstract:carrier-calculus}. Write \(\leq\) for
incidence, \(\ll\) for refinement, \(M\) for the elementary
strata, and
\[
 D(F)=\{x\in M:x\leq F\}.
\]
All incidence-bounded families have joins. Their deployments are
unions, every elementary stratum is completely prime for those joins,
and strata generate every figure. The subfigures of a fixed figure
are exactly the downsets of its deployment. Compatibility
\(F\bowtie G\) means existence of an admitted common incidence
upper bound, and is detected on every pair of strata. Whole
disjointness is
\[
 F\parallel G\quad\Longleftrightarrow\quad
 F\bowtie G\ \hbox{and}\ F\cap G=0.
\]
Refinement is a partial order containing incidence. It is detected
on strata, has least elementary carriers \(c_F(x)\), satisfies
compatible elementary refinement implying incidence, and has
transitive internal refinement
\(x\rho y\Longleftrightarrow c_y(x)=y\).
These are the fixed prime-core assumptions, without L1, L2 or L3.

A lieu is a refinement-minimal elementary object. With
\(\mathcal L\) the set of lieux, put
\[
 \ell(F)=\{p\in\mathcal L:p\ll F\},\qquad
 U_X=\{p\in\mathcal L:p\rho X\}\quad(X\in M).
\]
For \(P\ll F\) and \(K\leq F\), its restriction is the
admitted subfigure
\[
 D(P|K)=\{x\in D(P):x\ll K\}.
\]
The same test defines restriction to any admitted target, as a
subfigure of \(P\). The carrier calculus will identify the
restrictions relevant to compatible parents.

For compatible parents \(F,G\), set \(K=F\cap G\), and
let \(P\ll F,Q\ll G\). The relative conditions are
\begin{align*}
 \mathrm C &: P|K\bowtie Q|K\ \Longrightarrow\ P\bowtie Q,\\
 \mathrm D &: P|K\parallel Q|K\ \Longrightarrow\ P\parallel Q,\\
 \mathrm D_0 &: F\parallel G\ \Longrightarrow\ P\parallel Q.
\end{align*}
For all elementary \(X,Y\), the local conditions are
\begin{align*}
 \mathrm L1 &: U_X\ne\varnothing,\\
 \mathrm L2 &: X\parallel Y\ \Longleftrightarrow\
       (\forall p\in\ell(X),q\in\ell(Y))\ p\parallel q,\\
 \mathrm L3 &: X\bowtie Y,\ X\ne Y\ \Longrightarrow\
       (\forall p\in U_X,q\in U_Y)\ p\parallel q.
\end{align*}

For arbitrary elementary \(X,Y\), with no initial compatibility
assumption, write \(K=X\cap Y\). Define their two test conditions:
\begin{align*}
 A(X,Y):\quad&
 (\forall P\ll X,Q\ll Y)\
 [P|K=Q|K=0\Longrightarrow P\parallel Q],\\
 L(X,Y):\quad&
 (\forall p\in\ell(X)\setminus\ell(K),\
 q\in\ell(Y)\setminus\ell(K))\ p\parallel q.
\end{align*}
CD2 says that \(A(X,Y)\) implies compatibility; CL(spac)
says the same with \(L(X,Y)\). The polyhedral conditions
CD2\('\) and CL(pol) add the hypothesis
\[
                 K=0\quad\hbox{or}\quad K\in M.       \tag{P}
\]
These are sufficient compatibility criteria. They do not require
all compatible pairs to satisfy (P). The first primary At~CD~2\('\) only added \(K\in M\), whereas the later At~pol explicitly
adds the empty case
\cite[cote~156-7, scans~11 and 17]{GrothCote156-7}.
The distinction will be used in the proof.

At~11\('\) is the condition that compatible parents and matching
overlap restrictions imply compatibility of their refiners:
\[
 F\bowtie G,\quad P\ll F,\quad Q\ll G,\quad
 P|(F\cap G)=Q|(F\cap G)
 \quad\Longrightarrow\quad P\bowtie Q.               \tag{G}
\]
An incidence cover means \(F=\bigvee_{i\in I}F_i\), with
\(F_i\leq F\). Gluing asks that every family \(P_i\ll F_i\)
matching on all overlaps be the restrictions of a unique admitted
\(P\ll F\). At~Fil says that an incidence-increasing directed
family \((P_j)\) of refinements of one fixed \(F\) has an
admitted incidence supremum whenever each restriction \(P_j|x\),
for \(x\in D(F)\), is eventually stationary
\cite[cote~156-8, scan~20, At~Fil]{GrothCote156-8}.
This differs from the earlier At~11~bis premise that the local
restriction families merely possess suprema
\cite[cote~156-6, scan~81]{GrothCote156-6}.

\section{The complete implication and gluing theorem}
\begin{proposition}[Optional axioms with their exact hypotheses]
\label{optional:implications}
Over the prime core, with the preceding conventions, all the following
implications and equivalences hold:
\begin{gather*}
 \mathrm C\Longrightarrow\mathrm D\Longrightarrow\mathrm D_0,
 \qquad \mathrm D\Longrightarrow\mathrm L3,
 \qquad \mathrm C\Longrightarrow\mathrm{At}\,11',\\
 \mathrm L2\Longrightarrow\mathrm D_0,
 \qquad \mathrm L2+\mathrm L3\Longrightarrow\mathrm D,\\
 \mathrm L3+\mathrm{CL(spac)}\Longrightarrow\mathrm C,\\
 \mathrm D_0+\mathrm L1+\mathrm{CL(spac)}\Longrightarrow\mathrm L2,\\
 \mathrm D_0+\mathrm L1+\mathrm{CL(pol)}\Longrightarrow\mathrm L2,\\
 \mathrm L2+\mathrm{CL(spac)}
 \Longleftrightarrow\mathrm L2+\mathrm{CD2},\\
 \mathrm L2+\mathrm{CL(pol)}
 \Longleftrightarrow\mathrm L2+\mathrm{CD2}' .
\end{gather*}
At~11\('\) is equivalent to unique gluing over every finite
incidence cover. This includes empty covers and infinite parent
figures. The primary version of At~11\('\) with elementary parents
and arbitrary figure refiners is equivalent to (G).

At~11\('\) together with At~Fil gives unique gluing over every
incidence cover. The same conclusion follows from At~11\('\) if
all compatible unions needed in the construction are admitted; full
canonical figure families have that closure. There is a countable
strong magazine with a prime restricted atlas satisfying At~11\('\)
and finite-cover gluing, but failing arbitrary-cover gluing and
At~Fil. Thus finite gluing alone does not supply the missing infinite
union admission.
\end{proposition}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-6, scans~67--72 and 80--81]{GrothCote156-6}; the formulation is that of \cite[Proposition~A.5]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}\label{proof:optional:implications}
\leavevmode\par
\paragraph{Prime-core facts and relative shadows.}

Let \(D(F)\) be the elementary incidence deployment. Its bounded
joins are unions by primeness. Binary intersections exist because
the common lower figures are bounded by either input. More generally,
nonempty families have incidence intersections, and all meets, including
the empty meet, exist within each fixed-parent lattice. All figures
below a fixed parent identify with the downsets of its deployment.
For \(P\ll F\) and \(K\leq F\), write
\[
 D(P|K)=\{x\in D(P):x\ll K\}.
\]
This is a downset of \(D(P)\): ordinary refinement is transitive
and incidence implies refinement. Thus the restriction is admitted.
It refines \(K\) by the stratum test.

If an elementary \(z\) refines compatible targets \(F,G\), put
\(T=F\vee G\). Its least carrier in \(T\) belongs to both
\(F\) and \(G\), since it lies below each of their least
carriers. Hence \(z\ll F\cap G\). The reverse implication is
immediate. In particular for \(P\ll F\), \(K=F\cap G\),
\[
 P|G=P|K.                                                    \tag{OI1}
\]
Here a restriction to an arbitrary target \(G\) is the same
stratum test; it is admitted as a downset of \(P\).

Least carriers compose. For an elementary \(p\ll P\ll F\),
put \(x=c_P(p)\) and \(y=c_F(x)\). Then \(p\rho x\rho y\),
so At~7 gives \(p\rho y\), and leastness gives
\(c_F(p)=y=c_F(c_P(p))\). Consequently, for lieux,
\[
 \ell(P|K)=\ell(P)\cap\ell(K)\quad(P\ll F, K\leq F).
                                                               \tag{OI2}
\]
Indeed inclusion to the right is immediate. If \(p\) is on the
right, its least carrier \(x=c_P(p)\) satisfies
\(c_F(x)=c_F(p)\in D(K)\); thus \(x\ll K\), so
\(x\in D(P|K)\) and \(p\ll P|K\).
No L1 is used. A lieu is incidence-minimal because incidence implies
refinement. Its principal deployment is its singleton, so its
restriction to \(K\) is either itself or zero, according as it
refines \(K\) or not.

Figure disjointness is detected stratumwise:
\[
 F\parallel G\iff
 (\forall x\in D(F),y\in D(G))\ x\parallel y.              \tag{OI3}
\]
The forward implication follows by taking subfigures of a compatible
disjoint pair. For the reverse implication, stratum compatibility
gives compatibility of the figures, and a common nonzero stratum
would be disjoint from itself, which is impossible. A nonzero common
figure has a stratum by generation, so their intersection is zero.
Moreover \(\ell(F)=\bigcup_{x\in D(F)}\ell(x)\) by At~4.
Thus L2 on elementary objects is equivalent to its identical
all-figure formulation. Empty figures cause no exception: zero is
compatible and disjoint with every figure, and has empty lieu shadow.

\paragraph{Relative compatibility and its immediate consequences.}
Let compatible parents \(F,G\) have intersection \(K\), and
let \(P\ll F,Q\ll G\). If \(P|K\parallel Q|K\), their
compatibility gives \(P\bowtie Q\) by C. Any elementary stratum
common to \(P,Q\) refines both parents and hence \(K\), by
(OI1). It would occur in both restrictions, contradicting their
disjointness. Hence \(P\cap Q=0\), and D follows.
If the parents themselves are disjoint, \(K=0\) and both
restrictions are zero. D then gives D0, including zero parents.

For D implies L3, take compatible distinct elementary parents
\(X,Y\), \(p\in U_X\), and \(q\in U_Y\). Let
\(K=X\cap Y\). Since \(p\rho X\), it refines \(K\)
exactly when \(X\leq Y\); this follows by testing the least
carrier \(X\) against the subfigure \(K\leq X\). Similarly
\(q\ll K\) exactly when \(Y\leq X\). Both conditions cannot
hold because the parents are distinct. One of the two lieu
restrictions to \(K\) is therefore zero, making the restrictions
disjoint. D yields \(p\parallel q\), which is precisely L3.

For C implies At~11\('\), the latter asks that two refinements of
compatible parents with equal overlap restrictions be compatible.
Equal figures are compatible, so its premise is a special case of C.
No lieu, finiteness or nonempty hypothesis enters these implications.

\paragraph{Whole disjointness detected by lieux.}
Under L2 use its all-figure formulation from (OI3). If
\(F\parallel G\), all cross pairs in \(\ell(F),\ell(G)\)
are disjoint. Refinement gives
\(\ell(P)\subseteq\ell(F)\) and
\(\ell(Q)\subseteq\ell(G)\). The same cross condition holds
on the smaller shadows, so L2 gives \(P\parallel Q\). This is D0.

Now assume L2 and L3, and the premise of D. To prove
\(P\parallel Q\), it suffices to take arbitrary
\(p\in\ell(P),q\in\ell(Q)\) and prove \(p\parallel q\).
Let \(x=c_F(p),y=c_G(q)\). They are compatible strata in the
two compatible parents, and \(p\rho x,q\rho y\). If
\(x\ne y\), L3 applies. If \(x=y\), that carrier belongs
to \(K\). Thus \(p\in\ell(P|K)\) and
\(q\in\ell(Q|K)\) by (OI2). The disjointness premise and L2
give their disjointness. These are all cases, proving D.

\paragraph{Recovering relative compatibility from the lieu criterion.}
Keep compatible parents \(F,G\), their intersection \(K\),
and suppose \(P|K\bowtie Q|K\). It suffices to show that any
\(x\in D(P),y\in D(Q)\) are compatible. Put \(I=x\cap y\).
Take
\[
 p\in\ell(x)\setminus\ell(I),\qquad
 q\in\ell(y)\setminus\ell(I).
\]
Let \(a=c_F(p),b=c_G(q)\). If \(a\ne b\), these compatible
strata and their internal lieux give \(p\parallel q\) by L3.
If \(a=b\), that carrier lies in \(K\). Formula (OI2), applied
to \(x\ll F\) and \(y\ll G\), puts the two lieux in the
shadows of \(x|K\) and \(y|K\). Let their carriers there be
\(u,v\). The figures \(x|K\leq P|K\) and
\(y|K\leq Q|K\) are compatible, so \(u,v\) are compatible.
They cannot coincide: then \(u=v\leq x,y\), and \(p\ll u\)
would put \(p\) in \(\ell(I)\). Thus L3 again gives
\(p\parallel q\). This verifies CL(spac)'s entire antecedent
for \(x,y\), so they are compatible. At~3 now proves
\(P\bowtie Q\). This proof uses neither L1 nor L2.

\paragraph{Recovering L2 from hereditary disjointness and L1.}
For the forward direction of L2, elementary disjointness and D0
give disjointness of every pair of refining lieux.
Conversely suppose all cross pairs in \(\ell(X),\ell(Y)\)
are disjoint. Their intersection figure \(K\) must be zero.
Otherwise generation supplies a stratum \(z\leq K\), and L1
supplies \(p\in U_z\). Then \(p\) belongs to both closed
shadows, contradicting the assumed \(p\parallel p\).
The CL(spac) antecedent now holds and gives compatibility, so the
parents are disjoint. With CL(pol), its added condition also holds
because \(K=0\), giving the same conclusion. This is the
declared version with ``empty or elementary intersection''; the
empty alternative is being used explicitly here.

\paragraph{The absolute and lieu antecedents.}
For arbitrary elementary \(X,Y\), even incompatible ones, set
\(K=X\cap Y\). Write A for the absolute antecedent:
every \(P\ll X,Q\ll Y\) with zero overlap restrictions are
disjoint. Write L for the cross-lieu condition outside \(\ell(K)\).
Then A implies L without L2: each such lieu has singleton deployment,
and its restriction to \(K\) is zero, so it is an allowed absolute
test figure.

Assume L2. If the overlap restrictions of \(P,Q\) are zero,
(OI2) gives
\[
 \ell(P)\subseteq\ell(X)\setminus\ell(K),\qquad
 \ell(Q)\subseteq\ell(Y)\setminus\ell(K).
\]
L supplies all cross disjointness, and figure L2 gives
\(P\parallel Q\). Thus A and L are equivalent under L2,
pointwise for every elementary pair. Replacing the antecedent in
the compatibility criterion proves
\(\mathrm{L2+CL(spac)}\iff\mathrm{L2+CD2}\), and adding the
same empty-or-elementary intersection condition proves the polyhedral
equivalence. In those equivalences alone, the earlier variant that
adds only elementary intersection is also sufficient: if \(K=0\)
and either antecedent holds, L2 itself makes \(X,Y\) disjoint
and hence compatible. This explains the chronological empty-case
qualification without using it in a place where L2 is unavailable.

\paragraph{Elementary parents suffice for At~11\('\).}
The primary formulation uses elementary compatible parents and arbitrary
figure refinements of them. Assume that form, and let general compatible
parents \(F,G\) and refinements \(P\ll F,Q\ll G\) satisfy
\(P|K=Q|K\), where \(K=F\cap G\). For arbitrary strata
\(x\in D(P),y\in D(Q)\), let
\(a=c_F(x),b=c_G(y)\). The elementary parents \(a,b\) are
compatible. The figures \(P|a\ll a,Q|b\ll b\) contain
\(x,y\), respectively. Their restrictions to \(a\cap b\)
are equal, since \(a\cap b\leq K\) and restriction is transitive
along incidence inclusions. The elementary-parent form of At~11\('\) makes \(P|a,Q|b\) compatible, hence makes \(x,y\)
compatible. At~3 gives \(P\bowtie Q\). Conversely, the
all-figure condition includes the elementary-parent case. Thus these
parent domains give exactly the same axiom over the prime core; no
assumption that the refiners themselves are elementary is made.

\paragraph{Finite-cover gluing and uniqueness.}
Let a family \((F_i)\) cover \(F\) by incidence join and let
\(P_i\ll F_i\) have equal restrictions on every pairwise overlap.
Under At~11\('\), any \(P_i,P_j\) are compatible because their
parents lie below \(F\). For a finite family these compatible
figures have a common bound and a join: inductively, compatibility
of the accumulated join with the next figure follows from its
deployment union and the stratum criterion. Put
\(P=\bigvee_i P_i\), with \(P=0\) for the empty family.
Its deployment is the union, and At~4 gives \(P\ll F\).
Restrictions commute with this incidence union. By (OI1) and the
matching condition, for each \(i,j\),
\[
 P_j|F_i=P_j|(F_i\cap F_j)
          =P_i|(F_i\cap F_j)\leq P_i.
\]
The term \(j=i\) equals \(P_i\), so \(P|F_i=P_i\).

For uniqueness, any \(Q\ll F\) with those restrictions is
the union of them. Indeed for \(x\in D(Q)\), its elementary
carrier \(c_F(x)\) lies below some \(F_i\), because prime
deployment turns the incidence cover into a union. Hence
\(x\ll F_i\) and \(x\in D(Q|F_i)\). Thus \(Q=P\).
This uniqueness proof holds for arbitrary cover index sets whenever
the proposed union exists. In the empty case \(F=0\), refinement
to zero forces \(Q=0\), as the stratum test has no target candidate.
Conversely, apply finite-cover gluing to the two-parent cover of
\(F\vee G\). A glued refinement contains the two input
refinements, giving their compatibility and hence At~11\('\).

\paragraph{Locally stationary directed unions.}
For arbitrary indices, let \(J\) run over the finite subsets,
including the empty subset, and let \(P_J\) be the finite glued
union. This is an incidence-increasing directed family of refinements
of \(F\). Each elementary \(x\leq F\) lies in some \(F_i\)
by bounded primeness. For every \(J\) containing that index,
the matching restrictions give
\[
 P_J|x=P_i|x.
\]
For each other \(j\), the same overlap argument shows
\(P_j|x\leq P_i|x\); the included index realizes equality.
Thus the exact locally-stationary hypothesis of At~Fil holds.
It supplies \(\sup_J^{\leq}P_J\) in the atlas. Bounded primeness
makes its deployment the union of all the \(P_i\), so At~4 gives
refinement of \(F\); the preceding restriction and uniqueness
proofs apply unchanged. No L1 or finiteness of deployments is used.
In a full canonical magazine family, the union of any pairwise
compatible collection of figures is a closed clique and is admitted,
so the required union closure holds directly.

\paragraph{A complete prime-core obstruction to infinite gluing.}
Let the elementary set be \(\{a_i,b_i:i\in\mathbb N\}\),
with incidence equality, ordinary refinement consisting of equality
and \(a_i\ll b_i\), and primitive disjointness exactly between
different indices. The two orders satisfy Mag~1. A nonempty carrier
domain is a singleton, so Mag~2 holds and internal refinement equals
ordinary refinement. Mag~3 is symmetric/antireflexive and hereditary
because refinement preserves index. Mag~4 is vacuous under equality
incidence. Elementary compatibility says that two objects agree or
have different indices. Full figures are therefore partial choices
of at most one object per index.

Admit precisely such choices containing only finitely many of the
\(a_i\), with no restriction on the number of chosen \(b_i\).
This is an admitted atlas: it contains all principal singletons and zero,
is downward closed, and is closed under finite compatible unions.
Directly, every family bounded by an admitted figure has its union
there, since its number of choices of \(a_i\) is bounded by the parent's
finite number. Singletons are completely join-prime and generate
every admitted figure. Compatibility is agreement of choices at
common indices, and its stratum criterion is exact. Stratumwise
refinement is the indexwise two-element chain test; it is a partial
order, contains incidence, has the unique target object at each
used index as carrier, satisfies compatible-refinement implies
incidence, and has transitive internal refinement. Thus this is a
complete prime-core example, not merely a poset of selected subsets.

At~11\('\) holds throughout this atlas. Compatible parents make
the same choice at their common indices. Restrictions of refinements
to the common parent consist of exactly their choices at those
indices. Matching restrictions therefore forbid any conflicting
choices in the two refinements. Their union is a partial choice
with finitely many \(a_i\) and is admitted, giving compatibility.

Now \(F=\{b_i:i\in\mathbb N\}\) is admitted and is covered
by its singleton figures \(F_i=\{b_i\}\). The refinements
\(P_i=\{a_i\}\) match on all empty overlaps. Their unique
possible glued deployment would be \(\{a_i:i\in\mathbb N\}\),
which is not admitted. No other glue exists by the uniqueness
argument or directly by testing each index. The finite unions
\(P_J\) are directed refinements of \(F\), locally stationary
at every \(b_i\), but have no admitted incidence upper bound.
So At~Fil fails exactly where the infinite gluing argument requires
it. This proves that finite-cover gluing/At~11\('\) alone does not
imply infinite-cover gluing; a suitable closure assumption is needed
for that deduction. This infinite argument is symbolic.

\end{proof}

\section{Scope and the polyhedral empty case} \label{optional:source-comparison} The proof above gives the relative-shadow identity on its precise
fixed-parent domain, the all-figure reduction of L2, every carrier
case in the CL(spac) implication, and the empty and infinite cover
arguments. No L1 is inserted into the arrows whose hypotheses omit
it. In particular, L3 plus CL(spac) gives C without L1 or L2.

Primary scan~69 states At~11\('\) for elementary parents
and general refiners. The reduction in the proof explains exactly
why this is the all-figure version used here. The following pages
separate uniqueness and finite gluing from existence of the required
infinite supremum; scan~80 repeats the finite-versus-infinite
distinction in its revised diagram
\cite[cote~156-6, scans~67--71 and 80]{GrothCote156-6}.
The directed-family argument uses the eventually stationary At~Fil
premise, not the earlier At~11~bis condition. The countable partial-choice obstruction is the same known
admission pattern developed more fully in
Counterexample~\ref{filtered-atlas:independence}; its complete
prime-core verification is included here for the exact gluing claim.
No claim that At~Fil is individually necessary for every atlas with
infinite gluing is made.

The earlier elementary-intersection-only polyhedral criterion and
the later empty-or-elementary version have the same consequences
\emph{under L2}, because L2 supplies the empty-intersection case.
That observation applies to the two absolute/lieu equivalences.
It does not replace CL(pol) by the earlier restricted version in
\(\mathrm D_0+\mathrm L1+\mathrm{CL(pol)}\Rightarrow\mathrm L2\):
there L2 is the conclusion, and the proof explicitly uses the empty
alternative in (P). This retains the chronological conventions of
primary scans~11 and 17 without an extra hypothesis or an
unproved equivalence between their unrestricted formulations
\cite[cote~156-7, scans~11 and 17]{GrothCote156-7}.

  Earlier carrier results, several
constituent optional implications and the known filtered-atlas pattern
were background for both actors. This agrees with the original proposition at its whole scope.

\endgroup
\space
\chapter{The hypotheses behind the support dictionary}
\label{chap:support-dictionary}

\begingroup
\section*{Abstract}
We distinguish three support-witness conditions: an arbitrary refining
figure as witness, an elementary refining witness, and a refining lieu.
We prove the precise sufficient hypotheses that compare them. The
figure and lieu conditions agree under L1 and relative D. They do not
agree over the unrestricted prime carrier core, even when the strong
magazine axioms and all relative compatibility and disjointness clauses
hold. Our counterexample has only empty and singleton deployments,
so every admitted figure is finite although the set of strata is
infinite. We also correct a chronological locator while preserving the
valid maximality theorem and the separate extension conventions.

\noindent\textit{Methods: least carriers, stratumwise disjointness,
restriction to an elementary parent and a discrete incidence atlas.}

The arbitrary-figure support law is the proposition on scan~82 of cote~156-6, where the proposed label At~13 is struck out.
The displayed At~13 on page~84 has an elementary parent and asks for
a lieu witness. The later At~supp on scan~19 of cote~156-7
uses an elementary witness and states the arbitrary-parent version
separately
\cite[cote~156-6, scans~82 and 84]{GrothCote156-6}
\cite[cote~156-7, scan~19]{GrothCote156-7}.
In \cite[Definition~A.4]{AteliersSetAtlases2026} these names denote a normalized figure law; we keep each actual domain before comparing the laws.

\section{The three predicates and the relative hypotheses}
Work in the prime carrier core of
Theorem~\ref{abstract:carrier-calculus}. Write \(E(F)\) for the
incidence deployment of a figure \(F\), \(M\) for the elementary
strata, and \(0\) for the empty figure. Compatibility \(\bowtie\)
means an admitted common incidence upper bound. Whole disjointness is
\[
 F\parallel G\quad\Longleftrightarrow\quad
 F\bowtie G\text{ and }F\cap G=0.
\]
It is hereditary for incidence subfigures. It is also equivalent to
disjointness of every cross-pair of elementary strata: such a test
gives compatibility by the prime incidence axiom, and a common stratum
would have to be disjoint from itself. The converse follows by
incidence heredity. This includes zero figures and arbitrary infinite
admitted deployments.

Let \(L\) be the refinement-minimal members of \(M\), and put
\[
 \ell(F)=\{p\in L:p\ll F\},\qquad
 U_x=\{p\in L:p\rho x\}.
\]
L1 says \(U_x\ne\varnothing\) for every \(x\in M\).
A lieu is an incidence atom. The primary At~13 uses \(\ell(x)\),
not the potentially smaller open shadow \(U_x\).

For compatible parents \(F,G\), set \(K=F\cap G\), and take
\(P\ll F,Q\ll G\). The optional relative clauses are
\begin{align*}
 \mathrm C &: P|K\bowtie Q|K\Longrightarrow P\bowtie Q,\\
 \mathrm D &: P|K\parallel Q|K\Longrightarrow P\parallel Q,\\
 \mathrm D_0 &: F\parallel G\Longrightarrow P\parallel Q.
\end{align*}
Their parent-compatibility and refinement hypotheses remain in force.
Relative D implies D0: disjoint parents have overlap \(0\), and both
restrictions are \(0\), so its antecedent is true.

We name the three support conditions as follows. The normalized
figure law is
\begin{equation}
 \begin{split}
 \mathrm S:\quad P\ll F,\quad&H\parallel P,\quad H\not\parallel F\\
 &\Longrightarrow\exists Q\ll F\quad
       [Q\parallel P\text{ and }Q\not\parallel F].
 \end{split}
 \label{support-dictionary:S}
\end{equation}
The literal elementary-parent lieu condition is
\begin{equation}
 \begin{split}
 \mathrm E:\quad x\in M,\ P\ll x,\quad&H\parallel P,\quad H\not\parallel x\\
 &\Longrightarrow\exists p\in\ell(x)\quad
       [p\parallel P\text{ and }p\not\parallel x].
 \end{split}
 \label{support-dictionary:E}
\end{equation}
The later elementary-witness condition is
\begin{equation}
 \begin{split}
 \mathrm T:\quad x,h\in M,\ P\ll x,\quad&h\parallel P,\quad h\not\parallel x\\
 &\Longrightarrow\exists q\in M,\ q\ll x\quad
       [q\parallel P\text{ and }q\not\parallel x].
 \end{split}
 \label{support-dictionary:T}
\end{equation}
The test figure in E may be any admitted figure, as on physical
page~84. The test in the displayed later T is elementary, as on
physical 156-7/19. A test with the stated non-disjointness is
automatically nonzero.

\section{The complete comparison and its boundary}
\begin{theorem}[Qualified support normalizations]
\label{support-dictionary:complete}
In the prime carrier core, the following implications hold:
\begin{align*}
 \mathrm S+\mathrm{L1}+\mathrm D_0&\Longrightarrow\mathrm E,
 &\mathrm E+\mathrm D&\Longrightarrow\mathrm S,\\
 \mathrm S&\Longrightarrow\mathrm T,
 &\mathrm T+\mathrm D&\Longrightarrow\mathrm S.
\end{align*}
Consequently S, E and T are equivalent under L1 and relative D.
No assertion of necessity or minimality of this sufficient hypothesis
list is made.

There is a full canonical prime atelier satisfying the strong
Mag~1--4 clauses, C, D, D0, S and T in which E fails. Every admitted
figure in this example has finite deployment. Its stratum set is
infinite and has no lieux. Thus the unqualified identification of the
normalized figure law with literal At~13 is false over the prime core,
even with the stated relative axioms.
\end{theorem}
\sourcecredit{Grothendieck supplies the source predicates and questions, \citet[cote~156-7, scans~16--19]{GrothCote156-7}; the normalized figure law is that of \cite[Definition~A.4]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-dictionary:complete}
\leavevmode\par
\paragraph{From a figure witness to a lieu.}
Assume S, L1 and D0, and consider an E-input. S supplies a figure
\(Q\ll x\), disjoint from \(P\) and not disjoint from \(x\).
It is nonzero. Choose \(z\in E(Q)\) and then, by L1, choose
\(p\in U_z\). Thus \(p\ll z\leq Q\ll x\).
D0 transports \(Q\parallel P\) to \(p\parallel P\).
If \(p\parallel x\), D0 applied to \(p\ll x\) would give
\(p\parallel p\), which is impossible for a nonzero figure.
Hence \(p\in\ell(x)\) is the required E-witness.

\paragraph{From an elementary-parent lieu witness to a figure witness.}
Assume E and relative D. Take an S-input \(P\ll F\) with
\(H\parallel P\) and \(H\not\parallel F\).
By the stratumwise disjointness criterion, some \(x\in E(F)\)
satisfies \(H\not\parallel x\); otherwise every cross-pair of
strata of \(H,F\) would be disjoint. Since \(P|x\leq P\),
incidence heredity gives \(H\parallel P|x\). Apply E to the
refinement \(P|x\ll x\). It provides a lieu \(p\ll x\)
disjoint from \(P|x\).

Apply relative D to the compatible parents \(F,x\), whose
intersection is \(x\), and to their refiners \(P,p\).
Their overlap restrictions are \(P|x\) and \(p|x=p\).
Thus \(p\parallel P\). Also \(p\ll x\leq F\).
Since D implies D0, disjointness of \(p\) from \(F\) would again
make \(p\) disjoint from itself. Therefore \(p\) is the
required S-witness. L1 was not used in this direction.

\paragraph{The later elementary witness.}
Assume S and consider a T-input. Its witness \(Q\ll x\) is not
disjoint from \(x\). Some \(q\in E(Q)\) is therefore not
disjoint from \(x\), by the same stratumwise criterion. Incidence
heredity gives \(q\parallel P\), and \(q\ll x\). This proves T.

Conversely assume T and D, and start with an S-input. As above choose
\(x\in E(F)\) with \(H\not\parallel x\). Choose
\(h\in E(H)\) with \(h\not\parallel x\), again using the
stratum criterion. We have \(h\parallel P|x\). T gives
\(q\in M\), \(q\ll x\), with \(q\parallel P|x\) and
\(q\not\parallel x\). D for the parents \(F,x\) gives
\(q\parallel P\). If \(q\parallel F\), incidence heredity
along \(x\leq F\) would give \(q\parallel x\), a contradiction.
Thus \(q\) is an S-witness. These arguments prove all four
implications and the equivalence under L1 and D.

\paragraph{The complete separating atelier.}
Let
\[
 M=\{m_n:n\in\mathbb Z\},\qquad
 m_i\leq m_j\Longleftrightarrow i=j,\qquad
 m_i\ll m_j\Longleftrightarrow i\leq j,
\]
and take the primitive relation \(\delta\) to be empty. Every
incidence principal past is a singleton. The exclusive-past
compatibility test makes two distinct elements incompatible, because
their unique cross-pair is not in \(\delta\). Equal elements are
compatible by the empty universal test. Consequently the full
canonical family of clique downsets is
\[
 \mathscr F=\{0\}\cup\{F_n=\{m_n\}:n\in\mathbb Z\}.
\]
Incidence is inclusion. Figure refinement has \(0\) below every figure,
and \(F_i\ll F_j\) precisely when \(i\leq j\).

Every incidence-bounded family has at most one nonzero value. Its join
is that value if it occurs, and is \(0\) otherwise. This verifies all
bounded joins, including empty and arbitrarily indexed families.
The nonzero figures are exactly the completely join-irreducibles:
a family joining to \(F_n\) must contain \(F_n\). They are also
prime for bounded joins by the same description. Each figure is
generated by its elementary strata. Two figures are compatible iff
one is \(0\) or they are equal; their elementary-pair test has exactly
this truth value. These prove the full prime incidence core.

Refinement is a partial order containing incidence. Its stratum
formula is exactly the integer comparison for nonzero figures and
the vacuous formula for source \(0\). A nonzero source does not refine \(0\).
For \(m_i\ll F_j\), the sole carrier candidate is \(m_j\),
so the least-carrier axiom holds. Compatible elementary refinement
forces equality, hence incidence. Internal refinement is the integer
order itself, since \(c_j(m_i)=m_j\) whenever \(i\leq j\);
it is transitive. This verifies At~4--7.

The strong magazine laws also hold. The two elementary orders are
partial orders with the required inclusion, and every carrier candidate
set is a singleton. Empty primitive disjointness is symmetric,
irreflexive and hereditary under internal refinement. A principal
incidence past contains no distinct pair, so the full Mag~4 condition
is vacuous. All figures have at most one stratum, although there are
infinitely many strata and figures.

\paragraph{Every relative and support input.}
Whole disjointness means that at least one figure is \(0\): different
nonzero figures are incompatible, and a nonzero self-pair has nonzero
meet. Thus every nonzero figure has cosupport \(\{0\}\), while \(0\)
is disjoint from all figures.

For C and D, compatible nonzero parents must both equal \(F_n\).
Their overlap is \(F_n\), and every refinement restricts to itself
on that overlap. Both relative implications are therefore identities.
If one parent is \(0\), its only refiner is \(0\) and both overlap restrictions
are \(0\); the conclusions are the true compatibility and disjointness
of \(0\) with the other refiner. These cases exhaust all compatible
parent pairs. D0 holds because disjoint parents have a zero member.

For S, nonzero \(P\ll F\) have equal cosupport, so its antecedent
cannot occur. For \(P=F=0\), it also cannot occur. For
\(P=0\ll F_n\), take \(Q=F_n\): this witness refines the
parent, is disjoint from \(0\) and is not disjoint from the parent.
This verifies S on every input. The same witness is elementary, so
the identical cases verify T.

There is no lieu: \(m_{n-1}\ll m_n\) strictly for every integer.
Thus L1 fails, while L3 has empty open-shadow tests. For any
\(x=F_n\), the refinement \(P=0\) and test \(H=F_n\)
satisfy the premise of E. But \(\ell(F_n)=\varnothing\), so
there is no possible conclusion witness. This proves the asserted
failure and completes the counterexample, including every zero case.
\end{proof}

\section{The exact source correction and the surviving definitions}
\label{support-dictionary:source-comparison}
The corrected dictionary may define S as its normalized support axiom,
credit the proposition on physical 156-6/82, state the distinct E on
physical 84 and T on physical 156-7/19, and invoke the comparison above
when its hypotheses hold. The original source's unqualified
``At13, or At supp'' identification does not give an unconditional
equivalence of the actual primary predicates.

The displayed At D is on physical 156-7/16, manuscript p.~15; physical 17 contains the whole-figure proposition, the D0 corollary and At pol \cite[cote~156-7, scans~16--17]{GrothCote156-7}.
The first relative compatibility heading on physical 9 is overwritten; we do not resolve it from the later name.

The stated maximality theorem in the dictionary explicitly retains
L1--L3 and the relative calculus. Its full proof survives as
Theorem~\ref{modern-c:bridge}; the finite configuration proof and its
primary comparison are Theorem~\ref{refdata:maximality} and
Proposition~\ref{refdata:primary-bridge}. The counterexample above
does not satisfy L1. Likewise the mixed incidence rule of At~14~bis
must keep its geometric complementary-target domain separate from the
literal all-target reading. Both are explicitly stated in the extension
discussion preceding Theorem~\ref{extension-objects:full-model}.
The dictionary's short phrase ``mixed incidence rule'' does not change that domain. At~14~ter remains a separate optional
uniqueness axiom for an elementary extension of the prescribed boundary.

The neighboring notation and irreducibility definitions need no new
theorem. Their precise meanings are already printed in
\eqref{magatelier:eq:irreducible}--\eqref{magatelier:eq:prime},
Theorem~\ref{abstract:carrier-calculus},
\eqref{refdata:bs}, and the shadow comparison preceding
Proposition~\ref{refdata:primary-bridge}. Complete irreducibility is
weaker than bounded primeness, as the fully verified
Proposition~\ref{magatelier:diamond} shows. Finiteness of every
deployment does not imply finiteness of the entire figure system;
the present example makes that distinction explicit as well.

Two separate checks gave different valid separating models.  The second check used the already printed full downset atelier of the integer chain: every nonempty downset meets every other, there are no lieux, S holds by the same cosupport argument, and E fails at a zero refinement of a principal past. Those figures have a different incidence structure from our
singleton atlas. Both constructions rest on the support reductions of the literature and the earlier carrier theory.
Those views confirm the changed label on page 82, the ordinary
lieu-shadow domain on page 84 and the exact At D locator. They make no
claim about the uncertain heading on page 9.
\endgroup
\space
\chapter{Reconstruction from ordered spatial deployments}
\label{chap:typed-spatial}

\begingroup
\section*{Abstract}
We reconstruct a strong spatial magazine from its incidence order and
primitive orthogonality. Each principal incidence ideal is labeled by
the orthogonality closures of its strata. The labels must be distinct,
nonzero and pairwise orthogonal, and the resulting ordered deployments
must distinguish the strata. A unique monotone support-containing map
then determines ordinary refinement; requiring the greatest label to
map to the greatest label determines internal refinement. We prove
the least-carrier law, all strong magazine clauses and uniqueness,
including empty and infinite domains. A five-cycle distinguishes
orthogonal support labels from merely disjoint subsets and identifies
the exact additional strong At~4 condition needed for the latter reading.

\noindent\textit{Methods: orthogonality closure, transported incidence
orders, unique carriers and factorization through a principal ideal.}

The spatial condition and the reconstruction method are given in the
primary account on scans~46--50 of cote~156-9. Its target on
page~48 consists of nonzero pairwise orthogonal supports; the separate
order on a deployment is transported from incidence. The explicit
At~4 provisos on pages 47 and 49 remain part of that account
\cite[cote~156-9, scans~46--50 (his pp.~42--46)]{GrothCote156-9}.
The positive part of the typed theorem is \cite[Theorem~1.17]{AteliersSetAtlases2026}.

\section{The labels, their order and the spatial condition}

Let \(E\) be a set with a partial incidence order \(\leq\) and a
symmetric irreflexive relation \(\perp\). For \(A\subseteq E\), set
\[
 N(A)=\{z\in E:\forall a\in A,\ z\perp a\},\qquad
 \operatorname{cl}(A)=N^2(A),\qquad S_x=\operatorname{cl}\{x\}.
\]
A support is a closed subset. For subsets \(A,B\), the notation
\(A\perp B\) means that every member of \(A\) is orthogonal to
every member of \(B\). Equivalently, \(A\subseteq N(B)\).

For each \(x\), label \(\Delta x=\{u:u\leq x\}\) by
\(u\mapsto S_u\). When these labels are distinct, they inherit the
incidence order:
\[
 D_x=\bigl(\{S_u:u\leq x\},\leq_x\bigr),\qquad
 S_u\leq_x S_v\quad\Longleftrightarrow\quad u\leq v.
\]
The greatest label is \(S_x\). This transported order is separate
from inclusion between the supports. In particular, two different
nonzero orthogonal labels cannot contain one another, even when
their corresponding strata are incident.

A map between deployments will be called a carrier when it is
order preserving for the transported orders and contains each source
label in its image:
\begin{equation}
 h:D_x\longrightarrow D_y,\qquad S\subseteq h(S)
 \quad(S\in D_x).
 \label{typed-spatial:carrier}
\end{equation}
For an existing strong magazine, the primary spatial condition says
that existence of this map is sufficient as well as necessary for
ordinary refinement. Once ordinary refinement is known, internal
refinement is characterized by the map taking the greatest label to
the greatest label
\cite[cote~156-9, scan~46, lines 14--29, and pp.~46--47,
the definition of spatiality]{GrothCote156-9}.

For clarity, the strong magazine clauses used here require two partial
orders \(\leq,\ll\), with incidence implying refinement; for each
\(x\ll y\), a least member \(c_y(x)\) of
\(\{z\leq y:x\ll z\}\); and the derived internal relation
\(x\rho y\iff (x\ll y\text{ and }c_y(x)=y)\). Primitive orthogonality
must be symmetric, irreflexive and hereditary under internal
refinement on both sides. Finally, the full common-past law is
\begin{equation}
 u,v\leq w,\quad u\ne v\quad\Longrightarrow\quad u\perp v.
 \label{typed-spatial:strong-at4}
\end{equation}
These are the strong Mag~1--4 of
Theorem~\ref{relational:strong-equivalence}. We will verify them
directly, as well as the equivalent factorization and exchange laws.

\Needspace{8\baselineskip}
\begin{theorem}[The complete typed spatial reconstruction]
\label{typed-spatial:reconstruction}
Suppose that, for every \(x\in E\), the labels of \(D_x\) are
distinct, nonzero and pairwise orthogonal. Suppose also that
\(x\mapsto D_x\) is injective as a map to ordered families of
actual support labels. Then there is a unique spatial internal
refinement making these incidence and orthogonality data a strong
magazine. It is
\begin{equation}
 x\rho y\quad\Longleftrightarrow\quad
 \text{there is a carrier }h:D_x\to D_y\text{ with }h(S_x)=S_y.
 \label{typed-spatial:internal}
\end{equation}
Its ordinary refinement is existence of a carrier without the final
condition on the greatest labels. Every such map is unique. If
\(h(S_x)=S_z\), then \(z\leq y\) and
\begin{equation}
 \begin{aligned}
 x\ll y&\quad\Longleftrightarrow\quad
 \exists z\ (x\rho z\leq y),\\
 \{w\leq y:x\ll w\}&=\{w:z\leq w\leq y\}.
 \end{aligned}
 \label{typed-spatial:least}
\end{equation}
Thus \(z=c_y(x)\), and the factorization is unique.

The assertions hold for arbitrary \(E\), including the empty set,
and for infinite principal incidence ideals. They require no
nonempty-lieu or finite-principal-ideal hypothesis.

If pairwise orthogonality of labels is weakened to pairwise
set-disjointness, the conclusion can fail, even when every strict
incidence pair is orthogonal. Adding the full condition
\eqref{typed-spatial:strong-at4} is necessary and sufficient to
repair the weakened hypotheses.
\end{theorem}
\sourcecredit{Grothendieck supplies the spatial construction, \citet[cote~156-9, scans~46--50]{GrothCote156-9}; its positive part is \cite[Theorem~1.17]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:typed-spatial:reconstruction}
\leavevmode\par
\paragraph{Closure and orthogonality.}
The map \(N\) reverses inclusion. Symmetry gives
\(A\subseteq N^2(A)\), and this inclusion, applied both to \(A\)
and to \(N(A)\), gives \(N^3(A)=N(A)\). Consequently
\(\operatorname{cl}=N^2\) is extensive, monotone and idempotent,
and every polar is closed. Irreflexivity implies \(N(E)=\varnothing\):
a member of \(N(E)\) would be orthogonal to itself. Hence
\(\operatorname{cl}\varnothing=N(E)=\varnothing\), and
\(x\in S_x\) proves that each singleton closure is nonzero.

For arbitrary subsets we have
\begin{equation}
 A\perp B\quad\Longleftrightarrow\quad
 \operatorname{cl}(A)\perp\operatorname{cl}(B).
 \label{typed-spatial:closure-orthogonality}
\end{equation}
Indeed, \(A\subseteq N(B)\) and closedness of \(N(B)\) give
\(\operatorname{cl}(A)\subseteq N(B)=N(\operatorname{cl}(B))\).
The converse follows from extensivity. In particular,
\(x\perp y\iff S_x\perp S_y\). Orthogonal subsets are disjoint:
a point in their intersection would be orthogonal to itself.

\paragraph{Principal subdeployments and unique maps.}
If \(u\leq x\), the deployment \(D_u\) is exactly the principal
ordered subfigure of \(D_x\) below \(S_u\). Both its actual label
set and its transported order agree with that subfigure, by
transitivity of incidence and the definition of the transported order.

If a nonempty support \(S\) is contained in two labels \(T,T'\)
of one target deployment, then those labels intersect. Distinct target
labels are orthogonal and hence disjoint, so \(T=T'\). Every image
of a carrier is therefore unique. This proves uniqueness of the
whole map for each fixed source and target, without a finiteness
assumption.

Define \(x\ll y\) by existence of a carrier and define \(\rho\)
by \eqref{typed-spatial:internal}. Identity maps and composition
preserve order and support containment. Composition also preserves
the condition on greatest labels. Both relations are therefore
reflexive and transitive.

Suppose that carriers \(h:D_x\to D_y\) and \(g:D_y\to D_x\)
both exist. For each \(S\in D_x\),
\[
 \varnothing\ne S\subseteq h(S)\subseteq g(h(S)).
\]
The first and last supports are labels in the same deployment. Their
nonempty intersection forces \(g(h(S))=S\), and the intervening
inclusions force \(h(S)=S\) as actual subsets. The same argument
with \(x,y\) interchanged shows that \(g\) fixes every label.
The two label sets coincide, and the inverse order-preserving maps
give equality of their transported orders. Thus \(D_x=D_y\), and
the assumed injectivity gives \(x=y\). This proves antisymmetry
of \(\ll\), and hence of \(\rho\).

For \(x\leq y\), the inclusion \(D_x\hookrightarrow D_y\)
is a carrier, so incidence implies ordinary refinement. If also
\(x\rho y\), uniqueness makes this inclusion the internal carrier.
It takes \(S_x\) to itself, so \(S_x=S_y\) within \(D_y\).
Distinctness of the labels in that deployment then gives \(x=y\).

\paragraph{Exact factorization and the least carrier.}
Let \(h:D_x\to D_y\) be a carrier, and write its greatest-source
image as \(h(S_x)=S_z\), where \(z\leq y\). Monotonicity puts
every image label below \(S_z\) in the transported order. The
image therefore lies in the principal subdeployment \(D_z\).
Restriction of the codomain yields \(x\rho z\), followed by
\(z\leq y\). Conversely, a carrier witnessing \(x\rho z\)
composed with \(D_z\hookrightarrow D_y\) is a carrier to \(D_y\).
This proves the first formula in \eqref{typed-spatial:least}.

If \(w\leq y\) and \(x\ll w\), compose its carrier into
\(D_w\) with the inclusion into \(D_y\). Uniqueness forces this
composite to be \(h\), so its top image \(S_z\) belongs to
\(D_w\), and \(z\leq w\). Conversely, \(z\leq w\leq y\)
allows the same map to factor through \(D_w\). This proves the
whole candidate-set identity in \eqref{typed-spatial:least}. It
proves leastness, not only minimality, and shows that the internal
relation derived from the least-carrier rule is precisely \(\rho\).
A second factorization \(x\rho z'\leq y\) would give the same
map into \(D_y\), with greatest-source image \(S_{z'}=S_z\);
local label distinctness gives \(z'=z\).

For exchange, suppose \(x'\leq x\rho y\). Restrict the unique
map \(D_x\to D_y\) to \(D_{x'}\). Its greatest-source image
is \(S_{y'}\) for some \(y'\leq y\), and the same principal
factorization gives \(x'\rho y'\). Uniqueness of the image also
gives uniqueness of this \(y'\). Thus the full exchange domain is
covered, including arbitrary lower strata.

\paragraph{The primitive relation and all strong clauses.}
The primitive relation is the given symmetric irreflexive relation.
If \(x'\rho x\) and \(y'\rho y\), the greatest-label condition
gives \(S_{x'}\subseteq S_x\) and \(S_{y'}\subseteq S_y\).
If also \(x\perp y\), equation
\eqref{typed-spatial:closure-orthogonality} and heredity of subset
orthogonality give \(x'\perp y'\). This is Mag~3 on its full
two-sided domain; the one-sided forms use reflexivity on the
unchanged side.

For distinct \(u,v\leq w\), the labels \(S_u,S_v\) are distinct
members of \(D_w\), so the typed-target hypothesis makes them
orthogonal. Equation \eqref{typed-spatial:closure-orthogonality}
gives \(u\perp v\). This is the full strong common-past law,
including incomparable predecessors. Together with the two partial
orders and the least-carrier proof, it verifies all strong Mag~1--4.

\paragraph{Spatiality and uniqueness of the reconstruction.}
The ordinary relation of the constructed magazine is exactly carrier
existence by the factorization already proved. Thus it is spatial.
To prove uniqueness, consider any other strong spatial magazine
with these same incidence and orthogonality data, and write its
ordinary and internal relations as \(\ll_*\) and \(\rho_*\).
Internal heredity implies
\[
 a\rho_*b\quad\Longrightarrow\quad
 N(\{b\})\subseteq N(\{a\})
 \quad\Longrightarrow\quad S_a\subseteq S_b.
\]
For the first implication, a point orthogonal to \(b\) remains
orthogonal to \(a\) when the other side is left unchanged.

If \(x\ll_*y\), every \(a\leq x\) has a least carrier
\(c_y^*(a)\leq y\). The relation
\(a\rho_*c_y^*(a)\) follows from leastness: any target below
\(c_y^*(a)\) refined by \(a\) is also a candidate below \(y\),
and so must equal \(c_y^*(a)\). For \(a\leq b\leq x\),
incidence implies refinement and transitivity gives
\(a\ll_*c_y^*(b)\). Hence \(c_y^*(a)\leq c_y^*(b)\).
The assignment
\[
 S_a\longmapsto S_{c_y^*(a)}
\]
is consequently monotone and contains its source labels. This
proves necessity of the carrier condition directly from the strong
axioms. Spatiality supplies sufficiency, so \(\ll_* =\ll\).
Their candidate sets and least carriers coincide; therefore the
internal relations coincide as well. This is uniqueness among
spatial strong structures, with the original incidence and primitive
orthogonality fixed.

\paragraph{The weak target and its exact repair.}
Take \(E=\mathbb Z/5\mathbb Z\) and let orthogonality mean adjacency
in the five-cycle:
\[
 i\perp j\quad\Longleftrightarrow\quad j\in\{i-1,i+1\}.
\]
For every \(i\),
\[
 N(\{i\})=\{i-1,i+1\},\qquad
 S_i=N(\{i-1\})\cap N(\{i+1\})
     =\{i-2,i\}\cap\{i,i+2\}=\{i\}.
\]
Give \(E\) the incidence order whose only strict pairs are
\(1<0\) and \(4<0\). It is a partial order, and both strict
incidence pairs are orthogonal. The deployment of \(0\) consists
of \(\{1\},\{4\},\{0\}\), with the first two below the last.
Each other deployment consists of its own singleton label. Thus all
labels in each deployment are nonzero, distinct and pairwise disjoint
as subsets. The greatest label identifies the original object, so
the ordered deployments are injective.

Nevertheless \(1,4\leq0\) and \(1\not\perp4\). Strong
At~4 fails before any internal refinement is chosen. No relation
can therefore turn these fixed data into a strong magazine. More
explicitly, containment between the singleton labels forces any
carrier to fix every label. Carrier existence is then inclusion of
the principal incidence ideals, equivalently incidence itself, and
the greatest-label condition gives equality as internal refinement.
This formula does not repair the missing common-past orthogonality.

Conversely, add \eqref{typed-spatial:strong-at4} to the weak target
hypotheses. For distinct \(u,v\leq w\), it gives \(u\perp v\),
and equation \eqref{typed-spatial:closure-orthogonality} makes their
support labels orthogonal. All the fully typed hypotheses are now
present, so the positive construction applies. Necessity follows
from the definition of a strong magazine. This proves the exact
repair assertion.

\paragraph{Size and empty cases.}
All constructions are pointwise on arbitrary sets and arbitrary
principal incidence ideals. Each permitted image is unique, so no
choice among competing labels is needed. If \(E=\varnothing\),
both reconstructed refinement relations are empty, and all axioms
and uniqueness statements hold vacuously. No nonempty elementary
object is introduced in that case. No finiteness or nonempty-open-shadow
condition was used anywhere in the proof.
\end{proof}

\section{Exact source comparison and retained scope}
\label{typed-spatial:source-comparison}

The positive proof implements the primary carrier factorization
through the principal subfigure below the image of the greatest
label. The human text supplies the transported-order requirement,
the sufficient spatiality condition, the target orthogonality and
the explicit At~4 provisos
\cite[cote~156-9, scans~46--49]{GrothCote156-9}.
The final page's comparable-pair At spat~2 is enough only together
with the fully typed spatial target on page~48; a raw disjoint-subset
reading loses the common-past condition. We preserve the stated
target type and the provisos rather than declaring the qualified
human reconstruction false.

The finite verification is the displayed
neighborhood calculation and the complete list of strict incidence
pairs.

The theorem reconstructs a spatial strong magazine. It adds no
nonempty-lieu axiom or arbitrary extension-admission requirement.
The fully calculated examples in
Counterexample~\ref{spatial-separations:two-directions} therefore
retain their force: strong divisibility and extension existence do
not force ordered-deployment injectivity, and a fully typed spatial
structure can have an empty open-lieu shadow.
\endgroup
\space
\chapter{Cographs and orthomodular support lattices}
\label{chap:cographs}

\begingroup
\section*{Abstract}
The support lattice of a finite cograph is orthomodular. We prove
this directly from the recursive graph construction: graph join gives
a product of support ortholattices, and disjoint union gives their
horizontal sum. We identify every closed set and every operation in
both constructions, including the exceptional empty graph. The
condition is sufficient but not necessary, even for strict comparability
of a five-element poset. Its comparability graph contains an induced
four-vertex path, while its support lattice is an eight-element Boolean
algebra. An explicit set representation verifies the latter claim.

\noindent\textit{Methods: common-neighbor polarity, graph decomposition,
horizontal sums and finite Boolean representations.}

The original recursive cograph definition uses single vertices,
disjoint union and complementation
\cite[\S1, p.~163; finite induced-subgraph convention in \S2,
pp.~164--165]{C6RefCorneil1981}.
The equivalent join formulation will be justified below. The support lattice proposition is also \cite[Proposition~5.5]{AteliersSetAtlases2026}. The five-point example and the graph decomposition argument are given with their complete definitions and proofs.

\section{Conventions and the complete result}
Graphs here are simple and undirected. Their adjacency relation is
orthogonality; for a poset it is strict comparability, rather than
incomparability. For the vertex set \(E\), write
\[
 N(A)=\{x\in E:(\forall a\in A)\ x\perp a\},\qquad
 \Sigma(E)=\{A\subseteq E:N(N(A))=A\}.
\]
A graph join of two graphs on disjoint vertex sets adds every edge
between the two parts. Their disjoint union adds no such edges.
A nonempty finite cograph is built from single-vertex graphs by these
two operations. This is equivalent to using disjoint union and
complementation: join is the complement of the union of the two
complemented factors, and the union/join class is closed under
complementation by induction and the two graph De Morgan identities.
The empty graph is treated separately; if included among cographs,
its support lattice satisfies the orthomodular law vacuously.

\begin{proposition}[Cograph sufficiency and a strict comparability exception]
\label{cographs:strict-sufficiency}
Every finite cograph has an orthomodular support lattice. More
precisely, graph join gives a direct product of support ortholattices,
and disjoint union of two nonempty graphs gives their horizontal sum,
with all bottoms identified and all tops identified. These two
constructions preserve orthomodularity.

The converse fails even for the strict-comparability graph of the
five-element poset
\[
       u<v<w,\qquad r<w,\qquad u<s,
\]
with no additional strict relations except \(u<w\). Its graph has
an induced path \(r-w-u-s\), so is not a cograph, whereas its
support ortholattice is Boolean with eight elements.
\end{proposition}
\sourcecredit{\citet[\S1, p.~163; finite induced-subgraph convention in \S2,
pp.~164--165]{C6RefCorneil1981}.}

\Needspace{6\baselineskip}
\begin{proof}\label{proof:cographs:strict-sufficiency}
\leavevmode\par
\paragraph{The support ortholattice and empty graph.}

For a symmetric irreflexive relation on a set \(E\), put
\[
 N(A)=\{x\in E:(\forall a\in A)\ x\perp a\},\qquad
 \operatorname{cl}(A)=N(N(A)),\qquad
 \Sigma(E)=\{A:\operatorname{cl}(A)=A\}.
\]
Symmetry gives \(A\subseteq N(N(A))\). Antitonicity of
\(N\), applied to this inclusion and to its instance for \(N(A)\),
gives \(N^3(A)=N(A)\). Thus \(N^2\) is an extensive,
monotone, idempotent closure. Its closed sets form a complete lattice,
with intersections as meets and closure of unions as joins.
The map \(N\) preserves closed sets and is an antitone involution
on them. Irreflexivity gives \(N(E)=\varnothing\),
\(N(\varnothing)=E\) and \(A\cap N(A)=\varnothing\).
For closed \(A\),
\[
 N(A\cup N(A))=N(A)\cap N(N(A))=N(A)\cap A=\varnothing,
\]
so \(A\vee N(A)=E\). This is an ortholattice.
Orthomodularity means, for every closed \(A\subseteq B\),
\[
             B=A\vee(B\cap N(A)).                         \tag{C1}
\]
For \(E=\varnothing\), the one-element lattice satisfies this
identity. If a convention requires a nontrivial ortholattice, the
empty graph is instead stated separately with this vacuous law.

\paragraph{Graph join gives a direct product.}
Let finite or infinite orthogonality graphs \(G_1,G_2\) have
disjoint vertex sets \(E_1,E_2\). Their graph join adds every
cross edge. For \(A\subseteq E_1\amalg E_2\), put
\(A_i=A\cap E_i\). Then
\[
 \begin{aligned}
 N_G(A)&=N_1(A_1)\amalg N_2(A_2),\\
 \operatorname{cl}_G(A)&=\operatorname{cl}_1(A_1)
                         \amalg\operatorname{cl}_2(A_2).
 \end{aligned}                                           \tag{C2}
\]
A vertex in one part is already adjacent to every vertex in the other;
only its same-part requirements remain. This proves the first formula,
and applying it twice proves the second, including empty inputs or
parts. The map
\[
 \Sigma(G)\longrightarrow\Sigma(G_1)\times\Sigma(G_2),
 \qquad A\longmapsto(A_1,A_2)
\]
is an ortholattice isomorphism: inverse is disjoint union; order,
meets, joins and orthocomplement are componentwise by (C2).
If both factors satisfy (C1), their product does so componentwise.
No finiteness of the factors was needed in this argument.

\paragraph{Disjoint union gives a horizontal sum.}
Assume first that \(E_1,E_2\) are both nonempty. Let
\(G=G_1\amalg G_2\), with no cross edges. If a nonempty
\(A\) lies in \(E_i\), then \(N_G(A)=N_i(A)\).
If this is nonempty, its second polar is
\(\operatorname{cl}_i(A)\), still in \(E_i\). If it is
empty, its second polar is all of \(E\). If \(A\) meets
both parts, its polar is empty and its closure is all of \(E\).
Consequently the nonempty proper closed sets of \(G\) are exactly
the nonempty proper closed sets of its two factors. To justify the
word ``proper'', a closed set of a nonempty factor has empty polar
exactly when it is the factor's top; otherwise its polar is nonempty.
The empty set and all of \(E\) are the common bottom and top.

This describes the horizontal sum of the factor ortholattices:
identify their bottoms and tops, and retain every other element in
its own factor. Distinct-factor internal elements have meet zero
and join one: their sets have empty intersection, and their union
meets both parts. Within a factor, meets and joins are its own,
with its top represented by global \(E\); orthocomplement stays in
that factor on internal elements, and interchanges the common ends.
This verifies the complete claimed ortholattice isomorphism.

If \(A\leq B\) in this horizontal sum, either \(A=0\),
\(B=1\), or both internal elements belong to the same factor.
The orthomodular identity is immediate in the first case, is the
orthocomplement law in the second, and is (C1) inside that factor
in the third. Thus a horizontal sum of orthomodular ortholattices
is orthomodular. If a graph part is empty, omit that part; its union
is the other graph. One must not identify the sole element of an
empty factor with both ends of a nontrivial horizontal sum.

\paragraph{Induction on the graph construction.}
Use the recursive convention: a nonempty finite cograph is generated
from one-vertex graphs by graph joins and disjoint unions. The empty
graph may be included separately. A one-vertex graph has precisely
its empty and full closed sets, hence the two-element Boolean lattice.
The two preceding constructions preserve orthomodularity. Structural
induction proves the stated sufficient condition for every finite
cograph, and the opening paragraph covers the empty graph.

For the negative example below we also need the elementary fact
that such recursively generated graphs have no induced four-vertex
path \(P_4\). It follows by the same induction. An induced
\(P_4\) cannot use both parts of a disjoint union, since it is
connected. It cannot use both parts of a join, since its complement
would then be disconnected, whereas the complement of \(P_4\)
is again a connected four-vertex path. Therefore any induced
\(P_4\) must lie wholly inside one factor, which induction
excludes. No converse characterization is needed to certify that
our example is not a recursively generated cograph.

\paragraph{The five-element comparability counterexample.}
Let
\[
 E=\{u,v,w,r,s\},
\]
with strict order generated by
\[
 u<v<w,\qquad r<w,\qquad u<s.
\]
The exact strict pairs are
\[
 (u,v),(v,w),(u,w),(r,w),(u,s).                             \tag{C3}
\]
This is a strict partial order: its only nontrivial composable
strict pair is \(u<v<w\), whose composite \(u<w\) is
included, and no reversed pair or directed cycle occurs.
Its strict-comparability graph has precisely these five undirected
edges. On the four vertices \(r,w,u,s\), the edges are exactly
\(r-w,w-u,u-s\). The other three possible edges
\(r-u,r-s,w-s\) do not occur. Thus it contains an induced
\(P_4\) and is not a cograph.

Nevertheless its support lattice is Boolean. Put \(S=\{1,2,3\}\)
and assign nonempty sets
\[
 t(u)=\{1\},\quad t(v)=\{2\},\quad t(w)=\{3\},\quad
 t(r)=\{1,2\},\quad t(s)=\{2,3\}.                       \tag{C4}
\]
Inspection of all five edges (C3) and their five nonedges gives
\[
        x\perp y\quad\Longleftrightarrow\quad
                       t(x)\cap t(y)=\varnothing.        \tag{C5}
\]
The diagonal is also covered, since every assigned set is nonempty.
For \(A\subseteq E\) and \(T\subseteq S\), put
\[
 W(A)=\bigcup_{x\in A}t(x),\qquad
 H(T)=\{x\in E:t(x)\subseteq T\}.
\]
Equation (C5) gives \(N(A)=H(S\setminus W(A))\).
Each singleton of \(S\) occurs as the assigned set of a vertex,
so \(W(H(T))=T\) for every \(T\), including the empty
and full set. Hence
\[
                    \operatorname{cl}(A)=H(W(A)).        \tag{C6}
\]
Every \(H(T)\) is closed, and all closed sets have this form.
The map \(T\mapsto H(T)\) is injective by \(W(H(T))=T\)
and preserves and reflects inclusion. It satisfies
\[
 \begin{split}
 H(T)\cap H(U)&=H(T\cap U),\\
 H(T)\vee H(U)&=H(T\cup U),\\
 N(H(T))&=H(S\setminus T).
 \end{split}                                             \tag{C7}
\]
It is therefore an isomorphism from the Boolean algebra
\(\mathcal P(S)\) to the support ortholattice. Explicitly the
closed sets are
\[
 \varnothing,\{u\},\{v\},\{w\},\{u,v,r\},
 \{u,w\},\{v,w,s\},E.
\]
They form an eight-element Boolean lattice, so in particular they
satisfy (C1). This proves strictness within five-element comparability
posets, with the whole poset and all support operations specified.

\end{proof}

\section{Scope and finite controls} \label{cographs:source-comparison} The finite or empty graph convention is explicit; no claim about
arbitrary infinite graphs follows merely from the finite recursive
definition.

Corneil, Lerchs and Stewart Burlingham give the recursive definition
in their introduction and explicitly use induced subgraphs in their
terminology. Their Theorem~2 includes the equivalence with excluding
an induced \(P_4\)
\cite[\S1, p.~163; \S2, pp.~164--165; Theorem~2,
pp.~167--168]{C6RefCorneil1981}.
For the negative example we proved the needed direction directly:
a graph made by the recursive operations has no induced \(P_4\).
The original paper was read through a third-party OCR copy. 

A definition-based program checks eight selected models: empty and singleton graphs, one edge,
two isolated vertices, two disjoint edges, the join of two edgeless
pairs, the four-vertex path and the five-point Boolean example. It
computes all common-neighbor polars and closed sets, verifies the
lattice and orthocomplement laws, and tests the orthomodular equation
on all comparable closed pairs. The run covers 91 subset inputs and
84 comparable pairs. For the five-point example it additionally
checks the exact transitive order, the induced path, all 32 closure
identities and all 64 pairs of Boolean operations. The path supplies
a negative orthomodularity control. These are selected finite
controls, not a census or a proof for all finite cographs.

 It selects exactly the
original \texttt{Boolean\_noncograph} tuple and its
\texttt{check\_ortholattice} function, verifying 32 subsets,
eight closed sets and 64 closed-set pairs. It does not execute the
original main routine, other witness models or graph census. 

 General
support/polarity results were known background.

\endgroup
\space
\chapter{Spatios and saturated correspondences}
\label{chap:spatial-figures}

\begingroup
\section*{Abstract}
A spatios is a complete ortholattice, with its one-element case included.
Its nonzero elements form an ordinary orthoset whose closed sets recover
the entire ortholattice. If self-orthogonal points are retained under the
primary convention, they are universal points; deleting that radical
preserves the support lattice, with its bottom translated correctly.

The arrows require a separate dictionary. Saturated support-valued
assignments correspond exactly to complete join maps. Their composition
uses joins, their identity uses singleton closure, and their transpose
is the right adjoint conjugated by the two orthocomplements. We prove
the resulting category equivalence, including empty objects and maps
that annihilate nonzero elements. Ordinary orthogonality-preserving
functions give a different category. The two core inverse-map proofs
already established in Section~\ref{ht:sec-support-representation} are
credited and reused; the complete zero, radical and arrow scopes are
made explicit here.

\noindent\textit{Methods: polar closure, complete lattice adjunction,
arbitrary joins and explicit inverse correspondences.}

The primary object axioms are Spat~1--3 on scans~51 and 78
of cote~156-9. The final correspondence construction uses saturated
values and closed orthogonality fibers, culminating on scans~98--100. These are distinct from earlier uses of the word
\emph{morphism} with additional requirements
\cite[cote~156-9, scans~51--53,78--80,90,94--100]{GrothCote156-9}.
The two assertions are also in \cite[Theorem~1.4]{AteliersSetAtlases2026}, the second in part.

\section{Polar closure and the object convention}

For a symmetric relation on a set $E$, write
\[
 N_E(A)=\{x\in E:\forall a\in A,\ x\perp a\},
 \qquad \operatorname{cl}_E(A)=N_E^2(A).
\]
The map $N_E$ reverses inclusion, symmetry gives
$A\subseteq N_E^2(A)$, and these facts imply $N_E^3=N_E$.
Thus $\operatorname{cl}_E$ is a closure operator. Its fixed sets form
an inclusion-ordered complete lattice, denoted $\Sigma(E)$, with
\[
 \bigwedge_i S_i=\bigcap_i S_i,
 \qquad \bigvee_i S_i=\operatorname{cl}_E\Bigl(\bigcup_iS_i\Bigr).
\]
The polar $C_E=N_E$ restricts to an order-reversing involution of
this lattice. If the relation is irreflexive, $N_E(E)=\varnothing$,
and $S\cap N_E(S)=\varnothing$ for every closed $S$. Consequently
$\Sigma(E)$ is a complete ortholattice with bottom $\varnothing$
and top $E$. The definitions include $E=\varnothing$.

Here a complete ortholattice may have $0=1$. Its orthocomplement is
written $C_K$, or $s\mapsto s^\perp$. Orthogonality in that lattice
means $s\leq C_Kt$. It is stronger than the condition $s\wedge t=0$
in general. All complete join maps below preserve the empty join as
well as every nonempty indexed join; they need not preserve
orthocomplements or top.

\Needspace{8\baselineskip}
\begin{theorem}[The complete object dictionary and radical removal]
\label{spatial-figures:objects}
The primary Spat~1--3 are precisely the complete ortholattice axioms.
For any complete ortholattice $K$, let
\[
 E_K=K\setminus\{0\},\qquad
 x\perp y\quad\Longleftrightarrow\quad x\leq C_Ky.
\]
This is an orthoset, and
\begin{equation}
 \eta_K:K\longrightarrow\Sigma(E_K),\qquad
 \eta_K(s)=\{x\ne0:x\leq s\},
 \qquad \eta_K^{-1}(S)=\bigvee_K S
 \label{spatial-figures:object-maps}
\end{equation}
are inverse complete ortholattice isomorphisms.

Retaining zero gives a symmetric relation whose sole self-orthogonal
point is zero, which is orthogonal to every point. More generally,
suppose a symmetric relation on $A$ satisfies the primary condition
that every self-orthogonal point is orthogonal to every point. Put
$Z=N_A(A)$ and $E=A\setminus Z$. Then $E$ is an ordinary orthoset,
and
\begin{equation}
 \Sigma(A)\longrightarrow\Sigma(E),\quad S\longmapsto S\setminus Z,
 \qquad T\longmapsto Z\cup T
 \label{spatial-figures:radical-maps}
\end{equation}
are inverse complete ortholattice isomorphisms. The first bottom is
$Z$ and the second is $\varnothing$. These assertions include
$A=Z$, empty underlying sets and the one-element ortholattice.
\end{theorem}
\sourcecredit{\citet[cote~156-9, scans~51,78]{GrothCote156-9}.}

\begin{proof}
\label{proof:spatial-figures:objects}
\leavevmode\par
\paragraph{The literal axioms and the established object maps.}
Spat~1 is a partial order with arbitrary meets and joins and both
endpoints. Spat~2 is an order-reversing involution. Spat~3 is
$s\wedge C_Ks=0$, equivalently $s\vee C_Ks=1$ by that involution.
These are exactly the stated ortholattice axioms, with no
orthomodularity or distributivity requirement
\cite[cote~156-9, scans~51,78]{GrothCote156-9}.

Order reversal shows that $x\leq C_Ky$ is equivalent to
$y\leq C_Kx$. If $x\leq C_Kx$, the meet axiom forces $x=0$.
Thus the relation on $E_K$ is symmetric and irreflexive.
Section~\ref{ht:sec-support-representation} already proves the two
inverse maps in \eqref{spatial-figures:object-maps}. The exact formulas
used there, with their empty cases, are
\begin{equation}
 \begin{aligned}
 N_{E_K}(B)&=\eta_K\left(C_K\bigvee_K B\right),\qquad
 \bigvee_K\eta_K(s)=s,\\
 \operatorname{cl}_{E_K}(B)&=\eta_K\left(\bigvee_K B\right),\qquad
 N_{E_K}(\eta_K(s))=\eta_K(C_Ks).
 \end{aligned}
 \label{spatial-figures:principal-polars}
\end{equation}
The first equality is arbitrary De Morgan; the second holds because
$s$ belongs to its nonzero principal ideal when $s\ne0$, and both
sides are zero when $s=0$. Applying the polar twice gives the third.
Thus the closed sets are exactly these principal ideals, with the
inverse and complement formula displayed. An order isomorphism of
complete lattices preserves all joins and meets, so the maps have the
full asserted scope. For $K=\{0\}$, the representing orthoset is empty
and its support lattice has the single element $\varnothing$.

\paragraph{The radical and its exact inverse maps.}
On all of $K$, zero is universal for orthogonality and is the only
self-orthogonal point. In the general symmetric relation on $A$,
universal points are self-orthogonal. The stated additional condition
therefore says precisely that the set of self-orthogonal points is
$Z=N_A(A)$. Its removal leaves a symmetric irreflexive relation.
For every $B\subseteq A$, including the empty set, symmetry gives
\begin{equation}
 \begin{aligned}
 N_A(B)&=Z\cup N_E(B\setminus Z),\\
 \operatorname{cl}_A(B)&=Z\cup\operatorname{cl}_E(B\setminus Z).
 \end{aligned}
 \label{spatial-figures:radical-polars}
\end{equation}
A radical point lies in every polar, and requirements involving
radical members of $B$ impose no condition on a nonradical point.
This proves the first formula; applying it twice proves the second.
Every closed set contains $Z$, so the second formula proves that the
maps \eqref{spatial-figures:radical-maps} are mutually inverse order
isomorphisms. The first formula proves complement preservation.
They therefore preserve every lattice operation, including the ends.

For a closed $S$, membership in $S\cap N_A(S)$ implies
self-orthogonality, hence membership in $Z$, and the reverse inclusion
is automatic. Thus this intersection is the lattice bottom $Z$.
This also verifies directly that the generalized support lattice is
an ortholattice. If all points are radical, its only closed set is
$A$, which is sent to the only closed set of the empty orthoset.
The primary qualification is essential: if a symmetric-relation
support lattice has $S\cap N_A(S)=N_A(A)$ for every closed $S$, a
self-orthogonal $x$ lies in the closed polar $N_A\{x\}$, so
$\operatorname{cl}_A\{x\}\subseteq N_A\{x\}$. It follows that
$x$ lies in the intersection of its singleton closure and that
closure's polar, and hence is universal. This recovers exactly the
primary self-orthogonal-point condition
\cite[cote~156-9, scans~51--52,79--80]{GrothCote156-9}.
\end{proof}

\section{The complete correspondence category}

For ordinary orthosets $E,F$, a \emph{saturated correspondence} is a
map $\alpha:E\to\Sigma(F)$ satisfying
\begin{equation}
 x\in\operatorname{cl}_E B
 \quad\Longrightarrow\quad
 \alpha(x)\subseteq\bigvee_{b\in B}\alpha(b)
 \qquad(B\subseteq E).
 \label{spatial-figures:bond}
\end{equation}
Values are closed sets, and the join is in the support lattice.
This is the final saturation convention; it is not the requirement
that $\alpha$ be a point function preserving orthogonality.

\Needspace{8\baselineskip}
\begin{theorem}[The full arrow dictionary, transpose and category]
\label{spatial-figures:correspondences}
Saturated correspondences from $E$ to $F$ are in bijection with all
complete join-preserving maps $f:\Sigma(E)\to\Sigma(F)$, by the
inverse formulas
\begin{equation}
 f_\alpha(S)=\bigvee_{x\in S}\alpha(x),
 \qquad \alpha_f(x)=f(\operatorname{cl}_E\{x\}).
 \label{spatial-figures:arrow-maps}
\end{equation}
Their composition and identity are
\begin{equation}
 (\beta\alpha)(x)=\bigvee_{y\in\alpha(x)}\beta(y),
 \qquad \mathrm{id}_E(x)=\operatorname{cl}_E\{x\}.
 \label{spatial-figures:composition}
\end{equation}
If $g$ is the order right adjoint of $f$, its transposed correspondence
induces the complete join map
\begin{equation}
 f^\dagger=C_EgC_F,
 \qquad f(S)\perp T\quad\Longleftrightarrow\quad
                  S\perp f^\dagger(T).
 \label{spatial-figures:dagger}
\end{equation}
This characterization is unique, makes the dagger involutive and
reverses composition.

The functor $E\mapsto\Sigma(E)$ with the arrow maps above is an
equivalence from orthosets with saturated correspondences to complete
ortholattices with all complete join maps. It includes empty orthosets,
the one-element ortholattice and maps taking nonzero elements to zero.
It is not the category of orthosets with ordinary
orthogonality-preserving functions; those categories are not
abstractly equivalent under the stated empty-object convention.
\end{theorem}
\sourcecredit{\citet[cote~156-9, scan~98]{GrothCote156-9}.}

\begin{proof}
\label{proof:spatial-figures:correspondences}
\leavevmode\par
\paragraph{The established inverse maps and their complete domain.}
The proof in Section~\ref{ht:sec-support-representation} gives the
inverse formulas \eqref{spatial-figures:arrow-maps} on their entire
stated domains. Its key identity, retained here for use in composition,
is
\begin{equation}
 f_\alpha(\operatorname{cl}_E B)
       =\bigvee_{b\in B}\alpha(b).
 \label{spatial-figures:closure-extension}
\end{equation}
Indeed saturation bounds every term indexed by
$\operatorname{cl}_E B$ by the right side, and extensivity gives the
reverse inequality. Applied to $B=\bigcup_iS_i$, it proves preservation
of arbitrary joins; applied to a singleton, it recovers $\alpha$.
Conversely
$\operatorname{cl}_E B=\bigvee_{b\in B}\operatorname{cl}_E\{b\}$
shows that a complete join map gives a saturated assignment. Every
closed set is the join of its singleton closures, which recovers that
map. These arguments include the empty family and use no finiteness
or atomisticity assumption.

The composite in \eqref{spatial-figures:composition} is
$f_\beta(\alpha(x))=f_\beta f_\alpha(\operatorname{cl}_E\{x\})$.
It is therefore the saturated assignment corresponding to
$f_\beta f_\alpha$. Associativity follows from the bijection and
associativity of functions. The assignment corresponding to the
identity join map is exactly the displayed identity, so both unit
laws hold. Empty values are permitted. There is a unique correspondence
from the empty orthoset to any orthoset and a unique one in the opposite
direction, since the only closed set of an empty target is empty.

\paragraph{The right adjoint and the full transpose calculation.}
For a complete join map $f$, set
\[
 g(T)=\bigvee\{S\in\Sigma(E):f(S)\subseteq T\}.
\]
Since $f$ preserves that join, $f(g(T))\subseteq T$, and hence
\[
 f(S)\subseteq T\quad\Longleftrightarrow\quad S\subseteq g(T).
\]
This proves the right-adjoint law and uniqueness of $g$. Testing all
$S$ in that equivalence shows that $g$ preserves every meet, including
top. Arbitrary De Morgan then shows that $C_EgC_F$ preserves every
join, including bottom. For closed $S,T$,
\[
 f(S)\perp T
 \Longleftrightarrow f(S)\subseteq C_FT
 \Longleftrightarrow S\subseteq g(C_FT)
 \Longleftrightarrow S\perp C_Eg(C_FT).
\]
For fixed $T$, these tests determine the principal ideal below
$C_Ef^\dagger(T)$ and hence determine $f^\dagger(T)$ itself.
Symmetry of orthogonality and uniqueness give
$(f^\dagger)^\dagger=f$ and $\mathrm{id}^\dagger=\mathrm{id}$.
Applying the equivalence successively to two composable maps gives
$(hf)^\dagger=f^\dagger h^\dagger$.

The relation used for transposition is
\begin{equation}
 R_\alpha(x,y)\quad\Longleftrightarrow\quad \alpha(x)\perp y.
 \label{spatial-figures:relation}
\end{equation}
It is the graph of the polar of the value, not the membership graph
of $\alpha$ itself, exactly as the primary definition specifies
\cite[cote~156-9, scan~98]{GrothCote156-9}.
Its row at $x$ is $C_F\alpha(x)$, which is closed. For any closed $T$,
\[
 g(T)=\{x\in E:\alpha(x)\subseteq T\},
\]
because membership of $x$ in $g(T)$ is equivalent to
$\operatorname{cl}_E\{x\}\subseteq g(T)$ and therefore to
$f(\operatorname{cl}_E\{x\})\subseteq T$. Consequently the column
of $R_\alpha$ at $y$ is
\[
 B_y=g(C_F\operatorname{cl}_F\{y\}),
\]
a closed set. The assignment corresponding to $f^\dagger$ is
$\beta(y)=C_EB_y$. Hence $C_E\beta(y)=B_y$, proving
\[
 R_\beta(y,x)\quad\Longleftrightarrow\quad R_\alpha(x,y).
\]
Thus it is the literal transpose of the correctly encoded relation,
and equivalently $x\perp\beta(y)\iff\alpha(x)\perp y$.
This is the primary pretranspose condition
\cite[cote~156-9, scans~90,94]{GrothCote156-9}.

Conversely, suppose the values of $\alpha$ are closed and every
column $B_y=\{x:\alpha(x)\perp y\}$ is closed. If
$x\in\operatorname{cl}_E B$ and
$y\in N_F(\bigvee_{b\in B}\alpha(b))$, then $B\subseteq B_y$
and therefore $x\in B_y$. Thus
\[
 N_F\left(\bigvee_{b\in B}\alpha(b)\right)
       \subseteq N_F(\alpha(x)).
\]
Taking polars and using closedness gives
\eqref{spatial-figures:bond}. The column condition and saturation are
therefore equivalent. Any relation whose rows and columns are closed
recovers its saturated assignment by taking the polar of each row.
These inverse operations establish the exact final primary dictionary,
including empty fibers
\cite[cote~156-9, scans~95,98--100]{GrothCote156-9}.

\paragraph{The equivalence on all objects and arrows.}
The inverse arrow formulas prove full faithfulness of the support
functor. Theorem~\ref{spatial-figures:objects} proves essential
surjectivity. An explicit quasi-inverse sends $K$ to $E_K$ and a
complete join map $f:K\to L$ to the assignment
\[
 x\longmapsto\eta_L(f(x))\qquad(x\in E_K).
\]
The principal-polar formula proves saturation. Preservation of joins
and $\bigvee\eta_K(t)=t$ prove the identity and composition laws,
including $t=0$. The isomorphisms $\eta_K$ are natural: the induced
map takes $\eta_K(s)$ to $\eta_L(f(s))$.

On an orthoset $E$, the comparison with the nonzero closed sets
$E_{\Sigma(E)}$ is given by the inverse correspondences
\[
 \begin{aligned}
 x&\longmapsto
 \{T\in\Sigma(E)\setminus\{\varnothing\}:
                    T\subseteq\operatorname{cl}_E\{x\}\},\\
 T&\longmapsto T.
 \end{aligned}
\]
Their induced maps are $\eta_{\Sigma(E)}$ and its inverse from
Theorem~\ref{spatial-figures:objects}; their composites are identities
by the established hom-set bijection. The same naturality equation
and faithfulness give the natural comparison in this direction.
This proves the categorical equivalence with explicit types and
inverses, also when the underlying set is empty.

\paragraph{Why ordinary functions give a different category.}
For classical orthosets, with distinct points orthogonal, all subsets
are closed. Every set-valued assignment is then saturated, so arbitrary
relations give complete union-preserving maps of powersets. A relation
sending one point to two points is not a function. A relation sending
two distinct points to one point is a function but does not preserve
orthogonality. Both are valid saturated correspondences. These are
the two examples; the preceding all-subsets calculation verifies them directly.

Even an orthogonality-preserving function need not give a saturated
assignment by taking singleton closures of its values. Map a two-point
orthoset with no orthogonal pair bijectively to a two-point classical
orthoset. Orthogonality preservation is vacuous. In the source the
closure of a singleton is both points; in the target singleton
closures remain singletons. The saturation implication fails for the
other source point.

There is also an intrinsic categorical obstruction. Complete
ortholattices with all complete join maps have a zero object, the
one-element ortholattice: the unique map from it must take its element
to bottom, and the unique map to it preserves all joins. In the
ordinary-function category the empty orthoset is initial, and any
initial object must map to it, so must itself be empty. It is not
terminal, because a singleton admits no function to the empty set.
Thus that category has no zero object. Equivalences preserve zero
objects, so the two categories are not equivalent even after changing
the proposed object correspondence. This does not affect the true
object representation or the saturated-arrow equivalence.
\end{proof}

\section{The L7 wording and the exact source scope}
\label{spatial-figures:source-comparison}

The negative assertion above is exactly the unqualified replacement of
saturated correspondences by ordinary orthogonality-preserving
functions. The proof above establishes that failure and the complete
replacement category. It does not declare Grothendieck's qualified
final construction false: scans~98--100 use the saturated
assignments, closed orthogonality fibers and composition verified here.
Earlier uses of \emph{morphism} in the manuscript have other requirements and are not identified with this final category
\cite[cote~156-9, scans~94--100]{GrothCote156-9}.

No Boolean, orthomodular, finite-basis, nonempty-object or
complement-preserving-arrow condition has been added to the original
assertions.
\endgroup
\space
\chapter{Basis and neighborhood tests for supports}
\label{chap:support-criteria}

\begingroup
\section*{Abstract}
We give two exact tests for the support lattice of an arbitrary
orthoset. Orthomodularity is equivalent to every maximal orthogonal
subset of every closed set generating that closed set. We retain the
choice argument needed for existence and extension of such bases and
specialize the criterion to strict comparability in an arbitrary
partially ordered set. Booleanity has a pointwise neighborhood test:
each nonorthogonal pair must have a common point in the closures of
its two singleton sets. We prove that test without assuming
orthomodularity or finiteness. Empty sets, infinite bases, diagonal
pairs and the direct finite-poset test are all included.

\noindent\textit{Methods: orthogonality closure, Zorn's lemma,
basis extension and detection of zero meets by orthogonality.}

The support construction is classical and is described in the primary
manuscript, including its empty one-element case
\cite[cote~156-9, scans~51--53 and 78--80]{GrothCote156-9}.
The basis criterion is Dacey's theorem as stated by Jen\v{c}a;
the zero-meet characterization of Boolean ortholattices is also
recalled and proved there
\cite[Proposition~2.3, p.~4; Theorem~3.3, p.~5]{IS_Jenca}.
We give full proofs and the order-theoretic specializations of the statements; see also \cite[\S2 and Theorem~1.2]{AteliersSetAtlases2026}.
The original Dacey thesis has not been newly obtained; the attributed
criterion is read here through Jen\v{c}a's stated version.

\section{Definitions and the complete support construction}
\label{support-criteria:definitions}

An \emph{orthoset} is a set \(E\) with a symmetric irreflexive
relation \(\perp\). For \(A\subseteq E\), write
\begin{equation}
 \begin{aligned}
 N(A)&=\{x\in E:(\forall a\in A)\ x\perp a\},\\
 \operatorname{cl}(A)&=N^2(A),\qquad
 \Sigma(E)=\{A\subseteq E:\operatorname{cl}(A)=A\}.
 \end{aligned}
 \label{support-criteria:polar}
\end{equation}
We abbreviate \(N(\{x\})\) to \(N(x)\). Two subsets are
orthogonal when every cross-pair of their elements is orthogonal.
A \emph{basis} of \(A\) means an inclusion-maximal pairwise
orthogonal subset of \(A\); it need not be finite.

For a poset \(L\), its comparability orthoset has
\[
 x\perp_L y\quad\Longleftrightarrow\quad x<y\text{ or }y<x.
\]
We write \(N_L\) for its polar and \(\Sigma_{\mathrm{cmp}}(L)\)
for its support lattice. The underlying orthoset here consists of
the points of \(L\). The interval orthoset treated in
Chapter~\ref{chap:interval-supports} has a different underlying set and is
not substituted into these pointwise formulas.

An ortholattice is a bounded lattice with an order-reversing involution
\(A\mapsto A^\perp\) satisfying \(A\wedge A^\perp=0\) and
\(A\vee A^\perp=1\). We allow the one-element bounded lattice.
An ortholattice is Boolean when it is distributive, and orthomodular
when
\begin{equation}
 A\leq B\quad\Longrightarrow\quad
 B=A\vee(B\wedge A^\perp).
 \label{support-criteria:om-law}
\end{equation}
These are the conventions used in the cited primary definitions
\cite[\S2.2, pp.~3--4]{IS_Jenca}.

\subsection{The complete construction}
\label{support-criteria:construction}

For every orthoset, \(\Sigma(E)\) is a complete ortholattice, with
\begin{equation}
 \begin{aligned}
 \bigwedge_i A_i&=\bigcap_i A_i,&
 \bigvee_i A_i&=\operatorname{cl}\Bigl(\bigcup_i A_i\Bigr),\\
 A^\perp&=N(A),&0&=\varnothing,\qquad 1=E.
 \end{aligned}
 \label{support-criteria:operations}
\end{equation}
For \(E=\varnothing\), this is the one-element ortholattice with
\(0=1\). This is the classical construction, with the arbitrary and empty operations made explicit
\cite[\S3, pp.~4--5]{IS_Jenca}
\cite[cote~156-9, scans~51--52 and 78--79]{GrothCote156-9}.

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-criteria:construction}
The polar \(N\) reverses inclusion. Symmetry gives
\(A\subseteq N^2(A)\). Applying \(N\) to this inclusion, and
applying the same extensivity to \(N(A)\), gives
\(N^3(A)=N(A)\). Consequently \(N^2\) is extensive, monotone
and idempotent, and every polar is closed.

For any family of closed sets, monotonicity puts the closure of their
intersection inside each member. Extensivity gives the reverse
inclusion, so their intersection is closed. This includes the empty
intersection \(E\). The least closed set containing a union is
its closure, proving the arbitrary meet and join formulas.

Irreflexivity gives \(N(E)=\varnothing\), since a point in
\(N(E)\) would be orthogonal to itself. Also \(N(\varnothing)=E\).
Thus \(\operatorname{cl}\varnothing=\varnothing\) and
\(\operatorname{cl}E=E\), which proves the bottom and top formulas.
On closed sets \(N^2(A)=A\), so \(N\) is an order-reversing
involution. A member of \(A\cap N(A)\) would be orthogonal to
itself, so this intersection is empty. Finally
\[
 N(A\cup N(A))=N(A)\cap N^2(A)=N(A)\cap A=\varnothing,
\]
and hence \(\operatorname{cl}(A\cup N(A))=E\). These prove
both orthocomplementation laws. When \(E\) is empty, the only
subset and every displayed operation are empty, so the one-element
case is included directly.
\end{proof}

We will use two elementary consequences. First,
\begin{equation}
 N(\operatorname{cl}A)=N(A),\qquad
 A\perp B\quad\Longleftrightarrow\quad
 \operatorname{cl}A\perp\operatorname{cl}B.
 \label{support-criteria:closure-identities}
\end{equation}
The first is \(N^3=N\). For the second, \(A\subseteq N(B)\)
implies \(\operatorname{cl}A\subseteq N(B)\), because \(N(B)\)
is closed; now use \(N(B)=N(\operatorname{cl}B)\). The converse
follows from extensivity. Second, put \(s_x=\operatorname{cl}\{x\}\).
Symmetry gives
\begin{equation}
 \begin{aligned}
 N(x)\subseteq N(z)&\quad\Longleftrightarrow\quad z\in s_x,\\
 x\in A&\quad\Longleftrightarrow\quad s_x\subseteq A
 \quad(A\text{ closed}).
 \end{aligned}
 \label{support-criteria:point-membership}
\end{equation}
Indeed the first condition says exactly that \(z\) is orthogonal
to every member of \(N(x)\). The second follows from extensivity
and monotonicity of closure.

\section{Orthomodularity and maximal orthogonal subsets}

\Needspace{8\baselineskip}
\begin{theorem}[Dacey's criterion and its full poset specialization]
\label{support-criteria:orthomodular}
Work in ZFC. For an arbitrary orthoset \(E\), the complete
ortholattice \(\Sigma(E)\) is orthomodular if and only if the following
condition holds for every \(S\subseteq E\) and every basis \(D\) of \(N(S)\):
\begin{equation}
 \begin{gathered}
 S\subseteq E,\quad D\text{ a basis of }N(S)
 \quad\Longrightarrow\quad N(D)\subseteq N(N(S)).
 \end{gathered}
 \label{support-criteria:basis-test}
\end{equation}
Equivalently, every basis of every closed subset generates that
subset by double-polar closure.

For an arbitrary poset \(L\), this is the following exact condition
on its order: for every \(S\subseteq L\) and every maximal chain
\(D\) in the induced poset \(N_L(S)\), every point strictly
comparable with every member of \(D\) is strictly comparable with
every point of \(N_L(S)\). This condition is equivalent to
orthomodularity of \(\Sigma_{\mathrm{cmp}}(L)\). No finite-height,
lattice or boundedness hypothesis on \(L\) is imposed.
\end{theorem}
\sourcecredit{Dacey's basis criterion is read through \citet[Theorem~3.3 and Lemma~3.5, pp.~5--6]{IS_Jenca}. The general neighborhood formulation is also in \cite[\S2]{AteliersSetAtlases2026}.}

The closed-set formulation is the classical criterion stated by
Jen\v{c}a with attribution to Dacey; the equivalent polar formulation
is also recorded there
\cite[Theorem~3.3 and Lemma~3.5, pp.~5--6]{IS_Jenca}.

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-criteria:orthomodular}
\leavevmode\par
\paragraph{Equivalence of the two quantified formulations.}
Let \(A=N(S)\). It is closed, and \(D\subseteq A\) gives
\(N(A)\subseteq N(D)\). Thus
\eqref{support-criteria:basis-test} is precisely
\(N(D)=N(A)\), equivalently \(\operatorname{cl}D=A\).
Every closed \(A\) occurs as a polar by taking \(S=N(A)\).
This proves the equivalence with the stated spanning property,
including empty polars and arbitrary subsets \(S\).

\paragraph{Necessity.}
Suppose that \(\Sigma(E)\) is orthomodular, and let \(D\) be
a basis of a closed set \(A\). Set \(B=\operatorname{cl}D\),
so \(B\subseteq A\). A point of \(A\cap N(D)\) would be
orthogonal to every member of \(D\). It cannot already belong
to \(D\), by irreflexivity, so it could be adjoined to form a
strictly larger orthogonal subset of \(A\). Maximality excludes
such a point. Hence \(A\cap N(D)=\varnothing\), and
\eqref{support-criteria:om-law} gives
\[
 A=B\vee(A\cap N(B))=B\vee(A\cap N(D))=B.
\]
Thus every given basis spans its closed set.

\paragraph{Existence, extension and sufficiency.}
The union of an inclusion-chain of orthogonal subsets is orthogonal:
any two members of the union occur together in one of the nested
subsets. Zorn's lemma therefore gives a maximal orthogonal subset
of any specified set. The same argument for orthogonal subsets
containing a prescribed orthogonal set extends that set to a basis
of any larger containing set. This is the choice input in the proof.

Assume now that every basis of every closed set spans it. Let
\(A\subseteq B\) be closed. Choose a basis \(D\) of \(A\)
and extend it to a basis \(F\) of \(B\). The spanning hypothesis
gives \(\operatorname{cl}D=A\) and \(\operatorname{cl}F=B\).
Each member of \(F\setminus D\) is orthogonal to all of \(D\),
so
\[
 F\setminus D\subseteq B\cap N(D)=B\cap N(A).
\]
Consequently
\[
 B=\operatorname{cl}F
 \subseteq A\vee(B\cap N(A))\subseteq B.
\]
Equality is the orthomodular law. If \(A\) is empty, its unique
basis is empty and the same extension argument applies. If \(B\)
is empty too, all terms are the bottom element. Infinite bases are
covered by exactly the same Zorn argument.

\paragraph{The order formulation.}
Strict comparability is symmetric and irreflexive. Its pairwise
orthogonal subsets are exactly chains, so a basis of \(N_L(S)\)
is exactly a maximal chain in that induced subset. Membership in
\(N_L(D)\) says that a point is strictly comparable with every
member of \(D\); membership in \(N_L(N_L(S))\) says the same
with every member of \(N_L(S)\). Substitution into
\eqref{support-criteria:basis-test} proves the full specialization
without changing any quantifier or replacing strict comparison by
reflexive comparison.
\end{proof}

\section{Booleanity from point neighborhoods}

\Needspace{8\baselineskip}
\begin{theorem}[The exact pointwise Boolean test]
\label{support-criteria:boolean}
For any orthoset \(E\), finite or infinite, \(\Sigma(E)\) is
Boolean if and only if
\begin{equation}
 x\not\perp y\quad\Longrightarrow\quad
 \exists z\in E:\ N(x)\cup N(y)\subseteq N(z).
 \label{support-criteria:boolean-test}
\end{equation}
The quantifier includes \(x=y\). The empty set is included, with
its one-element Boolean support lattice.

For an arbitrary poset \(L\), replace \(N\) by the strict-
comparability polar \(N_L\) and \(\perp\) by strict comparability.
This is necessary and sufficient for \(\Sigma_{\mathrm{cmp}}(L)\)
to be Boolean. For finite \(L\), it is a direct test on triples
of points and their strict-comparability neighborhoods and requires
no enumeration of the closed-set lattice.
\end{theorem}
\sourcecredit{The classical zero-meet Boolean test is \citet[Proposition~2.3, p.~4]{IS_Jenca}. The neighborhood formulation is also \cite[Theorem~1.2]{AteliersSetAtlases2026}.}

The lattice-theoretic zero-meet criterion used in the proof is the
classical characterization in
\cite[Proposition~2.3, p.~4]{IS_Jenca}; the pointwise translation
and direct distributivity argument are given in full below.

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-criteria:boolean}
\leavevmode\par
\paragraph{Translation to singleton closures.}
Equation \eqref{support-criteria:point-membership} gives
\[
 N(x)\cup N(y)\subseteq N(z)
 \quad\Longleftrightarrow\quad z\in s_x\cap s_y.
\]
Also \(x\perp y\) is equivalent to \(s_x\perp s_y\) by
\eqref{support-criteria:closure-identities}. Orthogonal supports
have empty intersection. Thus the proposed test says exactly that
every nonorthogonal pair of points has intersecting singleton closures.

\paragraph{Necessity.}
In a Boolean lattice, \(A\cap B=0\) implies
\(A\subseteq B^\perp\), by distributivity in
\(A=A\cap(B\vee B^\perp)\). If \(x\not\perp y\), the
supports \(s_x,s_y\) are not orthogonal, so their meet cannot be
zero. Their intersection is therefore a nonempty subset of \(E\).
Any \(z\) in it satisfies the required neighborhood inclusion.

\paragraph{The test detects every zero meet.}
Conversely, assume \eqref{support-criteria:boolean-test}. For closed
supports we claim
\begin{equation}
 A\cap B=\varnothing\quad\Longleftrightarrow\quad A\subseteq N(B).
 \label{support-criteria:zero-meet}
\end{equation}
Orthogonality implies empty intersection by irreflexivity. For the
other direction, if \(A\) and \(B\) are not orthogonal, choose
\(x\in A,y\in B\) with \(x\not\perp y\). The test gives
\(z\in s_x\cap s_y\subseteq A\cap B\), so their intersection
is nonempty. This proves the equivalence for all closed supports.

\paragraph{Direct distributivity.}
Let \(A\) and \((B_i)_{i\in I}\) be closed, for an arbitrary
index set \(I\). Put
\[
 C=A\cap\bigvee_i B_i,\qquad
 D=\bigvee_i(A\cap B_i),\qquad T=C\cap N(D).
\]
We have \(D\subseteq C\). For every \(i\),
\[
 T\cap B_i\subseteq (A\cap B_i)\cap N(D)=\varnothing,
\]
because \(A\cap B_i\subseteq D\). By
\eqref{support-criteria:zero-meet}, \(T\subseteq N(B_i)\)
for all \(i\), so
\[
 T\subseteq\bigcap_iN(B_i)
   =N\Bigl(\bigvee_iB_i\Bigr).
\]
The last equality follows from the arbitrary join formula and
\(N\operatorname{cl}=N\). But \(T\subseteq\bigvee_iB_i\),
so \(T=\varnothing\). Applying
\eqref{support-criteria:zero-meet} to \(C,N(D)\) now gives
\(C\subseteq N^2(D)=D\). We have proved
\[
 A\cap\bigvee_i B_i=\bigvee_i(A\cap B_i).
\]
In particular finite distributivity holds. The complete support
ortholattice is therefore Boolean. This sufficiency proof has used
neither an orthomodular hypothesis nor a basis-existence argument.

\paragraph{Diagonal, empty and finite cases.}
When \(x=y\), irreflexivity makes the premise true and \(z=x\)
always satisfies the conclusion. Thus diagonal pairs are checked
explicitly. If \(E=\varnothing\), the universal test is vacuous
and the complete support construction gives the one-element Boolean
lattice. The distributivity argument also includes the empty join
family: both sides of the displayed formula are then empty.

For a poset, substitute strict comparability throughout. If it is
finite, compute each \(N_L(x)\) from the order relation. For each
pair \((x,y)\) which is not strictly comparable, test whether at
least one listed neighborhood \(N_L(z)\) contains
\(N_L(x)\cup N_L(y)\). Diagonal pairs pass with \(z=x\).
This procedure uses the original points and their neighborhoods
only. Its correctness is exactly the proved equivalence, so no
closed-subset enumeration or additional finite-case theorem is
required. No unit-cost complexity assumption for set inclusion is made.
\end{proof}

\section{Source comparison and the scope of the checks}
\label{support-criteria:source-comparison}

All three proofs agree with the complete arguments above.
The basis proof retains arbitrary maximal orthogonal subsets and
Zorn's lemma. Its poset specialization concerns the induced set
\(N_L(S)\), with strict comparison throughout. The Boolean proof
passes from the point test to the zero-meet criterion on all closed
supports. Our direct proof then establishes distributivity without
an intervening unproved lattice criterion.

The sources used are cote~156-9, scans~51--53 and 78--80, and Jen\v{c}a's arXiv version: \S2.2, the \S3 construction, Proposition~2.3 with its proof, the statement of Theorem~3.3 and Lemma~3.5 with its proof. The general manuscript construction also permits certain
reflexive disjoncteurs; the current statements use the irreflexive
case, which is exactly why the bottom support is empty.

  The
current criteria assert no graph-enumeration count. The finite procedure is
proved directly from the arbitrary-orthoset theorem. The definitions
remain tied to the chosen input relation: primitive internal
disjunction is not identified with a figure-disjointness relation.
\subsection{A product of two chains}

Grothendieck's two-strand construction introduces the interior product
and natural two-point shadows, then displays the crossed triple and
the failure of distributivity\cite[cote~156-7, scans~82--84]{GrothCote156-7}.
We give the broader weak-product formulation for arbitrary nonempty
total orders without least elements. The exact formulation was already
stated and proved in Hua's paper
\cite[\S86, Theorem~86.2, p.~415]{IS_Hua}.
We retain the absence of least elements and use the entire product.

\begin{proposition}[Closed singletons and a nondistributive join]
\label{coordinate-product:chains}
Let \(I,J\) be nonempty total orders without least elements. On
\(E=I\times J\), use the coordinatewise partial order and put
\[
 u\perp v\quad\Longleftrightarrow\quad
 u\ne v\ \text{ and }\ (u\leq v\ \text{ or }\ v\leq u).
\]
For this orthoset, every singleton is a closed polar support. Whenever
\[
 x_1<x_3<x_2,\qquad y_2<y_3<y_1,\qquad z_i=(x_i,y_i),
\]
we have \(z_3\in\operatorname{cl}\{z_1,z_2\}\). In particular,
writing \(A_i=\{z_i\}\), the support lattice satisfies
\[
 A_3\wedge(A_1\vee A_2)=A_3,\qquad
 (A_3\wedge A_1)\vee(A_3\wedge A_2)=\varnothing,
\]
and is not distributive. For the tagged two-point shadows
\(s(x,y)=\{\iota_I(x),\iota_J(y)\}\subseteq I\amalg J\),
we have \(s(z_1)\cap s(z_2)=\varnothing\), although
\(z_1\not\perp z_2\).
\end{proposition}
\sourcecredit{\citet[cote~156-7, scans~82--84]{GrothCote156-7}; \citet[\S86, Theorem~86.2, p.~415]{IS_Hua}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:coordinate-product:chains}
The relation is symmetric and irreflexive, so the support construction
and operations in \eqref{support-criteria:operations} apply.
In particular, \(\operatorname{cl}(\varnothing)=N(E)=\varnothing\),
because no point is orthogonal to itself.

Fix \(z=(a,b)\). Extensivity gives
\(z\in\operatorname{cl}\{z\}\). To exclude a distinct
\(w=(c,d)\), first suppose that \(w\) and \(z\) are comparable.
Then \(w\in N(z)\), and the failed self-test \(w\not\perp w\)
excludes \(w\) from \(N^2(z)\).
If they are incomparable, totality leaves two cases.
When \(c<a\) and \(b<d\), choose \(b'<b\). The point
\((a,b')\) is strictly below \(z\), but incomparable with \(w\),
and so separates \(w\) from \(N^2(z)\).
When \(a<c\) and \(d<b\), choose \(a'<a\) and use
\((a',b)\) in the same way. These lower elements exist
because the factors have no least elements. This proves
\(\operatorname{cl}\{z\}=\{z\}\) for every \(z\in E\).

Now let \(u\in N\{z_1,z_2\}\). It is comparable with both
crossed points. The mixed inequalities
\(z_1\leq u\leq z_2\) would force \(y_1\leq y_2\),
and \(z_2\leq u\leq z_1\) would force \(x_2\leq x_1\).
Both are impossible. Thus \(u\) is below both points or above both.
In the first case \(u\leq(x_1,y_2)\), strictly below \(z_3\)
in both coordinates. In the second, \((x_2,y_1)\leq u\),
strictly above \(z_3\) in both coordinates. Hence
\(u\perp z_3\) in every case. Testing every element of the full
polar proves \(z_3\in N^2\{z_1,z_2\}\).

The three closed singletons are distinct. The displayed distributive-law
failure follows from the join membership and their empty pairwise
intersections. Such crossed triples always exist in the stated domain:
start with a point in each nonempty order and choose two successive
strictly lower points. Consequently the failure is an actual witness
for every pair \(I,J\) under consideration.

Finally, the two first coordinates differ, as do the two second
coordinates, and the tags distinguish the summands even if \(I\)
and \(J\) have overlapping underlying sets. Their shadows are therefore
disjoint. The crossed inequalities make \(z_1,z_2\) incomparable,
so the two points are not orthogonal.
\end{proof}

Only lower elements were used; density, greatest elements and cardinality
restrictions play no role. Comparability here allows one coordinate to
remain equal. Proposition~\ref{coordinate-product:chains} is thus the exact weak-product result.
Hua's qualification concerns the interior strands of the primary example;
we add neither its separate endpoint objects nor a strict-coordinate
rectangle formula, and make no assertion about modularity.

\endgroup
\space
\chapter{Faithful external supports and complement coverage}
\label{chap:external-support}

\begingroup
\section*{Abstract}
A normalized faithful external support function need not be fully
faithful in the primary manuscript's sense. On a previously verified
two-object strong magazine, we check all four support-function axioms,
both normalization conditions and the entire faithfulness relation.
Full faithfulness then fails on one of the three admitted figures:
a point outside its support is covered by no open support internally
disjoint from that figure. We distinguish this complement-coverage
condition from ordinary injectivity of the set-valued assignment and
retain the exact primary domains.

\noindent\textit{Methods: finite magazines, open supports, point
separation and internal polarities.}

The support-function conditions and faithfulness definition are in
Grothendieck's primary manuscript
\cite[cote~156-8, scans~68--71]{GrothCote156-8}; the additional
full-faithfulness condition is introduced later
\cite[cote~156-8, scans~85--86]{GrothCote156-8}.
The counterexample is also \cite[Proposition~5.13]{AteliersSetAtlases2026}.
Its underlying magazine is already established in
Counterexample~\ref{extension-objects:full-model}; the new assertion
concerns a chosen external support map on that structure.

\section{The primary definitions}

For a magazine with incidence \(\leq\), refinement \(\ll\)
and primitive internal disjunction \(\delta\), a set-valued
external support assignment is \(X\mapsto|X|\subseteq P\).
Put
\[
 |\partial X|=\bigcup_{Y<X}|Y|,\qquad
 |X|^\circ=|X|\setminus|\partial X|.
\]
The primary support-function definition requires
\cite[cote~156-8, scans~68--71]{GrothCote156-8}:
\[
 \begin{split}
 X\ll Y&\Longrightarrow |X|\subseteq|Y|,\qquad\text{(i)}\\
 X\delta Y&\Longrightarrow |X|^\circ\cap|Y|^\circ=\varnothing,
                                                    \qquad\text{(ii)}\\
 |X|^\circ&\ne\varnothing\quad(X\in M),\qquad\text{(iii)}\\
 |X|&=\bigcup_{Y\leq X}|Y|^\circ\quad(X\in M).
                                                    \qquad\text{(iv)}
 \end{split}
\]
On scan~71, normalized means both
\(P=\bigcup_{X\in M}|X|\) and separation of the points of
\(P\) by this family of subsets. Faithful is exactly the
biconditional
\[
 X\delta Y\quad\Longleftrightarrow\quad
                  |X|^\circ\cap|Y|^\circ=\varnothing
                 \qquad(X,Y\in M).                      \tag{E1}
\]
It is not defined by ordinary injectivity of the assignment.
For \(A\subseteq M\), define
\[
 N(A)=\{Z\in M:(\forall X\in A)\ Z\delta X\},\qquad
 \varphi(A)=\bigcup_{Z\in A}|Z|^\circ.
\]
The primary full-faithfulness condition, begun on scan~85
and continued on p.~86, is for every admitted figure \(F\):
\[
        \varphi(N(F))=P\setminus|F|,\qquad
        |F|=\bigcup_{X\in F}|X|.                         \tag{E2}
\]
The primary explicitly marks its ambient \(X\) symbols for
correction to \(P\) in the margin. Conditions (ii),(iv) and
downward closure of \(F\) make the left side of (E2) a subset
of its right side. Equality is therefore equivalent to the following
coverage condition:
every point outside \(|F|\) belongs to an open support of a
multistratum internally disjoint from all of \(F\). The antecedent
is an admitted figure, not an arbitrary unbounded subset of \(M\).

\section{A faithful normalized map that fails full faithfulness}
\begin{counterexample}[An uncovered exterior point]
\label{external-support:faithful-not-full}
Let \(M=\{a,b\}\) have identity incidence, internal refinement
\(a\rho b\) in addition to the identities, and empty primitive
internal disjunction. Its full canonical figure family is
\[
        \mathscr F=\{\varnothing,\{a\},\{b\}\}.
\]
On \(P=\{p,q\}\), the assignment
\[
                     |a|=\{p\},\qquad |b|=\{p,q\}
\]
is an external support function satisfying all four primary conditions.
It is faithful and normalized, including separation of the ambient
points. It fails full faithfulness precisely at the figure
\(F=\{a\}\) among the three admitted figures: the two sides of
(E2) are \(\varnothing\) and \(\{q\}\), respectively.
\end{counterexample}
\sourcecredit{Grothendieck supplies the external-support faithfulness proposition, \citet[cote~156-8, scans~86]{GrothCote156-8}. The two-object witness is the example of \cite[Proposition~5.13]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}\label{proof:external-support:faithful-not-full}
\leavevmode\par
\paragraph{The previously established magazine and its full atlas.}

Let \(M=\{a,b\}\), incidence be equality, internal refinement
be the reflexive chain \(a\rho b\), and \(\delta=\varnothing\).
This is the magazine of
Counterexamples~\ref{extension-objects:full-model} and
\ref{spatial-separations:two-directions}. We reuse that established
structure and check the additional external support assignment here.
For completeness its defining relations are immediate: both orders
are partial orders, ordinary refinement is the same two-element
chain, and any nonempty carrier domain below a target singleton has
that target as its unique least element. Primitive heredity and the
strict-incidence disjunction condition are vacuous. Internal
transitivity holds for the two-element chain. Thus strong Mag~1--4
are satisfied.

The distinct strata \(a,b\) are incompatible: their exclusive incidence pasts are
the two singletons, and their cross pair is not primitively disjoint.
Each singleton is compatible with itself. Incidence is equality, so
all subsets are downward closed, but only the empty subset and the
two singletons are cliques. Hence the full canonical figure family is
\[
                  \mathscr F=\{\varnothing,\{a\},\{b\}\}.
\]
This is the exact universal domain in (E2).

\paragraph{All support-function, normalization and faithfulness conditions.}
Let \(P=\{p,q\}\), with
\[
                    |a|=\{p\},\qquad |b|=P.
\]
There are no proper incident faces, so
\(|a|^\circ=\{p\}\) and \(|b|^\circ=P\).
Condition (i) holds on the only nonidentity refinement \(a\ll b\), since
\(\{p\}\subseteq P\), and holds on identities. Condition (ii)
has no positive primitive-disjunction premise. Condition (iii) holds
because both open supports contain \(p\). Condition (iv) holds because
the principal incidence figure of \(X\) is just its singleton, so the
union on the right is \(|X|^\circ=|X|\). Thus all four primary conditions for an
external support function hold.

It is normalized: \(|b|=P\), while \(|a|\) contains
\(p\) and omits \(q\), separating the only distinct pair of
ambient points. Both clauses of primary normalization hold.
It is faithful in (E1): all four ordered pairs have false left-hand
side, and their open supports have nonempty intersection. More
explicitly the intersections for \((a,a),(a,b),(b,a)\) equal
\(\{p\}\), and the intersection for \((b,b)\) equals \(P\). Hence both sides of (E1) are false
on every pair. Distinct support values alone would not have verified
this condition; the full four-pair test does.

\paragraph{The exact full-faithfulness obstruction.}
Because primitive disjunction is empty,
\[
 N(\varnothing)=M,\qquad N(A)=\varnothing\quad(A\ne\varnothing).
\]
For the three admitted figures, the two sides of (E2) are therefore
\[
\begin{array}{c|c|c}
 F&\varphi(N(F))&P\setminus|F|\\\hline
 \varnothing&P&P\\
 \{a\}&\varnothing&\{q\}\\
 \{b\}&\varnothing&\varnothing
\end{array}
\]
Thus full faithfulness fails at \(F=\{a\}\), with outside point \(q\).
There is no possible separating multistratum \(Z\): both open supports
contain \(p\), so neither is contained in \(P\setminus\{p\}\),
and no \(Z\) is internally disjoint from \(a\). The other two figure inputs
satisfy the equation. This proves the literal counterexample at
all of its stated hypotheses and its exact primary figure domain.

The internal closed-support lattice has only \(\varnothing,M\):
the double polar of any nonempty subset is \(M\). In particular
\(\operatorname{supp}^{\circ}\{a\}=M\), and
\[
 \varphi(\operatorname{supp}^{\circ}\{a\})=P
                          \ne\{p\}=|\{a\}|^\circ.
\]
This is consistent with the proposition on primary scan~86,
whose hypothesis is full faithfulness
\cite[cote~156-8, scan~86, proposition and proof]{GrothCote156-8}. It is not a counterexample to that conditional
primary proposition and gives no new source-error finding. The two
existing magazine results remain valid; the new assertion concerns
its chosen external support map and the point \(q\).

\end{proof}

\section{Exact finite checks} \label{external-support:source-comparison} The proof above includes both primary normalization clauses and all
three admitted figures. The property is not substituted by ordinary
injectivity: faithfulness is (E1), while full faithfulness is (E2).
The support values in the counterexample happen to be distinct, but
that fact alone would not establish (E1).

The pages concerned are physical pp.~68, 71 and~86.
The normalization and faithfulness definitions on p.~71 agree with
the used formulas. On p.~86, the author circles the ambient
\(X\) and points to \(P\) as the intended correction; the
quantifier ranges over admitted figures. We retain this authorial
correction. The separate uncertain realization arrows in the p.~71
margin are not hypotheses of this result. The subsequent conditional
proposition on p.~86 assumes full faithfulness, so the example does
not contradict it. No new source-error finding is asserted.

A definition-based program checks the stated two-point assignment and a constant singleton
calibration. It verifies all four support conditions, the exact
figure family, eight ordered faithfulness inputs in total, both
normalization clauses and six figure inputs for full faithfulness.
The singleton calibration is faithful and normalized and is fully
faithful; it therefore does not produce the stated obstruction.
This illustrates again why injectivity of the assignment is not the
faithfulness definition. The exact three-figure table is also proved
symbolically above.

It does not execute unrelated witnesses, the original main routine
or a graph census. The original function explicitly checks coverage
and reports normalization; its point-separation clause is verified
in the present proof and definition-based control.

The primary definition access included adjoining human proof prose,
as recorded. The result is a checked separation of the two exact
external conditions, without a new witness-discovery or human
independent-validation claim.

\endgroup
\space
\chapter{The interval magazine and its figures}
\label{chap:interval-axioms}

\begingroup
\section*{Abstract}
Every partially ordered set gives a strong magazine whose elementary
objects are its points and its strictly ordered endpoint pairs.
We construct the ordinary refinement order, calculate every least
carrier and check all four strong magazine axioms. The magazine is
faithful exactly when the original order is linear. Its full figures
are positional chains closed under adjoining interval endpoints;
restricting to finite figures imposes no local finiteness or density
condition on the original order. The proof includes empty sets,
singletons and arbitrary infinite orders.

\noindent\textit{Methods: endpoint coordinates, least carriers,
primitive disjunction and incidence-closed positional chains.}

This proposition is also \cite[Theorem~1.16 and \S3.1]{AteliersSetAtlases2026}.
The point and interval data come from Grothendieck's construction
\cite[cote~156-8, scans~90--92]{GrothCote156-8}
and its later positional formulation
\cite[cote~156-9, scans~5--7]{GrothCote156-9}.
The support-lattice results of Chapter~\ref{chap:interval-supports} concern the
same elementary data; here we establish their magazine and atlas
structure directly.

\section{The four relations and the exact faithfulness convention}

Let \(L\) be any poset. Its symbols form the disjoint union
\[
 M(L)=\{P_a:a\in L\}\amalg\{I_{ab}:a<b\text{ in }L\}.
\]
Write \(\lambda(U)\) and \(\mu(U)\) for a symbol's first and last
endpoint:
\[
 (\lambda(P_a),\mu(P_a))=(a,a),\qquad
 (\lambda(I_{ab}),\mu(I_{ab}))=(a,b).
\]
This pair determines the symbol uniquely. Incidence, denoted
\(\leq_M\), has identities and exactly
\[
 P_a<_M I_{ab},\qquad P_b<_M I_{ab}.
\]
Thus its principal incidence sets are
\begin{equation}
 D(P_a)=\{P_a\},\qquad D(I_{ab})=\{P_a,I_{ab},P_b\}.
 \label{interval-axioms:principal}
\end{equation}
The strict positional order and primitive internal disjunction are
\begin{align}
 U<_{\mathrm p}V
 &\quad\Longleftrightarrow\quad
 U\ne V\ \text{ and }\ \mu(U)\leq\lambda(V),
 \label{interval-axioms:positional}\\
 U\delta V
 &\quad\Longleftrightarrow\quad
 U<_{\mathrm p}V\ \text{ or }\ V<_{\mathrm p}U.
 \label{interval-axioms:delta}
\end{align}
The given internal refinement \(\rho\) is
\begin{equation}
 \begin{array}{c|c}
 \text{symbols}&\text{condition for internal refinement}\\\hline
 P_x\rho P_y&x=y\\
 P_x\rho I_{ab}&a<x<b\\
 I_{cd}\rho I_{ab}&a\leq c<d\leq b\\
 I_{cd}\rho P_x&\text{never}.
 \end{array}
 \label{interval-axioms:rho}
\end{equation}
In particular the interval formula includes interval identities.

A strong magazine has the two orders \(\leq_M\subseteq\ll\), least
incident carriers for refinement, symmetric irreflexive internal
disjunction hereditary under \(\rho\), and the strong two-strata
condition
\[
 A,B\leq_M T,\quad A\ne B\quad\Longrightarrow\quad A\delta B.
\]
These are the four axioms on the primary opening page
\cite[cote~156-8, scan~8]{GrothCote156-8}; the internal relation
must agree with the one induced by the least carriers.

For this chapter, faithfulness means precisely
\begin{equation}
 U\delta V
 \quad\Longleftrightarrow\quad
 \nexists Z\in M(L): Z\rho U\text{ and }Z\rho V.
 \label{interval-axioms:faithful}
\end{equation}
This is the intrinsic definition expressed by the absence of an
internal common lower bound
\cite[cote~156-8, scans~39--40, displayed \textup{(*)} on p.~40]{GrothCote156-8}.
It is not a condition that an arbitrary external support assignment
be injective.

The literal elementary compatibility definition uses exclusive
incidence pasts:
\begin{equation}
 U\bowtie V
 \quad\Longleftrightarrow\quad
 \forall A\in D(U)\setminus D(V),\quad
 \forall B\in D(V)\setminus D(U),\quad A\delta B.
 \label{interval-axioms:compatibility}
\end{equation}
Full figures are incidence-downward compatibility cliques. This is
the full atlas convention already used in
Theorem~\ref{relational:strong-equivalence} and prescribed on the
primary figure page
\cite[cote~156-8, scan~9]{GrothCote156-8}.

\section{The construction for every poset}

\begin{proposition}[All carriers, faithfulness and the full atlas]
\label{interval-axioms:all-posets}
For every poset \(L\), the preceding interval data satisfy strong
Mag~1--4, with ordinary refinement
\begin{equation}
 U\ll V
 \quad\Longleftrightarrow\quad
 \lambda(V)\leq\lambda(U)\quad\text{and}\quad
 \mu(U)\leq\mu(V).
 \label{interval-axioms:refinement}
\end{equation}
The resulting magazine is faithful if and only if \(L\) is a chain,
including the empty and singleton cases. Its full figures are exactly
the positional chains closed under adjoining both endpoints of every
interval symbol. Its finite atlas consists exactly of the finite
such chains. No finiteness, local finiteness or density assumption on
\(L\) is needed. Its lieux are exactly the point symbols, and their
internal open sets are
\[
 U_{P_x}=\{P_x\},\qquad U_{I_{ab}}=\{P_x:a<x<b\}.
\]
All these open-lieu sets are nonempty exactly when every strict
comparable pair has a strict intermediate point.
\end{proposition}
\sourcecredit{Grothendieck supplies the interval and point definitions, \citet[cote~156-8, scans~90--92]{GrothCote156-8}; the full assertion is \cite[Theorem~1.16]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:interval-axioms:all-posets}
\leavevmode\par
\paragraph{The two orders and every carrier.}
Incidence is a partial order: its only strict arrows go from a point
to an interval, so two strict arrows cannot compose. The coordinate
relation \eqref{interval-axioms:refinement} is reflexive and transitive.
If it holds in both directions, the two endpoint coordinates agree,
so the symbols agree. It contains incidence and hence satisfies Mag~1.

For a point target \(P_y\), its only refiner is \(P_y\). For an
interval target, the refinement table reads
\[
 P_x\ll I_{ab}\iff a\leq x\leq b,
 \qquad
 I_{cd}\ll I_{ab}\iff a\leq c<d\leq b.
\]
No interval refines a point. Every least carrier is therefore given
by the following exhaustive table:
\[
 \begin{array}{c|c|c}
 V&U\ll V&c_V(U)\\\hline
 P_y&P_y&P_y\\
 I_{ab}&P_a&P_a\\
 I_{ab}&P_b&P_b\\
 I_{ab}&P_x,\ a<x<b&I_{ab}\\
 I_{ab}&I_{cd},\ a\leq c<d\leq b&I_{ab}.
 \end{array}
\]
For an endpoint refiner, the candidate set is that endpoint together
with \(I_{ab}\), and the endpoint is its least member. In the last
two rows neither endpoint can carry \(U\), so the candidate set is
\(\{I_{ab}\}\). The point target is immediate. This proves Mag~2.
The condition \(c_V(U)=V\) gives exactly
\eqref{interval-axioms:rho}. Thus ordinary refinement has not been
introduced with an incompatible internal relation. Conversely the
same table shows
\[
 U\ll V\iff\exists A\leq_M V:\ U\rho A,
\]
so it is also the order reconstructed from the original interval data.

\paragraph{Positional order and internal heredity.}
The positional relation is transitive. If \(U<_{\mathrm p}V<_{\mathrm p}W\),
then
\[
 \mu(U)\leq\lambda(V)\leq\mu(V)\leq\lambda(W).
\]
The possibility \(U=W\) would force every endpoint in these symbols
to agree, leaving only one point symbol and contradicting
\(U<_{\mathrm p}V\). The same endpoint argument rules out opposite
strict comparisons. Consequently \(\delta\) is symmetric and
irreflexive.

Suppose \(X<_{\mathrm p}Y\), \(U\rho X\) and \(V\rho Y\).
The refinement inequalities give
\begin{equation}
 \mu(U)\leq\mu(X)\leq\lambda(Y)\leq\lambda(V).
 \label{interval-axioms:heredity-chain}
\end{equation}
If \(U=V\), this symbol must be a point \(P_t\), because its last
endpoint would be at most its first. If \(X\) were an interval,
\(P_t\rho X\) would give \(t<\mu(X)\), contradicting
\eqref{interval-axioms:heredity-chain}. Similarly \(Y\) cannot be an
interval, since then \(\lambda(Y)<t\). Both \(X\) and \(Y\) would
therefore be \(P_t\), again a contradiction. Hence \(U\ne V\), and
\eqref{interval-axioms:heredity-chain} proves \(U<_{\mathrm p}V\).
The reversed positional order is symmetric. This proves all of Mag~3,
including intervals that meet at a common endpoint.

The principal set of a point is a singleton. The three elements
incident to \(I_{ab}\) satisfy
\[
 P_a<_{\mathrm p}I_{ab}<_{\mathrm p}P_b.
\]
Every distinct pair is disjoint, including the two endpoints.
This proves the strong Mag~4.

\paragraph{Compatibility and the two atlases.}
We claim
\begin{equation}
 U\bowtie V\iff U=V\text{ or }U\delta V.
 \label{interval-axioms:compatibility-result}
\end{equation}
For compatible distinct symbols that are incidence comparable,
Mag~4 gives disjunction under their larger member. Otherwise
\(U\in D(U)\setminus D(V)\) and
\(V\in D(V)\setminus D(U)\), so the exclusive-past test gives it.
Conversely suppose \(U<_{\mathrm p}V\). If
\(A\in D(U)\) and \(B\in D(V)\), their endpoint sets are subsets
of those of \(U\) and \(V\), respectively. Thus
\(\mu(A)\leq\lambda(B)\); if they differ then
\(A<_{\mathrm p}B\). The exclusive-past test excludes equality and
therefore holds. Equality \(U=V\) makes its two test sets empty.
This proves \eqref{interval-axioms:compatibility-result}.

A compatibility clique is now exactly a positional chain.
Incidence-downwardness is exactly closure under interval endpoints,
by \eqref{interval-axioms:principal}. These two conditions prove the
full-atlas description. They also show that adjoining endpoints to
any positional chain preserves its order: within one principal set
use Mag~4, and across two ordered principal sets use the endpoint
comparison just given. This includes arbitrary infinite chains.
A singleton interval is consequently a prefigure whose incidence
closure is a figure; it is not itself a figure.

Every principal set is finite. Subfigures of a finite figure remain
finite, and any finite compatible union of finite figures remains a
finite endpoint-closed positional chain. An arbitrary family bounded
by a finite figure has its union in that finite upper bound; this
union is the incidence join and is again a finite figure. Thus the
finite restriction is an atlas under the same chosen-atlas convention,
and consists exactly of the stated finite chains. Incidence requires
only the two endpoints of an interval, regardless of how many points
lie strictly between them.

\paragraph{Faithfulness.}
In every strong magazine, a common internal refiner of disjoint
\(U,V\) would be disjoint from itself by heredity. Thus the forward
implication in \eqref{interval-axioms:faithful} always holds.
If \(L\) is not a chain, choose incomparable \(a,b\). The points
\(P_a,P_b\) are not disjoint, but their principal internal lower sets
are the disjoint singletons \(\{P_a\}\) and \(\{P_b\}\).
Faithfulness fails.

Now suppose \(L\) is linearly ordered. We show that every nondisjoint
pair has a common internal refiner. Equal symbols use themselves;
distinct point symbols are always disjoint. A nondisjoint point
\(P_x\) and interval \(I_{ab}\) satisfy neither \(x\leq a\) nor
\(b\leq x\). Linearity gives \(a<x<b\), so \(P_x\) internally
refines both.

For two nondisjoint intervals \(I_{ab},I_{cd}\), neither \(b\leq c\)
nor \(d\leq a\) holds. Hence \(c<b\) and \(a<d\). Put
\[
 e=\max(a,c),\qquad f=\min(b,d).
\]
Each of \(a,c\) is strictly below both \(b,d\), so \(e<f\).
The symbol \(I_{ef}\) exists and internally refines both intervals.
No point between \(e\) and \(f\) is required, so adjacent endpoints
in a discrete chain cause no exception. This proves the reverse
implication of \eqref{interval-axioms:faithful}.

For \(L=\varnothing\), every axiom and faithfulness condition is
vacuous and the only figure is empty. For a singleton \(L\), there
is one point symbol, identity refinement and no primitive disjunction;
its self-pair has a common internal refiner. The two figures are
empty and the singleton. The preceding arguments apply without any
cardinality bound to all remaining posets.

\paragraph{Lieux and their internal open sets.}
\label{interval-axioms:open-lieux}
A lieu is minimal for ordinary refinement. By
\eqref{interval-axioms:refinement}, a point \(P_x\) has only
itself as an ordinary refiner, whereas every interval \(I_{ab}\)
has the proper ordinary refiner \(P_a\). Thus the set of lieux is
\(\mathcal L=\{P_x:x\in L\}\). For
\(U_X=\{p\in\mathcal L:p\rho X\}\), the complete internal
refinement table \eqref{interval-axioms:rho} gives
\[
 U_{P_x}=\{P_x\},\qquad
 U_{I_{ab}}=\{P_x:a<x<b\}.
\]
Consequently every \(U_X\) is nonempty exactly when every strict
comparable pair \(a<b\) has a strict intermediate point.
For the empty order there are no symbols to test; for a singleton
the only open-lieu set is its point singleton. These are also the
last clauses of the complete interval theorem,
the comparison fixes every point and interval
symbol and all their endpoint relations.
\end{proof}

\section{Exact relation to the primary formulations}
\label{interval-axioms:source-comparison}

The primary construction first assumes a densely ordered chain,
so that the ordinary open interval supplies a nonempty geometric
interior. It then explicitly passes to an arbitrary order and defines
the relations by endpoint formulas
\cite[cote~156-8, scans~90--92]{GrothCote156-8}.
Our proof uses those formulas as abstract relations. In particular,
an interval with no strictly intermediate point remains a legitimate
symbol and can itself be a common internal refiner. This explains
why density is absent from the theorem's faithfulness criterion.

The later presentation assumes connected \(L\) of cardinality at
least two in a margin and states its prefigure corollary for finite
subsets \cite[cote~156-9, scans~5 and 7]{GrothCote156-9}.
The endpoint argument above proves the extension to arbitrary \(L\)
and arbitrary positional chains; it does not attribute those enlarged
quantifiers to that restricted passage. It also retains the primary
distinction between a prefigure and its incidence-closed figure.
The compatibility and figure clauses agree with
Theorem~\ref{flags:two-constructions}. The terminal double-arrow
issue on the intervening primary page is already treated, with both
relation readings, in Counterexample~\ref{flags:incidence-converse};
neither reading is used as an axiom here.

The proof above calculates the ordinary order and every least carrier explicitly; it gives the full strong two-strata condition and the faithfulness and atlas conclusions, using the general magazine and atlas definitions. The symbolic
argument covers arbitrary posets and all permitted figure cardinalities.
\endgroup
\space
\chapter{Clique complements and the maximal-clique test}
\label{chap:clique-supports}

\begingroup
\section*{Abstract}
We characterize the relative-complement formula for the support of
an arbitrary clique by a condition involving maximal cliques and two
neighborhoods. Every clique is admitted, including infinite cliques;
the proof identifies the precise use of choice. We then compare the
finite condition with Sumner's original graph definition and with
Paseka--Vetterlein normality, retaining the latter source's nonempty
carrier and finite-rank conventions. The orthomodular basis criterion
implies the clique formula, but the converse already fails for an
eight-point comparability graph. We give all its neighborhoods and
verify the separation directly.

\noindent\textit{Methods: orthogonality closure, maximal-clique
extension, finite Boolean subalgebras and an explicit comparability
model.}

The finite maximal-clique condition is Sumner's definition
\cite[p.~492]{C6SupportSumner1974}. Its relation with Boolean
subalgebras is stated and proved by Paseka and Vetterlein
\cite[Definition~2.4 and Lemma~2.5, pp.~5--6 of arXiv v2]
{C6SupportPasekaVetterlein2022}.
The unrestricted equivalence and the finite-comparability separation are also in \cite[Theorem~1.3 and \S5.1]{AteliersSetAtlases2026}. We give complete proofs and keep the scope differences between these sources.

\section{The complete statement}

Let \(E\) be an orthoset: its relation \(\perp\) is symmetric
and irreflexive. As in Section~\ref{support-criteria:definitions}, put
\[
 N(A)=\{x\in E:(\forall a\in A)\ x\perp a\},\qquad
 \operatorname{cl}A=N^2(A),\qquad
 \Sigma(E)=\{A\subseteq E:\operatorname{cl}A=A\}.
\]
We abbreviate \(N(\{x\})\) to \(N(x)\). A \emph{clique}
means any pairwise orthogonal subset, and a \emph{maximal clique}
is maximal for inclusion. All cliques are admitted as figures.
In particular, no finiteness or nonemptiness condition is built into
this use of the word clique. Complements such as \(F\setminus A\)
are set differences inside the specified clique.

The support lattice \(\Sigma(E)\) has the complete operations
proved in Section~\ref{support-criteria:construction}. In particular,
\(N^3=N\), polar sets are closed, and
\[
 \operatorname{cl}(A\cup B)
       =\operatorname{cl}A\vee\operatorname{cl}B,
 \qquad N(A)=\bigl(\operatorname{cl}A\bigr)^\perp.
\]
The basis criterion means that every maximal orthogonal subset of
every closed support spans that support. Its equivalence with
orthomodularity is Theorem~\ref{support-criteria:orthomodular}.

\begin{theorem}[The unrestricted clique-complement criterion]
\label{clique-supports:criterion}
Work with the axiom of choice. For any orthoset \(E\), including
\(E=\varnothing\), the following conditions are equivalent:
\begin{enumerate}
\item For every clique \(F\subseteq E\) and every \(A\subseteq F\),
\begin{equation}
 \operatorname{cl}F\cap N(A)
       =\operatorname{cl}(F\setminus A).
 \label{clique-supports:split}
\end{equation}
\item For every maximal clique \(D\) and distinct \(u,v\in E\),
\begin{equation}
 D\subseteq N(u)\cup N(v)\quad\Longrightarrow\quad u\perp v.
 \label{clique-supports:two-neighborhoods}
\end{equation}
\end{enumerate}
These conditions are implied by the basis criterion, for arbitrary
finite or infinite cliques. The converse fails even when \(E\) is
the comparability orthoset of a finite poset.

For finite graphs, condition~\eqref{clique-supports:two-neighborhoods}
is exactly Sumner's graph condition. On the nonempty finite-rank
domain of Paseka and Vetterlein, it is equivalent to their normality:
for every finite nonempty orthogonal family, the ortholattice
subalgebra generated by the closures of its singleton subsets is
Boolean. The assertion for arbitrary cliques in an arbitrary-rank
orthoset is not identified with a condition testing only finite
families. The empty orthoset satisfies the displayed equivalence
directly; it is outside that source's nonempty-carrier definition.
\end{theorem}
\sourcecredit{\citet[p.~492]{C6SupportSumner1974}; \citet[Definition~2.4 and Lemma~2.5, pp.~5--6 of arXiv v2]{C6SupportPasekaVetterlein2022}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:clique-supports:criterion}
\leavevmode\par
\paragraph{The automatic inclusion and maximal-clique facts.}
Write \(B=F\setminus A\). Since \(F\) is a clique, the two
disjoint pieces \(A,B\) are orthogonal. Thus \(B\subseteq N(A)\),
and closedness of \(N(A)\) gives
\begin{equation}
 \operatorname{cl}B\subseteq\operatorname{cl}F\cap N(A).
 \label{clique-supports:automatic-inclusion}
\end{equation}
This inclusion needs neither condition of the theorem.

For any maximal clique \(D\), we have \(N(D)=\varnothing\).
Indeed, a point orthogonal to every element of \(D\) cannot belong
to \(D\), by irreflexivity, and could therefore be adjoined to it.
Consequently
\begin{equation}
 N(D)=\varnothing,\qquad\operatorname{cl}D=E.
 \label{clique-supports:maximal-closure}
\end{equation}
If \(E=\varnothing\), its unique maximal clique is empty and
these equalities still hold.

Every clique \(F\) extends to a maximal clique. To apply Zorn's
lemma, order the cliques containing \(F\) by inclusion. The union
of a chain is a clique: any two of its points lie together in one
of the nested members. It also contains \(F\). This verifies the
upper-bound hypothesis for Zorn's lemma. It is the only maximal
extension used in the unrestricted reverse implication below.

\paragraph{The clique formula implies the two-neighborhood test.}
Assume~\eqref{clique-supports:split}. Let \(D,u,v\) satisfy the
hypotheses of~\eqref{clique-supports:two-neighborhoods}, and put
\[
 A=D\cap N(u),\qquad B=D\setminus A.
\]
Then \(A\subseteq N(u)\) and \(B\subseteq N(v)\). By symmetry,
\(u\in N(A)\). The clique formula and
\eqref{clique-supports:maximal-closure} yield
\[
 N(A)=\operatorname{cl}D\cap N(A)=\operatorname{cl}B.
\]
The closed set \(N(v)\) contains \(B\), hence contains
\(\operatorname{cl}B\). Therefore \(u\in N(v)\), as required.
The same identities cover an empty part of the partition. No choice
is needed in this direction once the indicated maximal clique is given.

\paragraph{The two-neighborhood test implies the clique formula.}
Assume~\eqref{clique-supports:two-neighborhoods}. Fix a clique
\(F\), a subset \(A\subseteq F\), and \(B=F\setminus A\).
In view of~\eqref{clique-supports:automatic-inclusion}, it remains
to prove that every
\[
 u\in\operatorname{cl}F\cap N(A)
\]
belongs to \(\operatorname{cl}B\). Take an arbitrary \(v\in N(B)\).
We first check the distinctness premise of the maximal-clique test.
If \(u=v\), then \(u\in N(A)\cap N(B)=N(F)\). Since
\(u\in N(N(F))\) as well, this would force \(u\perp u\),
contrary to irreflexivity. Hence \(u\ne v\).

Extend \(F\) to a maximal clique \(D\). Every point of
\(D\setminus F\) is orthogonal to all of \(F\), and
\(u\in N(N(F))\). Symmetry therefore gives
\[
 D\setminus F\subseteq N(F)\subseteq N(u).
\]
Also \(A\subseteq N(u)\) and \(B\subseteq N(v)\). We obtain
\(D\subseteq N(u)\cup N(v)\), so the test gives \(u\perp v\).
Since \(v\) was arbitrary in \(N(B)\), this says
\(u\in N^2(B)=\operatorname{cl}B\), proving the equality.

If \(N(B)=\varnothing\), the last universal test is vacuous and
\(\operatorname{cl}B=E\), as it should be. If \(F=\varnothing\),
then both sides of~\eqref{clique-supports:split} are empty. These
arguments retain empty subsets and infinite clique pieces throughout.

\paragraph{The basis criterion implies the formula.}
By Theorem~\ref{support-criteria:orthomodular}, the basis criterion
makes \(\Sigma(E)\) orthomodular. Its dual orthomodular identity is
\begin{equation}
 x\leq y\quad\Longrightarrow\quad
 x=y\wedge(x\vee y^\perp).
 \label{clique-supports:dual-om}
\end{equation}
Indeed, apply the orthomodular law to \(y^\perp\leq x^\perp\)
and take orthocomplements.

For \(F=A\amalg B\), put \(a=\operatorname{cl}A\) and
\(b=\operatorname{cl}B\). Since the two pieces are orthogonal,
\(b\leq a^\perp\), while \(\operatorname{cl}F=a\vee b\).
Apply~\eqref{clique-supports:dual-om} to \(b\leq a^\perp\):
\[
 b=a^\perp\wedge(b\vee a)
   =N(A)\cap\operatorname{cl}F.
\]
This is the required formula for arbitrary clique pieces.

\paragraph{The finite-rank normality identification.}
Suppose first that \(E\ne\varnothing\) has finite rank and satisfies
the clique formula. Let \(D\) be a maximal clique. It is finite,
and the map
\[
 \Phi:\mathcal P(D)\longrightarrow\Sigma(E),\qquad
 T\longmapsto\operatorname{cl}T
\]
preserves joins, since closure of a union computes the support join.
The formula with parent \(D\) gives
\[
 N(T)=\operatorname{cl}(D\setminus T).
\]
Thus \(\Phi\) preserves complements, and then meets by De Morgan's
law; it sends \(\varnothing\) to \(\varnothing\) and \(D\) to
\(E\). It is injective because
\(\operatorname{cl}T\cap D=T\): a point of \(D\setminus T\)
is orthogonal to \(T\), so if it also belonged to
\(\operatorname{cl}T=N(N(T))\), it would be orthogonal to itself.
Consequently the image of \(\Phi\) is a finite Boolean subalgebra
whose atoms are the singleton closures of the points of \(D\).

Any finite nonempty clique \(F\) extends to such a finite maximal
\(D\). The subalgebra generated by the singleton closures from
\(F\) lies in this Boolean subalgebra and is Boolean. This is
normality in Definition~2.4 of the cited source.

Conversely, assume that normality. For a finite maximal clique
\(D\), the singleton closures \(q_d=\operatorname{cl}\{d\}\)
generate a Boolean subalgebra. They are nonzero and pairwise
orthogonal, and their join is \(\operatorname{cl}D=E\).
For every \(T\subseteq D\), ordinary complementation in this
Boolean subalgebra therefore gives
\[
 N(T)=\left(\bigvee_{d\in T}q_d\right)^\perp
     =\bigvee_{d\in D\setminus T}q_d
     =\operatorname{cl}(D\setminus T).
\]
The maximal-clique partition argument already proved now gives
\eqref{clique-supports:two-neighborhoods}; its reverse implication
gives the formula for every clique. This directly proves the
finite-rank identification, including infinite carriers of finite
rank. The distinct-pair and empty-part cases were already verified.
It does not replace an infinite maximal clique by a finite one.

Sumner's page~492 expressly takes finite undirected simple graphs
and uses ``clique'' for an inclusion-maximal complete vertex set.
With that translation of terminology, his displayed definition is
exactly~\eqref{clique-supports:two-neighborhoods}. Paseka and
Vetterlein require nonempty carriers in Definition~2.1, and impose
finite rank immediately before Definition~2.4. Their Lemma~2.5
expresses the same finite maximal-family partition test. Its proof
uses the Boolean subalgebra argument just expanded here. These are
the exact primary conventions being identified.

\paragraph{A finite comparability separation.}
Let the poset have minimal points \(p,q\), maximal points \(r,s\),
and four middle points \(a,b,c,d\). Its strict order is generated by
\[
 p<a<r,\qquad p<b<s,\qquad q<c<r,\qquad q<d<s.
\]
The additional strict comparisons are \(p<r,p<s,q<r,q<s\);
there are no others. The three levels prevent a cycle, and these
four comparisons supply exactly the transitive consequences. Hence
this is a partial order. Take strict comparability as orthogonality.
The complete neighborhoods are
\begin{equation}
 \begin{array}{c|c@{\qquad}c|c}
 x&N(x)&x&N(x)\\\hline
 p&\{r,s,a,b\}&q&\{r,s,c,d\}\\
 r&\{p,q,a,c\}&s&\{p,q,b,d\}\\
 a&\{p,r\}&b&\{p,s\}\\
 c&\{q,r\}&d&\{q,s\}.
 \end{array}
 \label{clique-supports:neighborhood-table}
\end{equation}
Its maximal cliques are exactly
\begin{equation}
 \{p,a,r\},\quad\{p,b,s\},\quad
 \{q,c,r\},\quad\{q,d,s\}.
 \label{clique-supports:four-triangles}
\end{equation}
To check completeness, a clique containing a middle point is
contained in that point and its two neighbors. A clique with no
middle point contains at most one minimum and at most one maximum;
such a pair extends by its unique middle point. A singleton and the
empty clique also extend to one of the four triangles.

Each triangle \(D\) has a middle point \(m\) with
\(N(m)=D\setminus\{m\}\). Suppose
\(D\subseteq N(u)\cup N(v)\). Covering \(m\) forces one of
\(u,v\) to be an endpoint of \(D\). Say it is \(u\).
Because \(u\in D\) and \(u\notin N(u)\), the same covering
condition forces \(u\in N(v)\). Thus \(u\perp v\).
Interchanging \(u,v\) handles the other possibility. This verifies
the two-neighborhood condition on its entire domain.

On the other hand, the table gives
\[
 N(\{p,q\})=\{r,s\},\qquad
 N(\{r,s\})=\{p,q\},\qquad
 \operatorname{cl}\{p\}=N(\{r,s,a,b\})=\{p\}.
\]
For the last equality, intersecting \(N(r)\) and \(N(s)\) gives
\(\{p,q\}\), intersecting also with \(N(a)\) leaves \(p\),
and \(p\) belongs to \(N(b)\). Thus \(X=\{p,q\}\) is closed,
and \(\{p\}\) is a basis of \(X\), since \(p,q\) are
incomparable; yet that basis does not span \(X\).
The literal polar criterion also fails: \(N(p)\) contains \(a\),
whereas \(N(X)=\{r,s\}\).

Equivalently, the closed supports \(A=\{p\}\) and \(B=\{p,q\}\)
satisfy \(A\subsetneq B\) and \(B\cap N(A)=\varnothing\), so
\[
 A\vee\bigl(B\cap N(A)\bigr)=A\ne B.
\]
This is a direct orthomodular-law failure. All cliques are admitted,
and the already proved equivalence gives the clique formula for
every one of them. The strictness assertion is therefore established
within the class of finite comparability graphs.
\end{proof}

\section{Source comparison and the established finite model}
\label{clique-supports:source-comparison}

The eight-point graph is the previously used point-and-interval
space \(M(L_4)\), where \(L_4\) has two minima \(\alpha,\beta\),
two maxima \(\gamma,\delta\), and all four comparisons from a
minimum to a maximum. The identification is
\[
 \begin{aligned}
 p&\mapsto p_\alpha,&q&\mapsto p_\beta,&
 r&\mapsto p_\gamma,&s&\mapsto p_\delta,\\
 a&\mapsto i_{\alpha\gamma},&b&\mapsto i_{\alpha\delta},&
 c&\mapsto i_{\beta\gamma},&d&\mapsto i_{\beta\delta}.
 \end{aligned}
\]
It is a bijection. The endpoint points have exactly the comparable
endpoint pairs of \(L_4\); each interval symbol is orthogonal
exactly to its two endpoint symbols; different interval symbols
are nonorthogonal. These are precisely all edges in
\eqref{clique-supports:neighborhood-table}, so the inverse bijection
also preserves orthogonality. The earlier subsection ``Proper
intervals and point symbols: the four-point map'' in
Chapter~\ref{chap:interval-supports} already proves the same
nonorthomodular closed-set obstruction. The same model is used in \cite[Counterexample~5.1]{AteliersSetAtlases2026}; here it gives the strictness clause, and it is not the different eight-stratum absorption model.

The proof gives the two neighborhood inclusions directly, including the reason that the two tested points are distinct. No finite program or graph census is needed for this proof.

Sumner's result is on page~492 of his paper. The orthoset definition, finite-rank convention, normality and the complete proof of Lemma~2.5 are in arXiv:2003.03313v2, pages~4--6; that paper was published in 2022.
The finite-family convention is kept distinct from
the unrestricted clique formula proved here.

\endgroup
\space
\chapter{Eight strata and twenty supports}
\label{chap:eight-strata}

\begingroup
\section*{Abstract}
The interval model of a four-point poset has twenty supports and fails
the orthomodular law. At the same time every figure satisfies the full
support-splitting identity, and its graph satisfies the finite Sumner
condition. We give the complete closed-set list, all clique and figure
cases, and the realization of the same graph as a comparability
orthoset on eight points. This separates the figure and graph
conditions from the closed-set basis criterion.

The four-point nonorthomodular inclusion is already proved in the
subsection ``Proper intervals and point symbols: the four-point map''
of Chapter~\ref{chap:interval-supports}, and is consistent with
Theorem~\ref{thm-forms-class}. That established obstruction is credited
here. The statement below also gives the count of supports, every figure's support identity, Sumner's condition and the positional-order interpretation; see also \cite[Counterexample~5.1]{AteliersSetAtlases2026}.

\noindent\textit{Methods: explicit neighborhood intersections,
complete clique classification and the orthomodular equation.}

\section{The exact model and the two positive conditions}

For a poset $L$, the interval model has objects
\[
 M(L)=\{P_x:x\in L\}\amalg\{I_{xy}:x<y\text{ in }L\}.
\]
Their endpoint sets are $\delta(P_x)=\{x\}$ and
$\delta(I_{xy})=\{x,y\}$. The strict positional order is
\[
 U<_{\rm p}V
 \quad\Longleftrightarrow\quad
 U\ne V\ \text{ and }\
 (\forall u\in\delta(U),v\in\delta(V))\ u\leq v.
\]
Primitive orthogonality is strict comparability for this order.
A prefigure is a positional chain. A figure is such a chain that
contains both endpoints of every interval it contains. In particular,
an interval singleton is not a figure
\cite[\S3.1]{AteliersSetAtlases2026}.

For the resulting orthoset $E$, write
\[
 N(A)=\{x\in E:(\forall a\in A)\ x\perp a\},\qquad
 \operatorname{cl}A=N^2(A),\qquad
 \Sigma(E)=\{A\subseteq E:\operatorname{cl}A=A\}.
\]
Its lattice meet is intersection, join is closure of union and
orthocomplement is $N$. The figure condition called Axiome supp~1 is
\begin{equation}
 \operatorname{cl}F\cap N(A)=\operatorname{cl}(F\setminus A)
 \qquad(A\subseteq F).
 \label{eight-strata:supp1}
\end{equation}
The finite Sumner condition is the following maximal-clique test:
\begin{equation}
 \begin{gathered}
 D\text{ a maximal clique},\quad u\ne v,\quad
 D\subseteq N(u)\cup N(v)
 \quad\Longrightarrow\quad u\perp v.
 \end{gathered}
 \label{eight-strata:sumner}
\end{equation}
These are the two conditions of \cite[Theorem~1.3]{AteliersSetAtlases2026}.
Sumner uses finite simple graphs and takes a clique to be maximal;
his displayed definition is exactly \eqref{eight-strata:sumner}
\cite[p.~492]{C6SupportSumner1974}.
The word clique in \eqref{eight-strata:sumner} is explicitly maximal;
no restriction places $u,v$ outside it. We will verify both conditions
directly for the example, without using their general equivalence.

\Needspace{10\baselineskip}
\begin{counterexample}[The complete eight-stratum separation]
\label{eight-strata:complete}
Let $L=\{a,b,c,d\}$ have exactly the strict relations
\[
 a<c,\quad a<d,\quad b<c,\quad b<d.
\]
Put $E=M(L)$. Its eight objects are the four points and the four
intervals $I_{ac},I_{ad},I_{bc},I_{bd}$. Its orthogonality edges are
exactly the four cross-point edges and the two endpoint edges of each
interval. Its twenty supports are exactly
\begin{equation}
 \varnothing;\quad \{x\}\ (x\in E);\quad
 \binom{\{P_a,P_b,P_c,P_d\}}2;\quad
 N(P_a),N(P_b),N(P_c),N(P_d);\quad E.
 \label{eight-strata:support-list}
\end{equation}
The closed sets
\[
 A=\{P_a\}\subsetneq B=\{P_a,P_b\},\qquad
 B\cap A^\perp=\varnothing
\]
violate the orthomodular law.

Nevertheless \eqref{eight-strata:supp1} holds for every figure and
every subset of that figure. It holds even for every clique, including
those prefigures that are not figures. The graph also satisfies
\eqref{eight-strata:sumner} for every maximal clique and every distinct
pair of vertices. Finally, the positional order itself is an
eight-element poset whose strict-comparability orthoset is $E$.
Thus the same failure occurs for supports of a finite comparability
disjoncteur, while both positive conditions remain true.
\end{counterexample}
\sourcecredit{Sumner supplies the finite Dacey-graph condition, \citet[p.~492]{C6SupportSumner1974}. The eight-stratum witness is the example of \cite[Counterexample~5.1]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:eight-strata:complete}
\leavevmode\par
\paragraph{All comparisons and all neighborhoods.}
Write $X=\{a,b\}$, $Y=\{c,d\}$, $p_i=P_i$ and $e_{ij}=I_{ij}$
for $i\in X,j\in Y$. The four pairs $(i,j)$ are all the strict
comparisons in $L$, so they give exactly four intervals. Testing the
endpoint definition gives
\begin{equation}
 p_i<_{\rm p}e_{ij}<_{\rm p}p_j,
 \qquad p_i<_{\rm p}p_j
 \qquad(i\in X,j\in Y),
 \label{eight-strata:position}
\end{equation}
and no other strict comparisons. Indeed a point below an interval
must be its lower endpoint, and dually for a point above one. Distinct
intervals cannot compare: that would require an upper endpoint of
one interval to be below a lower endpoint of the other.
Thus the graph has twelve edges, precisely those in the statement.
Its complete neighborhood list is
\begin{equation}
 \begin{aligned}
 N(p_i)&=\{p_c,p_d,e_{ic},e_{id}\} &&(i\in X),\\
 N(p_j)&=\{p_a,p_b,e_{aj},e_{bj}\} &&(j\in Y),\\
 N(e_{ij})&=\{p_i,p_j\}.&
 \end{aligned}
 \label{eight-strata:neighbourhoods}
\end{equation}
The orthogonality used here is the primitive positional relation,
not incidence or refinement.

\paragraph{The exhaustive support list.}
Every polar is closed because $N^3=N$, and every closed set $S$ is
the polar of $N(S)$. It suffices to classify intersections of the
eight neighborhoods. The intersection of no neighborhoods is $E$.
One neighborhood gives one of the four sets $N(p_x)$ or one of the
four cross-point pairs. For two distinct vertices all possibilities
are given by the following table:
\[
\begin{array}{c|c}
\text{neighbourhood pair}&\text{intersection}\\ \hline
N(p_a),N(p_b)&\{p_c,p_d\}\\
N(p_c),N(p_d)&\{p_a,p_b\}\\
N(p_i),N(p_j),\ i\in X,j\in Y&\{e_{ij}\}\\
N(e_{ij}),N(p_k),\ k\in X&\{p_j\}\\
N(e_{ij}),N(p_l),\ l\in Y&\{p_i\}\\
N(e_{ij}),N(e_{kl}),\ (i,j)\ne(k,l)
&\{p_i:i=k\}\cup\{p_j:j=l\}.
\end{array}
\]
The final row has at most one element, since the intervals are
distinct. Every intersection of at least two different neighborhoods
therefore has at most two elements; a two-element intersection is a
pair of point vertices. Further intersections give only subsets of
these sets, all of which belong to \eqref{eight-strata:support-list}.
This proves that the list is exhaustive.

Conversely, every listed set is a polar. The neighborhoods and the
four cross-point pairs occur as single polars. The remaining two
point pairs are the first two rows of the table. The third row gives
every interval singleton; the fourth and fifth give every point
singleton. The two endpoints are $N(\varnothing)=E$ and
$N(E)=\varnothing$, the latter by irreflexivity. The displayed sets
are distinct: their sizes separate the five classes, and the vertices
or interval labels distinguish sets within a class. Their number is
\[
 1+8+6+4+1=20.
\]
This is a proof of every support, not only a test of a proposed list.

\paragraph{The previously established orthomodular obstruction.}
The four-point calculation already printed in
Chapter~\ref{chap:interval-supports} gives the same closed inclusion
$A=\{p_a\}\subsetneq B=\{p_a,p_b\}$. The complete list above also
verifies both closedness claims. Formula~\eqref{eight-strata:neighbourhoods}
gives $B\cap N(A)=\varnothing$, and hence
\[
 A\vee(B\wedge A^\perp)=A\vee\varnothing=A\ne B.
\]
This is the failure in the entire support lattice, not merely in a
chosen sublattice. It also explains the basis-criterion failure:
$\{p_a\}$ is a maximal orthogonal subset of the closed set $B$, but
its closure is only itself. The known obstruction is reused with
its original hypotheses unchanged.

\paragraph{Every clique and every actual figure.}
Any clique containing $e_{ij}$ is contained in the triangle
\[
 D_{ij}=\{p_i,e_{ij},p_j\}.
\]
A clique containing only point vertices has at most one member of
$X$ and one of $Y$, and therefore extends to such a triangle. Every
vertex lies in an edge. Thus these four triangles are exactly the
maximal cliques. The full clique list consists of the empty set,
eight singletons, twelve edges and four triangles: twenty-five
cliques in all.

Endpoint closure leaves exactly thirteen figures: the empty figure,
four singleton points, four cross-point pairs and four triangles.
An interval singleton, or an edge consisting of an interval and just
one endpoint, is a prefigure but is not a figure. The following
calculation proves the stronger all-cliques statement and therefore
covers every figure without changing the model's admitted domain.

\paragraph{All cases of the support-splitting identity.}
For the empty clique, \eqref{eight-strata:supp1} follows from
$\operatorname{cl}\varnothing=\varnothing$. A singleton is closed;
its two subset choices satisfy the identity by irreflexivity.
A cross-point edge $\{p_i,p_j\}$ is closed and its intersection
with either endpoint's neighborhood is the other endpoint. The
empty subset gives a tautology, and the full subset gives the empty
set on both sides.

For the edge $F=\{p_i,e_{ij}\}$, the neighborhood table gives
\[
 \operatorname{cl}F=N(p_j),\qquad
 N(p_j)\cap N(p_i)=\{e_{ij}\},\qquad
 N(p_j)\cap N(e_{ij})=\{p_i\}.
\]
These are precisely the two one-element choices of $A$ in
\eqref{eight-strata:supp1}. The empty choice is tautological; the
full choice gives the empty set because $N(F)=\{p_j\}$ and
$p_j\notin N(p_j)$. The upper endpoint/interval edge is the same
calculation with the endpoint roles interchanged.

For a triangle $F=D_{ij}$, its polar is empty, so its closure is $E$.
The single-element choices of $A$ give exactly
\[
 \begin{aligned}
 N(p_i)&=\operatorname{cl}\{e_{ij},p_j\},\\
 N(p_j)&=\operatorname{cl}\{p_i,e_{ij}\},\\
 N(e_{ij})&=\operatorname{cl}\{p_i,p_j\},
 \end{aligned}
\]
by the edge calculations. If $A$ is an edge, its polar is the
complementary singleton in the triangle, by the intersection table.
The empty and full choices give $E$ and $\varnothing$. This treats
all eight subsets of each triangle, and hence every subset of every
clique. In particular all thirteen actual figures satisfy Supp1.

\paragraph{Every Sumner test.}
Fix a maximal clique $D_{ij}$ and distinct $u,v$ such that
$D_{ij}\subseteq N(u)\cup N(v)$. The vertex $e_{ij}$ has only two
neighbors, $p_i,p_j$. One of $u,v$ must therefore be an endpoint;
after interchanging them, say $u=p_i$. Since $p_i\in D_{ij}$ and
$p_i\notin N(p_i)$, the assumed covering forces $p_i\in N(v)$.
Thus $u\perp v$. The case $u=p_j$ is identical. This proves the
exact condition for all four maximal cliques and all distinct pairs.
It is not the stronger condition that every maximal orthogonal subset
of every closed set generate that closed set.

\paragraph{The eight-element comparability counterexample.}
Let $H$ be the set of eight objects with the positional order
\eqref{eight-strata:position}. Its strict-comparability graph is
precisely the twelve-edge graph already computed. The identity map
on vertices, with itself as inverse, preserves and reflects
orthogonality. Therefore it preserves all polars and closures and
identifies the two support lattices. The same twenty supports and
the same orthomodularity failure occur for the comparability
orthoset of $H$ itself. This is not a second application of the
interval functor to $H$. It proves the last clause at its exact
poset interpretation and completes the whole counterexample.
\end{proof}

\section{Source comparison and the focused finite control}
\label{eight-strata:source-comparison}

Here L2 denotes the universal orthomodularity readings, which this counterexample refutes; the finite Sumner condition itself is not an orthomodularity criterion.

The earlier printed four-point inclusion is the same witness under
$P_x\leftrightarrow p_x$ and $I_{xy}\leftrightarrow i_{xy}$, with
inverse relabellings. Its established proof is credited above.
A different eight-stratum datum used elsewhere in
Chapter~\ref{chap:interval-supports} concerns absorption and two
failed support operations; it is not substituted for this interval
model. The present result adds the complete unassessed clauses of
A07 and makes no claim to a new witness or a minimal cardinality.

 The statement
itself had supplied the witness and conclusions, and earlier polar
and interval background was disclosed.  The focused result was:
\[
\begin{array}{l|r}
\text{domain checked}&\text{number}\\ \hline
\text{vertices and edges}&8\text{ and }12\\
\text{all subsets}&256\\
\text{supports and ordered support pairs}&20\text{ and }400\\
\text{all cliques and actual figures}&25\text{ and }13\\
\text{clique/subset and figure/subset inputs}&97\text{ and }57\\
\text{maximal-clique/distinct-pair inputs}&112
\end{array}
\]
The exact support list and all the displayed operations agree with
the hand calculation.  Both passed.  The direct proof supplies all mathematical clauses.
\endgroup
\space
\chapter{Finite flags and an infinite support obstruction}
\label{chap:finite-flags}

\begingroup
\section*{Abstract}
Every finite positional flag in the interval magazine of an arbitrary
poset satisfies the relative-complement identity of Axiome supp~1.
We prove this directly with polars in the entire magazine. The proof
uses the consecutive members of a finite flag and the interval symbols
between their endpoints. A countable rational flag in an explicitly
defined larger poset fails the same identity. We verify the entire
countable example, including every possible point and interval symbol.

\noindent\textit{Methods: global polar closure, finite positional chains,
endpoint inequalities and an explicit countable order.}

The finite assertion applies to prefigures as well as figures.
Consequently it does not depend on adjoining the endpoint points to
the given flag. Its ambient poset may be infinite or lack intermediate
points. The second assertion shows why the finite quantifier must be
retained.

\section{The polar identity and its ambient domain}

Use the interval magazine \(M(L)\) of
Proposition~\ref{interval-axioms:all-posets}. Its symbols are
\(P_a\), for \(a\in L\), and \(I_{ab}\), for \(a<b\).
Their first and last endpoints are denoted \(\lambda\) and \(\mu\):
\[
 (\lambda(P_a),\mu(P_a))=(a,a),\qquad
 (\lambda(I_{ab}),\mu(I_{ab}))=(a,b).
\]
The positional relation is
\[
 U<_{\mathrm p}V
 \iff U\ne V\text{ and }\mu(U)\leq\lambda(V).
\]
Primitive internal orthogonality means strict positional comparability
in either direction. A prefigure is a positional chain; a figure is
such a chain containing the endpoint points of each interval it contains.

For every subset \(S\subseteq M(L)\), put
\[
 N(S)=\{Z\in M(L):Z\perp X\text{ for every }X\in S\},
 \qquad \operatorname{cl}(S)=N(N(S)).
\]
All polars in this chapter are taken in the entire \(M(L)\).
For a clique \(F\), the exact assertion of Axiome supp~1 is
\begin{equation}
 \operatorname{cl}(F)\cap N(A)
 =\operatorname{cl}(F\setminus A)
 \qquad\text{for every }A\subseteq F.
 \label{finite-flags:supp1}
\end{equation}
This is the typed condition of \cite[Theorem~1.3]{AteliersSetAtlases2026}.

We use three elementary polar facts. Every polar is closed,
\(\operatorname{cl}\) is increasing, and
\[
 \operatorname{cl}(S)\cap N(S)=\varnothing.
\]
The last identity follows because a member of both sets would be
orthogonal to itself. These statements also hold for an empty ambient
set. In particular \(\operatorname{cl}(\varnothing)=\varnothing\).

\section{Every finite positional flag satisfies the identity}

The following theorem is also in \cite[Theorem~1.3]{AteliersSetAtlases2026}.

\begin{theorem}[Finite flags with unrestricted ambient order]
\label{finite-flags:support-identity}
For every poset \(L\), every finite prefigure \(F\subseteq M(L)\)
satisfies \eqref{finite-flags:supp1}. In particular every finite figure
satisfies it. No density, local finiteness, linearity or global
orthomodularity hypothesis on the ambient structure is needed.
\end{theorem}
\sourcecredit{Grothendieck supplies the support definitions and questions, \citet[cote~156-9, scans~21--23]{GrothCote156-9}; the full assertion is \cite[Theorem~1.3]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:finite-flags:support-identity}
\leavevmode\par
The empty flag satisfies the identity because its closure is empty.
For a nonempty finite flag, write
\[
 F=\{f_1<_{\mathrm p}\cdots<_{\mathrm p}f_n\}.
\]
For any symbol \(Z\in M(L)\), define its set of nonorthogonal indices
by
\begin{equation}
 T_Z=\{i\in\{1,\ldots,n\}:Z\not\perp f_i\}.
 \label{finite-flags:indices}
\end{equation}

\paragraph{The indices form one interval.}
The set \(T_Z\) is an interval of the finite ordered index set,
possibly empty. Indeed, suppose \(i<j<k\) with \(i,k\in T_Z\).
If \(Z<_{\mathrm p}f_j\), transitivity gives
\(Z<_{\mathrm p}f_k\); if \(f_j<_{\mathrm p}Z\), it gives
\(f_i<_{\mathrm p}Z\). Both contradict the chosen indices.
Thus \(j\in T_Z\). If \(Z\in\operatorname{cl}(F)\), then
\(T_Z\ne\varnothing\), since otherwise \(Z\) would also belong
to \(N(F)\).

\paragraph{The last index bounds the last endpoint.}
Suppose \(Z\in\operatorname{cl}(F)\),
\(j=\max T_Z\), and \(j<n\). The symbol \(Z\) is orthogonal to
\(f_{j+1}\), but its orientation must be
\(Z<_{\mathrm p}f_{j+1}\): the reverse orientation would give
\(f_j<_{\mathrm p}Z\), contradicting \(j\in T_Z\).
Set
\[
 u=\mu(f_j),\qquad v=\lambda(f_{j+1});\qquad u\leq v.
\]
If \(u=v\), the preceding comparison already gives
\(\mu(Z)\leq u\). If \(u<v\), use the actual interval symbol
\(G=I_{uv}\). It is strictly between \(f_j\) and \(f_{j+1}\)
in positional order. Equality with either neighbor would force
\(u=v\), so all comparisons are strict. By transitivity \(G\) is
orthogonal to every member of \(F\), hence \(G\in N(F)\).

Now \(Z\in\operatorname{cl}(F)\) implies \(Z\perp G\).
The orientation \(G<_{\mathrm p}Z\) is impossible because it
would give \(f_j<_{\mathrm p}Z\). Thus \(Z<_{\mathrm p}G\),
and \(\mu(Z)\leq\lambda(G)=u\). We have proved
\begin{equation}
 Z\in\operatorname{cl}(F),\quad \max T_Z=j<n
 \quad\Longrightarrow\quad \mu(Z)\leq\mu(f_j).
 \label{finite-flags:right-bound}
\end{equation}
Only the symbol between two distinct endpoints was used. No point
strictly between those endpoints was required.

\paragraph{The first index bounds the first endpoint.}
Suppose \(Z\in\operatorname{cl}(F)\),
\(i=\min T_Z\), and \(i>1\). Then
\(f_{i-1}<_{\mathrm p}Z\); the other orientation would imply
\(Z<_{\mathrm p}f_i\). Put
\(u=\mu(f_{i-1})\) and \(v=\lambda(f_i)\).
When \(u=v\), this comparison gives \(v\leq\lambda(Z)\).
When \(u<v\), the symbol \(G=I_{uv}\) again belongs to \(N(F)\).
Its comparison with \(Z\) must be \(G<_{\mathrm p}Z\), since
\(Z<_{\mathrm p}G\) would imply \(Z<_{\mathrm p}f_i\).
Thus
\begin{equation}
 Z\in\operatorname{cl}(F),\quad \min T_Z=i>1
 \quad\Longrightarrow\quad \lambda(f_i)\leq\lambda(Z).
 \label{finite-flags:left-bound}
\end{equation}
Both endpoint-equality cases were treated without introducing a
nonexistent symbol \(I_{tt}\).

\paragraph{Disjoint sets of indices force orthogonality.}
Let \(Z\in\operatorname{cl}(F)\), and let \(W\in M(L)\) satisfy
\(T_Z\cap T_W=\varnothing\). If \(T_W=\varnothing\), then
\(W\in N(F)\), so \(Z\perp W\). Otherwise the two nonempty
index intervals are disjoint, and one lies entirely before the other.

If \(T_Z\) lies before \(T_W\), put \(j=\max T_Z\) and take
\(k\in T_W\) with \(k>j\). The symbol \(W\) is orthogonal to
\(f_j\). The orientation \(W<_{\mathrm p}f_j\) would imply
\(W<_{\mathrm p}f_k\), so instead \(f_j<_{\mathrm p}W\).
By \eqref{finite-flags:right-bound},
\[
 \mu(Z)\leq\mu(f_j)\leq\lambda(W).
\]
Also \(Z\ne W\), since their nonempty index sets differ.
Therefore \(Z<_{\mathrm p}W\).

If \(T_W\) lies before \(T_Z\), put \(i=\min T_Z\) and choose
\(k\in T_W\) with \(k<i\). Orthogonality of \(W\) and \(f_i\)
now has orientation \(W<_{\mathrm p}f_i\); the reverse would
make \(W\) orthogonal to \(f_k\). Equation
\eqref{finite-flags:left-bound} gives
\[
 \mu(W)\leq\lambda(f_i)\leq\lambda(Z),
\]
so \(W<_{\mathrm p}Z\). The claimed orthogonality follows in every case.

\paragraph{The relative-complement identity.}
For \(A\subseteq F\), put \(B=F\setminus A\). Since \(B\subseteq F\)
and \(B\) is orthogonal to \(A\), closure monotonicity and closedness
of \(N(A)\) give
\[
 \operatorname{cl}(B)\subseteq\operatorname{cl}(F)\cap N(A).
\]
Conversely let \(Z\in\operatorname{cl}(F)\cap N(A)\), and choose
any \(W\in N(B)\). The indices \(T_Z\) refer only to members
of \(B\), and \(T_W\) only to members of \(A\). They are disjoint,
so the preceding argument gives \(Z\perp W\). As this holds for
every \(W\in N(B)\), we have \(Z\in\operatorname{cl}(B)\).
This proves the reverse inclusion, including the choices
\(A=\varnothing\) and \(A=F\). The ambient set \(L\) was arbitrary
throughout.
\end{proof}

\subsection{The complete Boolean operations}
\label{finite-flags:boolean-consequence}

For a finite positional flag \(F\), write \(s(A)=\operatorname{cl}(A)\)
for \(A\subseteq F\). The map
\[
 \mathcal P(F)\longrightarrow[\varnothing,s(F)]\subseteq\Sigma(M(L)),
 \qquad A\longmapsto s(A)
\]
is a Boolean sublattice embedding, with inverse on its image
\(C\mapsto C\cap F\). This proves \cite[Proposition~5.1]{IS_EarlierAI} in full, including the
operation-preservation clauses beyond the support identity alone.

Indeed, \(s(A)\cap F=A\): extensivity includes every member of
\(A\), whereas a member of \(F\setminus A\) lies in \(N(A)\)
and cannot also lie in \(s(A)\) without being orthogonal to itself.
This proves injectivity and gives the stated inverse. Closure of
unions computes ambient joins, so
\[
 s(A)\vee s(B)=s(A\cup B).
\]
For meets, put \(D=A\setminus B\). Since \(B\perp D\), closedness
of \(N(D)\) gives \(s(B)\subseteq N(D)\). Apply
Theorem~\ref{finite-flags:support-identity} to the finite subflag
\(A\) and its subset \(D\):
\[
 s(A)\cap s(B)\subseteq s(A)\cap N(D)=s(A\cap B).
\]
The reverse inclusion follows from monotonicity. Thus this is a
sublattice for the actual ambient meet and join.

The polar identity \(N^3=N\) and the theorem applied to \(F\) give
\[
 s(F)\cap s(A)^\perp
 =s(F)\cap N(A)
 =s(F\setminus A).
\]
The bottom is \(s(\varnothing)=\varnothing\), and the relative top
is \(s(F)\). These formulas preserve all Boolean operations, including
the one-element Boolean algebra when \(F\) is empty. They do not
assert that the entire interval \([\varnothing,s(F)]\) is Boolean.
Counterexample~\ref{finite-flags:countable-failure} gives precisely
the possible failure of this relative-complement formula for infinite
figures, since \(N(s(A))=N(A)\).

\section{Two small interval magazines}
\label{finite-flags:small-examples}

We now work out a three-point example and the adjacent branching example, retaining the distinction between a support and an ordinary
refinement shadow.

\begin{proposition}[Three points and two branches]
\label{finite-flags:three-point-and-branch}
For the three-element chain \(L=\{a<b<c\}\), set
\[
 H=\{P_a,I_{ab},P_b,I_{bc},P_c\},\qquad
 K=\{I_{ab},P_b,I_{bc}\},\qquad R=\{P_a,P_c\}.
\]
Then \(M(L)=H\amalg\{I_{ac}\}\). Its complete list of closed
supports is
\begin{equation}
 C(A)=
 \begin{cases}
 A\cup\{I_{ac}\},&K\subseteq A,\\
 A,&K\nsubseteq A,
 \end{cases}
 \qquad A\subseteq H.
 \label{finite-flags:three-point-closures}
\end{equation}
Thus there are exactly \(32\) supports. The map \(A\mapsto C(A)\)
is an isomorphism of complete Boolean algebras from \(\mathcal P(H)\)
to the support lattice, and
\(\operatorname{cl}\{I_{ac}\}=C(K)\).
The four figures containing all three point symbols, their supports,
and their incidence components are
\[
\begin{array}{c|c|l}
\text{selected intervals}&\text{support}&\text{components}\\\hline
\varnothing&\{P_a,P_b,P_c\}&\text{three points}\\
 I_{ab}&\{P_a,P_b,P_c,I_{ab}\}&\text{one edge and one point}\\
 I_{bc}&\{P_a,P_b,P_c,I_{bc}\}&\text{one point and one edge}\\
 I_{ab},I_{bc}&M(L)&\text{one two-edge chain}.
\end{array}
\]

For the different three-element poset \(L'=\{a,c<b\}\), with
\(a,c\) incomparable, let
\[
 E'=\{P_a,P_b,P_c,I_{ab},I_{cb}\},\qquad
 F=\{P_a,P_b,I_{ab}\}.
\]
Then
\begin{equation}
 N(P_a)=\{P_b,I_{ab}\},\qquad
 \operatorname{cl}\{P_a\}=\{P_a\},\qquad
 N(F)=\varnothing,\qquad\operatorname{cl}(F)=E'.
 \label{finite-flags:branch-calculation}
\end{equation}
The ordinary refinement shadow of \(I_{ab}\) is exactly \(F\),
so its figure support strictly contains that shadow.
\end{proposition}
\sourcecredit{ Grothendieck's related cancelled singleton calculation is \citet[cote~156-8, scans~103]{GrothCote156-8}.}

\Needspace{10\baselineskip}
\begin{proof}\label{proof:finite-flags:three-point-and-branch}
\leavevmode\par
\paragraph{The entire graph on the chain.}
The five members of \(H\) are pairwise orthogonal. The only
neighbors of \(I_{ac}\) are \(P_a,P_c\): it overlaps the interior
point and both short intervals. The endpoint inequalities defining
\(M(L)\) prove each of these statements, and the six listed symbols
exhaust \(M(L)\).
For \(A\subseteq H\), its polar therefore has trace \(H\setminus A\)
on \(H\), and contains \(I_{ac}\) exactly when \(A\subseteq R\).
A second polar has trace exactly \(A\). It contains \(I_{ac}\)
exactly when all the members of \(K\) are in \(A\). Indeed,
\(H\setminus A\subseteq R\) is necessary and sufficient for
orthogonality to that trace; when it holds, \(K\subseteq A\), so
\(I_{ac}\) itself is absent from the first polar and creates no
self-orthogonality obstruction. This proves
\(\operatorname{cl}(A)=C(A)\).

Also \(N(I_{ac})=R\), whose polar is \(K\cup\{I_{ac}\}\).
Thus \(\operatorname{cl}\{I_{ac}\}=C(K)\). If a closed support
\(S\) contains \(I_{ac}\), it contains \(C(K)\), and hence is
\(C(S\cap H)\) by the already proved formula. If it omits
\(I_{ac}\), then \(S\subseteq H\) and the same assertion follows
from closedness. Consequently every support occurs exactly once
in \eqref{finite-flags:three-point-closures}. Its trace on \(H\)
is the unique inverse, and the complete Boolean operations follow
also from the preceding finite-flag theorem. We have proved the
exhaustive count \(2^5=32\), not just produced thirty-two candidates.

\paragraph{Figures and incidence components.}
A figure containing \(P_b\) cannot contain \(I_{ac}\), since these
symbols are nonorthogonal. Each short interval can be selected or
omitted independently once all its endpoints are present. This gives
exactly the four stated figures. Formula
\eqref{finite-flags:three-point-closures} gives their four supports.
The incidence graph is the selected part of
\[
 P_a\,--\,I_{ab}\,--\,P_b\,--\,I_{bc}\,--\,P_c,
\]
where an edge means endpoint incidence. Selecting neither, either,
or both interval vertices gives exactly the listed components.

\paragraph{The complete branching calculation.}
For \(L'\), the five neighborhoods are
\[
\begin{array}{c|l}
 X&N(X)\\\hline
 P_a&\{P_b,I_{ab}\}\\
 P_b&\{P_a,P_c,I_{ab},I_{cb}\}\\
 P_c&\{P_b,I_{cb}\}\\
 I_{ab}&\{P_a,P_b\}\\
 I_{cb}&\{P_c,P_b\}.
\end{array}
\]
Every entry follows by testing the two stated comparisons and the
endpoint rules; there is no further interval symbol. In particular
\(N(P_b)\cap N(I_{ab})=\{P_a\}\), giving the singleton closure.
Intersecting \(N(P_a),N(P_b),N(I_{ab})\) gives the empty set,
so the polar of \(F\) is empty and its closure is all of \(E'\).
Finally, a point refines \(I_{ab}\) just when it lies between
\(a,b\); these are only \(a,b\). A refining interval has both
endpoints between them, so it is only \(I_{ab}\). The ordinary
shadow is therefore \(F\), as asserted.
\end{proof}

\paragraph{The cancelled primary computation.}
The primary sheet draws the branching order and writes an incomplete
singleton cosupport before giving the figure computation
\cite[cote~156-8, scan~103 (his p.~94, archive sheet 103)]{GrothCote156-8}.
The margin marks that discussion as cancelled. Its former singleton
cosupport lists only \(P_b\); the interval \(I_{ab}\) is also a
neighbor, as \eqref{finite-flags:branch-calculation} shows. Restoring
that test restores the closed singleton. The figure computation,
which has empty polar and full support, remains correct and still
separates support from the ordinary shadow.

\subsection{A retained cut in an open shadow}

Grothendieck's unmarked residual interval store retains formal rays
and a whole-region object even when their point interiors are empty
\cite[cote~156-9, scans~25--26]{GrothCote156-9}. Its residual point
order and endpoint-marker rules are given on the next two pages
\cite[cote~156-9, scans~27--28]{GrothCote156-9}.
The following example separates that construction from a raw union of internal-refinement shadows.

For a selected prefigure \(\Phi\), its raw open shadow is
\[
 U(\Phi)=\bigcup_{X\in\Phi}\{Z:Z\rho X\}.
\]
A point stratum \(P_t\) contributes the residual order \(\{t\}\),
and an interval stratum \(I_{uv}\) contributes \(\{t:u<t<v\}\).
These residuals are summed in the positional order of \(\Phi\).
An outer endpoint is marked only when the actual origin or extremity
of \(\Phi\) is retained as a point stratum. A newly acquired extremum
of the residual order does not create a mark.

For an unmarked order \(J\), the residual store has point symbols
\(p_j\), finite-interval symbols \(J_{u,v}\) for \(u<v\),
both formal rays \(J_{<j},J_{>j}\) for every \(j\in J\),
and a distinct whole-region symbol \([J]\). These symbols are not
identified merely because their underlying point subsets coincide.

\begin{example}[Three raw objects and four residual-store objects]
\label{raw-cut:residual-store}
Let \(L=\{a<b<c\}\), and use its interval magazine from
Proposition~\ref{finite-flags:three-point-and-branch}. For
\(\Phi=\{I_{ab},P_b,I_{bc}\}\), we have
\[
 U(\Phi)=\{I_{ab},P_b,I_{bc}\},\qquad J=\{b\},
 \qquad \Omega_0=\Omega_1=\varnothing.
\]
The unmarked residual store on \(J\) has exactly four objects,
\[
                  p_b,\quad J_{<b},\quad J_{>b},\quad[J].
\]
It therefore cannot recover the three-object raw shadow. In the
original six-object interval magazine, the exact polar completion is
\[
 \operatorname{cl}U(\Phi)=\{I_{ab},P_b,I_{bc},I_{ac}\}.
\]
\end{example}
\sourcecredit{Grothendieck supplies the formal residual rays, whole symbol and endpoint rules, \citet[cote~156-9, scans~25--28]{GrothCote156-9}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:raw-cut:residual-store}
Only \(P_b\) internally refines the point \(P_b\). An interval
internally refining \(I_{uv}\) has endpoints between \(u,v\),
and an internally refining point lies strictly between them.
There is no point between \(a,b\) or between \(b,c\), and
there is no smaller interval in either adjacent pair. Thus each of
the three selected strata has only itself in its internal shadow.
Their residual point orders are, respectively,
\(\varnothing,\{b\},\varnothing\), giving \(J=\{b\}\).
The actual outer endpoints are \(a,c\), neither selected as a point,
so both marks are absent.

The singleton order has one point, no strict comparable pair, two
formal rays and one whole-region symbol. This gives exactly four
distinct objects. The first three correspond to \(P_b,I_{ab},I_{bc}\);
the whole-region object would correspond to the missing \(I_{ac}\).
Cardinality alone rules out a bijection of the two raw stores.

Finally, the complete three-point computation
\eqref{finite-flags:three-point-closures}, applied to its set \(K\),
gives the asserted four-object polar closure. Equivalently, the common
polar of the selected three symbols is \(\{P_a,P_c\}\), whose
polar is precisely the displayed four-element set.
\end{proof}

The four formal residual symbols are also different from the ordinary
point-and-finite-interval space on the singleton poset, which has only
its point symbol. Equal cardinality after polar completion does not
by itself assert an isomorphism of orders or disjointness relations.
The example concerns the raw construction and makes no assertion about
every constructible or completed-store interpretation of the manuscript.

\section{A countable figure for which the identity fails}

The following counterexample is also \cite[Counterexample~5.2]{AteliersSetAtlases2026}.

\begin{counterexample}[The two sides of a rational cut]
\label{finite-flags:countable-failure}
Let \(L=\mathbb Q\amalg\{a,b\}\). Retain the usual rational order,
and define exactly the additional strict comparisons
\[
 a<q\iff q\geq0,\qquad q<b\iff q<0
 \qquad(q\in\mathbb Q).
\]
There are no other comparisons involving \(a,b\).
Then
\[
 F=\{P_q:q\in\mathbb Q\}
\]
is a countable figure of the full interval atlas and fails
\eqref{finite-flags:supp1}. More precisely, with
\(A=\{P_q:q<0\}\) and \(B=F\setminus A\),
\[
 P_b\in\operatorname{cl}(F)\cap N(A),
 \qquad P_b\notin\operatorname{cl}(B).
\]
\end{counterexample}
\sourcecredit{Grothendieck supplies the support definitions and questions, \citet[cote~156-9, scans~21--23]{GrothCote156-9}; the full assertion is \cite[Counterexample~5.2]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:finite-flags:countable-failure}
\leavevmode\par
\paragraph{The order and the admitted figure.}
The stated relation is transitive. The rational successors of \(a\)
form an upper set, and the rational predecessors of \(b\) form a
lower set. A mixed chain \(a<q<b\) would require both \(q\geq0\)
and \(q<0\), and hence cannot occur. There are no arrows into \(a\)
or out of \(b\), so no other transitivity or antisymmetry issue arises.
Thus \(L\) is the stated poset, with \(a,b\) incomparable.

The point symbols \(P_q\) form a countable positional chain.
Each has singleton incidence past, so \(F\) is incidence closed.
It is therefore an actual figure of the full atlas. It is not a
figure of the finite atlas.

\paragraph{The polar of the entire figure is empty.}
Every possible symbol fails to be orthogonal to some member of \(F\):
\begin{itemize}
\item A rational point \(P_q\) fails against itself.
\item The point \(P_a\) fails against \(P_{-1}\), and \(P_b\)
  fails against \(P_0\).
\item A rational-endpoint interval \(I_{qr}\), with \(q<r\), fails
  against \(P_{(q+r)/2}\).
\item An interval \(I_{a q}\), necessarily with \(q\geq0\), fails
  against \(P_{-1}\): neither \(-1\leq a\) nor \(q\leq-1\) holds.
\item An interval \(I_{q b}\), necessarily with \(q<0\), fails
  against \(P_0\): neither \(0\leq q\) nor \(b\leq0\) holds.
\end{itemize}
These are all interval types. There is no interval with endpoints
\(a,b\), no interval ending at \(a\), and none starting at \(b\).
Consequently
\[
 N(F)=\varnothing,\qquad\operatorname{cl}(F)=M(L).
\]

\paragraph{The missing relative complement.}
Every negative rational is below \(b\), so \(P_b\in N(A)\).
It follows that \(P_b\in\operatorname{cl}(F)\cap N(A)\).
Every nonnegative rational, including zero, is above \(a\), so
\(P_a\in N(B)\). But \(P_a\not\perp P_b\), since \(a,b\) are
incomparable. Thus \(P_b\notin N(N(B))=\operatorname{cl}(B)\),
which is the asserted failure.
\end{proof}

\paragraph{The nonnegative-half witness.} \label{finite-flags:original-cut-witness} A second witness uses \(P_a\) and the nonnegative half of the same figure. Put
\[
 A_+=\{P_q:q\geq0\}=B,\qquad
 B_-=\{P_q:q<0\}=A.
\]
The identity map retains the carrier, its order, every symbol and
every polar. The preceding calculation gives
\(\operatorname{cl}(F)=M(L)\). Since \(a<q\) for every
nonnegative rational, \(P_a\in N(A_+)\); since \(q<b\) for
every negative rational, \(P_b\in N(B_-)\). As
\(P_a\not\perp P_b\), it follows that
\[
 P_a\in\operatorname{cl}(F)\cap N(A_+),\qquad
 P_a\notin N^2(B_-)=\operatorname{cl}(F\setminus A_+).
\]
This is the original witness with its exact subset choice, obtained
in the same ambient interval model. The primary support-question attribution above
is unchanged.

The finite theorem applies to every finite prefigure in this same
\(M(L)\), while its countable figure \(F\) fails the identity.
The finite proof used first and last indices and the consecutive
members adjacent to them. The rational cut has no last negative
rational. Its infinite quantifiers are therefore not supplied by that
finite endpoint argument.

\section{The primary finite-flag calculation and the proof comparison}
\label{finite-flags:source-comparison}

Grothendieck's text studies a finite alternating flag, formed from
points and the intervals between consecutive points, inside an
interval with specified endpoints. It then considers constructible
supports of subflags and their Boolean operations
\cite[cote~156-9, scans~21--23]{GrothCote156-9}.
The proof below gives the global comparison directly:
every occurrence of \(N\) quantifies over all of \(M(L)\), including
symbols outside the given finite chain.

Their prior knowledge of the interval magazine
and general polar calculus is disclosed. The polar/dual-prefigure formula of page~20 and the neighbouring pair-cover criterion are not used in the argument above. The countable witness is supplied in its source statement.
The positive result is symbolic for arbitrary ambient orders; the
negative proof examines every symbol type in its countable order.

\begin{correction}[A withdrawn singleton calculation in the branching interval example]
\label{corr:a-withdrawn-singleton-calculation-in-the-branching-interval-example}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-8, scan~103 (his p.~94), the explicitly cancelled branching-example calculation \cite[cote~156-8, scan~103]{GrothCote156-8}.
}

\findingfield{What the source states}{
Grothendieck's cote~156-8, scan~103, his p.~94,
archive sheet~103 and printed PDF archive sheet~102, draws the order
\(a<b\), \(c<b\) with \(a,c\) incomparable
\cite[cote~156-8, scan~103]{GrothCote156-8}.
The margin marks the discussion as cancelled. The former singleton
calculation gives only \(\{P_b\}\) for the internal cosupport of
\(P_a\), and consequently a nonsingleton double polar. We record
this as a withdrawn calculation, not as an endorsed primary theorem.
}

\findingfield{Kind}{
Withdrawn/cancelled incomplete computation: omitted interval polar test; not an endorsed false primary theorem.
}

\findingfield{Evidence}{
In the entire five-symbol interval magazine, the actual neighborhoods
needed for the test are
\[
\begin{aligned}
 N(P_a)&=\{P_b,I_{ab}\},\\
 N(P_b)&=\{P_a,P_c,I_{ab},I_{cb}\},\\
 N(I_{ab})&=\{P_a,P_b\}.
\end{aligned}
\]
Thus \(I_{ab}\) is the missing polar test and
\[
 N^2(P_a)=N(P_b)\cap N(I_{ab})=\{P_a\}.
\]
For the actual elementary figure \(F=\{P_a,P_b,I_{ab}\}\), however,
the intersection of its three displayed neighborhoods is empty.
Hence \(N(F)=\varnothing\) and \(N^2(F)=M(L)\), with all five
symbols. Its ordinary refinement shadow has only the three members
of \(F\). The source's separate figure-support observation therefore
survives exactly. The entire graph, all singleton tests and the
shadow comparison are proved in
Proposition~\ref{finite-flags:three-point-and-branch}.
}

\findingfield{Repair}{
Including the interval test repairs the singleton calculation. It
also explains why the failed support-versus-shadow equality does not
refute singleton closedness. On page~103 the cancelled marker, the incomplete polar and the surviving figure calculation are visible. The finite graph is checked by the explicit
five-neighborhood proof, without a program. The example and the
observation of cancellation come from the draft.
}

\findingfield{Earlier notice}{
The author cancelled the calculation on the manuscript page. That documentary withdrawal is preserved; the calculation is not reinstated as an endorsed claim.
}

\end{correction}
\sourcecredit{\citet[cote~156-8, scan~103]{GrothCote156-8}.}

\endgroup
\space
\chapter{The ten-element reconstruction}
\label{chap:ten-element}

\begingroup
\section*{Abstract}
A Boolean cube with two additional elements gives a ten-element
ortholattice that fails the orthomodular law. We establish every meet
and join, the full orthocomplement, all fourteen covers and the exact
failure witness. This gives the complete explicit reconstruction, not only its negative conclusion.

The raised mark at the powerset symbol in the manuscript is treated conditionally.

\noindent\textit{Methods: Boolean blocks, universal properties of
lattice bounds, explicit covers and typed comparison of set formulas.}

The example is on scan~113 of cote~156-9, his p.~107, archive sheet~112
\cite[cote~156-9, scan~113]{GrothCote156-9}. The assertion is also \cite[Proposition~5.11]{AteliersSetAtlases2026}.

\section{All ten elements and all lattice operations}

\Needspace{10\baselineskip}
\begin{counterexample}[The complete ten-element ortholattice]
\label{ten-element:complete}
Let $I=\{i,i',j,k\}$ and define
\begin{equation}
 \mathcal T=
 \{E\subseteq I:i\in E\Longleftrightarrow i'\in E\}
 \cup\bigl\{\{i\},\{i',j,k\}\bigr\}.
 \label{ten-element:family}
\end{equation}
With inclusion as its order and $E\mapsto I\setminus E$ as its
orthocomplement, this is a ten-element ortholattice. Its element
names and complements are exactly
\[
\begin{array}{c|c|c}
\text{label}&\text{subset of }I&\text{complementary label}\\ \hline
0&\varnothing&1\\
a'&\{i\}&A'\\
a&\{i,i'\}&A\\
b&\{j\}&B\\
c&\{k\}&C\\
A&\{j,k\}&a\\
A'&\{i',j,k\}&a'\\
B&\{i,i',k\}&b\\
C&\{i,i',j\}&c\\
1&I&0
\end{array}
\]
All and only its covers are
\begin{equation}
 \begin{gathered}
 0\prec a'\prec a,\qquad 0\prec b,c,\\
 a\prec B,C,\qquad b\prec A,C,\qquad c\prec A,B,\\
 A\prec A'\prec1,\qquad B,C\prec1.
 \end{gathered}
 \label{ten-element:covers}
\end{equation}
There are fourteen individual cover relations. In particular $c$ is
not below $C$ at all. The lattice is not orthomodular: $a'<a$ and
\[
 a\wedge(a')^\perp=0,\qquad
 a'\vee\bigl(a\wedge(a')^\perp\bigr)=a'\ne a.
\]
These assertions use the ordinary powerset in
\eqref{ten-element:family}; the different scopes of a literal
three-subset reading are distinguished below.
\end{counterexample}
\sourcecredit{Grothendieck supplies the ten-element construction, \citet[cote~156-9, scans~113]{GrothCote156-9}; the full assertion is \cite[Proposition~5.11]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:ten-element:complete}
\leavevmode\par
\paragraph{The eight-element Boolean part.}
Put $U=\{i,i'\}$, $J=\{j\}$, $K=\{k\}$, and let
$\mathcal B$ be the family of unions of the three disjoint blocks
$U,J,K$. This is an eight-element Boolean lattice, and its members
are exactly the subsets satisfying the equivalence in
\eqref{ten-element:family}. Write
\[
 u=\{i\}=a',\qquad v=I\setminus u=\{i',j,k\}=A'.
\]
Neither belongs to $\mathcal B$, so $\mathcal T$ has exactly ten
distinct elements. The named old elements are
\[
 a=U,\quad b=J,\quad c=K,\quad
 A=J\cup K,\quad B=U\cup K,\quad C=U\cup J.
\]
The least and greatest elements are $0=\varnothing$ and $1=I$.

\paragraph{Every newly introduced meet and join.}
For $X,Y\in\mathcal B$, the powerset intersection and union still
belong to $\mathcal B$. They remain the meet and join in $\mathcal T$,
since they have the required universal properties even among all
subsets of $I$. For an old element $X\in\mathcal B$, the operations
with $u$ are
\begin{equation}
 \begin{aligned}
 u\wedge X&=
 \begin{cases}u&U\subseteq X,\\0&U\nsubseteq X,\end{cases}\\
 u\vee X&=
 \begin{cases}
 X&U\subseteq X,\\
 u&X=0,\\
 U\cup X&0\ne X\subseteq A.
 \end{cases}
 \end{aligned}
 \label{ten-element:inserted-operations}
\end{equation}
The cases partition $\mathcal B$. The only subsets of $u$ are $0,u$,
and $u\subseteq X$ for an old $X$ exactly when $U\subseteq X$;
this proves the meet formula. In the last join case an old upper
bound containing $i$ must contain all of $U$, and must contain $X$.
The added element $u$ misses the nonempty $X\subseteq A$, and $v$
misses $i$, so neither can be a smaller upper bound. Thus $U\cup X$
is the least upper bound. The other join cases follow from inclusion.

Set complement, denoted temporarily by $\kappa$, preserves
$\mathcal B$ and exchanges $u,v$. It is an order-reversing involution
of the entire ordered set $\mathcal T$. The already proved bounds
with $u$ therefore give all bounds with $v$:
\begin{equation}
 v\wedge X=\kappa\bigl(u\vee\kappa(X)\bigr),\qquad
 v\vee X=\kappa\bigl(u\wedge\kappa(X)\bigr)
 \quad(X\in\mathcal B).
 \label{ten-element:dual-operations}
\end{equation}
These are universal-property statements: an order-reversing bijection
sends least upper bounds to greatest lower bounds and conversely.
Thus no existence of a meet or join has been assumed in deriving them.
Finally $u\wedge v=0$ and $u\vee v=1$, since their powerset
intersection is empty and their union is $I$. Equal-element pairs
are immediate. This handles every pair of $\mathcal T$ and proves
that it is a bounded lattice. It is also complete: every family has
the same join or meet as its finite set of distinct members, with
empty join $0$ and empty meet $1$.

For every $X\in\mathcal T$, its set complement belongs to
$\mathcal T$, its meet with that complement is $0$, and its join
with it is $1$. Hence $\kappa$ is an orthocomplement. Its five pairs
are precisely the pairs in the displayed table. Notice that
$\mathcal T$ is not closed under ordinary set intersection in general;
the order-theoretic meet must be used when the intersection is absent.

\paragraph{The full cover relation.}
In the Boolean part the covers are those of the three-atom Boolean
cube. The new $u$ has strict lower set $\{0\}$ and strict upper set
$\{a,B,C,1\}$, whose least member is $a$. It splits the old cover
$0\prec a$ into $0\prec u\prec a$ and introduces no other cover.
Dually, the new $v$ has strict lower set $\{0,b,c,A\}$, whose greatest
member is $A$, and strict upper set $\{1\}$. It splits the old cover
$A\prec1$ into $A\prec v\prec1$. The new elements are incomparable.
Every other old cover remains a cover, and every remaining comparable
pair has an intermediate element from these lists. This proves
exactly \eqref{ten-element:covers}: the old twelve covers are modified
by two subdivisions, giving fourteen.

The label $c$ represents $\{k\}$, while $C$ represents
$\{i,i',j\}$. Therefore $c\nsubseteq C$, so an edge $c\to C$ cannot
be part of the order or its Hasse diagram. The complement table gives
the same obstruction: a nonzero element cannot lie below its own
orthocomplement in an ortholattice.

\paragraph{The orthomodular-law failure.}
The inclusion $u=a'<a=U$ is strict. The powerset intersection
$U\cap v$ is $\{i'\}$, which does not belong to $\mathcal T$.
There is no nonempty allowed subset of it: $\{i'\}$ is neither an
old block union nor either added element. Consequently the lattice
meet $a\wedge A'$ is $0$, and
\[
 a'\vee\bigl(a\wedge(a')^\perp\bigr)=a'\vee0=a'\ne a.
\]
This is the asserted failure of orthomodularity in a fully verified
ortholattice. Treating the missing singleton $\{i'\}$ as the meet
would change the stated model.
\end{proof}

\section{The manuscript page}
\label{ten-element:source-comparison}

The original drawing contains overwritten construction strokes and unmarked crossings; they are not read as additional covers.

\paragraph{The raised mark and the scope of the powerset guard.}
The original formula has a raised, 3-like mark after the powerset symbol. Its semantic
role is not resolved by the lattice calculation. The ordinary
powerset reading with the paired-letter predicate gives
\eqref{ten-element:family}. If instead $\mathcal P^3(I)$ means
three-element subsets and its membership guard applies to all four
disjuncts, the family consists only of
\[
 \{i,i',j\},\qquad \{i,i',k\},\qquad \{i',j,k\}.
\]
The first two sets contain $i,i'$; a three-set cannot exclude both
because only $j,k$ remain; $\{i\}$ fails the guard; the last exception
supplies the third set. They are three incomparable sets, with
neither a bottom nor a top. This is the literal guarded reading.

A different syntactic change would restrict only the Boolean-part
family in \eqref{ten-element:family} to three-subsets and then adjoin
both exceptional sets outside that restriction. It gives the same
three sets together with $\{i\}$, hence four sets. That family also
has no bottom or top and is not complement-closed. It is not the
original all-disjunct guard, so the three-set and four-set conclusions
must not be conflated. Neither literal three-subset construction is
the ten-element ortholattice proved here.

\endgroup
\space
\chapter{Faithful refinement and regular-open supports}
\label{chap:regular-open-supports}

\begingroup
\section*{Abstract}
We identify the supports of a faithful refinement preorder with the
regular open subsets of its lower Alexandrov topology. The
identification is literal equality of subsets, and it preserves all
complete Boolean operations. No separation, antisymmetry, finiteness
or choice assumption is needed. We then prove the full family
consequences: arbitrary joins, relative complements and arbitrary
nonempty meets. Zero supports are allowed except when injectivity
is asserted, and the empty meet is distinguished in the full support
lattice and in the interval determined by the family.

\noindent\textit{Methods: common lower bounds, polar closure,
Alexandrov neighborhoods and complete Boolean operations.}

The intrinsic faithfulness relation is displayed in the primary
manuscript \cite[cote~156-8, scans~39--40, especially p.~40, formula
\textup{(*)}]{GrothCote156-8}. Its support-theorem
operation targets appear separately in
\cite[cote~156-7, scan~94, clauses \textup{(a)}--\textup{(c)}]{GrothCote156-7}.
The faithful regular-open realization is also \cite[Proposition~5.4]{AteliersSetAtlases2026}.
The regular-open argument already printed in the subsection
``The regular-open proof on the nonisolated chain'' of
Chapter~\ref{chap:interval-supports}, formulas \textup{(BR3)}--\textup{(BR8)},
is the same method in a particular interval model. Here we retain
its arbitrary-preorder hypotheses and spell out every stated family
consequence. Neither the neighboring primary axiom equivalence nor
the support theorem without faithfulness is inferred from this result.

\section{The complete faithful statement}

Let \(M\) be a set and \(\rho\) a preorder, written \(z\rho x\)
when \(z\) internally refines \(x\). For \(A\subseteq M\), put
\[
 \mathord\downarrow_\rho A
   =\{z\in M:(\exists a\in A)\ z\rho a\}.
\]
A set \(U\) is \(\rho\)-lower when
\(\mathord\downarrow_\rho U=U\). These lower sets form a topology
\(\tau\), closed under arbitrary intersections as well as unions.
We distinguish its closure \(\overline{A}^{\,\tau}\) from the
orthogonality closure below.

Assume intrinsic faithfulness in the precise form
\begin{equation}
 x\perp y
 \quad\Longleftrightarrow\quad
 \nexists z\in M\;(z\rho x\text{ and }z\rho y).
 \label{regular-open:faithfulness}
\end{equation}
This relation is symmetric, and it is irreflexive because reflexivity
of \(\rho\) makes \(x\) a common lower bound of \(x,x\).
Thus it defines an orthoset. Write
\[
 N(A)=\{x\in M:(\forall a\in A)\ x\perp a\},\qquad
 \operatorname{cl}_{\perp}A=N^2(A),\qquad
 \Sigma(M)=\{A:N^2(A)=A\}.
\]
A regular open set is an open \(U\) satisfying
\(U=\operatorname{int}_\tau\overline U^{\,\tau}\).
The theorem applies in particular to every magazine with the
preorder and faithfulness specified in \cite[Proposition~5.4]{AteliersSetAtlases2026}; no further magazine axiom enters the proof.

\begin{theorem}[Faithful supports and every orthogonal family]
\label{regular-open:faithful}
For every set \(M\) and preorder \(\rho\) satisfying
\eqref{regular-open:faithfulness}, the identity on subsets gives
\begin{equation}
 \Sigma(M)=\operatorname{RO}(M,\tau).
 \label{regular-open:identity}
\end{equation}
This is a complete Boolean algebra, with
\begin{equation}
 \begin{aligned}
 N(U)&=\operatorname{int}_\tau(M\setminus U),\\
 \bigvee_iU_i&=\operatorname{int}_\tau
              \overline{\bigcup_iU_i}^{\,\tau},&
 \bigwedge_iU_i&=\bigcap_iU_i,\\
 0&=\varnothing,&1&=M.
 \end{aligned}
 \label{regular-open:operations}
\end{equation}
All these formulas include empty indexing families and the empty
space; antisymmetry and topological separation are not assumed.

Let \((e_i)_{i\in I}\) be any pairwise orthogonal family of
supports, allowing zero supports. Put
\(S_A=\bigvee_{i\in A}e_i\) for \(A\subseteq I\), and \(S=S_I\).
Then
\begin{align}
 S_A\cap N(S_B)&=S_{A\setminus B}
       &&(A,B\subseteq I),
 \label{regular-open:relative-complement}\\
 S_{\bigcup_{t\in T}A_t}&=\bigvee_{t\in T}S_{A_t}
       &&(T\text{ arbitrary}),
 \label{regular-open:family-joins}\\
 S_{\bigcap_{t\in T}A_t}&=\bigcap_{t\in T}S_{A_t}
       &&(T\ne\varnothing).
 \label{regular-open:family-meets}
\end{align}
Empty meets are always preserved into the interval \([0,S]\),
and are preserved into the whole \(\Sigma(M)\) exactly when \(S=M\).
If every \(e_i\ne0\), the map \(A\mapsto S_A\) is an injective
order map; it is then an embedding of complete Boolean algebras
into \([0,S]\). A zero member prevents injectivity but does not
invalidate any of the displayed family identities.
\end{theorem}
\sourcecredit{\citet[Chapter~XI, \S5, pp.~176--177, Theorem~5]{C4EventsBirkhoff}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:regular-open:faithful}
\leavevmode\par
\paragraph{The polar formula.}
Reflexivity and transitivity make
\(\mathord\downarrow_\rho x\) the least open neighborhood of \(x\).
For an arbitrary subset \(A\), put
\(O(A)=\mathord\downarrow_\rho A\). It is open and contains \(A\).
By faithfulness, \(x\in N(A)\) if and only if
\(\mathord\downarrow_\rho x\) is disjoint from \(O(A)\).
The least-neighborhood description of interior therefore yields
\begin{equation}
 N(A)=\operatorname{int}_\tau(M\setminus O(A)).
 \label{regular-open:polar-formula}
\end{equation}
In particular \(N(A)\) is open. An open lower set \(U\) satisfies
\(O(U)=U\), so applying the formula again gives
\begin{equation}
 \begin{aligned}
 N^2(A)
 &=\operatorname{int}_\tau(M\setminus N(A))\\
 &=\operatorname{int}_\tau\overline{O(A)}^{\,\tau}.
 \end{aligned}
 \label{regular-open:closure-formula}
\end{equation}
The last step uses the topological complement identity
\(M\setminus\operatorname{int}_\tau(M\setminus V)
=\overline V^{\,\tau}\).

\paragraph{The two inverse identities.}
For an open set \(V\), put
\(r(V)=\operatorname{int}_\tau\overline V^{\,\tau}\).
Openness gives
\(V\subseteq r(V)\subseteq\overline V^{\,\tau}\), hence
\(\overline{r(V)}^{\,\tau}=\overline V^{\,\tau}\) and
\(r(r(V))=r(V)\). Thus every set in
\eqref{regular-open:closure-formula} is regular open.
Conversely, if \(U\) is regular open, then \(O(U)=U\), and that
formula gives \(N^2(U)=r(U)=U\). This proves
\eqref{regular-open:identity}. Both comparison maps are the identity
on actual subsets of \(M\), and both compositions are the identity.
No quotient of the preorder has been substituted.

\paragraph{All complete operations.}
The general support construction in
Section~\ref{support-criteria:construction} gives the complete
ortholattice operations. Its orthocomplement is
\eqref{regular-open:polar-formula} with \(O(U)=U\).
Since a union of lower opens is open, its join is precisely the
regularized union in~\eqref{regular-open:operations}.
An arbitrary intersection of closed supports is closed; topologically,
it is also open because \(\tau\) is Alexandrov. If
\(U=\bigcap_iU_i\), then monotonicity gives
\[
 r(U)\subseteq\bigcap_i r(U_i)=\bigcap_iU_i=U,
\]
and openness gives the reverse inclusion. Thus the literal
intersection is regular open, as asserted. Empty union and empty
intersection give \(\varnothing\) and \(M\), respectively.

\paragraph{Distributing a fixed meet over arbitrary joins.}
If closed supports \(U,V\) have empty intersection, then \(V\)
is an open subset of \(M\setminus U\). Therefore
\begin{equation}
 U\cap V=\varnothing\quad\Longrightarrow\quad V\subseteq N(U).
 \label{regular-open:zero-meet}
\end{equation}
In the intrinsic language, a common lower bound of a point in \(U\)
and a point in \(V\) would belong to both lower sets, giving the
same conclusion.

Let \(A\) and \((B_j)_{j\in J}\) be closed supports, and put
\[
 D=\bigvee_{j\in J}(A\cap B_j),\qquad
 C=A\cap\bigvee_{j\in J}B_j,\qquad T=C\cap N(D).
\]
We have \(D\subseteq C\). For each \(j\), the set
\(T\cap B_j\) is contained in
\((A\cap B_j)\cap N(D)=\varnothing\). By
\eqref{regular-open:zero-meet}, \(T\subseteq N(B_j)\) for every
\(j\), hence \(T\subseteq N(\bigvee_jB_j)\). But also
\(T\subseteq C\subseteq\bigvee_jB_j\), so \(T=\varnothing\).
Apply~\eqref{regular-open:zero-meet} to \(C,N(D)\): it gives
\(C\subseteq N^2(D)=D\). We obtain
\begin{equation}
 A\cap\bigvee_{j\in J}B_j
       =\bigvee_{j\in J}(A\cap B_j).
 \label{regular-open:complete-distribution}
\end{equation}
This includes \(J=\varnothing\), when both sides are empty.
In particular the complete ortholattice is distributive and therefore
Boolean. The argument does not assume a separation property of \(\tau\).

There is also a direct neighborhood verification of the same step.
For open \(V\), the upper closure of \(V\) is its topological
closure, and hence
\[
 x\in r(V)\quad\Longleftrightarrow\quad
 (\forall y\rho x)(\exists z\rho y)\ z\in V.
\]
If \(R\) is regular open, this criterion gives
\(R\cap r(V)=r(R\cap V)\). One inclusion follows from
monotonicity and regularity of \(R\). For the other, if
\(x\in R\cap r(V)\), choose the indicated \(z\rho y\rho x\)
for each fixed \(y\rho x\); lower closure of \(R\) puts that
\(z\) in \(R\cap V\). This is a pointwise argument, requiring
no simultaneous choice. Taking \(V=\bigcup_jB_j\) proves
\eqref{regular-open:complete-distribution} once more.

\paragraph{Relative complements for every orthogonal family.}
Let the family \((e_i)\) be as in the statement. If \(A,B\) are
disjoint index sets, each \(e_i\), \(i\in A\), lies in every
closed polar \(N(e_j)\), \(j\in B\). Taking joins gives
\(S_A\subseteq N(S_B)\). For arbitrary \(A,B\), decompose
\[
 S_A=S_{A\cap B}\vee S_{A\setminus B}.
\]
The first term lies below \(S_B\); the second is orthogonal to
\(S_B\). Distributivity gives
\[
 \begin{aligned}
 S_A\cap N(S_B)
 &=\bigl(S_{A\cap B}\cap N(S_B)\bigr)
       \vee\bigl(S_{A\setminus B}\cap N(S_B)\bigr)\\
 &=S_{A\setminus B},
 \end{aligned}
\]
which is~\eqref{regular-open:relative-complement}. In particular it
contains the support theorem's full \(B\subseteq A\) case.
Because \(N(S_B)=N(\bigcup_{i\in B}e_i)\), the equivalent
polar-of-union notation gives exactly the same identity.

\paragraph{Arbitrary joins, nonempty meets and the empty meet.}
Associativity of complete joins immediately gives
\eqref{regular-open:family-joins}, including empty \(T\).
For a nonempty family \((A_t)_{t\in T}\), let
\[
 C=\bigcap_{t\in T}A_t,\qquad
 X=\bigcap_{t\in T}S_{A_t}.
\]
Monotonicity gives \(S_C\subseteq X\), and nonemptiness of \(T\)
gives \(X\subseteq S\). If \(i\notin C\), some \(t\) has
\(i\notin A_t\). Orthogonality then gives
\(S_{A_t}\subseteq N(e_i)\), so \(X\subseteq N(e_i)\).
It follows that
\[
 X\subseteq S\cap N(S_{I\setminus C})=S_C,
\]
where the equality is the relative-complement formula.
This proves~\eqref{regular-open:family-meets}. The argument does
not require choosing a function of witnesses \(t\): each
existential statement proves only its corresponding inclusion.

For \(T=\varnothing\), the intersection of no index subsets is
\(I\), so its image is \(S\). The empty meet of images in the
full support lattice is \(M\); equality holds exactly when \(S=M\).
Inside \([0,S]\), the empty meet is \(S\), and the equality
always holds. This is the precise empty-meet distinction.

\paragraph{The role of nonzero supports.}
If all \(e_i\ne0\) and \(S_A\subseteq S_B\), an index
\(i\in A\setminus B\) would give
\[
 0\ne e_i\subseteq S_B\cap N(S_B)=\varnothing,
\]
a contradiction. Thus \(A\subseteq B\); the converse follows
from monotonicity. The map is an order embedding. Its complement
operation in \([0,S]\) is
\(S_A\mapsto S\cap N(S_A)=S_{I\setminus A}\), and the
preceding formulas prove that this embedding preserves all complete
Boolean operations. If some \(e_i=0\), then
\(S_{\{i\}}=S_\varnothing\), so injectivity fails. None of the
join, relative-complement or nonempty-meet proofs used nonzeroness.

If the original inputs are orthogonal subsets \(U_i\), replace
them by \(e_i=N^2(U_i)\). Polar closure preserves orthogonality,
and \(S_A=N^2(\bigcup_{i\in A}U_i)\). Nonempty \(U_i\) give
nonzero \(e_i\), so this recovers the corresponding set-family
formulation as well. If \(M\) or \(I\) is empty, the same
formulas apply; for \(M=\varnothing\) the Boolean algebra has
one element. No finite-dimensional, chain, density or point-existence
condition has entered the argument.
\end{proof}

\section{Exact scope and comparison of the proofs}
\label{regular-open:source-comparison}

In the phrase ``nonempty meets'', nonemptiness concerns the indexing
family of the meet. It does not assert that the resulting support
is nonzero.
The primary support theorem's relative-complement clause is the
same formula with \(B\subseteq A\)
\cite[cote~156-7, scan~94, clause \textup{(c)}]{GrothCote156-7}.
Its additional incidence-coverage clause concerns a separate
identification with subfigure supports; Booleanity alone is not
used here to infer that identification.

The literal equality of supports with regular opens is proved
without passing to equivalence classes of the preorder. The
specialized interval proof in Chapter~\ref{chap:interval-supports}
first verifies faithfulness in its chain model and then uses the
same polar/topological calculation. The present argument requires
only the abstract preorder and faithful common-lower-bound law.
We credit this existing method, and do not count a new instance of
the earlier interval classification as another theorem.

The relative-complement and nonempty-meet consequences are proved above on their complete domains, together with a direct pointwise neighborhood proof of distributivity.

The regular-open Boolean construction is classical. Birkhoff's
revised 1948 treatment identifies double pseudocomplement with
regularization and states its Boolean-algebra theorem for a
\(T_0\) space, after a calculation beginning with an arbitrary
topological space
\cite[Chapter~XI, \S5, pp.~176--177, Theorem~5]{C4EventsBirkhoff}.
Our proof gives every operation directly for the present preorder,
without imposing a separation condition.

The faithfulness and support formulas are on cote~156-8, scans~39--40, and cote~156-7, scan~94.
The adjacent primed-axiom assertion and hierarchy are not covered by this proof. The result is the faithful specialization of \cite[Proposition~5.4]{AteliersSetAtlases2026}.

\endgroup
\space
\chapter{Supports detected by lieux}
\label{chap:lieu-supports}

\begingroup
\section*{Abstract}
When primitive internal orthogonality in a strong magazine is detected
by its lieux, every closed support is determined by its trace on those
lieux. We identify the inverse map and prove that the two maps preserve
arbitrary meets, arbitrary joins and orthocomplements. Consequently
the exact graph criteria for orthomodularity and Booleanity apply to
the lieu graph. Every orthoset occurs as such a graph, including an
empty or infinite orthoset.

\noindent\textit{Methods: open shadows, polar identities, complete
ortholattice isomorphisms and the previously proved graph criteria.}

The statement retains the strong-magazine, divisibility and
detection hypotheses. The proof does not require distinct strata to
have distinct open shadows. The primary manuscript defines lieux,
their open shadows and the detection axiom on the pages used here
\cite[cote~156-8, scans~15--16]{GrothCote156-8}. The support-lattice isomorphism below is \cite[Proposition~5.6]{AteliersSetAtlases2026}; those primary pages supply its definitions, not the theorem.

\section{The exact detection hypothesis}
\label{lieu-supports:definitions}

Let \(M\) be a strong \textup{Mag1--4} structure, with incidence
\(\leq\), ordinary refinement \(\ll\), internal refinement \(\rho\)
and symmetric irreflexive primitive internal orthogonality \(\perp_M\).
We use the least-carrier definition of \(\rho\) from
Theorem~\ref{local-equivalence:complete}. A \emph{lieu} is a
\(\ll\)-minimal element. Let \(L\subseteq M\) be the set of lieux,
with the restriction \(\perp_L\) of \(\perp_M\), and put
\begin{equation}
 U_X=\{p\in L:p\rho X\}\qquad(X\in M).
 \label{lieu-supports:shadow}
\end{equation}
Divisibility supplies a lieu internally refining every stratum, so
\(U_X\ne\varnothing\). The specified \textup{Mag L2} detection axiom is
\begin{equation}
 X\perp_M Y
 \quad\Longleftrightarrow\quad
 (\forall p\in U_X)(\forall q\in U_Y)\ p\perp_L q.
 \label{lieu-supports:detection}
\end{equation}
This is the open-shadow condition, with primitive orthogonality on
both sides. It does not replace that relation by set-theoretic
disjointness or by a condition on closed shadows.

For any orthoset \(E\), use the global polar and support lattice
\[
 \begin{aligned}
 N_E(A)&=\{x\in E:(\forall a\in A)\ x\perp_E a\},\\
 \operatorname{cl}_E(A)&=N_E^2(A),\\
 \Sigma(E)&=\{A\subseteq E:\operatorname{cl}_E(A)=A\}.
 \end{aligned}
\]
The complete ortholattice operations are those of
\eqref{support-criteria:operations}: meets are intersections,
joins are closures of unions and orthocomplement is the polar.
Empty ground sets and the resulting one-element ortholattice are
allowed. For a point \(p\), write \(N_E(p)=N_E(\{p\})\).

For arbitrary subsets define
\begin{equation}
 u(S)=\bigcup_{X\in S}U_X\quad(S\subseteq M),
 \qquad
 \widehat T=\{X\in M:U_X\subseteq T\}\quad(T\subseteq L).
 \label{lieu-supports:lift}
\end{equation}
A basis of a subset of an orthoset means an inclusion-maximal
orthogonal subset; it may be infinite. Whenever bases are extended
or their existence is used, we retain the usual axiom-of-choice
convention of Theorem~\ref{support-criteria:orthomodular}.
The trace and lift construction itself makes no such choices.

\section{Realizing arbitrary detected orthosets}

The detection data alone admit the following explicit presentation.
It retains the original carrier, orthogonality and every specified
shadow, and so supplies an exact comparison with the magazine
formulation used below.

\begin{proposition}[A realization preserving the detected data]
\label{lieu-supports:detected-realization}
Let \((M,\perp_M)\) be an orthoset, let \(L\subseteq M\) carry
the induced relation \(\perp_L\), and assign a nonempty subset
\(U_x\subseteq L\) to every \(x\in M\). Assume
\begin{equation}
 \begin{gathered}
 U_p=\{p\}\quad(p\in L),\\
 x\perp_M y\quad\Longleftrightarrow\quad
 (\forall p\in U_x)(\forall q\in U_y)\ p\perp_L q
 \quad(x,y\in M).
 \end{gathered}
 \label{lieu-supports:realization-data}
\end{equation}
Define two orders on the same set \(M\) by
\begin{equation}
 \begin{aligned}
 x\leq_{\mathrm{inc}}y&\quad\Longleftrightarrow\quad x=y,\\
 x\ll y&\quad\Longleftrightarrow\quad
 x=y\ \text{or}\ (x\in L\text{ and }x\in U_y).
 \end{aligned}
 \label{lieu-supports:realization-orders}
\end{equation}
With the original \(\perp_M\), these orders give a strong
\textup{Mag1--4} structure. Its internally refining relation is
\(\rho=\ll\), its lieux are exactly \(L\), and its open shadows
are exactly the prescribed \(U_x\). Divisibility and
\textup{Mag L2} hold.

The identity maps on \(M\) and \(L\) identify the original
orthosets with these realized orthosets, preserving every polar and
closed support. In particular the original maps
\[
 \Sigma(M)\longrightarrow\Sigma(L),\quad S\longmapsto S\cap L,
 \qquad
 \Sigma(L)\longrightarrow\Sigma(M),\quad
 T\longmapsto\widehat T=\{x:U_x\subseteq T\}
\]
are inverse complete ortholattice isomorphisms. Their preservation of
the defining operations transports orthomodularity and Booleanity
in both directions. These assertions include empty carriers and
arbitrary infinite sets. Every orthoset is obtained by taking
\(M=L\) and \(U_x=\{x\}\).
\end{proposition}
\sourcecredit{Grothendieck supplies the magazine and lieu definitions,
\citet[cote~156-8, scans~8--9 and~15--16]{GrothCote156-8}.
}

\Needspace{8\baselineskip}
\begin{proof}
\label{proof:lieu-supports:detected-realization}
\leavevmode\par
\paragraph{The two orders and the least carriers.}
Incidence is equality and hence a partial order. Ordinary refinement
is reflexive. Every proper refinement arrow has source in \(L\)
and target outside \(L\): if its target were \(p\in L\), the
singleton identity \(U_p=\{p\}\) would force equality. Thus no
two proper arrows compose and no two proper arrows are opposite.
Chains containing an equality already satisfy transitivity. This
proves transitivity and antisymmetry of \(\ll\). Incidence
implies refinement, verifying \textup{Mag1}.

For \(x\ll y\), the incidence past of \(y\) is \(\{y\}\).
Consequently the least-carrier set in
Definition~\ref{magatelier:magazine} is
\[
 C_y(x)=\{z\leq_{\mathrm{inc}}y:x\ll z\}=\{y\}.
\]
Its least element is \(c_y(x)=y\). This proves \textup{Mag2}
and the exact equality \(\rho=\ll\).

\paragraph{Orthogonality and the strong incidence axiom.}
If \(x'\rho x\), then \(U_{x'}\subseteq U_x\). For equality
this is immediate. Otherwise \(x'=p\in L\cap U_x\), so
\(U_{x'}=\{p\}\subseteq U_x\). Therefore, when
\(x\perp_M y\), \(x'\rho x\) and \(y'\rho y\), detection
first gives orthogonality of every pair in \(U_x\times U_y\),
then of every pair in \(U_{x'}\times U_{y'}\), and then
\(x'\perp_M y'\). Together with the given symmetry and
irreflexivity, this proves \textup{Mag3}. No incidence past
contains two distinct elements, so the strong \textup{Mag4}
condition holds on every incidence past.

\paragraph{The exact lieux and shadows.}
Every \(p\in L\) is refinement-minimal, by its singleton
shadow. For every \(x\notin L\), nonemptiness of \(U_x\)
supplies some \(p\in U_x\), and \(p\ll x\) is proper.
Thus precisely the elements of \(L\) are lieux. For each
\(x\in M\), the definition of \(\ll\) and \(U_p=\{p\}\)
give
\[
 \{p\in L:p\rho x\}=U_x.
\]
This verifies the prescribed shadows, divisibility and exactly the
original detection axiom. No simultaneous choice of a point in
every shadow is used. The identities on \(M\) and on \(L\)
preserve and reflect orthogonality because the two relations were
retained unchanged. For every subset they therefore preserve its
polar, double polar and closedness.

\paragraph{The complete support maps.}
For arbitrary \(S\subseteq M\) and \(T\subseteq L\), put
\(u(S)=\bigcup_{x\in S}U_x\). Singleton shadows and detection
give, respectively,
\[
 \widehat T\cap L=T,\qquad u(\widehat T)=T,\qquad
 N_M(S)=\widehat{N_L(u(S))}.
\]
Indeed, each \(p\in T\) contributes its singleton shadow to
\(u(\widehat T)\), while every contributing shadow lies in
\(T\); the polar formula is the universal pairwise condition
in \eqref{lieu-supports:realization-data}. Applying these identities
again yields
\[
 N_M(\widehat T)=\widehat{N_L(T)},\qquad
 \operatorname{cl}_M S=\widehat{\operatorname{cl}_L u(S)}.
\]
Hence a closed \(S\) is the lift of its closed trace, and a
closed \(T\) has closed lift with trace \(T\). The two maps
are therefore inverse order isomorphisms and preserve all meets
and joins, including empty ones. The first displayed polar identity
for a lift proves preservation of orthocomplements. In particular
\(\widehat L=M\) and \(\widehat\varnothing=\varnothing\),
the latter by the nonempty-shadow assumption. Preservation of
each operation transports the orthomodular and Boolean laws in
both directions.

If \(L=\varnothing\), the hypotheses force \(M=\varnothing\);
both support lattices are the one-element ortholattice, and all
formulas remain valid. Finally, for an arbitrary orthoset \(E\),
the choice \(M=L=E\), \(U_x=\{x\}\), satisfies the hypotheses
and makes both orders equality. This realizes every orthoset,
including the empty one.
\end{proof}

\section{The complete trace and lift theorem}

The following theorem is \cite[Proposition~5.6]{AteliersSetAtlases2026}, at its full scope.

\begin{theorem}[Lieu reduction and its exact range]
\label{lieu-supports:reduction}
Assume strong \textup{Mag1--4}, divisibility and
\eqref{lieu-supports:detection}. Then
\begin{equation}
 \begin{aligned}
 \Sigma(M)&\longrightarrow\Sigma(L),&S&\longmapsto S\cap L,\\
 \Sigma(L)&\longrightarrow\Sigma(M),&T&\longmapsto\widehat T
 \end{aligned}
 \label{lieu-supports:inverse-maps}
\end{equation}
are inverse complete ortholattice isomorphisms. In particular:
\begin{enumerate}
\item The support lattice \(\Sigma(M)\) is orthomodular if and only if,
for every \(A\subseteq L\) and every basis \(D\) of \(N_L(A)\),
\begin{equation}
 N_L(D)\subseteq N_L^2(A).
 \label{lieu-supports:basis-test}
\end{equation}
\item The support lattice \(\Sigma(M)\) is Boolean if and only if
\begin{equation}
 \begin{split}
 (\forall p,q\in L)\quad p\not\perp_L q\ \Longrightarrow\qquad\quad\\
 (\exists r\in L)\quad N_L(p)\cup N_L(q)\subseteq N_L(r).
 \end{split}
 \label{lieu-supports:boolean-test}
\end{equation}
\item Every orthoset occurs as the lieu graph of a structure satisfying
all these hypotheses.
\end{enumerate}
There are no finiteness or nonemptiness restrictions on \(M\), \(L\)
or the families in the asserted complete isomorphism.
\end{theorem}
\sourcecredit{Grothendieck supplies the support definitions and questions, \citet[cote~156-8, scans~15--16 and 32]{GrothCote156-8}; the full assertion is \cite[Proposition~5.6]{AteliersSetAtlases2026}.}

\Needspace{10\baselineskip}
\begin{proof}
\label{proof:lieu-supports:reduction}
\leavevmode\par
\paragraph{Singleton shadows and nonempty shadows.}
Internal refinement is reflexive. Indeed, the least carrier of a
stratum \(p\) in its own incidence past is \(p\): if
\(p\ll Z\leq p\), then incidence implies \(Z\ll p\), and
antisymmetry of ordinary refinement forces \(Z=p\).
For a lieu \(p\), a lieu \(q\) satisfying \(q\rho p\) also satisfies
\(q\ll p\), hence \(q=p\) by minimality. Therefore
\begin{equation}
 U_p=\{p\}\qquad(p\in L).
 \label{lieu-supports:singletons}
\end{equation}
Moreover detection itself already forces \(U_X\ne\varnothing\):
if \(U_X\) were empty, the right side of
\eqref{lieu-supports:detection} with \(Y=X\) would be true vacuously,
contradicting irreflexivity. This observation agrees with the margin
on the primary page~16. We retain all the hypotheses; this
deduction does not introduce a separate injectivity condition.

\paragraph{Two identities on arbitrary subsets.}
For every \(T\subseteq L\), equation~\eqref{lieu-supports:singletons}
gives
\begin{equation}
 \widehat T\cap L=T,
 \qquad u(\widehat T)=T.
 \label{lieu-supports:trace-union}
\end{equation}
For the second equality, every shadow contributing to the union is
contained in \(T\). Conversely, each \(p\in T\) belongs to
\(\widehat T\), and its singleton shadow contributes \(p\).
Both assertions include \(T=\varnothing\).

For every \(S\subseteq M\), detection gives the exact polar identity
\begin{equation}
 N_M(S)=\widehat{N_L(u(S))}.
 \label{lieu-supports:polar}
\end{equation}
Indeed, \(X\in N_M(S)\) says that \(X\perp_M Y\) for every
\(Y\in S\). By detection this is equivalent to every member of
\(U_X\) being orthogonal to every member of every \(U_Y\), which is
exactly \(U_X\subseteq N_L(u(S))\). No finite-subset reduction occurs
in this equivalence. Applying it to \(\widehat T\) yields
\begin{equation}
 N_M(\widehat T)=\widehat{N_L(T)}
 \qquad(T\subseteq L).
 \label{lieu-supports:polar-lift}
\end{equation}

\paragraph{Closure and the two inverse maps.}
Apply the polar formula twice and use
\eqref{lieu-supports:trace-union}. For every \(S\subseteq M\),
\begin{equation}
 \begin{aligned}
 \operatorname{cl}_M(S)
   &=\widehat{\operatorname{cl}_L(u(S))},\\
 \operatorname{cl}_M(S)\cap L
   &=\operatorname{cl}_L(u(S)).
 \end{aligned}
 \label{lieu-supports:closure}
\end{equation}
To see the first equality directly, the first polar is
\(\widehat{N_L(u(S))}\). Its union of open shadows is exactly
\(N_L(u(S))\), so its next polar is
\(\widehat{N_L^2(u(S))}\). The second equality is then the trace
identity in \eqref{lieu-supports:trace-union}.

If \(S\) is closed in \(M\), these formulas show that
\(T=S\cap L\) is closed in \(L\) and \(S=\widehat T\).
If \(T\) is closed in \(L\), then
\[
 \operatorname{cl}_M(\widehat T)
 =\widehat{\operatorname{cl}_L(T)}=\widehat T,
 \qquad \widehat T\cap L=T.
\]
Thus both maps in \eqref{lieu-supports:inverse-maps} are well-defined
and inverse on their whole stated domains. Their monotonicity follows
from the definitions. Nothing here asserts that an arbitrary subset
of \(M\) is determined by its trace, or that different strata must
have different shadows.

\paragraph{All complete ortholattice operations.}
For every family \((T_i)_{i\in I}\) of closed subsets of \(L\),
the subset condition defining the lift gives
\begin{equation}
 \widehat{\bigcap_{i\in I}T_i}
   =\bigcap_{i\in I}\widehat T_i.
 \label{lieu-supports:meets}
\end{equation}
The union-of-shadows identity gives
\(u(\bigcup_i\widehat T_i)=\bigcup_iT_i\). Therefore the closure
formula gives the arbitrary-join identity
\begin{equation}
 \operatorname{cl}_M\Bigl(\bigcup_{i\in I}\widehat T_i\Bigr)
 =\widehat{\operatorname{cl}_L\Bigl(\bigcup_{i\in I}T_i\Bigr)}.
 \label{lieu-supports:joins}
\end{equation}
Orthocomplements are preserved by \eqref{lieu-supports:polar-lift}.
The empty families also have their required values:
\(\widehat L=M\), whereas \(\widehat\varnothing=\varnothing\)
because every \(U_X\) is nonempty. These are precisely the top and
bottom supports. Hence the inverse maps are complete ortholattice
isomorphisms, with arbitrary meets, joins and complements all accounted
for explicitly.

If \(L=\varnothing\), nonempty \(U_X\) forces \(M=\varnothing\).
Both support lattices are then the one-element ortholattice, and
all the preceding identities hold unchanged.

\paragraph{The exact graph criteria.}
An ortholattice isomorphism preserves and reflects orthomodularity and
Booleanity, since it preserves each operation in their defining laws.
Apply Theorem~\ref{support-criteria:orthomodular} to the orthoset
\((L,\perp_L)\). Its polar form of the basis criterion is precisely
\eqref{lieu-supports:basis-test}, including arbitrary infinite bases
with the choice convention stated above. Apply
Theorem~\ref{support-criteria:boolean} to the same orthoset to obtain
exactly \eqref{lieu-supports:boolean-test}. This quantifier includes
\(p=q\); it is not restricted to distinct nonorthogonal points.
No graph finiteness assumption enters either implication.
For empty \(L\), the unique basis is empty and the pointwise condition
is vacuous, in agreement with the one-element Boolean lattice.

\paragraph{Every orthoset is realized.}
Let \((E,\perp)\) be any orthoset. Set \(M=E\), give both incidence
and ordinary refinement the equality order, and keep the prescribed
orthogonality. Every refinement has its identical source and target
as the required least carrier, so the induced \(\rho\) is equality.
Thus the order and carrier axioms hold. Heredity of orthogonality
under internal refinement has only equality substitutions. The strong
incidence-disjunction condition has no pair of distinct strata below
one stratum, so its hypothesis is never satisfied. This verifies
all strong \textup{Mag1--4} directly.

Every member of \(E\) is a lieu and internally refines itself.
Consequently divisibility holds and \(U_x=\{x\}\) for every \(x\).
Detection reduces to the defining relation on these singleton sets:
\(x\perp y\) if and only if \(\{x\}\perp\{y\}\).
If the associated full figure atlas is included, incidence closure is
automatic and its figures are exactly the orthogonal cliques.
The lieu graph is literally the prescribed orthoset. This construction
also applies to \(E=\varnothing\), with the unique empty figure, and
to arbitrary infinite \(E\).
\end{proof}

\section{Source comparison and verification scope}
\label{lieu-supports:source-comparison}

The proof above gives explicit formulas for arbitrary closure, meets and joins, and records the empty cases and the exact two graph tests. Those tests keep their provenance and proofs in Chapter~\ref{chap:support-criteria}; they are not new characterizations of orthomodular or Boolean lattices.

Grothendieck's pages define the lieux and open shadows, state the
detection condition and observe that it forces nonempty shadows
\cite[cote~156-8, scans~15--16]{GrothCote156-8}. Their local
Scholie belongs to the separate source analysis in
Chapter~\ref{chap:local-equivalence}. The present theorem uses the
explicit strong-magazine hypotheses throughout, so it does not depend
on a shortened reconstruction list being sufficient.

  Both already knew the
strong-magazine dictionary and the earlier graph criteria.  Complete proof
comparisons agreed. No finite computation is used to establish
the arbitrary-set statements.

\endgroup
\space
\chapter{The complete support-family criterion}
\label{chap:support-theorem}

\begingroup
\section*{Abstract}
We characterize exactly when a mutually orthogonal family generates
all the operations of the support theorem. The criterion tests two
arbitrary elements against the entire indexed family. We prove both
directions, arbitrary joins and nonempty meets, relative complements,
and the precise empty-meet qualification. We then prove the separate
incidence-coverage condition and derive every automatic requirement
from the older atelier axioms using the actual open-stratum subsets.
All statements include infinite families and empty figures.

\noindent\textit{Methods: polar closure, indexed orthogonal families,
least carriers and detection of disjunction by lieux.}

The older open-stratum and support formulas come from Grothendieck's
manuscript \cite[cote~156-7, scans~90--95]{GrothCote156-7}.
A part of this criterion, with its incidence qualification, is \cite[Proposition~4.1 and the paragraph after it]{AteliersSetAtlases2026}.
The clique specialization in Chapter~\ref{chap:clique-supports} and the
faithful sufficient case in Chapter~\ref{chap:regular-open-supports}
are established special cases. We prove the complete general assertion
and the older automatic clauses here.

\section{The polar and atelier domains}

An \emph{orthoset} is a set \(E\) equipped with a symmetric,
irreflexive relation \(\perp\). Empty orthosets are allowed.
For \(A\subseteq E\), write
\[
 N(A)=\{x\in E:(\forall a\in A)\ x\perp a\},\qquad
 c(A)=N^2(A),\qquad \Sigma(E)=\{A:c(A)=A\}.
\]
For two subsets, orthogonality means that every element of one is
orthogonal to every element of the other. We shall use the elementary
identities
\begin{equation}
 A\subseteq c(A),\qquad N^3(A)=N(A),\qquad
 c(A)\cap N(A)=\varnothing.
 \label{support-theorem:polar}
\end{equation}
They imply that \(c\) is a closure operator and every polar is closed.
The complete support lattice has intersection as meet and closure of
union as join. Irreflexivity gives \(N(E)=\varnothing\), so its zero
is \(\varnothing\), including when \(E\) is empty.

For the historical specialization, we keep the \emph{old whole-figure
disjunction} \(\parallel\) on nonzero strata \(M\), and its polar
\(N_\parallel\). It is not replaced by a later primitive internal
relation. We use the older carrier-atelier setting: ordinary refinement
is \(\ll\), incidence is \(\leq\), and the admitted figure \(G\) has
deployment \(\widetilde G\). Every nonzero elementary refiner has a
unique least incident carrier in its target figure. A lieu is minimal
for ordinary refinement; its shadow is therefore a singleton. Put
\begin{equation}
 \ell(G)=\{p\in\mathcal L:p\ll G\},\qquad
 P_X=\ell(X)\setminus\ell(\partial X).
 \label{support-theorem:lieu-shadow}
\end{equation}
The boundary \(\partial X\) consists of the proper incident strata of
\(X\). The ordinary carrier and relative-calculus conventions are the
established ones; no least element of an arbitrary infinite subset is
being postulated in their place.

The older point assumptions used below are
\begin{align}
 &P_X\ne\varnothing &&\text{for every }X, \tag{L1}\label{support-theorem:l1}\\
 &A\parallel B\quad\Longleftrightarrow\quad
   (\forall p\in\ell(A),q\in\ell(B))\ p\parallel q,
   &&\tag{L2}\label{support-theorem:l2}\\
 &P_X\parallel P_Y
   &&\text{for distinct compatible }X,Y. \tag{L3}\label{support-theorem:l3}
\end{align}
The elementary and figure readings of \textup{L2} are the displayed
ones in the primary source
\cite[cote~156-7, scans~20--21, \textup{At L1--L3} and the figure corollary]{GrothCote156-7}. They differ from the later point-shadow recovery
conditions named \textup{ML2--ML3}.

The actual open-stratum subset is
\begin{equation}
 U_X=\{Z\in M:Z\ll X\text{ and }Z\parallel\partial X\}.
 \label{support-theorem:old-open}
\end{equation}
This is the strong boundary-disjoint representative of physical
page~90, also written there as a double-circle shadow. It is not the
larger class of merely immediate refiners. For any admitted figure,
\begin{equation}
 \operatorname{Supp}(G)=N_\parallel^2(\widetilde G).
 \label{support-theorem:figure-support}
\end{equation}

\section{The complete theorem}

\begin{theorem}[The exact family test and incidence coverage]
\label{support-theorem:criterion}
Let \(E\) be any orthoset and let \((U_i)_{i\in I}\) be a family of
nonempty mutually orthogonal subsets. For \(A\subseteq I\), put
\[
 V_A=\bigcup_{i\in A}U_i,\qquad e_i=c(U_i),\qquad
 S_A=c(V_A),\qquad S=S_I.
\]
The map \(A\mapsto S_A\) is an injective order embedding and preserves
arbitrary joins, including the empty join. The condition
\begin{equation}
 \begin{gathered}
 z\in S,\quad w\in E,\quad
 (\forall i\in I)\,[z\perp U_i\text{ or }w\perp U_i]
 \\
 \Longrightarrow\quad z\perp w
 \end{gathered}
 \label{support-theorem:test}
\end{equation}
is equivalent to all relative-complement identities
\begin{equation}
 S_A\cap N(V_B)=S_{A\setminus B}
 \qquad(B\subseteq A\subseteq I).
 \label{support-theorem:relative}
\end{equation}
When these conditions hold, the same formula holds for arbitrary
\(A,B\subseteq I\), and
\begin{align}
 S_{\bigcup_{t\in T}A_t}&=\bigvee_{t\in T}S_{A_t}
       &&(T\text{ arbitrary}),\label{support-theorem:joins}\\
 S_{\bigcap_{t\in T}A_t}&=\bigcap_{t\in T}S_{A_t}
       &&(T\ne\varnothing).\label{support-theorem:meets}
\end{align}
The empty meet is preserved into \([0,S]\); it is preserved into all
of \(\Sigma(E)\) exactly when \(S=E\). The image is a complete Boolean
subalgebra of \([0,S]\), with relative complement
\(S_A\mapsto S\cap N(S_A)=S_{I\setminus A}\).

For the atelier specialization take \(I=\widetilde F\) for an admitted
figure and use the actual subsets \eqref{support-theorem:old-open} in
\(E=(M,\parallel)\). For every incidence-closed subfigure \(G\leq F\),
the support theorem's clause~\textup{(d)} is equivalent to the exact
additional condition
\begin{equation}
 N_\parallel(\widetilde G)
 =N_\parallel\left(\bigcup_{X\in\widetilde G}U_X\right).
 \label{support-theorem:coverage}
\end{equation}
Under the older carrier hypotheses and \textup{L1--L3}, all these
\(U_X\) are nonempty, are mutually orthogonal within any admitted
figure, and satisfy \eqref{support-theorem:coverage}.
Consequently \eqref{support-theorem:test}, imposed for each admitted
figure, is exactly the remaining condition for all four support
clauses, with the displayed empty-meet qualification retained.

Sets with the same individual polars may replace the actual \(U_X\):
all support maps, tests and coverage conditions remain unchanged.
Without the older hypotheses the three requirements must be included
explicitly. Injectivity forces nonemptiness, and the relative-complement
formula for two distinct indices forces mutual orthogonality.
These assertions hold for arbitrary infinite figures and families,
and include the empty family and empty subfigure.
\end{theorem}
\sourcecredit{Grothendieck supplies the support definitions and questions, \citet[cote~156-7, scans~20--21 and 87--95]{GrothCote156-7}; part of the assertion is \cite[Proposition~4.1]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-theorem:criterion}
\leavevmode\par
\paragraph{Polar identities and automatic operations.}
Symmetry gives \(A\subseteq N^2(A)\), while \(N\) reverses inclusion.
Applying these facts both to \(A\) and to \(N(A)\) gives \(N^3=N\).
If \(x\in c(A)\cap N(A)\), its first membership makes it orthogonal
to every member of \(N(A)\), including itself. This contradicts
irreflexivity and proves \eqref{support-theorem:polar}.

For any family of subsets,
\begin{equation}
 N\left(\bigcup_j A_j\right)=\bigcap_jN(A_j),\qquad
 c\left(\bigcup_jc(A_j)\right)=c\left(\bigcup_jA_j\right).
 \label{support-theorem:union-closure}
\end{equation}
For the second equality, the closed set on the right contains every
\(A_j\), hence every \(c(A_j)\); the other inclusion follows from
extensivity. This proves \eqref{support-theorem:joins} without any
extra test.

The nonzero supports \(e_i\) are mutually orthogonal. Indeed,
\(U_i\subseteq N(U_j)\) and closedness of the polar give
\(e_i\subseteq N(U_j)\); symmetry and closure on the other side give
\(e_i\subseteq N(e_j)\). If \(A\subseteq B\), monotonicity gives
\(S_A\subseteq S_B\). Conversely take \(i\in A\setminus B\).
A member \(u\) of the nonempty \(U_i\) lies in \(S_A\cap N(V_B)\),
whereas \(S_B\cap N(V_B)=\varnothing\). Thus \(S_A\) cannot be
contained in \(S_B\). This proves order reflection and injectivity.
Only one existential witness is used; no simultaneous choice is needed.

\paragraph{The test gives every relative complement.}
Suppose \eqref{support-theorem:test}. Orthogonality immediately gives
\[
 S_{A\setminus B}\subseteq S_A\cap N(V_B)
 \qquad(B\subseteq A).
\]
For the reverse inclusion let \(z\in S_A\cap N(V_B)\) and take any
\(w\in N(V_{A\setminus B})\). For an index in \(B\), we have
\(z\perp U_i\); for an index in \(A\setminus B\), we have
\(w\perp U_i\). If \(i\notin A\), the set \(V_A\) is orthogonal
to \(U_i\), so its closure \(S_A\) is orthogonal to \(U_i\) as well.
Thus \(z\perp U_i\) also in this third case. The three cases exhaust
\(I\), and \(z\in S_A\subseteq S\). The test gives \(z\perp w\).
As \(w\) was arbitrary, \(z\in N^2(V_{A\setminus B})\), proving
\eqref{support-theorem:relative}.

\paragraph{Relative complementation gives the test.}
Conversely suppose \eqref{support-theorem:relative}, and let \(z,w\)
satisfy the premise of \eqref{support-theorem:test}. Define
\[
 J=\{i\in I:z\perp U_i\}.
\]
Then
\[
 z\in S\cap N(V_J)=S_{I\setminus J}.
\]
For every \(i\notin J\), the premise forces \(w\perp U_i\), hence
\(w\in N(V_{I\setminus J})=N(S_{I\setminus J})\). Therefore
\(z\perp w\). The proof retains the whole domain \(w\in E\), and
has neither a distinctness restriction on \(z,w\) nor a hidden
assumption \(S=E\).

For arbitrary \(A,B\), all of \(S_A\) is orthogonal to
\(V_{B\setminus A}\). Hence its intersection with \(N(V_B)\) equals
its intersection with \(N(V_{A\cap B})\). Applying the already proved
formula to \(A\cap B\subseteq A\) proves its unrestricted version.

\paragraph{All nonempty meets and the empty meet.}
Let \(T\ne\varnothing\), set
\(A_* =\bigcap_{t\in T}A_t\), and put
\(K=\bigcap_{t\in T}S_{A_t}\). Monotonicity gives
\(S_{A_*}\subseteq K\), and nonemptiness of \(T\) gives \(K\subseteq S\).
For every \(i\notin A_*\) there is a \(t\) with \(i\notin A_t\).
Then \(S_{A_t}\subseteq N(U_i)\), so \(K\subseteq N(U_i)\).
This argument is pointwise and does not choose all the witnesses
\(t\) at once. Consequently
\[
 K\subseteq S\cap N(V_{I\setminus A_*})=S_{A_*}.
\]
This proves \eqref{support-theorem:meets}. Its resulting support may
be zero: nonemptiness refers to the indexing family.

For \(T=\varnothing\), the intersection in \(\mathcal P(I)\) is
\(I\), with image \(S\). This is the top of \([0,S]\), whereas the
top of \(\Sigma(E)\) is \(E\). Thus precisely the stated empty-meet
qualification holds. Since \(N(S_A)=N(V_A)\), the relative formula
with first index set \(I\) gives the displayed relative complement.
The order embedding now carries all complete Boolean operations from
\(\mathcal P(I)\) onto its image in \([0,S]\). No global
orthomodularity of \(\Sigma(E)\) has been asserted.

\paragraph{The exact incidence criterion.}
For any two subsets \(A,B\) of an orthoset,
\begin{equation}
 c(A)=c(B)\quad\Longleftrightarrow\quad N(A)=N(B).
 \label{support-theorem:equal-polar}
\end{equation}
Apply \(N\) to the equality of closures and use \(N^3=N\) for one
direction; apply \(N\) to the equality of polars for the other.
Clause~\textup{(d)} compares precisely
\[
 N_\parallel^2(\widetilde G)
 \quad\text{and}\quad
 N_\parallel^2\left(\bigcup_{X\in\widetilde G}U_X\right).
\]
Thus \eqref{support-theorem:equal-polar} proves both necessity and
sufficiency of \eqref{support-theorem:coverage}. No family test alone
has been used to identify these independently specified supports.

\paragraph{Carriers partition the old lieu shadows.}
For every admitted figure \(G\), its least-carrier property gives
\begin{equation}
 \ell(G)=\coprod_{X\in\widetilde G}P_X.
 \label{support-theorem:carrier-partition}
\end{equation}
Indeed let \(p\ll G\) be a lieu, and let \(X\) be its unique least
incident carrier. The lieu refines \(X\), and it cannot refine a
proper incident stratum of \(X\), since that would contradict
leastness. Thus \(p\in P_X\). Conversely membership in \(P_X\)
forces the carrier to equal \(X\). This also proves disjointness of
the displayed union. Applied to \(\partial X\), it expresses the
boundary shadow as the union of \(P_Y\) over the proper incident
\(Y<X\). The same proof applies to infinite admitted figures.

\paragraph{The actual open strata are nonempty.}
We prove the two inclusions
\begin{equation}
 P_X\subseteq U_X,\qquad
 Z\in U_X\ \Longrightarrow\ \ell(Z)\subseteq P_X.
 \label{support-theorem:open-shadows}
\end{equation}
For \(p\in P_X\) and \(q\in\ell(\partial X)\), the carrier partition
puts \(q\) in \(P_Y\) for some proper incident \(Y<X\). The strata
\(X,Y\) are compatible and distinct, so \textup{L3} gives
\(p\parallel q\). A lieu has \(\ell(p)=\{p\}\), so \textup{L2}
gives \(p\parallel\partial X\). Hence \(p\in U_X\).
By \textup{L1}, this proves nonemptiness of \(U_X\).

If \(Z\in U_X\), transitivity gives \(\ell(Z)\subseteq\ell(X)\).
Were a lieu \(p\) of \(Z\) also in \(\ell(\partial X)\), applying
\textup{L2} to \(Z\parallel\partial X\) would give
\(p\parallel p\), contrary to irreflexivity. Thus
\(\ell(Z)\subseteq P_X\), proving the other inclusion.
These arguments also show
\[
 U_X\cap\mathcal L=P_X,
 \qquad\bigcup_{Z\in U_X}\ell(Z)=P_X.
\]

\paragraph{Mutual orthogonality and coverage.}
If \(X,Y\) are distinct strata of one admitted figure, they are
compatible. For \(Z\in U_X\) and \(W\in U_Y\), their lieu shadows
lie respectively in \(P_X,P_Y\). By \textup{L3} every pair of lieux
is disjoint, and \textup{L2} gives \(Z\parallel W\). This proves
mutual orthogonality of the actual subsets, which is stronger than
mere set-theoretic disjointness.

Let \(T\in N_\parallel(\widetilde G)\). For \(X\in\widetilde G\)
and \(Z\in U_X\), we have \(\ell(Z)\subseteq\ell(X)\).
The criterion \textup{L2} therefore transports \(T\parallel X\)
to \(T\parallel Z\). This proves one inclusion in
\eqref{support-theorem:coverage}.

Conversely suppose \(T\) is disjoint from every member of each
\(U_X\), for \(X\in\widetilde G\). It is disjoint in particular
from every \(p\in P_X\), since \(P_X\subseteq U_X\). By \textup{L2}
and \(\ell(p)=\{p\}\), every lieu of \(T\) is disjoint from each
such \(p\). The carrier partition exhausts \(\ell(G)\) by these
\(P_X\). Applying \textup{L2} once more gives \(T\parallel X\) for
every \(X\in\widetilde G\). This proves the reverse inclusion.
For empty \(G\), both polars are simply \(M\). No finite cover or
point-support injectivity was used.

\paragraph{Exactly justified substitutions.}
The same argument applied to one stratum gives
\begin{equation}
 N_\parallel(U_X)=N_\parallel(P_X).
 \label{support-theorem:lieu-replacement}
\end{equation}
One inclusion follows from \(P_X\subseteq U_X\). For the other,
disjointness from every \(p\in P_X\), together with
\(\ell(Z)\subseteq P_X\) for \(Z\in U_X\), gives disjointness from
\(Z\) by \textup{L2}. Thus the lieu representative is justified by
an actual equality of polars.

More generally suppose \(N(V_i)=N(U_i)\) individually. Their closures
then agree by \eqref{support-theorem:equal-polar}. These common
closures are nonzero and mutually orthogonal. Since the empty set has
zero closure, every \(V_i\) is nonempty; since \(V_i\) lies in its
closure, the \(V_i\) are mutually orthogonal.
Taking intersections of the individual polars proves equality of the
polars of all indexed unions. Hence all \(S_A\), the test and every
coverage formula remain unchanged.

\paragraph{Necessity of the guards and degenerate cases.}
If \(U_i=\varnothing\), then the distinct index subsets
\(\varnothing\) and \(\{i\}\) both map to zero, contradicting
injectivity. If the relative formula holds for distinct \(i,j\), use
\(A=\{i,j\}\) and \(B=\{i\}\). It gives
\[
 S_{\{j\}}=S_{\{i,j\}}\cap N(U_i),
\]
so \(U_j\subseteq N(U_i)\). Thus mutual orthogonality is necessary.
The exact necessity of coverage was already proved independently.
These arguments derive the guards without presupposing them.

When \(I=\varnothing\), the map has a one-element domain and image
\(\{\varnothing\}\); the test is vacuous because \(S=\varnothing\).
The whole-lattice empty meet is preserved just when \(E=\varnothing\).
If \(E=\varnothing\), nonempty \(U_i\) force \(I=\varnothing\).
All infinite cases were covered by the same formulas. This finishes
every assertion.
\end{proof}

\section{Primary definitions and the precise source comparison}
\label{support-theorem:source-comparison}

The primary distinguishes several historical formulas. Physical
page~87 proposes
\(\operatorname{Supp}(X)\cap N_\parallel(\widetilde{\partial X})\)
as an open subset and states the additional absorption axiom
\textup{At supp1}: membership implies refinement of \(X\).
Under that named axiom it equals \eqref{support-theorem:old-open}.
Indeed absorption gives one inclusion. Conversely, if \(Y\ll X\),
then every stratum disjoint from \(X\) is disjoint from \(Y\), by
\textup{L2} and inclusion of shadows. Thus \(Y\in\operatorname{Supp}(X)\),
and boundary disjointness gives the other inclusion.

This comparison is conditional on that additional absorption axiom.
scan~89 explicitly sets the proposed support axioms aside
before the new definition on page~90. The main theorem uses that
actual boundary-disjoint definition and derives its automatic guards
from the carrier structure and \textup{L1--L3}; it does not add
\textup{At supp1} to those hypotheses
\cite[cote~156-7, scans~87--90, especially p.~89, opening sentence]{GrothCote156-7}. The distinction also explains why the strong open
stratum cannot be replaced by mere immediate refinement.

The source first introduces \(S_A\) for a finite subset on scan~93. Its next page formulates the desired support operations, and
page~95 gives the coverage argument using the earlier lieu criterion
\cite[cote~156-7, scans~90--95]{GrothCote156-7}. We credit that method.
The arbitrary-family and infinite-figure assertions here are proved directly.
Our exact empty-meet distinction also remains visible.

The proof obtains the relative formula for every \(A,B\) directly by separating the three
index regions, and derives arbitrary nonempty meets by omitted
indices.
Scans~21 and~90 have the old \textup{L2--L3} formulas and the first boundary-disjoint definition.

\endgroup
\space
\chapter{Lieu atoms and Boolean supports}
\label{chap:lieu-atoms}

\begingroup
\section*{Abstract}
A lieu generates an atomic support exactly when inclusion of its
orthogonality neighborhood in another neighborhood forces equality.
That condition allows different lieux to generate the same atom.
We distinguish it from the stronger condition that every lieu has
its singleton as support. Under open-lieu detection and divisibility,
intrinsic faithfulness is equivalent to Booleanity with distinct
lieux represented by distinct atoms. Booleanity alone does not force
this separation, even for an interval magazine with genuine interval
strata and nonempty open shadows.

\noindent\textit{Methods: polar identities, minimal supports, open-lieu
detection and the established arbitrary-poset interval criterion.}

\section{Definitions and the two questions}
\label{lieu-atoms:definitions}

For an orthoset \((M,\perp)\), write
\[
 \begin{aligned}
 N(A)&=\{Y\in M:(\forall X\in A)\ Y\perp X\},\\
 \operatorname{cl}(A)&=N^2(A),\qquad
 \Sigma(M)=\{A\subseteq M:N^2(A)=A\},\\
 N(X)&=N(\{X\}),\qquad C_X=\operatorname{cl}(\{X\}).
 \end{aligned}
\]
The support lattice is ordered by inclusion. Its bottom is
\(\varnothing\), its meets are intersections, its joins are closures
of unions and its orthocomplement is \(N\). These formulas include
empty ground sets and empty indexing families, as in
Chapter~\ref{chap:support-criteria}. An \emph{atom} is a nonzero
support with no strictly smaller nonzero support.

For the statements involving lieux, use a strong \textup{Mag1--4}
structure with incidence \(\leq\), ordinary refinement \(\ll\),
internal refinement \(\rho\) and the specified primitive internal
orthogonality. A lieu is an element minimal for \(\ll\). Let
\(L\subseteq M\) be the set of lieux and put
\[
 U_X=\{p\in L:p\rho X\}.
\]
Divisibility means \(U_X\ne\varnothing\) for every \(X\in M\).
The detection hypothesis \textup{Mag L2}, together with the forward
implication supplied by heredity, is
\begin{equation}
 X\perp Y\quad\Longleftrightarrow\quad
 (\forall p\in U_X)(\forall q\in U_Y)\ p\perp q.
 \label{lieu-atoms:detection}
\end{equation}
These are the conventions of Section~\ref{lieu-supports:definitions}
and of the primary open-lieu pages
\cite[cote~156-8, scans~15--16]{GrothCote156-8}.
In particular, minimality is for ordinary refinement, and the
orthogonality in \eqref{lieu-atoms:detection} is the primitive relation.

Intrinsic \emph{faithfulness} has the exact meaning
\begin{equation}
 X\perp Y\quad\Longleftrightarrow\quad
 \nexists Z\in M:\ Z\rho X\text{ and }Z\rho Y.
 \label{lieu-atoms:faithfulness}
\end{equation}
This is the primary common-internal-refinement condition
\cite[cote~156-8, scan~40, displayed \((*)\)]{GrothCote156-8},
used also in Theorem~\ref{regular-open:faithful}.
Point separation of lieux will mean the stronger support condition
\(C_p=\{p\}\) for every \(p\in L\).

The primary question asks whether a lieu support is minimal among
nonzero supports and proceeds to a formulation separating distinct
objects by their cosupports
\cite[cote~156-9, scan~3]{GrothCote156-9}.
The following criterion keeps atomicity and singleton support distinct.

\section{The complete atom criterion}

The next theorem is also in \cite[Theorem~1.2 and Proposition~5.6]{AteliersSetAtlases2026}.

\begin{theorem}[Atoms generated by individual objects]
\label{lieu-atoms:criterion}
Let \(M\) be any orthoset, finite or infinite, and let \(x\in M\).
The nonzero support \(C_x\) is an atom if and only if
\begin{equation}
 N(x)\subseteq N(y)\quad\Longrightarrow\quad N(x)=N(y)
 \qquad(y\in M).
 \label{lieu-atoms:atom-test}
\end{equation}
If \(x\) is a lieu in a strong magazine satisfying divisibility and
\eqref{lieu-atoms:detection}, it suffices to test \(y\in L\), while
keeping the neighborhoods \(N(x),N(y)\) in the whole \(M\).
Thus every lieu has an atomic support exactly when this restricted
condition holds for every \(x\in L\).

The stronger singleton assertion has the exact criterion
\begin{equation}
 C_x=\{x\}\quad\Longleftrightarrow\quad
 \bigl[N(x)\subseteq N(y)\Longrightarrow y=x\bigr]
 \qquad(y\in M).
 \label{lieu-atoms:singleton-test}
\end{equation}
Atomicity does not imply this singleton condition. The universal
lieu assertions are vacuous when \(M=\varnothing\); the resulting
one-element support lattice has no nonzero atoms.
\end{theorem}
\sourcecredit{Grothendieck supplies the lieu definitions and tentative atom/Booleanity questions, \citet[cote~156-9, scans~2--3]{GrothCote156-9}; the assertion is also in \cite[Theorem~1.2 and Proposition~5.6]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:lieu-atoms:criterion}
\leavevmode\par
\paragraph{Polar identities.}
Symmetry gives \(A\subseteq N^2(A)\). Antitonicity then gives
\(N^3(A)\subseteq N(A)\), and extensivity applied to \(N(A)\)
gives the reverse inclusion. Thus \(N^3=N\), and \(N^2\) is a
closure operator. Irreflexivity gives \(N(M)=\varnothing\), so the
bottom support is empty. Extensivity gives \(x\in C_x\), making
\(C_x\) nonzero. For every \(x,y\in M\),
\begin{equation}
 y\in C_x
 \quad\Longleftrightarrow\quad N(x)\subseteq N(y)
 \quad\Longleftrightarrow\quad C_y\subseteq C_x.
 \label{lieu-atoms:inclusion}
\end{equation}
The first equivalence expands membership in the polar and uses
symmetry. The second uses that a closed set contains \(y\) exactly
when it contains its closure. Taking polars also shows
\begin{equation}
 C_x=C_y\quad\Longleftrightarrow\quad N(x)=N(y).
 \label{lieu-atoms:equality}
\end{equation}

\paragraph{Minimality.}
If \(C_x\) is an atom and \(N(x)\subseteq N(y)\), then
\(\varnothing\ne C_y\subseteq C_x\). Atomicity forces equality,
and \eqref{lieu-atoms:equality} gives \(N(x)=N(y)\).
Conversely suppose \eqref{lieu-atoms:atom-test} holds and let
\(S\subseteq C_x\) be a nonzero closed support. Choose \(y\in S\).
Then \(C_y\subseteq S\subseteq C_x\), so
\eqref{lieu-atoms:inclusion} and the hypothesis give
\(N(x)=N(y)\). Hence \(C_x=C_y\subseteq S\), proving \(S=C_x\).
This proves the atom criterion on the whole carrier without a
finiteness assumption.

\paragraph{Restriction to lieux.}
For a lieu \(p\), reflexivity of \(\rho\) and minimality for
\(\ll\) give \(U_p=\{p\}\). If \(p\rho X\), heredity of
orthogonality gives
\(N(X)\subseteq N(p)\), hence \(C_p\subseteq C_X\).
Every nonzero closed support \(S\) therefore contains a lieu:
choose \(X\in S\), then \(p\in U_X\) by divisibility; one has
\(p\in C_p\subseteq C_X\subseteq S\).

Now suppose the test in \eqref{lieu-atoms:atom-test} holds only for
\(y\in L\), with \(x\) a lieu. For a nonzero closed
\(S\subseteq C_x\), choose a lieu \(p\in S\) as just described.
Then \(N(x)\subseteq N(p)\), so the restricted test gives equality.
It follows that \(C_x=C_p\subseteq S\), and \(S=C_x\).
Necessity follows from the already proved unrestricted test.
This direct argument applies under the full stated hypotheses.

Finally, the first equivalence in \eqref{lieu-atoms:inclusion} gives
\eqref{lieu-atoms:singleton-test} immediately. The two-lieu example
in the next theorem has a common atomic support for two different
lieux, and proves that the singleton conclusion is strictly stronger.
The empty case has no \(x\) to test and follows from the definitions.
\end{proof}

\section{Booleanity and the exact separation hypothesis}

The following theorem is also in \cite[\S5.3]{AteliersSetAtlases2026}.
Its general Boolean criterion and its arbitrary-poset interval
criterion retain their established proofs in
Theorems~\ref{support-criteria:boolean} and \ref{thm-forms-class}.

\begin{theorem}[Faithfulness, distinct atoms and Boolean supports]
\label{lieu-atoms:boolean}
Two distinct lieux with no orthogonality edge can have the two-element
Boolean support lattice, with both lieu supports equal to its unique
atom. Thus distinct nonorthogonal lieux alone do not force failure
of distributivity.

In any strong magazine satisfying divisibility and
\eqref{lieu-atoms:detection}, the following are equivalent:
\begin{enumerate}
\item intrinsic faithfulness \eqref{lieu-atoms:faithfulness};
\item \(\Sigma(M)\) is Boolean, and the supports \(C_p\), for
      \(p\in L\), are distinct atoms;
\item every two distinct lieux are orthogonal.
\end{enumerate}
In the additional point-separating case \(C_p=\{p\}\) for all lieux,
Booleanity alone is equivalent to condition~\textup{(3)}.
Without that hypothesis, the exact general Boolean criterion is
\begin{equation}
 x\not\perp y\quad\Longrightarrow\quad
 \exists z\in M:\ N(x)\cup N(y)\subseteq N(z).
 \label{lieu-atoms:boolean-test}
\end{equation}
It includes \(x=y\), and under the stated detection hypotheses it
may equivalently be applied to the lieu orthoset.

For every poset \(P\), the interval support lattice \(\Sigma(M(P))\)
is Boolean exactly when
\[
 P_* = \{p\in P:p\text{ is comparable with some }q\ne p\}
\]
is a chain. If \(P\) has a connected undirected comparability graph, Booleanity
is therefore equivalent to totality of \(P\), and hence to pairwise
orthogonality of its distinct lieux. This includes the singleton
case and also the empty case if that connectivity convention admits it.
The unqualified implication from Booleanity to orthogonality of
distinct lieux fails for
\begin{equation}
 P=\mathbb Q\amalg\{c\},\qquad
 c\text{ incomparable with every rational}.
 \label{lieu-atoms:dense-example}
\end{equation}
Its interval magazine has genuine interval strata, is divisible,
satisfies \textup{Mag L2}, and has a Boolean support lattice.
All equivalences above allow empty or infinite carriers.
\end{theorem}
\sourcecredit{Grothendieck supplies the lieu definitions and tentative atom/Booleanity questions, \citet[cote~156-9, scans~2--3]{GrothCote156-9}; the full assertion is \cite[\S5.3]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:lieu-atoms:boolean}
\leavevmode\par
\paragraph{Two lieux with the same atom.}
Take \(M=L=\{p,q\}\), with \(p\ne q\), equality incidence and
refinement, and empty primitive orthogonality. This is the strong
magazine realization of an orthoset in
Theorem~\ref{lieu-supports:reduction}. Its shadows are singletons,
so divisibility and detection hold. Its full figure atlas is
\(\{\varnothing,\{p\},\{q\}\}\).
For every nonempty \(A\subseteq L\), one has
\(N(A)=\varnothing\), whereas \(N(\varnothing)=L\). Therefore
\[
 \Sigma(M)=\{\varnothing,L\},\qquad C_p=C_q=L.
\]
The common support is the unique atom of this Boolean algebra.
The distinct lieux are nonorthogonal, proving the first assertion
and the strict distinction in Theorem~\ref{lieu-atoms:criterion}.

\paragraph{Common internal refiners.}
A common internal lower bound of \(X,Y\) exists exactly when
\(U_X\cap U_Y\ne\varnothing\). A member of this intersection is
itself a common internal lower bound. Conversely, if
\(Z\rho X\) and \(Z\rho Y\), choose \(p\in U_Z\) by divisibility.
Transitivity of \(\rho\) gives \(p\in U_X\cap U_Y\).

Suppose faithfulness holds and \(p,q\) are distinct lieux.
A common internal refiner \(Z\) would satisfy \(Z\ll p\) and
\(Z\ll q\); ordinary minimality would force \(Z=p=q\).
Hence no such refiner exists, and \(p\perp q\).
Conversely, if every pair of distinct lieux is orthogonal, two
subsets of \(L\) are orthogonal exactly when they are disjoint.
Detection then gives
\(X\perp Y\Longleftrightarrow U_X\cap U_Y=\varnothing\).
The preceding common-refiner equivalence proves faithfulness.
Thus conditions~(1) and~(3) are equivalent.

\paragraph{Booleanity with distinct atoms.}
Under condition~(3), the polar on \(L\) is ordinary complement:
\(N_L(T)=L\setminus T\) for every \(T\subseteq L\).
Hence \(\Sigma(L)=\mathcal P(L)\). The trace and lift isomorphism
of Theorem~\ref{lieu-supports:reduction} identifies this complete
Boolean algebra with \(\Sigma(M)\). The support \(C_p\) is the
lift of \(\{p\}\), so the lieu supports are distinct atoms.
This proves condition~(2).

Conversely suppose condition~(2) holds. Distinct atoms \(C_p,C_q\)
have meet zero. In a Boolean algebra this gives
\(C_q\subseteq N(C_p)\), since
\[
 C_q=(C_q\cap C_p)\vee(C_q\cap N(C_p)).
\]
Because \(p\in C_p\) and \(q\in C_q\), it follows that
\(p\perp q\). This proves condition~(3) and completes the three-way
equivalence. If every \(C_p=\{p\}\), these supports are automatically
distinct atoms, so Booleanity alone suffices. The exact replacement
without point separation is Theorem~\ref{support-criteria:boolean};
Theorem~\ref{lieu-supports:reduction} gives its equivalent lieu-graph
form under detection.

If \(L=\varnothing\), divisibility forces \(M=\varnothing\).
The support lattice then has one element and all three assertions
hold with their stated empty quantifiers. If there is one lieu, the
powerset trace has two elements and the same proof applies. No
finite-cardinality assumption was used in any implication.

\paragraph{The interval criterion and connectedness.}
Theorem~\ref{thm-forms-class} gives the stated criterion for every
poset \(P\): its nonisolated points must form a chain.
The lieux of \(M(P)\) are exactly the point symbols \(P_p\).
Indeed, an interval has its endpoints as proper ordinary refiners,
while a point has no proper ordinary refiner, by the explicit
interval relations in Theorem~\ref{interval-axioms:all-posets}.
Distinct point symbols are orthogonal exactly when their base
points are comparable. Thus all distinct lieux are orthogonal
exactly when \(P\) is total.

If the undirected comparability graph of \(P\) is connected and
has at least two vertices, none is isolated, so \(P_*=P\).
The criterion therefore reduces to totality. A singleton is a chain
and has Boolean interval supports. The empty poset is a chain and
has a one-element support lattice, regardless of whether a separate
convention calls the empty graph connected. This accounts for every
boundary case in the connected assertion.

\paragraph{A divisible infinite example with intervals.}
Take \(P\) as in \eqref{lieu-atoms:dense-example}. Its nonisolated
core is \(\mathbb Q\), which is a chain, so its support lattice is
Boolean by the established criterion. Its interval symbols are
exactly \(I_{a,b}\) with rational \(a<b\); in particular,
\(I_{0,1}\) is a genuine interval stratum. The strong magazine laws
hold by Theorem~\ref{interval-axioms:all-posets}. Its open shadows are
\begin{equation}
 U_{P_x}=\{P_x\},\qquad
 U_{I_{a,b}}=\{P_r:a<r<b,\ r\in\mathbb Q\}.
 \label{lieu-atoms:dense-shadows}
\end{equation}
Rational density makes every interval shadow nonempty, proving
divisibility.

To check detection on all symbol types, first consider rational
points. Their orthogonality is inequality, so it agrees with the
singleton-shadow test. A rational point \(P_r\) is orthogonal to
\(I_{a,b}\) exactly when \(r\le a\) or \(b\le r\), equivalently
when \(r\notin(a,b)\). This is precisely orthogonality to every
point in its open shadow. Two rational intervals \(I_{a,b}\) and
\(I_{d,e}\) are orthogonal exactly when
\(b\le d\) or \(e\le a\). Their open rational intervals are
disjoint under exactly that condition: otherwise
\(\max(a,d)<\min(b,e)\), and density supplies a common rational
point. Such a point is not orthogonal to itself, so the pairwise
shadow test fails exactly when primitive orthogonality fails.

Finally, \(P_c\) is orthogonal to no symbol. Its shadow is
\(\{P_c\}\), and every other shadow is nonempty and contains only
lieux nonorthogonal to \(P_c\). Thus both sides of detection are
false for every pair involving \(P_c\), including its diagonal.
These cases exhaust all symbols and prove \textup{Mag L2}.

The lieu graph is the complete graph on \(\mathbb Q\) with the
additional isolated vertex \(c\). Its closed subsets are all proper
subsets of \(\mathbb Q\), together with the whole
\(\mathbb Q\amalg\{c\}\). The map from \(\mathcal P(\mathbb Q)\)
that fixes proper subsets and sends its top to
\(\mathbb Q\amalg\{c\}\) is a complete Boolean isomorphism;
its polars correspond to complements. The trace and lift theorem
gives the same Boolean algebra on \(M(P)\).

Nevertheless, \(P_c\) and every rational \(P_q\) are distinct
nonorthogonal lieux. Since \(N(P_c)=\varnothing\), one has
\(C_{P_c}=M(P)\). Rational point supports are singleton atoms:
their traces are singleton closed sets, and no interval's open
shadow is contained in a singleton, by density. Hence the top
support of \(P_c\) is not an atom. The example fails point separation
and intrinsic faithfulness, while satisfying every claimed interval,
divisibility and detection hypothesis. It proves the exact
unqualified failure in the original statement.
\end{proof}

\section{The complete interval atom class}
\label{lieu-atoms:interval-class}

The arbitrary-poset proof of Theorem~\ref{thm-forms-class} already
establishes the exact point-support calculations used below. Together
with the ordinary-lieu identification in
Theorem~\ref{interval-axioms:all-posets} and the atom criterion above,
they give \cite[Corollary~3.2]{AteliersSetAtlases2026}. This section records that consequence at its full scope.

For every poset \(P\), the lieux of \(M(P)\) are exactly its point
symbols, and
\begin{equation}
 \begin{split}
 &\text{every lieu of }M(P)\text{ has an atomic support}\\
 &\qquad\Longleftrightarrow\quad
 P\text{ is an antichain, or }P\text{ has no isolated points}.
 \end{split}
 \label{lieu-atoms:interval-criterion}
\end{equation}
In particular, the atom assertion holds for every nonempty connected
poset, including the singleton. For the empty poset it is vacuous.
Here isolation means isolation in the undirected comparability graph;
no density, divisibility or local-finiteness assumption is imposed.

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:lieu-atoms:interval-class}
Only a point symbol refines that point symbol. Every interval has a
proper endpoint incidence, and therefore a proper ordinary refiner.
Thus the lieux are exactly the point symbols, even when an interval
has no point strictly between its endpoints. This uses minimality for
ordinary refinement rather than minimality for \(\rho\) alone.

The arbitrary-poset point calculation in the proof of
Theorem~\ref{thm-forms-class} gives
\begin{equation}
 C_{P_x}=\begin{cases}
 \{P_x\},&x\text{ is nonisolated},\\
 M(P),&x\text{ is isolated}.
 \end{cases}
 \label{lieu-atoms:interval-point-support}
\end{equation}
Its separation argument is short. If \(x<y\), then \(I_{x,y}\)
is orthogonal to \(P_x\). Every other symbol orthogonal to
\(I_{x,y}\) is also orthogonal to \(P_x\): it lies positionally
before \(P_x\) or at or beyond \(P_y\). A member of \(C_{P_x}\) must
be orthogonal to \(I_{x,y}\); if it differed from \(P_x\), it
would belong to \(N(P_x)\) as well and would have to be orthogonal
to itself. This is impossible. The case \(y<x\) reverses the order.
If \(x\) is isolated, \(P_x\) is orthogonal to no symbol, so its
polar is empty and its double polar is the whole magazine.
This proves both lines of \eqref{lieu-atoms:interval-point-support}
at the full arbitrary-poset scope.

If there are no isolated points, every lieu support is a nonzero
singleton and hence an atom. If \(P\) is a nonempty antichain, there
are no intervals and no orthogonality edges. The support lattice is
\(\{\varnothing,M(P)\}\), so every lieu has its unique atom as
support. Both conclusions hold for infinite posets as well.

Conversely, an isolated point \(z\) and a nonisolated point \(x\)
would give
\[
 \varnothing\ne\{P_x\}=C_{P_x}\subsetneq M(P)=C_{P_z}.
\]
The isolated lieu would therefore fail to have atomic support.
Thus, if all lieu supports are atomic and an isolated point exists,
every point must be isolated, which says exactly that \(P\) is an
antichain. This proves \eqref{lieu-atoms:interval-criterion}.

A connected comparability graph with at least two vertices has no
isolated point; a singleton is an antichain. For \(P=\varnothing\)
there are no lieux, so the universal atom assertion is vacuous.
These exhaust the connected and empty cases in the original statement.
\end{proof}

The proof uses the same ordinary-minimality convention and
the same isolated/nonisolated calculation.  The nonisolated singleton lemma was already printed in the earlier interval chapter.
No additional computation, source finding or new classification
claim is attached to this consequence.

\section{Source comparison and verification scope}
\label{lieu-atoms:source-comparison}

The proofs above account explicitly for all objects in the detection
test of the infinite example and for empty support lattices.
The general Boolean test and the nonisolated-core criterion keep their earlier proofs and attribution.

On the primary sheet, the possible implication from Booleanity to
faithfulness is marked as a question to verify, and the atom issue
is also posed as a question
\cite[cote~156-9, scans~2--3]{GrothCote156-9}.
The distinction between minimal nonzero support and separation of
objects is therefore recorded explicitly. No false answered primary
theorem is inferred from that tentative discussion. The source's
historical \textup{R2}/\textup{L3} shorthand does not alter the exact
connected and point-separating hypotheses proved here.

  Both witnesses were present
in the formal statement, and the earlier graph and interval
criteria were known background.  Subsequent complete
source and peer comparisons agreed. No
finite computation is used to establish the arbitrary-set claims.

\endgroup
\space
\chapter{Orthomodularity and universal support families}
\label{chap:orthomodular-supports}

\begingroup
\section*{Abstract}
We prove that orthomodularity gives every support-family operation
for arbitrary orthogonal families, and that testing just two nonzero
orthogonal elements forces orthomodularity. This identifies the
support axiom on universal spatial figures, including the finite
universal system used in the primary manuscript. We then exhibit
the exact difference for actual magazine figures: the established
eight-point graph, with equality incidence and refinement, satisfies
all strong magazine and point hypotheses and every actual-figure
support test, while its support lattice is not orthomodular.

\noindent\textit{Methods: the orthomodular law, complete joins,
nonzero principal supports and the identity-order orthoset realization.}

Grothendieck's primary support axiom and its universal finite spatial
example are stated in \cite[cote~156-9, scans~115--117]{GrothCote156-9}.
Part of this equivalence is \cite[Proposition~5.3 and Counterexample~5.1]{AteliersSetAtlases2026}. We keep the nonzero and infinite-family domains and separate the empty-meet qualification proved in
Theorem~\ref{support-theorem:criterion}.

\section{The complete lattice statement}

A complete ortholattice \(L\) has an order-reversing involution
\(x\mapsto x^\perp\), least element \(0\), greatest element \(1\),
and \(x\wedge x^\perp=0\), \(x\vee x^\perp=1\).
We allow \(0=1\). We write \(x\perp y\) when \(x\leq y^\perp\).
Orthomodularity is the law
\begin{equation}
 x\leq y\quad\Longrightarrow\quad
 y=x\vee(y\wedge x^\perp).
 \label{orthomodular-supports:om}
\end{equation}

\begin{theorem}[Universal families and the actual-figure distinction]
\label{orthomodular-supports:equivalence}
For a complete ortholattice \(L\), the following are equivalent:
\begin{enumerate}
\item \(L\) is orthomodular.
\item For every mutually orthogonal family \((e_i)_{i\in I}\) of
nonzero elements, put \(s_A=\bigvee_{i\in A}e_i\) and \(s=s_I\).
The map \(A\mapsto s_A\) is an injective order embedding preserving
arbitrary joins and nonempty meets, and
\begin{equation}
 s_A\wedge s_B^\perp=s_{A\setminus B}
 \qquad(A,B\subseteq I).
 \label{orthomodular-supports:relative}
\end{equation}
Its image is a complete Boolean subalgebra of \([0,s]\), with relative
complement \(s_A\mapsto s\wedge s_A^\perp\). The empty meet is
preserved into \([0,s]\), and into \(L\) exactly when \(s=1\).
\item The relative-complement formula holds for every two-element
orthogonal family of nonzero elements.
\end{enumerate}
The implication from the third condition to the first needs only an
ortholattice, without completeness.

For the universal spatial figures of a spatios, the family support
axiom is therefore equivalent to orthomodularity. The finite universal
figures already suffice for the converse, since they include every
nonzero orthogonal pair; the forward implication applies to every
admitted family, finite or infinite.

For actual figures of a particular magazine the axiom is strictly
weaker. There is a finite magazine satisfying strong \textup{Mag1--4},
divisibility and \textup{Mag L2}, with the full atlas of its figures,
for which every actual-figure support-family formula holds but the
complete support lattice is not orthomodular.
\end{theorem}
\sourcecredit{\citet[cote~156-9, scans~50--52]{GrothCote156-9}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:orthomodular-supports:equivalence}
\leavevmode\par
\paragraph{The elementary orthomodular identity.}
Applying \eqref{orthomodular-supports:om} to
\(y^\perp\leq x^\perp\) and taking complements gives its dual form
\[
 x\leq y\quad\Longrightarrow\quad
 x=y\wedge(x\vee y^\perp).
\]
Consequently, if \(a\perp b\), then \(a\leq b^\perp\) and
\begin{equation}
 (a\vee b)\wedge b^\perp=a.
 \label{orthomodular-supports:pair}
\end{equation}
This includes zero values. No distributivity of \(L\) is used.

\paragraph{All family operations from orthomodularity.}
Let the family be as in the second condition. For disjoint subsets
\(A,B\subseteq I\), every \(e_i\), \(i\in A\), lies below every
\(e_j^\perp\), \(j\in B\). Completeness gives
\begin{equation}
 s_A\leq\bigwedge_{j\in B}e_j^\perp=s_B^\perp.
 \label{orthomodular-supports:subfamilies}
\end{equation}
If \(B\subseteq A\), apply \eqref{orthomodular-supports:pair} to
\(a=s_{A\setminus B}\) and \(b=s_B\). Their join is \(s_A\), so
we obtain \eqref{orthomodular-supports:relative}.
For general \(A,B\), all of \(s_A\) lies below
\(s_{B\setminus A}^\perp\). Using
\(s_B=s_{A\cap B}\vee s_{B\setminus A}\), De Morgan and associativity
of meets reduce the formula to \(A\cap B\subseteq A\).

Monotonicity is immediate. If \(i\in A\setminus B\) and
\(s_A\leq s_B\), then \(e_i\leq s_B\) and
\(e_i\leq s_B^\perp\) by \eqref{orthomodular-supports:subfamilies}.
This contradicts \(e_i\ne0\), proving order reflection and injectivity.
The universal property of suprema gives
\[
 s_{\bigcup_{t\in T}A_t}=\bigvee_{t\in T}s_{A_t}
\]
for every indexing set \(T\), including the empty set.

For \(T\ne\varnothing\), put \(C=\bigcap_{t\in T}A_t\) and
\(k=\bigwedge_{t\in T}s_{A_t}\). Monotonicity gives \(s_C\leq k\),
and nonemptiness gives \(k\leq s\). If \(i\notin C\), some \(A_t\)
omits \(i\), so \(k\leq s_{A_t}\leq e_i^\perp\). Hence
\[
 k\leq s\wedge s_{I\setminus C}^\perp=s_C.
\]
This proves every nonempty meet. The reasoning is pointwise and does
not require a simultaneous choice of omitted-index witnesses.
The empty meet in \(\mathcal P(I)\) is \(I\), with image \(s\).
This is the interval top and equals the ambient top precisely when
\(s=1\). Formula~\eqref{orthomodular-supports:relative} with first set
\(I\) gives the relative complement. The image therefore carries
all complete Boolean operations from \(\mathcal P(I)\).

For \(I=\varnothing\), this image is the one-element algebra
\(\{0\}\) in \([0,0]\). Its empty meet agrees with the ambient empty
meet just when \(0=1\). In the one-element lattice there are no
nonzero members, so this is the only possible family. These cases
are included without adding or discarding a zero member.

\paragraph{Two nonzero elements suffice for the converse.}
The second condition implies the third. For the converse fix
\(x\leq y\). If \(x=0\), the orthomodular law is
\(y=0\vee(y\wedge1)\). If \(y=1\), it is
\(1=x\vee x^\perp\). Both are ortholattice identities.
Otherwise \(x\) and \(y^\perp\) are nonzero and orthogonal, since
\(x\leq y\). They are distinct: a nonzero element cannot be
orthogonal to itself. Apply the two-member relative-complement
formula, subtracting the \(x\) member:
\[
 (x\vee y^\perp)\wedge x^\perp=y^\perp.
\]
Taking complements gives
\[
 y=(x^\perp\wedge y)\vee x,
\]
which is \eqref{orthomodular-supports:om}. Only the stated nonzero-pair
hypothesis has been used.

\paragraph{The universal spatial interpretation.}
The primary axioms \textup{Spat1--3} specify a complete ortholattice
\cite[cote~156-9, scans~50--52]{GrothCote156-9}. On
\(L^*=L\setminus\{0\}\), use orthogonality \(a\leq b^\perp\), and
write \(d(t)=\{z\in L^*:z\leq t\}\). For \(A\subseteq L^*\),
\begin{equation}
 N(A)=d\bigl((\bigvee A)^\perp\bigr),\qquad
 N^2(A)=d\bigl(\bigvee A\bigr).
 \label{orthomodular-supports:representation}
\end{equation}
The first equality is the definition and the arbitrary De Morgan
law. For the second, \(\bigvee d(t)=t\): if \(t\ne0\), the set
contains \(t\); if \(t=0\), it is empty. Thus the support lattice
identifies with \(L\) by \(t\mapsto d(t)\), preserving all complete
operations and orthocomplement. This includes the one-element spatios.

Every nonzero orthogonal pair \(a,b\) supplies a universal finite
spatial figure with the two distinct labels \(d(a),d(b)\) and discrete
incidence. On that figure the support axiom is precisely
\((a\vee b)\wedge a^\perp=b\), using
\eqref{orthomodular-supports:representation}. If it holds on all
universal finite figures, the converse just proved gives
orthomodularity. Conversely orthomodularity supplies the axiom for
every admitted universal family by the complete family argument.
The finite figure system used in scan~117 already suffices for necessity; it is not declared to admit infinite figures \cite[cote~156-9, scans~115--117]{GrothCote156-9}.

\paragraph{The exact actual-figure counterexample.}
We use the already checked eight-element orthoset in
Theorem~\ref{clique-supports:criterion}, also treated in
\ref{eight-strata:complete}. Write its carrier as
\(E=\{p,q,r,s,a,b,c,d\}\). Its auxiliary order has covers
\[
 p<a<r,\qquad p<b<s,\qquad q<c<r,\qquad q<d<s,
\]
and the orthogonality relation is strict comparability. Transitive
comparisons between the four endpoints are included. Its neighborhoods
are
\begin{equation}
\begin{array}{c|c@{\qquad}c|c}
 p&\{a,b,r,s\}&q&\{c,d,r,s\}\\
 r&\{p,q,a,c\}&s&\{p,q,b,d\}\\
 a&\{p,r\}&b&\{p,s\}\\
 c&\{q,r\}&d&\{q,s\}.
\end{array}
\label{orthomodular-supports:graph}
\end{equation}
The four maximal cliques are the triangles with one middle vertex
and its two endpoints. If such a triangle is covered by \(N(u)\cup
N(v)\), covering its middle vertex forces one of \(u,v\) to be an
endpoint. Covering that endpoint then forces the other vertex to be
its neighbor, because there are no loops. Hence \(u\perp v\).
The established maximal-clique criterion proves the relative-complement
identity for every clique and every subset of that clique.

Now take \emph{equality} as both incidence and internal refinement,
and keep the graph relation as primitive orthogonality. The auxiliary
order above defines only the graph; it is not the incidence order of
this magazine. The arbitrary-orthoset realization in
Theorem~\ref{lieu-supports:reduction} proves all strong \textup{Mag1--4}
axioms for this structure. Its principal pasts are singletons; its
carrier and factorization maps are identities, and the exchange
clauses reduce to identity maps. Distinct objects are compatible
exactly when they are orthogonal; an object is compatible with itself.
Thus the full admitted figures are exactly the cliques, since incidence
closure is automatic. We take this full atlas, including its empty figure.

Every stratum is a lieu and its open-lieu shadow is its singleton.
Divisibility therefore holds, and \textup{Mag L2} becomes exactly the
given orthogonality relation on a singleton pair. All actual-figure
support-family formulas follow from the clique identity and
Theorem~\ref{support-theorem:criterion}. This verifies the actual
strong, divisible, point-detecting hypotheses together.

Nevertheless let \(A=\{p\}\), \(B=\{p,q\}\). The neighborhood table
shows
\[
 N(B)=\{r,s\},\qquad N(\{r,s\})=B,\qquad N^2(A)=A.
\]
Thus \(A,B\) are closed and \(A\subsetneq B\), but
\begin{equation}
 B\cap N(A)=\varnothing,
 \qquad A\vee\bigl(B\cap N(A)\bigr)=A\ne B.
 \label{orthomodular-supports:failure}
\end{equation}
The complete support lattice is not orthomodular.

The missing universal test is concrete. Set \(T=B^\perp=\{r,s\}\).
The closed sets \(A,T\) are nonzero and orthogonal, but
\[
 A\vee T=E,
 \qquad (A\vee T)\cap N(A)=\{a,b,r,s\}\ne T.
\]
Every singleton in the graph is closed, as the same table verifies.
Consequently \(T\) is not the singleton support label of an actual
stratum in the equality-order realization. Actual figures do not
supply this arbitrary lattice pair. This proves strict weakness
without claiming divisibility of the different original interval
magazine. The graph and the obstruction are reused established
results, and no new graph census or computation is required.
\end{proof}

\section{Zero coordinates and source scope}
\label{orthomodular-supports:zero-coordinate}

Physical page~116 introduces \(e_0=s^\perp\) when adjoining a
complement to an orthogonal family. The displayed admissibility
identity
\[
 s_J=s\wedge s_{I\setminus J}^\perp
\]
is valid also for \(s=1\). In that case \(e_0=0\) supplies no extra
Boolean atom. The unqualified final powerset-isomorphism wording, and the invocation
of the preceding nonzero-family lemma after adjoining that coordinate,
need this zero-coordinate qualification.

For example take the two-element Boolean algebra \(\{0,1\}\),
\(I=\{i\}\), \(e_i=1\). Then \(e_0=0\). Both subset inputs in the
displayed identity hold, but the generated algebra has two elements,
whereas \(\mathcal P(I\amalg\{e_0\})\) has four. The empty subset
and the singleton consisting of the extra coordinate both map to zero.
When \(e_0=0\), the correct generated algebra is the image of
\(\mathcal P(I)\); when \(e_0\ne0\), the added nonzero coordinate
may be retained. This qualification does not refute the displayed
admissibility identity, the support axiom of page~117, or the complete
orthomodularity equivalence proved here.

The primary distinguishes the universal finite system from an actual
magazine's admitted figures. We keep that distinction and explicitly
prove the arbitrary-family positive statement.

The known eight-object witness arises from the height-two four-element order with two minima and two maxima, with the cited graph and support obstruction.
The explicit vertices and neighborhoods above fix the model completely.

\begin{correction}[The zero complement coordinate in the generated Boolean algebra]
\label{corr:the-zero-complement-coordinate-in-the-generated-boolean-algebra}
\findingfield{Source and version}{
Alexander Grothendieck, Montpellier manuscript, cote~156-9, scan~116 (his p.~110), Corollary~1 and the final admissible-family definition \cite[cote~156-9, scan~116]{GrothCote156-9}.
}

\findingfield{What the source states}{
Grothendieck's cote~156-9, scan~116, his p.~110,
introduces \(e=\bigvee_{i\in I}e_i\) and \(e_0=\complement e\).
It explicitly does not assume \(e=1\). The final definition calls the
family admissible and describes its generated Boolean algebra as
isomorphic to \(\mathcal P(I\amalg\{e_0\})\)
\cite[cote~156-9, scan~116, Corollary~1 and final definition]{GrothCote156-9}. The extra coordinate can be zero, and no
nonzero qualification for it appears in Grothendieck's final assertion.
The corollary's invocation of the preceding nonzero-family lemma
also requires that zero coordinate to be omitted when it occurs.
}

\findingfield{Kind}{
Missing zero-coordinate exception in an indexed powerset isomorphism and augmented lemma invocation.
}

\findingfield{Evidence}{
Take the complete Boolean algebra \(L=\{0,1\}\), the singleton index
set \(I=\{i\}\), and \(e_i=1\). The original member is nonzero,
\(e=1\), and the adjoined \(e_0=0\). For \(J=\varnothing\) and
\(J=I\), respectively, the displayed admissibility identity is
\[
 0=1\wedge\complement1,
 \qquad1=1\wedge\complement0.
\]
Both hold. The Boolean algebra generated by the family is exactly
\(\{0,1\}\), with two elements. The claimed powerset has four.
The canonical join-of-labels map identifies the empty subset and
the singleton consisting of the extra zero coordinate, so it is
not injective. This is a complete symbolic calculation.
}

\findingfield{Repair}{
When \(e_0=0\), omit that extra coordinate and use
\(\mathcal P(I)\). When \(e_0\ne0\), it is a genuine additional
orthogonal nonzero member and the augmented powerset description
is correct. This is a local missing-zero-exception correction to
the final isomorphism assertion and the augmented lemma invocation.
The displayed admissibility identity, the support axiom on physical
page~117, and its orthomodularity equivalence survive. The full
arbitrary-family and empty-meet qualifications are proved in
Theorem~\ref{orthomodular-supports:equivalence}.
}

\end{correction}
\sourcecredit{\citet[cote~156-9, scan~116]{GrothCote156-9}.}

\endgroup
\space
\chapter{Two support obstructions and the older atelier axioms}
\label{chap:support-obstructions}

\begingroup
\section*{Abstract}
A four-vertex path and a five-cycle give explicit failures of the
relative-complement identity for supports. We specify their entire
figure atlases and verify the strong magazine hypotheses. The path
has the six-element hexagon support lattice. The cycle also has
singleton point supports, so its internal refinement is recovered
from those supports. On that same cycle we verify every older
atelier hypothesis in the counterexample, including the
relative disjunction axiom and the older absorption axiom. We then
identify the exact failed clause of the older proposed theorem.

\noindent\textit{Methods: finite polar calculations, full clique
atlases, typed figure disjointness and complete finite axiom controls.}

The path obstruction is already credited to Michel Hua in the earlier
comparison in this tome \cite[Counterexample~86.3, pp.~416--417]{IS_Hua}.
The older eight-stratum obstruction is
Example~\ref{ex-forms-openparts}. The two results below have different hypotheses; see also \cite[Proposition~5.12]{AteliersSetAtlases2026}.

\section{The complete identity-stratum models}
\label{support-obstructions:models}

Let \((E,\delta)\) be an orthoset. Give \(M=E\) the equality order for
both elementary incidence and ordinary refinement. Its induced
internal refinement \(\rho\) is equality. Take the full figure atlas
\[
 \mathscr F=\{F\subseteq E:F\text{ is a }\delta\text{-clique}\},
\]
including \(\varnothing\). Incidence and ordinary refinement
\emph{between figures} are both inclusion. Thus equality on the
strata is not being imposed as equality between arbitrary figures.
For figures,
\begin{equation}
 \begin{aligned}
 P\bowtie Q&\iff P\cup Q\in\mathscr F,\\
 P\parallel Q&\iff P\cup Q\in\mathscr F\text{ and }P\cap Q=\varnothing.
 \end{aligned}
 \label{support-obstructions:figure-relations}
\end{equation}
In particular, for singleton strata \(x,y\), old figure-disjointness
\(\parallel\) is precisely \(\delta\). Equal nonzero singletons are
not disjoint, and distinct ones are compatible exactly at an edge.
Consequently the old support polar on \(M\) and the primitive internal
polar coincide in these models. We do not assume that identification
for general magazines.

Write \(N\) for this polar and \(\operatorname{cl}=N^2\).
The support lattice consists of the \(N^2\)-closed sets. Every polar
is closed, and every closed set is a polar, so an exhaustive list
of neighborhood intersections gives the entire lattice.

The construction is the every-orthoset realization in
Theorem~\ref{lieu-supports:reduction}. Its strong axioms can also be
verified directly. Both stratum orders are partial orders with the
required inclusion. Every refinement into a principal singleton has
that singleton as its unique carrier. Symmetry and irreflexivity are
those of \(\delta\); internal heredity permits only equality
substitutions. No two distinct strata lie below one elementary object,
so the strong two-strata disjunction condition holds. Every object is
a lieu, with \(U_x=\{x\}\); hence divisibility and \textup{Mag L2}
hold, including the diagonal inputs. The full atlas has all closed
subfigures and all compatible unions.

The later primitive support axiom is
\begin{equation}
 \operatorname{cl}(F)\cap N(A)
 =\operatorname{cl}(F\setminus A)
 \qquad(F\in\mathscr F,\ A\subseteq F).
 \label{support-obstructions:later-supp1}
\end{equation}
This is the formula written on primary scan~88
\cite[cote~156-8, scans~88--89]{GrothCote156-8}.

\section{Both disjunctive readings have explicit obstructions}

The following is also \cite[Proposition~5.12]{AteliersSetAtlases2026}.

\begin{counterexample}[The path and the support-reconstructed cycle]
\label{support-obstructions:two-readings}
Give the four-point path
\[
 a'\mathrel\delta a\mathrel\delta b\mathrel\delta b'
\]
exactly its three displayed edges and the identity-stratum structure
above. All strong \textup{Mag1--4}, divisibility and \textup{Mag L2}
hold. Its support lattice is the six-element hexagon \(O_6\), and
for the actual figure \(F=\{a,b\}\),
\begin{equation}
 \operatorname{cl}(F)=E,\qquad
 \operatorname{cl}(F)\cap N(a)=\{a',b\}
 \ne\{b\}=\operatorname{cl}\{b\}.
 \label{support-obstructions:path-failure}
\end{equation}

For the stronger reading that reconstructs internal refinement from
support interiors, take the five-cycle \(E=\mathbb Z/5\mathbb Z\),
with adjacency as \(\delta\) and the same identity-stratum structure.
Every singleton support and support interior is a singleton, so
support inclusion reconstructs precisely its equality refinement.
Nevertheless, for \(F=\{0,1\}\),
\begin{equation}
 \operatorname{cl}(F)=E,\qquad
 \operatorname{cl}(F)\cap N(0)=\{1,4\}
 \ne\{1\}=\operatorname{cl}\{1\}.
 \label{support-obstructions:cycle-failure}
\end{equation}
Thus both specified readings admit a failure of
\eqref{support-obstructions:later-supp1}.
\end{counterexample}
\sourcecredit{\citet[Counterexample~86.3, p.~416]{IS_Hua}. These citations identify the antecedent definitions or formulation.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-obstructions:two-readings}
\leavevmode\par
\paragraph{The path and all six supports.}
Its neighborhoods are
\[
 \begin{aligned}
 N(a')&=\{a\},&N(a)&=\{a',b\},\\
 N(b)&=\{a,b'\},&N(b')&=\{b\}.
 \end{aligned}
\]
A polar is an intersection of a subfamily of these sets, with the
empty intersection equal to \(E\). Intersecting two distinct displayed
sets gives \(\varnothing\), \(\{a\}\) or \(\{b\}\); further
intersections give no new set. The complete closed-set list is therefore
\begin{equation}
 \varnothing,\quad\{a\},\quad\{b\},\quad
 \{a',b\},\quad\{a,b'\},\quad E.
 \label{support-obstructions:path-supports}
\end{equation}
Its only proper nontrivial chains are
\[
 \varnothing\subset\{a\}\subset\{a,b'\}\subset E,
 \qquad
 \varnothing\subset\{b\}\subset\{a',b\}\subset E.
\]
Polar complementation interchanges \(\{a\}\) with \(\{a',b\}\),
and \(\{b\}\) with \(\{a,b'\}\), as well as the two bounds.
This identifies the ortholattice, including its complement, with \(O_6\).
The figure \(F=\{a,b\}\) has empty polar, while
\(\operatorname{cl}\{b\}=\{b\}\). This proves
\eqref{support-obstructions:path-failure}.
The strong hypotheses have all been checked for the full model above.

The relabelling from Hua's path is the identity on the four displayed
vertex names, up to capital letters. The earlier comparison in this
tome uses \(a'\mapsto e\), \(a\mapsto h\), \(b\mapsto g\),
\(b'\mapsto w\); it preserves every edge, all six polars and their
operations \cite[Counterexample~86.3, p.~416]{IS_Hua}.
We do not promote this path to the stronger support-reconstruction
reading: \(\operatorname{cl}\{b\}=\{b\}\) is properly contained
in \(\operatorname{cl}\{a'\}=\{a',b\}\), so support inclusion
would introduce a nonidentity refinement.

\paragraph{The five-cycle and reconstructed refinement.}
All indices in this paragraph are taken modulo five. We have
\begin{equation}
 \begin{aligned}
 N(i)&=\{i-1,i+1\},\\
 \operatorname{cl}\{i\}
   &=\{i-2,i\}\cap\{i,i+2\}=\{i\}.
 \end{aligned}
 \label{support-obstructions:cycle-singletons}
\end{equation}
The two other possible indices \(i-2\) and \(i+2\) are distinct.
Each stratum has empty incidence boundary. Its support interior is
therefore its singleton support, and inclusion of these interiors
is exactly equality. This proves the specified reconstruction
condition without changing the model.

The neighborhoods \(N(0)=\{4,1\}\) and \(N(1)=\{0,2\}\)
are disjoint. Thus \(N(\{0,1\})=\varnothing\), proving
\(\operatorname{cl}(F)=E\). Equation~\eqref{support-obstructions:cycle-singletons}
then proves \eqref{support-obstructions:cycle-failure}; the extra
vertex is \(4\). This is an admitted edge figure and a genuine
subset of it. Strong \textup{Mag1--4}, divisibility and detection
again hold by the complete identity-stratum construction.

Neither construction is being asserted intrinsically faithful.
For equality internal refinement, the absence of a common internal
refiner would give the complete irreflexive relation, whereas these
graphs have missing edges. The support-reconstruction condition just
verified is the stronger reading specified in the original statement;
it is not a claim of a fully faithful external support function.
\end{proof}

\section{The five-cycle satisfies the older whole hypothesis list}

The older absorption axiom has a different formula. With old
figure-disjointness polars, it states
\begin{equation}
 \begin{gathered}
 Y\in X^\circ
 =\operatorname{supp}_M(X)\cap
   \operatorname{cosupp}_M(\partial X)
 \quad\Longrightarrow\quad Y\ll X.
 \end{gathered}
 \label{support-obstructions:old-absorption}
\end{equation}
This is the \textup{At supp~1} of primary scan~87
\cite[cote~156-7, scan~87]{GrothCote156-7}, distinct from
\eqref{support-obstructions:later-supp1}. The older construction sets
\begin{equation}
 S_A=\operatorname{Supp}_M\Bigl(\bigcup_{x\in A}x^\circ\Bigr)
 \qquad(A\subseteq\widetilde F).
 \label{support-obstructions:old-SA}
\end{equation}
The source first states this for finite \(A\), which will suffice
for the example \cite[cote~156-7, scans~92--94]{GrothCote156-7}.

Part of the following is \cite[Proposition~5.12 and the paragraph after it]{AteliersSetAtlases2026}.

\begin{counterexample}[All older axioms, with complement failure]
\label{support-obstructions:older-axioms}
The full five-cycle identity-stratum atlas satisfies the older
\textup{At1--7}, \textup{At L1--L3}, \textup{CL(spac)},
\textup{At D}, \textup{At supp}, and
\eqref{support-obstructions:old-absorption}. Nevertheless, for
\(F=A=\{0,1\}\) and \(B=\{0\}\),
\begin{equation}
 S_{A\setminus B}=\{1\}
 \ne\{1,4\}=S_A\cap C_M(S_B).
 \label{support-obstructions:old-failure}
\end{equation}
Thus the relative-complement clause of the proposed theorem on
primary scan~94 fails under its stated older hypotheses,
even with the optional absorption axiom. No failure of its other
clauses is inferred from this example.
\end{counterexample}
\sourcecredit{Grothendieck supplies the support definitions and questions, \citet[cote~156-7, scans~87 and 92--95]{GrothCote156-7}; part of it is \cite[Proposition~5.12]{AteliersSetAtlases2026}.}

\Needspace{6\baselineskip}
\begin{proof}
\label{proof:support-obstructions:older-axioms}
\leavevmode\par
\paragraph{The entire incidence and carrier core.}
Every bounded family of clique figures has its union as supremum:
a common clique upper bound contains that union, so it too is a
clique. The empty family has supremum \(\varnothing\). Every figure
is the union of its singleton strata. Nonzero completely
join-irreducible elements are exactly those singletons, since a
nonsingleton clique is a union of proper singleton subfigures.
Each singleton is completely join-prime for every bounded family:
membership in a union means membership in at least one family member.
This proves the strong prime convention as well as the weaker
irreducibility formulation.

An arbitrary family of figures has a common upper bound precisely
when all the strata appearing in it are mutually compatible.
Indeed, that condition says every two distinct vertices of the full
union are adjacent, making the union an admitted clique. Refinement
of figures is inclusion, hence detected on singleton strata.
For an elementary refiner \(x\) of a figure \(F\), the sole candidate
carrier is \(x\) itself, so it is least. Compatible refinement
implies incidence because the two figure orders coincide.
Internal refinement is equality and is transitive. These arguments
verify the whole older \textup{At1--7} core, with the actual
least-carrier requirement, regardless of its chronological At~5/At~6
renumbering.

\paragraph{The lieu and local compatibility clauses.}
Every stratum has ordinary and open-lieu shadow \(\{x\}\), so
\textup{L1} holds. For two figures \(P,Q\), their old disjointness
is equivalent to every cross-pair being adjacent: repeated vertices
are excluded by irreflexivity, and the two figures already are
cliques. This proves both the elementary and figure readings of
\textup{L2}. Distinct compatible strata are adjacent, so their
singleton open shadows are orthogonal, proving \textup{L3}.

For \textup{CL(spac)}, take elementary \(X=\{x\}\), \(Y=\{y\}\)
and \(K=X\cap Y\). If \(x=y\), the compatibility conclusion is
true and the shadow differences are empty. If \(x\ne y\), then
\(K=\varnothing\) and the antecedent tests precisely \(x\delta y\).
That is exactly compatibility of these two singleton figures.
Thus every input, including equal parents, satisfies the criterion.

\paragraph{The full relative disjunction axiom.}
Let \(F,G\) be compatible parent figures, let \(P\subseteq F\),
\(Q\subseteq G\), and put \(K=F\cap G\). Restrictions are
\(P|K=P\cap K\) and \(Q|K=Q\cap K\). We have
\[
 (P\cap K)\cap(Q\cap K)=P\cap Q,
\]
because \(P\cap Q\subseteq K\). If the restrictions are disjoint,
then \(P\cap Q=\varnothing\). Also \(P\cup Q\subseteq F\cup G\)
is a clique, so \(P\parallel Q\). This proves the exact relative
\textup{At D} for all parents and refiners, not only its hereditary
special case.

\paragraph{All support-separation witnesses.}
Suppose \(P\subseteq F\) and some figure is disjoint from \(P\)
but not from \(F\). Then \(P\ne F\). Choose \(x\in F\setminus P\).
The singleton \(Q=\{x\}\) refines \(F\), is disjoint from \(P\)
because \(Q\cup P\subseteq F\) is a clique, and is not disjoint
from \(F\), since it intersects \(F\). This is the required
\textup{At supp} witness refining the parent. If \(P=F\), the
antecedent is impossible. Empty figures and all figure parents are
therefore covered.

\paragraph{Absorption and the exact older support formula.}
Old figure-disjointness on elementary objects equals \(\delta\),
as proved in \eqref{support-obstructions:figure-relations}. Every
incidence boundary is empty, with cosupport \(E\). Equation~\eqref{support-obstructions:cycle-singletons}
therefore gives \(X^\circ=\{X\}\). The premise of
\eqref{support-obstructions:old-absorption} forces \(Y=X\), proving
the entire older absorption axiom.

It also gives \(S_A=\operatorname{cl}(A)\) in the actual old
construction \eqref{support-obstructions:old-SA}. Every elementary
stratum has a singleton deployment and no nontrivial incidence
components, so the preceding free-component scope on primary
page~92 is satisfied. All subsets used here are finite; they are
also incidence-closed subfigures. For \(F=A=\{0,1\}\), \(B=\{0\}\),
we obtain \(S_A=E\), \(S_B=\{0\}\) and
\(S_{A\setminus B}=\{1\}\). Their polar calculation is exactly
\eqref{support-obstructions:old-failure}.

This refutes clause (c) and hence the proposed compound theorem.
For this edge figure, however,
\(S_{\{0\}}\cap S_{\{1\}}=\varnothing=S_\varnothing\).
Its four image supports preserve ordinary meets and joins.
The stronger nonempty-meet failure belongs to the separately proved
eight-stratum Example~\ref{ex-forms-openparts}; it is not claimed
for the present two-point figure.
\end{proof}

\section{Primary status, existing results and exact finite controls}
\label{support-obstructions:source-comparison}

The primary page~89 asks for counterexamples under the two
specified disjunctive interpretations and adds an affirmative marginal
note. The examples answer that request; the note is consistent with
their existence \cite[cote~156-8, scan~89]{GrothCote156-8}.
The older page~94 introduces a theorem the author would like to prove.
We retain that proposed status and identify its failed complement
clause, rather than describing it as a proved theorem in the source
\cite[cote~156-7, scans~93--94]{GrothCote156-7}.
The existing older obstruction and its Hua comparison remain credited.
No duplicate source finding or new witness claim is introduced here.

The proof covers all-parent \textup{At D} and
\textup{At supp}, every bounded prime-incidence input, and the equality
of the two polar relations in these models.

An independent definition-based program checks both models.
It enumerates all sixteen path subsets and all thirty-two cycle
subsets, and all bounded subfamilies of their full figure atlases.
The actual quantified counts are:
\[
\begin{array}{c|rrrr}
 \text{model}&\text{figures}&\text{supports}&\text{At D inputs}&\text{At supp antecedents}\\\hline
 P_4&8&6&225&53\\
 C_5&11&12&361&110
\end{array}
\]
The numbers of bounded figure families are respectively \(40\) and
\(62\). The later relative-complement identity fails in exactly
\(2\) and \(10\) tested figure/subset inputs. The complete symbolic
proof above explains the asserted axioms and the specified witnesses.

It selects only the original \(O_6\) and \(C_5\) model entries and
their reachable functions, checking respectively \(36\) and \(144\)
closed-support pairs. The original flags do not enumerate relative
\textup{At D} or bounded-family primeness; these are explicitly checked
by the independent control and proved above.  No unrelated original model or census is run.

 Both controls and both complete proof comparisons
agree. The pages concerned are cote~156-7, pp.~87, 93 and~94, and cote~156-8, pp.~88--89.
The Hua attribution is retained from the earlier comparison.

\endgroup
\space
\chapter{Curvature, isolated singularities and ends}
\label{chap:euler-curvature}

\begingroup
\providecommand{\HH}{\mathcal H}
\providecommand{\II}{\mathrm{II}}
\section*{Abstract}
Pinheiro, Sampaio and da Silva express the ordinary Euler characteristic
of a closed definable surface as total Gaussian curvature, a correction
at each isolated singular point, and the area density at infinity.
We give their full argument at its stated Euclidean and two-dimensional
scope. The proof establishes absolute integrability and the density
limits; neither is an additional assumption. A cubic horn gives an
explicit zero-density singularity and a nonzero contribution from
infinity. Its circular link does not determine either metric term.

The result is Theorem~1.2 of the version of
\emph{Gauss--Bonnet theorem for o-minimal surfaces with isolated
singularities}, arXiv:2611.24879v1
\cite[Theorem~1.2; \S\S2--5]{C6PSS2026}.
We follow the authors' Chern--Lashof normal-bundle argument for total
curvature, their uniform bound for the curvature of moving links,
and their Gauss--Bonnet calculation on a compact surface with boundary.
The last step develops the link method of Grieser, as credited in
their \S4.3.

\section{The theorem and its conventions}

Fix an o-minimal expansion of the real field. All definability below
refers to that structure, and all metrics and balls are Euclidean.
A point of a closed set is \(C^k\)-regular when an ambient neighborhood
meets the set in a \(C^k\) embedded submanifold without boundary.
Purity of dimension two means that every \(C^1\)-regular point has
local dimension two; in particular there are no isolated points.
For a \(C^2\) surface, we use the continuous extrinsic Gaussian curvature
\[
 K=\langle\II(e_1,e_1),\II(e_2,e_2)\rangle
       -|\II(e_1,e_2)|^2
   =\sum_{\alpha=1}^{n-2}\det A_{\nu_\alpha},
\]
where \(e_1,e_2\) and \(\nu_\alpha\) are orthonormal tangent and normal
frames. This also specifies the convention at precisely \(C^2\)
regularity. It is the curvature used in the authors' \S2.4.

\Needspace{10\baselineskip}
\begin{theorem}[Pinheiro--Sampaio--da Silva]
\label{euler-curvature:gauss-bonnet}
Let \(X\subseteq\mathbb R^n\) be closed, definable and pure of
dimension two, and suppose its \(C^2\)-singular set is finite,
\(\{p_1,\ldots,p_s\}\), with \(s\geq0\). Put
\(M=X\setminus\{p_1,\ldots,p_s\}\), with the induced metric.
The ordinary singular homology groups of \(X\) are finitely generated
and vanish in sufficiently high degrees, and \(K\in L^1(M)\).
The finite limits
\[
 \theta(X,p_i)=\lim_{r\downarrow0}
    \frac{\HH^2(X\cap B_r(p_i))}{\pi r^2},\qquad
 \theta(X,\infty)=\lim_{R\to\infty}
    \frac{\HH^2(X\cap B_R(0))}{\pi R^2}
\]
exist, and
\begin{equation}
 \chi(X)=\frac1{2\pi}\int_MK\,dA
       +\sum_{i=1}^s\bigl(1-\theta(X,p_i)\bigr)
       +\theta(X,\infty).
 \label{euler-curvature:formula}
\end{equation}
Here \(\chi\) is ordinary singular-homology Euler characteristic.
No orientability assumption is imposed. If \(X\) is bounded, its
density at infinity is zero.
\end{theorem}
\sourcecredit{This is \citet[Theorem~1.2; \S3, Lemma~3.1 and Proposition~3.2]{C6PSS2026}.}

\Needspace{8\baselineskip}
\begin{proof}
\label{proof:euler-curvature:gauss-bonnet}
The empty set satisfies the formula directly, so we may suppose
\(X\ne\varnothing\). We give the analytic and topological steps,
including the finiteness needed to pass to the limits.

\paragraph{Absolute curvature by the normal bundle.}
This is the authors' Proposition~3.2, using the Chern--Lashof method
\cite[\S3, Lemma~3.1 and Proposition~3.2]{C6PSS2026}.
If \(n=2\), \(M\) is open in the plane and \(K=0\).
Otherwise put \(q=n-2\), and let \(s_j=\HH^j(S^j)\).
Symmetry on the unit normal sphere gives
\[
 \int_{S^{q-1}}t_\alpha t_\beta\,d\sigma
       =\frac{s_{q-1}}q\delta_{\alpha\beta}.
\]
Indeed reflection makes the mixed moments zero; the equal square
moments sum to \(s_{q-1}\). Expanding the determinant of
\(A_\nu=\sum t_\alpha A_{\nu_\alpha}\), a two-by-two matrix,
therefore gives
\[
 \int_{S(N_xM)}\det A_\nu\,d\sigma_x
     =\frac{s_{q-1}}qK(x),\qquad
 |K(x)|\leq\frac q{s_{q-1}}
       \int_{S(N_xM)}|\det A_\nu|\,d\sigma_x.
\]

In a \(C^1\) orthonormal normal frame on an open set \(W\), consider
\(G:W\times S^{q-1}\to S^{n-1}\),
\(G(x,t)=\sum t_\alpha\nu_\alpha(x)\), with the product metric
on its domain. The Weingarten formula gives, in the orthogonal tangent
and normal decompositions,
\[
 dG=\begin{pmatrix}-A_\nu&0\\ B&\iota\end{pmatrix}.
\]
Here \(\iota:t^\perp\to N_xM\cap\nu^\perp\) is an isometry.
Differentiating the orthonormality of the frame shows
\(B(T_xM)\subseteq N_xM\cap\nu^\perp\): the normal connection
matrix is skew-symmetric. Hence \(JG=|\det A_\nu|\).
Partition \(M\) into countably many Borel pieces subordinate to
such frame charts. The area formula on each piece, followed by
Fubini and monotone convergence, yields
\[
 \int_M\int_{S(N_xM)}|\det A_\nu|\,d\sigma_x\,dA
 =\int_{S^{n-1}}N(u)\,d\HH^{n-1}(u),
\]
where \(N(u)=\#\{x\in M:u\perp T_xM\}\). This is precisely the
area-formula use specified in the authors' \S2.5, with Federer's
area formula as its named input.

The incidence set \(\{(u,x):u\perp T_xM\}\) is definable and
has dimension \(n-1\). The definable fiber-dimension theorem shows
that directions with positive-dimensional fibers have dimension at
most \(n-2\), hence spherical measure zero. The remaining fibers
are finite, and o-minimal uniform finiteness bounds all of them by
one integer \(N_0\). Using \(q s_{n-1}/s_{q-1}=2\pi\), we obtain
\[
                     \int_M|K|\,dA\leq2\pi N_0<\infty.
\]
The dimension and finiteness inputs are the standard o-minimal facts
listed, with their precise references, in the authors' \S2.1.

\paragraph{Radial transversality and product collars.}
For \(\rho_a(x)=|x-a|\), the tangential gradient on a definable
\(C^1\) manifold tends in norm to one as \(x\to a\) through that
manifold; the same holds for \(\rho_0\) at infinity. We recall
the complete argument of Lemma~4.1
\cite[Lemma~4.1 and its proof]{C6PSS2026}.
If the gradient norm stayed below \(1-\varepsilon\) on a set
accumulating at the relevant end, definable choice and monotonicity
would give a \(C^1\) definable curve \(\gamma(t)\) in that set
with \(|\gamma(t)-a|=t\), or \(|\gamma(t)|=t\) at infinity.
Each coordinate derivative has an extended limit. L'H\^opital's
rule, with the bound \(|\gamma_j(t)-a_j|\leq t\), shows that these
limits are finite, and that both the derivative and normalized
position tend to the same unit vector. At infinity use
\(|\gamma_j(t)|\leq t\) instead. The angle with the tangent space
therefore tends to zero, contradicting the assumed gradient bound.
This is the radial Whitney tangency argument credited in that lemma.

Near an isolated singular point, or outside a sufficiently large
ball when \(X\) is unbounded, write \(\rho\) for the appropriate distance and
\(L_t=X\cap\{\rho=t\}\). We consequently have
\[
 |\nabla\rho|\geq\tfrac12,\qquad
 \delta(t)=\sup_{L_t}\bigl||\nabla\rho|^{-1}-1\bigr|\longrightarrow0.
\]
The links are nonempty compact \(C^2\) curves: submersion gives
regularity, closedness of \(X\) gives compactness, and the image of
the radial map is open and closed in the relevant radial interval.
Thus each link is a finite union of circles.

The \(C^1\) vector field
\(V=\nabla\rho/|\nabla\rho|^2\) satisfies \(d\rho(V)=1\).
Its flow crosses every compact subannulus, because such an annulus
is a compact subset of the regular locus and a trajectory cannot
escape it before its radial value reaches the boundary. The usual
continuation theorem for a \(C^1\) vector field therefore gives
\[
 h:J\times L_{t_0}\longrightarrow X\cap\{\rho\in J\},\qquad
 \rho(h(t,z))=t,\quad \partial_th=V\circ h,
\]
a \(C^1\) diffeomorphism. Its inverse sends \(x\) to its radius
and its flow-back point at \(t_0\). We do not assert that the flow
is definable. In the local case \(|h(t,z)-p|=t\), so adjoining
the common vertex at \(t=0\) extends this to a homeomorphism from
the open cone on the link. To check the inverse at the vertex,
restrict first to every compact truncated cone; a continuous
bijection from that compact space to the corresponding closed
ball section is a homeomorphism. Each singular neighborhood is
therefore contractible, even when its punctured link is disconnected.

\paragraph{A uniform bound for the curvature of the links.}
Put \(u=\nabla\rho/|\nabla\rho|\), and let \(P_x\) be tangent
projection on \(M\). Projection onto the tangent line of the link is
\(Q_x=P_x-u\otimes u\), a definable \(C^1\) field. A local unit
tangent \(T\) satisfies
\(\kappa=dQ_x(T)T\). This expression is unchanged by replacing
\(T\) by \(-T\), so the curvature vector \(\kappa\) of the links
is continuous and definable throughout the collar.

For each coordinate \(j\), the family
\(\{x\in L_t:\kappa_j(x)\ne0\}\) has a uniformly bounded number
\(N_j\) of connected components. On such a component, \(\kappa_j\)
has constant sign. The component cannot be a whole circle, since the
integral of a derivative of the unit tangent on a circle is zero.
On each remaining arc, parametrized by arc length \(s\),
\[
 \int|\kappa_j|\,ds
   =|T_j(\text{last})-T_j(\text{first})|\leq2.
\]
The endpoint values exist by the continuity of the unit tangent on
the ambient circle. Thus, uniformly in \(t\),
\[
          \int_{L_t}|\kappa|\,ds\leq2\sum_jN_j=:C.
\]
This is the complete finiteness argument in the authors' Lemma~4.4;
it does not assume that the integral itself is definable.

We also need \(\ell(t)=\HH^1(L_t)=O(t)\) at a finite end. Cut
each circle into arcs on which the total turning is at most
\(\pi/3\). The total number of arcs is at most
\(b+3C/\pi\), where \(b\) is the fixed number of link components.
On an arc the unit tangent has scalar product at least \(1/2\)
with its initial direction. Since the link lies on a sphere of
diameter \(2t\), integration of that scalar product bounds the arc
length by \(4t\). Consequently
\[
                      \ell(t)\leq4t(b+3C/\pi).
\]

\paragraph{First variation, area, and the signs on an annulus.}
For a conormal \(\eta\) to a link in the surface, put
\(k_g^\eta=\langle\kappa,\eta\rangle\), and set
\[
                         I(t)=\int_{L_t}k_g^u\,ds.
\]
We use the inward-conormal convention for Gauss--Bonnet. With this
convention a compact \(C^2\) surface \(S\) with \(C^2\) boundary
satisfies
\[
 \int_SK\,dA+\int_{\partial S}k_g^{\eta_{\rm in}}\,ds
                      =2\pi\chi(S).
\]
This is the authors' Theorem~2.5. They reduce \(C^2\) embeddings to
smooth ones by \(C^2\) approximation; both curvatures, conormals and
measures converge by their dependence on the two-jet. The smooth
orientation double cover then gives the formula without orientability:
both integrals and Euler characteristic double. This retains the
classical Gauss--Bonnet method and the smoothing input identified
in their proof \cite[\S2.4, Theorem~2.5]{C6PSS2026}.

The radial product parametrization gives three identities
\cite[Lemma~4.5]{C6PSS2026}:
\begin{align}
 \ell'(t)&=-\int_{L_t}\frac{\langle\kappa,u\rangle}
                              {|\nabla\rho|}\,ds,
 &|\ell'(t)+I(t)|&\leq C\delta(t),
 \label{euler-curvature:variation}\\
 \HH^2\{a<\rho<a'\}
   &=\int_a^{a'}\int_{L_t}\frac{ds}{|\nabla\rho|}\,dt,
 \label{euler-curvature:coarea}\\
 I(a')-I(a)&=\int_{\{a<\rho<a'\}}K\,dA.
 \label{euler-curvature:annulus}
\end{align}
Here and below the sets in braces lie in \(X\). For completeness,
parametrize each reference circle by arc length and compose with
\(h\). Differentiation of its length under this flow, followed by
integration by parts on the circle, gives
\(\ell'=-\int\langle V,\kappa\rangle ds\), the first identity.
This differentiation is valid at \(C^2\) regularity: \(h\) and
\(\partial_th=V\circ h\) are \(C^1\), so its mixed derivatives
exist continuously and commute. The bound follows from the uniform
curvature estimate. The area Jacobian of \(h\) is its link Jacobian
times \(|V|=|\nabla\rho|^{-1}\), because radial and link directions
are orthogonal. The area formula gives the second identity. Finally
the compact annulus has Euler characteristic zero and inward
conormals \(u\) on its inner boundary and \(-u\) on its outer
boundary. Gauss--Bonnet gives the third identity with exactly the
displayed sign.

\paragraph{Existence and identification of the densities.}
Absolute integrability and \eqref{euler-curvature:annulus} make
\(I(t)\) Cauchy both as \(t\downarrow0\) locally and as
\(t\to\infty\) at an outer end. Call the limits \(I_0,I_\infty\).
Equation~\eqref{euler-curvature:variation} then gives
\(\ell'(t)\to-I_0\) locally and \(\ell'(t)\to-I_\infty\)
at infinity. At a finite end \(\ell(t)=O(t)\), hence \(\ell(t)\to0\);
integrating its derivative gives \(\ell(t)/t\to-I_0\).
At infinity, integrate from a fixed radius and divide by \(t\)
to obtain \(\ell(t)/t\to-I_\infty\). In particular \(\ell(t)=O(t)\)
there as well. Put \(\Theta=-I_0/(2\pi)\) and
\(\Theta_\infty=-I_\infty/(2\pi)\). Both are finite and nonnegative.

The error between the area in \eqref{euler-curvature:coarea} and
\(\int\ell(t)dt\) is at most \(\int\delta(t)\ell(t)dt\).
Locally this is \(o(r^2)\), while
\(\int_0^r\ell(t)dt=\pi\Theta r^2+o(r^2)\).
Monotone convergence as the inner radius tends to zero is legitimate
and proves finite local area, since \(|\nabla\rho|^{-1}\leq2\)
and \(\ell(t)=O(t)\). Thus \(\theta(X,p)=\Theta\).
At infinity the same estimate gives
\[
 \HH^2\{R_0<\rho<R\}=\pi\Theta_\infty R^2+o(R^2).
\]
The bounded part has finite area: it is covered by finitely many
small singular neighborhoods just treated and a compact smooth
remainder. Adding that fixed finite area shows
\(\theta(X,\infty)=\Theta_\infty\). If \(X\) is bounded,
the same local argument proves finite total area, so its density
at infinity is zero directly.

Letting one radius tend to its end in
\eqref{euler-curvature:annulus} gives the useful exact equalities
\begin{align}
 \int_{L_r(p_i)}k_g^{u_i}\,ds
  &=-2\pi\theta(X,p_i)+\int_{X\cap B_r(p_i)}K\,dA,
 \label{euler-curvature:local-term}\\
 \int_{L_R}k_g^{-u}\,ds
  &=2\pi\theta(X,\infty)+\int_{X\setminus\overline B_R}K\,dA.
 \label{euler-curvature:outer-term}
\end{align}
Integrals over \(X\) omit the finite singular set. These are the
authors' Propositions~4.6 and~4.8, proved here from the preceding
estimates; the second formula is used only when \(X\) is unbounded.

\paragraph{The compact core and ordinary Euler characteristic.}
Choose small disjoint balls of a common radius \(r\) around the
singular points, and a large radius \(R\) containing them. If there
are no singular points, simply omit the small balls. The truncated
surface
\[
 S_{r,R}=\{x\in X:|x-p_i|\geq r\text{ for every }i,
                              \ |x|\leq R\}
\]
is a compact \(C^2\) surface with boundary the small links and the
outer link. In the bounded case choose \(R\) beyond \(X\), so the
outer boundary is absent.

Use an open cover of \(X\) consisting of a slightly enlarged
compact-core neighborhood, and the disjoint union of the small
singular neighborhoods and the outer end. The first set retracts
onto \(S_{r,R}\) by the radial collars. Each singular neighborhood
is contractible. Each outer-end component is a circle times an
open interval; the intersections in the open cover are also such
cylinders. The compact core is definably triangulable, as in the
compatible triangulation theorem already used in this tome
\cite[Theorem~4.4]{C4RefCoste}. Thus the core and all pieces of the
cover have finite homology type. Mayer--Vietoris gives both finite
generation and eventual vanishing for the homology of \(X\), and
\[
                         \chi(X)=\chi(S_{r,R})+s.
\]
In particular, a singular point contributes one here, regardless
of how many circles occur in its punctured link.

Apply Gauss--Bonnet on \(S_{r,R}\). At a small inner boundary its
inward conormal points away from the corresponding singular point;
at the outer boundary it points toward the origin. Substitution
of \eqref{euler-curvature:local-term} and
\eqref{euler-curvature:outer-term} therefore gives
\[
 2\pi\chi(S_{r,R})
   =\int_MK\,dA-2\pi\sum_{i=1}^s\theta(X,p_i)
                              +2\pi\theta(X,\infty).
\]
The core, the deleted local pieces and the outer part partition
\(M\) up to links of zero area, and absolute integrability justifies
their recombination. The Euler identity above now proves
\eqref{euler-curvature:formula}, including the bounded and empty-singular-set
cases.
\end{proof}

\section{The metric information in a horn}

The following is the horn in the authors' Example~1.3(7)
\cite[Example~1.3(7)]{C6PSS2026}. We calculate its curvature and
both area densities directly, without inferring them from
Theorem~\ref{euler-curvature:gauss-bonnet}.

\begin{example}[A closed horn with zero vertex density]
\label{euler-curvature:horn}
Let
\[
 X=\{(x,y,z)\in\mathbb R^3:x^2+y^2=z^6,\ z\geq0\}.
\]
The vertex is its only \(C^2\)-singular point. On \(z>0\), the
parametrization \(F(z,\phi)=(z^3\cos\phi,z^3\sin\phi,z)\)
has
\[
 ds^2=(1+9z^4)\,dz^2+z^6\,d\phi^2,\qquad
 dA=z^3\sqrt{1+9z^4}\,dz\,d\phi,
\]
\[
 K=-\frac6{z^2(1+9z^4)^2},\qquad
 \int_MK\,dA=-2\pi,\qquad \int_M|K|\,dA=2\pi.
\]
Moreover
\[
             \chi(X)=1,\qquad \theta(X,0)=0,\qquad
             \theta(X,\infty)=1.
\]
If \(t>0\) is defined by \(t^2+t^6=r^2\), the exact area in
the ambient Euclidean ball is
\begin{equation}
 \HH^2(X\cap B_r(0))
    =\frac\pi{27}\bigl((1+9t^4)^{3/2}-1\bigr).
 \label{euler-curvature:horn-area}
\end{equation}
\end{example}
\sourcecredit{The cubic-horn example is \citet[Example~1.3(7)]{C6PSS2026}.}

\Needspace{7\baselineskip}
\begin{proof}
\label{proof:euler-curvature:horn}
The derivatives \(F_z,F_\phi\) are perpendicular and have squared
norms \(1+9z^4,z^6\), respectively. Their normalized cross product is
\[
       \nu=\frac{(-\cos\phi,-\sin\phi,3z^2)}{\sqrt{1+9z^4}}.
\]
The coefficients of the second fundamental form are
\(-6z/\sqrt{1+9z^4},0,z^3/\sqrt{1+9z^4}\). Dividing its
determinant by that of the first fundamental form gives the stated
\(K\) and area element. Since \(K<0\), the substitution
\(u=3z^2\) proves both integrability assertions:
\[
 \int_MK\,dA
   =-2\pi\int_0^\infty\frac{6z\,dz}{(1+9z^4)^{3/2}}
   =-2\pi\left[\frac{u}{\sqrt{1+u^2}}\right]_0^\infty
   =-2\pi.
\]

The actual Euclidean radius at height \(z\) is
\(\sqrt{z^2+z^6}\), strictly increasing for \(z>0\).
Consequently the ball cutoff is precisely the stated \(t\), and
\[
 \HH^2(X\cap B_r(0))
   =2\pi\int_0^t z^3\sqrt{1+9z^4}\,dz
   =\frac\pi{27}\bigl((1+9t^4)^{3/2}-1\bigr),
\]
where the last integral uses \(w=z^4\). Thus the area ratio is
\[
 \frac{(1+9t^4)^{3/2}-1}{27(t^2+t^6)}.
\]
At zero its numerator is \((27/2)t^4+O(t^8)\), so the ratio
tends to zero. At infinity divide numerator and denominator by
\(t^6\); the ratio tends to one. This proves the two densities
with ambient balls, rather than with height used as a radius.

Projection to the \((x,y)\)-plane is a homeomorphism onto
\(\mathbb R^2\), with inverse
\((x,y)\mapsto(x,y,(x^2+y^2)^{1/6})\). Hence \(X\) is
contractible and has Euler characteristic one. The positive-height
part is smooth. At zero every normalized secant tends to the
positive vertical direction, since its horizontal norm is
\(z^3/\sqrt{z^2+z^6}\to0\). The tangent cone is the positive
vertical ray; it cannot be the two-dimensional linear tangent cone
of a regular embedded \(C^1\) surface. Thus the vertex is singular
and no other singular point occurs.
\end{proof}

The Gauss--Bonnet identity for this example reads
\[
                             1=(-1)+(1-0)+1.
\]
Every positive-radius link is a circle. A plane also has circular
links, but has area density one at its center, whereas this horn has
density zero. Neither the Euler characteristic nor the topological
type of the link determines the local area term.

\section{Scope and attribution}

The theorem concerns the induced Euclidean metric on real definable
surfaces with finitely many \(C^2\) singularities. The proof has not
introduced assumptions that the two density limits exist or that
curvature is integrable: those facts were proved. An arbitrary ambient
metric, a higher-dimensional singular set, and an arbitrary real closed
field are different settings and are not asserted here.

Closedness and purity have actual mathematical roles. An open planar
disc has ordinary Euler characteristic one, zero curvature and zero
density at infinity, so the displayed formula without the closedness
hypothesis would fail. A plane together with a separate isolated point
has Euler characteristic two and zero curvature, with density one at
infinity; the isolated point is a regular zero-dimensional component
under the stated definition. This is exactly why purity is retained
\cite[Remark~1.4(1)]{C6PSS2026}.

\endgroup

\space
\chapter{Conical ends and Euler characteristics}
\label{ch:conical-euler}
\label{chap:conical-euler}

Grothendieck's calculation in cote~93 relates ordinary cohomology,
compact supports, and the link of an added point at infinity. We give
all three comparisons as maps of pairs or explicit homotopies. The
finiteness needed for the Euler sums follows from the recursive conical
condition and the Euclidean neighborhood-retract theorem.

Fix a field \(k\). We use singular cohomology, with the convention
\[
 H_c^q(X;k)=\operatorname*{colim}_{C\subset X\;\mathrm{compact}}
 H^q(X,X\setminus C;k).
\]
The maps in this directed system are those induced by inclusions of
pairs. For finite total cohomology write
\[
 \chi(X;k)=\sum_q(-1)^q\dim_kH^q(X;k),\qquad
 \chi_c(X;k)=\sum_q(-1)^q\dim_kH_c^q(X;k).
\]
These are the compact-support conventions of
\cite[Section~3.3, pp.~242--245]{HatcherAT}. Empty spaces have zero
cohomology in every degree. For a compact space \(L\), let
\[
 C(L)=\{v\}\sqcup\bigl(L\times(0,1]\bigr),\qquad
 C(\varnothing)=\{v\}.
\]
For nonempty \(L\) the topology is obtained by collapsing
\(L\times\{0\}\) in \(L\times[0,1]\). The convention for the empty
link retains an isolated cone vertex.

\section{Recursive conical compacta}
\label{sec:recursive-conical-compacta}

\begin{definition}[Recursive conical compacta]
\label{def:recursive-conical-compacta}
Set \(\mathcal C_{-1}=\{\varnothing\}\). For \(n\geq0\), let
\(\mathcal C_n\) be the class of compact Hausdorff spaces \(Z\)
such that every \(z\in Z\) has a closed neighborhood homeomorphic to
\(C(L)\) for some \(L\in\mathcal C_{n-1}\), by a homeomorphism
sending the cone vertex to \(z\).
\end{definition}
\sourcecredit{Alexander Grothendieck's recursive conical construction,
\cite[cote~93, scan~62]{GrothCote93}. The manuscript writes \(E_{n-1}\) at the link clause, while introducing \(C_n\) there.
The definition above explicitly specifies the recursive class used in
this chapter. }

\begin{proposition}[Euclidean realization and finiteness]
\label{prop:conical-compacta-finiteness}
Every member of \(\mathcal C_n\), for \(n\geq-1\), embeds in a
finite-dimensional Euclidean space, is a Euclidean neighborhood retract,
and is a retract of a finite simplicial complex. Its singular cohomology
over every field has finite total dimension.
\end{proposition}
\sourcecredit{Grothendieck's finiteness argument begins with local
contractibility in \cite[cote~93, scan~62]{GrothCote93}.
The established neighborhood-retract input is Hatcher's
Theorem~A.7 and Corollary~A.8,
\cite[pp.~525--527]{HatcherAT}. The proof below supplies the finite
Euclidean embedding and the induced cohomology maps.}
\begin{proof}
\label{proof:conical-compacta-finiteness}

We prove by induction on \(n\) that each member embeds in some finite
Euclidean space. The empty space has its empty embedding. Members of
\(\mathcal C_0\) are finite discrete spaces: their conical neighborhoods
are singletons, and compactness supplies a finite cover by them.

For the inductive step, an embedding \(e:L\hookrightarrow\mathbb R^m\)
of a link gives an embedding of its cone by
\[
 c_e(v)=0,\qquad c_e(\ell,t)=(t e(\ell),t)
                   \in\mathbb R^{m+1}.
\]
The map is continuous at the vertex by the quotient construction. Its last
coordinate separates positive radii from the vertex and determines the
radius; division by this positive radius then recovers \(e(\ell)\).
It is a continuous injection from a compact space to a Hausdorff space, so
it is an embedding. The empty link gives the single-point embedding.

Choose finitely many closed conical neighborhoods \(N_1,\ldots,N_s\) whose
interiors cover \(Z\), and embeddings
\(e_i:N_i\hookrightarrow\mathbb R^{d_i}\). Compact Hausdorff normality
and a finite shrinking of this cover give continuous functions
\(\varphi_i:Z\to[0,1]\), each zero on
\(Z\setminus\operatorname{int}(N_i)\), with
\(\sum_i\varphi_i=1\). One direct construction is to choose a finite
closed shrinking that still covers \(Z\), choose Urysohn functions equal
to one on the shrinking and zero outside the corresponding interior, and
divide by their everywhere positive sum.
Define the finite-dimensional map
\[
 F:Z\longrightarrow\prod_{i=1}^s\mathbb R^{d_i+1},\qquad
 F_i(z)=
 \begin{cases}
 (\varphi_i(z),\varphi_i(z)e_i(z)),&z\in N_i,\\
 (0,0),&z\notin N_i.
 \end{cases}
\]
Continuity follows by pasting on the two closed sets \(N_i\) and
\(Z\setminus\operatorname{int}(N_i)\), on whose intersection both formulas
are zero. To prove injectivity, take \(z\ne z'\) and choose \(i\) with
\(\varphi_i(z)>0\). Distinct scalar coordinates already separate the
points. Equal scalar coordinates are positive, put both points in \(N_i\),
and leave the injective coordinates \(e_i(z)\) and \(e_i(z')\) distinct
after multiplication by the same nonzero scalar. Therefore \(F\) is
injective and, by compactness, an embedding. This completes the induction.

\paragraph{Local contractibility.}
At a point \(z\) choose a closed conical neighborhood \(N=C(L)\).
For any open neighborhood \(O\) of \(z\), choose an open neighborhood
\(W\) of \(z\) contained in \(N\). Compactness of \(L\) supplies
\(a>0\) such that the truncated cone of radius at most \(a\) lies inside
\(O\cap W\). Its part of radius less than \(a\) is open in \(N\)
and lies inside the open set \(W\subset N\); hence it is open in \(Z\).
The radial homotopy \((\ell,t)\mapsto(\ell,(1-s)t)\), completed by its
vertex, contracts that neighborhood within itself. The empty link gives
an isolated point and the constant contraction. Thus every point has
arbitrarily small contractible open neighborhoods.

\paragraph{A Euclidean neighborhood retraction and a finite simplicial retract.}
The input from the literature is Hatcher's Euclidean neighborhood-retract criterion: a compact subspace of a finite Euclidean space having arbitrarily
small neighborhoods contractible inside prescribed neighborhoods is a
retract of a neighborhood. This is \emph{Algebraic Topology}, Appendix A,
Theorem~A.7, pp.~525--527, in the author's open PDF. Applying that theorem
to the explicit embedding and contractions above gives an open
\(U\subset\mathbb R^N\) and a retraction \(r:U\to F(Z)\).

Here is the finite simplicial retract construction, also the conclusion of
Hatcher's Corollary~A.8, p.~527. Identify \(Z\) with \(F(Z)\). Compactness gives \(\delta>0\) such that the \(\delta\)-neighborhood
of \(Z\) lies in \(U\). Take a cubical grid with cube diameter less
than \(\delta\),
and let \(P\) be the union of the finitely many closed cubes meeting \(Z\),
together with their faces. Then \(Z\subset P\subset U\). Triangulate
the finite cubical complex compatibly across faces. The inclusion
\(i:Z\hookrightarrow P\) and restriction \(r|_P:P\to Z\) satisfy
\(r|_P\,i=\operatorname{id}_Z\). The empty space is handled by the empty
finite simplicial complex.

For every field \(k\), the induced maps satisfy
\[
 i^*(r|_P)^*=\operatorname{id}_{H^q(Z;k)}.
\]
Thus \((r|_P)^*\) embeds \(H^q(Z;k)\) as a direct summand of
\(H^q(P;k)\). The finite simplicial cochain complex of \(P\) is finite
dimensional and zero above its finite dimension. This proves finite total
cohomology for \(Z\) over every field.

\end{proof}

\subsection{Cone and suspension charts}
\label{sec:conical-cone-suspension-charts}

For a compact Hausdorff space \(P\), write \(o\) for the vertex of
\(C(P)\) and \(\rho_P\) for its radial function:
\(\rho_P(o)=0\) and \(\rho_P([p,s])=s\) for positive radii.
We retain both poles in the suspension
\[
 \Sigma P=
 \bigl(P\times[-1,1]\amalg\{p_-,p_+\}\bigr)/
 \bigl(P\times\{-1\}\sim p_-,\quad P\times\{1\}\sim p_+\bigr).
\]
Thus \(\Sigma\varnothing\) is the discrete two-point space.
The cone and suspension are compact Hausdorff: each displayed quotient
collapses closed subsets of a compact Hausdorff space and has a closed
equivalence relation. Away from the vertex or poles, their coordinates
are \(P\times(0,1]\) and \(P\times(-1,1)\), respectively.

\begin{lemma}[Cone and suspension closure]
\label{lem:conical-cone-suspension-closure}
For every \(n\geq-1\) and every \(L\in\mathcal C_n\),
\[
 C(L),\ \Sigma L\ \in\mathcal C_{n+1}.
\]
\end{lemma}
\sourcecredit{The explicit product charts and simultaneous induction below
provide the local construction used to verify Grothendieck's compact-core
assertion in \cite[cote~93, scan~64]{GrothCote93}. They are the present
construction for the recursive classes of
Definition~\ref{def:recursive-conical-compacta}.}
\begin{proof}
\label{proof:conical-cone-suspension-closure}

\par\medskip\noindent\textbf{Shrinking a closed cone neighborhood.}\enspace
Let \(f:C(P)\to D\subset Z\) be a closed cone neighborhood of
\(z=f(o)\), where \(P\) is compact and \(Z\) is Hausdorff.
For every open neighborhood \(U\) of \(z\), the inverse image of
\(U\cap\operatorname{int}_Z D\) is an open neighborhood of the vertex.
Its inverse image in \(P\times[0,1]\) contains \(P\times\{0\}\).
A finite subcover by product neighborhoods gives \(0<b<1\) such that
\[
 f\bigl(\rho_P^{-1}([0,b])\bigr)
       \subset U\cap\operatorname{int}_Z D.
\]
This assertion also holds directly for \(P=\varnothing\).
The truncated image is compact, hence closed in \(Z\). Its part of
radius less than \(b\) is open in \(D\) and contained in
\(\operatorname{int}_Z D\), so it is open in \(Z\) and contains \(z\).
The maps \([p,s]\mapsto[p,bs]\) and \([p,t]\mapsto[p,t/b]\), with
the vertices fixed, identify the truncation with the same cone \(C(P)\).

\par\medskip\noindent\textbf{The two product diamonds.}\enspace
For compact Hausdorff \(P\) and \(0<\varepsilon<1\), put
\begin{align}
 D^+_\varepsilon(P)
  &=\{(x,t)\in C(P)\times[0,\infty):\rho_P(x)+t\leq\varepsilon\},
       \label{eq:conical-half-diamond}\\
 D^{\pm}_\varepsilon(P)
  &=\{(x,t)\in C(P)\times\mathbb R:
                        \rho_P(x)+|t|\leq\varepsilon\}.
       \label{eq:conical-signed-diamond}
\end{align}
These are compact Hausdorff. The first map is
\begin{align}
 F_+:C(C(P))&\longrightarrow D^+_\varepsilon(P),\notag\\
 {}[[p,u],r]&\longmapsto
       \bigl([p,\varepsilon r u],\varepsilon r(1-u)\bigr).
       \label{eq:conical-half-diamond-map}
\end{align}
At the inner vertex its value is \((o,\varepsilon r)\), independently
of \(p\); at the outer vertex it is \((o,0)\). The formula respects
both cone identifications and descends continuously from the product
coordinates. For a target point \((x,t)\), set \(s=\rho_P(x)\).
At \((o,0)\) the inverse is the outer vertex. Otherwise its outer
radius and inner radius are
\begin{equation}
 r=\frac{s+t}{\varepsilon},\qquad u=\frac{s}{s+t}.
 \label{eq:conical-half-diamond-inverse}
\end{equation}
For \(s>0\), the inner label is the label \(p\) of \(x\); for
\(s=0\), the inner point is the vertex. Substitution in both directions
gives the identity, including these vertex cases. Thus \(F_+\) is a
continuous bijection from a compact space to a Hausdorff space and is
a homeomorphism. For \(P=\varnothing\), it is the explicit interval
map from \(C(\{o\})\) to \(\{o\}\times[0,\varepsilon]\).

The second map uses the suspension coordinate \(a\):
\begin{align}
 F_{\pm}:C(\Sigma P)&\longrightarrow D^{\pm}_\varepsilon(P),\notag\\
 {}[[p,a],r]&\longmapsto
    \bigl([p,\varepsilon r(1-|a|)],\varepsilon r a\bigr).
    \label{eq:conical-signed-diamond-map}
\end{align}
At the positive and negative suspension poles this means
\((o,\varepsilon r)\) and \((o,-\varepsilon r)\), respectively;
the outer vertex maps to \((o,0)\). These formulas again descend
continuously through all the quotient identifications. For a target
point \((x,t)\), write \(s=\rho_P(x)\). The origin goes to the outer
vertex. Away from it, the inverse has coordinates
\begin{equation}
 r=\frac{s+|t|}{\varepsilon},\qquad a=\frac{t}{s+|t|}.
 \label{eq:conical-signed-diamond-inverse}
\end{equation}
When \(s>0\), the label \(p\) is recovered from \(x\). When
\(s=0\) and \(t\ne0\), the inverse uses the pole with the sign of
\(t\). Substitution gives both inverse identities. Compactness and
the Hausdorff property therefore make \(F_{\pm}\) a homeomorphism.
For \(P=\varnothing\), the two poles give the two halves of
\(\{o\}\times[-\varepsilon,\varepsilon]\).

Both diamonds are closed neighborhoods of \((o,0)\) in their respective
products. Indeed they contain, respectively, the open product neighborhoods
\[
 \rho_P^{-1}([0,\varepsilon/3))\times[0,\varepsilon/3),\qquad
 \rho_P^{-1}([0,\varepsilon/3))\times(-\varepsilon/3,\varepsilon/3).
\]
The first interval is open relative to \([0,\infty)\). For a closed
cone neighborhood \(f:C(P)\to D\subset Z\), choose \(\varepsilon\)
so small that its closed radial truncation lies in
\(\operatorname{int}_Z D\). The open radial subcone in these products
is then open in \(Z\). Their diamond images are compact, hence closed
in the ambient Hausdorff product, and contain the displayed open
neighborhoods there.

\par\medskip\noindent\textbf{Simultaneous induction.}\enspace
For \(n=-1\), the cone is a point and the suspension has two isolated
points. Their singleton neighborhoods have empty links, so both belong
to \(\mathcal C_0\). For the induction step, take
\(L\in\mathcal C_n\) with \(n\geq0\), and assume both closure
statements at level \(n-1\). The vertex of \(C(L)\) has the whole
cone as a closed neighborhood with link \(L\in\mathcal C_n\).
At \((\ell,t_0)\), \(0<t_0<1\), choose a closed cone neighborhood
\(f:C(P)\to D\subset L\) of \(\ell\), with
\(P\in\mathcal C_{n-1}\). For sufficiently small \(\varepsilon\),
also less than \(\min(t_0,1-t_0)\), the map
\[
 D^{\pm}_\varepsilon(P)\longrightarrow C(L),\qquad
 (x,t)\longmapsto[f(x),t_0+t]
\]
gives a closed neighborhood with cone presentation \(C(\Sigma P)\).
Its link \(\Sigma P\) belongs to \(\mathcal C_n\) by induction.
At a base point \((\ell,1)\), use instead
\[
 D^+_\varepsilon(P)\longrightarrow C(L),\qquad
 (x,t)\longmapsto[f(x),1-t].
\]
Its cone presentation is \(C(C(P))\), and its link
\(C(P)\) belongs to \(\mathcal C_n\). These maps are homeomorphisms
onto their images by their product coordinates; the neighborhood and
closedness assertions were proved above.

Each pole of \(\Sigma L\) has a closed cap homeomorphic to \(C(L)\).
For example, \([\ell,s]\mapsto[\ell,1-\delta s]\), with
\(0<\delta<1\), sends the vertex to the positive pole and gives a
positive cap with link \(L\). All other points
lie in \(L\times(-1,1)\), where the two-sided diamond gives link
\(\Sigma P\in\mathcal C_n\). For empty \(L\), the vertex and pole
cases already exhaust the spaces. This completes the simultaneous induction.
\end{proof}

\subsection{The compact core in the same class}
\label{sec:conical-core-membership}

\begin{proposition}[The recursive class of an admissible compact core]
\label{prop:conical-core-membership}
Let \(n\geq0\), let \(Y\in\mathcal C_n\), and let \(v\in Y\).
Let
\[
 h:C(L)\xrightarrow{\ \cong\ }N\subset Y,
 \qquad h(o)=v,\qquad L\in\mathcal C_{n-1},
\]
be a closed cone neighborhood with its specified admissible link.
Choose \(0<a<1\) such that
\[
 T=h\bigl(\rho_L^{-1}([0,a])\bigr)
       \subset\operatorname{int}_Y N,
 \qquad K=Y\setminus\operatorname{int}_Y T.
\]
Such radii exist, and \(K\in\mathcal C_n\). This same-index conclusion
includes \(n=0\), empty links and empty cores.
\end{proposition}
\sourcecredit{Grothendieck's compact-core class-membership assertion is
marked for verification in \cite[cote~93, scan~64]{GrothCote93}.
The explicit boundary charts below verify it for the admissible data of
Definition~\ref{def:recursive-conical-compacta}; that definition fixes
the scope of the recursive notation used here.}
\begin{proof}
\label{proof:conical-core-membership}
The shrinking argument in
Lemma~\ref{lem:conical-cone-suspension-closure} supplies the stated radii.
The core \(K\) is closed in the compact Hausdorff space \(Y\), so it
is compact Hausdorff.

For \(L=\varnothing\), the chart and its truncation are the isolated
point \(\{v\}\). The core is open and closed in \(Y\). At each of
its points, shrink an admissible cone neighborhood of \(Y\) into the
open set \(K\). The original link remains in \(\mathcal C_{n-1}\),
which proves the assertion. This covers \(n=0\): its admissible link
belongs to \(\mathcal C_{-1}=\{\varnothing\}\), and its compact
spaces are finite discrete. An empty core satisfies the definition
vacuously.

Now take nonempty \(L\), so that \(n\geq1\). The exact interior and
boundary are
\begin{equation}
 \operatorname{int}_Y T=h\bigl(\rho_L^{-1}([0,a))\bigr),\qquad
 \partial_Y T=h(L\times\{a\}).
 \label{eq:conical-core-interior-boundary}
\end{equation}
The radial set with radius less than \(a\) is open in \(N\) and lies
in \(\operatorname{int}_Y N\), so its image is open in \(Y\).
At each \(h([\ell,a])\), radial continuation
\(h([\ell,a+t])\), \(t>0\), gives points outside \(T\) approaching
the given point. It is therefore outside \(\operatorname{int}_Y T\).
Since \(T\) is closed, this proves both equalities.

At a point of \(K\setminus\partial_Y T=Y\setminus T\), shrink an
admissible cone chart into the open complement \(Y\setminus T\).
Its image is a closed neighborhood in \(K\) with its original link
in \(\mathcal C_{n-1}\).

It remains to give the charts at \(h([\ell,a])\), with \(\ell\in L\).
Compactness of \(L\) and the inclusion
\(h(L\times\{a\})\subset\operatorname{int}_Y N\) give
\(0<\eta<\min(a,1-a)\) such that
\[
 h\bigl(L\times(a-\eta,a+\eta)\bigr)
      \subset\operatorname{int}_Y N.
\]
This image is open in \(Y\). Its intersection with \(K\), using
\eqref{eq:conical-core-interior-boundary}, is the product neighborhood
\(h(L\times[a,a+\eta))\). Translating the radial coordinate identifies
it with \(L\times[0,\eta)\).

Choose a closed cone neighborhood
\(g:C(P)\to A\subset L\) of \(\ell=g(o)\), with
\(P\in\mathcal C_{n-2}\). Choose \(0<\varepsilon<\min(\eta,1)\)
so that \(g(\rho_P^{-1}([0,\varepsilon]))\) lies inside
\(\operatorname{int}_L A\). The subset
\[
 N_\ell=
 \{h([g(x),a+t]):(x,t)\in D^+_\varepsilon(P)\}\subset K
\]
is compact and hence closed in \(K\). In the displayed product
neighborhood it contains the open set
\[
 g\bigl(\rho_P^{-1}([0,\varepsilon/3))\bigr)
       \times[0,\varepsilon/3),
\]
which contains the boundary point. Its explicit cone homeomorphism is
\begin{align}
 C(C(P))&\xrightarrow{\ \cong\ }N_\ell,\notag\\
 {}[[p,u],r]&\longmapsto
 h\left(\left[g([p,\varepsilon r u]),
                     a+\varepsilon r(1-u)\right]\right).
 \label{eq:conical-core-boundary-chart}
\end{align}
At the inner vertex the first base coordinate is \(g(o)=\ell\), and
the outer vertex maps to \(h([\ell,a])\). The inverse first applies
the product-coordinate inverse of \(h\) and then \(g^{-1}\), obtaining
\((x,t)\in D^+_\varepsilon(P)\). Formula~
\eqref{eq:conical-half-diamond-inverse}, with \(s=\rho_P(x)\), gives
its two cone radii and its label, including both vertex cases.
Thus the link of this neighborhood is \(C(P)\), which belongs to
\(\mathcal C_{n-1}\) by
Lemma~\ref{lem:conical-cone-suspension-closure}. For \(P=\varnothing\),
this is an interval starting at the boundary point, with a one-point link.
Every point of \(K\) has now received the required closed cone
neighborhood. Hence \(K\in\mathcal C_n\).
\end{proof}

\section{The comparison at infinity}
\label{sec:conical-end-comparison}

\begin{lemma}[Relative compactification and the compact core]
\label{lem:conical-compact-support-comparison}
Let \(Y\) be compact Hausdorff, \(v\in Y\), and
\(X=Y\setminus\{v\}\). Let \(T\subset Y\) be a closed
neighborhood identified with \(C(L)\), with vertex \(v\), for a
compact \(L\), such that \(\partial_Y T\) is its base
\(L\times\{1\}\). Put \(K=Y\setminus\operatorname{int}_Y(T)\).
There are inverse cohomology maps induced by an inclusion and a strong
deformation retraction between \(K\) and \(X\), and specified
isomorphisms
\[
 H_c^q(X;k)\xrightarrow{\ \cong\ }H^q(Y,\{v\};k)
 \quad(q\geq0).
\]
The latter map is specified by excision and the inclusions of the pairs
\((Y,\{v\})\), \((Y,U_\varepsilon)\), and
\((X,U_\varepsilon\setminus\{v\})\), where
\(U_\varepsilon=C_{<\varepsilon}(L)\).
\end{lemma}
\sourcecredit{The conical compact-support comparison is stated in
\cite[Section~3.3, Exercise~21, p.~259]{HatcherAT}; the compact core
and radial retraction occur in
\cite[cote~93, scans~62--64]{GrothCote93}. We provide the comparison
maps, their inverses, and the empty-link case explicitly.}
\begin{proof}
\label{proof:conical-compact-support-comparison}
Write \(v=\infty\) in the cone coordinates. Complements of
neighborhoods of \(v\) are compact in \(X\), and compact subsets
of \(X\) are closed in \(Y\). Thus \(Y\) is the one-point
compactification with the convention that a compact \(X\) acquires
an isolated added point.

The following homotopy on \(X\) is defined without using compact supports:
\[
 H_s(x)=x\quad(x\in K),\qquad
 H_s(\ell,t)=\bigl(\ell,(1-s)t+s\bigr)
       \quad(\ell\in L,\ 0<t\leq1).
\]
Both formulas agree on the base \(t=1\). The sets \(K\) and
\(T\setminus\{\infty\}\) are closed in \(X\), so the pasting lemma applied
also after product with \([0,1]\) proves joint continuity. Positive radii remain
positive. Thus \(H\) is a strong deformation retraction onto \(K\). For the
inclusion \(i:K\hookrightarrow X\) and retraction \(r:X\to K\), one has
\(ri=\operatorname{id}_K\) and \(ir\simeq\operatorname{id}_X\); consequently
\[
 i^*:H^q(X;k)\longrightarrow H^q(K;k),\qquad
 r^*:H^q(K;k)\longrightarrow H^q(X;k)
\]
are inverse isomorphisms. 

For \(0<\varepsilon<1\), let
\[
 U_\varepsilon=\{\infty\}\sqcup
                 \bigl(L\times(0,\varepsilon)\bigr),\qquad
 C_\varepsilon=Y\setminus U_\varepsilon.
\]
The boundary condition on \(T\) makes \(U_\varepsilon\) open in \(Y\).
Each \(C_\varepsilon\) is a compact subset of \(X\). These compact subsets
are cofinal among all compact subsets of \(X\). Indeed, a compact
\(C\subset X\) is closed in the compact Hausdorff space \(Y\). The inverse
image of \(Y\setminus C\) in \(L\times[0,1]\) is an open neighborhood of
\(L\times\{0\}\). Compactness of \(L\), through a finite subcover of its
product neighborhoods, supplies \(\varepsilon>0\) with
\(U_\varepsilon\subset Y\setminus C\). Hence \(C\subset C_\varepsilon\).
For the empty link the same assertion holds with \(C_\varepsilon=X\).

Consider the two maps of pairs
\[
 j_\varepsilon:(X,U_\varepsilon\setminus\{\infty\})
                    \longrightarrow(Y,U_\varepsilon),\qquad
 a_\varepsilon:(Y,\{\infty\})\longrightarrow(Y,U_\varepsilon).
\]
Excision of the closed set \(\{\infty\}\), whose closure lies inside the open
set \(U_\varepsilon\), gives an isomorphism
\[
 j_\varepsilon^*:H^q(Y,U_\varepsilon;k)
          \xrightarrow{\ \cong\ }
          H^q(X,U_\varepsilon\setminus\{\infty\};k).
\]
Radial contraction of \(U_\varepsilon\) to \(\infty\) makes
\(H^q(U_\varepsilon,\{\infty\};k)=0\) in every degree. The long exact
sequence of the triple therefore makes
\[
 a_\varepsilon^*:H^q(Y,U_\varepsilon;k)
                    \xrightarrow{\ \cong\ }H^q(Y,\{\infty\};k)
\]
an isomorphism. The maps
\(j_\varepsilon^*(a_\varepsilon^*)^{-1}\) commute with the compact-support
transition maps as \(\varepsilon\) decreases, by functoriality of the
inclusions of pairs. Cofinality now gives the specified isomorphism
\[
 H^q(Y,\{\infty\};k)\xrightarrow{\ \cong\ }H_c^q(X;k).
\]

The inverse of this last isomorphism is the map in the statement.
For an empty link, \(v\) is isolated and \(C_\varepsilon=X\);
the same argument has terminal compact support \(X\).

\end{proof}

\begin{theorem}[The Euler characteristic of a conical end]
\label{thm:conical-end-euler-identity}
Let \(n\geq0\), let \(Y\in\mathcal C_n\), let \(v\in Y\), and let a closed
conical neighborhood of \(v\) have link
\(L\in\mathcal C_{n-1}\). Then \(X=Y\setminus\{v\}\)
has finite total ordinary and compactly supported cohomology over every
field, and
\[
 \chi(X;k)-\chi_c(X;k)=\chi(L;k).
\]
The equality includes empty links, isolated \(v\), and empty \(X\).
\end{theorem}
\sourcecredit{Alexander Grothendieck,
\cite[cote~93, scans~62--64]{GrothCote93}, for the recursive finiteness,
compact core, and end-link calculation. The required established
neighborhood-retract theorem and relative compactification comparison
are cited in Proposition~\ref{prop:conical-compacta-finiteness} and
Lemma~\ref{lem:conical-compact-support-comparison}.}
\begin{proof}
\label{proof:conical-end-euler-identity}
Write \(v=\infty\) in the cone coordinates.

The space \(Y\) is the one-point compactification of \(X\) with the
convention above: complements of neighborhoods of \(v\) are compact in
\(X\), and compact subsets of \(X\) are closed in \(Y\).
Choose the given conical neighborhood \(N=C(L)\) of \(v\), with
\(L\in\mathcal C_{n-1}\). Choose a radius \(a\in(0,1)\) small enough
that the closed truncated cone \(T=C_{\leq a}(L)\) lies inside
\(\operatorname{int}_Y(N)\), and rescale its radial coordinate to
\([0,1]\). Its interior in \(Y\) is exactly its vertex and its radii
strictly below one. Indeed these points have the open neighborhoods just
constructed. At a positive-radius base point, the radial path continuing
slightly beyond radius \(a\) gives points of \(N\setminus T\) approaching
it, so that point is outside \(\operatorname{int}_Y(T)\). Accordingly
\[
 K=Y\setminus\operatorname{int}_Y(T),\qquad K\cap T=L
\]
under the rescaled base identification. For the empty link, \(v\) is
isolated and \(T=\{v\}\).

There is an explicit open cover giving the requisite excision. Put
\[
 A=Y\setminus C_{\leq1/3}(L),\qquad
 B=\operatorname{int}_Y(T)=C_{<1}(L).
\]
Here \(C_{\leq1/3}(L)\) includes the vertex. It is compact, so \(A\) is
open; \(B\) is open by its definition. The cover satisfies \(A\cup B=Y\).
The radial homotopy already written retracts \(A\) onto \(K\).
The space \(B\) contracts to its vertex, and
\[
 A\cap B=L\times(1/3,1)
\]
retracts onto \(L\times\{2/3\}\). Proposition~\ref{prop:conical-compacta-finiteness} gives finite total
cohomology for \(Y\) and \(L\). In the Mayer--Vietoris sequence
\[
 H^q(Y;k)\longrightarrow H^q(A;k)\oplus H^q(B;k)
 \longrightarrow H^q(A\cap B;k),
\]
exactness bounds the dimension of the middle term by the sum of those
of the outer terms, and makes it zero in all sufficiently high degrees.
Thus \(A\), \(K\), and \(X\) have finite total ordinary cohomology.
Lemma~\ref{lem:conical-compact-support-comparison} and the sequence of
\((Y,\{v\})\) prove finite total compactly supported cohomology and
\[
 \chi_c(X;k)=\chi(Y;k)-1.
\]
The restriction \(H^0(Y;k)\to H^0(\{v\};k)=k\) is surjective:
the constant class of value one restricts to one. This includes degree
zero in the displayed equality. The Mayer--Vietoris sequence, with the
restriction maps and their difference on the overlap, now gives
\[
 \chi(Y;k)=\chi(K;k)+1-\chi(L;k).
\]
For completeness, the algebra used here is that a finite exact sequence of
finite-dimensional vector spaces has alternating sum of dimensions zero:
write the dimension of each term as the sum of the dimensions of its incoming
and outgoing images, and cancel adjacent image terms. Applied to the long
exact sequence after its vanishing ends, this proves the displayed equality.
Combining the three established equalities proves
\[
 \boxed{\chi(X;k)-\chi_c(X;k)=\chi(L;k).}
\]
For \(L=\varnothing\), the cone is the isolated point \(\infty\),
\(K=X\) is compact, \(B=\{\infty\}\), and \(A\cap B=\varnothing\).
The direct limit defining compact supports has terminal support \(X\),
so both sides of the boxed identity are zero.

\end{proof}

The preceding proof establishes the finiteness needed for the calculation
by the displayed cohomology maps.
Proposition~\ref{prop:conical-core-membership} supplies the additional
class-membership verification requested in
\cite[cote~93, scan~64]{GrothCote93}: the admissibly truncated compact
core \(K\) used here belongs to the same class \(\mathcal C_n\).
The recursive notation has the scope fixed in
Definition~\ref{def:recursive-conical-compacta}.

\section{Intervals and the circle}
\label{sec:euler-interval-circle}

\begin{example}[Ordinary and compactly supported Euler values]
\label{ex:euler-interval-circle}
For every field \(k\), the ordinary and compactly supported cohomology
of the following four spaces is given by the table. All groups above
degree one vanish.

\[
\begin{array}{c|cc|cc|rr}
 Z&H^0(Z;k)&H^1(Z;k)&H_c^0(Z;k)&H_c^1(Z;k)&\chi(Z;k)&\chi_c(Z;k)\\ \hline
 [0,1]&k&0&k&0&1&1\\
 (0,1)&k&0&0&k&1&-1\\
 {}[0,1)&k&0&0&0&1&0\\
 S^1&k&k&k&k&0&0
\end{array}
\]

\end{example}
\sourcecredit{These standard cellular and relative-cohomology
calculations realize the comparison in
\cite[cote~93, scans~56--58]{GrothCote93}; compact supports on Euclidean
space are treated in \cite[Example~3.34, p.~244]{HatcherAT}.
}
\begin{proof}
\label{proof:euler-interval-circle}

The homotopies \(x\mapsto(1-s)x\) on \([0,1]\) and \([0,1)\), and
\(x\mapsto(1-s)x+s/2\) on \((0,1)\), give their ordinary cohomology.
For a compact space \(Z\), the support \(C=Z\) is terminal in the defining
direct limit and its term is \(H^q(Z,\varnothing;k)=H^q(Z;k)\). This proves
the compact-support comparison for \([0,1]\) and \(S^1\).

The map \(t\mapsto e^{2\pi it}\) identifies the one-point compactification
of \((0,1)\) with \(S^1\), taking the adjoined point to \(1\).
Neighborhoods of the adjoined point correspond under this map because every
compact subset of \((0,1)\) stays a positive distance from both endpoints.
The relative cellular complex of \((S^1,\{1\})\) has one copy of \(k\)
in degree one and zero elsewhere. The preceding comparison by excision
therefore gives \(H_c^1((0,1);k)=k\) and zero in the other degrees.

The one-point compactification of \([0,1)\) is \([0,1]\), with the new
point equal to \(1\). The relative cellular chain complex of
\(([0,1],\{1\})\), using the oriented edge from \(0\) to \(1\), is
\(k\xrightarrow{-1}k\) in chain degrees one and zero. Its dual cochain
differential is also multiplication by \(-1\), including in characteristic
two where this scalar equals one. It follows that all compactly supported
cohomology groups of \([0,1)\) vanish.

For the circle with constant coefficients, its one-vertex, one-edge cellular
complex has zero differential: the boundary of the edge is the terminal
vertex minus the initial vertex, and both are the chosen vertex.

\end{proof}

For the partition of the closed interval into its two endpoints and open
interior, the relative computations give
\(1=1+1-1\) for compact supports. The three ordinary Euler values of
those pieces are \(1,1,1\), whose sum is \(3\). The cohomology maps
in the proof explain each value and the compact-support comparison used
in the first equality.

\begin{proposition}[Circle monodromy and the cochain complex]
\label{prop:circle-local-system-cohomology}
Let \(V\) be a finite-dimensional vector space over a field \(k\),
given the discrete topology, and let \(T\in\operatorname{GL}(V)\). The local system
\[
 E_T=(\mathbb R\times V)/\bigl((t+1,w)\sim(t,Tw)\bigr)
\]
on \(S^1=\mathbb R/\mathbb Z\) has positive monodromy \(T\).
Its singular cochains are cochain homotopy equivalent to
\[
 0\longrightarrow V\xrightarrow{\ T-I\ }V\longrightarrow0
\]
in degrees zero and one. Consequently
\[
 H^0(S^1;E_T)\cong\ker(T-I),\qquad
 H^1(S^1;E_T)\cong V/(T-I)V,
\]
all higher groups vanish, and
\(\chi(S^1;E_T)=\chi_c(S^1;E_T)=0\).
For the one-dimensional system \(T=-I\) in characteristic different
from two, both groups vanish; in characteristic two this is the constant
system, with one-dimensional groups in degrees zero and one.
\end{proposition}
\sourcecredit{The local-coefficient framework and the universal-cover
comparison are given in \cite[Section~3.H, pp.~328--329, 333--334]{HatcherAT}.
Grothendieck's finite-rank Euler calculation appears in
\cite[cote~93, scan~60]{GrothCote93}.
We specify the monodromy convention and the chain maps below.}
\begin{proof}
\label{proof:circle-local-system-cohomology}

Let \(V\) be a finite-dimensional \(k\)-vector space, given the discrete
topology for the local-system bundle, and let
\(T\in\operatorname{GL}(V)\) be the monodromy around the positively
oriented circle. A concrete local system with this monodromy is the bundle
\[
 E_T=(\mathbb R\times V)/\bigl((t+1,v)\sim(t,Tv)\bigr).
\]
Lifting a positive circuit from \(0\) to \(1\) and keeping the vector
coordinate constant transports \([0,v]\) to \([1,v]=[0,Tv]\).
A cochain on the base, expressed in the lifted fiber coordinates, consequently
satisfies \(f(g\sigma)=T^{-1}f(\sigma)\), where \(g(t)=t+1\).
This fixes the inverse appearing in the module convention.

Write \(R=k[g,g^{-1}]\), and regard \(V\) as a left \(R\)-module with
\(g\) acting by \(T^{-1}\). Cohomology with these local coefficients is
computed by \(\operatorname{Hom}_R(S_*(\mathbb R;k),V)\), where the action
on singular chains is by deck translations. This module description is
treated in Hatcher, section 3.H, pp.~328--329 and 333--334. The following
comparison supplies the two-term complex explicitly.

Let \(P_1=Re_1\), \(P_0=Re_0\), and
\(\partial e_1=(g-1)e_0\). With augmentation
\(\epsilon:R\to k\), this is a free resolution of \(k\): multiplication
by \(g-1\) is injective, and a Laurent polynomial has augmentation zero
exactly when it is divisible by \(g-1\). Map \(e_0\) to the singular
vertex \(0\), and \(e_1\) to the singular path from \(0\) to \(1\).
This defines an augmented \(R\)-linear chain map \(j:P_*\to S_*\).
An explicit left inverse \(q:S_*\to P_*\) is
\[
 q_0([x])=g^{\lfloor x\rfloor}e_0,\qquad
 q_1(\sigma)=
 \frac{g^{\lfloor\sigma(1)\rfloor}-g^{\lfloor\sigma(0)\rfloor}}{g-1}e_1,
 \qquad q_d=0\quad(d\geq2).
\]
The quotient is a Laurent polynomial. Its formula proves
\(\partial q_1=q_0\partial\). For a singular two-simplex, the contributions
of its three oriented edges telescope, so \(q_1\partial=0\). The higher
chain equations are zero equations, and \(qj=\operatorname{id}_{P_*}\).

For clarity, these maps also give the cohomological comparison, rather than
only a count of cells. Both augmented complexes are exact: for the singular
complex this follows from contractibility of \(\mathbb R\). Singular chain
modules are free over \(R\), choosing one simplex from each deck orbit.
Construct an \(R\)-linear homotopy between \(jq\) and the identity
inductively. In degree zero the difference has augmentation zero and hence
lifts through \(\partial:S_1\to S_0\). In degree \(d\), after the lower
homotopy components have been chosen, the residual
\(\operatorname{id}-jq-h_{d-1}\partial\) lands in
\(\ker(\partial:S_d\to S_{d-1})=\operatorname{im}\partial\);
choose its lifts on a free \(R\)-basis. Thus \(j\) and \(q\) are chain
homotopy inverses. Precomposition gives cochain homotopy inverses after
applying \(\operatorname{Hom}_R(-,V)\).

In the resulting two-term cochain complex, evaluation on \(e_0,e_1\)
gives the differential \(T^{-1}-I\). The degreewise maps
\(F^0=I\), \(F^1=-T\) give an isomorphism to the complex with
differential \(T-I\), because
\[
 (-T)(T^{-1}-I)=T-I.
\]
We have therefore proved, with the coefficient convention and comparison
maps specified, that the cohomology is computed by
\[
 0\longrightarrow V\xrightarrow{\ T-I\ }V\longrightarrow0
       \qquad\text{in degrees zero and one}.
\]
Consequently
\[
 H^0(S^1;E_T)=\ker(T-I),\qquad
 H^1(S^1;E_T)=V/(T-I)V,
\]
up to the displayed cochain identifications, and all higher groups vanish.
Writing \(d=\dim_k V\) and \(r=\operatorname{rank}(T-I)\), both groups
have dimension \(d-r\). Thus \(\chi(S^1;E_T)=0\). Compactness makes
\(H_c^*(S^1;E_T)=H^*(S^1;E_T)\) through the terminal support \(S^1\),
and its compactly supported Euler characteristic is also zero.
For \(V=k\) and \(T=-I\), the differential is multiplication by
\(-2\). It is invertible when the characteristic differs from two.
In characteristic two, \(-I=I\), and the differential is zero.

\end{proof}

\section{End links in the elementary models}
\label{sec:elementary-end-links}

\begin{example}[Euclidean and interval end links]
\label{ex:euler-end-links}
For \(n\geq1\), Euclidean space has end link \(S^{n-1}\), and
\[
 \chi(\mathbb R^n;k)=1,\qquad
 \chi_c(\mathbb R^n;k)=(-1)^n,\qquad
 \chi(S^{n-1};k)=1+(-1)^{n-1}.
\]
The open interval has a two-point end link and Euler difference two;
the half-open interval has a one-point end link and Euler difference one.
For \(\mathbb R^0\), the end link is empty and the difference is zero.
\end{example}
\sourcecredit{Alexander Grothendieck,
\cite[cote~93, scans~58, 62--64]{GrothCote93};
\cite[Example~3.34, p.~244, and Section~3.3, Exercise~21, p.~259]{HatcherAT}.
The zero-dimensional convention is made explicit here.}
\begin{proof}
\label{proof:euler-end-links}
The map
\[
 x\longmapsto\left(\frac{2x}{1+\lVert x\rVert^2},
             \frac{\lVert x\rVert^2-1}{1+\lVert x\rVert^2}\right)
\]
is a homeomorphism from \(\mathbb R^n\) to the complement of the
north pole in \(S^n\); its inverse divides the first \(n\)
coordinates by one minus the last coordinate. As \(\lVert x\rVert\)
tends to infinity, the image tends to the north pole. Neighborhoods of
the pole correspond to complements of compact subsets, so this map
extends to a homeomorphism of the one-point compactification with
\(S^n\). A small spherical cap at the pole is the cone on
\(S^{n-1}\): geodesic distance is its radial coordinate and the unit
tangent direction is its link coordinate. The sphere \(S^0\) is a
finite discrete space; induction on this same local cone description
puts \(S^m\) in \(\mathcal C_m\).

Radial contraction of \(\mathbb R^n\) to the origin gives its ordinary
cohomology. The relative cellular cochain complex of \((S^n,\{v\})\)
has one copy of \(k\) in degree \(n\) and zero elsewhere. The maps
of Lemma~\ref{lem:conical-compact-support-comparison} give the stated
compact-support groups. The sphere's cellular complex gives
\(\chi(S^{n-1};k)=1+(-1)^{n-1}\), including the two zero-cells
when \(n=1\). The identity is therefore
\[
 1-(-1)^n=1+(-1)^{n-1}.
\]
The compactifications and their maps for the two intervals were given
in Example~\ref{ex:euler-interval-circle}. A neighborhood of the added
point in their compactifications has, respectively, two radial
branches or one radial branch. Their links therefore consist of two
points or one point. Finally \(\mathbb R^0\) is compact, so the
added point is isolated, its link is empty, and terminal compact support
gives \(\chi=\chi_c=1\).
\end{proof}
\space
\backmatter
\microtypesetup{protrusion=false}
\bibliographystyle{seriesnat}

\end{document}